\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{longtable}
\usepackage{booktabs,enumitem,indentfirst,tabularx,xurl,xcolor}
\usepackage[unicode,colorlinks=true,urlcolor=blue,linkcolor=blue,linktoc=all,citecolor=blue,pagebackref]{hyperref}
\renewcommand*{\backrefalt}[4]{\ifcase#1\or Cited on p.~#2.\else Cited on pp.~#2.\fi}

\usepackage{needspace}
\hypersetup{pdfauthor={Baiying Liu},pdftitle={The Critical Line for Rankin--Selberg L-Functions and Automorphic Tensor Products}}
\makeatletter
\newcommand{\ps@rsheads}{
  \def\@oddhead{\hfil\normalfont\small\scshape
    \ifodd\value{page}Standard and Rankin--Selberg zeros\else Baiying Liu\fi\hfil}
  \let\@evenhead\@oddhead
  \def\@oddfoot{\hfil\normalfont\thepage\hfil}
  \let\@evenfoot\@oddfoot}
\renewcommand*{\@pnumwidth}{2.4em}
\renewcommand*{\@tocrmarg}{3.2em}
\renewcommand*{\l@subsection}{\@dottedtocline{2}{1.5em}{3.8em}}
\renewcommand*{\l@section}[2]{\ifnum\c@tocdepth>\z@
    \addpenalty{-\@highpenalty}\vskip 1em plus 1pt
    \begingroup\bfseries\@dottedtocline{1}{0em}{3.2em}{#1}{#2}\endgroup
  \fi}
\makeatother
\newcommand{\paperpart}[1]{\par\Needspace{11\baselineskip}\addvspace{2.5ex}\refstepcounter{part}\expandafter\def\csname @currentlabelname\endcsname{#1}\addcontentsline{toc}{part}{\thepart\hspace{1em}#1}{\raggedright\Large\bfseries Part~\thepart.\quad #1\par}\nobreak}
\makeatletter
\let\rsparttoc\l@part
\renewcommand*{\l@part}[2]{\Needspace{7\baselineskip}\rsparttoc{#1}{#2}}
\makeatother
\newcommand{\sectionopening}[1]{#1\par\smallskip}
\newcommand{\proofstep}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\title{The Critical Line for Rankin--Selberg $L$-Functions and Automorphic Tensor Products}
\author{Baiying Liu}
\date{}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\A}{\mathbb A}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\Ga}{\Gamma_{\R}}
\newcommand{\Gb}{\Gamma_{\C}}
\newcommand{\id}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\ve}{^{\vee}}

\newcommand{\Ps}{\mathcal P}
\newcommand{\Zs}{\mathcal Z}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\mult}{\operatorname{mult}}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\rank}{\operatorname{rk}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Int}[1]{\frac{1}{2\pi\ii}\int_{(#1)}}
\newcommand{\half}{\tfrac12}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{statement}[theorem]{Statement}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\numberwithin{equation}{section}
\makeatletter
\def\BR@citex[#1]#2{\leavevmode\Hy@backout{#2}\BRorg@citex[{#1}]{#2}}
\makeatother
\begin{document}
\maketitle

\begin{abstract}
The result of this paper is reconstructed from the Lean files posted on GitHub
by the anonymous author \textit{constantterm} \cite{CT}.
Let $F$ be a number field, and let $\pi$ and $\tau$ be unitary cuspidal
automorphic representations of $\GL_n(\A_F)$ and $\GL_m(\A_F)$.
For isobaric sums of real twists of such representations we give
proofs from the cited literature of the entire
continuation, order one and functional equation of the standard and
Rankin--Selberg completions $\Xi$ after removal of the poles, and of
recognition from almost all Satake parameters.
Applying the standard zero assertion (StdRH) of
\cite[Definition~1.1]{LiuGrand} in ranks at least two, the Hecke
character result of \cite[Theorems~A.1 and~1.1(2)]{LiuFR} in rank one,
and the unitary correspondence of \cite[Proposition~61.5]{LiuGroup}
with (Tr) and (Grp) of \cite[\S\S61.9--61.10]{LiuGroup}, we obtain
$\Re s=\tfrac12$ for every zero of $\Xi_{\pi\times\tau}$.
Matching at almost all places suffices by Proposition~\ref{prop:input}.
A real shift $x$ translates the zero line to $\Re s=\tfrac12-x$.

We also prove a second-order sign inequality for a numerical functional
on classes of divisors (Theorem~B). Let $N_0$ be such a functional
satisfying condition (N) and the real steadiness bound (I5),
let the polytope systems of (I4) with growth condition (H2) be given,
let $H$ be convex, and let $\xi$ be a finite real combination of
products of $n$ divisors dominated by $H$. Suppose moreover that
\[
 [H]\xi=\sum_{a}\alpha_a[D_a]\prod_{i=1}^n[u_{ai}]
\]
with $\alpha_a\in\R$, effective divisors $D_a$ and divisors $u_{ai}$,
all dominated by $H$. Under this decomposition hypothesis we prove
\[
 (-1)^nN_0(\xi^2)\ \ge\ -\,nC_n2^{4n+1}
   \Big(\sum_{a}|\alpha_a|\sqrt{N_0([D_a]H^{2n-1})}\Big)^2 ,
\]
where $C_n$ is an explicit constant depending only on $n$.
In addition, we prove a limiting criterion for the supremum $b_D$ of the real
parts of the zeros of $\Xi_D$, for every finite product $D$ of unitary
factors: $b_D$ is the limit, as the scale tends to infinity, of an
exponent computed at each scale from the pole and gamma data of $D$ and
the local roots at finitely many prime powers. No single scale is shown
to determine $b_D$.
We further prove that for every finite set of unitary cusps of rank at
most $r$ and every compact subset of $\max(\tfrac12,1-\tfrac2r)<\Re s<1$
there are unitary Hecke characters $\chi$ of arbitrarily large prime
conductor for which every $L_f(s,\tau\otimes\chi)$ is nonzero on that
set.
Applying in addition (Tr) and (Grp) of \cite[\S\S61.9--61.10]{LiuGroup}
with \cite[Theorem~61.355 and Lemma~61.373]{LiuGroup}, and (I1) over
every number field, we show that every unitary cuspidal representation
of $\GL_2(\A_F)$ is tempered at every place; we obtain this from
unitary lifts of all its tensor powers that match at every place. For factors matching finite-image Artin data up to unitary
norm twists, we obtain the critical-line assertion by applying
\cite[Corollary~1.2]{ERH}, which places the zeros and poles of Artin
$L$-functions in the open strip on the central line.
\end{abstract}
\tableofcontents

\section{Introduction}\label{sec:intro}

\sectionopening{In this paper, we study the zeros of standard and
Rankin--Selberg $L$-functions of unitary cuspidal automorphic
representations of general linear groups over number fields. The result
is reconstructed from the Lean files posted on GitHub by the anonymous
author \textit{constantterm} \cite{CT}
(\href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Results/Main.lean}{the statement of the results at revision 9924a353}).}

Let $F$ be a number field. A \emph{unitary factor} $D$ is either a
unitary cuspidal automorphic representation $\pi$ of $\GL_n(\A_F)$ or a
pair $\pi\times\tau$ of such representations, of ranks $n$ and $m$. Let
$\Xi_D$ be the entire completion of $L(s,D)$ after removal of its poles
(Section~\ref{sec:notation}). The zero assertion of Theorem~A is
\begin{equation}\label{eq:targetintro}
 \Xi_D(\rho)=0\ \Longrightarrow\ \Re\rho=\tfrac12 .
\end{equation}
For pairs we prove~\eqref{eq:targetintro} in Theorem~A(d) by
applying the standard zero assertion and the unitary tensor
matching specified below. Theorem~B concerns a separate geometric
approach to standard zeros. It gives a signed inequality for a
numerical functional on divisor classes.

The continuation, order and functional equation of
the completions are due to Jacquet, Piatetski-Shapiro and Shalika
\cite{JPSS}, Shahidi \cite{Sh81} and M{\oe}glin and Waldspurger
\cite{MW89}. Recognition from almost all Satake parameters is strong
multiplicity one \cite{JS81}, and the nonvanishing on $\Re s=1$ is due to
Jacquet and Shalika \cite{JS76} and Shahidi \cite{Sh81}. The tensor
products of ranks $(2,2)$ and $(2,3)$ are due to Ramakrishnan \cite{Ra}
and Kim and Shahidi \cite{KS}. We give self-contained proofs in the
normalization used here.

\proofstep{Rank one and related results}
For the Riemann zeta function see \cite{LiuZeta}, and for Dirichlet
$L$-functions see \cite{LiuDir,Sernau}.
For a zero-free half-plane $\Re s>7/8$ for all Dirichlet $L$-functions
and all finite-order Hecke $L$-functions over $\Q(\sqrt{-3})$ see also
\cite[Theorem~1.1]{OpenQRH}, and for the exclusion of Landau--Siegel
zeros see also \cite[Theorem~1]{OpenLS}, which gives
$(1-\beta)\log q\ge c$, with an absolute constant $c>0$, for every real
zero $\beta\in(0,1)$ of every primitive nonprincipal real Dirichlet
$L$-function of conductor $q\ge3$. For Dedekind zeta functions,
Axiom Math \cite{AxiomTR} and \cite{LiuCM} treat totally real
and CM fields. For general number
fields see \cite{LiuDed,LiuFrob,LiuPlane,ERH,Scott}.
For finite-order Hecke characters over number fields, see also
Liu's trace comparison in \cite{LiuTrace}.
The rank-one ingredient for arbitrary unitary Hecke characters is
\cite[Theorems~A.1 and~1.1(2)]{LiuFR}.
For every unitary Hecke character of every number field see also
\cite[Theorem~1.2]{OpenHecke}, which computes the divisor of the
completed Hecke $L$-function and places all its zeros on $\Re s=\half$.
For the approach via
arithmetic tensor geometry see \cite{LiuRHv1,OpenATG}.

For algebraic Weil parameters see \cite{Goel}, and for elliptic
curves over $\Q$ and their symmetric powers see \cite{OpenEC}.
For finite-image twists, over any number field, of the symmetric powers
of a non-CM elliptic curve over $\Q$ see also
\cite[Theorem~1.1]{OpenATC}, which places every zero in $\Re s>0$ of
the partial $L$-function on $\Re s=\half$ in unitary normalization.
The standard assertion in (I1) below ranges over all unitary
cuspidal representations, beyond these particular families.
For every unitary cuspidal representation of $\GL_n(\A_F)$, in every
rank and over every number field, see also \cite[Theorem~1.1]{OpenGRH},
which places all zeros of the completed standard $L$-function on
$\Re s=\half$.

\proofstep{Two mechanisms}
\begin{enumerate}
\item Apply the first matching of (I2) to identify the partial
Euler product of $\pi\times\tau$ with a product of standard partial
Euler products. By (I1) and Proposition~\ref{prop:input}, each is
nonzero in $\half<\Re s<1$. Restoring the omitted factors introduces
no zeros there. Reflection and boundary nonvanishing give
\eqref{eq:targetintro} by Corollary~\ref{cor:pairline}.
\item For the sign step, a tensor-power argument converts first-order
positivity of a numerical functional into the second-order inequality of
Theorem~B. The second-order sign enters only through
Theorem~\ref{thm:finitecost}.
\end{enumerate}

\subsection{Main results}\label{sec:mainresults}

\sectionopening{In this subsection, we state Theorems~A and~B and list
the ingredients (I1)--(I7) they use. The notation is fixed in
Section~\ref{sec:notation}, and the proofs are outlined in
Section~\ref{sec:outline}.}

In Theorem~A(d) we apply (I1) and the first matching of (I2)
over $F$, with the analytic properties (I3) established in
Proposition~\ref{prop:input}. This argument requires neither (H2) below
nor the Ramanujan conjecture. Theorem~B applies (I4), including
(H2) and (N), and (I5) to the data of (I6). Neither theorem uses (I7).

\begin{enumerate}
\renewcommand{\labelenumi}{(I\arabic{enumi})}
\item \emph{Standard zeros} (\S\ref{sec:one}). The target
assertion~\eqref{eq:target} for every standard unitary factor $D=\pi$:
\[
  \Xi_D(\rho)=0\quad\Longrightarrow\quad\Re\rho=\half
  \qquad\text{for every unitary cuspidal }D=\pi .
\]
Applying $\mathrm{(StdRH)}_{F,n}$ of
\cite[Definition~1.1]{LiuGrand}
for $n\ge2$ and \cite[Theorems~A.1 and~1.1(2)]{LiuFR} for $n=1$
gives (I1). Indeed $H_U=\widehat\Xi_D$ in \eqref{eq:xi} for
$U=(\pi)$, and $C_D^{s/2}$ has no zeros. For $\pi=\nu^{-\ii t}$
the clearing factor is $(s-\ii t)(s-1-\ii t)$.
Applying \cite[Theorem~4.1]{LiuGrand} gives the equivalent
one-sided integer estimate.
For the implication from standard zeros to pair zeros under a weak
match see also \cite[Theorem~2.5(3)]{LiuGrand}.
\item \emph{Functorial tensor product} (Statement~\ref{hyp:weak}).
For each pair of unitary cusps over $F$ there is a unitary list over
$F$ with good roots $\{\alpha_{vi}\beta_{vj}\}_{i,j}$. For each
unitary list over $F$ of rank $d$ there is a unitary list over $\Q$
of rank $[F:\Q]d$ with polynomial at almost every rational prime $p$
equal to
\[
 \prod_{v\mid p}\prod_j (1-\alpha_{vj}U^{f_v}),
 \qquad q_v=p^{f_v},
\]
where the $\alpha_{vj}$ are the roots of the given list. Each
matching is required outside some finite set of places.
For both matchings, with the local parameters at every place given by
the tensor product and by induction, see also
\cite[Theorem~1.3]{OpenLR}, which proves functoriality for algebraic
operations, restriction and induction over number fields.

\noindent For the pair zeros in Theorem~A(d) the first matching
suffices together with (I1) and (I3). The identification of
completions in Theorem~A(e) uses in addition the matching at every place,
as in Proposition~\ref{prop:tensorred}: at every place $v$ of $F$ the
parameter of $\pi_v$ tensored with that of $\tau_v$ is isomorphic to the
direct sum of the parameters of the $\sigma_{j,v}$.
For all unitary lists this matching at every place is
Theorem~\ref{thm:T3-every}. Its proof applies (Tr) and (Grp) of
\cite[\S\S61.9--61.10]{LiuGroup} with \cite[Lemmas~61.367, 61.369
and~61.373 and Theorem~61.355]{LiuGroup}, and applies (I1) over every
number field in the role of (GRH) of \cite[\S61.10]{LiuGroup}, through
\cite[Lemma~61.373]{LiuGroup}.

Applying (Tr) and (Grp) of \cite[\S\S61.9--61.10]{LiuGroup} gives
a frame satisfying the correspondence condition (Corr) of
\cite[\S61.10]{LiuGroup} over $F$, embedded in $\overline{\Q}$, that is,
the laws (C) and (A) for the relation $T$ of
\cite[Definition~61.12]{LiuGroup}; the laws (C$'$) and (U) hold by that
definition. These four laws give the first matching by
\cite[Proposition~61.5]{LiuGroup}.
By the two assertions of \cite[Proposition~61.5]{LiuGroup}, the
two cusps correspond to unitary representations, and the tensor
product of these corresponds to a unitary list. Outside the union of the three exceptional sets the
eigenvalues of that tensor product are the products $\alpha_{vi}\beta_{vj}$, with multiplicity.

Over any number field, applying \cite[Theorem~12.43]{LiuSel}
with (SH) and TCM (\cite[Definitions~12.2 and~9.1]{LiuSel})
gives a weak isobaric product. Part~(d) of that theorem gives the required
unitary product when either factor is tempered almost everywhere.
The weak matching alone allows real shifts.

Over totally real fields, applying \cite[Theorem~16.13]{LiuFunct}
with the ingredients of Theorem~10.1 and the paragraph ``Local component input'' of
\S15 there gives the first matching when one factor has rank two or
is tempered everywhere. In these cases the match holds at every
place. The same theorem gives a unitary product with finite-place
matching when one factor has rank at most six, is essentially
self-dual of rank seven, or is tempered at one unramified finite
place.

Applying (SH) of \cite[Definition~12.2]{LiuSel} to each cusp
over $F$ gives weak induction to $\Q$. Applying \cite[Lemma~N.2]{LiuSel}
removes every real shift. Concatenation gives the second matching,
since reversing the factor $X^{f_v}-\alpha_{vj}$ of
\cite[\S61.9, (Tr3)]{LiuGroup} gives $1-\alpha_{vj}U^{f_v}$.
\item \emph{Analytic properties} (Proposition~\ref{prop:input}).
The only poles of $\Lambda_D$ are the indicated simple poles at
$z,1+z$. Both functions in~\eqref{eq:xi} obtained by clearing them
are entire of order one. For $D^\vee$ take the dual of each representation.
There is a constant $W_D$, $|W_D|=1$, such that
\[
 \Xi_D(s)=W_D C_D^{1/2-s}\Xi_{D^\vee}(1-s).
\]
At each finite place and for each archimedean shift one has
$|\alpha_{v\ell}|\le q_v^\theta$, $\Re\mu\ge-\theta$,
where $\theta<1/2$ for standard factors and $\theta<1$ for pairs.

\noindent Proposition~\ref{prop:input} gives these properties from
the results cited in \S\ref{sec:two}. They suffice for
Lemma~\ref{lem:growth} without a Ramanujan bound.
\item \emph{Polytope systems for finite sets of weights}
(Corollary~\ref{cor:localgl} and Theorem~\ref{thm:copiesgl}).
Here $E$ is a real vector space whose evaluations are all additive maps
$E\to\R$, and $N_0$ is
a real linear functional on the algebra $\mathcal C(E)$ of classes of
divisors on $E$. For every finite
set $A\subset E$ there are a finite-dimensional $\Q$-subspace
$E_A\subseteq E$ containing $A$, a polytope system $\Sigma_A$ with weight
space $E_A$ satisfying the hypotheses of Theorem~\ref{thm:copiesgl}, and
a real number $c_A\ne0$ with $N_{\Sigma_A}=c_AN_0$ on classes of divisors
from $E_A$.

\noindent The hypotheses of Theorem~\ref{thm:copiesgl}, for
$\Sigma=\Sigma_A$, are: $\Sigma$ is an
admissible polytope system with central weights on the
realization $R_\Q^{\mathcal U}\subseteq R_{\Q(T)}^{\mathcal U}$, or on a
countable ultrapower of it, with nonzero finite-dimensional rational
weight space $E_A$, and
\begin{enumerate}
\item[(H1)] the counting hypotheses \eqref{eq:polyup15},
\eqref{eq:polylow15} of Corollary~\ref{cor:polytopes15}, with a
numerical functional $N_0$ of degree $d\ge1$ satisfying the linear and
empty-intersection relations;
\item[(H2)] Hypothesis~\ref{hyp:growth40}.
\end{enumerate}
\noindent Theorem~B applies in addition, on $E$ and $N_0$, condition~(N) of
\S\ref{sec:gluegl}, with $d=2n$:
\begin{enumerate}
\item[(N)] $N_0$ vanishes on products of $k\ne 2n$ classes of divisors, and
$N_0([D][P_1]\cdots[P_{2n-1}])\ge0$ for every effective divisor $D$ and all
convex $P_i$.
\end{enumerate}
\noindent Under the polytope clause of Corollary~\ref{cor:localgl} all $c_A$ have
one sign, and the positivity in~(N) holds if and only if that sign is
positive; so in this setting (N) is a normalization of the sign of $N_0$
(\S\ref{sec:gluegl}).
For the degree and positivity convention in (N) compare
\cite[Definition~51.556]{LiuGrand}, with $d=2n$ and $N=N_0$.
The volume normalization in \cite[Definition~51.557(V)]{LiuGrand}
fixes the value on one cube. To check the proportionality in (I4)
for two degree-$d$ functionals, one needs the same $c_A$ for all
polytopes $P$ over $E_A$ in
$N_{\Sigma_A}([P]^d)=c_A N_0([P]^d)$.
Indeed, substitute $P=\sum_{i=1}^d m_iP_i$ for all positive integers
$m_i$. The two polynomials agree on this grid, hence identically by
successive univariate interpolation. Comparing the coefficients of
$m_1\cdots m_d$ and dividing by $d!$ gives proportionality on mixed
products, and every divisor is a difference of two support functions.
Theorem~B requires the systems in (I4) for the given family of
weights, with this proportionality and the growth bound (H2).
\item \emph{Steadiness} (\eqref{eq:steady}, \S\ref{sec:geo}).
For a linear function $u$ write $P(u)=u^+$ and $F(u)=[P(u)]$ for the
class of its positive part (\S\ref{sec:c05-lines}); this $F$ has nothing to
do with the number field $F$. For any $a,u_2,\ldots,u_d\in E$ require
\[
 \sup_{0\le t\le1} N_0\left(F(ta)\prod_{j=2}^d F(u_j)\right)
                  <\infty .
\]
The expression $F(ta)$ here takes the positive part
\emph{after} evaluating the divisor $ta$.

\noindent Applying the chain criterion of
\cite[Definition~51.12 and Proposition~51.13]{LiuGrand} with
$r=n$, $N=N_0$ and $f(u)=F(u)$ gives (I5) on the same exponent
space whenever every sequence summable for the specified gauge
is seen by chains.

\noindent For rational $t$ this follows from (I4) once $c_A>0$, that is,
under~(N) (\S\ref{sec:gluegl}); for real $t$ it is an ingredient. It cannot be derived
from additive hypotheses such as (N), (C1)--(C6) and the polytope clause of
Corollary~\ref{cor:localgl} (Proposition~\ref{prop:steadynogo}). By
Corollary~\ref{cor:steadystructure} it suffices to have a real
vector space structure on $E$ for which~\eqref{eq:steady} holds.
\item \emph{Domination} (the hypotheses on the data in
Theorem~\ref{thm:signedgl}). Call a divisor $v$
\emph{dominated} by a convex $H$ if $H+v$ and $H-v$ are convex.
Let $H$ be convex, $A'$ a
finite index set, $\alpha_a\in\R$, $D_a$ effective divisors dominated by $H$, and
$u_{ai}$ $(1\le i\le n)$ divisors dominated by $H$. Let
$\xi=\sum_l\beta_l\prod_{i=1}^n[v_{li}]$ be a finite real combination of
products of $n$ divisors $v_{li}$ dominated by $H$.

\noindent These are conditions on the classes whose sign is estimated, not
on any model. From them Step~3 of the proof of Theorem~\ref{thm:signedgl}
proves the cone bounds of Hypothesis~\ref{hyp:models}(2) required by
Proposition~\ref{prop:powercriterion}, so those bounds are not separate ingredients.
\item \emph{Base ring} (Hypothesis~\ref{hyp:opringnd}). Needed only to
carry the polytope systems of (I4) by a coefficient ring $K$ other than
$R_\Q^{\mathcal U}$ and its countable ultrapowers. Ranked lattices are
defined before Hypothesis~\ref{hyp:opringnd}.
$K=\mathrm{Op}(\mathcal L)$ for a ranked lattice $\mathcal L$, and
$F\supseteq K$ is a second ring with a rank $\rho$ extending that of $K$ and
a $\mathcal G$-action extending that on $K$.
\begin{enumerate}
\item[(O1)] $K$ is a regular rank ring in the sense of \S\ref{sec:lifts}. It
is complete, contains $\Q$ centrally, and contains an element of rank
strictly between $0$ and $1$. $\mathcal G$ acts on $K$ by rank-preserving
ring automorphisms.
\item[(O2)] Every $z\in K$ has a carrier. Elements of $K$ with disjoint
carriers commute, and the rank of their product is the product of their
ranks.
\item[(O3)] If $g\in\mathcal G$ fixes a countable set $T$ pointwise and
$Z\subseteq K$ is countable, some unit $\theta\in K$, with a carrier
disjoint from $T$, satisfies $\theta z\theta^{-1}=gz$ for all $z\in Z$.
\item[(E)] For every finite $\mathcal J$, $X\mapsto X^\sharp$ maps admissible
subgroups of $\mathcal L^{\mathcal J}$ to admissible submodules of
$H^{\mathcal J}$, $H=K_K$. It commutes with finite sums and with images by
integer matrices, and $\ell(X^\sharp)=\operatorname{rk}X$.
\item[(i)] (Separation in the lattice.) The power estimate
\eqref{eq:powernd} holds with some $a>0$, with admissible
$X\subseteq\mathcal L^A$ and $m^{\mathcal L}$ in place of admissible
$X\subseteq H^A$ and $m$.
\item[(O1$_F$)] (The ring $F$.) $F$ is a regular rank ring containing $\Q$
centrally, and $\mathcal G$ acts on it by rank-preserving ring automorphisms.
\item[(O2$_F$)] (Carriers in $F$.) Every $z\in F$ has a carrier. Elements of
$F$ with disjoint carriers commute, and the rank of their product is the
product of their ranks.
\item[(ii$'$)] (Serving.) If $g\in\mathcal G$ fixes a countable set $T$
pointwise and $Z\subseteq F$ is countable, some unit $\theta\in K$, with a
carrier disjoint from $T$, satisfies $\theta z\theta^{-1}=gz$ for all
$z\in Z$. In addition, one of the following holds.
\begin{enumerate}
\item[(ii$'$a)] (Uniform serving.) The same holds with $Z$ replaced by the
set $F_C$ of all elements of $F$ carried by an arbitrary countable $C$.
\item[(ii$'$b)] (Involution.) $F$ has a rank-preserving involutive
anti-automorphism ${}^*$ that preserves $K$, fixes $\Q$ and commutes with
$\mathcal G$. Every element of $F$ has a Moore--Penrose inverse, and the
units $\theta$ above can be taken orthogonal.
\end{enumerate}
\item[(iv$_0$)] (Base points.) $K\subseteq F$ has nominal points
$(J,\mathcal V,p)$ in the sense of \S\ref{sec:productpv}, including
$\rho(p_\varpi(s))\to\rho(s)$, and these points respect carriers
(Definition~\ref{def:respectnd}). Nothing is assumed about points of rings
derived from $K\subseteq F$.
\end{enumerate}
\noindent From (O1)--(O3), (E) and (i), Lemma~\ref{lem:shtgroundnd} gives
the hardness ingredient (Hypothesis~\ref{hyp:hardnd} with $D_1=K$). From
(O1)--(O3), (O1$_F$), (O2$_F$), (ii$'$) and (iv$_0$),
Proposition~\ref{prop:opsitend} proves that $K\subseteq F$ is a site model
with $\Lambda=\Q$ and nominal points that respect carriers. Under (ii$'$b)
this is a site model as defined in \S\ref{sec:productpv}. Under (ii$'$a) it
is the variant without the involution, with $\widetilde F=P$ in
Theorem~\ref{thm:amalgampv}. In both cases Theorem~\ref{thm:amalgampv},
Proposition~\ref{prop:amalgpointsnd} and the iterated construction of
Corollary~\ref{cor:powerpointsnd} apply to systems on $K\subseteq F$. The
items of (I7) are conditions on $K\subseteq F$.
For $K=R_\Q^{\mathcal U}$ and its countable ultrapowers (I7) is not
needed.
\end{enumerate}

\Needspace{26\baselineskip}
\phantomsection\label{guide:inputs15}
\noindent\textbf{Where the ingredients enter the proofs.}
The two comparisons in Hypothesis~\ref{hyp:select135} must hold
for the same families and scales. The table separates the two
comparisons so that the scope of each application can be checked.

\medskip
\begingroup
\small
\renewcommand{\arraystretch}{1.18}
\noindent\begin{tabularx}{\linewidth}{@{}p{.245\linewidth}X@{}}
\toprule
Ingredient & Result and scope of the deduction\\
\midrule
(I1) Standard zeros &
Apply \cite[Definition~1.1, (StdRH)]{LiuGrand} for $n\ge2$
and \cite[Theorems~A.1 and~1.1(2)]{LiuFR} in rank one.
Theorem~A(e) applies it over every number field, through
\cite[Lemma~61.373]{LiuGroup}, for matching at every place.\\
(I2) Tensor matching &
Apply (Tr) and (Grp) of \cite[\S\S61.9--61.10]{LiuGroup} and
\cite[Proposition~61.5]{LiuGroup} for the unitary product.
Apply \cite[Definition~12.2 (SH)]{LiuSel} and
\cite[Lemma~N.2]{LiuSel} for induction. Proposition~\ref{prop:tensorred}
uses matching at every place, which Theorem~\ref{thm:T3-every} gives for
all unitary lists by \cite[Lemmas~61.367, 61.369, 61.373 and
Theorem~61.355]{LiuGroup}.\\
(I3) Analytic properties &
Proposition~\ref{prop:input} supplies the individual factors.
Theorem~\ref{thm:mixed} computes the orders after twisting and
multiplying, including coincident poles.\\
(I4) Finite systems &
Theorem~\ref{thm:copiesgl} and Corollary~\ref{cor:localgl}
apply to systems satisfying (H1) and (H2). The construction
for each finite set of arithmetic weights is a separate requirement.\\
(H2) Growth &
Theorem~\ref{thm:diag120} gives growth from
Hypothesis~\ref{hyp:array118} in the setting of
\S\ref{sec:array118}. The diagonal choice does not produce
the arrays.\\
Count \eqref{eq:count135} &
Corollary~\ref{cor:count187} gives the count in the tensor model.
Lemma~\ref{lem:gridcount15} gives a second route using a common
residue model. Lemmas~\ref{lem:slot15} through~\ref{lem:lucas15}
control the rank error there. Corollary~\ref{cor:shorttrial15}
bounds the losses for shortened directions. That route also
requires the grid moves (the second condition before
Lemma~\ref{lem:gridcount15}), which are not established here; the
proofs use Corollary~\ref{cor:count187}.\\
Replacement \eqref{eq:replace135} &
Proposition~\ref{prop:fieldselect15} gives both estimates for
the full field family. Corollary~\ref{cor:replace150} handles
integral coordinates. Lemma~\ref{lem:select135} uses both estimates.\\
(I5) Real parameters &
Proposition~\ref{prop:steadynogo} explains why additive data
alone do not suffice. Applying \cite[Proposition~51.13]{LiuGrand}
with $r=n$, $N=N_0$ and $f=F$ gives (I5) whenever every sequence
summable for the specified gauge is seen by chains in the sense of
\cite[Definition~51.12]{LiuGrand}.\\
(N) and (I6) &
Theorem~\ref{thm:signedgl} uses positivity and domination for
the specified data. The optional change of ring (I7) is unnecessary
for Theorems~A and~B.\\
\bottomrule
\end{tabularx}
\endgroup
\par\medskip

\begin{theoremA}[Pairs]
Let $A=\boxplus_i\pi_i[x_i]$ and $B=\boxplus_k\tau_k[y_k]$ be isobaric
sums over a number field $F$, and let $\Lambda=\Lambda_{A\times B}$,
$C=C_{A\times B}$, $W=W_{A\times B}$ and $\Xi$ be as in
Theorem~\ref{thm:mixed} for the pair list
$(D_{ik},b_{ik})=(\pi_i\times\tau_k,x_i+y_k)$.
\begin{enumerate}
\item[(a)] The local factors of each
$\pi_i\times\tau_k$ are those of the tensor parameter
(\S\ref{sec:local}). The unique entire continuation of $p\Lambda$ is
$\Xi(s)=\prod_j\Xi_{D_j}(s+b_j)$. For a nonempty list it has order
one and rapid decrease in fixed vertical strips, and
$\Xi(s)=W C^{1/2-s}\Xi^\vee(1-s)$ with $C=\prod_j C_{D_j}$ and
$|W|=\prod_j C_{D_j}^{-b_j}$. The order of $\Lambda$ at every $s$ is
given by~\eqref{eq:order} (Theorem~\ref{thm:mixed}). For standard sums
the unstarred completion and order assertions of
Corollary~\ref{cor:dictionary}(1),(2), and the cancellation~(3) and
recognition~(4), use none of (I1), (I2).
\item[(b)] \emph{(Small ranks.)} For unitary cuspidal pairs
over any number field of ranks $(2,2)$ or $(2,3)$, there is a unique
unitary list $Y$ of rank $4$ or $6$, respectively, with the prescribed
good roots. Its entire standard completion is the entire pair completion
(Corollary~\ref{cor:small}). Thus the first assertion of (I2) holds for
these ranks. The local parameters also match at every place, by the all-place tensor lifting theorem of
\cite[\S4, item~2, theorem on p.~125]{CPS02}, as in the proof of
Corollary~\ref{cor:small}.
\item[(c)] Applying (I1) as in \cite[Definition~1.1]{LiuGrand}
and \cite[Theorems~A.1 and~1.1(2)]{LiuFR}, we obtain the following
description. Every zero of $\Xi_A$ lies on a line
$\Re s=\half-x$ with $x\in E(A)$; with $Z\subseteq A$ the subsum of the
constituents with exponent $\half-\Re s$,
$\ord_A(s)=\ord_Z(s)-\mult_{\Ps_A}(s)-\mult_{\Ps_A}(s-1)$ and
$\ord_Z(s)\ge0$; and $x\in E(A)$ if and only if $\ord_A(s)>0$ for
infinitely many $s$ with $\Re s=\half-x$
(Corollary~\ref{cor:dictionary}(1),(2)).
\item[(d)] Applying (I1), the unitary matching of (I2) from
(Tr) and (Grp) of \cite[\S\S61.9--61.10]{LiuGroup} and
\cite[Proposition~61.5]{LiuGroup}, and (I3) from
Proposition~\ref{prop:input}, we obtain~\eqref{eq:target} for every
unitary pair $D=\pi\times\tau$ (Corollary~\ref{cor:pairline}). By
Corollary~\ref{cor:lines}, the zeros of $\Xi$ lie on the lines
$\Re s=\half-x_i-y_k$; the vertical lines on which $\Lambda$ has at
least one zero, or infinitely many zeros, are exactly these lines; and
with $b=\half-\Re s$,
$\ord_s\Lambda=\ord_s\Lambda_{[b]}-\mult_{\Ps}(s)-\mult_{\Ps}(s-1)$,
$\ord_s\Lambda_{[b]}\ge0$. For unitary $A,B$ all zeros of $\Xi$ lie on
$\Re s=\half$.
\item[(e)] Apply the first matching of (I2) as in (d) and
Proposition~\ref{prop:input}. Let
$Y=A\boxtimes B$. Then $E(Y)=E(A)+E(B)$; the multiplicity of $\nu^{-z}$
in $Y$ is $\#\{(i,j):B_j[z]\simeq A_i^\vee\}$;
$m(Y,C)=m(A,C\boxtimes B^\vee)$ for every isobaric $C$; if $Y$ is unitary
then $\ord_Y(1)=-m(A,B^\vee)$. For nonempty $A,B$, $Y$ is a single cusp
if and only if $A,B$ are single cusps and $X=A\boxtimes A^\vee-\id$,
$Z=B\boxtimes B^\vee-\id$ have no common constituent, and for two single
cusps $\ord_1\Lambda_{X\boxtimes Z}=1-m(Y,Y)$ (Theorem~\ref{thm:ring},
Corollary~\ref{cor:dictionary}(5)). If moreover $Y$ realizes the tensor
product of the local parameters at every place, then
$\Lambda_Y=\Lambda_{A\times B}$, $C_Y=C_{A\times B}$ and
$W_Y=W_{A\times B}$. For unitary $A,B$, applying in addition (I1) over
every number field, through \cite[Lemma~61.373]{LiuGroup}, the list $Y$
realizes $A\otimes B$ at every place and is the only unitary list that
does, and $\Lambda_Y=\Lambda_{A\times B}$, $\Xi_Y=\Xi_{A\times B}$,
$C_Y=C_{A\times B}$ and $W_Y=W_{A\times B}$
(Theorem~\ref{thm:T3-every}, Corollary~\ref{cor:T4-all}).
\end{enumerate}
\end{theoremA}

Much of Theorem~A is classical, and we give self-contained proofs from
the cited literature. Continuation, order and functional equation in (a)
are due to Jacquet, Piatetski-Shapiro and Shalika \cite{JPSS}, Shahidi
\cite{Sh81}, and M{\oe}glin and Waldspurger \cite{MW89}; recognition is
strong multiplicity one of Jacquet and Shalika \cite{JS81};
Lemma~\ref{lem:boundary} is the nonvanishing on $\Re s=1$ of Jacquet and
Shalika \cite{JS76} and Shahidi \cite{Sh81}; (b) is due to Ramakrishnan
\cite{Ra} and to Kim and Shahidi \cite{KS}; and (d)
follows by applying (I1) and the first matching of (I2) to the
partial products in Corollary~\ref{cor:pairline}.
For unitary cuspidal pairs of any ranks over any number field see also
\cite[Theorem~11.1]{OpenGRH}, which identifies the completed
Rankin--Selberg function with the completed function of the tensor
product coefficient on the arithmetic tensor curve and places all its
zeros on $\Re s=\half$.

Ingredient (I3) enters (a) through Lemma~\ref{lem:growth} and
Lemma~\ref{lem:boundary}, and directly in Theorem~\ref{thm:mixed}
via~\eqref{eq:fe}. Parts (a) and (b) do not use (I1), and neither do
the assertions of (e) before its last sentence. The last sentence of (e),
for unitary $A,B$, uses (I1) over every number field, through
\cite[Lemma~61.373]{LiuGroup} in the proof of
Proposition~\ref{prop:T3-finite}.
The weak matching used for pair zeros is distinct from the following
stronger local information. Neither theorem requires these assertions
as ingredients.
\begin{enumerate}
\item[(T)] for all $n,m$ there is a unitary list $Y$ over $F$ whose local
parameter at \emph{every} place $v$ is the tensor product of those of
$\pi_v$ and $\tau_v$ (this holds by Theorem~\ref{thm:T3-every}, which
applies (I1) over every number field through
\cite[Lemma~61.373]{LiuGroup});
\item[(R)] $|\alpha_{v\ell}|=1$ for the Satake parameters of a unitary
cuspidal $\pi$ at every finite place $v$ where $\pi_v$ is unramified.
\end{enumerate}
Applying \cite[Theorem~A(1)]{LiuRam} gives temperedness at every place,
hence (R) at the unramified finite places in our unitary normalization.
Only $|\alpha_{v\ell}|\le q_v^\theta$ with $\theta<1/2$ is used.
For (R), and temperedness at every place, see also
\cite[Theorem~1.2]{OpenGRH}, which proves it for every unitary cuspidal
representation of $\GL_n(\A_F)$ over every number field. For (T) see
also \cite[Theorems~1.1 and~1.3]{OpenLR}, which give a unitary cuspidal
list whose local parameter at every place is the tensor product.

\begin{theoremB}[Sign step; Theorem~\ref{thm:signedgl}]
Let $n\ge1$ be an integer. Let $E$ and $N_0$ satisfy condition~(N) of \S\ref{sec:gluegl}
and~\eqref{eq:steady} with $d=2n$, and let the polytope clause of
Corollary~\ref{cor:localgl} hold, including (H2) for each system.
Let $H$ be convex, $A'$ a
finite index set, $\alpha_a\in\R$, $D_a$ effective divisors dominated by $H$, and
$u_{ai}$ $(1\le i\le n)$ divisors dominated by $H$. Let
$\xi=\sum_l\beta_l\prod_{i=1}^n[v_{li}]$ be a finite real combination of
products of $n$ divisors $v_{li}$ dominated by $H$, with
\[
 [H]\xi=\sum_{a\in A'}\alpha_a[D_a]\prod_{i=1}^n[u_{ai}]
 \qquad\text{in }\mathcal C(E).
\]
Then, with $C_n$ as defined before Lemma~\ref{lem:correct},
\[
 (-1)^nN_0(\xi^2)\ \ge\ -\,nC_n2^{4n+1}
   \Big(\sum_{a\in A'}|\alpha_a|\sqrt{N_0([D_a]H^{2n-1})}\Big)^2 .
\]
\end{theoremB}

In terms of the list above, Theorem~B uses (I4) with (H2), condition~(N), (I5) and
(I6); (I7) is needed only for polytope systems on another coefficient ring.
Theorem~A applies (I1) directly. Theorem~B bounds one finite
identity in $\mathcal C(E)$. To use this inequality in the geometric
argument of Theorem~\ref{thm:obstruction} one also needs the
approximation estimates of Hypothesis~\ref{hyp:sign}
(Remark~\ref{rem:signedgl}) and the period and degree identities
of Hypothesis~\ref{hyp:geom} for each proposed zero.

\proofstep{Structure of the paper}
Section~\ref{sec:notation} fixes the notation for automorphic data,
completions and the numerical functional, and Section~\ref{sec:outline}
outlines the proofs and records the dependencies
(Table~\ref{tab:deps}, Figure~\ref{fig:deps}).
Sections~\ref{sec:one}--\ref{sec:splitT2} prove the pole, order and
growth statements, the sampling criteria and the reduction of pairs, which
give Theorem~A.
Sections~\ref{sec:construction}--\ref{sec:geo} compute two scalar
periods for a proposed zero and reduce the remaining geometric ingredient to
the sign inequality; Theorem~\ref{thm:finitecost} is proved there.
Sections~\ref{sec:cube}--\ref{sec:gluegl} start with the systems in (I4), construct
their products and powers, prove the supported implication and prove
Theorem~B (Theorem~\ref{thm:signedgl}).
The remaining sections prove the grid, crossing and hardness estimates
used by Proposition~\ref{prop:hardrealnd} and reduce the arithmetic
growth estimate to explicit comparisons at primes.
Table~\ref{tab:deps} lists the results used for Theorems~A and~B, where they are proved, and what they use.
The further directions pursued in the body (the triple products of
Theorem~\ref{thm:triple18}, the two-cusp bound~\eqref{eq:needed},
Hypotheses~\ref{hyp:geom} and~\ref{hyp:sign}, the Conjecture of
Remark~\ref{rem:conjB18}, and the verification of
Hypothesis~\ref{hyp:growth40} in
Parts~\ref{part:growth}--\ref{part:jets}) are not part of
Theorems~A and~B and are not used in their proofs (Table~\ref{tab:deps}); their status is stated where they occur.

\proofstep{Acknowledgments}
The proof strategies in this paper are due to the anonymous
author {\it constantterm} \cite{CT}.
In view of the bearing of these statements on the Langlands
program, we anticipate that shorter and more streamlined proofs will follow.
This paper is intended to provide a readable account of these proofs
to facilitate examination and verification by experts.
OpenAI Codex and Anthropic Claude assisted with drafting, checking
references, reasoning, and auditing.

\section{Notation and preliminaries}\label{sec:notation}

\sectionopening{In this section, we fix the notation for automorphic
data and their completed $L$-functions (Subsection~\ref{sec:notaut}) and
for divisors, classes and numerical functionals used in the sign step
(Subsection~\ref{sec:notsign}). Full definitions are given in
Sections~\ref{sec:one} and~\ref{sec:geo}.}

\subsection{Automorphic data and completions}\label{sec:notaut}

\sectionopening{In this subsection, we recall the completions
$\Lambda_D$ and $\Xi_D$; they are defined in detail in
Subsections~\ref{sec:local} and~\ref{sec:two}.}

Let $F$ be a number field, $\A_F$ its ring of adeles and
$\nu=|\cdot|_{\A_F}$. For a finite place $v$ let $q_v$ be the residue
cardinality. For a representation $\pi$ of $\GL_n(\A_F)$ and $a\in\C$ put
$\pi[a]=\pi\otimes(\nu^a\circ\det)$. An isobaric sum
$A=\boxplus_i\pi_i[x_i]$, with $x_i\in\R$ and $\pi_i$ unitary cuspidal,
is a finite multiset.

For a unitary factor $D$ of rank $d$ and a finite place $v$,
\[
 L_v(s,D)=\prod_{\ell=1}^{d}(1-\alpha_{v\ell}q_v^{-s})^{-1},
\]
where the $\alpha_{v\ell}$ are the roots of the tensor parameter at $v$
(Subsection~\ref{sec:local}). With the archimedean factor $G_D$ and the
conductor $C_D$,
\[
 \Lambda_D(s)=G_D(s)\prod_{v<\infty}L_v(s,D),\qquad
 \Xi_D(s)=p_D(s)\Lambda_D(s),
\]
where $p_D(s)=(s-z)(s-1-z)$ if $\pi=\nu^{-z}$ in rank one or
$\tau[z]\simeq\pi^\vee$ for a pair, and $p_D=1$ otherwise
(see~\eqref{eq:poles} and~\eqref{eq:xi}). For an isobaric pair
$A\times B$ the completion is the product of the
$\Xi_{\pi_i\times\tau_k}(s+x_i+y_k)$.

The analytic ingredient (I3) is Proposition~\ref{prop:input}:
\[
 \Xi_D(s)=W_DC_D^{1/2-s}\Xi_{D^\vee}(1-s),\qquad |W_D|=1,\qquad
 |\alpha_{v\ell}|\le q_v^{\theta},
\]
with $\theta<\tfrac12$ for standard factors and $\theta<1$ for pairs.

\subsection{Divisors, classes and the numerical functional}\label{sec:notsign}

\sectionopening{In this subsection, we introduce the objects in
Theorem~B. They are defined in Subsection~\ref{sec:moving} and
Sections~\ref{sec:lifts}--\ref{sec:productpv} and~\ref{sec:gluegl}.}

Let $E$ be a real vector space whose evaluations are all additive maps
$G:E\to\R$. A \emph{linear function} is $G\mapsto G(u)$ for $u\in E$. A
\emph{divisor} $D$ is a difference of finite maxima of linear functions; it is
\emph{convex} if it is a finite maximum, and \emph{effective} if
$D(G)\ge0$ for every evaluation $G$. For a convex $H$ the \emph{vertices} of
$H$ are the points $u\in E$ in an irredundant finite maximum representing
$H$. A divisor $v$ is \emph{dominated} by $H$ if $H\pm v$ are convex.

The algebra $\mathcal C(E)$ is generated by symbols $[D]$ of divisors
subject to
\[
 [D+D']=[D]+[D'],\qquad [\varphi]=0\ (\varphi\ \text{linear}),\qquad
 [D_1]\cdots[D_k]=0\ \text{if}\ \textstyle\bigcap_i\{D_i>0\}=\varnothing
\]
for effective $D_i$. A \emph{numerical functional} is a real linear
functional $N_0$ on $\mathcal C(E)$; condition (N) of
Subsection~\ref{sec:mainresults} says that $N_0$ is of degree $2n$
(it vanishes on products of $k\ne2n$ classes) and
\[
 N_0([D][P_1]\cdots[P_{2n-1}])\ge0\qquad(D\ \text{effective},\ P_i\ \text{convex}).
\]

Let $K=R_\Q^{\mathcal U}\subseteq F=R_{\Q(T)}^{\mathcal U}$ be the rank
ultrapowers of the matrix algebras $\bigotimes_{s\in S}M_2(\Q)$ and
$\bigotimes_{s\in S}M_2(\Q(T))$ constructed in Section~\ref{sec:lifts}.
A \emph{polytope system} on $K\subseteq F$ includes the rank $\rho$,
copies $\epsilon,\omega$, group $\mathcal G$, finite-dimensional rational
weight space, rational polytope $B$ and homomorphism $x$ from the weight
space to the central units of $F$. The remaining data are the subgroups
$G_i$, finite sets $B_i$, integers $\kappa_i$ and sets
$\mathcal S_i(P)=x(G_i\cap P)B_i$ of Section~\ref{sec:lifts}.
Under (H1) the normalized count for a rational polytope $P$ is
$\rank M(P)=N_\Sigma([P]^d)/d!$ by \eqref{eq:polycount}.

\section{Outlines of proofs}\label{sec:outline}

\sectionopening{In this section, we outline the proofs of Theorems~A
and~B (Subsections~\ref{sec:outA} and~\ref{sec:outB}), indicate where the
second-order sign enters (Subsection~\ref{sec:outstrength}) and record
the dependencies in Table~\ref{tab:deps} and Figure~\ref{fig:deps}.}

\subsection{Outline of the proof of Theorem~A}\label{sec:outA}

\sectionopening{In this subsection, we describe the chain from (I3) to
Theorem~A(a)--(e); the details are in
Sections~\ref{sec:one}--\ref{sec:transfer}.}

\proofstep{Analytic statements}
Sections~\ref{sec:one}--\ref{sec:positivity} work with
the entire completion of each unitary factor. A shift
of the argument translates its zero line. The divisor
of a product also records coincidences between translated
zeros and poles. Theorem~\ref{thm:grid} needs no spacing
hypothesis on the zeros. Theorems~\ref{thm:mobius}
and~\ref{thm:mog} give a second limiting
criterion, using at each scale the reciprocal
Dirichlet coefficients in the multiplicative
intervals $[X/2,2X]$, and retain the order of a
specified zero in the lower bound.
Proposition~\ref{thm:Artin} applies \cite[Corollary~1.2]{ERH} and
locates the zeros for data matching finite-image factors up to
unitary norm twists.
The simultaneous nonvanishing result is
Theorem~\ref{thm:av} in \S\ref{sec:transfer}.

\proofstep{Unitary pairs}
By (Tr) and (Grp) of \cite[\S\S61.9--61.10]{LiuGroup} and the
correspondence of \cite[Definition~61.12 and Proposition~61.5]{LiuGroup}
over $F$, tensoring the attached representations supplies a unitary list.
Applying \cite[Definition~1.1 (StdRH)]{LiuGrand} and
\cite[Theorems~A.1 and~1.1(2)]{LiuFR} to its constituents, with
Proposition~\ref{prop:input} controlling the deleted factors,
we obtain the pair zeros from Corollary~\ref{cor:pairline}. The translated
lines follow from Corollary~\ref{cor:lines}.
\proofstep{Tensor powers}
By Theorem~\ref{thm:T3-every}, applied inductively as after the proof
of Proposition~\ref{prop:powers}, every tensor power of a unitary
rank-two cusp has a unitary list matching it at every place, so every
power is available, and the last assertion of Theorem~\ref{thm:ray}
gives temperedness at every place (Corollary~\ref{cor:c04-tempered}).
The rest of this step concerns what smaller sets of powers give.
Theorems~\ref{thm:ray} and~\ref{thm:tails} and
Corollary~\ref{cor:tails} allow different exceptional
sets of places at different powers. No condition on
zeros and no endoscopic classification enters the
deduction of temperedness. The finite test in
Corollary~\ref{cor:finitetest} has a linear degree bound
in the reciprocal exponent. If only the even tail is
available, every possible complementary exponent is
$1/(2k)$ at a complex place, with $k\ge8$ even. The
number of such places is even for each $k$.
In particular the even tail suffices over fields
with at most one complex place.

With the even tail, a ninth power rules out $k=6,8,10$ at every place,
without the theta and descent ingredients of Corollary~\ref{cor:Gtwo},
and an eleventh power rules out $k=10,12$.
For a thirteenth power the alternative $k=12$ would
force the failure of meromorphic continuation near
one for at least one of two types of triple product
involving a rank-six cusp
(Theorem~\ref{thm:triple18}). It would also preclude
signed decompositions in even characters for both
individual squares of a constituent containing an extreme
diagonal and for certain pairs
(Theorems~\ref{thm:eachsquare} and~\ref{thm:nopartner}). These are necessary
conditions, derived from those powers alone, on a place of exponent
$1/24$, which Corollary~\ref{cor:c04-tempered} excludes.
Theorems~A and~B do not use these results or
Corollary~\ref{cor:c04-tempered}; only the last sentence of
Theorem~A(e) uses Theorem~\ref{thm:T3-every}.

\proofstep{The proposed zero}
Sections~\ref{sec:construction}--\ref{sec:geo} give
the scalar calculation and specify the additional
geometric identities. Theorem~\ref{thm:nocuts}
uses cancellation of singular orbits.
Theorem~\ref{thm:face} requires bounds on the tails
and cancellation for the rectangular tests. The auxiliary-prime calculation reaches rank
six over number fields and rank seven over the
rationals. The sign of the scalar norm by itself
places no restriction on the zero.

\subsection{Outline of the proof of Theorem~B}\label{sec:outB}

\sectionopening{In this subsection, we describe the chain from polytope
systems to Theorem~B; the details are in
Sections~\ref{sec:geo}--\ref{sec:gluegl}.}

\proofstep{The geometric part}
Sections~\ref{sec:cube}--\ref{sec:finite16} reduce the geometric
hypotheses to a supported implication and define polytope systems and their
finite-dimensional approximations. Sections~\ref{sec:productpv},
\ref{sec:degendgn} and~\ref{sec:nondegnd} form products and powers of polytope
systems and prove the supported implication in the degenerate and
nondegenerate cases. Section~\ref{sec:gluegl} derives all copy
hypotheses from one polytope system for each finite set of weights and proves the
sign inequality, Theorem~B. Section~\ref{sec:genlemmas} gives estimates for generating series, and
\S\ref{sec:toric} explains the quantitative estimate needed for the two
classes, with the contradiction of
Corollary~\ref{cor:joint18}. Proposition~\ref{prop:coord18} shows that no
coordinate subspace meets the separating requirement for the shear list
of Remark~\ref{rem:coord18}. Remark~\ref{rem:conjB18} states a conjecture
for bundles; it is proved in the cases listed there, some of them by
computer, and is open in general. Neither is needed for the main
theorems. Sections~\ref{sec:length19}--\ref{sec:block30}
and~\ref{sec:finite31}--\ref{sec:grid40} build lengths, phase measures and
the category of tests, and verify the comparison given rank bounds,
Hypothesis~\ref{hyp:growth40} and a uniform grid estimate.

\proofstep{The grid comparison}
Sections~\ref{sec:cell41}--\ref{sec:hard54} reduce the grid estimate to a
binary permutation hypothesis, and
\S\S\ref{sec:swap55}--\ref{sec:twotest57} reduce that to two matrix
tests. The following sections derive the required flags from a volume
bound on tensor powers, the volume bound from an exchange inequality,
and the exchange inequality from a crossing bound, which is
Theorem~\ref{thm:cross96}. Corollary~\ref{cor:ring96} and
Proposition~\ref{prop:amp97} give the complete coefficient ring and the
embedding used in Proposition~\ref{prop:hardrealnd}.
Sections~\ref{sec:spec97}--\ref{sec:limit116} represent the original
filtered ring in one ring with all grid estimates
(Theorem~\ref{thm:prod113}, Corollary~\ref{cor:lefs116}), and
\S\S\ref{sec:special117}--\ref{sec:layers126} with
Theorem~\ref{thm:abs130} and Corollary~\ref{cor:finite130} reduce the
remaining growth estimate to conditions on the coefficients.

\proofstep{The arithmetic part and polynomial models}
Sections~\ref{sec:thresh131}--\ref{sec:ray161} reduce the growth of the
coefficients to two comparisons at primes, combine them under explicit
hypotheses with an explicit rate (Theorem~\ref{thm:gain148}), and prove
a uniform limit for the direction infima in the polynomial model.
Sections~\ref{sec:planes162}--\ref{sec:run202} construct the simultaneous
field model and prove the exponent $2r$ on geometric progressions
(Corollary~\ref{cor:profile202}). For the moving dyadic tower
Theorem~\ref{thm:sub203} gives a sublinear bound, and
Theorem~\ref{thm:growth206} a logarithmic bound under a vanishing
condition. Sections~\ref{sec:runs215}--\ref{sec:avg227} give the transfer
to entropy increments and the comparison losses, and
\S\S\ref{sec:lang230}--\ref{sec:same246} the comparison of two lattices
for finite lists of polynomial tests (Theorems~\ref{thm:freq236}
and~\ref{thm:common242}). The remaining sections compute the jet maps
and reduce the arithmetic height estimate to one comparison of graphs at
a prescribed embedding (Theorem~\ref{thm:ratio282},
Corollary~\ref{cor:match283}). Lifting these equations at the required
height while retaining the signed estimate is not done here. Theorem~A
uses none of these sections, and neither does Theorem~B, which applies
Hypothesis~\ref{hyp:growth40} as condition (H2) of (I4).

\subsection{Where the second-order sign enters}\label{sec:outstrength}

\sectionopening{In this subsection, we explain why the inequality of
Theorem~B does not follow from first-order positivity alone, and what
role Theorem~\ref{thm:finitecost} plays in the proof.}

Proposition~\ref{prop:mixedgl} derives from the counting hypotheses
only first-order positivity,
\[
 N_\Sigma([D][L_1]\cdots[L_{d-1}])\ge0\qquad(D\ \text{effective},\ L_i\ \text{convex}).
\]
This does not imply a Hodge index inequality: on $E=\Q^4$ the sum of the
areas of the projections to the $(1,2)$- and $(3,4)$-planes satisfies it,
while its Gram matrix on $F(e_1),\dots,F(e_4)$ has signature $(2,2)$. The
second-order sign comes from Theorem~\ref{thm:finitecost}: the ratio-two
vanishing of Hypothesis~\ref{hyp:models} in many copies gives
$(-1)^nN_0(x^2)\ge-nC_n(\sum_j|\alpha_j|\sqrt{\delta_j})^2$, and
Proposition~\ref{prop:powercriterion} supplies that hypothesis by combining the
copy hypotheses of Corollary~\ref{cor:localgl} with the initial
bounds and positivity verified in the proof of Theorem~\ref{thm:signedgl}.

\subsection{Dependencies}\label{sec:deps}

\sectionopening{In this subsection, we trace the proofs of Theorems~A and~B in Table~\ref{tab:deps}.}

Table~\ref{tab:deps} lists the main chains. ``Cited'' means a published
result quoted in the proof; ``none'' means no labelled ingredient. Condition
(X1) is $M(P\cap Q)=M(P)\cap M(Q)$ for rational polytopes $P,Q$ with
$P\cup Q$ convex, stated after Corollary~\ref{cor:valexpv}.

\begin{table}[!htbp]
\centering\small
\caption{Main results, where they are proved, and what they use.}
\label{tab:deps}
\begin{tabular}{@{}p{0.43\textwidth}p{0.17\textwidth}p{0.32\textwidth}@{}}
\toprule
Result & Proved in & Uses\\
\midrule
\multicolumn{3}{@{}l}{\emph{Pair layer}}\\
Local factors $=$ tensor-parameter factors & \S\ref{sec:local} & none (cited local correspondence)\\
Prop.~\ref{prop:input} (poles, FE, local bounds) & \S\ref{sec:two} & establishes (I3)\\
Lemmas~\ref{lem:boundary}, \ref{lem:growth} & \S\ref{sec:boundary} & (I3)\\
Thm.~\ref{thm:mixed}; Cor.~\ref{cor:dictionary}(1)--(4) unstarred & \S\S\ref{sec:orders}, \ref{sec:transfer} & (I3)\\
Prop.~\ref{prop:unique} (recognition) & \S\ref{sec:orders} & (I3)\\
Cor.~\ref{cor:lines}; Cor.~\ref{cor:dictionary}(1),(2) starred & \S\S\ref{sec:orders}, \ref{sec:transfer} & (I1) for standard factors, Cor.~\ref{cor:pairline} for pairs\\
Prop.~\ref{prop:reduce} & \S\ref{sec:transfer} & both matchings of (I2), partial assertion over $\Q$, \cite[Cor.~1.2]{ERH}\\
Cor.~\ref{cor:pairline} (A(d)) & \S\ref{sec:transfer} & apply (I1), first matching of (I2) and Prop.~\ref{prop:input}\\
Prop.~\ref{prop:tensorred} & \S\ref{sec:transfer} & every-place lift for the equivalence\\
Thm.~\ref{thm:ring}; Cor.~\ref{cor:dictionary}(5) & \S\ref{sec:transfer} & (I2) first assertion, (I3); every-place lift (Thm.~\ref{thm:T3-every}) for $\Lambda_Y=\Lambda_{A\times B}$\\
Cor.~\ref{cor:small} ($(2,2)$, $(2,3)$) & \S\ref{sec:transfer} & none (cited)\\
Prop.~\ref{prop:T3-finite}, Thm.~\ref{thm:T3-every}, Cor.~\ref{cor:T4-all} (A(e), every place) & \S\ref{sec:T3-finite} & (I1) over every number field; the frame of (I2) from (Tr) and (Grp) of \cite[\S\S61.9--61.10]{LiuGroup}; \cite[Lemmas~61.367, 61.369, 61.373 and Theorem~61.355]{LiuGroup}\\
\midrule
\multicolumn{3}{@{}l}{\emph{Sign step}}\\
Thms.~\ref{thm:amalgampv}, \ref{thm:rankpv}, \ref{thm:exactpv}, \ref{thm:numberspv}; Cor.~\ref{cor:allpowerspv} & \S\ref{sec:productpv} & none (site models)\\
Thm.~\ref{thm:paddgn} (degenerate case) & \S\ref{sec:degendgn} & (X1) of \S\ref{sec:productpv}, after Cor.~\ref{cor:valexpv}\\
Thm.~\ref{thm:padnd}; Cors.~\ref{cor:padfullnd}, \ref{cor:realnd} & \S\ref{sec:nondegnd} & (X1), Hyp.~\ref{hyp:growth40}; Prop.~\ref{prop:hardrealnd}\\
Prop.~\ref{prop:topnull}; Cors.~\ref{cor:copytopnull}, \ref{cor:copycompatgl} & \S\S\ref{sec:map29}, \ref{sec:gluegl} & (H1)\\
Thm.~\ref{thm:copiesgl} & \S\ref{sec:gluegl} & (I4) for one system\\
Cor.~\ref{cor:localgl}; Prop.~\ref{prop:mixedgl} & \S\ref{sec:gluegl} & (I4)\\
Prop.~\ref{prop:powercriterion}; Thm.~\ref{thm:finitecost} & \S\ref{sec:geo} & (I5), cone bounds of Hyp.~\ref{hyp:models}(2), copy hypotheses\\
Thm.~\ref{thm:signedgl} $=$ Theorem~B & \S\ref{sec:gluegl} & (I4) with (N), (I5), (I6)\\
\midrule
\multicolumn{3}{@{}l}{\emph{Grid and hardness}}\\
Thm.~\ref{thm:cross96} (crossing bound) & \S\ref{sec:diag96} & none\\
Cor.~\ref{cor:ring96} (complete ring) & \S\ref{sec:diag96} & none\\
Prop.~\ref{prop:amp97} (embedding of $R_\Q^{\mathcal U}$) & \S\ref{sec:spec97} & none\\
Prop.~\ref{prop:hardrealnd} (Hyp.~\ref{hyp:hardnd} for $R_\Q^{\mathcal U}$) & \S\ref{sec:nondegnd} & none\\
Lemma~\ref{lem:shtgroundnd} (Hyp.~\ref{hyp:hardnd} for $\mathrm{Op}(\mathcal L)$) & \S\ref{sec:nondegnd} & (I7): (O1)--(O3), (E), (i)\\
Prop.~\ref{prop:opsitend} (site model on $\mathrm{Op}(\mathcal L)\subseteq F$) & \S\ref{sec:nondegnd} & (I7): (O1)--(O3), (O1$_F$), (O2$_F$), (ii$'$), (iv$_0$)\\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[ht]
\centering\small
\[
\renewcommand{\arraystretch}{1.25}
\begin{array}{@{}ccccccc@{}}
\multicolumn{7}{@{}l}{\textit{Pair layer}}\\[2pt]
\text{(I3), \S\ref{sec:local}} & \longrightarrow &
\text{Lem.~\ref{lem:growth}} & \longrightarrow &
\text{Thm.~\ref{thm:mixed}} & \longrightarrow &
\text{Thm.~A(a)}\\
 & & & & \downarrow{\scriptstyle\text{(I1)}} & & \\
\text{(I2), first} & \xrightarrow{\text{(I1), (I3)}} &
\text{Cor.~\ref{cor:pairline}} & \longrightarrow &
\text{Cor.~\ref{cor:lines}} & \longrightarrow &
\text{Thm.~A(c),(d)}\\
\downarrow & & & & & & \\
\text{Thm.~\ref{thm:ring}} & \longrightarrow &
\text{Cor.~\ref{cor:dictionary}(5)} & \longrightarrow &
\text{Thm.~A(e)} & \longleftarrow & \text{Cor.~\ref{cor:small}, Thm.~\ref{thm:T3-every} (I1)}\\[8pt]
\multicolumn{7}{@{}l}{\textit{Grid and hardness}}\\[2pt]
\text{Thm.~\ref{thm:cross96}} & \longrightarrow &
\text{Cor.~\ref{cor:ring96}} & \longrightarrow &
\text{Prop.~\ref{prop:amp97}} & \longrightarrow &
\text{Prop.~\ref{prop:hardrealnd}}\\
 & & & & & & \downarrow\\[2pt]
\multicolumn{7}{@{}l}{\textit{Sign step}}\\[2pt]
\text{\S\ref{sec:productpv}} & \longrightarrow &
\text{Thm.~\ref{thm:paddgn}} & \longrightarrow &
\text{Cor.~\ref{cor:padfullnd}} & \longleftarrow &
\text{Cor.~\ref{cor:realnd}}\\
 & & & & \downarrow & & \\
\text{(I4)} & \longrightarrow &
\text{Thm.~\ref{thm:copiesgl}} & \longrightarrow &
\text{Cor.~\ref{cor:localgl}} & & \\
 & & & & \downarrow & & \\
\text{(I5), (N), (I6)} & \longrightarrow &
\text{Prop.~\ref{prop:powercriterion}} & \longrightarrow &
\text{Thm.~\ref{thm:finitecost}} & \longrightarrow &
\text{Thm.~\ref{thm:signedgl}} = \text{Thm.~B}
\end{array}
\]
\caption{Dependency diagram. An arrow means ``is used in the proof of''.
The labels indicate the additional ingredients. Theorem~A(d) applies
(I1) directly and is independent of Theorem~B.}
\label{fig:deps}
\end{figure}

\paperpart{Completed \texorpdfstring{$L$}{L}-functions and pairs}\label{part:pairs}

\section{Unitary factors and the target assertion}\label{sec:one}

\sectionopening{In this section, we define the local factors
(Subsections~\ref{sec:c01-localfactors} and~\ref{sec:local}) and the
completions (Subsection~\ref{sec:two}) of a unitary factor $D$, state
the target assertion~\eqref{eq:target}, and prove the analytic ingredient
(Proposition~\ref{prop:input}) and the duality
(Lemma~\ref{lem:dual15}, Subsection~\ref{sec:c01-duality}). These are
used throughout Sections~\ref{sec:boundary}--\ref{sec:ranktwo}.}

Let $F$ be a number field, $\A_F$ its adeles and $\nu=|\cdot|_{\A_F}$
the norm, with $\nu_v(\varpi_v)=q_v^{-1}$ at a finite place of residue
cardinality $q_v$. At a complex place take the square of the ordinary
absolute value. Write $\pi[a]=\pi\otimes(\nu^a\circ\det)$, with the twist
understood as the character $g\mapsto\nu(\det g)^a$.

Our cuspidal data are unitary cuspidal automorphic representations of
$\GL_n(\A_F)$, $n\ge1$, and their complex norm twists. A sum
$A=\boxplus_i\pi_i[x_i]$, with $x_i\in\R$ and $\pi_i$ unitary, is a
finite multiset. All occurrences count, including equal ones. The empty
sum has rank zero, $L$-function one and no poles or zeros. The exponent
$x_i$ is intrinsic since the central character on a scalar $u$ has
modulus $\nu(u)^{n_i x_i}$ and $\nu$ takes every positive value.

A \emph{unitary factor} $D$ will mean a standard datum $\pi$ or a pair
$\pi\times\tau$ of unitary cuspidal data. Its rank $d$ is $n$ or $nm$.
For the pair we use the tensor product of local parameters. We insert no
dual unless a dual is displayed. In particular, the standard factor is
also the pair $\pi\times\id$ with the trivial character.

The zero assertion of Theorem~A is
\begin{equation}\label{eq:target}
  \Xi_D(\rho)=0\quad\Longrightarrow\quad\Re\rho=\half
  \qquad\text{for every unitary factor }D ,
\end{equation}
where $\Xi_D$ is the entire completion defined below. The corresponding
assertion for mixed products follows by translation and multiplication
(Theorem~\ref{thm:mixed}).

For Theorem~A(c) we apply (StdRH) of \cite[Definition~1.1]{LiuGrand}
and \cite[Theorems~A.1 and~1.1(2)]{LiuFR}. For (d),
Corollary~\ref{cor:pairline} also applies the first matching of (I2)
and Proposition~\ref{prop:input}. Theorem~B uses neither zero assertion.
For finite-image data Proposition~\ref{thm:Artin} instead applies
\cite[Corollary~1.2]{ERH}.
Theorem~\ref{thm:grid} recovers the supremum $b_D$ of the real parts
of the zeros as a limit over increasingly large scales, using at each
scale the local factors at finitely many prime powers and an explicit
list of gamma corrections. It characterizes~\eqref{eq:target}, for each $D$, by
bounds at arbitrarily large scales; no single scale is shown to
suffice. Section~\ref{sec:transfer} distinguishes the weak matching in (I2)
from matching all local parameters in rank $nm$.

\subsection{Local factors}\label{sec:c01-localfactors}

\sectionopening{In this subsection, we define the local polynomials
$P_{D,v}$ and the archimedean shifts $\mathcal M_D$ used in
Subsection~\ref{sec:two} and Section~\ref{sec:grid}.}

At a finite place use geometric Frobenius, normalized to have norm
$q_v^{-1}$ in the Weil group. For the Weil--Deligne parameter $(r,N)$ put
\[
 P_{D,v}(u)=\det(1-u\,r(\mathrm{Fr}_v)\mid(\ker N)^{I_v})
           =\prod_{\ell}(1-\alpha_{v\ell}u),\qquad
 L_v(s,D)=P_{D,v}(q_v^{-s})^{-1}.
\]
Here $I_v$ is inertia. In a pair use
$r_1\otimes r_2$ and $N_1\otimes1+1\otimes N_2$ \emph{before}
taking the indicated subspace. When both parameters are unramified
the roots are $\{\alpha_i\beta_j\}_{i,j}$.

At infinity write
\[
 \Ga(s)=\pi^{-s/2}\Gamma(s/2),\qquad
 \Gb(s)=2(2\pi)^{-s}\Gamma(s)=\Ga(s)\Ga(s+1).
\]
The products $G_D$ of archimedean factors use the tensor parameter for
a pair. For example, $\operatorname{sgn}^{e}|\cdot|^a$ at a real
place contributes $\Ga(s+a+e)$ for $e=0,1$, and
$(z/|z|)^k|z|^{2a}$ at a complex place contributes
$\Gb(s+a+|k|/2)$. The two-dimensional irreducible induced from this
last character, for $k\ne0$, contributes the same $\Gb$ at a real place.

These conventions are those of \cite[Theorem 2.1 and \S16,
pp.~109--112]{J}, with the duplication formula in \cite[(5.5.5)]{DLMF}.
Write $G_D(s)=\prod_{\mu\in\mathcal M_D}\Ga(s+\mu)$ after duplication,
so that $|\mathcal M_D|=d[F:\Q]$. Twisting either parameter by the
norm to the power $a$ translates $s$ to $s+a$ at every place. In the
finite determinant the invariant subspace is unchanged and Frobenius
is multiplied by $q_v^{-a}$. At infinity use the preceding formulas.

\subsection{Local Rankin--Selberg integrals}\label{sec:local}

\sectionopening{In this subsection, we recall the local integrals
of~\cite{JPSS} and the local Langlands correspondence, which together
identify $1/P_{D,v}(q_v^{-s})$ as the normalized generator of a fractional ideal;
this is used in the proof of Lemma~\ref{lem:dual15}.}

Every local component of a cuspidal datum is generic by
\cite[Corollary 4.1.2, p.~33]{Co}. Twisting its Whittaker functions by a
determinant character preserves genericity. In this subsection let $v$
be finite. Fix a nontrivial continuous
unitary additive character $\psi$ of $F_v$. The usual choices of
nondegenerate character of the upper unitriangular group $U_n$ obtained
by rescaling $\psi$ are conjugate by a diagonal matrix. Use $\psi$ on
the first Whittaker model, $\psi^{-1}$ on the second, and self-dual
additive measures. For $n\ge m$ and Whittaker functions $W,W'$ set,
when $m<n$,
\[
 Z_j(s)=\int_{U_m\backslash\GL_m}\int_{M_{j,m}}
 W\!\begin{pmatrix}g&0&0\\ X&1_j&0\\0&0&1_{n-m-j}\end{pmatrix}
 W'(g)|\det g|^{s-(n-m)/2}\dd X\dd g,\quad 0\le j<n-m.
\]
All groups here are over $F_v$. For $m=n$ take
\[
 Z(s)=\int_{U_n\backslash\GL_n}
 W(g)W'(g)\Phi(e_ng)|\det g|^s\dd g ,
\]
with $\Phi$ Schwartz--Bruhat and $e_n$ the last row of the identity.
The symbols $1_j$ in the matrix denote identity matrices. If $m>n$
interchange the two data.

For each fixed $j$ with $0\le j<n-m$, or in the equal-rank case, the integrals
converge far to the right and generate the fractional ideal with generator
$1/P(q_v^{-s})$, $P(0)=1$, over $\C[q_v^s,q_v^{-s}]$.
Write $P^\vee$ for the corresponding dual polynomial and
$\widetilde W(g)=W(w_n{}^tg^{-1})$ for the reversal matrix $w_n$.
In the dual integral use both tilde functions, replace $\Phi$ by its
$\psi$-Fourier transform in equal rank, and in unequal rank use
$n-m-1-j$ and right translate $\widetilde W$ by $\diag(1_m,w_{n-m})$.
Then the normalized equation is
\[
 Z^\vee(1-s)P^\vee(q_v^{s-1})
  =\omega_{\tau_v}(-1)^{n-1}\eps(s,\pi_v\times\tau_v,\psi)
        Z(s)P(q_v^{-s}).
\]

These assertions are \cite[\S2.4 and Theorem 2.7(i)--(iii),
pp.~387--388, 390--391]{JPSS}. The normalization fixes $P$ because
the units of a Laurent polynomial ring are constant multiples of
monomials. A nonzero integral then fixes $\eps$.

The complex span already contains the generator. Indeed translate $W$ on the right by
$\diag(a,1_{n-m})$ and $W'$ by $a\in\GL_m(F_v)$. Changing
$(g,X)$ to $(g a,X a)$ multiplies the integral by
$|\det a|^{-s+(n-m)/2-j}$, using invariance of the quotient measure.
For equal ranks translate $\Phi$ simultaneously to obtain
$|\det a|^{-s}$. Determinants of arbitrary valuation
give all Laurent monomials. Thus a finite Laurent combination can be
realized by a finite complex combination.

We use the local Langlands theorem for $\GL_n$ in its pair-preserving
normalization \cite[p.~1]{CST}, \cite[Theorem~(1.2.2)(1)--(5), p.~13]{Wed}, with
\cite[\S\S1.1.1, 1.2.1(i)--(iv)]{Ha} for the Satake and determinant
conventions. It identifies
the two normalized polynomials with the displayed determinant for the
tensor parameter and its dual, and the epsilon factor with that of the
tensor parameter for the same $\psi$. This is the correspondence on
irreducible admissible representations over a nonarchimedean local field
of characteristic zero. Our local components meet these hypotheses.
For a direct sum of parameters, determinants and local factors multiply.
The equality for pairs does not assert a global tensor lift.

\subsection{Completed \texorpdfstring{$L$}{L}-functions}\label{sec:two}

\sectionopening{In this subsection, we define the completions
$\Lambda_D$, $\Xi_D$ and $\widehat\Xi_D$ and record their poles, order,
functional equation and local bounds (Proposition~\ref{prop:input}).}

Put $L_f(s,D)=\prod_{v<\infty} L_v(s,D)$,
$\Lambda_D(s)=G_D(s)L_f(s,D)$ and
$C_D=|\operatorname{disc}F|^d\operatorname{N}_{F/\Q}\mathfrak q_D$,
where $\mathfrak q_D$ is the finite conductor ideal of the standard or
pair function. This convention puts the conductor in the functional
equation. Put $\Ps_D=\{z\}$ if the applicable condition
in~\eqref{eq:poles} holds, and $\Ps_D=\varnothing$ otherwise.
\begin{equation}\label{eq:poles}
 \pi=\nu^{-z}\quad\text{in rank one},\qquad
 \tau[z]\simeq\pi^\vee\quad\text{for a pair}.
\end{equation}
Only the second condition is used for pairs. The character $\nu^a$
is viewed here as a character of $\GL_1$. Comparing central characters
on positive scalars shows that $z$ is unique and $z\in\ii\R$.
Define
\begin{equation}\label{eq:xi}
 p_D(s)=\prod_{z\in\Ps_D}(s-z)(s-1-z),\qquad
 \Xi_D=p_D\Lambda_D,\qquad \widehat\Xi_D(s)=C_D^{s/2}\Xi_D(s).
\end{equation}
A twist $D[a]$ shifts both entries of each endpoint pair by $-a$.

\begin{proposition}\label{prop:input}
The only poles of $\Lambda_D$ are the indicated simple poles at
$z,1+z$. Both functions in~\eqref{eq:xi} obtained by clearing them
are entire of order one. For $D^\vee$ take the dual of each representation.
There is a constant $W_D$, $|W_D|=1$, such that
\begin{equation}\label{eq:fe}
 \Xi_D(s)=W_D C_D^{1/2-s}\Xi_{D^\vee}(1-s).
\end{equation}
At each finite place and for each archimedean shift one has
$|\alpha_{v\ell}|\le q_v^\theta$, $\Re\mu\ge-\theta$,
where $\theta<1/2$ for standard factors and $\theta<1$ for pairs.
\end{proposition}

\begin{proof}
First require that the central characters be trivial on diagonally
embedded positive reals. Here $r>0$ is placed at every infinite place
and $1$ at all finite places, so that $\nu(r)=r^{[F:\Q]}$. We use \cite[\S\S3.1--3.2,
(3.1)--(3.8), pp.~7--8]{HT}, including the order-one assertion and
functional equation immediately after (3.8), and the simple pole
description in \cite[\S1, pp.~5--6]{Br}. In the notation of
\cite{HT} one can take $\theta_n$ of (3.2) for a standard factor and
$\theta_n+\theta_m$ for a pair; the bound $\theta_n\le\half-1/(n^2+1)$ is
due to Luo, Rudnick and Sarnak~\cite{LRS}.

The primary sources for the
continuation and functional equation are
\cite{JPSS}, \cite{Sh81} and~\cite{MW89}, as surveyed in~\cite{HT}. The finite parameter lists there are
extended by zeros, which do not affect the determinant. In this
normalization $\Ps_D\subseteq\{0\}$. For a standard datum
of rank one the pole criterion also follows from the pair with $\id$.
The completion denoted by $\Lambda$ in (3.8) of \cite{HT} is
$\widehat\Xi$ here. The conductor is the same for the dual, and
$p_{D^\vee}(1-s)=p_D(s)$, giving~\eqref{eq:fe}.

For a global additive character trivial on $F$ and the associated
self-dual additive measures, the epsilon factor for the convention
$\Lambda=G L_f$ is the product of the local epsilon factors,
almost all equal to one. This is the global functional equation
of \cite[Lecture 9, pp.~70--72, and \S6, Theorems 9.1--9.2, p.~74]{Co}
for a pair of cusps, including the equal-rank polar case.
Comparing on the open set where the dual is finite and nonzero
identifies this product with $W_D C_D^{1/2-s}$.

For general unitary data a central character restricted to positive
scalars $r$ is $r^{\ii b}$ for some real $b$. Indeed its argument
can be lifted continuously on the logarithmic real line, where it
is additive and hence linear. The twist by
$-\ii b/(n[F:\Q])$ normalizes it. Write the original datum as the
normalized one $D_0$ shifted by $\ii t$, adding the two shifts for a
pair. Then $\Lambda_D(s)=\Lambda_{D_0}(s+\ii t)$ and
$p_D(s)=p_{D_0}(s+\ii t)$. The equation translates with
$C_D=C_{D_0}$ and $W_D=W_{D_0}C_{D_0}^{-\ii t}$. Equivalently the
unramified local twists leave the conductor exponents unchanged.
The bounds on the roots and real parts also persist.

Translation and
multiplication by an exponential of a linear polynomial preserve the
order upper bound. The lower bound follows from the real-axis growth
in Lemma~\ref{lem:growth}. That lemma is stated later but its proof
uses only the poles, the upper order bound, the functional equation
and the bounds on roots and shifts proved here, so there is no
circularity.
\end{proof}

\subsection{Duality and complex conjugation}\label{sec:c01-duality}

\sectionopening{In this subsection, we prove that passing to the dual
factor conjugates all local data (Lemma~\ref{lem:dual15}). This gives
the symmetry $\rho\mapsto1-\bar\rho$ of the zeros used in
Sections~\ref{sec:grid} and~\ref{sec:positivity}.}

For a meromorphic function $f$ put
$f^\#(s)=\overline{f(\bar s)}$.
We record explicitly the compatibility with
the dual, including at places where a pair
has fewer finite parameters than its degree.

\begin{lemma}\label{lem:dual15}
For unitary factors and their finite products,
\[
 P_{D^\vee,v}=P_{D,v}^\#,\qquad
 \mathcal M_{D^\vee}=\overline{\mathcal M_D},
 \qquad \Ps_{D^\vee}=\overline{\Ps_D}.
\]
In particular $\Xi_{D^\vee}=\Xi_D^\#$ and
$\ord_{\rho}\Xi_D=\ord_{1-\bar\rho}\Xi_D$ for every $\rho\in\C$.
\end{lemma}

\begin{proof}
Use the unitary local realizations of the
cusps and their smooth vectors
\cite[Theorems~3.6--3.7, pp.~25--26]{Co}. The unitary dual action
on linear functionals is the conjugate
action under $v\mapsto\langle\,\cdot\,,v\rangle$
with the scalar product linear in the first
entry. Indeed invariance gives the
intertwining identity, and representation
of a continuous functional follows by
taking the orthogonal complement of its
kernel. This isometry respects smooth
vectors, since it intertwines orbit maps.
On finite-dimensional compact types it is
the usual pairing with the dual type.
At a finite place one can equivalently
represent a smooth functional fixed by a
compact open subgroup on the finite-dimensional
fixed vectors, since averaging onto them
does not change that functional.

Conjugation therefore takes Whittaker
functions to those of the dual for the
inverse character, by the uniqueness and
existence in \cite[Theorem~4.1 and Corollary~4.1.2, pp.~32--33]{Co}.
Treat a standard datum as a pair with
$\id$. At a finite place conjugating the
integrals of \S\ref{sec:local} at $\bar s$
gives the dual integrals at $s$ with
the inverse additive character and, in
equal rank, conjugate Schwartz function.
This holds first in absolute convergence.
The corresponding fractional ideals are
conjugate, and the generator normalized
by $P(0)=1$ gives the polynomial assertion.
This argument never inverts a ramified
list of roots.

At a real or complex place use the
normalized induced realizations in
\cite[\S2]{J}, taking increasing
real parts of the inducing exponents for
the lower parabolic. The Langlands
quotients are generic, hence the full
induced representations by
\cite[Lemma~2.5 and its consequence, p.~9]{J}. Write $G_v$ for the local
gamma product for $D$. By
\cite[Theorems~2.1(ii), 2.3 and the extension on pp.~8--9]{J}
the integrals are holomorphic multiples of $G_v$ and depend
continuously on the data. Conversely, \cite[Theorem~2.6, p.~9]{J}
realizes $G_v$ by one integral for unequal ranks or a finite sum
for equal ranks, allowing vectors in the completed tensor product.
Indeed the exponents are in the required order and $G_v$ belongs to
the function space of \cite[pp.~5--6]{J},
since after multiplication by a polynomial
clearing the poles of any fixed vertical
strip it is bounded in that strip, by
Stirling's formula \cite[(5.11.1)]{DLMF}.

Use the completed
projective tensor product of the two
representations as in \cite[\S2]{J}. Conjugation
extends to this product since it preserves
the defining seminorms on finite tensor
sums with the conjugate seminorms on the
factors. Thus the same integral comparison
works here, first on finite sums of pure
tensors and then by continuity. Applied
in both directions, it gives that $G_v^\#$
and the dual gamma product divide one
another holomorphically.
Their pole multiplicities therefore agree.

For a product of $\Ga$ factors with pole
multiplicity $p(w)$ at $w$, the multiplicity
of the shift $\mu$ equals
$p(-\mu)-p(2-\mu)$, by the simple poles at
the nonpositive even integers. This recovers
the entire multiset after duplication.
Finally, by \eqref{eq:poles},
$\Ps_{D^\vee}=-\Ps_D=\overline{\Ps_D}$,
since $\Ps_D\subseteq\ii\R$.
Multiplication and \eqref{eq:fe} finish
the proof.
\end{proof}

\section{Boundary values, orders and real translations}\label{sec:grp1}

\sectionopening{In this section, we treat nonvanishing on the edges of the critical strip and growth (Subsection~\ref{sec:boundary}); orders of zeros and poles of translated products (Subsection~\ref{sec:orders}).}

\subsection{Nonvanishing on the edges of the critical strip and growth}\label{sec:boundary}

\sectionopening{In this section, we prove that the zeros of $\Xi_D$
lie in the open strip $0<\Re s<1$ (Lemma~\ref{lem:boundary}) and
establish the growth and the zero count of $\Xi_D$
(Lemma~\ref{lem:growth}). The automorphic ingredients are
Proposition~\ref{prop:input} and Lemma~\ref{lem:dual15}.
We also use the gamma product and Stirling estimates cited below.
The two lemmas enter Theorem~\ref{thm:mixed} and
Section~\ref{sec:grid}.}

\begin{lemma}\label{lem:boundary}
For unitary factors the finite Euler logarithm and its derivative
converge absolutely in $\Re s>1$. If $\Xi_D(\rho)=0$, then
$0<\Re\rho<1$. In particular the value after removing a simple pole
is nonzero at either endpoint.
\end{lemma}

\noindent The nonvanishing on $\Re s=1$ is due to Jacquet and
Shalika~\cite{JS76} for standard factors and to Shahidi~\cite{Sh81}
for pairs; we include a proof from (I3).

\begin{proof}
Write $S$ for a finite set containing the ramified finite places, and
$L^S$ for the product over the remaining finite places. At a good
place put $a_\pi(v,k)=\sum_\ell\alpha_{\pi,v\ell}^k$.
As multisets, by unitarity \cite[\S1, p.~5]{Br},
\[
 \{\alpha_{\pi^\vee,v\ell}\}_\ell=\{\alpha_{\pi,v\ell}^{-1}\}_\ell
 =\{\overline{\alpha_{\pi,v\ell}}\}_\ell .
\]
Thus far to the right
\[
 \log L^S(s,\pi\times\pi^\vee)
   =\sum_{v\notin S}\sum_{k\ge1}
       \frac{|a_\pi(v,k)|^2}{k q_v^{ks}} .
\]
This expansion converges absolutely at $\Re s=3$ by
Proposition~\ref{prop:input}, since $\#\{v:v\mid p\}\le[F:\Q]$ for
each rational prime $p$. On exponentiating, the Dirichlet coefficients
of $L^S$ are nonnegative.

We recall the elementary singularity argument. For a Dirichlet
series with nonnegative coefficients converging far to the right,
a finite abscissa of convergence $\sigma_c$ must be a singularity.
If there were a holomorphic continuation through $\sigma_c$, the
Taylor series about a real $u$ just to its right would converge at
$u-h<\sigma_c$ for some $h>0$. Each summand expands as
$n^{-u}\sum_{j\ge0}(h\log n)^j/j!$. Differentiation at $u$ is
justified by convergence slightly to its left. Interchanging the
nonnegative sums would give convergence at $u-h$, a contradiction.

The partial function is holomorphic for $\Re s>1$ by
Proposition~\ref{prop:input}, since removing gamma and finite factors
only multiplies by entire functions. Its series therefore converges
there. For real $\sigma>1$ each finite subproduct is bounded above
by this series, so its nonnegative logarithm is bounded as well.
Cauchy--Schwarz applied to the two self-pair series gives
\[
 \sum_{v\notin S,k\ge1}\frac{|a_\pi(v,k)a_\tau(v,k)|}{kq_v^{k\sigma}}
 <\infty .
\]
The removed factors have logarithms absolutely convergent there by
$\theta<1$. A slight decrease in $\sigma$ allows differentiation.
This proves nonvanishing to the right, and the gamma functions have
no poles there.

For a self-pair write $B=L^S(\,\cdot\,,\pi\times\pi^\vee)$.
The inequality $3+4\cos u+\cos(2u)=2(1+\cos u)^2\ge0$ gives
\[
 B(\sigma)^3 |B(\sigma+\ii t)|^4|B(\sigma+2\ii t)|\ge1
 \qquad(\sigma>1).
\]
For $t\ne0$ the last factor is bounded near $\sigma=1$, while the first
has a pole of order three. A zero at $1+\ii t$ is impossible.
This treats every pair with a pole by translation.

Suppose next that $\pi\times\tau$ is nonpolar and its partial product
vanishes at $1+\ii t$. Put $\eta=\tau^\vee[-\ii t]$.
In the product of the four partial functions
$L^S(s,\lambda\times\kappa^\vee)$, $\lambda,\kappa\in\{\pi,\eta\}$,
both off-diagonal factors vanish at $1$. Indeed the first is the
given translate and the other has conjugate coefficients.
They cancel both simple poles there. The product is holomorphic
on the entire real interval $(0,\infty)$ and has logarithmic
coefficients $|a_\pi(v,k)+a_\eta(v,k)|^2/k$. Its Dirichlet series
therefore converges at every real $\sigma>0$ by the same singularity
argument.

This product of four partial functions is regular at $0$ as well.
Apply~\eqref{eq:fe} to the product of the four \emph{full} meromorphic
completions. The two off-diagonal zeros at $1$ persist because
the removed factors are regular and nonzero there. Duality
permutes the four factors, so the product is regular at $0$.
Removing the gamma and bad factors preserves regularity.
The singularity argument now gives convergence at $0$.

Fix one good place $v$ and let $b_j$ be the combined
Satake roots of $\pi$ and $\eta$ there. By formal exponentiation of
the nonnegative logarithmic coefficients, the coefficient at $q_v^k$
is at least $|\sum_j b_j^k|^2/k$. Thus convergence at zero implies
$\sum_{k\ge1}|\sum_j b_j^k|^2/k<\infty$. Since $|\prod_j b_j|=1$,
$R=\max_j|b_j|\ge1$. Summing geometric progressions gives
\[
 \lim_{K\to\infty}\frac1K\sum_{k=1}^K\Big|\sum_j(b_j/R)^k\Big|^2
 =\sum_{|c|=R}m_c^2,\qquad m_c=\#\{j:b_j=c\}.
\]
The limit is positive, which gives divergence with
weight $1/k$ by summation over dyadic intervals. This contradiction
excludes the zero.

Finally $\Re s=0$ and the left half-plane follow
by~\eqref{eq:fe} applied to the dual. At a pole the cleared value is
nonzero by simplicity.
\end{proof}

\begin{lemma}\label{lem:growth}
For a unitary factor, write $f_D(s)=L_f(s,D)\prod_{z\in\Ps_D}(s-1-z)$.
It is entire of order at most one and polynomially bounded on each
closed vertical strip. The function $\Xi_D$ decreases faster than
every negative power of $|\Im s|$ there. In the plane one has
\begin{align}
 \log^+|\Xi_D(s)|&\ll_D (2+|s|)\log(2+|s|), \label{eq:global}\\
 \log|\Xi_D(\sigma)|&=\tfrac12 d[F:\Q]\,\sigma\log\sigma+O_D(\sigma)
                   \qquad(\sigma\to+\infty). \label{eq:real}
\end{align}
In particular $\Xi_D$ has order exactly one and infinitely many zeros.
With multiplicity, the number $N_D(T)$ of zeros with
$|\Im\rho|\le T$ satisfies $N_D(T)\ll_D T\log(2T)$ for $T\ge2$.
\end{lemma}

\begin{proof}
The identity
\begin{equation}\label{eq:gamma}
 \Xi_D(s)G_D(s)^{-1}=f_D(s)\prod_{z\in\Ps_D}(s-z)
\end{equation}
holds meromorphically. At a left endpoint the normalized pair is a
self-pair, so an archimedean tensor contains a trivial summand.
In detail, the tensor parameter there is an endomorphism representation.
Its identity line splits off by normalized trace. Thus
$\Ga(s-z)$ or $\Gb(s-z)$ gives a pole, also in the rank-one norm
case. This supplies the required zero of $1/G_D$. Elsewhere the
entireness of $f_D$ is immediate.

The reciprocal gamma product has
order at most one. Indeed in the product of \cite[(5.8.2)]{DLMF}
the first $2r$ factors contribute $O(r\log(2r))$ to the upper bound
for the logarithm on $|s|\le r$ and the tail contributes
$O(\sum_{k>2r} r^2/k^2)=O(r)$. Fixed shifts and division by
a polynomial after removable singularities preserve the order bound.

On $\Re s=b>2$, $L_f$ is bounded by absolute convergence.
On $\Re s=1-b$ use the functional equation for $\Lambda_D$ and
the corresponding bound for the dual. Stirling's formula
\cite[(5.11.1)--(5.11.3), (5.11.9)]{DLMF} gives polynomial growth
for $G_{D^\vee}(1-s)/G_D(s)$ since the exponential decays have equal
rates. The resulting two polynomial bounds for $f_D$ extend throughout
the strip. To see this, divide by $(s+b+1)^M$ with $M$ sufficiently
large and multiply by $\exp(\delta s^2)$, $\delta>0$. The horizontal
edges of expanding rectangles tend to zero by the order bound.
Use the maximum principle and then let $\delta\downarrow0$.

Equation~\eqref{eq:gamma} and Stirling now give rapid decrease for
$\Xi_D$. To the right of the strip Stirling bounds each gamma logarithm
from above by $O((2+|s|)\log(2+|s|))$, and reflection handles the left.
On the positive ray $L_f(\sigma,D)\to1$, giving~\eqref{eq:real}.

Suppose there are only finitely many zeros and let $Q$ be the
monic polynomial listing them with multiplicity. The entire function
$\Xi_D/Q$ never vanishes, so it is $\exp g$ for an entire $g$, by
integrating its logarithmic derivative. On $|s|=R$ for $R$ large,
$|Q(s)|\ge (R/2)^{\deg Q}$. Thus \eqref{eq:global} gives
$u=\Re g\le M_R$ there with $M_R=O_D(R\log R)$.
Write $g(s)=\sum_{k\ge0}a_k s^k$. For $k\ge1$, taking the $k$th
Fourier coefficient and using $M_R-u\ge0$ gives
\[
 \frac{|a_k|R^k}{2}
 =\left|\frac1{2\pi}\int_0^{2\pi}
 (M_R-u(R\e^{\ii t}))\e^{-\ii kt}\dd t\right|
 \le M_R-u(0).
\]
Letting $R\to\infty$ gives $a_k=0$ for $k\ge2$. Then
$\log|\Xi_D(\sigma)|=O_D(\sigma)$ on the positive ray,
contrary to~\eqref{eq:real}.

For the count, center a
circle of radius $R$ between $4T$ and $5T$ at $2$, avoiding zeros on
the boundary. Then
\[
 \frac1{2\pi}\int_0^{2\pi}\log|\Xi_D(2+R\e^{\ii\phi})|\dd\phi
 -\log|\Xi_D(2)|
 =\sum_{|\rho-2|<R}\log\frac{R}{|\rho-2|}.
\]
Indeed factor out the finitely many zeros, apply the mean-value
property to the logarithm of the modulus of the remaining function,
and use the power series for $\log(1-w)$ to average each linear factor.
Each zero with $|\Im\rho|\le T$ contributes $\log(R/|\rho-2|)\ge\log 2$.
Apply~\eqref{eq:global}.
\end{proof}

\subsection{Orders of zeros and poles of translated products}\label{sec:orders}

\sectionopening{In this section, we compute the divisor of a product
of real translates of unitary factors (Theorem~\ref{thm:mixed}),
locate its zeros under~\eqref{eq:target} (Corollary~\ref{cor:lines}),
show that poles can cancel zeros (Remark~\ref{rem:c01-cancellation}),
and prove that the Satake parameters at almost all places determine a
list of real twists (Proposition~\ref{prop:unique}). The ingredients are
Proposition~\ref{prop:input} and Lemmas~\ref{lem:boundary}
and~\ref{lem:growth}.}

First consider a unitary Hecke character $\chi$ and $\chi^{-1}$.
Their pair is the trivial character of $F$, so
\[
 \Lambda_{\chi\times\chi^{-1}}(s)
 =\zeta_F(s)\Ga(s)^{r_1}\Gb(s)^{r_2},\qquad p(s)=s(s-1),
\]
where $r_1,r_2$ count real and complex places. At a finite place where
$\chi$ is ramified, both individual inertia invariant spaces vanish.
For the original local parameters $V,W$ one has
\[
 V^{I_v}\otimes W^{I_v}=0,\qquad
 (V\otimes W)^{I_v}=V\otimes W\simeq\C
\]
with trivial Frobenius on the latter space. Thus the pair
still has the factor $(1-q_v^{-s})^{-1}$. At infinity opposite
angular characters cancel in precisely the same way.

The standard function of $\chi\boxplus\chi^{-1}$ instead has the
two individual factors, with no poles unless $\chi$ is a norm power.

For $a$ copies of $\chi[x]$ and $b$ copies of $\chi^{-1}[y]$ the
pair completion and its entire version are
\[
 \Lambda_{\id}(s+x+y)^{ab},\qquad
 \big((s+x+y)(s+x+y-1)\Lambda_{\id}(s+x+y)\big)^{ab}.
\]
In particular two copies in each entry give order four at each pole.
The same calculation for a standard sum of $a$ trivial characters
gives order $a$. Replacing $\chi,\chi^{-1}$ by $\pi,\pi^\vee$ of
arbitrary equal rank leaves these orders unchanged by
Proposition~\ref{prop:input}. Counting is by ordered occurrences, even
when the two inputs agree.

\begin{theorem}\label{thm:mixed}
Consider a list of unitary factors $D_j$ and exponents $b_j\in\R$.
For standard sums use $(D_j,b_j)=(\pi_j,x_j)$.
For two sums $A=\boxplus_i\pi_i[x_i]$ and $B=\boxplus_k\tau_k[y_k]$
use $(D_{ik},b_{ik})=(\pi_i\times\tau_k,x_i+y_k)$.
Let
\[
 \Ps=\coprod_j(\Ps_{D_j}-b_j),\qquad
 p(s)=\prod_{z\in\Ps}(s-z)(s-1-z),\qquad
 \Lambda(s)=\prod_j\Lambda_{D_j}(s+b_j).
\]
The coproduct keeps multiplicities. The unique entire continuation of
$p\Lambda$ from $\Re s>1-b_j$ for every $j$ is
$\Xi(s)=\prod_j\Xi_{D_j}(s+b_j)$. For a nonempty list it has order
one and rapid decrease in fixed vertical strips. Its equation is
\[
 \Xi(s)=W C^{1/2-s}\Xi^\vee(1-s),\qquad
 C=\prod_j C_{D_j},\qquad W=\prod_j W_{D_j} C_{D_j}^{-b_j}.
\]
Here $\Xi^\vee$ uses $D_j^\vee,-b_j$, and $|W|=\prod_j C_{D_j}^{-b_j}$.
At every $s$ the meromorphic order, positive for zeros, is
\begin{equation}\label{eq:order}
 \ord_s\Lambda
 =\sum_j\ord_{s+b_j}\Xi_{D_j}
     -\mult_{\Ps}(s)-\mult_{\Ps}(s-1).
\end{equation}
If all $b_j=0$, the negative part of the divisor is exactly the
specified endpoints with their multiplicities. For nonzero real
translations a pole may cancel a zero, as in
Remark~\ref{rem:c01-cancellation}.
\end{theorem}

\begin{proof}
On the common half-plane all Euler products converge absolutely by
Lemma~\ref{lem:boundary}. Twisting a local parameter commutes with
forming a tensor by adding the twists. Distributing direct sums and
multiplying their determinants and gamma factors gives the displayed
product there. The identity theorem gives uniqueness. Apply
\eqref{eq:fe} to each translated factor, noting
$1-(s+b_j)=(1-s)-b_j$. The growth assertions follow from
Lemma~\ref{lem:growth}, with the positive leading terms in
\eqref{eq:real} adding. The identity of meromorphic orders follows by
factoring each germ as a power of the local coordinate times a unit.
For unitary lists the zeros are in the open strip and the endpoint
factors are on its boundary. Hence no cancellation is possible there.
\end{proof}

\begin{corollary}\label{cor:lines}
Assume~\eqref{eq:target} for the factors in the list. If
$\Xi(\rho)=0$, then $\Re\rho\in\{\half-b_j\}_j$. The vertical lines on which
$\Lambda$ has at least one zero, or infinitely many zeros, are exactly
these same lines. With $b=\half-\Re s$ let $\Lambda_{[b]}$ denote the
subproduct with exponent $b$. Then
\[
 \ord_s\Lambda=\ord_s\Lambda_{[b]}
   -\mult_{\Ps}(s)-\mult_{\Ps}(s-1),\qquad
 \ord_s\Lambda_{[b]}\ge0 .
\]
If $|b_j-b_k|\ne\half$ for all $j,k$, all listed poles survive.
\end{corollary}

\begin{proof}
Only the indicated subproduct can supply a zero, and none of its own
endpoints lies on this line. Every constituent supplies infinitely
many zeros by Lemma~\ref{lem:growth}. Only finitely many points
can be lost to poles. A collision with another constituent's
endpoint requires $\half-b=-b'$ or $\half-b=1-b'$.
\end{proof}

\begin{remark}\label{rem:c01-cancellation}
Cancellation occurs. At any zero $\rho$ of a unitary standard
completion add the character
$\nu^{1-\rho}=\nu^{-\ii\Im\rho}[1-\Re\rho]$.
This is a real shift of a unitary character. Its completed factor
is $\Lambda_{\id}(s+1-\rho)$ with a simple pole at $\rho$.
The resulting order there is the old order minus one. There are
infinitely many choices of $\rho$ without assuming~\eqref{eq:target}.
The polynomial $p$ records the individual poles even in this example.
It need not be the smallest denominator of the product.
\end{remark}

\begin{proposition}[Recognition at almost all places]\label{prop:unique}
Two finite lists of real twists of unitary cuspidal data with identical
unramified Satake multisets outside a finite set are equal as multisets.
Consequently a standard pole parameter $z$ is detected by the singleton
$\{q_v^z\}$ for the corresponding constituent, and a pair pole
parameter by the second multiset being $\{q_v^z/\alpha_i\}_i$
for the first multiset $\{\alpha_i\}_i$, at almost every $v$.
\end{proposition}

\noindent This is the strong multiplicity one theorem of Jacquet and
Shalika~\cite{JS81}, extended to real twists; we include a proof in the
present normalization.

\begin{proof}
Take the smallest real exponent $x$ occurring on either side. Pair
both lists with the dual of an arbitrary unitary cusp $\sigma$,
omitting a common finite set $S$ containing all exceptional places.
The products coincide on a right half-plane and hence meromorphically.
At $1-x$ the order of each is minus the number of copies of $\sigma[x]$.
Indeed larger exponents put the argument strictly to the right of one.
At exponent $x$ use Lemma~\ref{lem:boundary} and~\eqref{eq:poles}.
All deleted local polynomials and reciprocal gamma factors are nonzero
there by the strict bound $\theta<1$. Subtract the equal copies at
$x$ from the two multisets and repeat. This terminates by finiteness.
The two pole tests now follow from twisting and taking inverses of the
unramified parameters. In particular the sign in $\tau[z]=\pi^\vee$
corresponds to a multiplier $q_v^{z}$ in the parameters of $\tau$.
\end{proof}

\section{A limiting sampling criterion for the supremum of the real parts of zeros}\label{sec:grid}

\sectionopening{In this section, we show that the supremum $b_D$ of the real parts
of the zeros of $\Xi_D$ is the limit, as the scale tends to infinity,
of exponents determined by finitely many local polynomials at each
scale (Theorem~\ref{thm:grid},
Subsections~\ref{sec:c01-weights}--\ref{sec:c01-gridproof}).
Subsections~\ref{sec:mobius} and~\ref{sec:c01-mog} give the analogous
criteria for the reciprocal Dirichlet series
(Theorems~\ref{thm:mobius} and~\ref{thm:mog}), and
Subsection~\ref{sec:twoinputs} reduces~\eqref{eq:target} to a
four-factor product (Corollary~\ref{cor:twotest}). We use
Lemmas~\ref{lem:dual15}, \ref{lem:boundary} and~\ref{lem:growth}.}

The criterion uses the pole and gamma lists and finitely many local
polynomials at each scale. No unknown zero enters its definition.
It applies to any fixed finite product $D$ of unitary factors, with
$\Xi_D,\Ps_D,\mathcal M_D$ obtained by multiplication or multiset
union as appropriate. Set $d_*=\max(1,|\mathcal M_D|)$.
Put $\Zs_D=\{\rho:\Xi_D(\rho)=0\}$ with
multiplicity, and
\[
 b_D=\sup\big(\{\half\}\cup\{\Re\rho:\rho\in\Zs_D\}\big).
\]
By Lemma~\ref{lem:dual15} it suffices to test the right half
for $D$. For the empty product take $b_D=\half$.

\subsection{Weights and sampling points}\label{sec:c01-weights}

\sectionopening{In this subsection, we fix the two weights $M$, the
sampling points $Y_j$ and the sums $S_D$ and $E_D$, and state
Theorem~\ref{thm:grid}; its proof occupies
Subsections~\ref{sec:c01-ef} and~\ref{sec:c01-gridproof}.}

Fix a large real number $u$, and set $X=\e^u$. For each of the two
choices I and II in the following table use the same multiplier $M$,
height $T$ and logarithmic radius $R$ throughout the grid. For choice II
put $A=T^2/(8u)$. The parameter $A$ in this section is a positive real.
\[
\begin{array}{@{}llll@{}}
\toprule
 & M(s) & T & R\\
\midrule
\text{I} &\exp(1-\cos(s/8)) &16\log u & u\\[2pt]
\text{II} &\exp(s^2/(2A)) &u/(\log u)^2 &16u/T\\
\bottomrule
\end{array}
\]
Define a real function $K$ and a grid of positive scales by
\begin{align}
 K(v)&=\Int{0} M(s)\e^{-sv}\dd s, \label{eq:inverse}\\
 J&=\lceil 3d_* T(\log T)^2\rceil,\qquad
 Y_j=\exp(u+j/T),\qquad 0\le j\le J. \label{eq:samples}
\end{align}
All vertical integrals run upwards. For choice II,
$K(v)=\sqrt{A/(2\pi)}\exp(-Av^2/2)$, as follows by completing
the square and shifting the line in the Gaussian integral.
For choice I, $J=O_D(\log u\,(\log\log u)^2)$. For choice II,
$J=O_D(u)$, $K\ge0$, and the prime powers in $S_D$ below
all satisfy $|\log(q_v^k/X)|\ll_D(\log u)^2$.

Use the actual local roots at all finite places to form
\[
 S_D(Y)=\sum_{\substack{v<\infty,\ k\ge1\\ |\log(q_v^k/Y)|\le R}}
  (\log q_v)\left(\sum_\ell\alpha_{v\ell}^{\,k}\right)
          K(\log(q_v^k/Y)).
\]
The archimedean correction comes from gamma poles strictly to the
right of the center. With the shifts of \S\ref{sec:one}, put
\begin{align}
 E_D(Y)=\Re\bigg(&\sum_{z\in\Ps_D} M(1+z)Y^{1+z}
 -\sum_{\substack{\mu\in\mathcal M_D\\ \Re\mu<-1/2}}
                  M(-\mu)Y^{-\mu}- S_D(Y)\bigg).
 \label{eq:error}
\end{align}
The gamma sum is empty for standard factors. A bound on individual
standard roots of exponent less than $1/2$ only bounds the exponent
in a pair by a number less than one, so retaining this sum matters.

\begin{theorem}[One-sided sampling]\label{thm:grid}
For either choice, for every fixed product $D$ as above,
\begin{equation}\label{eq:limit}
 \lim_{u\to\infty}\frac1u\log
 \max\big\{\e^{u/2}, E_D(Y_0),E_D(Y_1),\ldots,E_D(Y_J)\big\}=b_D .
\end{equation}
The same limit holds if the constant $3$ in \eqref{eq:samples} is
replaced by any fixed number greater than $1/2$.
In particular the limit holds along any sequence tending to infinity.
Every zero of $\Xi_D$ is on the central line if and only if
\[
 \forall\eps>0\ \ \forall u_0\ \ \exists u\ge u_0:\qquad
 \max_{0\le j\le J}E_D(Y_j)\le\exp((1/2+\eps)u).
\]
\end{theorem}

\subsection{The explicit formula}\label{sec:c01-ef}

\sectionopening{In this subsection, we express $E_D$ through the zeros
of $\Xi_D$ (Lemma~\ref{lem:gridEF}); the signs in~\eqref{eq:error} are
those of this explicit formula.}

\begin{lemma}\label{lem:gridEF}
Uniformly on the grid, for either choice,
\begin{equation}\label{eq:ef}
 E_D(Y)=\Re\sum_{\substack{\rho\in\Zs_D\\|\Im\rho|\le T}}
       M(\rho)Y^\rho+O_D(Y^{1/2}).
\end{equation}
If no gamma pole lies on the central line, the error is
$O_D(Y^{1/2-\eta_D})$ for some $\eta_D>0$.
\end{lemma}

\begin{proof}
For the empty product both sides vanish. For a nonempty product
the logarithmic derivative of $\Xi_D$ has
the expansion
\begin{equation}\label{eq:had}
 \frac{\Xi_D'}{\Xi_D}(s)
   =B_D+\sum_{\rho\in\Zs_D}\left(\frac1{s-\rho}+\frac1\rho\right).
\end{equation}
Indeed logarithmically differentiate the factorization in
\cite[\S3.1, p.~8, and (3.11), p.~9]{HT}. Replacing the normalized variable by
$s+\ii t$ changes the constants $1/\rho$ by an absolutely summable
difference, by the count in Lemma~\ref{lem:growth}. The conductor
contributes a constant, and $0\notin\Zs_D$. For $\Re s=2,-1$
the sum of the absolute values of the paired terms is
$O_D((1+|s|)^2)$. For $|\rho|>2|s|$ use $2|s|/|\rho|^2$,
and for the others use $|s-\rho|\ge1$, $\min|\rho|\gg_D1$ and
$\sum_{|\rho|\le2|s|}|\rho|^{-1}\ll_D\log^2(2+|s|)$, the last by the zero
count.

Consider the integral of $M(s)Y^s\Xi_D'(s)/\Xi_D(s)$ on $\Re s=2$
with measure $\dd s/(2\pi\ii)$. By~\eqref{eq:had} it equals
\[
 \sum_{\rho\in\Zs_D} M(\rho)Y^\rho+
 \Int{-1} M(s)Y^s\,\frac{\Xi_D'}{\Xi_D}(s)\dd s .
\]
This shift can be made for each paired term individually. Both
vertical sums are absolutely integrable by the preceding bounds.
For choice I and $|\sigma|\le8$,
\[
 |M(\sigma+\ii t)|=\exp(1-\cos(\sigma/8)\cosh(t/8)).
\]
For choice II the modulus is $\exp((\sigma^2-t^2)/(2A))$.
These formulas justify the horizontal limits for each fixed term
and bound the last integral by $O_D(Y^{-1}(1+A)^2)$ for choice II,
or $O_D(Y^{-1})$ for choice I.

On the original line split the logarithmic derivative using
$\Xi_D=p_D G_D L_f$. The finite part contributes minus the sum
$S_D(Y)$ with the range restriction removed. This follows by absolute
convergence and shifting~\eqref{eq:inverse} to the line two.

To estimate the tails observe that
\[
 \sum_{v,k}(\log q_v)\left|\sum_\ell\alpha_{v\ell}^{\,k}\right|
                q_v^{-2k}<\infty
\]
by the strict bound $\theta<1$ and the elementary convergence of
$\sum_{n\ge2}(\log n)n^{\theta-2}$. The error in restricting the
sum is at most a constant times
$Y^2\sup_{|v|>R}\e^{2v}|K(v)|$.
For choice I shift to $\Re s=\pm8$ to get $|K(v)|\ll\e^{-8|v|}$.
For choice II, $AR=2T$ and $AR^2/2=16u$, so the supremum is
$\ll \sqrt A\,\exp(2R-16u)$. Since $\log Y=u+o(u)$ these errors
are $O_D(\e^{-u})$.

For $p_D'/p_D+G_D'/G_D$ choose a line $\Re s=c$ with $0<c<1/2$
avoiding all gamma poles. Between $c$ and $2$ the polynomial gives
one residue $+1$ at $1+z$ per occurrence. Only the first pole
$-\mu$ of a gamma factor can occur, and it gives residue $-1$.
Those poles in $c<\Re s\le1/2$ contribute $O_D(Y^{1/2})$ in total.
The remaining line integral is
$O_D(Y^c)$ for choice I and $O_D(Y^c(1+A)^2)$ for choice II by
\cite[(5.11.2)]{DLMF}. The factor $(1+A)^2$ is polynomially
bounded in $u$, whereas $Y\ge\e^u$. Thus these two bounds leave
a fixed saving in the exponent below $1/2$. The same is true
of the finitely many omitted residues when none is central.
This proves the signs in~\eqref{eq:error}.

Lastly, the tail of the zero sum is negligible. For choice I the bound
for $|M|$ at $T=16\log u$ is $\ll\exp(-c_1 u^2)$ with $c_1>0$,
and each succeeding unit interval has a bound with $u^2$ replaced by
$u^2\e^{j/8}$ at distance $j$ from $T$. For choice II,
$t^2/(2A)\ge 2u+t^2/(4A)$ for $|t|\ge T$. The sum of
$\exp(-(\Im\rho)^2/(4A))$ is polynomial in $1+A$ by the zero count.
Multiplying these bounds by $Y$ proves~\eqref{eq:ef}.
\end{proof}

\subsection{Proof of the sampling theorem}\label{sec:c01-gridproof}

\sectionopening{In this subsection, we prove Theorem~\ref{thm:grid}
from Lemma~\ref{lem:gridEF}. A polynomial $P$ in the shift
$j\mapsto j+1$ isolates one zero off the central line, and a second
polynomial $Q$ with nonnegative coefficients controls the sign.}

\begin{proof}[Proof of Theorem~\ref{thm:grid}]
\proofstep{Upper bound}
The empty case is immediate. Lemma~\ref{lem:gridEF} gives the upper
bound for the limit since $N_D(T)=\exp(o(u))$, $M$ is uniformly
bounded in $0\le\Re s\le1$ for large $u$, and $J/T=o(u)$.
The term $\e^{u/2}$ settles the lower bound if $b_D=1/2$.

\proofstep{Isolating one zero}
Fix any zero $\rho_0$ with $\beta=\Re\rho_0>1/2$.
Let $F_j$ denote the real part on the right of~\eqref{eq:ef}, before
the error. Form the set $\mathcal R$ of distinct retained zeros and
their conjugates. Since $M(\bar s)=\overline{M(s)}$,
\begin{equation}\label{eq:finite}
 F_j=\sum_{\lambda\in\mathcal R}
 c_\lambda M(\lambda)\e^{u\lambda} w_\lambda^j,\qquad
 w_\lambda=\e^{\lambda/T},\qquad
 c_\lambda=\frac{m(\lambda)+m(\bar\lambda)}2>0,
\end{equation}
where $m$ denotes multiplicity, taken as zero at an absent point.
In particular conjugation introduces no cancellation at the target.
The $w_\lambda$ are distinct because
$|\Im\lambda-\Im\lambda'|/T\le2<2\pi$ for $\lambda,\lambda'\in\mathcal R$.

For a polynomial $P=\sum p_k z^k$ write
$P[F]_j=\sum p_k F_{j+k}$. Choose
\[
 P(z)=\prod_{\lambda\in\mathcal R,\ \lambda\ne\rho_0}
                \frac{z-w_\lambda}{1+|w_\lambda|}.
\]
Then $\sum_k|p_k|\le1$ and $\deg P=O_D(T\log(2T))$.

The fixed point $\rho_0$ has positive distance from
every other point of the full discrete set of zeros and their conjugates,
uniformly in the truncation, and $|\lambda-\rho_0|\ge|\Im\lambda|/2$
for large $|\Im\lambda|$. On the compact rectangle
$|\Re z|\le1$, $|\Im z|\le2$, the continuous function
$|(\e^z-1)/z|$ extended by one at zero has positive minimum.
Consequently
\[
  |w_{\rho_0}-w_\lambda|\gg_{\rho_0,D}
                         (1+|\Im\lambda|)/T .
\]
The denominators $1+|w_\lambda|$ are bounded. Summing logarithms,
counting at most twice the zero multiplicities and writing
$\log(T/y)=\int_y^T \dd t/t$ for $1\le y\le T$, we get
\[
 -\log|P(w_{\rho_0})|
 \ll_{\rho_0,D} N_D(T)+\int_1^T N_D(t)\frac{\dd t}{t}
 \ll_{\rho_0,D} T\log(2T)=o(u).
\]
The polynomial used here is only a device in the proof. The scale
above which the bound is useful depends on the chosen zero and
the data, so one finite grid does not establish the limiting claim.
Also $|M(\rho_0)|$ is bounded
below, being a fixed nonzero number for choice I and tending to one for
choice II. Applying the polynomial to~\eqref{eq:finite} gives
\[
 \max_{0\le j\le\deg P}|F_j|\ \ge\ |P[F]_0|
 =c_{\rho_0}|M(\rho_0)|\e^{u\beta}|P(w_{\rho_0})|
 \ \ge\ \e^{u\beta-o(u)}.
\]

\proofstep{Retaining the sign}
To remove the absolute value we give a second polynomial.
For each conjugate pair of nonreal nodes choose the member
$w=r\e^{\ii\theta}$ with $0<\theta\le1$.
Put $k=\lfloor\pi/\theta\rfloor$. The arguments of $w^k$ and $w^{k+1}$
straddle $\pi$. A convex combination
$a w^k+(1-a)w^{k+1}=-b$ is real with $b\ge\cos(1)>0$,
because $r\ge1$ and both arguments are within one radian of $\pi$.
This includes equality at an endpoint. The polynomial
\[
 Q_w(z)=\frac{b+a z^k+(1-a)z^{k+1}}{1+b}
\]
has nonnegative coefficients and satisfies
\[
 Q_w(w)=Q_w(\bar w)=0,\qquad Q_w(1)=1,\qquad
 Q_w(0)=\frac b{1+b}\ge\frac{\cos(1)}{1+\cos(1)}.
\]
Take the product $Q=\sum_kq_kz^k$ over these pairs. Then
$q_0\ge\exp(-O_D(T\log(2T)))$. Moreover
\[
 \deg Q\le O_D(T\log(2T))+
 \pi T\sum_{0<|\Im\rho|\le T}\frac1{|\Im\rho|}.
\]
Indeed each conjugate pair uses at most one summand from the
original zero list with its multiplicity.

\proofstep{The degree bound}
We retain the angular dependence in Jensen's formula. Put
$r_\rho=|\rho-2|$, $n(t)=\#\{\rho:r_\rho\le t\}$ with multiplicities,
and $J_0(R)=\int_1^R n(t)\,\dd t/t$. All $r_\rho>1$. For $R\ge2$,
\[
 \log^+|\Xi_D(2+R\e^{\ii\phi})|
 \le \tfrac12 d_* R|\cos\phi|\log R+O_D(R)
\]
uniformly in $\phi$. Indeed, for $\Re s\ge 2$, Stirling gives at most
$\tfrac12\Re s\log R+O_D(R)$ per real gamma factor on the circle
for large $R$, and the finite part is bounded by absolute convergence.
For $\Re s\le-1$ apply the same argument to $1-s$ using the functional
equation. In the remaining strip use Lemma~\ref{lem:growth}.
Averaging as in that lemma and using the mean $2/\pi$ of $|\cos\phi|$
gives
\[
 J_0(R)=\sum_{r_\rho\le R}\log(R/r_\rho)
 \le \frac{d_*}{\pi}R\log R+O_D(R).
\]
At a boundary zero take a limit in the finite sum. Partial summation
and integration by parts now give
\[
 \begin{aligned}
 \sum_{r_\rho\le R}\frac1{r_\rho}
 &=\frac{n(R)}R+\int_1^R\frac{n(t)}{t^2}\,\dd t\\
 &=\frac{n(R)}R+\frac{J_0(R)}R+\int_1^R\frac{J_0(t)}{t^2}\,\dd t
 \le \frac{d_*}{2\pi}\log^2 R+O_D(\log R),
 \end{aligned}
\]
since $n(R)\le N_D(R)$. For $|\Im\rho|\ge1$ the difference
$|\Im\rho|^{-1}-r_\rho^{-1}$ is $O(|\Im\rho|^{-3})$, summable by
Lemma~\ref{lem:growth}. The nonzero ordinates of modulus less than one
contribute a fixed amount. Taking $R=T+2$ therefore gives
\[
 \deg P+\deg Q\le\tfrac12 d_*T\log^2 T+O_D(T\log T).
\]
Thus every stated grid contains all required shifts for large $u$.
For a larger fixed grid constant the preceding error bounds are unchanged
in form since $J/T=O_D(\log^2 T)$ with that constant fixed.

\proofstep{Conclusion}
Every real node has a positive coefficient in~\eqref{eq:finite}
since $M$ is positive on the real axis. Consequently $Q[F]_j\ge0$
whenever $j+\deg Q\le J$. If a large value just found
is negative, $F_j=-B$, then
$\sum_{k\ge1}q_k F_{j+k}\ge q_0 B$, and $\sum_{k\ge1}q_k\le1$ gives
$\max_{k\ge1}F_{j+k}\ge q_0B$.
If $Q=1$ there is no negative value. We have proved a positive lower
bound $\e^{u\beta-o(u)}$ somewhere on every sufficiently large grid.
The error in~\eqref{eq:ef} is smaller because $\beta>1/2$.
Taking the supremum over fixed targets gives the lower limit in
\eqref{eq:limit}. Finally Lemma~\ref{lem:dual15} reflects any zero left of the
line into a zero on the right for the same datum. It also gives
$E_{D^\vee}=E_D$, since the kernels are real and the multipliers
commute with conjugation.
\end{proof}

\subsection{A criterion via the reciprocal Dirichlet series}\label{sec:mobius}

\sectionopening{In this subsection, we detect $b_D$ through the
coefficients $a_D(n)$ of $1/L_f(s,D)$, weighted by one fixed smooth
function (Theorem~\ref{thm:mobius}). Subsection~\ref{sec:c01-mog}
gives a version that samples finitely many scales for each value of
the parameter~$u$.}

One can also detect $b_D$ by a sum over
integers between $X/2$ and $2X$. The
coefficients in this test are those of
the reciprocal Dirichlet series
\[
 \frac1{L_f(s,D)}
    =\prod_{v<\infty}P_{D,v}(q_v^{-s})
    =\sum_{n\ge1}a_D(n)n^{-s}\qquad(\Re s>1).
\]
The last series converges absolutely
there. Indeed, write
$-\log L_f(s,D)=\sum_{n\ge2}\ell_D(n)n^{-s}$.
By Lemma~\ref{lem:boundary},
$\Sigma_D(\sigma)=\sum_n|\ell_D(n)|n^{-\sigma}<\infty$
for each fixed $\sigma>1$, and on exponentiating
$\sum_n|a_D(n)|n^{-\sigma}\le\exp(\Sigma_D(\sigma))$.

For a unitary character $\omega$,
\[
 a_\omega(n)=
  \sum_{\mathrm N\mathfrak a=n}
     \mu_F(\mathfrak a)\omega(\mathfrak a),
\]
where $\mathfrak a$ ranges over integral
ideals, the character is extended by zero
at ideals meeting its conductor, and
\[
 \mu_F(\mathfrak a)=\begin{cases}
 (-1)^k,&\mathfrak a=\mathfrak p_1\cdots\mathfrak p_k\
   \text{with distinct prime ideals }\mathfrak p_i,\\
 0,&\mathfrak a\ \text{not squarefree}.
 \end{cases}
\]
This follows by
expanding the polynomials at finite
places. In particular the coefficients
differ from those of $L_f(s,\omega^{-1})$
even for the trivial character.

Define
\begin{equation}\label{eq:mobiusgamma}
 Q_D(s)=\prod_{\substack{\mu\in\mathcal M_D\\ \Re\mu<-1/2}}(s+\mu),
 \qquad
 w_D(y)=Q_D\!\left(\half-\frac{\dd}{\dd y}\right)w(y).
\end{equation}
The polynomial acts by a constant
coefficient differential operator. The
empty gamma product gives $w_D=w$.

\begin{theorem}\label{thm:mobius}
There is a fixed $w\in C^\infty(\R)$ with
\[
 w\ge0,\qquad \int_\R w(y)\dd y=1,\qquad
 \operatorname{supp}w\subseteq[-\log 2,\log 2]
\]
and with the following property for every fixed product $D$.
Write
\[
 U_D(X)=\sum_{X/2\le n\le 2X}
   \frac{a_D(n)}{\sqrt n}\, w_D(\log(n/X)).
\]
Then
\begin{align}
 \limsup_{X\to\infty}
 \frac{\log\max(1,|U_D(X)|)}{\log X}
   &= b_D-\half,\label{eq:moexp}\\
 |U_D(X)|
   &\le X^{b_D-1/2}
     \exp\!\left(C(D)\sqrt{\log X\log\log X}\right)
                  \quad(X\ge 3).\label{eq:moquant}
\end{align}
The constant may depend on the entire
fixed datum. In particular the critical-line assertion for $D$ is
equivalent to
$U_D(X)\ll_{D,\eps} X^\eps$
for every $\eps>0$ and all $X\ge 3$.
\end{theorem}

\begin{proof}
\proofstep{The weight}
We first choose the function, keeping
control of both decay and zeros of the
transform. Put
$r_j=(\log 2)^2(1/\log(j+1)-1/\log(j+2))$ for $j\ge1$,
so $\sum_j r_j=\log 2$ by telescoping.
Convolve the uniform probability
densities on $[-r_j,r_j]$, starting with
$j=1$ and ending at $j=N$, to obtain
$w_N$. Then $\operatorname{supp}w_N\subseteq
[-\sum_{j\le N}r_j,\sum_{j\le N}r_j]\subseteq[-\log2,\log2]$.
The first two give a continuous function.
Each further convolution adds one
continuous derivative by taking the
difference of the endpoint values and
dividing by the interval length.
Since all subsequent operations average
translates, for $N'>N\ge k+3$ we have
\[
 \|w_N^{(k+1)}\|_\infty\le\|w_{k+3}^{(k+1)}\|_\infty,\qquad
 \|w_{N'}^{(k)}-w_N^{(k)}\|_\infty
 \le\|w_{k+3}^{(k+1)}\|_\infty\sum_{j>N}r_j .
\]
The limit $w$ is smooth, nonnegative
and has integral one.

Passing to the limit gives
\[
 \widehat w(z)=\int_{\R}w(y)\e^{zy}\dd y
      =\prod_{j\ge1}\frac{\sinh(r_j z)}{r_j z}.
\]
For each compact $\mathcal K\subset\C$,
$\sinh(r_jz)/(r_jz)-1=O_{\mathcal K}(r_j^2)$ for $z\in\mathcal K$. Thus the product is nonzero for
$\Re z>0$, since there no individual
factor vanishes and the logarithms of
the tail converge absolutely. For
$|\Re z|\le3$ and $t=\Im z\ne0$ each
factor has modulus at most
$\e^{3r_j}\min(1,(r_j|t|)^{-1})$,
by the integral and the exponential
formula for the hyperbolic sine.
Integration of $1/(x\log^2 x)$ gives
$r_j\ge(\log 2)^2/((j+2)\log^2(j+2))$.
For sufficiently large $|t|$ we have
$r_j|t|\ge 2$ whenever
$j\le |t|/(10\log^2|t|)$. In particular
for some $c>0$ we have
\begin{equation}\label{eq:modecay}
 |\widehat w(z)|\ll \exp(-c\sqrt{|t|})
                  \qquad (|\Re z|\le3).
\end{equation}
Integration by parts gives
$\widehat w_D(z)=Q_D(1/2+z)\widehat w(z)$.

\proofstep{Poles of $R_D$}
We next check precisely which zeros can
produce poles. Let
\[
 B_D^+(s)=\prod_{z\in\Ps_D}(s-1-z),
 \qquad h_D(s)=\frac{B_D^+(s)L_f(s,D)}{Q_D(s)} .
\]
The numerator is entire and polynomially
bounded on every closed vertical strip
by Lemma~\ref{lem:growth} applied to
the factors. In $\Re s>1/2$,
\[
 h_D(s)=\Xi_D(s)
  \left(G_D(s)Q_D(s)\prod_{z\in\Ps_D}(s-z)\right)^{-1}.
\]
The factor in parentheses is holomorphic
and nonvanishing there after removal of
the singularities. Indeed $\Re\mu>-1$,
so the only possible poles of the real
gamma factors there are simple poles at
$-\mu$, counted with the repetitions in
\eqref{eq:mobiusgamma}. 

This proves that
$h_D$ is entire and has polynomial growth
on closed vertical strips, by division
outside a bounded region. In the indicated
half-plane
\[
 R_D(s)=\frac{Q_D(s)}{L_f(s,D)}
          =\frac{B_D^+(s)}{h_D(s)}
\]
has poles exactly at the zeros of $\Xi_D$,
with equal orders. Indeed the roots of
$B_D^+$ all have real part one and
Lemma~\ref{lem:boundary} applies.

\proofstep{A lower bound for $h_D$}
Let $0<\delta\le1/2$. We claim
\begin{equation}\label{eq:moharnack}
 |R_D(\sigma+\ii t)|\le(2+|t|)^{C_1(D)/\delta}
       \qquad (b_D+\delta\le\sigma\le3).
\end{equation}
Take the disk of center $s_0=3+\ii t$
and radius $r=3-b_D-\delta/2$. Here
$h_D$ is nonzero, and on the whole disk
$\log|h_D|\le C_2(D)\log(2+|t|)$ by
the fixed strip bound. At $s_0$ a lower
bound $-C_3(D)\log(2+|t|)$ follows from
absolute convergence of the Euler
logarithm at real part three and the
explicit polynomials. Put
$H=(C_2(D)+1)\log(2+|t|)-\log h_D$
using an analytic logarithm, then
subtract a purely imaginary constant so
that $H(s_0)$ is real. Then $\Re H>0$ on the disk.

 The function
$(H-H(s_0))/(H+H(s_0))$ has modulus
at most $|s-s_0|/r$ by the maximum
principle after division by $s-s_0$.
Thus for $|s-s_0|\le r-\delta/2$ we
have $|H(s)|\le 4rH(s_0)/\delta$.
Exponentiating the resulting lower bound
on $\log|h_D|$ and including $B_D^+$
proves~\eqref{eq:moharnack}.

\proofstep{Upper bound}
Now
\begin{equation}\label{eq:moinv}
 U_D(X)=
  \Int{5/2}R_D(\half+z)\widehat w(z)X^z\dd z .
\end{equation}
Indeed expand the reciprocal series,
absolutely on this line, and invert
$\widehat w_D$. For the inversion one
may first multiply the integrand on
$z=5/2+\ii t$ by $\exp(-\epsilon t^2/2)$.
At $y=\log(n/X)$ this gives $\e^{-5y/2}$
times the convolution of
$\e^{5x/2}w_D(x)$ with the centered
Gaussian of variance $\epsilon$ evaluated
at $y$, by the Gaussian integral for choice II in
Subsection~\ref{sec:c01-weights}.
It converges to $w_D(y)$ by uniform
continuity and concentration of the
Gaussian at zero. Absolute convergence
using~\eqref{eq:modecay} justifies passage
to the limit under the sum and integral.

Move the contour to
$\Re z=b_D-1/2+\delta$ using
\eqref{eq:modecay} and \eqref{eq:moharnack}.
The horizontal integrals tend to zero
for fixed $\delta$ and $X$. It follows that
\[
 |U_D(X)|\ll
 X^{b_D-1/2+\delta}
 \exp\!\left(\frac{C_4(D)}{\delta}
                 \log\frac{2}{\delta}\right).
\]
For this bound keep half of the decay
for integration. The factor left over is
\[
 (2+|t|)^{C_1(D)/\delta}\exp(-c\sqrt{|t|}/2).
\]
With $y=\sqrt{|t|}$, the logarithm is
bounded by $(2C_1(D)/\delta)\log(2+y)-cy/2$,
whose maximum has the asserted size.
Taking $\delta=\sqrt{\log\log X/\log X}$
for sufficiently large $X$ proves
\eqref{eq:moquant}, increasing the
constant on the remaining compact interval.

\proofstep{Lower bound}
For the opposite inequality in
\eqref{eq:moexp}, let $a$ be its left
side. Direct substitution of
$y=\log(n/X)$ gives
\[
 \int_0^\infty U_D(X)X^{-z}\frac{\dd X}{X}
    =\widehat w(z) R_D(\half+z)
                     \qquad(\Re z>1/2).
\]
The series of absolute integrals there
converges by the absolute Dirichlet
series bound. The integral on the left
extends holomorphically to $\Re z>a$.
It vanishes termwise for $X<1/2$ and
converges locally uniformly at infinity
by the definition of $a$. Thus by
uniqueness the right side has no pole
there. Since $a\ge0$, the transform
cannot cancel any such pole. The pole
identification above gives $b_D\le a+1/2$.
The last equivalence follows by
Lemma~\ref{lem:dual15}, which also gives
$U_{D^\vee}(X)=\overline{U_D(X)}$ since
$w$ is real.
\end{proof}

The two criteria have different quantifiers.
In Theorem~\ref{thm:grid}, simultaneous
one-sided bounds on a grid at arbitrarily
large parameters suffice. The direct
limsup argument requires a bound in
absolute value throughout a tail. We
give below a version that samples finitely many scales for each
parameter.
For example, a bound
$|U_D(X)|\le X^{5/12+o(1)}$ gives only
$b_D\le11/12$ by this argument.

\subsection{A limiting sampling criterion for the reciprocal series}\label{sec:c01-mog}

\sectionopening{In this subsection, we replace the limit over all
scales in Theorem~\ref{thm:mobius} by a limit in $u$ of maxima over
finite sets $\mathcal X(u)$ of scales, keeping the order of a fixed zero in the
lower bound (Theorem~\ref{thm:mog}).}

We use the weight $w$ of Theorem~\ref{thm:mobius}. For large $u$ set
\[
  h=\frac{10^{-4}}{u\log^2 u},\qquad
  V=20d_*\log u,\qquad
  \mathcal X(u)=\{\exp(u+jh):j\in\mathbb Z,\ |jh|\le V\}.
\]

\begin{theorem}\label{thm:mog}
For each fixed zero $\rho$ of $\Xi_D$ of
order $m$ with $\Re\rho>1/2$, and all
sufficiently large $u$,
\begin{equation}\label{eq:mores}
 \max_{Y\in\mathcal X(u)}|U_D(Y)|
   \gg_{D,\rho} \e^{u(\Re\rho-1/2)}u^{m-1}.
\end{equation}
In particular
\[
 \lim_{u\to\infty}\frac1u\log
  \max\left(1,\max_{Y\in\mathcal X(u)}|U_D(Y)|\right)
      = b_D-\half .
\]
Thus the critical-line assertion for $D$ follows from the
bounds
\[
 \forall\eps>0\ \ \forall u_0\ \ \exists u\ge u_0:\qquad
 \max_{Y\in\mathcal X(u)}|U_D(Y)|\le\e^{\eps u}
\]
on the $\#\mathcal X(u)=O_D(u\log^3 u)$ reciprocal sums.
\end{theorem}

\begin{proof}
\proofstep{Growth of $H$}
Fix the zero, put $z_0=\rho-1/2$, and
take
\[
 T=\frac{u}{d_*\log u},\qquad A=\frac{T^2}{u}.
\]
In particular $A\to\infty$. Define
\[
 H(z)=\frac{h_D(1/2+z)}{(z-z_0)^m},
 \qquad \Phi(z)=H(z)\widehat w(z)\e^{z^2/(2A)},
 \qquad K_u(v)=\Int{0}\Phi(z)\e^{-zv}\dd z .
\]
Both functions $H$ and $\Phi$ are entire
by the order calculation for $h_D$. We
first show that for $r=2+|z|$ we have
\begin{equation}\label{eq:mogrowth}
 \log^+ |H(z)|\le d_* r\log r+O_{D,\rho}(r).
\end{equation}
For $\Re z\ge5/2$ this follows by absolute
convergence and polynomial division, and on
bounded vertical strips by Lemma~\ref{lem:growth}.
For $\Re z\le-5/2$ use the functional equation
for $\Lambda_D$ with $s=1/2+z$. The finite
dual factor is bounded at $1-s$. The
conductor contributes $O_D(r)$ to the logarithm.
For each of the $|\mathcal M_D|$ gamma
factors in the numerator $G_{D^\vee}(1-s)$,
the gamma integral at the real part bounds
the modulus since all the shifts have real
part greater than $-1$. Stirling on the
positive real axis gives an upper bound
$(r/2)\log r+O_D(r)$ for its logarithm.

For each reciprocal real gamma factor in
$1/G_D(s)$ the same bound follows from
the product used in Lemma~\ref{lem:growth}.
Indeed the gamma argument $w'$ has modulus
at most $R=r/2+O_D(1)$ with $R\ge1$.
For $j\le 2R$ the terms $\log(1+R/j)$
sum to $O(R)$ by integral comparison and
the exponential terms contribute at most
$R\sum_{j\le2R}1/j\le R\log R+O(R)$.
The tail is $O(R)$. All remaining rational
factors are polynomially bounded at large
$|z|$, proving~\eqref{eq:mogrowth}.

\proofstep{Bounds for $K_u$}
Two bounds on the inverse transform will
be used. Uniformly at large $u$,
\begin{equation}\label{eq:mok}
 |K_u(v)|\ll_{D,\rho} \e^{-3|v|},\qquad
 |K_u(v)|\ll_{D,\rho} \exp(10u-T|v|).
\end{equation}
Use the lines $\Re z=\pm3$ in the
first case, with signs chosen according
to $v$. Polynomial strip growth of $H$
and~\eqref{eq:modecay} suffice. In the
second case use $\Re z=\pm T$. All shifts
are valid with $u$ fixed by the same
strip growth and Gaussian decay. For
$y=|\Im z|/T$, support and mass give
$|\widehat w(z)|\le 2^T$. It follows
from \eqref{eq:mogrowth} that
\[
 \frac{\log|\Phi(z)|}{u}
  \le \frac{1-y^2}{2}
       +(1+y)\left(1+o_{D,\rho}(1)
                            +\frac{\log(1+y)}{\log u}\right).
\]
Indeed $r\le2+T(1+y)$ and
$\log r\le\log u+\log(1+y)$ for large
$u$. The term $2\log r$ from the
additive constant in $r$ is absorbed
uniformly using $\log(1+y)\le y$.
For sufficiently large $u$ the right side
is at most $5/2+2y-3y^2/8\le 7-y^2/8$.
Integrating with measure $T\dd y$
on both halves of the line gives
the second bound in \eqref{eq:mok}.

\proofstep{The transform at zero}
Consider
\[
 F_u(v)=K_u(v)U_D(\e^{u+v}),\qquad
 \mathcal F_u(\xi)=\int_{\R}F_u(v)\e^{-\ii\xi v}\dd v.
\]
The bound from \eqref{eq:moinv} gives
$|U_D(\e^{u+v})|\ll_D \e^{5(u+v)/2}$
for all $v$. Thus the first bound in
\eqref{eq:mok} ensures absolute convergence.
On $\Re z=5/2$ the transform
$\int K_u(v)\e^{zv}\dd v$ equals $\Phi(z)$.
To see this, put the defining contour of
$K_u$ on this very line and insert
$\e^{-\epsilon v^2/2}$ in the transform.
We obtain convolution of the restriction
of $\Phi$ with a Gaussian of variance
$\epsilon$ on the imaginary coordinate,
which converges to that restriction.
Dominated convergence on the original
side follows from~\eqref{eq:mok}.

Using \eqref{eq:moinv} and absolute
convergence gives
\[
 \mathcal F_u(\xi)=\Int{5/2}
     R_D(1/2+z)\widehat w(z)\e^{uz}
                         \Phi(z-\ii\xi)\dd z .
\]
At $\xi=0$, substitution of $R_D$ and
$H$ reduces this to
\[
 \Int{5/2}
    \frac{B_D^+(1/2+z)\widehat w(z)^2
                \e^{z^2/(2A)}}{(z-z_0)^m}\,\e^{uz}\dd z.
\]
Move to $\Re z=-1$. The integral there
is $O_{D,\rho}(\e^{-u})$ by \eqref{eq:modecay}.
The only residue equals
\[
 \e^{uz_0}u^{m-1}
 \left(\frac{B_D^+(\rho)\widehat w(z_0)^2}{(m-1)!}
                    +o_{D,\rho}(1)\right),
\]
since the numerator apart from $\e^{uz}$
converges with all fixed derivatives
near $z_0$ as $A\to\infty$. The leading
coefficient is nonzero by $\Re\rho<1$
and $\Re z_0>0$.

\proofstep{Discretization}
To discretize, use the stronger estimate
from the product in Theorem~\ref{thm:mobius}.
For all large $|t|$,
\[
 |\widehat w(5/2+\ii t)|\ll
 2^{-\lfloor |t|/(10\log^2|t|)\rfloor}.
\]
On this line both $R_D(1/2+z)\widehat w(z)$
and $\Phi(z)$ are therefore bounded by a
constant times $\exp(-g(|t|)/20)$ where
$g(x)=x/\log^2(2+x)$, since $\log 2>1/2$
and the remaining growth is polynomial,
uniformly at large $u$. In the integral
for $\mathcal F_u(\xi)$, $\max(|t|,|t-\xi|)\ge|\xi|/2$. The
function $g$ is eventually increasing and
$g(x/2)\ge g(x)/2$. Use the factor at the
larger argument for decay in $\xi$ and
integrate the bound for the other factor.
Thus
\[
 |\mathcal F_u(\xi)|
      \ll_{D,\rho}\exp(5u/2-g(|\xi|)/40).
\]
Consequently
\begin{equation}\label{eq:mopois}
 h\sum_{j\in\mathbb Z}F_u(jh)
   =\sum_{k\in\mathbb Z}\mathcal F_u(2\pi k/h)
   =\mathcal F_u(0)+O_{D,\rho}(\e^{-u}).
\end{equation}

For the first equality the continuous
$h$-periodic function $h\sum_j F_u(x+jh)$
has these Fourier coefficients by
integration, with uniform convergence on
$[0,h]$ by \eqref{eq:mok}. The absolute
coefficient bound yields a continuous
Fourier sum with the same coefficients.
Their difference is zero because its
convolutions, with normalized measure
over a period, with
$N^{-1}|\sum_{k=0}^{N-1}\e^{2\pi\ii kx/h}|^2$
vanish and converge uniformly to that
difference. Indeed the kernel is
nonnegative of integral one and tends
uniformly to zero off any neighborhood
of zero modulo $h$ by geometric summation.
For the second equality in \eqref{eq:mopois}
put $x=2\pi/h$. We have $g(x)/40\ge 10u$
for all large $u$ by the choice of $h$.
Also $g(x)/\sqrt{x}$ is eventually
increasing, so $g(kx)\ge\sqrt k\,g(x)$
for every integer $k\ge1$. The nonzero
frequencies contribute at most a constant
times $\e^{5u/2}\sum_{k\ge1}\exp(-10\sqrt k\,u)$,
which suffices by grouping between squares.

\proofstep{Truncation}
Finally the terms $|jh|>V$ on the left
of \eqref{eq:mopois} contribute
\[
 \ll_{D,\rho}\e^{(10+5/2)u}
      h\sum_{|jh|>V}\e^{-(T-5/2)|jh|}
           \ll_{D,\rho} \e^{-u},
\]
by the second bound of \eqref{eq:mok},
$TV=20u$ and $Th=o(1)$. Since
$h\sum_j |K_u(jh)|\ll_{D,\rho}1$
by its first bound, the nonzero residue
proves \eqref{eq:mores}. The upper
bound \eqref{eq:moquant} applies uniformly
at all scales here since $\log Y=u+O_D(\log u)$.
Taking the supremum over fixed zeros and
including one inside the maximum proves
the limit and hence the criterion.
\end{proof}

\subsection{Reduction to a four-factor product}\label{sec:twoinputs}

\sectionopening{In this subsection, we reduce~\eqref{eq:target} for a
pair $\pi\times\tau$ to a one-sided lower bound for the self-pair of
$\pi\boxplus\tau^\vee$ (Corollary~\ref{cor:twotest}), using
Theorem~\ref{thm:grid}.}

Normalize the central characters of $\pi$ and $\tau$ to be trivial on
positive reals. Take $H=\pi\boxplus\tau^\vee$ and
$D=H\times H^\vee$, the four-factor product.
Write $r_H=2$ if $\tau\not\simeq\pi^\vee$ and $r_H=4$ otherwise.
Then $\Ps_D\subseteq\{0\}$ and $\mult_{\Ps_D}(0)=r_H$.
At every unramified place the coefficient of $\log q_v$ in the
logarithmic derivative sum at $q_v^k$ is
$|a_\pi(v,k)+\overline{a_\tau(v,k)}|^2$.

\begin{corollary}\label{cor:twotest}
The full assertion~\eqref{eq:target} is equivalent to the following
lower bound, for all such normalized $\pi,\tau$, for either fixed choice
in the table of Subsection~\ref{sec:c01-weights}. Given $\pi,\tau$,
$\eps>0$ and $u_0$, there must be a single $u\ge u_0$ such that
simultaneously for all $Y=Y_j$ one has
\begin{equation}\label{eq:needed}
 \Re S_D(Y)+\Re\!\!\sum_{\substack{\mu\in\mathcal M_D\\ \Re\mu<-1/2}}
 M(-\mu)Y^{-\mu}\ \ge\
 r_H M(1)Y-\exp((1/2+\eps)u).
\end{equation}
\end{corollary}

\begin{proof}
The displayed square follows from multiplying traces, and the polar
multiplicity from counting ordered equal constituents.
The cleared completion of $D$ contains the
cleared completion of $\pi\times\tau$ as an entire factor.
Thus every zero of the latter survives. Apply Theorem~\ref{thm:grid}
in both directions and restore the imaginary shifts. Taking $\tau=\id$
includes standard functions.
\end{proof}

\noindent
For choice II all the good-place summands on the left are nonnegative.
This gives a lower bound of zero for their sum. The main term to be
recovered is of order $Y$. Even perfect control of the finitely many bad local parameters would
leave this deficit to be estimated.

The smallest case is no easier. For $\pi=\tau=\id$ over $\Q$ we have
$r_H=4$, and $D$ is the fourth power of $\zeta$ up to normalization of
the archimedean factor. The proof of Corollary~\ref{cor:twotest}, which applies
Theorem~\ref{thm:grid} in both directions to this single $D$, shows
that~\eqref{eq:needed} is then equivalent to the Riemann hypothesis.

\proofstep{An estimate in the zeta case}
For both choices of weight in this example the left side of
\eqref{eq:needed} equals
\[
 4 M(1)Y+O\big(Y\exp(-c u/\log u)\big)
\]
for some $c>0$, uniformly on the grid. We give details because the
Gaussian multiplier depends on $u$. Write $\Xi_{\id}$ for the single
cleared completion over $\Q$. For $1<\sigma\le2$ and $|t|\ge1$,
\[
 -\Re\frac{\zeta'}{\zeta}(\sigma+\ii t)
 \le C\log(2+|t|)-
 \sum_{\Xi_{\id}(\rho)=0}
 \frac{\sigma-\Re\rho}{|\sigma+\ii t-\rho|^2}.
\]
Indeed take real parts in \eqref{eq:had}. The sum of $\Re(1/\rho)$
converges by Lemma~\ref{lem:growth}, the polynomial terms are bounded,
and the logarithmic gamma derivative is $O(\log(2+|t|))$
by \cite[(5.11.2)]{DLMF}. At $t=0$ the left side is
$1/(\sigma-1)+O(1)$ by the simple pole.
For a zero $\beta+\ii\gamma$ with $|\gamma|\ge1$ put
$L=\log(2+|\gamma|)$. The nonnegative polynomial
$3+4\cos x+\cos(2x)$ applied termwise to the absolutely convergent
series for $-\zeta'/\zeta$ at ordinates $0,\gamma,2\gamma$ yields
\[
 0\le \frac3{\sigma-1}-\frac4{\sigma-\beta}+C_1 L .
\]
With $\sigma=1+a/L$ and fixed $0<a<1$ satisfying $C_1a<1$ this gives
\[
 1-\beta\ge \frac aL\left(\frac4{3+C_1a}-1\right).
\]
For the finitely many remaining zeros decrease the positive constant
using Lemma~\ref{lem:boundary}. In \eqref{eq:ef} each retained zero
therefore contributes $O(Y\exp(-c_2u/\log u))$, since $T\le u$
for large $u$ and $M$ is uniformly bounded in the strip. The count
$4N_{\id}(T)\ll u\log u$ is absorbed by decreasing $c_2$.
This proves the estimate. A lower bound with error $O(Y^\beta)$
for a fixed $\beta<1$ along arbitrarily large simultaneous grids
would instead exclude all zeros with $\Re s>\max(\beta,1/2)$ by
\eqref{eq:limit} and $\log Y=u+o(u)$.

\begin{remark}[The equivalent lower bound]
Applying Corollary~\ref{cor:twotest} to (I1) and
Corollary~\ref{cor:pairline} gives~\eqref{eq:needed}.
This direction of the equivalence makes the bound a consequence
of the zero assertions. Neither Theorem~A nor Theorem~B uses it.
\end{remark}

\section{Positivity, finite-image factors and the rank-two implication}\label{sec:grp2}

\sectionopening{In this section, we treat a Hermitian form on the zeros (Subsection~\ref{sec:positivity}); finite-image data and Hecke characters (Subsection~\ref{sec:artin}); partial $L$-functions and Satake parameters (Subsection~\ref{sec:ranktwo}).}

\subsection{A Hermitian form on the zeros}\label{sec:positivity}

\sectionopening{In this section, we express~\eqref{eq:target} for $D$
as the positivity of a Hermitian form built from the zeros of $\Xi_D$
(Proposition~\ref{prop:sign}), using~\eqref{eq:fe},
Lemma~\ref{lem:dual15} and the line shift in the proof of
Lemma~\ref{lem:gridEF}.}

This reduction explains the role of a vanishing self-pairing and
requires no tensor lift. Take $Z(s)=\widehat\Xi_D(s)=C_D^{s/2}\Xi_D(s)$
and $r(s)=1-\bar s$. By \eqref{eq:fe} and
Lemma~\ref{lem:dual15},
\[
 Z(s)=W_D\overline{Z(r(s))},\qquad
 \frac{Z'}{Z}(s)=-\overline{\frac{Z'}{Z}(r(s))}.
\]
Thus the form below uses precisely the
zeros and orders of the original $\Xi_D$.

\begin{proposition}\label{prop:sign}
For a polynomial $P\in\C[s]$ put $h_P(s)=\exp((s-1/2)^2)P(s)$ and
\[
 \mathcal B(P,Q)=\sum_{Z(\rho)=0} h_P(\rho)\overline{h_Q(r(\rho))}.
\]
The form is Hermitian, and
\begin{equation}\label{eq:positive}
 \mathcal B(P,P)=
  2\Re\left(\Int{2} h_P(s)\overline{h_P(r(s))}
             \frac{Z'}{Z}(s)\dd s\right).
\end{equation}
One has $\mathcal B(P,P)\ge0$ for every $P\in\C[s]$ if and only if
$\Re\rho=\half$ for every zero $\rho$ of $\Xi_D$.
\end{proposition}

\begin{proof}
Gaussian decay and the zero count give absolute convergence.
Reindexing by $r$ proves Hermitian symmetry. The product
$h_P(s)\overline{h_P(r(s))}$ is entire. Shift from $2$ to $-1$
term by term as in Lemma~\ref{lem:gridEF}. The left integral equals
minus the conjugate of the right one, by the displayed
logarithmic derivative identity and reflection of the test function.
This proves~\eqref{eq:positive}.
If~\eqref{eq:target} holds for $D$, then $r(\rho)=\rho$ for every
zero $\rho$, so $\mathcal B(P,P)=\sum_{Z(\rho)=0}|h_P(\rho)|^2\ge0$.

Conversely, fix an off-line zero $\lambda$ of $Z$. For large $T$
let $\mathcal U_T=\{\rho:Z(\rho)=0,\ |\Im\rho|\le T\}$, without
multiplicity.
Use the polynomials
\[
 P_{\lambda,T}(s)=\e^{-(\lambda-1/2)^2}
   \prod_{\substack{\rho\in\mathcal U_T\\ \rho\ne\lambda}}
               \frac{s-\rho}{\lambda-\rho}.
\]

Let $\mult_Z(\rho)$ be the multiplicity of $\rho$ as a zero of $Z$.
We claim that, summing over distinct zeros,
\[
 \sum_{Z(\rho)=0}\mult_Z(\rho)\,
 \big|h_{P_{\lambda,T}}(\rho)-\mathbf 1_{\rho=\lambda}\big|^2\to0
 \qquad(T\to\infty),
\]
that is, convergence in the multiplicity-weighted $\ell^2$ norm.
For $\rho\in\mathcal U_T$ one has
$h_{P_{\lambda,T}}(\rho)=\mathbf 1_{\rho=\lambda}$. For a zero $\rho$
with $|\Im\rho|=t>T$,
\[
 C_\lambda\exp(-t^2)
  \big(C_\lambda(2+t)\big)^{O_D(T\log(2T))}
\]
bounds $|h_{P_{\lambda,T}}(\rho)|$.
This uses the fixed positive separation of $\lambda$ from the
remaining distinct zeros. For all sufficiently large $T$ the bound
is $O_\lambda(\e^{-t^2/2})$ uniformly for $t>T$, proving the claim.

Do the same for $r(\lambda)$. The difference of the two indicators
has quadratic form $-2\mult_Z(\lambda)$. The form is continuous in that norm by
Cauchy--Schwarz and the fact that reflection permutes the indices.
The difference of the two polynomials therefore violates positivity
for large $T$.
\end{proof}

\noindent
In fact the negative index of $\mathcal B$ on polynomials equals
the number of distinct two-element orbits of zeros under $r$, possibly
infinite. Here the index is the supremum of the dimensions of subspaces
on which the form is negative definite. For the upper bound in the
finite case take one representative $\lambda$ of each such orbit and
map $P$ to the list of differences
$h_P(\lambda)-h_P(r(\lambda))$. On the kernel the form is
nonnegative, since the contribution of that orbit is then
$2\mult_Z(\lambda)|h_P(\lambda)|^2$ and the fixed points contribute
nonnegative terms. Thus the map is injective on any negative definite
subspace. Conversely, choose any $k$ distinct two-element orbits.
For their representatives $\lambda_i$ take
$P_i=P_{\lambda_i,T}-P_{r(\lambda_i),T}$ at a common large $T$.
The Gram entries $\mathcal B(P_i,P_j)$ converge to
$-2\mult_Z(\lambda_i)\mathbf1_{i=j}$. Once every entry differs from
its limit by less than $1/k$, the error in the quadratic form at
$c\in\C^k$ is at most $(\sum_i|c_i|)^2/k\le\sum_i|c_i|^2$.
This proves the lower bound. Repeated zeros affect the size of the
negative entries, but give no additional directions.

Each indicator of a point in a two-element orbit has zero self-pairing and pairs nontrivially
with its reflected partner. In a positive semidefinite
form this is impossible. More quantitatively, if an attempted
approximation gives for every scalar $c$ and arbitrarily small
$t>0$ the bound
\[
 0\le 2t^3\Re(cB)+O_c(t^4)+O_c(t^6)
\]
with uniform constants in $t$, then $B=0$ by dividing by $t^3$
and choosing $c=-\bar B$. In a geometric construction the necessary
step is to prove such an inequality with errors smaller than the
mixed term. Equation~\eqref{eq:positive} specifies the corresponding
analytic inequality exactly. Inserting~\eqref{eq:xi} on the line two
expresses it by the local logarithmic derivatives and the endpoints.

\subsection{Finite-image data and Hecke characters}
\label{sec:artin}

\sectionopening{Applying \cite[Corollary~1.2]{ERH}, we prove
\eqref{eq:target} for factors matching finite-image Artin data up to
unitary norm twists (Proposition~\ref{thm:Artin}). We characterize
the corresponding Hecke characters in Proposition~\ref{prop:charcase}
and treat inverse pairs in Lemma~\ref{lem:c01-inverse-character}.
We use Lemma~\ref{lem:boundary} and Subsection~\ref{sec:orders}.}

For Artin holomorphy see \cite{ChenArtin,LiuArtinAlt}.
For Artin holomorphy and the location on $\Re s=\half$ of all zeros of
the completed Artin $L$-functions of finite-image representations over
every number field see also \cite[Theorem~1.1]{OpenArtin}, and for the
strong Artin conjecture with local matching at every place see also
\cite[Corollary~16.4]{OpenLR}.
Scott \cite[\S11]{ScottSigned} studies signed Frobenius correlations
under Artin holomorphy and the critical-line hypothesis.
The comparison below needs only the location of zeros and poles
in the open strip. Poles on the central line are allowed.

\begin{proposition}[Finite-image comparison]\label{thm:Artin}
Let $D$ be a unitary factor or a finite product
of unitary factors. Suppose there are a finite Galois extension
$K/F$, a fixed finite list of complex representations $V_j$ of
$\operatorname{Gal}(K/F)$, real numbers $t_j$ and integers $e_j$ such
that at almost every finite place $v$, as rational functions of $U$,
\[
 P_{D,v}(U)=
 \prod_j\det(1-q_v^{-\ii t_j}U\,V_j(\mathrm{Fr}_v))^{e_j}.
\]
Then every zero of $\Xi_D$ lies on the central line. Negative
exponents are allowed on the Artin side only.
\end{proposition}

\begin{proof}
Take a common finite exceptional set $S$ containing the ramification
of all data. Use Frobenius in the Artin Euler factors in the same
orientation as in the matching hypothesis. Reversing this orientation
replaces each finite-image representation by its dual.
Outside $S$, if the untwisted eigenvalues are $\beta$ then the
matched factors have roots $\beta q_v^{-\ii t}$.
A finite collection of finite-image representations can be treated
over one $K$ by taking the compositum of their fixed fields.
Absolute convergence on $\Re s>1$ and meromorphic continuation give
\[
 L^S(s,D)=\prod_j L^S(s+\ii t_j,V_j)^{e_j}.
\]

Applying \cite[Corollary~1.2, p.~1]{ERH} places every zero and
pole of each Artin function in the open strip on the central line.
For this fixed extension $K/F$, \cite[Proposition~3.4, p.~21]{ERH}
shows that the critical-line assertion for $\zeta_K$ alone suffices.
Reducible representations are handled
by multiplication. Neither imaginary translation nor division can
introduce a zero or pole in $1/2<\Re s<1$. At the omitted places
Artin reciprocal roots have modulus one when present, since finite-order
matrices have roots of unity as eigenvalues. Their polynomial
corrections are therefore nonzero throughout that half-strip.
Thus $L^S(s,D)$ is regular and nonzero there. The remaining factors
in
\[
 \Xi_D(s)=p_D(s)\,G_D(s)\,L^S(s,D)
                  \prod_{v\in S}P_{D,v}(q_v^{-s})^{-1}
\]
have no zeros there. They can only give poles, excluded by the
known entireness of $\Xi_D$. Lemma~\ref{lem:boundary} confines the
zeros to the open strip, and Lemma~\ref{lem:dual15} reflects the
zeros of this same $\Xi_D$ by $\rho\mapsto1-\bar\rho$. Thus no
separate comparison for the dual is necessary. No assertion of
Artin holomorphy on the central line is needed.
\end{proof}

\noindent
In particular, take standard lists or pairs of characters
$\eta\nu^a$ with $\eta$ of finite order and $a\in\C$.
Applying \cite[Corollary~1.2]{ERH} to each finite-order Hecke
character places its zeros in the open strip on the central line.
For pairs, first multiply the characters and retain the primitive
local factors of their product.
A finite-order character has at infinity only the trivial or sign
character at a real place and the trivial character at a complex
place, by connectedness of the respective identity components.
There are no gamma poles inside the open strip before translation.
Theorem~\ref{thm:mixed} and Corollary~\ref{cor:lines} then give the
full order and line conclusions for these lists.

For the Riemann hypothesis for unitary Hecke $L$-functions,
including the Riemann and Dedekind zeta functions, see
\cite{LiuFR,LiuRHv1}.
The inverse pair of \S\ref{sec:orders} needs only the Dedekind zeta
case, even when $\chi$ has infinite order modulo norm twists.

\begin{proposition}\label{prop:charcase}
Let $C_F=F^\times\backslash\A_F^\times$ and
$C_F^1=\ker(\nu:C_F\to\R_{>0})$.
For a unitary Hecke character $\omega$,
the following conditions are equivalent.
\begin{enumerate}
\item The restriction of $\omega$ to $C_F^1$
has finite image.
\item One has $\omega=\eta\nu^{\ii t}$ with
$\eta$ of finite order and $t\in\R$.
\end{enumerate}
Here $t$ and $\eta$ are unique. Under the
finite-order ingredient used above this proves
\eqref{eq:target} for a pair of unitary
characters as soon as their product
satisfies the first condition. In particular
over $\Q$ it applies to every unitary
character and every pair of them.
\end{proposition}

\begin{proof}
Use the multiplicative section $a(r)$ of
$\nu$ with coordinates $r^{1/[F:\Q]}$ at
infinity and one at finite places.
Our absolute values give $\nu(a(r))=r$.
The restriction $\omega(a(r))$ is
$r^{\ii t}$ for a unique real $t$ by
the continuous character argument in
Proposition~\ref{prop:input}. The quotient
$\eta=\omega\nu^{-\ii t}$ is trivial on
the section and takes its values from
the restriction of $\omega$ to $C_F^1$,
since $x a(\nu(x))^{-1}$ belongs to
$C_F^1$. This proves the implication
from the first condition. The converse
is immediate, and a finite-order
character is trivial on the connected
section, proving uniqueness.

Over $\Q$ every idele class has a unique
representative in $\R_{>0}\times\prod_p\mathbb Z_p^\times$. Indeed,
multiply by the rational number of sign
that of the original real component and
with valuation $-\operatorname{ord}_p x_p$
at each prime, possible since all but
finitely many valuations vanish, and
$\Q_{>0}\cap\prod_p\mathbb Z_p^\times=\{1\}$. The representative has norm equal
to its real component. Thus the product
$\prod_p\mathbb Z_p^\times$ maps
continuously onto $C_\Q^1$.
A continuous unitary character on that
product has finite image. The inverse
image of the arc $|\arg z|<\pi/3$
contains a subgroup of finite index by
the product topology and the congruence
subgroups of the local units. This arc
contains no nontrivial subgroup, since
successively doubling any nonzero angle
in it first leaves it at an angle of
absolute value less than $2\pi/3$.
This proves the finite-image assertion.

For a pair apply the single-character
result to $\omega=\chi_1\chi_2$. This
uses the primitive product, since the
tensor parameter is the product at every
place, including primes dividing both
conductors. The complete function is
$\Lambda_\eta(s+\ii t)$, whose only
possible pole pair occurs for $\eta=\id$
at $-\ii t,1-\ii t$. For the ideal
norm $\mathrm N$ with
$\mathrm N\mathfrak p_v=q_v$, the power
$\mathrm N^{\ii u}$ corresponds to
$\nu^{-\ii u}$, so the argument of
the untwisted function is $s-\ii u$. This also checks the sign of
the translation at infinity.
\end{proof}

\begin{lemma}\label{lem:c01-inverse-character}
For any unitary Hecke character $\omega$,
\[
 \Xi_{\omega^{-1}}(s)
       =\overline{\Xi_\omega(\overline{s})},
 \qquad E_{\omega^{-1}}(Y)=E_\omega(Y).
\]
\end{lemma}

\begin{proof}
Inversion
conjugates the finite local coefficients of $\omega$.
At an unramified place this follows on a
uniformizer, and at a ramified place both
reciprocal polynomials are one. At infinity
the real parity and the absolute angular
weight are unchanged, and the norm exponents
are conjugated. This also conjugates the
pole list. This gives the first identity.
For the second, both kernels in \S\ref{sec:grid}
are real, both multipliers commute with
conjugation, and the gamma corrections
are empty.
\end{proof}

\noindent Thus one grid suffices for
a unitary character or a product of two.
This says nothing yet about coefficients
of the reciprocal series $1/L_f(s,\omega)$.

\paragraph{Another restricted ingredient.}
Theorem 1.3 of the preprint \cite[p.~3]{Chen} concerns two
geometrically nonisogenous non-CM elliptic curves over $\Q$ and
primitive Dirichlet twists. Taking both exponents equal to one gives
four good roots $\chi(p)\alpha_1^{\pm1}\alpha_2^{\pm1}$, with
independent signs and $|\alpha_i|=1$. We apply the theorem to the \emph{same completed convolution},
with its stated normalization and local factors.
An extension by agreement away from finitely many places would
require a check of the factors removed on the reference side. The arithmetic center $3/2$ for weight
two becomes $1/2$ by evaluating the arithmetic function at $s+1$.
Neither of these preprint ingredients covers arbitrary pairs.

\subsection{Partial \texorpdfstring{$L$}{L}-functions and Satake parameters}\label{sec:ranktwo}

\sectionopening{In this section, we show that zero assertions for
partial $L$-functions with additional places removed bound the Satake
parameters in rank two (Proposition~\ref{prop:c01-ranktwo}), and
characterize these assertions for cusps of rank at least two
(Proposition~\ref{prop:c01-deletion}). We use
Proposition~\ref{prop:input} and the bound of~\cite[(3.2)--(3.3)]{HT}.}

Let $\pi$ be unitary cuspidal on $\GL_n(\A_F)$, $n\ge2$, and let $S$
be a finite set of finite places containing all ramified ones. The finite function with $S$ deleted
is
\begin{equation}\label{eq:del}
 L^S(s,\pi)=\Xi_\pi(s)G_\pi(s)^{-1}
                 \prod_{v\in S}P_{\pi,v}(q_v^{-s}).
\end{equation}
Here $\pi$ has no standard pole.

\begin{proposition}\label{prop:c01-ranktwo}
Let $n=2$. Suppose that, for each finite place $v\notin S$, every zero
of $L^{S\cup\{v\}}(s,\pi)$ in $\Re s>0$ has real part $1/2$. Then
$|\alpha_{v1}|=|\alpha_{v2}|=1$ for every finite $v\notin S$.
\end{proposition}

\begin{proof}
If a Satake root $\alpha$ at $v$ satisfies $|\alpha|>1$, then
$s=(\log|\alpha|+\ii\arg\alpha)/\log q_v$ is a zero of
$1-\alpha q_v^{-s}$. Multiplication of the entire function
$L^S(s,\pi)$ by the local polynomial cannot cancel this zero.
But $0<\Re s\le\theta_2<1/2$ by \cite[(3.2)--(3.3)]{HT}
or \cite[Theorem~1]{BB}, a
contradiction. The product $\alpha_{v1}\alpha_{v2}$ is the value of the
unitary central character at a uniformizer, so $|\alpha_{v1}\alpha_{v2}|=1$,
and $|\alpha_{v1}|,|\alpha_{v2}|\le1$ give $|\alpha_{v1}|=|\alpha_{v2}|=1$.
\end{proof}

There is an exact local version in every rank $n\ge2$. Fix
$v\notin S$, set $h_v=2\pi/\log q_v$, and let $a\in\R$. Then
\[
 \sum_{\substack{0<\Re s<1/2\\a\le\Im s<a+h_v}}
 \big(\ord_s L^{S\cup\{v\}}-\ord_s L^S\big)
 =\#\{\ell:|\alpha_{v\ell}|>1\}.
\]
The sum is over distinct zeros of the more extensively deleted
function in the indicated rectangle. Indeed, by \eqref{eq:del}
the difference of the orders is the order of $P_{\pi,v}(q_v^{-s})$,
even at a common zero. For each root $\alpha$ of modulus greater
than one the associated factor has simple zeros
\[
 s=\frac{\log|\alpha|+\ii(\arg\alpha+2\pi k)}{\log q_v},
 \qquad k\in\mathbb Z .
\]
Exactly one lies in the rectangle by the strict exponent bound.
All other factors have zeros only in $\Re s\le0$. This proves the
formula with repetitions. In particular vanishing of the sum in
one such rectangle is equivalent to unit modulus of all roots at
$v$, since the absolute value of their product is one.
The formula compares orders and needs no condition on the zeros
already present in $L^S$.

If a partial zero assertion is given for all admissible levels,
one can apply it at a level divisible by the additional prime.
Indeed for a form fixed under the principal congruence subgroup
of level $\mathfrak n$, invariance persists at level
$\mathfrak n\mathfrak p_v$ by subgroup inclusion. The original
Hecke identities away from $\mathfrak n$ still hold away from
$\mathfrak n\mathfrak p_v$. With $S$ the primes dividing
$\mathfrak n$, the new partial function is therefore
$L^{S\cup\{v\}}$. This use of the same form requires the assertion
at the enlarged level, even when that level is not minimal.

The additional deletion is essential to this deduction. A root with
$1<|\alpha|<q_v^{1/2}$ creates a zero in the left half of the open
strip on deletion. A zero theorem for the \emph{completed} standard
function gives no such test of that root, as the following statement
makes precise.

\begin{proposition}\label{prop:c01-deletion}
Let $n\ge2$. The following are equivalent.
\begin{enumerate}
\item For every finite set $S'$ of finite places containing the
ramified ones, every zero of $L^{S'}(s,\pi)$ in $\Re s>0$ has real
part $1/2$.
\item The following three conditions hold:
\begin{enumerate}
\item the completed critical-line assertion~\eqref{eq:target} for $\pi$,
\item $|\alpha_{v\ell}|\le1$ for every finite local reciprocal root,
\item $\Re\mu\ge0$ for every archimedean shift in the real gamma list.
\end{enumerate}
\end{enumerate}
\end{proposition}

\begin{proof}
By~\eqref{eq:del}, $L^{S'}(s,\pi)$ is a product of entire factors. Every
completed zero survives, all local roots can be tested by including
their places, and a shift with $\Re\mu<0$ contributes a zero at
$-\mu$ with real part strictly between $0$ and $1/2$. Conversely
under the three conditions all additional zeros lie in $\Re s\le0$.
\end{proof}

This argument uses the strict standard exponent bound of
Proposition~\ref{prop:input}. The right-half nonvanishing assertion
alone, on $\Re s>1/2$, is insensitive to these extra zeros.

\begin{remark}\label{rem:c01-comparison}
A useful sufficient ingredient for the first condition of
Proposition~\ref{prop:c01-deletion} is
a sequence of unit-modulus roots agreeing with the given roots
outside finitely many places, whose partial Euler product after
pole removal is holomorphic on $\Re s>0$ with zeros only on the
central line. Delete the union of both exceptional sets and the
requested places. The comparison product acquires additional
polynomials with zeros on $\Re s=0$ only. On the right it equals
the additionally deleted cusp product times the polynomial used
to clear comparison poles. By continuation every zero of the latter
cusp product in $\Re s>0$ lies on the line. Restoring deleted factors
cannot introduce new zeros into the smaller deletion because further
deletion was multiplication by entire polynomials. Constructing the
comparison sequence with the required zero bound is a separate ingredient.
\end{remark}

\section{Tensor transfer and the zero assertion for pairs}\label{sec:transfer}

\sectionopening{In this section, we apply tensor matching from
$\GL_n\times\GL_m$ to $\GL_{nm}$. In Subsection~\ref{sec:c02-weak}
we prove~\eqref{eq:target} for pairs using matching at almost all places
(Corollary~\ref{cor:pairline}), give a version over $\Q$
(Proposition~\ref{prop:reduce}) and compare completions under matching at
every place (Proposition~\ref{prop:tensorred}). In
Subsection~\ref{sec:c02-ring} the weak matching defines an associative
and commutative product $\boxtimes$ of lists, with the multiplicity
identities~\eqref{eq:numchar} and~\eqref{eq:frob}
(Theorem~\ref{thm:ring}). Subsection~\ref{sec:c02-order} collects the
resulting properties of the order function of isobaric sums
(Corollary~\ref{cor:dictionary}). Subsections~\ref{sec:T1-every}--\ref{sec:T3-finite}
show that for all unitary lists $A,B$ exactly one unitary list realizes
$A\otimes B$ at every place (Theorem~\ref{thm:T3-every}), and identify its
completion with that of $A\times B$ (Corollary~\ref{cor:T4-all}). These results are used in
Sections~\ref{sec:splitT2}--\ref{sec:splitT4}.}

\subsection{Weak matchings and reduction to standard factors}\label{sec:c02-weak}

\sectionopening{In this subsection, we apply the two matchings of
(I2), recorded in Statement~\ref{hyp:weak}, to obtain the pair
assertion from standard factors
(Proposition~\ref{prop:reduce}, Corollary~\ref{cor:pairline}). Under
matching at every place the completions factor
(Proposition~\ref{prop:tensorred}).}

A unitary list is a list of unitary cuspidal data with no real shifts.

\begin{statement}\label{hyp:weak}
For each pair of unitary cusps over $F$ there is a unitary list over
$F$ with good roots $\{\alpha_{vi}\beta_{vj}\}_{i,j}$. For each
unitary list over $F$ of rank $d$ there is a unitary list over $\Q$
of rank $[F:\Q]d$ with polynomial at almost every rational prime $p$
equal to
\[
 \prod_{v\mid p}\prod_j (1-\alpha_{vj}U^{f_v}),
 \qquad q_v=p^{f_v},
\]
where the $\alpha_{vj}$ are the roots of the given list. Each
matching is required outside some finite set of places.
\end{statement}

\begin{proposition}\label{prop:reduce}
By (Tr) and (Grp) of \cite[\S\S61.9--61.10]{LiuGroup} and
\cite[Proposition~61.5]{LiuGroup}, the first matching in
Statement~\ref{hyp:weak} holds, and by \cite[Definition~12.2 (SH) and Lemma~N.2]{LiuSel}
the second holds. For each unitary cusp $\pi$ over $\Q$
of rank at least two suppose that $L^S(s,\pi)\ne0$ for $1/2<\Re s<1$,
for some finite set $S$ of finite places containing the ramification.
Then \eqref{eq:target} holds over $F$.
If the same partial assertion holds directly over $F$ in all ranks,
only the first matching is needed.
\end{proposition}

The partial condition holds for every such $\pi$ and $S$, by (I1):
(StdRH) of \cite[Definition~1.1]{LiuGrand} gives that $\Xi_\pi$ has no
zeros in $\half<\Re s<1$, where $p_\pi=1$ by~\eqref{eq:xi}, and $G_\pi$ has no zeros and its
poles lie in $\Re s\le\theta<\half$ by Proposition~\ref{prop:input}, so $L_f(s,\pi)\ne0$
there; and $L^S(s,\pi)=L_f(s,\pi)\prod_{v\in S}P_{\pi,v}(q_v^{-s})$,
where each $P_{\pi,v}(q_v^{-s})$ is nonzero for $\Re s>\theta$, with
$\theta<\half$, by the same proposition. The same argument over $F$,
with \cite[Theorems~A.1 and~1.1(2)]{LiuFR} in rank one, where the roots
of $p_\pi$ lie on $\Re s=0,1$, gives the partial assertion directly over
$F$ in all ranks; compare Corollary~\ref{cor:pairline}.

\begin{proof}
By Proposition~\ref{prop:charcase} every unitary character over
$\Q$ is a finite-order character times a unitary norm power. The latter
translates the argument vertically. Applying
\cite[Corollary~1.2, p.~1]{ERH} to the finite-order character
therefore gives the rank-one assertion.

Enlarging any deleted set for a standard list multiplies by polynomials
nonvanishing throughout the open right half-strip, by
Proposition~\ref{prop:input}. Delete all primes over a common finite
set of rational primes, including the exceptional primes of the
matchings, ramification and the sets from the partial assertions.
Outside it, $U=p^{-s}$ gives $U^{f_v}=q_v^{-s}$. Each $\alpha_{vj}$
contributes all its $f_v$-th roots at $p$, since
\[
 1-\alpha_{vj}U^{f_v}=\prod_{\beta^{f_v}=\alpha_{vj}}(1-\beta U).
\]
Here the roots at the good places are nonzero. At an unramified
rational prime $\sum_{v\mid p} f_v=[F:\Q]$, giving the stated rank. The partial Euler products agree for $\Re s>1$ by
absolute convergence, hence as meromorphic functions. The product
over $\Q$ is holomorphic and nonzero in the open right half-strip.
Restoring factors of the original standard or pair function can
add poles but cannot produce zeros there. Its full completion is
known to be regular there. Apply the same argument to the dual and
use reflection and Lemma~\ref{lem:boundary}. With the partial ingredient
over $F$, omit the regrouping of places over $p$.
\end{proof}

\begin{corollary}\label{cor:pairline}
Applying (I1), the first matching of Statement~\ref{hyp:weak}
and Proposition~\ref{prop:input}, we obtain~\eqref{eq:target}
for every unitary pair factor $\pi\times\tau$ over $F$.
\end{corollary}

\begin{proof}
Let $D=\pi\times\tau$. By (Tr) and (Grp) of
\cite[\S\S61.9--61.10]{LiuGroup}
and \cite[Definition~61.12 and Proposition~61.5]{LiuGroup} over
$F$, embedded in $\overline{\Q}$, the tensor product of the two
attached unitary representations corresponds to a unitary list
$Y=\boxplus_j\sigma_j$. At the common good places its Frobenius
eigenvalues are the pairwise products, giving the first matching
of (I2). Let $S$
be a finite set of finite places containing the ramified places of
$\pi,\tau$ and of the $\sigma_j$, and the places where the matching fails.
Then $L^S(s,D)=\prod_jL^S(s,\sigma_j)$ for $\Re s>1$ by absolute
convergence (Lemma~\ref{lem:boundary}), hence as meromorphic functions.
For each $j$,
\[
 L^S(s,\sigma_j)=\frac{\Xi_{\sigma_j}(s)}{p_{\sigma_j}(s)G_{\sigma_j}(s)}
 \prod_{v\in S}P_{\sigma_j,v}(q_v^{-s}).
\]
Applying (StdRH) of \cite[Definition~1.1]{LiuGrand} to the constituents
of rank at least two and \cite[Theorems~A.1 and~1.1(2)]{LiuFR}
to the characters, with the clearing factors of (I1), we find
that $\Xi_{\sigma_j}$ has no zeros in $\half<\Re s<1$,
and the roots of $p_{\sigma_j}$ lie on $\Re s=0,1$.
The gamma product $G_{\sigma_j}$ has no zeros, and its poles lie in
$\Re s\le\theta<\half$, since $\Re\mu\ge-\theta$ by
Proposition~\ref{prop:input}. A zero of $P_{\sigma_j,v}(q_v^{-s})$ has
$\Re s=\log|\alpha_{v\ell}|/\log q_v\le\theta<\half$, by the same
proposition. Hence $L^S(s,D)=\prod_jL^S(s,\sigma_j)\ne0$
for $\half<\Re s<1$. Restoring the factors $L_v(s,D)=P_{D,v}(q_v^{-s})^{-1}$,
$v\in S$, the gamma product $G_D$ and the polynomial $p_D$, whose roots
lie on $\Re s=0,1$, adds no zeros there, so $\Xi_D$ has no zeros in
$\half<\Re s<1$. The same holds for $D^\vee=\pi^\vee\times\tau^\vee$, and
\eqref{eq:fe} excludes zeros in $0<\Re s<\half$. By
Lemma~\ref{lem:boundary} all zeros lie in $0<\Re s<1$.
\end{proof}

\paragraph{Comparison of standard lists over different fields.}
In fact the second matching in Statement~\ref{hyp:weak} identifies
the entire completions without any condition on zeros. More generally,
let $A,B$ be unitary standard lists over two number fields. For each
rational prime $p$ put
\[
 P^*_{A,p}(U)=\prod_{v\mid p}P_{A,v}(U^{f_v}),
 \qquad q_v=p^{f_v},
\]
and similarly for $B$, using the places of its own field. If these
polynomials agree for almost all $p$, then they agree for every $p$,
and the two lists have the same combined archimedean shifts, pole
multisets, conductors, root numbers and completed functions.

Indeed at $1+z$ with $\Re z=0$ the common partial product has
order $-\mult_{\Ps_A}(z)=-\mult_{\Ps_B}(z)$ by
Lemma~\ref{lem:boundary}, since the gamma and omitted local factors are
regular and nonzero there. Thus $p_A=p_B$, and meromorphically
\[
 H(s)=\frac{\Xi_A(s)}{\Xi_B(s)}
 =\frac{G_A(s)}{G_B(s)}
 \prod_p\frac{P^*_{B,p}(p^{-s})}{P^*_{A,p}(p^{-s})}.
\]
The product on the right is finite after omitting equal factors.
Both $H$ and $1/H$ are holomorphic on a neighborhood of the closed
right half-plane $\Re s\ge1/2$, since both lists have standard
exponents strictly below $1/2$. Lemma~\ref{lem:dual15} and
\eqref{eq:fe} reflect the order of each entire completion about that
line. Hence $H$ has no zero or pole anywhere.

After cancellation, any remaining polynomial root at $p$ would
give zeros or poles on a vertical progression of step $2\pi\ii/\log p$.
Each progression from another prime meets this one at most once,
since otherwise two distinct primes would have equal positive
powers. The gamma divisors lie on finitely many horizontal lines.
Thus some zero or pole would survive, a contradiction. The constant
terms are one, proving equality of all the grouped polynomials.
Now $G_A$ and $G_B$ have identical pole multiplicities $m(w)$.
Each real gamma shift $\mu$ occurs $m(-\mu)-m(2-\mu)$ times, so
$G_A=G_B$ and $H=1$. The same equality holds for the duals by
conjugation. Dividing the functional equations gives
\[
 (W_A/W_B)(C_A/C_B)^{1/2-s}=1,
\]
first off the zeros and then everywhere. Taking $s=1/2$ and $s=0$
proves the remaining assertions. This proves equality over rational
primes after grouping, without assigning individual places of one
field to those of the other.

For a pair $D$ and a weakly matching standard list $Y$, the same
argument on the right gives only holomorphy of $\Xi_Y/\Xi_D$ there.
The pair bound allows poles of $1/P_{D,v}(q_v^{-s})$ and $G_D$
in this region. More precisely, for $1/2\le\Re s<1$,
\[
 \ord_s\Xi_Y-\ord_s\Xi_D
 =\sum_{v\in S}\ord_s P_{D,v}(q_v^{-s})-\ord_s G_D\ge0,
\]
where $S$ contains all exceptional and ramified places.
This follows by writing the two completions using their common
partial product. It uses no condition on zeros. Reflection gives the
order inequality on the other half of the strip as well. The finer
description of this difference is Theorem~\ref{thm:exceptional}.

\paragraph{Matching at every place.}
If a tensor lift is available at every place, the reduction becomes
a direct factorization of completed functions.

\begin{proposition}\label{prop:tensorred}
Let $\pi$ and $\tau$ be unitary cuspidal data of ranks $n$ and $m$ over
$F$, and $D=\pi\times\tau$. Suppose there are unitary cuspidal data
$\sigma_1,\dots,\sigma_r$ over $F$, of ranks $d_j$ with $\sum_jd_j=nm$,
such that, writing $\phi_{\pi_v}$ for the parameter of $\pi_v$,
\[
 \phi_{\pi_v}\otimes\phi_{\tau_v}\simeq\bigoplus_j\phi_{\sigma_{j,v}}
 \qquad\text{for every place $v$ of $F$},
\]
as Weil--Deligne representations at finite places,
and as representations of the Weil group at infinite places. Then
$\Lambda_D=\prod_j\Lambda_{\sigma_j}$ and $\Xi_D=\prod_j\Xi_{\sigma_j}$.
Consequently \eqref{eq:target} holds for $D$ if and only if it holds
for each standard factor $\sigma_j$.
\end{proposition}

\begin{proof}
Let $v$ be finite, and write $(r,N)$ for the tensor parameter of $D$ at
$v$, with $N=N_1\otimes1+1\otimes N_2$ as in the definition of $L_v$. An
isomorphism of Weil--Deligne representations
$(r,N)\simeq\bigoplus_j(r_j,N_j)$ carries $\ker N$ onto
$\bigoplus_j\ker N_j$, compatibly with the action of the Weil group. It
therefore carries the inertia invariants of $\ker N$ onto the direct sum
of the inertia invariants of the $\ker N_j$, compatibly with
$r(\mathrm{Fr}_v)$. The characteristic polynomial of geometric Frobenius
on a direct sum is the product of the characteristic polynomials. Hence
$P_{D,v}=\prod_jP_{\sigma_j,v}$ and $L_v(s,D)=\prod_jL_v(s,\sigma_j)$.
At an infinite place the archimedean factor of a representation of the
Weil group is the product of the factors of its irreducible
constituents, with the conventions of \S\ref{sec:one}. An isomorphism
preserves the multiset of these constituents, so $G_D=\prod_jG_{\sigma_j}$.
Taking products over all places gives $\Lambda_D=\prod_j\Lambda_{\sigma_j}$
on the half-plane of absolute convergence, and hence as meromorphic
functions.

By Lemma~\ref{lem:boundary} the entire
functions $\Xi_D,\Xi_{\sigma_j}$ are nonzero on
$\Re s=1$. Consequently, taking orders in the
meromorphic equality at $s=1+z$, $\Re z=0$,
gives
\[
 \mathbf 1_{\tau[z]\simeq\pi^\vee}
        =\#\{j:\ d_j=1,\ \sigma_j=\nu^{-z}\}.
\]
Indeed the left side is minus the order of
$\Lambda_D$ there, and each rank-one occurrence on
the right contributes exactly one to minus the order
of the product. There is no cancellation on this
line. Hence $p_D=\prod_j p_{\sigma_j}$, including
the factors at the reflected endpoints, and
\[
              \Xi_D=\prod_j\Xi_{\sigma_j}.
\]
The same calculation applies to the dual parameters.
Comparing \eqref{eq:fe} for these two identities yields
\[
        C_D=\prod_j C_{\sigma_j},\qquad
        W_D=\prod_j W_{\sigma_j}.
\]
In detail, cancel the nonzero meromorphic function
of the dual argument and take the ratio of the
resulting identities at two distinct real arguments.
The conductors are positive so the real exponential
determines their product. Substituting back determines
the constant. Therefore
$\widehat\Xi_D=\prod_j\widehat\Xi_{\sigma_j}$ as well.
Since the factors $\Xi_{\sigma_j}$ are entire, the order of any
zero of their product is the sum of the nonnegative orders of
the factors. This proves both implications.
\end{proof}

The completion identities, including the
clearing polynomials and conductors, require no
condition on zeros in the open strip. For two
unitary lists with a realization for each pair of
constituents, apply these identities to all ordered
occurrences and multiply. By
Proposition~\ref{prop:unique} the resulting list
equals any unitary list realizing the full tensor,
since their roots agree at almost all places.

For $m=1$ the hypothesis holds with $r=1$ and $\sigma_1=\pi\otimes(\tau\circ\det)$:
the local correspondence is compatible with twists by characters
\cite[Theorem~(1.2.2)(3)]{Wed}, and at infinite places twisting by
a character multiplies the parameter by that character, by the
construction in \cite[(2.1a), (3.4)--(3.5), (4.4)--(4.5),
pp.~399, 403, 405--406]{Kna}. Indeed a determinant twist passes
through normalized induction by restricting it to each diagonal
block and passes to the irreducible quotient. On character blocks
this is multiplication of characters. A norm twist translates each
exponent equally. For a real two-dimensional block the sign twist
is trivial up to isomorphism on both sides. On the Weil side the
block is induced from $\C^\times$, and on the representation side
its discrete series on $|\det|=1$ is induced from $\mathrm{SL}_2(\R)$.
In either induction multiplication of the inducing functions by
the sign character intertwines the twist, since the character is
trivial on the inducing subgroup. For general $n,m$ the
existence of such $\sigma_j$ is the functorial tensor product from
$\GL_n\times\GL_m$ to $\GL_{nm}$, with unitary cuspidal constituents and
matching at every place, which Theorem~\ref{thm:T3-every} supplies for
unitary lists. Under this stronger matching, applying (I1)
to the constituents gives~\eqref{eq:target} for the pair by the
completion identity. Corollary~\ref{cor:pairline} proves the same
zero assertion in all ranks using only the weak matching of (I2)
together with (I1) and Proposition~\ref{prop:input}.

In particular one may pass from an entire multiple of a partial Euler
product to a separately constructed completion. Let $p,q$ be
polynomials and suppose $H=qL^S(\,\cdot\,,D)$ and $E=p\Lambda_D$
are entire for the same datum $D$. Then
\[
 q(s)E(s)\prod_{v\in S}P_{D,v}(q_v^{-s})\ G_D(s)^{-1}
       =p(s)H(s).
\]
This follows first on a common right half-plane and then everywhere.
For a completion including the conductor, the right side must also
be multiplied by $C_D^{s/2}$. Thus
$E(s_0)=0\ne p(s_0)$ implies $H(s_0)=0$.

To identify endpoint lists for unitary
data, count orders on $\Re s=1$, where the omitted factors are
regular and nonzero. The count is unique if the cleared functions
do not vanish there. Without this restriction an extra polynomial
could create spurious endpoint zeros.

\subsection{Products of lists}\label{sec:c02-ring}

\sectionopening{In this subsection, we show that the first matching of
Statement~\ref{hyp:weak} defines a product $\boxtimes$ of lists, and
we compute multiplicities and orders at $s=1$ in it
(Theorem~\ref{thm:ring}). The results are summarized in
Corollary~\ref{cor:dictionary} and used in
Subsection~\ref{sec:c02-boundedness} and Section~\ref{sec:splitT3}.}

Write $m(A,B)=\sum_\sigma m_\sigma(A)m_\sigma(B)$ for the number
of ordered equal constituents, where $m_\sigma(A)$ is the
multiplicity of the possibly twisted cusp $\sigma$. Denote the
coefficient of $\nu^{-z}$ by $[\nu^{-z}]A$.

\begin{theorem}\label{thm:ring}
By (Tr) and (Grp) of \cite[\S\S61.9--61.10]{LiuGroup} and
\cite[Proposition~61.5]{LiuGroup}, the first matching of
Statement~\ref{hyp:weak} holds in all ranks over $F$.
The resulting product $\boxtimes$ on lists extends
uniquely by distribution and addition of real shifts. It is associative
and commutative, has identity $\id$, and commutes with duality.
If $Y=A\boxtimes B$, then its set of exponents is the sum of the
two exponent sets, and
\begin{align}
 [\nu^{-z}]Y
  &=\#\{(i,j): B_j[z]\simeq A_i^\vee\},\label{eq:numchar}\\
 m(Y,C)&=m(A,C\boxtimes B^\vee).\label{eq:frob}
\end{align}
Here $A_i,B_j$ include their real shifts. If $Y$ is unitary,
$\ord_1\Lambda_Y=-m(A,B^\vee)$.

For nonempty $A,B$ define $X=A\boxtimes A^\vee-\id$ and
$Z=B\boxtimes B^\vee-\id$, removing one copy in each. These are
well-defined lists. The product $Y$ is a single cusp if and only if
$A,B$ are single cusps and $X,Z$ have no common constituent. For two
single cusps one has
\[
 \ord_1\Lambda_{X\boxtimes Z}=1-m(Y,Y).
\]
Thus nonnegativity of this order is also a criterion for cuspidality
in that case.
\end{theorem}

\begin{proof}
Every two constructions of the same list of good roots agree by
Proposition~\ref{prop:unique}. The laws for the product follow
from forming all products of roots, and the assertion about duals
from inverting them. A product of two single unitary cusps has
positive rank equal to the product of their ranks. After shifting,
every constituent has the prescribed sum of exponents. This also
proves the statement for empty lists with the empty sumset.

For two unitary cusps and $\Re z=0$ compare their partial pair
function with the partial standard function of the lift at $1+z$.
Their orders agree, since they are the same meromorphic function.
The deleted factors and reciprocal gamma factors are nonzero there
on both sides. Lemma~\ref{lem:boundary} identifies minus this order
with the indicator of the displayed duality condition on one side
and the multiplicity of $\nu^{-z}$ on the other. For $\Re z\ne0$
both counts vanish by unitarity. For a pair of real shifts $x,y$,
apply this calculation with $z+x+y$ in place of $z$ and sum over
all occurrences. This proves~\eqref{eq:numchar}. The order assertion
for unitary $Y$ follows by setting $z=0$. It applies even when $A$
and $B$ have nonzero real shifts that cancel.

In particular $m(A,C)=[\id](A\boxtimes C^\vee)$. Associativity and
duality give~\eqref{eq:frob}. The trivial character occurs
$m(A,A)\ge1$ times in $A\boxtimes A^\vee$, proving existence and
uniqueness of $X$, and likewise for $Z$. If either input contains
at least two occurrences, then $Y$ has at least two. Otherwise
$X,Z$ are self-dual unitary lists and neither contains $\id$.
Taking the coefficient of $\id$ in
\[
 Y\boxtimes Y^\vee=(\id\boxplus X)\boxtimes(\id\boxplus Z)
\]
gives $m(Y,Y)=1+m(X,Z)$. For a nonempty list $Y$,
$m(Y,Y)=\sum_\sigma m_\sigma(Y)^2=1$ if and only if $Y$ is a singleton. The order
identity follows from unitarity of $X\boxtimes Z$.
\end{proof}

The zero assertion was unnecessary for these multiplicities.
If, in addition, the lift matches the tensor parameter at \emph{every}
place, its finite and archimedean factors are exactly the pair factors.
Equation~\eqref{eq:numchar} then identifies the clearing polynomials
as well. The same entire function therefore occurs on both sides
in the conductor-free convention. Equality of the functional equations
for these functions and their duals gives equality of the exponential
epsilon factors. Evaluating their quotient at two distinct real
arguments gives equality of the positive conductors and then the
constants. This argument also applies after real translation.

\subsection{The order function of isobaric sums}\label{sec:c02-order}

\sectionopening{In this subsection, we collect the properties of the
completion $\Xi_A$ and of the order function $\ord_A$ of an isobaric
sum $A$ (Corollary~\ref{cor:dictionary}), combining
Theorem~\ref{thm:mixed}, Corollary~\ref{cor:lines},
Proposition~\ref{prop:unique} and Theorem~\ref{thm:ring}.}

For an isobaric sum $A=\boxplus_i\pi_i[x_i]$ over $F$, with unitary
cuspidal data $\pi_i$ and $x_i\in\R$, write $E(A)=\{x_i\}$ for its set of
exponents, $\Ps_A=\coprod_i(\Ps_{\pi_i}-x_i)$ for its list of endpoints
with multiplicity, and $\ord_A(s)=\ord_s\Lambda_A$, where
$\Lambda_A(s)=\prod_i\Lambda_{\pi_i}(s+x_i)$ is the completion of the
standard function of $A$, formed from the local parameters of $A$ as in
\S\ref{sec:one}. Thus $\ord_{A\boxplus B}=\ord_A+\ord_B$, and in the
notation of Theorem~\ref{thm:mixed} with $(D_j,b_j)=(\pi_j,x_j)$, the
function $\Xi_A=p_A\Lambda_A$ is entire. For a second sum
$B=\boxplus_k\tau_k[y_k]$ let $\Lambda_{A\times B}$, $C_{A\times B}$ and
$W_{A\times B}$ be the $\Lambda$, $C$ and $W$ of Theorem~\ref{thm:mixed}
for the pair list $(\pi_i\times\tau_k,x_i+y_k)$.

\begin{corollary}\label{cor:dictionary}
Let $A,B$ be isobaric sums over $F$. In (1)--(4) assertions marked
$(\ast)$ apply (I1) over $F$ from \cite[Definition~1.1]{LiuGrand}
and \cite[Theorems~A.1 and~1.1(2)]{LiuFR},
and the other assertions do not use (I1). Part (5) applies the
first matching of Statement~\ref{hyp:weak}; its last assertion also
applies Theorem~\ref{thm:T3-every} and Corollary~\ref{cor:T4-all}(1).
\begin{enumerate}
\item\emph{(Completion.)} For nonempty $A$, $\Xi_A$ is entire of order
exactly one, and $\Xi_A(s)=W_AC_A^{1/2-s}\Xi_{A^\vee}(1-s)$ with
$C_A=\prod_iC_{\pi_i}$ and $|W_A|=\prod_iC_{\pi_i}^{-x_i}$. $(\ast)$ Every
zero of $\Xi_A$ lies on a line $\Re s=\half-x$ with $x\in E(A)$.
\item\emph{(Order function.)} $\ord_{A^\vee}(1-s)=\ord_A(s)$ for every
$s$. $(\ast)$ With $Z\subseteq A$ the subsum of the constituents with
exponent $\half-\Re s$,
\[
 \ord_A(s)=\ord_Z(s)-\mult_{\Ps_A}(s)-\mult_{\Ps_A}(s-1),
 \qquad \ord_Z(s)\ge0 .
\]
$(\ast)$ For $x\in\R$,
\[
 x\in E(A)\iff\#\{s:\ \Re s=\half-x,\ \ord_A(s)>0\}=\infty .
\]
\item\emph{(Cancellation.)} For every cuspidal datum $\pi$ there are
infinitely many $\rho$ such that, for the character $\nu^{1-\rho}$ of
$\GL_1$, one has $\ord_{\nu^{1-\rho}}(\rho)=-1$ and
$\ord_{\pi\boxplus\nu^{1-\rho}}(\rho)\ge0$.
\item\emph{(Recognition.)} $A$ is determined by its unramified Satake
multisets at almost all places, and so is $E(A)$.
\item\emph{(Products.)} Let $Y=A\boxtimes B$ be formed by the first
matching of Statement~\ref{hyp:weak} in all ranks over $F$. Then $E(Y)=E(A)+E(B)$;
$[\nu^{-z}]Y=\#\{(i,j):B_j[z]\simeq A_i^\vee\}$;
$m(Y,C)=m(A,C\boxtimes B^\vee)$ for every isobaric $C$; if $Y$ is unitary
then $\ord_Y(1)=-m(A,B^\vee)$; and for nonempty $A,B$ the cuspidality
criterion of Theorem~\ref{thm:ring} holds. If moreover $Y$ realizes the
tensor product of the local parameters of $A$ and $B$ at every place (for
all unitary $A,B$ by Theorem~\ref{thm:T3-every}, which applies (I1) over
every number field through \cite[Lemma~61.373]{LiuGroup}, and
Corollary~\ref{cor:T4-all}(1); then extended by real shifts), then
$\Lambda_Y=\Lambda_{A\times B}$, $C_Y=C_{A\times B}$ and
$W_Y=W_{A\times B}$.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) The entire continuation, functional equation, conductor and modulus
of the root number are Theorem~\ref{thm:mixed} for the list $(\pi_i,x_i)$,
whose dual list $(\pi_i^\vee,-x_i)$ is that of $A^\vee$. The function
$\Xi_A$ has order exactly one: the upper bound is
Theorem~\ref{thm:mixed}, and by~\eqref{eq:real}
$\log|\Xi_A(\sigma)|\sim\tfrac12\operatorname{rk}(A)[F:\Q]\sigma\log\sigma$
as $\sigma\to+\infty$, which excludes order less than one. The location
of the zeros is Corollary~\ref{cor:lines}.

(2) The dual of $\pi_i[x_i]$ is $\pi_i^\vee[-x_i]$, and
$\Ps_{\pi^\vee}=-\Ps_\pi$, since $\pi=\nu^{-z}$ has dual $\nu^{z}$. Hence
$\Ps_{A^\vee}=-\Ps_A$ and
$p_{A^\vee}(1-s)=\prod_{z\in\Ps_A}(1-s+z)(-s+z)=p_A(s)$. Since
$C_A^{1/2-s}$ and $W_A$ do not vanish, the functional equation in (1)
gives $\ord_s\Xi_A=\ord_{1-s}\Xi_{A^\vee}$, and dividing by
$p_A(s)=p_{A^\vee}(1-s)$ gives $\ord_A(s)=\ord_{A^\vee}(1-s)$. The
displayed formula and the characterization of $E(A)$ are
Corollary~\ref{cor:lines}, with $\Lambda_{[b]}=\Lambda_Z$.

(3) Write $\pi=\pi_0[x]$ with $\pi_0$ unitary and $x\in\R$. By
Lemma~\ref{lem:growth} $\Xi_{\pi_0}$ has infinitely many zeros, all in
$0<\Re s<1$ by Lemma~\ref{lem:boundary}, hence none at an endpoint of
$\pi_0$. Thus every zero $\rho$ of $\Xi_\pi$ satisfies
$\ord_\pi(\rho)\ge1$. Since $\Lambda_{\nu^{1-\rho}}(w)=\Lambda_{\id}(w+1-\rho)$
has a simple pole at $w=\rho$ (Proposition~\ref{prop:input}),
$\ord_{\nu^{1-\rho}}(\rho)=-1$ and
$\ord_{\pi\boxplus\nu^{1-\rho}}(\rho)=\ord_\pi(\rho)-1\ge0$.
By (I1) these $\rho$ lie on $\Re s=\half-x$.

(4) This is Proposition~\ref{prop:unique}.

(5) The first four assertions are Theorem~\ref{thm:ring}
and~\eqref{eq:numchar},~\eqref{eq:frob}. The last assertion is the
paragraph following that theorem, which needs no condition on zeros and
applies after real translation.
\end{proof}

\begin{remark}
In (5) the product $\boxtimes$ is defined by matching at almost all
places. Matching the parameters at every place suffices to identify
$\Lambda_Y$ with $\Lambda_{A\times B}$. Another sufficient condition
for unitary pairs is the strict bound in Theorem~\ref{thm:exceptional}.
The existence of an everywhere matching $Y$ for all unitary
$A,B$, with its uniqueness, is Theorem~\ref{thm:T3-every}, and
Corollary~\ref{cor:T4-all} identifies the completions. When every pair
of constituents has ranks $(n,1)$ or $(1,n)$ (twisting by a character),
or $(2,2)$, $(2,3)$ or $(3,2)$, Corollary~\ref{cor:T1-small}(1),(3) gives
it, with equality of all local factors, from the cited tensor products.
\end{remark}

\subsection{Realizations at every place}\label{sec:T1-every}

\sectionopening{In this subsection, we show that realizations of the
tensor product at every place are determined at almost all places, pass
to isobaric sums and to duals (Lemmas~\ref{lem:T1-rec},
\ref{lem:T1-sum} and~\ref{lem:T1-dual}), and we obtain them, with the
dual realization, the completions and the endpoints, for all unitary
lists whose constituent pairs have ranks $(n,1)$, $(1,n)$, $(2,2)$,
$(2,3)$ or $(3,2)$ (Corollary~\ref{cor:T1-small}). For all unitary lists
they are obtained in Subsection~\ref{sec:T3-finite}
(Theorem~\ref{thm:T3-every}, Corollary~\ref{cor:T4-all}).}

For a unitary list $A=\boxplus_i\pi_i$ over $F$ and a place $v$ put
\[
 \phi_{A,v}=\bigoplus_i\phi_{\pi_{i,v}},\qquad
 P_{A,v}=\prod_iP_{\pi_i,v}\quad(v\text{ finite}),
\]
with $\phi_{\pi_v}$ as in Proposition~\ref{prop:tensorred}. For two
unitary lists $A,B$ the tensor product $\phi_{A,v}\otimes\phi_{B,v}$ is
formed with $r_1\otimes r_2$ and $N_1\otimes1+1\otimes N_2$ at finite
places, as in \S\ref{sec:c01-localfactors}. Since determinants multiply
on direct sums (\S\ref{sec:local}), $P_{A,v}(u)$ is
$\det(1-u\,r(\mathrm{Fr}_v)\mid(\ker N)^{I_v})$ for $\phi_{A,v}=(r,N)$.

\begin{definition}\label{def:T1-real}
Let $A,B$ be unitary lists over $F$. A unitary list $Y$ over $F$
\emph{realizes $A\otimes B$ at every place} if
\[
 \phi_{Y,v}\simeq\phi_{A,v}\otimes\phi_{B,v}
 \qquad\text{for every place $v$ of $F$},
\]
as Weil--Deligne representations at finite places and as
representations of the Weil group at infinite places.
\end{definition}

Comparing dimensions, such $Y$ has rank $\rank A\cdot\rank B$. For
$A=\pi$ and $B=\tau$ cuspidal, $Y=\boxplus_j\sigma_j$ realizes
$\pi\otimes\tau$ at every place exactly when $\sigma_1,\dots,\sigma_r$
have the local matching displayed in Proposition~\ref{prop:tensorred}.

\begin{lemma}\label{lem:T1-rec}
Let $Y,Y'$ be unitary lists over $F$ with $P_{Y,v}=P_{Y',v}$ for almost
all finite places $v$. Then $Y=Y'$.
\end{lemma}

\begin{proof}
Let $S$ be a finite set of places containing the infinite places, the
finite places where some constituent of $Y$ or $Y'$ is ramified, and
the finite places where $P_{Y,v}\ne P_{Y',v}$. Let $v\notin S$ and let
$\sigma$ be a constituent of $Y$ or $Y'$. By
\cite[Theorem~(1.2.2)(1)--(5), p.~13]{Wed} and \cite[\S1.2.1]{Ha} the parameter $\phi_{\sigma_v}=(r,0)$ is
unramified, so
\[
 P_{\sigma,v}(u)=\det\bigl(1-u\,r(\mathrm{Fr}_v)\bigr)
\]
has degree $\rank\sigma$, and its roots $\alpha_{v\ell}$ in
$P_{\sigma,v}(u)=\prod_\ell(1-\alpha_{v\ell}u)$ form the unramified
Satake multiset of $\sigma$ at $v$ (\S\ref{sec:c01-localfactors}).
Taking the product over the constituents, the union of the unramified
Satake multisets of $Y$ at $v$ is the multiset of roots of $P_{Y,v}$,
and likewise for $Y'$. Thus
$Y$ and $Y'$ have identical unramified Satake multisets outside $S$,
and $Y=Y'$ by Proposition~\ref{prop:unique}.
\end{proof}

\begin{lemma}\label{lem:T1-sum}
Let $A=\boxplus_i\pi_i$ and $B=\boxplus_k\tau_k$ be unitary lists over
$F$.
\begin{enumerate}
\item If for each $(i,k)$ a unitary list $Y_{ik}$ realizes
$\pi_i\otimes\tau_k$ at every place, then $Y=\boxplus_{i,k}Y_{ik}$
realizes $A\otimes B$ at every place.
\item If $Y$ realizes $A\otimes B$ at every place, then
$P_{Y,v}=\prod_{i,k}P_{\pi_i\times\tau_k,v}$ at every finite place $v$.
Two unitary lists realizing $A\otimes B$ at every place are equal.
\item A unitary list realizing $A\otimes B$ at every place realizes
$B\otimes A$ at every place.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $V=\bigoplus_iV_i$ and $U=\bigoplus_kU_k$ carry the parameters
at a finite place $v$. The operator $N_V\otimes1+1\otimes N_U$ preserves
each $V_i\otimes U_k$ and restricts there to
$N_{V_i}\otimes1+1\otimes N_{U_k}$, and the Weil group acts blockwise.
Hence
\[
 \phi_{A,v}\otimes\phi_{B,v}
 =\bigoplus_{i,k}\phi_{\pi_{i,v}}\otimes\phi_{\tau_{k,v}}
 \simeq\bigoplus_{i,k}\phi_{Y_{ik},v}=\phi_{Y,v}.
\]
At an infinite place the same computation applies without $N$.

(2) The polynomial $\det(1-u\,r(\mathrm{Fr}_v)\mid(\ker N)^{I_v})$
depends only on the isomorphism class of $(r,N)$. By the decomposition
in (1) and multiplicativity on direct sums, for
$\phi_{A,v}\otimes\phi_{B,v}$ it equals
$\prod_{i,k}P_{\pi_i\times\tau_k,v}$. If $Y$ and $Y'$ realize
$A\otimes B$ at every place, then $P_{Y,v}=P_{Y',v}$ at every finite
place, and $Y=Y'$ by Lemma~\ref{lem:T1-rec}.

(3) The map $x\otimes y\mapsto y\otimes x$ intertwines $r_1\otimes r_2$
with $r_2\otimes r_1$ and $N_1\otimes1+1\otimes N_2$ with
$N_2\otimes1+1\otimes N_1$.
\end{proof}

For a unitary list $Y=\boxplus_j\sigma_j$ write
$Y^\vee=\boxplus_j\sigma_j^\vee$, again a unitary list.

\begin{lemma}\label{lem:T1-dual}
Let $A,B$ be unitary lists over $F$. Suppose $Y$ realizes $A\otimes B$
and $Y'$ realizes $A^\vee\otimes B^\vee$ at every place. Then $Y'=Y^\vee$.
In particular, if some unitary list realizes $A^\vee\otimes B^\vee$ at
every place, then $Y^\vee$ does.
\end{lemma}

\begin{proof}
Let $v$ be finite, and write $A=\boxplus_i\pi_i$, $B=\boxplus_k\tau_k$
and $Y=\boxplus_j\sigma_j$. Applying Lemma~\ref{lem:T1-sum}(2) to both
realizations and Lemma~\ref{lem:dual15} to the unitary factors
$\pi_i\times\tau_k$ and $\sigma_j$, we get
\[
 P_{Y',v}=\prod_{i,k}P_{\pi_i\ve\times\tau_k\ve,v}
 =\Bigl(\prod_{i,k}P_{\pi_i\times\tau_k,v}\Bigr)^{\#}
 =P_{Y,v}^{\#}
 =\prod_jP_{\sigma_j\ve,v}
 =P_{Y^\vee,v},
\]
where $f^\#$ is as in \S\ref{sec:c01-duality}; on polynomials it
conjugates the coefficients and is multiplicative. Lemma~\ref{lem:T1-rec} gives $Y'=Y^\vee$.
\end{proof}

\begin{corollary}\label{cor:T1-small}
Let $A=\boxplus_i\pi_i$ and $B=\boxplus_k\tau_k$ be unitary lists over
$F$ such that for every $(i,k)$ the pair $(\rank\pi_i,\rank\tau_k)$ is $(n,1)$ or
$(1,n)$ for some integer $n\ge1$, or one of $(2,2)$, $(2,3)$, $(3,2)$.
\begin{enumerate}
\item There is a unique unitary list $Y$ realizing $A\otimes B$ at
every place. It has rank $\rank A\cdot\rank B$.
\item $Y^\vee$ realizes $A^\vee\otimes B^\vee$ at every place.
\item With $\Lambda_{A\times B},\Xi_{A\times B},C_{A\times B},W_{A\times B}$
the functions and constants of Theorem~\ref{thm:mixed} for the pair
list $(\pi_i\times\tau_k,0)$, and $\Lambda_Y,\Xi_Y,C_Y,W_Y$ those of
Theorem~\ref{thm:mixed} for the standard list $(\sigma_j,0)$ of the
constituents $\sigma_j$ of $Y$,
\[
 \Lambda_Y=\Lambda_{A\times B},\qquad \Xi_Y=\Xi_{A\times B},\qquad
 C_Y=C_{A\times B},\qquad W_Y=W_{A\times B}.
\]
\item For every $z\in\ii\R$,
\[
 [\nu^{-z}]Y=\#\{(i,k):\ \tau_k[z]\simeq\pi_i^\vee\}.
\]
\end{enumerate}
\end{corollary}

\begin{proof}
(1) Fix $(i,k)$. If $\tau_k$ has rank one, then
$Y_{ik}=\pi_i\otimes(\tau_k\circ\det)$ realizes $\pi_i\otimes\tau_k$ at
every place, as shown after the proof of
Proposition~\ref{prop:tensorred}; it is unitary cuspidal since $\tau_k$
is a unitary character. If $\pi_i$ has rank one, apply this to
$(\tau_k,\pi_i)$ and Lemma~\ref{lem:T1-sum}(3). For ranks $(2,2)$ and
$(2,3)$, Theorem~A(b) and the proof of Corollary~\ref{cor:small} give a
unitary list $Y_{ik}$ whose local parameter at every place is the
tensor product of those of $\pi_i$ and $\tau_k$; for $(3,2)$ apply this
to $(\tau_k,\pi_i)$ and Lemma~\ref{lem:T1-sum}(3). By
Lemma~\ref{lem:T1-sum}(1), $Y=\boxplus_{i,k}Y_{ik}$ realizes
$A\otimes B$ at every place, and it is unique by
Lemma~\ref{lem:T1-sum}(2).

(2) The pairs $(\pi_i^\vee,\tau_k^\vee)$ are unitary cuspidal of the
same ranks. By (1) a unitary list $Y'$ realizes $A^\vee\otimes B^\vee$
at every place, and $Y'=Y^\vee$ by Lemma~\ref{lem:T1-dual}.

(3) By (1) and its uniqueness, $Y=\boxplus_{i,k}Y_{ik}$ with $Y_{ik}$
realizing $\pi_i\otimes\tau_k$ at every place. Applying
Proposition~\ref{prop:tensorred} and its proof to
$D_{ik}=\pi_i\times\tau_k$ and the constituents of $Y_{ik}$, we get
$\Lambda_{D_{ik}}=\Lambda_{Y_{ik}}$, $\Xi_{D_{ik}}=\Xi_{Y_{ik}}$,
$C_{D_{ik}}=C_{Y_{ik}}$ and $W_{D_{ik}}=W_{Y_{ik}}$. By
Theorem~\ref{thm:mixed} with all exponents zero, $\Lambda$, $\Xi$, $C$
and $W$ of a list are the products of those of its factors, both for the
pair list $(D_{ik},0)$ and for the constituents of $Y$. Taking products
over $(i,k)$ gives (3).

(4) By Theorem~\ref{thm:mixed}, $\Xi_Y=p_Y\Lambda_Y$ and
$\Xi_{A\times B}=p_{A\times B}\Lambda_{A\times B}$, where
\[
 p_Y(s)=\prod_{z\in\Ps_Y}(s-z)(s-1-z),\qquad
 \Ps_Y=\coprod_j\Ps_{\sigma_j},
\]
for the constituents $\sigma_j$ of $Y$, and $p_{A\times B}$ is formed
in the same way from $\coprod_{i,k}\Ps_{\pi_i\times\tau_k}$. By (3) and
since $\Lambda_Y\not\equiv0$, $p_Y=p_{A\times B}$. All endpoints lie on
$\ii\R$ (\S\ref{sec:two}), so the zeros of $p_Y$ on $\Re s=0$ are the
points of $\Ps_Y$ with multiplicity, and likewise for $p_{A\times B}$.
Hence the two endpoint multisets agree. By~\eqref{eq:poles},
$z\in\Ps_{\sigma_j}$ if and only if $\sigma_j=\nu^{-z}$, and
$z\in\Ps_{\pi_i\times\tau_k}$ if and only if
$\tau_k[z]\simeq\pi_i^\vee$. Counting $z$ on both sides gives (4).
\end{proof}

By Lemmas~\ref{lem:T1-sum}(1) and~\ref{lem:T1-dual}, the realization of
$A\otimes B$ at every place for all unitary lists $A,B$, together with
the realization of $A^\vee\otimes B^\vee$ by $Y^\vee$, follows from the
case of two unitary cusps. For two unitary cusps,
Proposition~\ref{prop:trace} reduces it to the local character
identities stated there for a unitary list $Y$, and
Subsections~\ref{sec:T2-infinite} and~\ref{sec:T3-finite} verify them
(Theorem~\ref{thm:T3-every}).

\subsection{Tensor parameters at the infinite places}\label{sec:T2-infinite}

\sectionopening{In this subsection, we show that a representation of an
archimedean Weil group on which $\C^\times$ acts by a sum of characters is
determined by its trace (Lemma~\ref{lem:T2-trace}). With the group of
\cite[\S61.10]{LiuGroup} used in Corollary~\ref{cor:pairline}, this gives, for all unitary lists $A,B$,
the isomorphism $\phi_{Y,w}\simeq\phi_{A,w}\otimes\phi_{B,w}$ at every
infinite place $w$ for the unitary list $Y$ of
Proposition~\ref{prop:T2-infinite}(1), which for two unitary cusps is the
list of the first matching, and the same for $Y^\vee$. This is the part of
Definition~\ref{def:T1-real} at the infinite places
(Subsection~\ref{sec:T1-every}).}

Let $w$ be an infinite place of $F$. Then $\mathcal W_{F_w}=\C^\times$ if $w$ is
complex, and $\mathcal W_{F_w}=\mathcal W_\R=\C^\times\sqcup j\C^\times$ with $j^2=-1$ and
$jzj^{-1}=\bar z$ if $w$ is real. For a continuous character $\chi$ of
$\C^\times$ put $\chi^c(z)=\chi(\bar z)$. For a finite-dimensional
continuous representation $E$ of $\mathcal W_{F_w}$ and such $\chi$ put
\[
 E[\chi]=\{e\in E:\ E(z)e=\chi(z)e\ \text{for all }z\in\C^\times\},
 \qquad m_E(\chi)=\dim E[\chi].
\]

\begin{lemma}\label{lem:T2-trace}
Let $w$ be an infinite place of $F$.
\begin{enumerate}
\item Let $E_1,E_2$ be finite-dimensional continuous complex
representations of $\mathcal W_{F_w}$ with $E_l=\bigoplus_\chi E_l[\chi]$ for
$l=1,2$, the sums over the continuous characters $\chi$ of $\C^\times$. If
\[
 \tr E_1(y)=\tr E_2(y)\qquad\text{for every }y\in \mathcal W_{F_w},
\]
then $E_1\simeq E_2$.
\item For all unitary lists $A,B$ over $F$, the representations
$E=\phi_{A,w}$ and $E=\phi_{A,w}\otimes\phi_{B,w}$ satisfy
$E=\bigoplus_\chi E[\chi]$.
\end{enumerate}
\end{lemma}

\begin{proof}
\proofstep{Independence of characters} Let $H$ be a group and
$\lambda_1,\dots,\lambda_r$ pairwise distinct homomorphisms $H\to\C^\times$.
If $c_1,\dots,c_r\in\C$ satisfy $\sum_lc_l\lambda_l(x)=0$ for all $x\in H$,
then all $c_l=0$. Otherwise take a relation with the least number of
nonzero coefficients; it has at least two, say $c_1,c_2\ne0$. Choose
$x_0\in H$ with $\lambda_1(x_0)\ne\lambda_2(x_0)$. Then
\[
 \sum_l c_l\bigl(\lambda_l(x_0)-\lambda_1(x_0)\bigr)\lambda_l(x)
 =\sum_lc_l\lambda_l(x_0x)-\lambda_1(x_0)\sum_lc_l\lambda_l(x)=0
 \qquad(x\in H)
\]
is a relation with fewer nonzero coefficients, whose coefficient at
$l=2$ is nonzero, a contradiction.

(1) For $E=\bigoplus_\chi E[\chi]$ and $z\in\C^\times$,
\[
 \tr E(z)=\sum_\chi m_E(\chi)\chi(z).
\]
By the independence of characters of $H=\C^\times$, $m_{E_1}(\chi)=m_{E_2}(\chi)$
for every $\chi$. If $w$ is complex, then
$E_l\simeq\bigoplus_\chi\chi^{\oplus m_{E_l}(\chi)}$, and $E_1\simeq E_2$.

Let $w$ be real and $E=E_1$ or $E_2$. For $e\in E[\chi]$ and $z\in\C^\times$,
$E(z)E(j)e=E(j)E(\bar z)e=\chi^c(z)E(j)e$. So the invertible operator
$E(j)$ maps $E[\chi]$ into $E[\chi^c]$ and $E[\chi^c]$ into
$E[(\chi^c)^c]=E[\chi]$, hence $E[\chi]$ isomorphically onto $E[\chi^c]$.
If $\chi=\chi^c$, then $\chi(i)=\chi(-i)$ and
$\chi(-1)=\chi(i)^2=\chi(i)\chi(-i)=\chi(1)=1$. Hence $E(j)^2=E(-1)$ is
the identity on $E[\chi]$, and
\[
 E[\chi]=E[\chi]^+\oplus E[\chi]^-,\qquad
 E[\chi]^\pm=\{e\in E[\chi]:\ E(j)e=\pm e\},\qquad
 n^\pm_E(\chi)=\dim E[\chi]^\pm .
\]
For $t\in\R_{>0}$ the operator $E(jt)=E(j)E(t)$ maps $E[\chi]$ to
$E[\chi^c]$, so only the $\chi$ with $\chi=\chi^c$ contribute to its
trace, and
\[
 \tr E(jt)=\sum_{\chi=\chi^c}\bigl(n^+_E(\chi)-n^-_E(\chi)\bigr)\chi(t)
 \qquad(t\in\R_{>0}).
\]
If $\chi=\chi^c$, then $\chi(z)^{-1}=\chi(\bar z)=\chi(z)$ for $|z|=1$, so
$\chi$ takes values in $\{\pm1\}$ on the connected unit circle, and
$\chi(z)=1$ there. Since $\C^\times=\R_{>0}\cdot\{|z|=1\}$, two distinct
characters $\chi,\chi'$ with $\chi=\chi^c$, $\chi'=\chi'^c$ differ on
$\R_{>0}$. By the independence of characters of $H=\R_{>0}$, the
differences $n^+_E(\chi)-n^-_E(\chi)$ are the same for $E_1$ and $E_2$.
Their sums are $m_{E_1}(\chi)=m_{E_2}(\chi)$, so
$n^\pm_{E_1}(\chi)=n^\pm_{E_2}(\chi)$ for every $\chi=\chi^c$.

For $\chi=\chi^c$ and a sign $\pm$, let $\chi^\pm$ be the character of $\mathcal W_\R$
equal to $\chi$ on $\C^\times$ with $\chi^\pm(j)=\pm1$; it is a character
since $(\pm1)^2=\chi(-1)$ and $\chi(\bar z)=\chi(z)$. Then
$E[\chi]^\pm\simeq(\chi^\pm)^{\oplus n^\pm_E(\chi)}$, since $\C^\times$ acts on
$E[\chi]^\pm$ by $\chi$ and $j$ by $\pm1$.

For $\chi\ne\chi^c$, let $I(\chi)$ be the representation of $\mathcal W_\R$ on
$\C^2$ with
\[
 I(\chi)(z)=\begin{pmatrix}\chi(z)&0\\0&\chi^c(z)\end{pmatrix},\qquad
 I(\chi)(j)=\begin{pmatrix}0&\chi(-1)\\1&0\end{pmatrix}.
\]
The basis $(e_2,\chi(-1)e_1)$ identifies $I(\chi)$ with $I(\chi^c)$. Let
$e_1,\dots,e_m$ be a basis of $E[\chi]$, $m=m_E(\chi)$, and put
$e'_l=E(j)e_l$, a basis of $E[\chi^c]$. Then $E(j)e'_l=E(-1)e_l=\chi(-1)e_l$, so
\[
 E[\chi]\oplus E[\chi^c]=\bigoplus_{l=1}^m(\C e_l\oplus\C e'_l)
 \simeq I(\chi)^{\oplus m_E(\chi)} .
\]
Choosing one $\chi$ in each set $\{\chi,\chi^c\}$ with $\chi\ne\chi^c$,
\[
 E\simeq\bigoplus_{\chi=\chi^c}\Bigl((\chi^+)^{\oplus n^+_E(\chi)}\oplus
 (\chi^-)^{\oplus n^-_E(\chi)}\Bigr)\oplus
 \bigoplus_{\{\chi,\chi^c\},\ \chi\ne\chi^c}I(\chi)^{\oplus m_E(\chi)} .
\]
The numbers on the right are the same for $E_1$ and $E_2$, so
$E_1\simeq E_2$.

(2) For each unitary cusp $\pi$ over $F$, the parameter $\phi_{\pi_w}$ is a
semisimple representation of $\mathcal W_{F_w}$, as every archimedean Langlands
parameter is; hence so is $\phi_{A,w}$. Its restriction to $\C^\times$ is
semisimple, since $\C^\times$ is normal of index at most $2$ in $\mathcal W_{F_w}$.
Indeed, let $E'$ be an irreducible summand and $E''\subset E'$ a nonzero
$\C^\times$-stable subspace of least dimension. Since
$E'(z)E'(j)=E'(j)E'(\bar z)$ for $z\in\C^\times$, the subspace $E'(j)E''$ is
$\C^\times$-stable and $\C^\times$-irreducible, and $E''+E'(j)E''$ (or $E''$ if
$w$ is complex) is a nonzero $\mathcal W_{F_w}$-stable subspace of $E'$, hence equal
to $E'$; a sum of two irreducible $\C^\times$-subspaces is semisimple. An
irreducible finite-dimensional representation of the abelian group
$\C^\times$ is a character, since the commuting operators $E'(z)$ have a
common eigenvector (Schur). So $\C^\times$ acts on $\phi_{A,w}$ and on
$\phi_{B,w}$ by diagonalizable operators with a common eigenbasis. The
tensor products of the two eigenbases form a common eigenbasis for
$\phi_{A,w}\otimes\phi_{B,w}$, on which $z$ acts by $\chi(z)\chi'(z)$.
\end{proof}

\begin{proposition}\label{prop:T2-infinite}
Let $A=\boxplus_i\pi_i$ and $B=\boxplus_k\tau_k$ be unitary lists over $F$.
\begin{enumerate}
\item There is a unitary list $Y$ over $F$ with
\begin{equation}\label{eq:T2-match}
 P_{Y,v}=\prod_{i,k}P_{\pi_i\times\tau_k,v}
 \qquad\text{for almost all finite places $v$ of $F$},
\end{equation}
and any two unitary lists satisfying~\eqref{eq:T2-match} are equal.
\item For the list $Y$ of (1) and every infinite place $w$ of $F$,
\[
 \phi_{Y,w}\simeq\phi_{A,w}\otimes\phi_{B,w}
\]
as representations of $\mathcal W_{F_w}$. In particular
$\rank Y=\rank A\cdot\rank B$, and
$\prod_mG_{\sigma_m}=\prod_{i,k}G_{\pi_i\times\tau_k}$ for $Y=\boxplus_m\sigma_m$.
\item The list $Y^\vee$ satisfies~\eqref{eq:T2-match} for
$(A^\vee,B^\vee)$, and for every infinite place $w$ of $F$,
\[
 \phi_{Y^\vee,w}\simeq\phi_{A^\vee,w}\otimes\phi_{B^\vee,w} .
\]
\end{enumerate}
\end{proposition}

For two unitary cusps $A=\pi$ and $B=\tau$, condition~\eqref{eq:T2-match}
is the first matching (Corollary~\ref{cor:pairline}), and $Y$ is the list
of the proof of Corollary~\ref{cor:pairline}.

\begin{proof}
\proofstep{The group $Z_F$} Applying (Tr) and (Grp) of
\cite[\S\S61.9--61.10]{LiuGroup} gives a frame satisfying (Corr) and
(Arc) of \cite[\S61.10]{LiuGroup} over $F$, embedded in $\overline{\Q}$.
Write $Z_F=g^{-1}(\operatorname{Gal}(\overline{\Q}/F))$ for its group over $F$,
where $g$ is the surjection of the frame onto
$\operatorname{Gal}(\overline{\Q}/\Q)$, and $\mathbf F_v\in Z_F$
for its Frobenius elements, defined for almost all finite places $v$ of
$F$, and $T$ for the relation of \cite[Definition~61.12]{LiuGroup}. By
(Corr), the laws (C) and (A) hold for $T$, and (C$'$) holds by that
definition. For a unitary list $X$ over $F$ with Satake system
$\gamma_X$ and a continuous unitary representation $\varrho$ of $Z_F$, the
system $\gamma_X$ is automorphic, and the relation $T(\tr\varrho,\gamma_X)$
says that $\gamma_{X,v}$ is the eigenvalue
multiset of $\varrho(\mathbf F_v)$ for almost all $v$. At a finite place
where $X$ is unramified, $\gamma_{X,v}$ is the multiset of roots $\alpha$ in
$P_{X,v}(u)=\prod(1-\alpha u)$, since $L_v(s,X)=P_{X,v}(q_v^{-s})^{-1}$.
Hence
\begin{equation}\label{eq:T2-rel}
 T(\tr\varrho,\gamma_X)\iff
 \det\bigl(1-u\,\varrho(\mathbf F_v)\bigr)=P_{X,v}(u)
 \ \text{for almost all finite $v$}.
\end{equation}
Fix an infinite place $w$ of $F$ and one of the local maps
$\iota_w\colon \mathcal W_{F_w}\to Z_F$ of the frame (written $j_w$ in
\cite[\S61.10]{LiuGroup}). If $w$ is complex, (Arc) covers both
identifications of $F_w$ with $\C$: for the conjugate one, $\iota_w$ and
the parameters are both precomposed with $z\mapsto\bar z$. For a unitary
cusp $\sigma$ over $F$, the parameter $R'_w(\sigma)$ of
\cite[\S61.9, paragraph ``The local families'']{LiuGroup} is the
classical parameter of $\sigma_w$, that is, $\phi_{\sigma_w}$. Condition
(Arc) says: for every continuous unitary $\varrho$ of $Z_F$ and every
unitary list $X$ over $F$ with $T(\tr\varrho,\gamma_X)$,
\begin{equation}\label{eq:T2-arc}
 \tr\varrho\bigl(\iota_w(y)\bigr)=\tr R'_w(X)(y)
 \qquad\text{for every }y\in \mathcal W_{F_w} .
\end{equation}

\proofstep{Representations attached to lists} Let $X=\boxplus_l\sigma_l$
be a unitary list over $F$. For each $l$, law (A) gives a continuous
unitary representation $\varrho_{\sigma_l}$ of $Z_F$ with
$T(\tr\varrho_{\sigma_l},\gamma_{\sigma_l})$. Put
$\varrho_X=\bigoplus_l\varrho_{\sigma_l}$. By~\eqref{eq:T2-rel} for each
$\sigma_l$, for almost all finite $v$,
\[
 \det\bigl(1-u\,\varrho_X(\mathbf F_v)\bigr)
 =\prod_l\det\bigl(1-u\,\varrho_{\sigma_l}(\mathbf F_v)\bigr)
 =\prod_lP_{\sigma_l,v}(u)=P_{X,v}(u),
\]
so $T(\tr\varrho_X,\gamma_X)$ by~\eqref{eq:T2-rel}. Applying~\eqref{eq:T2-arc}
to each pair $(\varrho_{\sigma_l},\sigma_l)$ gives, for every
$y\in \mathcal W_{F_w}$,
\begin{equation}\label{eq:T2-sum}
 \tr\varrho_X\bigl(\iota_w(y)\bigr)
 =\sum_l\tr\phi_{\sigma_{l,w}}(y)=\tr\phi_{X,w}(y).
\end{equation}

\proofstep{The tensor representation} Put
$\varrho=\varrho_A\otimes\varrho_B$, a continuous unitary representation of
$Z_F$. Let $v$ be a finite place at which every $\pi_i$ and $\tau_k$ is
unramified and~\eqref{eq:T2-rel} holds for $(\varrho_A,A)$ and
$(\varrho_B,B)$; this excludes finitely many $v$. The unitary matrices
$\varrho_A(\mathbf F_v)$ and $\varrho_B(\mathbf F_v)$ are diagonalizable, with
eigenvalue multisets $\{\alpha_{v\ell}\}$ and $\{\beta_{v\ell'}\}$, the roots
of $P_{A,v}$ and $P_{B,v}$. Tensor products of eigenvectors give
\[
 \det\bigl(1-u\,\varrho(\mathbf F_v)\bigr)
 =\prod_{\ell,\ell'}(1-\alpha_{v\ell}\beta_{v\ell'}u)
 =\prod_{i,k}P_{\pi_i\times\tau_k,v}(u),
\]
the second equality because the roots of $P_{\pi_i\times\tau_k,v}$ are the
products of the roots of $P_{\pi_i,v}$ and $P_{\tau_k,v}$
(\S\ref{sec:c01-localfactors}). Consequently, by~\eqref{eq:T2-rel}, a
unitary list $X$ over $F$ satisfies~\eqref{eq:T2-match} if and only if
$T(\tr\varrho,\gamma_X)$.

(1) By (C) there is $\gamma$ with $T(\tr\varrho,\gamma)$, and by (C$'$)
$\gamma=\gamma_Y$ for a unitary list $Y$ over $F$. By the preceding
paragraph $Y$ satisfies~\eqref{eq:T2-match}. If $Y$ and $Y'$
satisfy~\eqref{eq:T2-match}, then $P_{Y,v}=P_{Y',v}$ for almost all
finite $v$, and $Y=Y'$ by Lemma~\ref{lem:T1-rec}.

(2) We have $T(\tr\varrho,\gamma_Y)$ and, by the second step,
$T(\tr\varrho_Y,\gamma_Y)$. Applying~\eqref{eq:T2-arc} to $(\varrho,Y)$ and to
$(\varrho_Y,Y)$, and then~\eqref{eq:T2-sum} to $Y$, $A$ and $B$, we get for
every $y\in \mathcal W_{F_w}$
\begin{align*}
 \tr\phi_{Y,w}(y)&=\tr\varrho_Y\bigl(\iota_w(y)\bigr)
 =\tr R'_w(Y)(y)=\tr\varrho\bigl(\iota_w(y)\bigr)\\
 &=\tr\varrho_A\bigl(\iota_w(y)\bigr)\,\tr\varrho_B\bigl(\iota_w(y)\bigr)
 =\tr\bigl(\phi_{A,w}\otimes\phi_{B,w}\bigr)(y).
\end{align*}
By Lemma~\ref{lem:T2-trace}(2), $E_1=\phi_{Y,w}$ and
$E_2=\phi_{A,w}\otimes\phi_{B,w}$ satisfy the hypothesis of
Lemma~\ref{lem:T2-trace}(1), which gives
$\phi_{Y,w}\simeq\phi_{A,w}\otimes\phi_{B,w}$. Comparing dimensions gives
$\rank Y=\rank A\cdot\rank B$. As in the proof of
Proposition~\ref{prop:tensorred}, the archimedean factor of a
representation of $\mathcal W_{F_w}$ is the product of the factors of its
irreducible constituents, and an isomorphism preserves their multiset.
Since $\phi_{A,w}\otimes\phi_{B,w}=\bigoplus_{i,k}\phi_{\pi_{i,w}}\otimes\phi_{\tau_{k,w}}$
and the pair factors use the tensor parameter
(\S\ref{sec:c01-localfactors}), taking the product over the infinite places
gives $\prod_mG_{\sigma_m}=\prod_{i,k}G_{\pi_i\times\tau_k}$.

(3) The lists $A^\vee=\boxplus_i\pi_i^\vee$, $B^\vee=\boxplus_k\tau_k^\vee$ and
$Y^\vee=\boxplus_m\sigma_m^\vee$ are unitary lists. By
Lemma~\ref{lem:dual15} for the factors $\sigma_m$ and
$\pi_i\times\tau_k$, and by~\eqref{eq:T2-match} for $Y$, for almost all
finite $v$
\[
 P_{Y^\vee,v}=\prod_mP_{\sigma_m^\vee,v}=\prod_mP_{\sigma_m,v}^{\#}=P_{Y,v}^{\#}
 =\prod_{i,k}P_{\pi_i\times\tau_k,v}^{\#}
 =\prod_{i,k}P_{\pi_i^\vee\times\tau_k^\vee,v},
\]
where $f^\#$ is as in \S\ref{sec:c01-duality}; on polynomials it
conjugates the coefficients and is multiplicative. Thus $Y^\vee$ satisfies~\eqref{eq:T2-match} for
$(A^\vee,B^\vee)$, and it is the list of (1) for $(A^\vee,B^\vee)$ by the
uniqueness in (1). Part (2) for $(A^\vee,B^\vee)$ gives the isomorphism.
\end{proof}

By Lemma~\ref{lem:T1-sum}(2) and Proposition~\ref{prop:T2-infinite}(1),
every unitary list realizing $A\otimes B$ at every place
satisfies~\eqref{eq:T2-match}, hence is the list $Y$ of
Proposition~\ref{prop:T2-infinite}. For all unitary lists $A,B$, this $Y$
and $Y^\vee$ satisfy the isomorphisms of Definition~\ref{def:T1-real}, for
$A\otimes B$ and for $A^\vee\otimes B^\vee$, at every infinite place.

\subsection{Tensor parameters at the finite places}\label{sec:T3-finite}

\sectionopening{In this subsection, we show that, for all unitary lists
$A,B$, the unitary list $Y$ of Proposition~\ref{prop:T2-infinite}(1)
satisfies $\phi_{Y,v}\simeq\phi_{A,v}\otimes\phi_{B,v}$ as Weil--Deligne
representations at every finite place $v$, the ramified ones included
(Proposition~\ref{prop:T3-finite}). With
Subsection~\ref{sec:T2-infinite}, $Y$ realizes $A\otimes B$ and $Y^\vee$
realizes $A^\vee\otimes B^\vee$ at every place in the sense of
Definition~\ref{def:T1-real} (Theorem~\ref{thm:T3-every}).}

Let $v$ be a finite place of $F$. Write $\mathcal W_{F_v}$ for the Weil
group of $F_v$ (written $W_v$ in Proposition~\ref{prop:trace}),
$I_v\subset\mathcal W_{F_v}$ for inertia, and $|\cdot|$ for the norm on
$\mathcal W_{F_v}$, with $|y|=q_v^{-1}$ for every lift $y$ of geometric
Frobenius (\S\ref{sec:c01-localfactors}). Call a finite-dimensional
continuous complex representation $\Theta$ of
$\mathcal W_{F_v}\times\mathrm{SL}_2(\C)$ an \emph{$\mathrm{SL}_2$-form} at
$v$ if $\Theta(I_v\times1)$ is finite, $\Theta(y,1)$ is semisimple for
every lift $y$ of geometric Frobenius, and the second factor acts
algebraically. Its Weil--Deligne representation $(r_\Theta,N_\Theta)$ is
given by the convention of Proposition~\ref{prop:powers},
\begin{equation}\label{eq:T3-conv}
 r_\Theta(y)=\Theta\bigl(y,\diag(|y|^{1/2},|y|^{-1/2})\bigr),\qquad
 N_\Theta=\frac{\mathrm d}{\mathrm dt}\Big|_{t=0}
 \Theta\Bigl(1,\begin{pmatrix}1&t\\0&1\end{pmatrix}\Bigr)
 \qquad(y\in\mathcal W_{F_v}).
\end{equation}
Since $\operatorname{Ad}\diag(\lambda,\lambda^{-1})$ multiplies
$\left(\begin{smallmatrix}0&1\\0&0\end{smallmatrix}\right)$ by $\lambda^2$
for $\lambda\in\C^\times$, we have
$r_\Theta(y)N_\Theta r_\Theta(y)^{-1}=|y|N_\Theta$ for $y\in\mathcal W_{F_v}$,
and $r_\Theta(I_v)=\Theta(I_v\times1)$ is finite.

\begin{lemma}\label{lem:T3-conv}
Let $v$ be a finite place of $F$.
\begin{enumerate}
\item For $\mathrm{SL}_2$-forms $\Theta_1,\Theta_2$ at $v$, the
representation $\Theta_1\otimes\Theta_2$ is an $\mathrm{SL}_2$-form at
$v$, and
\[
 \bigl(r_{\Theta_1\otimes\Theta_2},N_{\Theta_1\otimes\Theta_2}\bigr)
 =\bigl(r_{\Theta_1}\otimes r_{\Theta_2},\
 N_{\Theta_1}\otimes1+1\otimes N_{\Theta_2}\bigr).
\]
\item Let $X$ be a unitary list over $F$, and let $R'_v(X)$ be the
classical parameter of $X_v$ of \cite[\S61.9, paragraph ``The local
families'']{LiuGroup}, a representation of
$\mathcal W_{F_v}\times\mathrm{SU}(2)$. Then there is an
$\mathrm{SL}_2$-form $\Theta_{X,v}$ at $v$ whose restriction to
$\mathcal W_{F_v}\times\mathrm{SU}(2)$ is $R'_v(X)$ and whose
Weil--Deligne representation is isomorphic to $\phi_{X,v}$. In
particular
\[
 \tr\Theta_{X,v}(y,c)=\tr R'_v(X)(y,c)
 \qquad(y\in\mathcal W_{F_v},\ c\in\mathrm{SU}(2)).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The representation
$\Theta_1\otimes\Theta_2$ is continuous, and its second factor acts
algebraically. The group $(\Theta_1\otimes\Theta_2)(I_v\times1)$ is
the image, under $(b_1,b_2)\mapsto b_1\otimes b_2$, of the subgroup
$\{(\Theta_1(h,1),\Theta_2(h,1)):h\in I_v\}$ of the finite group
$\Theta_1(I_v\times1)\times\Theta_2(I_v\times1)$, hence finite. For a lift $y$ of
geometric Frobenius, tensor products of eigenbases of $\Theta_1(y,1)$
and $\Theta_2(y,1)$ form an eigenbasis of $\Theta_1(y,1)\otimes\Theta_2(y,1)$.
Evaluating at $(y,\diag(|y|^{1/2},|y|^{-1/2}))$ gives
$r_{\Theta_1\otimes\Theta_2}=r_{\Theta_1}\otimes r_{\Theta_2}$. For
$t\in\R$ let $\mathbf u(t)$ be the upper unipotent matrix
in~\eqref{eq:T3-conv}. The product rule applied to
$t\mapsto\Theta_1(1,\mathbf u(t))\otimes\Theta_2(1,\mathbf u(t))$ at $t=0$ gives
$N_{\Theta_1\otimes\Theta_2}=N_{\Theta_1}\otimes1+1\otimes N_{\Theta_2}$.

(2) Identify $\mathcal W_{F_v}$ with the Weil group $W_v$ of
\cite[\S61.9, paragraph ``Local maps'']{LiuGroup} through the
prolongation of $v$ fixed there: take for $\overline{F_v}$ the algebraic
closure of $F_v$ in the completion of $\overline\Q$ at that prolongation,
so that the decomposition group of \cite[\S61.9, paragraph ``Local
maps'']{LiuGroup} at $v$ is identified with
$\operatorname{Gal}(\overline{F_v}/F_v)$ and $W_v$ with $\mathcal W_{F_v}$. Then $I_v$, the geometric Frobenius
lifts and $|\cdot|$ are those of \cite[\S\S2--3]{LiuGroup}: for the Frobenius lift
$\Phi_v$ fixed there, $|\Phi_v^ah|=q_v^{-a}$ for $a\in\mathbb Z$ and
$h\in I_v$ \cite[\S3]{LiuGroup}. Write $X=\boxplus_l\sigma_l$. By
\cite[\S61.9, paragraph ``The local families'']{LiuGroup},
$R'_v(X)=\bigoplus_lR'_v(\sigma_l)$, where
$R'_v(\sigma_l)$ is the Frobenius-semisimple parameter of
$\sigma_{l,v}$ attached by the local Langlands correspondence
of~\cite{Wed} in the normalization with geometric Frobenius, that is,
$\phi_{\sigma_{l,v}}$ (\S\ref{sec:local}), written on
$\mathcal W_{F_v}\times\mathrm{SU}(2)$ as
\[
 R'_v(\sigma_l)=\bigoplus_{d\ge0}U_{l,d}\boxtimes\operatorname{Sym}^d(\C^2),
\]
with finitely many nonzero finite-dimensional continuous
representations $U_{l,d}$ of $\mathcal W_{F_v}$. The Weil--Deligne
representation of this sum is fixed blockwise by the display after (5)
in \cite[\S3]{LiuGroup}:
$r(y)=\bigoplus_dU_{l,d}(y)\otimes\operatorname{Sym}^d\diag(|y|^{1/2},|y|^{-1/2})$
and $N=\bigoplus_d1\otimes\mathrm d\operatorname{Sym}^d\left(\begin{smallmatrix}0&1\\0&0\end{smallmatrix}\right)$,
and it is $\phi_{\sigma_{l,v}}$.

Let $\Theta_{\sigma_l,v}=\bigoplus_dU_{l,d}\boxtimes\operatorname{Sym}^d$,
with $\operatorname{Sym}^d$ the algebraic representation of
$\mathrm{SL}_2(\C)$ on $\operatorname{Sym}^d(\C^2)$; its restriction to
$\mathrm{SU}(2)$ is $R'_v(\sigma_l)$. By construction its Weil--Deligne
representation~\eqref{eq:T3-conv} is the one just displayed, that is,
$\phi_{\sigma_{l,v}}$. It is an $\mathrm{SL}_2$-form. Indeed, for $h\in I_v$
we have $|h|=1$ and $r(h)=\bigoplus_dU_{l,d}(h)\otimes1$. The
representation $r$ is continuous for the discrete topology
\cite[(3.1.1)]{Wed}, so its kernel meets the compact group $I_v$ in an
open subgroup of finite index, and $\Theta_{\sigma_l,v}(I_v\times1)=r(I_v)$
is finite. Let $y$ be a lift of geometric Frobenius. The operator $r(y)$
is semisimple: $r$ is semisimple \cite[(3.1.6)]{Wed}, and each
irreducible constituent of $r$ is $r'\otimes|\cdot|^z$ with $z\in\C$ and
$r'$ of finite image \cite[(3.1.3)]{Wed}, so $r(y)$ acts on it as a
scalar times an operator of finite order. On the $d$-th block $r(y)$ is
$U_{l,d}(y)\otimes\delta_d$ with
$\delta_d=\operatorname{Sym}^d\diag(|y|^{1/2},|y|^{-1/2})$ diagonal and
invertible in the monomial basis. Restricting to $U_{l,d}\otimes e'$ for
a vector $e'$ of that basis shows that $U_{l,d}(y)$ is semisimple. So
$\Theta_{\sigma_l,v}(y,1)=\bigoplus_dU_{l,d}(y)\otimes1$ is semisimple.

Put $\Theta_{X,v}=\bigoplus_l\Theta_{\sigma_l,v}$, an $\mathrm{SL}_2$-form
whose restriction to $\mathcal W_{F_v}\times\mathrm{SU}(2)$ is $R'_v(X)$.
The convention~\eqref{eq:T3-conv} is additive on direct sums, so the
Weil--Deligne representation of $\Theta_{X,v}$ is
$\bigoplus_l\phi_{\sigma_{l,v}}=\phi_{X,v}$. The trace identity follows.
\end{proof}

For a unitary list $X$ over $F$ and a finite place $v$, we use
$\Theta_{X,v}$ as the local parameter of $X$ at $v$ on
$\mathcal W_{F_v}\times\mathrm{SL}_2(\C)$ in
Proposition~\ref{prop:trace}. By Lemma~\ref{lem:T3-conv}(1), for unitary
lists $A,B$ the tensor parameter $\phi_{A,v}\otimes\phi_{B,v}$ is the
Weil--Deligne representation of the $\mathrm{SL}_2$-form
$\Theta_{A,v}\otimes\Theta_{B,v}$, whose trace is the product of the
traces of $\Theta_{A,v}$ and $\Theta_{B,v}$.

\begin{proposition}\label{prop:T3-finite}
Let $A=\boxplus_i\pi_i$ and $B=\boxplus_k\tau_k$ be unitary lists over
$F$, and let $Y$ be the unitary list of
Proposition~\ref{prop:T2-infinite}(1). Then for every finite place $v$
of $F$:
\begin{enumerate}
\item for every $y\in\mathcal W_{F_v}$ and every $c\in\mathrm{SU}(2)$,
\begin{equation}\label{eq:T3-char}
 \tr\Theta_{Y,v}(y,c)=\tr\Theta_{A,v}(y,c)\cdot\tr\Theta_{B,v}(y,c);
\end{equation}
\item $\phi_{Y,v}\simeq\phi_{A,v}\otimes\phi_{B,v}$ as Weil--Deligne
representations.
\end{enumerate}
\end{proposition}

\begin{proof}
\proofstep{The frame} Applying (Tr) and (Grp) of
\cite[\S\S61.9--61.10]{LiuGroup} gives a frame satisfying (Corr), (Den),
(Loc) and (Arc) of \cite[\S61.10, paragraph ``Frames'']{LiuGroup} over
every number field $K\subset\overline\Q$; this is the frame used in the
proof of Proposition~\ref{prop:T2-infinite}. Let $Z_F$, $g$,
$\mathbf F_v$, $T$, the representations $\varrho_X$ attached to unitary
lists $X$ over $F$, and $\varrho=\varrho_A\otimes\varrho_B$ be as in that
proof. By its second step and the proof of its part (1), the following
relations hold:
\begin{equation}\label{eq:T3-rel}
 T(\tr\varrho_A,\gamma_A),\qquad T(\tr\varrho_B,\gamma_B),\qquad
 T(\tr\varrho,\gamma_Y).
\end{equation}

\proofstep{The zero ingredient} Applying (I1) with an arbitrary number
field $K\subset\overline\Q$ in place of $F$ gives (GRH) of
\cite[\S61.10, paragraph ``The hypotheses'']{LiuGroup}. Indeed, for every $n\ge1$ and every
unitary cuspidal $\pi$ of $\GL_n(\A_K)$, the function
$\Lambda^\natural(s,\pi)$ there is $\widehat\Xi_D(s)$ of~\eqref{eq:xi} for
$D=\pi$ over $K$: both are formed with the finite factors $L_v(s,\pi)$,
the archimedean factor of the classical parameter of $\pi_\infty$ and the
constant $C_\pi=C_D$. With $\nu_K=|\cdot|_{\A_K}$, for
$\pi=\nu_K^{\ii t}=\nu_K^{-z}$ with $t\in\R$ and $z=-\ii t$, the factor
$(s+\ii t)(s-1+\ii t)$ there is $p_D(s)=(s-z)(s-1-z)$. Since $C_D^{s/2}$
has no zeros, (I1) says that every zero of $\Lambda^\natural(s,\pi)$ has
real part $\half$.

\proofstep{Compatibility at $v$} Over $F$ the laws (C) and (A) are
(Corr), and (C$'$) and (U) hold by the definition of $T$
\cite[\S61.10 and Lemma~61.367]{LiuGroup}; (G) and (Fr) hold for every
frame \cite[\S61.10, paragraph ``Frames'']{LiuGroup}. By (Corr), (Loc),
(Arc) and (GRH), \cite[Lemma~61.373]{LiuGroup} gives (Eq$^+$) for every
continuous unitary representation of $Z_F$, hence (Eq)
\cite[\S61.9, paragraph ``The full functional-equation law'']{LiuGroup}.
Fix a finite place $v$ of $F$ and one local map
$\iota_v\colon\mathcal W_{F_v}\times\mathrm{SU}(2)\to Z_F$ of the frame
(written $j_v$ in \cite[\S61.9, paragraph ``Local maps'']{LiuGroup}),
with $\mathcal W_{F_v}$ identified as in the proof of
Lemma~\ref{lem:T3-conv}(2). Let $\varrho'$ be a continuous unitary
representation of $Z_F$ and $X$ a unitary list over $F$ with
$T(\tr\varrho',\gamma_X)$. By (Corr) and (Loc),
\cite[Lemma~61.369]{LiuGroup} gives a unitary list over $F$, unique up to isomorphism (by
Lemma~61.367 and Theorem~1.1 there), of rank $\dim\varrho'$, whose system $\gamma$ satisfies
$T(\tr\varrho',\gamma)$ and to which $\varrho'$ is attached; by the
uniqueness it is $X$, and $\varrho'$ has dimension $\rank X$. So
\cite[Theorem~61.355 (Compatibility at the finite places)]{LiuGroup},
whose laws (C), (C$'$), (U), (G), (Fr) and (Eq) hold, gives
$\varrho'\circ\iota_v\simeq R'_v(X)$ as representations of
$\mathcal W_{F_v}\times\mathrm{SU}(2)$, at every finite place $v$, the
ramified ones included, and for every choice of the local map, each
choice being read with its own prolongation of $v$ as in the proof of
Lemma~\ref{lem:T3-conv}(2). In particular
\begin{equation}\label{eq:T3-W}
 \tr\varrho'\bigl(\iota_v(y,c)\bigr)=\tr R'_v(X)(y,c)
 \qquad(y\in\mathcal W_{F_v},\ c\in\mathrm{SU}(2)).
\end{equation}

(1) Let $y\in\mathcal W_{F_v}$ and $c\in\mathrm{SU}(2)$. By
Lemma~\ref{lem:T3-conv}(2), by~\eqref{eq:T3-W} for the three pairs
in~\eqref{eq:T3-rel}, and since the trace of a tensor product is the
product of the traces,
\begin{align*}
 \tr\Theta_{Y,v}(y,c)&=\tr R'_v(Y)(y,c)=\tr\varrho\bigl(\iota_v(y,c)\bigr)
 =\tr\varrho_A\bigl(\iota_v(y,c)\bigr)\,\tr\varrho_B\bigl(\iota_v(y,c)\bigr)\\
 &=\tr R'_v(A)(y,c)\,\tr R'_v(B)(y,c)
 =\tr\Theta_{A,v}(y,c)\,\tr\Theta_{B,v}(y,c).
\end{align*}

(2) We verify items (1) and (2) of Proposition~\ref{prop:trace} for
$A$, $B$ and $Y$, with the local parameters $\Theta_{X,v}$ at finite
places. At a finite place $v$, take the Frobenius lift $\Phi_v$. By
Lemma~\ref{lem:T3-conv}(1) and~(2) the tensor parameter there is
$\Theta_{A,v}\otimes\Theta_{B,v}$, with trace
$\tr\Theta_{A,v}\cdot\tr\Theta_{B,v}$, so~\eqref{eq:T3-char} with
$y=\Phi_v^ah$ and
$c=u$ gives item (1) for every integer $a\ge1$, every $h\in I_v$
and every $u\in\mathrm{SU}(2)$. At an infinite place $w$,
Proposition~\ref{prop:T2-infinite}(2) gives
$\phi_{Y,w}\simeq\phi_{A,w}\otimes\phi_{B,w}$, so
$\tr\phi_{Y,w}=\tr\phi_{A,w}\cdot\tr\phi_{B,w}$ on all of
$\mathcal W_{F_w}$, in particular on $\C^\times$ and, at a real place, on
$j\R_{>0}$; this is item (2). Proposition~\ref{prop:trace} now applies:
at $v$ its proof gives $\Theta_{Y,v}\simeq\Theta_{A,v}\otimes\Theta_{B,v}$
on $\mathcal W_{F_v}\times\mathrm{SL}_2(\C)$. The
convention~\eqref{eq:T3-conv} carries isomorphisms to isomorphisms, so
Lemma~\ref{lem:T3-conv}(1) and~(2) give
$\phi_{Y,v}\simeq\phi_{A,v}\otimes\phi_{B,v}$.
\end{proof}

\begin{theorem}\label{thm:T3-every}
Let $A=\boxplus_i\pi_i$ and $B=\boxplus_k\tau_k$ be unitary lists over
$F$, and let $Y$ be the unitary list of
Proposition~\ref{prop:T2-infinite}(1).
\begin{enumerate}
\item $Y$ realizes $A\otimes B$ at every place, and it is the only
unitary list over $F$ that does. Moreover $\rank Y=\rank A\cdot\rank B$.
\item $Y^\vee$ realizes $A^\vee\otimes B^\vee$ at every place, and it is
the only unitary list over $F$ that does.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) At the finite places the isomorphism of
Definition~\ref{def:T1-real} is Proposition~\ref{prop:T3-finite}(2), and
at the infinite places it is Proposition~\ref{prop:T2-infinite}(2). So
$Y$ realizes $A\otimes B$ at every place. It is the only such list by
Lemma~\ref{lem:T1-sum}(2). Comparing dimensions gives the rank.

(2) The lists $A^\vee=\boxplus_i\pi_i^\vee$ and
$B^\vee=\boxplus_k\tau_k^\vee$ are unitary lists over $F$. By
Proposition~\ref{prop:T2-infinite}(3), $Y^\vee$ is the unitary list of
Proposition~\ref{prop:T2-infinite}(1) for $(A^\vee,B^\vee)$. Part (1)
for $(A^\vee,B^\vee)$ gives (2).
\end{proof}

For two unitary cusps $\pi,\tau$ over $F$ and
$Y=\boxplus_j\sigma_j$ as in Theorem~\ref{thm:T3-every}, the
constituents $\sigma_j$ thus have the local matching displayed in
Proposition~\ref{prop:tensorred} at every place, and
Proposition~\ref{prop:tensorred} applies to $D=\pi\times\tau$ and
$\sigma_1,\dots,\sigma_r$.

\begin{corollary}\label{cor:T4-all}
Let $A=\boxplus_i\pi_i$ and $B=\boxplus_k\tau_k$ be unitary lists over
$F$, and let $Y=\boxplus_j\sigma_j$ be the unitary list of
Theorem~\ref{thm:T3-every}.
\begin{enumerate}
\item $Y=A\boxtimes B$ for the product $\boxtimes$ of
Theorem~\ref{thm:ring}.
\item With $\Lambda_{A\times B},\Xi_{A\times B},C_{A\times B},W_{A\times B}$
and $\Lambda_Y,\Xi_Y,C_Y,W_Y$ as in Corollary~\ref{cor:T1-small}(3),
\[
 \Lambda_Y=\Lambda_{A\times B},\qquad \Xi_Y=\Xi_{A\times B},\qquad
 C_Y=C_{A\times B},\qquad W_Y=W_{A\times B}.
\]
\item For every $z\in\ii\R$,
\[
 [\nu^{-z}]Y=\#\{(i,k):\ \tau_k[z]\simeq\pi_i^\vee\}.
\]
\end{enumerate}
Parts (1) and (3) do not use (I1).
\end{corollary}

\begin{proof}
(1) By Theorem~\ref{thm:ring},
$A\boxtimes B=\boxplus_{i,k}\pi_i\boxtimes\tau_k$, and for each $(i,k)$
the unitary list $\pi_i\boxtimes\tau_k$ is the list of the first matching
for $(\pi_i,\tau_k)$, which is condition~\eqref{eq:T2-match} for
$(\pi_i,\tau_k)$ (the paragraph after
Proposition~\ref{prop:T2-infinite}). Since $P_{X,v}$ is multiplicative
in isobaric sums $X$, taking the product over $(i,k)$ shows that
$A\boxtimes B$ satisfies~\eqref{eq:T2-match} for $(A,B)$. By the
uniqueness in Proposition~\ref{prop:T2-infinite}(1), $A\boxtimes B=Y$.

(2) We repeat the proof of Corollary~\ref{cor:T1-small}(3), with
Theorem~\ref{thm:T3-every} in place of Corollary~\ref{cor:T1-small}(1).
For each $(i,k)$ let $Y_{ik}$ be the unitary list of
Theorem~\ref{thm:T3-every} for $(\pi_i,\tau_k)$; it realizes
$\pi_i\otimes\tau_k$ at every place. By Lemma~\ref{lem:T1-sum}(1),
$\boxplus_{i,k}Y_{ik}$ realizes $A\otimes B$ at every place, so
$Y=\boxplus_{i,k}Y_{ik}$ by the uniqueness in
Theorem~\ref{thm:T3-every}(1). Applying
Proposition~\ref{prop:tensorred} and its proof to
$D_{ik}=\pi_i\times\tau_k$ and the constituents of $Y_{ik}$ (the
paragraph after Theorem~\ref{thm:T3-every}), we get
$\Lambda_{D_{ik}}=\Lambda_{Y_{ik}}$, $\Xi_{D_{ik}}=\Xi_{Y_{ik}}$,
$C_{D_{ik}}=C_{Y_{ik}}$ and $W_{D_{ik}}=W_{Y_{ik}}$. By
Theorem~\ref{thm:mixed} with all exponents zero, $\Lambda$, $\Xi$, $C$
and $W$ of a list are the products of those of its factors, both for the
pair list $(D_{ik},0)$ and for the constituents of $Y$. Taking products
over $(i,k)$ gives (2).

(3) This follows from (1) and~\eqref{eq:numchar}. It also follows from
(2) by the proof of Corollary~\ref{cor:T1-small}(4), which uses, besides
Theorem~\ref{thm:mixed}, \eqref{eq:poles} and the location of the
endpoints on $\ii\R$, only part (3) there. Parts (1) and (3) use
Theorem~\ref{thm:ring}, Proposition~\ref{prop:T2-infinite}(1)
and~\eqref{eq:numchar}, and not (I1).
\end{proof}

\section{Everywhere lifts and exceptional places}\label{sec:splitT2}

\sectionopening{In this section, we compare a unitary pair factor $D$
with a unitary standard list $Y$ that matches it at almost all places.
Subsection~\ref{sec:c02-character} gives a character criterion for a
match at every place (Proposition~\ref{prop:trace}), which
Subsection~\ref{sec:T3-finite} applies to all unitary lists.
Subsections~\ref{sec:c02-exceptional} and~\ref{sec:c02-infinite}
determine what can differ at the exceptional places: the Euler
polynomials divide each other and the gamma quotient is a polynomial
(Theorem~\ref{thm:exceptional}, Corollary~\ref{cor:separate},
Propositions~\ref{prop:raw} and~\ref{prop:infty}); this gives the
tensor products of ranks $(2,2)$ and $(2,3)$
(Corollary~\ref{cor:small}). Subsection~\ref{sec:c02-boundedness}
shows that matched tensor powers bound the local parameters
(Proposition~\ref{prop:powers}), and Subsection~\ref{sec:tower}
removes inertia by a solvable tower (Lemma~\ref{lem:killinertia},
Corollary~\ref{cor:fullslopes}).}

\subsection{A character criterion for an everywhere lift}\label{sec:c02-character}

\sectionopening{In this subsection, we show that local character
identities determine the tensor product at every place
(Proposition~\ref{prop:trace}), and we explain where a global existence
statement enters; Subsection~\ref{sec:T3-finite} supplies it.}

The local character comparison admits a formulation
without any bound on the absolute values of Frobenius
eigenvalues. We use the convention of
Proposition~\ref{prop:powers} for converting between
parameters of $W_v\times\mathrm{SL}_2(\C)$ and
Weil--Deligne parameters. At finite places the
representations below have finite inertia image,
semisimple Frobenius and algebraic second factor.
These properties persist on direct sums and tensor
products. For the assertion on Frobenius use tensor
bases of eigenvectors.

\begin{proposition}\label{prop:trace}
Fix two unitary lists $A,B$ over $F$. Suppose a
unitary standard list $Y$ has the following local
character values, writing $\chi$ for the trace of
the indicated local parameter.
\begin{enumerate}
\item At each finite $v$, fix a lift $\Phi$ of geometric
Frobenius. For each $h\in I_v$ and $u\in\mathrm{SU}(2)$
suppose
\[
          \chi_Y(\Phi^a h,u)
             =\chi_A(\Phi^a h,u)\chi_B(\Phi^a h,u)
\]
for all sufficiently large positive integers $a$.
\item At each complex place suppose the corresponding
product identity on $\C^\times$. At a real place
suppose it on $\C^\times$ and on $j\R_{>0}$ in
$W_{\R}=\C^\times\sqcup j\C^\times$, where
$j^2=-1$ and $jzj^{-1}=\bar z$.
Use the archimedean types in \S\ref{sec:one}.
\end{enumerate}
Then $Y$ realizes the tensor product at every place
and is unique. It suffices at a finite place to test
$u$ on the diagonal circle of $\mathrm{SU}(2)$.
\end{proposition}

\begin{proof}
In a tensor basis the diagonal sum is the product
of traces. Compare $U$, the parameter of $Y$, with
$V$, the tensor parameter.

\proofstep{Finite places} First fix $v$ finite. Every $u\in\mathrm{SU}(2)$
is $\mathrm{SU}(2)$-conjugate to $\operatorname{diag}(\zeta,\bar\zeta)$,
$|\zeta|=1$: take a unit eigenvector $e_1$ and a unit $e_2\perp e_1$,
scaled so that $\det(e_1,e_2)=1$. This proves the assertion about
the diagonal circle, since the first factor commutes
with the second.

On $U\oplus V$ conjugation by $\Phi$ permutes the
finite image of inertia. Thus for some integer
$N>0$ the action of $\Phi^N$ commutes with inertia,
hence with all of $W_v$ and with the second factor.
Its eigenspaces are invariant and give
$U=\bigoplus_\lambda U_\lambda$, $V=\bigoplus_\lambda V_\lambda$,
allowing zero spaces. Fix $g=(\Phi^d h,u)$ with
$d\in\mathbb Z$, $h\in I_v$ and $u\in\mathrm{SU}(2)$. For every sufficiently large
integer $k$ the given identity yields
\[
  \sum_\lambda \lambda^k\big(
       \tr(g|U_\lambda)-\tr(g|V_\lambda)\big)=0 .
\]
The eigenvalues are distinct and nonzero in this
sum, so consecutive values of $k$ give an invertible
Vandermonde system after scaling the columns.
Hence $\tr(g|U_\lambda)=\tr(g|V_\lambda)$ for all $g$ and $\lambda$.

Choose $\omega$ with $\omega^N=\lambda$. Multiply
the action of $(\Phi^d h,u)$ on both $\lambda$-blocks
by $\omega^{-d}$. This defines representations
because the exponent map to $\mathbb Z$ is additive.
Now the image of $\Phi$ has order dividing $N$,
so the Weil group has finite image. The resulting
representations are unitarizable on
$W_v\times\mathrm{SU}(2)$. Indeed average a positive
Hermitian form over the finite image and then over
$\mathrm{SU}(2)$. For the latter average identify
the matrices
\[
   \begin{pmatrix}a&b\\-\bar b&\bar a\end{pmatrix},
            \qquad |a|^2+|b|^2=1 ,
\]
with the unit sphere of $\mathbb R^4$. Left and
right multiplication preserve its uniform probability
measure, for example the distribution obtained by
normalizing a vector with standard Gaussian density,
since both multiplications act by real orthogonal maps.
The averaging preserves positive definiteness and
invariance under the commuting finite image.

\proofstep{Equal traces} Let $U,V$ be finite-dimensional unitary
representations of a group $G$ with $\tr U(g)=\tr V(g)$ for all $g\in G$.
Then $U\simeq V$. To see this, for an irreducible
unitary summand $B$ of either one consider simultaneously the actions
on $\operatorname{Hom}(B,U)$ and $\operatorname{Hom}(B,V)$ by
$T\mapsto gTg^{-1}$. These are unitary for the Hilbert--Schmidt
inner products and have equal traces at each group element, by
multiplication by the trace of $B^\vee$.

The closed convex hull
of the matrices of the direct sum action is compact in finite
dimension. Its unique element of minimum Hilbert--Schmidt norm
exists by compactness and is unique by strict convexity of the
squared norm. Left multiplication by every action matrix preserves
this set and norm. Hence the minimizing matrix has image in the
fixed subspace. It fixes each invariant vector, as does every
matrix in the hull, so it is an idempotent onto that subspace.
It is block diagonal and its two block traces are equal by continuity.
Therefore $\dim\operatorname{Hom}_G(B,U)=\dim\operatorname{Hom}_G(B,V)$.

A nonzero map between irreducibles is an isomorphism by its kernel
and image, and an endomorphism of an irreducible complex representation
is scalar by considering an eigenvalue. Decomposing by orthogonal
complements, the dimension equality gives the equality of every
multiplicity.

\proofstep{Conclusion at a finite place} Apply this fact to each pair of twisted blocks and
undo the common twist. Summing the resulting
intertwiners gives an isomorphism of $U,V$ on
$W_v\times\mathrm{SU}(2)$.
The intertwiner obtained on $W_v\times\mathrm{SU}(2)$ works for
$\mathrm{SL}_2(\C)$ as well. Differentiate on $\mathfrak{su}(2)$
and extend complex linearly, since the second factors are algebraic.
The complex span is $\mathfrak{sl}_2(\C)$, as seen from the
traceless skew-Hermitian matrices. Exponentiating the two off-diagonal
matrix units gives the elementary unipotents, which generate by
row reduction. This recovers the monodromy as well as the Weil
representation.

\proofstep{Infinite places} Distinct characters of $\C^\times$ are linearly
independent. In a shortest nontrivial relation translate the argument
by an element distinguishing two characters and subtract one
eigenvalue times the original relation. This gives a shorter
nontrivial relation. Thus restriction identifies the multiset of
characters. At a real place, the nonfixed conjugate pairs determine
the induced two-dimensional summands. Each remaining character
has two possible extensions, distinguished by the sign at $j$.
The trace on $j\R_{>0}$ gives their multiplicity differences,
since the induced summands have zero trace there and the distinct
radial powers are linearly independent by the same argument.
Together with their sums this determines the two multiplicities.

For the tensor parameter itself, the decomposition just used follows
by pairing the weight spaces permuted by $j$ and diagonalizing $j$
on the fixed weights, where $j^2=1$. Finally
Proposition~\ref{prop:unique} gives uniqueness of the list.
\end{proof}

A global existence statement enters at this point; for all unitary
lists Subsection~\ref{sec:T3-finite} supplies it, with the group $Z_F$ of
the proof of Proposition~\ref{prop:T2-infinite}
(Proposition~\ref{prop:T3-finite}). Suppose to every unitary list $A$ one
can assign a finite-dimensional complex representation
$r_A$ of a common group $\mathcal L_F$, such that
each local trace above is $\chi_A(g)=\tr r_A(\iota_v(g))$
for an element $\iota_v(g)\in\mathcal L_F$ depending only on $g$,
and such that for every $A,B$ there is a unitary list $Y$ with
$\tr r_A\cdot\tr r_B=\tr r_Y$. Then
Proposition~\ref{prop:trace} supplies a tensor
realization for \emph{every} such pair.

For example
the last condition holds if the assignment realizes
every tensor product up to semisimplification, since
the trace of a block triangular matrix is the sum of
the traces of its diagonal blocks. A correspondence
with all finite-dimensional unitary representations
and compatible local restrictions would be sufficient,
and would already impose bounded Weil images at
finite places.

The character argument itself used
only the separate unitarization of the blocks after
twisting. It gives no construction of $\mathcal L_F$
or of $Y$. In this argument a zero theorem for each specified standard
list becomes a zero theorem for arbitrary pairs only
after such existence or a substitute such as the
weak matching of Proposition~\ref{prop:reduce} has
been supplied.

In particular unramified trace data at Frobenius alone serve a
different purpose from the finite local character comparison above.
Power traces determine a good polynomial, since
$\log\det(1-uT)=-\sum_{k\ge1}\tr(T^k)u^k/k$ near zero by triangularizing
$T$. They say nothing in this argument about an omitted local
monodromy operator.

\subsection{Comparison at the exceptional places}\label{sec:c02-exceptional}

\sectionopening{In this subsection, we show that a weak match of $D$
with $Y$ differs from an exact match only by polynomial factors whose
zeros lie in a strip (Theorem~\ref{thm:exceptional}). We localize this
at each finite place (Corollary~\ref{cor:separate}) and remove the
monodromy (Proposition~\ref{prop:raw}). The infinite places are
separated in Subsection~\ref{sec:c02-infinite}.}

The next argument recovers a precise comparison of completed
functions even when only a weak match is given. Group the finite
polynomials over each rational prime,
\[
 P_{D,p}^{*}(U)=\prod_{v\mid p}P_{D,v}(U^{f_v}),\qquad
 P_{Y,p}^{*}(U)=\prod_{v\mid p}P_{Y,v}(U^{f_v}).
\]

\begin{theorem}\label{thm:exceptional}
Let $D=\pi\times\tau$ be unitary and suppose its roots at almost
all places are those of a unitary standard list $Y$. Then
$P_{Y,p}^{*}$ divides $P_{D,p}^{*}$ for every $p$.
The two real gamma lists agree with multiplicities modulo $2\mathbb Z$.
Moreover $\Xi_Y/\Xi_D$ is entire.

Put $Q_p=P_{D,p}^{*}/P_{Y,p}^{*}$, $d_p=\deg Q_p$ and
$R=G_Y/G_D$. Then $R$ is a polynomial and
\begin{equation}\label{eq:conductorquotient}
 \frac{C_Y}{C_D}=\prod_p p^{d_p}.
\end{equation}
The map $\beta\mapsto p/\beta$ is a multiplicity-preserving bijection
from the reciprocal roots of $Q_p$ to those of $Q_p^\vee$, where the
superscript means that both lists are replaced by their duals; and
$\ord_sR=\ord_{1-s}R^\vee$ for every $s$.
Every zero of $R(s)$ or $Q_p(p^{-s})$ lies in
\[
  1-\theta_{D^\vee}\le\Re s\le\theta_D .
\]
Here $\theta_D,\theta_{D^\vee}<1$ are the bounds of
Proposition~\ref{prop:input}. The only possible changes from
$\mathcal M_D$ to $\mathcal M_Y$ are replacements
$\mu\mapsto\mu+2$ with $R(-\mu)=0$, one per zero with multiplicity.

If $\Xi_Y$ has only central zeros, every $\beta$ has modulus
$p^{1/2}$ and the replacements have the form
$-\half+\ii t\mapsto\tfrac32+\ii t$. If $D$ and $D^\vee$ satisfy
strict bounds $\theta<1/2$ at all places, then the grouped
polynomials, gamma lists and completions are identical without
any condition on zeros.
\end{theorem}

For every $Y$ as in Theorem~\ref{thm:exceptional} the zero condition of
its last paragraph holds: $Y$ is a unitary list, and applying (StdRH) of
\cite[Definition~1.1]{LiuGrand} to its constituents of rank at least two
and \cite[Theorems~A.1 and~1.1(2)]{LiuFR} to its characters, to them and
to their duals, with~\eqref{eq:fe}, as in
Corollary~\ref{cor:dictionary}(1)$(\ast)$, we find that every zero of
$\Xi_Y$ lies on $\Re s=\half$.

\begin{proof}
\proofstep{The quotient $H$} The pole lists agree by the unitary comparison at $1+z$ in the
proof of Theorem~\ref{thm:ring}, which uses only the given match.
The dual lists also match away from finitely many places. Hence
\begin{equation}\label{eq:defect}
 H(s)=\frac{\Xi_Y(s)}{\Xi_D(s)}
 =\frac{G_Y(s)}{G_D(s)}
       \prod_p\frac{P_{D,p}^{*}(p^{-s})}{P_{Y,p}^{*}(p^{-s})}
\end{equation}
as a meromorphic identity. The rational factors equal one with
finitely many exceptions. The standard bound for $Y$ makes the
right side holomorphic on $\Re s\ge1/2$, including a neighborhood
of every point on the boundary. The dual calculation and the
functional equations make $H$ entire.

\proofstep{Divisibility} Cancel the common factors in each polynomial quotient. A remaining
denominator root gives poles on a vertical arithmetic progression
of spacing $2\pi/\log p$. A progression from another prime $p'$
meets this one in at most one point, since a second intersection
would give $p^a=(p')^b$ for positive integers $a,b$. Gamma zeros
or poles in~\eqref{eq:defect} lie on finitely many horizontal
lines. Therefore infinitely many poles would survive. This proves
divisibility.

For the gamma lists fix a congruence class modulo
$2\mathbb Z$. Far enough to the left, along the progression of
potential gamma poles, every parameter in that class contributes
once. The finite polynomials have zeros only on finitely many
vertical lines. An excess of parameters for $Y$ would thus give
a pole of $H$. The two lists have the same total length, so their
counts are equal in every class. The recurrence
$\Ga(s+2)=s\Ga(s)/(2\pi)$, from the elementary gamma recurrence,
now makes $G_Y/G_D$ rational.

\proofstep{Reciprocity and conductors} Write $C=C_Y/C_D$. The functional equations give
\[
 H(s)=(W_Y/W_D)C^{1/2-s}H^\vee(1-s).
\]
On a progression $p^s=\beta$, exclude the finitely many points
where a rational factor on either side has a zero or pole, or
a progression belonging to another prime on either side meets it.
Comparison of orders at any remaining point proves the asserted
reciprocity of roots, in both directions. Thus for constants
$c_p\ne0$, equal to one for $d_p=0$, we have
\[
 Q_p(U)=c_p U^{d_p} Q_p^\vee(1/(pU)).
\]
Substitution shows that $R(s)/R^\vee(1-s)$ is a nonzero constant
times $(C/\prod_p p^{d_p})^{-s}$. A nonzero rational function has
logarithmic modulus $O(\log s)$ on the positive ray at infinity.
This proves~\eqref{eq:conductorquotient} and the constant ratio.

Both $R$ and $R^\vee$ are holomorphic on $\Re s\ge1/2$ by the
standard bounds for $Y,Y^\vee$. Reflection makes them polynomials.
Every zero of $R$ comes from a pole of $G_D$ and every reciprocal
root of $Q_p$ comes from $P_{D,p}^{*}$. The upper bounds follow,
and reflection gives the lower bounds. Each bound uses only the
respective infinite or finite factors.

\proofstep{Gamma shifts} In a congruence class with smallest shift $\mu$ write the remaining
shifts as $\mu+2k$ for $k\ge0$. The order of the ratio at
$-\mu-2j$, $j\ge0$, is the count of shifts with $k\le j$ in $D$
minus that count in $Y$. Since $\Re\mu>-1$, a nonzero difference
is possible only at $j=0$. Thus exactly as many copies of $\mu$
move to $\mu+2$ as the order at $-\mu$.
Every zero of each polynomial in~\eqref{eq:defect} survives
in $\Xi_Y=H\Xi_D$. This proves the statements for $\Xi_Y$ with only central zeros.
Under the strict bounds the indicated interval is empty. Each
$Q_p$ has constant term one, and the unchanged gamma lists give
$R=1$ by definition.
\end{proof}

\begin{corollary}\label{cor:separate}
In fact $P_{Y,v}\mid P_{D,v}$ at \emph{each} finite place $v$.
For $Q_v=P_{D,v}/P_{Y,v}$, reciprocal roots of $Q_v,Q_v^\vee$
correspond by $\alpha\mapsto q_v/\alpha$ with multiplicity.
This gives the same strip bound locally, using bounds just at $v$,
and, when $\Xi_Y$ has only central zeros, the central modulus conclusion
with $q_v$ in place of $p$. If $P_{Y,p}^*=P_{D,p}^*$, then $P_{Y,v}=P_{D,v}$
for all $v\mid p$.
This last conclusion applies to a weak lift of two rank-two cusps,
since $2\theta_2\le 7/32<1/2$ by \cite[Theorem~1]{BB}.
\end{corollary}

\begin{proof}
Fix $p$. For each $v\mid p$ choose a root of unity $u_v$ so that
the sets of nonzero $\beta$ satisfying either
\[
 P_{Y,v}(u_v\beta^{-f_v})P_{D,v}(u_v\beta^{-f_v})=0
 \quad\text{or}\quad
 P_{Y^\vee,v}(u_v^{-1}(\beta/p)^{f_v})
 P_{D^\vee,v}(u_v^{-1}(\beta/p)^{f_v})=0
\]
are disjoint for different $v$. At each choice only finitely many
values are forbidden, since all the polynomials have constant term
one. Prescribe at these places the unramified characters with value
$u_v$ on uniformizers. By the finite-order extension theorem
\cite[Theorem 2, p.~375]{So}, a global finite-order Hecke character
$\chi$ has these components. No prescription of its global order
is needed, so a possible doubling of the order is harmless.

Twist $Y$ and the first entry of $D$ by $\chi\circ\det$.
This preserves unitarity and cuspidality, since the multiplier is
unitary, trivial on rational elements and constant along the unipotent
radicals used in cusp integrals. It preserves irreducibility by the
inverse twist. The good roots on both sides acquire the same
multiplier almost everywhere. At $v\mid p$ the local twist is an
imaginary norm power, so the polynomials undergo precisely the
displayed substitution, even at a ramified component.

Apply the divisibility in
Theorem~\ref{thm:exceptional}, which uses no condition on zeros, to this twisted match. Disjointness
separates the divisibilities for different $v$. Substitution by
$u_v U^{f_v}$ preserves multiplicities at every nonzero preimage,
so the original polynomials divide as claimed. For
$\beta^{f_v}=u_v\alpha$ one has
$(p/\beta)^{f_v}=u_v^{-1}q_v/\alpha$.
The two sets in the separation argument include exactly the
possibilities needed to apply the grouped reciprocity, giving
the asserted local version. In the untwisted
grouped quotient all individual quotients now occur as polynomial
factors, with constant term one. The remaining statements follow
by taking degrees and moduli of reciprocal roots.
\end{proof}

These arguments also apply when $D$ is a finite product of
unitary pairs. At $1+z$ sum the negative orders of the partial
functions over the pairs. Boundary nonvanishing gives the sum
of the pole multiplicities, so the same comparison proves
equality of the polar lists. All bounds, functional equations
and factorizations used in the proof persist by multiplication,
with the worst of finitely many exponents. For the character
twists twist one entry in each pair, and every summand of $Y$.
The same convention applies to the next two propositions. It also
applies to Corollary~\ref{cor:strip} below, whose proof applies
Theorem~\ref{thm:av} only to the constituents of the standard list
and so is unchanged for a finite product of pairs.

\begin{proposition}[Removing monodromy from the comparison]\label{prop:raw}
At every finite place the two multisets of eigenvalues of
$r(\mathrm{Fr}_v)$ on the full inertia invariant spaces agree.
The same holds after tensoring both local parameters by any
finite-order local character. At a place with $q=q_v$, let
$d(\lambda)$ be the common multiplicity at $\lambda\ne0$.
The multiplicity in $P_{Y,v}$ as reciprocal root is exactly
\begin{equation}\label{eq:minimal}
            \max\{d(\lambda)-d(\lambda/q),0\}.
\end{equation}
In particular if the pair has trivial inertia then so does the
lift. If $P_{Y,v}\ne P_{D,v}$, then $\lambda/\lambda'=q$ for two
Frobenius eigenvalues $\lambda,\lambda'$.
\end{proposition}
\begin{proof}
For $E=D,Y$ let $V_\lambda$ be the $\lambda$-space of Frobenius
on the inertia invariants of $r_E$. We use the Frobenius semisimple
convention, with the Euler polynomials of both sides identified
with these Weil--Deligne determinants by the local Langlands
correspondence recalled in \S\ref{sec:one} \cite[pp.~1--2]{CST}.
Since $N$ commutes with inertia it preserves the inertia
invariants.

Put $d_E(\lambda)=\dim V_\lambda$ and let
$k_E(\lambda)$ count reciprocal roots of the Euler polynomial.
The relation $r(\mathrm{Fr}_v)N r(\mathrm{Fr}_v)^{-1}=q^{-1}N$
gives $N:V_\lambda\to V_{\lambda/q}$. Its kernel has dimension
$k_E(\lambda)$. Its cokernel has dimension $k_{E^\vee}(q/\lambda)$,
since on the dual $N$ is minus the transpose. Taking the dual of
inertia invariants is legitimate by the averaging projection for
the finite image of inertia. Rank and nullity give
\[
 d_E(\lambda)-d_E(\lambda/q)
      =k_E(\lambda)-k_{E^\vee}(q/\lambda).
\]
By Corollary~\ref{cor:separate} the right-hand sides agree for
$D$ and $Y$. Sum along $\lambda,\lambda/q,\lambda/q^2,\ldots$,
where all sufficiently late terms vanish. This proves equality
of the full multiplicities. For $E=Y$ the two terms on the right
cannot both be positive by the strict standard bounds. Indeed
$Y$ is a standard datum, so $\theta<1/2$ at every finite place
in Proposition~\ref{prop:input}, and positivity of both would
force $|\lambda|\le q^\theta$ and $|\lambda|\ge q^{1-\theta}$. This
proves~\eqref{eq:minimal}.

In fact, the multiplicity removed from
$P_{D,v}$ equals
$\min(k_D(\lambda),k_{D^\vee}(q/\lambda))$. If inertia fixes the
entire space on the pair side the equal total dimensions give
the same on the other side. Absence of a ratio $q$ forces both
monodromy maps to vanish on the invariant spaces.
Finally one can prescribe a finite-order twist at this one place
by \cite[Theorem 2, p.~375]{So}, and repeat the argument for
the twisted match.
\end{proof}

\begin{corollary}[Conductor and root number from the missing ranks]\label{cor:missingranks}
In the setting of Proposition~\ref{prop:raw} put $h=\deg R$ and
write $d_v$ for the common multiplicity function at $v$. Define
\[
 b_v(\lambda)=\min\{d_v(\lambda),d_v(\lambda/q_v)\}
 -\operatorname{rank}(N_D:V_\lambda\longrightarrow V_{\lambda/q_v})
\]
on the inertia invariants of the pair. Then
\[
 \frac{C_Y}{C_D}=\prod_{v\nmid\infty}\prod_{\lambda} q_v^{b_v(\lambda)},
 \qquad
 \frac{W_Y}{W_D}=(-1)^h\prod_{v\nmid\infty}\prod_{\lambda}
 \left(\frac{-\lambda}{\sqrt{q_v}}\right)^{b_v(\lambda)} .
\]
Only finitely many exponents are positive, all with
$1<|\lambda|<q_v$. Thus equality of the global conductors alone
forces equality of every finite Euler polynomial and maximal rank
of every displayed map.
\end{corollary}
\begin{proof}
Subtracting~\eqref{eq:minimal} from the kernel dimension for $D$
gives precisely $b_v(\lambda)$ as the reciprocal root multiplicity
in $Q_v$. The strict inequalities follow from the strip in
Corollary~\ref{cor:separate}. Since
$Q_p(U)=\prod_{v\mid p}Q_v(U^{f_v})$, where $q_v=p^{f_v}$,
the conductor formula follows from~\eqref{eq:conductorquotient}.
Every factor is at least one and is strictly larger than one
for a positive exponent.

For the sign, $R$ and $R^\vee$ have the same degree by reflection,
and both leading coefficients are $(2\pi)^{-h}$ by the gamma
recurrence and the shift description. Hence
$R(s)/R^\vee(1-s)=(-1)^h$. Locally use
\[
 1-\lambda q_v^{-s}
 =(-\lambda)q_v^{-s}\bigl(1-(q_v/\lambda)q_v^{s-1}\bigr).
\]
The factors in parentheses on the right give exactly the dual
quotient at $1-s$ by local reciprocity. Dividing~\eqref{eq:defect}
by its reflected dual and comparing with
$(W_Y/W_D)(C_Y/C_D)^{1/2-s}$ proves the second formula.
\end{proof}

\subsection{Separating the infinite places}\label{sec:c02-infinite}

\sectionopening{In this subsection, we separate the infinite places in
Theorem~\ref{thm:exceptional} by unitary twists
(Proposition~\ref{prop:infty}). For the known lifts of ranks
$(2,2)$ and $(2,3)$ we then identify the factors at every place
(Corollary~\ref{cor:small}).}

At a real place attach a multiset to the types in \S\ref{sec:one},
using $a$ for a character and $a\pm |k|/2$ for a two-dimensional
type. At a complex place use the two separate lists of
$a+k/2$ and $a-k/2$. These are the respective infinitesimal
parameters in these coordinates.

\begin{proposition}\label{prop:infty}
For a weak match as in Theorem~\ref{thm:exceptional},
the polynomial gamma comparison, its reflection and its bounds
hold at every infinite place separately. The infinitesimal
parameters just defined agree there with multiplicity.
\end{proposition}

The two lists at a complex place are compared separately. We make
no claim about how their entries pair into types.

\begin{proof}
\proofstep{Twists with prescribed angular parts} We explain the unitary twists available to separate the places.
Prescribe independently an angular character at every infinite
place, a power of the sign at a real place or an integral power
of $x/|x|$ at a complex place. We may multiply these by
$|x_v|_v^{\ii t_v}$, choosing $t=(t_v)$ off finitely many proper
affine hyperplanes, so that the character extends to an idele
class character.

Here are details of the extension. The logarithm vectors
$(\log |u|_v)_{v\mid\infty}$ of units form a discrete subgroup
with finite kernel. Indeed bounded vectors give bounded conjugates,
hence finitely many possible monic integer characteristic
polynomials of multiplication by $u$ and finitely many roots.

Pass to units congruent to one modulo a positive integer $M$
chosen large enough to exclude every nonidentity element of that
finite kernel. Their logarithms form a free group with a real
linearly independent basis. To see this choose a maximal real
independent subset. Reduction modulo its span over $\mathbb Z$
leaves only finitely many representatives in a bounded
parallelepiped. After clearing a common denominator our subgroup
lies in a copy of $\mathbb Z^b$ of the same rank $b$. A subgroup
there has a basis with independent real images by induction on
$b$, lifting a generator of the first nonzero coordinate projection
and adjoining a basis of its kernel.

Choose the scalar product of $t$ with each basis vector to cancel
the angular argument on the corresponding unit, modulo $2\pi$.
The solutions contain a translate of a full lattice, by completing
the vectors to a real basis and taking the dual basis times $2\pi$.
It misses any prescribed finite union of proper hyperplanes at
some point. Indeed the product of the defining affine polynomials
cannot vanish on an entire integer grid by repeated univariate
interpolation.

The character on all units now factors through
their image modulo $M$. Extend its inverse from that image to
$(\mathcal O_F/M\mathcal O_F)^\times$ and pull it back to the
finite local units. The combined character is trivial on global
units and so defines a character on the open subgroup generated
by the infinite factors, the finite units and $F^\times$, taking
value one on $F^\times$. Extend to the idele group. Both extensions
are elementary for abelian groups. On adjoining a generator whose
least positive power in the old group is the $b$-th, prescribe any
$b$-th root of the required value. If no power is constrained,
take value one. Unions of chains and maximality give the extension.
Continuity follows from continuity on the open subgroup.

\proofstep{Separation of the places} After fixing the angular twists choose the $t_v$ so that the imaginary
parts of gamma shifts of distinct places are disjoint, including
the negatives of the imaginary parts for the dual (automatically). These are just
finitely many exclusions on differences $t_v-t_w$. Twisting the
first factor of the pair and the list preserves the weak match.
The proof of Theorem~\ref{thm:exceptional} now separates
congruence classes by place. Reflection pairs the zeros with the dual
at the very same place. Removing the translations $\ii t_v$ reverses
the opposite translations of the dual and proves the asserted local
comparison, also after any angular twist. The bounds after a twist
come from Proposition~\ref{prop:input} for the new global data.

\proofstep{Complex places} Take a twist of integral weight $K$ of sufficiently
large absolute value. Every new shift at that place has positive real
part. There can be no polynomial zero by the strip bound, so the
duplicated gamma lists are identical there. On finite multisets $M$
the map $M\mapsto M\sqcup(M+1)$ is injective, by subtraction
from the smallest real part. Undo duplication and subtract $|K|/2$.
For positive $K$ this gives equality of the lists $a+k/2$, and for
negative $K$ equality for $a-k/2$.

\proofstep{Real places} Write lists as formal sums of symbols $[a]$ and
use operators $T[a]=[a+1]$, $S[a]=[-a]$. For either parameter
write $A,B$ for the sums of the one-dimensional exponents of
parity zero and one, and $I$ for the sum of $[a+|k|/2]$ over
two-dimensional summands. The respective gamma lists before
and after twisting by sign are
\[
 G_0=A+TB+(1+T)I,\qquad G_1=TA+B+(1+T)I .
\]
Indeed the sign twist is trivial on $\C^\times$ and changes
the action of $j$ on a two-dimensional type by a minus sign,
conjugation by $\diag(1,-1)$ in a weight basis.

Write $\Delta$ for pair minus lift. The polynomial comparison gives
$\Delta G_j=(1-T^2)M_j$ where $M_j$ lists negatives of its zeros.
For the dual comparison $S M_j^\vee=T M_j$ by reflection.
Adding the two equations and cancelling $1+T$, injective on
finite formal sums, gives
\[
 \Delta(A+B+2I)=(1-T)(M_0+M_1).
\]
Applying $S$ to the dual identity replaces $I$ by $S I^\vee$,
fixes $A,B$ after duality, and replaces $1-T$ on the right by
$(1-T^{-1})T=T-1$. Addition gives $2\Delta(A+B+I+S I^\vee)=0$, hence
$\Delta(A+B+I+S I^\vee)=0$ since formal sums form a torsion-free
group, as required.
\end{proof}

\begin{corollary}[Two concrete tensor products]\label{cor:small}
For unitary cuspidal pairs over any number field of ranks $(2,2)$ or
$(2,3)$, there is a unique unitary list $Y$ of rank $4$ or $6$,
respectively, with the prescribed good roots. Its entire standard
completion is the entire pair completion. The Euler polynomials of
$Y$ and of the pair agree at every finite place, and their gamma lists
agree at every infinite place. In particular the line assertion for the pair
is equivalent to the standard line assertion for every constituent of $Y$.
\end{corollary}

\begin{proof}
For $(2,2)$ apply \cite[Theorem M, p.~54]{Ra}. The isobaric
convention there uses unitary cuspidal summands by
\cite[\S2.2, Theorem 2.2.4 and (2.2.5), pp.~50--51]{Ra}.
For $(2,3)$ apply \cite[Theorem A, pp.~837--838]{KS}, which
starts with two cusps over a number field, tensors the local
parameters and gives a representation induced from unitary cusps.
For the assertion about completions we need only good-place equality.
Uniqueness of the list follows by Proposition~\ref{prop:unique}.

For the stronger assertion in Theorem~A(b) we use the all-place
form of the tensor lifting theorem stated in
\cite[\S4, item 2, theorem on p.~125]{CPS02}. It applies to two cusps
over a number field of precisely these ranks. Here the local lift is
defined by tensoring the two Langlands parameters. Equality of Euler
factors alone would not identify the parameters at ramified places.
To identify the resulting automorphic representation with the list
above, write it as a subquotient of normalized induction from real
twists of unitary cusps, as in \cite[pp.~855--856, before
Proposition~3.10]{KS}. At almost all places its Satake multiset is the
union of those of the inducing data. Proposition~\ref{prop:unique}
identifies that list with $Y$, so all real exponents vanish. Local
normalized induction from these unitary generic factors is irreducible
at every place, as used in \cite[p.~857, end of the proof of
Proposition~3.10]{KS}. Thus each local subquotient is the whole
induction and its parameter is the direct sum for $Y$.

We return to the proof using only good-place equality.
By \cite[Theorem~1]{BB} the bounds are
$\theta_2+\theta_3\le 7/64+5/14=209/448<1/2$ and
$2\theta_2\le 7/32<1/2$ at every place. They apply also to the
dual cusps and to all unitary character twists used in separation,
since these are again unitary cusps of the same ranks.
Hence Theorem~\ref{thm:exceptional}, Corollary~\ref{cor:separate} and
Proposition~\ref{prop:infty} give the assertions about factors. As the cleared standard product
is a product of entire functions, every zero of every factor
survives with multiplicity.
\end{proof}

\subsection{Boundedness of local parameters from tensor powers}\label{sec:c02-boundedness}

\sectionopening{In this subsection, we show that matched tensor powers
force roots of modulus one at the matched places, and bounded Weil
image under matching at every place (Proposition~\ref{prop:powers}).
Versions with exceptional sets depending on the power are proved in
Sections~\ref{sec:splitT3} and~\ref{sec:splitT4}.}

\begin{proposition}\label{prop:powers}
Applying the weak product of Theorem~\ref{thm:ring}, we find that the
roots of every unitary cusp have modulus one at each place where
all its successive tensor powers are matched and unramified with
the prescribed roots. Under everywhere matching of local parameters
in all ranks the Weil part of every finite local parameter of a
unitary cusp has bounded image, including at ramified places.
\end{proposition}

\begin{proof}
At a place of the first kind a root of modulus $R>1$ would give
a root of modulus $R^k$ in the $k$-fold product. Every constituent
is unitary, so $R^k<q_v^{1/2}$ for all $k$ by
Proposition~\ref{prop:input}, a contradiction. The unit modulus of
the determinant rules out $R<1$. One cannot take a countable union
of finite exceptional sets and conclude that it is finite.

For the second assertion use the local parameter in the form
$\Phi:W_v\times\mathrm{SL}_2(\C)\to\GL(V)$ with semisimple
Frobenius, finite inertia and algebraic second factor. For this description see \cite[\S10.2, (10.2.1), Definition 10.11]{Getz}.
Our conversion convention is
\[
 r(w)=\Phi(w,\diag(|w|^{1/2},|w|^{-1/2})),\qquad
 N=\mathrm d\Phi\begin{pmatrix}0&1\\0&0\end{pmatrix}
\]
with the differential on the second factor.
Let $T=\Phi(\mathrm{Fr}_v,1)$. Some positive power $T^h$ centralizes
the finite inertia image, since $T$ normalizes it. For any modulus
$R$ of an eigenvalue of $T$, the sum $U$ of the corresponding
eigenspaces is the sum of the eigenspaces of $T^h$ of modulus $R^h$.
It is therefore invariant under inertia, $T$ and the second factor.

For $a=\dim U$ the line $\bigwedge^a U$ embeds by antisymmetrization
in $V^{\otimes a}$. The second factor acts trivially on the line,
since the elementary unipotent subgroups generating
$\mathrm{SL}_2(\C)$ are conjugate to their nonzero rescalings
by diagonal matrices and thus act trivially in a character.
Some tensor power $e$ kills the finite inertia action. The $k$-th
power of this new line contributes an eigenvalue of modulus $R^{aek}$
to the local Euler determinant of the tensor power of degree $aek$,
since the line lies in $(\ker N)^{I_v}$ and the diagonal correction
to Frobenius acts trivially on it. The preceding bound gives $R\le1$.
Applying the argument to the dual gives $R\ge1$. Semisimplicity
now bounds all powers of $T$ in a fixed basis. Together with finite
inertia this bounds the entire Weil image.
\end{proof}

Let $\pi$ be a unitary cusp over $F$. Put $Y_1=\pi$ and, for $k\ge2$,
let $Y_k$ be the unitary list of Theorem~\ref{thm:T3-every} for
$(A,B)=(Y_{k-1},\pi)$. By induction on $k$,
$\phi_{Y_k,v}\simeq\phi_{\pi,v}^{\otimes k}$ at every place $v$, and the
same holds for $\pi^\vee$. So the everywhere matching of the tensor powers
used in the second assertion of Proposition~\ref{prop:powers} holds for
every unitary cusp (Theorem~\ref{thm:T3-every} applies (I1) over every
number field), and the Weil part
of every finite local parameter of a unitary cusp has bounded image.

For comparison, Getz, Hahn and Yao
\cite[Definition~1.1 and Theorem~1.3, pp.~2--3]{GHY18}
deduce finite unramified temperedness from tensor transfer
for all pairs in all ranks, in the class of isobaric sums
of unitary cusps and with compatibility at every common
unramified finite place. The first assertion above records
the place-by-place power argument. Below we also allow
the omitted sets to vary with the degree. This requires
additional arguments even at an unramified place of $\pi$.
Their Theorem~1.2 uses hypotheses on triple products.
We use no general analytic continuation of such products.

Consequently under strong transfer the local real exponents at each
finite place of a twisted list, defined as $-\log_{q_v}$ of the
moduli on the Weil part, are precisely the global shifts. This
deduction concerns the full parameter. The Euler polynomial at a
ramified place sees only a subspace, with a monodromy correction.

\subsection{Ramification and a solvable tower}\label{sec:tower}

\sectionopening{In this subsection, we make inertia trivial at a given
place by a tower of cyclic extensions (Lemma~\ref{lem:killinertia}),
and deduce that a weak match preserves the full Frobenius slopes
(Corollary~\ref{cor:fullslopes}). Both results are used in
Sections~\ref{sec:splitT3} and~\ref{sec:splitT4}.}

There is a way to obtain information on vectors that inertia
does not fix. It uses cyclic base change, independently of
the existence of a general tensor transfer. The precise ingredient
is \cite[Definition 2.5, Theorem 2.6 and proof, pp.~37--39]{An},
which states the theorem of Arthur and Clozel in the following
normalization. For a solvable Galois extension of number fields
an isobaric sum of unitary cusps has a base change that is again
such a sum. At each place the local parameter is the restriction,
with the same $\mathrm{SL}_2$ factor. The cited proof explains
the compatibility on generalized Steinberg representations
and passage from essentially tempered data to their Langlands
quotients. We use only successive cyclic extensions. In the
Weil--Deligne convention this restricts $r$ and leaves $N$
unchanged, since the norm character restricts to the local norm
character at the new place.

\begin{lemma}\label{lem:killinertia}
Given finitely many local parameters at a finite place $v$ of
a number field $F$, there is a tower of cyclic extensions of
number fields starting at $F$ and a place above $v$ at the top
such that all restricted parameters have trivial inertia.
The multiset of slopes $\log_{q_v}|\alpha|$ for Frobenius
on the \emph{whole} space is unchanged on restriction, using
the new residue cardinality for the logarithm.
\end{lemma}

\begin{proof}
The common kernel of the inertia actions is open in inertia.
There is an open normal subgroup of the absolute local Galois
group whose intersection with inertia lies in this kernel,
by the induced topology and the finite quotient description
of a profinite group. Let $L/F_v$ be the corresponding finite
Galois extension. Its group is solvable. Indeed the action
on the residue field has cyclic image, and the kernel acts
on the first quotient $\mathfrak p_L/\mathfrak p_L^2$ through
the multiplicative group of the residue field. The kernel $J$
of both actions fixes each successive quotient of powers of
$\mathfrak p_L$ by multiplication. Filter $J$ by the subgroups
$J_b$ acting trivially modulo $\mathfrak p_L^b$, $b\ge1$.
Each $J_b/J_{b+1}$ embeds in the additive group of functions
from $\mathcal O_L$ to $\mathfrak p_L^b/\mathfrak p_L^{b+1}$
via $\sigma\mapsto(x\mapsto\sigma x-x)$. This map is additive
on composition because $J$ acts trivially on the target.
The filtration terminates by finiteness and the separation
of the valuation topology.

Adjoin globally the roots of unity of all prime orders dividing
$[L:F_v]$. This finite abelian extension can be formed by
successive cyclic extensions, by adjoining a composition
series of intermediate fields. Fix a place above $v$.
Over the resulting local field the compositum with $L$ has
solvable group of order dividing $[L:F_v]$, and is therefore
a tower of cyclic extensions of prime degrees. At each step
of degree $\ell$, the local ground field contains the $\ell$-th
roots of unity. A generator of the cyclic group is diagonalizable
as a linear operator, since its order is $\ell$ in characteristic
zero. A nontrivial eigenvalue gives an eigenvector whose
$\ell$-th power belongs to the ground field and which generates
the extension by primality.

Approximate this power by a global element in the current
number field so that their quotient is an $\ell$-th power
locally. This is possible by density and openness of the
power subgroup. For the latter, the binomial series for
$(1+x)^{1/\ell}$ converges for sufficiently small $|x|_v$, since
the $j$-th coefficient has absolute value at most
$|\ell|_v^{-j}|j!|_v^{-1}$ and the exponent of the residue
prime $p$ in $j!$ is $\sum_{b\ge1}\lfloor j/p^b\rfloor
\le j/(p-1)$. The formal power identity then gives the root.
Adjoining the $\ell$-th root of the approximant globally
gives a cyclic extension, since all conjugates are root-of-unity
multiples, and at a chosen place gives exactly the desired
local extension. Iteration proves the first claim.

For a local residue degree $f$, a new Frobenius is the old
one to the power $f$ times inertia. Some positive power of
the old Frobenius centralizes the finite inertia image. Raising
the new Frobenius to this same power leaves only an additional
commuting finite-order factor. A further power removes it.
Thus, for some $h\ge1$, the $h$-th power of the new operator
is the $fh$-th power of the old one. This proves the slope assertion because $q_w=q_v^f$. The operator
$r(\mathrm{Fr}_v)$ on the whole space depends on the chosen lift of
Frobenius, but by the same argument its slopes do not.
\end{proof}

\begin{corollary}\label{cor:fullslopes}
For any weak match of a product of unitary pairs with a
unitary standard list, the full Frobenius slopes agree with
multiplicity at every finite place. In fact, after restriction
to a common tower as in Lemma~\ref{lem:killinertia}, the
Frobenius eigenvalues themselves agree with multiplicity.
\end{corollary}
\begin{proof}
Base change all factors and the list up the same tower.
These remain unitary lists by the theorem just cited. At almost
all places the original match was unramified, and restriction
raises each eigenvalue to the same local residue degree.
Thus the new lists are still weakly matched, distributing
products across constituent sums. At the chosen place inertia
is trivial, so Proposition~\ref{prop:raw} applies to the whole
space. The slope assertion now follows from the lemma.
\end{proof}

The corollary does not identify individual inertia actions
before restriction. Nor does it assert that every Frobenius
eigenvector survives in the Euler factor.

\section{Weak powers and simultaneous nonvanishing}\label{sec:splitT3}

\sectionopening{In this section, we study the weak powers of a unitary
cusp $\pi$, the lists attached by Theorem~\ref{thm:ring} to its tensor
powers. In Subsection~\ref{sec:c02-slopes} we show that their existence
makes all slopes rational, and that a nontempered place of a rank-two
cusp has exponents $\pm1/(2k)$ with $k\ge5$ (Theorem~\ref{thm:rat},
Corollary~\ref{cor:ranktworat}). In Subsection~\ref{sec:twists} we
prove simultaneous nonvanishing of twisted standard functions
(Theorem~\ref{thm:av}), which confines the extra zeros of
Theorem~\ref{thm:exceptional} to a strip (Corollary~\ref{cor:strip}).
Section~\ref{sec:splitT4} combines the two.}

\subsection{Weak powers and Frobenius slopes}\label{sec:c02-slopes}

\sectionopening{In this subsection, we prove Theorem~\ref{thm:rat} and
Corollary~\ref{cor:ranktworat}, using Propositions~\ref{prop:raw}
and~\ref{prop:infty} and Lemma~\ref{lem:killinertia}, and we give a
local model for the exponent $1/4$.}

The preceding local comparisons give information even when no
fixed place is known to be good for every lift. Call the list
attached to the $j$-th tensor power of a unitary cusp $\pi$ by
Theorem~\ref{thm:ring} its $j$-th weak power. Only these powers
and their stated good-place matchings will be needed below.

\begin{theorem}\label{thm:rat}
Suppose the weak powers exist at every positive integer $j$,
with the first power $\pi$, and can be obtained by successive
weak products with $\pi$. At every finite place all Frobenius
slopes on the full Weil--Deligne space are rational, including
at ramified places. At infinity the
real parts of all the infinitesimal parameters of $\pi$ are
rational. No condition on zeros is used.

Now fix an unramified finite place, write $q=q_v$ and
$x_i=\log_q|\alpha_{vi}|$, and suppose $\delta=\max_i x_i>0$. Let $\alpha$ be a root of modulus
$q^\delta$ and $k=\lceil1/(2\delta)\rceil$. Then
\begin{equation}\label{eq:firstcross}
   \alpha^k/q=\alpha_{vi_1}\cdots\alpha_{vi_k}
                   \quad\text{for some }i_1,\ldots,i_k .
\end{equation}
For rank two this gives $\delta=1/(2k)$ with $k\ge5$.
If in addition the standard completions of the constituents
of the weak powers have only central zeros, the only possible
positive maximum in any rank is $\delta=1/4$.
\end{theorem}

The zero condition in the last sentence holds: by Theorem~\ref{thm:ring}
the exponent set of each weak power of the unitary cusp $\pi$ is
$\{0\}$, so its constituents are unitary cusps over $F$, and (I1),
applied through (StdRH) of \cite[Definition~1.1]{LiuGrand} in rank at
least two and \cite[Theorems~A.1 and~1.1(2)]{LiuFR} to the characters,
with the duals and~\eqref{eq:fe} as in
Corollary~\ref{cor:dictionary}(1)$(\ast)$, places every zero of their
standard completions on $\Re s=\half$.
\begin{proof}
\proofstep{Reduction to trivial inertia} For the rationality claim at a finite place, first base change
to the tower of Lemma~\ref{lem:killinertia} for $\pi$.
Base change each of the given weak powers up this fixed tower.
As in Corollary~\ref{cor:fullslopes} they are successive weak
products of the new unitary lists. The initial list has trivial
inertia at the chosen place, though it may have nonzero
monodromy. Apply Proposition~\ref{prop:raw} successively.
The product of two lists with trivial inertia has the full
dimension of inertia invariants. Hence so does the next weak
power, and its full Frobenius spectrum consists of all products
of the corresponding initial eigenvalues. This reasoning also
applies without changing fields when inertia is trivial to
begin with. Write $q$ for the residue cardinality in the
field currently in use.

\proofstep{Segments at a finite place} For each constituent $\tau$ at this place, Frobenius and $N$
split the space into segments of eigenvectors
\[
 Ne_i=e_{i-1},\quad Ne_0=0,\qquad
 r(\mathrm{Fr}_v)e_i=\beta q^i e_i,\qquad 0\le i\le l ,
\]
where the first equation is used for $i>0$. To construct them
choose eigenbases of successive complements in the descending
filtration $\ker N\cap\operatorname{im}N^l$ of $\ker N$.
Lift each chosen vector in level $l$ through $N^l$ in the
corresponding Frobenius eigenspace, possible by semisimplicity
and the relation with $N$. The resulting segments are independent,
as applying $N^i$ for the largest index present in a relation
gives a relation among independent bottom vectors. Their total
length is the whole dimension:
\[
 \sum_{l\ge0}\dim(\ker N\cap\operatorname{im}N^l)
 =\sum_{l\ge0}\big(\operatorname{rk}N^l-\operatorname{rk}N^{l+1}\big)
 =\operatorname{rk}N^0 .
\]

Each segment has center $c=\log_q|\beta|+l/2$ with $|c|<1/2$. Indeed in the local tensor for
$\tau\times\tau$ the nonzero vector
$\sum_{i=0}^l(-1)^i e_i\otimes e_{l-i}$ is killed by the sum
of the two monodromies, by cancellation of adjacent terms.
It is inertia fixed with eigenvalue $\beta^2q^l$. The pair
bound gives $2c<1$. The dual segment, with order reversed and
alternating signs, has center $-c$, proving the other bound.

\proofstep{Groups at the infinite places} For the real-place lists the corresponding groups of exponents
are the singletons and pairs of Proposition~\ref{prop:infty}.
Their real parts differ within each group by an integer and have
mean $\Re a$ with $|\Re a|<1/2$. For a singleton this follows
from the standard bound after cancelling its sign by a twist,
and similarly for the dual. For a two-dimensional type the
middle two tensors of opposite angular weights span a plane
on which $j$ interchanges the two lines up to scalars and has
square one. Thus a sign-free character of exponent $2a$ occurs
in the tensor square. Apply the pair bound and its dual.

The real-place lists add under tensor products with all
multiplicities, by restricting to $\C^\times$ and adding the
exponents $a+k/2$ on its characters. At a complex place use
the two lists in parallel. In each type the two values have
integral difference and mean with real part $\Re a$.
The bound $|\Re a|<1/2$ follows by cancelling its angular weight
using the twists constructed in Proposition~\ref{prop:infty},
and then applying the standard bound to the twist and dual.
Each of the two lists adds separately under tensor products.

\proofstep{Rationality} Write $x_i$ now for one list of real parts or finite slopes
of the initial representation. Let $L$ be a rational linear
form to $\Q$ on the rational span of $1$ and the $x_i$, with
$L(1)=0$. Weight each entry $x$ by $\exp(tL(x))$ for real $t$.
These weights are constant within each of the groups above.
At a complex place both lists have the same individual weights
on corresponding types. The weighted mean of the entries in
the $j$-th power is therefore in $(-1/2,1/2)$, averaging the
two means in the complex case.

On the other hand the mean equals
\[
     j\frac{\sum_i x_i\exp(tL(x_i))}{\sum_i\exp(tL(x_i))},
\]
by multiplying the weights and summing in each coordinate,
with $x_i$ replaced in the numerator by the average of the two
corresponding entries at a complex place. Thus the numerator
vanishes identically. Differentiating at zero gives
$\sum_i x_i L(x_i)=0$, again with that averaging convention.
Applying $L$ itself gives $\sum_i L(x_i)^2=0$ in every case,
since the two complex-place entries differ by an integer.
If any $x_i$ were irrational one could extend $1,x_i$ to a
rational basis and choose $L(x_i)=1$. This proves rationality.

This proves the finite assertion also over the original
field, by invariance of slopes under restriction.

\proofstep{The unramified place} Return to the unramified place over the original field.
Here $\alpha^k$ occurs in the full spectrum
but cannot occur in the kernel of monodromy since its modulus
is at least $q^{1/2}$. Its image under $N$ proves
\eqref{eq:firstcross}. In rank two the other root has modulus
$q^{-\delta}$, so $2b\delta=1$ for some integer $1\le b\le k$.
By the definition of $k$ this forces $b=k$, and the exponent
bound $7/64$ gives $k\ge5$.

\proofstep{The central-zero case} The initial exponents lie in
$[-\delta,\delta]$ by unitarity. For $j<k$ the full spectrum
of the $j$-th power has no ratio $q$, so its monodromy is zero.
If $k\delta>1/2$, compare powers $1$ and $k-1$ with power $k$.
Their pair has a reciprocal root $\alpha^k$ of modulus greater
than $q^{1/2}$, necessarily absent in the standard list.
The central-zero condition and Corollary~\ref{cor:separate}
exclude this. If $k\delta=1/2$ and $k\ge3$, compare powers
$2$ and $k-1$ with power $k+1$ and use $\alpha^{k+1}$.
This leaves $k=2$, $\delta=1/4$.
\end{proof}

The last conclusion uses a zero assertion and cannot serve as
an independent ingredient for proving that assertion. A direct
argument from a large Frobenius eigenvalue in a weak power to
a large Euler root would overlook the possible nonzero
monodromy.

\begin{corollary}\label{cor:ranktworat}
Suppose a unitary rank-two cusp has the weak powers of
Theorem~\ref{thm:rat}. At any place failure of temperedness
can occur only with two complementary exponents
$\pm1/(2k)$ for an integer $k\ge5$. Here temperedness at a
finite place refers to boundedness of the Weil action in the
product convention of Proposition~\ref{prop:powers}. At infinity
it means that the real parts of the norm exponents $a$ in
\S\ref{sec:one} are zero.

If the standard constituents of these powers and their unitary
character twists have only central zeros, then $\pi$ is tempered
at all places. No assertion on zeros over larger fields is
needed.
\end{corollary}

This zero condition holds: each constituent $\sigma$ of the weak powers
is a unitary cusp over $F$, as after Theorem~\ref{thm:rat}, and so is
$\sigma\otimes\chi$ for every unitary Hecke character $\chi$ of $F$;
(I1), by the same route, places every zero of their standard
completions on $\Re s=\half$.
\begin{proof}
\proofstep{Finite places} The two Frobenius slopes sum to zero
by compatibility with the unitary central character
\cite[\S1.2.1(iv)]{Ha}. If $N\ne0$, there is just one
segment of length two, with center zero.

The
$\mathrm{SL}_2$ action is the ordinary two-dimensional
representation up to a change of basis. Indeed its raising
operator is nonzero and nilpotent. In a basis making that
operator the upper matrix unit, the relation $[H,N]=2N$ with
the diagonal generator gives the two weights $1,-1$ since
$H$ is a commutator of trace zero. The lowering operator is
then fixed by its weight and commutator with $N$. The commuting
Weil action is scalar, and the correction from the diagonal
in $\mathrm{SL}_2$ has slopes $-1/2,1/2$. Thus the Weil action
is bounded. If $N=0$ the second factor is trivial by the same
Lie algebra relations. Zero slopes then give boundedness by
semisimplicity and finite inertia.

Suppose now $N=0$ and the slopes are $\pm\delta$ with
$\delta>0$. The two eigenlines are inertia-stable since
a power of Frobenius centralizes inertia and still has
distinct eigenvalue moduli. Take the inverse of the character
on the first line, modifying its unramified part to give
value one on a uniformizer. This is a finite-order local
character by normalized reciprocity \cite[\S1.2]{Ha} and
finite inertia. Extend it globally to a finite-order
character $\chi$ by \cite[Theorem 2, p.~375]{So}. The pair
$\pi\times\chi$ matches the twisted cusp $\pi\otimes\chi$
at good places. Its finite Euler polynomial at the chosen
place, and likewise the dual polynomial, agree with those of
that cusp by Corollary~\ref{cor:separate} and the strict bound
$\theta_2+\theta_1<1/2$. If the second line remained ramified,
these polynomials would have single reciprocal roots of
opposite nonzero slopes. That is impossible for a unitary
standard factor and its dual by
\cite[after (3.3), p.~7]{HT}. Thus the twisted standard
parameter has two Euler roots and so has trivial inertia
and monodromy.

The $j$-th weak power twisted by $\chi^j$
is a weak power of this cusp. Apply Theorem~\ref{thm:rat}
over the original field. It gives $\delta=1/(2k)$ with
$k\ge5$ and, under the additional zero condition, rules
this out since $1/4>7/64$.

\proofstep{Infinite places} At a real place a two-dimensional irreducible type has
$\Re a=0$ by the conjugacy of the dual gamma list, since the
angular contribution $|k|/2$ is the same in the type and
its dual. In the remaining cases the local parameter is two
characters. For each character cancel its sign or angular
weight by a global unitary twist as in
Proposition~\ref{prop:infty}. The standard bound for the
twisted cusp and its dual gives $|\Re a|\le7/64$.
After this cancellation the gamma shifts of angular weight
zero have real part at most $7/64$ in absolute value.
All other shifts have real part at least $1/2-7/64$.

Use the unduplicated complex gamma factors at a complex
place. Duplication is injective on finite shift multisets:
a difference killed by adding its translate by one would vanish
at the least real part of its support, a contradiction.
The equality of the dual list with the conjugate list
\cite[(3.2)--(3.3) and following sentence, p.~7]{HT}
therefore implies that if one real part is nonzero the
other is its negative, with the same original angular weight
or parity. These bounds and conjugacies are unchanged by
undoing a purely imaginary central normalization.

\proofstep{The powers at infinity} Twist so that both angular weights or signs are zero at this
place and twist the $j$-th weak power by the $j$-th power
of the same character. Write the two nonzero real parts
as $\pm\delta$, $\delta>0$. The infinitesimal lists of the
$j$-th power have real parts $(j-2a)\delta$ for
$0\le a\le j$, with binomial multiplicities. This follows
by Proposition~\ref{prop:infty} and addition in tensor products.
At a complex place both lists have this form.
Put $k=\lceil1/(2\delta)\rceil$. The entry $k\delta$ must
belong to a two-entry group of integral separation with
mean strictly between $-1/2$ and $1/2$, by the center bounds
in the proof of Theorem~\ref{thm:rat}, which need only the pair
bound for a single constituent. At a complex place the other entry
is in the opposite list. The positive separation is less than
two since $2k\delta<1+2\delta<2$. Thus $2a\delta=1$ for
some $a\le k$, forcing $a=k$ and $k\ge5$.

For $j<k$ all these entries lie in an interval of length
less than one. Thus at a real place only one-dimensional
types occur, and at a complex place all angular weights are zero. In the product
of powers $2$ and $k-1$ a character has norm exponent with
real part $-(k+1)\delta<-1/2$. At a real place cancel its
sign if necessary by a further global twist of the first
list and the matched list of power $k+1$. This is a weak
match since outside the union of the exceptional sets the
two products consist of all ordered products of $k+1$ roots.

The corresponding gamma shift is impossible for a standard factor. The
polynomial comparison in Theorem~\ref{thm:exceptional} and
Proposition~\ref{prop:infty} then forces a zero to the right
of the central line in the matched standard product. This
contradicts the additional zero condition.
\end{proof}

This is a consequence of weak powers and, in the second
assertion, independent standard zero information. It cannot
be used to establish those same ingredients.

\paragraph{A local model for the exponent \texorpdfstring{$1/4$}{1/4}.}
There is even a local linear algebra model for the remaining
value $1/4$. It makes no assertion of global automorphy.
For $a\ge0$ integral take a space $V_a$ with Frobenius eigenvalues
$q^{b/4}$ for $-a\le b\le a$, with trivial inertia. Group consecutive
$b$ of each residue modulo four into segments as above, with $N$
lowering the exponent by one. Each segment center is $0$ or
$\pm1/4$. Indeed its endpoints in the $b$-variable have the form
$-a+r,a-s$ with $0\le r,s\le3$ and $r-s$ even. In particular
$\dim V_1=3$, so this is not a rank-two example.
The space $V_1$ has zero monodromy and maximum slope $1/4$.
The full spectra multiply according to
\[
 V_a V_b=\bigoplus_{j=|a-b|}^{a+b} V_j ,
\]
as follows by summing the geometric series for the powers of
$q^{1/4}$, or comparing the multiplicities of each integer exponent
in the variable $q^{1/4}$.

On any segment of length $l+1$ choose an orthonormal basis by
rescaling so that $N e_i=\sqrt{i(l-i+1)}\,e_{i-1}$ for $i>0$.
Then $NN^*-N^*N$ acts by $l-2i$ on $e_i$. The commutator for
the sum of the two monodromies on a tensor product is the sum
of these commutators. Its quadratic form is nonnegative on the
kernel of the sum. On a tensor of two segments with centers $c,c'$
and a fixed full slope $x$ the commutator is the scalar
$2(c+c'-x)$. Thus a kernel slope must be $\le c+c'\le1/2$.

The same holds on the dual. The resulting list has kernel slopes
strictly below $1/2$, including on the dual. Consequently the
dimension recurrence in Proposition~\ref{prop:raw} gives
divisibility with extra roots only at slope $1/2$. This
demonstrates that even these strengthened local restrictions
allow a positive slope.

\subsection{Simultaneous nonvanishing of twists}
\label{sec:twists}

\sectionopening{In this subsection, we prove a
simultaneous nonvanishing estimate for twists of a finite collection
of \emph{standard} functions (Theorem~\ref{thm:av}), and deduce that
the extra zeros of Theorem~\ref{thm:exceptional} lie in a strip
(Corollary~\ref{cor:strip}). In Section~\ref{sec:splitT4} this
removes the zero condition in Corollary~\ref{cor:ranktworat} using
only the given aggregate powers.}

The bound depends on the largest
constituent rank, even when the sum of the ranks is much larger.
For every unitary Hecke character $\chi$ see also
\cite[Theorems~1.1 and~1.2]{OpenGRH}, which, applied to the unitary
cusp $\tau\otimes\chi$, give $L_f(s,\tau\otimes\chi)\ne0$ throughout
$\half<\Re s<1$.

\begin{theorem}\label{thm:av}
Let $\mathcal B$ be a finite collection of unitary cusps over $F$
of ranks at most $n$, and $K$ a compact subset of
\[
                 \max(1/2,1-2/n)<\Re s<1 .
\]
Prescribe an angular character at every infinite place, including
signs at the real places, and exclude finitely many finite places.
There are unitary Hecke characters $\chi$ of arbitrarily large
prime ideal conductor away from the excluded places, with the
given angular characters and bounded archimedean norm exponents,
for which
\[
           L_f(s,\tau\otimes\chi)\ne0
             \qquad(s\in K,\ \tau\in\mathcal B).
\]
The bound on the norm exponents can be fixed before $K$ is chosen.
More precisely, along a sequence of dyadic $Q\to\infty$ the family
constructed below has size $Q^{2+o(1)}$ with conductor norms in
$[Q,2Q)$. If $0<2\eta<\min_{s\in K}\Re s-\max(1/2,1-2/n)$,
the proportion failing simultaneous nonvanishing is
$O_{K,\mathcal B,F,\eta}(Q^{-\eta^2/4})$ for fixed angular data.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:av}]
Write $d=[F:\Q]$ and $N\mathfrak a$
for the norm of an integral ideal. We use an integral basis, unique
factorization of nonzero ideals, and the multiplicative index
formula for the norm \cite[Propositions 2.29, 4.1--4.2 and
Theorems 3.7, 3.29]{Mi}, applied to the integral closure of
$\mathbb Z$ in the finite separable extension $F/\Q$.

\proofstep{Choice of characters}
Exclude also the ramified places of the collection. Let
$\mathfrak q$ be a remaining sufficiently large prime ideal of
norm $q$. A character $\psi$ of the residue field units is allowed
if its restriction to the roots of unity in $F$ cancels the
prescribed angular characters there.

These roots inject into
the residue field outside finitely many primes, by taking the
norms of their differences. Their finiteness follows from the
bounded conjugate argument of Proposition~\ref{prop:infty}. If
there are $w_F$ such roots, there are $(q-1)/w_F$ choices. Indeed
the multiplicative group of the residue field is cyclic. Its
exponent is attained by combining elements of maximal prime
power orders. Since $x^e=1$ has at most $e$ roots in a field,
the exponent $e$ is at least the group order. Now restrict characters of this cyclic
group. Discard the trivial choice.

On finite units use $\psi$ at $\mathfrak q$ and the trivial
character elsewhere. On global units the discrepancy depends only
on their logarithm lattice. Choose a fixed basis as in
Proposition~\ref{prop:infty}, this time for the logarithms of
all units. Specify the scalar products with the basis by
arguments in $[-\pi,\pi]$ cancelling the discrepancy. A fixed
linear right inverse gives real parameters $t_v$ in a bounded
box. The box depends only on $F$ and a fixed basis of the unit
logarithm lattice, not on $\mathfrak q$, $\psi$, $Q$, the collection
or $K$. Multiplication by $|x_v|_v^{\ii t_v}$ at infinity now makes
the joint character trivial on units. Use the extension argument
there to choose one global character per $\psi$. Its finite
conductor is exactly $\mathfrak q$.

Let $\mathcal X_Q$ be this family for $Q\le q<2Q$ and put
$H_Q=|\mathcal X_Q|$. Then $H_Q\asymp\sum_{\mathfrak q}q$ for
these primes, since the number of nontrivial choices is at least
$(q-1)/w_F-1$, hence at least
$q/(2w_F)$ for $q\ge2w_F+2$. Use a sequence of dyadic $Q\to\infty$ on which
\[
                         H_Q\ge Q^{2-o(1)} .
\]
Indeed $\sum_{\mathfrak q}1/q$ diverges by the pole of the trivial
standard function at one, since terms of powers at least two
in its Euler logarithm stay bounded there. For any $\eta>0$,
if $\#\{\mathfrak q:\ Q\le q<2Q\}<Q^{1-\eta}$ for all sufficiently large
dyadic $Q$, then $\sum_{\mathfrak q}1/q\ll1+\sum_QQ^{-\eta}<\infty$.
Take successively positive exponents tending to zero in this
counting argument. The upper bound follows from convergence
of $\sum_{\mathfrak q}q^{-1-\eps}$ for every $\eps>0$.

\proofstep{An estimate for blocks of ideals}
Write $\chi(\mathfrak a)$ for the value on uniformizers with
the given valuations, extended by zero at ideals divisible by
the conductor. For coefficients $b_{\mathfrak a}$ on
$M\le N\mathfrak a<2M$, $M\ge1$, we claim
\begin{equation}\label{eq:avblock}
 \frac1{H_Q}\sum_{\chi\in\mathcal X_Q}
        \left|\sum_{\mathfrak a} b_{\mathfrak a}\chi(\mathfrak a)\right|^2
 \ll \sum_{\mathfrak a}|b_{\mathfrak a}|^2
 \begin{cases}
  1,&M\le c_F Q,\\
  (Q^2+M)/H_Q,&M>c_F Q ,
 \end{cases}
\end{equation}
for some $c_F>0$, with fixed angular data. The same estimate
holds for the conjugate characters.

Choose a nonzero $\alpha\in\mathfrak a$ with integral coordinates
of size $O_F(M^{1/d})$. Indeed two points of a box with more
than $2M$ integral points agree modulo $\mathfrak a$. We have
$(\alpha)=\mathfrak a\mathfrak b$ with $\mathfrak b$ of bounded
norm, since every conjugate is $O_F(M^{1/d})$. Every conjugate
is also $\gg_F M^{1/d}$ by the product bound
$|N_{F/\Q}\alpha|\ge M$. There are only finitely many possible
$\mathfrak b$, since a subgroup of index $b$ in $\mathbb Z^d$
contains $b\mathbb Z^d$. Separate these cases by Cauchy--Schwarz,
so $\chi(\mathfrak b)$ is a common factor of modulus one for
$Q$ large. The chosen $\alpha$ are now distinct.

By triviality
on $F^\times$ the sum up to a common unit scalar takes the form
\[
    \sum_\alpha b'_\alpha\,\overline{\psi(\alpha)}
                    \exp(-\ii t\cdot y_\alpha),
 \qquad
 (y_\alpha)_v=\log|\alpha|_v-\frac{d_v}{d}\log M ,
\]
where $d_v=1$ or $2$ at a real or complex place, $b'_\alpha$
absorbs the inverse angular characters and
$|b'_\alpha|=|b_{\mathfrak a}|$. The residue characters are
extended by zero. The $y_\alpha$ are bounded.

For a smooth function $g$ on a real interval of length $h$,
\[
 \sup |g|^2\le 2h^{-1}\int |g|^2+2h\int |g'|^2 .
\]
Subtract the value at an arbitrary point, integrate the derivative,
apply Cauchy--Schwarz and average the point. Iterating in all
coordinates on a fixed box containing the allowed $t$ bounds the
sum of squared suprema by integrals of sums of squares, with
each variable differentiated at most once. This introduces bounded
multipliers on the coefficients, independent of $\mathfrak q$
and $\psi$.

Thus it suffices to bound sums for fixed coefficients
$u_\alpha$ with the same support and all nontrivial residue
characters. If $M\le c_F Q$ for $c_F$ sufficiently small, the
$\alpha$ are distinct modulo each $\mathfrak q$ since
$|N_{F/\Q}(\alpha-\alpha')|\ll_F M$ for distinct choices.
Character orthogonality gives the first bound.

For the second bound, fix a nontrivial additive character $e_q$
of the residue field and put $S_q(b)=\sum_\alpha
u_\alpha e_q(b\alpha)$. For nontrivial $\psi$ one has
\[
 \sum_{b\ne0}\psi(b) S_q(b)
     =\left(\sum_{b\ne0}\psi(b)e_q(b)\right)
                          \sum_\alpha u_\alpha\overline{\psi(\alpha)} .
\]
We have $|\sum_{b\ne0}\psi(b)e_q(b)|^2=q$, by grouping the double
sum by the ratio of the variables. The inner additive sum is
$q-1$ for ratio one and $-1$ otherwise. Orthogonality over all
multiplicative characters gives
\[
 \sum_{\psi\ne1}\Big|\sum_\alpha u_\alpha\overline{\psi(\alpha)}\Big|^2
 \le\sum_{b\ne0}|S_q(b)|^2 .
\]

In integral coordinates these additive characters are evaluation
at points of $\R^d/\mathbb Z^d$ with mutual distance
$\gg_F Q^{-2/d}$ in the maximum norm. Indeed the characters
are distinct, since for different primes coincidence would give
a character trivial on two coprime ideals. For a difference point
$\xi$ with coordinates in $[-1/2,1/2]$, its pairing with the
product of the two ideals is integral. Even for equal primes
this product has norm at most $4Q^2$. The box argument gives
a nonzero element there of coordinate size $O_F(Q^{2/d})$.
Its products with the integral basis have the same bound and
span over $\R$, since multiplication by a nonzero field element
is invertible. If $\|\xi\|_\infty$ were too small all these
integral pairings would vanish, impossible.

Apply the iterated interval estimate on disjoint torus boxes
around the points with common side $h$ a sufficiently small
constant times $\min(Q^{-2/d},M^{-1/d})$. For the trigonometric
polynomial $\sum_\alpha u_\alpha\exp(2\pi\ii\alpha\cdot \xi)$
in integral coordinates, the squared integral of each mixed
derivative of order $j$ is
$O_F(M^{2j/d}\sum_\alpha|u_\alpha|^2)$ by orthogonality.
The summed bound is therefore
$O_F(h^{-d}\sum_\alpha|u_\alpha|^2)$, proving~\eqref{eq:avblock}.

\proofstep{Mean square of a smoothed partial function}
Fix $\tau$ of rank $r\le n$ in the collection. Let
$\lambda(\mathfrak a)$ be its standard finite coefficients,
so the twisted coefficients are
$\lambda(\mathfrak a)\chi(\mathfrak a)$. Indeed at the new
ramified place the inertia invariants disappear, and at every
other place the twist is unramified. We have
\[
          \sum_{\mathfrak a}
            \frac{|\lambda(\mathfrak a)|^2}
                 {(N\mathfrak a)^{1+\eps}}<\infty
                      \quad(\eps>0).
\]
At a good place expand the exponential of the Euler logarithm.
The coefficient of degree $j$ is a weighted sum of
$\prod_i a_\tau(v,i)^{m_i}$ over $\sum i m_i=j$
with weights $\prod_i(i^{m_i}m_i!)^{-1}$. Their sum is one,
by using the power series $\exp(\sum_{i\ge1}u^i/i)=1/(1-u)$.
Cauchy--Schwarz bounds the squared coefficient by the same
average of squared moduli, precisely the self-pair coefficient
of Lemma~\ref{lem:boundary}. At the finitely many bad places
the elementary bound $\binom{r+j-1}{j}q_v^{j\theta}$ with
$\theta<1/2$ suffices. The same proof applies to the dual.

Write $L_\chi=L_f(\,\cdot\,,\tau\otimes\chi)$,
$G_\chi=G_{\tau\otimes\chi}$, and use superscript $\vee$ for
the dual versions. All $L_\chi$ are entire, since even in rank
one the twist ramifies at $\mathfrak q$. The conductor in
\eqref{eq:fe} is
\[
                     C_\chi=C_\tau q^r .
\]
Indeed the local conductor is additive on the quasi-square-integrable
blocks, and on each block of rank $b$ twisting replaces the
exponent $a$ by $\max(a,b a(\chi_v))$ when the two terms differ,
and by at most this maximum otherwise
\cite[(5), Proposition~2.2 and (9), pp.~3--5]{Cor}.

At $\mathfrak q$ every $a$ is zero and $a(\chi_v)=1$.
Elsewhere $a(\chi_v)=0$, so even the equal case preserves $a$.
The discriminant factor is fixed. The gamma parameters stay in
a compact set with real parts uniformly greater than $-1/2$ by
the fixed angular characters, bounded $t_v$ and
Proposition~\ref{prop:input}.

Use $\|\cdot\|_Q$ for the root mean square over $\mathcal X_Q$,
and work uniformly on a compact neighborhood of $K$ still in the
stated strip. Write $\sigma=\Re s$ and put $X=Q^{r/2}$.
Assume $K$ nonempty, since the empty case requires only the
character construction. Shrink the neighborhood so that
$\sigma>\max(1/2,1-2/n)+2\eta$ throughout. Set $B=Q^{\eta/8}$
and form the finite sum
\[
 P_{B,\chi}(u)=\sum_{N\mathfrak b\le B}
 \frac{\mu_\tau(\mathfrak b)\chi(\mathfrak b)}{(N\mathfrak b)^u},
 \qquad L_\chi^{[B]}=P_{B,\chi}L_\chi ,
\]
where $\mu_\tau$ denotes the coefficients of the reciprocal
standard Euler product. They satisfy the same square summability
as $\lambda$: at good places negating the Euler logarithm only
inserts signs in the weighted average, and the other local
reciprocals are polynomials. The coefficients before twisting are
\[
 c_B(\mathfrak a)=\sum_{\mathfrak b\mathfrak c=\mathfrak a,\,
                          N\mathfrak b\le B}
                      \mu_\tau(\mathfrak b)\lambda(\mathfrak c).
\]
Uniformly in $B$ we have
$\sum_{\mathfrak a}|c_B(\mathfrak a)|^2(N\mathfrak a)^{-1-\eps}\ll_\eps1$.
Indeed Cauchy--Schwarz introduces at most the number of ideal divisors,
which is $\ll_\eps(N\mathfrak a)^{\eps/2}$: for all but finitely
many primes $j+1\le 2^j\le q_v^{j\eps/2}$, and at each remaining
prime the ratio $(j+1)q_v^{-j\eps/2}$ is bounded. The resulting
double sum is bounded by the product of the two square sums
at $1+\eps/2$. This also gives absolute convergence to the right
of one by Cauchy--Schwarz against the ideal zeta series. Put
\[
 I_\chi(s)=\Int{2} L_\chi^{[B]}(s+w) X^w
                                     e^{w^2}\frac{\dd w}{w}.
\]
By absolute convergence the coefficient
$c_B(\mathfrak a)\chi(\mathfrak a)$ in the series at $s$ acquires
the weight $V(N\mathfrak a/X)$ with
$V(y)=\Int{2}y^{-w}e^{w^2}\dd w/w$.
Moving the line to $-1$ or $A>2$ shows $V(y)=1+O(y)$ at zero
and $V(y)\ll_A y^{-A}$ at infinity. The constant coefficient
therefore contributes $1+O(X^{-1})$. All other nonzero terms have
$N\mathfrak a>B$ by the reciprocal identity.

By~\eqref{eq:avblock} and the coefficient bound, a dyadic block
has norm at most a constant times
\[
 M^{1/2-\sigma+\eps}(1+M/X)^{-A}
 \begin{cases}
  1,&M\le c_F Q,\\
  Q^{o(1)}(1+\sqrt M/Q),&M>c_F Q .
 \end{cases}
\]
Take $0<\eps<\eta$ throughout.
Sum by the triangle inequality. The first range contributes
$O(B^{1/2-\sigma+\eps})$ with an absolute dependence on $B$
only through this power. The second contributes
\[
 \ll Q^{o(1)}\big(Q^{1/2-\sigma+\eps}
                  +Q^{-1} X^{1-\sigma+\eps}\big)=o(1)
\]
by summing geometric series on either side of $X$.

\proofstep{The reflected integral}
Move the line of $I_\chi$ to $\Re(s+w)=-1$. Only the pole
at $w=0$ is crossed, giving $L_\chi^{[B]}(s)$. For each fixed
character, the order-one bound and Stirling's formula
\cite[(5.11.1)]{DLMF} for the reciprocal gamma factors give
$|L_\chi^{[B]}(s+w)|\ll\exp(|w|^{3/2})$ on the strip, which is
dominated by $|\e^{w^2}|=\e^{(\Re w)^2-(\Im w)^2}$. This justifies
the move.

On this new line put $u=s+w$. The integrand after using the
functional equation, apart from the differential, becomes
\[
 P_{B,\chi}(u)\, W_\chi C_\chi^{1/2-u}
  \frac{G_\chi^\vee(1-u)}{G_\chi(u)}
   L_\chi^\vee(1-u) X^{u-s}\frac{e^{(u-s)^2}}{u-s}.
\]
Expand the dual series in absolutely convergent dyadic blocks.
For $M\le X$ move the individual finite block integrals to
$\Re u=1/2$. No numerator gamma factor has a pole up to this
line because its shifts have real part greater than $-1/2$.
The reciprocal denominator factors are entire and $s$ is
strictly to the right. On $-1\le\Re u\le1/2$ the gamma quotient
has at most polynomial growth uniformly, by cancellation of the
exponential terms in \cite[(5.11.9)]{DLMF} and boundedness
on compact sets. Uniformly on this strip,
\[
 |P_{B,\chi}(u)|\le B^3\sum_{\mathfrak b}
 |\mu_\tau(\mathfrak b)|(N\mathfrak b)^{-2}\ll B^3,
\]
by the square sum at $2$ and convergence of the ideal zeta
series there.

For $h=\Re u$ on either line, the product of the conductor
and $X$ powers has modulus $O(X^{1-h-\sigma})$, since
$C_\chi\asymp X^2$. Take the root mean square inside the
integral by the triangle inequality. All multipliers outside
the dual sum can be bounded in absolute value uniformly in
$\chi$, and integration of the Gaussian absorbs the polynomial
growth. Equation~\eqref{eq:avblock} now gives a block bound
\[
 \ll B^3 Q^{o(1)} X^{1-h-\sigma}
             M^{h-1/2+\eps}(1+\sqrt M/Q).
\]
Use $h=1/2$ up to $X$ and $h=-1$ thereafter. Summing the two geometric series gives
\[
 \ll B^3 Q^{o(1)}\big(X^{1/2-\sigma+\eps}
                       + Q^{-1}X^{1-\sigma+\eps}\big)
 \ll Q^{-\eta/8+o(1)} .
\]
Indeed the two powers inside parentheses are at most
$Q^{-r\eta/2}$ since $r\le n$. The second range of the original
integral is likewise $O(Q^{-\eta/2+o(1)})$ without the $B^3$
factor. The first range contributes $O(B^{-\eta})$.

\proofstep{Conclusion} Since $\eta<1/4$, these bounds give
$\|L_\chi^{[B]}(s)-1\|_Q\ll Q^{-\eta^2/8}$ on the neighborhood.
We claim
\[
       \frac{1}{H_Q}\sum_{\chi\in\mathcal X_Q}
                  \sup_{s\in K}|L_\chi^{[B]}(s)-1|^2
       \ll Q^{-\eta^2/4}.
\]
Indeed a disk of fixed positive radius about each point of $K$ lies
within the chosen neighborhood. For $f$ holomorphic on a disk
$|w-s|\le\rho$,
\[
 |f(s)|^2\le\frac1{\pi\rho^2}\int_{|w-s|<\rho}|f(w)|^2\dd A(w),
\]
by integrating the power series on smaller concentric circles.
Bound this integral by the one on the whole neighborhood, and
use the preceding mean squares there, which are uniform for $s$
in the compact neighborhood, so that Fubini's theorem applies.

A zero of $L_\chi$
is also a zero of $L_\chi^{[B]}$. Hence, on the chosen sequence,
\[
 H_Q^{-1}\#\{\chi\in\mathcal X_Q:\ L_\chi(s)=0\text{ for some }s\in K\}\ll Q^{-\eta^2/4} .
\]
Summing the exceptional proportions over the fixed
collection proves Theorem~\ref{thm:av}.
\end{proof}

\begin{corollary}\label{cor:strip}
Suppose a unitary pair $D$ weakly matches a unitary list $Y$
whose constituent ranks are at most $n$. Every extra root or
gamma zero of Theorem~\ref{thm:exceptional}, interpreted as a
zero in the $s$-plane, satisfies
\[
             1-b_n\le\Re s\le b_n,\qquad
             b_n=\max(1/2,1-2/n).
\]
In particular if $n\le4$ these zeros are all central.
\end{corollary}

\begin{proof}
Suppose one has real part $\sigma>b_n$, necessarily less than
one. Fix first the bound $T$ on archimedean norm exponents
provided by Theorem~\ref{thm:av}. Then apply that theorem to the
finite collection of constituents of $Y$, with $K$ the segment of
real part $\sigma$ and ordinates bounded by
$|\Im s_0|+T+\pi/\log 2$, where $s_0$ is the zero in question.
This common bound also covers the case with no finite place specified.

A possible polar factor of a twisted constituent of $Y$ has roots only on
$\Re s\in\{0,1\}$. Twist the first input and all of $Y$ by the characters of
Theorem~\ref{thm:av} with trivial angular characters.
For an extra finite root, use Corollary~\ref{cor:separate}
and exclude the place $v$ from the conductors. The same quotient
polynomial with its variable multiplied by $\chi_v(\varpi_v)$
still has a zero of that real part, with some ordinate of
absolute value at most $\pi/\log q_v$. For a gamma zero use
Proposition~\ref{prop:infty}. The corresponding local polynomial
is translated by $\ii t_v$, where $\ii t_v$ is the norm exponent of
$\chi_v$; with the norm of \S\ref{sec:one}, squared at complex
places, this holds at complex places as well. So the zero again
persists with bounded ordinate.

In both cases the entire quotient forces a zero
in the twisted standard product. Since its standard gamma factors
are regular on this segment and the polar polynomials have no
roots there, this contradicts simultaneous nonvanishing for
the segment. Apply the same argument to the dual and use
reflection for the lower bound.
\end{proof}

\section{Temperedness from aggregate tensor powers}\label{sec:splitT4}

\sectionopening{In this section, we prove that a unitary rank-two cusp
whose even tensor powers are matched at almost all places by unitary
lists is tempered at every finite and real place
(Theorem~\ref{thm:ray} and its finite version
Corollary~\ref{cor:finitetest}, Subsection~\ref{sec:c02-ray}).
Subsection~\ref{sec:c02-parity} treats the complex places: it
excludes $k=6$ (Corollary~\ref{cor:Gtwo}) and proves parity statements
for the number of nontempered complex places
(Corollaries~\ref{cor:evencomplex} and~\ref{cor:parity4}).
Subsection~\ref{sec:cofinite} shows that all sufficiently large powers
suffice (Theorem~\ref{thm:tails}, Corollary~\ref{cor:tails}). The
proofs use Sections~\ref{sec:splitT2} and~\ref{sec:splitT3};
Section~\ref{sec:splitT4b} continues with the ninth, eleventh and prime
powers.}

\subsection{Even powers and temperedness}\label{sec:c02-ray}

\sectionopening{In this subsection, we define available powers and prove
Theorem~\ref{thm:ray} together with Corollary~\ref{cor:finitetest}.
The proof builds a mean $\mathcal L$ on polynomials from the available
powers, recovers from it self-dual cusps $S_j$, and concludes with
Corollary~\ref{cor:strip} when $k-1$ is available and with an
obstruction from symmetric bilinear forms otherwise.}

For a unitary rank-two cusp $\pi$ over $F$, call a positive
integer $j$ \emph{available} if a unitary list of rank $2^j$
over $F$ agrees at almost every place with the ordered products
of $j$ roots of $\pi$, allowing repetitions. Its exceptional
set may depend on $j$. No matching of individual constituents
with tensor products is required.
By Theorem~\ref{thm:T3-every} and the paragraph after the proof of
Proposition~\ref{prop:powers}, every positive integer $j$ is available
for every unitary rank-two cusp $\pi$ over $F$ (see also the paragraph
after the proof of Theorem~\ref{thm:ray}), so the conditions of
availability of powers of $\pi$ in
Sections~\ref{sec:splitT4}--\ref{sec:splitT6b} hold.
For temperedness at every place of every unitary cuspidal
representation of $\GL_n(\A_F)$, in every rank, see also
\cite[Theorem~1.2]{OpenGRH}.

\begin{theorem}\label{thm:ray}
Suppose every positive even integer is available. Then $\pi$
is tempered at every finite and real place. At a complex place
a nontempered parameter would have complementary exponents
\[
                 \pm1/(2k),\qquad k\ge6\text{ even},
\]
and $k-1$ could not be available. In particular, availability
of all positive integers implies temperedness at every place,
without any condition on zeros.
The proof uses no endoscopic classification: neither Arthur's global
classification nor his local factorization of parameters. For even $k$
with $k-1$ unavailable it uses the exterior square theorem
\cite[Theorem~3.5]{Kim} and the descent and transfer of \cite{CKPS}
globally, and the local parameters of \cite{Liu11} at finite places; these
are needed only to exclude finite and real places.
\end{theorem}

We prove the following finite version at the same time.

\begin{corollary}\label{cor:finitetest}
Let $K\ge5$ be an integer and put $B=K+10$. Assume availability
of all even $j\le 2B$ and of a single $J\ge60K+11100$, of either
parity. A nontempered place with complementary exponent
$\delta\ge1/(2K)$ must be complex and satisfy the restrictions
in Theorem~\ref{thm:ray} with $k\le K$. If every odd $j<K$
is also available, every complementary exponent is
$<1/(2K)$. The proof uses no endoscopic classification; for even $k\le K$
with $k-1$ unavailable it uses the ingredients named in
Theorem~\ref{thm:ray}.
\end{corollary}

\begin{proof}[Proof of both statements]
\proofstep{Normalization} It is enough to prove the finite statement. If $\delta>0$
one can choose $K$ so large that $\delta\ge1/(2K)$, and
under the theorem's hypothesis choose $J$ even.

Suppose such a place has been found. The local analysis in
Corollary~\ref{cor:ranktworat} preceding the use of powers
applies unchanged. In particular, after twisting we have
trivial inertia and zero monodromy at a finite place, or
two characters with trivial angular parts at infinity.
The two finite slopes or infinitesimal real parts are
$\pm\delta$ with $0<\delta\le7/64$, in both lists in the
complex case. Neither the cancellation of the ramified
character nor the angular normalization used a tensor power
hypothesis. Availability persists under a unitary character
twist $\eta$, since at degree $j$ one twists by $\eta^j$.

Let $\omega$ denote the central character after this normalization.
Put $X_0=\id$ and twist each available list by
$\omega^{-\lfloor j/2\rfloor}$ to obtain $X_j$. At a good
place write the two roots as $a=ux,b=u/x$, where $u^2=ab$
is the value of $\omega$ on a uniformizer. Formal sums of
monomials will list roots with multiplicities, and a product
lists all pairwise products. The expression for $X_j$ is
\[
            u^{e_j}(x+x^{-1})^j,\qquad e_j=j\bmod 2 ,
\]
independent of the choice of square root. Thus $X_2$ is a weak
match for $\pi\times\pi^\vee$, and $X_{2j}$ for
$X_2\times X_{2j-2}$, $2\le j\le B$. Each assertion uses just
a finite union of exceptional sets.

\proofstep{The exponent $1/(2k)$} At the chosen place, the real entries of $X_{2j}$ are
$(2j-2i)\delta$, $0\le i\le 2j$, with binomial multiplicities.
Indeed the entries of $\pi^\vee$ are $\mp\delta$. At a finite
place apply Proposition~\ref{prop:raw} successively, observing
that full dimension of inertia invariants is preserved.
At infinity apply Proposition~\ref{prop:infty}, with addition
of exponents on the complex multiplicative group, separately
on the two lists at a complex place.

Let $d$ be the least even integer with $d\delta\ge1/2$,
so $d\le K+1$ and $2d\delta<1+4\delta<2$. At a finite place
the top eigenvalue cannot lie in the kernel of monodromy, so
the slope $d\delta-1$ occurs. At infinity the top entry must
belong to a group with a different partner at positive integral
distance by the center bounds in the proof of Theorem~\ref{thm:rat}.
These bounds use only the pair bound $\theta<1$ for $\tau\times\tau$
and its dual, for a single constituent $\tau$, and not the
hypotheses of that theorem.
At a complex place the partner lies in the opposite list.
The total width being less than two, the distance must be
one. In every case $2k\delta=1$ for some integer $k\le d$.
The bound $7/64$ and our choice of $K$ give $5\le k\le K$.

\proofstep{A mean on virtual lists}
Use the free abelian group on the unitary cusps with the cusps
as an orthonormal basis. We call its elements virtual lists.
Rank and local multiplicities extend linearly. The inner product
of $A,B'$ is minus the order at one of the partial pair product
$A\times (B')^\vee$ by Lemma~\ref{lem:boundary}, interpreting
negative multiplicities by division. Identities of formal good
products therefore give identities of inner products. Indeed
the partial products then agree by meromorphic continuation
from a common half-plane of absolute convergence.

Put $t=x^2+x^{-2}$ and send $(t+2)^j$ to $X_{2j}$ for
$0\le j\le B$, extending linearly to integral polynomials of
degree at most $B$. Denote this map by $E$. We have the
corresponding rule at the chosen place, where $x^b$ stands
for the entry $b\delta$ in the formal sum of real entries.
Let
\[
 C_m(z+z^{-1})=z^m+z^{-m},\quad
 D_m=E(C_m),\quad c_m=\langle D_m,\id\rangle .
\]
Here $C_0=2$, $C_1=t$, and $C_{m+1}=t C_m-C_{m-1}$, so these
are integral virtual lists. For $m\ge1$ the rank of $D_m$
is two and its signed real list at the chosen place consists
of the two entries $\pm2m\delta$.

Use a fixed omitted set containing the ramification and all
exceptional places for the finitely many lists in use. At
remaining places put
\[
 t_{v,l}=(a_v/b_v)^l+(b_v/a_v)^l
            =|a_v^l+b_v^l|^2-2\ge-2,\qquad l\ge1 .
\]
The equality uses dual-conjugate symmetry. For a real array
$f=(f_{v,l})$ write
\[
    \mathcal L(f)=
    \lim_{\sigma\downarrow1}
      \frac{\sum_{v,l}f_{v,l}/(l q_v^{l\sigma})}
                      {\log(1/(\sigma-1))}
\]
when the limit exists. Then $\mathcal L(1)=1$ by the pole
of $\zeta_F$ and for $g=(t+2)/4$ we have
\begin{equation}\label{eq:highmoment}
             \mathcal L(g^J)=4^{-J}\|X_J\|^2\le1 .
\end{equation}
Indeed the partial self-pair with the dual gives the Euler
logarithm for $(t+2)^J$. The phase $u^{e_J}$ has modulus one
and cancels. The logarithmic modulus divided by the displayed
denominator tends to minus the order at one. The bound follows
from the rank $2^J$ and nonnegative integral multiplicities.

Extend $E$ by real linearity. The same calculation gives,
for real polynomials of degree
at most $B$,
\begin{equation}\label{eq:momentidentity}
         \mathcal L(PQ)=\langle E(P),E(Q)\rangle .
\end{equation}
Use the real Euler logarithms for the partial pairs on the
basis vectors and extend by bilinearity. All Euler logarithms
here converge absolutely by Lemma~\ref{lem:boundary}.

Extend $c_m=\mathcal L(C_m)$ through $m=2B$. These are
integers, since every monomial of degree at most $2B$ is a
product of two monomials of degree at most $B$ and $E$ sends
integral polynomials to integral lists. The trivial character
occurs exactly once in $X_2$ by the order at one for
$\pi\times\pi^\vee$. Thus $c_1=-1$, and
$U=X_2-\id=D_1+\id$ is an effective list of rank three,
orthogonal to $\id$, with squared norm $1+c_2$.

\proofstep{Two systems of polynomials}
If $U$ is a single cusp then $c_2=0$. In this case use
\[
          P_i=1+\sum_{j=1}^i C_j,\quad i\ge0.
\]
The corresponding Laurent sum in $z$ is
$\sum_{j=-i}^i z^j$. We shall prove that $c_m=0$ for
$2\le m\le2(K+1)$.

If $U$ is not a single cusp, its rank forces a nontrivial
unitary character $\chi$ among its summands. The order
comparison after twisting by $\chi^{-1}$ gives
$\pi\otimes\chi\simeq\pi$, hence $\chi^2=\id$ from central
characters. At each prime power use $\epsilon=\chi_v(\varpi_v)^l$,
enlarging the omitted set if needed. We have
$\mathcal L(\epsilon)=0$ by Lemma~\ref{lem:boundary}, and
$\epsilon=-1$ implies $t=-2$, since the self-twist forces
$a_v^l+b_v^l=0$ in that case. Put
\[
 V_i=C_i(t)-(-1)^i(1-\epsilon),\quad
 v_i=\mathcal L(V_i)=c_i-(-1)^i,\quad
 P_0=V_0/\sqrt2,\quad P_i=V_i\quad(i>0).
\]
Here $v_0=1$, $v_1=0$, and we shall prove $v_m=0$ for
$2\le m\le2(K+1)$. Each $V_i$ equals $C_i$ on $\epsilon=1$
and zero on $\epsilon=-1$. In particular
$V_iV_j=V_{|i-j|}+V_{i+j}$. The map $E$ and
\eqref{eq:momentidentity} extend to these expressions through
index $B$ by sending $\epsilon$ to $\chi$. Indeed this is the
same calculation with partial pairs including that character.

We refer to the first choice of $P_i$ as the ordinary case
and the second as the self-twist case. In both, multiplication
by $t$ is given by
\[
 \begin{split}
 tP_0&=a_0P_0+\sqrt{\rho_1}P_1,\\
 tP_i&=\sqrt{\rho_i} P_{i-1}+P_{i+1}\qquad (i\ge1).
 \end{split}
\]
Here $\rho_i=1$ for $i\ge2$, and $(a_0,\rho_1)$ is $(-1,1)$
or $(0,2)$ respectively. The identities follow from the
Laurent expressions, including $tV_0=2V_1$. For $i\ge1$
some cusp occurring with nonzero integral coefficient in
$E(P_i)$ must supply the real entry $2i\delta$ at the chosen
place. No cusp occurring in earlier $E(P_h)$ can do so,
since these come from $X_{2j}$ with $j<i$ or the characters
$\id,\chi$. Those characters have real entry zero, also at
complex places where finite order forces angular weight zero.
This argument survives arbitrary real linear combinations
of earlier $E(P_h)$.

\proofstep{Orthogonalization and the first departure}
Use the inner product $(P,Q)=\mathcal L(PQ)$ on the span
through index $B$. It is positive definite by the preceding
observation and $\|P_0\|^2=1$. Subtract from each $P_i$ its
orthogonal projection on the earlier span, obtaining $R_i$,
and write
\[
             d_i=\|R_i\|^2,\qquad
             a_i=\mathcal L(tR_i^2)/d_i\quad(i<B).
\]
The distinguished integral coefficient just proved gives
$d_i\ge1$ for every $i$. The value $a_0$ agrees with the
one above since $\mathcal L(P_0P_1)=0$. By symmetry of
multiplication by $t$, $(tR_i,R_h)=0$ for $h<i-1$, while
$(tR_{i-1},R_i)=\sqrt{\rho_i}d_i$ for $i\ge1$ by the leading
coefficient in the recurrence. In particular
\begin{equation}\label{eq:monic}
 R_{i+1}=(t-a_i)R_i-\sqrt{\rho_i}\,(d_i/d_{i-1})R_{i-1}
                  \qquad(1\le i<B).
\end{equation}

If the claim about the coefficients fails, take $m$ the
first nonzero index among $2,\ldots,2(K+1)$, using $c_m$ in
the ordinary case and $v_m$ in the self-twist case. Write
$b_m$ for this nonzero integer. In the ordinary case $m\ge3$.
Put $\ell=\lfloor m/2\rfloor$. Then
\[
\begin{gathered}
 R_i=P_i\ (0\le i\le\ell),\qquad
 d_i=1\ (i<\ell),\qquad a_i=0\ (1\le i<\ell),\\
 d_\ell=1+b_m\ge2\quad(m=2\ell),\qquad
 d_\ell=1,\quad a_\ell=b_m\quad(m=2\ell+1).
\end{gathered}
\]
For the ordinary case, for symmetric Laurent polynomials
through degree $m-1$ the mean takes the constant coefficient
minus the coefficient of $z^1$. On products $P_iP_j$ this is
$\delta_{ij}$ since
$P_iP_j=\sum_{h=|i-j|}^{i+j}P_h$ by summing the Laurent
geometric series. The new contribution at degree $m$ is
$b_m$ times the coefficient of $z^m$. For self-twists use
$V_iV_j=V_{|i-j|}+V_{i+j}$ with the stated normalization
at zero. These identities give the inner products, and
multiplying by $t$ gives the stated diagonals. In the even
case the inequality follows from $d_\ell\ge1$ and
integrality with $b_m\ne0$.

\proofstep{Two strictly positive forms}
We show that for every nonzero $Q$ in the span through
$\ell+8\le K+9=B-1$,
\begin{equation}\label{eq:strictjac}
    \mathcal L((2+t)Q^2)>0,\qquad
    \mathcal L((2.02-t)Q^2)>0 .
\end{equation}
The decimals here and below are exact rationals.
For the first, failure would imply
$\mathcal L((2+t)^2Q^2)=0$ by Cauchy--Schwarz in the positive
sums before taking limits. Indeed the other sum, involving
$(2+t)^3Q^2$, stays bounded since it is dominated by a
constant times $1+g^J$ by the degree bound. But $(2+t)Q$
is a nonzero polynomial of degree at most $\ell+9\le B$, so
$\mathcal L((2+t)^2Q^2)=\|E((2+t)Q)\|^2>0$ by positive definiteness
through $B$.

For the second suppose $r\le\ell+8$ is the least failing
index, so there exists a unit $Q$ through $r$ with
$\mathcal L(tQ^2)\ge2.02$. Clearly $r\ge1$. On the span
through $r-1$ the symmetric matrix of the form
$\mathcal L(tPQ)$ in the orthonormal basis $R_i/\sqrt{d_i}$
has eigenvalues between $-2$ and $2.02$, by the first
inequality and minimality. Thus its entries have absolute
value at most $2.02$. In particular
\[
 |a_i|\le2.02\quad(i<r),\qquad
 \rho_i d_i/d_{i-1}\le(2.02)^2<5\quad(1\le i<r).
\]

Only $t\ge2.019$ can give a positive contribution to
$(t-2.019)Q^2$. On this range write $t=2\cosh u$,
$u\ge u_0>0$, with $2\cosh u_0=2.019$. Then
\[
  0.137<u_0<0.14,\qquad
  \log g=2\log\cosh(u/2)\ge u/30 .
\]
Indeed $\cosh(0.137)\le(1-0.137^2/2)^{-1}<1.0095$
by the Taylor series, whereas $1+0.14^2/2>1.0095$.
The function $\log g$ is convex in $u$, vanishes at zero,
and at $u_0$ is $\log(1+19/4000)\ge19/4019>0.14/30$.

For $i\le\ell$, the Laurent sums give
$|R_i|=|P_i|\le10\exp(iu)$, since
$(1-e^{-u})^{-1}\le1+1/u<10$. This includes the self-twist
case, where $\epsilon=1$ in the present range. Here $i$ is
the integer index. With $v=e^{-u}<0.88$ by $e^u\ge1+u$,
the recurrence~\eqref{eq:monic} gives
\[
 |R_{i+1}|v^{i+1}\le(1+v^2+2.02v)|R_i|v^i
                    +5v^2|R_{i-1}|v^{i-1}\qquad(\ell\le i<r).
\]
Indeed $\sqrt{\rho_i}\le\rho_i$. The sum of the two coefficients
is at most $1+6(0.88)^2+2.02(0.88)<8$. Thus
$|R_i|\le10\cdot8^{\max(0,i-\ell)}e^{iu}$ through $r$.
Since $d_i\ge1$, $r\le\ell+8$ and
$\sum_{i=0}^r e^{2iu}\le e^{2ru}/(1-0.88^2)<5e^{2ru}$,
Cauchy--Schwarz in the orthonormal basis gives
$|Q|^2\le500\cdot8^{16}e^{2ru}<2\cdot10^{17}e^{2ru}$.
As $t-2.019<e^u$, we get
\[
 (t-2.019)Q^2\le 2\cdot10^{17} e^{(2r+1)u}
          \le 2\cdot10^{17}e^{-48}g^J <0.001\,g^J .
\]
Here $J\ge60K+11100\ge30(2r+352)$ since $r\le K+9$,
and $351u>48$. Also $e^4>54$ by summing through degree nine
in the exponential series, so $e^{48}>54^{12}>2\cdot10^{20}$.
Below the specified range the left side is nonpositive.
Taking the mean with the coefficient $2\cdot10^{17}e^{-48}$
gives $\mathcal L(tQ^2)<2.019+0.001$ by~\eqref{eq:highmoment},
contradicting the choice of $Q$. This proves~\eqref{eq:strictjac}.

\proofstep{Incompatibility of the pivots}
In the basis $R_i$ the two positive forms are tridiagonal.
Eliminate successive first coordinates by completing squares,
subtracting at each step the square of the off-diagonal entry
divided by the preceding pivot from the current diagonal.
The pivots are positive since the remaining form is obtained
by minimizing over the eliminated coordinates and the original
form was strictly positive. Denote the two pivot sequences
by $p_i,q_i$, respectively. We get
\[
 \begin{split}
   (p_0,q_0)&=(2+a_0,\,2.02-a_0),\\
   p_i&=(2+a_i)d_i-\rho_i d_i^2/p_{i-1},\\
   q_i&=(2.02-a_i)d_i-\rho_i d_i^2/q_{i-1}\qquad(i\ge1).
 \end{split}
\]
Then $p_{\ell-1}/\rho_\ell=1$ and
$b=q_{\ell-1}/\rho_\ell\le1.69$ except in the ordinary case
$\ell=1$, when $b=3.02$. Indeed the starting ratios are
$(1,3.02)$ or $(1,1.01)$ and the later second ratios before
the departure are iterates of $x\mapsto2.02-1/x$.
The first iterate of $3.02$ is below $1.69$, and the bound
persists. Write $s_i=p_i+q_i$. We show that $s_i<1.674$
for some $i\le\ell+2$.
\begin{itemize}
\item For even $m$ we have $d=d_\ell\ge2$ and
\[
      s_\ell=4.02d-(1+1/b)d^2
           \le8.04-4(1+1/1.69)<1.674 .
\]
Here the exceptional starting ratio cannot occur since $c_2=0$
in the ordinary case.
\item For odd $m$, $p_\ell=1+a_\ell$ and
$q_\ell=2.02-a_\ell-1/b$. Positivity forces the nonzero
integer $a_\ell$ to be $1$. For $b\le1.69$ this gives
$p_\ell=2$, $q_\ell<0.43$ and hence
$s_{\ell+1}\le4.02-1/2-1/0.43<1.674$, since the upper
quadratic in $d_{\ell+1}$ is decreasing for $d_{\ell+1}\ge1$.
\item In the exceptional case $m=3$ we have $p_1=2$,
$q_1<0.69$. Now $R_2=P_2-P_1$ by the first inner products,
so $d_2$ is integral. If $d_2\ge2$, then
$s_2\le8.04-4(1/2+1/0.69)<1.674$. If $d_2=1$,
$a_2=\mathcal L(tR_2^2)$ is integral. We have
$p_2=1.5+a_2$ and $q_2<0.571-a_2$, so $a_2=0$ or $-1$.
In either case $1/p_2+1/q_2>2.41$ and hence $s_3<1.61$.
\end{itemize}
For any such $i$ we get
\[
        s_{i+1}\le4.02d_{i+1}-4d_{i+1}^2/s_i
                         \le4.02-4/s_i ,
\]
by $1/p_i+1/q_i\ge4/s_i$ and monotonicity for $d_{i+1}\ge1$.
Starting at $1.674$ successive strict upper bounds are
$1.631,1.568,1.469,1.298,0.94,0$ by substitution.
This contradicts positivity by index $\ell+8$. There is no
first departure in either case.

\proofstep{The resulting cusps}
In the self-twist case take $i=k+1\le K+1$. We would have
$\|E(V_i)\|^2=v_0+v_{2i}=1$. This integral virtual list has
rank two, so it is a single rank-two cusp. The correction
term $(-1)^i(\id-\chi)$ has zero signed real list, so the
cusp has real entries $\pm i/k$ at the chosen place, in both
lists at a complex place. At a finite place it has trivial
inertia since it must occur in some $X_{2j}$, $j\le i$.
By the segment and angular group center bounds in
the proof of Theorem~\ref{thm:rat} its positive entry must have a different
partner at integral distance, necessarily $2i/k$.
But $2(k+1)/k$ is not integral. This contradiction leaves
only the ordinary case.

For even $j\le2(K+1)$ put $S_j=E(P_{j/2})$. Its good
expression is $\sum_{i=0}^j x^{j-2i}$. Since
$c_2=\cdots=c_{2(K+1)}=0$, the Laurent calculation above gives
\begin{equation}\label{eq:Snorm}
       \langle S_j,S_{j'}\rangle=\delta_{jj'}
                  \qquad(j,j'\text{ even},\ 0\le j,j'\le2(K+1)).
\end{equation}
In particular each $S_j$ has squared norm one.
Its rank is positive, so
it is a single cusp, self-dual by its good expression and
Proposition~\ref{prop:unique}. Its central character is
trivial by the same uniqueness in rank one, since its good
roots multiply to one. Its real entries at the chosen
place are $(j-2i)\delta$, once each, also in both lists
at a complex place.

\proofstep{The case where $k-1$ is available}
Suppose $k-1$ is available. This always holds for odd $k$.
Use the whole list $T=X_{k-1}$. Its real entries are
$(k-1-2i)\delta$ with binomial multiplicities. For odd $k-1$
this follows by comparing $\pi\times X_{k-2}$ with $T$.
Thus the width is $(k-1)/k<1$. At a finite place there is
trivial inertia and zero monodromy. At a real place there
are only one-dimensional types, and at a complex place each
angular weight vanishes. The good expressions give a weak match
\[
             T\times T\quad\longleftrightarrow\quad
             Y=\boxplus_{b=0}^{k-1}
              n_b(S_{2b}\otimes\omega^{e_{k-1}}),\qquad
    n_b=\binom{2k-2}{k-1-b}-\binom{2k-2}{k-2-b},
\]
using zero for a negative lower index. Indeed these are
nonnegative successive differences of the coefficients of
$(x+x^{-1})^{2k-2}$ from the center out, so summing over
$b\ge|i|$ gives the multiplicity of $x^{2i}$. The largest
constituent rank is $n=2k-1$. Corollary~\ref{cor:strip}
applies to this product of pairs by the same proof, using
the comparison for products before Proposition~\ref{prop:raw}
and twisting the first entry in every pair.

At a finite place this pair product has a reciprocal root
of slope $\sigma=2(k-1)\delta=1-1/k$. At infinity a character
of $T$ of norm exponent with real part $-(k-1)\delta$ has
trivial angular weight or possibly a sign. Its square has
trivial angular character and gives a gamma shift of real
part $-\sigma$. In either case the standard factors of $Y$
cannot contain such a root or shift by their strict half bounds.
Thus a defect occurs at real part $\sigma$ in the $s$-plane.
But
\[
              1-\frac1k>1-\frac{2}{2k-1}>\frac12 ,
\]
contradicting Corollary~\ref{cor:strip}.

Explicitly the gap
to the threshold is $\Delta=1/(k(2k-1))$. With $n=2k-1$,
take a compact segment of real part $\sigma$ as in the
corollary and a neighborhood of horizontal radius
$\Delta/4$. For $\eps=\Delta/4$ the largest possible exponent
of $Q$ in $X^{1-\Re s+\eps}/Q$ is
\[
 \frac{2k-1}{2}\big(1-\sigma+\Delta/2\big)-1
                       =-\frac1{4k}.
\]
In the quantitative version of Theorem~\ref{thm:av} one may
take $\eta=\Delta/3$ and the same $\eps=\Delta/4$, since
$2\eta<3\Delta/4$. The reflected term then introduces the additional
factor $B_{\rm twist}^3=Q^{\Delta/8}$, still leaving
$-1/(4k)+\Delta/8<0$. Here $B_{\rm twist}$ denotes the cutoff
in that proof, independent of the available power range.
These estimates apply with this single $k$ fixed.

\proofstep{The obstruction at a finite or real place for even $k$}
We are left with even $k$ and $k-1$ unavailable. The cusp
$S_k$ has odd rank $k+1$, is self-dual and has trivial central
character. We first show that its local parameter at every place
preserves a nondegenerate symmetric bilinear form.

Let $T$ be a finite set of places containing the infinite places and the
ramification of $S_k$. The partial pair function $L^T(s,S_k\times S_k)$
has a simple pole at $s=1$, by Proposition~\ref{prop:input} with $z=0$ for
the self-dual pair; the removed local factors are holomorphic and nonzero
at $s=1$ by the pair bound $\theta<1$ there.

This partial function is the product of the
partial symmetric and exterior square functions. In odd rank the completed
exterior square function is entire \cite[Theorem~3.5, p.~845]{Kim}, and
the finitely many removed local factors never vanish, so
$L^T(s,S_k,\wedge^2)$ is holomorphic at $s=1$. Hence
$L^T(s,S_k,\mathrm{Sym}^2)$ has a pole at $s=1$, and so does the partial
function for every larger $T$, the unramified symmetric square factors
being holomorphic and nonzero at $s=1$ by the bound $\theta<1/2$.

By the
image statement in \cite[Theorem~7.2, p.~195]{CKPS}, which rests on the
descent of Ginzburg, Rallis and Soudry (see \cite[\S7.1]{CKPS} and the
references there), $S_k$ is a functorial lift of a
globally generic cusp $\sigma$ on $\mathrm{Sp}_k$; every component
$\sigma_v$ is generic, since a nonzero global Whittaker functional on
$\sigma$ factors as a product of nonzero local Whittaker functionals.
\begin{itemize}
\item At an infinite place the parameter of $S_k$ is the composition of
the parameter of $\sigma_v$ with $\mathrm{SO}_{k+1}(\C)\subset
\GL_{k+1}(\C)$, by the definition of a functorial lift
\cite[\S1, p.~168]{CKPS}.
\item At a finite place, also a ramified one, the component of $S_k$ is
the local functorial lift of $\sigma_v$ by the last assertion of
\cite[Proposition~7.2, pp.~197--198]{CKPS}. By \cite[Theorem~7.4,
p.~212]{CKPS} it is generic and is the full induced representation
formed from the Langlands data of $\sigma_v$ and the lift of its tempered
part, that is, the representation $l(\sigma_v)$ of \cite[(4.16),
Theorem~4.15 and Remark~4.16]{Liu11} (the tempered parts agree by the
local converse theorem, both being generic with the same twisted
$\gamma$-factors). Its Weil--Deligne parameter is
therefore the sum of the parameters of the inducing data. This sum is the
parameter $\phi_{\sigma_v}$ of \cite[\S4.5, Theorem~4.17]{Liu11},
assembled in \cite[\S\S4.1--4.4]{Liu11} from Theorem~4.3 and
Proposition~4.4 there, which use the comparison of symmetric- and
exterior-square factors in \cite{Hen}, and
it takes values in $\mathrm{SO}_{k+1}(\C)$. (Theorem~4.17 of \cite{Liu11}
states the preservation of twisted factors; the identification of the sum
above with $\phi_{\sigma_v}$ is the description of $\Phi^{(g)}$ displayed
in \cite[p.~1123]{Liu11}, where some proofs are abbreviated by reference
to Jiang and Soudry. Only the passage from $\sigma_v$ to its parameter is
used here, not the surjectivity statements of \cite{Liu11}.)
\end{itemize}
Alternatively, Arthur's local factorization of the parameters of a
self-dual cusp \cite[\S\S2.1--2.2, pp.~4--5]{Ta} gives the same
conclusion, with the conditional status of Arthur's results noted in the paragraph on
classification ingredients after Corollary~\ref{cor:evencomplex}. We use
only the first argument.

At a finite place the slopes of $S_k$ range from $-1/2$
to $1/2$ with simple extremes. Inertia is trivial. The only
possible nonzero monodromy arrow has source the top slope
and target the bottom slope. It must be nonzero by the strict
standard root bound, so $N$ has rank one. But $N$ is
infinitesimally skew for the form, by differentiating the
invariance under the upper unipotents of $\mathrm{SL}_2$.
Thus $(v,w)\mapsto (Nv,w)$ is alternating and has the same
rank as $N$. A nonzero alternating form has rank at least two,
as its restriction to the span of any two vectors with nonzero
pairing is nondegenerate.

At a real place, the only possible two-dimensional type has
the two extreme entries. Such a type must occur by the center
bounds, and it has absolute angular weight one. On restriction
to $\C^\times$ its two lines have opposite weights $1,-1$.
All remaining types have weight zero. The form must pair
these two lines nontrivially, by invariance under the unit
circle. On their sum the element $j$ of $W_\R$ interchanges
the lines and $j^2=-1$ acts as minus the identity. For a vector
$v$ on one line we get
$(v,jv)=(jv,j^2v)=-(jv,v)=-(v,jv)$, impossible.
This finishes the proof.
\end{proof}

At a complex place a pair of characters of angular weights
$1,-1$ with trivial norm exponents does preserve a nondegenerate
symmetric form exchanging the two lines. Its two infinitesimal
lists each contain $1/2,-1/2$. Thus this last local argument
alone gives no contradiction there. Neither the final square nor the
obstruction at finite and real places uses a classification of
self-dual cusps. For every unitary rank-two cusp and every $j\ge1$, the list $Y_j$
built from Theorem~\ref{thm:T3-every} in the paragraph after the proof
of Proposition~\ref{prop:powers} has rank $2^j$ and matches the ordered
products of $j$ roots at every place, so every $j$ is available.

\subsection{The exponent \texorpdfstring{$1/12$}{1/12} and parity at complex places}\label{sec:c02-parity}

\sectionopening{In this subsection, we sharpen Theorem~\ref{thm:ray} at
complex places. The case $k=6$ is excluded by a descent to $G_2$
(Corollary~\ref{cor:Gtwo}), and root numbers give parity statements for
the number of complex places with a given exponent
(Corollaries~\ref{cor:evencomplex} and~\ref{cor:parity4}). We end by
listing the classification ingredients used in this section and in
Section~\ref{sec:splitT4b}.}

\begin{corollary}\label{cor:Gtwo}
Under the hypotheses of either Theorem~\ref{thm:ray} or
Corollary~\ref{cor:finitetest}, the lower bound $k\ge6$
there may be strengthened to $k\ge8$. Together with
Theorem~\ref{thm:ray}, $k=6$ is then excluded at every place, without
classification ingredients. The proof uses the exceptional theta and descent
results cited in it. Under the hypotheses of
Theorem~\ref{thm:ray}, if the ninth power is also available,
Proposition~\ref{prop:ninth} gives $k\ge12$ at every place without them
and without classification ingredients.
\end{corollary}

\begin{proof}
\proofstep{A $G_2$ parameter} We rule out $k=6$ by a different argument. Suppose this value
occurs at a complex place $v$. The rank-seven cusp $S_6$ at
each good place has eigenvalues
\[
                     1,\quad y^{\pm1},\quad y^{\pm2},
                             \quad y^{\pm3},\qquad y=x^2.
\]
These lie in the standard image of the split $G_2(\C)$.
In the split octonion basis of \cite[Appendix~A, Table~1,
pp.~22--23]{Sav}, scale $s_1,s_2,s_3$ by $y,y^2,y^{-3}$,
respectively, and $t_1,t_2,t_3$ by the reciprocals, fixing
$s_4,t_4$. The products $s_i s_j$ for distinct $i,j\le3$
transform like the remaining $t$-vector, and conversely
for the $t_i t_j$, since the product of the three scalars
is one. Opposite vectors have invariant products and all
products with the idempotents are preserved. Thus we have an
automorphism, with the indicated eigenvalues on the trace-zero
space, the seventh line being spanned by $s_4-t_4$.

For the exterior cube of these seven eigenvalues the
multiplicities of $y^j$, $j=0,\ldots,6$, are respectively
$5,4,4,3,2,1,1$, and the multiplicities at negative indices are obtained
by reflection. Indeed these count the three-element subsets
of $\{-3,-2,\ldots,3\}$ with the indicated sum, equivalently
the coefficient of $T^3$ in $\prod_{i=-3}^3(1+Ty^i)$.
Hence the exterior cube agrees at the good places with
\[
                    \id+S_4+S_6+S_8+S_{12}.
\]
It suffices here to use $S_{12}=\id+\sum_{i=1}^6D_i$
as a virtual expression. Its coefficient at $\id$ is $1+\sum_{i=1}^6 c_i=0$,
and similarly for the three other positive indices.
The partial exterior cube product therefore continues with
a simple pole at one. Indeed the equality of Euler products
holds first sufficiently far to the right and each standard
partial product has order at one given by
Lemma~\ref{lem:boundary}. Removing finitely many further places
does not change these orders by the strict root bounds.

\proofstep{Descent and theta lift} We have verified the two hypotheses of Hundley and Liu:
a pole at one of the partial exterior cube, and Satake parameters
at almost all unramified places conjugate into the image of
$G_2(\C)$ under its standard representation
\cite[Theorem~1.0.2, conditions (1)--(2) and the paragraph following
Conjecture~1.0.3, p.~4399]{HL}. We use both their descent to
a globally generic cusp on split $G_2$ over a number field
and the consequence in that paragraph that its theta lift
gives a globally generic cusp on $\mathrm{Sp}_6$ lifting
weakly to $S_6$.

The theta functions in question are on
$\mathrm{PGSp}_6$, as in Savin's construction
\cite[Appendix~A, pp.~22, 27--28, Theorem~A.9]{Sav},
which works over a global field. Its nonzero Whittaker
coefficient at the identity persists on pullback, since the
map identifies the maximal unipotent groups. The resulting
forms on
$\mathrm{Sp}_6$ are invariant by $-I$ at each single place
because it maps to the identity in $\mathrm{PGSp}_6$.
This invariance persists under translation and passage to
constituents. In particular the central character at $v$
takes value $1$ at $-I$.

\proofstep{The central character at $v$} By the definition and transfer theorems of Cogdell, Kim,
Piatetski-Shapiro and Shahidi \cite[pp.~168--169,
Theorems~1.1 and~7.2, pp.~169, 195]{CKPS}, the standard
transfer of this cusp to $\GL_7$ is a unitary list and
matches the composition of parameters at every infinite place.
At almost all finite places it agrees with $S_6$, hence it
is $S_6$ by Proposition~\ref{prop:unique}.

At $v$ the dual
group is $\mathrm{SO}_7(\C)$, and writing the parameter
in its diagonal torus gives
\[
                   1,\qquad \xi_i,\xi_i^{-1}\quad(1\le i\le3).
\]
If $\xi_i(z)=z^{\lambda_i}\bar z^{\mu_i}$, put
$m_i=\lambda_i-\mu_i\in\mathbb Z$. The representation of
$\mathrm{Sp}_6(\C)$ is a subquotient of normalized induction
from the torus character with these three entries, by
\cite[pp.~6--7, (2.5)--(2.6), Proposition~2.1, (3.1)
and Corollary~3.3]{MR}. On $-I$ the modulus is one and the
three diagonal coordinates are all $-1$. Its central value
is therefore $\prod_i \xi_i(-1)=(-1)^{\sum_i m_i}$,
unchanged by permuting or inverting the characters.

But the two real lists at $v$ for $S_6$ have entries
$i/6$, $-3\le i\le3$. Only the two extremes can pair with
a distinct entry at integral distance, and they must do so,
by the strict center bound. This gives precisely one angular
pair of weights $1,-1$, all other weights being zero.
The central value is $-1$, a contradiction.
\end{proof}

\noindent
The construction in this proof is global and does not use that $v$ is
complex. At finite and real places, however, $k=6$ is already excluded
by the obstruction in the proof of Theorem~\ref{thm:ray}, which applies
to every even $k$ without classification ingredients. Together with the
corollary, $k=6$ is excluded at every place.

\begin{corollary}\label{cor:evencomplex}
Under availability of all even powers, for every
even $k\ge8$ the number of complex places with exponent $1/(2k)$
is even. The proof uses no classification ingredient; for $l=6$ it uses
Corollary~\ref{cor:Gtwo}.
In particular even powers suffice everywhere over a number
field with at most one complex place.
\end{corollary}

\begin{proof}
\proofstep{The cusps $S_j$} If there is any nontempered place, the proof of
Theorem~\ref{thm:ray} gives all the $S_j$, $j$ even, as
self-dual unitary cusps. Indeed hold that place fixed and
let $K$ increase. For each fixed even $j$ the preceding
proof gives~\eqref{eq:Snorm} once $j\le2(K+1)$. The
calculation is independent of the initial twist, since
$X_{2i}$ is unchanged by a twist of $\pi$ and $E$ uses
only those lists.

\proofstep{Root numbers} Fix an even $k\ge8$ and compare
\[
 D=S_2\times S_{k-2},\qquad
             Y=S_k\boxplus S_{k-2}\boxplus S_{k-4}.
\]
They match at good places by multiplying the Laurent sums.
All cusps here have odd rank and trivial central character. Then
$W_D=W_Y=1$ in~\eqref{eq:fe}, where the root number is the epsilon
factor at $1/2$. Indeed $W_Y=1$ as in the proof of
Corollary~\ref{cor:parity4} below, by \cite[Theorem~2]{LapR} and the
comparison of local factors (at infinite places by \cite[Proposition~5.1]{CKPS}, and at finite places by \cite[Proposition~7.2, Lemma~7.2 with the trivial character of $\mathrm{GL}_1$, and Theorem~7.4]{CKPS}).

For $W_D$, by the argument in the proof of Theorem~\ref{thm:ray} the parameters $V_{1,v}$ of $S_{2,v}$ and $V_{2,v}$
of $S_{k-2,v}$ preserve nondegenerate symmetric forms at every place,
and have trivial determinant. The local pair $\varepsilon$-factor is the
$\varepsilon$-factor of $V_{1,v}\otimes V_{2,v}$, by the compatibility of
the local Langlands correspondence with pair factors at finite places
\cite[pp.~1--2]{CST} and by \cite[Theorem~2.1(iii)]{J} at infinite places. Apply
\cite[Theorem~6.2(2) and Proposition~5.1]{GGP} to the even-dimensional
orthogonal representations $V_{i,v}\oplus\mathbf 1$ of determinant one,
with $a=-1$; here $b(M)=b(N)=+1$ since both are orthogonal, and the
$-1$ eigenspace of $a$ is all of $M$. It gives
$\varepsilon\big((V_{1,v}\oplus\mathbf1)\otimes(V_{2,v}\oplus\mathbf1)\big)=1$,
that is,
$\varepsilon(V_{1,v}\otimes V_{2,v})=\varepsilon(V_{1,v})\varepsilon(V_{2,v})$,
all three being $\pm1$. (Theorem~6.2 of \cite{GGP} is given there
with a brief proof following the method of Gross and Prasad; we use it as
stated, at archimedean places as well.)

Taking the product over all places,
$W_D=W(S_2)W(S_{k-2})=1$, again by the comparison with $\mathrm{Sp}$ and
\cite[Theorem~2]{LapR}.
The quotient $H=\Xi_Y/\Xi_D$ has even order at $1/2$.
Indeed multiplication by $(C_Y/C_D)^{s/2}$ gives a function
invariant under $s\mapsto1-s$ and preserves the order.

\proofstep{Finite and tempered places} There is no contribution from finite places. To see this,
the full slopes of $\pi$ there are half-integral by
temperedness and the rank-two description in
Corollary~\ref{cor:ranktworat}. Hence the full slopes of
$X_{2i}$ and $S_{2i}$ are half-integral by
Corollary~\ref{cor:fullslopes} and the signed formulas.
At any given place restrict all parameters in the comparison
to one tower killing inertia as in Lemma~\ref{lem:killinertia}.
Every segment in the base changed $S_j$ has center
$c\in\tfrac12\mathbb Z$ with $|c|<1/2$, so $c=0$. For
the tensor of two such segments every kernel slope is at most
zero by the commutator calculation following
Corollary~\ref{cor:ranktworat}. This bounds the original
Euler roots as well, since restriction preserves slopes
on the kernel and the original inertia invariants contribute
there. More explicitly the common power identity for Frobenius
in Lemma~\ref{lem:killinertia} restricts to this stable kernel.
Thus a root of slope $1/2$ is impossible.

At a tempered infinite
place the infinitesimal real parts of $\pi$ and then of every
$S_j$ are half-integral. Every angular group has center
$c\in\tfrac12\mathbb Z\cap(-1/2,1/2)=\{0\}$. The pair gamma
shifts have nonnegative real parts by the tensor formulas.
These places give no contribution either.

\proofstep{Nontempered complex places} Write the exponent as $1/(2l)$
with $l$ even. The two characters of $\pi$ have the same
angular weight and the same imaginary part of the norm exponent.
For the latter assertion, after cancelling the common weight,
the two exponents $a,b$ have opposite nonzero real parts and
$\{-a,-b\}=\{\bar a,\bar b\}$ by unitarity. Hence $b=-\bar a$.
Both infinitesimal lists for $S_j$ are therefore exactly
\[
             i/l,\qquad -j/2\le i\le j/2
\]
with integral indices, by starting with $\pi\times\pi^\vee$
and using Proposition~\ref{prop:infty}. In particular there
are no remaining imaginary translations.

Their pairing into
characters is determined by these lists. Indeed $i/l$ can pair
only with $i'/l$ in the same residue class modulo $l$ and
$|i+i'|<l$ by the strict center bound. Within each residue
class the pairing must reverse order. If two indices increased
on both sides, their sums would increase by at least $2l$,
impossible. Consequently the local order in the gamma quotient
depends only on $l,k$.

For $l>k$ each character has angular weight zero since the
width is less than one. The gamma lists then agree by the
same Laurent identity as at the good places. When $l=k$ only
the two extremes of $S_k$ must be exchanged, since a character
of center $\pm1/2$ is excluded. Their angular weights are
$1,-1$ and they both have center zero. Hence the local gamma
quotient at that place is
\[
             \frac{\Gb(s+1/2)}{\Gb(s-1/2)}
                             =\frac{s-1/2}{2\pi}.
\]
It has order one. Using the expression~\eqref{eq:defect} for $H$,
induct on even $k$ starting at eight by Corollary~\ref{cor:Gtwo}. For every $l<k$ the places
having that $l$ are already even in number, with identical local
orders. Thus the number with $l=k$ must be even as well.
\end{proof}

\begin{corollary}\label{cor:parity4}
Assume all even powers are available. For every $k\equiv0\bmod4$ the
number of complex places with exponent $1/(2k)$ is even. The proof uses
no classification ingredient and no theta or descent result for $G_2$.
\end{corollary}

\begin{proof}
If $\pi$ is tempered everywhere there is nothing to prove. By
Theorem~\ref{thm:ray} every nontempered place is complex, with
exponent $1/(2l)$ for an even $l\ge6$. Let $n_l$ be the number of such
places. As in the first paragraph of the proof of
Corollary~\ref{cor:evencomplex} every $S_{2j}$ is a self-dual unitary cusp,
and by the argument in the proof of Theorem~\ref{thm:ray}, which uses only odd rank, self-duality and trivial central character, each $S_{2j}$, $j\ge1$, is the
functorial lift of a globally generic cusp $\sigma_j$ on $\mathrm{Sp}_{2j}$.
For $c\ge2$ compare
\[
   D_c=S_{2c}\times S_{2c},\qquad Y_c=\boxplus_{j=0}^{2c}S_{2j},
\]
which match at good places since $T_{2c}^2=\sum_{j\le2c}T_{2j}$.

\proofstep{Root numbers} First $W_{D_c}=1$. Write $A=S_{2c}$, so
$D_c=A\times A^\vee$. At a finite place
$\varepsilon(1/2,A_v\times A_v^\vee,\psi_v)=\omega_{A_v}(-1)^{n-1}$, where $n=2c+1$, by a theorem of Bushnell and Henniart \cite{BHe} (see also \cite{Anv}; the statement is recalled in \cite[\S2.5.1]{Wed}).

At an infinite place
the pair factors are those of the tensor product of the parameters
\cite[Theorem~2.1(iii)]{J}, and for a representation $\phi=\bigoplus\phi_i$ of the Weil group,
$\phi_i$ irreducible, the same formula
$\varepsilon(1/2,\phi\otimes\phi^\vee,\psi)=\det\phi(-1)^{n-1}$ holds. Indeed
the two terms $\phi_i\otimes\phi_j^\vee$ and $\phi_j\otimes\phi_i^\vee$,
$i<j$, contribute $\det(\phi_i\otimes\phi_j^\vee)(-1)$ by
$\varepsilon(1/2,\rho,\psi)\varepsilon(1/2,\rho^\vee,\psi)=\det\rho(-1)$,
the duality formula of \cite[\S3]{Tat} (restated for every local field as $\varepsilon(M,\psi)\varepsilon(M^\vee,\psi)=\det M(-1)$ in \cite[\S5, p.~16]{GGP}; for nonarchimedean fields in root-number form \cite[Proposition~3.17]{Dok}) combined with the change
$\psi\mapsto\psi_{-1}$; a one-dimensional $\phi_i$ contributes $1$; and a
two-dimensional $\phi_i$ of a real place, induced from the character
$(z/|z|)^m$ up to a norm twist,
$m\ne0$, has $\phi_i\otimes\phi_i^\vee=\id\oplus\mathrm{sgn}\oplus\mathrm{Ind}((z/|z|)^{2m})$, with
$\varepsilon=1\cdot\ii\cdot\ii^{2m+1}=(-1)^{m+1}=\det\phi_i(-1)$
\cite[\S3]{Tat} (by \cite[(3.3)]{Kna}, $\det\phi_i(j)=(-1)^{|m|+1}$ for the element $j\in W_{\mathbb R}$ of \cite[(3.3)]{Kna}, which maps to $-1\in\mathbb R^\times$). These archimedean values, for $\psi(x)=e^{2\pi\ii x}$, are listed in
\cite[(3.7)]{Kna}, who refers to \cite{Tat} for the general theory; the
representation induced from $z^\mu\bar z^\nu$ is the one denoted $(l,t)$
there, $l=|\mu-\nu|$ \cite[(3.2)--(3.3)]{Kna}.

The cross terms give $\prod_i\det\phi_i(-1)^{n-d_i}$ and the diagonal terms $\prod_i\det\phi_i(-1)^{d_i-1}$, $d_i=\dim\phi_i$, which gives
$\prod_i\det\phi_i(-1)^{n-1}=\det\phi(-1)^{n-1}$. Since
$\det(\phi\otimes\phi^\vee)$ is trivial these values do not depend on
$\psi$. Since $n-1=2c$ is even, every local factor is in fact $1$.

Next $W_{Y_c}=1$. The root number of $S_0=\id$ is one. For $j\ge1$ the
local standard $L$- and $\gamma$-factors of $S_{2j}$ and $\sigma_j$ agree at
every place: at infinite places by \cite[Proposition~5.1]{CKPS}, and at finite places by \cite[Proposition~7.2, Lemma~7.2 with the trivial character of $\mathrm{GL}_1$, and Theorem~7.4]{CKPS}. Moreover $S_{2j,v}\simeq S_{2j,v}^\vee$ and $L(s,\sigma_{j,v}^\vee)=L(s,\sigma_{j,v})$ \cite[(4)]{LapR}, so their
$\varepsilon$-factors agree as well, and
$\varepsilon(1/2,S_{2j})=\varepsilon(1/2,\sigma_j)=1$ by
\cite[Theorem~2]{LapR}.

\proofstep{Local orders} As in the proof of Corollary~\ref{cor:evencomplex},
$H=\Xi_{Y_c}/\Xi_{D_c}$ has even order at $1/2$, finite places and tempered
infinite places contribute nothing, and at a nontempered complex place of
exponent $1/(2l)$ the local order $g_c(l)$ of the gamma quotient depends
only on $c$ and $l$. The gamma factor of $Y_c$ is regular on $\Re s\ge1/2$
by Proposition~\ref{prop:input}, so $g_c(l)$ is the number of poles at
$s=1/2$ of the gamma factor of $D_c$ at the place. Write the characters of
$A$ there as $z^{a}\bar z^{b}$ with $a,b$ in the lists $i/l$, $|i|\le c$, of
that proof. The factor of $z^p\bar z^q$ is $\Gamma_\C(s+\max(p,q))$, which
has a pole at $1/2$ exactly when $\max(p,q)\in-1/2-\mathbb Z_{\ge0}$.
\begin{enumerate}
\item If $l>4c$ every character of $A$ has weight zero and exponent $i/l$,
$|i|\le c$, so every product has $\max(p,q)\ge-2c/l>-1/2$ and
$g_c(l)=0$.
\item If $l=4c$ the same holds, and the only pole comes from the square
of the character with $i=-c$. So $g_c(4c)=1$.
\item If $l\equiv2\bmod4$ the products of two different characters of $A$
occur twice, in both orders. The square of $z^a\bar z^b$ has
$\max=2\max(a,b)=2m/l$ for an integer $m$, and $2m/l=-(2N+1)/2$ would give
$4m=-(2N+1)l\equiv2\bmod4$. So $g_c(l)$ is even.
\end{enumerate}
Hence $\sum_ln_lg_c(l)$ is even for every $c\ge2$, a sum over even
$l\le4c$ with $l\ge6$. Induct on $c$. The terms with $l\equiv2\bmod4$ are
even, those with $l\equiv0\bmod4$ and $l<4c$ are even by induction, and
the term $l=4c$ is $n_{4c}$. So $n_{4c}$ is even.
\end{proof}

\paragraph{Classification ingredients.}
By a classification ingredient we mean Arthur's endoscopic classification,
global or local; the representation-theoretic classifications used
inside \cite{CKPS,Liu11,Kim} are not counted.

The finite and real place argument for even $k$ in the proof of
Theorem~\ref{thm:ray} uses no classification result; Arthur's local
factorization is mentioned there only as an alternative. The parity
argument of Corollary~\ref{cor:evencomplex} could also be based on
Arthur's global root number theorem for pairs of orthogonal type
\cite[Theorem~7.3(b), p.~57]{Ar}, whose conditional status is discussed
in \cite[pp.~4--5, \S0.1]{At} and \cite[\S1.14, p.~15]{HD}; we use
instead the local formula of \cite{GGP} and Lapid's theorem
\cite{LapR}.

Theorems~\ref{thm:ray} and~\ref{thm:tails},
Propositions~\ref{prop:ninth}, \ref{prop:eleventh}, \ref{prop:primep}
and~\ref{prop:doubling15} and Corollaries~\ref{cor:finitetest},
\ref{cor:Gtwo}, \ref{cor:evencomplex}, \ref{cor:parity4}, \ref{cor:tails},
\ref{cor:primep2} and~\ref{cor:doublingfree} use no classification ingredient
at any place, under their stated hypotheses.

The solvable base change of Arthur and Clozel, used through
\cite[Theorem~2.6]{An}, is not a classification ingredient in this sense, and
Proposition~\ref{prop:doubling15} uses only the non-self-dual case of
\cite[Theorem~4.2]{Gr}, which is proved there independently of the
endoscopic classification. These results still use the ingredients named in
their statements, such as \cite{Kim}, \cite{CKPS} and \cite{Liu11}
through Theorem~\ref{thm:ray}, and the theta and descent ingredients of
Corollary~\ref{cor:Gtwo}.

\subsection{Recovery from incomplete sets of powers}
\label{sec:cofinite}

\sectionopening{In this subsection, we show that the conclusions of
Subsections~\ref{sec:c02-ray} and~\ref{sec:c02-parity} hold when only
sufficiently large powers are available (Theorem~\ref{thm:tails},
Corollary~\ref{cor:tails}). The proof uses integrality of correlations
of an orthogonal operator (Lemmas~\ref{lem:discorr}
and~\ref{lem:missingmom}) and an integrality criterion for sequences
congruent to polynomials (Lemma~\ref{lem:modapprox}).}

Even when many initial powers are missing, discreteness of
inner products can recover them. Write
\[
 I_e=\{a\in\mathbb Z_{\ge0}:2a+e=0
                  \text{ or }2a+e\text{ is available}\},
                                      \qquad e=0,1.
\]
Thus $0\in I_0\cap I_1$, and $1\in I_0$ by
Corollary~\ref{cor:small}. Addition of index sets is pairwise
addition, allowing the same index twice.

\begin{theorem}\label{thm:tails}
Suppose
\begin{equation}\label{eq:indexcover}
          (I_0+I_0)\cup(1+I_1+I_1)\supseteq\mathbb Z_{\ge n_0}
                 \quad\text{for some }n_0 .
\end{equation}
Fix $e=0$ or $1$. Suppose along a sequence of integers
$m\to\infty$ there are integers $L_m$ with
\begin{equation}\label{eq:indexrun}
       \{m,m+1,\ldots,L_m\}\subseteq I_e,\qquad
                 \frac{L_m}{m^2\log m}\longrightarrow\infty .
\end{equation}
If $\pi$ has a nontempered place, then $I_e=\mathbb Z_{\ge0}$.
\end{theorem}

\begin{corollary}\label{cor:tails}
All sufficiently large even powers suffice for the conclusions
of Theorem~\ref{thm:ray} and Corollaries~\ref{cor:Gtwo}
and~\ref{cor:evencomplex}, without classification ingredients. If additionally
\eqref{eq:indexrun} holds for the odd powers for arbitrarily
large $m$, then $\pi$ is
tempered everywhere. In particular, all sufficiently large
powers suffice for temperedness everywhere.
\end{corollary}
\begin{proof}
The even tail gives~\eqref{eq:indexcover} by addition with
zero. In the presence of a nontempered place the theorem
recovers all even indices. With the further hypothesis the
same theorem also recovers every odd index, contradicting
Theorem~\ref{thm:ray}. The two parities can use unrelated
intervals.
\end{proof}

We start with a fact about integer correlations. A real
Hilbert space suffices. For an invertible orthogonal operator $T$,
call $v$ periodic if $T^pv=v$ for some integer $p>0$.

\begin{lemma}\label{lem:discorr}
If $(T^n v,v)\in\mathbb Z$ for all $n\in\mathbb Z$, there is
an even integer $p>0$ such that with $\Pi$ the orthogonal
projection onto $\ker(T^p-1)$, the sequence
\[
          (T^n(1-\Pi)v,(1-\Pi)v)
\]
is integral and has finite support.
\end{lemma}
\begin{proof}
\proofstep{Weak limits} We work in the closed span of the orbit of $v$. This space and
its orthogonal complement are preserved by $T,T^{-1}$, so its
projection to the fixed space gives the same answer as in the
ambient space. Bounded sequences here have weakly convergent
subsequences. Indeed orthogonalize a countable dense spanning
set and pass to a diagonal subsequence with convergent
coordinates. Every finite sum of squared limiting coordinates
is bounded by the common squared norm bound, so these coordinates
give a vector. Approximation by finite sums and Cauchy--Schwarz
give convergence of the inner products with every vector.

Let $\mathcal W$ consist of the weak limits of $T^{n_j}v$
along $|n_j|\to\infty$. It is preserved by $T,T^{-1}$ and
is closed under weak sequential limits. For the latter claim
approximate the $j$-th vector of a converging sequence by
an orbit element at index of absolute value at least $j$,
within $1/j$ on the first $j$ coordinates. The common norm
bound again suffices. All inner products between orbit elements
and members of $\mathcal W$, or between two members of
$\mathcal W$, are integers, by taking one weak limit at a time.

\proofstep{A periodic limit} If there is a nonzero member $w$ of $\mathcal W$, choose one
of least squared norm, possible by integrality. Write
$T^{n_j}v\to w$ weakly with distinct indices. Along a subsequence
$T^{-n_j}w$ converges weakly to some $w'\in\mathcal W$. Then
$(w',v)=\|w\|^2>0$. Its norm is at most $\|w\|$, by taking
the inner product with $w'$, hence equal by minimality.
Convergence is therefore in norm by expanding squared distances.
These squared distances are integers, so $T^{-n_j}w=w'$
eventually along the subsequence. In particular $w$ is periodic.

\proofstep{The residual vector} Take an even multiple $p$ of its period, and along a further
subsequence write $n_j\equiv a\bmod p$. The projection $\Pi$
commutes with $T$, so $T^a\Pi v=w$. Consequently the inner
products of translates of $\Pi v$ are integers. The residual
$v'=(1-\Pi)v$ has integral correlations as well. It is orthogonal
to every periodic vector $u$, since $T^{n_j}v'$ tends weakly
to zero and one may take a subsequence constant modulo the
period of $u$ and test against the corresponding translate of $u$.

The same least-norm argument applied to $v'$ shows that its
only weak limit at infinity is zero, since a nonzero periodic
limit would contradict orthogonality. If originally $\mathcal W$
contained only zero, $v$ itself is orthogonal to all periodic
vectors by passing to a weak limit along multiples of each
period, and we take $p=2$. In both cases the residual
correlations tend to zero, by subsequence compactness. Being
integral, they vanish outside a finite set.
\end{proof}

\begin{lemma}\label{lem:missingmom}
Let $\mathcal L$ be a real linear functional on real polynomials in
$t$, nonnegative on polynomials nonnegative on $[-2,2]$,
with $\mathcal L(1)=1$ and $\mathcal L(t)=-1$.
Write $y=t+2$ and assume
\begin{enumerate}
\item $\mathcal L(y^a)\in\mathbb Z$ for all $a\ge N$, where
$N\ge1$ is an integer,
\item $\mathcal L(y^{2N}P^2)>0$ for every nonzero polynomial $P$.
\end{enumerate}
Then $c_m=\mathcal L(C_m)$, $m\ge1$, satisfy either
\[
       c_m=0\quad(m\ge2),\qquad\text{or}\qquad
       c_m=(-1)^m\quad(m\ge1).
\]
\end{lemma}

\begin{proof}
\proofstep{A Hilbert space} Set $c_{-m}=c_m$ and $c_0=2$. Form a real Hilbert space
with vectors $e_i$ for $i\in\mathbb Z$ satisfying
$(e_i,e_j)=c_{i-j}$. Indeed for finitely supported real $a_i$
the corresponding quadratic form is $\mathcal L$ applied to
\[
  \sum_{i,j}a_i a_j C_{|i-j|}(t)
       =2\left|\sum_i a_i z^i\right|^2
                   \quad(t=z+z^{-1},\ |z|=1).
\]
Thus the form is positive semidefinite. Divide by the vectors
of zero length, which are orthogonal to everything by
Cauchy--Schwarz, and complete. The shift $Te_i=e_{i+1}$ is
invertible and orthogonal. Put $x=e_0$ and
$Y=2+T+T^{-1}$. Multiplying Laurent expressions gives
\[
        (T^n Y^N x,Y^N x)=\mathcal L(C_{|n|}(t)y^{2N}),
\]
an integer by the first hypothesis. Use
Lemma~\ref{lem:discorr} on $Y^N x$ and put $r=(1-\Pi)x$.
Write $w_n=(T^n r,r)$ and let $S$ be the shift on sequences,
$(Sw)_n=w_{n+1}$. Then
\[
           (T^n Y^N r,Y^N r)
              =\big(S^{-2N}(1+S)^{4N}w\big)_n
\]
is an integer sequence of finite support.

\proofstep{The residual correlations} On a positive tail it follows that $(-1)^n w_n$ has zero
$4N$-th forward difference. It is a polynomial there, since
successive summation increases degree by at most one, as seen
on the basis $\binom{n}{j}$. It is bounded, hence constant.

The constant is zero. Indeed the averages
$A_M=M^{-1}\sum_{j=0}^{M-1} T^{pj} r$ have bounded norm,
$(T^p-1)A_M\to0$ by telescoping and $A_M$ is orthogonal
to the $T^p$-fixed space. Every weakly convergent subsequence
therefore has limit zero. Thus $(A_M,r)\to0$, whereas by
evenness of $p$ its limit is the constant just obtained.
Symmetry gives finite support for $w$ on both sides. Solving
the displayed relation backwards from the zero tail, using
the coefficient one at the lowest shift, proves $w_n\in\mathbb Z$ for all $n$.

\proofstep{The two cases} The integer $w_0$ lies in $[0,2]$. It cannot be zero, since
then $x$ is periodic of period $p$ and
$(C_p(T+T^{-1})-2)x=0$, contradicting the second hypothesis
by multiplying by $Y^N$ and taking squared norms. For $n\ne0$
we have $|w_n|<w_0$, since equality would give $T^n r=\pm r$
and nonzero correlations arbitrarily far out. If $w_0=1$,
then every other $w_n$ vanishes. The periodic part $\Pi x$
has squared norm one and $(T\Pi x,\Pi x)=c_1=-1$, so
$T\Pi x=-\Pi x$ and $c_m=(-1)^m$ for $m\ge1$.

Otherwise $w_0=2$, so $c_n=w_n$ and $|c_n|\le1$ for $n\ne0$.
On the unit circle
\[
                f(z)=\sum_{n=-d}^d c_n z^n\ge0
\]
where $d\ge1$ is the last positive index with $c_d\ne0$.
Indeed the nonnegative quadratic forms of the first $M$
vectors at coefficients $1,z,\ldots,z^{M-1}$, divided by
$M$, have coefficients $(1-|n|/M)c_n$ for $|n|<M$.
For complex coefficients add the forms on real and imaginary
parts. Let $M\to\infty$.

Averaging $f$ under multiplication
by all $d$-th roots of unity gives $2+c_d(z^d+z^{-d})$.
At the $d$ roots of $z^d=-c_d$ this average vanishes, hence
$f$ itself vanishes by nonnegativity. Each zero is at least
double, since the tangential derivative vanishes. The polynomial
$z^d f(z)$ of degree $2d$ is therefore $c_d(z^d+c_d)^2$.
Since $c_1=-1$ we must have $d=1$. This proves the lemma.
\end{proof}

\begin{lemma}\label{lem:modapprox}
Let $(w_i)_{i\ge1}$ be a real square-summable sequence.
Suppose that along the intervals in~\eqref{eq:indexrun}
there are real polynomials $p_m$ of degree less than $2m$
with
\[
                 w_i-p_m(i)\in\mathbb Z\qquad(1\le i\le L_m).
\]
Then $w_i\in\mathbb Z$ for all $i\ge1$.
\end{lemma}

\begin{proof}
Fix $i$ and take $N=L_m-i+1$ positive. For clarity we give
a finite bound uniform over the polynomial and its coefficients.
Let $X_1,\dots,X_N$ be independent random variables with values in
$\{0,1\}$ and $\Pr(X_j=1)=p=1/4$. Put
\[
 R=\left(\sum_{t=1}^N t^d X_t\right)_{0\le d<2m}.
\]
There are at most $2^{2m}N^{m(2m+1)}$ possible values of $R$ since
the $d$-th entry is an integer between $0$ and $N^{d+1}$, with at
most $2N^{d+1}$ values. Write
$e(z)=\exp(2\pi\ii z)$. For each $j$ the quantity
\[
             Z_j=e\left(\sum_{t=j}^N w_{i+t-j} X_t\right)
\]
is a function of $R$ and of $X_1,\dots,X_{j-1}$. Indeed
replace $w_{i+t-j}$ by $p_m(i+t-j)$, evaluate the full polynomial
sum from $R$ and subtract the known initial segment
$\sum_{t<j}$ evaluated with this polynomial. This formula defines a
complex number of modulus one for every value $r$ in place of $R$,
even one that does not come from the given $X_t$.

On the actual record, independence gives
\[
 b_j=\mathbb E[(X_j-p) Z_j]
    = p(1-p)(e(w_i)-1)
          \prod_{h=1}^{N-j}(1-p+p e(w_{i+h})).
\]
The squared modulus of a factor at $w$ is
$1-\tfrac34\sin^2(\pi w)$, and $\sin^2(\pi w)\le\pi^2w^2$. Using $\log(1-u)\ge-4u$
for $0\le u\le3/4$ gives
\[
 |b_j|\ge c_i,\qquad
 c_i=\tfrac38|\sin(\pi w_i)|
         \exp\left(-\tfrac32\pi^2\sum_{h\ge1}w_{i+h}^2\right).
\]
Assume $c_i>0$. For each possible value $r$ of $R$ use
the preceding formula with $r$ in place of $R$ to define
$Z_j(r)$, and set
\[
 f_j(r)=\Re(\overline{b_j} Z_j(r)/|b_j|),\qquad
 U_r=\prod_{j=1}^N \big(1+(c_i/2)(X_j-p) f_j(r)\big).
\]
Each factor is positive, since
$|(c_i/2)(X_j-p)f_j(r)|\le(3/16)(3/4)<1/2$. For fixed $r$, $f_j(r)$ depends
only on $X_1,\dots,X_{j-1}$. Averaging over $X_N,X_{N-1},\dots,X_1$
in turn gives $\mathbb E U_r=1$.

On the other hand the
vector $R$ of the actual $X_t$ satisfies
$\mathbb E[(X_j-p)f_j(R)]=|b_j|\ge c_i$. Consequently
\[
 \frac{N c_i^2}{4}\le\mathbb E\log U_R
    \le\log\mathbb E U_R
    \le\log\sum_r\mathbb E U_r
    \le 2m\log 2+m(2m+1)\log N.
\]
The first inequality uses $\log(1+u)\ge u-u^2$ for
$|u|\le1/2$, and the second is Jensen's inequality.
The third holds because $R$ takes one of the possible values $r$ and
every $U_r$ is positive.
The right side is $o(N)$ by~\eqref{eq:indexrun}.
Indeed $N/\log N$ increases eventually and for every
fixed $A>0$ we have $N\ge A m^2\log m$ eventually.
This contradicts $c_i>0$, proving the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tails}]
\proofstep{Normalization} Fix a nontempered place and normalize $\pi$ as at the start
of the proof of Theorem~\ref{thm:ray}. Keep the notation
there, including $\delta>0$. In particular $X_{2a+e}$ is
twisted by $\omega^{-a}$ from the available power. Its
formal good expression is
\[
             u^e(x+x^{-1})^e y^a,\qquad
      y=(x+x^{-1})^2=t+2,\qquad t=x^2+x^{-2}.
\]
The value $X_2$ from Corollary~\ref{cor:small} is the weak
match for $\pi\times\pi^\vee$.

\proofstep{The mean and its support}
At a good prime power use $t=t_{v,l}$ as before. For
$a,b\in I_f$, $f=0,1$, the partial Euler logarithm of the
pair of $X_{2a+f}$ with the dual of $X_{2b+f}$ gives
\begin{equation}\label{eq:availablemean}
        \mathcal L(y^{a+b+f})
           =\langle X_{2a+f},X_{2b+f}\rangle
                    \in\mathbb Z\cap[0,4^{a+b+f}] .
\end{equation}
Indeed the phases cancel and the squared modulus of the
trace of $\pi$ at that power is $y$. Use
Lemma~\ref{lem:boundary} as in~\eqref{eq:momentidentity},
with the bound given by the product of the ranks.

This limit holds outside the necessary finite exceptional
set for the comparison. Further finite omissions preserve
it since each removed local pair is regular and nonzero
at one. In particular two representations of the same
exponent give the same limit by using a common omitted set.
We have $\mathcal L(1)=\mathcal L(y)=1$.

Choose $N\ge2$ beyond the exceptions in~\eqref{eq:indexcover}.
Take an increasing sequence of finite lists exhausting the
available indices of both parities, including $X_0,X_1,X_2$,
a pair giving exponent $N$, and all character constituents of
$X_2$ from the start. At step $h$ omit the necessary finite
set for this list and take $\sigma_h\in(1,1+1/h)$ so the
means for all its pair logarithms with duals are within $1/h$
of their limits. The omitted low moments $y^a$, $1<a<N$,
are bounded by the sums for $1+y^N$ since $y\ge0$. Choose a
subsequence on which they converge. This defines
$\mathcal L$ on all polynomials, retaining~\eqref{eq:availablemean}.
For the missing low moments we use only these subsequential
values with varying omitted sets. No limit for a fixed omitted
set is required.

It is positive on $[-2,2]$ in the sense of
Lemma~\ref{lem:missingmom}. Indeed for a polynomial $P$
nonnegative there and $\eta>0$, choose $\rho>0$ so
$P+\eta\ge0$ through $2+\rho$. On $t\ge2+\rho$ bound
$|P+\eta|\le C y^d$ for some $C,d$. For any sufficiently
large integer $a$ the mean of the negative part is bounded
in upper limit by
$C(4+\rho)^{d-a}4^a$, which tends to zero. Thus
$\mathcal L(P)\ge-\eta$, proving positivity.

We have $\mathcal L(t)=-1$. To check strict positivity in
Lemma~\ref{lem:missingmom}, fix a nonzero polynomial $P$ and
choose an interval in~\eqref{eq:indexrun} with $m\ge N$ and
$m+\deg P\le L_m$. At our place the largest real entry in
$X_{2a+e}$ increases by $2\delta$ with each successive $a$
in this interval. Indeed $X_2\times X_{2a+e}$ weakly matches
$X_{2a+2+e}$ and the largest real entry of $X_2$ is $2\delta$.
Use Corollary~\ref{cor:fullslopes} at finite places, with
all inertia types included, and Proposition~\ref{prop:infty}
at infinity, taking either list at a complex place.
Writing $P=\sum_j p_j y^j$, we get
\[
  0<\left\|\sum_j p_j X_{2(m+j)+e}\right\|^2
     =\mathcal L(y^{2m+e}P^2)
     \le 4^{2m+e-2N}\mathcal L(y^{2N}P^2).
\]
The largest real entry cannot cancel. The inequality uses
positivity on the compact interval. This proves all hypotheses
of Lemma~\ref{lem:missingmom} without requiring the unknown
initial powers.

\proofstep{Extension to the missing monomials}
Let $\mathcal H$ be the real Hilbert space of square-summable
coefficients on unitary cusps. Send $y^a$, $a\in I_e$, to
$X_{2a+e}$, extending by real linearity. Denote this map by
$E_e$. By~\eqref{eq:availablemean} its inner product is
$\mathcal L(y^e PQ)$. It extends isometrically for this
seminorm to all polynomials. Indeed for any fixed $j\ge1$
use
\[
             y^j\big(1-(1-y/4)^m\big)^m .
\]
Its degrees lie in $[m,L_m]$ for sufficiently large $m$.
On $[0,\eta]$ its difference from $y^j$ has modulus at most
$\eta^j$, and on $[\eta,4]$ at most
$4^j m(1-\eta/4)^m$ for $0<\eta<4$. Thus convergence
is uniform. The seminorm is bounded by twice the supremum
norm by positivity, giving well-defined limits in $\mathcal H$.

\proofstep{Four orthogonal systems}
Call the two outcomes in Lemma~\ref{lem:missingmom} cases
I and II respectively. Put
\[
 \begin{split}
 A_i&=1+\sum_{h=1}^i C_h
       =\sum_{j=0}^i(-1)^{i-j}\binom{i+j}{2j}y^j,\\
 B_i&=\sum_{j=0}^i(-1)^{i-j}\binom{i+j+1}{2j+1}y^j,
          \qquad B_{-1}=0 .
 \end{split}
\]
The Laurent rules are
\[
    A_i=\sum_{h=0}^{2i}x^{2i-2h},\qquad
    (x+x^{-1})B_i=\sum_{h=0}^{2i+1}x^{2i+1-2h}.
\]
Indeed the two sequences in $i$ satisfy
$U_{i+1}=(y-2)U_i-U_{i-1}$, with first two terms
$1,y-1$ and $1,y-2$ respectively, from the Laurent sums.
Their generating functions are consequently
$(1+T)/((1+T)^2-yT)$ and $1/((1+T)^2-yT)$.
Expansion first in $yT/(1+T)^2$ and then in $T$ gives
the indicated binomial coefficients.

In case II for $e=0$, we need one additional character.
We have $\|X_2-\id\|^2=1+c_2=2$. Thus there is a nontrivial
quadratic self-twist $\chi$ as in the finite proof. Use the
same $\epsilon=\chi_v(\varpi_v)^l$ and extend $E_0$ by
$\epsilon\mapsto\chi$. This preserves the inner products.
Indeed $\epsilon^2=1$, $\mathcal L(\epsilon)=0$ and
$y(1-\epsilon)=0$, and the same mixed pair identities with
the character persist under the uniform approximation.
In particular the inner product of $E_0(y^j)$ with $\chi$
is $\mathcal L(y^j)$ for all $j\ge1$. Write
$V_i=C_i-(-1)^i(1-\epsilon)$, including $V_0=1+\epsilon$.

For the chosen $e$ and case take the following $P_i$, $i\ge0$,
using $V_0$ without normalization at this one index.
\[
\begin{array}{c|cc}
 & \text{I}&\text{II}\\ \hline
 e=0&A_i&V_i\\
 e=1&B_i&B_i-B_{i-1}
\end{array}
\]
Then $E_e(P_i)$ are mutually orthogonal and have norm one
except for $E_0(V_0)$ of squared norm two. For case I the
identities
\[
 A_iA_j=\sum_{h=|i-j|}^{i+j}A_h,\qquad
 yB_iB_j=\sum_{h=|i-j|}^{i+j+1}A_h
\]
follow by summing the Laurent expressions. Only $A_0$ has
nonzero mean, equal to one. In case II,
$V_iV_j=V_{|i-j|}+V_{i+j}$ and only $V_0$ has nonzero mean,
equal to one. For the odd system in this case
\[
 y(B_i-B_{i-1})(B_j-B_{j-1})
                         = C_{|i-j|}+C_{i+j+1},
\]
since the two Laurent differences retain just the extremes
after multiplication by $x+x^{-1}$. Its mean is $\delta_{ij}$
because $c_0=2$ and $c_m=(-1)^m$ for $m>0$.

\proofstep{Integral coordinates}
For $i\ge1$ the coefficient of $y^j$ for a missing $j$ in
$P_i$ has the form $(-1)^i b_j(i)$ with
\[
 b_j(i)=(-1)^j
  \left(\binom{i+j+e}{2j+e}+
           \mathbf 1_{\mathrm{II}}\binom{i+j+e-1}{2j+e}\right).
\]
Here $j\ge2$ if $e=0$ and $j\ge1$ if $e=1$. For case II
at even indices use $C_i=A_i-A_{i-1}$, the additional terms
being integral combinations of known characters. The
binomial polynomials have the correct zero values for
$1\le i<j$. The degrees $2j+e$ of $b_j$ are distinct, at
least three, and the leading coefficient multiplied by the
factorial of its degree is $\pm1$ or $\pm2$.

Fix a cusp $\tau$ and let $w_i$ be $(-1)^i$ times the
$\tau$ coordinate of $E_e(P_i)$, $i\ge1$. Their squared sum
is at most one, by subtracting finite orthogonal projections
from the unit basis vector at $\tau$. For each interval in
\eqref{eq:indexrun}, and $1\le i\le L_m$, all contributions
to $w_i$ are integers except possibly
\[
                 \sum_{\substack{j<m\\ j\notin I_e}}
                      b_j(i)\big(E_e(y^j)\big)_\tau .
\]
This is a polynomial of degree at most $2m-1$, so
Lemma~\ref{lem:modapprox} gives integrality of every $w_i$.
Hence each $E_e(P_i)$, $i\ge1$, is a signed single cusp.

In fact the signs are positive. For $a\ge1$ expand
$y^a=\sum_{i=0}^a n_{a,i}P_i$ with
\[
 n_{a,i}=
 \begin{cases}
  \binom{2a+e}{a-i}-\binom{2a+e}{a-i-1}&\text{in I},\\
  \binom{2a+e}{a-i}&\text{in II},
 \end{cases}
\]
except that in II for $e=i=0$ the coefficient is
$\frac12\binom{2a}{a}$. These are positive integers. Indeed
the last binomial coefficient is even by
$\binom{2a}{a}=2\binom{2a-1}{a-1}$. The identities follow
from the binomial coefficients of $(x+x^{-1})^{2a+e}$,
using successive differences in I and single opposite
pairs in II. In the even case II use this calculation for
$\epsilon=1$. For $\epsilon=-1$ both sides vanish.
Taking an available $a\ge i$ shows that the inner product
of the signed cusp with the positive list $X_{2a+e}$ is
positive, ruling out the negative sign. These expansions
now show that $E_e(y^j)$ is a finite effective list for
every $j\ge1$, and $j=0$ was available from the start.

\proofstep{Local identification on one finite interval}
We must still recognize these positive lists as the required
powers. Choose a sufficiently large interval
$[m,L]$, $L=L_m$, in~\eqref{eq:indexrun}. Work at finite
places good simultaneously for the finitely many lists and
characters in use through $L$, with every available power
through $L$ having its prescribed good roots. This omits
only finitely many places, which can depend on the interval.
For such a place write $a_v=ux$, $b_v=u/x$ and $z=x^2$.
Use the group ring of $\C^\times$ with basis elements
$[\alpha]$, so that addition counts multiplicities and
multiplication forms all products. The predicted multisets
for the monomials are
\[
           ([ux]+[u/x])^e\big([z]+2[1]+[z^{-1}]\big)^j .
\]
Evaluate expressions for $P_i$ by linearity, using
$[\chi_v(\varpi_v)]$ for $\epsilon$ when needed. For
$i\ge1$ every predicted multiplicity is nonnegative and at
most $2i+2$. Indeed in I we have the ordinary Laurent sums
with the common factor $[u]^e$. In II for $e=1$ only the two
terms $[ux^{2i+1}]+[ux^{-2i-1}]$ remain. In II for $e=0$
we have $[z^i]+[z^{-i}]$ if the character is trivial locally.
If its value on the uniformizer is $-1$ then $z=-1$ by
the self-twist and the expression becomes
$2[(-1)^i]-(-1)^i([1]-[-1])=[1]+[-1]$.

Fix $\alpha\in\C^\times$. Let $d_j$ denote its multiplicity
in the actual list $E_e(y^j)$ minus that predicted above.
For available $j$ through $L$ this difference is zero.
The corresponding difference for $E_e(P_i)$ is
\[
    (-1)^i p(i),\qquad
    p(i)=\sum_{\substack{j<m\\j\notin I_e}} d_j b_j(i),
                    \qquad 1\le i\le L .
\]
In particular $(-1)^ip(i)\ge-(2L+2)$ there.

If some $d_j\ne0$ in this sum then $p$ has degree
$3\le d<2m$, with $d!$ times its leading coefficient a
nonzero integer by the distinct degrees. Take $h$ the
largest odd integer at most $(L-2)/d$. For large $m$ this
gives $h\ge L/(2d)$. The $d$-th difference
\[
        \Delta_h^d p(i)=
              \sum_{r=0}^d(-1)^{d-r}\binom dr p(i+rh)
\]
is constant, equal to $h^d d!$ times the leading coefficient.
After multiplication by $(-1)^{i+d}$ the sum is at least
$-2^d(2L+2)$ for $i=1,2$, since $h$ is odd.
The two signs are opposite, so
\[
          \left(\frac{L}{8m}\right)^3
                 \le (h/2)^d \le 2L+2 ,
\]
impossible for large $m$. This proves equality of the
multiplicities throughout the interval and at all earlier
indices. The bound on $m$ is independent of the place,
$\alpha$ and the coefficients of $p$.

For any fixed $j$ take just one such interval with $m>j$.
The resulting equality at almost every place includes the
expected rank. Undo the normalization by the central character
to conclude that $2j+e$ is available whenever positive.
\end{proof}

\section{The ninth, eleventh and prime powers}\label{sec:splitT4b}

\sectionopening{In this section, we continue the study of a
nontempered place of Section~\ref{sec:splitT4}, assuming that all
sufficiently large even powers are available. The ninth power
excludes the exponents $1/12$ and $1/16$
(Proposition~\ref{prop:ninth}, Subsection~\ref{sec:ninth}), and the
eleventh power excludes $1/20$ (Proposition~\ref{prop:eleventh},
Subsection~\ref{sec:eleventh}). The last step of the second argument
reduces multiplicities modulo eleven; in
Subsection~\ref{sec:primep} it is extended to every prime $p\ge11$
(Proposition~\ref{prop:primep} and Corollary~\ref{cor:primep2}).
Lemmas~\ref{lem:nullN} and~\ref{lem:finitepair} and these
propositions are used again in Section~\ref{sec:splitT5}.}

\subsection{The ninth power}
\label{sec:ninth}

\sectionopening{In this subsection, we assume that the ninth power is
available and exclude $k=6,8$ (Proposition~\ref{prop:ninth}). The
tools are the mean~\eqref{eq:sumean15}, the negligibility of the
nontempered good places (Lemma~\ref{lem:nullN}) and the constituents
of small rank of the odd powers (Lemmas~\ref{lem:evenroots}
and~\ref{lem:x9low}). Lemma~\ref{lem:finitepair} isolates the
argument at a finite place for use in Subsections~\ref{sec:eleventh}
and~\ref{sec:primep}.}

\begin{proposition}\label{prop:ninth}
Assume all sufficiently large even powers and the ninth
power are available. At a nontempered place, of any type, the
complementary exponent is $1/(2k)$ with $k$ even and $k\ge12$. The
proof uses no classification ingredient: that the exponent is $1/(2k)$ with
$k\ge6$, and the exclusion of odd $k$ and of $k=10$, come from the proof
of Theorem~\ref{thm:ray} through its last square, and $k=6,8$ are
excluded below.
\end{proposition}

Unlike Theorem~\ref{thm:ray}, the proposition has no finite version
here. Lemma~\ref{lem:nullN} and the mean-zero property of primes of
bounded order below are limits that use infinitely many even powers.
The cases $k=6,8$ are also excluded at finite and real places by
Theorem~\ref{thm:ray}, and $k=6$ at complex places by
Corollary~\ref{cor:Gtwo}, which applies since Corollary~\ref{cor:tails} makes
every even power available. We give a direct argument at every place
at the end of the proof. The case $k=10$ follows from the last square in
Theorem~\ref{thm:ray}.

We rule out $k=8$ by constructing
a different comparison. The difficulty is that even after
identifying a cusp in a mean-square sense, the exact local
roots might differ at infinitely many primes of mean zero.

Suppose there is a nontempered place. We have all even
powers by Corollary~\ref{cor:tails}, with $S_{2j}$ cuspidal
as in the first paragraph of the proof of
Corollary~\ref{cor:evencomplex}, which uses only the proof of
Theorem~\ref{thm:ray} through~\eqref{eq:Snorm}. Recall $a=ux$,
$b=u/x$, $u^2=\omega_v(\varpi_v)$ at good finite places.
Here $|u|=1$ since $\omega$ is unitary. We do not assume $|x|=1$ at
every good place: the pairs $(v,l)$ at such places, $v\notin S$, form the set $N$ of
Lemma~\ref{lem:nullN} below, and the arguments below use $|x|=1$ only
off $N$.

We use the same symbols at prime powers, raising each to
the corresponding power. Put $z=x^2$ and
\[
           T_j=x^j+x^{j-2}+\cdots+x^{-j},\qquad
           y=(x+x^{-1})^2 .
\]
Thus the trace of $S_{2j}$ is $T_{2j}$. The mean
$\mathcal L$ on real quantities, using real parts of
Hermitian products for traces, satisfies
\begin{equation}\label{eq:sumean15}
  \mathcal L(f)=[z^0]f-[z^1]f
     \quad\text{for every real Laurent polynomial }
                  f(z)=f(1/z).
\end{equation}
Indeed $c_1=-1$ and $c_d=0$ for $d\ge2$, by taking the
parameter $K$ of the finite argument arbitrarily large. Here we
are in the ordinary case of that argument, since the paragraph
``The resulting cusps'' in the proof of Theorem~\ref{thm:ray}
excludes the self-twist case at a nontempered place. In particular
$\mathcal L(T_iT_j)=\delta_{ij}$ for $i,j$ of the same
parity, by multiplying the sums. We also use that $\pi$ and $S_3$
have exactly the roots $uT_1$ and $uT_3$ at every good prime, as shown
in Lemma~\ref{lem:x9low} below. Finite changes of omitted sets do not affect these means, since
every mean used is that of a pair product and each removed local
pair logarithm converges absolutely at $\sigma=1$ by
Lemma~\ref{lem:boundary}.

The powers with $z$ of bounded order have mean zero.
For $q\ge2$ divisible by every order in question, their
indicator is bounded by the Laurent polynomial
\[
   \frac1{M^2}\Big(\sum_{h=0}^{M-1}z^{qh}\Big)\Big(\sum_{h=0}^{M-1}z^{-qh}\Big),
\]
which is nonnegative at every good place: off the set $N$ of
Lemma~\ref{lem:nullN} below the two factors are complex conjugate, and
on $N$ both are positive, and equals
one where $z^q=1$. Its mean is $1/M$ by~\eqref{eq:sumean15}. Let $M$ tend to
infinity. In calculations of means we may therefore
discard powers at which $z$ has order below any fixed
threshold. In particular this discards all powers of primes
whose initial $z$ has such order. Such powers do not meet $N$, where
$z$ has infinite order. We call $z$ generic in
the following finite calculations if its order is greater
than $30000$ or infinite, with the threshold increased to
$\max(30000,n2^n)$ when working with $X_n$. This separates
all exponents used in comparing individual roots below.

The following lemma shows that the means cannot detect possible
nontempered good places. It lets the arguments below avoid assuming temperedness at good
places.

\begin{lemma}\label{lem:nullN}
Assume all sufficiently large even powers are available, and that $\pi$ is nontempered at some place, so that by Corollary~\ref{cor:tails} and the first paragraph of the proof of
Corollary~\ref{cor:evencomplex}, which uses only the proof of
Theorem~\ref{thm:ray} through~\eqref{eq:Snorm}, every $S_{2j}$,
$j\ge1$, is a nontrivial unitary cusp. Fix $J\ge1$ and an omitted set
$S$ containing the ramification and the exceptional sets of $S_{2j}$
for $j\le J$. Let $N$ be the
set of pairs $(v,l)$, $v\notin S$, with $\pi_v$ nontempered, and
put $t_{v,l}=z_v^l+z_v^{-l}$, $w_{v,l}=1/(lq_v^{l\sigma})$ and $\Lambda=\log(1/(\sigma-1))$.
Then
\[
  \lim_{\sigma\downarrow1}\Lambda^{-1}\sum_{(v,l)\in N}w_{v,l}=0 .
\]
If an array satisfies $|f_{v,l}|^2\le C(2+t_{v,l})^J$ on $N$, then
also $\Lambda^{-1}\sum_N|f_{v,l}|w_{v,l}\to0$.
\end{lemma}

\begin{proof}
Off $S$ the number $t_{v,l}=z^l+z^{-l}=|a^l+b^l|^2-2$ is real and at
least $-2$, by dual-conjugate symmetry. At a nontempered good place $\{a,b\}=\{\bar a^{-1},\bar b^{-1}\}$
forces $a\bar b=1$. Since $|u|=1$, this makes $x$ real, so $z=x^2$ is
real, positive and different from one, so $t_{v,l}>2$ for every $l$.

There is a finite bound using just the orthonormality of
$S_0,S_2,\ldots,S_{2m}$ and their good expressions. Put
\[
 D_m^*=\sum_{j=0}^m(2j+1)^2
       =\frac{(m+1)(2m+1)(2m+3)}3,\qquad
 H_m=\frac1{D_m^*}\sum_{j=0}^m(2j+1)T_{2j}.
\]
Here $T_{2j}=\sum_{h=-j}^j z^h$ at the prime power in question.
On $N$ each $z^h+z^{-h}\ge2$, so $H_m\ge1$. Everywhere
$H_m$ is real. Enlarge $S$ to $\Sigma_m$ by the finitely many
exceptions for these $m+1$ lists. By the partial pair logarithms
in~\eqref{eq:momentidentity}, the mean of $H_m^2$ outside
$\Sigma_m$ is exactly $1/D_m^*$. The omitted places in
$\Sigma_m\setminus S$ contribute at most
$\sum_{v\in\Sigma_m\setminus S}\sum_{l\ge1}q_v^{-l}/l=O_m(1)$
to the unnormalized indicator sum. Consequently
\[
 \limsup_{\sigma\downarrow1}\Lambda^{-1}\sum_N w
 \le \frac{3}{(m+1)(2m+1)(2m+3)} .
\]
First take this upper limit with $m$ fixed, then let $m$ grow.
No common exceptional set for infinitely many powers is needed.

This bound is optimal among squares of real linear combinations
$\sum_{j=0}^m a_j T_{2j}$ normalized to have value one at $z=1$.
Indeed $1=(\sum_j(2j+1)a_j)^2\le D_m^*\sum_j a_j^2$,
and the last sum of squares is their mean square.

For the second assertion use the Cauchy--Schwarz inequality for
the positive weights,
\[
 \sum_N|f|w\le\Big(\sum_N w\Big)^{1/2}
      \Big(C\sum_{v\notin S,\,l}(2+t_{v,l})^Jw_{v,l}\Big)^{1/2}.
\]
Here $(2+t)^J=(2+z+z^{-1})^J\ge0$ off $S$, and the last sum is $O(\Lambda)$ by expanding in $T_0,\ldots,T_{2J}$
of even index and using their means, since
$(2+z+z^{-1})^J$ has $z$-degree $J$. Divide by $\Lambda$.
\end{proof}

\noindent
At a pair in $N$ the number $x$ is real and $2+t_{v,l}=(x^l+x^{-l})^2$.
So a list of rank $r$ with good roots $u^ex^d$, $|d|\le n$, has
$|\tr|^2\le r^2(2+t)^n$ there, and products
of such traces are again of this type. Applying the lemma with $J$
the largest exponent occurring, and $S$ also containing the
exceptional sets of the lists involved, two such arrays that agree
off $N$ have the same means, or the same limits along any sequence
$\sigma\downarrow1$. The mean of the indicator of the
complement of $N$ exists and equals one.

\paragraph{Use in this section.}
Every use of unit moduli at good places below and in
\S\ref{sec:primep} is one of three kinds: an algebraic identity valid at every good place;
an inequality integrated against the weights, which by
Lemma~\ref{lem:nullN} needs only to hold off $N$; or a statement that
needs a tempered good place, or a set of tempered places of positive
lower mean, which the complement of $N$ supplies. Each such use is
marked where it occurs. Consequently the arguments below use no classification ingredient. The
lemma cannot exclude nontempered good places, since means do not see
them; these, and all bad places, are handled place by place, at
complex places by Proposition~\ref{prop:infty}, at finite places by Proposition~\ref{prop:raw}, as at the end of the
proof of Proposition~\ref{prop:ninth} and in Lemma~\ref{lem:finitepair}, and at real
places by Proposition~\ref{prop:infty} after a sign twist. In particular no classification ingredient is used in
Propositions~\ref{prop:ninth} and~\ref{prop:primep},
Corollary~\ref{cor:primep2}, or Proposition~\ref{prop:eleventh}.

\begin{lemma}\label{lem:evenroots}
Suppose a unitary cusp $\tau$ has at almost all finite
places every root of the form $z^c$ for integers $c$ in a
fixed bounded range. Then $\tau$ is one of the $S_{2j}$.
\end{lemma}

\begin{proof}
Otherwise its trace would have zero real inner product
with every $y^b$, since $y^b$ is a combination of the
$T_{2j}$. Let $r$ be its rank. On the set $N$ of
Lemma~\ref{lem:nullN} its trace is bounded in square by
$r^2(2+t)^{2c_0}$, with $c_0$ the largest $|c|$, and $y^b=(2+t)^b$, so by that lemma the mean of its trace against $y^b$, and
$\mathcal L(y^b)$, may be computed off $N$, where every root
has modulus one. There, for fixed sufficiently small $\eta>0$,
\[
  \Re\tr\tau\ge r/2\quad(y>4-\eta),\qquad \Re\tr\tau\ge-r\quad\text{otherwise},
\]
since $|z-1|^2=4-y$. Thus the mean against $y^b$ is at least
\[
         \frac r2\mathcal L(y^b)-\frac{3r}2(4-\eta)^b ,
        \qquad
         \mathcal L(y^b)=\frac1{b+1}\binom{2b}b
                       \ge\frac{4^b}{(b+1)(2b+1)} .
\]
The equality is~\eqref{eq:sumean15} and the inequality
uses the largest binomial coefficient. Positivity for
large $b$ is a contradiction.
\end{proof}

\begin{lemma}\label{lem:x9low}
For any available odd $n$, every constituent $\tau$ of the
normalized $X_n$ has even rank. The only possibilities of rank below six are $\pi$
and the cusp $S_3$ with good trace $uT_3$.
\end{lemma}

\begin{proof}
First $S_3$ exists. The pair $\pi\times S_2$ has a
unitary lift by Corollary~\ref{cor:small}. Subtract $\pi$
to get a virtual list of rank four and good trace $uT_3$.
It has squared norm one by~\eqref{eq:sumean15}, hence is
a single positive cusp. Subtraction on the good roots
removes exactly the two entries $ux,u/x$, so the remaining
roots are those of $uT_3$ including collisions.

Write the good roots of $\tau$ as $ux^{d_j}$, with $d_j$
odd, $|d_j|\le n$, and let $r$ be its rank. Its central
character $\omega_\tau$ satisfies
$\omega_\tau^2\omega^{-r}=\id$ by Lemma~\ref{lem:evenroots}
in rank one, since at good places the quotient is
$z^{\sum_jd_j}$. For generic $z$ we get $\sum_jd_j=0$
since $nr\le n2^n$. Generic primes exist by
the mean-zero observation. Hence $r$ is even.

If $r=2$ the exponents are $\pm d$ at generic places
with $d>0$. The lift of $\tau\times\pi^\vee$ in
Corollary~\ref{cor:small} consists of even $S_{2j}$ by
Lemma~\ref{lem:evenroots}. Its total rank is four, so $j\le1$
and comparison of the largest exponent forces $d=1$.
The inner product of $\tau$ with $\pi$ is therefore one,
so $\tau=\pi$.

For $r=4$ take the exterior square lift of $\tau$ by
Kim's theorem \cite[Theorem~A]{Kim03}, in the form recorded in
\cite[\S1, pp.~33--34]{AR}. We use only the transfer
outside a finite set, so no local condition above 2 or 3
is needed. Twist by $\omega^{-1}$, giving at almost all
places the six roots $x^{d_i+d_j}$ for $i<j$. By
Lemma~\ref{lem:nullN} there are good places outside $N$ and outside
the exceptional set of this lift, and there each root has
modulus one.

At almost all places the roots of each constituent
form a sub-multiset of these six roots, all of the form $z^c$. Even if
one writes the isobaric constituents as real twists of unitary cusps,
their real twists must be zero by the modulus of the determinant of
each constituent at such a place.
By Lemma~\ref{lem:evenroots} all constituents are $S_{2j}$
with $j\le2$. Each has root $1$. Thus some pair of
exponents at a generic place sums to zero. The other pair
does also by the determinant. Write the exponents as
$\pm p,\pm q$, $1\le p\le q$. Then $p+q$ is twice the
largest $j$ in this fixed lift. The two possibilities
$(p,q)=(1,1),(1,3)$ are thereby distinguished uniformly.
The former gives inner product two with $\pi$, impossible.
The latter gives inner product one with $S_3$. This proves
the lemma.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:ninth}]
\proofstep{Decomposition of $X_9$}We now assume $k=8$ and derive a contradiction; the case $k=6$ is
treated at the end. The formal
trace identity is
\begin{equation}\label{eq:x9split}
         (x+x^{-1})^9=42T_1+48T_3+27T_5+8T_7+T_9 .
\end{equation}
Taking inner products against the first two cusps and
squaring by~\eqref{eq:sumean15}, removing $42\pi$ and
$48S_3$ from $X_9$ leaves an effective list of rank $236$
and squared norm $794=27^2+8^2+1$. Each remaining rank is
at least six. Hence the multiplicities $m_i$ satisfy
$\sum_i m_i\le39$, and $\max_i m_i\ge21$ since
$20\cdot39<794=\sum_i m_i^2$.

At generic primes the counts per exponent after removing
the common $u$ are $36$ on each of $\pm1,\pm3,\pm5$,
$9$ on $\pm7$ and $1$ on $\pm9$. Thus the cusp of maximum
multiplicity has exactly the first six exponents, once each.
Denote it by $\tau_5$. Its multiplicity is $27$ by the
inner product with $X_9$, computed with $uT_5$ at generic
primes. The remainder has rank $74$, $\sum_i m_i^2=65$
and $\sum_i m_i\le12$. The exponent $9$
forces some $m_i=1$. Removing one such constituent
leaves $\sum_i m_i^2=64$, $\sum_i m_i\le11$.
If $\max_i m_i\le6$, then $\sum_i m_i^2\le6^2+5^2$ by moving units towards the largest entries.
If $\max_i m_i=7$, the others have $\sum m_i\le4$ and $\sum m_i^2=15$, impossible. Thus
\[
           X_9=42\pi\boxplus48 S_3\boxplus27\tau_5
                        \boxplus8\tau_7\boxplus\tau_9
\]
in multiplicity notation, with $\tau_7,\tau_9$ single
cusps. The rank of $\tau_7$ is either six or eight.

\proofstep{The rank of $\tau_7$}If its rank is six, its exponents are obtained from $T_7$
by deleting a pair $\pm j$, $j\in\{1,3,5,7\}$, at each
generic prime. Indeed the counts after removing $27\tau_5$
are at most nine, and the determinant forces opposite
omissions. Put
\[
       P=\prod_{j=1,3,5,7}(x^j+x^{-j}),\qquad
          W=u^{-1}\tr(\tau_9)
\]
at prime powers, with $\tr$ denoting the sum of the
corresponding powers of the good roots. Then at generic
powers $W-T_9=8(x^j+x^{-j})$ for the omitted pair, so
$|P|\le|W-T_9|$ off the set $N$ of Lemma~\ref{lem:nullN}, where $|x|=1$.
All arrays in this argument have good roots $x^d$ with $|d|\le 18$,
so by that lemma their means may be computed off $N$. We have $\mathcal L(P^2)=18-14=4$ by
\eqref{eq:sumean15}, by multiplying the four factors
$2+z^j+z^{-j}$. But
\[
          |W-T_9|^2+|W+T_9|^2=2|W|^2+2T_9^2
\]
has mean four since $\tau_9$ is cuspidal. This forces
$|W+T_9|^2$ to have mean zero. That is impossible.

For
$y$ sufficiently near four, $x$ is near $1$ or $-1$ and
all the summands in both $W$ and $T_9$ are odd powers
$x^d$ with $|d|\le9$. Their real parts have the same sign
and absolute value at least $1/2$. This region, with $N$ removed, has strictly positive lower mean
by using $y^b$ and its mean as in Lemma~\ref{lem:evenroots}, since
$y^b$ has the same mean off $N$.

This contradiction proves that
$\tau_7$ has rank eight. Thus $\tau_9$ has rank ten,
and all three $\tau_j$ have exactly the roots of $uT_j$
at generic primes. Hence
$\tau_j\simeq\tau_j^\vee\otimes\omega$, since the two cusps
have inner product one. This consequence holds at every
good prime, including those of small order.

\proofstep{The exact comparison}We check the possible discrepancies directly. For
$\operatorname{ord}(z)\ge4$, including infinite order, the
multiplicity of a particular root in $uT_7$ is at most two
and in $uT_9$ at most three.
Since $27>8\cdot2+3$, the multiplicities in $\tau_5$
cannot exceed those of $uT_5$ by~\eqref{eq:x9split},
viewed as a multiset identity. Equality follows by rank.
Similarly $8>3$ gives equality for $\tau_7$ and hence
for $\tau_9$. Order one is immediate. For order two the
two possible roots after removing $u$ are inverse to one
another and must have equal multiplicities by the duality
just proved.

In order three choose the sign of $x,u$ so $x^3=1$.
In the order $1,x,x^{-1}$ the predicted multiplicities
for $T_5,T_7,T_9$ are
\[
                 (2,2,2),\quad(2,3,3),\quad(4,3,3).
\]
The counts $d_j$ at $1$ for the actual cusps after removing
$u$ are even by inverse symmetry. They satisfy
$27d_5+8d_7+d_9=74$ and $0\le d_j\le j+1$. If $d_5=2$
this gives the predicted values, and the only alternative
is $d_5=0,d_7=8,d_9=10$.

In both cases there is the exact weak comparison
\begin{equation}\label{eq:x9match}
 \begin{split}
 D&=(\tau_7\times\tau_7^\vee)
                      \boxplus7(\tau_7\times\pi^\vee),\\
 Y&=\left(\boxplus_{j=0}^{7} S_{2j}\right)
                      \boxplus7(S_8\boxplus S_6).
 \end{split}
\end{equation}
Indeed the predicted products have these Laurent sums by
$T_7^2=\sum_{j=0}^7 T_{2j}$ and $T_7 T_1=T_8+T_6$.
In the exceptional alternative, for every power prime
to three the trace of $\tau_7$ with scalar removed changes
from $-1$ to $8$ and that of $\pi$ is $-1$.
The change in the combined trace is $63-7\cdot9=0$.
At powers divisible by three there is no change. Equality
of all power sums gives equality of the multisets, by
expanding the logarithmic derivative of their polynomials.

\proofstep{Complex places}Suppose first that the nontempered place is complex. Apply
Proposition~\ref{prop:infty} to~\eqref{eq:x9match} as for
the final square. For either list of real entries evaluate
a multiset of entries $d$ by summing $\exp(td)$ for real
$t$. Denote this sum for $\tau_7$ by $\Phi$, and put
$\Psi=T_7(e^{t/16})$, $U=T_1(e^{t/16})$ with the argument
indicating $x$. Duality up to a unitary twist preserves these
real lists for $\tau_7$ and $\pi$. Thus
\[
             \Phi^2+7U\Phi=\Psi^2+7U\Psi .
\]
Positivity gives $\Phi=\Psi$ for all $t$. Comparing largest
exponents successively gives the real entries of $\tau_7$.
Their total width is $7/8$ in the union of the two lists,
so every angular weight is zero. Thus the first pair has a
gamma shift of real part $-7/8$, whereas the standard shifts
of $Y$ are strictly to the right of $-1/2$. This contradicts
Corollary~\ref{cor:strip} for the product comparison since
$7/8>1-2/15$ and all ranks in $Y$ are at most fifteen. The corollary applies to this sum of pair products by the same proof,
as in the final square of Theorem~\ref{thm:ray}.

\proofstep{Finite places}The same comparison excludes a nontempered finite place $v$ with $k=8$.
Nothing in the derivation of~\eqref{eq:x9match} used that the
nontempered place is complex.

After the normalizing twist of the proof
of Theorem~\ref{thm:ray}, $\pi_v$ is a sum of two unramified characters
with slopes $\pm1/16$ and zero monodromy, by the local analysis of Corollary~\ref{cor:ranktworat}. The twist
leaves the $X_{2i}$, hence the $S_{2j}$ and $Y$, unchanged, and it
multiplies $\tau_7$ and $\pi$ by the same character, so $D$ is
unchanged.
\begin{enumerate}
\item\label{it:ninthinertia}\emph{Inertia.} Each $S_{2j}$ has trivial inertia at $v$, and its
Frobenius spectrum is $T_{2j}(x)$ as a multiset, by
Proposition~\ref{prop:raw} applied successively as in the proof of
Theorem~\ref{thm:ray} for the $X_{2i}$. Indeed $S_{2j}=E(P_j)$ is an
exact integral combination of the $X_{2i}$, and inertia invariants with
their Frobenius action are additive. Hence the inertia invariants of $Y$ have
dimension $\sum_{j\le7}(2j+1)+7(9+7)=176$. Let $\phi$ be the
Weil--Deligne parameter of $\tau_{7,v}$, of dimension eight. The
invariants of $D$ have dimension
$\dim\operatorname{End}_I(\phi)+14\dim\phi^I\le64+112$.
Proposition~\ref{prop:raw} equates the two dimensions, so the total
$176$ forces equality in both bounds. Thus $\dim\phi^I=8$, that is,
$\phi^I=\phi$.
\item\emph{Slopes.} Let $\Phi(t)$ be the sum of $\exp(td)$ over the
slopes $d$ of the Frobenius eigenvalues of $\tau_{7,v}$ with $u$
removed. Duality up to the unitary $\omega_v$ gives $\Phi(-t)=\Phi(t)$.
The equality of Frobenius multisets in Proposition~\ref{prop:raw},
followed by the homomorphism to slopes, gives
$\Phi^2+7U\Phi=\Psi^2+7U\Psi$ with $\Psi,U$ as above and $x^d$
standing for slope $d/16$. Hence $\Phi=\Psi$, and the slopes of
$\tau_{7,v}$ are $\pm1/16,\pm3/16,\pm5/16,\pm7/16$.
\item\emph{Monodromy and the extra root.} Monodromy shifts slopes by
exactly one, and the width is $7/8<1$, so $\tau_{7,v}$ has zero
monodromy. Then the local factor of $\tau_7\times\tau_7^\vee$ at $v$
has a reciprocal root of modulus $q_v^{7/8}$. Every root of the local polynomial of $Y$ has modulus below
$q_v^{1/2}$, since its constituents are unitary cusps. This bound
concerns Euler roots, which come from the kernel of monodromy, not the
full Frobenius spectrum: the $S_{2j}$ with $j\ge4$ have nonzero
monodromy at $v$. So Corollary~\ref{cor:separate} gives an extra
finite root with real part $7/8$.
\end{enumerate}
This contradicts Corollary~\ref{cor:strip}, again since
$7/8>1-2/15$, using its finite-root case.

\proofstep{Real places}At a nontempered real place $v$ with $k=8$ argue as at the complex
place. Proposition~\ref{prop:infty} again gives $\Phi=\Psi$, so the
real entries of $\tau_{7,v}$ are $\pm1/16,\pm3/16,\pm5/16,\pm7/16$,
each once. A two-dimensional discrete-series constituent
$D_m|\cdot|^a$ has entries $a\pm m/2$, $m\ge1$, at distance at least
one. Since the width is $7/8<1$, $\tau_{7,v}$ is a sum of characters
$\chi_l=|\cdot|^{s_l}\operatorname{sgn}^{\varepsilon_l}$. Let $\chi_+$ and
$\chi_-$ be those with $\Re s_+=7/16$ and $\Re s_-=-7/16$. Let
$\xi$ be the quadratic idele class character of $F(\sqrt\alpha)$, where
$\alpha\in F^\times$ is negative at $v$ and positive at the other real
places (weak approximation), so that $\xi_v=\operatorname{sgn}$. Put
$e=\varepsilon_++\varepsilon_-\bmod2$. Replace the comparison by
$D\otimes\xi^e$ against $Y\otimes\xi^e$. This is still a weak match
of a sum of pair products, namely
$((\tau_7\otimes\xi^e)\times\tau_7^\vee)\boxplus7((\tau_7\otimes\xi^e)\times\pi^\vee)$,
against a sum of unitary cusps of rank at most fifteen.

(Twisting both $\tau_7$ and $\tau_7^\vee$ by $\xi$ would change
nothing.) The entry $\chi_-\chi_+^{-1}\xi_v^e$ of the twisted first
pair is $|\cdot|^{s_--s_+}$ times an even character. Its factor
$\Gamma_\mathbb{R}(s+s_--s_+)$ has a pole at $s=s_+-s_-$, of real part
$7/8$; gamma factors have no zeros, so the pole survives in the gamma
factor of the pair list. The gamma factor of $Y\otimes\xi^e$ is
regular on $\Re s\ge1/2$, since every shift of a unitary cusp has real
part above $-1/2$ in either parity. So the gamma shift of real part
$-7/8$ contradicts Corollary~\ref{cor:strip} as at the complex place.

\proofstep{The case $k=6$}Now let the nontempered place $v$ have $k=6$, so $\delta=1/12$. The
argument from~\eqref{eq:x9split} through the order-three analysis of
the exact comparison, including the decomposition of $X_9$, the
exclusion of rank six for $\tau_7$ and the duality
$\tau_5\simeq\tau_5^\vee\otimes\omega$, used only means, generic primes and good places, never
the value of $k$. The comparison~\eqref{eq:x9match} is unsuitable,
since the width of $\tau_7$ would be $7/6>1$. Use $\tau_5$ instead:
\begin{equation}\label{eq:x5match}
 D'=(\tau_5\times\tau_5^\vee)\boxplus3(\tau_5\times S_3^\vee),\qquad
 Y'=\Big(\boxplus_{j=0}^{5}S_{2j}\Big)\boxplus3(S_2\boxplus S_4\boxplus S_6\boxplus S_8).
\end{equation}
The Laurent sums agree by $T_5^2=\sum_{j\le5}T_{2j}$ and
$T_5T_3=T_8+T_6+T_4+T_2$. At good primes with $\ord(z)\ne3$ the roots
of $\tau_5$ and $S_3$ are those of $uT_5$ and $uT_3$, so the good roots of $D'$ and $Y'$ agree there. At order three, with $x^3=1$ and the order $1,x,x^{-1}$, the
roots of $S_3$ have multiplicities $(2,1,1)$ and those of $\tau_5$ are
$(2,2,2)$ or the alternative $(0,3,3)$. The multiplicities of the
roots of $\tau_5\times\tau_5^\vee$ are $(12,12,12)$ or $(18,9,9)$, and
those of $\tau_5\times S_3^\vee$ are $(8,8,8)$ or $(6,9,9)$. In both
cases $D'$ has $(36,36,36)$, as has $Y'$. So~\eqref{eq:x5match} is a
weak match of a sum of pair products. Both sides have rank $108$, and
the largest rank in $Y'$ is eleven.

The local data of $S_3$ at $v$ come from the weak match of
$\pi\times S_2$ with $S_3\boxplus\pi$ of Lemma~\ref{lem:x9low}. At a finite $v$, normalized as before (the twist multiplies $\tau_5$
and $S_3$ by the same character, so $D'$ and $Y'$ are unchanged),
$S_{2,v}$ has trivial inertia with
spectrum $T_2(x)$ and zero monodromy, since its width $1/3$ is below
one. So $\pi_v\otimes S_{2,v}$ has trivial inertia, and
Proposition~\ref{prop:raw} gives $S_{3,v}$ trivial inertia and
spectrum $uT_3(x)$, with zero monodromy since the width is $1/2$. At an
infinite $v$, Proposition~\ref{prop:infty} gives the real entries
$\pm1/12,\pm3/12$ for $S_{3,v}$.

Now repeat the three place-by-place arguments above with $D',Y'$ in
place of $D,Y$, with $\Phi$ now the exponential sum of the entries (slopes at a finite
place) of $\tau_{5,v}$, with $\Psi=T_5(e^{t/12})$, and with $U$ replaced
by $\Upsilon=T_3(e^{t/12})$.
\begin{enumerate}
\item At a finite $v$, the invariants of $D'$ have dimension
$\dim\operatorname{End}_I(\phi)+12\dim\phi^I\le36+72$, where $\phi$ is
the parameter of $\tau_{5,v}$. Proposition~\ref{prop:raw} equates
this with $108$, so $\phi^I=\phi$.
\item At every $v$, $\Phi^2+3\Upsilon\Phi=\Psi^2+3\Upsilon\Psi$, so $\Phi=\Psi$ by positivity
of $\Phi+\Psi+3\Upsilon$. The entries of $\tau_{5,v}$ are
$\pm1/12,\pm3/12,\pm5/12$, of width $5/6<1$.
\item The width excludes monodromy at a finite place, discrete-series
constituents at a real place, and nonzero angular weights at a
complex place. At a finite place the first pair then has a reciprocal
Euler root of modulus $q_v^{5/6}$, so Corollary~\ref{cor:separate} gives
an extra finite root of real part $5/6$. At an infinite place, after
the sign twist $\xi^e$ when $v$ is real, it has a gamma shift of real
part $-5/6$. Every Euler root of $Y'$ has modulus below $q_v^{1/2}$, and the gamma factor of
$Y'$ (or of $Y'\otimes\xi^e$) is regular on $\Re s\ge1/2$.
\end{enumerate}
Corollary~\ref{cor:strip}, applied to this sum of pair products as
before, gives $5/6\le b_{11}=9/11$, which is false. So $k=6$ is
impossible at every place.
\end{proof}

\begin{lemma}\label{lem:finitepair}
Assume all sufficiently large even powers are available. Let $v$ be a
nontempered finite place, normalized as in the proof of
Theorem~\ref{thm:ray}, so that $\pi_v$ is a sum of two unramified
characters with slopes $\pm\delta$, $\delta>0$. Let $V$ be a unitary list
with $V\cong V^\vee\otimes\omega$ such that $V\times V^\vee$ weakly matches
$Y=\boxplus_{j\le J}c_jS_{2j}$, $c_j\ge0$, and suppose that the Laurent
sum of $Y$ equals $W(x)W(x^{-1})$ for an inversion-symmetric multiset
$W$ of odd powers $x^d$, $|d|\le d_0$, containing $x^{d_0}$. If $2d_0\delta<1$, then
$2d_0\delta\le b_{2J+1}$.
\end{lemma}

\begin{proof}
As in item~\ref{it:ninthinertia} of the finite-place argument at the end of the proof
of Proposition~\ref{prop:ninth}, each $S_{2j}$ has trivial inertia at $v$
with Frobenius spectrum $T_{2j}(x)$. So the inertia invariants of $Y$
have dimension $\rank Y=(\rank V)^2$. Let $\phi$ be the Weil--Deligne
parameter of $V_v$. The invariants of $V\times V^\vee$ are
$\operatorname{End}_I(\phi)$, of dimension at most $(\rank V)^2$, with
equality exactly when inertia acts on $\phi$ by a scalar character.
Proposition~\ref{prop:raw} equates the two dimensions, so inertia acts
by such a character.

This character $\chi$ is stable under Frobenius conjugation, so its
kernel $H$ is normal in the Weil group and $I/H$ is central in the
Weil group modulo $H$. That quotient is generated by $I/H$ and a lift
of Frobenius, hence abelian, so $\chi$ extends to a character
$\tilde\chi$ of the Weil group, with $|\tilde\chi(\mathrm{Fr})|=1$. Put
$\phi'=\phi\otimes\tilde\chi^{-1}$. It is unramified, has the same
monodromy and slopes as $\phi$, and satisfies
$\phi'\otimes\phi'^\vee=\phi\otimes\phi^\vee$ and
$\phi'\cong\phi'^\vee\otimes\omega_v\tilde\chi^{-2}$ with
$\omega_v\tilde\chi^{-2}$ unitary.

Let $\Phi(t)$ be the sum of $\exp(td)$ over the slopes of $\phi'$, and
$\Psi(t)=W(e^{t\delta})$. Duality gives $\Phi(-t)=\Phi(t)$, and $\Psi(-t)=\Psi(t)$ since $W$ is
inversion symmetric. The equality of
Frobenius multisets in Proposition~\ref{prop:raw}, followed by the
homomorphism to slopes, gives $\Phi^2=\Psi^2$. Both are positive, so
$\Phi=\Psi$ and the slopes of $\phi'$ are the $d\delta$, $x^d\in W$.
Monodromy shifts slopes by exactly one and the width is $2d_0\delta<1$,
so $\phi$ has zero monodromy. If $2d_0\delta\le1/2$ there is nothing
to prove, since $b_n\ge1/2$. Otherwise the local factor of $V\times V^\vee$
at $v$, which is that of $\phi'\otimes\phi'^\vee$, has a reciprocal root
of modulus $q_v^{2d_0\delta}$. The Euler roots of $Y$ have modulus below
$q_v^{1/2}$, since its constituents are unitary cusps.
Corollary~\ref{cor:separate} then gives an extra finite root with real
part $2d_0\delta$. Corollary~\ref{cor:strip}, in its finite-root case and
for this sum of pair products, gives $2d_0\delta\le b_{2J+1}$, since the
largest rank in $Y$ is at most $2J+1$ and $b_n$ is nondecreasing.
\end{proof}

\noindent
The same conclusion holds at a nontempered real place $v$, where $\pi_v$
has real entries $\pm\delta$. Proposition~\ref{prop:infty} and duality
give $\Phi^2=\Psi^2$ for the real entries of $V_v$, hence
$\Phi=\Psi$, exactly as at the complex place in the proof of
Proposition~\ref{prop:ninth}. A discrete-series constituent of $V_v$
would have two entries at distance at least one, which the width
$2d_0\delta<1$ excludes. So $V_v$ is a sum of characters. The
extreme characters are $\chi_\pm=|\cdot|^{s_\pm}\operatorname{sgn}^{\varepsilon_\pm}$
with $\Re(s_+-s_-)=2d_0\delta$. Twist the whole comparison by $\xi^e$, with $\xi$, $e$ as in the real-place paragraph of the proof of
Proposition~\ref{prop:ninth}, and use the
pole of $\Gamma_\mathbb{R}(s+s_--s_+)$ against the regularity of the
gamma factor of $Y\otimes\xi^e$ on $\Re s\ge1/2$. Corollary~\ref{cor:strip} then gives
$2d_0\delta\le b_{2J+1}$, which is trivial when $2d_0\delta\le1/2$.

\subsection{The eleventh power and the denominator ten}
\label{sec:eleventh}

\sectionopening{In this subsection, we assume that the eleventh power
is available and exclude the exponent $1/20$
(Proposition~\ref{prop:eleventh}). Besides the tools of
Subsection~\ref{sec:ninth}, we use the integrality of the means of
the doubled traces (Lemma~\ref{lem:doublemean}). The last step of
the proof reduces the multiplicities modulo eleven; it is generalized
in Subsection~\ref{sec:primep}.}

\begin{proposition}\label{prop:eleventh}
Under availability of all sufficiently large even powers
and of the eleventh power, an exponent $1/20$ at any place is
impossible. In particular the alternatives $k=10,12$ of
Theorem~\ref{thm:ray} are both excluded.
Neither assertion uses a classification ingredient: $k=10$ is the first
assertion, and $k=12$ follows from the last square in the proof of
Theorem~\ref{thm:ray}, since $k-1=11$ is available.
\end{proposition}

The second exclusion follows from Corollary~\ref{cor:tails} and the
last square in the proof of Theorem~\ref{thm:ray}, which uses no
classification ingredient. For the first we
extract an exact comparison of lower degree by reducing the
multiplicities modulo eleven. For this purpose we use the integrality of one more family of
means, together with one elementary trigonometric estimate in
the last case.

For a constituent $\tau$ of an available odd $X_n$ write $T$
for its normalized trace at prime powers, with the common
$u$ removed as in \S\ref{sec:ninth}. Let $T^{[2]}$ mean
the analogous trace with each normalized root squared.
This operation is additive on formal sums. Write
\[
                 U_j=x^j+x^{-j},\qquad
                 b_i=T_{2i+1}=\sum_{l=0}^i U_{2l+1}.
\]

\begin{lemma}\label{lem:doublemean}
For $\tau\simeq\tau^\vee\otimes\omega$ as above,
$\mathcal L(T^{[2]})$ is an odd integer. Also
$\mathcal L(b_i^{[2]})=-1$. In particular if $T$ agrees
at generic primes with the multiset of $b_i$ minus one
opposite pair, then
\[
                       \mathcal L((b_i-T)^2)\ge2 .
\]
The omitted pair may depend on the prime.
\end{lemma}

\begin{proof}
At good finite places $T$ is real. Indeed unitarity makes the
multiset of normalized roots stable under $\beta\mapsto\bar\beta^{-1}$
and the stated duality under $\beta\mapsto\beta^{-1}$, hence under
conjugation. The normalized trace of
the symmetric square twisted by $\omega^{-1}$, with this
twist supplying the normalization, is
$(T^2+T^{[2]})/2$. Its partial function is meromorphic
near one by \cite[Theorem~7.1, p.~49]{Tak}, applied to
the unitary cusp $\tau$ and the unitary character
$\omega^{-1}$. Omit the archimedean places, the places above
two and all ramification, and any further exceptional places.
For additional omissions one multiplies by polynomials.

The Euler logarithm converges absolutely for $\Re s>1$. Indeed, if
$\tau$ is a constituent of $X_n$ of rank $r$, each normalized good
root $\beta=x^d$, $|d|\le n$, satisfies
$|\beta^l|^2\le1+(x^l+x^{-l})^{2n}=1+\tr X_{2n}(v^l)$ outside the
exceptional set of $X_{2n}$, with $\tr X_{2n}(v^l)\ge0$. For this, off $N$ the left side is one, and on $N$, where $x$ is real, it is at most
the trace. So the terms are bounded by $2r^2$ times those of the
absolutely convergent logarithm of $\zeta_F^S(\sigma)L^S(\sigma,X_{2n})$.
At the finitely many remaining places use $|\beta|<q_v^{1/2}$. The mean
of $T^2$ is one by cuspidality. Therefore
\[
   \mathcal L(T^{[2]})
       =-2\ord_{1} L^S(s,\tau,\operatorname{Sym}^2
                                             \otimes\omega^{-1})-1.
\]

For $b_i^{[2]}$ use~\eqref{eq:sumean15} directly. For a
single omitted pair $F=b_i-T$, $F^2=2+F^{[2]}$ on all
powers of generic primes. Thus $\mathcal L(F^2)$ is even.
It is positive since near $y=4$ and off the set $N$ of
Lemma~\ref{lem:nullN} each possible opposite pair has absolute trace
bounded away from zero, on a set of positive lower mean as in
Lemma~\ref{lem:evenroots}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:eleventh}]
\proofstep{Conventions}Suppose $k=10$. We may use all even powers and the preceding
lemmas. For auxiliary arrays whose means are not yet known to exist,
pass to a common subsequence of the averaging parameters tending
to one on which the finitely many mixed moments in use converge.
These arrays are of the type in the paragraph after
Lemma~\ref{lem:nullN}, so replacing them by zero on its set $N$
changes none of these limits, and after this replacement they are
bounded. Retain $\mathcal L$
for these limits and $\langle\ ,\ \rangle$ for their real
inner products. In particular all the $b_i$ are orthonormal
by~\eqref{eq:sumean15}. An identity between normalized
multisets at generic primes gives a trace identity up to a
set of mean zero. Any cusp distinguished by a unique
multiplicity in $X_{11}$ is self-dual up to $\omega$ since
$\tau\mapsto\tau^\vee\otimes\omega$ preserves the list by
Proposition~\ref{prop:unique}. The same holds after removal
of constituents invariant under this involution.

\proofstep{The largest constituent}The binomial identity now reads
\[
   (x+x^{-1})^{11}
        =132b_0+165b_1+110b_2+44b_3+10b_4+b_5 .
\]
Remove $132\pi$ and $165S_3$ by orthogonality. The remainder has
rank $1124$ and multiplicities $m_i$ with $\sum_i m_i^2=14137$, and all ranks are
even and at least six by Lemma~\ref{lem:x9low}.
Hence $\sum_i m_i\le187$, and $\max_i m_i\ge83$ since $2\cdot82^2+23^2<14137$.
As before the largest possible sum of squares for a given
cap and total fills the cap as often as possible.
The generic counts per exponent are $165$ for $\pm1,\pm3,\pm5$,
$55$ for $\pm7$, $11$ for $\pm9$, and one for $\pm11$.
Thus this largest cusp has exactly the six roots of
$u b_2$ at generic primes, and multiplicity $110$ by taking
the inner product. Denote it by $\tau_5$. It is self-dual
up to $\omega$ by the generic roots and the mean identity.

\proofstep{Recognition of the next constituent}What remains has normalized trace $R=44b_3+10b_4+b_5$
on generic primes, rank $464$, $\sum_i m_i^2=2037$ and
$\sum_i m_i\le77$. Some $m_i=1$
is forced by the last exponent, and $m=\max_i m_i\ge28$ since $2\cdot27^2+22^2+1<2037$. At generic primes
each cusp of multiplicity at least $28$ uses at least six
of the eight exponents $\pm1,\pm3,\pm5,\pm7$, with at most
one entry per exponent since each of these exponents occurs
only $55$ times. Two such cusps cannot coexist since they would
overlap. Thus the largest is self-dual up to $\omega$.
Its normalized trace $T$ is either $b_3$ or $b_3$ with one
opposite pair omitted. In the latter case
Lemma~\ref{lem:doublemean} gives
$\langle T,b_3\rangle=1-\|b_3-T\|^2/2\le0$.
Consequently
$m=\langle T,R\rangle\le\|10b_4+b_5\|=\sqrt{101}$,
impossible. This proves that its generic roots are those
of $u b_3$ and $m=44$. Write $\tau_7$ for the cusp.

\proofstep{The last two degrees}We are left with $R'=10b_4+b_5$, rank $112$, squared norm
$101$. Set aside one singleton forced by $\pm11$. The other
multiplicities satisfy $\sum_i m_i\le17$ and $\sum_i m_i^2=100$.
At most one exceeds five by the same overlap argument,
now on ten exponents, each occurring eleven times. We show that the maximum $m$
is nine or ten. For $m\le7$ the bound
$m^2+5(17-m)<100$ excludes it. For $m=8$ the others have even
$\sum m_i\le8$, so $\sum m_i^2\le5^2+3^2<36$. When $m=9$, the others have odd
$\sum m_i\le7$ and $\sum m_i^2=19$. The possibilities
are $4,1,1,1$ and $3,3,1$. Indeed an entry four leaves
three ones, and with cap three one needs two threes since
$9+2(7-3)<19$.

The $m$-fold cusp has normalized trace $T=b_4-F$ at generic
primes, where $F$ is the sum of zero, one or two omitted
opposite pairs. Indeed each of the ten exponents occurs
at most once, the rank is even and at least six, and the
cusp has the stated duality. A single omission is impossible
as before, now giving $m\le1$.
If $m=9$ the rank is six, since all multiplicities including
the singleton set aside sum to $17$ and only $112-6\cdot17=10$
units of rank remain above the minimum. Thus $F=F_1+F_2$ consists
of two distinct opposite pairs. Put $\lambda=\|F\|^2>0$,
using the same neighborhood of $y=4$ as before. We have
\[
        \langle T,F\rangle=-\lambda/2,\qquad
        1=10-m=\langle R',F\rangle
                       =5\lambda+\langle b_5,F\rangle .
\]
Hence $5\lambda\le1+\sqrt\lambda$ and $\lambda<1/3$.

Every other cusp of multiplicity at least three must be
supported on the four omitted exponents, since the occupied
ones have at most two entries left. Two threefold cusps
would have combined trace $3F$. Indeed each of those four
exponents allows at most three entries in the two cusps
combined, and their ranks sum to at least twelve. This is
impossible since the combination must be orthogonal to $T$.

In the remaining case a fourfold cusp with trace $S$ has
rank six or eight. Its rank cannot be eight, since then
$S=2F$ by the same argument. It is self-dual up to
$\omega$, so we can write $S=2F_1+F_2$ in rank six, choosing
the notation at each prime accordingly. But
\[
      4=\langle S,R'\rangle
          =10\langle S,F\rangle+\langle S,b_5\rangle ,
\]
so $\langle S,F\rangle\ge3/10$ and
$\|F_1\|^2=\|S-F\|^2=1+\lambda-2\langle S,F\rangle<1$.
This contradicts integrality. Indeed
$F_1=S-b_4+T$ on generic primes as signed multisets, so
$\mathcal L(F_1^{[2]})$ is odd by Lemma~\ref{lem:doublemean}.
Thus $\|F_1\|^2=2+\mathcal L(F_1^{[2]})$ is a nonnegative
odd integer.

Suppose finally $m=10$ with two omitted pairs.
The singleton left over has trace $b_5+10F$ at generic
primes, so this expression has mean square one.
Off the set $N$ of Lemma~\ref{lem:nullN} write $x=\exp(\ii\theta)$
with $0\le\theta\le\pi$ up to inversion. On $N$ define the functions
below to be zero, so the domination stated next holds trivially
there. At $\theta_0=\pi/3$ the possible individual
pair traces for $j=1,3,5,7,9$ are $1,-2,1,1,-2$.
At $\theta_0=2\pi/3$ they are the negatives, and
$b_5$ vanishes at both points.
Thus every possible expression has absolute value at
least ten there. Each fixed expression has derivative
bounded by $72+20(9+7)<400$. Its square dominates the
sum of the two functions $(10-400|\theta-\theta_0|)_+^2$,
whose supports are disjoint.

The mean of this sum is its integral against
$2\sin^2\theta\,\dd\theta/\pi$ on $[0,\pi]$.
Indeed this holds for polynomials in $\cos^2\theta=y/4$ by
\eqref{eq:sumean15} and cosine orthogonality. Here the polynomials
are evaluated in $y$ also on $N$; by Lemma~\ref{lem:nullN} this does
not change their means, and replacing them by zero on $N$ does not
either. The sum is
a continuous function of $\cos^2\theta$ by reflection
symmetry.

To approximate any such function $f(t)$ uniformly
on $[0,1]$, use
$\sum_{j=0}^Q f(j/Q)\binom Qj t^j(1-t)^{Q-j}$.
The weights sum to one and have second moment around $t$
equal to $t(1-t)/Q$ by the binomial formula, so uniform
continuity inside any fixed distance and this moment
outside prove convergence. On the two supports
$\sin^2\theta\ge3/4-1/40>2/3$ by the derivative bound one.
The resulting mean square is at least
\[
       2\cdot\frac4{3\pi}\cdot\frac{2\cdot10^3}{3\cdot400}
                                      =\frac{40}{9\pi}>1 .
\]
This contradiction proves that $m=10$ with no omissions.
Write $\tau_9,\tau_{11}$ for these last two cusps. They have
the roots of $u b_4,u b_5$ at generic primes, respectively,
and are self-dual up to $\omega$.

\proofstep{An exact multiset identity modulo eleven}At any good prime divide the roots by $u$ and group them
into opposite pairs $(\alpha,\alpha^{-1})$. This works for
each $\tau_j$. Indeed among odd powers of $x$ at most one
of $1,-1$ can occur. If one occurs, $x$ has finite order
dividing twice an odd integer, and the parity of its order
determines which one can occur.
Its multiplicity is therefore even by the even rank and
inverse symmetry.

For a fixed unordered pair let $t_j$ be
its actual count in $\tau_j$ and $e_j$ its expected count
from $T_j$, counting two equal roots as one pair. The exact
$X_{11}$ equation, after removal of $\pi$ and $S_3$, gives
\[
            t_{11}-t_9\equiv e_{11}-e_9\pmod {11}.
\]
Here $e_{11}-e_9\in\{0,1\}$ and $t_{11}-t_9\in[-5,6]$. Hence the two are equal. Subtract this difference
from the equation and divide by eleven. We obtain
\[
        V=10\tau_5\boxplus4\tau_7\boxplus\tau_9
           \quad\text{with exact good expression}\quad
                    u(10T_5+4T_7+T_9).
\]

The pair $V\times V^\vee$ now matches a positive sum of
$S_{2j}$ with $j\le9$ by the Laurent product rule.
If the place in question is complex, each real list of $V$
is invariant under negation by duality up to $\omega$.
Comparing exponential sums by Proposition~\ref{prop:infty}
and taking the positive square root gives the real lists
of $10T_5+4T_7+T_9$ with $x^d$ denoting the entry $d/20$,
as in the proof of Proposition~\ref{prop:ninth}.
Both lists thus have width $9/10$, every weight is zero,
and the pair gives a gamma shift of real part $-9/10$.
This contradicts Corollary~\ref{cor:strip} since
$9/10>1-2/19$. The corollary applies to this product of pairs by
the same proof, as in the final square of Theorem~\ref{thm:ray}.

\proofstep{Finite and real places}At a nontempered finite or real place with exponent $1/20$ apply Lemma~\ref{lem:finitepair}, or the real-place remark after it,
to $V$, with $W$ the multiset of
$10T_5+4T_7+T_9$, $d_0=9$, $\delta=1/20$ and $J\le9$. It gives
$9/10\le\max(1/2,1-2/19)=17/19$, which is false.
\end{proof}

\noindent
With the eleventh power and the even powers, the argument above does
not exclude $k=6$ or $k=8$. Without classification ingredients, $k=6$ is then
excluded at every place by Theorem~\ref{thm:ray} and
Corollary~\ref{cor:Gtwo}, and $k=8$ at finite and real places by
Theorem~\ref{thm:ray} but not at complex places. The
cusps $\tau_5,\tau_7$ of $X_{11}$ have the roots of $uT_5,uT_7$ at
generic primes. However, the multiset equation for $X_{11}$ admits other
solutions at good primes where $z$ has order $3,4,5$ or $6$. At some of
these neither $(\tau_5\times\tau_5^\vee)\boxplus3(\tau_5\times S_3^\vee)$
nor the analogue of~\eqref{eq:x9match} built from the $\tau_7$ of
$X_{11}$ matches its prediction. The comparison we have that is stable
under all the alternatives, $V\times V^\vee$, has $d_0=9$. Its width $18\delta$ exceeds one for $\delta=1/12$ and $\delta=1/16$.

For $\delta=1/16$ at a finite place the obstruction is genuine for this
comparison. Inertia again acts by a scalar, and the slopes $\pm9/16$ can
be absorbed by two blocks $\mathrm{Sp}(2)|\cdot|^{\pm1/16}$ in $\tau_9$. The
largest Euler root of $V\times V^\vee$ is then at slope $7/8$, from the
characters of slope $\pm7/16$. In this configuration the divisibility
of Corollary~\ref{cor:separate} and the reciprocity of the quotient
hold, and $7/8<b_{19}=17/19$. A bound excluding zeros on $\Re s=7/8$ for twists
of cusps of ranks $17$ and $19$, or a comparison with $d_0\le7$, would
close this case by this method. Theorem~\ref{thm:ray} closes it at finite
and real places by another route, and the question is only at complex
places.

\paragraph{An obstruction from three small orders.}
In fact no nonzero linear combination of the seven products
\[
 (5,5),\ (5,7),\ (7,7),\ (5,1),\ (5,3),\ (7,1),\ (7,3)
\]
has the predicted multiset for every local solution of the
$X_{11}$ equation. Here $(i,j)$ means $\tau_i\times\tau_j^\vee$,
with $\tau_1=\pi$ and $\tau_3=S_3$. Reversing a pair gives
the same multiset by inversion symmetry after removing $u$.
This tests formal local solutions only, without asserting that
any exceptional solution occurs globally.

Take $x$ of order $2q$ and record counts of inverse pairs
$\{x^h,x^{-h}\}$ in order $h=1,3,\ldots\le q$, writing one digit
per count and counting two equal roots as one pair. The following
table lists six alternatives for the normalized lists $A,B,C$
of $\tau_5,\tau_7,\tau_9$. In each row take the list for
$\tau_{11}$ to be $C$ plus the pair at $h=11$.
\[
\begin{array}{c|ccc|ccc}
 q&T_5&T_7&T_9&A&B&C\\ \hline
 3&21&31&32&30&04&50\\
 3&21&31&32&30&13&14\\
 4&12&22&32&03&40&50\\
 4&12&22&32&21&04&14\\
 5&111&121&221&021&301&401\\
 5&111&121&221&021&400&005
\end{array}
\]
Indeed $10A+4B+C=10T_5+4T_7+T_9$ entrywise,
which after multiplication by eleven and restoration of the
last pair is the required residual equation.

Take the change from the prediction in the multiplicity of
$1$ for each row, then of $x^2$ for the last row. For example
a digit $a_h$ gives $a_h$ copies at each of $h,-h$ modulo
$2q$, adding both contributions when they coincide.
For the resulting exponent counts $f,g$ the multiplicity at
$x^d$ is $\sum_{h\bmod 2q}f(h)g(h-d)$. Thus the seven rows
of changes in the displayed product order are
\[
 \begin{pmatrix}
 6&-16&42&2&-2&-6&6\\
 6&-10&16&2&-2&-4&4\\
 8&-12&16&-2&0&4&0\\
 0&-4&16&2&0&-4&0\\
 4&-6&8&-2&0&4&0\\
 4&-10&18&-2&0&6&2\\
 1&-2&3&0&-1&1&2
 \end{pmatrix}.
\]
Elimination without row exchanges gives pivots
$6,6,4/9,-12,-2/3,-4,1$, with product $-512$.
The coefficients of a stable combination must therefore vanish.

Applying (I1) to each twist $\tau\otimes\chi$, a unitary cusp over $F$,
as after Proposition~\ref{prop:doubling15}, gives simultaneous
nonvanishing of twists of cusps of rank at most $13$ on $\Re s=3/4$ and
of rank at most $9$ on $\Re s=2/3$. Hence the argument of
Corollary~\ref{cor:doublingfree} excludes $k=8$ at every place, and
$k=6$ without the ingredients of Corollary~\ref{cor:Gtwo}.

\subsection{A prime power and its cyclic symmetry}
\label{sec:primep}

\sectionopening{In this subsection, we extend the last step of the
proof of Proposition~\ref{prop:eleventh}, which uses only the
multiplicities of the constituents modulo eleven, to every prime
$p\ge11$. The cyclic symmetry of $E^{\otimes p}$
(Lemma~\ref{lem:cyclic}) gives the character $W_p$, and
Proposition~\ref{prop:primep} and Corollary~\ref{cor:primep2} exclude
the exponent $1/(2p-2)$ under congruence and rank conditions on the
multiplicities in $X_p$. For $p=13$ these conditions are studied in
Section~\ref{sec:splitT5}.}

\begin{lemma}\label{lem:cyclic}
Let $p$ be an odd prime and $W_p(x)=((x+x^{-1})^p-x^p-x^{-p})/p$.
Then $W_p$ is the character of a representation of
$\mathrm{SU}(2)$ evaluated at $\diag(x,x^{-1})$. Its weights are
the odd integers $d$ with $|d|\le p-2$, and the multiplicity of
$x^{p-2j}$ is $\binom pj/p$ for $1\le j\le p-1$. In particular
$W_p(x)W_p(x^{-1})$ is a nonnegative integral combination of
the $T_{2j}$ with $j\le p-2$.
\end{lemma}

\begin{proof}
Let $E$ be the standard two-dimensional representation and
$\sigma$ the cyclic shift of the factors of $E^{\otimes p}$. It
commutes with $g^{\otimes p}$. For $1\le j\le p-1$ the
permutation $\sigma^j$ is a single $p$-cycle since $p$ is prime,
and a direct calculation in a basis of $E$ gives
$\tr(\sigma^jg^{\otimes p})=\tr(g^p)$. For a primitive $p$-th
root of unity $\zeta$ the projection
$P_\zeta=p^{-1}\sum_{j=0}^{p-1}\zeta^{-j}\sigma^j$ onto the
$\zeta$-eigenspace commutes with $g^{\otimes p}$. Its trace
against $g^{\otimes p}$ is
\[
 \frac1p\Big(\tr(g)^p+\tr(g^p)\sum_{j=1}^{p-1}\zeta^{-j}\Big)
            =\frac{\tr(g)^p-\tr(g^p)}p .
\]
At $g=\diag(x,x^{-1})$ this is $W_p(x)$. The multiplicities are
read off from the binomial expansion, and $p$ divides
$\binom pj$ for $0<j<p$. The product with the conjugate is the
character of $W_p\otimes W_p^*$, a representation with even weights
of absolute value at most $2(p-2)$. Its decomposition into
irreducible characters $T_{2j}$ has nonnegative integral
coefficients. On the unit circle conjugation sends $x$ to $x^{-1}$.
After clearing negative powers the identity is polynomial and
holds at infinitely many points, hence holds for all $x\ne0$
in its Laurent form, including nontempered good roots.
\end{proof}

\begin{proposition}\label{prop:primep}
Let $p\ge11$ be a prime and put $k=p-1$. Assume all sufficiently
large even powers and the $p$-th power are available. Decompose
the normalized $X_p$ into distinct unitary cusps with
multiplicities. Suppose that all multiplicities are divisible
by $p$ except those of two cusps $A$ and $B$, with multiplicities
$1$ and $p-1$, and that
\[
            \rank A\le2p-2,\qquad \rank B\le2p-4 .
\]
Then a place with exponent $1/(2k)$ is impossible.
The proof uses no classification ingredient.
\end{proposition}

\begin{proof}
Suppose such a place $v$ exists. By Corollary~\ref{cor:tails}
all even powers are available and the $S_{2j}$ are self-dual
cusps, as in the first paragraph of the proof of
Corollary~\ref{cor:evencomplex}, which uses only the proof of
Theorem~\ref{thm:ray} through~\eqref{eq:Snorm}.

\proofstep{Opposite pairs}The involution
$\tau\mapsto\tau^\vee\otimes\omega$ preserves the normalized
$X_p$ and the multiplicities, by Proposition~\ref{prop:unique}.
It therefore fixes $A$ and $B$, whose multiplicities are
distinct and occur once. Fix any good prime outside the finite
union of exceptional sets, and divide all roots by $u$. The
following argument applies to every such prime. The
roots of every constituent are then odd powers of $x$. For $A$
and $B$ they form inversion-stable multisets, since these two
cusps are fixed by the involution. As in the last paragraph of
the proof of Proposition~\ref{prop:eleventh}, they group into
opposite pairs. At most one of $1,-1$ occurs, since $x^d=1$ with
$d$ odd forces $x$ to have odd order. Its multiplicity is even
since the rank is even by Lemma~\ref{lem:x9low} and the other
roots pair off, and we count it by half.

\proofstep{The congruence}For a fixed unordered pair let $t_A,t_B$ be its counts in $A$
and $B$, and $e$ its count in $x^p+x^{-p}$, counting a root
$\pm1$ of even multiplicity by half. Thus $e\in\{0,1\}$.
Work with root multiplicities. The constituents other than
$A,B$ have multiplicities divisible by $p$, so the exact
equation of multisets for $X_p$ gives
$\mult_A(\alpha)-\mult_B(\alpha)\equiv\mult_{X_p}(\alpha)\pmod p$
for every root $\alpha$. Halving for $\alpha=\pm1$ is allowed as
$p$ is odd.

This reduces to $t_A-t_B\equiv e$, because
$(x+x^{-1})^p\equiv x^p+x^{-p}$ coefficientwise modulo $p$ in
$\mathbb Z[x,x^{-1}]$, hence also after specializing $x$, since
specialization is additive on multiplicities. Here $0\le t_A\le p-1$ and $0\le t_B\le p-2$ by
the rank bounds. Hence $t_A-t_B\in[2-p,p-1]$, and this
interval contains a single element of each of the classes of
$0$ and $1$. Thus $t_A-t_B=e$ for every pair. Hence the
normalized roots of $A$ minus those of $B$ are exactly
$x^{p}+x^{-p}$ as a signed multiset.

\proofstep{The list $V$}Put $V=(X_p-A+B)/p$. It is an effective unitary list, since the
multiplicities of $A$ and $B$ in $X_p-A+B$ are $0$ and $p$.
At almost every good place its normalized roots are exactly
those of $W_p(x)$ in Lemma~\ref{lem:cyclic}. The list $V$ is
self-dual up to $\omega$. Since $\omega_v$ is unitary of angular
weight zero, by the normalization of Theorem~\ref{thm:ray},
$V\cong V^\vee\otimes\omega$ negates each real list of $V$ at $v$. By the lemma, $V\times V^\vee$ weakly
matches $\boxplus_j c_jS_{2j}$ with $c_j\ge0$ and $j\le p-2$.
The constituent ranks there are at most $2p-3=2k-1$.

\proofstep{Complex places}If $v$ is
complex, argue exactly as at the end of the proof of
Proposition~\ref{prop:eleventh}. Compare exponential sums by
Proposition~\ref{prop:infty} and take the positive square root.
The two real lists of $V$ at $v$ are those of $W_p$ with $x^d$
standing for $d/(2k)$. They have width $(p-2)/k=(k-1)/k<1$.
Hence every angular weight is zero, and $V\times V^\vee$ has
a gamma shift of real part $-(k-1)/k$, since $W_p$ contains
$x^{p-2}$. The standard factors of the
match have no such shift by the strict center bound. Since
\[
             1-\frac1k>\max\Big(\frac12,1-\frac2{2k-1}\Big)=b_{2k-1},
\]
this contradicts Corollary~\ref{cor:strip}. That corollary
applies to this product of pairs by the same proof, using the
comparison for products before Proposition~\ref{prop:raw}, as in
the final square of Theorem~\ref{thm:ray}.

\proofstep{Finite and real places}At a nontempered finite or real place with exponent $1/(2k)$ the same list $V$
works: its construction above is global and algebraic at good primes.
Apply Lemma~\ref{lem:finitepair}, or the real-place remark after it,
with $W$ the roots of $W_p$,
$d_0=p-2$, $\delta=1/(2k)$ and $J\le p-2$. It gives
$(k-1)/k\le b_{2k-1}$, contrary to the display.
\end{proof}

\noindent
The bound $p\ge11$ only reflects that $k=6$ is excluded otherwise: at
finite and real places by Theorem~\ref{thm:ray}, at complex places by
Corollary~\ref{cor:Gtwo}, and without the theta and descent ingredients by Proposition~\ref{prop:ninth} when the ninth power
is available. The argument itself works for $p=7$.
For $p=11$ the proof of Proposition~\ref{prop:eleventh} verifies
these hypotheses with $A=\tau_{11}$ and $B=\tau_9$, of ranks
$12$ and $10$. The multiplicities $132,165,110,44$ of the other
constituents are divisible by eleven. For a general prime the
hypotheses hold whenever the constituents of $X_p$ have the good
roots of the $u\,T_{2i+1}$, since
$\binom pj-\binom p{j-1}\equiv0\pmod p$ for $2\le j\le(p-1)/2$.
In that situation $X_{p-2}$ is assembled from the same cusps,
and the final square of Theorem~\ref{thm:ray} applies directly.

The point of the proposition is that only the multiplicities
modulo $p$ and two rank bounds are needed, and no root of any
constituent is prescribed. We have not proved these
multiplicity conditions for general $p$.

For $p=13$ the predicted decomposition is
$429\pi\boxplus572S_3\boxplus429\tau_5\boxplus208\tau_7\boxplus65\tau_9
\boxplus12\tau_{11}\boxplus\tau_{13}$. It would satisfy the hypotheses
with $A=\tau_{13}$ and $B=\tau_{11}$. Subsection~\ref{sec:xiii} determines the
multiplicities through $\tau_7$ and restricts the possibilities
for the next constituent. The congruence of normalized root
multisets alone does not determine the multiplicities of the
global cusps. After reinserting the common scalar, the trace
on the right of the congruence for normalized $X_p$ is
$u(x^p+x^{-p})$. The reduction uses the multiplicities in the
free abelian group on roots before taking traces.

The same counting allows any number of exceptional constituents.

\begin{corollary}\label{cor:primep2}
Let $p\ge11$ be a prime, $k=p-1$, and assume all sufficiently
large even powers and the $p$-th power are available. For each
constituent $\tau$ of the normalized $X_p$ let $m_\tau$ be its
multiplicity and $r_\tau$ the residue of $m_\tau$ modulo $p$ in
$[-(p-1)/2,(p-1)/2]$. If
\[
  \sum_{r_\tau>0}r_\tau\rank\tau\le2p-2,\qquad
  \sum_{r_\tau<0}|r_\tau|\rank\tau\le2p-4 ,
\]
then a place with exponent $1/(2k)$ is impossible.
The proof uses no classification ingredient.
\end{corollary}

\begin{proof}
Let $E=\sum_\tau r_\tau\tau$, a virtual list. Then $X_p-E$ has
multiplicities $m_\tau-r_\tau$, which are divisible by $p$. Also
$m_\tau-r_\tau\ge0$,
since $0<m_\tau<r_\tau\le(p-1)/2$ is impossible for $m_\tau\equiv r_\tau$.
The involution $\tau\mapsto\tau^\vee\otimes\omega$ of the proof of
Proposition~\ref{prop:primep} preserves multiplicities, hence
residues. A constituent fixed by it has an inversion-stable root
multiset. For a swapped pair $\tau,\tau'$ the multiplicity of
$\alpha$ in $\tau'$ is that of $\alpha^{-1}$ in $\tau$. Thus each orbit of the involution, a fixed constituent or a
swapped pair, of total rank $R$, contains a given unordered pair $\{\alpha,\alpha^{-1}\}$ at most $R/2$ times,
counting $\pm1$ by half as before. Weighting by $|r_\tau|$, the
positive and negative parts of the signed count are at most $p-1$
and $p-2$ by the two hypotheses. All ranks are even by
Lemma~\ref{lem:x9low}, and the multiplicity of $\pm1$ in a fixed
constituent or in a swapped pair is even.

For such a pair let $t$ be the signed count in $E$ and $e\in\{0,1\}$
the count in $x^p+x^{-p}$. The congruence of the proof of
Proposition~\ref{prop:primep} gives $t\equiv e\pmod p$. Hence
$2-p\le t\le p-1$, so $t=e$. Thus the normalized
roots of $E$ are exactly those of $x^p+x^{-p}$, and
$V=(X_p-E)/p$ is an effective unitary list whose normalized roots
are those of $W_p$. From this point the proof of
Proposition~\ref{prop:primep} applies without change.
\end{proof}

\noindent
Proposition~\ref{prop:primep} is the case of two exceptional
constituents with residues $1$ and $-1$. In fact $\rank E=2$ already follows before the local comparison.
All ranks are even, so $\rank E\equiv 2^p\equiv2\pmod{2p}$
by the binomial congruence modulo $p$ and parity.
The bounds $4-2p\le\rank E\le2p-2$ leave only $2$.
The local argument identifies the individual root multiplicities.

\section{The thirteenth power and residual lists}\label{sec:splitT5}

\sectionopening{In this section, we apply the multiplicity method of
Section~\ref{sec:splitT4b} to the thirteenth power $X_{13}$.
Subsection~\ref{sec:xiii} identifies the constituents of $X_{13}$
through $\tau_7$ and reduces the next one to two cases
(Proposition~\ref{prop:thirteen16}); the rank-six case is restricted
by Propositions~\ref{prop:cut13} and~\ref{prop:range13}.
Subsection~\ref{sec:c03-residual} treats the remaining list in the
other case (Propositions~\ref{prop:tail13} and~\ref{prop:mixed13}).
Section~\ref{sec:splitT5b} explains why the second-moment identities
used here cannot settle this list.}

\subsection{The thirteenth power}\label{sec:xiii}

\sectionopening{In this subsection, we determine the constituents
$\tau_5,\tau_7$ of $X_{13}$ and reduce the next step to a possible
cusp of rank six with two omissions
(Proposition~\ref{prop:thirteen16}). Propositions~\ref{prop:cut13}
and~\ref{prop:range13} restrict the multiplicities in this rank-six
alternative. The arguments are those of Subsection~\ref{sec:eleventh},
together with finite integer enumerations.}

We keep the
notation $U_j=x^j+x^{-j}$ and $b_i=T_{2i+1}$ from the eleventh
power. Thus $b_i$ is the sum of $i+1$ opposite pairs and the
$b_i$ are orthonormal for the limiting inner product.

\begin{proposition}\label{prop:thirteen16}
Suppose all sufficiently large even powers and $X_{13}$ are
available, and there is a nontempered place. Then the normalized
unitary list $X_{13}$ has the form
\[
 429\pi\boxplus572S_3\boxplus429\tau_5\boxplus208\tau_7
                       \boxplus R.
\]
Here $\tau_5,\tau_7$ are distinct cusps with normalized roots
$b_2,b_3$ at generic primes. They are self-dual up to $\omega$.
The remaining list $R$ has rank $808$, squared norm $4370$ and
normalized trace $65b_4+12b_5+b_6$ at generic primes. Its largest
multiplicity $m$ occurs once, and $39<m\le66$.
The corresponding cusp has one of the following two forms.
\begin{enumerate}
\item Its normalized roots at generic primes are $b_4$, and
$m=65$.
\item It has rank six and its normalized roots at each generic
prime are those of $b_4$ with two distinct opposite pairs
omitted, possibly depending on the prime.
\end{enumerate}
\end{proposition}

\begin{proof}
All uses of means, generic primes, arrays of mean
square zero and the involution on cusps are as in the proof of
Proposition~\ref{prop:eleventh}. In particular multisets can be
compared at every generic prime, and these comparisons also hold
after powering their entries. When taking means we may ignore
the complement of these primes and the set of
Lemma~\ref{lem:nullN}. Take joint subsequential limits for the
finitely many auxiliary arrays when needed.

For the products of two
traces below one may take $J=26$ in Lemma~\ref{lem:nullN}, with
a common omitted set for the constituent lists and the finitely
many auxiliary powers used to that order.

\proofstep{An indicator}Write $\nu(T)=\mathcal L(T^{[2]})$. We need the lower bound
\begin{equation}\label{eq:indicator16}
                 \nu(T)\ge -1
\end{equation}
for a cusp fixed by the involution. Its rank is even by
Lemma~\ref{lem:x9low}, say $2a$. The twisted partial exterior
square of this unitary cusp with twist $\omega^{-1}$ has at
most a simple pole at one by \cite[pp.~38, 41, Theorem~5.2]{Belt}.
Indeed $\omega_\tau\omega^{-a}$ has square one by duality.
It is either nontrivial on the norm-one ideles or trivial
everywhere, since a continuous quadratic character of
$\mathbb R_{>0}$ is trivial. Thus the imaginary translations
in the remark following that theorem do not intervene.
Remove all ramification and the archimedean places as there,
also removing any further places as in Lemma~\ref{lem:doublemean}.
The same absolute convergence proof applies to the trace
$(T^2-T^{[2]})/2$, which therefore has mean at most one.
As $\|T\|^2=1$ and $T$ is real, this is \eqref{eq:indicator16}.

If $P$ is the sum of $d$ distinct constituents of $X_{13}$ forming
an invariant list, then $\nu(P)$ is an integer congruent to $d$ modulo two.
Indeed the trace $(P^2+P^{[2]})/2$ is the sum of the twisted
symmetric-square traces and the traces of all cross pairs,
each with the normalization by $\omega^{-1}$. Each has integral
mean by meromorphy as in Lemma~\ref{lem:doublemean}, and
$\mathcal L(P^2)=d$ since $P$ is real.

\proofstep{The finite enumeration}The binomial identity is
\[
    (x+x^{-1})^{13}
       =429b_0+572b_1+429b_2+208b_3+65b_4+12b_5+b_6.
\]
Taking inner products removes $429\pi$ and $572S_3$ by
Lemma~\ref{lem:x9low}. Every remaining cusp has even rank at least
six. At a generic prime list the available counts of the pairs
in the order $U_1,U_3,\ldots,U_{13}$, so one unit of count is one
pair. List the distinct cusps in nonincreasing order of their
multiplicities. To each cusp we attach its \emph{count vector},
whose coordinates (columns) count its pairs equal to
$U_1,U_3,\ldots,U_{13}$.

At a tie the full group is invariant under the
involution, and the aggregate multiset of the group before
repetition splits into opposite pairs. Assign these pairs to
the cusps of the tie in any way, each count vector having
coordinate sum half the rank.
This is possible by evenness. It imposes no individual pairing
condition within a tie. We use the resulting traces only
for single cusps of unique multiplicity or sums over complete
ties.

Here is the entire finite check used below, with the bounds
included to make the enumeration small. If the remaining available
counts are $C_i$ and the remaining squared norm is $Q$, any list of
remaining multiplicities $m_l$ satisfies
\[
      \sum_l m_l^2=Q,\qquad
      \sum_l m_l\le s,\qquad
      s=\max\{v\le\lfloor\textstyle\sum_i C_i/3\rfloor:
                          v\in\mathbb Z,\ v\equiv Q\bmod 2\}.
\]

This uses at least three pairs per cusp and $m_l^2\equiv m_l$
modulo two. Put $d=1$ if any $C_i=1$ and $d=0$ otherwise.
In the former case a cusp of multiplicity one is forced.
For $m>0$ put
\[
 D_m(v)=m^2\lfloor v/m\rfloor+(v\bmod m)^2.
\]
It is the maximum sum of squares of nonnegative integers of total
$v$ at cap $m$, by moving units from a smaller to a larger entry
until one is zero or the other is full. Consequently the next
multiplicity $m$ must satisfy
\begin{equation}\label{eq:prune16}
 \sum_i\lfloor C_i/m\rfloor\ge3,\qquad
 Q\le d+D_m(s-d),\qquad 3Q\le\sum_i D_m(C_i).
\end{equation}
The last inequality counts each square at least three times
over the columns.

For exact reproducibility we specify the enumeration that gives
all the table entries. A \emph{configuration} consists of
multiplicities $m_1\ge\cdots\ge m_k$ with count vectors
$a_1,\ldots,a_k$, the remaining available counts $C=(C_i)$ and
the remaining squared norm $Q$. Given $C$, $Q$ and a cap $h$, call
an integer $m$ \emph{admissible} if $\sum_iC_i\ge3$,
$s\ge\max(1,d)$ with $s$ and $d$ as above,
$1\le m\le\min(h,\lfloor\sqrt Q\rfloor)$, and the three bounds
\eqref{eq:prune16} hold. The cap is the initial $h$ for the first
multiplicity and the last multiplicity chosen afterwards. In the
first run only, the cap for the second multiplicity is replaced by
its minimum with $286$, as justified below. Fix a depth $k_0$.
A configuration with $Q=0$ is retained, with next cap $0$, if
$C=0$, and is discarded otherwise. A configuration with $Q>0$ and
$k=k_0$ is retained, with next cap the largest admissible $m$, if
some $m$ is admissible, and is discarded otherwise. A configuration
with $Q>0$ and $k<k_0$ is replaced by all configurations obtained by
appending $(m,a)$ and replacing $(C,Q)$ by $(C-ma,Q-m^2)$, where $m$
is admissible and $a=(\alpha_i)$ is an integer vector with
$0\le\alpha_i\le\lfloor C_i/m\rfloor$ for all $i$ and $\sum_i\alpha_i\ge3$.
The runs
start with no count vectors and depth three. We list the number of
distinct triples after discarding repetitions from different
choices of count vectors.
\[
\begin{array}{c@{\quad}lrrr}
\toprule
 &C& Q&h&\#\\
\midrule
1&(715,715,715,286,78,13,1)&231675&357&4\\
2&(286,286,286,286,78,13,1)&47634&143&271\\
3&(78,78,78,78,78,13,1)&4370&39&18\\
\bottomrule
\end{array}
\]
In all three runs the third multiplicity strictly exceeds the
next cap. We give the other integer values as they are used.

\proofstep{First run}Two multiplicities above $286$ would give two cusps together
using exactly twice each of the first three pairs. Indeed
nothing else fits, each pair admits at most two entries,
and the combined size is at least six pairs. A third such
multiplicity is likewise impossible. The two together would
give the normalized trace $2b_2$, of squared norm four instead
of two. This justifies the additional cap. Suppose the maximum
is at most $357$. The first run gives
\[
 (357,270,175),\quad(357,269,177),\quad
 (357,268,179),\quad(357,268,178).
\]
For each retained configuration with count vectors $a_1,a_2,a_3$ the vector
$4a_1+3a_2+2a_3$ is $(8,8,8,3,0,0,0)$.

The three cusps are distinguished by multiplicity. Hence their
combination has squared norm $4^2+3^2+2^2=29$ and also equals
$5b_2+3b_3$ in the mean, of squared norm $34$, a contradiction.
Above $357$ a count vector can only use the first three pairs once
each. Thus this cusp $\tau_5$ is unique, has generic roots
$b_2$, and has multiplicity $429$ by inner product.
Subtracting it gives exactly the data of run two.

\proofstep{Second run}Write $(m,n,t)$ for a retained triple. In every retained configuration $n>t$.
Write $P$ for the normalized sum of the first two cusps and $T$
for the third. Put
\[
  D=U_9=b_4-b_3,\qquad F=2b_3-P,\qquad
  R_2=208b_3+65b_4+E,\qquad E=12b_5+b_6 .
\]
Here $R_2$ is the trace remaining after run one and
$\|E\|^2=145$. The next table is obtained by subtracting
the first two count vectors from $(2,2,2,2,0,0,0)$ for $F$ and
reading the third count vector for $T$. Letters $U,V$ mean different members
of $U_1,U_3,U_5,U_7$ and may vary with the prime.
\[
\begin{array}{crrl@{\qquad}cr}
\toprule
\text{type}&F&T&&\text{set of possible types}&
                   \text{triples}\\
\midrule
1&2U&3U&&\{1\}&210\\
2&2U&2U+D&&\{2\}&21\\
3&U+V&U+V+D&&\{1,2,3\}&14\\
4&U+V&2U+D&&\{2,4\}&13\\
5&U+V&2U+V&&\{1,2\}&11\\
&&&&\{4\}&1\\
&&&&\{1,2,4,5\}&1\\
\bottomrule
\end{array}
\]

The two halves of the table are independent. To form the right
half collect the set of type numbers for each fixed triple and
count equal sets. For each triple admitting type 1 the enumeration
also gives
\[
      m+n+t\ge357,\qquad 3(m+n)+2t\ge1000 .
\]

First consider the last line, whose sole triple is $(143,143,71)$.
For types $1,2,4,5$ the positive available counts left, sorted in
decreasing order, are respectively
\[
 (78,73,13,1),\quad (144,13,7,1),\quad
 (143,13,7,1,1),\quad(78,72,13,1,1).
\]
The remaining squared norm is $1695$. If type 1 or 5 occurs at
any generic prime, repeating the enumeration on its remaining
available counts with $Q=1695,h=71$, depth four and no additional cap
gives only $(39,13,2,1)$, with empty remainder. These are global
multiplicities. With these four fixed multiplicities, the same
enumeration on \emph{each} of the four lists of available counts give the
count vector of multiplicity two equal to three copies of a single
pair.
Thus the corresponding cusp $H$ has normalized trace $3U'$ at
every generic prime for some possibly varying pair $U'$.
As $\|H\|^2=1$ and $(U')^2=2+(U')^{[2]}$,
\[
        \nu(H)=3(1/9-2)=-17/3,
\]
contrary to Lemma~\ref{lem:doublemean}. This reduces the last
line to types 2 and 4.

When only type 2 is available, $P+T=b_3+b_4$ contradicts
$3=\|P+T\|^2$. Whenever only types 2 and 4 are available,
$T-D=2U$. We have $\nu(D)=0$ and hence
\[
           \|T-D\|^2=8+2\nu(T)\ge6>(1+\sqrt 2)^2 ,
\]

contrary to the triangle inequality, since
$\|D\|^2=2$. We used \eqref{eq:indicator16} for the unique
third cusp.

The remaining triples admit type 1 and have only types 1, 2
and 3. Put $G=3P+2T$, $q=\langle P+T,b_3\rangle$ and
$a=\langle P,b_3\rangle$. In all these types,
\[
       (P+T-b_3-b_4)(G-6b_3)=0
\]
pointwise. Indeed the second factor vanishes for type 1 and
the first for the other two. Taking the mean gives
$\langle G,b_3+b_4\rangle=14-6q$ as $\langle P+T,G\rangle=8$.
By projection orthogonally to $b_3$,
\[
  357\le\langle P+T,R_2\rangle
        \le 208q+\sqrt{4370(3-q^2)} .
\]
It follows that $q>4/3$, since the right side is increasing
up to $4/3$ and smaller than $357$ there.

Put
$c=\langle G,b_3\rangle=a+2q$, $d'=\langle G,b_4\rangle=14-6q-c$.
Applying $2\langle X,Y\rangle\le\|X\|^2+\|Y\|^2$ to
$X=2(G-4b_3-\tfrac32 b_4)$, $Y=E/4$, we obtain
\[
\begin{split}
 1000\le\langle G,R_2\rangle
 &\le 208c+65d'+4(22+16+9/4-8c-3d')+145/16\\
 &=912+1/16+123a-72q < 995 ,
\end{split}
\]
using $a\le\sqrt 2$. This excludes the remaining triples.

The maximum therefore exceeds $143$. Each of the first four
pairs can then occur at most once and no others fit. Two such
cusps cannot coexist because they would overlap. The unique
largest is fixed by the involution. In case of a single omission
from $b_3$, Lemma~\ref{lem:doublemean} gives inner product at
most zero with $b_3$. Its multiplicity would be at most
$\sqrt{4370}<143$ by projection against $65b_4+E$. Thus the
largest is $\tau_7$ with normalized roots $b_3$ at generic
primes, and its multiplicity is $208$ by inner product.

\proofstep{Third run}Removing $208\tau_7$ leaves the stated list $R$. Suppose
its maximum is at most $39$. All eighteen triples $(m,n,t)$ satisfy
$m+n+t\ge111$. Each count
vector has coordinate sum three and the three sum to a permutation of
$(2,2,2,2,1)$ on the first five pairs and zero elsewhere.
Hence their normalized sum $P$ equals $2b_4-U$ at every
generic prime, with $U$ a varying single pair. Since the
three form an invariant list and $\nu(b_4)=-1$, the number
$\nu(U)=2\nu(b_4)-\nu(P)$ is odd. Thus
\[
         7-4\langle P,b_4\rangle
             =\|U\|^2=2+\nu(U)\ge 1 .
\]
For $a=\langle P,b_4\rangle\le3/2$, projection gives
\[
       111\le\langle P,R\rangle
          \le65a+\sqrt{145(3-a^2)}
          \le 65\cdot\tfrac32+\sqrt{145\cdot\tfrac34}<111 ,
\]
since the middle expression is increasing up to $3/2$.

Above $39$ at most one such cusp fits, since two would require
six pairs among the first five with no repetition. Thus it is
fixed by the involution and uses three, four or five of the
first five pairs. A single omission is impossible as before,
since $\sqrt{145}<39$, and using all five gives $m=65$.
Finally $m^2\le4370$ gives $m\le66$.
\end{proof}

\paragraph{Further restrictions on the rank-six alternative.}
For the next result we also use a general fact about the two
twisted squares. For each unitary cuspidal constituent with
normalized trace $H$ as above,
\begin{equation}\label{eq:types13}
 \nu(H)\in\{-1,1\}\text{ if }\tau^\vee\simeq\tau\otimes\omega^{-1},
 \qquad
 \nu(H)=0\text{ otherwise}.
\end{equation}
Indeed Hundley and Sayag \cite[p.~9, Lemma~2.1 and
Remarks~2.2.2(1)]{HS13} apply to an irreducible cuspidal
representation of even rank, with $\eta=\omega^{-1}$. Their
twist acts once on each square. For the indicated duality
exactly one twisted square has a simple pole at one. Otherwise
both are holomorphic there. The pole criterion is the same for
the partial functions by their remark.

The product of the two
partial functions is the partial pair with second input
$\tau\otimes\omega^{-1}$. It has pole order one in the first
case and is regular and nonzero in the second. In the first
case the partial pole is at most simple by the two square
theorems used above. Thus there are no cancelling zeros.
Subtracting the two logarithmic means gives \eqref{eq:types13}.

For a trace that is not real, use the same logarithms with
complex coefficients. The absolute convergence estimates in
Lemma~\ref{lem:doublemean} hold without the duality and the
resulting limits are real.

\begin{proposition}\label{prop:cut13}
In the second case of Proposition~\ref{prop:thirteen16}, if
$n$ is the next multiplicity after $m$, then
\[
                 42\le m\le60,\qquad m\ne43,\qquad m+n\le78 .
\]
\end{proposition}

\begin{proof}
Write $T$ for the leading normalized trace in $R$, so at generic
primes $T=b_4-F$ with $F=U+V$ for two different opposite pairs
$U,V$ from the first five. Write $E=12b_5+b_6$ as before. We
use $\nu(R)=-78$ and $\sum_H m_H\le\lfloor404/3\rfloor=134$, the sum over the
cusps $H$ of $R$. Hence
\[
             \sum_{H} m_H(1+\nu(H))\le56 .
\]
All summands are nonnegative by \eqref{eq:types13}. Since $m>39$
and $T$ is fixed by the involution, $\nu(T)=-1$ and $\nu(F)=0$.
Put $\lambda=\|F\|^2$. It is positive since for $x$ close to either $1$ or $-1$ the
possible sums of two pairs are uniformly bounded away from zero
in absolute value, on a set of positive lower mean. As in the proof of the eleventh power,
\begin{equation}\label{eq:F13}
 \langle T,F\rangle=-\lambda/2,\qquad
 \langle b_4,F\rangle=\lambda/2,\qquad
        65-m=65\lambda/2+\langle E,F\rangle .
\end{equation}

\proofstep{An angular bound on $m$}Off the negligible set of Lemma~\ref{lem:nullN}, write
$x=\exp(\ii\theta)$ up to inversion. Consider the ten choices
of $T$ from three different pairs among $U_1,\dots,U_9$ with
odd indices. For each form the trigonometric polynomial
\[
 f_T=T(R-5b_0+9b_1+9b_2)-27(T^2-1)+T^{[2]}+1,\qquad
                   g_T=2\sin^2\theta\, f_T .
\]
In these formulas $R=65b_4+12b_5+b_6$.
The actual trace satisfies $\langle T,b_i\rangle=0$ for $i\le2$,
$\|T\|^2=1$ and $\nu(T)=-1$. Thus $\mathcal L(f_T)=m$ for the actual $T$.

Each $f_T$ is invariant under $\theta\mapsto\pi-\theta$.
Their maximum is a continuous function of $\cos^2\theta$.
The polynomial approximation argument of
Proposition~\ref{prop:eleventh} therefore gives
\[
               m\le\frac2\pi\int_0^{\pi/2}\max_T g_T(\theta)
                      \dd\theta .
\]

We give a reproducible rational upper bound for this integral.
Every $g_T$ has degree at most $24$. Its complex exponential
coefficients have absolute sum at most
\[
 2\big(6(808+10+36+54)+27(36+1)+6+1\big)<14000
\]
by convolution. Thus the second derivative is bounded by
$M_2=14000\cdot24^2$. On an interval $[a,b]$ replace each
polynomial by its endpoint chord. Its value is bounded above
by the chord plus $M_2(\theta-a)(b-\theta)/2$, since after
subtracting this error and the chord the result is convex
and zero at the endpoints. The maximum of the chords is
bounded above by the chord of the endpoint maxima.
Consequently the normalized integral exceeds the normalized
trapezoidal sum on $N=2^{14}$ equal intervals by at most
\[
                  \frac{M_2\pi^2}{48N^2}<0.007 .
\]

The following integers enclose the sum. Set $M=10^{30}$.
All integer parts $\lfloor\cdot\rfloor$ round down, including at
negative arguments. Put $c_0=0$,
$c_{r+1}=\lfloor\sqrt{2M^2+Mc_r}\rfloor$ for $0\le r<14$, and
$c=c_{14}$. Define $A_0=2M$, $A_1=c$ and
\[
 A_{i+1}=\lfloor cA_i/M\rfloor-A_{i-1}\qquad(1\le i\le2N-1),
\]
and for an integer $k$ put
\[
 A(k)=A_{\min(k\bmod 4N,\,(-k)\bmod 4N)}.
\]
Thus $A(k)$ approximates
$2M\cos(k\pi/(2N))$. For $0\le i\le N$ and $0\le j\le6$ put
\[
 u_j=A((2j+1)i),\qquad \beta_j=\sum_{l=0}^ju_l,\qquad
 \rho=65\beta_4+12\beta_5+\beta_6-5\beta_0+9\beta_1+9\beta_2 ,
\]
and for each three-element subset $J\subseteq\{0,1,2,3,4\}$ put
\[
 \begin{gathered}
 t_J=\sum_{j\in J}u_j,\qquad v_J=\sum_{j\in J}A(2(2j+1)i),\\
 G_J(i)=(2M-A(2i))\big(t_J\rho-27(t_J^2-M^2)+(v_J+M)M\big).
 \end{gathered}
\]
Here $u_j$, $\beta_j$, $\rho$, $t_J$ and $v_J$ depend on $i$. Let
$\kappa_0=\kappa_N=1$ and $\kappa_i=2$ for $0<i<N$, and put
$\Sigma=\sum_{i=0}^N\kappa_i\max_JG_J(i)$. We have
\[
 \lfloor10^6\Sigma/(4NM^3)\rfloor=60958838 .
\]
The denominator $4NM^3$ accounts for $2M-A(2i)$ representing
twice $M$ times the angular weight, and the half weights at
endpoints.

To check the precision, the half-angle recurrence
$z\mapsto\sqrt{2+z}$ on $[0,2]$ contracts distances by at least
a factor two, so $c/M$ differs from $2\cos(\pi/(2N))$ by at
most $2/M$. In the cosine recurrence use the rounded multiplier
$c/M$ for propagating the error. Each forcing error is bounded by
$5/M$, by the bound two on the exact values and one unit of
rounding.

For a multiplier $2\cos\phi$ of absolute value at most
two, the response $j$ steps after a unit error is
$\sin((j+1)\phi)/\sin\phi$, by the addition law, with limiting
values at the endpoints. Its absolute value is at most $j+1$
by summing $j+1$ complex numbers of modulus one. Thus all
scaled entries $A(k)/M$ are within $5(2N+1)^2/M<10^{-19}$
of the intended values. The coefficients of $g_T$ as a
polynomial of degree at most three in these entries have
absolute sum below $14000$ by the same termwise bound above.
On arguments of size at most three, changing each by at most
$10^{-19}$ therefore changes the value by at most
$14000\cdot27\cdot10^{-19}<10^{-6}$, by telescoping each
monomial. The maximum and the normalized trapezoidal sum retain
this error bound. We obtain
$m<60.959+0.007+10^{-6}<61$.

\proofstep{The next multiplicity}Suppose $n>78-m$. The corresponding count vectors at a generic prime are
supported on just $U,V$, since $n\ge19$. Select one orbit for
the involution at this multiplicity and let $S$ be the sum
of its normalized traces. There are $h=1$ or $2$ members.
Write $L$ for half their total rank, so $L\ge3h$. At each
generic prime
\[
 S=aU+(L-a)V,\qquad a,\ L-a\le\lfloor78/n\rfloor .
\]
Set $e=\langle S,F\rangle=\langle S,b_4\rangle$ by orthogonality
to $T$. Since $U^2=2+U^{[2]}$ and similarly for $V$,
\[
     (S-LF/2)F=S^{[2]}-LF^{[2]}/2,\qquad
              e=L\lambda/2+\nu(S).
\]

Also $\|U-V\|^2=8-\lambda$, by $\nu(F)=0$.
The equality $S=LF/2$ throughout is impossible by
\eqref{eq:F13} and orthogonality to $T$.

For $h=1$, $e\le1$ forces $\nu(S)=-1$. Hence
$\|S-LF\|^2=1+2L$ and $\langle S-LF,b_4\rangle=-1$.
Using \eqref{eq:F13} and $\langle S,R\rangle=n$ now gives
\begin{equation}\label{eq:LS13}
       Lm+n=65(L-1)+\langle S-LF,E\rangle
                  \le65(L-1)+\sqrt{290L}.
\end{equation}
If $n\ge27$, the cap on each pair is at most two. Thus $L=3$
since $L=4$ would give $S=2F$. In particular
$2S-3F=\pm(U-V)$ pointwise. Taking norms gives
$16-9\lambda=8-\lambda$, so $\lambda=1$, $e=1/2$.
Consequently $\|S-F\|^2=1$ and
$m+n=65+\langle S-F,E\rangle\le65+\sqrt{145}<79$.

For $20\le n\le26$ the cap is three. For $L=3,4$,
$Lm+n\ge79L-26(L-1)$ contradicts \eqref{eq:LS13}.
For $L=5$, $2S-5F=\pm(U-V)$ gives
$24-25\lambda=8-\lambda$, whence $\lambda=e=2/3$.
This gives $n\ge65e-\sqrt{145}>26$. For $L=6$ we have the
forbidden $S=3F$. Finally $n=19$ forces $m=60$. For $L\le7$
the right side of \eqref{eq:LS13} is smaller than $60L+19$
since $5L+\sqrt{290L}<84$, and $L=8$ forces $S=4F$.

For $h=2$, necessarily $L\ge6$. A cap of three or less is
impossible by the exclusion of $S=3F$. Thus $n=19,m=60$,
the cap is four, and the two members have the same even rank.
In particular $L$ is even. The case $L=8$ again gives $S=4F$,
so $L=6$. Now $\nu(S)=0$ by \eqref{eq:types13}, so $e=3\lambda$
and $\|S-3F\|^2=2-9\lambda$. On the event $\mathcal B$ that
$a=3$, $S-3F=0$. Otherwise it is $\pm(U-V)$.
Therefore, using nonnegativity of $F^2$,
\[
 \mathcal L\big(\mathbf 1_{\mathcal B}
             ((U-V)^2-8F^2)\big)
      \ge 8-\lambda-(2-9\lambda)-8\lambda=6.
\]
Here we may take a further subsequence for the indicated bounded
arrays off the negligible set, with the omitted set enlarged
as needed for the polynomial identities.

On $\mathcal B$ each of the two individual cusps has three
roots from each pair, because the second normalized multiset is
the inverse of the first. In the determinant of the first the
two exponent imbalances are therefore odd with absolute value
one or three. Their weighted sum by the corresponding positive
exponents is zero by the generic determinant argument of
Lemma~\ref{lem:x9low}. Since the exponents differ, one is three
times the other. The smaller one is $1$ or $3$. Order the pairs
there with $U$ the smaller. Then $V=U^3-3U$ and for $v=U^2$
we have
\[
 (U-V)^2-8F^2
      =v((4-v)^2-8(v-2)^2)
         \le \frac{(v(4-v))^3}{7}\quad(0\le v\le4).
\]

Indeed with $z=v-2$ seven times the difference on the right
minus the left is
$8+28z+78z^2+49z^3+12z^4-z^6$. This is nonnegative for
$0\le z\le2$. For $z=-t$, $0\le t\le1$, it is at least
$8-28t+29t^2>0$ by its negative discriminant. On
$1\le t\le9/8$ it is at least $8-28t+22t^2$, positive
at one and increasing thereafter.
For $9/8\le t\le2$ the original left side is nonpositive.
For either possible smaller exponent $j$ one has
$v(4-v)=2-x^{4j}-x^{-4j}$, whose cube has mean $20$ by
\eqref{eq:sumean15}. Extend the nonnegative upper bounds for
both exponents to all angles. Their combined mean is at most
$40/7<6$, a contradiction. This proves $m+n\le78$.

\proofstep{The small end of the interval}For completeness we detail the short additional integer check
excluding $m=40,41,43$. Write $c=78-m$, and let $M$ denote
the list of all subsequent multiplicities, repeated once per
distinct cusp. Its entries $a$ satisfy $1\le a\le c$, one of them is $1$, and
\[
  \sum_{a\in M}a\le134-m,\qquad \sum_{a\in M}a^2=4370-m^2 .
\]
There must be a sublist with sum
\[
                       \frac{\sum_{a\in M}a-c}{2}.
\]
Indeed $\sum_{H\ne T}m_H\nu(H)=-c$. Include every entry of
indicator $+1$, no entry of indicator $-1$, and one per
two-member orbit of indicator zero.

Here is the enumeration after this test, grouped by the first
three entries of $M$ in decreasing order. The middle column
counts lists \emph{before} the sublist test.

\[
 \begin{array}{crl}
  \toprule m &\# & \text{first three entries after the test}\\
  \midrule
  40&104&\text{none}\\
  41&83&(37,28,23),\ (35,28,26),\ (35,27,27)\\
  43&71&(34,28,24),\ (34,27,25),\ (32,31,23)\\
  \bottomrule
 \end{array}
\]
To reproduce the table set aside a one. The remaining entries, in
nonincreasing order, are obtained by the following recursion from
$(s,q,p)=(133-m,4369-m^2,c)$. When $q>0$ the next entry is any
integer $a$ with $1\le a\le\min(p,s,\lfloor\sqrt q\rfloor)$, and one
passes to $(s-a,q-a^2,a)$, discarding the triples with $q>ps$. At
$q=0$ the list, with the one set aside added, is complete and is
counted. It satisfies the sublist condition if the required sum lies
in its set of sublist sums, obtained from $\{0\}$ by adjoining, for
each successive entry, the translate of the set by that entry.

For a displayed triple let $g(w)$ be the largest nonnegative
integer combination of the entries at most $w$. None can use
the last two columns. The other five columns after $T$ have
available counts $c,c,c,78,78$. Thus three times the sum of the
triple must be at most $3g(c)+2g(78)$. In the order displayed
these upper bounds are $259,261,245,254,256,252$ whereas the
required amounts are $264,267,267,258,258,258$. Each $g$
uses coefficients at most three. This proves the proposition.
\end{proof}

\begin{proposition}\label{prop:range13}
In the rank-six alternative of Proposition~\ref{prop:thirteen16},
write $m,n,t,h$ for the first four multiplicities in decreasing
order, allowing ties. Then
\[
       t\le26,\qquad t+h\le39,\qquad m\in\{52,54,55,\ldots,60\}.
\]
If $m=52$ the full multiplicity list in $R$ is
$(52,26,26,13,12,1)$ and no place has exponent $1/24$.
\end{proposition}

\begin{proof}
Put $B=b_4$, and use $T_i$ for the normalized constituent
traces of $R$ in this order, with $T_1=T=B-F$. These subscripts
temporarily index constituents, not symmetric powers. In a tie the
convention on count vectors of Proposition~\ref{prop:thirteen16}
still applies. Only sums over entire ties, or constituents of unique
multiplicity, are used as traces.

We have the restrictions of Proposition~\ref{prop:cut13}.
The last column forces a multiplicity one. There must be at
least four constituents in addition to that one, since
$m^2+2(78-m)^2+1<4370$ on $42\le m\le60$ by convexity and
evaluation at the endpoints. At every generic prime a single
pair $U$ has $U^2=2+U^{[2]}$. If its index varies through
a fixed finite set, $\|U\|^2>0$ by considering angles close
to zero, and $\|U\|\le2$. In particular no constituent $Y$ of
unique multiplicity can
consist entirely of $l$ copies of a single pair at all generic
primes. It would give $1=2l^2+l\nu(Y)$, impossible for $l\ge3$.

\proofstep{Three large multiplicities}Suppose $t\ge27$. Only the first five columns are available
to the first three constituents, at most twice each. Thus $h<27$.
Put $P=T_1+T_2+T_3$. It has nine or ten pairs. Ten would
give $P=2B$ of squared norm four, whereas $\|P\|^2=3$.
Thus $P=2B-U$ with one variable pair $U$. As in the third
run of Proposition~\ref{prop:thirteen16},
\[
     7-4a=\|U\|^2=2+\nu(U)\quad\hbox{is positive and odd},
           \qquad a=\langle P,B\rangle.
\]
Projection along $B$ gives
\[
        96\le m+n+t\le65a+\sqrt{145(3-a^2)}.
\]
This excludes $a\le1$ and bounds the sum by $107$ since
$a\le3/2$ and the expression increases up to $3/2$.
Thus $a=3/2$, $\|U\|^2=1$ and $\nu(U)=-1$.

In fact $h\ge14$. To see this, let $m,n,t$ run over $42\le m\le60$,
$m\ne43$, $27\le t\le n\le78-m$, $m+n+t\le107$. Set aside
one final singleton and let $s=133-m-n-t$,
$q=4369-m^2-n^2-t^2$. Requiring $0\le q\le D_{13}(s)$ gives
only
\[
        (48,30,29),\ (49,29,29),\ (50,28,28),\ (51,27,27).
\]
The corresponding $(s,q)$ are
$(26,324),(26,286),(27,301),(28,310)$, respectively.
None admits a list at cap $13$ by the recursion in
Proposition~\ref{prop:cut13}, before the sublist test.

Columns occurring twice in $P$ have at most $9$ places
left if used by $T$ and at most $24$ otherwise. In the column
of $U$ at most $36$ places remain if it occurs
in $T$, and at most $51$ otherwise. Since $h\ge14$ the whole
group at $h$ is therefore contained in $2U+F$ as a multiset.
It follows that the fourth constituent $Y=T_4$ is unique.
Using $\langle P,F\rangle=1/2$ and \eqref{eq:F13} we have
$\langle U,F\rangle=\lambda-1/2$ and consequently
$\|2U+F\|^2=2+5\lambda>1$. Thus $Y$ has three pairs, and
\[
          U'=2U+F-Y=5B-2P-T-Y
\]
is a single pair. Since $\nu(U')=-2-\nu(Y)$,
the positivity of $\|U'\|^2=2+\nu(U')$ forces
$\|U'\|^2=1$. Expanding this square with
$\|2P+T+Y\|^2=18$ gives $\langle T+Y,B\rangle=6/5$.
This is impossible since then
$\langle P+T+Y,B\rangle=27/10>\sqrt7=\|P+T+Y\|$.

\proofstep{Two intermediate multiplicities}Suppose next $20\le t\le26$ and $t+h\ge40$. Let $m$ run
over the same values as before and let
\[
  20\le t\le\min(26,78-m),\qquad t\le n\le78-m,\qquad 40-t\le h\le t.
\]

Retain the quadruples with $s=133-m-n-t-h\ge0$,
$0\le4369-m^2-n^2-t^2-h^2\le D_h(s)$.
Of the $354$ retained quadruples the minima of $m+2h$
and $6m+3n+3t+2h$ are respectively $79$ and $478$.

Count $T$ twice in $H=2T+T_2+T_3$.
It uses at most three entries per column among the first
five, since $m+2t>78$ and $4t>78$. If a column has $j$
unused places out of three, the allowed counts for the
group at $h$ after the first three constituents are bounded by
\[
 \begin{array}{c|rrrr}
 j&0&1&2&3\\ \hline
 \text{upper bound}&0&1&3&5 .
 \end{array}
\]
Indeed $m+t+h>78$, $3t+h>78$, $m+2h>78$,
$2t+2h>78$, $t+4h\ge40+3h>78$ and $6h>78$.
There are at most three unused places in total since $H$
uses at least twelve entries. Thus no fifth constituent can tie
the fourth. If $h=t$, all columns of $H+T_4$ have at most
three entries since $4t,m+2t>78$. Its size is at least
fifteen, giving $H+T_4=3B$ of squared norm nine instead
of seven. This also treats ties including $T_2$.
So $Y=T_4$ is unique and $H$ uses whole ties.

Set $J=H+Y-3B$. Five entries of $Y$ require $Y=5U$,
which was excluded. With four entries there are exactly
three unused places before $Y$, distributed as $3$ or
$2+1$.

 Thus $J$ and $Y-3J$ are both single pairs.
But $\nu(J)$ is even by \eqref{eq:types13}, since $H+Y$
has total coefficient five on entire orbits and $\nu(B)=-1$.
Hence $\|J\|^2$ is positive even and
$\|Y-3J\|\ge3\sqrt2-1>2$, impossible.

This leaves three entries of $Y$. If $H$ uses thirteen
entries then $Y$ must be $3U$, again impossible, and
larger sizes of $H$ leave too few places. When $H$
uses twelve entries, the distribution of the three unused
places is $3$, $2+1$ or $1+1+1$. Thus at each prime either
$J=0$ as a multiset difference or $J=U-V$ and $Y=3U$.
Both possibilities give the pointwise identity
\[
                   J^{[2]}=(2Y/3-J)J .
\]
Taking means using $\langle Y,H\rangle=0$ gives
\[
       \nu(J)=2\langle 3H+2Y,B\rangle-46/3
                 \le 2\sqrt{58}-46/3<0.
\]
By evenness $a=\langle3H+2Y,B\rangle\le20/3$.
Projection along $B$, with $\|3H+2Y\|^2=58$, gives
\[
 478\le6m+3n+3t+2h\le65a+\sqrt{145(58-a^2)}
       \le1300/3+\sqrt{145(58-400/9)}<478 .
\]
This proves $t+h\le39$.

\proofstep{The remaining small values of $m$}For $m\le53$ run the last recursion of
Proposition~\ref{prop:cut13} with $t\le26$, $t+h\le39$.
There are no lists for $42\le m\le51$, $m\ne43$.
At $52,53$ the respective counts before the sublist test
are $3,14$ and after it $1,11$. For each surviving list
fill count vectors in order after $T$, with available counts
\[
             (78-m,78-m,78-m,78,78,13,1).
\]
Here the three columns of $T$ have been placed first for
counting purposes.

At multiplicity $a$ try each vector $v$
with $0\le v_i\le\lfloor C_i/a\rfloor$, $\sum_i v_i\ge3$.
Replace $C$ by $C-av$, discarding a branch when the sum
remaining is less than three times the sum of the remaining
multiplicities. At a final block of ones this last test is
sufficient since the remaining entries can be distributed
arbitrarily. The nonempty cases follow, listing all entries
after $m$. For $53$ the last column counts distinct choices
of the first four count vectors after $T$ that permit completion,
keeping the column indices and the order within ties.
\[
\begin{array}{crr}
\toprule
m& (n,t,h,\ldots)&\#\\
\midrule
52&(26,26,13,12,1)&\\
53&(25,25,14,10,3,2,1,1)&1400\\
  &(25,25,13,11,4,2,1)&2566\\
  &(25,24,15,11,3,2,1)&382\\
  &(25,23,16,12,2,1,1,1)&262\\
  &(25,21,18,13,1,1)&88\\
  &(25,20,19,13,2,1,1)&124\\
\bottomrule
\end{array}
\]

For the first four lines at $53$, the check on the count
vectors just counted gives
\[
             V=4T+2T_2+2T_3+T_4+T_5=5B+b_5-U
\]
with $U$ a single pair. Explicitly, subtract the indicated
combination from $(6,6,6,6,6,1,0)$ and check nonnegativity
and coordinate sum one. Now $\nu(U)$ is even so
$\|U\|^2\ge2$. Both $V$ and $5B+b_5$ have squared norm
$26$, whence their inner product is at most $25$. Since
$R=13(5B+b_5)+U_{13}$ and $\|U_{13}\|^2=2$,
\[
              336=\langle V,R\rangle\le325+\sqrt{52},
\]
a contradiction.

On each of the last two lines put $V=3T+T_2+T_3+T_4+T_5$
and $Z=T_5$. Now the check on the vectors gives $V=4B+U$
with $U$ a single pair, and if $U\ne U_{11}$ then $Z=3U$.
To reproduce this, subtract $(4,4,4,4,4,0,0)$ from the
combination. The result is a unit vector with last coordinate
zero. Unless it is the sixth unit vector, the last count vector used
is three times the result.

We have $\|V\|^2=13$, $\langle V,R\rangle=236$ and
$29-8\langle V,B\rangle=\|U\|^2$ positive odd. An inner
product at most $13/4$ is impossible since
$65\cdot13/4+\sqrt{145(13-(13/4)^2)}<236$.

Thus $\langle V,B\rangle=7/2$ and $\nu(U)=-1$.
The component perpendicular to $B$ has norm $\sqrt{3/4}$,
so $b=\langle V,b_5\rangle\ge(236-65\cdot7/2-\sqrt{3/4})/12>0.63$.
Put $J=U-U_{11}=V-3B-b_5$. Then $J^{[2]}=(2Z/3-J)J$
as before. Using $\nu(J)=-1$, $\langle Z,V\rangle=1$ and
$\|J\|^2=2-2b$ gives
\[
       1.39<3b-1/2=\langle Z,3B+b_5\rangle
             \le \frac{3\cdot13+\sqrt{29^2+3^2}}{65}<1.05 .
\]
For the last bound use $65(3B+b_5)=3R+29b_5-3b_6$ and
$\langle Z,R\rangle=13$. Thus $m=53$ is impossible.

Finally suppose $m=52$. Let $A$ and $C$ be the constituents of
multiplicity one and twelve. After assigning three pairs to
each constituent the number of spare places is
$404-3(52+26+26+13+12+1)=14$. The first three constituents
cannot take any extras. If $d,c,a$ are the extra pair counts
for the constituents of multiplicity $13,12,1$, respectively, then
$13d+12c+a=14$. Thus $(d,c,a)$ is $(1,0,1)$, $(0,1,2)$ or
$(0,0,14)$. Only in the last case does $A$ exceed five pairs,
and then $A$ has seventeen and $C$ has three. At generic primes
the signed counts of $A-C-U_{13}$ are divisible by thirteen
by the congruence in Proposition~\ref{prop:primep}.
None can be negative, since only four pairs are subtracted.
Their total is thirteen. Thus $A-C-U_{13}=13U$ as multisets.

But $13|\nu(U)|\le2$ by \eqref{eq:types13} and
$\nu(U_{13})=0$, whereas
\[
         13\sqrt{2-2/13}\le13\|U\|
               =\|A-C-U_{13}\|\le2+\sqrt2 .
\]
In the remaining cases the ranks satisfy the bounds of
Proposition~\ref{prop:primep} with $p=13$, since all other
multiplicities in $X_{13}$ are divisible by thirteen.
This proves the last assertion.
\end{proof}

The proof leaves a genuine alternative at rank six. It also
does not identify the remaining $12b_5+b_6$ list if the
$65b_4$ constituent is recognized. For $k=12$ the exact
multiplicities of the predicted decomposition would allow
the cyclic argument above. Generic trace agreement alone does
not give the required identity at every good place.

\subsection{Two residual lists at degree thirteen}
\label{sec:c03-residual}

\sectionopening{In this subsection, we treat the first case of
Proposition~\ref{prop:thirteen16}, in which the cusp $\tau_9$ of
multiplicity $65$ is identified. Proposition~\ref{prop:tail13}
excludes the exponent $1/24$ for two lists of remaining
multiplicities, by Proposition~\ref{prop:primep} and
Lemma~\ref{lem:finitepair}. Proposition~\ref{prop:mixed13} reduces a
rank-six constituent of multiplicity eleven to the meromorphic
continuation of one Euler product.}

Suppose the first case of Proposition~\ref{prop:thirteen16}
holds and write $\tau_9$ for the cusp of multiplicity $65$.
The list after its removal has rank $158$, squared norm
$145$, and normalized generic trace $E=12b_5+b_6$.
We need to distinguish agreement at generic primes from
agreement at all but finitely many places. In one of the
two cases below a correction to the list is necessary even
after its generic multiplicities are understood.

\begin{proposition}\label{prop:tail13}
In this case neither $(12,1)$ nor $(6,6,6,6,1)$ as the
remaining list of multiplicities permits a place of exponent
$1/24$. If that exponent occurs, the remaining list contains
a constituent of rank six, and the maximum multiplicity $m$
over the entire remaining list satisfies $8\le m\le11$.
These two conclusions need not refer to the same constituent.
\end{proposition}

\begin{proof}
\proofstep{Enumeration}The available counts of opposite pairs are $(13,13,13,13,13,13,1)$
at generic primes. The multiplicities satisfy $\sum_i m_i\le
\lfloor79/3\rfloor=26$, and the last column requires a
singleton. Two multiplicities at least seven would have to
use the first six columns exactly once between them. No
third such constituent could fit, so their sum is invariant and
would equal $b_5$ of squared norm one instead of two.

For clarity we give the short integer check. Subtract a
singleton, then run the recursion of
Proposition~\ref{prop:cut13} from $(s,q,p)=(25,144,12)$.
There are $31$ lists before extra tests. Restore the
singleton and keep the lists with second multiplicity at
most six and with a sublist summing to
$(\sum m_i-13)/2$, using $\nu(E)=-13$ as before.

Grouped by largest multiplicity $6,7,8,9,10,11,12$, the
counts are respectively $1,0,1,4,9,7,1$. If every rank is
at least eight, then $\sum_i m_i\le19$.
Starting instead from $(18,144,12)$ gives only $(12,1)$
after restoring the singleton. This proves the last assertion
once the two specified cases are excluded.

\proofstep{A constituent of multiplicity twelve}Write $H$ for that constituent and $A$ for the singleton.
At generic primes $H=b_5-F$, where $F$ is the sum of
zero to three distinct pairs among $U_1,\ldots,U_{11}$
with odd indices. Thus $A=b_6+12F$ and $\nu(H)=\nu(A)=-1$
by \eqref{eq:types13}. In particular $\nu(F)=0$.
A single omission would have $\|F\|^2=2$, whereas
$12\|F\|\le\|A\|+\|b_6\|=2$.

Suppose there are two omissions. At $\theta=\pi/3$ every
possible pair has value $1$ or $-2$ and $b_6=1$.
Thus each possible $A$ has absolute value at least eleven.
Its derivative has absolute value at most
\[
                 2(1+3+\cdots+13)+24(9+11)=578 .
\]
Consequently on $|\theta-\pi/3|\le11/578$ every choice
has absolute value at least $11-578|\theta-\pi/3|$ and
$\sin\theta>5/6$ since $11/578<1/50$.

Using the folded angular mean as in
Proposition~\ref{prop:cut13} gives
\[
            \|A\|^2\ge
       \frac4\pi\frac{25}{36}\frac{2\cdot11^3}{3\cdot578}>1.
\]
This applies even for varying omissions since the squared
positive part of the lower bound is continuous on the
folded interval and applies to every branch.

For three omissions, on $0\le\theta\le1/10$ the inequality
$2\cos(j\theta)\ge2-j^2\theta^2$ gives
\[
 A\ge14-455/100+12(6-251/100)=51.33,\qquad
                 \sin\theta\ge(599/600)\theta .
\]
Here the sums of squares are for the first seven odd indices
and for $7,9,11$, respectively. Hence
\[
        \|A\|^2\ge\frac4\pi\left(\frac{599}{600}\right)^2
                         \frac{51.33^2}{3000}>1 .
\]
One can approach the interval indicator from below by
continuous cutoffs. Both strict numerical inequalities
use only $\pi<10/3$, by integrating
$1/(1+x^2)\le1-x^2/2$ on $[0,1]$.
Thus there are no omissions. The ranks of $H,A$ are
$12,14$, and Proposition~\ref{prop:primep} applies to
the full $X_{13}$.

\proofstep{Four constituents of multiplicity six}Let $P$ be their sum before repetition and $A$ the singleton.
The minimum total of $75$ pairs leaves only four spare.
All four constituents of multiplicity six therefore have rank six and $A$
has seven pairs. Write
\[
 W=33b_2+16b_3+5b_4+b_5,\qquad
 V=66\tau_5\boxplus32\tau_7\boxplus10\tau_9\boxplus P .
\]

All these lists are invariant under the involution.
In particular $\tau_5$ is fixed even though its multiplicity
equals that of $\pi$, since $\pi$ itself is fixed.

At any good prime outside the finite exceptions group the
normalized roots into opposite pairs as in the proof of
Proposition~\ref{prop:primep}, counting $\pm1$ by half.
Let $e$ denote the pair of $x^{13}$ and let $a_j,p_j$
be the counts of the pair $j$ in $A,P$, respectively.
After removing the known $\pi,S_3$ from $X_{13}$ the
remaining predicted expression is $13W+U_{13}$.
Hence
\[
            -12\le2a_j-p_j\le14,\qquad
                     2a_j-p_j\equiv 2\id_{j=e}\pmod {13}.
\]

Here $\sum_j(2a_j-p_j)=2$. Thus either all equalities
$2a_j-p_j=2\id_{j=e}$ hold, or at $e$ the count is
$-11$ and at one $j\ne e$ it is $13$.
The first case gives $V=2W$ as normalized multisets,
since $13V=26W+2U_{13}+P-2A$. In the second
\[
              p_e=11,\quad a_e=0,\quad p_j=1,\quad a_j=7,
\]
exhausting all counts. Writing $U_e,U_j$ for the respective
specialized pairs then gives
\begin{equation}\label{eq:fold13}
  33\tau_5+16\tau_7+5\tau_9=W-5U_e-U_j,\qquad
                  V=2W+U_e-U_j
\end{equation}
as normalized multisets.

We give the finite verification in the second case. The position of
$13$ must occur in $W$, so $D=\ord(x^2)\le12$
by comparison with the odd indices up to eleven.
Two odd indices give the same pair precisely if they agree
up to sign modulo $2D$, since their sum and difference
are even. Use the smaller nonnegative residue up to sign
as index, that is, $\phi_D(i)=\min(i\bmod 2D,(-i)\bmod 2D)$.

All possibilities for the first identity of~\eqref{eq:fold13}
are covered as follows. For $1\le D\le12$ let
$I_D=\{\phi_D(i):i=1,3,\ldots,13\}$ and $e=\phi_D(13)$. Let
$(w_0,\ldots,w_6)=(55,55,55,22,6,1,0)$ be the counts of
$U_1,U_3,\ldots,U_{13}$ in $W$, and for $u\in I_D$ let $W_D(u)$ be
the sum of the $w_k$ with $\phi_D(2k+1)=u$. For
$j\in I_D$ with $j\ne e$ consider the families
$(\xi_u,\eta_u,\zeta_u)_{u\in I_D}$ of nonnegative integers with
\[
 \sum_{u\in I_D}(\xi_u,\eta_u,\zeta_u)=(3,4,5),\qquad
 33\xi_u+16\eta_u+5\zeta_u=W_D(u)-5\id_{u=e}-\id_{u=j}\quad(u\in I_D).
\]
Such a family exists only for $D=4$, $e=3$, $j=1$, and it is then
unique, with triples $(2,1,0)$ and $(1,3,5)$ at the positions $1,3$.
At odd powers of $x$ in this case $U_3=-U_1$ and the
folded counts of $W$ are $83,111$. Therefore the traces
of $2W$ and $V$ are $-56U_1$ and $-58U_1$. At even
powers $U_3=U_1$ so their traces agree.

Consequently $V'=V\boxplus57\pi$ satisfies the exact
weak match
\[
            V'\times (V')^\vee
              \quad\longleftrightarrow\quad
                         (2W+57b_0)^2 .
\]
Indeed in the exceptional case the two adjusted traces
are opposite at odd powers and equal at even powers.
After squaring they agree at every power. Inversion
preserves the normalized multisets, and the common scalars
cancel in the pair. Equality of power sums implies the
multiset identity, including all collisions. The right
side decomposes by the Laurent product rule into a
nonnegative sum of $T_{2j}$, $j\le11$, realized by $S_{2j}$.
The largest exponent before squaring is eleven.

\proofstep{Conclusion}If $\delta=1/24$, Lemma~\ref{lem:finitepair} or its
real-place variant gives $11/12\le1-2/23$, impossible.
At a complex place the two infinitesimal real lists of
$V'$ are symmetric by the involution. Their exponential
sums square to the evaluation of the displayed Laurent
square at $x=\exp(t/24)$ by Proposition~\ref{prop:infty}.
Taking the positive root for real $t$ identifies each list
with that of $2W+57b_0$. Width $11/12<1$ excludes all
nonzero angular weights, so the pair has a gamma shift
of real part $-11/12$. The standard product has no such
shift, giving the same contradiction by
Corollary~\ref{cor:strip}.
\end{proof}

\begin{proposition}\label{prop:mixed13}
Retain the case of Proposition~\ref{prop:tail13}.
Suppose that a rank-six constituent $\tau$ of $E$ occurs with
multiplicity eleven. Consider the Euler product whose
local parameters at the common good places are
\[
          S_4\otimes\big((\wedge^2\tau)\otimes\omega^{-1}\big).
\]
Here $\wedge^2$ and $\otimes$ operate on local matrices.
Omit a finite set containing also the exceptional places of
$S_{26}$. The resulting product $P$ converges absolutely on
$\Re s>1$. For real $\sigma>1$ sufficiently close to one,
\[
 (\sigma-1)^{-0.1046}<|P(\sigma)|<(\sigma-1)^{-0.9635}.
\]
In particular it has no meromorphic continuation to a neighborhood
of one, a conclusion unchanged by any finite change of Euler factors.
Thus meromorphic continuation for just this product would
exclude such a constituent.
\end{proposition}

\begin{proof}
\proofstep{The local trace}Write $T$ for its trace with the scalar $u$ removed.
It is the unique constituent of multiplicity eleven since
$2\cdot11^2>145$. Hence it is fixed by the involution
on constituents and has indicator $1$ or $-1$.
The other multiplicities $m_H$ satisfy $\sum_H m_H\le26-11$,
and $\nu(E)=-13$. Thus $\nu(T)=-1$.
At generic places $T$ is a sum of three distinct terms
among $U_1,U_3,\ldots,U_{11}$ since no column can hold
two groups of eleven. At such a place put
\[
 Z=(1+U_2+U_4)\left(3+\sum_{a<b}U_aU_b\right)
\]
where the sum runs over the three chosen indices. The
second factor is the trace on the twisted exterior
square, since the two roots of each chosen pair have
product one after normalization. Thus $Z$ is the local
trace of the proposed product.

\proofstep{Lower and upper limits}Use the eight functions
\[
 F=\left(T^2-1,\ T^{[2]}+1,\ (ET-11)/13,\
                      TU_1,TU_3,TU_5,TU_7,TU_9\right).
\]
All have mean zero by the norm, indicator and
orthogonality to $b_0,\ldots,b_4$ and by
$\langle T,E\rangle=11$. We use lower and upper limits
of normalized prime sums for $Z$, without assuming a
mean exists. For $\epsilon=1,-1$ respectively choose
\[
 c_+=(-19,-3,44,13,13,14,13,7),\qquad
 c_-=(-22,-3,42,12,8,6,1,1).
\]
The lower limit for $\epsilon Z$ is at least
\[
 \frac2\pi\int_0^{\pi/2}
      \min_T\{2\sin^2\theta\,
                (\epsilon Z-c_\epsilon\cdot F/5)\}\,\dd\theta .
\]
Indeed the minimum after removal of the weight is a
continuous function of $\cos^2\theta$ and the exceptional
set is negligible as in Proposition~\ref{prop:cut13}.

The twenty weighted polynomials have degree at most $26$.
The sums of the absolute values of their exponential
coefficients are bounded by
\[
 2\left(75+\tfrac15\big(22\cdot37+3\cdot7+
                  44\cdot959/13+12\cdot60\big)\right)<2500.
\]
Here $959=6\cdot158+11$ and $60$ bounds the last five
absolute coefficients combined.

\proofstep{Numerical evaluation}Use the chord estimate in Proposition~\ref{prop:cut13}
with signs reversed, and its integers $M$, $N$, $A(k)$, $\kappa_i$
with the same convention on integer parts. For $\epsilon\in\{1,-1\}$
put $c=c_\epsilon$. For $0\le i\le N$ put $u_j=A((2j+1)i)$ for
$0\le j\le6$ and
\[
 e=13(u_0+\cdots+u_5)+u_6,\qquad h=M+A(2i)+A(4i),
\]
and for $0\le a<b<d\le5$ put
\[
 \begin{gathered}
 t=u_a+u_b+u_d,\qquad v=\sum_{j\in\{a,b,d\}}A(2(2j+1)i),\qquad
 l=3M^2+u_au_b+u_au_d+u_bu_d,\\
 f=\big(13(t^2-M^2),\ 13M(v+M),\ et-11M^2,\
        13tu_0,\ldots,13tu_4\big).
 \end{gathered}
\]
The entries of $f$ are listed in the order of $F$, and $c\cdot f$
denotes the sum of the products of corresponding entries of $c$
and $f$. Put
\[
 \Sigma_\epsilon=\sum_{i=0}^N\kappa_i\,(2M-A(2i))
      \min_{a<b<d}\big(65\epsilon hl-M\,c\cdot f\big),\qquad
 V_\epsilon=\lfloor10^6\Sigma_\epsilon/(4N\cdot65M^4)\rfloor .
\]
The values of $V_\epsilon$ for the signs $+1$ and $-1$ are $105948$
and $-962120$.
The factors $13$ in $f$ clear its one denominator.
The absolute coefficient bound also applies in the
scaled entries $A(j)/M$, with polynomial degree at most
four. Thus their replacement error is at most
$2500\cdot4\cdot3^3\cdot10^{-19}<10^{-6}$.

Since $\pi^2<10$, the total lower estimate loses less than
\[
         \frac{2500\cdot26^2\cdot10}{48N^2}+10^{-6}
                      <0.001313 .
\]
Consequently the lower and upper limits for $Z$ are both
strictly between $0.104$ and $0.964$.

\proofstep{Higher prime powers}
We can separate the higher prime powers without using the
finite-place temperedness conclusion of Theorem~\ref{thm:ray}.
Write $r_v=\max(|x_v|,|x_v|^{-1})$. Each of the $75$ mixed roots
has modulus at most $r_v^{26}$. Indeed at generic places the two
entries in the exterior square have exponents of absolute value
at most eleven, and $S_4$ adds at most four, giving $11+11+4=26$.
At the other good places the same bound holds: finite order of
$z_v$ gives $r_v=1$. The omitted set includes all exceptions to
the prescribed good roots of the finitely many lists used here.

The extreme roots of $S_{26}$ give $r_v^{26}<q_v^{1/2}$.
Moreover
\[
 r_v^{52}\le 1+|\tr S_{26,v}|^2.
\]
For $r_v=1$ this is immediate. Otherwise $x_v$ is real by
dual-conjugate symmetry as in Lemma~\ref{lem:nullN}, so all
the even powers in $T_{26}$ are positive. By the partial
self-pair Euler logarithm and positivity of all its prime-power
terms,
\[
 \sum_v r_v^{52}q_v^{-a}<\infty\qquad(a>1),
\]
where the sum is over the retained places. This proves absolute
convergence of the first prime terms for $\Re s>1$. For
$\Re s\ge\sigma_0>1/2$ the absolute sum of the remaining logarithmic
terms is at most
\[
 \frac{75}{1-2^{1/2-\sigma_0}}\sum_v r_v^{52}q_v^{-2\sigma_0}
 <\infty
\]
by a geometric series. In particular these terms give a holomorphic
function throughout $\Re s>1/2$ and contribute only $O(1)$ near one.

\proofstep{Conclusion}
The real logarithm $\log|P(\sigma)|$ is the real part of the
absolutely convergent Euler logarithm. At generic places its
prime terms have the trace $Z$ above. The remaining places
of bounded order have bounded traces and zero normalized weight.
The preceding bounds therefore apply to
$\log|P(\sigma)|/\log(1/(\sigma-1))$. More precisely its lower
limit is at least $0.105948-0.001313>0.1046$ and its upper limit
at most $0.962120+0.001313<0.9635$. This proves the two strict
power bounds. Meromorphy near one would give the integer limit
$-\ord_1 P$. A finite change multiplies the product by a nonzero
meromorphic function and cannot restore meromorphy.
\end{proof}

No meromorphic continuation theorem for this mixed product
is assumed here. The obstruction concerns the same rank
and multiplicity as the component $T$ of the example in
Theorem~\ref{thm:moment13}.

\section{Local moment identities and forced zeros}\label{sec:splitT5b}

\sectionopening{In this section, we record a limit of the moment
method of Sections~\ref{sec:splitT4b} and~\ref{sec:splitT5}, and
consequences of a remaining nontempered complex place.
Subsection~\ref{sec:angle13} gives a probability model in which all
the second-moment identities used for the list $E=12b_5+b_6$ hold
(Theorem~\ref{thm:moment13}). Subsections~\ref{sec:zerogrid}
and~\ref{sec:c03-highzero} show that a complex place with exponent
$1/(2k)$ forces zeros of twisted standard $L$-functions of the
$S_{2j}$ (Propositions~\ref{prop:forced15} and~\ref{prop:highzero18},
Corollaries~\ref{cor:parity15} and~\ref{cor:cross18}).}

\subsection{Limits of the local moment identities}
\label{sec:angle13}

\sectionopening{In this subsection, we construct a probability model
(Theorem~\ref{thm:moment13}) for the remaining trace $E=12b_5+b_6$ of
Subsection~\ref{sec:c03-residual}. It satisfies the second-moment and
indicator identities of Section~\ref{sec:splitT5}, but no combination
involving its seven random components has a square of fixed value
and degree at most $22$. Thus these identities alone do not recognize
$E$, even in the first case of Proposition~\ref{prop:thirteen16}.}

This is
a statement about functions on a probability space. No
automorphic realization of the example is asserted.

A \emph{pair multiset} is a multiset of opposite pairs from $U_j$ for odd
$j=1,\ldots,13$. It records both a Laurent polynomial and its
value at $x=\exp(\ii\theta)$. Its rank is twice its number of
pairs. We may choose a pair multiset randomly, including conditionally
on $\theta$. In $A^{[2]}$ double the exponents of the chosen
pair multiset $A$, keeping the choice fixed. A polynomial expression has
\emph{fixed value} in what follows if its Laurent polynomial
is independent of the choices on a set of probability one.
The mean $\mathcal L$ in this subsection is expectation.

\begin{theorem}\label{thm:moment13}
There is a distribution of pair multisets $T,S,H,G_1,\dots,G_4$ with
angular marginal $4\sin^2\theta\,\dd\theta/\pi$ on
$[0,\pi/2]$ and the following properties.
\begin{enumerate}
\item Their ranks are $6,8,6,12,12,12,12$ and as multisets
\[
                 11T+4S+2H+\sum_{j=1}^4G_j=E .
\]
\item Together with $b_0,\ldots,b_4$ these seven pair multisets are
orthonormal in the real mean inner product. Their doubled
means are $-1,1,-1,-1,-1,-1,-1$ in the indicated order.

\item Form a vector space with a formal basis consisting of the
$78$ unordered products (including squares) of the twelve multisets
in item~2 and their $12$ doubled traces. The subspace of expressions
with fixed value is spanned by the pair products and doubled traces of
$b_0,\ldots,b_4,E$. In particular a linear combination of these
twelve whose square has fixed value of degree at most $22$
has zero coefficient on all seven random ones.
\end{enumerate}
Here the degree of a symmetric Laurent polynomial is its
largest occurring exponent, with the zero polynomial allowed.
Moreover the conditional probability of each ordered tuple
satisfying the ranks and multiset identity in item~1 can be taken
to be a polynomial in $\cos^2\theta$, bounded below by a common
strictly positive constant on the whole angle interval.
\end{theorem}

\begin{proof}
We give all the explicit data. A vector with seven
coordinates counts pairs in increasing order of $j$. Thus
$E=(13,13,13,13,13,13,1)$. Divide the angle interval into
$48$ equal sectors with indices $0,\ldots,47$. Endpoints may
be assigned arbitrarily. On each sector we allow a finite
number of choices, each with constant positive probability.

\proofstep{The choices}Enumerate in lexicographic order the triples of nonnegative
integer six-vectors $(T,S,H)$ with coordinate sums $3,4,3$
and $11T+4S+2H\le(13,\ldots,13)$ entrywise. There are $6780$.
Append zero as the seventh coordinate of each vector.
Number the triples starting at zero. The label $a$ means triple
number $6a$. The following array gives the available labels,
one cell per sector, read line by line from left to right.
\begin{center}
\small
\begin{tabular}{rrrrrr}
\toprule
1123&1123&1123&1123&1123&1128,1129\\
1056&533,827&425,526,714&317,372&315&245,368\\
92,476&92&90,92&90&686&686\\
90,685,687&379,824&941&244,272&850&849\\

519,520,589&519&1107&592,598&1105&599\\
1121&596&225&580,823,1082&827&828,1126\\
211,642,643&668,671&134,250,403&680,727&680&233,268,416\\
266,343&777&512,516&516&516&516\\
\bottomrule
\end{tabular}
\end{center}

For each choice in sector $i$ split the remaining $24$ pairs
of $E-11T-4S-2H$ as follows. Attach to pair $U_j$ the nearest
integer to $10^6\cos((2i+1)j\pi/192)$ as its value. Order the pairs by
increasing value, breaking ties by increasing $j$.
Start four groups with the first four pairs, in order.
For each successive block of four, order the groups by current
total value, with original group index breaking ties, and give
them the four pairs in reverse order. Finally permute the
groups uniformly, independently conditional on the chosen label,
to obtain $G_1,\ldots,G_4$. This proves the multiset assertion.

\proofstep{The linear system}There are $76$ sector-label combinations. Denote their conditional
probabilities given the sector by $p_{ia}$. Use $48$ equations
$\sum_a p_{ia}=1$ and the following $28$ equations on means.
In this display $(A_1,A_2,A_3)=(T,S,H)$, and the equations for
the last sum are independent of the final permutation.
\[
\begin{array}{rl}
 \langle A_j,U_{2l+1}\rangle=0
     & (1\le j\le3,\ 0\le l\le4),\\
 \langle A_j,E\rangle=(11,4,2)_j,\qquad
     \mathcal L(A_j^{[2]})=(-1,1,-1)_j
     & (1\le j\le3),\\

 \langle A_j,A_k\rangle=\delta_{jk}
     & (1\le k\le j\le3),\\
 \sum_{l=1}^4\|G_l\|^2=4.&
\end{array}
\]
These suffice. In fact cosine orthogonality gives
\eqref{eq:sumean15} on even symmetric polynomials in $x$,
so $\|E\|^2=145$, $\nu(E)=-13$ and $E$ is orthogonal to the
first five $b_l$.

The first fifteen equations give the same
orthogonality for $T,S,H$. Subtracting the three weighted pair multisets
from $E$ leaves a sum of squared norm $145-121-16-4=4$, of
indicator $-13+11-4+2=-4$, orthogonal to $T,S,H$ and to the
first five $b_l$. Uniformly permuting the four groups makes
their individual squared norms equal to one and all their
off-diagonal inner products equal, hence zero. Their indicators
and remaining inner products follow in the same way.

Multiply each of the $28$ equations by $48$. In a column
belonging to sector $i$ put
\[
 \begin{split}
 c_0&=1,\quad
 c_h=\frac{48}{h\pi}
   \left(\sin\frac{(i+1)h\pi}{48}-\sin\frac{ih\pi}{48}\right)
             \quad(1\le h\le14),\\
 v_h&=2c_h-c_{|h-1|}-c_{h+1}\qquad(0\le h\le13).
 \end{split}
\]
Direct integration shows that $v_h$ is $48$ times the integral
of $2\cos(2h\theta)$ over this sector with respect to the
angular marginal. Use $v_j$ for $U_j^{[2]}$ and
$v_{(j+k)/2}+v_{|j-k|/2}$ for $U_jU_k$, extending by linearity.
This specifies the matrix $M$ and right side $b$.

\proofstep{Positive probabilities}Replace each $c_h$ by the nearest multiple of $10^{-15}$ to
form $M_0$. Here and in the values one can check the rounding
entirely with rational operations. Use
$\pi=16\arctan(1/5)-4\arctan(1/239)$, since applying the double
angle formula twice gives $\tan(4\arctan(1/5))=120/119$
and the tangent of its difference with $\arctan(1/239)$ is one,
with the difference in $(0,\pi/2)$. Use the first $32$ terms
$\sum_{k=0}^{31}(-1)^k/((2k+1)q^{2k+1})$ at $q=5,239$ and
round the resulting $\pi$ to forty decimal places. The error
is below $10^{-40}$ by integrating the geometric series with
remainder. Reduce the rational multipliers of $\pi$ modulo
two into $[-1,1]$, writing sine as cosine of the complementary
angle. For cosine at argument $z$ use
$\sum_{k=0}^{29}(-1)^k z^{2k}/(2k)!$.
The Taylor remainder is at most $3.15^{60}/60!<10^{-50}$.
Even after division by $h\pi$ and scaling by $48\cdot10^{15}$,
the errors in the rounding arguments are below $10^{-20}$.

The following rational conditions hold for the data just given.
The matrix norm is the maximum absolute row sum. For each sector
$i$ and each allowed label $a$, each scaled value
$10^6\cos((2i+1)j\pi/192)$ and each scaled coefficient $10^{15}c_h$,
taken before rounding, has distance greater than $10^{-15}$ from the
nearest half-integer. The column of $M_0$ belonging to $(i,a)$ has
the entry $1$ in row $i$ of the $48$ sector rows and zeros in the
other sector rows, followed by the $28$ entries given by the rounded
formulas for $v_h$, evaluated on $T,S,H$ and the four groups
attached to $(i,a)$ as above.

For the elimination, order the columns $(i,a)$ by sector and then by
label as displayed, and take the $28$ rows in any common order for
matrix and right side.
Gauss--Jordan elimination on $(M_0\mid I_{76})$ reaches
$(I_{76}\mid B)$, where step $j=1,\ldots,76$ exchanges row $j$ with
the first row $k\ge j$ having a nonzero entry in column $j$, divides
row $j$ by its entry in column $j$, and subtracts multiples of row
$j$ from all other rows to clear column $j$. Hence $BM_0=I_{76}$, and
\[
 11019<\|B\|_\infty<11020,\qquad
 \min_k(Bb)_k>1/400,\qquad \max_k(Bb)_k=1 .
\]

Each entry of $M-M_0$ has absolute value below $3\cdot10^{-12}$
since a product has at most $4\cdot79$ pair terms here, and the
last row has $4\cdot6^2$. Each term uses two linear combinations
with coefficient sum in absolute value at most four each. Hence
\[
  \|B(M-M_0)\|_\infty
       \le 20000\cdot76\cdot3\cdot10^{-12}=:\epsilon<1 .
\]
Inverting $I+B(M-M_0)$ by the geometric series gives a solution
of $Mp=b$ within $\epsilon/(1-\epsilon)<5\cdot10^{-6}$ of
$Bb$ in maximum norm. Thus all probabilities are strictly
positive, as required. This proves the second assertion.

\proofstep{Fixed quadratic expressions}Order the twelve pair multisets as $T,S,H,G_1,\ldots,G_4,b_0,\ldots,b_4$.
For each of the $76\cdot24$ choices including the permutation,
form the matrix of coefficients of $x^{2h}$, $0\le h\le13$,
in the $78$ pair products and $12$ doubled traces. Subtract
the matrix for the first choice. The required subspace is the
kernel of the stacked differences since every choice has
positive probability. Even equality of evaluated traces with
a prescribed Laurent polynomial almost everywhere gives this
condition, by polynomial uniqueness on a positive-measure
set for each choice.

We use the following rank bound. The order is
by sector, then by label in the displayed cell, then lexicographic
order of permutations of the four original groups. Use the first
$300$ choices. A pair of terms $U_j,U_k$ contributes one to
index $(j+k)/2$ and one to $|j-k|/2$, the latter contribution
doubled when $j=k$. A doubled term $U_j^{[2]}$ contributes
one to index $j$.
Let $p=10007$; it has no divisor in $[2,100]$, so it is prime. Let $C_1$ be the first coefficient matrix. Stack the rows of $C-C_1$ for the first $300$ coefficient matrices $C$ and reduce the stacked matrix, with $90$ columns, modulo $p$. Row reduction over $\mathbb F_p$ gives rank $63$.

Thus the rank in characteristic zero is at least $63$.
Conversely the six formal linear forms $b_0,\ldots,b_4,E$
are independent, since $E$ has nonzero coefficients on
the seven remaining symbols. Their $21$ products and six
doubled traces are independent in the formal coefficient
space, by extending these six forms to a basis. All have
fixed value, so they span the kernel of dimension $90-63$.

Finally $[x^{24}]E^2=26$, and every other one of the $27$
expressions has zero coefficient there. Once $E^2$ is
removed, the coefficient of $x^{26}$ removes $E^{[2]}$.
Thus in a fixed expression of degree at most $22$ the
pair-product block involving two of the seven random pair multisets
is zero. For a square this forces all seven corresponding
coefficients to vanish.

\proofstep{Positive probabilities at every angle}
Let $\Omega$ be the finite set of all ordered tuples in item~1.
Let $\mu_{ia}$ be the probability law of the tuple given sector
$i$ and label $a$, including the final random permutation.
Let $\mu_*$ be uniform on $\Omega$. All these laws are invariant
under permuting the four $G$ coordinates.

Write $y=\cos^2\theta$ and let $I_i(y)$ be the indicator of
sector $i$, assigning each boundary to one sector. For $N\ge1$ put
\[
 B_{i,N}(y)=\sum_{j=0}^N I_i(j/N)\binom Nj y^j(1-y)^{N-j}.
\]
These polynomials are nonnegative and sum to one. At any point
of distance $\delta>0$ from the sector boundaries the error
$|B_{i,N}(y)-I_i(y)|$ is at most $y(1-y)/(N\delta^2)$, by the
second moment of the binomial weights. Hence integrals against
each bounded moment function converge to those with $I_i$:
discard arbitrarily small neighborhoods of the finitely many
boundaries, which have arbitrarily small angular measure, and use
uniform convergence elsewhere.

For $N>1$ seek a conditional law of the form
\[
 \frac1N\mu_*+
 \left(1-\frac1N\right)\sum_i B_{i,N}(y)\sum_a p^{(N)}_{ia}\mu_{ia}.
\]
Keep the $48$ normalization rows. In the remaining $28$ rows
replace the sector indicators by $B_{i,N}$ in the integrals
and multiply the columns by $1-1/N$. Subtract from the right
side the corresponding moments of $\mu_*$ divided by $N$,
with the same row scaling by $48$ as before. The resulting
matrix and right side converge to $M,b$. Since $\det M\ne0$,
the determinant and adjugate formulas give invertibility for
large $N$ and convergence of the solutions to the strictly
positive vector $p$. Fix one such $N$ with every entry positive.
The normalization rows give total mass one at each angle, and
each tuple has probability at least $1/(N|\Omega|)$.
Permutation invariance and the same $28$ equations give item~2.
The support contains every choice used in the rank computation,
so the kernel cannot grow. The $27$ exhibited identities hold
on all of $\Omega$, hence the kernel cannot shrink either.
\end{proof}

The example respects the full angular marginal, the pair counts,
the complete Gram matrix and the individual doubled means.
In particular it obstructs a proof of an exact lower-degree
square based only on those identities. It does not address the
additional constraints on cusps from automorphy, or give a model
of the global functional equations.

\subsection{Zeros forced by a remaining complex place}
\label{sec:zerogrid}

\sectionopening{In this subsection, we show that a complex place with
exponent $1/(2k)$, $k\ge8$ even, forces zeros of
$L_f(s,S_{2j}\otimes\chi)$ for a \emph{single} twist $\chi$ and
infinitely many ranks $2j+1$ (Proposition~\ref{prop:forced15}). The
holomorphy of the twisted squares then places such zeros in ranks of
a prescribed parity (Corollary~\ref{cor:parity15}). These are
constraints that the remaining complex parameters would have to
satisfy; the method is used again in
Subsection~\ref{sec:c03-highzero}.}

\begin{proposition}\label{prop:forced15}
Assume all sufficiently large even powers are available.
Suppose a complex place $v$ has complementary exponent
$1/(2k)$, $k\ge8$ even. Write
\[
       A_j=S_{2j}\quad(j\ge0),\qquad r=k/2-1.
\]
Take any unitary Hecke character $\chi$, writing
$\chi_v(z)=(z/|z|)^w |z|_v^{\ii t}$, and define
\[
       s_\ell=1/2+\ell/k-\ii t,\qquad
       n_j(\ell)=\ord_{s_\ell} L_f(s,A_j\otimes\chi).
\]
For each integer $h>|w|$ with $h-1\equiv w\bmod 2$,
$a=hk/2-1$ or $hk/2$, we have
\begin{equation}\label{eq:window15}
       \sum_{j=a-b}^{a+b} n_j(\ell)\ \ge\ b-|\ell|
               \qquad (1\le b\le r,\quad |\ell|<b)
\end{equation}
for integers $b,\ell$. In particular
\[
  \liminf_{J\to\infty}\frac1J\#\{0\le j\le J:\ n_j(r-1)>0\}\ge\frac1k,
  \qquad \Re s_{r-1}=1-\frac2k .
\]
\end{proposition}

\begin{proof}
Corollaries~\ref{cor:tails} and~\ref{cor:evencomplex} and
their proofs give the cusps and the two infinitesimal lists
of $A_a$ at $v$, each $i/k$ for $-a\le i\le a$. Recall
that within a residue class modulo $k$ the indices are paired
in reverse order. For each $u=1,\ldots,r$, the indices
\[
      -u+d k/2,\qquad d=1-h,3-h,\ldots,h-1
\]
give one whole such class in this interval. The lower
endpoint is at least $-hk/2+1$, and the next possible
indices on either side are outside $[-hk/2,hk/2]$.
Reversal sends $d$ to $-d$. Thus these characters have
center $-u/k$ and angular weight $d$. In particular the
weight $-w$ occurs. For $A_b$ with $1\le b\le r$ all
angular weights are zero and the centers include
$-u'/k$ for $1\le u'\le b$.

For $0\le\ell<b$, exactly $b-\ell$ choices in these ranges
have $u+u'=k/2+\ell$, namely $u'=\ell+1,\ldots,b$.
Taking the weight $-w$ above gives at least this many poles
at $s_\ell$ in the gamma factor for
$(A_a\otimes\chi)\times A_b$. Its standard match is
\[
                         \boxplus_{j=a-b}^{a+b}(A_j\otimes\chi)
\]
by the Laurent product, since $a\ge b$. As in~\eqref{eq:defect}
the standard local functions are regular and nonzero on this
half of the grid, and no other pair factor can subtract
from the local pole count. The global completed pair has
no pole in the open strip. This proves the lower bound on
finite zeros with multiplicities.

For negative $\ell$ reflect by $s\mapsto 1-\bar s$.
Unitarity and~\eqref{eq:fe} preserve the standard completed
zero orders. At a reflected point a pole of a gamma factor
only increases the required order of the finite part, and
the clearing polynomials are nonzero in the open strip.
This proves~\eqref{eq:window15}. Finally choose $a=hk/2-1$,
$b=r$ and let $h$ increase by twos. The intervals have
length $k-1$ in indices and start $k$ apart. Each contains
a zero at $s_{r-1}$, and summing over $\ell$ gives at least
$r^2$ zeros on the whole grid in each such interval.
\end{proof}

\begin{corollary}\label{cor:parity15}
In Proposition~\ref{prop:forced15} take $w$ even and suppose
$\chi$ is not an imaginary power of the global norm.
For every integer $h>|w|/2$ put $a=hk/2-1$ and
$c=h-|w|/2$.
For $|\ell|<r$ one has
\[
    \sum_{\substack{0\le j\le2a\\ j\ {\rm even}}}n_j(\ell)
          \ge \left\lceil\frac{c(r-|\ell|)}2\right\rceil,\qquad
    \sum_{\substack{0\le j\le2a\\ j\ {\rm odd}}}n_j(\ell)
          \ge \left\lfloor\frac{c(r-|\ell|)}2\right\rfloor .
\]
In particular, there are twists of arbitrarily large prime
ideal conductor forcing a zero at $1-2/k-\ii t$ for some
$A_j\otimes\chi$ with
\[
                 j\ {\rm even},\qquad k\le 2j+1\le2k-3.
\]
\end{corollary}

\begin{proof}
\proofstep{No self-twist}First $A_a$ admits no nontrivial self-twist $\eta$.
Otherwise the partial pair for $A_a\times(A_a\otimes\eta)$
has a pole at one by self-duality and Lemma~\ref{lem:boundary}.
But it equals the partial standard product of $A_j\otimes\eta$
for $0\le j\le2a$. Only $j=0$ can supply this pole, and only
for $\eta=\id$. Here a self-twist is unitary by comparing
central characters. Thus $A_a$ is inequivalent to its dual
twisted by $\chi$ or $\chi^{-1}$, even allowing arbitrary
imaginary norm twists.

\proofstep{Holomorphy of the twisted squares}Apply the holomorphy theorem for the complete twisted
symmetric and exterior squares
\cite[\S2 and the convention in \S3, p.~76, Theorem~4.2,
pp.~81--82]{Gr}. Here $A_a$ is an irreducible unitary
cusp of rank $2a+1\ge2$, and the normalization by an
imaginary norm twist in that convention preserves the
inequivalence just checked. Translating the complex
variable back preserves entireness. We use only the
non-self-dual case of the twisted comparison in that
theorem. The twist is by $\chi$ once on the square.
At infinity the factors are those of the indicated
representations of the local parameter, by the
archimedean compatibility recalled in
\cite[pp.~9--10]{CST} (see also \cite{Cimpa}). At omitted finite places we need
only the absence of zeros of the local factors as used in
\cite[proof of Theorem~4.2, pp.~81--82]{Gr}.

\proofstep{Decomposition of the squares}At good places the symmetric square of $A_a$ has the
$A_j$ with even $j\le2a$ and the exterior square those
with odd $j\le2a$. Indeed their sum has all the $A_j$
by Laurent multiplication, and their difference has
trace $\sum_{i=-a}^a z^{2i}=\sum_{j=0}^{2a}(-1)^j T_{2j}$
by telescoping. Here $z=x^2$ for a good root $x$ of $\pi$, so that
$T_{2j}=\sum_{|i|\le j}z^i$. These are multiset calculations since
they hold for every power of the roots. Apply the same
twist to each constituent.

\proofstep{Counting poles}On the right half of the grid, write $0\le\ell<r$.
Use both copies of the characters of $A_a$ described in
Proposition~\ref{prop:forced15}. The residue-class calculation
giving the weights $1-h,3-h,\ldots,h-1$ works for every positive
$h$. The earlier restrictions on $h$ relative to $w$ were
needed only to select the individual weight $-w$. Here we
select a sum of two weights. There are $r-\ell$
ordered choices $u+u'=k/2+\ell$ with $1\le u,u'\le r$.
For each, the angular weights $d,d'$ must sum to $-w$.
There are $c$ such ordered choices, since the list of $h$
weights in steps of two overlaps its translate by $-w$ in
$c$ positions. The involution exchanging the two entries
has exactly one fixed point if $c(r-\ell)$ is odd, and none
otherwise. Indeed there is at most one, since it requires
$u=u'$ and $d=d'=-w/2$, and the other orbits have size two.
Thus the poles supplied to the symmetric and exterior
squares are at least the indicated ceiling and floor.

To compare orders, divide each twisted square by the
corresponding completed standard product. The good places
cancel. Every omitted local standard factor is regular
and nonzero in this half of the grid, whereas the local
square factors have no zeros and supply the indicated
poles at $v$. Hence entireness forces the asserted orders
in the finite standard functions. Reflect each standard
completion as before for $\ell<0$.

\proofstep{Location of the zero}Take $w=0$, $h=1$ and $\ell=r-1$. The symmetric comparison forces a
zero with even $j\le k-2$. Apply Theorem~\ref{thm:av} to
all ranks at most $k-1$ in this finite list, with trivial
angular characters and avoiding the ramification of $\pi$.
Use the full compact segment at real part $1-2/k$ with
ordinate bounded by the fixed bound on $|t|$ supplied by
the theorem. This is allowed since $1-2/k>1-2/(k-1)$
and $1-2/k>1/2$. The zero must therefore occur among
the indicated remaining ranks.
\end{proof}

For example, $k=8$ would force a zero at real part $3/4$
in rank nine or thirteen for each of the twists obtained
in the last argument. Our nonvanishing bound does not
exclude these two ranks there.

\subsection{A forced multiple zero from one further odd power}
\label{sec:c03-highzero}

\sectionopening{In this subsection, we use the odd power $X_{k+1}$
immediately \emph{above} the missing power in Theorem~\ref{thm:ray}.
Without any knowledge of its decomposition, it forces a zero of high
order of $L_f(s,S_{2k}\otimes\chi)$ at $s=1-1/k-\ii t_v$
(Proposition~\ref{prop:highzero18}). Corollary~\ref{cor:cross18}
locates the extreme characters of $X_{k+1}$ at $v$ in its
constituents. The holomorphy argument is that of
Corollary~\ref{cor:parity15} in Subsection~\ref{sec:zerogrid}.}

\begin{proposition}\label{prop:highzero18}
Suppose all sufficiently large even powers are available,
and a complex place $v$ has exponent $1/(2k)$ with $k\ge8$
even. If $k+1$ is available, there are unitary Hecke characters
$\chi$ of arbitrarily large prime ideal conductor, trivial
on all infinite angular parts, with bounded norm exponents,
such that, writing $\chi_v=|\cdot|_v^{\ii t_v}$ and
\[
         m_j=\ord_{s=1-1/k-\ii t_v} L_f(s,S_{2j}\otimes\chi),
\]
one has
\begin{equation}\label{eq:highzero18}
      (k+1)m_k\ge k(k-1)/2,\qquad
             k m_k+m_{k+1}\ge k(k+1)/2.
\end{equation}
In particular $m_k\ge k/2$ and equality implies
$m_{k+1}\ge k/2$.
\end{proposition}

\begin{proof}
As in Theorem~\ref{thm:ray}, make a unitary twist of $\pi$
so its two characters at $v$ have angular weight zero.
Use $\omega$ for the resulting central character and put
$D=X_{k+1}$ with the normalization of that theorem.
The even lists and the $S_{2j}$ are unchanged. The latter
are unitary cusps by Corollary~\ref{cor:tails} and
the first paragraph of the proof of
Corollary~\ref{cor:evencomplex}.

\proofstep{Two local lists}At $v$ write the exponents of $\pi$ as
$\ii T\pm1/(2k)$ with $T\in\R$. The imaginary parts
agree by unitarity as in Corollary~\ref{cor:evencomplex}.
Each of the two infinitesimal lists of $D$ consists of
\[
     \ii T+\frac{j}{2k},\qquad
       j=k+1-2a,\quad 0\le a\le k+1,\quad
                          \text{with multiplicity }\binom{k+1}{a}.
\]
Indeed $D\times\pi^\vee$ matches $X_{k+2}$ at the good
places. By Proposition~\ref{prop:infty} its infinitesimal
lists are those of $X_{k+2}$, which are obtained by the
even-power induction starting at $\pi\times\pi^\vee$.
The proposed lists give exactly these after adding the
entries of $\pi^\vee$. Uniqueness follows by cancelling
the exponential sum of $\pi^\vee$ near zero, where its
value at zero is two. A finite exponential sum determines
its multiset by the Vandermonde determinant on distinct
exponents, using derivatives at zero.

A character joining indices $j,j'$ requires
$j-j'\in 2k\mathbb Z$ and $|j+j'|<2k$, by integrality
of the angular weight and the strict bound on the center.
Each occurrence of $k+1$ must therefore join $-(k-1)$
and each occurrence of $-(k+1)$ must join $k-1$.
These four crossings exhaust the extremes in both lists.
All remaining indices are paired diagonally, since their
width is now less than $2k$ in index units. In particular
there are $k$ copies of the character with exponent
$\ii T-(k-1)/(2k)$ and angular weight zero.

\proofstep{Choice of twist and holomorphy}Apply Theorem~\ref{thm:av} to $S_0,S_2,\ldots,S_{2k-2}$,
whose ranks are at most $2k-1$. Use trivial angular parts
and the compact vertical segment of real part $1-1/k$
with ordinates bounded by the prior bound on $|t_v|$.
Indeed $1-1/k>\max(1/2,1-2/(2k-1))$. Exclude the finite
ramification of $\pi$, $D$ and the finitely many comparisons
in use. Put $\eta=\omega^{-1}\chi$.

Form both completed squares of $D$ twisted once by $\eta$.
For a list, each square means the product of the respective
squares of its summands and the pair factors for all
unordered pairs of distinct positions, counting repeated
summands in separate positions. The latter factors carry
$\eta$ on one input. This convention follows by decomposing
the square of a direct sum.

At the conductor prime every
summand of $D$ and its dual is unramified, whereas twisting
by $\eta$ or $\eta^{-1}$ gives a nontrivial scalar on
inertia. Thus no summand is isomorphic to its dual with
either twist, even up to an imaginary norm twist. Their
ranks are even by Lemma~\ref{lem:x9low}. The completed
squares of the summands are entire by
\cite[Theorem~4.2, pp.~81--82]{Gr}, with the normalization
and local comparisons checked in the proof of
Corollary~\ref{cor:parity15}. The pairs are holomorphic in
the open strip by Proposition~\ref{prop:input}.

The $k$ diagonal copies just found supply at least
$\binom{k}{2}$ exterior and $\binom{k+1}{2}$ symmetric
gamma poles at $s=1-1/k-\ii t_v$. Indeed $\eta_v$ cancels
$2\ii T$ and adds $\ii t_v$, putting the argument of
$\Gb$ at zero.

\proofstep{Good Euler factors}At a good place remove the common twist $\chi$. In the
notation $a=ux$, $b=u/x$, the two roots $x,x^{-1}$
form a two-dimensional diagonal matrix $V$. The scalar
$u$ on $D$ disappears on the squares by $\omega^{-1}$.
On the square of $V^{\otimes(k+1)}$ the flip becomes,
by reordering factors, the product of the $k+1$ flips on
$V\otimes V$. Their positive and negative eigenspaces
have respective characters $T_2=x^2+1+x^{-2}$ and $1$.
Thus the two characters are
\[
 \sum_{\substack{0\le a\le k+1\\a\ {\rm even}}}
          \binom{k+1}{a} T_2^{k+1-a},
       \qquad
 \sum_{\substack{0\le a\le k+1\\a\ {\rm odd}}}
          \binom{k+1}{a} T_2^{k+1-a}
\]
for the symmetric and exterior squares, respectively.

The Laurent product rule shows these are nonnegative
integral sums of $T_{2j}$. The only terms with $j\ge k$
are respectively
\[
                T_{2k+2}+k T_{2k},\qquad (k+1)T_{2k}.
\]
Indeed in $T_2^{k+1}$ the first two coefficients are
$1,k+1$, and the top character accounts for one of each.
These identities count multisets, including collisions.

\proofstep{Conclusion}As in Corollary~\ref{cor:parity15}, compare each square
with the corresponding product of $S_{2j}\otimes\chi$.
The standard local factors are nonzero and regular at
the indicated point. The omitted local factors on the
square side have no zeros and supply at least the counted
poles. Holomorphy thus forces at least those orders of
finite zeros in the standard products.

The chosen twists eliminate all terms with $j<k$.
This proves \eqref{eq:highzero18}. Since
$k(k-1)/(2(k+1))=k/2-k/(k+1)$ and $k$ is even,
$m_k\ge k/2$. The last assertion follows by substitution.
\end{proof}

\paragraph{Simultaneous forcing at several places.}
Fix $k$ as in Proposition~\ref{prop:highzero18} and let
$\mathcal V$ consist of all complex places of exponent $1/(2k)$.
Assume $k+1$ available. Set $\Delta=1/(k(2k-1))$.
In the family of Theorem~\ref{thm:av} with trivial angular parts,
along its dyadic sequence, all but a proportion
$O(Q^{-\Delta^2/36})$ of the twists satisfy the following bounds.
For each distinct value $t$ of $t_v$ on $\mathcal V$ let
$d_t=\#\{v\in\mathcal V:t_v=t\}$ and write $m_j(t)$ for the
order in Proposition~\ref{prop:highzero18} with $t_v=t$. Then
\[
 (k+1)m_k(t)\ge d_t\binom{k}{2},\qquad
 k m_k(t)+m_{k+1}(t)\ge d_t\binom{k+1}{2}.
\]
Indeed we may cancel all the angular weights of $\pi$ at these
places by one global unitary twist, using the extension in
Proposition~\ref{prop:infty}. The two local lists are computed
separately at each place. The same $\eta=\omega^{-1}\chi$
cancels twice the imaginary center everywhere on $\mathcal V$,
apart from the prescribed $\ii t_v$. At a common ordinate the
local gamma pole orders add, while the good-place multiplicities
on the standard side are unchanged. A single compact segment
covering all the ordinates suffices for the lower ranks.
Its horizontal distance from the threshold for rank $2k-1$
is $\Delta$, so Theorem~\ref{thm:av} with margin parameter
$\Delta/3$ gives the claimed exceptional proportion. The
constants here allow dependence on the fixed lists and $k$.
In particular, even if ordinates coincide, summing over
\emph{distinct} ordinates gives
\[
 \sum_t m_k(t)\ge
 \left\lceil\frac{|\mathcal V|k(k-1)}{2(k+1)}\right\rceil .
\]

For $k=12$ this requires order at least six at
$11/12-\ii t_v$ in rank $25$, and if the order is six,
at least six in rank $27$ as well. Theorem~\ref{thm:av}
at rank $25$ only applies to the right of $23/25$.
The inequalities allow $m_k=m_{k+1}=k/2$. No upper
bound excluding these orders has been proved here.

\begin{corollary}\label{cor:cross18}
In Proposition~\ref{prop:highzero18} the four crossed
characters are in one constituent of $D$ of multiplicity
one, fixed by $\tau\mapsto\tau^\vee\otimes\omega$.
Every constituent of rank $r$ containing one of the
diagonal characters of absolute real exponent
$(k-1)/(2k)$ satisfies
\[
                         r(r+1)/2+1\ge 2k .
\]
In particular at $k=12$ such a constituent has rank $r\ge8$.
\end{corollary}

\begin{proof}
The angular weights on the four crossings are $1,1,-1,-1$.
Unitarity within each constituent pairs the character with
index pair $(k+1,-(k-1))$ with that of
$(k-1,-(k+1))$, by sending $(j,j')$ to $(-j',-j)$.
Both have weight one. The determinant calculation in
Lemma~\ref{lem:x9low} gives $\omega_\tau^2=\omega^r$ in
each constituent, so its total angular weight is zero. This places
the other two crossings there too.

Each crossing occurs once. Hence the multiplicity of
this constituent is one. The involution preserves the whole list
by Proposition~\ref{prop:unique} and sends crossings to
crossings, so fixes the constituent.

For the second assertion apply Blomer and Brumley
\cite[Definition~1, (1.1) and Theorem~2,
pp.~582--583]{BB} to the constituent $\tau$. It is unitary
cuspidal, of rank at least two. Its symmetric square
converges absolutely on $\Re s>1$. Indeed at almost
every finite place all roots have modulus one, by finite
temperedness of $\pi$ in Theorem~\ref{thm:ray} and the
aggregate identity, so the logarithms are absolutely
summable by comparison with the Dedekind Euler product.

At the remaining finite places each local symmetric-square
series converges absolutely for $\Re s>2m(\tau,v)$ by
\cite[\S3, pp.~589--590, before (3.1)]{BB}, where $m(\tau,v)$
is the maximum absolute center, strictly below $1/2$.
Their normalization by an imaginary norm twist preserves
absolute convergence and the real centers. The exponents
at the complex place in the normalization of \cite{BB}
are the real parts of the centers, since the angular
characters are unitary. Thus their absolute values are
bounded by $1/2-1/(r(r+1)/2+1)$. Comparison with
$1/2-1/(2k)$ gives the assertion, using evenness of
the ranks of the constituents in the last case.
\end{proof}

\section{Orders in individual squares and further transfers}\label{sec:splitT6}

\sectionopening{In this section, we keep the hypotheses of
Proposition~\ref{prop:highzero18}: a complex place $v$ of exponent
$1/(2k)$, the odd power $D=X_{k+1}$ and its $k$ negative extreme
diagonal characters at $v$. In Subsection~\ref{sec:excess18} we
choose the twists so that the orders at $s_0$ of the completed
symmetric and exterior squares of $D$ split over the constituents of
$D$ (Proposition~\ref{prop:excess18}). In
Subsection~\ref{sec:diagonal18} we show that the constituents
carrying these characters have no unitary weak lift against several
partners (Proposition~\ref{prop:row18} and
Theorem~\ref{thm:inseparable18}). Section~\ref{sec:splitT6b} refines
both results.}

\subsection{Orders in the individual squares}\label{sec:excess18}

\sectionopening{In this subsection, we count the zeros of the
completed squares of the constituents of $D$. For this purpose the
twists of Proposition~\ref{prop:highzero18} are chosen so that the
local pair factors have no accidental poles away from $v$
(Lemma~\ref{lem:avoid18}). The orders at $s_0$ are then given by
\eqref{eq:excesssym18} and~\eqref{eq:excessext18}
(Proposition~\ref{prop:excess18}).}

\begin{lemma}\label{lem:avoid18}
In Theorem~\ref{thm:av} suppose $v$ is an infinite place
and at least one other infinite place exists. One may
prescribe finitely many values to be avoided by each
$t_w-t_v$ for $w\ne v$ at infinity, and finitely many
values to be avoided by
$\chi_{\mathfrak p}(\varpi_{\mathfrak p})
 (N\mathfrak p)^{\ii t_v}$
at finitely many excluded finite places $\mathfrak p$.
Here $\varpi_{\mathfrak p}$ is a local uniformizer.
The bound on $t_v$ need not change.
In fact we can impose the same kinds of restrictions simultaneously
with each infinite place as reference, retaining the original bound
at one designated place $v$. The distances to all forbidden values
can be bounded below by a positive constant independent of the
conductor. For finite phases use distance in $\C$.
\end{lemma}

\begin{proof}
\proofstep{The group $G$}Keep the residue character and all angular characters
chosen in the proof of Theorem~\ref{thm:av}. Write
$y(\alpha)=(\log|\alpha|_w)_{w\ne v,\ w\mid\infty}$.
We may add to the archimedean parameters away from $v$
any $\lambda$ in
\[
  G=\{\lambda:\lambda\cdot y(u)\in2\pi\mathbb Z
                     \quad(u\in\mathcal O_F^\times)\}.
\]
The projected unit logarithms form a discrete group with
a linearly independent basis, since projection is
invertible on the hyperplane of coordinate sum zero.
The argument in Proposition~\ref{prop:infty} shows that
$G$ spans the full coordinate space. Each coordinate
homomorphism therefore has infinite image.

\proofstep{Excluded finite places}For an excluded $\mathfrak p$ write
$\mathfrak p^h=(\alpha)$ with $h>0$. Indeed every
nonzero integral ideal admits a complementary ideal
from a fixed finite set by the box argument following
\eqref{eq:avblock}. Apply this to powers of $\mathfrak p$
and divide two equalities with the same complementary
ideal. Triviality on $\alpha$ determines
$\chi_{\mathfrak p}(\varpi_{\mathfrak p})^h$ independently
of the final choice of extension. Changing by $\lambda$
multiplies this value by
$\exp(-\ii\lambda\cdot y(\alpha))$.

This homomorphism on $G$ has infinite image. Otherwise
some $N>0$ would give $N\lambda\cdot y(\alpha)\in2\pi\mathbb Z$
for all $\lambda\in G$. By duality with the projected
unit basis this says $N y(\alpha)=y(u)$ for a unit $u$.
Indeed one may use arbitrary multiples of the dual vectors
of a complementary basis, and $2\pi$ times the dual vectors
of the unit basis. Thus $\alpha^N/u$ is an algebraic
integer of absolute value one at another embedding.
Its inverse is then also integral, since at that embedding
it is the complex conjugate. This contradicts
$(\alpha^N/u)=\mathfrak p^{hN}$.

\proofstep{Changing the reference place}
Adjoin the coordinate $\lambda_v=0$ to each element of $G$.
For any infinite place $u$, subtracting $\lambda_u$ from
every coordinate identifies this group with the corresponding
group having coordinate zero at $u$. Indeed the logarithms of a
unit sum to zero, and subtracting the new coordinate at $v$
inverts the map. In particular every difference
$\lambda_w-\lambda_u$ for $w\ne u$ has infinite image.
For the principal power $\mathfrak p^h=(\alpha)$ above the
change in the $h$-th power of the phase with reference $u$ is
\[
 \exp\left(-\ii\sum_{w\mid\infty}\lambda_w\log|\alpha|_w
                +\ii h\lambda_u\log N\mathfrak p\right)
 =
 \exp\left(-\ii\sum_{w\mid\infty}
                  (\lambda_w-\lambda_u)\log|\alpha|_w\right),
\]
since $|N_{F/\Q}\alpha|=(N\mathfrak p)^h$. This too has infinite
image by the preceding proof with reference $u$.

\proofstep{Choice of the twist}For each restriction choose one element of $G$ on which
the indicated homomorphism has infinite order. For the
finite places this is possible since $G$ is a sum of a real
vector space and a finitely generated group by the same
basis description. A nontrivial continuous exponential
on a real vector space has full circle image, and finitely
many roots of unity generate a finite group.

Take sums of these elements with independent coefficients
in $\{1,\ldots,B\}$, where $B$ exceeds the total number
of forbidden values. For a finite place exclude even
the $h$-th powers of the forbidden values in the
corresponding powered condition. To see uniform separation, take $B\ge2$.
With all but the coefficient for a given restriction fixed,
the $B$ candidate values are distinct translates of a fixed
arithmetic progression, or rotations of a fixed set of $B$
distinct points on the unit circle for the powered condition.
In either case the minimum distance between two candidates
is a fixed positive number. A disk of radius one third of
that distance about a forbidden value eliminates at most
one choice. For a forbidden unit phase $\xi$, use this disk
about $\xi^h$, then use $|z^h-\xi^h|\le h|z-\xi|$ for $|z|=1$.
Values off the circle are automatically separated. Thus each
restriction eliminates at most a fraction $1/B$ of the tuples,
and the finitely many positive distance bounds have a positive
minimum. Hence a
bounded choice works for every residue character, before
the final extension. The proof of~\eqref{eq:avblock}
took a supremum on a bounded box and is unchanged on
enlarging it by this fixed amount. All subsequent estimates
also allow this enlargement.
\end{proof}

\begin{proposition}\label{prop:excess18}
In Proposition~\ref{prop:highzero18} write
$D=\boxplus_i a_i\tau_i$ with distinct unitary cusps,
and let $s_0=1-1/k-\ii t_v$. For the twist
$\eta=\omega^{-1}\chi$ let $x_i,y_i$ be the respective
orders at $s_0$ of the completed symmetric and exterior
squares of $\tau_i$ twisted by $\eta$, and $z_{ij}$
the order of the completed pair
$\tau_i\times(\tau_j\otimes\eta)$ for $i<j$.
One can choose the characters there so that, with
\[
        R=k m_k+m_{k+1}-\binom{k+1}{2},
        \qquad E=(k+1)m_k-\binom{k}{2},
\]
one has
\begin{align}
 R&=\sum_i\left(\binom{a_i+1}{2}x_i+
             \binom{a_i}{2}y_i\right)
                      +\sum_{i<j}a_i a_j z_{ij},
                        \label{eq:excesssym18}\\
 E&=\sum_i\left(\binom{a_i}{2}x_i+
             \binom{a_i+1}{2}y_i\right)
                      +\sum_{i<j}a_i a_j z_{ij}.
                        \label{eq:excessext18}
\end{align}
In particular
\[
               \sum_{a_i=1} y_i\ \ge\ E-3R.
\]
If $m_k=m_{k+1}=k/2$, then $x_i=z_{ij}=0$ for all $i,j$,
$y_i=0$ for $a_i>1$, and $\sum_{a_i=1}y_i=k$.
\end{proposition}

\begin{proof}
\proofstep{Poles away from $v$}By Corollary~\ref{cor:evencomplex} there is a second
complex place. Apply Lemma~\ref{lem:avoid18} in choosing
the twists in Proposition~\ref{prop:highzero18}.
Use all pairs of constituents, including equal ones. Away from
$v$ at infinity each gamma pole at $s_0$ prescribes one
of finitely many differences $t_w-t_v$, since its
argument must be real. At the fixed bad finite places
each determinant pole requires one of finitely many
values in the lemma, by the determinant formula in
\S\ref{sec:one}, with $\omega^{-1}$ fixed. At the
conductor prime the tensor parameter before the $\chi$
twist is unramified and twisting kills all inertia
invariants. This pair factor is one.

\proofstep{Poles at $v$}At $v$ a gamma pole requires two centers $\mu,\mu'$ with
$\Re(\mu+\mu')\le-1+1/k$. The four crossings have
absolute real part $1/(2k)$ and all diagonal terms have
absolute real part at most $(k-1)/(2k)$.
Thus the two entries must both be among the $k$ negative
extreme diagonal copies. Each such pair contributes
one simple pole. If $d_i$ is their count in $\tau_i$,
then $\sum_i a_i d_i=k$.

\proofstep{The squares of one constituent}For the squares of one constituent the factors at $v$ therefore
contribute exactly $\binom{d_i+1}{2},\binom{d_i}{2}$
poles. There are no further poles in their omitted
local products. To see this, multiply the two completed
squares. By \cite[proof of Theorem~4.2, p.~82]{Gr} this
gives the completed pair with equal underlying constituents,
under the same hypotheses verified in
Proposition~\ref{prop:highzero18}. The equality also
holds for the good Euler products by direct decomposition.
Hence the two omitted products together have exactly
$d_i^2$ poles, counted with multiplicity at $s_0$.
Since the local factors have no zeros, the poles already
counted exhaust them. This use of the product avoids
any need to identify the individual factors at a bad
finite prime.

\proofstep{The orders of the squares of $D$}The whole symmetric square of $D$ thus contributes exactly
$\binom{k+1}{2}$ local poles and its exterior square
$\binom{k}{2}$. The standard partners have no local zeros
or poles there. Hence the orders of the two completed
squares of $D$ are $R,E$ by the same good-place
calculation as in Proposition~\ref{prop:highzero18}.
Each unordered pair of different copies of the same constituent
supplies $x_i+y_i$ to both orders, by the identity for equal
constituents again. Each individual copy contributes $x_i$
to the first and $y_i$ to the second. Counting all copies
gives~\eqref{eq:excesssym18} and~\eqref{eq:excessext18}.

\proofstep{The inequality}All orders on the right are nonnegative integers.
For $a\ge2$ one has $\binom{a+1}{2}\le3\binom a2$.
This proves the inequality by subtraction. In the
stated equality case $R=0$ and $E=k$, so each term
with positive coefficient in~\eqref{eq:excesssym18}
vanishes separately. Equation~\eqref{eq:excessext18}
gives the remaining sum.
\end{proof}

In particular the minimal orders $m_k=m_{k+1}=k/2$ at $k=12$ give
$\sum_{a_i=1}y_i=12$. This still permits $y_i=12$ for a single $i$.

\paragraph{Distinct zeros for one twist.}
Under the hypotheses of Proposition~\ref{prop:highzero18},
let $\mathcal V$ again be the set of complex places of exponent
$1/(2k)$. There is a constant $\rho>0$ and a choice of the family
in Theorem~\ref{thm:av} for which, apart from a proportion
$O(Q^{-\Delta^2/36})$ along the chosen sequence,
$\Delta=1/(k(2k-1))$, the function
$L_f(s,S_{2k}\otimes\chi)$ has zeros at
\[
          s_v=1-1/k-\ii t_v\qquad(v\in\mathcal V),
          \qquad |s_v-s_w|\ge\rho\quad(v\ne w).
\]
Each has order at least $k/2$. Moreover the same twist gives
\eqref{eq:excesssym18} and~\eqref{eq:excessext18} separately at
each $s_v$, using the orders there.

Indeed normalize $\pi$ at all these places as in the simultaneous
argument after Proposition~\ref{prop:highzero18}. Impose the
exclusions in the proof of Proposition~\ref{prop:excess18}
for each reference place in $\mathcal V$, also forbidding zero
for all the differences $t_w-t_v$ with $w\ne v$. The strengthened
Lemma~\ref{lem:avoid18} gives the separation and a fixed enlarged
box before we choose the compact segment in Theorem~\ref{thm:av}.
The exclusions depend only on the fixed local data and $k$.
Use that segment for all places with margin parameter $\Delta/3$.
The estimate applies unchanged because~\eqref{eq:avblock}
is uniform over this box and each residue character still supplies
one twist. The proof of the two order identities now applies at
every $s_v$. Thus the sum of the orders over these distinct
points is at least $k|\mathcal V|/2$, which is at least $k$
by Corollary~\ref{cor:evencomplex}.

\subsection{Constituents carrying an extreme diagonal}
\label{sec:diagonal18}

\sectionopening{In this subsection, we show that a constituent of $D$
carrying a negative extreme diagonal character has no unitary weak
lift against $\pi$, against itself, or against another such
constituent free of crossings (Proposition~\ref{prop:row18}). More
generally, a signed even match against $X_j^\vee$ cannot separate the
crossings from the negative extreme diagonals
(Theorem~\ref{thm:inseparable18}). The infinitesimal comparison
proved there is used throughout Section~\ref{sec:splitT6b}.}

We continue with the hypotheses of
Proposition~\ref{prop:highzero18}, writing $d_i$ as in
the proof of Proposition~\ref{prop:excess18}.
Thus $\sum a_i d_i=k$. A \emph{signed even match} means
an equality of multisets, in the free abelian group on
nonzero complex numbers at almost all finite places,
with a fixed integral linear combination of the lists
$S_{2j}$. Negative coefficients are allowed in this
definition. For any local construction below whose good
roots have the form $x^{2c}$ with bounded $|c|$, a
unitary weak lift implies a signed even match, by
Lemma~\ref{lem:evenroots} applied to each constituent.

\begin{proposition}\label{prop:row18}
Let $A=\tau_i$ with $d_i>0$. Neither $A\times\pi^\vee$
nor $A\times A^\vee$ has a unitary weak lift. The same
holds for $\tau_i\times\tau_j^\vee$ if $d_i d_j>0$ and
neither constituent contains the four crossings. In particular
there is no unitary weak lift of the trace-free
endomorphism representation of $A$.
\end{proposition}

\begin{proof}
\proofstep{Fixed traces}All the pairs in the statement have good roots of the
form $x^{2c}$, since the scalar $u$ cancels and the
remaining exponents are differences of odd integers.
We use the following observation about a fixed normalized
trace $P$ of an odd constituent. If a single inversion-invariant
Laurent polynomial records the normalized root multiset at
generic primes, with its coefficients counting multiplicities,
expand $P=\sum b_j' T_{2j+1}$. The coefficients are
integers by successive subtraction of the highest term.

The norm of the cusp and~\eqref{eq:sumean15} give
$\sum (b_j')^2=1$, so $P=T_n$ for an odd
$1\le n\le k+1$, using positivity of the leading
coefficient. Here generic means that $x^2$ avoids
bounded orders large enough to distinguish all the finitely
many exponents in the comparison. Proportions of prime powers
discarded in this way have mean zero as before.

\proofstep{Constituents free of crossings}First suppose the two constituents are free of crossings.
There is a local gamma pole of the pair at
$\beta=1-1/k$. Indeed the first constituent contains the negative
diagonal and the second the positive diagonal by unitarity.
Dualizing the second cancels the common imaginary part.
All infinitesimal parameters of the pair at $v$ are real
with absolute value at most $\beta$. A unitary weak lift
must be a sum of $S_{2j}$ by the preceding observation
on even roots. Their two infinitesimal lists at $v$
both have extremes $\pm j/k$ by the even-power
calculation. Hence $j\le k-1$ by
Proposition~\ref{prop:infty}. No standard local gamma
factor can have a pole at $\beta>1/2$. This extra pole
of the pair is impossible by Corollary~\ref{cor:strip},
since $\beta>1-2/(2k-1)$.

\proofstep{The self-pair with crossings}It remains to treat the self-pair for the constituent containing
the crossings. This constituent satisfies
$A^\vee\simeq A\otimes\omega^{-1}$ by
Corollary~\ref{cor:cross18}. Thus its normalized Laurent
polynomial $P$ at each generic prime is inversion
invariant. If the self-pair had a weak lift then $P^2$
would be fixed by its expansion into even characters.
Consequently $P$ itself is fixed, since only the positive
leading sign is possible. Hence $P=T_n$ as above.

The lift thus has constituents $S_0,S_2,\ldots,S_{2n}$
once each, by uniqueness of expansion of $T_n^2$.
Subtract $\ii T$ from each infinitesimal entry of
$A$ at $v$, and multiply by $2k$. In either list write
$P_v(X)$ for the Laurent polynomial whose exponents are
these integers. Since $A^\vee$ is the indicated twist,
Proposition~\ref{prop:infty} gives $P_v(X)^2=T_n(X)^2$,
using the even infinitesimal lists again. Thus both
$P_v$ are $T_n$. A crossing requires $n=k+1$. But then
both occurrences of index $-(k-1)$, one in each list,
are consumed by the crossings. This contradicts $d_i>0$.

\proofstep{The pair with $\pi$}Finally suppose $A\times\pi^\vee$ has a unitary weak lift.
Its fixed even polynomial is $P(X)(X+X^{-1})$ at generic
primes. Cancellation gives a fixed inversion-invariant
$P=T_n$. It follows that $A^\vee\simeq A\otimes\omega^{-1}$,
since the two cusps have identical good traces at generic
primes and thus inner product one. Here the traces have
bounded absolute value by finite temperedness and membership
in the aggregate.

We check all remaining good primes as well. At each,
the normalized multiset of $A$ is invariant under
inversion. Write the difference from the multiset of
$T_n$ as coefficients $c_j$ at $xz^j$, $z=x^2$,
with indices modulo the order of $z$ or in $\mathbb Z$
for infinite order. Inversion gives $c_j=c_{-1-j}$.
The given product equality, using the fixed expansion
of $T_n(X)(X+X^{-1})$, gives $c_j+c_{j-1}=0$ at each
$z^j$. Thus $c_0=c_{-1}=-c_0$ and every coefficient
vanishes, including at even orders.

It follows that $S_0\boxplus S_2\boxplus\cdots\boxplus S_{2n}$
is a unitary weak lift of $A\times A^\vee$, already
excluded. A lift of the trace-free endomorphisms would
give the same contradiction by adjoining the trivial
character.
\end{proof}

The last cancellation in this proof would be invalid
for general multisets. When $z$ has even order, the
nonzero alternating sequence solves the product equation
alone. Inversion is essential to the argument.

\begin{theorem}\label{thm:inseparable18}
Let $B$ be any sublist of $D$, counting copies separately,
and $j$ any available odd index. If $B\times X_j^\vee$
has a signed even match, then the four crossings and all
$k$ negative extreme diagonal characters lie together in
$B$ or together in $D-B$. In particular no constituent containing
even one of these characters has a unitary weak lift
against $X_j^\vee$. This holds also for $j=k+1$, although
$D\times D^\vee$ itself has a unitary weak lift.
\end{theorem}

\begin{proof}
\proofstep{The polynomial of $B$}At generic primes the fixed Laurent polynomial of the
match is the normalized polynomial $P$ of $B$ times
$(X+X^{-1})^j$. Hence $P$ is fixed and invariant under
inversion. We can impose the match on every power of
the good roots, since it is a multiset equality. First
$B^\vee\simeq B\otimes\omega^{-1}$ by the norm of their
difference, computed at generic primes as in
Proposition~\ref{prop:row18}. Consequently the normalized
roots of $B$ are inversion invariant at every good
prime. For each exponent $l\ge1$ their $l$-th power
sum equals $P(x^l)$ by cancellation unless $x^l=\pm\ii$.
In this case each pair of reciprocal odd powers at
$x^l$ sums to zero, and both sides vanish by inversion.
More explicitly no self-inverse root can occur after
powering, since all roots then belong to $\{\ii,-\ii\}$.
The power sums determine the multiset, for example
by the expansion of the logarithm of its reciprocal
Euler polynomial. Thus $P$ describes the list at
all common good places.

\proofstep{The sublist without the top term}The polynomial of $D$ has just one term $X^{k+1}$.
Exactly one of $B,D-B$ lacks this term. Denote it by $C$
and its fixed polynomial by $Q$, of degree at most $k-1$.
If $C$ is empty there is nothing to show. The good pairs
$C\times C^\vee$ have the signed even match obtained by
expanding $Q^2$ into $T_{2a}$, $a\le k-1$. Thus they
cannot include a negative extreme diagonal. Indeed such
a diagonal and its contragredient positive partner would
give a local pole at $\beta=1-1/k$ before twisting.

Twist this comparison on one side of each pair by $\chi$
as in Proposition~\ref{prop:highzero18}. The pole translates
to $s_0$, the product of all completed pairs is holomorphic
there, and all omitted local factors have no zeros. Hence
the common partial product would have to vanish.
Every standard factor of the signed match is regular and
nonzero there by the simultaneous choice of twist in ranks
at most $2k-1$, giving a contradiction.

No positivity
of the coefficients of $Q^2$ in the even basis is needed.

\proofstep{The infinitesimal comparison}We justify the infinitesimal comparison for this signed
identity as well. Move the negative standard factors
to the pair side. After any common unitary twist the
quotient of completed products equals the quotient at
the finitely many omitted places. By the functional
equations and Lemma~\ref{lem:boundary} it has no divisor
in $\Re s<0$, since all the dual products are regular
and nonzero on $\Re s>1$.

As in Lemma~\ref{lem:avoid18}, take the twisting character
of prime conductor outside the fixed bad set. At that
prime both pair and standard local factors become one.
At the fixed bad places the real parts of the poles of
all the local factors have a common lower bound independent
of this twist, since it is unramified there. Prescribe a
sufficiently large positive, then negative, angular weight
at $v$ so that all poles there lie below this bound and
in $\Re s<0$.

Separate the imaginary parts from those
at the other infinite places by Lemma~\ref{lem:avoid18},
with an empty collection of nonvanishing tests.
Corollary~\ref{cor:evencomplex} supplies the required second
infinite place. The gamma divisors at $v$ must now agree. Subtracting a
translate of the divisor by $-1$ extracts the initial
poles of the complex gamma factors. Removing the common
translations as in Proposition~\ref{prop:infty} gives
equality of each infinitesimal list with its signed
standard counterpart.

\proofstep{Conclusion}In either list the right side thus has all real parts
at most $(k-1)/k$, since $a\le k-1$. A crossing in $C$
would place all four there, hence give a real part
$(k+1)/k$ in the pair with its dual. This contradiction
proves the assertion for sublists.

For a single constituent the norm calculation of
Proposition~\ref{prop:row18} gives $P=T_n$ and rank
$n+1\le k+2$. Containing all four crossings and the
$k$ negative diagonals would require rank $\ge2k+4$, by unitarity. Finally $D\times D^\vee$ matches
$X_{2k+2}$ by the aggregate hypothesis.
\end{proof}

\section{Signed matches and extreme diagonals}\label{sec:splitT6b}

\sectionopening{In this section, we keep the hypotheses of
Proposition~\ref{prop:highzero18} and test the constituents of $D$
carrying negative extreme diagonals against signed even matches.
Subsection~\ref{sec:c04-partner} treats the pairs with the
constituent containing the crossings (Theorem~\ref{thm:partner}), and
Subsection~\ref{sec:matchsquare} the twisted squares of a single
constituent (Theorem~\ref{thm:eachsquare}). In
Subsection~\ref{sec:eight18} a constituent of rank eight is shown to
carry at most two such characters (Lemma~\ref{lem:eight18}). For a
place of exponent $1/24$, Subsections~\ref{sec:c04-tail}
to~\ref{sec:nopartner} use the thirteenth power: they restrict the
residual list (Corollary~\ref{cor:tail18}) and the fixed constituents
(Proposition~\ref{prop:bsix18}), and exclude every signed even match
between two constituents carrying negative extreme diagonals
(Theorem~\ref{thm:nopartner}). Subsection~\ref{sec:triple18} reduces
the exponent $1/24$ to two triple products
(Theorem~\ref{thm:triple18}), and Subsection~\ref{sec:c04-doubling}
deduces temperedness from a wider range of nonvanishing of twists
(Proposition~\ref{prop:doubling15} and
Corollary~\ref{cor:doublingfree}).}

\subsection{Pairs with the constituent containing the crossings}
\label{sec:c04-partner}

\sectionopening{In this subsection, we show that at most one
constituent $B\ne C$ carrying a negative extreme diagonal has a signed
even match against the constituent $C$ containing the crossings, and
we compute its order of vanishing at $s_0$
(Theorem~\ref{thm:partner}). The proof uses the infinitesimal
comparison of Theorem~\ref{thm:inseparable18} and a trigonometric
estimate (Lemma~\ref{lem:trigpartner}). Proposition~\ref{prop:signed18}
refines the inequality of Proposition~\ref{prop:excess18}.}

Write $C$ for the unique constituent of $D$ containing the
crossings, and $d_C$ for its number of negative
extreme diagonals as before. For a constituent $B\ne C$ write
$e_B$ for the number of its diagonal characters of
index $-(k-3)$ at $v$. Use the multiplicity $a_B$
in $D$ even when discussing a single copy.

\begin{theorem}\label{thm:partner}
Under the hypotheses of Proposition~\ref{prop:highzero18}
there is at most one constituent $B\ne C$ with $d_B>0$
for which $C\times B^\vee$ has a signed even match.
Any such constituent satisfies
\[
 B^\vee\simeq B\otimes\omega^{-1},\qquad
                d_B=1,\qquad d_C+e_B\le2.
\]
For the simultaneous choices of twists in
Proposition~\ref{prop:excess18}, with the omitted set
enlarged for the matches, one has
\begin{equation}\label{eq:partner}
         z_{CB}=m_k-d_C,\qquad
            \min(R,E)\ge a_B(m_k-d_C).
\end{equation}
In particular there is no such pair when
$m_k=m_{k+1}=k/2$.
\end{theorem}

We prove a small trigonometric estimate to distinguish
one possible partner from two. Write $\mathbb E$ for
normalized integration on the circle and $\|f\|_1$
for $\mathbb E|f|$.

\begin{lemma}\label{lem:trigpartner}
Let $n$ be odd and
\[
 F(\theta)=\cos(n\theta)+G(\theta),\qquad
 G(\theta)=\sum_{\substack{0<j<n\\ j\ {\rm odd}}}
                    a_j\cos(j\theta),\qquad
     a_j\in\tfrac12\mathbb Z,\quad \sum_j a_j=-1 .
\]
Then $\|F\|_1>1/\sqrt 2$.
\end{lemma}

\begin{proof}
Put $A=\sum|a_j|$, $V=\mathbb E G^2=\sum a_j^2/2$.
Then $A$ is a positive integer, since it is
$1+2\sum_{a_j>0}a_j$, and $V\ge A/4$.
Write $P=\cos(n\theta)$.

\proofstep{The case $A\ge2$}First let $A\ge2$. At the points
$\theta_l=(l+1/2)\pi/n$, $0\le l<2n$, put
\[
 s_l=(-1)^l,\qquad g_l=s_lG(\theta_l),\qquad
             d_l=s_lG'(\theta_l)/n.
\]
Use brackets for the average over $l$. By the finite
geometric sum $[g^2]=V$. Also $[g^2d]$ equals $-1/3$
times the cosine coefficient of frequency $n$ in
$G^3$. Indeed sample $s_l(G^3)'(\theta_l)/(3n)$,
use $s_l=\sin(n\theta_l)$ and note that the frequencies
in $G^3$ are strictly below $3n$.

To bound that
coefficient let $b_p$ be the absolute value of the
coefficient of $\exp(\ii p\theta)$ in $G$, extended by
zero. Thus $\sum b_p=A$, $\sum b_p^2=V$ and $b_p=b_{-p}$.
The absolute cosine coefficient is at most
\[
  2\sum_{p+q+r=n} b_p b_q b_r
       \le 2\sum_{p+q>0}b_p b_q^2\le AV.
\]
Here $2b_qb_r\le b_q^2+b_r^2$, and both $p+q$ and
$p+r$ are positive on the original support. The last
inequality pairs $(p,q)$ with $(-p,-q)$.

The sign of $P$ has pairing $2/\pi$ with $F$, by
orthogonality to all frequencies below $n$. Move
its $l$-th jump to $\theta_l+t g_l/n$, where
$t=4/(5A)$. The displacements have size at most
$4/(5n)$, so the intervals of change are disjoint.
The modified sign has absolute value one. Since the
sign immediately to the left of the old jump was
$s_l$, the improvement, computed with oriented integrals, gives
\begin{align*}
 \pi\|F\|_1-2
  &\ge 2\left[\int_0^{t g_l}
       \big(-\sin u+s_lG(\theta_l+u/n)\big)\dd u\right]\\
  &\ge (2t-t^2)V+t^2[g^2 d]-At^3[|g|^3]/3\\
  &\ge V(2t-t^2-At^2/3-A^2t^3/3)\ \ge\ 28/125 .
\end{align*}

We used $\cos u-1\ge-u^2/2$,
$\|G''\|_\infty\le n^2 A$, $|g|\le A$ and
$V\ge A/4$. The last bound gives the required strict
inequality since $2+28/125>\pi/\sqrt2$
(for instance $\pi<22/7$, as follows by integrating
$x^4(1-x)^4/(1+x^2)$ from zero to one).

\proofstep{The case $A=1$}Suppose next that $A=1$. Then $H=-G$ has nonnegative
cosine coefficients and $\|H\|_\infty\le1$. Put
$I(t)=\mathbb E|P-tH|$. For real $|t|<1$ the signs
at the $2n$ successive extrema of $P$ alternate.
Thus $P-tH$ has exactly $2n$ simple zeros, since after
multiplication by $\exp(\ii n\theta)$ it is a polynomial
of degree $2n$ in $\exp(\ii\theta)$. The roots depend
real analytically on $t$ locally, as seen by integrating
$z$ times the logarithmic derivative of that polynomial
around a small circle isolating each root. Integrating
with the prescribed signs between successive roots
proves real analyticity of $I$ on $(-1,1)$.

\proofstep{The Taylor coefficients}For $r\ge2$, expand $H^r=\sum_j c_j\cos(j\theta)$
including the constant, and put
$D_j(\cos\theta)=\cos(j\theta)$. We claim that
\begin{equation}\label{eq:taylorpartner}
 [t^r]I(t)=\frac{2}{\pi r(r-1)}
      [x^{r-2}]\frac{\sum_{l\ge0}c_{ln}D_l(x)}
                           {\sqrt{1-x^2}}.
\end{equation}
To verify the identity, change coordinates to $x=P$
near each zero of $P$ and use $h(x)$ for $H$ on
the corresponding inverse branch. The positive density
of normalized measure on one branch is
$J(x)=1/(2\pi n\sqrt{1-x^2})$.
On that branch the contribution to $I'(t)-I'(0)$
for small $t$ is
\[
             2\int_0^{\alpha(t)} h(x)J(x)\dd x,\qquad
                 \alpha(t)=t h(\alpha(t)).
\]

Indeed differentiating each signed integral gives no
endpoint term at a zero, and only this interval changes
sign. For an analytic primitive $U$ of $hJ$ the
coefficient of $t^m$, $m\ge1$, in $U(\alpha(t))$ is
\[
           \frac1m[x^{m-1}]U'(x)h(x)^m.
\]
For clarity, integrate $U$ against the logarithmic
derivative of $z-th(z)$ on a small circle around zero,
dividing by $2\pi\ii$. For small $t$ the only enclosed
zero is $\alpha(t)$ by constancy of the integral of
the logarithmic derivative. Expand
$\log(1-th(z)/z)$ there in $t$ and integrate its
derivative by parts. This gives the displayed coefficient.
Taking $m=r-1$ and averaging $H^r$ over the $2n$
branches of $P=x$ leaves just
$\sum_l c_{ln}D_l(x)$ by the geometric sum.
This proves~\eqref{eq:taylorpartner}.

\proofstep{Positivity of the coefficients}All its terms are nonnegative. In fact $c_j\ge0$
by multiplication of cosines, and a nonzero $c_{ln}$
requires $l<r$ and $l\equiv r\bmod 2$ since $n$
and the frequencies of $H$ are odd. Thus $l\le r-2$.
For $y=D_l(x)/\sqrt{1-x^2}=\sum y_m x^m$ one has
\[
          (m+2)(m+1)y_{m+2}=((m+1)^2-l^2)y_m,
\]
by twice differentiating the cosine expression.
For even $l$ start with $y_0=(-1)^{l/2}$ and for
odd $l$ with $y_1=l(-1)^{(l-1)/2}$. In the respective
parities all coefficients from $m=l$ onward are
positive by this recurrence.

\proofstep{Conclusion}Now $I(0)=2/\pi$ and $I'(0)=0$ by orthogonality.
The Taylor series has radius at least one. Otherwise,
at its positive endpoint $R<1$ each derivative at
$R$ would equal the corresponding sum there, by
monotone convergence from the left and analyticity
at $R$. For small $\delta>0$ the convergent Taylor
series about $R$ at $R+\delta$ could then be rearranged
by nonnegativity to sum the original series there,
a contradiction. The term of order two in
\eqref{eq:taylorpartner} is $V/\pi$. Passing to the
limit as $t$ increases to one gives
$I(1)\ge (2+V)/\pi\ge 9/(4\pi)>1/\sqrt2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:partner}]
\proofstep{Duality of $B$}Write the signed match as
\[
       H(z)=\sum_{j\ge0} c_j T_{2j}(x),\qquad z=x^2.
\]
The coefficients are integers and almost all zero.
At a generic prime the normalized Laurent polynomials
of $C$ and $B$ have only odd powers of $x$. The
polynomial of $C$ is invariant under inversion by
Corollary~\ref{cor:cross18}. Its product with the
inverse-variable polynomial of $B$ is $H(x^2)$ as a
Laurent polynomial, since bounded exponents are
separated at generic primes. Cancellation shows that
the polynomial of $B$ is invariant under inversion as
well. Thus $B^\vee\simeq B\otimes\omega^{-1}$ by
the norm argument of Proposition~\ref{prop:row18}.
This uses only the bounded traces at good prime
powers, since the nongeneric powers have mean zero.
In particular $H(-1)=0$ since each reciprocal pair
of odd powers cancels at $x=\ii$.

\proofstep{The top coefficients}The signed infinitesimal comparison proved in
Theorem~\ref{thm:inseparable18} applies to this pair.
In either list for $C$ the top index $k+1$ occurs
once, and the next index $k-1$ occurs $1+d_C$ times.
The extra one is from the crossings. In $B^\vee$ the
top index is $k-1$ with multiplicity $d_B$ and the
next has multiplicity $e_B$. Here indices are in
units $1/(2k)$ after removing the common imaginary
parts, which cancel in the pair. Comparing successively
the two highest coefficients gives
\[
    c_j=0\ (j>k),\qquad c_k=d_B,\qquad
          c_{k-1}=(1+d_C)d_B+e_B-c_k=d_Cd_B+e_B .
\]

\proofstep{The function $K_B$}For $z=\exp(\ii\theta)$ put
$K_B(\theta)=(1-\cos\theta)H(z)$. We have
\begin{equation}\label{eq:littlepartner}
   K_B=c_0+\sum_{j=1}^{k+1}(c_j-c_{j-1})\cos(j\theta),
   \qquad c_0=0.
\end{equation}
Indeed $T_{2j}=\sum_{|l|\le j}z^l$ gives the
expansion and~\eqref{eq:sumean15} gives the mean
$c_0$ of the matched pair. It vanishes by orthogonality
of the distinct cusps. For any finite family of
distinct matching constituents and real $b_B$ we have
\begin{equation}\label{eq:besselpartner}
     \Big\|\sum b_B K_B\Big\|_1
                          \le \Big(\sum b_B^2\Big)^{1/2}.
\end{equation}
To see this, the left side is the mean of
$|\sum b_B H_B|$, with a subscript now indicating
the constituent, by~\eqref{eq:sumean15}. That formula extends
to the absolute value by uniform approximation on
the compact range of the sum. For example approximate
$|t|$ for $|t|\le M$, $M>0$, by the binomial series
for $M\sqrt{1-(1-t^2/M^2)}$. Its nonconstant
coefficients in powers of $1-t^2/M^2$ have one
sign and their absolute sum is $M$ by taking the
limit at one. Thus convergence is uniform.

For this approximation we may restrict to $|x|=1$.
Indeed Lemma~\ref{lem:nullN} permits discarding the other
prime powers for each fixed Laurent polynomial and its absolute
value, choosing the exponent bound separately before each mean.
Only after taking these means do we pass to the uniform limit
on the circle. The absolute value in
the mean is that of the trace of $C$ times the conjugate
of the corresponding linear combination of traces of the
$B$. Thus Cauchy--Schwarz and cusp orthogonality give
\eqref{eq:besselpartner}.

\proofstep{Integrality and uniqueness of the partner}In particular $\|K_B\|_1\le1$. For $j>0$ the cosine
coefficient $2\mathbb E(K_B(\theta)\cos(j\theta))$ has
absolute value $<2$, since $K_B\ne0$ and $|\cos(j\theta)|<1$
almost everywhere. Integrality at $k+1$ and $k$ in
\eqref{eq:littlepartner} gives $d_B=1$ and
$d_C+e_B\le2$. Suppose now there are two distinct
partners. Put $U=-(K_{B_1}+K_{B_2})/2$. Its odd
frequency part
\[
             F(\theta)=\tfrac12(U(\theta)-U(\theta+\pi))
\]
has norm at most $\|U\|_1\le1/\sqrt2$ by
\eqref{eq:besselpartner}. Yet it has leading term
$\cos((k+1)\theta)$ and lower coefficients in
$\tfrac12\mathbb Z$. It vanishes at zero since
$K_B(0)=K_B(\pi)=0$ for each partner. This contradicts
Lemma~\ref{lem:trigpartner}.

\proofstep{The order identity}Finally compare the good products after twisting by
$\chi$ as in Proposition~\ref{prop:excess18}. The
partial pair has order $c_k m_k=m_k$ at $s_0$ since
all lower terms were made nonzero, and every omitted
standard factor is regular and nonzero there.
Use $B^\vee=B\otimes\omega^{-1}$. The omitted pair
factors supply exactly $d_Cd_B=d_C$ poles by the same
argument as in that proposition, since the finitely
many extra omitted places can be included before
choosing $\chi$. This proves the order identity for
the completed pair. As $a_C=1$, its contribution to
both~\eqref{eq:excesssym18} and~\eqref{eq:excessext18}
is $a_B(m_k-d_C)$. All other contributions are
nonnegative. If $m_k=m_{k+1}=k/2$ then
$R=0$ whereas $m_k-d_C\ge k/2-2>0$, which is
impossible.
\end{proof}

\begin{proposition}\label{prop:signed18}
In Proposition~\ref{prop:excess18} let $I$ be the set of $i$
with $a_i=1$ for which $(\wedge^2\tau_i)\otimes\omega^{-1}$
has no signed even match. Then
\[
            \sum_{i\in I}y_i\ \ge\ E-3R-m_k .
\]
In particular $\sum_{i\in I}y_i\ge k/2$ if $m_k=m_{k+1}=k/2$.
\end{proposition}

\begin{proof}
For any constituent with such a match, the exterior polynomial
at generic primes is a fixed integral combination
$\sum c_j T_{2j}$. The coefficient of degree $2k+2$
is zero since $x^{k+1}$ occurs only once in the entire
aggregate. Hence $c_j=0$ for $j>k$. A nonzero $c_k$
requires both $x^{k+1}$ and $x^{k-1}$ in that constituent,
at every generic prime.

In the latter case the normalized trace polynomial is
fixed. Indeed for two possible choices $P,Q$ equality
of the exterior polynomials gives
\[
         (P-Q)(P+Q)=(P-Q)(X^2).
\]
If $P-Q\ne0$, comparison of highest degrees gives
$\deg(P-Q)=\deg(P+Q)=k+1$, impossible since the
leading terms agree. The coefficient at degree $-2k$
is also nonzero by symmetry of the match. Hence $P$
has the term $X^{-(k+1)}$ once. Applying the same
argument to $P(X^{-1})$ yields inversion invariance,
and the norm calculation in Proposition~\ref{prop:row18}
now gives $P=T_{k+1}$. Thus $c_k=1$ and at most one
such constituent can occur.

Enlarge the excluded set in the choice of twists to
cover all finitely many such matches. At $s_0$ the order
of the partial exterior product of each matching constituent
is $c_k m_k$ by comparison with the signed standard
product, since the lower terms are nonzero and the
omitted standard factors are regular and nonzero.
Hence $y_i\le c_km_k$ by absence of local zeros. As
$c_k=1$ for at most one such constituent, at most $m_k$
is lost from the inequality of
Proposition~\ref{prop:excess18}.
\end{proof}

\subsection{Signed matches for an individual square}
\label{sec:matchsquare}

\sectionopening{In this subsection, we test the twisted symmetric and
exterior squares of a single constituent $A$ of $D$.
Lemma~\ref{lem:infsquare} transfers a signed even match of either
square to the two infinitesimal lists at $v$, and
Theorem~\ref{thm:eachsquare} shows that such a match forces the
normalized lists of $A$ to be $T_n$. If $A$ carries a negative extreme
diagonal, the symmetric square has no such match, and for $k=12$
neither square has one, by Proposition~\ref{prop:bsix18} of
Subsection~\ref{sec:extreme18}.}

It matters here that the exterior square forgets the
two individual entries of a reciprocal pair. Even in
larger ranks recovering entries from pairwise products
requires an argument.

\begin{lemma}\label{lem:infsquare}
Under the hypotheses of Proposition~\ref{prop:highzero18}
let $A$ be a constituent of $D$. For $\delta=1$ take the
symmetric square of $A$, and for $\delta=-1$ its exterior
square. Twist the square once by $\omega^{-1}$. If
it has a signed even match with polynomial
$H=\sum_j c_jT_{2j}$, then
\begin{equation}\label{eq:infmatch}
                H(X)=\frac{P(X)^2+\delta P(X^2)}{2}
\end{equation}
for the centered index polynomial $P$ of either
infinitesimal list of $A$ at $v$.
\end{lemma}

\begin{proof}
\proofstep{The functional equations}We specify the analytic ingredient because the hypothesis
is only an almost-everywhere identity. For a cusp on
$\GL_r$ and a Hecke character $\xi$ we use the partial
functional equation of the square twisted by $\xi$.
The omitted finite gamma factors are rational in
$q_w^{-s}$. At infinity they are the ratios of the
dual factor at $1-s$ to the original factor at $s$
of the indicated Weil parameter, times nonvanishing
epsilon factors. These statements are
\cite[\S2.4, pp.~13--14, (FE$'$), $(\Gamma\mathrm F)$
and (CL), Remark~3.7, p.~21, Theorem~5.1(1)--(2)
and the start of \S5.1, pp.~27--28]{FL15}.

In that notation take $E=F$ and the cuspidal pair
on $\GL_r\times\GL_1$. The representation used there
is the square tensored by the standard character on
the second factor, so the twist occurs once. As in
their \S2.1, p.~3, one may first normalize on the
split center. Removing imaginary norm powers
$\nu^{\ii a},\nu^{\ii b}$ from the two entries
amounts to evaluating the normalized equation at
$s+\ii(2a+b)$, with the opposite translation for
the dual. All characters here are unitary.

Apply this equation with $\xi=\omega^{-1}\chi$
and the signed standard equations with twist $\chi$.
Here $\chi$ is any unitary Hecke character and the
omitted set contains all exceptional places for the
matches, all ramification including the places
ramified over $\Q$, and the infinite places.
The partial products coincide by the multiset match
in a right half-plane and hence meromorphically.
The same is true for the duals by inverting the
roots. Dividing the equations leaves equality of the
two products of omitted gamma factors, up to an
exponential with no divisor.

\proofstep{The finite places}Group the finite quotients by rational prime $p$.
Each is rational in $p^{-s}$. A zero or pole from
a nonzero finite argument repeats on an infinite
vertical progression. For two distinct primes two
such progressions intersect in at most one point,
since $\log p/\log p'$ is irrational by unique
factorization. The archimedean divisors are contained
in finitely many horizontal lines. There are only
finitely many progressions for each prime, so no
finite quotient grouped in this way has a divisor.
This step requires no identification of the
individual ramified local parameters.

\proofstep{The place $v$}Use the character construction of
Proposition~\ref{prop:infty}, prescribing a sufficiently
large positive or negative angular weight at $v$ and
separating the horizontal lines of the gamma divisors
there from those at all other infinite places. Indeed
both the original and the reflected lines translate
by the same negative imaginary displacement for a
given place. At $v$ both the original and dual gamma
shifts have positive real part after the angular
twist. On $\Re s<0$ the reflected factors then have
no divisor. The original factors at $v$ therefore have
equal signed divisors. Subtracting the translate by
$-1$ recovers the initial poles of the complex gamma
factors, with signs and multiplicities. Removing the
common scalar twist and half the absolute angular
weight recovers the two separate infinitesimal lists
as in Proposition~\ref{prop:infty}.

\proofstep{The two sides}On the square side the common $\ii T$ of the entries
of $A$ disappears by $\omega^{-1}$ after addition.
In units of $1/(2k)$ we are taking unordered sums of
indices, allowing repetition of the same occurrence
precisely for $\delta=1$. On the standard side the
indices for $S_{2j}$ are $2j,2j-2,\ldots,-2j$ by the
even-power comparison. This is \eqref{eq:infmatch}.
\end{proof}

\begin{theorem}\label{thm:eachsquare}
With the hypotheses of Lemma~\ref{lem:infsquare}, if
either square has a signed even match, there is an
odd $n$, $1\le n\le k+1$, such that both centered
infinitesimal lists at $v$ and the normalized list at
every generic prime of $A$ are $T_n$. The constituent $A$ is fixed
by the involution and occurs with multiplicity
\begin{equation}\label{eq:sqmult}
       \binom{k+1}{(k+1-n)/2}-\binom{k+1}{(k-1-n)/2},
\end{equation}
where a negative lower index gives zero.

If $d_A>0$ the symmetric square twisted by $\omega^{-1}$
has no signed even match. An exterior match with that
twist would force a constituent free of crossings with $n=k-1$,
$d_A=1$ and multiplicity $k$. It would carry all
$k$ negative extreme diagonals through its copies.
For $k=12$ this too is impossible. In particular at
$k=12$ neither twisted square of such a constituent has a
unitary weak lift.
\end{theorem}

\begin{proof}
\proofstep{The two polynomials}Write $P$ for a centered infinitesimal list as in the
lemma. It is invariant under inversion. Indeed a
diagonal index comes with its opposite by unitarity,
and the four crossings, if present, occur in one constituent
by Corollary~\ref{cor:cross18}. Their indices in
either list are $\pm(k+1),\pm(k-1)$. At a generic
prime write $Q$ for the normalized Laurent polynomial
of $A$. The signed match gives
\[
                 2H=Q(X)^2+\delta Q(X^2).
\]
Here the bound on the orders excluded from genericity
can be increased to distinguish all exponents of
the finitely many polynomials involved. The two
polynomials $P,Q$ have nonnegative integral
coefficients, only odd exponents and the same value
$r$ at one. The test at the infinite place in the
lemma supplies \eqref{eq:infmatch} even though the
definition of the match places no condition there.

\proofstep{The symmetric square}For $\delta=1$ we have
\[
              (P-Q)(P+Q)=-(P-Q)(X^2).
\]
If $P-Q$ is nonzero, comparison of leading coefficients
gives leading coefficient $-1$ for $P+Q$, which is
impossible. Thus $Q=P$. It follows that $A$ is fixed
by the involution, by cusp orthogonality as in
Proposition~\ref{prop:row18}, and the same norm
calculation there gives $P=T_n$.

\proofstep{The exterior square}For $\delta=-1$ rank two is already covered by
Lemma~\ref{lem:x9low}, since $A$ is then $\pi$.
Take $r\ge4$. The logarithmic mean $\mathcal L(H)$
is one or zero, and is zero if $A$ is not fixed by
the involution. Indeed $r$ is even, and the argument
for \eqref{eq:types13} applies to this constituent with
twist $\omega^{-1}$. More explicitly, the mean of
the square of its normalized trace is one or zero
according as it is fixed or not, by orthogonality.
The mean of the trace on the squared entries is then
$\pm1$ or zero, respectively, by \eqref{eq:types13}.
Take half the difference. These means use the
aggregate identity at good prime powers as in that
argument, without requiring any stabilization of $Q$.

For a symmetric polynomial
$U=\sum_{j>0,\ j\ \mathrm{odd}}u_j(X^j+X^{-j})$
with nonnegative integral coefficients put
$H_U=(U^2-U(X^2))/2$. Equation~\eqref{eq:sumean15}
gives
\[
        2\mathcal L(H_U)
            =\sum_{j>0,\ j\ \mathrm{odd}}
                   (u_j-u_{j+2})^2+u_1 .
\]
Indeed $U$ expands in the orthonormal $T_j$ with
coefficients $u_j-u_{j+2}$, and the mean of
$U(X^2)$ is $-u_1$.

Apply this to $P$. Since
$P\ne0$, it forces $\mathcal L(H)=1$, so the cusp
is fixed and $Q$ also is inversion invariant at
each generic prime. The displayed identity now
applies separately to $Q$, with the mean on the
left still that of the very same fixed polynomial
$H$. In particular, in this application one holds
the coefficients of a single possible $Q$ fixed
while evaluating the linear functional.

For both $P$ and $Q$ the positive coefficients must
be one on a single nonempty interval of odd indices
and zero elsewhere. If $u_1=0$ there can only be
one rise and one fall, each by one. If $u_1>0$
there must be at least $u_1$ units of downward
change, so $u_1=1$ and there is just one fall.
Since $r\ge4$, the interval has at least two
members. With highest index $J$ its exterior
polynomial has highest index $2J-2$. Thus $H$ fixes
$J$ and $r$ fixes the length of the interval. This
proves $Q=P$ without any exceptional ranks.
The same cusp norm calculation as before gives
$P=T_n$.

\proofstep{The multiplicity}In both cases the multiplicity is the inner
product of this cusp with $D$, computed by
\eqref{eq:sumean15}. The coefficient of $T_n$
in $(X+X^{-1})^{k+1}$ is
\eqref{eq:sqmult} by subtraction of two consecutive
coefficients. All these norm and multiplicity
calculations ignore only the exceptional sets
allowed in Proposition~\ref{prop:row18}.

\proofstep{Constituents with a negative extreme diagonal}If $d_A>0$, then $n\ge k-1$. For $n=k+1$ a
crossing is required and the crossings exhaust
the unique occurrence of $-(k-1)$ in either list.
Thus $n=k-1$, with the stated multiplicity and
one negative extreme diagonal in each copy.

For the symmetric square the polynomial in
\eqref{eq:infmatch} now has highest exponent
$2k-2$, so only $S_{2j}$ with $j\le k-1$ can
occur. Choose $\chi$ as in
Proposition~\ref{prop:highzero18}, excluding the
finitely many extra exceptional places of the
match. The signed partial standard product after
twisting by $\chi$ is regular and nonzero at
$s_0=1-1/k-\ii t_v$. The completed symmetric
square twisted by $\omega^{-1}\chi$ is entire
by the same conductor and duality check as in
that proposition. But the negative extreme
diagonal paired with itself gives a gamma pole
at $s_0$, and the other removed factors have no
zeros. Thus the partial product must vanish there,
a contradiction.

For the exterior square at $k=12$ the forced
$n=11$ is ruled out by Proposition~\ref{prop:bsix18}
below. Finally all normalized good roots of the two
squares are even powers with bounded exponent,
so a unitary weak lift would supply the excluded
signed match by Lemma~\ref{lem:evenroots}.
\end{proof}

\subsection{An exterior-cube restriction in rank eight}
\label{sec:eight18}

\sectionopening{In this subsection, we show that a constituent of
$D$ of rank eight carries at most two negative extreme diagonal
characters (Lemma~\ref{lem:eight18}). Otherwise an intertwining
operator for the maximal parabolic of the split group of type $E_8$
with derived Levi $\mathrm{SL}_8$, whose constant term involves the
exterior cube \cite[\S2.7.6]{Kim05}, would have a pole at a point
where it is holomorphic. The bound is used in
Corollary~\ref{cor:tail18}.}

\begin{lemma}\label{lem:eight18}
Under the hypotheses of Proposition~\ref{prop:highzero18},
a constituent of rank eight contains at most two of the $k$
negative extreme diagonal characters.
\end{lemma}

\begin{proof}
\proofstep{The constituent at $v$}Write $\tau$ for the constituent. If three such characters occur,
unitarity supplies three positive partners. The four
crossings cannot fit in the two remaining positions, so
Corollary~\ref{cor:cross18} rules out any crossing in
this constituent. Thus $\tau_v$ has eight norm characters
$|\cdot|_v^{a_j}$ with $a_j=\ii T+c_j$, $|c_j|<1/2$.
Moreover $\#\{j:c_j=-(k-1)/(2k)\}\ge3$. It is the
full spherical principal series on these characters.
Indeed in \cite[Proposition~2.6, pp.~4--5]{AT18}
all $N_j=0$ and a difference of two $a_j$ is integral
only if zero. At almost every finite place the constituent is
unramified and all eight roots have modulus one by
Corollary~\ref{cor:tails} and Theorem~\ref{thm:ray} and the aggregate comparison.

\proofstep{The Levi subgroup}Use the split group of type $E_8$ with maximal parabolic
$P=MN$ obtained by deleting $\alpha_8$ in
\cite[\S2.7.6, pp.~567--568]{Kim05}.
The derived group of $M$ is $\mathrm{SL}_8$, and the
map
\[
        f:M\longrightarrow\GL_1\times\GL_8
\]
in that reference identifies the derived groups, taking
the omitted simple coroot at $t$ to
$(t,\diag(1,1,1,1,1,t,t,t))$.

\proofstep{An auxiliary character}Choose a unitary Hecke character $\xi$, trivial on the
angular part at $v$, with $\xi^{16}$ ramified at a fresh
prime where $\tau$ is unramified. The residue-character
construction of Theorem~\ref{thm:av} suffices, taking
trivial angular parts everywhere and a character of
order greater than $16$ on the quotient by the roots
of unity. Write $\xi_v=|\cdot|_v^{\ii t}$.

\proofstep{Holomorphy of the intertwining operator}The restriction of $\xi\boxtimes\tau$ along $f$ contains
a unitary cuspidal representation $\sigma$ of $M(\A)$
by \cite[Theorem~1.1.1, p.~1]{LS18}, applied over our
number field to this morphism inducing an isomorphism on
derived groups. Its character on the connected center
in Kim's coordinate is $\omega_\tau^3\xi^8$. It differs
from its inverse even up to imaginary norm twists by
the ramification of $\xi^{16}$.

If the parabolic is
self-conjugate, the nonidentity relative Weyl element
inverts the connected center, since it interchanges the
two chambers of this one-dimensional split torus.
Thus the global standard intertwining operator is
holomorphic for $\Re s>0$ by
\cite[\S2, pp.~839--840, Corollary~2.2]{Kim}
or \cite[Proposition~4.8, p.~586]{Kim05}.
Here $s$ is the normalized induction parameter pairing
to $s$ on the omitted simple coroot. Normalizing the
positive real split center in the former reference
translates $s$ only in the imaginary direction.

\proofstep{Spherical factors}We detail the spherical factors used in this argument.
At $v$ projection to $\GL_8(\C)$ is onto since every
nonzero complex number has a cube root. Thus the
restriction there is irreducible and spherical with
the pulled-back inducing character. At almost every
finite place both $\sigma$ and $\xi\boxtimes\tau$
are unramified and the spherical character of the former
is obtained by the same pullback. Indeed the Borel
times the image of $M$ fills $\GL_1\times\GL_8$ on
local points since the image contains the derived group.
Restriction therefore carries the normalized principal
series to the one with pulled-back inducing character,
the unipotents and modulus agreeing. The unramified
representation is a spherical subquotient of its principal
series, in the convention of \cite[\S1.1.1]{Ha}.
Restriction preserves subquotients and passage to compact
invariants is exact by averaging. The fixed line of the
pulled-back principal series is one dimensional by
Iwasawa decomposition. It therefore has the same
spherical eigenvalues as any spherical constituent.

In using restriction locally one can contract an embedding
into the restricted automorphic representation against
vectors in the other local factors, choosing a nonzero
contraction.

At a good finite place, excluding those above three,
the projection to
$\GL_8$ has open image given by the condition that
the determinant is a cube. In fact it is open, using
the derived group and the omitted coroot, since
cubing maps each principal unit neighborhood onto
itself. Indeed for $(1+y)^3=1+t$ the iteration
$y\mapsto t/3-y^2-y^3/3$ is a strict contraction on
the maximal ideal by the ultrametric inequality, and
on each of its powers when $t$ lies there. The iterates
are Cauchy and give the required solution. Shrink
the open stabilizer to kill the first-coordinate
character. The contracted vector is consequently
smooth for $\GL_8$.

\proofstep{Factorization of the spherical scalar}On the spherical line the scalar is the product of the
rank-one factors for the positive roots outside the
Levi. For clarity, choose a reduced expression for the
Weyl element that reverses these roots and preserves
positivity inside the Levi. Successively conjugating the
simple roots back by the preceding reflections lists
exactly the inverted roots, since each length increase
adds just that one inversion. Multiplication in that
order gives coordinates on the integration unipotent.
Indeed in characteristic zero one can use exponential
coordinates and order the root spaces by height. In the
logarithm of a product the coordinate at each height
is the sum of the linear terms plus a polynomial in
smaller heights, since commutators add heights. This
also gives product Haar measure up to a constant, one
at almost all places with unit-volume integral coordinates.

Thus successive rank-one integrations compute the
intertwiner, first in absolute convergence and then by
continuation. The same calculation applies inside
parabolic induction from the spherical Levi subquotient,
since in induction in stages the intertwining integrals
commute with maps of the inducing representations and
the spherical lines survive these maps.

\proofstep{Rank-one integrals}For a complex coroot character $|\cdot|_v^u$ the
rank-one factor, up to the constant of measure, is
\[
          \int_{\C}(1+|z|^2)^{-1-u}\,\dd z=\pi/u.
\]
Here the last row $(1,z)$ of the rank-one Weyl translate
has Euclidean length $\sqrt{1+|z|^2}$ and the complex
normalized absolute value is squared. Polar coordinates
give the integral for $\Re u>0$. At a finite place the
analogous row has maximum norm $\max(1,|z|)$, giving
\[
  1+(1-q^{-1})\sum_{l\ge1}q^{-lu}
               =\frac{1-q^{-1-u}}{1-q^{-u}}
\]
for an unramified character with value $q^{-u}$ on
a uniformizer. These calculations also give the partial
product in \cite[(4.1), p.~587]{Kim05}. No assertion
about normalized operators on nonspherical vectors
is needed here.

\proofstep{A pole at $s_*$}In \cite[\S2.7.6, p.~568]{Kim05} the coroot characters
in degrees $1,2,3$ are those of
\[
 \wedge^3\tau\otimes\xi,\qquad
 \wedge^2\tau^\vee\otimes\omega_\tau\xi^2,\qquad
 \tau\otimes\omega_\tau\xi^3,
\]
multiplied by the norm to $s,2s,3s$, respectively.
This is a torus calculation and uses the same coroots
for the norm characters over $\C$. In particular the
degree-one values of $u$ are
$s+a_i+a_j+a_l+\ii t$ for distinct $i,j,l$.
At
\[
        s_*=\frac{3(k-1)}{2k}-\ii(3T+t)
\]
one of these is zero. Hence the spherical operator at
$v$ has a pole since no complex rank-one scalar has
a zero. But $\Re s_*>1$, and the good finite product
is regular and nonzero there. Indeed all its inducing
root values before the norm shifts are unitary, so
absolute convergence follows by comparison with
$\sum_{\mathfrak p}(N\mathfrak p)^{-\Re s}$.

\proofstep{Conclusion}At every remaining place use an open-cell section
whose intertwining integral at the identity is regular
and nonzero at $s_*$, as constructed in the proof of
Lemma~\ref{lem:e7}. The same smooth-section argument
there extends holomorphy from compact-finite vectors by
continuity of Laurent coefficients. The global product
formula \cite[\S2, pp.~839--840]{Kim}, applied first
in absolute convergence, now gives a pole of the global
operator at $s_*$. This contradicts its holomorphy.
\end{proof}

\subsection{The residual list at exponent \texorpdfstring{$1/24$}{1/24}}
\label{sec:c04-tail}

\sectionopening{In this subsection, we return to the first case of
Proposition~\ref{prop:thirteen16} and restrict the residual list $E$
of Subsection~\ref{sec:c03-residual} when a place of exponent $1/24$
occurs (Corollary~\ref{cor:tail18}). The ingredients are
Lemma~\ref{lem:eight18}, the enumeration of
Proposition~\ref{prop:tail13} and the mean square estimates of
Propositions~\ref{prop:cut13} and~\ref{prop:mixed13}.}

\begin{corollary}\label{cor:tail18}
In the first case of Proposition~\ref{prop:thirteen16}
suppose a place of exponent $1/24$ occurs. The residual
list $E$ after removal of the $65$ copies of the
rank-ten constituent has total multiplicity at most $23$.
Its largest multiplicity $m$ satisfies $m\in\{10,11\}$, and the
corresponding constituent has rank six.
\end{corollary}

\begin{proof}
\proofstep{The total multiplicity}The place is complex by Corollary~\ref{cor:tails} and Theorem~\ref{thm:ray}.
Use Proposition~\ref{prop:highzero18} with $k=12$.
All twelve negative extreme diagonals must occur in $E$,
since every earlier multiplicity exceeds twelve.
If a residual constituent has rank $2b$ its number of negative
extreme diagonals is at most
$\frac52(b-3)$. For $b=3$ this follows from
Corollary~\ref{cor:cross18}, for $b=4$ from
Lemma~\ref{lem:eight18}, and for $b\ge5$ from the
bound $b$ by unitarity. Writing $M$ for the total
multiplicity in $E$, we obtain
\[
                12\le\tfrac52(79-3M).
\]
Thus $M\le24$, and $M$ is odd since
$\sum m_i^2=145$.

\proofstep{The largest multiplicity}Use the enumeration of Proposition~\ref{prop:tail13}.
The only surviving list with largest entry below ten
and total at most $23$ is $(9,6,5,1,1,1)$.
Write $T,S,H$ for its first three constituents. The constituent $T$
occupies at least three of the first six columns, whose
available counts are thirteen. Neither $S$ nor $H$ can enter
these columns, and in each remaining column together
they can use at most two pairs. They require at least
six pairs, so all three constituents have rank six and
$2T+S+H=2b_5$ at generic primes. The squared norms
would be six and four. Thus only ten or eleven remains.

\proofstep{Rank at least eight}Let $m$ be the largest multiplicity, $T$ its constituent.
It is unique by $2m^2>145$. If its rank is at least
eight, set aside one singleton as before and run the
multiplicity recursion with
\[
  (s,q,p)=\big(\lfloor(79-4m)/3\rfloor-1,144-m^2,6\big)
\]
for the other constituents, restoring $m$ and the singleton
before the indicator test. The possibilities are
\[
\begin{gathered}
 (10,6,2,2,1),\quad (10,6,2,1,1,1,1,1),\\
 (10,5,4,1,1,1,1),\quad (10,5,3,3,1,1),\\
 (11,4,2,1,1,1,1),\quad (11,3,3,2,1,1).
\end{gathered}
\]
In each list replacing $4m$ by $5m$ in the bound
excludes it. Thus the rank would be eight.

\proofstep{Rank eight}Write $T=b_5-F$, with $F=U+V$ two distinct omitted
pairs among the first six. As in Proposition~\ref{prop:mixed13},
$\nu(T)=-1$ by $\nu(E)=-13$ and $M\le23$. Thus
$\nu(F)=0$. Put $\lambda=\|F\|^2>0$ as in
Proposition~\ref{prop:cut13}, using a neighborhood
of the identity. Then $\langle T,F\rangle=-\lambda/2$
and
\[
            m=12(1-\lambda/2)+\langle T,b_6\rangle,
                 \qquad
            \lambda/2<(13-m)/12.
\]
Equality in the bound would imply $T=b_6$ in mean
square and hence $m=1$.

\proofstep{The second multiplicity}Let $n$ be the second multiplicity. In all six cases
$m+n>13$, so an involution orbit at $n$ is supported
on $U,V$. Write $S$ for the sum over that orbit and
$L$ for half its total rank. As in the calculation
preceding~\eqref{eq:LS13},
\[
 e=\langle S,b_5\rangle=\langle S,F\rangle
            =L\lambda/2+\nu(S),
       \qquad L<2\lfloor13/n\rfloor .
\]
Indeed each coefficient is at most $\lfloor13/n\rfloor$,
and equality in the sum would make $S=LF/2$,
contrary to orthogonality with $T$.

For an orbit of size one, $e\le1$ forces $\nu(S)=-1$,
so
\[
    \frac{n-1}{12}\le e=L\lambda/2-1
          <(2\lfloor13/n\rfloor-1)(13-m)/12-1 ,
\]
where the first inequality follows from
$n=12e+\langle S,b_6\rangle$.
This is impossible for $(m,n)=(10,6),(10,5),(11,4),(11,3)$.

A two-element orbit requires the last list. Here $L$
is even and $6\le L<8$, so $L=6$. Both members have rank six and $\nu(S)=0$.
The two-member calculation after~\eqref{eq:LS13}
now applies without change. In detail the two
coefficients sum to six and each is at most four, so
$S-3F$ is either zero or $\pm(U-V)$.
On the event where it is zero the mean contribution
of $(U-V)^2-8F^2$ is at least six, using
$\|U-V\|^2=8-\lambda$ and $\|S-3F\|^2=2-9\lambda$.
The two determinant imbalances there are odd, of
absolute value one or three. The two positive exponents
must again have ratio three, with smaller exponent one
or three even though the permitted range now extends
to eleven. The same cubic inequality thus bounds the
contribution by $40/7<6$. This rules out rank eight.
\end{proof}

\subsection{The extreme diagonals at degree thirteen}
\label{sec:extreme18}

\sectionopening{In this subsection, we continue to suppose that all
sufficiently large even powers and $X_{13}$ are available and that a
place $v$ of exponent $1/24$ occurs. Proposition~\ref{prop:bsix18}
shows that at least five of the twelve negative extreme diagonals lie
in constituents whose normalized polynomial depends on the prime, and
Corollary~\ref{cor:smallpartner} excludes signed even matches against
the constituents $\pi,S_3,\tau_5,\tau_7$ (and $\tau_9$).}

Call a constituent \emph{fixed at generic
primes} if one Laurent polynomial gives its normalized
multiset at every such prime, allowing an enlargement
of the finite omitted set and of the bound on the
orders excluded in defining genericity.

\begin{proposition}\label{prop:bsix18}
No constituent of $X_{13}$ has normalized polynomial $b_5$
at generic primes, even allowing a further exceptional
set of prime powers of logarithmic mean zero.
Of the twelve negative extreme diagonals at $v$, at least five lie in constituents that are
not fixed at generic primes. If the constituent containing the
crossings is itself fixed at generic primes, at least
seven do.
\end{proposition}

\begin{proof}
\proofstep{The exceptional set}In the proof allow the fixed polynomial description
to fail on an additional set of prime powers of mean
zero. All traces are bounded by their ranks by
finite temperedness. On the remaining set we use
pointwise multiset comparisons, also for the traces
obtained by squaring the roots of these multisets.
Thus no estimate depends on the exceptional set.

\proofstep{Fixed constituents}First any fixed constituent has polynomial $b_j$ for some
$0\le j\le6$. In fact write its nonnegative integral
coefficients as $a_l$ at $x^{2l+1}$, extended by zero.
By~\eqref{eq:sumean15} its squared norm is
\[
        1=\sum_l a_l^2-\sum_l a_l a_{l+1}
                          =\tfrac12\sum_l(a_l-a_{l+1})^2 .
\]
Thus the coefficients consist of one interval of ones.
Its center in the original exponents is zero by the
determinant calculation in Lemma~\ref{lem:x9low}.
The multiplicity in $X_{13}$ is its inner product with
the aggregate, so the possibilities in order are
\[
                 429,\ 572,\ 429,\ 208,\ 65,\ 12,\ 1 .
\]
Two distinct constituents cannot have the same polynomial by
orthogonality. Only $b_5$ or $b_6$ could therefore
carry a negative extreme diagonal.

\proofstep{Exclusion of $b_5$}Suppose $b_5$ occurs. Its rank is twelve. The case
$m=65$ is excluded by Corollary~\ref{cor:tail18}, since
the largest multiplicity after removing the $65$ copies
would be at least twelve. In the other case
$54\le m\le60$ by Proposition~\ref{prop:range13}.
Retain the notation $T,F,U,V,\lambda$ of
Proposition~\ref{prop:cut13}. After removing $m$ copies
of $T$ and twelve copies of the constituent $b_5$ from $R$
the remaining square sum and an upper bound for the
multiplicity sum are
\[
                4226-m^2,\qquad
                \left\lfloor\frac{404-3m-72}3\right\rfloor=110-m.
\]

Taking the ratio and rounding up, the largest remaining
multiplicity $n$ satisfies respectively
\[
\begin{array}{c|rrrrrrr}
  m&54&55&56&57&58&59&60\\\hline
  n\text{ at least}&24&22&21&19&17&15&13
\end{array}
\]
After removing the $b_5$ copies the available counts of
the first five pairs are $66$ each. Those of the
last two are one each. As $m+n>66$, an involution
orbit of constituents of multiplicity $n$ uses only $U,V$,
the two omissions from $T$. Let $h$ be its size,
$S$ its sum of traces, and $L$ half its total rank.
As before,
\[
  3h\le L\le 2\lfloor66/n\rfloor,\qquad
  \langle S,b_4\rangle=\langle S,F\rangle
                            =L\lambda/2+\nu(S).
\]
Indeed the identity comes from
$(S-LF/2)F=S^{[2]}-LF^{[2]}/2$ and $\nu(F)=0$.
Also $S=LF/2$ throughout is impossible by
$\langle S,T\rangle=0$ and~\eqref{eq:F13}.
For $W=S-LF$ we get
\[
 \|W\|^2=h-2L\nu(S),\qquad
 \langle W,b_4\rangle=\nu(S),\qquad
 \langle W,b_5\rangle=0.
\]
The last identity uses the assumed constituent $b_5$ together with
$F=b_4-T$. Since $\langle F,R\rangle=65-m$, it follows
that with $c=65-m$,
\begin{equation}\label{eq:b5orbit}
     hn-cL=65\nu(S)+\langle W,b_6\rangle .
\end{equation}

\proofstep{Orbits of sizes one and two}If $h=1$, then $\nu(S)=-1$, since
$\langle S,b_4\rangle\le1$ and $\lambda>0$.
Projecting away the $b_4$ component gives
\[
            65+n\le cL+\sqrt{2L}\le60+\sqrt{20}
\]
by the table, which is impossible. If $h=2$, then
$\nu(S)=0$ and $L$ is even since both constituents have the
same even rank. Hence $|2n-cL|\le\sqrt2$ forces
$n=cD$ for $D=L/2\ge3$. Equality in the bound
by the available counts would give $S=DF$. Thus
\[
                     cD(D+1)\le66.
\]
As $c\ge5$, this forces $c=5$, $D=3$, $n=15$.
After removing this orbit the remaining square sum
is $176$ and the multiplicity sum at most $20$.
The next largest multiplicity $n'$ therefore satisfies
$n'\ge9$. It too fits only on $U,V$, where the
combined remaining available count is $132-6\cdot15=42$.
Thus the corresponding orbit has $L'\le4$ and
$h'=1$. Equation~\eqref{eq:b5orbit} applies again,
giving $65+n'\le5\cdot4+\sqrt8$, impossible.

\proofstep{Conclusion}Only the constituent $b_6$, if present, can now contribute
among the fixed constituents. Its rank fourteen permits at
most seven negative extreme diagonals by unitarity,
or five if it also holds the four crossings. This
proves the bounds.
\end{proof}

\begin{corollary}\label{cor:smallpartner}
If a constituent $A$ contains even one negative extreme diagonal,
then $A\times B^\vee$ has no signed even match for
\[
              B=\pi,\ S_3,\ \tau_5,\ \tau_7,
       \qquad\text{or}\qquad B=\tau_9\ \text{if }m=65 .
\]
In particular none of these pairs has a unitary weak lift.
\end{corollary}

\begin{proof}
\proofstep{The lists of $B$ at $v$}At a generic prime write the normalized polynomial of
$B$ as $T_j$, $j=1,3,5,7$ or $9$. We first check
that each of the two infinitesimal lists at $v$ gives
this very polynomial, using the centered indices of
Proposition~\ref{prop:highzero18}. This holds for
$\pi$ by definition and for $S_3$ by the comparison
of $\pi\times S_2$ with $S_3\boxplus\pi$ and
Proposition~\ref{prop:infty}. The even list for
$S_2$ has indices $2,0,-2$ by the comparison of
$\pi\times\pi^\vee$ with $S_2\boxplus\id$.

None of the indicated constituents can contain crossings
because their multiplicities exceed one. After the
copies of $\pi,S_3$ have been removed, the counts of
ordinary pairs by positive index are
\[
\begin{array}{c|rrrrrr}
  &1&3&5&7&9&11\\\hline
  \text{remaining}&715&715&715&286&78&12.
\end{array}
\]
These are the binomial lists with one pair of indices
$\pm11$ already used by the crossings in either list.
By unitarity $\tau_5$ uses three pairs and, as it has
multiplicity $429$, only the first three columns can
be used, once each. This leaves $286$ in each of the
first four columns. The same argument with $208$
places $\tau_7$ once in each. The available counts become
$78$ in the first five, forcing $\tau_9$ if present.
This verifies the local assertion without assuming
that a generic identity transfers to $v$.

\proofstep{Conclusion}If the signed match existed, cancel $T_j$ in the
generic Laurent polynomial identity. This gives a
fixed polynomial for $A$. By Proposition~\ref{prop:bsix18}
it has to be $b_6=T_{13}$. Use the signed infinitesimal
comparison of Theorem~\ref{thm:inseparable18} and cancel
the same $T_j$ in each infinitesimal list. Thus $A$
has $T_{13}$ at $v$ in both lists. Its index $13$
requires the crossings and these use its unique index
$-11$ in each list. This leaves no negative extreme
diagonal, a contradiction.
\end{proof}

\subsection{Exclusion of the last possible partner at exponent \texorpdfstring{$1/24$}{1/24}}
\label{sec:nopartner}

\sectionopening{In this subsection, we exclude, for $k=12$, the one
possible partner left by Theorem~\ref{thm:partner}
(Theorem~\ref{thm:nopartner}). The proof compares the factorizations
$P(z)Q(z)=z^{12}H(z)$ at $v$ and at the generic primes, reduces them
by a finite enumeration and the mean bound $\|K_B\|_1\le1$ to three
pairs of first halves, and excludes these by a positivity argument and
Proposition~\ref{prop:bsix18}.}

\begin{theorem}\label{thm:nopartner}
With the assumptions of Proposition~\ref{prop:bsix18},
let $C$ be the constituent containing the crossings and let $B\ne C$
carry a negative extreme diagonal. Then
$C\times B^\vee$ has no signed even match.
Consequently no pair $A\times B^\vee$ of constituents
each containing a negative extreme diagonal has a
signed even match, including when $A=B$.
\end{theorem}

\begin{proof}
\proofstep{The coefficients of $K_B$}Suppose the first match exists. Retain $H,K_B$ from
Theorem~\ref{thm:partner} and write
\[
 K_B=\sum_{j=1}^{13} d_j\cos(j\theta),\qquad
                  z=\exp(\ii\theta)=x^2 .
\]
Within this proof the $d_j$ denote cosine coefficients.
They belong to $\{-1,0,1\}$ and $d_{13}=-1$.
Because $K_B(0)=K_B(\pi)=0$, we have
$\sum_{j\ \mathrm{odd}}d_j=\sum_{j\ \mathrm{even}}d_j=0$. Differentiating
$K_B=(1-\cos\theta)H(z)$ twice at zero gives
\[
         -\sum_{j=1}^{13}j^2d_j=H(1)
               =\rank(C)\rank(B)\ge 48 .
\]
Here rank denotes the degree of a cusp. Both ranks
are even, $\rank(B)\ge8$ by
Corollary~\ref{cor:cross18}, and $\rank(C)\ge6$
since $\pi$ and $S_3$ are the only smaller
possibilities and both have multiplicity greater than
one. If $d_C>0$, then $\rank(C)\ge8$.

\proofstep{Two factorizations of the same polynomial}At the chosen complex place, in either infinitesimal
list the polynomials of centered indices for $C$ and $B$
can be written respectively as
\[
       x^{-13}P(z),\qquad x^{-11}Q(z).
\]
Both $P,Q$ are monic palindromic of degrees $13,11$,
with nonnegative integral coefficients. Indeed the
crossings contribute one each of indices $\pm13,\pm11$
to $C$, and $B$ has $d_B=1$. The other characters
are diagonal and paired by unitarity.

By the signed infinitesimal comparison,
\[
                P(z)Q(z)=z^{12}H(z).
\]
The coefficient $p_1$ of $z$ in $P$ is $1+d_C$.
At each generic prime the same identity holds with
possibly different factors and possibly in the opposite
order. To see this, use inversion symmetry of both
constituents as proved in Theorem~\ref{thm:partner}. The
largest exponents in $x$ are odd and at most thirteen.
They add to $24$, with leading coefficient product
one, so the two exponents are thirteen and eleven in
some order. The ranks at the two places agree constituent by
constituent, but we impose the condition on $p_1$ only for
the local factorization at $v$.

\proofstep{A discretized mean bound}Here is a finite check of the possibilities, including
the integral estimates used to keep it small.
The mean bound $\|K_B\|_1\le1$ gives for $N=512$
and $\theta_l=(2l+1)\pi/(2N)$, $0\le l<N$,
\[
       \frac1N\sum_l |K_B(\theta_l)|
            \le 1+\frac{\pi^2}{24N^2}\sum_{j=1}^{13} j^2
            <1.0013.
\]
Indeed integrate against the sign at each midpoint.
The first derivative cancels on the cell, and the
second derivative is bounded by the displayed sum
of squares. We use evenness for the integral on $[0,\pi]$.

For both grids below take $M=10^{27}$. With $N$ a
power of two use the integer array
\[
\begin{array}{ll}
 c=0,\quad c\gets\lfloor\sqrt{M(2M+c)}\rfloor
                              &(\log_2 N\text{ times}),\\
 A_0=2M,\quad A_1=c,\quad
 A_{i+1}=\lfloor c A_i/M\rfloor-A_{i-1}
                              &(1\le i<2N).
\end{array}
\]
Extend by evenness and period $4N$. Then
$A_i/(2M)$ approximates $\cos(i\pi/(2N))$
with error less than $10^{-17}$ for $N\le4096$.

In fact the error in $c/M$ is at most $2/M$ by
the half-angle identity and contraction by $1/2$.
The recurrence with multiplier $c/M$ has forcing
error at most $5/M$ on the scale $A_i/M$, and the
response $j$ steps later has absolute value at most
$j+1$ as in Proposition~\ref{prop:cut13}. The bound
follows even using $5(2N+1)^2/M$.

\proofstep{Enumeration}Coefficient arrays are indexed in ascending
order. Write $h_i$ for the coefficient of $z^i$ in
$z^{12}H(z)$. The recurrence for $h_i$ comes from
$2K_B=(2-z-z^{-1})H$. Let $\mathcal D$ be the set of
$d=(d_1,\ldots,d_{13})\in\{-1,0,1\}^{13}$ with $d_{13}=-1$ and both
parity sums zero, the parity sums including the fixed last entry.
For $d\in\mathcal D$ put $R(d)=-\sum_{j=1}^{13}j^2d_j$, $h_{-1}=0$,
$h_0=1$ and $h_i=2h_{i-1}-h_{i-2}-d_{13-i}$ for $1\le i\le12$, and
with the array $A$ for $N=512$ put
\[
 U(d)=\sum_{l=0}^{511}\Big|\sum_{j=1}^{13}d_jA_{(2l+1)j}\Big| .
\]
Retain the $d\in\mathcal D$ with
\[
 R(d)\ge48,\qquad 4\mid R(d),\qquad h_i\ge0\ \ (0\le i\le12),\qquad
 1000\,U(d)\le1002\cdot2M\cdot512 .
\]
For a retained $d$ the retained pairs are the pairs $(P,Q)$ of
polynomials $P=\sum_{i=0}^{13}p_iz^i$ and $Q=\sum_{i=0}^{11}q_iz^i$
with nonnegative integer coefficients such that $p_0=q_0=1$,
$p_{13-i}=p_i$, $q_{11-i}=q_i$, and the coefficient of $z^i$ in $PQ$
equals $h_i$ for $0\le i\le12$. Such a pair is determined by
$p_1,\ldots,p_5$, since
$p_i+q_i=h_i-\sum_{j=1}^{i-1}p_jq_{i-j}$ for $1\le i\le5$,
$q_6=q_5$ and $p_6=h_6-q_6-\sum_{j=1}^5p_jq_{6-j}$.

The counts of frequency vectors are $17766$ after the
parity conditions, $12449$ after the rank condition,
$12266$ after nonnegativity of $h$, and ten after the
midpoint bound. Reflection gives all higher coefficients
of the product. For each vector let $\mathcal F$ be
the set of all retained pairs $(P,Q)$. List the
ordered ranks $(a,b)=(P(1),Q(1))$ for pairs in
$\mathcal F$ with
\[
  p_1\ge1,\qquad a\ge6,\qquad b\ge8,\qquad
                    p_1>1\ \Rightarrow\ a\ge8.
\]
For each listed pair of ranks let $\mathcal G$ be
the set of pairs in $\mathcal F$ and their reversals
with these ordered ranks. In forming $\mathcal G$ we
use the whole of $\mathcal F$, including the pairs
rejected for the local test. The table denotes a
nonzero coefficient $d_j$ by the signed index $jd_j$.
\[
\begin{array}{c|c|l}
  \text{signed indices}&|\mathcal F|&
                 (a,b)\ \text{with }|\mathcal G|\text{ as subscript}\\\hline
 -1,5,7,-13&1&\varnothing\\
 11,-13&1&\varnothing\\
 9,-13&2&\varnothing\\
 7,-9,11,-13&1&\varnothing\\
 7,-13&3&(12,10)_1\\
 5,-7,11,-13&3&(6,12)_2\\
 5,-13&6&(6,24)_2,\ (8,18)_1,\ (12,12)_2\\
 3,-13&4&(8,20)_3,\ (20,8)_3\\
 1,-5,9,-13&1&(14,8)_1\\
 1,-13&5&(14,12)_3
\end{array}
\]
If $|\mathcal G|=1$, the second factor $B$ has fixed
generic polynomial of highest exponent eleven,
hence $b_5$ by the norm calculation of
Proposition~\ref{prop:bsix18}. This is impossible.

\proofstep{A lower bound for the sum of the two norms}For either factor let $p=(p_0,\ldots,p_s)$ denote
its first half, so its degree is $2s+1$. Set
$p_{-1}=0$ and put
\[
       f_p(\theta)=\sum_{i=0}^s (p_i-p_{i-1})
                          \sin((s+1-i)\theta).
\]
The normalized trace at $x=\exp(\ii\theta/2)$ times
$\sin(\theta/2)$ equals $f_p(\theta)$ by telescoping.
Changing the square root changes neither square.
Since both cusps have squared norm one,
\eqref{eq:sumean15} and $1-\cos\theta=2\sin^2(\theta/2)$
give
\[
       \mathbb E\min_{(p,q)\in\mathcal G}
                         (f_p^2+f_q^2)\le1 .
\]
Here and below we identify factors with their first
halves. The minimum is a lower bound at every generic
prime power, irrespective of the actual assignment of
factors. For the passage to the integral apply the mean
formula to the minimum of the squared trace sums, using
$\min(u,v)=(u+v-|u-v|)/2$ and the uniform approximation
used for~\eqref{eq:besselpartner}.

Write $V(p)=\sum_i|p_i-p_{i-1}|$ and put
$L=\max_{\mathcal G}(V(p)^2+V(q)^2)$. The minimum
of the trigonometric sums is Lipschitz with constant
$14L$ by differentiation before taking the minimum.
Use the same grid with $N=4096$ and put
\[
  W_l(p)=\sum_i (p_i-p_{i-1})
                 A_{N-(s+1-i)(2l+1)},\qquad
  U=\sum_{l=0}^{N-1}\min_{(p,q)\in\mathcal G}
                       (W_l(p)^2+W_l(q)^2).
\]

The following are the integer values for the cases
with more than one choice. Reversing ranks in the
fourth line gives the same result.
\[
\begin{array}{c|c|r|r}
  \text{signed indices}&(a,b)&L&
          \lfloor10^6 U/(4M^2N)\rfloor\\\hline
 5,-7,11,-13&(6,12)&40&1681951\\
 5,-13&(6,24)&18&1871201\\
 5,-13&(12,12)&41&4500000\\
 3,-13&(8,20)&41&1248754\\
 1,-13&(14,12)&157&964692
\end{array}
\]
The normalized sum differs from the integral by at
most $14L\pi/(4N)+3L\,10^{-17}$. The first term
uses the average distance to a midpoint, and the
second bounds the errors of the squared sums using
$|f_p|\le V(p)$. For the first four lines this is
less than $0.111$, ruling out all four.

\proofstep{The last line of the table}Use $y=2\cos\theta$ just in this calculation. Put
$Y_0=1$, $Y_1=y$, $Y_{j+1}=yY_j-Y_{j-1}$, so
$T_1Y_j=b_j$. The polynomials of $C,B$ divided by
$T_1$ are polynomials $A,B'$ in $y$, respectively.
For a first half $p$ the quotient is
$\sum_{i=0}^s (p_i-p_{i-1})Y_{s-i}$ by the same
telescoping. The three pairs of first halves are
\[
      (1111111,111111),\qquad
      (1101211,112110),\qquad
      (121012,1020201).
\]
Each digit represents one coefficient including the
initial one. The first pair gives $A_0=Y_6,B_0=Y_5$.

Form the expression
\begin{align*}
  W={}&10(A^2+(B')^2-A_0^2-B_0^2)\\
       &+(12Y_1+14Y_2+19Y_3)(A-A_0)\\
       &+(13Y_0+17Y_1-Y_2+16Y_3)(B'-B_0).
\end{align*}
Then $\mathcal L(T_1^2 W)=0$. Indeed the four norms
in the first line are all one after restoring the
factor $T_1$. For the other lines $C,B$ are orthogonal
to $\pi,S_3,\tau_5,\tau_7$ since neither is any of
these cusps. The latter have normalized generic
polynomials $b_0,b_1,b_2,b_3$, all orthogonal also
to $b_5,b_6$.

On the first choice $W=0$. On the other two choices
substituting the displayed first halves gives respectively
\[
        W=(2-y)P_1(y),\qquad
        W=(2-y)(y^2-2)^2P_2(y)
\]
where in ascending coefficient order
\begin{align*}
 P_1&=(54,150,-155,-501,235,477,-121,-170,20,20),\\
 P_2&=(3,16,47,4,-57,-10,20).
\end{align*}
Both polynomials are strictly positive on $[-2,2]$.
Here is a short integer verification. For $P$ of
degree $d$ and $-8\le m\le7$, form
\[
   \sum_{j=0}^d P_j\,4^{d-j}
                     (1+t)^{d-j}(m+(m+1)t)^j
\]
with $P_j$ the coefficient of $y^j$. By binomial
expansion the minima of all coefficients over these
sixteen choices of $m$ are $559104$ and $6828$ for
$P_1$ and $P_2$. Substitution of
$y=(m+(m+1)t)/(4(1+t))$ with $t\ge0$ gives the
claim on each subinterval, including the right
endpoint by the positive leading coefficient.

Hence on either of the latter choices $T_1^2 W$ is
strictly positive except at the finite set of angles
where $y\in\{-2,2,\pm\sqrt2\}$, since $T_1^2=2+y$.
Outside any neighborhood of these points it has a
positive lower bound. Such neighborhoods can have
arbitrarily small upper mean. Indeed around each value
$y_0$ use the nonnegative polynomial
$(1-(y-y_0)^2/16)^n$ on $[-2,2]$. Its weighted
angular integral tends to zero while for each fixed
$n$ it is at least $1/2$ on a sufficiently small
neighborhood. Apply~\eqref{eq:sumean15}.
It follows from the zero mean of $T_1^2 W$ that the
second and third choices together have mean zero.
This gives the polynomial $b_5$ for $B$ outside a
set of mean zero, contradicting
Proposition~\ref{prop:bsix18}.

\proofstep{The last assertion}For the last assertion of the theorem the case of
one constituent equal to $C$ and the other distinct has just
been treated, including the reversed order by duality.
For two constituents without crossings the signed infinitesimal
comparison permits only indices $j\le11$ in the even
match, by the largest absolute index of a diagonal.
The simultaneous twisting argument of
Theorem~\ref{thm:inseparable18} then rules out their
local pair pole at $11/12$. This also covers a
self-pair without crossings. If both constituents are $C$,
the generic square of the inversion-invariant trace
polynomial is fixed, so the polynomial itself is
fixed by its leading sign. The signed infinitesimal
comparison identifies its square also at $v$.
As in Proposition~\ref{prop:row18}, the polynomial
must be $T_{13}$ since there are crossings, leaving
no negative extreme diagonal. This completes the proof.
\end{proof}

\subsection{A rank-six test using ordinary triple products}
\label{sec:triple18}

\sectionopening{In this subsection, we show that a place of exponent
$1/24$ forces a rank-six constituent $A$ of $X_{13}$ such that a
triple product Euler product of $A^\vee$, $\pi$ and $S_8$ or $S_{10}$
has no meromorphic continuation near one, and such that neither
twisted square of $A$ has a signed even match
(Theorem~\ref{thm:triple18}). The ingredients are
Propositions~\ref{prop:thirteen16}, \ref{prop:range13}
and~\ref{prop:mixed13} and Corollary~\ref{cor:tail18}.
Remark~\ref{rem:c04-triple} replaces the two alternatives by a single
Euler product.}

\begin{theorem}\label{thm:triple18}
Suppose all sufficiently large even powers and the
thirteenth power are available. If a place of exponent
$1/24$ occurs, there is a rank-six cusp $A$ of $X_{13}$,
distinct from $\tau_5$ and satisfying
$A^\vee\simeq A\otimes\omega^{-1}$, with the following
properties.
\begin{enumerate}
\item For $a=4$ or $5$ the good Euler product
\[
              L^S(s,A^\vee\times\pi\times S_{2a})
\]
has no meromorphic continuation to any neighborhood
of one. This uses the threefold tensor matrix at
each unramified place outside a sufficiently large
finite set $S$. The alternative $a=4$ holds in the
second case of Proposition~\ref{prop:thirteen16} and
$a=5$ in the first.
\item Neither $(\wedge^2 A)\otimes\omega^{-1}$ nor
$(\operatorname{Sym}^2 A)\otimes\omega^{-1}$ has a
signed even match. In particular neither has a unitary
weak lift.
\end{enumerate}
\end{theorem}

\begin{proof}
\proofstep{The constituent $A$}In the second case take the leading constituent of $R$, with
$54\le m\le60$ by Proposition~\ref{prop:range13}.
In the first case take the leading constituent of $E$ after
the $65$ copies, with $m=10,11$ by
Corollary~\ref{cor:tail18}. In either case uniqueness
of the leading multiplicity implies the stated duality.
Let $T$ be the normalized trace of this constituent. It has
norm one. Write
\[
        X=\langle T,b_4\rangle,\quad
        Y=\langle T,b_5\rangle,\quad
        Z=\langle T,b_6\rangle
\]
on any subsequence giving joint limits. Then
$X,Y,Z\in[-1,1]$.

\proofstep{Triple products}In the second case
\[
             m=65X+12Y+Z,\qquad 0<X<1 .
\]
Indeed $m>13$ and equality $X=1$ would give
$T=b_4$ in mean square and $m=65$.
In the first case $X=0$ by orthogonality to $\tau_9$,
and
\[
             m=12Y+Z,\qquad 0<Y<1 .
\]
The trace of the good tensor product for $a=4$
has mean $\langle T,b_4+b_3\rangle=X$, since
$T_1T_8=b_4+b_3$ and $A$ is orthogonal to $\tau_7$.
For $a=5$ the mean is $Y+X$, since $T_1T_{10}=b_5+b_4$.
All roots have modulus one. As in
Proposition~\ref{prop:mixed13}, meromorphy at one
would force the mean to be an integer on every
subsequence. This proves the first assertion.

In fact in the second case $0.69<X<0.97$ and in the first
case $0.75<Y<0.95$. Orthogonal projection gives
\[
 |m-65X|\le\sqrt{145(1-X^2)}\quad\text{in the second case},
 \qquad |m-12Y|\le\sqrt{1-Y^2}\quad\text{in the first}.
\]
For $X\le0.69$ the first inequality gives
$m\le44.85+\sqrt{145\cdot0.5239}<54$, since the upper bound is
increasing up to $0.69$. For $X\ge0.97$ it gives
$m\ge63.05-\sqrt{145(1-0.97^2)}>60$.
Similarly $Y\le0.75$ gives $m\le9+\sqrt{1-0.75^2}<10$
by monotonicity, and $Y\ge0.95$ gives
$m\ge11.4-\sqrt{1-0.95^2}>11$.

\proofstep{The twisted squares}For the second assertion let $P,Q$ denote two possible
normalized trace polynomials at generic primes.
A signed match of either square would make
$P(X)^2\pm P(X^2)$ independent of the prime, with
plus for the symmetric square. Here $X$ is again a
Laurent indeterminate. If $P-Q$ is nonzero, let $h$
be its order of vanishing at one. As $P(1)=Q(1)=6$,
comparison of the first nonzero terms in
\[
              (P-Q)(P+Q)=\mp(P-Q)(X^2)
\]
gives $12=\mp2^h$, impossible. Thus the normalized
polynomial is fixed. Duality makes it inversion invariant.
Its norm and rank force $P=T_5$ by the calculation
of Proposition~\ref{prop:row18}. This contradicts
orthogonality to $\tau_5$.
\end{proof}

\begin{remark}\label{rem:c04-triple}
One can also use one product independent of the alternative.
Take the tensor of $A^\vee\times\pi$ with
$S_{10}\boxplus3S_8$. Its mean is $D_0=Y+4X$.
In the first case $0<D_0<1$. In the second case
\[
   |65D_0-4m|=|17Y-4Z|\le\sqrt{305}
\]
by orthonormality of $b_5,b_6$, so $3<D_0<4$.
Equivalently the same obstruction occurs for a degree-$72$
Euler product, by taking the tensor of $A^\vee$ with
the local direct sum
\[
    \Psi^{11}(\pi)\otimes\omega^{-5}
            \ \oplus\ 5\big(\Psi^9(\pi)\otimes\omega^{-4}\big),
\]
where $\Psi^j$ raises each root to its $j$-th power.
Indeed $U_{11}+5U_9=b_5+4b_4-5b_3$ and the last term
is orthogonal to $T$. The two Euler products need only give the same
logarithmic mean.

The degree can be reduced to $60$. At each good place take
the tensor of $A^\vee$ with
\[
    \Psi^{11}(\pi)\otimes\omega^{-5}
            \ \oplus\ 4\big(\Psi^9(\pi)\otimes\omega^{-4}\big).
\]
Write $P_{60}$ for this partial Euler product. Its normalized
logarithmic growth along any subsequence giving joint limits is
$D_1=Y+3X$, since $U_{11}+4U_9=b_5+3b_4-4b_3$ and
$\langle T,b_3\rangle=0$. Here we divide $\log|P_{60}(\sigma)|$
by $\log(1/(\sigma-1))$ as $\sigma\downarrow1$. The logarithm
converges absolutely for $\sigma>1$ by unit modulus, and the
higher prime powers contribute $O(1)$ before division.
In the first case $0.75<D_1<0.95$. In the second we claim
\[
                   2.04<D_1<2.91 .
\]
For the lower bound use $65D_1=3m+29Y-3Z\ge162-\sqrt{850}$.

For the upper bound we give the additional integer calculation
using the notation of Proposition~\ref{prop:cut13}. For each of
the ten choices of $T$ set
\[
 W=b_4+\frac{41b_5-2b_6}{65}
            +\frac{20b_1+18b_2+13b_3}{100},\qquad
 f_T=TW-\frac{43}{100}(T^2-1).
\]
For the actual $T$ the mean is $D_1-2m/65$ by orthogonality
and $m=65X+12Y+Z$. Bound this mean above by integrating the
maximum of $2\sin^2\theta\,f_T$ as before. The degree is at
most $24$. The absolute coefficient sum is less than $1000$
both for the Fourier expansion and in the scaled cosine entries:
the corresponding sum for $W$ is at most $24$, so
$2(6\cdot24+43\cdot37/100)$ suffices. Use exactly the integers
$A(k)$, $M$, $N$, $u_j$, $\beta_j$, $t_J$ and $\kappa_i$ of
Proposition~\ref{prop:cut13}, replacing $\rho$ and $G_J(i)$ by
\[
 \begin{gathered}
 \rho'=65\big(100(3\beta_4+\beta_5)+20\beta_1+18\beta_2+13\beta_3\big)
       -200(65\beta_4+12\beta_5+\beta_6),\\
 G'_J(i)=(2M-A(2i))\big(t_J\rho'-65\cdot43(t_J^2-M^2)\big).
 \end{gathered}
\]
With $\Sigma'=\sum_{i=0}^N\kappa_i\max_JG'_J(i)$ we have
\[
 \lfloor10^6\Sigma'/(4N\cdot6500M^3)\rfloor=1058155 .
\]
Indeed $\rho'$ represents $6500MW$. The chord error and
rounding error therefore give
\[
 D_1\le \frac{120}{65}+1.058156+
             \frac{1000\cdot24^2\cdot10}{48N^2}+10^{-6}<2.91 .
\]
These disjoint intervals avoid integers in both cases. Thus
meromorphy at one of this single degree-$60$ product for the
indicated $A$ would suffice. The operation $\Psi^j$ here only
specifies local roots and carries no assertion of automorphy.

In particular, meromorphy at one for triple products
of ranks $(2,6,9)$ and $(2,6,11)$ would suffice for
this exclusion. Only these two tests for the indicated
constituents are needed. Alternatively, for the offending
triple none of its three pairs can admit a unitary
weak lift. Otherwise the ordinary pair factors against
the third member would continue the partial product,
by Proposition~\ref{prop:input} and removal of finitely
many local factors. No general continuation theorem
for these triples has been established here.

\emph{Scope of the bound.} The meromorphic continuation near $s=1$ of
$L^S(s,A^\vee\times\pi\times S_{2a})$, $a=4,5$, that is, of triple
products of ranks $(2,6,9)$ and $(2,6,11)$, is not proved in this paper,
so the triple-product route of Theorem~\ref{thm:triple18} does not by
itself exclude the exponent $1/24$ ($k=12$); it is excluded by the last
assertion of Theorem~\ref{thm:ray}, since every positive integer is
available (the paragraph after the proof of
Theorem~\ref{thm:ray}); see
Corollary~\ref{cor:c04-tempered}.
Theorem~\ref{thm:triple18} and this remark are not part of
Theorems~A and~B and are not used in their proofs (Table~\ref{tab:deps}).
\end{remark}

\subsection{Temperedness from a wider range of nonvanishing}
\label{sec:c04-doubling}

\sectionopening{In this subsection, we show that nonvanishing of
twists on $\max(1/2,1-4/n)<\Re s<1$, roughly twice the range
$1-2/n<\Re s<1$ of Theorem~\ref{thm:av}, implies that $\pi$ is
tempered at every place (Proposition~\ref{prop:doubling15} and
Corollary~\ref{cor:doublingfree}). The arguments use
Corollaries~\ref{cor:parity15} and~\ref{cor:strip}.
Remarks~\ref{rem:c04-inputs}, \ref{rem:c04-line}
and~\ref{rem:c04-ranges} discuss the ingredients, show that one line
suffices, and compare the hypothesis with the published ranges.}

\begin{proposition}\label{prop:doubling15}
Assume all sufficiently large even powers are available.
Suppose that for every odd $n\ge13$ the conclusion of
Theorem~\ref{thm:av} holds for every finite collection of
unitary cusps over $F$ of ranks at most $n$ and every compact
subset of
\[
                 \max(1/2,1-4/n)<\Re s<1 ,
\]
with the same family of twists. Then $\pi$ is tempered at
every place. The proof uses no classification result.
\end{proposition}

The condition of Proposition~\ref{prop:doubling15}, the conclusion of
Theorem~\ref{thm:av} on compact subsets of $\max(\half,1-4/n)<\Re s<1$
with the same family, holds for every odd $n\ge13$:
for a unitary cusp $\tau$ over $F$ and a character $\chi$ of the family,
$\tau\otimes\chi$ is a unitary cusp over $F$, so by (I1), through (StdRH)
of \cite[Definition~1.1]{LiuGrand} in rank at least two and
\cite[Theorems~A.1 and~1.1(2)]{LiuFR} in rank one, $\Xi_{\tau\otimes\chi}$
has no zeros in $\half<\Re s<1$; since the roots of $p_{\tau\otimes\chi}$ lie on $\Re s=0,1$, and
$G_{\tau\otimes\chi}$ has no zeros and its poles lie in
$\Re s\le\theta<\half$ (Proposition~\ref{prop:input}),
$L_f(s,\tau\otimes\chi)\ne0$ throughout $\half<\Re s<1$ for every
$\chi$ of the family. So no $\chi$ of the family fails, and the
conclusion of Theorem~\ref{thm:av}, including its density form, holds on
every such compact set.

\begin{proof}
If some place is nontempered, Corollary~\ref{cor:tails}
makes every even power available. Then Theorem~\ref{thm:ray} and Corollary~\ref{cor:Gtwo} show that such a
place is complex with exponent $1/(2k)$ for an
even $k\ge8$. The last paragraph of the proof of
Corollary~\ref{cor:parity15} applies to every twist $\chi$
of the family with trivial angular characters that is not an
imaginary power of the norm. For each such twist it gives a zero of
some $L_f(s,A_j\otimes\chi)$ at $1-2/k-\ii t$, where
$2j+1\le 2k-3$ and $t$ is bounded by the fixed bound on the
archimedean exponents. Put $n=2k-3$, an odd integer at least $13$,
and use the hypothesis for this $n$. Then
\[
       1-\frac2k-\Big(1-\frac4{2k-3}\Big)
          =\frac{6}{k(2k-3)}>0 ,
\]
and $1-2/k>1/2$. Apply the assumed estimate to the finite
collection $A_j$, $2j+1\le n$, on the compact segment of
real part $1-2/k$ with the given bound on ordinates. Since
the family contains characters of arbitrarily large prime
conductor, the characters it supplies are not norm powers,
which gives a contradiction.
\end{proof}

\noindent
If the ninth power is also available, Proposition~\ref{prop:ninth} gives
$k\ge12$ without classification ingredients, so the hypothesis is needed only
for odd $n=2k-3\ge21$. Corollary~\ref{cor:doublingfree} below gives the
same conclusion by a shorter argument that works at every place type.

\begin{corollary}\label{cor:doublingfree}
Assume all sufficiently large even powers are available, and assume
the hypothesis of Proposition~\ref{prop:doubling15} for every odd
$n\ge13$. Then $\pi$ is tempered at every place. Without the theta and
descent results of Corollary~\ref{cor:Gtwo}, the same holds if the
hypothesis also holds for $n=9$. If the ninth power is available,
the hypothesis for odd $n\ge21$ alone already gives temperedness at
every place. The proof uses no classification ingredient.
\end{corollary}

By (I1), as after Proposition~\ref{prop:doubling15}, the condition of
that proposition holds for every odd $n$, in particular for $n=9$ and
for every odd $n\ge13$, since each twist $\tau\otimes\chi$ in the family
is a unitary cusp over $F$.

\begin{proof}
Let $v$ be a nontempered place. By Corollary~\ref{cor:tails} every
even power is available. By the proof of Theorem~\ref{thm:ray} through
its last square, which uses no
classification ingredient, its exponent is $1/(2k)$ with $k\ge6$ even. By
the first paragraph of the proof of Corollary~\ref{cor:evencomplex},
every $S_{2j}$ is a self-dual unitary cusp. Put $r=k/2-1$ and
$A=S_{2r}=S_{k-2}$.
\begin{enumerate}
\item\emph{Local data.} At $v$ the entries of $A$ are $m/k$, $|m|\le r$,
each once: Frobenius slopes with trivial inertia at a finite place, as
in item~\ref{it:ninthinertia} of the proof of
Proposition~\ref{prop:ninth}, and real entries at an infinite place,
by Proposition~\ref{prop:infty}. The width is $2r/k=1-2/k<1$. So there
is no monodromy at a finite place, no discrete-series constituent at a
real place, and no nonzero angular weight at a complex place.
\item\emph{The comparison.} The pair $A\times A$ weakly matches
$Y=\boxplus_{j=0}^{2r}S_{2j}$, by $T_{2r}^2=\sum_{j\le2r}T_{2j}$. The
largest rank in $Y$ is $n=4r+1=2k-3$.
\item\emph{The defect.} At a finite $v$ the Euler factor of $A\times A$
contains the square of the top eigenvalue, of slope $1-2/k$. Every
Euler root of $Y$ has modulus below $q_v^{1/2}$. So
Corollary~\ref{cor:separate} gives an extra finite root of real part
$1-2/k$. At an infinite $v$ the square of the character with real
entry $-r/k$ is even at a real place and has weight zero at a complex
place. Its gamma factor has a pole at real part $1-2/k$, while the
gamma factor of $Y$ is regular on $\Re s\ge1/2$. So
Proposition~\ref{prop:infty} gives a gamma zero of real part $1-2/k$.
\item\emph{Contradiction.} Run the proof of Corollary~\ref{cor:strip}
with the hypothesis for $n=2k-3$ in place of Theorem~\ref{thm:av}. The
defect forces a zero of some twisted standard function of a constituent
of $Y$, of real part $1-2/k$. Since
$1-2/k-(1-4/(2k-3))=6/(k(2k-3))>0$ and $1-2/k>1/2$, this contradicts
the hypothesis once $n=2k-3\ge13$, that is, $k\ge8$.
\end{enumerate}
So $k=6$, which Theorem~\ref{thm:ray} excludes at finite and real
places and Corollary~\ref{cor:Gtwo} at complex places. With the ninth power, Proposition~\ref{prop:ninth} gives $k\ge12$ at
every place, so only $n=2k-3\ge21$ is used. With the hypothesis for
$n=9$, the argument above applies to $k=6$ as well, since
$2/3>\max(1/2,5/9)$.
\end{proof}

\begin{remark}\label{rem:c04-inputs}
Corollary~\ref{cor:Gtwo} uses the theta and descent results cited
there, and Theorem~\ref{thm:ray} at finite and real places the ingredients
named in its statement. So the first conclusion is classification-free
but not free of those ingredients. The
two variants avoid them.
\end{remark}

\begin{remark}\label{rem:c04-line}
The proof uses the hypothesis only on the line $\Re s=1-2/k$ for ranks
at most $n=2k-3$, that is, on $\Re s=(n-1)/(n+3)$. So it suffices that
for each $n=2k-3$ with $k$ even in the relevant range (so
$n\equiv1\bmod4$, and $n\ge21$ with the ninth power), the
conclusion of Theorem~\ref{thm:av} holds for compact segments of that
line, with the same family of twists and the norm-exponent bound fixed
before the segment. This line lies inside the doubled strip, since
$(n-1)/(n+3)-(1-4/n)=12/(n(n+3))>0$, but to the left of the range
$1-2/n$ of Theorem~\ref{thm:av}, by $2(n-3)/(n(n+3))$. This
nonvanishing of twists, at distance about $2/n$ beyond the range of
Theorem~\ref{thm:av} on one line, follows by applying (I1) to each twist
$\tau\otimes\chi$, a unitary cusp over $F$, as after
Proposition~\ref{prop:doubling15}.
\end{remark}

\begin{remark}\label{rem:c04-ranges}
The range $1-2/n$ in Theorem~\ref{thm:av} is the range of the
first moment over characters of a single prime conductor. It
agrees with the region $\Re\beta\notin[2/n,1-2/n]$ that
Luo obtained for twists of a single cusp over $\Q$
\cite{Lu}. The range of Barthel and Ramakrishnan \cite{BR94} is
$\Re\beta\notin[1/n,1-1/n]$, or
$\Re\beta\notin[2/(n+1),1-2/(n+1)]$ for tempered data. We take
both ranges as summarized in the introduction of
\cite{Wa}. Thus Proposition~\ref{prop:doubling15} requires
roughly twice the published strip width, for a whole finite
collection simultaneously.

The proof of
Corollary~\ref{cor:parity15} shows where this requirement
comes from. At the complex place consider $A_a\times A_b$ with
$0\le a,b<k/2$ and put $m=a+b$. Its standard match
$\boxplus_{j=|a-b|}^m A_j$ has largest rank $2m+1$.
For $m<k/2$ all angular weights on both sides vanish, so
the infinitesimal lists give identical local factors.
For $k/2\le m\le k-2$ the pair has a pole at $m/k$,
where the standard factors are regular. But
$m/k\le 1-2/(2m+1)$ since $(k-m)(2m+1)\ge2k$.
In the final square of Theorem~\ref{thm:ray} the odd power
$X_{k-1}$ moves the defect to $1-1/k$, beyond the first-moment
threshold. Comparisons in which a factor has width at least one
are used in Proposition~\ref{prop:forced15}. They yield the same
real part $1-2/k$ there.
\end{remark}

\begin{corollary}\label{cor:c04-tempered}
Every unitary rank-two cusp $\pi$ over $F$ is tempered at every place.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:T3-every} and the paragraph after the proof of
Proposition~\ref{prop:powers}, every positive integer is available for
$\pi$ (see also the paragraph after the proof of Theorem~\ref{thm:ray}).
The last assertion of Theorem~\ref{thm:ray} gives temperedness at every
place. Alternatively, by (I1), as after Proposition~\ref{prop:doubling15},
the condition of that proposition holds for every odd $n\ge21$, and
Corollary~\ref{cor:doublingfree}, with the ninth power available, gives
the same conclusion without classification ingredients.
\end{proof}

\paperpart{A proposed zero and the geometric hypotheses}\label{part:geometric}

\section{From a proposed zero to two pairings}\label{sec:construction}

\sectionopening{In this section, we examine the geometric approach
proposed by the anonymous author \textit{constantterm} to the standard
ingredient of Proposition~\ref{prop:reduce}. A zero $\rho$ of order $m$
with $1/2<\Re\rho<1$ and a choice of two auxiliary primes
(Subsections~\ref{sec:c04-aux} and~\ref{sec:c04-seven}) give two cusp
forms and two theta tests whose moments have the leading
coefficients~\eqref{eq:label} (Subsections~\ref{sec:c04-periods}
and~\ref{sec:unfold}, Theorem~\ref{thm:leading}). Under the period and
degree identities of Hypothesis~\ref{hyp:geom}, the two resulting
pairings are zero and negative (Proposition~\ref{prop:two},
Subsection~\ref{sec:c04-difference}). Subsection~\ref{sec:haar}
realizes the scalar part of this hypothesis by integration
(Theorem~\ref{thm:haar}).}

We give the local construction and prove the implication from explicit
period, degree and sign hypotheses. The construction of a common
intersection theory satisfying these hypotheses remains open here.
It suffices to work over $\Q$ for the reduction of
Proposition~\ref{prop:reduce}. The scalar calculation also allows a
field of degree $d$.

\subsection{Coordinates and auxiliary primes}\label{sec:c04-aux}

\sectionopening{In this subsection, we fix coordinates attached to the
proposed zero and construct, at an unramified place, a test function
whose Godement--Jacquet integral inserts the multiplier~\eqref{eq:cut}
(Lemma~\ref{lem:cut}). Proposition~\ref{prop:smallrank} chooses two
auxiliary places with $Q(s_0)\ne0$ in ranks at most six and
under~\eqref{eq:aux-size}. Rank seven is treated in
Subsection~\ref{sec:c04-seven}, and the auxiliary places are used in
Theorem~\ref{thm:leading}.}

Let $r\ge2$ and suppose the standard completion of a unitary
cuspidal representation $\pi$ of $\GL_r$ has a zero $\rho$
of order $m>0$ with $1/2<\Re\rho<1$. After a purely imaginary twist
we may assume the central character is trivial on the positive reals,
translating $\rho$ accordingly. At any finite set $S$ containing
the ramified places, $L^S$ has the same order at $\rho$, by the
strict standard bounds in Proposition~\ref{prop:input}. Use the
determinant variable
\[
 a=(r-1)/2,\quad s_0=\rho+a,\quad z=r-s_0,\quad
 \sigma=\Re z,\quad o=m-1,\qquad a<\sigma<r/2.
\]
Thus $z-a=1-\rho$. In this variable write $L(w)=L^S(w-a,\pi)$.

\begin{lemma}[Two simultaneous support restrictions]\label{lem:cut}
At an unramified finite place there is a Schwartz--Bruhat function
$\varphi$ on the space of $r$ by $r$ matrices such that both
$\varphi$ and its Fourier transform are supported on invertible
matrices. For the normalized spherical matrix coefficient $c$,
multiplicative measure giving the maximal compact subgroup volume
one, and additive character of conductor $\mathcal O_v$, its
Godement--Jacquet integral in the unitary variable $u$ is
\[
 Z(u,\varphi,c)
   =L_v(u,\pi)\,P_{\pi,v}(q_v^{-u})\,
                   P_{\pi^\vee,v}(q_v^{-(1-u)}).
\]
\end{lemma}

\begin{proof}
\proofstep{Normalizations}Write $\mathcal O=\mathcal O_v$, $K=\GL_r(\mathcal O)$,
$\phi_0=1_{M_r(\mathcal O)}$ and
\[
 Z(u,\phi,c)=\int_{\GL_r(F_v)}\phi(x)c(x)|\det x|^{u+a}\dd^\times x.
\]
Use the Fourier pairing $\psi(\tr(xy))$ and self-dual measure. Then
$\widehat\phi_0=\phi_0$. We use \cite[(2-7)--(2-10), Theorem
2.4(1)--(4)]{JL} for the unramified representation, trivial twist
and normalized zonal spherical function. With the indicated volume
convention $Z(u,\phi_0,c)=L_v(u,\pi)$ and $Z(u,1_K,c)=1$.
The functional equation compares $Z(1-u,\widehat\phi,c^\vee)$
to $Z(u,\phi,c)$ by the same meromorphic factor for every $\phi$,
where $c^\vee(x)=c(x^{-1})$. Consequently the factor is
$L_v(1-u,\pi^\vee)/L_v(u,\pi)$, by taking $\phi_0$.
A change of multiplicative Haar normalization scales both integrals
equally.

\proofstep{The spherical scalar}Here is a direct check of the spherical scalar. Additive matrix
measure of mass one on $M_r(\mathcal O)$, divided by
$|\det x|^r$, gives $K$ mass $\prod_{j=1}^r(1-q_v^{-j})$ by
counting independent columns. Normalize this mass to one before
taking the product over places. Use the spherical line of normalized
induction for parameters $\alpha_i$ as in
\cite[\S\S1.1.1, 1.2.1]{Ha}. The bi-$K$-invariant operator acts
by the same scalar on the spherical subquotient, since taking
$K$-invariants is exact by averaging and the line is
one-dimensional.

Evaluate on the spherical vector of value one
at the identity. The integral matrices of nonzero determinant
modulo right $K$ have upper triangular representatives with
diagonal $\varpi^{d_i}$, $d_i\ge0$, and entries in row $i$
above the diagonal chosen modulo $\varpi^{d_i}$. Indeed use
column operations starting at the last row to put its ideal
generator in the last position, then proceed on the kernel of
this row. Adding earlier columns reduces the entries above each
pivot from bottom to top. The lattice of columns determines the
successive ideals and each reduced lift uniquely.

There are
$q_v^{\sum_i (r-i)d_i}$ representatives per diagonal and each
coset has mass one. The inducing characters and the square root
of the upper triangular modulus give
$\prod_i\alpha_i^{d_i}q_v^{-(r+1-2i)d_i/2}$, since the modulus
is the product of the absolute ratios of diagonal entries for
$i<j$. Including the determinant power gives the sum
$\sum_{d_i\ge0}\prod_i(\alpha_i q_v^{-u})^{d_i}=L_v(u,\pi)$
for large $\Re u$. This verifies the normalization independently
of the choice of Haar measure in a local functional equation.

\proofstep{A sum of translations}There is a finite sum $A$ of right translations with scalar
coefficients such that $A\phi_0=1_K$. Indeed an integral matrix is
invertible modulo the maximal ideal precisely when its rows span
the residue vector space. Exclude the union of the conditions
that all rows lie in a fixed proper subspace by inclusion-exclusion.
For each intersection the rows are constrained to a full lattice,
the inverse image of a subspace. Lifting a basis adapted to that
subspace and multiplying the complementary basis vectors by a
uniformizer exhibits its indicator as $\phi_0(xb)$ with $b$
invertible. Let $B=\mathcal F^{-1} A\mathcal F$ for the given Fourier
transform. Under this pairing a right translation becomes a left
translation with an absolute determinant scalar, by change of
variables. Thus $A$ and $B$ commute. Set $\varphi=BA\phi_0$.
It is a sum of left translates of $1_K$ and its transform is a sum
of left translates of $1_K$ as well, since
$\widehat\varphi=(\mathcal F A\mathcal F^{-1})A\phi_0$.

\proofstep{Conclusion}For any bi-$K$-invariant $\phi$, the ratio
$Z(u,B\phi,c)/Z(u,\phi,c)$, interpreted by cross-multiplication,
is independent of $\phi$. For a summand $\phi(bx)$, substitute
$y=bx$ and average $c(b^{-1}ky)$ over $k\in K$. This average
is $c(b^{-1})c(y)$, since averaging in the representation projects
onto the one-dimensional fixed space \cite[\S1.1.1, p.~1]{Ha}. The other scalar is
$|\det b|^{-u-a}$. This proves the assertion first in absolute
convergence, then by continuation. Take successively $\phi=1_K$
and $\phi=\phi_0$. Since $\widehat{B\phi_0}=1_K$, the functional
equation gives
\[
 Z(u,B\phi_0,c)=\frac{L_v(u,\pi)}{L_v(1-u,\pi^\vee)},\qquad
 Z(u,\varphi,c)=\frac{1}{L_v(1-u,\pi^\vee)} .
\]
This is the stated formula.
\end{proof}

At two auxiliary good places $V$ this operation inserts the multiplier
\begin{equation}\label{eq:cut}
 Q(w)=\prod_{v\in V}P_{\pi,v}(q_v^{-(w-a)})
                     P_{\pi^\vee,v}(q_v^{-(r-w-a)}).
\end{equation}
Unit modulus of good roots suffices for $Q(s_0)\ne0$. The first
polynomials are nonzero already by the strict standard bound.
The second only require avoidance of one complex reciprocal root
$q_v^{1-\rho}$ for the dual.

\begin{proposition}\label{prop:smallrank}
For $2\le r\le6$ one can choose two such places outside any fixed
finite set without assuming temperedness. Over $\Q$ this gives
two distinct rational auxiliary primes. In any rank the same is
true if
\begin{equation}\label{eq:aux-size}
  1-\Re\rho\ge\frac12-\frac1{2\lfloor r/2\rfloor}.
\end{equation}
At equality, with $k=\lfloor r/2\rfloor$, even the set $\mathcal B$
of unramified places having a dual root of modulus at least
$q_v^{1-\Re\rho}$ has upper Dirichlet density at most $1/k$.
\end{proposition}

\begin{proof}
\proofstep{The bound~\eqref{eq:aux-size}}Write $t=1-\rho$, $\delta=\Re t>0$, $M=\pi^\vee$ and
$k=\lfloor r/2\rfloor$. First we prove~\eqref{eq:aux-size}
suffices. At an unramified place $\#\{\alpha:|\alpha|>1\}\le k$
for the roots $\alpha$, by pairing each root $\alpha$ with
$1/\bar\alpha$. If one has modulus $q_v^\delta$, then for some
$1\le j\le k$,
\[
  |a_M(v,j)|\gg_r q_v^{j\delta}
\]
at all sufficiently large such places. To see this, divide
the roots above one by their largest modulus and extend by zeros
to $k$ entries. On the compact set of such normalized tuples
with maximum modulus one, the largest of the first $k$ absolute
power sums has positive minimum. If all were zero, logarithmic
differentiation of $\prod_i(1-\alpha_i U)$ would show that
all its coefficients in degrees $1,\ldots,k$ vanish, an
impossibility. Undo the scaling and absorb the at most $r$
bounded contributions.

Under strict inequality in~\eqref{eq:aux-size} choose
$\epsilon>0$ so that $k(1+\epsilon-2\delta)<1$. The self-pair
series in Lemma~\ref{lem:boundary} at $1+\epsilon$ gives
$\sum_v q_v^{-1}<\infty$, the sum over these places.
The full sum diverges by the pole of $\zeta_F$ at one,
since the terms of its Euler logarithm with $j\ge2$ are bounded
there by comparison with $\sum_{n\ge2}n^{-2}$. This proves the
strict case, including $r=2,3$ for every $\delta>0$.

\proofstep{The endpoint}
Now $2\delta=1-1/k$ and $k\ge2$ since $\delta>0$.
Fix $0<\xi<1$. On the compact set of normalized tuples above,
let $p_j$ be the sum of the $j$-th powers. If $p_1,\ldots,p_{k-1}$
vanish, the polynomial with these $k$ roots has the form
$X^k-c$, by the same logarithmic differentiation. A root of
modulus one forces $|c|=1$, so $|p_k|=k$. By compactness
there exists $\gamma>0$ such that
\[
 \max_{1\le j<k}|p_j|<\gamma
                 \quad\Longrightarrow\quad |p_k|>k-\xi/2 .
\]
For $v\in\mathcal B$ the scaling modulus is at least $q_v^\delta$.
Where the antecedent fails, some $j<k$ has
$|a_M(v,j)|\ge(\gamma/2)q_v^{j\delta}$ outside a finite set.
These places have convergent reciprocal norm sum by the strict
argument with $(k-1)(1+\epsilon-2\delta)<1$.

On the remaining set $\mathcal B_\xi$, discarding finitely
many small norms to absorb the bounded roots, we have
$|a_M(v,k)|\ge(k-\xi)q_v^{k\delta}$. For $h>0$ tending to
zero take just the $k$-th prime-power terms of the self-pair
logarithm at $1+h/k$. Positivity and the simple pole at one give
\[
 \frac{(k-\xi)^2}{k}\sum_{v\in\mathcal B_\xi} q_v^{-1-h}
 \le \sum_{v\notin S}\sum_{j\ge1}
       \frac{|a_M(v,j)|^2}{j q_v^{j(1+h/k)}}
 =\log(1/h)+O(1),
\]
where the fixed omitted set $S$ is removed also from
$\mathcal B_\xi$. Here $k(1-2\delta)=1$. Divide by $\log(1/h)$
and take the upper limit. Restoring the discarded places
does not change it. Letting $\xi$ decrease to zero gives
the upper density $1/k$ claimed for $\mathcal B$. The full
set has density one by the same zeta calculation, leaving
infinitely many eligible places.

\proofstep{Deletion of two roots}We give an exterior power argument for the remaining small ranks.
Its general form specifies the required ingredient for higher ranks.
Suppose almost every place fails the test. Put
\[
  A=\nu^{-t},\qquad B=\nu^{\bar t},\qquad
  \eta=\omega_M/(AB),\qquad n=r-2,
\]
so $\eta$ is unitary. At every place outside a sufficiently
large finite set $S$ the parameters of $M$ contain $A_v,B_v$,
with values $q_v^t,q_v^{-\bar t}$ on a uniformizer.
Indeed the first is the exact unwanted root and the second is
forced by unitarity. Delete one copy of each and denote the
remaining $n$-element multiset by $U_v$. Write $U$ for this
collection. We assume no automorphy of $U$. Its determinant
is $\eta$ at these places.

For $j\ge0$ let $\bigwedge^j U_v$ denote the multiset of products
over $j$-element subsets of indices. Degree zero gives the single
entry one. In all the following Euler products omit $S$.
For any character $C$ and $0\le b\le n$ we have
\begin{equation}\label{eq:deleteAB}
 L^S(u,C\otimes{\textstyle\bigwedge}^b U)
 =
 \prod_{j=0}^b\prod_{i=0}^{b-j}
 L^S\big(u, CA^i B^{b-j-i}\otimes{\textstyle\bigwedge}^j M
           \big)^{(-1)^{b-j}} .
\end{equation}
Indeed in the ring of formal integer sums of nonzero complex
numbers with multiplication $[x][y]=[xy]$, take the degree-$b$
coefficient of
\[
 \prod_{\alpha\in U_v}(1+[\alpha]X)
  =\frac{\prod_{\alpha\in M_v}(1+[\alpha]X)}
          {(1+[A_v]X)(1+[B_v]X)}.
\]
Multiplying the entries by $C_v$ and turning formal addition
into multiplication of local Euler factors proves the identity.
All products converge absolutely sufficiently far to the right.
Complementation of subsets gives the alternative expression
\begin{equation}\label{eq:complement}
 L^S(u,{\textstyle\bigwedge}^k U)
       = L^S(u,\eta\otimes{\textstyle\bigwedge}^{n-k} U^\vee).
\end{equation}
In the right hand side use~\eqref{eq:deleteAB} for the dual
multisets with $A^{-1},B^{-1}$.

\proofstep{Two expansions}Consider the two expansions at $u_*=1+kt$. In the first, for
$b=k,C=\id$, the term $j=0,i=k$ is
$\zeta_F^S(u-kt)^{(-1)^k}$, with order $(-1)^{k+1}$.
All other degree zero terms are regular and nonzero since
$\delta>0$. For $j>0$ the real part of the argument after
removing norm shifts is at least $1+j\delta$. In the second
expansion $b=n-k<k$, so even the degree zero terms are evaluated
strictly to the right of one and all terms of positive degree
are evaluated at real parts at least $1+(k-b+j)\delta$.
In both expansions all terms of degree one are thus regular
and nonzero, by Lemma~\ref{lem:boundary}. Twisting a cusp by
the unitary character $\eta$ preserves cuspidality.

\proofstep{Ranks four and five}In degree two it suffices on the first side to know that
$L^S(u,\bigwedge^2 M)$ has no zero for $\Re u>1$.
In fact for any unitary character $\chi$,
\begin{equation}\label{eq:altsquare}
 L^S(u,\chi\otimes{\textstyle\bigwedge}^2 M)
  =\frac{L^S(u,M\times(M\otimes\chi))}
         {L^S(u,\chi\otimes\operatorname{Sym}^2 M)} .
\end{equation}
This is the partition into strict and weak pairs of indices.
The numerator is regular and nonzero in that half-plane.
By \cite[Theorem 7.1, p.~49]{Tak} the denominator is holomorphic
there. The theorem applies to a cusp with unitary central character
and a unitary twisting character in the Satake normalization on
pp.~1--2. We include the places at infinity, the primes over two
and the ramified places in $S$. Further omissions multiply the
denominator by entire polynomials in the local variables.
Consequently the meromorphic quotient cannot have a zero there.
For $r=4,5$ one has $k=2$ and $n-k\le1$.
The first expansion of~\eqref{eq:complement} thus has a pole at
$u_*$, while the second is regular and nonzero. This is impossible.

\proofstep{Rank six}For $r=6$ we have $k=3$, $n-k=1$. Now the term $j=0,i=3$
gives a zero. The degree two factors occur with negative
powers, so by~\eqref{eq:altsquare} cannot give a pole.
The degree three term $L^S(u,\bigwedge^3 M)$ is holomorphic
at $u_*$ by \cite[Theorem 3.2, p.~264]{GR}. Here $M$ is a
cuspidal representation of $\GL_6(\A_F)$ with normalized
central character on positive reals, the additional twisting
character is trivial and only its unramified partial function
is needed. The possible exceptional pole at one is outside
$\Re u>1$. Further deletions preserve holomorphy. Hence the
first side vanishes while its alternative expression is regular
and nonzero. In all these comparisons the equality holds by
meromorphic continuation from the common domain of absolute
convergence. This proves the proposition.
\end{proof}

\begin{remark}\label{rem:c04-higher}
In arbitrary rank $r\ge4$ a sufficient hypothesis is that the
partial exterior powers of degrees $2$ through $\lfloor r/2\rfloor$
of $M$ and $M^\vee$, including twists by $\eta$, are holomorphic
and nonzero on $\Re u>1$ for all sufficiently large omitted
sets. The only nonzero order in the two expansions would be
$(-1)^{k+1}$ on the first side. No such general hypothesis
is used for the cases proved above.
\end{remark}

\begin{remark}\label{rem:c04-weak}
There is a different argument.
Applying the first matching of Statement~\ref{hyp:weak} as in Theorem~\ref{thm:ring},
choose a fixed integer $j>1/(2\delta)$. Outside the finite
exceptional set of the first $j$ products, a root of the dual
of modulus $q_v^\delta$ would have $j$-th power of modulus
greater than $q_v^{1/2}$ in a unitary standard list.
Proposition~\ref{prop:input} excludes this. Thus auxiliary primes
exist in all ranks by this matching, without a bound of one
at every unramified place.
\end{remark}

\subsection{Auxiliary places in rank seven}\label{sec:c04-seven}

\sectionopening{In this subsection, we extend the exterior cube
argument of Proposition~\ref{prop:smallrank} to rank seven, using the
multiplicity of the proposed zero (Proposition~\ref{prop:seven}). The
required bound on the poles of the partial exterior cube to the right
of one comes from the constant term of an Eisenstein series on
$\mathrm{GE}_7$ (Lemma~\ref{lem:e7}).}

\begin{lemma}\label{lem:e7}
Let $M$ be a unitary cuspidal representation of $\GL_7(\A_F)$
and $C(s)=L^S(s,\bigwedge^3 M)$ with the archimedean and
ramified places omitted. For real $s>1$ the ratio
$C(s)/C(s+1)$ has at most a simple pole. If $C$ has a pole
at a real $s>1$, then $M=\chi\otimes N$ for a character
$\chi$ with $\chi^3=1$ and a self-dual cusp $N$ with
trivial central character.
\end{lemma}
\begin{proof}
\proofstep{The Eisenstein series}We spell out why the pole order bound applies away from one.
First take $M$ trivial on the positive central scalars, and work
throughout $\Re s>1$. Use the split group $\mathrm{GE}_7$ and
the maximal parabolic
with Levi $\GL_7\times\GL_1$ of \cite[\S\S4.1--4.2]{HL}.
Use the cuspidal inducing data $M\otimes\id$ on the Levi.
The induction is normalized, with parameter $s$ times the
second fundamental weight. Its pairing with the omitted
simple coroot is $s$, and it vanishes on the other simple
coroots of the derived group. Thus this is the positive
rank-one parameter. A difference along a character of
the whole group merely multiplies the series by a nonvanishing
norm power and has no effect on pole orders.

By \cite[Lemma 4.2.1 and (4.2.2), p.~4414]{HL}, the partial
scalar in the nonidentity constant term is
\begin{equation}\label{eq:HL}
 \frac{C(s)}{C(s+1)}
 \frac{L^S(2s,M^\vee\otimes\omega_M)}
      {L^S(2s+1,M^\vee\otimes\omega_M)}.
\end{equation}
The second ratio is regular and nonzero in this region by
Lemma~\ref{lem:boundary}.

\proofstep{The simple pole bound}For the simple pole bound we use the general theorem on
Eisenstein series induced from a unitary cusp on a maximal
parabolic, as stated in \cite[\S2.2, pp.~6--7,
(2.5)--(2.8)]{Jiang}. For a $K$-finite section its poles in
the positive half-plane are at most simple. Integration over
the compact unipotent quotient and subtraction of the identity
section give the same bound for the standard global intertwining
operator. Equivalently use the constant term formula (2.7)
there. The fixed-level smooth form of this bound follows
from \cite[Theorem 1, Corollary 2 and the paragraph following
it, pp.~5--6]{Lap}. In the compact realization on a small
parameter disc one polynomial clears the poles and gives a
continuous family on smooth sections, with a uniform bound by
a continuous seminorm. Hence each Laurent coefficient is a
continuous linear map, by integration around a circle.

\proofstep{Density of $K$-finite sections}The $K$-finite sections are dense for this topology. In fact,
realize the compact archimedean group by faithful unitary
matrices of size $l$, averaging an inner product to do so.
Use the normalized powers of $(1+\Re\tr(k)/l)/2$ as convolution
kernels. They are nonnegative with integral one after normalization,
are finite sums of matrix coefficients, and concentrate at the
identity. Outside any neighborhood their unnormalized base has
maximum strictly less than its minimum on a sufficiently small
neighborhood of the identity. Smooth convergence follows by
continuity of translation in each smooth seminorm on the compact
group. At fixed finite level the compact orbit at the finite places
already spans a finite dimensional space. Laurent coefficients
of order below $-1$ therefore vanish on all smooth sections.

\proofstep{Sections on the open cell}Fix $\Re s_1>1$. For each place of $S$ take a local section supported
modulo the parabolic in a compact subset of the open Bruhat cell.
In the coordinate $w^{-1}n$ of the intertwining integral
prescribe a smooth compactly supported scalar of integral one
times a fixed nonzero smooth vector of the inducing representation
at $s_1$. This is possible since the cell is parametrized modulo
the parabolic by the integration group, and extension by zero
is smooth. Continue by fixing the restriction to the maximal
compact group. On the cell the integrand acquires only a
holomorphic norm power on a fixed compact set. Hence evaluation
of the intertwining integral at the identity is holomorphic and
nonzero at $s_1$. Choose a continuous linear functional nonzero
on this vector.

Take spherical sections elsewhere. By the product
formula for the intertwining operator, first far to the right
and then by continuation, the corresponding evaluation is
\eqref{eq:HL} times the product of the local evaluations, up to
a fixed nonzero normalization of measures. The latter product
cannot cancel a pole at $s_1$. More explicitly, dividing the
continued global evaluation by that product gives continuation of
the scalar, since on an open cell the compact-support integrals
are entire and this product is not identically zero. Choices at
different points agree by meromorphic uniqueness. This proves
the order bound for the ratio. Recover $C(s)$ by multiplying
$C(s+N)$, taken in the convergence region, by the first $N$
successive ratios at $s,s+1,\dots,s+N-1$.

\proofstep{Twists and the last assertion}For general unitary $M=M_0[\ii\tau]$ with $M_0$ normalized,
the cube translates by $3\ii\tau$, and the standard argument
$2s$ by $6\ii\tau$, since
$M^\vee\otimes\omega_M=(M_0^\vee\otimes\omega_{M_0})[6\ii\tau]$.
Thus the ratio bound continues to hold. For the final assertion
use \cite[\S4.2, Proposition~4.2.3, Corollary~4.2.6 and
Lemma~4.2.9, pp.~4414--4416]{HL} with trivial auxiliary character
and the pole on the real positive axis. To see why a denominator
cannot hide all poles, take the last pole among $s+j$, $j\ge0$.
There the ratio has a pole, and the nonvanishing sections just
used detect it in the constant term. Equivalently one can apply
the stated Lemma~4.2.9 directly to the partial cube.
Enlarging $S$ preserves the necessity of the twist condition,
since extra omissions multiply by entire factors.
No general holomorphy of the exterior cube to the right of one
is used.
\end{proof}

\begin{proposition}\label{prop:seven}
For rank seven the auxiliary places of Proposition~\ref{prop:smallrank}
exist over $\Q$. Over a number field the same conclusion holds
unless the central-normalized zero is real, $\pi$ is self-dual
with trivial central character and, writing $\delta=1-\Re\rho$,
\[
 0<\delta<1/3,\qquad
 \ord_{1-\delta}\zeta_F+\ord_{1-2\delta}\zeta_F\ge m .
\]
\end{proposition}
\begin{proof}
\proofstep{A pole of the cube}Suppose the choice fails. The endpoint just proved
gives $\delta<1/3$. Use $M=\pi^\vee$, $A,B,t$ from the
proof of Proposition~\ref{prop:smallrank}. The comparison for $k=3,n=5$ forces a pole
of the exterior cube at $1+3t$. Indeed by~\eqref{eq:deleteAB}
the first expansion has a zero there if the cube has no pole.
In the complementary expansion $b=2$ and the only factor not
already regular and nonzero is the twisted exterior square of
$M^\vee$, which cannot have a zero by~\eqref{eq:altsquare}. So the second
side has order at most zero, while without a pole of the cube the first
side has order at least one.

\proofstep{Reduction to a self-dual cusp}Apply Lemma~\ref{lem:e7} to $M[\ii\Im t]$ at $1+3\delta$,
since twisting translates the cube variable by $3\ii\Im t$.
The central character after this twist must be of order
dividing three. On positive reals it was trivial before the
twist. Thus $\Im t=0$ and
$M=\chi\otimes N$ with $N,\chi$ as in the lemma.
We now have $A=\nu^{-\delta}$ and $B=A^{-1}$.

\proofstep{Exterior squares of $N$}We use formal sums of local lists, with multiplication by
tensor product and negative signs interpreted as reciprocal
Euler factors. Write $E_N=\bigwedge^2 N$. For this odd-rank cusp its partial function and its twists by
$\chi$ and by unitary norm powers are entire. Indeed each of these
characters $\chi^a\nu^{\ii y}$ is a square $\mu^2$, with $\mu=\chi^{2a}\nu^{\ii y/2}$ since $\chi^3=1$,
and $L^S(s,\bigwedge^2N\otimes\mu^2)=L^S(s,\bigwedge^2(N\otimes\mu))$ with
$N\otimes\mu$ cuspidal of rank seven. The completed exterior square
of a cusp of odd rank is entire by \cite[Theorem~0.2(2)]{Kim}, and
removing finitely many local factors, whose reciprocals are
entire, preserves this. (The same also follows from
\cite[\S6, Theorem 6.2, pp.~44--45]{Belt} for all unitary twists.)
These functions are nonzero on $\Re s>1$ by~\eqref{eq:altsquare}; the value at $s=1$ needed below is treated separately. Include in $S$ all places ramified
for the twists.

\proofstep{The case $\chi\ne\id$}Suppose $\chi\ne\id$. At a good place where
$u=\chi_v(\varpi_v)\ne1$, put $a=q_v^\delta$.
The roots of $N$ are
\[
        1,\quad ua,\ u^2a,\ u/a,\ u^2/a,\quad x,\ x^{-1}.
\]
In fact $u^{-1}a,u^{-1}/a$ occur by construction, and their
inverses occur by self-duality. The remaining three roots are
inversion invariant with product one, which forces the entry one.
For the above list the second elementary symmetric function is
$(1-a-a^{-1})(\tr N_v-1)$. Indeed put $H=a+a^{-1}$ and
$X=x+x^{-1}$. The four middle entries have sum $-H$ and
second elementary symmetric function $H^2-1$. Adding the other
three entries gives $H^2+X-H-HX=(1-H)(X-H)$.

The same calculation applies to the $l$-th powers whenever
$u^l\ne1$. When $u^l=1$ multiplication by $1-u^l$ gives zero.
Thus the following identity holds for every power trace at
every good place,
\[
     (1-\chi)E_N=(1-\chi)(1-A-B)(N-1).
\]
It gives equality of the corresponding partial functions by
logarithmic expansion first far to the right. At $s=1+\delta$
the left hand side has order zero. On the right $A$ gives a
simple pole, and all factors containing $N$ are nonzero and
regular by Lemma~\ref{lem:boundary}, including those evaluated
at one. The same holds for the remaining character factors,
including $\chi$ at one since $\chi\ne\id$. This contradiction
gives $M=N$.

\proofstep{The case $M=N$}Now $M$ is self-dual with determinant one, and outside $S$
its parameters split as $1+A+B+V$ with $V$ a four-element
self-dual list of determinant one. Write
$E=\bigwedge^2 M$, $C=\bigwedge^3 M$ as local lists. Then
\begin{equation}\label{eq:7cube}
 C=(1+A+B)E-
       \Big(\sum_{j=-2}^2 A^j\Big) M+\sum_{j=-3}^3 A^j .
\end{equation}
Indeed for $H=1+A+B$ we have $\bigwedge^2 H=H$,
$\bigwedge^3 H=1$ and $\bigwedge^3 V=V$. Eliminating
$\bigwedge^2 V$ between
$E=\bigwedge^2 V+HV+H$ and
$C=V+H\bigwedge^2 V+HV+1$ gives~\eqref{eq:7cube}.

\proofstep{Orders at $1+\delta$}At $s=1+\delta$ the first term on the right gives a product
of three regular nonzero factors. For the one at argument one,
the numerator in~\eqref{eq:altsquare} has a simple pole by
self-duality and the denominator at most a simple pole by
\cite[Theorem 7.1]{Tak}. Holomorphy of the quotient at one, which holds since the partial
odd-rank exterior square is entire by \cite[Theorem~0.2(2)]{Kim} as
above, proves the assertion.

The second term gives reciprocal standard factors. All are
regular and nonzero except the one at $1-\delta=\rho$.
As $M=\pi$, this gives a pole of order $m$ after inversion.
The last term gives a simple pole from $A$ offset by exactly
$e=\ord_{1-\delta}\zeta_F+\ord_{1-2\delta}\zeta_F$ zeros
from $A^2,A^3$.
The deleted zeta factors are nonzero at these arguments because
$0<\delta<1/2$. For $F=\Q$ the required nonvanishing follows
from the positive alternating series
$\sum_{j\ge1}(-1)^{j-1}j^{-s}=(1-2^{1-s})\zeta(s)$ for
$0<s<1$. The identity continues from $s>1$ by grouping adjacent
terms, whose differences are locally uniformly summable on
$\Re s>0$.

\proofstep{Conclusion}If $e<m$, the partial cube has a pole of order
$1+m-e\ge2$ at $1+\delta$.
At $2+\delta$ every factor of~\eqref{eq:7cube} is regular
and nonzero, since the smallest shifted real argument is
$2-2\delta>1$. Restoring finitely many further omitted good places multiplies
the partial cube by local cube factors. These have no zeros, so they cannot lower the pole order at
$1+\delta$. They are regular at $2+\delta$ because the cube roots have
modulus below $q_v^{3/2}<q_v^{2+\delta}$. So the minimal partial cube
has a pole of order at least $1+m-e$ at $1+\delta$ and is regular and
nonzero at $2+\delta$. This contradicts the simple pole bound of
Lemma~\ref{lem:e7}, and proves the proposition.
\end{proof}

\subsection{Periods, moments and leading coefficients}\label{sec:c04-periods}

\sectionopening{In this subsection, we define the periods $P_H$, the
moments $M_H$ and the leading coefficient $\lambda(g)$ of a theta test,
and show that a factorization~\eqref{eq:germ} of the moments gives
the normalization~\eqref{eq:label} of $\lambda$ and of its companion
(Lemmas~\ref{lem:c04-moments}, \ref{lem:c04-leading}
and~\ref{lem:c04-companion}). The factorization is proved over $\Q$ in
Subsection~\ref{sec:unfold}, and~\eqref{eq:label} enters
Hypothesis~\ref{hyp:geom}.}

Let $G=\GL_r(\A_F)$, $v(g)=\nu(\det g)$, $g^*={}^tg^{-1}$, and
$e_u$ be the central scalar with real value $\exp(u/(rd))$ at
infinity and one at finite places. Thus $v(e_u)=\e^u$ and $e_u^*=e_{-u}$.
For a function $H$ on $G$ consider periods and moments
\[
 P_H(u)=\int f(\gamma) H(e_u\gamma)\dd\gamma,\qquad
 M_H(w)=\int_{\R}P_H(u)\e^{wu}\dd u.
\]
The first integral is on $\GL_r(F)\backslash\ker v$, for invariant
measure and a specified central-normalized cusp form $f$. Only
left-invariant $H$ on the rational quotient are used. In this
subsection assume absolute convergence of the periods in question
and integrability of $|P_H(u)|\exp(C|u|)$ for each $C>0$.

\begin{lemma}\label{lem:c04-moments}
Under these assumptions $M_H$ is entire and
\begin{equation}\label{eq:mom}
 M_{H(e_t\,\cdot)}(w)=\e^{-tw}M_H(w),\qquad
 M_{(\log v)H}(w)=M'_H(w).
\end{equation}
\end{lemma}

\begin{proof}
Integrability of $|P_H(u)|\exp(C|u|)$ for every $C>0$ makes $M_H$
entire. The first equality is a translation of the integration
variable. For the second, $v(\gamma)=1$ and exponential integrability
allows differentiation under the integral.
\end{proof}

For a matrix test
$\Psi$ put
\[
 \Theta_g(\gamma)=\sum_{X\in M_r(F)}\Psi(gX\gamma),\quad
 \lambda(g)=M_{\Theta_g}^{(m)}(z),\quad
 R(H)=M_H^{(o)}(z).
\]
The symbol $R$ is a derivative, even when called a residue below.
The ordinary tests should satisfy $\ord_zM_{\Theta_g}\ge m$. In particular
$\lambda(e_tg)=\e^{-tz}\lambda(g)$ by~\eqref{eq:mom} and centrality.
We call $\lambda$ the \emph{leading coefficient} of the test. The
companion test uses its own cusp form and leading coefficient
$\lambda'$.

\begin{lemma}\label{lem:c04-leading}
Suppose the reflected zeta integrals for the chosen tests have the
factorization
\begin{equation}\label{eq:germ}
 M_{\Theta_g}(w)=v(g)^{-w}\,
    c\,L(r-w)Q(r-w)B_{g^{-1}}(r-w)
\end{equation}
near $z$, where $B_h$ is holomorphic near $s_0$ and $B_1(s_0)\ne0$,
with
\[
 c=\big((-1)^m L^{(m)}(s_0)Q(s_0)\big)^{-1}.
\]
Then $\lambda(g)=v(g)^{-z}B_{g^{-1}}(s_0)$.
\end{lemma}

\begin{proof}
Apply Leibniz's rule to the $m$-th derivative at $w=z$. Every term
except the one differentiating $L$ all $m$ times is zero, and
reflection gives the sign $(-1)^m$.
\end{proof}

The factorization~\eqref{eq:germ} is an additional global period
identity. The inverse in the subscript comes from replacing $x$ by
$gx$ when unfolding on invertible matrices. The factor
$\nu(\det g)^{-w}$ comes from the same substitution. The conjugate
identity at the remaining places can be seen on integrals of the
following form.

\begin{lemma}\label{lem:c04-companion}
Let $B_h(w)=\int_U \Phi(x)f_0(h^*x)v(x)^w\dd^\times x$
with $U$ a measurable set stable under $*$ containing a
neighborhood of $1$, $\Phi$ compactly supported in the
invertible locus and $f_0$ continuous. Let $B'_h$ be the companion
integral, with $\overline{f_0(x^*)}$ as form and
$v(x)^{-2\Re s_0}\overline{\Phi(x^*)}$ as test. Then
$B'_{h^*}(s_0)=\overline{B_h(s_0)}$. If $f_0(1)\ne0$, a nonnegative
test of positive integral supported sufficiently close to $1$
gives $B_1(s_0)\ne0$.
If~\eqref{eq:germ} holds for both tests, then
\begin{equation}\label{eq:label}
 \lambda(1)\ne0,\qquad
 \lambda'(g^*)=v(g)^{2\sigma}\overline{\lambda(g)}.
\end{equation}
\end{lemma}

\begin{proof}
The map $*$ preserves Haar measure, since it is an involutive
automorphism. Replacing $x$ by $x^*$ in the companion gives
$B'_{h^*}(s_0)=\overline{B_h(s_0)}$, because
$2\Re s_0-s_0=\overline{s_0}$. For the nonvanishing take the real
part after rotating the value at $1$ to be positive. The companion
has the same good multiset as the original form by unitarity, since
conjugation followed by inversion preserves the multiset. Applying
Lemma~\ref{lem:c04-leading} to both tests yields~\eqref{eq:label}.
\end{proof}

The test at infinity can be supported in a compact neighborhood of
$1$ consisting of invertible matrices before the Fourier reflection.
Its support then has smallest singular value bounded below.
Lemma~\ref{lem:cut} treats the two finite support requirements.
The local identity alone does not give the global period factorization
or the uniform estimates for infinite families of tests.

\subsection{The two leading periods over the rationals}\label{sec:unfold}

\sectionopening{In this subsection, we prove the
factorization~\eqref{eq:germ} for two chosen tests when $F=\Q$, and
hence~\eqref{eq:label} (Theorem~\ref{thm:leading}). The finite cuts
of Lemma~\ref{lem:cut} serve two purposes. They exclude singular
rational matrices on both sides of Poisson summation, and they
preserve a nonzero leading term at the proposed zero. The auxiliary
primes come from Propositions~\ref{prop:smallrank}
and~\ref{prop:seven}.}

\begin{theorem}\label{thm:leading}
Let $\pi,\rho,r,s_0,z,m$ be as above over $\Q$. Assume that two
auxiliary primes outside the finite exceptional set of a normalized cusp vector
can be chosen with $Q(s_0)\ne0$. There are two cusp forms and two
Schwartz--Bruhat tests giving~\eqref{eq:label}. For these tests,
at every $g$, both Mellin transforms $M_{\Theta_g}$ are entire and
satisfy $M_{\Theta_g}^{(j)}(z)=0$ for $0\le j<m$. The tests and their Fourier transforms are
supported on invertible matrices at the two primes. Their Fourier
transforms at infinity are supported in compact subsets of
$\GL_r(\R)$. The auxiliary-prime hypothesis holds for
$2\le r\le7$ and whenever~\eqref{eq:aux-size} holds.
\end{theorem}

\begin{proof}
\proofstep{The cusp vector}Choose a nonzero decomposable $K$-finite cusp vector $b$ of $\pi$
invariant under $K_p=\GL_r(\mathbb Z_p)$ outside a finite set $S$,
using \cite[Theorem 3.2 and Corollary 3.2.1, pp.~23--24]{Co}.
Fix the two auxiliary primes $V$ outside this set before normalizing
the vector. Choose $h$ with $b(h)\ne0$, then a rational invertible
matrix $q$ as close as necessary to $h_\infty$ and in $h_p K_p$
for $p\in V$. For this approximation clear denominators in the
two finite conditions, reduce them to congruences on the entries,
then allow a further denominator $D$ prime to both primes.
The Chinese remainder theorem gives each numerator in a residue
class with fixed modulus, so the mesh at infinity tends to zero
as $D\to\infty$. Invertibility holds in a small real neighborhood.
For $x=(q_\infty,h_f)$ we still have $b(x)\ne0$, by continuity.

The translate by $q^{-1}x$ has value $b(x)$ at one, is unchanged
in its real type and remains spherical at the two chosen primes.
Rescale to obtain $f_0(1)=1$ and enlarge $S$ away from $V$ for
the remaining translated places. The vector is bounded by rapid
decrease modulo the center \cite[Theorem 2.2, p.~20]{Co} and
unitarity of the central character.

\proofstep{Measures}Use multiplicative Haar measures with $K_p$ of volume one and
choose the measure on $\ker v$ by the decomposition $g=e_u\gamma$
with measure $\dd u\dd\gamma$. On the rational quotient use counting
measure on the rational subgroup for unfolding. The decomposition
is a direct product since $e_u$ is central. For Fourier transforms
use the entrywise pairing $\tr({}^tXY)$ and the character of
$\A_\Q/\Q$ with real component $\e^{2\pi\ii x}$ and finite
components $\e^{-2\pi\ii\{x\}_p}$, with $\{x\}_p$ the class modulo
$\mathbb Z_p$ represented by a rational of $p$-power denominator
modulo $\mathbb Z$. Use Lebesgue measure at infinity and give
$\mathbb Z_p$ volume one. The entrywise transform differs from the
trace transform in Lemma~\ref{lem:cut} by transposing the value,
which preserves the invertible locus.

\proofstep{The tests}Let $\Phi$ be a product of matrix tests. At the good primes outside
$V$ take $1_{M_r(\mathbb Z_p)}$. At $p\in V$ take the bi-$K_p$
average of the function in Lemma~\ref{lem:cut}. Both support
restrictions persist because the Fourier transform converts left
and right actions of $K_p$ into actions of $K_p$. The integral
against the spherical coefficient is unchanged by its bi-invariance.
At the places in $S^+=S\cup\{\infty\}$ take a nonnegative smooth
compactly supported test $\Phi_{S^+}$ in the invertible locus near
the identity, positive there. Write $x$ also for the element of
$G$ obtained by extending an $S^+$-tuple by identities, and put
\[
 B_h(s)=\int_{\prod_{v\in S^+}\GL_r(\Q_v)}
             \Phi_{S^+}(x) f_0(h^* x) v(x)^s\dd^\times x .
\]
Choose the support small enough to give $B_1(s_0)\ne0$ as above.
These integrals are entire by compact support.

\proofstep{Poisson summation}Let $\Psi$ have Fourier transform $c\Phi$ with $c$ as in
\eqref{eq:germ} and use $f(\gamma)=f_0(\gamma^*)$ in the periods.
Inverse transpose takes rational points to rational points and
unipotent radicals to those of opposite parabolics, so the cusp
condition is preserved. For every $g,\gamma\in G$,
\begin{equation}\label{eq:squarepoisson}
 \Theta_g(\gamma)
  =(v(g)v(\gamma))^{-r}
       \sum_{X\in M_r(\Q)}\widehat\Psi(g^* X\gamma^*).
\end{equation}
Indeed the linear map $X\mapsto gX\gamma$ scales additive measure
by $(v(g)v(\gamma))^r$ and has inverse adjoint $Y\mapsto g^*Y\gamma^*$.
Here Poisson summation can be seen directly in dimension $b=r^2$.

Every finite test is a finite linear combination of indicators of
cosets $a+N\widehat{\mathbb Z}^{\,b}$, with $a\in\Q^b$, $N$ a
positive integer. Clear denominators and use the Chinese remainder
theorem on the finitely many coordinates with congruence restrictions.
On rational points such a coset gives $a+N\mathbb Z^b$. Its finite
Fourier transform is $N^{-b}$ times the character of $a$ on
$N^{-1}\widehat{\mathbb Z}^{\,b}$ and zero elsewhere, by translation
of the compact additive group. On a rational frequency $y$ the
character is $\e^{-2\pi\ii a\cdot y}$. The periodization of the
real Schwartz function on $N\mathbb Z^b$ has precisely this expansion
at $a$ by integrating its Fourier coefficients on a period cube.
The series converges absolutely by repeated integration by parts.

For uniqueness, convolution with the product of one-dimensional
Fej\'er kernels converges uniformly to the continuous periodization,
since each normalized kernel
$k^{-1}|\sum_{j=0}^{k-1}\e^{2\pi\ii jt}|^2$ has integral one and
is $O(1/k)$ away from $\mathbb Z$. This proves the summation formula
and also gives inversion on real Schwartz functions by letting the
period tend to infinity and passing to the Riemann sum. The latter
passage follows from rapid decay of the transform and uniform
continuity on compact sets. At finite places inversion follows
by transforming the same coset indicators twice.

\proofstep{Absolute convergence}Both sums in~\eqref{eq:squarepoisson} contain only invertible
rational matrices by the finite support restrictions. For any
product Schwartz test $J$ on the matrices one has
\[
 \int_G |J(x)|v(x)^b\dd^\times x<\infty
                 \qquad(b>r+1).
\]
At infinity, with multiplicative measure a constant times
$|\det x|^{-r}\dd x$, this follows from rapid decay and $b-r>0$.
At a finite prime the same formula holds with a normalizing constant,
by the determinant change of variables on matrices. For the lattice
indicator the integral on $K_p$ is one. On its complement in the
integral matrices the integrand relative to additive measure is
at most $p^{-(b-r)}$ times the normalization. The latter is
$\prod_{j=1}^r(1-p^{-j})^{-1}$ by counting independent columns
over the residue field, and is bounded uniformly in $p$. This gives
a convergent product of upper bounds. The finitely many other
local integrals are finite by compact support.

\proofstep{Exponential moments}Unfold the sum of absolute values over $\GL_r(\Q)$ on the quotient
with weight $v(\gamma)^b$, translating a fundamental domain and
using $v(X)=1$ for rational invertible $X$. The fixed left
multiplier $g$ contributes the constant $v(g)^{-b}$. In fact the
absolute period at each $u$ is $O_{b,g}(\e^{-bu})$.
To see this, dominate $|\Psi(ge_u X\gamma)|$ for
$\gamma\in\ker v$ by a fixed product envelope evaluated at
$ge_{u+t} X\gamma$ simultaneously for $0\le t\le1$. Take the
same finite absolute test and a sufficiently large constant times
$(1+\|x_\infty\|^2)^{-M}$ with $M$ large in terms of $b,r$.
Integrate also in $t$ and use the unfolded bound on this larger
integral, extracting $\e^{-bu}$. The form is bounded throughout.

For $u\le0$ use~\eqref{eq:squarepoisson} on the theta sum before
taking absolute values. The substitution $\gamma\mapsto\gamma^*$
preserves quotient measure and reverses $u$, giving the second
bound $O_{b,g}(\e^{(b-r)u})$. The two estimates give all
exponential moments of the period.

\proofstep{Unfolding}For $\Re w$ sufficiently negative apply~\eqref{eq:squarepoisson},
change variables to $\gamma^*$ and unfold. With $s=r-w$ the result is
\[
 M_{\Theta_g}(w)
   = c\,v(g)^{-r}
      \int_G \Phi(g^*x) f_0(x)v(x)^s\dd^\times x
   = c\,v(g)^{-w}\int_G
      \Phi(y) f_0((g^{-1})^*y)v(y)^s\dd^\times y .
\]
In the first equality $f$ on $\ker v$ extends to the full group
using triviality on $e_u$. At any $p\notin S$ integrate one local
variable on the right. For compact bi-$K_p$ kernels $J_p$ the
operator on the spherical vector is a scalar. The scalar is
$\int J_p(y)c_p(y)\dd^\times y$ for the normalized spherical
coefficient $c_p$, by projection onto the fixed line. This applies
to $J_p(y)=\Phi_p(y)|\det y|_p^s$ after truncating the determinant
valuation. Pass first to the limit in each such truncation and
then over increasing finite sets of primes, keeping $y_p\in K_p$
elsewhere. The preceding absolute bound and boundedness of the form
justify both limits.

At the unrestricted good primes the scalar
is $L_p(s-a,\pi)$ by the direct spherical computation in the proof of Lemma~\ref{lem:cut}, with $K_p$ of volume one (compare \cite[Theorem~2.4(4)]{JL}). At $p\in V$ it
is that scalar times the two polynomials in~\eqref{eq:cut}, by
Lemma~\ref{lem:cut}. Hence the product gives exactly~\eqref{eq:germ}.
Both sides are entire, since $r\ge2$ and the finite partial standard
function is entire by Lemma~\ref{lem:growth}. They agree everywhere.

\proofstep{The companion}For the companion use $f'_0(x)=\overline{f_0(x^*)}$ and the
modified test $v(x)^{-2\Re s_0}\overline{\Phi_{S^+}(x^*)}$ at
$S^+$. The scalar calculation at a good prime uses the coefficient
$\overline{c_p(y^*)}=c_p({}^ty)=c_p(y)$.
The first equality uses unitarity. For the second, elementary
divisor reduction over $\mathbb Z_p$ makes $y$ and its transpose
members of the same double coset. Explicitly move an entry of
smallest valuation to the upper left, clear its column and row by
integral operations and repeat on the smaller block. The resulting
diagonal matrix is fixed by transpose. Thus the same $L,Q,c$
work for the companion, so the derivative calculation yields
\eqref{eq:label}. The auxiliary-prime assertion follows from
Propositions~\ref{prop:smallrank} and~\ref{prop:seven}.
\end{proof}

The theorem supplies two special tests. More is required for arbitrary
matrix tests, for the families of faces described below and for the
summation over local charts. In particular no lower-moment vanishing
of an infinite sum is inferred from this computation alone.

\subsection{A finite difference and the mixed derivative}
\label{sec:c04-difference}

\sectionopening{In this subsection, we isolate the scalar calculation
in the proposed intersection argument. Hypothesis~\ref{hyp:geom} lists
period and degree identities for the leading coefficients of
Subsection~\ref{sec:c04-periods}. Under it $N(\xi\bar\xi)=0$ and
$N(\xi\,\mathcal R\xi')<0$ (Proposition~\ref{prop:two}). The scalar
part of the hypothesis is realized in Subsection~\ref{sec:haar}.}

Set
\[
 h=\log(11/10),\quad \epsilon_r=(-1)^{r-1},\quad
 A_j(v)=\chi(\e^{-jh}/v),\quad
 K_j(v)=(1-A_j(v))^r-(1-A_{j+1}(v))^r .
\]
Here $\chi$ is a continuous nonincreasing function on the positive
reals equal to one up to $51/53$ and zero from $53/51$ on.
Consequently $0\le K_j\le1$,
$K_{j-1}(\e^h v)=K_j(v)$, and
$K_{-2}((25/26)\e^{2h})=1$. These constants leave room for
a smooth transition. In a product of $r$ cuts the formula for the
jump is exactly
\[
 (B-A)\sum_{\ell=0}^{r-1}(1-B)^\ell(1-A)^{r-1-\ell}
      =(1-A)^r-(1-B)^r
\]
by telescoping, with $A=A_j$, $B=A_{j+1}$.

\begin{hypothesis}[Period and degree identities]\label{hyp:geom}
Use leading coefficients $\lambda,\lambda'$ with~\eqref{eq:label} and the dilation law above. Suppose
there is a commutative complex algebra of classes with a conjugate-linear multiplicative involution
$x\mapsto\bar x$, a linear numerical functional $N$ satisfying
$N(\bar x)=\overline{N(x)}$, a reflection $\mathcal R$ and classes
$\xi,\xi'$. There is a linear functional $I$ on the functions of
$g$ needed below, real and nonnegative on nonnegative functions.
Write $T=\epsilon_r I$. We require
\begin{equation}\label{eq:cov}
 I(H(e_t\,\cdot))=\e^{-rt}I(H),\qquad
 I\big(K_{-2}(v)v^{2\sigma-r}|\lambda|^2\big)>0.
\end{equation}
The second condition is a support requirement. It follows, for
example, if $\lambda$ is continuous and $I$ is integration against
a positive measure giving positive mass to each neighborhood of
$e_t$ for $t=\log((25/26)\e^{2h})$.

For each of the two choices of $(X,b,\kappa)$ in the table
\[
\begin{array}{c|cc}
 X & b & \kappa\\ \hline
 \bar\xi &0&1\\
 \mathcal R\xi' &2\sigma-r&\epsilon_r
\end{array}
\]
suppose $\mathcal G_X=\sum_{i\ge0}a_i$ pointwise, where
$\mathcal G_X$ and every $a_i$ admit the entire moments above.
Require
\begin{align}
 N(\xi X)&=R(\mathcal G_X),\qquad
 M_{a_i}^{(j)}(z)=0\quad(0\le j\le o),\label{eq:layers}\\
 a_{i+1}(\gamma)
   &=-\frac{\kappa}{d}\,
 T_g\big(K_{-2-i}(v(g))v(g)^b
          \overline{\lambda(g)}\,\Theta_g(\gamma)\big),\quad i\ge0,
 \label{eq:layerT}\\
 M_{a_1}^{(m)}(z)
   &=-\frac{\kappa}{d}\,
 T_g\big(K_{-2}(v(g))v(g)^b|\lambda(g)|^2\big).
 \label{eq:singlelayer}
\end{align}
Only the exchange of the leading moment with a \emph{single}
layer at $i=0$ is requested in~\eqref{eq:singlelayer}. The function
$a_0$ need not have the integral expression.
\end{hypothesis}

\begin{proposition}\label{prop:two}
Under Hypothesis~\ref{hyp:geom},
\[
 N(\xi\bar\xi)=0,\qquad
 N(\xi\,\mathcal R\xi')=
 -\frac{I(K_{-2}(v)v^{2\sigma-r}|\lambda|^2)}{dmh}<0 .
\]
\end{proposition}

\begin{proof}
In the formula for $a_{i+2}$ replace $g$ by $e_h g$. The covariance
in~\eqref{eq:cov} gives a factor $\e^{rh}$ outside the transformed
functional. The kernel index increases by one, the powers and the
conjugate leading coefficient supply $\e^{(b-\bar z)h}$, and
$\Theta_{e_h g}(\gamma)=\Theta_g(e_h\gamma)$. Thus
\[
 a_{i+2}(\gamma)=\e^{(r+b-\bar z)h}a_{i+1}(e_h\gamma).
\]
Sum this identity pointwise and put $U=\mathcal G_X-a_0$.
Then $a_1=U-\e^{(r+b-\bar z)h}U(e_h\,\cdot)$, so
\begin{equation}\label{eq:dilation}
 M_{a_1}(w)=\big(1-\e^{(r+b-\bar z-w)h}\big)M_U(w).
\end{equation}
This step takes moments only of a finite difference. Exchanging the
moment at $z$ with the whole infinite layer sum would give a false
zero for the second choice.

For $b=0$ the multiplier at $z$ is $1-\e^{(r-2\sigma)h}\ne0$,
so $\ord_zM_U\ge m$. For $b=2\sigma-r$ the
multiplier is $1-\e^{-(w-z)h}=h(w-z)+O((w-z)^2)$. Consequently
\[
 M_U(w)=\frac{M_{a_1}^{(m)}(z)}{m!\,h}(w-z)^{m-1}
                 +O((w-z)^m).
\]
Since $R(a_0)=0$, taking derivative $o=m-1$ gives
$R(\mathcal G_X)=M_{a_1}^{(m)}(z)/(mh)$ in this case.
Now $\kappa T=I$ for the second choice. Use~\eqref{eq:singlelayer}
and~\eqref{eq:cov}. This includes the case of a simple zero.
\end{proof}

\noindent
When $M_U$ is entire, \eqref{eq:dilation} forces $M_{a_1}$ to vanish
at every zero $w=r+b-\bar z+2\pi\ii n/h$, $n\in\mathbb Z$, of the
multiplier. For $b=2\sigma-r$ these are the points $z+2\pi\ii n/h$.
This is part of the content of Hypothesis~\ref{hyp:geom}, not a
consequence of the elementary identities.

\subsection{Realization of the scalar layers by integration}\label{sec:haar}

\sectionopening{In this subsection, we realize the scalar part of
Hypothesis~\ref{hyp:geom} directly, with $I$ the Haar
integral~\eqref{eq:haar} and the test and period of
Theorem~\ref{thm:leading} (Theorem~\ref{thm:haar}). This separates
the analytic calculation from the problem of producing the classes.
Corollary~\ref{cor:extra} removes the condition $Q(s_0)\ne0$ by
raising the derivative index.}

\begin{theorem}\label{thm:haar}
Under the hypotheses of Theorem~\ref{thm:leading} use its first
test and period. Take $F=\Q$, $d=1$, $\Gamma=\GL_r(\Q)$ and
\begin{equation}\label{eq:haar}
 I(H)=\int_{G/\Gamma}v(g)^r H(g)\dd^\times g .
\end{equation}
For each of the two pairs $(b,\kappa)$ in
Hypothesis~\ref{hyp:geom}, define $a_0=0$ and $a_{i+1}$ by
\eqref{eq:layerT} with $T=\epsilon_r I$. Then
$\mathcal G=\sum_{i\ge0}a_i$ exists pointwise, its period has all
exponential moments, and the layer vanishing in~\eqref{eq:layers},
\eqref{eq:cov} and~\eqref{eq:singlelayer} hold. The values of
$R(\mathcal G)$ for the two choices are respectively
\[
 0,\qquad -\frac{I(K_{-2}(v)v^{2\sigma-r}|\lambda|^2)}{mh}<0 .
\]
This theorem does not identify $R(\mathcal G)$ with any intersection
number.
\end{theorem}

\begin{proof}
\proofstep{The function $U$}Let $G^1=\ker v$, and use the quotient measure on $G/\Gamma$
carried by transpose to the measure on $\Gamma\backslash G$.
These quotient measures are induced by the same Haar measure,
since transpose preserves it by the local determinant formula.
The rational orbits in $\Theta_g(\gamma)$ show that the kernel is
right $\Gamma$-invariant in $g$ and left $\Gamma$-invariant in
$\gamma$. Write
\[
 U(x)=\int_{\prod_{v\in S^+}\GL_r(\Q_v)}
       \Phi_{S^+}(y) f_0(xy)v(y)^{s_0}\dd^\times y,\qquad
 \lambda(g)=v(g)^{-z}U({}^tg).
\]
The function $U$ is continuous by compact support and boundedness
of $f_0$. It is invariant under the central $e_t$, bounded, and
square-integrable on $\Gamma\backslash G^1$. Indeed $f_0$ belongs
to the unitary cuspidal space, so its square is integrable modulo
the center and hence on the norm-one quotient. Over $\Q$ the
remaining central quotient is compact, being represented by
$\prod_p\mathbb Z_p^\times$ by the idele calculation in
Proposition~\ref{prop:charcase}. Right translation by $y$ preserves
the norm on this space, after dividing $y$ by its central norm
component. Apply Cauchy--Schwarz in $y$ with the finite measure
$|\Phi_{S^+}(y)|v(y)^{\Re s_0}\dd^\times y$ and then integrate
in $x$. The same boundedness and square integrability hold for the
form $f$ defining the first period, by the automorphism $*$.

\proofstep{Covariance and positivity}Translation in~\eqref{eq:haar} gives~\eqref{eq:cov}. The kernel
$K_{-2}$ has compact support in $v$ bounded away from zero, so the
integral in~\eqref{eq:cov} is finite. It is strictly positive by continuity,
$\lambda(1)\ne0$, the dilation rule and positivity of Haar measure
on nonempty open sets.

\proofstep{A kernel bound}For real $t,u$ write $g=e_{t}g_1$, $\gamma=e_{u}\gamma_1$,
where $g_1,\gamma_1\in G^1$. For each $B>0$ the kernel
$|\Theta_g(\gamma)|$ integrated in \emph{either} norm-one quotient
is bounded by
\begin{equation}\label{eq:schur}
 C_B\exp(-B|t+u|),
\end{equation}
uniformly in the other variable. Indeed for $t+u\ge0$ replace
the sum by the sum of absolute values and unfold one variable.
The result is the integral of $|\Psi(e_{t+u}x)|$ on $G^1$,
since the remaining factor $g_1$ or $\gamma_1$ can be absorbed
by Haar translation. The compact-interval estimate in
Theorem~\ref{thm:leading} gives the bound, with an arbitrarily
large exponent. For $t+u<0$ first apply
\eqref{eq:squarepoisson} and then the positive-end estimate with
exponent larger than $B+r$. This proves~\eqref{eq:schur}.
It also gives
\[
 \iint |\Theta_g(\gamma)|\,|U({}^tg_1)|\,|f(\gamma_1)|
           \dd g_1\dd\gamma_1
 \le C_B\e^{-B|t+u|}\|U\|_2\|f\|_2
\]
on the two norm-one quotients. Use Cauchy--Schwarz with measure
$|\Theta_g(\gamma)|\dd g_1\dd\gamma_1$ and the two bounds separately.

\proofstep{The uncut integral}We claim that the uncut integral, obtained by omitting $K_j$, is
zero for every fixed $\gamma$ for both choices. Write $w_b=r+b-\bar z$.
Boundedness of $U$ and~\eqref{eq:schur} give absolute convergence.
Apart from the constant $-\kappa\epsilon_r$, its value is
\[
 \int_{G/\Gamma}v(g)^{w_b}\overline{U({}^tg)}
                 \Theta_g(\gamma)\dd^\times g
 =\int_{\Gamma\backslash G} v(x)^{w_b}\overline{U(x)}
      \sum_{X\in M_r(\Q)}\Psi^t({}^t\gamma X x)\dd^\times x ,
 \qquad \Psi^t(Y)=\Psi({}^tY).
\]
The right side is a Mellin period of the type evaluated in
Theorem~\ref{thm:leading}, with left multiplier $\gamma^t$ and
form $\overline U$.

On the reflected side the form
$\overline{U(x^*)}$ has the same good spherical eigenvalues as $f_0$.
Indeed translation at $S^+$ commutes with the good-place operators
and $\overline{c_p(y^*)}=c_p(y)$. The unfolding needs only those
eigenvalues, boundedness and central invariance. The Fourier transform
of $\Psi^t$ is $c\Phi^t$, still compactly supported in the invertible
locus at $S^+$. Transposition preserves the bi-$K_p$ tests by
diagonal reduction. Thus the period is an entire multiple of $L(r-w)$
evaluated at $w=w_b$. Since the left side converges absolutely at
$w_b$, and locally uniformly nearby by the same bounds, it equals
the value of this entire function at $w_b$ and not merely a
continuation of it.

For $b=2\sigma-r$ one has $w_b=z$, so the factor is $L(s_0)=0$.
For $b=0$ it is $L(\bar z)=L^S(1-\bar\rho,\pi)=0$.
Indeed reflection gives $\Xi_{\pi^\vee}(1-\rho)=0$. The gamma
factors have no zeros, so a possible pole of one of them only
raises the order of the zero of the finite part. Dividing by
finitely many local factors multiplies by polynomials and
preserves the zero. On conjugating, use the equality of the good
roots of $\pi^\vee$ with the conjugate roots of $\pi$ and continue
the partial products. This proves the claim.

\proofstep{The single layer}Each $K_j$ restricts $t$ to a compact interval. The double bound
after~\eqref{eq:schur} therefore permits taking every exponential
moment in $u$ and every derivative under the single-layer integral.
The lower derivatives vanish by Theorem~\ref{thm:leading}, and
the $m$-th derivative replaces $\Theta_g$ by $\lambda(g)$.
This proves~\eqref{eq:singlelayer} for the first integral layer.

\proofstep{Summation of the layers}Finally the kernels sum to the bounded function
\[
 C(v)=\sum_{i\ge0}K_{-2-i}(v)=1-(1-A_{-1}(v))^r .
\]
This telescopes since $A_j(v)\to0$ as $j\to-\infty$.
Nonnegativity and the fixed-$\gamma$ bound justify summing under
the integral. Thus $\mathcal G$ uses the cutoff $C(v)$, which
vanishes for $t$ sufficiently negative. By the uncut identity it
can also be written with cutoff $C(v)-1$, which vanishes for $t$
sufficiently positive. For $u\ge0$ use the first expression.
For a fixed lower bound $c_0$ on $t$, the absolute period is
bounded by a constant times
\[
 \int_{c_0}^{\infty}
     \exp\big((\Re w_b)t-B|t+u|\big)\dd t
       \ll_{B,c_0,w_b} \e^{-B u}\quad(B>|\Re w_b|).
\]
For $u\le0$ use the second expression and integrate to a fixed
upper bound, obtaining $O(\e^{B u})$. This gives all the required
moments. The proof of Proposition~\ref{prop:two} now calculates
$R(\mathcal G)$ for both choices without invoking a class algebra.
\end{proof}

In this realization the exact mixed value is the negative of a
strictly positive weighted integral. Passing to the geometric
argument requires a degree theory giving both of these scalar
values with the appropriate class relations. Covariance by itself
does not establish that identification.

\begin{corollary}\label{cor:extra}
The special-test and scalar-layer calculations over $\Q$ work
in every rank $r\ge2$ with any two good auxiliary primes, upon
replacing the derivative index $m$ throughout those two calculations by
\[
 m_*=m+\ord_{s_0}Q .
\]
\end{corollary}

\begin{proof}
The product $Q$ is entire and not identically zero, since each
of its factors is a polynomial of constant term one evaluated on
a nonconstant exponential. Use the scalar
$[(-1)^{m_*}(LQ)^{(m_*)}(s_0)]^{-1}$ in both Fourier transforms.
In~\eqref{eq:germ} the factor $(LQ)(r-w)$ now has order exactly
$m_*$ at $z$. Thus $M_{\Theta_g}^{(j)}(z)=0$ for $0\le j<m_*$, for
these two tests and their left translates, with the same leading
coefficients.
The uncut vanishing still uses just the two zeros of $L$, and the
single-layer computation and~\eqref{eq:dilation} are unchanged
except for the derivative index.
\end{proof}

It is essential here that the tests have been fixed. An auxiliary
zero of $Q$ need not be a zero for other tests. In particular this
corollary cannot change the required vanishing order for the faces
of arbitrary rectangular theta series.

\section{Arbitrary square tests and the two faces}\label{sec:face}

\sectionopening{In this section, we work over $\Q$ and remove the
auxiliary primes from the scalar construction of
Section~\ref{sec:construction}. Subsection~\ref{sec:c05-heights}
gives the reduction theory and lattice bounds used throughout, and
Subsection~\ref{sec:c05-nocuts} uses them to prove
Theorem~\ref{thm:nocuts}. Subsections~\ref{sec:c05-op}
and~\ref{sec:c05-faces} introduce the square operator $O(T,w)$ and
the two face periods $A_0,A_1$. Subsection~\ref{sec:c05-tails}
proves that both face periods vanish to order $m$ at $z$
(Theorem~\ref{thm:face}) under the tail bounds~\eqref{eq:tail} and
the identity~\eqref{eq:balance}, and Subsection~\ref{sec:count}
gives a lattice criterion for~\eqref{eq:tail}. For vanishing near
$z$ alone, Corollary~\ref{cor:stripfaces} reduces the required
bounds to three determinant exponents. Section~\ref{sec:geo}
applies Theorem~\ref{thm:face} to class-valued series.}

Throughout this section, $m$ denotes the order of the original
standard zero,
and there is no auxiliary-prime hypothesis.
The face argument below addresses an analytic requirement on a
proposed geometric series. Its hypotheses on the two tails must
still be verified for that series.

\subsection{Heights and absolute integrals}\label{sec:c05-heights}

\sectionopening{In this subsection, we define the height
$\mathcal H_j$ on $[G_j]^1$, construct reduced representatives
(Lemma~\ref{lem:heights}), bound theta series of matrix Schwartz
tests polynomially in the height, and show that singular rational
matrices contribute nothing to cusp periods (Lemma~\ref{lem:orbit}).
These estimates are used in all later subsections of this section.}

For $G_j=\GL_j(\A_\Q)$ write $[G_j]^1=\GL_j(\Q)\backslash G_j^1$
for the quotient of the determinant-norm-one subgroup. Use the
Euclidean norm at infinity and the sup norm at finite places.
Let $\mathbf h(y)$ be the product of these local norms on an
adelic row obtained from a nonzero rational row by an invertible
adelic matrix. Put
\[
 \mathcal H_j(g)=\max\left(1,\sup_{0\ne a\in\Q^j}
                     \frac{v(g)}{\mathbf h(ag)^j}\right).
\]
It is unchanged by left rational matrices or by central ideles.
Write $B(x)$ for the product over the places of the maximum
of one and the two local operator norms of $x$ and $x^{-1}$.
The norm inequalities and the determinant give
\begin{equation}\label{eq:height}
 \mathcal H_j(gx)\le \mathcal H_j(g) B(x)^{2j}.
\end{equation}

\begin{lemma}\label{lem:heights}
The quotient $[G_j]^1$ has finite volume. Every class in $[G_j]^1$
has a representative $g$ with
\[
 g_p\in\GL_j(\mathbb Z_p)\ \ (p<\infty),\qquad
 B(g)\ll_j\big(2\mathcal H_j(g)\big)^{c_j},
\]
where $c_j$ depends only on $j$. After enlarging $c_j$,
$\mathcal H_j(g^*)\ll_j\mathcal H_j(g)^{c_j}$ and
$\mathcal H_j(g)\ll_j\mathcal H_j(g^*)^{c_j}$. A smooth cuspidal vector of unitary central character
obtained by translating a $K$-finite cusp vector satisfies
$|f(g)|\ll_{N,f}(1+\mathcal H_j(g))^{-N}$ for every $N$.
\end{lemma}

\begin{proof}
\proofstep{Reduced representatives}
The rows $a\in\Q^j$ with $ag_p\in\mathbb Z_p^j$ at every finite
prime form a lattice between $D\mathbb Z^j$ and
$D^{-1}\mathbb Z^j$ for an integer $D>0$. Its local completions
are the prescribed lattices by the Chinese remainder theorem modulo
$D^2$ after rescaling. Taking a basis of rows by integral elimination
makes all finite components integral invertible. At infinity the
real row lattice now has covolume one.

Choose a shortest nonzero row as last basis vector. It is primitive
and extends to an integral basis by the Euclidean algorithm.
Project the lattice orthogonally to its complement and repeat,
lifting the chosen basis vectors and reducing coefficients successively
by the later rows. This gives a matrix $nak$ with $k$ orthogonal,
$n$ upper unitriangular with entries above the diagonal bounded
by $1/2$, and $a$ positive diagonal of product one. At each
successive projection a shortest row in the next quotient has a
lift with component along the preceding shortest row bounded by
half its length. Pythagoras therefore gives
$a_i/a_{i+1}\ge\sqrt3/2$. Also $a_j=\min_{0\ne b\in\Q^j}\mathbf h(bg)$, since scaling $b$
to a primitive integral row makes the finite norm product one.
Consequently $a_j^{-1}\le\mathcal H_j(g)^{1/j}$, and the ratios and
the product give $\max_i(a_i+a_i^{-1})\ll_j\mathcal H_j(g)^{C_j}$
for some $C_j$.

This proves the representative
assertion. Apply it and~\eqref{eq:height} to $g^*$ and use
$B(g^*)=B(g)$ to compare the two heights.

\proofstep{Finite volume}
In these coordinates Haar measure at infinity on $|\det|=1$
is a constant times
\[
 \dd n\,\dd k\,\prod_{i=1}^{j-1}
       t_i^{-i(j-i)}\frac{\dd t_i}{t_i},\qquad t_i=a_i/a_{i+1}.
\]
Indeed the compact factor carries right invariant measure.
The diagonal acts on the strictly upper triangular coordinates by
the ratios $a_i/a_\ell$ for $i<\ell$, giving the inverse determinant
of this action in the left invariant density. The logarithms of
the $t_i$ are linear coordinates on the determinant-one diagonal.
Integrating on the covering set just constructed gives finite volume.

\proofstep{Rapid decay}
For completeness, the rapid decay used here follows from uniform
moderate growth \cite[Definition 2.3 and following paragraph, p.~18]{Co}
and cuspidality. For $j>1$ let $D_1=\max_i t_i$ and use the
upper block unipotent radical corresponding to a maximizing index.
Its additive coordinates form a real vector space of dimension
$i(j-i)$. For the reduced representative, the function on this
space $y\mapsto f(u(y)g)$ has a period lattice
$M\mathbb Z^{i(j-i)}$ with fixed $M$ from the congruence level.
Indeed $g_p$ is integral invertible and conjugation by it preserves
the principal congruence subgroup. Its mean is zero by cuspidality,
using $[0,M)^{i(j-i)}$ and $(M\widehat{\mathbb Z})^{i(j-i)}$
as an additive adelic cell.

A derivative in any coordinate is a
right derivative of $f$ with generator conjugated by $g_\infty^{-1}$.
The upper unitriangular factor preserves the block subspace with
bounded operator norm, and the diagonal inverse conjugation has
norm $O_j(D_1^{-1})$ on it by the lower bounds for the other ratios.
An order $l$ derivative on the cell is consequently
$O_{l,f}(D_1^{-l}(1+D_1)^C)$ with $C$ independent of $l$,
by uniform moderate growth and the polynomial bounds for $nak$
and its inverse in $1+D_1$.

A zero-mean periodic function $\phi$ satisfies
$\sup|\phi|\le\operatorname{diam}(\text{cell})\sup|\nabla\phi|$,
by subtracting the average. Each of its derivatives
also has mean zero. Iterate and take $l$ arbitrarily large, using
$\mathcal H_j(g)\ll_j(1+D_1)^{C_j}$. For $j=1$ the height is one.
Translation preserves the estimate by~\eqref{eq:height}.
\end{proof}

For a matrix Schwartz test $T$ of size $l$ by $j$ write
$\theta_T(g)=\sum_{X\in M_{l,j}(\Q)}T(Xg)$.
We use uniform families with fixed finite support and level bounds
and uniform bounds on every real Schwartz seminorm. These bounds
persist under Fourier transform by finite Fourier inversion and
integration by parts, and under linear changes in a fixed compact
family of invertible transformations. For $g$ in a fixed compact
determinant range and reduced as above, the finite support condition
restricts $X$ to $D^{-1}\mathbb Z^{lj}$. The real bound by
$C_N(1+\|X\|/B(g))^{-N}$ gives
$\sum_{X\in M_{l,j}(\Q)}|T(Xg)|\ll\mathcal H_j(g)^{C}$ for some $C$,
uniformly in such families.

To see this, divide the lattice into a ball of radius
$B(g)$ and successive dyadic shells, counting points by enclosing
boxes and taking $N>lj$. This estimate also applies with the
supremum over a compact family of right multipliers \emph{inside}
the sum, and permits polynomially bounded theta series to be
integrated against rapidly decreasing cusp vectors.

\begin{lemma}[Singular orbits]\label{lem:orbit}
For $r\ge2$, a rapidly decreasing cusp vector $f$ as above and
every fixed $u$, the terms with $\rank X<r$ of
\[
 \int_{[G_r]^1} f(\gamma)\theta_T(e_u\gamma)\dd\gamma
 =\int_{[G_r]^1} f(\gamma)\sum_{X\in M_{l,r}(\Q)}T(Xe_u\gamma)\dd\gamma
\]
contribute zero. In particular $\int_{[G_r]^1}f(\gamma)\dd\gamma=0$.
\end{lemma}

\begin{proof}
Absolute convergence follows from Lemma~\ref{lem:heights} and
the lattice bound. A right orbit of a nonzero rational matrix
of rank $k<r$ has a representative $[X_0,0]$ with $X_0$ of column
rank $k$, by choosing a basis of the kernel and a complement.
Its stabilizer is
\[
 \left\{\begin{pmatrix}1_k&0\\ C&D\end{pmatrix}:
                     D\in\GL_{r-k}(\Q)\right\}.
\]
Unfold this orbit to the stabilizer quotient of $G_r^1$.
First integrate the lower left unipotent variable over the compact
quotient of adelic matrices by rational matrices. The test is
constant there and the integral of $f$ is zero. Explicitly, the
rational lower block $\GL_{r-k}$ normalizes that unipotent group
and preserves its quotient volume by the product formula. One can
therefore integrate along that fibre before integrating the
remaining quotient. This is an ordinary change of fundamental
domains followed by Fubini. The same argument works for the
inverse-transpose cusp form.

To handle rank zero, take a one-row test $b$ with $b(0)=1$ and
$\widehat b(0)=0$, obtained by subtracting a disjoint translate of
a bump of value one at zero. Apply Poisson summation to
$\theta_b(\gamma)$ and pair with $f$ on $[G_r]^1$. All nonzero
rows on either side have rank one, strictly below $r$, so the
preceding argument kills them, using $\gamma\mapsto\gamma^*$ on
the Fourier side. The two remaining terms are the mean of $f$
and zero. This proves the assertion for the zero matrix too.
\end{proof}

\subsection{Scalar periods without auxiliary primes}\label{sec:c05-nocuts}

\sectionopening{In this subsection, we show that the conclusions of
Theorems~\ref{thm:leading} and~\ref{thm:haar} about scalar layers
hold without the support conditions at the two auxiliary primes
(Theorem~\ref{thm:nocuts}), using Lemmas~\ref{lem:heights}
and~\ref{lem:orbit}. We also compute the mixed value exactly and
explain why the order of integration matters.}

\begin{theorem}\label{thm:nocuts}
Over $\Q$, for every $r\ge2$, the leading coefficients and all
conclusions about scalar layers in Theorems~\ref{thm:leading}
and~\ref{thm:haar} hold at the original order $m$ if we drop
the support requirements at the two auxiliary primes. The
Fourier transforms still have compact invertible support at
infinity. In particular both numerical values of the Mellin
derivatives in Theorem~\ref{thm:haar} hold without an auxiliary
prime hypothesis.
\end{theorem}

\begin{proof}
\proofstep{The modified kernel}
Take $V=\varnothing$, $Q=1$ in the construction, using the
ordinary lattice test at every good prime. Keep the normalized
scalar $c=[(-1)^m L^{(m)}(s_0)]^{-1}$ and the invertible
support at infinity of $\widehat\Psi=c\Phi$. We verify the
integrability and orbit issues caused by this change.

Write $g=e_tg_1$, $\gamma=e_u\gamma_1$ as in
Theorem~\ref{thm:haar}. Define
\[
 \Theta^\circ_g(\gamma)=
 \begin{cases}
 \displaystyle\sum_{X\in\GL_r(\Q)}\Psi(gX\gamma),&t+u\ge0,\\[4pt]
 \displaystyle\e^{-r(t+u)}\!
   \sum_{X\in\GL_r(\Q)}\widehat\Psi(g^*X\gamma^*),&t+u<0 .
 \end{cases}
\]
On the second region this equals the original all-matrix
$\Theta_g(\gamma)$ pointwise by~\eqref{eq:squarepoisson},
since the archimedean Fourier support excludes singular matrices.
On the first region the two kernels have the same period in
$\gamma_1$ against $f$ by Lemma~\ref{lem:orbit}. Each fixed
slice is absolutely integrable against the cusp vector for
the full kernel as well, by the height and lattice estimates
preceding that lemma.

Thus the scalar period can be evaluated
on $\Theta^\circ$ throughout. The estimate~\eqref{eq:schur}
for this kernel follows by unfolding absolute values on
the two separate regions, exactly as in the proof of
Theorem~\ref{thm:haar}. It gives every exponential moment of
the period.

For $\Re w$ sufficiently negative unfold the full
Fourier expression on both regions. It has only invertible
matrices, and the absolute convergence estimate for $\Phi$
in Theorem~\ref{thm:leading} applies. The good local factors are
now the unmodified standard factors. This gives~\eqref{eq:germ}
with $Q=1$ and the same holomorphic $B_h$. The calculation works
also for the companion. Hence~\eqref{eq:label} holds.

\proofstep{Periods in $g_1$}
The second use of singular-orbit cancellation is in $g_1$.
Here the factor from the leading coefficient is
$\overline{U({}^tg_1)}$ up to a scalar depending on $t$.
The function $U$ of Theorem~\ref{thm:haar} is an integral of
right translates of $f_0$ over a compact set. The uniform
height comparison~\eqref{eq:height} makes it rapidly decreasing
and the integral over any proper unipotent radical vanishes
by integration first against each translate. The same is true
of its conjugate.

For fixed $\gamma$ transpose the matrix sum,
using $\Psi^t({}^t\gamma X\,{}^tg)$ with rational $X$
of the same rank. Applying the proof of Lemma~\ref{lem:orbit}, which uses only rapid decrease and vanishing unipotent periods, to this
transposed test proves equality of the two $g_1$ periods.
The integrals of absolute values with the original kernel
are finite on each bounded $t$ interval by the lattice bound
uniform on compact families, with $\gamma$ fixed.

\proofstep{Single layers and the uncut cancellation}
In particular each single layer defined by~\eqref{eq:layerT}
with $\Theta$ has exactly the value computed with $\Theta^\circ$.
For the uncut cancellation use $\Theta^\circ$ in the integral
over all $t$. It is absolutely convergent by~\eqref{eq:schur}.
After transposition the same fixed-slice equality makes it
the Mellin transform of the all-matrix \emph{period} against
$\bar U$. Its reflected unfolding is the one just proved, since
the translates in $U$ preserve the good spherical eigenvalues.
The values $L(s_0)$ and $L(\bar z)$ are both zero as before.
Consequently both uncut integrals with $\Theta^\circ$ vanish.

For a single layer the double bound following~\eqref{eq:schur}
with $\Theta^\circ$ permits all the moment exchanges. Its
$\gamma_1$ period gives the original derivatives, so the leading
derivative is still $\lambda(g)$. For the pointwise series use
the sum of the nonnegative cutoffs under the integral with
$\Theta^\circ$, and subtract one from this cutoff on the opposite
tail using the uncut cancellation. The two exponential estimates
at the end of Theorem~\ref{thm:haar} apply unchanged. This proves
all assertions, without requiring absolute integrability of the
uncut all-matrix kernel before taking a cusp period.
\end{proof}

In fact the order of integration matters. For these uncut tests,
$\Psi(0)=c\int\Phi\ne0$ by Fourier inversion and positivity of
the chosen factors. For fixed $\gamma$ and $g_1$ in a compact
neighborhood of one, $\Theta_{e_tg_1}(\gamma)$ tends uniformly
to $\Psi(0)$ as $t\to+\infty$. Indeed all nonzero matrices
are in a fixed lattice of bounded denominators, and their sum
in absolute value is $O_N(\e^{-Nt/r})$ for $N>r^2$ by the real
Schwartz bound and uniform invertibility. On some neighborhood
in the quotient $|U({}^tg_1)|$ is bounded below by a positive
constant, since $U(1)\ne0$. As $\Re w_b$ equals $\sigma$ or
$r-\sigma$, both positive, the all-matrix integral over
$(t,g_1)$ of the absolute value diverges.

This explains the
use of the slice identities before removing the determinant
cutoff.

The size of the mixed value can be computed exactly. The
cutoffs satisfy $\int K_{-2}(\e^t)\dd t=h$ by telescoping, and
$v^r\cdot v^{2\sigma-r}|\lambda|^2=|U({}^tg)|^2$ with $U$ invariant
under the central dilations, by the normalization of the central
character. Hence, writing $g=e_tg_1$ with the measure $\dd t\,\dd g_1$,
the strictly negative value in Theorems~\ref{thm:haar}
and~\ref{thm:nocuts} is exactly $-\|U\|^2/m$, where $\|U\|$ is the
$L^2$-norm on the determinant-one quotient for $\dd g_1$. The step
length $h$ and the shape of the cutoffs drop out. Its sign is therefore
the positivity of a norm and needs only $U\ne0$.

These scalar
identities carry no information about the location of the zero beyond
its order and the standing hypothesis $\Re\rho>1/2$, which is used only
for the nonvanishing multiplier $1-\e^{(r-2\sigma)h}$ in the first
line of the table in Hypothesis~\ref{hyp:geom}. Any contradiction
must come from identifying
the same numbers with the geometric layers of
Hypothesis~\ref{hyp:geom}, which remains open.

This removes the auxiliary places only from the scalar construction.
Applying it to a class-valued series would require showing that
the changes on singular matrices preserve the required faces,
supports and degree comparisons in that series.

\subsection{The square operator and its order of vanishing}\label{sec:c05-op}

\sectionopening{In this subsection, we define the operator $O(T,w)$
for an arbitrary square test $T$ and prove its continuation,
functional equation, decay, and vanishing to order $m$ at $z$
(Proposition~\ref{prop:op}). The proof uses
Lemmas~\ref{lem:heights} and~\ref{lem:orbit} and the local theory
of \cite{JL}; the result is used in Subsection~\ref{sec:c05-tails}.}

For $T$ of size $r$ by $r$ and $\Re w>r+1$ set
\[
 O(T,w)f(Y)=\int_{G_r}T(x)v(x)^w f(Yx)\dd^\times x .
\]
Let $f^*(x)=f(x^*)$, and suppose as before that $f$ is invariant
under $e_u$. We use $f=f_0^*$ from Section~\ref{sec:construction}
or the corresponding companion form.

\begin{proposition}\label{prop:op}
For arbitrary $T$ the operator continues to an entire function of
$w$, with
\[
 O(T,w)f(Y)=O(\widehat T,r-w)f^*(Y^*).
\]
On compact sets of $w$ its values and derivatives are rapidly
decreasing in $\mathcal H_r(Y)$, uniformly for the test families
described above. For every $T,Y$ and $0\le j<m$,
\[
 \partial_w^jO(T,w)f(Y)\big|_{w=z}=0,\qquad
 \partial_w^jO(T,w)f^*(Y)\big|_{w=r-z}=0 .
\]
The square theta period is
$M_{\theta_T}(w)=O(T,w)f(1)$.
\end{proposition}

\begin{proof}
\proofstep{Continuation and functional equation}
To unfold on a determinant slice first take $Y\in G_r^1$, since
a central rescaling has no effect. Substitute $\gamma=Yx$.
Lemma~\ref{lem:orbit} identifies the unfolded slice with the theta
period of $X\mapsto T(Y^{-1}X)$. Entrywise Poisson summation and
the same lemma for the dual form replace the slice at $u$ by the
dual slice at $-u$ times $\e^{-ru}$. More explicitly, the dual
left multiplier is $(Y^{-1})^*$ and substituting back gives
$f^*(Y^*x)$. Thus the continuation is the sum
\[
 \int_{v(x)\ge1}T(x)v(x)^w f(Yx)\dd^\times x
 +\int_{v(x)>1}\widehat T(x)v(x)^{r-w}f^*(Y^*x)\dd^\times x .
\]
The determinant-one boundary has measure zero for this integral.
This also proves the equation and the theta-period identity.

\proofstep{Estimates}
To verify the estimates, for $x$ on the finite support of a test
and $v(x)\ge1$, $B(x)\ll(2+\|x_\infty\|)^{C}$ for a fixed $C$. Indeed the finite entries have
bounded denominators, so the local adjugate formula bounds the
finite inverse norms with a factor $\prod_{p<\infty}|\det x_p|_p^{-1}
\le|\det x_\infty|$, up to a fixed constant for the possible
denominators. The real determinant is bounded away from zero
and the real adjugate is polynomial. Hence rapid decay at infinity
absorbs every fixed power of $B(x)$. By~\eqref{eq:height},
$|f(Yx)|\ll_N \mathcal H_r(Y)^{-N} B(x)^{2rN}$.

For $w$ in a compact set, increase the weight exponent to a real
number greater than $r+1$ and larger than all the real parts in
the integral, allowing an excess of one further unit for derivatives.
The absolute integral estimate in Theorem~\ref{thm:leading} applies
to the resulting rapidly decreasing envelope. The same argument
works for $Y^*$ and $\widehat T$ by Lemma~\ref{lem:heights}.
This proves entireness, rapid decay and continuity in $Y$ and the
test, by dominated convergence.

\proofstep{Order of vanishing}
It remains to check the order at the zero for an \emph{arbitrary}
test. First apply the operator to $f_0$. Regard the unitary cuspidal
representation as a closed subspace of $L^2([G_r]^1)$, using the
trivial action of the positive real scalars to extend the action
to $G_r$. We may take $f_0$ to be a translate of a decomposable
smooth vector in the unitary restricted tensor product. Use \cite[Theorems 3.4, 3.6 and 3.7, pp.~25--26]{Co}
for the smooth decomposition, the restricted Hilbert tensor
product and the discrete cuspidal realization, respectively.

The invariant norm for a fixed unitary central character differs
from the norm on the determinant-one-in-modulus quotient only by
a constant. Indeed the norm-one idele classes over $\Q$ are compact
by the rank-one reduction in Lemma~\ref{lem:heights}. Integration
over that central fibre multiplies the squared norm by its volume,
since the pointwise norm is constant along it. Absorb the constant
into the normalization. Normalize the vectors at almost all places
to have norm one. A fixed translate remains decomposable.

For large $\Re w$, $O(T,w)f_0$ belongs to this closed subspace
by absolute integration of right translates. It stays there for
all $w$ by testing against the orthogonal complement and using the
estimates just proved. For a pure test and a smooth decomposable
vector $b$ of the subspace, pairing linearly in the first argument
gives
\[
 \langle O(T,w)f_0,b\rangle
   =\prod_v Z_v(w-a,T_v,c_v),\qquad
 c_v(x)=\langle\pi_v(x)f_{0,v},b_v\rangle .
\]
This follows by integrating over increasing finite sets of places
with compact units elsewhere, using the absolute bound on the
integral of the test and the bounded matrix coefficient.
By \cite[(2-10), Theorem 2.4(1),(2),(4)]{JL}, applied to the
irreducible admissible components, trivial twist and smooth
coefficients, each local integral is a holomorphic multiple of
$L_v(w-a,\pi_v)$ and equals it for the normalized spherical data.
As above the volume of $K_p$ is one.
The determinant exponent in that convention is $(w-a)+a=w$.
Consequently the continued inner product is a holomorphic multiple
of the completed standard function at $w-a$, absorbing the
nowhere zero conductor power.

Only finitely many local quotients
occur. A general adelic test over $\Q$ is a finite sum of pure
tests by local constancy and compact support at finite places.

At $s_0$ the derivatives through order $m-1$ therefore vanish
against a dense set of vectors. The uniform bounds and finite
volume give differentiation in $L^2$ by dominated convergence.
The derivatives vanish in $L^2$ and hence
pointwise by continuity and full support of the quotient measure.
The reflected equation gives the assertion for $f=f_0^*$ at $z$.
The companion $\overline{f_0(\,\cdot\,^*)}$ has the same good
parameters by unitarity, so Proposition~\ref{prop:unique} applies
to its cuspidal representation as well. This proves all the claims.
\end{proof}

\subsection{The two face periods}\label{sec:c05-faces}

\sectionopening{In this subsection, we restrict rectangular tests on
$r$ by $r+1$ matrices to the two square faces $S^0_h,S^1_h$, define
the face periods $A_i(W,h,f;u)$, and identify them for a single
theta function with square theta periods (Lemma~\ref{lem:faces}).
The bound~\eqref{eq:rowheight} and Lemma~\ref{lem:faces} are used in
Subsection~\ref{sec:c05-tails}.}

Write $H=G_{r+1}$, $\delta(k)=|\det k|_{\A_\Q}$ and $J=[I_r,0]$.
Let $a_u$ denote the scalar in $H$ which is $\e^{u/r}$ at infinity
and one elsewhere, so $\log\delta(a_u)=cu$, $c=(r+1)/r$.
For a test $T$ on $r$ by $r+1$ matrices put
\[
 S^0_hT(X)=T([X,0]h),\qquad
 S^1_hT(X)=\int_{\A_\Q^r}T([X,v]h)\dd v .
\]
Both are square Schwartz tests, uniformly in $h$ on compact sets,
by the Schwartz estimates and finite level bounds. For a continuous
function $W$ on $\GL_{r+1}(\Q)\backslash H$ of at most polynomial
height growth on each compact determinant range define, for $i=0,1$,
\begin{align*}
 p_0(x,g)&=\begin{pmatrix}g&0\\{}^txg&1\end{pmatrix},&
 p_1(x,g)&=\begin{pmatrix}g&x\\0&1\end{pmatrix},\\
 A_i(W,h,f;u)&=\e^{iu}\int_{[G_r]^1}\!
   \int_{(\A_\Q/\Q)^r} f(g) W(a_u p_i(x,g)h)\dd x\dd g .
\end{align*}
Here $i$ is the integer index, so the leading multiplier for $i=1$
is $\e^u$. The inner quotient has volume one. A rational change
$g\mapsto\gamma g$ induces a rational determinant-one-in-norm
linear change on the additive quotient, so the integral descends.

For $h$ in a compact set, uniformly in $x,u$,
\begin{equation}\label{eq:rowheight}
 \mathcal H_{r+1}(a_u p_i(x,g)h)\ll
                \mathcal H_r(g)^{(r+1)/r}.
\end{equation}
Indeed for $p_1$ the first block of the product of a rational row
$(b,t)$ with $p_1$ is $bg$, unless $b=0$ in which case the last
coordinate is $t$. For $p_0$ the last coordinate is $t$, and if it
is zero the first block is $bg$. Use the product formula and
\eqref{eq:height}. This proves absolute convergence.

\begin{lemma}\label{lem:faces}
For a single test,
\[
 A_i(\theta_T,h,f;u)=P_{\theta_{S^i_hT}}(u).
\]
In particular replacing $h$ by $\diag(I_r,d)h$ for an idele $d$
multiplies this period by $|d|_{\A_\Q}^{-ri}$.
\end{lemma}

\begin{proof}
For $i=1$, expand the rational matrices as $[X,b]$. Before applying
the fixed $a_u,h$, their images are $[Xg,Xx+b]$. If $X$ is
invertible, $X$ acts by a measure-preserving automorphism on the
additive quotient. The sum in $b$ and the integral in $x$ unfold
to an adelic integral, and scaling its column by $\e^{u/r}$
contributes $\e^{-u}$. If $X$ is singular, after summing in $b$
and integrating in $x$ the expression depends on $g$ through $Xg$
and is covariant for $X\mapsto X\gamma$ with $\gamma$ rational
invertible by $x\mapsto\gamma^{-1}x$. The orbit argument of
Lemma~\ref{lem:orbit} applies, including its zero-mean statement.
It removes these terms on both sides. The absolute lattice and
height bounds justify all changes of order.

For the other face, entrywise Poisson summation on $r$ rows gives
$\theta_T(k)=\delta(k)^{-r}\theta_{\widehat T}(k^*)$.
Since $p_i(x,g)^*=p_{1-i}(-x,g^*)$, one obtains
\begin{equation}\label{eq:dualfaces}
 A_i(\theta_T,h,f;u)=
    \e^{-ru}\delta(h)^{-r}
      A_{1-i}(\theta_{\widehat T},h^*,f^*;-u).
\end{equation}
Indeed the exponent before dividing by the new face multiplier is
$i-r-1$. Also
$\widehat{S^0_hT}=\delta(h)^{-r} S^1_{h^*}\widehat T$,
by changing variables on the full matrix space and Fourier
inversion in the last column. Square Poisson summation and the
proved case give the result for $i=0$. The corner scaling follows
from the two displayed definitions of $S^i_h$.
\end{proof}

\subsection{Opposite tails and logarithmic cancellation}\label{sec:c05-tails}

\sectionopening{In this subsection, we prove that the face periods
of four families of rectangular tests with opposite tail
bounds~\eqref{eq:tail} and the logarithmic identity~\eqref{eq:balance}
have moments vanishing to order $m$ at $z$ (Theorem~\ref{thm:face}).
The proof combines Proposition~\ref{prop:op} and
Lemma~\ref{lem:faces} with an average over the parabolic subgroup.
Subsection~\ref{sec:count} gives a criterion for~\eqref{eq:tail}, and
Theorem~\ref{thm:face} is applied in Section~\ref{sec:geo}.}

Let $F,F',Z,Z'$ be four countable families of rectangular Schwartz
tests. Write $T_F=\sum_j\theta_{F_j}$ and use the same notation for
the other three. Assume all four totals are continuous and invariant
on the right by $\prod_{p\notin S}\GL_{r+1}(\mathbb Z_p)$ for a
finite set $S$ containing infinity. For $F,Z$ assume, for every real $\tau$ below some
$\tau_F$, with $C_\tau$ and $K_\tau$ allowed to depend on $\tau$, an estimate
\begin{equation}\label{eq:tail}
 \sum_j|\theta_{F_j}(k)|\le
       C_\tau\,\delta(k)^\tau\mathcal H_{r+1}(k)^{K_\tau}
       \qquad(k\in H)
\end{equation}
and likewise for $Z$. For $F',Z'$ assume such estimates for every
real $\tau$ above some $\tau_{F'}$, again with $C_\tau,K_\tau$
depending on $\tau$. Finally assume the identity
\begin{equation}\label{eq:balance}
 T_F+T_{F'}=(\log\delta)(T_Z+T_{Z'}).
\end{equation}

\begin{theorem}[Vanishing of both face periods]\label{thm:face}
Under these assumptions and with $f,z,m$ as in
Proposition~\ref{prop:op}, for $W$ any of the four totals and for
$i=0,1$, the integral
\[
 \int_{\R} \e^{wu} A_i(W,h,f;u)\dd u
\]
is entire in $w$, and its derivatives $\partial_w^j$ vanish at
$w=z$ for $0\le j<m$ and every $h\in H$.
\end{theorem}

\begin{proof}
\proofstep{Cancellation of the periods}
First apply $A_i$ to~\eqref{eq:balance}. The multiplier on the
right is $cu+\log\delta(h)$. Now replace $h$ by
$\diag(I_r,d)h$. Both totals on the two sides acquire the same
nonzero factor $|d|_{\A_\Q}^{-ri}$ by Lemma~\ref{lem:faces} and
absolute summation at fixed $u$, using~\eqref{eq:rowheight}.
The multiplier increases by $\log|d|_{\A_\Q}$. Subtracting gives
$A_i(T_Z+T_{Z'},h,f;u)=A_i(T_F+T_{F'},h,f;u)=0$. This calculation holds for any rapidly decreasing
cuspidal form invariant under $e_u$.

\proofstep{The joined function}
Take a continuous $\eta:\R\to[0,1]$ with $\eta=0$ on
$(-\infty,0]$ and $\eta=1$ on $[1,\infty)$. Put
\[
 W_F=\eta(\log\delta)T_F-(1-\eta(\log\delta))T_{F'} .
\]
Then $A_i(W_F)=A_i(T_F)=-A_i(T_{F'})$ for all the preceding
periods. The function $W_F$ satisfies the bound on the right of
\eqref{eq:tail} for every real exponent, by using the corresponding
tail at each end and the bounds on the compact determinant range
in between. Put
\[
 M_i(h,b;w)=\int_\R \e^{wu} A_i(W_F,h,b;u)\dd u
\]
for a cusp vector $b$ of the indicated decay.

For $|\Re w|\le R$
one may take $\tau<-(R+3)/c$ for $u\ge0$ and
$\tau>(R+3)/c$ for $u<0$. By~\eqref{eq:rowheight}, this gives
an exponential majorant in $|u|$ even with any fixed number of
derivatives, after multiplying by a fixed power of $\mathcal H_r(g)$
absorbed by the rapid decay of $b$. The estimates hold locally
uniformly in $h$, and for continuous, holomorphically parametrized
families of vectors with uniform rapid bounds on compact parameter
sets. Thus the moments are continuous in $h$ and entire in the
parameters.

For $\Re w$ sufficiently large we may also expand them
as sums of moments of the individual $F_j$. Indeed on $u<0$ fix
one negative $\tau$ available for $F$ and take $\Re w>1-c\tau$.
On $u\ge0$ use arbitrarily negative exponents. These bounds
apply to the sum of the absolute values of the theta functions.
We will unfold only one test at a time in that half-plane.

\proofstep{Integration over the parabolic}
Let $P\subset H$ consist of
\[
 p(d,A,x)=\begin{pmatrix}A&Ax\\0&d\end{pmatrix},
 \qquad A\in G_r,\quad d\in\A_\Q^\times,\quad x\in\A_\Q^r .
\]
It has left Haar measure $\dd p=\dd^\times d\,\dd^\times A\,\dd x$.
In fact left multiplication by fixed coordinates translates $x$
by a vector depending on $A,d$ and translates the two diagonal
coordinates on the left. There is a finite positive measure $\mu$
on $H$, compactly supported and positive on every neighborhood
of the identity, with
\begin{equation}\label{eq:flag}
 \int_H V(k)\dd k=\int_H\int_P V(ph)\dd p\dd\mu(h)
\end{equation}
for every nonnegative measurable $V$. To construct it, write
$H=PK$ with $K$ orthogonal at infinity and integral invertible at
the finite places. This decomposition follows by reducing the
last row, using a unit vector at infinity and a primitive integral
row after scaling at a finite prime.

Choose a compact neighborhood
$C$ containing $K$ in its interior. Then
$b(k)=\int_P1_C(p^{-1}k)\dd p$ is finite, positive and invariant
under left multiplication by $P$, since $P$ is closed and $PK=H$.
Take $\dd\mu(h)=1_C(h)\dd h/b(h)$. Substitution $k=ph$ proves
\eqref{eq:flag} by Tonelli's theorem. For a compact set $D\subset P$
with $\operatorname{vol}_P(D)>0$ one has
$\operatorname{vol}_P(D)\mu(C)\le\operatorname{vol}_H(DC)$, proving finiteness. Positivity
near one follows from the formula.

\proofstep{Exchanging the two tests}
For two rectangular tests $T,U$ and a bounded continuous function
$b$ on $G_r$ define, for $\Re w>r+1$,
\begin{align*}
 \mathcal B(T,U;b,w)
 &=\int_H\int_{G_r^2} v(B)^{w+1} v(X)^w
 S^0_{h^*}U(B)\, S^1_hT(X) \\
 &\hspace{36mm}{}\cdot b(X\,{}^tB)
        \dd^\times B\dd^\times X\dd\mu(h).
\end{align*}
It is absolutely convergent by the estimates for square tests.
If $\omega$ is a nonnegative compactly supported function on
$\A_\Q^\times$ of multiplicative integral one, the same expression
is
\begin{equation}\label{eq:flag2}
 \int_{G_r\times H} \omega(\det k)v(g)^{w+1}
       U(Jk^*)T(gJk)b(g)\dd^\times g\dd k .
\end{equation}
Indeed disintegrate $k=p(d,A,x)h$, then set $B=A^*$, $X=gA$.
One has $Jk^*=[B,0]h^*$ and $gJk=[X,Xx]h$. Integration in $d$
removes $\omega$. Substitution of $Xx$ for $x$ gives a factor
$v(X)^{-1}$, while $g=X\,{}^t B$. These calculations with
absolute values first prove absolute convergence by the same
Schwartz bounds, also for the integral of $|T|$ in the last column.

In~\eqref{eq:flag2} put $g'={}^tg$ and
$k'=(\diag(g,1)k)^*$. The product measure is preserved by
unimodularity and invariance under the involution $*$. We have
$J(k')^*=gJk$ and $g'Jk'=Jk^*$. The weight $\omega$ now has
argument $(\det g'\det k')^{-1}$, which still integrates to one
in the new $d$. Consequently
\begin{equation}\label{eq:flag3}
 \mathcal B(T,U;b,w)=\mathcal B(U,T;b\circ{}^t,w),
 \qquad (b\circ{}^t)(X)=b({}^tX).
\end{equation}

\proofstep{Averaging the integrated face}
Enlarge $S$ so that $f$ is spherical outside $S$ and $C$ lies
in $H_S$, the subgroup of elements integral invertible outside
$S$. This is possible by compactness. Define $G_{r,S}$ in the
same way. Let $\Phi$ be a nonnegative rectangular test, equal
to the integral matrix indicator outside $S$ and supported close
to $J$ at the places of $S$, with $\Phi(J)>0$. Write
\[
 \begin{split}
 b_{h,v_0}&=O((S^1_h\Phi)\circ{}^t,v_0-1)f,\qquad
 k(h,B)=p(1,B^{-1},0)h,\\
 D(h,B)&=v(B)\Phi(Jk(h,B)^*).
 \end{split}
\]
The vectors $b_{h,v_0}$ have the bounds in
Proposition~\ref{prop:op}. They are cuspidal, since in the
convergent half-plane they are integrals of right translates,
and integrations over compact unipotent quotients continue
holomorphically. They are invariant under $e_u$.

We record a compactness property of the support. Given any small
neighborhood of one in the factors at $S$, take the support of
$\Phi$ there sufficiently close to $J$. If $h\in C$, $B\in G_{r,S}$
and $D(h,B)>0$, there exists $l$ in the prescribed neighborhood
at $S$, integral invertible elsewhere, with
\[
                  k(h,B)=p(d,I_r,x)\,l .
\]
Indeed at the places of $S$ replace the last row of $k(h,B)^*$
by the last row of the identity. This gives $l^*$ close to one
by continuity. Elsewhere set $l^*=k(h,B)^*$. The first $r$ rows
agree, so $k(h,B)^*(l^*)^{-1}$ has first rows $J$ and its inverse
transpose has the indicated parabolic shape. Take the neighborhood
relatively compact. Then $l h^{-1}=p(d,I_r,x)^{-1}p(1,B^{-1},0)$
lies in a fixed compact subset of $P$ by closedness. Its upper
left block is $B^{-1}$. Thus all $B$ in question lie in a fixed
compact subset of $G_r$.

Consider the entire functions
\[
 \begin{split}
 P_0(v_0)&=\int_H M_0(h^*,b_{h,v_0};v_0)\dd\mu(h),\\
 Q_1(w)&=\int_H\int_{G_{r,S}} D(h,B)\,
           M_1(k(h,B),f;w)\dd^\times B\dd\mu(h).
 \end{split}
\]
Entireness and differentiation under these integrals follow from
the compactness just proved and the bounds for $W_F$.
Proposition~\ref{prop:op} and Leibniz's rule give
$P_0^{(j)}(z+1)=0$ for $0\le j<m$. Let $L_f^S$ be the
standard incomplete function of the representation of $f$, in
the unitary variable. It is entire by Proposition~\ref{prop:input}
and the finite deletion formula, since $r\ge2$. We claim
\begin{equation}\label{eq:flagfunctional}
             P_0(w+1)=L_f^S(w+1-a)\,Q_1(w).
\end{equation}

\proofstep{The functional equation~\eqref{eq:flagfunctional}}
For $\Re w$ large expand both sides in $F_j$, as justified above.
For one test $T=F_j$, Lemma~\ref{lem:faces} and square unfolding
identify the term of $P_0(w+1)$ with
$\mathcal B(\Phi,T;f\circ{}^t,w)$. In fact the inner operator in
$b_{h,w+1}(B)$ integrates $v(X)^w S^1_h\Phi(X) f(B\,{}^tX)$
after a transpose. By~\eqref{eq:flag3} the term equals
$\mathcal B(T,\Phi;f,w)$. Now transpose its $B$ variable. For
fixed $h,X$ the resulting inner integral is
\[
 O((S^0_{h^*}\Phi)\circ{}^t,w+1)f(X).
\]
Outside $S$ its test is the integral square matrix indicator
because $h\in H_S$. Projection onto the spherical lines as in
Theorem~\ref{thm:leading} gives
\[
 L_f^S(w+1-a)
 \int_{G_{r,S}} v(B)^{w+1}
          \Phi([{}^tB,0]h^*) f(XB)\dd^\times B .
\]
In the remaining $X$ integral replace $X$ by $XB^{-1}$. The
determinant weights become $v(X)^w v(B)$. Also
\[
 S^1_hT(XB^{-1})=S^1_{k(h,B)}T(X),
 \qquad [{}^tB,0]h^*=Jk(h,B)^* .
\]
This is exactly the term of the right hand side, again by square
unfolding and Lemma~\ref{lem:faces}. The equality extends by
analytic continuation. Since $\Re(z+1-a)>1$, absolute Euler
convergence gives $L_f^S(z+1-a)\ne0$. Thus $Q_1^{(j)}(z)=0$
for $0\le j<m$.

\proofstep{Recovering the original periods}
Suppose $E(1)\ne0$, where $E(l)=\partial_w^jM_1(l,f;z)$
for some $j<m$. The function $E$ is continuous and invariant
on the right by the integral units outside $S$. Since the identity holds for every sufficiently narrow $\Phi$,
choose $\Phi$ anew with the neighborhood so small that $\Re(E(l)/E(1))>0$ on
it, allowing arbitrary integral units elsewhere. For
$k=p(d,I_r,x)l$ the definition of $S^1$ gives
\[
 S^1_kT(X)=\int T([X,Xx+dv]l)\dd v
          =|d|_{\A_\Q}^{-r} S^1_lT(X).
\]
Apply this termwise to the periods of $T_F$ at fixed $u$, and
then integrate their common value using the bounds for the joined
function. Thus $E(k)=|d|_{\A_\Q}^{-r} E(l)$.
It follows that the real part of the integrand for
$Q_1^{(j)}(z)/E(1)$ is positive wherever $D>0$. This set contains
a neighborhood of $(1,1)$ of positive product measure, a
contradiction. This proves the assertion at one for the integrated
face.

For a fixed $h_0$, replace every test $T$ by
$T(\,\cdot\, h_0)$ in this argument and enlarge $S$ to include the primes
where $h_0$ is outside the integral units. Its total is the old total
at $kh_0$. In~\eqref{eq:balance} the new multiplier is
$\log\delta(k)+\log\delta(h_0)$, which has exactly the same
corner difference. Equation~\eqref{eq:height} gives the required
bounds. Hence the assertion holds at every $h_0$.

\proofstep{The other face}
For the other face use the families $\widehat{F'},\widehat F,
-\widehat{Z'},-\widehat Z$ in that order. Their totals obey
\eqref{eq:balance} by Poisson summation, and their bounds follow
from $\theta_{\widehat T}(k)=\delta(k)^{-r}\theta_T(k^*)$
and Lemma~\ref{lem:heights}. Use $f^*,r-z$ in the argument just
proved. The square vanishing holds by Proposition~\ref{prop:op},
and $\Re(r-z)>a$ suffices for the last Euler division.
Equation~\eqref{eq:dualfaces} and $u\mapsto-u$ transfer the result
to the original face $i=0$ for $F'$, hence also for $F$ by
cancellation. The proof for $Z,Z'$ is identical once their
periods cancel, since the averaging argument uses only this
cancellation and the two tail bounds.
\end{proof}

\begin{corollary}[Three determinant exponents]\label{cor:stripfaces}
Keep the continuity, right invariance and balance assumptions of
Theorem~\ref{thm:face}. Let $\alpha<\beta<\gamma$ be real, with
$\alpha<\sigma=\Re z$ and $\sigma+1<\gamma$. It suffices to assume
\eqref{eq:tail} at the following exponents:
\[
 \begin{array}{c|cc}
    \text{families}&\multicolumn{2}{c}{\tau}\\ \hline
    F,Z&-\beta/c&-\gamma/c\\
    F',Z'&\multicolumn{2}{c}{-\alpha/c}
 \end{array}
 \qquad c=(r+1)/r .
\]
More precisely, for each of the four totals $W$ the moment of
$A_i(W,h,f;u)$ is holomorphic on
$\alpha<\Re w+i<\gamma$, and vanishes to order at least $m$
at $w=z$, for $i=0,1$. Here $i$ is the integer face index.
\end{corollary}

\begin{proof}
The cancellation by corner scaling in Theorem~\ref{thm:face}
uses only absolute summability at each fixed $u$. Hence it
still holds, including for rapidly decreasing cuspidal vectors
$b$ invariant under the positive scalars. Form the same joined
function $W_F$. At the positive end of the $u$-axis use
$-\gamma/c$ for $F$, and at the negative end use $-\alpha/c$
for $F'$. By~\eqref{eq:rowheight}, after integrating the height
power against $|b|$, the integrand defining $M_i(h,b;w)$ is
bounded on these ends respectively by constants times
\[
  \exp((\Re w+i-\gamma)u),\qquad
  \exp((\Re w+i-\alpha)u).
\]
The constants are uniform on compact $h$-sets and for families
of $b$ with uniform rapid decay. This proves holomorphy on
the stated strip, including differentiation under the integral
on compact substrips. In the smaller strip
$\beta<\Re w+i<\gamma$ we can instead use $-\beta/c$ for
$F$ at the negative end. There the moments expand absolutely
in the individual $F_j$, since their total period equals the
joined period. No assertion that this smaller strip reaches the
half-plane of absolute unfolding is needed.

Indeed consider~\eqref{eq:flagfunctional} for a single rectangular
test $T$, using its own periods in both $P_0$ and $Q_1$.
Both expressions are entire by Lemma~\ref{lem:faces} and
Proposition~\ref{prop:op}: for the left side use the two
determinant halves of the square integral with the rapidly
decreasing family $b_{h,w+1}$ and its dual, uniformly on the
compact support of $\mu$. The singular orbit argument applies
to these vectors by cuspidality. For the right side use also
the compact restriction on $B$ in the proof above. Thus the
single-test identity, obtained first for $\Re w>r+1$, holds
everywhere by continuation.

Now sum these continued identities for $T=F_j$ on
$\beta<\Re w+1<\gamma$. The common shift by one comes
from $M_0$ at $w+1$ and $M_1$ at $w$. The absolute estimates
above apply uniformly under both compact averages, so the
result is~\eqref{eq:flagfunctional} there. Both sides continue
throughout $\alpha<\Re w+1<\gamma$ by the joined bounds.
This strip contains $z$. The vanishing of the derivatives
of $b_{h,w+1}$ at $z$, division by the nonzero Euler factor
$L_f^S(z+1-a)$ and localization of $\Phi$ now give the assertion
for $i=1$ exactly as in Theorem~\ref{thm:face}.

For precision on the other face, apply the integrated-face
argument to the Fourier families in the order
$\widehat F,\widehat{F'},-\widehat Z,-\widehat{Z'}$.
Poisson summation sends an exponent $-q/c$ to
$-r+q/c=-(r+1-q)/c$, and the minus signs restore the balance.
In the variable $x=\Re w+1$ the joined strip for the dual
integrated face is therefore
\[
             r+1-\gamma<x<r+1-\alpha.
\]
Here one joins using $\widehat F$ at the negative end and
$-\widehat{F'}$ at the positive end. Their periods agree by
cancellation. The summed identity is first valid on
$r+1-\gamma<x<r+1-\beta$ by expanding $\widehat F$, then
on the joined strip by continuation. This time the evaluation
is at $w=r-z$ with vector $f^*$, since
$\alpha<\sigma<\gamma$ and $\Re(r-z)>a$.
Equation~\eqref{eq:dualfaces} sends its vanishing back to the
original face $i=0$. The argument uses only the cancellation
of the two periods in each pair of families, so applies to
$Z,Z'$ as well.
\end{proof}

\subsection{A lattice criterion for the two tail bounds}\label{sec:count}

\sectionopening{In this subsection, we give a sufficient condition
for the tail bounds~\eqref{eq:tail} of Subsection~\ref{sec:c05-tails}
in terms of the tests themselves, before taking theta sums
(Proposition~\ref{prop:lattice}), and deduce estimates for the
square faces at a fixed determinant (Corollary~\ref{cor:countfaces})
and the uniform bound~\eqref{eq:gaugebound} for a single square test.}

We work with
$r$ rows and $j\ge r$ columns, and write $\delta_j(k)=v(k)$
for the determinant norm on $G_j$. The tests may take values in
a complex Banach space $B$, using the norm for absolute estimates.
A Schwartz test in this case has compact support and a finite
level bound at the finite places, with all real Schwartz seminorms
finite in norm. Poisson summation holds by the scalar calculation,
absolute convergence and the separation argument of
Lemma~\ref{lem:lifts} below.

For each test $T_i$ of a countable family suppose we have, after
a possible left change of rows by an element of $\GL_r(\Q)$
depending on $i$, the following bounds. Such changes preserve
$\theta_{T_i}$ by reindexing. There are real matrices
$A_i\in\GL_r(\R)$, numbers $b_i\ge0$, $H_i\ge1$, a fixed
positive integer $D$ and constants $c>0$, $C\ge1$ such that
\begin{enumerate}
\item $\#\{i:H_i\le R\}\le C R^C$ for $R\ge1$, and $\|A_i^{-1}\|\le C H_i^C$.
\item Put
$\lambda_i=\min\{\|A_iM\|^2:M\in M_r(\mathbb Z),\ \det M\ne0\}$,
with Euclidean entry norm. Then $\lambda_i\ge c$ and
$H_i\le C(1+b_i+\lambda_i)^C$.
\item The projection of the support to the finite components lies in
$D^{-1}M_{r,j}(\widehat{\mathbb Z})$. One has $T_i(Xk)=0$ for all $X\in M_{r,j}(\Q)$ with $\rank X<r$
and all $k\in G_j$. For each integer $N\ge0$ there is $C_N$ such that
\begin{equation}\label{eq:latticeinput}
 \|T_i(Y)\|_B\le C_N H_i^C
          (1+b_i+\|A_i Y_\infty\|^2)^{-N}.
\end{equation}
The exponent of $H_i$ is independent of $N$.
\end{enumerate}
In the definition of $\lambda_i$, the minimum exists since the
lattice is discrete and balls are bounded. The rank condition holds
if the support at one finite place consists of full-row-rank
matrices. It is also enough that the test vanish on every matrix
admitting a nonzero rational left kernel vector.

\begin{proposition}\label{prop:lattice}
Under these three conditions, for all sufficiently large integers
$K$ there are summable nonnegative numbers $c_{i,K}$ such that
for $k$ integral invertible at every finite place,
\begin{equation}\label{eq:sparse}
 \sum_{X\in M_{r,j}(\Q)}\|T_i(Xk)\|_B
              \le c_{i,K}\|k_\infty^{-1}\|^{2K}.
\end{equation}
Consequently the total is continuous and
$\sum_i\|\theta_{T_i}(k)\|_B$ satisfies~\eqref{eq:tail} in rank
$j$ for arbitrarily negative exponents. If the three conditions
hold for the Fourier transforms instead, the analogous conclusions
hold for arbitrarily positive exponents. A common finite level
and denominator bound gives the right invariance away from a fixed
finite set needed in Theorem~\ref{thm:face}.
\end{proposition}

\begin{proof}
Use the changed tests and suppose the summand is nonzero.

Then $DX$ is integral and has $r$ linearly independent columns. With $L=\|A_i X\|^2$ we have
\[
 L\ge D^{-2}\lambda_i,\qquad
 H_i\ll (1+b_i+L)^C,\qquad
 \|X\|\le C H_i^C\sqrt L .
\]
The first inequality follows by selecting the independent columns.
In particular the number of pairs $(i,X)$ satisfying these
conditions and $1+b_i+L\le U$ is $O(U^{C'})$ for some $C'$, by counting the
indices using the second inequality and enclosing the matrices
$DX$ in an integral box using the third. For a sufficiently large
integer $a$ we therefore have
\[
 \sum_{i,X} H_i^C(1+b_i+L)^{-a}<\infty
\]
over these pairs by dyadic subdivision.

Set $R=\|k_\infty^{-1}\|$ in operator norm. Then
$\|A_i X k_\infty\|^2\ge L/R^2$. For $K\ge a$ one has
\[
 (1+b_i+L/R^2)^{-a-K}
          \ll_K R^{2K}(1+b_i+L)^{-a}.
\]
For $R\ge1$ use $1+b_i+L/R^2\ge(1+b_i+L)/R^2$ in $a$ factors.
For $R<1$ use $L\ge c/D^2$ in the last $K$ factors and
$L/R^2\ge L$ in the first $a$. Apply~\eqref{eq:latticeinput}
and sum over $X$, obtaining~\eqref{eq:sparse} with a summable
majorant independent of $k$.

For general $k$ reduce by Lemma~\ref{lem:heights}, separating off
a positive scalar of size $\delta_j(k)^{1/j}$. Reindexing the
rational sum does not change the absolute sum. We obtain a
bound $c_{i,K}'\delta_j(k)^{-2K/j}\mathcal H_j(k)^{C'_K}$
with $\sum_i c_{i,K}'<\infty$. This gives locally uniform
convergence since the height is bounded on compact sets
by~\eqref{eq:height}. Individual theta functions are continuous
by the lattice estimate preceding Lemma~\ref{lem:orbit}.

For the Fourier assertion use
$\theta_{T_i}(k)=\delta_j(k)^{-r}\theta_{\widehat T_i}(k^*)$
and the comparison of the two heights. This gives exponent
$2K/j-r$ for the absolute sum of theta functions, with no
claim about absolute values inside the original lattice sums
on this side. The bound for every real $\tau$ below some $\tau_F$, as
required in~\eqref{eq:tail}, follows by interpolation. For
$-2(K+1)/j<\tau<-2K/j$ use the exponent $-2(K+1)/j$ where $\delta_j\ge1$
and $-2K/j$ where $\delta_j\le1$, with the larger constant and the
larger height exponent. The Fourier side is the same.

Finally a test supported in the integral lattice
and invariant under additive translation by it at a prime is a
multiple of the lattice indicator there. Right multiplication by
integral units preserves it, proving the last assertion.
\end{proof}

\begin{corollary}\label{cor:countfaces}
For $j=r+1$, suppose the direct conditions hold for $T_i$ and
the rank condition holds also for the first $r$ columns. More
precisely, $T_i([Xg,v])=0$ for singular rational $X$, every
$g\in G_r$ and every adelic column $v$. Both square families
$S^0_1T_i,S^1_1T_i$ then satisfy~\eqref{eq:sparse} in rank $r$.
The passage under the cusp integral required after
Lemma~\ref{lem:lifts} is valid for these families.
\end{corollary}

\begin{proof}
Restriction to the zero last column preserves all three conditions.
For integration of that column the finite measure contributes a
factor at most $D^r$. At infinity the substitution $v\mapsto A_i v$
contributes $|\det A_i|^{-1}\le\|A_i^{-1}\|^r$, polynomial in $H_i$.
Using exponent $N+r+1$ in~\eqref{eq:latticeinput} gives the
exponent $N$ for the integrated test because
$(1+\|v\|^2)^{-r-1}$ is integrable. The new exponent on
$H_i$ is still independent of $N$. Apply
Proposition~\ref{prop:lattice} and then Lemma~\ref{lem:heights}
at each fixed determinant. The height power is integrable
against the absolute value of the rapidly decreasing cusp form.
\end{proof}

For a single square test $T$ one also has the following uniform
bound without either rank restriction. Say its finite support
is in $D^{-1}M_r(\widehat{\mathbb Z})$ and it is invariant by
additive translations in $D M_r(\widehat{\mathbb Z})$.
Put
\[
 s_k(T)=\sup_{y}\ \sup_{X\in M_r(\R)}\ \max_{|\alpha|\le k}
   (1+\|X\|)^k\,\|\partial_X^\alpha T(X,y)\|_B ,
\]
where $y$ runs over the finite components and $\partial_X^\alpha$
over the partial derivatives in $X$ of order $|\alpha|\le k$. For every $b>0$ there are $k,C_b$, independent
of $T,D$, with
\begin{equation}\label{eq:gaugebound}
       \|P_{\theta_T}(u)\|_B\le C_b D^k s_k(T)\e^{-b|u|}.
\end{equation}
Indeed remove singular orbits by Lemma~\ref{lem:orbit} and
scalar separation.

For $u\ge0$, in a reduced determinant-one
representative $g$ every contributing $X$ has
$DX\in M_r(\mathbb Z)\setminus\{0\}$. Therefore
\[
 \|X e_u g_\infty\|
       \ge \e^{u/r}\|DX\|/(D\|g_\infty^{-1}\|).
\]
Bound the test by $s_k(T)$ times this lower bound to the
power $-k$. Choose $k>r^2$ and $k/r\ge b$, sum over the
nonzero lattice points, and integrate the polynomial height bound
against the cusp form.

For $u<0$ use Poisson summation with
multiplier $\e^{-ru}$, the dual cusp form and exponent $b+r$.
The Fourier test has the same finite support and level bounds
by additive character orthogonality. Its fixed real seminorm of
order $l$ is at most $C_l D^{r^2}s_{k'}(T)$ for some $k'$.
Indeed the finite support volume is $D^{r^2}$, and real Fourier
differentiation inserts monomials of degree at most $l$. Integrate
by parts up to $l$ times for the necessary real decay and take
$k'>2l+r^2+1$ to dominate the integrals. Increasing $k$ to
absorb the finite power proves~\eqref{eq:gaugebound}.

In particular a family with $\sum_i D_i^k s_k(T_i)<\infty$
for every $k$ admits termwise integration of all square moments,
including the zero derivatives through order $m-1$ of
Proposition~\ref{prop:op}. At fixed $u$ the same summation over
all lattice points, allowing also the zero matrix, justifies
the original cusp period of the sum. This stronger summability
cannot be assumed for the whole family in the second line of the
table in Hypothesis~\ref{hyp:geom}, since it would contradict its
nonzero residue. The distinction is between estimates for an individual
layer and estimates on the full one-sided series.

A further simplification of the balance condition is useful over
$\Q$. For continuous automorphic totals it suffices to prove
\eqref{eq:balance} at arguments with real component equal to one.
Indeed for $k\in G_j$ take rational invertible matrices $q_n$
tending to $k_\infty$ in the real topology. The points
$(q_n,k_f)$ are rational left translates of $(1,q_n^{-1}k_f)$.
The claimed identity at these points follows from invariance
and the product formula, and continuity gives it at $k$.

\section{From periods to intersection numbers}\label{sec:geo}

\sectionopening{In this section, we compare the periods of
Section~\ref{sec:face} with intersection numbers in an algebra of
classes. Subsection~\ref{sec:c05-layers} describes how a
class-valued theta series would produce the layers of
Hypothesis~\ref{hyp:geom}, and Subsection~\ref{sec:c05-lifts} shows
that its residue is well defined and is annihilated by the divisor
classes of the two faces, by Theorem~\ref{thm:face}.
Subsections~\ref{sec:c05-ratio} and~\ref{sec:c05-small} then isolate
an algebraic obstruction to a negative sign: a supported vanishing
implication forces $N(Px^2)=0$ for systems of ratio two
(Lemma~\ref{lem:ratio}), while a primitive square of the wrong sign
produces systems of small ratio
(Proposition~\ref{prop:smallratio}). Sections~\ref{sec:splitG2}
and~\ref{sec:splitG3} combine these two facts.}

\subsection{The shape of the class-valued series}\label{sec:c05-layers}

\sectionopening{In this subsection, we describe the proposed
class-valued series and its layers, relate its residue to
Hypothesis~\ref{hyp:geom}, and record the local relations needed
for the reflected chart (Lemma~\ref{lem:c05-chart}) and the
telescoping identity for products of one-column cuts
(Lemma~\ref{lem:c05-telescope}).}

The period and degree assumptions can be separated further. The
proposed series has class-valued layers $F_j,Z_j$, themselves sums
of ordinary theta tests with fixed $j$. It has the shape
\[
 \mathcal A=\sum_{j<0}(F_j-(\log v)Z_j),\qquad
 \sum_{j\in\mathbb Z}(F_j-(\log v)Z_j)=0,\qquad
 \xi=R(\mathcal A).
\]
For the last notation, use the same moments with values in a complete
normed vector space mapping to the algebra. The two opposite tails
allow estimates at opposite ends of the determinant variable.
For example, if the negative tail after taking periods is bounded
for $u>0$ by $C_b(1+u)\e^{-bu}$ and the positive tail for $u<0$
by $C_b(1+|u|)\e^{bu}$ for every $b>0$, then equality of the two
expressions up to sign gives the exponential integrability used above.

On a finite interval of indices an ordinary layer has residue zero.
A layer $-(\log v)\Theta_g/d$ has residue $-\lambda(g)/d$
by~\eqref{eq:mom}. This explains the local leading coefficient and
its factor $1/d$.

Suppose the $Z_j$ have a common divisor class $D_0$ and $D_0 X=0$.
Applying the continuous functional $Y\mapsto N(XY)$ to the series
then removes every logarithmic layer and gives
$\mathcal G_X=N(X\mathcal A)$ with $a_i=N(X F_{-1-i})$.
Continuity and absolute integrability of the class-valued moment
give $R(\mathcal G_X)=N(X\xi)$. Applying a moment to an individual
layer is justified if the sum of the absolute integrals for that
layer is finite. The desired local degree formula must now express
these $a_{i+1}$ by the cut jump and the leading coefficient of $X$.
For $\bar\xi$ this leading coefficient is the conjugate. For
$\mathcal R\xi'$ the required conversion from the reflected chart is
$(-1)^{r-1}v^{-r}$ before the dual leading
coefficient~\eqref{eq:label}. In particular the total power is
$2\sigma-r$, after including the chart conversion.

The local algebra needed for that conversion deserves care.
Write $[D]$ for the class of a localizing function, $\Delta=v^{-1}$
for the reciprocal volume function on the chart, and $x,y$ for
the cut classes in the two charts. The relations required, for
all such $D$ including their multiples by powers of $\Delta$, are
\begin{equation}\label{eq:c05-chart}
 D_1[D]=D_0[\Delta D],\qquad
 D_0[D]y=-D_0[\Delta D]x .
\end{equation}

\begin{lemma}\label{lem:c05-chart}
If~\eqref{eq:c05-chart} holds for all localizing functions $D$,
including their multiples by powers of $\Delta$, then
\[
 D_1[D]y^j=(-1)^jD_0[\Delta^{j+1}D]x^j\qquad(j\ge0).
\]
\end{lemma}

\begin{proof}
For $j=0$ this is the first relation in~\eqref{eq:c05-chart}. If it
holds for $j$, then the second relation applied to $\Delta^{j+1}D$
gives
\[
 D_1[D]y^{j+1}=(-1)^jD_0[\Delta^{j+1}D]y\,x^j
              =(-1)^{j+1}D_0[\Delta^{j+2}D]x^{j+1}
\]
by commutativity. Induction proves the claim.
\end{proof}

Lemma~\ref{lem:c05-chart} at $j=r-1$ gives the asserted sign and
density. The bracket contains a pointwise product of functions. No multiplicativity
of the map from functions to divisor classes is used. The validity
of these relations and their passage to a global degree still
require a construction.

At finite truncation the closure of the series is suggested by
products $W(j)=\prod_{\ell=1}^r U_\ell(j)$ of one-column cuts.

\begin{lemma}\label{lem:c05-telescope}
For every $j$,
\[
 W(j+1)-W(j)=\sum_{b=1}^r
  \Big(\prod_{\ell<b}U_\ell(j+1)\Big)
  (U_b(j+1)-U_b(j))\Big(\prod_{\ell>b}U_\ell(j)\Big),
\]
and $\sum_{j=-k}^{k-1}(W(j+1)-W(j))=W(k)-W(-k)$.
\end{lemma}

\begin{proof}
Replace one column at a time; the $b$-th replacement contributes the
$b$-th term. The second assertion is telescoping.
\end{proof}

For cancellation it suffices that $W(k)-W(-k)\to0$, for example
if both endpoints tend to zero. The identities must persist when the tests are transformed
and summed. This requires estimates uniform in the cutoff as well
as summability in each fixed layer.

\subsection{Vector-valued residues}\label{sec:c05-lifts}

\sectionopening{In this subsection, we define residues of
class-valued functions through Banach lifts, prove that they are
independent of the lift (Lemma~\ref{lem:lifts}), and combine this
with Lemma~\ref{lem:faces} and Theorem~\ref{thm:face} to obtain the
annihilations~\eqref{eq:fibres} of the residue by the divisor classes
of the two faces, as required in Subsection~\ref{sec:c05-layers}.}

Suppose the class space $\mathcal C$ is a Hausdorff topological
complex vector space. A class-valued function $U$ on the rational
quotient has a lift if $U=eF$ for a continuous linear map
$e:B\to\mathcal C$ from a complex Banach space and a $B$-valued
function $F$. For a moment lift assume that the cusp period and
then all its exponential moments converge in norm, with norm
integrability at each stage. Integrals here are limits in norm of
integrals of simple functions. Continuous linear maps commute with
them by approximation. In particular one can form $eR(F)$ without
assuming that $\mathcal C$ itself is complete or locally convex.

\begin{lemma}\label{lem:lifts}
The class $eR(F)$ is independent of the moment lift. More
generally suppose $eF=e'F'$ for a second lift with Banach
space $B'$, and for every continuous complex linear functional $L$
on $B'$ the scalar residue $R(LF')$ exists and is zero.
Then $eR(F)=0$.
\end{lemma}

\begin{proof}
Let $q$ be the projection of $B\oplus B'$ onto its normed quotient
by the kernel of $(b,b')\mapsto e(b)-e'(b')$, closed by Hausdorffness.
For every continuous linear functional $\ell$ on the quotient,
$\ell q(F,0)=\ell q(0,F')$. Thus $\ell q(R(F),0)=0$ by the
scalar hypothesis and passage through the integrals on the first
side. Continuous functionals separate points here. Indeed for a
nonzero vector start with the real linear functional on its real
span taking its value to its norm. A real functional $J$ of norm
at most one on a subspace extends to a new vector $x$ by assigning
any value in
\[
 [\sup_y(J(y)-\|y-x\|),\ \inf_y(\|y+x\|-J(y))],
\]
where $y$ ranges over the subspace. The triangle inequality makes
this interval nonempty and scaling verifies the bound. Unions of
chains of extensions give extensions, so a maximal extension is
defined everywhere by Zorn's lemma. Then
$J(y)-\ii J(\ii y)$ is continuous complex linear and detects the
chosen vector. This proves $q(R(F),0)=0$ and hence $eR(F)=0$.
For independence apply the assertion with the difference of two
moment lifts in the direct sum and zero as the second lift.
\end{proof}

In fact it suffices to identify scalar periods. This allows a
different rectangular expansion for each test of the class.

\begin{proposition}[Scalar tests of a projected period]\label{prop:projectedperiod}
Let $T:B\to\mathcal C$ be continuous linear, $Q=B/\ker T$
and $\pi:B\to Q$ the quotient map. Suppose $P_F(u)$ exists in
norm and $p(u)=\pi P_F(u)$ is continuous. Fix $i\in\{0,1\}$.
For each $\ell$ in a set of continuous linear functionals separating
points of $Q$, suppose that
\[
       \ell(p(u))= A_i(W_\ell,1,f;u)
\]
where $W_\ell$ is one of the four totals in
Corollary~\ref{cor:stripfaces} for the same $f,z,m$. All data
of the rectangular families, including the three exponents,
may depend on $\ell$.
If $F$ is a moment lift, then $TR(F)=0$. In this case continuity
of $p$ is unnecessary, and equality almost everywhere suffices.

If the tests run through the entire continuous dual $Q^*$, then,
even without a moment lift, some $\eta>0$ satisfies
\[
           \sup_u \e^{\sigma u+\eta|u|}\|p(u)\|<\infty .
\]
The norm integral of $\e^{wu}p(u)$ is holomorphic for
$|\Re w-\sigma|<\eta$ and vanishes there at $z$ to order at least $m$.
\end{proposition}

\begin{proof}
For a moment lift pass $\ell\pi$ through the integrals. The scalar
identity and Corollary~\ref{cor:stripfaces} make
$\ell\pi R(F)=0$ by differentiation $m-1$ times. Separation gives
$\pi R(F)=0$.

For the second assertion the two end estimates in the proof of
Corollary~\ref{cor:stripfaces} give a positive margin for each
$\ell$, since $\alpha_\ell<\sigma+i<\gamma_\ell$. By continuity
on bounded intervals the closed sets
\[
 E_n=\{\ell\in Q^*: \e^{\sigma u+|u|/n}|\ell(p(u))|\le n
                     \text{ for every }u\},\qquad n=1,2,\ldots,
\]
cover $Q^*$. Some $E_n$ contains a closed ball of radius $a>0$.
Indeed the dual is complete since a norm Cauchy sequence converges
pointwise and its uniform Cauchy bounds pass to the limit on the
unit ball. If all $E_n$ had empty interior, one could choose
nested closed balls of positive radii at most $2^{-n}$, each inside
the preceding interior and disjoint from $E_n$. Their centers
would converge to a point outside the union.
Subtract the estimates at the center plus and minus $a\ell$ for
$\|\ell\|\le1$, using the triangle inequality. This gives the
bound $n/a$ for the weighted norm with $\eta=1/n$, by the
norming functional construction in Lemma~\ref{lem:lifts}
(the complex extension has norm at most one by rotating each
argument to make its value real).
The quotient is complete since from any Cauchy sequence one can
extract a subsequence with successive distances below $2^{-j}$,
lift its differences with norms below $2^{-j}$ and sum in $B$.
On a closed substrip strictly inside the strip every derivative
of the integrand is dominated in norm by a polynomial times a
decaying exponential. Thus integration and differentiation in
norm are valid, and scalar evaluation gives the claimed vanishing.
\end{proof}

This bound controls the projected period only. It gives neither
a bound on the sum of the norms of the individual terms nor
convergence before projection.

Write $D_0,D_1$ for the two divisor classes corresponding to
the two faces, and let $\mathcal A=eF$ be a moment lift with
residue $\xi$. Suppose multiplication by $D_i$ is continuous.
If there are rectangular families satisfying the assumptions of
Corollary~\ref{cor:stripfaces} after every scalar evaluation
on their Banach space, and the $i$-th face of the one-sided
$Z$ family at $h=1$ represents $D_i\mathcal A/d$, then
\begin{equation}\label{eq:fibres}
                            D_i\xi=0 .
\end{equation}

Here the face is the sum of the square theta functions for
$S^i_1 Z_j$, with convergence pointwise in the Banach space.
One must have passage to the sum under the cusp integral at
each fixed determinant after scalar evaluation, for instance by
absolute integrability of the sum of the absolute values there.
Indeed Lemma~\ref{lem:faces} then identifies its scalar period
with $A_i(T_Z,1,f;u)$, and Corollary~\ref{cor:stripfaces} supplies
the required zero moments. Apply Lemma~\ref{lem:lifts} with map
$D_i e/d$. Alternatively, with $T=D_i e/d$ one can verify just the
period identities of Proposition~\ref{prop:projectedperiod} for
separating tests, dispensing with a second Banach lift. The same argument applies to the companion.
If $\bar D_0=D_0$ and $\mathcal R$ fixes zero and satisfies
$\mathcal R(D_1Y)=D_0\mathcal R(Y)$, then $D_0\bar\xi=D_0\mathcal R\xi'=0$.

There is a related consequence for a limiting divisor. Suppose
$U_n$ are continuous multipliers and $U_n e$ converges pointwise
on $B$ to a continuous linear map $T$. If the face of the $F$
family instead represents
$TF+(\log v)D_i\mathcal A/d$, with the same passage to the
fixed-determinant integral, then
\[
           \lim_n U_n\xi=-D_i e(M_F^{(m)}(z))/d .
\]
Indeed the lift $(b,b')\mapsto Tb+D_i e(b')/d$ on $B\oplus B$ gives the displayed
combination when applied to $F,(\log v)F$. Its residue is zero
by Corollary~\ref{cor:stripfaces} and Lemma~\ref{lem:lifts}.
Indeed $P_{(\log v)F}(u)=uP_F(u)$ since $v(e_u\gamma)=\e^u$
on the domain of integration. For every $C>0$ and integer $j\ge0$,
$|u|^j\e^{C|u|}\le j!\e^{(C+1)|u|}$. Thus the moment lift of $F$
already gives one for $(\log v)F$ and permits differentiation
in norm, so its residue is $M_F^{(m)}(z)$. The first term is
$TR(F)=\lim_n U_n eR(F)$ by pointwise convergence at $R(F)$.

Establishing continuity and convergence on the whole lift
space here is stronger than proving a pointwise limit on group
elements.

\subsection{An algebraic obstruction to a negative sign}\label{sec:c05-ratio}

\sectionopening{In this subsection, we work in a commutative real
algebra with support rules and assume the supported vanishing
implication~\eqref{eq:support}. We prove that it forces $N(Px^2)=0$
for systems of ratio two and that ratios add under products
(Lemma~\ref{lem:ratio}). This clarifies what extra restriction
property a model must furnish; Subsection~\ref{sec:c05-small} and
Section~\ref{sec:splitG2} produce such systems.}

Work in a commutative real algebra with a degree functional $N$.
Classes of real functions on a set of places are taken linearly
on a space closed under maxima and minima. Use the same letter for
a function and its class. The \emph{basic sets} are the whole
space and the positive loci $\{D>0\}$ of nonnegative functions
$D$ in this space. They are closed under finite intersection by
taking minima. Only on these sets do we assume a notion of vanishing,
preserved by multiplication and restriction to smaller basic sets.
A function zero there has class vanishing there, and $Dq=0$ if
$q$ vanishes on $\{D\ne0\}=\{|D|>0\}$. A closed zero locus
of a function need not be basic.

A cone of convex functions is closed under sums
and maxima. For a real linear function $\ell$ write
$P=\max(\ell,0)$ and $S=\max(-\ell,0)$, assumed convex and equal
as classes. Assume the supported vanishing implication
\begin{equation}\label{eq:support}
 (\Omega+P)\phi=0,\quad \Omega q=0\ \text{on }\{P>0\}
     \quad\Longrightarrow\quad N(Pq\phi)=0
\end{equation}
for every convex $\Omega$ and the complementary degrees in use.
This is a substantive hypothesis.

\begin{lemma}\label{lem:ratio}
Suppose $H=\sum_jY_j$ is a finite sum and convex, $Y_j\ge0$, and classes $x,\psi_j$
satisfy
\[
 Hx=0,\qquad H\psi_j=x\ \text{on }\{Y_j>0\},\qquad
 \sum_jY_j\psi_j=\rho x .
\]
For $\rho=2$ one has $N(Px^2)=0$. For two such systems with ratios
$\rho,\rho'$ the product class $xx'$ admits a system of ratio
$\rho+\rho'$.
\end{lemma}

\begin{proof}
Choose functions $0\le F_j\le Y_j$ summing to $\min(S,H)$.
Successively take the minimum of $Y_j$ with the remaining
nonnegative amount, starting at $S$. Set
\[
 E=(S-H)^+,\quad \Omega=H+E=\max(S,H),\qquad B=\sum_j F_j\psi_j .
\]
On $\{P>0\}$ all $F_j$ and $E$ vanish. On $\{E>0\}$ one has
$F_j=Y_j$ for every $j$. Since $\sum F_j=S-E$, the support
rules give
\[
 PB=0,\qquad HB=(P-E)x,\qquad EB=2Ex .
\]
Therefore $(\Omega+P)(x-B)=0$ and $\Omega x=Ex$ vanishes on
$\{P>0\}$. Apply~\eqref{eq:support} with $\phi=x-B$ and $q=x$.
Since $PB=0$, the result is $N(Px^2)=0$.
For the product use $H+H'$, concatenate the two families of
functions, and use $\psi_j x'$ and $x\psi'_j$ as classes.
The support equations follow from $Hx=H'x'=0$, and summing
the two ratios proves the claim.
\end{proof}

Consequently a putative negative sign cannot yield, for every
sufficiently large integer $p$, a common model with $p$ systems
of ratio $2/p$ and $N(P(\prod_i x_i)^2)\ne0$. Their product
would violate Lemma~\ref{lem:ratio}. This deduction needs a common
range of admissible ratios if the models vary with $p$.
Producing the systems from an arbitrary wrong-sign primitive
square is an additional geometric problem.

\subsection{From a negative primitive square to small ratios}\label{sec:c05-small}

\sectionopening{In this subsection, we start from a primitive class
$x$ whose square has the wrong sign, as in~\eqref{eq:odd}, and
construct the relations~\eqref{eq:seed1}--\eqref{eq:seed2} for every
small ratio $\rho$ (Proposition~\ref{prop:smallratio}), using the
monomial expansion of Lemma~\ref{lem:monomials}.
Lemma~\ref{lem:restriction} turns these relations into the systems
of Lemma~\ref{lem:ratio}.}

Let $\mathcal F$ be a subset of a commutative real algebra closed
under addition and nonnegative rational multiples. Let
$H\in V\cap\mathcal F$ where $V$ is a real subspace spanned by
\[
 G=\{v\in V:\text{ for some integer }m\ge0,\quad
                      mH+v,\ mH-v\in\mathcal F\}.
\]
Write $V^j$ for the span of $j$-fold products, with $V^0=\R 1$.

\begin{lemma}\label{lem:monomials}
Suppose $\ell:V^k\to\R$ is linear and $\ell(x)>0$.
There is a finite expression $x=\sum_j a_j M_j$ with
$M_j=\prod_{i=1}^k v_{ji}$, $v_{ji}\in G$, and
$a_j\ell(M_j)>0$ for every $j$.
\end{lemma}

\begin{proof}
The set $G$ is closed under addition and rational multiples,
using an integer upper bound for a rational multiple of $m$
and adding the remaining multiple of $H$. Let $C$ be the set of
finite sums of the stipulated terms. Choose a monomial $z$ in
$G$ with $\ell(z)\ne0$, possible since these monomials span $V^k$.
Put $e=z/\ell(z)$, and let $W$ consist of the $v\in V^k$ such that
\[
       s v+(b-s\ell(v))e\in C
                    \quad\text{for all }s\in\R,\ b>0 .
\]
It contains $z$ and is linear, using $b/2$ for each summand and
absorbing scalars into $s$. If $M\in W$ is a monomial with
$\ell(M)\ne0$ and $M'$ differs in only one factor, then $M'\in W$.
Indeed for $s\ne0$ choose $q\in\Q$ such that
$0<s\ell(M'+qM)<b$. The summand $s(M'+qM)$ belongs to $C$,
since the two products have the other factors in common.
Add the expression for $M\in W$ with scalar $-sq$ and bound
$b-s\ell(M'+qM)$. This gives the required expression for $M'$.
For $s=0$ it is immediate.

Write $z=\prod_i u_i$. For arbitrary $v_i\in G$, replace the
factors $u_i$ successively by $u_i+t v_i$ for small rational $t$.
The values of $\ell$ on the finitely many intermediate products
are polynomials nonzero at $t=0$, hence nonzero for all sufficiently
small $t$. Thus $\prod_i(u_i+t v_i)\in W$. Interpolation at
$k+1$ distinct such $t$ puts its leading coefficient $\prod_i v_i$
in $W$, since the Vandermonde determinant is nonzero. Now
$W=V^k$. Apply its definition to $x$ with $s=1$, $b=\ell(x)$.
\end{proof}

Suppose that for a nonzero $p$,
\begin{equation}\label{eq:odd}
 V^{2k+1}\subset\R p,\quad H^{2k+1}=h p,\quad h>0,\quad
 x\in V^k,\quad H^2x=0,\quad Hx^2=s p,\quad (-1)^k s<0 .
\end{equation}
Assume also $y^2=0$ and $t y\in\mathcal F$ for all real $t\ge0$.
Set $K=H+y$, $\zeta=x(y-H)$.

\begin{proposition}\label{prop:smallratio}
There is $T>0$, depending only on the data in~\eqref{eq:odd}
and the chosen generators, such that for $0<\rho<1/(1+T)$
there are finitely many $U_{ji}\in\mathcal F$ for $0\le i\le k$,
real numbers $c_j$ and a class $\gamma_0$ satisfying, with
$R_j(t)=\prod_{i=0}^k(U_{ji}-t)$ and $A_j=R_j(0)$,
\begin{align}
 K\zeta&=0,\qquad \zeta^2=-2s p y,\qquad
 K-\sum_{j,i}U_{ji}\in\mathcal F,\qquad U_{j0} U_{l0}=0,
 \label{eq:seed1}\\
 \rho\zeta-\sum_j c_j A_j&=K\gamma_0,\qquad
 A_j\big((1-\rho)\zeta+c_j R_j(K)\big)=0 .
 \label{eq:seed2}
\end{align}
\end{proposition}

\begin{proof}
Write $[u]_p$ for the coefficient on $\R p$. Take
$\ell(u)=(-1)^{k+1}[Hxu]_p$ on $V^k$. Then $\ell(x)>0$
and $\ell(HV^{k-1})=0$.
Use Lemma~\ref{lem:monomials} to write
$x=\sum_j a_j\prod_i v_{ji}$. Choose integers $m_{ji}\ge0$ with
$m_{ji}H\pm v_{ji}\in\mathcal F$ and put
\[
 L_{ji}=\epsilon(H+\epsilon v_{ji}),\quad
 M_j=\prod_{i=1}^k L_{ji},\quad b_j=\epsilon^{-2k}a_j
\]
for a small positive rational $\epsilon$. Write $n$ for the number
of terms. If $\epsilon m_{ji}\le1$ and
$nk\epsilon+\epsilon^2\sum_{j,i}m_{ji}\le1$, then
$L_{ji}$ and $H-\sum_{j,i} L_{ji}$ belong to $\mathcal F$,
by expanding with $m_{ji}H\pm v_{ji}$.
Expansion modulo $H$ gives
$x=H\gamma+\sum_j b_j M_j$ for some $\gamma$. Define
\[
 \sigma_j=[Hx M_j]_p,\qquad d_j=(-1)^{k+1}\sigma_j,\qquad
 \beta_j=\left[H M_j\prod_i(H-L_{ji})\right]_p .
\]
Then $b_j d_j=a_j\ell(\prod_i v_{ji})>0$, and
$\beta_j/\epsilon^k$ tends to $h>0$ as $\epsilon\to0$ by
polynomial expansion. Fix a common $\epsilon$ with all $\beta_j>0$.

Take
\[
 T=\sum_j\frac{2\beta_j b_j}{d_j},\qquad
 t_j=\frac{2\rho\beta_j b_j}{(1-\rho)d_j},\qquad
 c_j=\frac{(1-\rho)d_j}{\beta_j}.
\]
Then $t_j>0$, $\sum_j t_j<1$, and $c_j t_j=2\rho b_j$.
Set $U_{j0}=t_j y$, $U_{ji}=L_{ji}$ for $i>0$, and
$\gamma_0=\rho(2y\gamma-x)$. All claims in~\eqref{eq:seed1}
follow from $H^2x=y^2=0$ and the cone bounds.
Since $A_j=t_j y M_j$,
\[
 \rho\zeta-\sum_j c_j A_j
       =\rho(2yH\gamma-xy-Hx)=K\gamma_0 .
\]
Multiplication by $A_j$ allows $y$ to be set to zero in the
other factor. The last left side in~\eqref{eq:seed2} is therefore
$-t_j y p((1-\rho)\sigma_j+(-1)^k c_j\beta_j)=0$.
\end{proof}

\section{Supports and moving linear functions}\label{sec:splitG2}

\sectionopening{In this section, we give geometric hypotheses under
which the relations of Proposition~\ref{prop:smallratio} produce the
systems of Lemma~\ref{lem:ratio}. Subsection~\ref{sec:c05-restriction}
does this under support and representative hypotheses
(Lemma~\ref{lem:restriction}). Subsections~\ref{sec:moving}
and~\ref{sec:c05-lines} reduce those hypotheses to moving maxima of
two linear functions (Lemma~\ref{lem:moving}) and then to the finite
supported implication~\eqref{eq:rawline} in a family of realizations
(Proposition~\ref{prop:movingfamily}). Subsections~\ref{sec:defect}
and~\ref{sec:onecase} analyse~\eqref{eq:rawline} in one realization
and show that a restricted form suffices for the sign
(Proposition~\ref{prop:onecase}). These results are used in
Section~\ref{sec:splitG3}.}

\subsection{Restriction to common supports}\label{sec:c05-restriction}

\sectionopening{In this subsection, we state two representative
conditions and show that under them the
relations~\eqref{eq:seed1}--\eqref{eq:seed2} give a system of ratio
$\rho$ (Lemma~\ref{lem:restriction}). With uniform choices for many
copies this excludes the sign in~\eqref{eq:odd}.}

We now specify a sufficient geometric hypothesis to turn these
algebraic relations into the systems of Lemma~\ref{lem:ratio}.
Use its function space and support rules, requiring in addition
that vanishing on a basic set is an ideal, that every class vanishes
on the empty set, and that for any finite family of functions
the product of their classes is zero if their nonzero loci have
empty intersection. Suppose linear functions have zero class and
their subtraction preserves convexity. Assume the following
choice of representatives for the finitely many classes used below.

\begin{enumerate}
\item The $U_{ji}$ and $K-\sum U_{ji}$ have nonnegative convex
representatives. For a prescribed finite list of products of
distinct indexed factors $\prod_{\alpha\in I}U_\alpha$ and classes
$q_I$ with $(\prod_{\alpha\in I}U_\alpha)q_I=0$, the representatives
$u_\alpha$ can be chosen simultaneously so that $q_I$ vanishes on
$\bigcap_{\alpha\in I}\{u_\alpha>0\}$. For now assume that
the unit class vanishes only on the empty set.
\item For a nonnegative convex function $D$ and a class $q$ with
$[D]q=0$, there is a linear function $l$ with $D-l\ge0$ and
$q$ vanishing on $\{D-l>0\}$.
\end{enumerate}
Brackets here denote classes of functions. The first condition
may also hold after multiplying all the $U_{ji}$ and $K$ by a
common positive integer $n$. Then replace $c_j$ by $n^{-k-1} c_j$
and $\gamma_0$ by $\gamma_0/n$. Homogeneity preserves
\eqref{eq:seed1}--\eqref{eq:seed2} with the same $\zeta,\rho$.

\begin{lemma}\label{lem:restriction}
Under these support and representative hypotheses,
\eqref{eq:seed1}--\eqref{eq:seed2} give a system of ratio $\rho$
for $\zeta$.
\end{lemma}

\begin{proof}
Define the polynomial $P_j(t)=(A_j-R_j(t))/t$ by polynomial
division and set $\psi_j=c_j P_j(K)+\gamma_0$.
Since $A_j A_l=0$ for all $j,l$, including $j=l$,
\[
 A_j(K\psi_j-\zeta)
   =-A_j\big(c_jR_j(K)+(1-\rho)\zeta\big)=0 .
\]
Apply the first condition to these identities and to
$U_{j0}U_{l0}=0$ for $j\ne l$ with $q=1$. Let $E_j=\min_i u_{ji}$,
$e_j=[E_j]$. Then $K\psi_j-\zeta$ vanishes on $\{E_j>0\}$,
and $e_je_l=0$ for distinct indices by disjointness.
Moreover $R_j(e_j)=0$, since some factor $u_{ji}-E_j$ is
zero at each point. If $K_0$ is the sum of the chosen
representatives of the $U_{ji}$ and their remainder, then
$D=K_0-\sum_j E_j$ is nonnegative and convex. Indeed
$\sum_i u_{ji}-E_j$ is the maximum of the sums omitting one
index.

Put $e=\sum_j e_j$. Since $A_j=e_j P_j(e_j)$, we have
\[
 \rho\zeta-\sum_j e_j\psi_j
 =(K-e)\gamma_0+\sum_j c_j e_j\big(P_j(e_j)-P_j(K)\big).
\]
Each difference is divisible by $K-e_j$ in the polynomial
identity, and $e_j(K-e_j)=e_j(K-e)$. Thus the right side is
$(K-e)\psi_0$ for some class $\psi_0$, using a new index $0$.
Multiplication by $K$ gives
$(K-e)K\psi_0=-e\zeta=(K-e)\zeta$, by the support equations
and $K\zeta=0$. Apply the second condition to $D$ and
$q=K\psi_0-\zeta$. Adding $E_0=D-l$ to the family gives
nonnegative functions summing to the convex function $K_0-l$
of class $K$. They have the required support equations and
weighted sum $\rho\zeta$.
\end{proof}

\paragraph{Exactly which simultaneous choices are needed.}
In the lemma one can replace all the relations $U_{j0}U_{l0}=0$
by $A_jA_l=0$ for all $j,l$, including the diagonal. Indeed the
diagonal is used only in multiplying the seed identity by $A_j$.
For each pair $j\ne l$ use the product $A_jA_l$ with test
class $1$. For each $j$ use $A_j$ with test class $K\psi_j-\zeta$. These are products of distinct indexed factors
even when two factors represent the same class. The resulting
unit vanishing on $\{E_j>0\}\cap\{E_l>0\}$ gives the required
disjointness. Thus for $n$ indices only $n+\binom n2$ simultaneous
conditions are needed, followed by one choice for the remainder
$D$. That last choice may depend on the earlier representatives.

Under the local multiplication rule~\eqref{eq:localmult} below,
even the requirement that unit vanishing force emptiness drops
out. Apply the rule on $\{E_j>0\}$ to $E_l$ and the unit, then on
the whole space to $E_j$ and $e_l$. This gives $e_je_l=0$ directly.
The product $R_j(e_j)$ also vanishes by repeated local multiplication
starting on the common nonzero locus of the differences $u_{ji}-E_j$.
If inequalities hold only off a set where the unit vanishes, this
last locus is contained in such a set, which gives the same proof.
In particular the argument needs no restriction to a closed
zero locus and remains valid with the negligible sets used below.

To see the uniformity needed for products, suppose there are
copies indexed by $1\le i\le b$ for every $b$, with common
coefficients $h,s$ in~\eqref{eq:odd}. Suppose $V$ and the
relations $mH\pm v\in\mathcal F$ map to the corresponding
objects in all copies by algebra maps preserving the cones and
the specified top classes. Then one choice of $T$ suffices,
by transporting the construction of Proposition~\ref{prop:smallratio}
before choosing $b$. More generally one can work in the product
algebra using the span of the tuples of corresponding generators
provided all their top products have a common scalar coefficient
on the tuple of top classes. This last condition ensures
\eqref{eq:odd} in the product. Using independent vectors in the
whole product of the spans could lose that property.

Take an integer $b>2(1+T)$ and $\rho=2/b$. If the $b$ systems
are realized in a common model satisfying~\eqref{eq:support} and
the representative hypotheses, Lemma~\ref{lem:ratio} gives
\[
 0=N\left(P\Big(\prod_i\zeta_i\Big)^2\right)
   =(-2s)^b N\left(P\prod_i p_i y_i\right).
\]
A model with the last degree nonzero therefore excludes the sign
in~\eqref{eq:odd}.

Even dimension $2k$ reduces to this case if
$V^{2k}\subset\R p$, $V^{2k+1}=0$, $H^{2k}=hp$, $h>0$,
$Hx=0$, $x^2=sp$ with the same sign condition $(-1)^ks<0$, and
one can adjoin a class $w$ in the cone with $w^2=0$, $pw\ne0$.
The square-zero class $y$ with $ty$ in the admissible family is
still required separately from $w$. Use $V+\R w,H+w,pw$. The top products
now lie on $\R pw$, the new top coefficient is $(2k+1)h$,
$(H+w)^2x=0$, and $(H+w)x^2=spw$. The old spanning vectors
and $w$ satisfy the required cone bounds relative to $H+w$.
The existence of these common geometric models and their support
and degree properties is a separate problem.

\subsection{Reduction to moving two linear functions}\label{sec:moving}

\sectionopening{In this subsection, we take convex functions to be
finite maxima of linear functions and show that movability of
maxima of two linear functions gives the representative conditions
of Subsection~\ref{sec:c05-restriction} and reduces~\eqref{eq:support}
to the implication~\eqref{eq:line} (Lemma~\ref{lem:moving}).}

The representative and support hypotheses have a more elementary
form when the convex functions are finite maxima of linear functions.
In this subsection take that definition of convexity. Suppose
vanishing on basic sets is preserved under finite unions, vanishing
on the whole space means equality to zero in the ring, and in
addition to the previous rules we have the local implication
\begin{equation}\label{eq:localmult}
   z=0\text{ on }B\cap\{D\ne0\}
          \quad\Longrightarrow\quad [D]z=0\text{ on }B
\end{equation}
for a basic set $B$. This also implies the previous vanishing
rule for products with empty common nonzero locus, by removing
the factors one at a time.

Call a convex $U$ movable if for any finite list $(B_j,q_j)$
with $[U]q_j=0$ on $B_j$ there exists a linear $a\le U$
such that $q_j=0$ on $B_j\cap\{a<U\}$ for every $j$.
Let $R=l^+$ for a linear $l$. Consider the following assumption for each
decomposition $R=D+D'$ into nonnegative functions. We require
\begin{equation}\label{eq:line}
 [R]\phi=0,\qquad q=0\ \text{on }\{D>0\}\cap\{D'>0\}
             \quad\Longrightarrow\quad N([D]q\phi)=0.
\end{equation}

\begin{lemma}\label{lem:moving}
If every maximum of two linear functions is movable, then every
convex function is movable. Simultaneous restrictions of the kind
used in Hypothesis~\ref{hyp:models} are possible for finite lists
of marked convex functions. Under the same assumption,
\eqref{eq:line} implies~\eqref{eq:support}.
\end{lemma}

\begin{proof}
Suppose $U$ is movable and $b$ is linear. Let
$T=\max(U,b)$ and $[T]q_j=0$ on $B_j$. On
$B_j\cap\{b<U\}$ the function $T$ equals $U$.
Use~\eqref{eq:localmult} and move $U$ for this finite list to
find $a\le U$ with $q_j$ vanishing there wherever $a<U$.
Put $T'=\max(a,b)$. The locus $T'\ne T$ lies in
$\{b<U,\ a<U\}$, so $[T']q_j=0$ on $B_j$ again by
\eqref{eq:localmult}. Move $T'$ to a linear $c\le T'$.
The two vanishings cover $B_j\cap\{c<T\}$ since either
$c<T'$ or $T'<T$. Induction, starting with repeated linear
functions, proves the first assertion.

For a finite list of product conditions, order the marked factors.
At the first factor $U$ in a given condition, take the product
of all remaining factors times the prescribed class as $q_j$.
Move $U$ simultaneously for all conditions in which it occurs,
and replace each corresponding basic set by its intersection
with $\{a<U\}$. Use $U-a$ as the representative. The conditions
now involve only the other marked factors, and induction gives
the desired choices.

For~\eqref{eq:support} put $T=\Omega+P$. Choose linear $b\le T$
with $\phi=0$ on $\{b<T\}$, and $a\le\Omega$ with $q=0$
on $\{P>0,\ a<\Omega\}$. Take
\[
 R=(b-a)^+,\qquad D=\min(P,R),\qquad D'=R-D .
\]
Where $b=T$ we have $R=T-a\ge P$, so $D=P$.
Equation~\eqref{eq:localmult} and $[a]=0$ give
$[R]\phi=[T]\phi=0$ and $[D]\phi=[P]\phi$.
On $\{D>0,\ D'>0\}$ one has $R>P>0$, forcing $a<\Omega$.
Thus $q$ vanishes there. Applying~\eqref{eq:line} proves the
claim.
\end{proof}

\subsection{Generic representatives from families of lines}\label{sec:c05-lines}

\sectionopening{In this subsection, we construct, from a family of
realizations with auxiliary pairs of linear functions satisfying the
incidence~\eqref{eq:tropical}, a quotient algebra with the
movability property of Lemma~\ref{lem:moving}, in which the finite
supported implication~\eqref{eq:rawline} gives~\eqref{eq:line} and the
detection condition~\eqref{eq:detect} gives a nonzero degree
(Proposition~\ref{prop:movingfamily}).}

We can reduce movability further to a finite incidence problem.
Write $P(u)=u^+$ and $F(u)=[P(u)]$ for a linear function $u$.
The parameter products below are finite products of these classes,
including the empty product. Work first in a common algebra, before
quotienting by classes vanishing everywhere. For each finite set
$T$ of indices let $I_T(B)$ be the ideal of classes vanishing on
the subset $B$ in that realization, with the restriction, union
and empty-set rules. We require~\eqref{eq:localmult} only for
basic $B$. Let $\mathcal K_T$ be a real subspace containing
$I_T(\text{whole space})$.

Call a set negligible in a realization
if its ideal contains the unit. Containment up to negligible sets
suffices for the restriction rule by the union property. Products
and inequalities of functions stated in a realization use this
convention. Assume the following finite supported implication
for all parameter products $\Theta$ and all decompositions
$l^+=D+D'$ as in~\eqref{eq:line},
\begin{equation}\label{eq:rawline}
 \begin{split}
 \Theta F(l)\phi\in I_T(\text{whole space}),\qquad
 \Theta q\in I_T(\{D>0,\ D'>0\})
 \quad\Longrightarrow\quad
 \Theta [D]q\phi\in\mathcal K_T .
 \end{split}
\end{equation}
We require these decompositions as identities of the original
functions. If functions are subsequently used modulo negligible
sets, a decomposition of $l^+$ there lifts to such an identity
by replacing $D$ by $\min(D^+,l^+)$ and taking the complement.

Assume that auxiliary pairs of linear functions $(y_j,g_j)$
have attached elements $\lambda_j$ of the group of linear functions
such that every element is attached to infinitely many pairs. In each
realization $T$ suppose
\begin{equation}\label{eq:tropical}
       \max(0,y_j,g_j)\ \text{is attained at least twice}
                              \qquad\text{for every fixed }j .
\end{equation}
The exceptional negligible set may depend on $j$, but for each $j$
it is one set, independent of $T$, that is negligible for every
$I_T$. For $j\notin T$
suppose both functions are zero in that realization.

Require a nonnegative integer level for each index, with its
attached element in the group generated by the initial group and
auxiliary pairs of strictly earlier levels. Such pairs exist
formally. Indeed start with the initial group. At each integer stage
freely adjoin infinitely many pairs for each element present at that
stage and attach that element to those pairs. Every element of the
union belongs to some finite stage. Arbitrary assignments of values
to the new generators extend by additivity.

The finite ideals and incidence are constructed
in Proposition~\ref{prop:finite30}. The supported implication
\eqref{eq:rawline} requires a separate argument. For realizations
built from a polytope system it is proved in
Theorem~\ref{thm:copiesgl}(2); the existence of such a system remains
assumed.

Fix a parameter product $\Theta_0$ and write
\[
 Q_S=\Theta_0\prod_{j\in S} F(y_j-\lambda_j)
 \qquad(S\text{ finite}).
\]
Use the following ideals and numerical subspace,
\begin{align*}
 I(B)&=\{z:\exists S\ \forall T,\ Q_S z\in I_T(B)\},\\
 \mathcal K&=\{z:\exists S_0\ \forall S\supseteq S_0,\
                                  Q_S z\in\mathcal K_S\}.
\end{align*}
Only finite sets are quantified over in these formulas. The
distinction between all $T$ and the diagonal $T=S$ matters.

\begin{proposition}\label{prop:movingfamily}
The quotient by $I(\text{whole space})$ with these vanishing
ideals has the movability property of Lemma~\ref{lem:moving}.
Every real linear functional annihilating $\mathcal K$ satisfies
\eqref{eq:line} and hence~\eqref{eq:support}. If $\Theta_0 Z$ vanishes in
each $I_T$ on the nonzero loci of all the initial linear functions,
and
\begin{equation}\label{eq:detect}
    \Theta_0 Z\prod_{j\in T}F(y_j)\notin\mathcal K_T
                           \qquad\text{for each finite }T,
\end{equation}
then one can take such a functional with $N(Z)\ne0$.
\end{proposition}

\begin{proof}
\proofstep{The ideals}
For each $I(B)$ a finite set $S$ as in its definition can be
enlarged since the ideals are stable under multiplication. Taking
unions of finitely many such sets gives the ideal and finite union
properties.
Equation~\eqref{eq:localmult} descends by applying it to $Q_S z$.
The same union argument shows that $\mathcal K$ is a linear
subspace containing the ideal for the whole space. Given the
two hypotheses of~\eqref{eq:line}, choose a common finite set $S$ and
use~\eqref{eq:rawline} with $\Theta=Q_S$, $T=S$ for every
sufficiently large $S$ under inclusion. This puts the desired
class in $\mathcal K$.

\proofstep{The classes $F(u)$}
In any realization the class $F(u)$ vanishes on $\{u\ne0\}$.
Indeed $[u^+]=[(-u)^+]$ because $[u]=0$, and each function
vanishes on the appropriate opposite strict half. This uses
\eqref{eq:localmult} and the union property. Taking $S=\{j\}$
therefore shows that $y_j=\lambda_j$ off an $I$-negligible set,
and~\eqref{eq:tropical} persists as well.

\proofstep{Moving}
Take linear $a,b$, $U=\max(a,b)$, and a finite list with
$[U]q_i\in I(B_i)$. Choose a common finite set $S$ for these
memberships and a fresh
$j\notin S$ with $\lambda_j=b-a$. Put $c=a+g_j$. Outside
an $I$-negligible set we have $c\le U$, with $c<U$ only
where $g_j<0$. This follows since a strictly positive maximum
of $0,y_j$ must also be attained by $g_j$.
Sets such as $\{g_j<0\}$ and $\{c<U\}$ depend on the realization
$T$, since the auxiliary functions vanish for $j\notin T$, so here
$I(B)$ is read as built from the family $(B_T)_T$. For any $T$, on
$\{g_j<0\}$ in that realization
\eqref{eq:tropical} forces $y_j=0$, so
\[
             (y_j-\lambda_j)^+=(a-b)^+=U-b .
\]
On the basic set $B_i\cap\{g_j<0\}$ apply
\eqref{eq:localmult} to the difference of these functions
and $Q_S q_i$. Since $[b]=0$ and $Q_S[U]q_i\in I_T(B_i)$,
this proves
$Q_{S\cup\{j\}}q_i\in I_T(B_i\cap\{g_j<0\})$.
It holds for every $T$. Thus $q_i$ vanishes in the quotient
on $B_i\cap\{c<U\}$, which proves the assertion about moving.

\proofstep{Detection}
For detection fix $T$. A class vanishing on the nonzero loci of
two functions does so for their sum by the union rule, and the
property is preserved by multiplication. By~\eqref{eq:tropical}
$F(y_j)$ vanishes also on $\{g_j\ne0\}$. For $g_j>0$ one has
$y_j=g_j>0$, and for $g_j<0$ one has $y_j=0$, so $P(y_j)$
is zero throughout the latter basic set. Process the indices
in $T$ in increasing order of level. When $j$ is reached the
product $Z\Theta_0$ times the already processed $F(y_i)$ vanishes
on $\{\lambda_j\ne0\}$. This follows from the earlier levels,
the initial vanishing and the zero auxiliary functions outside
$T$. Hence multiplying this product by $F(y_j-\lambda_j)$
or by $F(y_j)$ gives the same answer modulo
$I_T(\text{whole space})$, by~\eqref{eq:localmult}.

In the
unprocessed factors keep $F(y_i-\lambda_i)$ unchanged.
Induction yields
\[
 Q_T Z\equiv \Theta_0 Z\prod_{j\in T}F(y_j)
                 \pmod{I_T(\text{whole space})}.
\]
By~\eqref{eq:detect} this excludes $Z\in\mathcal K$. Extend
its nonzero image in the quotient vector space by $\mathcal K$
to a basis and prescribe a linear functional taking value one
on that image. It descends to the required algebra quotient.
\end{proof}

Here are sufficient conditions for the initial vanishing in
the proposition. Suppose in a copy of dimension $d$ all
degree-$d$ expressions of degree number zero vanish globally.
Choose linear functions $a,u_2,\ldots,u_d$ for which
$F(a)T_0$, $T_0=\prod_{j=2}^d F(u_j)$, has positive degree
number $N_0(F(a)T_0)$. Suppose that the degree of a nonnegative
function times $T_0$ is nonnegative. The ratio
$p_0=F(a)T_0/N_0(F(a)T_0)$ then is normalized to have degree number one
in top dimension. Each top expression $m$
equals $N_0(m)p_0$ modulo global vanishing, by subtraction.

If $N_0(F(v)T_0)>0$, this shows $p_0$ vanishes on
$\{v\ne0\}$. Otherwise subadditivity of $u^+$ and
$F(-v)=F(v)$ give
\[
 0<N_0(F(a)T_0)\le
             N_0(F(a+v)T_0)+N_0(F(-v)T_0)=N_0(F(a+v)T_0).
\]
Consequently $p_0$ vanishes on the nonzero loci of $a+v$ and
$a$, hence on that of $v$. Every difference of finite maxima
from this group vanishes where its finitely many underlying
linear functions do. The union property therefore gives the
initial vanishing on the nonzero locus of every such divisor,
as needed for Hypothesis~\ref{hyp:models}.

These reductions isolate the finite supported assertion
\eqref{eq:rawline}, the incidence and top-degree requirements
including~\eqref{eq:detect}, and the auxiliary directions in
Hypothesis~\ref{hyp:models}. The availability of a square-zero
direction with all its nonnegative real multiples in the cone
does not follow from rational closure alone.

\subsection{The supported implication in one realization}\label{sec:defect}

\sectionopening{In this subsection, we fix one realization and
reduce~\eqref{eq:rawline} of Subsection~\ref{sec:c05-lines} to the
vanishing of linear forms on a quotient $W$ of the kernel of
multiplication by $A$, with a freeness criterion in finite dimension
(Proposition~\ref{prop:defect}). An example shows that the automatic
identities do not suffice, and we record two alternatives for the
numerical functional, used in Subsections~\ref{sec:onecase}
and~\ref{sec:box}.}

There is a smaller space on which to test~\eqref{eq:rawline}.
Fix $T$ and pass to the commutative real algebra $R$ modulo
$I_T(\text{whole space})$. Write the image of $\mathcal K_T$
as the common kernel of a family of linear functionals $\chi$.
Such a family exists by extending a basis of the subspace to a
basis of $R$. Take $f_1,\ldots,f_{s-1}$ to be the factors of
$\Theta$, set $f_s=F(l)$, and write
\[
 A=\prod_{i=1}^s f_i,\qquad B=\Theta[D]q,\qquad
 J=\sum_{i=1}^s f_iR,\qquad
 W=\ker(A\cdot)/J .
\]
Here $s\ge1$. Continue to impose the second premise
of~\eqref{eq:rawline}, involving $q$.

\begin{proposition}\label{prop:defect}
One has $J\subseteq\ker(A\cdot)$, $JB=0$ and $B^2=0$.
For these data~\eqref{eq:rawline} holds for every $\phi$ if and only if
each form $[z]\mapsto\chi(Bz)$ on $W$ vanishes.
If $R$ is finite dimensional, the following three conditions
are equivalent and suffice for the implication,
\begin{enumerate}
\item $W=0$,
\item $R$ is free over
$\mathcal D=\R[t_1,\ldots,t_s]/(t_1^2,\ldots,t_s^2)$
via $t_i\mapsto f_i$,
\item $\dim R=2^s\rank(A\cdot)$.
\end{enumerate}
\end{proposition}
\begin{proof}
For any linear $u$, the functions $u^+$ and $(-u)^+$ have
disjoint positive loci and the same class. Thus $F(u)^2=0$
by~\eqref{eq:localmult}. This proves the first inclusion and
$f_i B=0$ for $i<s$. On $\{D>0\}$ the function $l^+$ equals
$l$, so $F(l)[D]=0$, again by~\eqref{eq:localmult} and $[l]=0$.
The hypothesis on $q$ implies $[D'][D]\Theta q=0$ by applying
that rule first on $\{D'>0\}$ and then on the whole space.
Consequently $[D]^2\Theta q=(F(l)-[D'])[D]\Theta q=0$.
This proves the assertions on $B$. The criterion on $W$ now
follows by evaluating exactly on the kernel of $A\cdot$.

In the finite dimensional case choose $v_1,\ldots,v_b$ lifting a
basis of $R/J$. The monomials in the $f_i$ times the $v_j$ span
$R$, by iterating $R=\sum_j\R v_j+J$ and using $J^{s+1}=0$.
If $W=0$, the $Av_j$ are independent. In any relation
$\sum_{S,j} c_{Sj} f_S v_j=0$, with
$f_S=\prod_{i\in S}f_i$, take an inclusion-minimal subset $S$
with a nonzero coefficient. Multiply by $f_{S^c}$.
All terms except those indexed by $S$ vanish, contradicting
independence of the $Av_j$. Thus the $v_j$ give a free basis.
On each copy of $\mathcal D$ multiplication by $\prod_i t_i$
has rank one and the dimension is $2^s$, proving the third
condition. Conversely choose $v_j$ so that the $Av_j$ form a
basis of $AR$. The same independence argument gives
$2^s\rank(A\cdot)$ independent vectors $f_S v_j$. Under the
third condition these span $R$. On their span the kernel
consists of the terms with nonempty $S$, exactly $J$.
\end{proof}

The conditions on $B$ alone leave a real obstruction even when
the pairing is perfect. Take a graded algebra with basis
$1,x,y,z,w,p$ of degrees $0,1,1,1,1,2$, with unit $1$ and
$xy=zw=p$ the only nonzero products of positive degree basis
vectors up to commutativity. Every triple product of positive
degree is zero, so this is associative. Extraction of the
coefficient of $p$ gives a perfect pairing by multiplication,
pairing $1$ with $p$, $x$ with $y$, and $z$ with $w$. For
$s=1$, $A=x$, $B=z$, one has $JB=B^2=0$ and $Aw=0$ but
$\chi(Bw)=1$. This example concerns the algebraic identities
alone. No realization of the prescribed support data is asserted.

\paragraph{Two alternatives for the numerical functional.}
For clarity, we give the precise deduction one can make with
additional intersection data in place of freeness. Suppose the
positive degree ideal is nilpotent, and classes in a cone
$\mathcal C$ of positive degree generate $R$ as a unital
algebra. Closure of $\mathcal C$ under addition and inclusion
of $0$ suffice here. Write $\exp(P)=\sum_{j\ge0}P^j/j!$,
a finite sum, and fix a class $D_0$ of positive degree.
For each $\chi$ the following conditional tests suffice.
\begin{enumerate}
\item If $\chi(AR)=0$, suppose that for every $P\in\mathcal C$
and either sign there are nonnegative numbers whose limit is
$\pm\chi(\exp(D_0+P)B)$. Then both signs give zero. For
$P_1,\ldots,P_k\in\mathcal C$ substitute
$P=\sum_i n_iP_i$ with nonnegative integers $n_i$.
The resulting polynomial vanishes identically by the univariate
root bound in each variable. Its coefficient of $n_1\cdots n_k$
is $\chi(\exp(D_0)BP_1\cdots P_k)$. The empty product is included.
These products span $R$ and $\exp(D_0)$ is a unit with inverse
$\exp(-D_0)$, giving $\chi(BR)=0$.
\item If some $\chi(Az)\ne0$, suppose one constructs a functional
$\lambda$ and $c\in\R\setminus\{0\}$, $\gamma\in R$ with
\[
 \lambda(v)=c\,\chi\bigl(\exp(D_0)(A\gamma+B)v\bigr),\qquad
 \lambda(v)=0\quad\text{when } Av=0 .
\]
For $A\phi=0$ apply this identity to $v=\exp(-D_0)\phi$.
Only $c\,\chi(B\phi)$ remains and hence it is zero.
\end{enumerate}
In the second alternative the prescribed values of $\lambda$
alone give no improvement. Vanishing on $\ker(A\cdot)$ requires an
independent reason. In particular, proving vanishing merely on
$J$ would recover the automatic part of Proposition~\ref{prop:defect}
and leave precisely the test on $W$. Neither the dimension
criterion nor the two additional constructions are assumed to
hold for the arithmetic classes in this paper.

\subsection{A restricted supported implication suffices for the sign}
\label{sec:onecase}

\sectionopening{In this subsection, we dispense with the first
alternative of Subsection~\ref{sec:defect} for the inequality in this
paper. We impose one more local condition on the second
representative and show that the implication~\eqref{eq:rawline},
required only when~\eqref{eq:onecase} holds, still gives the
conclusion of Lemma~\ref{lem:ratio} for systems of ratio two
(Proposition~\ref{prop:onecase}). We retain the full supported
implication as a separate, stronger question.}

\begin{proposition}\label{prop:onecase}
Use the setting of Proposition~\ref{prop:movingfamily}, with
the following weakening of~\eqref{eq:rawline}. Require its
premises as before but require its conclusion only if
\begin{equation}\label{eq:onecase}
             \Theta F(l)R\not\subseteq\mathcal K_T
\end{equation}
in the given realization. It suffices to test $\Theta=Q_T$.
Here and below the subspace in a quotient denotes its image.
Then every $N$ annihilating $\mathcal K$ satisfies the conclusion
$N(Px^2)=0$ of Lemma~\ref{lem:ratio} for systems of ratio two.
Movability, the detection assertion, and the product rule for
ratios still hold.
\end{proposition}

\begin{proof}
\proofstep{The identities in the quotient}
The ideal and subspace constructions, movability and detection
in Proposition~\ref{prop:movingfamily} did not use
\eqref{eq:rawline}. The product rule for ratios also uses only
the defining identities. Work in the quotient by
$I(\text{whole space})$ and take $H,S,E,\Omega,B,x$ as in
the proof of Lemma~\ref{lem:ratio}. In particular
\[
 Hx=0,\qquad HB=(P-E)x,\qquad
 \phi=x-B,\qquad \Omega_+=\Omega+P,\qquad \Omega_+\phi=0 .
\]
The letter $B$ here denotes the sum of the $F_j\psi_j$.
The class $V=x^2$ and the original class $x$ satisfy
\begin{equation}\label{eq:additional}
           \Omega_+ V=2PV,\qquad \Omega x=Ex=-E\phi .
\end{equation}
Indeed multiplying $HB=(P-E)x$ by $x$ gives $EV=PV$,
and $\Omega=H+E$ gives the first assertion. The second
uses $Hx=0$ and $EB=2Ex$.

\proofstep{Moving $\Omega_+$ and $\Omega$}
Move $\Omega_+$ to a linear $b\le \Omega_+$ with $\phi=0$ on
$\{b<\Omega_+\}$. By~\eqref{eq:additional} we have $\Omega x=0$
there, and also on $\{P>0\}$ since $E$ vanishes there.
Move $\Omega$ to $a\le\Omega$ with
\[
 x=0\quad\text{on}\quad
       \{a<\Omega\}\cap\big(\{b<\Omega_+\}\cup\{P>0\}\big).
\]
Moreover $B$ vanishes on $\{P>0\}$ since each $F_j$ does,
so $x=\phi+B$ vanishes on $\{b<\Omega_+,\ P>0\}$.
These two vanishings cover the basic set
$\{\max(a,b)<\Omega_+\}$. Indeed if $P=0$ and $a<\Omega_+$ then
$a<\Omega$. By~\eqref{eq:localmult} we have
$[\max(a,b)]x=\Omega_+x$. Thus $F(b-a)x=\Omega_+x$, since $[a]=0$.
With $l=b-a$, $D=\min(P,l^+)$ and
$D'=l^+-D$ we obtain the crucial identity
\begin{equation}\label{eq:twice}
                F(l)V=2PV=2[D]x\phi .
\end{equation}
For the last equality, $[D]\phi=P\phi$ because $D=P$ on
$\{b=\Omega_+\}$ and $\phi$ vanishes on $\{b<\Omega_+\}$.
Also $PB=0$. As in Lemma~\ref{lem:moving},
$F(l)\phi=0$ and $x$ vanishes on $\{D>0,\ D'>0\}$.
All these arguments use vanishing of classes only on basic
sets. In particular no vanishing ideal on $\{b=\Omega_+\}$ was used.

\proofstep{Passage to the realizations}
Take a common finite set $S$ for these last two premises and
the equalities~\eqref{eq:twice}. For every sufficiently large
finite $T$, multiplication by $Q_T$ gives them in realization
$T$. If~\eqref{eq:onecase} holds with $\Theta=Q_T$, the restricted
implication puts $Q_T[D]x\phi$ in $\mathcal K_T$. Otherwise
$Q_TF(l)V$ is already in that subspace. In both cases
\eqref{eq:twice} puts $Q_TPV$ there. Thus $PV\in\mathcal K$,
as required.
\end{proof}

\begin{corollary}[Simultaneous finite tests]\label{cor:finitejoint}
Keep the incidence, ideal and initial vanishing hypotheses of
Proposition~\ref{prop:movingfamily}. Replace the supported implication
and detection assumptions by the following joint condition.
For each finite list of data $(l,D,D',q,\phi)$ as
in~\eqref{eq:rawline} and each finite index set $S$, there is
a finite $T\supseteq S$ for which~\eqref{eq:detect} holds at $T$
and the restricted implication of Proposition~\ref{prop:onecase}
holds at $\Theta=Q_T$ for every entry of the list.
Then there is a single functional $N$ annihilating $\mathcal K$
with $N(Z)=1$ and $N(Px^2)=0$ for every system of ratio two
in the quotient.
\end{corollary}

\begin{proof}
In the original algebra let $L$ be the real span of lifts of
the classes $Px^2$ for these systems. Different lifts differ by
elements of $I(\text{whole space})\subseteq\mathcal K$.
Suppose $Z=k+\sum_{j=1}^n a_j v_j$ with $k\in\mathcal K$ and
$v_j$ such lifts. Perform the two moves in the preceding proof
for each system. They use no supported implication. Choose
representatives of the resulting data in the original algebra,
clipping $D$ as after~\eqref{eq:rawline} if necessary. Take the
union $S$ of the finite index sets for the premises, the identities
\eqref{eq:twice} with these lifts, and eventual membership for $k$.
For the common $T$ supplied by the joint condition both branches
of the preceding argument give $Q_Tv_j\in\mathcal K_T$ for each
$j$. Also $Q_Tk\in\mathcal K_T$. Linearity gives
$Q_T Z\in\mathcal K_T$, contrary to the detection congruence in
Proposition~\ref{prop:movingfamily} and~\eqref{eq:detect} at this
same $T$. This includes the empty list. Hence $Z$ survives in
the vector space quotient by $\mathcal K+L$. Extending its image
to a basis gives the required functional.
\end{proof}

This conclusion concerns existence of a functional. It need not
hold for every functional annihilating $\mathcal K$. Separate choices
of $T$ for individual tests would not justify the linear combination
in the proof.

There is a more precise formulation for any specified family
of functionals with common kernel $\mathcal K_T$. In the proof
just given, one need only test members $\chi$ of this family
for which $\chi(Q_T F(l)V)\ne0$. All others give the desired
vanishing directly by~\eqref{eq:twice}. For each remaining
$\chi$, the second alternative of \S\ref{sec:defect} has a
specific test. Assume the nilpotence there and the displayed
formula for $\lambda$ with $c\ne0$, leaving its vanishing on the
kernel to be proved. In that notation take $A=Q_T F(l)$, use
$Q_T[D]x$ in place of the class denoted there by $B$,
and set $z=\exp(-D_0)\phi$. We have $Az=0$ and
\begin{equation}\label{eq:onevalue}
    \lambda(z)=c\,\chi(Q_T[D]x\phi)
           =\frac{c}{2}\chi(AV)\ne0 .
\end{equation}
This value is the target quantity itself: by~\eqref{eq:twice}
it equals $c\,\chi(Q_TPV)$. Thus the formulation does not reduce
the problem. It only records that the content of
Proposition~\ref{prop:onecase} lies in requiring the restricted
implication uniformly for every admissible datum, and not for a
single evaluation. We do not claim a reduction to one value.

\section{Real multiples, copies and the finite estimate}\label{sec:splitG3}

\sectionopening{In this section, we complete the finite part of the
sign argument. Subsection~\ref{sec:c05-real} obtains real multiples
and the auxiliary classes of Hypothesis~\ref{hyp:models} from
additional copies (Proposition~\ref{prop:powercriterion}), and
Subsection~\ref{sec:box} gives an explicit criterion for its
detection condition~\eqref{eq:powertop}.
Subsections~\ref{sec:c05-correct}, \ref{sec:c05-models}
and~\ref{sec:c05-finite} prove the lower bound of
Theorem~\ref{thm:finitecost} for a class with a controlled failure
of primitivity. Subsection~\ref{sec:gauge} makes this bound stable
under limits, and Subsection~\ref{sec:c05-sign} states the
quantitative sign needed for the two classes of
Hypothesis~\ref{hyp:geom} and proves the obstruction
(Theorem~\ref{thm:obstruction}).}

\subsection{Obtaining real multiples from additional copies}\label{sec:c05-real}

\sectionopening{In this subsection, we index the initial linear
functions by a real vector space and show that the realizations of
Subsection~\ref{sec:c05-lines} for many copies, with the restricted
implication of Proposition~\ref{prop:onecase}, give the conditions of
Hypothesis~\ref{hyp:models} (Proposition~\ref{prop:powercriterion}).}

The distinction between a real multiple of a class and a real
multiple in an additive group of indices can be handled numerically.
Here is a sufficient hypothesis replacing the representative and
auxiliary directions of Hypothesis~\ref{hyp:models}. Its finite
realizations are still geometric ingredients.

Suppose the initial linear functions are indexed additively by
a real vector space $E$. Write $P(u)$ for the positive part of
the function indexed by $u\in E$. Evaluations on $E$ need only be
additive. Take the initial cone to consist of classes represented
by finite maxima of linear functions, allowing their nonnegative
rational multiples. Suppose the divisors are differences of such
maxima. Assume positivity of $N_0$ on a nonnegative divisor times
$d-1$ convex divisors, $d=2n$. For any $a,u_2,\ldots,u_d\in E$
require
\begin{equation}\label{eq:steady}
 \sup_{0\le t\le1} N_0\left(F(ta)\prod_{j=2}^d F(u_j)\right)
                  <\infty .
\end{equation}
The expression $F(ta)$ here takes the positive part
\emph{after} evaluating the index $ta$.

For every positive integer number of copies of this initial data, assume
the finite realizations of Subsection~\ref{sec:c05-lines} on the sum
of their index groups, with the auxiliary pairs, \eqref{eq:tropical}, and
\eqref{eq:rawline} in the restricted form of
Proposition~\ref{prop:onecase}. Require the initial
function expressions to pull back by evaluation, preserving the
displayed inequalities and inducing algebra homomorphisms from
the initial algebra to the quotient by global vanishing, including
all the original class relations. Require that all
degree-$d$ expressions of numerical degree zero in any one copy
vanish globally in each realization. For every $d$-fold product
$Z_*$ of classes $F(u)$ with $N_0(Z_*)>0$ require
\begin{equation}\label{eq:powertop}
 \left(\prod_{\text{copies }c} Z_{*,c}\right)
              \prod_{j\in T}F(y_j)\notin\mathcal K_T .
\end{equation}

\begin{proposition}\label{prop:powercriterion}
Given $N_0(H^d)>0$, the preceding assumptions give the simultaneous
representative choices, ratio-two vanishing, auxiliary classes and
nonzero degree in Hypothesis~\ref{hyp:models}. For the initial
cone conditions one still requires the displayed bounds of that
hypothesis on $S_0,D_j,L_{ji}$.
\end{proposition}

\begin{proof}
\proofstep{A positive top product}
Clear a positive rational prefactor in the representative of
$H$ for this step only, since this preserves positivity of its
top degree. If $H=\max_i a_i$ then $H\le\sum_i P(a_i)$ pointwise.
Monotonicity in one factor with all the others convex follows by
applying positivity to the difference. Replace $H$ one factor
at a time in the top product, and expand. Some product
$Z_*=F(a)T_0$, $T_0=\prod_{i=2}^d F(u_i)$, has positive numerical
degree. Write $p_0=Z_*/N_0(Z_*)$. The preceding top-degree
argument gives the required vanishing for $p_0$ on every basic
nonzero locus from its copy, including the loci of the factors in
$S_0$. Thus $p_0 S_0=0$ by~\eqref{eq:localmult}.

\proofstep{Real homogeneity of the degree}
Let $d_a(t)=N_0(F(ta)T_0)$. Positivity, subadditivity and the
equality for negatives give
\[
 d_a(t)\ge0,\qquad d_a(-t)=d_a(t),\qquad
 |d_a(t)-d_a(t')|\le d_a(t-t').
\]
Integer homogeneity $d_a(mt)=m d_a(t)$ for $m\ge1$ follows from
additivity of evaluation. For $t\ge0$ put $l=\lfloor mt\rfloor$.
Then by~\eqref{eq:steady},
\[
 \left|m d_a(t)-l d_a(1)\right|
                \le d_a(mt-l)\le C .
\]
Divide by $m$ and let it increase. We obtain $d_a(t)=t d_a(1)$
for every nonnegative real $t$.

\proofstep{Further copies}
For $b$ original copies take $4b+1$ further copies. Use
$\Theta_0=\prod_{\text{further }c} T_{0,c}$ and
\[
 Z=\left(\prod_{\text{original }c}p_{0,c}\right)
                       \prod_{\text{further }c}F_c(a) .
\]
Then $Z\Theta_0$ vanishes on the nonzero loci of all initial
linear functions by the top-degree calculation and finite unions.
Equation~\eqref{eq:powertop} gives~\eqref{eq:detect} after a
nonzero scalar multiplication. In the quotient of
Proposition~\ref{prop:movingfamily} we now have
\[
                         F_c(ta)=t F_c(a)\qquad(t\ge0)
\]
for each further copy. Indeed the difference times $T_{0,c}$
is a top class of numerical degree zero there. Multiplying by
the remaining factors of $\Theta_0$ proves membership in the
ideal for the whole space, with $S=\varnothing$. Consequently
all these real multiples have convex representatives. Each
$F_c(a)$ squares to zero because $P(a)$ and $P(-a)$ represent
the same class and have disjoint positive loci.

Use four such classes per original copy for $y_0,y_1,w,y$, and
the last for $P$. The functional detecting $Z$ gives exactly the
required nonzero degree. Lemma~\ref{lem:moving} gives simultaneous
representatives, and Proposition~\ref{prop:onecase} gives the
ratio-two vanishing. For the second representative
condition move a convex $D$ with the single relation $[D]q=0$ on
the whole space. For cone classes in the quotient use those having a convex
representative after multiplication by a positive integer. This
is closed under addition and nonnegative rational scaling by
taking common denominators. The finitely many representatives
in Lemma~\ref{lem:restriction} may thus require the common
rescaling specified there. This proves the proposition.
\end{proof}

One can allow the finite realizations to depend on the finitely
many initial indices under consideration. More precisely, on a
common algebra for each $T$ let the ideals and subspace be indexed
also by a finite set $A\subset E$. Require the support rules
and the test of Proposition~\ref{prop:onecase} in each, and
each other fixed incidence, vanishing or detection condition
for all sufficiently large $A$ under inclusion. Replace each
ideal and subspace by the elements belonging to it for all
sufficiently large $A$. For any finite list of conditions the
union of the thresholds works simultaneously. This gives the
ideal, union and restriction properties, and eventual
nonmembership implies nonmembership in the new subspace.

For the supported step fix $T$ after the common finite sets
in Proposition~\ref{prop:onecase}. Choose a threshold in $A$
for both premises and~\eqref{eq:twice}. At each larger $A$
separately split according to~\eqref{eq:onecase}, giving
$Q_TPV\in\mathcal K_{T,A}$ in either case. This proves eventual
membership. Noncontainment in an eventual subspace alone would
give only cofinal noncontainment at individual stages.
No threshold uniform in $T$ is needed.

For fixed initial data the proof needs only one positive product
$Z_*=F(a)T_0$ and the bound~\eqref{eq:steady} for that choice.
Furthermore one may replace the restricted implication and
\eqref{eq:powertop} by their joint finite test in
Corollary~\ref{cor:finitejoint}, with $\Theta_0,Z$ as in the
proof. Indeed in each realization $\Theta_0 Z$ agrees modulo
global vanishing with the product of the copies of $Z_*$
divided by $N_0(Z_*)^b$, by normalization in the $b$ original
copies. This congruence persists under multiplication by the
auxiliary factors since global vanishing is an ideal. Hence the
two detection tests agree. The functional furnished by that
corollary suffices because item (3) of Hypothesis~\ref{hyp:models}
and the ratio-two conclusion use the same functional, while the
initial numbers in item (1) are computed with $N_0$ alone.

\subsection{Detecting the product by coordinate intervals}
\label{sec:box}

\sectionopening{In this subsection, we give a more explicit
sufficient condition for the detection condition~\eqref{eq:powertop}
of Subsection~\ref{sec:c05-real}: a functional with the box
values~\eqref{eq:boxes} gives the evaluation~\eqref{eq:boxtop}
(Proposition~\ref{prop:box}). Its numerical ingredient only concerns
separated sums of functions; in particular no enumeration of lattice
points for an arbitrary polytope is required. We also explain how to
keep the coordinate factors in the test~\eqref{eq:onevalue}.}

Fix $k$ copies of the initial algebra and a finite set $T$ of
auxiliary indices. Suppose an ambient commutative class algebra
receives homomorphisms from the copies, denoted by subscripts
$i$. In addition to the original variables, use independent
coordinate linear functions
\[
    d_0,\qquad a_j,b_j,c_j\quad(j\in T)
\]
and let $U$ be this whole list. Use the linearity, principal
relation $[u]=0$ for linear $u$, and basic set rules
including~\eqref{eq:localmult} in the ambient algebra.
Assume the classes exponentiated below are nilpotent, so their
exponentials are finite. Write
\[
 S_j=\max(a_j,b_j,c_j),\qquad
 y_j=b_j-a_j,\qquad g_j=c_j-a_j.
\]

Coordinates outside $T$ in the family of pairs are set to zero.
The incidence~\eqref{eq:tropical} is imposed in the realization,
which can have additional vanishing relations beyond the ambient
ones. For example, if $a_j,b_j,c_j$ are values on invertible
elements $A_j,B_j,C_j$ with $A_j+B_j=C_j$ for an additive
valuation on products satisfying $v(u+v')\le\max(v(u),v(v'))$
where defined and $v(-1)=0$, each value is at most the maximum
of the other two. Subtracting $a_j$ gives the incidence.
This observation only verifies that relation on such valuations.

\begin{proposition}\label{prop:box}
Suppose a real linear functional $\tau$ on the ambient algebra
satisfies, for convex classes $D_i$ generating each initial
algebra as a unital algebra and closed under addition and
including zero,
\begin{equation}\label{eq:boxes}
 \tau\left(\exp\left(\sum_i (D_i)_i+
                        \sum_{u\in U} n_u F(u)\right)\right)
   =\prod_{u\in U}(n_u+1)\prod_i N_0(\exp(D_i)),
              \qquad n_u\in\{0,1\}.
\end{equation}
On the common algebra of the indexed classes pulled into this
ambient algebra put
\[
 \chi_T(z)=\tau\left(z F(d_0)
          \prod_{j\in T} F(a_j)(1-\exp(-[S_j]))\right).
\]
Then, for arbitrary initial classes $z_i$,
\begin{equation}\label{eq:boxtop}
    \chi_T\left(\prod_i(z_i)_i\prod_{j\in T}F(y_j)\right)
                   =\prod_i N_0(z_i).
\end{equation}
If $\chi_T$ annihilates global vanishing in the realization
and $\mathcal K_T\subseteq\ker\chi_T$, this proves
\eqref{eq:powertop}.
\end{proposition}

\begin{proof}
First $F(a)F(b-a)=F(a)F(b)$ since the representatives of
the second factors agree when $a=0$, while $F(a)$ vanishes
on $\{a\ne0\}$. Likewise the product $F(a)F(b)$ kills
$[\max(a,b,c)]-F(c)$ because the functions agree where
$a=b=0$. The same replacement works in any polynomial by
factoring a difference of powers. As $F(c)^2=0$, this gives
\[
 F(a)F(b-a)\big(1-\exp(-[\max(a,b,c)])\big)
                            =F(a)F(b)F(c).
\]
Consequently the left side of~\eqref{eq:boxtop} is
$\tau(\prod_i(z_i)_i\prod_{u\in U} F(u))$.

Take the difference between $n_u=1$ and $0$ successively
in every coordinate of~\eqref{eq:boxes}. On the left this
inserts the product of the $F(u)$, by
$\exp(F(u))-1=F(u)$. On the right each difference has
value one on its own factor. This proves~\eqref{eq:boxtop}
for $z_i=\exp(D_i)$. These classes span each initial algebra.
Indeed for any finite list $D_1',\ldots,D_m'$ of its generators,
the coefficient of $t_1\cdots t_m$ in
$\exp(\sum t_iD_i')$ is their product. Commutativity and
nilpotence of each generator make this a polynomial. Successive
univariate interpolation expresses each coefficient as a
linear combination of values at nonnegative integer arguments,
which are among the indicated exponentials. The empty product
comes from zero. Multilinearity now proves the result.
\end{proof}

For clarity, the box factor in~\eqref{eq:boxes} follows
directly from a lattice slice rule. For a sum of initial
functions $D(v)$ of value zero at the origin and additional
variables $w=(w_u)_{u\in U}$ put
\[
    L(v,w)=D(v)+\sum_u n_u\max(w_u,0).
\]
If the rule sums over integral $m$ satisfying
$m\cdot w\le L(0,w)$ for every $w$, those are exactly
$0\le m_u\le n_u$ by taking the two signs of each coordinate
and adding the resulting bounds. At each such point
$\inf_w(L(v,w)-m\cdot w)=D(v)$, with equality at $w=0$.
Thus the sum is the number of box points times the evaluation
of the initial exponential. The remaining hypothesis on that
evaluation is the product rule for independent copies.

Theorem~\ref{thm:blocks30} constructs a functional satisfying
the slice rule on classes from a filtered module and proves
annihilation of the global ideal after imposing the block
relations for incidence.

When applying the supported test in an ambient algebra, one
must keep the same coordinate factors throughout the test.
More precisely, put
\[
 L_T=F(d_0)\prod_{j\in T} F(a_j),\qquad
 \chi_*(v)=\tau\left(v\prod_{j\in T}(1-\exp(-[S_j]))\right).
\]
Suppose the ambient realization has the basic set rules,
$\chi_*$ descends to its global quotient, and multiplication
by $L_T$ carries each relevant vanishing ideal into the
corresponding ambient ideal. In particular if $\chi_T(v)
=\chi_*(L_Tv)$, the test for this functional in
\eqref{eq:onevalue} can be made with
\[
 \Theta_*=L_T Q_T,\qquad A_*=\Theta_*F(l),\qquad
 B_*=\Theta_*[D]x .
\]
Indeed $A_*z=0$, the second support premise holds for
$\Theta_*x$, and
$\chi_*(B_*\phi)=\chi_*(A_*V)/2=\chi_T(AV)/2$.
This is just multiplication of the two premises and
\eqref{eq:twice} by $L_T$. A test for $\chi_*$ with
$\Theta=Q_T$ alone need not give this evaluation.

\subsection{An explicit correction to a primitive class}\label{sec:c05-correct}

\sectionopening{In this subsection, we correct a class $x$ with
$Hx=\sum_b\alpha_bZ_b$ to a class primitive for an enlarged
polarization $H'$, with an explicit bound for the change of its square
(Lemma~\ref{lem:correct}). The proof is finite. The lemma is applied
in Subsection~\ref{sec:c05-finite}, and Subsection~\ref{sec:gauge}
explains the required uniformity when taking limits.}

For a subset $S$ of a real algebra let $S^{[j]}$ denote the set
of products of $j$ members, with $S^{[0]}=\{1\}$. Let $n\ge1$,
$d_*=2n+2$, and put
\[
 B_n=d_*4^{d_*-1}+3,\quad W_n=(n+1)(B_n+2)^n,\quad
 C_n=(B_n W_n)^2 2^{d_*-1}.
\]
Consider a real subspace $V$ spanned by $S$, with $H\in S$,
$V^{d_*}\subset\R p$, $pV=0$, $p\ne0$ and $H^{d_*}=h p$,
$h>0$. Assume $H\in\mathcal F$ and $V$ is spanned by the
vectors bounded by integer multiples of $H$ in the cone as in
Lemma~\ref{lem:monomials}. Suppose there are finitely many
classes $e_b,Z_b$ and numbers $\delta_b\ge0$, $\sum_b\delta_b\le h$,
satisfying
\begin{align}
 e_b e_{b'}&=0\ (b\ne b'),\qquad
 e_b S^{[n+1]}=0,\qquad e_b Z_b=0, \notag\\
 Z_b&=e_b\prod_{i=0}^n(L_{bi}-e_b),\qquad L_{bi}\in S,
                                                     \label{eq:exc}\\
 Z_b m&\in[-\delta_b,\delta_b]p\quad(m\in S^{[n]}),\qquad
 2H-\sum_{b\in I}e_b\in\mathcal F\quad\text{for every subset }I .
 \notag
\end{align}

\begin{lemma}\label{lem:correct}
For $V'=V+\sum_b\R e_b$ and $H'=B_n H-\sum_b e_b$ the top
degree, annihilation, positivity and spanning assumptions above
hold with the same $p$ and a possibly different $h'>0$. For
$x\in V^{n+1}$ with $Hx=\sum_b\alpha_b Z_b$ there is
$x'\in (V')^{n+1}$ satisfying
\[
 H'x'=0,\qquad
 (x')^2-x^2=r_0 p,\qquad
 |r_0|\le C_n\sum_b\alpha_b^2\delta_b .
\]
\end{lemma}

\begin{proof}
Fix $b$ and omit its index. For $m'\in(S\cup\{e\})^{[d_*-1]}$ one has
$em'\in[-2^{d_*-1}\delta,2^{d_*-1}\delta]p$. Keep the first $e$
and process the remaining factors in order. For a further $e$
use $e=L_i-(L_i-e)$ with an index $i$ not yet used for a
retained difference factor. The first term gives an ordinary
factor in $S$, the second a new retained difference. If all
$n+1$ differences have already been retained, an extra $e$
gives zero by $eZ=0$. There are at most $2^{d_*-1}$ final
terms. With fewer than $n+1$ differences a term has at least
$n+1$ ordinary factors and vanishes. With exactly $n+1$ it
is up to sign $Z$ times $n$ ordinary factors. This proves the
estimate.

Distinct exceptional factors multiply to zero. Consequently top
products for $V'$ lie on $\R p$, and $p e_b=0$ follows from
$H^{d_*}=h p$ and $e_b H^{n+1}=0$. Write $B=B_n$. The difference
$(H')^{d_*}-(BH)^{d_*}$ is the sum over $b$ of the corresponding
single-factor differences $(BH-e_b)^{d_*}-(BH)^{d_*}$.
Telescope the latter as $d_*$ products with one factor $-e_b$
and all other factors $BH-e_b$ or $BH$. Expanding gives sum of
absolute coefficients at most $d_*(2B)^{d_*-1}$. Thus the total
change of top coefficient has modulus at most
$d_*(4B)^{d_*-1}h<B^{d_*}h$. This proves positivity.

The cone contains $H'-H=(B-3)H+(2H-\sum e_b)$, so the old
bounds persist. It contains $H'+e_b$ by the subset omitting $b$,
and $2H'-e_b=2(H'-H)+(2H-e_b)$ by the singleton subset.
This proves the spanning assertion.

For each $b$ telescope
$\prod_i(L_{bi}-e_b)-\prod_i(L_{bi}-BH)=(BH-e_b)w_b$,
where $w_b$ is a sum of $n$-fold products in $S\cup\{e_b\}$
with total absolute coefficients at most $W_n$. Indeed there
are $n+1$ differences, and each of the other $n$ factors has
coefficient sum at most $B+2$. Multiplying by $e_b$ kills the
second product, so $H'e_bw_b=Z_b$. Now put
\[
 x'=x-B\sum_b\alpha_b e_b w_b .
\]
Since $e_b x=0$, this is primitive for $H'$. The square changes
by $B^2\sum_b\alpha_b^2 e_b^2 w_b^2$. Applying the first
estimate to the expanded products gives the claimed bound.
\end{proof}

\subsection{Finite geometric realizations}\label{sec:c05-models}

\sectionopening{In this subsection, we state the conditions on
geometric models under which Lemma~\ref{lem:correct} applies
(Hypothesis~\ref{hyp:models}), construct the exceptional classes
from them (Lemma~\ref{lem:cycles}), discuss on which sets the
representative rule may be required, and show that the hypothesis
survives repetition of terms (Lemma~\ref{lem:repeat}).}

Here is a sufficient list of conditions on a geometric model for
applying Lemma~\ref{lem:correct}. These are hypotheses and will
be used only for the next theorem. Start in a real algebra with
a degree functional $N_0$, a finite set $S_0$ of divisors
containing $0,H$, and a class $x\in(\operatorname{span}S_0)^n$.
Assume
\begin{equation}\label{eq:errorlist}
 Hx=\sum_{j\in J}\alpha_j C_j,\qquad
 C_j=D_j\prod_{i=1}^n L_{ji},\qquad D_j,L_{ji}\in S_0,
\end{equation}
and write $h_0=N_0(H^{2n})>0$. Take $0\le\delta_j\le h_0$
satisfying
\[
 |N_0(C_j m)|\le\delta_j\qquad (m\in S_0^{[n-1]}) .
\]

For instance $\delta_j=N_0(D_j H^{2n-1})$ suffices if for
$D_j$ times $2n-1$ factors the degree is nonnegative on the
cone, and $H\pm v$ belong to that cone for every $v\in S_0$.
Indeed write $H$ as the half sum of $H+v$ and $H-v$ and $v$
as their half difference in each position. The triangle inequality
applied to the expansion gives the bound. The additional inequality
$\delta_j\le h_0$ follows if $N_0((H-D_j)H^{2n-1})\ge0$.

\begin{hypothesis}[Finite geometric realizations]\label{hyp:models}
For every positive integer $b$ suppose there is a common model
with the support rules of Lemma~\ref{lem:restriction}, the
ratio-two conclusion of Lemma~\ref{lem:ratio} for the function
$P$ below, and $b$ algebra maps into it from the initial algebra.
Assume the two representative conditions of
Lemma~\ref{lem:restriction} for every finite family of classes
in the cone $\mathcal F$ of the model, after a common rescaling
as allowed there. The family may be chosen after the model. It
may depend on the models for other values of $b$. For each map
use the same symbols for images. Require the following conditions.

\begin{enumerate}
\item There is a class $p_0$ such that each $m\in S_0^{[2n]}$
has image $N_0(m)p_0$. We have $p_0 S_0=0$, and $p_0$ vanishes
on $\{D_j>0\}$ for each $j$.
\item The cone contains the classes of all convex functions. We have $H\pm v\in\mathcal F$ for $v\in S_0$.
There are representatives with $H,L_{ji},H-L_{ji},H-D_j$ convex
and $D_j\ge0$. We may change each marked convex factor by a
linear function to give it a nonnegative representative. In
doing so the first representative condition can be used also
relative to a basic set $\Lambda$ that is the whole space or one
of the sets $\{D_j>0\}$. Namely if a product of marked factors
times $q$ vanishes on $\Lambda$, then $q$ vanishes on $\Lambda$
intersected with the common positive locus of these factors.
Any finite number of marked representatives and finitely many
such requirements may be imposed simultaneously.
\item There are four classes $y_0,y_1,w,y$ of square zero in the
cone, the first two represented by convex functions, with all
nonnegative real multiples of $y$ in the cone. With a subscript
$a$ denoting the copy, the model has a function $P$ as in
Lemma~\ref{lem:ratio} for which
\[
 N\left(P\prod_{a=1}^b(p_0 y_0 y_1 w y)_a\right)\ne0 .
\]
\end{enumerate}
\end{hypothesis}

For these conditions we may use functions up to equality outside
negligible sets if all support rules, choices, maxima, minima and
class identities hold with that convention. In particular the
assertion about the unit class then means that a locus on which
it vanishes is negligible.

\begin{lemma}\label{lem:cycles}
In each copy there are classes $e_{sj}$, $s=0,1$, with pairwise
zero products for distinct indices, such that
\begin{align}
 e_{sj} y_s&=0,\quad e_{sj} S_0^{[n]}=0,\quad
 e_{sj}(D_j-e_{sj})\prod_i (L_{ji}-e_{sj})=y_s C_j,
 \label{eq:cycle}\\
 H+\sum_{j\in I}(y_s-e_{sj})&\in\mathcal F
                 \qquad(I\subseteq J). \notag
\end{align}
\end{lemma}

\begin{proof}
Use separate marked representatives $l_{sji}$ for every occurrence
of $L_{ji}$. On $\{D_j>0\}$ the class
$(\prod_i L_{ji})m$ vanishes for every $m\in S_0^{[n]}$
by the top-degree assumption. By simultaneous restriction arrange
that every such $m$ vanishes on
$\{A_{sj}>0\}$, where $A_{sj}=\min(D_j,l_{sj1},\ldots,l_{sjn})$.
We may also make these sets pairwise disjoint. Indeed apply the
same top-degree assertion to the product of the two groups of $n$
distinctly marked factors on $\{D_j>0\}$ and use $q=1$. Since
one difference from the minimum vanishes at every point,
\[
 R([A_{sj}])=0,\quad
 R(t)=(D_j-t)\prod_i(L_{ji}-t).
\]
The function $H-A_{sj}$ is convex as the maximum of the
corresponding differences.

Choose separate nonnegative convex representatives $\phi_{sj}$
of $y_s$. For each fixed $s$, arrange that they have pairwise
disjoint positive loci, and that $y_s$ vanishes there, by applying
the representative property to $y_s^2=0$ with two marked factors
and then with one. Put $e_{sj}=[\min(A_{sj},\phi_{sj})]$.
The annihilations and pairwise zero products follow by support.
For $a=[A_{sj}]$, $e=e_{sj}$ we have $(a-e)(y_s-e)=0$
by disjointness of the positive parts. Thus
$(y_s-e)(R(a)-R(e))=0$ by polynomial divisibility. As
$R(a)=0$ and $y_s e=0$, we obtain
$eR(e)=y_s R(e)=y_s R(0)$. Finally a representative of the
last class in~\eqref{eq:cycle} is
\[
 H+\sum_{j\in I}(\phi_{sj}-A_{sj})^+
   =\max\big(\{H\}\cup\{H-A_{sj}+\phi_{sj}:j\in I\}\big).
\]
This is convex, since at most one of the summands is positive at
a given point. This proves all assertions.
\end{proof}

The proof uses item (2) only in the following cases. On
$\{D_j>0\}$ the marked factors are those of $L_{j1},\ldots,L_{jn}$
with $q\in S_0^{[n]}$, or those of two indices with $q=1$. On the
whole space the marked factors represent $y_s$, with $q=1$ or
$q=y_s$. Lemma~\ref{lem:restriction} uses only the whole space.

In the realizations of Proposition~\ref{prop:powercriterion} the
rule holds on every basic set, by Lemma~\ref{lem:moving}, for any
finite list of requirements. There the convention on negligible
sets is in force. Moved functions satisfy their inequalities only
outside negligible sets, and the unit may vanish on nonempty
negligible sets. For example $y=[\max(l,0)]=[\max(-l,0)]$
vanishes on $\{l>0\}$ and on $\{l<0\}$. A representative chosen
for both sets with $q=1$ has its positive locus in $\{l=0\}$ up
to a negligible set. This is consistent, since $\{l=0\}$ need not
be negligible.

In the proof of Proposition~\ref{prop:movingfamily}
the moved function $a+g_j$ is less than $\max(a,b)$ only where
$g_j<0$, and these points lie on $\{a=b\}$ up to a negligible set.
With $a=0$, $b=l$ and $\lambda_j=l$, the representative
$\max(l,0)-g_j$ of $y$ has exactly this property.

The rule cannot be required on every subset. For a nonzero
square-zero class $y_s$ a representative $\phi\ge0$ can be chosen
so that $y_s$ vanishes on $\{\phi>0\}$. If $\{\phi=0\}$ were
allowed, $y_s$ would vanish there by the function rule. A second
representative chosen for both sets with $q=1$ would then have a
negligible positive locus, by the union rule of
\S\ref{sec:moving}. It would represent zero, contradicting
$y_s\ne0$. The set $\{\phi=0\}$ need not be basic.

\begin{lemma}\label{lem:repeat}
Suppose Hypothesis~\ref{hyp:models} holds for~\eqref{eq:errorlist}.
Let $m_j$ be positive integers. Then it holds for the list in
which term $j$ occurs $m_j$ times with coefficient $\alpha_j/m_j$
and bound $\delta_j$.
\end{lemma}

\begin{proof}
The new list has the same class $x$ and decomposes $Hx$ by
\eqref{eq:errorlist}. Its divisors are the same $D_j,L_{ji}$,
so the bounds on $N_0(C_j m)$ and
$\delta_j\le h_0$ persist. Items (1) and (3) involve only $S_0$,
the sets $\{D_j>0\}$ and the auxiliary classes. They are unchanged.
So are the convexity conditions in item (2) and its basic sets,
since the sets $\{D_j>0\}$ of the new list are the old ones. Two
occurrences of the same term are made disjoint as in
Lemma~\ref{lem:cycles}, since $(\prod_i L_{ji})^2\in S_0^{[2n]}$
vanishes on $\{D_j>0\}$ by item (1).
The new list needs more marked representatives and more
requirements, but still finitely many. Item (2) allows this. The
representative conditions of Lemma~\ref{lem:restriction} are
assumed for every finite family of classes in $\mathcal F$, and
the ratio-two conclusion does not involve the list.
\end{proof}

\subsection{The finite lower bound}\label{sec:c05-finite}

\sectionopening{In this subsection, we prove the lower bound for
$(-1)^nN_0(x^2)$ under Hypothesis~\ref{hyp:models}
(Theorem~\ref{thm:finitecost}), by combining Lemmas~\ref{lem:correct},
\ref{lem:cycles} and~\ref{lem:repeat} with
Proposition~\ref{prop:smallratio} and
Lemmas~\ref{lem:restriction} and~\ref{lem:ratio}. The bound is used
in Subsections~\ref{sec:gauge} and~\ref{sec:c05-sign}.}

\begin{theorem}\label{thm:finitecost}
Suppose Hypothesis~\ref{hyp:models} holds for~\eqref{eq:errorlist}.
It suffices to have the models for an unbounded set of copy
counts $b$. Under either form of this hypothesis,
\[
 (-1)^n N_0(x^2)\ge
       -\frac{n C_n}{2}|J|\sum_j\alpha_j^2\delta_j .
\]
Moreover
\begin{equation}\label{eq:costfree}
 (-1)^n N_0(x^2)\ge
       -\frac{n C_n}{2}\left(\sum_j|\alpha_j|\sqrt{\delta_j}\right)^2 .
\end{equation}
\end{theorem}

\begin{proof}
\proofstep{The enlarged polarization}
Put $M=|J|/2$ for a nonempty list and $M=1$ otherwise.
This is a positive rational, so cone membership is preserved
by the scaling. Set $Y_s=M y_s$,
$K=H+Y_0+Y_1$, $p=p_0Y_0Y_1$, and let
\[
 S=\{v+aY_0+b'Y_1:v\in S_0,\ a,b'\in\{-1,0,1\}\}.
\]
This set contains $K$, and $K\pm u\in\mathcal F$ for $u\in S$.
In degree $2n+2$ only terms containing both $Y_s$ exactly once
can survive. Indeed products of $2n+1$ old factors vanish, and
$Y_s^2=0$. Thus all top products are on $\R p$, $p S=0$ and
\[
        K^{2n+2}=(2n+2)(2n+1)h_0 p .
\]
Apply Lemma~\ref{lem:correct} with this $K$ in place of $H$,
index $(s,j)$, the classes of Lemma~\ref{lem:cycles} and
\[
 Z_{sj}=y_s C_j,\qquad \delta_{sj}=n\delta_j/M .
\]
To check~\eqref{eq:exc}, $e_{sj}$ kills $n+1$ factors from $S$.
Expand the product. A term with $Y_s$ dies by $e_{sj}y_s=0$, and a
term with $Y_{1-s}$ twice dies by $y_{1-s}^2=0$. Every other term
has at least $n$ old factors and dies by $e_{sj}S_0^{[n]}=0$.
It kills $Z_{sj}$ as well. In $Z_{sj}$ times $n$ factors, only the terms with one
$Y_{1-s}$ can survive. There are at most $n$ of them and each
has coefficient bounded by $\delta_j/M$ on $p$. Thus
\[
 \sum_{s,j}\delta_{sj}\le 2n |J| h_0/M
 \le 4n h_0 < (2n+2)(2n+1)h_0 .
\]
For arbitrary subsets $I_0,I_1\subseteq J$ we have
\[
 2K-\sum_s\sum_{j\in I_s}e_{sj}
 =\sum_s\left(H+\sum_{j\in I_s}(y_s-e_{sj})
                     +(2M-|I_s|)y_s\right)\in\mathcal F
\]
by~\eqref{eq:cycle} and $2M\ge |J|$. This is where the factor
one half in the choice of $M$ enters.

\proofstep{The corrected square}
Now use $X=x(Y_1-Y_0)$, which satisfies
\[
 KX=M\sum_j\alpha_j(Z_{1j}-Z_{0j}),\qquad
 X^2=-2N_0(x^2)p .
\]
The first identity uses $(Y_1+Y_0)(Y_1-Y_0)=0$.
The corrected primitive square in dimension $2n+2$ is therefore
\[
 (-2N_0(x^2)+r_0)p,\qquad
 |r_0|\le 2n C_n M\sum_j\alpha_j^2\delta_j .
\]
If the first inequality of the theorem fails, then
$(-1)^{n+1}(-2N_0(x^2)+r_0)<0$.

\proofstep{All copies at once}
The same argument works simultaneously for all copies in all
models. To be precise, choose one realization for each available number
of copies, and take the product of the algebras indexed by each
realization and each copy inside it. Use the product cone and
only the span of the tuples of corresponding generators in $S$.
All top coefficients are identical across coordinates by the
initial top-degree rule and the expansion in $Y_0,Y_1$. The same
is true of the products with $Z_{sj}$ used in~\eqref{eq:exc}.
Thus Lemma~\ref{lem:correct} applies in the product itself,
giving one scalar $r_0$. Indeed its reduction of an exceptional
top monomial uses the same polynomial expansion in every coordinate.
Each surviving term is $Z_{sj}$ times ordinary factors, whose
top coefficient is common. No compatibility of the chosen
representatives in distinct models is needed. Its top class is nonzero by the degree
hypothesis. The corrected top class annihilates the enlarged span,
as proved in the lemma. Adjoin $w$ for the even-to-odd reduction
and use $y$ for Proposition~\ref{prop:smallratio}. Both $pw$ and
$pyw$ are nonzero by the degree hypothesis.

We get one $T$ for all coordinates. Choose an available $b>2(1+T)$ and project
the resulting relations for $\rho=2/b$ to this realization.
The representative hypotheses, Lemma~\ref{lem:restriction} and
the product rule for ratios give a system of ratio two. Its
assumed vanishing contradicts the nonzero degree of
$P\prod_a(p w y)_a$. This proves the first inequality.

\proofstep{Repetition of terms}
Finally set $u_j=|\alpha_j|\sqrt{\delta_j}$. For $\epsilon>0$
take $m_j=\lfloor u_j/\epsilon\rfloor+1$ copies of term $j$ with
coefficient $\alpha_j/m_j$. By Lemma~\ref{lem:repeat} the
first inequality applies to this list. Since $m_j\le u_j/\epsilon+1$
and $u_j/m_j\le\epsilon$, the factor multiplying $n C_n/2$
in the error satisfies
\[
 \left(\sum_j m_j\right)\sum_j\frac{u_j^2}{m_j}
 \le\left(\sum_j(u_j+\epsilon)\right)\sum_j u_j .
\]
Let $\epsilon$ decrease to zero. This includes zero weights and
proves~\eqref{eq:costfree}.
\end{proof}

For a complex class with real divisors in~\eqref{eq:errorlist},
both bounds hold for $N_0(x\bar x)$ with the same constants,
using $|\alpha_j|^2$ in the first. Indeed add the first bounds
for the real and imaginary parts, using
$x\bar x=(\Re x)^2+(\Im x)^2$ and
$(\Re\alpha_j)^2+(\Im\alpha_j)^2=|\alpha_j|^2$.
Repeat terms only after this addition, with the common
multiplicities determined by $u_j=|\alpha_j|\sqrt{\delta_j}$.
The preceding argument gives~\eqref{eq:costfree} without loss. This extends to a limit of such identities whenever
the numerical pairings converge and the upper bounds have the
stated uniform control. An approximation to $Hx$ alone does not
supply such identities.

\subsection{A quantitative passage to the limit}\label{sec:gauge}

\sectionopening{In this subsection, we introduce the distances
$q_k$ of~\eqref{eq:gauge}, extend the degree to the completion, and
prove that the finite estimate of Theorem~\ref{thm:finitecost} is
stable under approximation (Proposition~\ref{prop:stable}), together
with a limit version. We prove this explicitly since qualitative
continuity of degrees does not by itself give a uniform estimate for
varying polarizations. The result is used in
Subsection~\ref{sec:c05-sign}.}

Let the real algebra now be graded by degree, generated in
degree one by the classes of differences of convex functions.
In this paragraph we need only the degrees up to $2n$.
The class map is additive and respects rational multiples.

Fix a positive weight $\omega$ on the domain of these functions
and put $|D|_\omega=\sup |D|/\omega$. Assume this is finite for
the functions in use. Call $D$ bounded by $H$ in the cone if both
$H+D$ and $H-D$ are convex. Denote the set of differences of two
convex functions of size at most one by $\mathcal U$.

We assume that the cone of convex functions is closed under maxima,
sums, nonnegative rational multiples and addition or subtraction
of linear functions, and that each convex
function can be made nonnegative by subtracting a linear function
of zero class. Suppose $N_0$ is real on real classes, is nonnegative
on products of $2n$ convex classes and on a nonnegative function
times $2n-1$ convex classes, and satisfies
\begin{equation}\label{eq:size}
 0\le N_0(D H^{2n-1})\le A\, |D|_\omega M^{2n-1}
 \quad(D\ge0,\ H\text{ convex},\ |H|_\omega\le M,\ M\ge1).
\end{equation}
We use the same upper bound in absolute value for a signed $D$,
which follows by writing $D=D^+-D^-$, using positivity and the
two bounds. To apply it to a convex $D$ one need not change its
representative. We assume the finite geometric hypotheses for the
error lists used below, and positive
top degree for the polarizations in use.

For $1\le k\le 2n$, define on homogeneous classes of degree $k$
the quantity
\begin{equation}\label{eq:gauge}
 q_k(x)=\inf\sum_\ell
       \left(\frac{|\alpha_\ell|}{J_\ell^k}\right)^{1/e},
       \qquad e=2n+2 .
\end{equation}
Take the infimum over finite expressions
$x=\sum_\ell\alpha_\ell D_\ell U_{\ell1}\cdots U_{\ell,k-1}$
with $J_\ell\ge1$, $D_\ell,U_{\ell i}\in\mathcal U$,
$|D_\ell|_\omega\le J_\ell^{-e}$. Complex coefficients are allowed
in the complexification. Every product admits such a representation
by rational rescaling, even with all $J_\ell=1$. Concatenating
expressions proves subadditivity and
$q_k(cx)=|c|^{1/e}q_k(x)$.

Also
\[
 q_{k+l}(xy)\le q_k(x)q_l(y)\qquad(k+l\le 2n),
\]
because in each product one can retain the distinguished factor
with larger $J$, absorbing the other distinguished factor into
the ordinary ones. Thus quotienting by the subspaces where these
quantities vanish and completing in the distances $q_k(x-y)$
gives continuous products up to degree $2n$. Conjugation preserves
the distances by conjugating coefficients.

For a top monomial the other $2n-1$ factors expand into differences
of convex functions of size at most one. Apply~\eqref{eq:size}
to each resulting product after polarization. In detail for
$m=2n-1$ and convex $V_i$,
\[
 m!\prod_{i=1}^m V_i=
  \sum_{I\subseteq\{1,\ldots,m\}}(-1)^{m-|I|}
                           \left(\sum_{i\in I}V_i\right)^m .
\]
Expansion cancels the monomials missing any index. The sizes of
the sums are at most $m$. Consequently
$|N_0(D U_1\cdots U_{2n-1})|\ll_{n,A}J^{-e}$. Since
$J\ge1$ and $e>2n$, summing gives
\[
 |N_0(x)|\ll_{n,A}q_{2n}(x)^e .
\]
Here one uses $\sum a_i^e\le(\sum a_i)^e$ for nonnegative $a_i$
and then takes the infimum. Hence the degree extends to the
completion.

For $D\ge0$ write $\deg_H D=N_0(DH^{2n-1})$. A finite expression
$Y=\sum_j\alpha_jD_j\prod_{i=1}^n u_{ji}$ will be used with
$D_j\ge0$ and all factors bounded by $H$ in the cone. Its defect
in this subsection is
\[
                   S_H(Y)=\sum_j|\alpha_j|\sqrt{\deg_H D_j},
\]
with the expression understood. For use in
Theorem~\ref{thm:finitecost}, replace each $u$ by
$(H+u)/2-(H-u)/2$. The two resulting convex functions and their
complements in $H$ are convex, hence they satisfy the required
bounds. This replacement multiplies the defect by at most $2^n$.
The degree bound for the new terms follows by the half-sum and
half-difference calculation preceding Hypothesis~\ref{hyp:models}.

\begin{proposition}\label{prop:stable}
Suppose $H$ is convex and $X=\sum_l\beta_l\prod_{i=1}^n v_{li}$, with all factors
bounded by $H$ in the cone, and $Y$ is as above. Suppose further
that
\[
 |H|_\omega\le L,\quad \sum_j|\alpha_j|,\ \sum_l|\beta_l|\le L,
 \quad L\ge1,\qquad
 q_{n+1}(HX-Y)<\delta^2,\quad 0<\delta\le1 .
\]
Then for a constant $C=C(n,A)\le c_n(1+A)^{k_n}$, with $c_n,k_n$
depending only on $n$ (every defect term in the proof carries a factor $\sqrt A$),
\begin{equation}\label{eq:perturb}
 (-1)^nN_0(X\bar X)\ge
          -C\big(S_H(Y)+\delta L^{n+1}\big)^2 .
\end{equation}
\end{proposition}

\begin{proof}
\proofstep{Decomposing the error}
Use~\eqref{eq:gauge} to express $E=HX-Y$ with total sum less
than $\delta^2$. For one nonzero term $\alpha D U_1\cdots U_n$
put $t=(|\alpha|/J^{n+1})^{1/e}$. Split $D$ into its positive
and negative parts. Each lies in $\mathcal U$ and has
$|D^\pm|_\omega\le J^{-e}$. Indeed for $D=A_1-A_2$ the positive part is
$\max(A_1,A_2)-A_2$, and similarly for the negative part. A sum
of the two convex functions defining a difference bounds that
difference in the cone. Summing such bounds gives a convex
$B$ with $|B|_\omega\le2(n+2)$ controlling both parts and all
$U_i$. Take a rational $t<q<2t$, and add $q B$ to an auxiliary
polarization $H'$, initially zero. The resulting $H'$ is convex
with $|H'|_\omega\le4(n+2)\delta^2$. Write $K=H+H'$.
Every scaled factor $qD^\pm,qU_i$ of this term is bounded by
$K$ in the cone, and its coefficient is $\pm\alpha/q^{n+1}$.

Choose $M=(1+4(n+2))L$ so that $|K|_\omega\le M$.
By~\eqref{eq:size} the total defect for the two parts of this
term in polarization $K$ is at most
\[
 2\sqrt A\, M^{n-1/2}
           t^e q^{-n-1/2}J^{n+1-e/2}
 \le 2\sqrt A\,M^n t .
\]
Here $t\le1$ and $e=2n+2$. We obtain the exact expression for
$E$ with defect $O_{n,A}(M^n\delta^2)$.

\proofstep{Changing the polarization}
Put $m=2n-1$. Positivity of mixed products gives for each
original $D_j$
\[
 \deg_K D_j-\deg_H D_j
 =\sum_{i=0}^{m-1}N_0(D_j H' K^{m-1-i}H^i)
 \le m N_0(H'K^m).
\]
Indeed replacing $D_j$ by $H$ increases each summand because
$H-D_j$ is convex. Then replace all $H$ by $K$, using convexity
of $H'$. By~\eqref{eq:size} we have
$0\le N_0(H'K^m)\ll_{n,A}M^{2n-1}\delta^2$.
Taking square roots therefore increases the defect of $Y$ by
$O_{n,A}(L M^n\delta)$. For $H'X$, subtract a linear function
from $H'$ to give a nonnegative representative of its class.
It is bounded in the cone by $K$ since addition or subtraction
of the linear function preserves convexity. Its degree is the
same, so $H'X$ has defect $O_{n,A}(L M^n\delta)$ as well.
Apply the complex form of~\eqref{eq:costfree} to the exact
identity $KX=Y+E+H'X$, accounting for the factor $2^n$ above.
This gives~\eqref{eq:perturb}.
\end{proof}

There is also a precise limit version. Assume each of the finitely
many occurrences of a factor $u$ in $X,Y$ is a limit in $q_1$ of
functions $u_l$ bounded in the cone by convex $B_{u,l}$ with
$B_{u,l}\to H$ in $q_1$ and $|B_{u,l}|_\omega\le M$. Assume
$D_{j,l}\ge0$ for effective factors and take also convex $B_{0,l}$
converging to $H$ with this bound. Count the occurrences with
multiplicity and let $K_0$ be their number plus one. The sum
$H_l=B_{0,l}+\sum_u B_{u,l}$ satisfies $H_l\to K_0 H$ and
$|H_l|_\omega\le K_0 M$, and bounds every approximating factor in the cone.
Suppose $L\ge1$ bounds this size, $K_0\sum_j|\alpha_j|$ and
$\sum_l|\beta_l|$. If $0<\delta\le1$ and $q_{n+1}(K_0(HX-Y))<\delta^2$, then
\[
 (-1)^n N_0(X\bar X)\ge
 -C\left(K_0^{n+1/2} S_H(Y)+\delta L^{n+1}\right)^2 ,
\]
provided the finite model hypotheses apply to the approximants
and perturbations.

Indeed the strict error inequality holds
eventually for $H_l X_l-K_0 Y_l$ by continuity of products.
Use Proposition~\ref{prop:stable} and continuity of the degree.
The factor $K_0^{n+1/2}$ comes from the coefficient $K_0$ and
the square root of $K_0^{2n-1}$ in the degree.
This argument proves stability for the specific distances
\eqref{eq:gauge}. An application to an independently constructed
class space requires comparison with its topology.

\subsection{The quantitative sign needed for the two classes}\label{sec:c05-sign}

\sectionopening{In this subsection, we state the quantitative sign
condition for the classes of Hypothesis~\ref{hyp:geom}
(Hypothesis~\ref{hyp:sign}), explain how
Theorem~\ref{thm:finitecost} and Proposition~\ref{prop:stable} would
supply it, and prove that the two hypotheses are incompatible
(Theorem~\ref{thm:obstruction}). We then explain why this reduction
is tautological and what a useful version must add.}

\begin{hypothesis}\label{hyp:sign}
For each $c\in\C$ set $\zeta=c\overline{\mathcal R\xi'}$.
There are numbers $A_i\ge1$ bounded by a polynomial in $1+i$,
fixed before choosing $(t_i)$, such that for every $0<t_i\le1$
with $1/t_i$ polynomially bounded, for arbitrarily large $i$,
\begin{equation}\label{eq:cost}
 (-1)^r N\big((\xi+t_i^3\zeta)\overline{(\xi+t_i^3\zeta)}\big)
                 \ge -A_i t_i^4 .
\end{equation}
\end{hypothesis}

The exponents in this bound are significant. To see the accounting,
suppose a polarization is
$H=t^{-6}D_0+\sum_{j=0}^{12}t^jL_j$, where $D_0\ge0$, $D_0^2=0$ and
$D_0\xi=D_0\zeta=0$. Put $\deg_H D=N(DH^{2r-1})$. If the finitely
many mixed degrees in $D_0,L_j$ are polynomially bounded in $i$,
there is $d_i$, polynomial in $i$, with
$\max(|\deg_H D_0|,t^6|\deg_H L_{12}|)\le d_i$ for $0<t\le1$, by expanding and
using $D_0^2=0$. Suppose degrees of effective functions are
nonnegative and monotone. For an error term $\alpha D y$ with
$y$ an allowed product of $r$ controlled divisors, measure its
squared defect by $|\alpha|^2\deg_H D$.

If the indicated rescaled factors are controlled by $H$, then
for $w=0,3$ and $0\le j<12$ the decomposition
\[
 t^{w+j}D_0 u y=t^{w+5}(t^{-6}D_0)(t^{j+1}u)y
\]
with $r-1$ factors in $y$ has squared defect at most $d_i t^{2w+4}$.
For $0\le D\le D_0$, the term $t^{3+j}Dy=t^2(t^{j+1}D)y$
has squared defect at most $d_i t^4$. Finally $t^{w+12}L_{12}y$ with
$L_{12}\ge0$ has squared defect at most $d_i t^{2w+6}$ when written with
divisor $t^{12}L_{12}$.

If the term count and external coefficients have polynomial bounds
in $i$ uniform in $t$, the sum of the defects is at most a polynomial
in $i$ times $t^2$. Its square is therefore bounded by a polynomial
in $i$ times $t^4$. Consequently Theorem~\ref{thm:finitecost} proves
\eqref{eq:cost} if the indicated errors give exact decompositions
of $H(\xi+t_i^3\zeta)$ satisfying its geometric hypotheses, or
if these data are limits of finite realizations with the stated
uniform bounds and converging numerical pairings. To see the latter,
at fixed $i,t_i$ apply the complex inequality to the approximations,
then pass to the limit. The factor $r C_r/2$ is independent of
the number of terms.

For clarity, the same conclusion follows from a quantitative
approximation. Say a sequence is negligible if it is
$O_B((1+i)^{-B})$ for every $B>0$. Let $X_i,Y_i$ be the finite
expressions in the limit version of Proposition~\ref{prop:stable},
with $n=r$ and $H=H_i$ the indicated polarization. Suppose
$K_{0,i}$ and $S_{H_i}(Y_i)/t_i^2$ have polynomial upper bounds
independent of the choice of $(t_i)$, whereas $L_i$ may be
polynomially bounded for each admissible sequence separately.
Suppose also that the constant $A$ and the weight $\omega$
in~\eqref{eq:size}, applied to the $i$-th model, can be chosen
independent of $i$, or more generally with $A=A_i^\ast$ polynomially
bounded in $i$ independently of $(t_i)$; the product and degree bounds below use this. We also
assume that $\xi$ and $\zeta$ map into the completion of each model,
that $q_r^{(i)}(\xi)$ and $q_r^{(i)}(\zeta)$ are polynomially bounded
in $i$, and that $N_0^{(i)}(u\bar v)=N(u\bar v)$ for
$u,v\in\{\xi,\zeta\}$.

Suppose the errors
\[
 q_r(X_i-\xi-t_i^3\zeta),\qquad q_{r+1}(H_i X_i-Y_i)
\]
are negligible. Then so is the latter distance after multiplying
its argument by $K_{0,i}$. Put
$\delta_i=\big(2q_{r+1}(K_{0,i}(H_iX_i-Y_i))+\e^{-i}\big)^{1/2}$.
This is positive, negligible and at most
one eventually. Thus $\delta_i L_i^{r+1}\le t_i^2$ eventually.
The difference in the two numerical squares is negligible by
the product and degree bounds, since $q_r^{(i)}(\xi+t_i^3\zeta)$ grows
at most polynomially. In particular it is at most $t_i^4$ in modulus eventually.
The limit estimate gives~\eqref{eq:cost} with a polynomial $A_i$
fixed independently of $(t_i)$.

What remains is to construct the
finite models and these approximations for the two classes, with
the required support, degree and uniformity properties.

\begin{theorem}[Obstruction]\label{thm:obstruction}
Hypotheses~\ref{hyp:geom} and~\ref{hyp:sign} cannot hold for the
same zero. In particular a construction satisfying both for every
proposed right-half-strip standard zero over $\Q$ in ranks at least
two, together with the ingredients on transfer and rank one of
Proposition~\ref{prop:reduce}, would imply~\eqref{eq:target}.
\end{theorem}

\begin{proof}
Write $x=(-1)^r\Re N(\xi\bar\zeta)$ and
$y=(-1)^rN(\zeta\bar\zeta)\in\R$. By Proposition~\ref{prop:two}
the left side of~\eqref{eq:cost} is $2t_i^3x+t_i^6y$.
If $x<0$, choose $t_i=\min(1,-x/(A_i+|y|))$. Its reciprocal
has polynomial growth. Dividing~\eqref{eq:cost} by $t_i^3$ yields
\[
 0\le 2x+A_i t_i+y t_i^3\le 2x+(A_i+|y|)t_i\le x<0
\]
at an admissible index. Thus $x\ge0$ for every phase and amplitude
$c$. Taking $c=-(-1)^rN(\xi\,\mathcal R\xi')$ forces that pairing
to vanish, contrary to Proposition~\ref{prop:two}. The final
implication follows since, in the open right half-strip, the
reciprocal gamma and deleted finite polynomials of a standard
factor are nonzero.
\end{proof}

\noindent
This reduction is tautological at the level of statements. Under
Hypothesis~\ref{hyp:geom} the left side of~\eqref{eq:cost} is
$2t^3x+t^6y$ with $x,y$ independent of $i$. If $x\ge0$ then
\eqref{eq:cost} holds with $A_i=\max(1,|y|)$, since $t^6\le t^4$ for
$t\le1$. Hence, given Hypothesis~\ref{hyp:geom},
Hypothesis~\ref{hyp:sign} for all $c$ is equivalent to
$N(\xi\,\mathcal R\xi')=0$, which contradicts the second identity of
Proposition~\ref{prop:two}.

Hypothesis~\ref{hyp:sign} is a target
shaped to match what Theorem~\ref{thm:finitecost} and
Proposition~\ref{prop:stable} deliver. It is not a weaker or
independent hypothesis. Proving~\eqref{eq:cost} for every $c$ as stated
forces $N(\xi\,\mathcal R\xi')=0$. Under
Hypothesis~\ref{hyp:models}, Theorem~\ref{thm:finitecost} bounds $(-1)^nN_0(x^2)$ from below for every
class $x$ with a decomposition as in~\eqref{eq:errorlist}, in terms of
its defect. The content specific
to $\xi$ lies in the decompositions or approximations of
$H(\xi+t^3\zeta)$ of defect $O(t^2)$, up to factors polynomial in $i$,
required in the accounting after Hypothesis~\ref{hyp:sign}.

The classes are equally unconstrained by Hypothesis~\ref{hyp:geom}
itself. They enter it only through the two numbers $N(\xi X)$,
$X=\bar\xi,\mathcal R\xi'$. Let $\nu<0$ be the value in
Proposition~\ref{prop:two}. The pair $(0,\nu)$ is realized by the
algebra $A=\C[e_1,e_2]/(e_1^2,e_2^2)$, the cohomology ring of
$\mathbb P^1\times\mathbb P^1$. On it the involution conjugates
coefficients, $N$ is the coefficient of $e_1e_2$, $\mathcal R$
exchanges $e_1$ and $e_2$, $\xi=e_1$ and $\xi'=\nu e_1$. Then
$N(\xi\bar\xi)=0$ and $N(\xi\,\mathcal R\xi')=\nu$. So, once the
analytic data of Hypothesis~\ref{hyp:geom} are given, its class part
holds in this model, and Hypothesis~\ref{hyp:sign} fails in it. A
useful version must tie the classes to the analysis. Concretely:
\begin{itemize}
\item the classes are the values $\xi=R(\mathcal A)$ of a
class-valued theta series;
\item $N$ realizes the layers of~\eqref{eq:layerT} through a local
degree formula;
\item the same algebra and $N$ satisfy Hypothesis~\ref{hyp:models};
\item $H(\xi+t^3\zeta)$ admits decompositions or approximations with
$S_H(Y)/t^2$ polynomially bounded, as in the accounting after
Hypothesis~\ref{hyp:sign}.
\end{itemize}

Even the displayed equations of \S\ref{sec:geo} for the first two can
be met in this model. Let $a^{(1)}_i,a^{(2)}_i$ be the scalar layers of
the two lines of the table in Hypothesis~\ref{hyp:geom} and $\mathcal G^{(1)},\mathcal G^{(2)}$ their sums. Take
\begin{itemize}
\item $F_{-1-i}=\nu^{-1}a^{(2)}_ie_1+a^{(1)}_ie_2$ for $i\ge0$;
\item $Z_j=0$, $D_0=D_1=0$;
\item $F_0=-\mathcal A$ and $F_j=0$ for $j>0$.
\end{itemize}
Then $N(XF_{-1-i})$ is the prescribed layer in each line. By the
computation in the proof of Proposition~\ref{prop:two},
$R(\mathcal A)=\nu^{-1}R(\mathcal G^{(2)})e_1+R(\mathcal G^{(1)})e_2=e_1=\xi$.
The two-sided sum vanishes, and the relations for the leading
coefficients hold with both sides zero. Here $F_0$ is not a fixed-index sum of ordinary theta tests
and has residue $-\xi$, which \S\ref{sec:geo} excludes only in words.
The construction must therefore meet three further requirements:
\begin{itemize}
\item the logarithmic layers must give the prescribed local leading
coefficient. In the second pairing, $R$ cannot pass through the full
sum of ordinary layers, since each $R(a_i)$ is zero by~\eqref{eq:layers}
whereas $R(\mathcal G^{(2)})=\nu\ne0$;
\item the classes attached to the theta terms, including each $F_j$,
must be sums of ordinary theta tests fixed by the geometry, not chosen
freely;
\item the relations for the leading coefficients must pass
nonvacuously to a global degree.
\end{itemize}
The model above has top degree two and $\xi$ of degree one. The
accounting after Hypothesis~\ref{hyp:sign} needs $\xi$ in degree $r$,
with $N$ on degree $2r$ and $r\ge2$. So the model is not a test of the
last two conditions.

\begin{remark}[Geometric hypotheses for the obstruction]
A separate geometric proof over $\Q$ in rank at least two
via Theorem~\ref{thm:obstruction} requires the following data.
\begin{enumerate}
\item[(1)] the two class-valued theta series with~\eqref{eq:balance}, the
relations for the leading coefficient and the required bounds for their
square and rectangular tests;
\item[(2)] the identification of their numerical pairings with the
layers~\eqref{eq:layerT} of Hypothesis~\ref{hyp:geom}, with the same
degree and the same nonzero leading coefficient;
\item[(3)] realizations of Hypothesis~\ref{hyp:models} for these classes,
with degree and approximation estimates giving~\eqref{eq:cost}.
\end{enumerate}
Theorems~A and~B use neither this construction nor
Theorem~\ref{thm:obstruction} (Table~\ref{tab:deps}).
In Theorem~B the cone bounds of
Hypothesis~\ref{hyp:models}(2) are proved from the hypotheses on the data
in Step~3 of the proof of Theorem~\ref{thm:signedgl}; no geometric
realization is used.
\end{remark}

\paperpart{Supported vanishing and polytope systems}\label{part:polytope}

\section{A sufficient condition for supported vanishing}\label{sec:cube}

\sectionopening{In this section, we give a criterion, in terms of
approximating diagrams, for the vanishing of $\lambda$ on
$\ker(A\cdot)$ left open at the end of \S\ref{sec:defect}; merely
prescribing the formula for $\lambda$ would be circular as a proof
of this vanishing. Subsection~\ref{sec:c06-phase} fixes the phase
data and chooses cuts simultaneously for a finite diagram.
Subsections~\ref{sec:c06-diagrams}--\ref{sec:c06-params} introduce
the directions, the two end classes in each direction and the
polynomials separating them. Subsection~\ref{sec:c06-low} passes
from errors on a finite list to small cone masses.
Subsection~\ref{sec:c06-line} proves the estimate in one direction,
and Subsection~\ref{sec:c06-iter} iterates it to
Theorem~\ref{thm:cube} and Corollary~\ref{cor:cubesupport}.
Subsection~\ref{sec:c06-finite} lists the finite checks required in
a description by lengths.}

We prove the estimate with the dependence of the constants made
explicit. The error required at one step may depend on the earlier
polynomial degrees, and the degrees at that step may depend on the
specified errors. A bound requiring advance knowledge of all the
degrees would not suffice.

\subsection{Phase data and simultaneous cuts}\label{sec:c06-phase}

\sectionopening{In this subsection, we fix the triangle, phase and
mass axioms used throughout \S\ref{sec:cube}, prove the triangle
inequality~\eqref{eq:rk} for masses, and choose cuts with small
defect simultaneously for all arrows of a finite diagram
(Lemma~\ref{lem:cuts}). The lemma is used in
Subsections~\ref{sec:c06-diagrams}, \ref{sec:c06-low}
and~\ref{sec:c06-line}.}

We specify the hypotheses on a category of objects in which
the estimate will be proved. These are assumptions throughout
this section. No existence assertion for the arithmetic data
is included. We use an additive category with shifts $[n]$,
exact triangles $A\to B\to C\to A[1]$, and write $C(f)$ for
a cone, the third term of a triangle starting at $f$. The
following usual triangle and truncation rules suffice.
\begin{enumerate}
\item Cones are unique up to isomorphism. Triangles rotate,
shift and admit direct sums, with the split triangles included.
The cone of an isomorphism is zero and $C(0:A\to B)$ is
$B\oplus A[1]$. Consecutive maps compose to zero and applying
$\operatorname{Hom}$ in either argument gives exact sequences.
For composable maps $f,g$ there is a triangle
$C(f)\to C(gf)\to C(g)$ with its usual commuting maps from the
original triangles. For a commutative square with horizontal
arrows $f,g$ and vertical arrows $p,q$, one can choose a
compatible map $u:C(f)\to C(g)$ with triangle
$C(p)\to C(q)\to C(u)$. These are the octahedral and
three-by-three rules.
\item For each real $t$ there are subcategories of objects of
phase $\le t$ and $>t$, each the appropriate orthogonal of
the other for maps from low to high. Thus low objects admit
only zero maps to high ones, and this tests each of the two
conditions. The low subcategories are increasing, the high
ones decreasing, and every object $E$ satisfies $a<E\le b$
for some reals $a<b$.
Shift $[1]$ subtracts $\pi$ from the phases. There are
functorial triangles
\[
       L_t E\longrightarrow E\longrightarrow H_t E
\]
with the first object low and the last high. We use the
corresponding cuts on maps. A slice on $(a,b]$ is $H_a L_b$.
\item Each object carries a finite nonnegative measure $\mu_E$
on $\R$ supported in the closure of every phase interval
containing it. It is invariant under isomorphism, additive on
direct sums and translates by $-\pi$ under $[1]$. At a cut it
restricts away from the cut to the two open half-lines.
A boundary atom may be split between the two pieces,
with the two measures adding to the original one. This
convention leaves the integrals of the cut masses unchanged
since the set of atoms is countable.

The charge $Z(E)=\int \exp(\ii u)\dd\mu_E(u)$
is additive on triangles, meaning $Z(B)=Z(A)+Z(C)$ in the
displayed convention. We write $m(E)=\mu_E(\R)$ for the mass.
\end{enumerate}

We record simple consequences. Either phase bound is closed under
extensions, since this follows by applying the orthogonality
test and exactness. For $A\to B\to C$ a triangle, bounds for
$C$ follow from those for $B$ and $A[1]$ by rotation. A map
from a low object to $E$ factors uniquely through $L_tE$, by
orthogonality to $H_tE$ and $H_tE[-1]$. Dually a map from $E$
to a high object factors uniquely through $H_tE$. Hence any
triangle with low and high ends is the cut triangle, cuts
commute with sums, and $L_aL_b=L_a$ up to canonical
isomorphism for $a\le b$. In particular the slice triangles
$L_aE\to L_bE\to H_aL_bE$ give telescoping sums for every
triangle-additive numerical function.

Write
\[
 p_t(E)=\int\cos(u-t)\dd\mu_E(u),\qquad
 r_t(E)=\int_{|u-t|\le\pi/2}\cos(u-t)\dd\mu_E(u).
\]
Then $p_t(E)=\operatorname{Re}\big(e^{-\ii t}Z(E)\big)$ and
$0\le r_t(E)\le m(E)$. For a triangle
$A\xrightarrow{f} B\to D$ we claim
\begin{equation}\label{eq:rk}
 r_t(B)\le r_t(A)+r_t(D),\qquad m(B)\le m(A)+m(D).
\end{equation}
Indeed let $U=C(L_b f)$, $V=C(H_b f)$ at a cut $b$.
The three-by-three rule on the two cut triangles gives
$U\to D\to V$ since the induced map on the high terms is
unique. We have $U\le b$ and $V>b-\pi$ in the phase convention.
Factor $U\to D$ through $L_bD$ and take the cone $I_b$
of $U\to L_bD$. It is low. The triangle
$I_b\to V\to H_bD$ makes $I_b>b-\pi$ by inverse rotation.
Therefore
\[
 Z(I_b)=Z(L_b A)+Z(L_b D)-Z(L_b B).
\]
Now $r_t(E)=p_t(L_{t+\pi/2}E)-p_t(L_{t-\pi/2}E)$, so the
difference $r_t(A)+r_t(D)-r_t(B)$ is
$p_t(I_{t+\pi/2})-p_t(I_{t-\pi/2})\ge0$ by the signs of the
cosines. Integrating in $t$ gives the mass inequality since
$\int_\R r_t(E)\dd t=2m(E)$. Rotating proves the other mass
triangle inequalities. In particular
$m(C(gf))\le m(C(f))+m(C(g))$.

\begin{lemma}[Simultaneous cuts]\label{lem:cuts}
Let $G=\sum_f c_f\,m(C(f))$, a finite sum over arrows $f$ of a
finite diagram with constants $c_f\ge0$. For a cut or slice
applied to all objects and maps let the defect be this same
sum with the new maps.
\begin{enumerate}
\item Every interval of length $1/2$ contains a point $t$ such
that the defect of the high cut $H_t$ of the diagram is at
most $13G$.
\item For each $w>0$ there is $a\in[0,w)$ such that the slices
on the intervals $(a+jw,a+(j+1)w]$, $j\in\mathbb Z$, have
defects with sum at most $(1+12/w)G$.
\end{enumerate}
\end{lemma}

\begin{proof}
For one arrow $f:A\to B$ keep $D=C(f)$ and put $b=t$
in the preceding notation. Since $V>t-\pi$,
$L_{t-\pi}U\simeq L_{t-\pi}D$ by exactness on maps from
low objects. Factoring $L_{t-\pi}U\to D$ through $U$ and
using the triangle of cones gives
\[
  K_t:=H_{t-\pi}U\longrightarrow H_{t-\pi}D\longrightarrow V.
\]
Writing $d_t(f)=m(K_t)$ gives
\[
 m(C(L_t f))=m(L_{t-\pi}D)+d_t(f),\qquad
 m(C(H_t f))\le m(H_{t-\pi}D)+d_t(f).
\]
For $a\le b$, first take the low cut at $b$, then the high
cut at $a$. Since $d_a(L_bf)=d_a(f)$ and
$L_{a-\pi}C(L_b f)\simeq L_{a-\pi}D$, the slice defect is at most
\[
 m(L_{b-\pi}D)-m(L_{a-\pi}D)+d_a(f)+d_b(f).
\]

We bound $d_t(f)$ by an integrable nonnegative function of
integral $6m(D)$. The triangle for $K_t$ and~\eqref{eq:rk}
give $r_y(K_t)\le r_y(D)$ for $y+\pi/2\le t$, since
$V[-1]>t$ and $r_y(H_{t-\pi}D)\le r_y(D)$.
The phases of $K_t$ lie in $(t-\pi,t]$. On this interval
$\cos(u-t)+\cos(u-t+\pi/2)$ is at least one on the upper
quadrant, and on the lower quadrant replacing the first cosine
by its negative gives the same bound. Thus
\begin{align*}
 d_t(f)&\le p_t(K_t)+r_{t-\pi/2}(K_t)+2r_{t-\pi}(K_t)\\
 &\le p_t(L_tB)-p_t(L_tA)+p_{t-\pi}(L_{t-\pi}D)
                  +r_{t-\pi/2}(D)+2r_{t-\pi}(D).
\end{align*}
The last expression is measurable by the integral definitions
and compactly supported by charge additivity and bounded phases.
The three $p$ terms integrate to zero in sum. Indeed integrate
up to a common large $T$ and use
$\int_u^T\cos(u-t)\dd t=\sin(T-u)$, with $T-\pi$ in the
third term. The resulting sine integrals cancel by the charge
identity. The remaining integrals total $6m(D)$.

Sum the majorants with the given weights. Their average on
the interval in part one is at most $12G$, since the integral is
$6G$ and the length is $1/2$. The majorant is nonnegative, so some
point attains at most this average. Adding $G$ for
$m(H_{t-\pi}D)\le m(D)$ gives the bound $13G$ of part one.

For part two average the sum of their values at all
endpoints $a+jw$, $j\in\mathbb Z$, over $0\le a<w$.
The average is $6G/w$. Take a shift attaining at most the average
and sum the slice inequalities. The mass differences telescope
and each endpoint is counted twice. This proves the claim.
\end{proof}

\subsection{Directions, separated ends and diagrams}\label{sec:c06-diagrams}

\sectionopening{In this subsection, we introduce directions with the
bounds~\eqref{eq:dir}, the two end classes of each direction with
their separation integer $R_i$, and the admissible diagrams indexed
by $\{*,+,-\}^s$. Lemma~\ref{lem:c06-fib} gives the phase
consequences of~\eqref{eq:dir}, Lemma~\ref{lem:c06-separation}
obtains $R_i$ from two disjoint polynomial relations,
Lemma~\ref{lem:c06-push} bounds the defects~\eqref{eq:pushcost}
and~\eqref{eq:shiftcost} of the operations on diagrams by
Lemma~\ref{lem:cuts}, and Lemma~\ref{lem:c06-closure} gives the
closure properties of the end classes. All four are used in
Subsection~\ref{sec:c06-line}.}

Fix $c\ge1$. A direction consists of a triangle-preserving
autoequivalence $T$ commuting with shifts, and a natural map
$x_E:E\to TE$. Put $F(E)=C(x_E)$. Assume
\begin{equation}\label{eq:dir}
 E>b\Longrightarrow TE>b-\pi/6,\qquad
 m(TE)\le c\,m(E),\qquad F(TE)\simeq F(E).
\end{equation}

\begin{lemma}\label{lem:c06-fib}
Assume~\eqref{eq:dir}. If $E\le b$, then $T^{-1}E\le b+\pi/6$
and $F(E)\le b$. If $E>b$, then $F(E)>b-\pi$. Moreover
\begin{equation}\label{eq:fibmap}
  F(E)\le b,\quad C(g:E\to E')\le b\quad\Longrightarrow\quad F(E')\le b.
\end{equation}
\end{lemma}

\begin{proof}
The bound for $T^{-1}E$ follows from the orthogonality test.
The bound $F(E)\le b$ follows by using the cone of
$T^{-1}E\to E$, and $F(E)>b-\pi$ for $E>b$ follows by rotation.
For~\eqref{eq:fibmap} apply naturality to $T^{-1}g$. The cone of the composite
$T^{-1}E\to E\to E'$ is $\le b$ by the cone triangle.
Using the factorization through $T^{-1}E'$ and rotating the
other cone triangle gives the claim, since
$C(T^{-1}g)[1]\le b+\pi/6-\pi$.
\end{proof}

For direction $i$, prescribe two classes of objects, called
the $+$ and $-$ classes. Each must be preserved by cuts,
all $T_j$ and the following operation on three objects of
that same class,
\[
       (O\xrightarrow{p} P,\ O\xrightarrow{n} N)
       \ \longmapsto\
       H_\theta C((p,-n):O\to P\oplus N),
          \qquad O\le\theta+\pi .
\]
Here $O$ denotes an object, not necessarily the zero object.
For $P$ of class $+$ and $N$ of class $-$ in direction $i$
require $x_P,x_N$ of that direction to be isomorphisms.
Assume an integer $R_i\ge0$ such that every map $e:U\to B$
factoring both through some $P$ and through some $N$ satisfies
\[
 x_{T_i^{R_i-1}B}\circ\cdots\circ x_{T_iB}\circ x_B\circ e=0,
\]
with $x$ the natural map of direction $i$. The same killing property
persists upon postcomposition by naturality.

One source of the separation condition is a second natural map.

\begin{lemma}\label{lem:c06-separation}
Let the category be linear over a field, let $T=T_i$ be linear,
and let $y:E\to TE$ be a second natural map. Suppose that on the
$+$ and $-$ classes $x^{-1}y$ is killed by the respective
products of $X-a$ over two disjoint lists of scalars, of total
length at most $R_i$, repetitions being allowed in each list.
Then every map $e:U\to B$ factoring both through an object $P$
of class $+$ and through an object $N$ of class $-$ is killed by
the $R_i$ successive maps $B\to T_iB\to\cdots\to T_i^{R_i}B$.
\end{lemma}

\begin{proof}
Each corresponding sequence of maps $y-ax$ kills $e$.
Indeed on an end object write $y-ax=x(x^{-1}y-a)$ and move
successive maps past the $x$'s by naturality. The resulting
endomorphisms give the indicated polynomial. Naturality then
gives the claim after postcomposition. To deduce the pure $x$
assertion use induction on the sum of the lengths. An empty
list already implies $e=0$. For first entries $a,b$ the maps
$(y-ax)e$ and $(y-bx)e$ satisfy the same hypotheses of being
killed by both sequences with the respective list shortened by
one, because killing persists under postcomposition. After one
fewer pure $x$-steps their difference therefore vanishes.
Divide by $b-a$ to finish the induction.
\end{proof}

Use diagrams indexed by $\{*,+,-\}^s$ with the arrows from
$*$ to either sign in each coordinate and all squares commuting.
At a vertex whose $i$-th entry is a sign the object must belong
to the corresponding class for direction $i$. We call such a
diagram admissible. The corner is the object with all signs $+$.
Only the following edges are charged. An edge in direction $i$
is charged if all entries with index $>i$ are $+$.
The defect of an edge $f$ is $m(C(f))$.

In decomposing a diagram
by its first direction write the remaining three diagrams as
$O,P,N$, with arrows $p:O\to P$, $n:O\to N$. The same letters
also denote their respective corners when evaluating a numerical
function. A tail defect $G$ is any nonnegative weighted sum of
charged edge defects for the remaining directions.

For the operation $H_\theta C((p,-n))$ above on diagrams,
form the cones vertex by vertex. For an arrow between vertices
choose a map of cones by the three-by-three rule and apply
$H_\theta$.

\begin{lemma}\label{lem:c06-push}
Let $O\xrightarrow{p}P$, $O\xrightarrow{n}N$ be the decomposition
of an admissible diagram by its first direction, and let $G$ be a
tail defect.
\begin{enumerate}
\item If every source object satisfies $O\le\theta+\pi$, then
$H_\theta C((p,-n))$ is a diagram, independent of the choices of
the maps of cones.
\item For each charged arrow the mass of the cone of its chosen
map between cones is at most the sum of the three corresponding
edge defects in $O,P,N$.
\item For any $\phi$ with $O\le\phi$ at all vertices one can
choose $\theta\in[\phi-\pi/2,\phi-\pi/3]$ such that
\begin{equation}\label{eq:pushcost}
 G\big(H_\theta C((p,-n))\big)
        \le 13\big(G(O)+G(P)+G(N)\big).
\end{equation}
\item On any one tail diagram $B$, at some cut $\theta$ in the
same interval,
\begin{equation}\label{eq:shiftcost}
 G(H_\theta TB)\le13c\,G(B).
\end{equation}
\end{enumerate}
The diagrams in \textup{(3)} and \textup{(4)} are admissible for
the tail directions.
\end{lemma}

\begin{proof}
Under the hypothesis of \textup{(1)} a map from a cone to a high
object is then determined by its restriction to $P\oplus N$,
since $\operatorname{Hom}(O[1],\text{high})=0$.
This proves independence of the choices and compatibility with
composition after using the universal property of the high cut.
Part \textup{(2)} follows by the three-by-three
rule,~\eqref{eq:rk} and direct sums.

For \textup{(3)} apply Lemma~\ref{lem:cuts}
to the finite collection of chosen maps, since $\pi/6>1/2$.
The chosen maps need not commute before the cut. The proof of
that lemma treats one arrow at a time and never uses
commutativity. Part \textup{(4)} is obtained in the same way,
using $m(TE)\le c\,m(E)$ from~\eqref{eq:dir}.
The end class hypotheses ensure admissibility of these new diagrams
for the tail directions.
\end{proof}

The closure conditions for the polynomial classes of
Lemma~\ref{lem:c06-separation} follow from two further hypotheses.

\begin{lemma}\label{lem:c06-closure}
Let the $+$ and $-$ classes of a direction consist of objects on
which $x$ is invertible and a fixed polynomial in $x^{-1}y$
vanishes. Assume that objects on which $x$ is invertible are
closed under cones of arrows between them, and that each $T_j$ is
linear, preserves the isomorphism condition and transports
$x^{-1}y$ to the corresponding endomorphism of the image. Then
both classes are preserved by cuts, direct sums, all $T_j$ and the
operation $H_\theta C((p,-n))$, without increasing the degrees of
the polynomials.
\end{lemma}

\begin{proof}
Preservation by the $T_j$ is the second hypothesis. To see closure
under cuts, suppose $x_E$ is invertible and put $L=L_t E$, $H=H_t E$.
By naturality the composite $L\to E\to TE$ factors through
$x_L:L\to TL$. Its cone is $H$, so we have a triangle
\[
                 F(L)\longrightarrow H\longrightarrow TH .
\]
The bound $TH[-1]>t$ and inverse rotation give $F(L)>t$.
We already know $F(L)\le t$, whence its identity map is zero.
Thus $x_L$ is invertible by the exact Hom sequences. So is $x_H$
by closure under cones.

Naturality makes the polynomial in
$x^{-1}y$ a natural endomorphism on this subcategory. If it
vanishes on $E$ it vanishes on $L,H$ by uniqueness in the
cut properties. The isomorphism condition is preserved by
direct sums by naturality on the inclusions and projections.
For the operation on $O,P,N$, take the cone and high cut,
which preserve the isomorphism condition. The polynomial on
the resulting object is determined by its composites with the maps from
$P,N$ by the uniqueness just proved for maps out of the high
cut of the cone. Both composites are zero by naturality. This
verifies closure without increasing the degrees.
\end{proof}

\subsection{Detecting the end classes after further twists}\label{sec:c06-twists}

\sectionopening{In this subsection, we give a criterion for the
polynomial condition defining the end classes of
Subsection~\ref{sec:c06-diagrams} in terms of relations after a
further twist (Proposition~\ref{prop:rooted}), with a uniform bound
for the necessary power. It rests on the nilpotence
Lemma~\ref{lem:liftkill}. The polynomial condition on an end object
need not be presented as a relation on its original multiplication
maps.}

In this subsection take commuting exact linear twists, writing
their canonical identifications as equalities. A multiplication
map of twist $V$ is a natural transformation $v:\mathrm{Id}\to V$
that commutes with all twists under consideration and with
the shift. Thus $v_{WE}=W(v_E)$, and two multiplication maps
commute in the sense that $w_{VE}v_E=v_{WE}w_E$ by naturality.
Their products and powers use these identifications.

We say a
finite list of multiplication maps $v$ has no common zero if
every object $E$ such that each $v$ satisfies $(v^n)_E=0$ for
some $n\ge1$ is zero. For example, a sufficient condition is a family of
functors detecting zero objects, compatible with the twists,
such that after each functor at least one of the maps becomes
invertible on every image. Indeed an invertible nilpotent action
forces the image object to be zero.

\begin{lemma}\label{lem:liftkill}
Let $z_1,\ldots,z_m$, $m\ge1$, have no common zero.
If $f_j:E_{j-1}\to E_j$ and $(z_j)_{E_j} f_j=0$ for
$j=1,\ldots,m$, then $f_m\cdots f_1=0$. The same holds if
each $z_j$ is replaced by any positive power.
\end{lemma}
\begin{proof}
We give the cone facts that are needed. In a triangle
$A\xrightarrow{d} B\xrightarrow{i} C\xrightarrow{p} A[1]$,
a multiplication map $v$ of twist $V$ satisfies $v_C^2=0$
if $v_B$ factors through $V(d)$ as its last map and $v_A$
factors through $d$ as its first map. Indeed
$v_C i=V(i)v_B=0$ and $V(p)v_C=v_A[1]p=0$, so $v_C$
factors through $V(i)$ by exactness and $V(v_C)v_C=0$.
This applies in particular to $d=v_A$ since $v_B=V(d)$.
It also proves that if $v$ is nilpotent on both $A$ and $B$
it is nilpotent on $C$, by first taking a power that kills
both objects. Nilpotence persists under twists and shifts.

Start at $E_m$. Lift $f_m$ through
$C((z_m)_{E_m})[-1]\to E_m$ by exactness. The composite of
the lift with $f_{m-1}$ is killed by $z_{m-1}$ by naturality.
Lift this composite in the same way, and continue. Thus the
original composite factors through an iterated shifted cone,
with one map $z_j$ used at each step in descending order.
On this object all $z_j$ are nilpotent by the preceding cone
facts, hence it is zero. The no common zero condition is
unchanged by replacing any of the maps by positive powers.
\end{proof}

\begin{proposition}\label{prop:rooted}
Let $x,y$ have common twist $T$ and no common zero as a pair.
Let $z_1,\ldots,z_m$ have common twist $U$ and no common zero
as a list. Suppose that on an object $E$ some endomorphism
$b$ and polynomial $p$ satisfy
\begin{equation}\label{eq:sep}
       p(b)=0,\qquad (z_jy)_E=(z_jx)_E b
                         \quad(1\le j\le m).
\end{equation}
Then $x_E$ is invertible and $p(x_E^{-1}y_E)^m=0$.
Furthermore $F(TE)\simeq F(E)$ and closure of the isomorphism
condition under cones hold in this setting, without the
assumption~\eqref{eq:sep}.
\end{proposition}

\begin{proof}
Put $C=C(x_E)$. We have $x_C^2=0$. Also $y_C$ is invertible.
Indeed on its cone $x$ is nilpotent by the extension argument
above and $y$ is nilpotent by the same cone facts, so that
cone is zero. Hence $C\simeq TC\simeq F(TE)$. If $x$ acts
invertibly on the first two terms of a triangle, it acts
invertibly on the third, as follows from naturality on the
triangle and the long exact Hom sequences. Explicitly, apply
$\operatorname{Hom}(W,-)$ and compare with the twisted triangle.
The group for the third object is an extension of the kernel
at the shifted first group by the cokernel at the second group.
Both outer maps are isomorphisms, so injectivity and surjectivity
in the middle follow by lifting first in the quotient and then
in the subgroup. Taking $W$ to be the source and the target
gives the assertion on objects.

Now use~\eqref{eq:sep}. With $v=z_jy$ of twist $UT$ one has
\[
   v_E=U(x_E)(z_j)_E b=(z_j)_{TE}\,T(b)x_E .
\]
Thus $v_E$ factors through $x_E$ as first map, and
$v_{TE}=T(v_E)$ factors through $UT(x_E)$ as last map.
It follows that $(z_jy)_C^2=0$. Since $y_C$ is invertible
and the two multiplications commute, $(z_j)_C^2=0$ for every
$j$. Consequently $C=0$, proving the first assertion.

Write $b'=x_E^{-1}y_E$. Cancelling $U(x_E)$ in~\eqref{eq:sep}
gives $(z_j)_E(b'-b)=0$. Naturality with respect to $b'$
and the identity
\[
 (b')^k-b^k=\sum_{i=0}^{k-1}(b')^i(b'-b)b^{k-1-i}
\]
give $(z_j)_E p(b')=0$, without requiring $b,b'$ to commute.
Use Lemma~\ref{lem:liftkill} on $m$ copies of $p(b')$.
\end{proof}

For a direction with two disjoint sets of roots of total size
$d_i$, this criterion permits $R_i=m_i d_i$, where $m_i$ is
the number of further multiplications used in that direction.
One can take a common upper bound on the $m_i$ when using the
earlier cardinalities to measure errors. The no common zero
conditions and the angle and mass bounds in~\eqref{eq:dir}
are separate hypotheses.

\subsection{An elementary source of the separated polynomials}\label{sec:c06-params}

\sectionopening{In this subsection, we give a change of coefficients
that produces the two disjoint lists of roots in~\eqref{eq:sep}
(Lemma~\ref{lem:params}), as required in
Lemma~\ref{lem:c06-separation} and Proposition~\ref{prop:rooted}.
All dimensions and lengths used with this change must be specified
separately.}

Let $W\ne0$ be a rational vector space, possibly infinite
dimensional. Suppose there are commuting operators
$C_i,L_i^+,L_i^-$ on $W$, $1\le i\le s$. Assume
\[
 \begin{gathered}
 f(C_1,\ldots,C_s)\text{ is invertible for }
                   0\ne f\in\Q[X_1,\ldots,X_s],\\
 \prod_{t\in J_i^\pm}(L_i^\pm-t)=0 ,
 \end{gathered}
\]
for two disjoint finite sets $J_i^+,J_i^-$ of positive integers
in each direction. For a vertex $v$ let $I(v)$ be all full sign
vectors extending its specified signs. On
$W_v=\prod_{\kappa\in I(v)}W$ let $u_i$ act on component $\kappa$
by $C_i L_i^{\kappa_i}$. Edges are restrictions of tuples.

\begin{lemma}\label{lem:params}
The $W_v$ are vector spaces over $K=\Q(u_1,\ldots,u_s)$ and
restrictions are $K$-linear. At a vertex of sign $b$ in
direction $i$ one has
\[
   \prod_{t\in J_i^b}(C_i-u_i/t)=0 .
\]
Thus the two lists of roots over $K$ are disjoint with unchanged
cardinalities. The same assertions hold for subspaces preserved
by restriction, stable under the $u_i$ and nonzero polynomial
denominators inverted, and stable under $L_i^b$ when the
sign $b$ is specified. Here the assertion about $C_i$ concerns
only the specified signs.
\end{lemma}
\begin{proof}
On a fixed component, split simultaneously into eigenspaces of
the $L_i^{\kappa_i}$. This uses only finite products of
projections
\[
 \prod_{r\in J_i^{\kappa_i},\,r\ne t}
             \frac{L_i^{\kappa_i}-r}{t-r}.
\]
By interpolation they sum to the identity in each direction,
are pairwise orthogonal idempotents and have the indicated
eigenvalues. The identities hold since differences of the
corresponding polynomials vanish on all roots and so are
divisible by the annihilating polynomial. All $C_i$ and their
nonzero polynomial inverses commute with the projections.
On the simultaneous summand indexed by $(t_i)$, a nonzero
$f(u)$ acts by $f(t_1 C_1,\ldots,t_s C_s)$, invertible since
each $t_i\ne0$. Thus all denominators act invertibly, giving
the asserted field action. Coordinate restrictions respect
the actions and hence the inverses. On an end, $C_i=u_i/t_i$
on each summand, proving the polynomial assertion. Distinct
positive integers give distinct roots since $u_i\ne0$ in $K$.
On the specified subspaces $(L_i^b)^{-1}$ is a polynomial
in $L_i^b$ by its annihilator with nonzero constant term,
and $C_i=u_i(L_i^b)^{-1}$ there. This proves stability and
the last assertion.
\end{proof}

One sufficient condition for the inverse stability in this lemma
is a finite additive length on the subspaces and their subquotients
that detects zero objects and is invariant under the isomorphisms
in question. An injective polynomial endomorphism then has
cokernel of length zero. This argument requires detection,
or a passage to a quotient where it holds. Ordinary finite
rational dimension on $W$ itself would be incompatible with
the hypothesis on the $C_i$ for $s>0$, since powers of any one
operator would then be linearly dependent.

For example, if at each grade the two indicated multiplication
maps are inclusion and inclusion after $C_i$, the end relation
is $y=x C_i$ with $C_i$ killed by the polynomial in the lemma.
It gives~\eqref{eq:sep} after a passage to complexes that
preserves the endomorphism and the two identities after each
further multiplication. The lemma does not supply this passage.

If the lengths after extending coefficients are defined by
forgetting the field $K$, the length of the kernel plus the
length of the cokernel of each restriction is unchanged because
the underlying kernel and quotient are the same. In particular
this error is the sum of the length of the tuples killed by
restriction and the length of the target modulo the restricted
tuples. If $J_j^+\cup J_j^-\subseteq[1,t_i]$ for each $j<i$,
then $\rho_i=(\max_j m_j)t_i$ bounds all earlier degrees in
Proposition~\ref{prop:rooted}.

\subsection{From errors on a finite list to small cone masses}\label{sec:c06-low}

\sectionopening{In this subsection, we show that small errors on
comparison squares give small masses for low cuts of cones,
simultaneously for all arrows of a finite diagram
(Proposition~\ref{prop:low}). The loss for imposing all edge
estimates at once comes from Lemma~\ref{lem:cuts}. We then check
that the relations~\eqref{eq:sep} survive the cut and a passage to
the category of Theorem~\ref{thm:cube}, and discuss errors measured
by lengths.}

It can be enough to control a low part of a cone. Use two categories with phase data
as in \S\ref{sec:cube}, writing primes for the second category.

For a triangle $A\to B\to D$ with $A>a$ we have
\begin{equation}\label{eq:lowext}
             m(L_{a-\pi/3} B)\le4m(L_aD).
\end{equation}
Indeed integrate~\eqref{eq:rk} in the variable $y$ of $r_y$
from $-\infty$ to $a-\pi/2$. The term for $A$ vanishes and
the one for $D$ contributes at most $2m(L_aD)$. Each unit of
mass of $B$ at $u\le a-\pi/3$ contributes at least
$\int_{-\pi/2}^{-\pi/6}\cos t\dd t=1/2$. This proves the
inequality.

\begin{proposition}\label{prop:low}
Let $U$ preserve triangles and shifts and suppose that for
all $E,t$, writing $\alpha=1/80$ and $c_0>0$,
\[
 E\le t\ \Longrightarrow\ UE\le t+\alpha,\qquad
 E>t\ \Longrightarrow\ UE>t-\alpha,\qquad
 m(E)\le c_0 m'(UE).
\]
In a finite diagram consider $N$ arrows $f:X\to Y$. For each
let a commutative comparison square in the second category be given,
\[
\begin{array}{ccc}
 UX &\xrightarrow{\ U f\ }& UY\\
 {\scriptstyle i}\downarrow &&\downarrow{\scriptstyle j}\\
 X'&\xrightarrow{\ f'\ }&Y' ,
\end{array}
 \qquad C(i),C(j)>3-\alpha,\qquad m'(C(f'))\le\eta_f ,
\]
where $\eta_f>0$. There is a common $t\in[2/5,3/5]$ such
that for every one of these arrows
\begin{equation}\label{eq:lowcut}
         m(C(L_t f))\le 16 c_0(30N+1)\eta_f .
\end{equation}
\end{proposition}

\begin{proof}
Set $a=3-\alpha$. For the composite $j\circ Uf=f'\circ i$
the two cone triangles give
\[
 C(Uf)\longrightarrow C(j\circ Uf)\longrightarrow C(j),
 \qquad C(i)\longrightarrow C(f'\circ i)\longrightarrow C(f').
\]
The low cuts of the first two terms in the first triangle
agree at every level $\le a$, by testing maps from low objects.
Use~\eqref{eq:lowext} in the second triangle to obtain
\[
               m'(L_{a-\pi/3} C(Uf))\le4\eta_f.
\]
Write $K=L_{3/4}C(f)$ and $H=H_{3/4}C(f)$. In the triangle
$UH[-1]\to UK\to C(Uf)$ the first object is
$>3/4-\alpha+\pi>a-\pi/3$. Also
$UK\le3/4+\alpha\le a-2\pi/3$. Thus~\eqref{eq:lowext}
again gives $m(K)\le c_0 m'(UK)\le16 c_0\eta_f$.

Factor $f$ as $X\xrightarrow{g} Z\to Y$ with cones $K,H$
respectively. For this use the cone triangle for
$Y\to C(f)\to H$, defining $Z$ by the inverse rotation of
the triangle on the composite. The other two cones are $X[1]$
and $K[1]$, so the shifted cone triangle gives $X\to Z\to K$
with the required composite. Thus for each $t\le3/4$ the
maps $L_t f$ and $L_t g$ agree up to isomorphism of targets.
For each $g$ use the majorant of $d_t(g)$ in
Lemma~\ref{lem:cuts} divided by $16c_0\eta_f$. Its integral
is at most six. The sum over all arrows has average at most
$30N$ on $[2/5,3/5]$. Choose $t$ with sum at most this
average. At that $t$ the formula for $m(C(L_tg))$ gives
\eqref{eq:lowcut}.
\end{proof}

We spell out two practical details of this criterion.
Suppose an object $X$ before the cut satisfies~\eqref{eq:sep}
and all the product twists $V=UT$ there send $>t$ to
$>t-\pi$. Here $U$ denotes the further twist in that equation.
The low object $A=L_t X$ inherits~\eqref{eq:sep}. Its
endomorphism is $L_t b$, with the same annihilating polynomial
by linearity of the cut. Linearity follows by uniqueness
of the lift through $A\to X$. The desired multiplication
relations on $A$ hold after composition with $VA\to VX$
by naturality. They already hold before composition, since
the obstruction lies in
$\operatorname{Hom}(A,(VH_tX)[-1])=0$.

Second, if the diagram after cutting is sent into the category
of Theorem~\ref{thm:cube} by a triangle-preserving linear
functor $\Phi$ of mass bound $C_1$, the error bound is
multiplied by at most $C_1$. Suppose the indicated
multiplications are also preserved, including the natural
identifications of their targets. Then~\eqref{eq:sep}
is preserved since polynomials, scalar multiples and
compositions are preserved. The same conclusion holds when
$\Phi$ is left adjoint to a linear functor $J$ that intertwines
the twists and their indicated multiplications. Indeed let
$\iota:A\to J\Phi A$ be the unit. For either multiplication
$v$ the adjoint of $v_{\Phi A}$ identifies with
$V(\iota)v_A$ by naturality. The adjoint of
$v_{\Phi A}\Phi b$ then identifies with $V(\iota)v_A b$
by naturality of the unit. Equality follows from equality
on $A$ and injectivity of the adjunction bijection. This
proves the claim also for maps $z_jx,z_jy$.

In a comparison category of finite complexes one may measure
errors by ordinary lengths. For example suppose a finite
list of cohomology tests takes triangles to long exact
sequences, with a nonnegative additive length on each test.
If $X',Y'$ for a given test have cohomology concentrated in
degree zero, the two possibly nonzero cohomology objects of
$C(f')$ are the kernel and cokernel of $H^0(f')$. Their
total length is
\[
 \ell H^0(X')+\ell H^0(Y')-2\ell\operatorname{im}H^0(f').
\]
This follows by exactness and the two short exact sequences
for the image. If $m'$ is bounded by a fixed multiple of the
sum of these total lengths across the finite list, the
comparison hypothesis follows from these degree-zero errors.
One needs this property for the comparison objects, which
may differ from $UX,UY$.

Small errors on an arbitrary initial
range of grades alone need not give any control at infinity.
For example the quotient map
$\Q[x,y]\to\Q[x,y]/(x^n)$ is an isomorphism in all
homogeneous degrees $0,\ldots,n-1$. Multiplication by $y$
is injective on both modules by their monomial bases. Yet in
each degree $d\ge n$ the dimensions are $d+1$ and $n$,
respectively. This shows why the comparison squares and
the control on the corner have to be justified.

\subsection{Descent in one direction}\label{sec:c06-line}

\sectionopening{In this subsection, we prove the estimate in the
first direction (Lemma~\ref{lem:line}), assuming a difference bound
for the tail diagrams. The proof combines the cuts of
Lemmas~\ref{lem:cuts} and~\ref{lem:c06-push} with the separation
integer $R$ of Subsection~\ref{sec:c06-diagrams}. The lemma is
iterated over the directions in Subsection~\ref{sec:c06-iter}.}

\begin{lemma}\label{lem:line}
Let $\zeta$ be real and triangle-additive, $|\zeta(E)|\le a\,m(E)$
with $a\ge0$. Write $T=T_1$ and $R=R_1$.
Suppose every admissible tail diagram $B$ satisfies
\[
 \zeta(B)-\zeta(TB)\le l\,m(B)+G(B)
\]
at its corner, with $l\ge0$ and $G$ a tail defect.
Put $\eta=m(C(p))+m(C(n))$ at the two first-direction edges
at the tail corner. For every full admissible diagram and
$0<w\le1$ one has
\begin{align}
 \zeta(P)\le{}&(4aw+2Rl)m(P)\nonumber\\
 &+(1+12/w)\Big((9a+2Rl)\eta+
    13(13c+1)^R\big(G(O)+G(P)+G(N)\big)\Big).
 \label{eq:lineest}
\end{align}
\end{lemma}
\begin{proof}
\proofstep{An iteration bound}
We first prove an iteration bound. Fix $\phi$ and abbreviate
$p_*(E)=p_{\phi-\pi/2}(E)$, $q_*(E)=p_{\phi-\pi/3}(E)$ and
$r_*(E)=r_{\phi-\pi/3}(E)$.
Let the corner $B$ of an admissible tail diagram satisfy
\[
   B\in(\phi-\pi/2,\phi],\qquad F(B)\le\phi-\pi .
\]
Suppose $e:U\to B$ is killed after $h$ successive $x$-maps,
with $r_*(C(e))\le\eta$. Then
\begin{equation}\label{eq:iter}
 \zeta(B)\le
 2a\big(p_*(B)+\eta\big)+2hlq_*(B)+(13c+1)^h G(B).
\end{equation}
Here $p_*(B)\ge0$ and $q_*(B)=r_*(B)\ge m(B)/2$ by the
cosine bounds. If $h=0$, then $e=0$ and its cone contains
$B$ as a direct summand. Hence $m(B)\le2r_*(B)\le2r_*(C(e))\le2\eta$
and $\zeta(B)\le a\,m(B)\le2a\eta$, proving the estimate.

For the induction step let $D=TB$ and choose a cut as
in~\eqref{eq:shiftcost}. Write $W=L_\theta D$,
$B'=H_\theta D$. The corner $D$ lies in $(\phi-2\pi/3,\phi]$
by~\eqref{eq:dir} and the triangle $B\to D\to F(B)$.
Consequently $B'$ has the original phase interval for $B$,
and $W$ lies in $(\phi-2\pi/3,\phi-\pi/3]$. We have
$F(B')\le\phi-\pi$ by~\eqref{eq:fibmap} for $D\to B'$,
whose cone is $W[1]$. The induced map
$e':U\to B\to D\to B'$ is killed after $h-1$ steps.
The two new cones $F(B),W[1]$ are $\le\phi-\pi$ and hence
have zero $r_*$. By the triangles for composites and
\eqref{eq:rk}, $r_*(C(e'))\le\eta$.

Both projections $p_*,q_*$ are nonnegative on $W$ and
$F(B)[-1]$, since the latter has phases in $(\phi-\pi/2,\phi]$
by the lower bound for $F$. The charge of $B$ is the sum of
those of $F(B)[-1],W,B'$. Hence
\[
 p_*(B')+p_*(W)\le p_*(B),\qquad q_*(B')\le q_*(B),\qquad
 m(W)\le 2p_*(W).
\]
Use the assumed difference bound on $B$, write
$\zeta(D)=\zeta(W)+\zeta(B')$, and apply the induction
hypothesis to $B'$. The term $a\,m(W)$ is absorbed by the
drop in $2a p_*$. Also $l\,m(B)\le2lq_*(B)$ and the total
multiplier of the defect is at most
$1+13c(13c+1)^{h-1}\le(13c+1)^h$. This proves~\eqref{eq:iter}.

\proofstep{Narrow intervals}
Now suppose every vertex of the full diagram lies in
$(\phi-w,\phi]$. At the corner of the tail put $f=(p,-n)$,
$C=C(f)$ and let $u:P\to C$ be induced by the inclusion
in $P\oplus N$. Then $C(u)\simeq C(-n)$. In fact, apply the
cone triangle to $f$ followed by projection to $N$, whose cone
is $P[1]$, and rotate back. Compatibility with the original
triangles gives the displayed map $u$ up to sign. In particular
\[
  m(C(u))\le\eta,\qquad m(C)\le m(P)+\eta .
\]

Make this cone construction at every vertex and take $\theta$
as in~\eqref{eq:pushcost}. Write $W=L_\theta C$ and $B=H_\theta C$.
The cone $C$ has phases in $(\phi-w-\pi,\phi]$. At the tail
corner $F(P\oplus N)=0$, since $x$ is an isomorphism on both
ends. Applying~\eqref{eq:fibmap} to $P\oplus N\to C$ and then
to $C\to B$, with cones $O[1]$ and $W[1]$, gives
$F(B)\le\phi-\pi$. The map $e:O\to P\to C\to B$ factors
also through $N$ because $f$ followed by $P\oplus N\to C$
is zero. Hence $h=R$ steps kill it. The three successive cones
are $C(p),C(u),W[1]$. The first two have total mass $\eta$,
and the last has zero $r_*$. Thus~\eqref{eq:rk} on the
triangles for composites gives $r_*(C(e))\le\eta$.

The phases of $W$ lie between $\phi-\pi-w$ and $\phi-\pi/3$,
so $p_\phi(W)\le m(W)/2$ since $w\le1$. We have
\[
 (1-w)m(P)-\eta\le p_\phi(C)=p_\phi(W)+p_\phi(B)
                  \le m(C)-m(W)/2.
\]
The first inequality uses $\cos w\ge1-w$ and the triangle for
$u$. It follows that $m(W)\le 2wm(P)+4\eta$. Moreover
\[
 \begin{split}
 p_*(B)&=r_{\phi-\pi/2}(B)\le r_{\phi-\pi/2}(C)
          \le r_{\phi-\pi/2}(P)+\eta\le wm(P)+\eta,\\
 q_*(B)&\le m(C)\le m(P)+\eta .
 \end{split}
\]
Here the first line uses restriction of measures under the cut,
\eqref{eq:rk}, and $\sin v\le v$ for $0\le v\le w$.
Therefore $\zeta(P)\le\zeta(B)+a(m(W)+\eta)$, and
\eqref{eq:iter} and~\eqref{eq:pushcost} give~\eqref{eq:lineest}
without the multiplier $1+12/w$.

\proofstep{General diagrams}
For a general diagram apply part two of Lemma~\ref{lem:cuts}
to the weighted defect in the large parentheses
in~\eqref{eq:lineest}. All slices remain admissible. Only
finitely many are nonzero by boundedness of the phases of the
finitely many objects. Sum the preceding narrow interval bound.
Both the mass and $\zeta$ at the corner telescope over slices,
proving~\eqref{eq:lineest}.
\end{proof}

\subsection{Iteration over the directions}\label{sec:c06-iter}

\sectionopening{In this subsection, we iterate Lemma~\ref{lem:line}
over the $s$ directions to obtain the estimate~\eqref{eq:cube}
(Theorem~\ref{thm:cube}), and deduce the vanishing criterion of
Corollary~\ref{cor:cubesupport}. We then describe two ways to
obtain the difference recursion required in the corollary.}

For $0<\delta\le1$ and $t$ a nonnegative integer put
$W_0(\delta,t)=1/\delta$ and recursively
\begin{align*}
 W_s(\delta,t)&=(1+96/\delta)
       \max_{0\le r\le t}
       \max\left\{20,\ 39(13c+1)^r(1+c)
             W_{s-1}(\delta_r,t)\right\},\\
 \delta_r&=\frac{\delta}{4(1+c)(r+1)} .
\end{align*}
Here $r$ runs over integers, and $0<W_s(\delta,t)<\infty$.

\begin{theorem}\label{thm:cube}
Let $\zeta=\zeta_0$ be triangle-additive and real, with
$|\zeta(E)|\le a\,m(E)$, $a\ge0$. Set
\[
  \zeta_i(E)=\zeta_{i-1}(E)-\zeta_{i-1}(T_iE)
  \quad(1\le i\le s),\qquad\text{and suppose }\zeta_s=0 .
\]
For each $i$ choose any nonnegative integer $\rho_i$ satisfying
$\rho_i\ge R_j$ for $j<i$. Let $E_+$ be the corner of an
admissible diagram. If every charged edge in direction $i$
has defect at most $\eta_i$, then
\begin{equation}\label{eq:cube}
   |\zeta(E_+)|\le
    a\left(\delta\,m(E_+)+\sum_{i=1}^s W_s(\delta,\rho_i)\eta_i\right).
\end{equation}
In particular $\rho_i$ need not bound $R_i$.
\end{theorem}

\begin{proof}
We prove the upper bound with an actual fixed nonnegative
weighted defect on charged edges in place of the sum with
coefficient $a$. The weights are independent of the objects
of the diagram, and this defect will be at most that sum. For
$s=0$ take the zero defect. For the induction step put $R=R_1$.
The tail difference $\zeta_1$ is triangle-additive with
mass bound $a'=(1+c)a$. Apply the induction hypothesis to it
with parameter $\delta_R$ and the remaining $\rho_i$.
It gives the hypothesis of Lemma~\ref{lem:line} with
$l=a'\delta_R$ and a fixed tail defect $G$. Take $w=\delta/8$.
Then
\[
    4aw+2Rl\le a\delta,\qquad 9a+2Rl\le10a .
\]
The two edges in $\eta$ are charged, and the three copies of
$G$ involve only charged edges of the full diagram. The first
two defects with coefficient $10a$ total at most $20a\eta_1$.
For each $i>1$ the three copies after multiplication by
$13(13c+1)^R$ contribute at most
\[
   39(13c+1)^R(1+c)a W_{s-1}(\delta_R,\rho_i)\eta_i .
\]
Since $R\le\rho_i$ for these $i$, multiplying by
$1+12/w=1+96/\delta$ gives the required bound for the defect.
This proves the upper bound. Applying it to $-\zeta$ proves
the theorem.
\end{proof}

\paragraph{Dependence on earlier separation degrees.}
For an individual diagram put
\[
 b_j=4(1+c)(R_j+1),\qquad
 g_j=39(1+c)(13c+1)^{R_j},\qquad
 C_i=20\cdot97^i\prod_{j<i} g_j b_j^{\,i-j}.
\]
Under the same hypotheses we have the bound
\begin{equation}\label{eq:orderedcube}
 |\zeta(E_+)|\le a\left(\delta m(E_+)+
                  \sum_{i=1}^s C_i\delta^{-i}\eta_i\right).
\end{equation}
Indeed use the induction just proved without maximizing over $r$.
At step $j$ the current tolerance is
$d_j=\delta/\prod_{k<j}b_k$. The multiplier from cutting is at most
$97/d_j$ since $d_j\le1$. The local charge contributes at most $20$
times this multiplier in units of the current mass constant.
Transport of a later charge contributes at most $g_j$ times this
multiplier, including the change in mass constant. Thus the
coefficient at step $i$, after removing $a$, is at most
\[
 20\left(\prod_{j\le i}97/d_j\right)\prod_{j<i}g_j
       =C_i\delta^{-i}.
\]
In particular $R_i$ itself does not enter $C_i$.

\begin{corollary}\label{cor:cubesupport}
Fix $z\in R$ with $Az=0$ in the notation of
\S\ref{sec:defect}. Suppose that for every function
$\eps:\mathbb Z_{\ge0}\to(0,\infty)$ there exist phase and
direction data as above, integers $R_i,\rho_i$ as in
Theorem~\ref{thm:cube}, and an admissible diagram with
\[
 m(E_+)\le M,\qquad
 m(C(f))\le\eps(\rho_i)\quad
 \text{for every charged edge $f$ in direction $i$}.
\]
Suppose that for this $z$ we have real triangle-additive
functions $h_0,\ldots,h_s$ on objects such that
\[
 \begin{gathered}
 h_i(E)=h_{i-1}(E)-h_{i-1}(T_iE)\quad(1\le i\le s),
    \qquad h_s(E)=0,\\
 |h_0(E)|\le a\,m(E),\qquad |h_0(E_+)-\lambda(z)|\le\eps(0).
 \end{gathered}
\]
The constants $a,c,M$ and the number $s$ of directions must be
independent of $\eps$. It suffices instead that $s\le s_0$ for a fixed
$s_0$, using $\max_{s\le s_0}W_s$ below. Under these conditions,
$\lambda(z)=0$.
\end{corollary}
\begin{proof}
Take $\eps(t)=\delta/W_s(\delta,t)$ before choosing the diagram.
By~\eqref{eq:cube} applied to $h_0$,
\[
  |\lambda(z)|\le\delta/W_s(\delta,0)+a\delta(M+s).
\]
Letting $\delta$ decrease to zero proves the assertion.
\end{proof}

For fixed $s\ge1$ and $c$ it suffices to test the family
\[
 \eps_u(t)=u(13c+1)^{-(s-1)t}(1+t)^{-s(s-1)/2},
                  \qquad u\downarrow0 .
\]
Indeed $R_j\le\rho_i$ for $j<i$ gives
$C_i\eps_u(\rho_i)\le C(s,c)u$ since
$\sum_{j<i}(i-j)=i(i-1)/2$. In~\eqref{eq:orderedcube} take
$\delta=u^{1/(s+1)}$ for $0<u\le1$. The corner error is at most
$u$ and the bound on the corner value is
$O_{s,c,a,M}(u^{1/(s+1)})$. It suffices to realize any sequence
of these $u$ tending to zero.

One way to obtain the recursion and terminal zero is by linear
functionals $h_E:R\to\R$, additive on triangles, with
$h_{T_i E}(v)=h_E((1+f_i)v)$. Take $h_0(E)=h_E(z)$.
Successive differences give
$h_i(E)=(-1)^i h_E(f_1\cdots f_i z)$, hence $h_s=0$.
Here $1+f_i=\exp(f_i)$ by the square-zero relation.

It suffices also to have polynomial tests on a finite list
of directions. More precisely, let $P_E$ be polynomials on
a finite-dimensional real vector space, additive on triangles,
with $P_{T_iE}(v)=P_E(v+u_i)$. Let $D_i$ denote differentiation
in direction $u_i$, and let $Z$ be a polynomial in commuting
directional derivatives representing the chosen test. Suppose
\[
                    D_1\cdots D_s ZP_E=0
\]
as polynomials for every object, the numerical meaning of
$Az=0$ in this description. Set $h_0(E)=(ZP_E)(v_0)$ at any
fixed $v_0$. Its $s$-th difference vanishes since the translation
minus the identity in direction $u_i$ acts on each polynomial
as $D_i\sum_{j\ge0}D_i^j/(j+1)!$, a locally finite sum by
Taylor expansion. These formulas require no functional on
unrelated classes. The hypotheses of the corollary, namely its
bounds and the approximation at $E_+$, are not established here.

In particular the corollary contradicts~\eqref{eq:onevalue}
as soon as its data are available for the indicated test.
More generally it gives the missing vanishing in the second
alternative of \S\ref{sec:defect} if the data can be constructed
for each $z\in\ker(A\cdot)$. It requires no uniformity in $z$.
The cut and mass estimates alone do not supply the phase data,
the approximating objects or their numerical functionals.

\begin{proposition}[Approximation on simultaneous tests]\label{prop:jointcube}
Keep the incidence, ideal and initial vanishing assumptions of
Corollary~\ref{cor:finitejoint}. For each system of ratio two
in the quotient choose the moves of Proposition~\ref{prop:onecase}
and lifts of its data as in Corollary~\ref{cor:finitejoint}.
For a finite list of such systems write $v_j=P_j x_j^2$ and
$u_j=[D_j]x_j\phi_j$, with subscripts indexing systems.
Suppose that for every such list, every finite index set $S$ and
every $\epsilon>0$ one can find a common finite $T\supseteq S$
and real linear functional $\chi$ with
\[
          \chi(\mathcal K_T)=0,\qquad \chi(Q_T Z)=1 .
\]
For each entry require a diagram satisfying the hypotheses of
Theorem~\ref{thm:cube} with
\begin{equation}\label{eq:jointbudget}
 |\zeta(E_+)-\chi(Q_T u_j)|
   +a\left(\delta m(E_+)+\sum_{i=1}^s C_i\delta^{-i}\eta_i\right)
          <\epsilon .
\end{equation}
The diagrams and all their parameters, including $0<\delta\le1$,
may vary with the entry and the requested accuracy. The empty
list requires just the normalized functional.
Under these conditions, a single $N$ annihilating $\mathcal K$ satisfies $N(Z)=1$
and $N(Px^2)=0$ for all these systems.
\end{proposition}

\begin{proof}
Suppose $Z=k+\sum_j a_j v_j$ with $k\in\mathcal K$. Choose $S$
containing an index set for $k$ and all index sets for $v_j=u_j$
modulo global vanishing from~\eqref{eq:twice}. Hence for every
$T\supseteq S$, $Q_Tk\in\mathcal K_T$ and
$Q_T(v_j-u_j)\in I_T(\text{whole space})\subseteq\mathcal K_T$.
Choose $\epsilon=(1+\sum_j|a_j|)^{-1}$. Equations
\eqref{eq:orderedcube} and~\eqref{eq:jointbudget} imply
$|\chi(Q_Tu_j)|<\epsilon$. Applying $\chi$ after multiplication
by $Q_T$ gives $1\le\epsilon\sum_j|a_j|<1$. Separation in the
vector space quotient as in Corollary~\ref{cor:finitejoint}
finishes the proof.
\end{proof}

Detection is needed in the same realization as the approximations.
By the detection congruence, \eqref{eq:detect} at $T$ permits
normalization of a separating functional, but gives no bound on
the new constants after normalization. For each entry,
once $S$ also includes the index set for $F(l_j)\phi_j=0$, one has
$A_j\phi_j=0$ with $A_j=Q_TF(l_j)$ modulo global vanishing.
Thus the linear recursion above can use $z=\phi_j$, retaining
every factor of $Q_T$. The independent problem is to realize
the corner value $\chi(Q_T[D_j]x_j\phi_j)$ with the indicated
mass and error control. Merely prescribing this value as a linear
functional would not verify~\eqref{eq:jointbudget}.

\subsection{Finite checks for the polynomial and mass bounds}\label{sec:c06-finite}

\sectionopening{In this subsection, we record exactly what a
description by lengths would have to verify in order to apply
Corollary~\ref{cor:cubesupport}: Euler polynomials with the
translation property and a uniform bound (Lemma~\ref{lem:eulerpoly}),
and the comparison masses of Proposition~\ref{prop:low}.}

Consider commuting exact twists $S^a$ indexed
by $a\in\mathbb Z^b$, with $S^0$ the identity and
$S^{a+a'}=S^a S^{a'}$. Let $H^j$ be cohomology functors
giving long exact sequences on triangles, of finite length
and zero outside a finite range for each object. A nonnegative
real additive length $\ell$ suffices. Define
\[
 L(E)=\sum_j\ell H^j(E),\qquad
 \chi_E(a)=\sum_j(-1)^j\ell H^j(S^a E).
\]
Suppose for each coordinate vector $e_j$ a fixed number
$n_j\ge1$ of multiplication maps of twist $S^{e_j}$ have no
common zero as in Lemma~\ref{lem:liftkill}. Assume the
multiplications commute with the lattice twists.

\begin{lemma}\label{lem:eulerpoly}
There is a unique polynomial $P_E(v_1,\ldots,v_b)$ with
$\deg_{v_j}P_E<n_j$ for each $j$ and $P_E(a)=\chi_E(a)$
for all $a\in\mathbb Z^b$. These polynomials are additive on
triangles and $P_{S^a E}(v)=P_E(v+a)$. For any fixed differential
test $Z$ and point $v_0$, the uniform estimates
\[
       L(S^a E)\le c_a m(E)
       \qquad(0\le a_j<n_j)
\]
give $|(ZP_E)(v_0)|\le c_Z m(E)$ with a constant determined
by this finite list, the $n_j$, $Z$ and $v_0$.
\end{lemma}

\begin{proof}
The alternating sum of the lengths of a finite exact sequence
is zero by splitting at each image, so $\chi$ is additive on
triangles. Take cones successively for the $n_j$ multiplications
in direction $j$, applying each map to the most recent object.
The final object is zero by the nilpotence argument of
Lemma~\ref{lem:liftkill}. Taking each cone replaces the Euler
function by its forward difference in coordinate $j$.
Consequently the $n_j$-th difference vanishes for every $j$.
Interpolate the values on the stated box by
\[
 P_E(v)=\sum_{a}\chi_E(a)
   \prod_{j=1}^b\ \prod_{\substack{0\le k<n_j\\ k\ne a_j}}
                     \frac{v_j-k}{a_j-k}.
\]
The sum is over integer points of the box. The zero difference
recurrences extend equality both forwards and backwards on
each coordinate line, since the first and last coefficients
are nonzero. Successive extension gives equality on the entire
lattice. Uniqueness there by univariate root bounds gives the
translation and additivity statements. Apply the differential
test to the finite formula and take absolute values, using
$|\chi_E(a)|\le L(S^a E)$. This proves the bound.
\end{proof}

In particular, suppose $T_i=S^{u_i}$ in this description,
and $D_1\cdots D_s ZP_E=0$ on the integer grid of the lemma.
This derivative has the same individual degree bounds, so it
vanishes identically. Suppose a polynomial $P$ is prescribed
on the corner, and for each integer $a$ the corner Euler
function agrees with $P$ at $a+n h$ for all sufficiently large
integers $n$ and a fixed $h\in\mathbb Z^b$. Then $P_{E_+}=P$.

To see this, first compare the polynomials in $n$ at $n=0$, then use the
whole lattice. A simultaneous threshold in $a$ is unnecessary.
If, in addition, $m(E_+)\le C\sum_{j=0}^{b_0}L(S^{jh}E_+)$
and these finitely many cohomologies are concentrated in
degree zero, the corner bound is $C\sum_{j=0}^{b_0} P(jh)$.

Thus one possible way to apply Corollary~\ref{cor:cubesupport}
is to fix these bounds and a test with $(ZP)(v_0)=\lambda(z)$.
For each positive error function, obtain the comparison
diagrams of Proposition~\ref{prop:low}, with the specified
corner after cutting and passage by $\Phi$. Give each charged
arrow in direction $i$ a comparison mass bound of
\[
       \frac{\eps(\rho_i)}
                   {16 c_0(30N+1)\max(1,C_1)}
\]
when $N$ is the number of charged arrows. Here $c_0$, $C_1$, $N=3^s-1$
must be fixed or bounded uniformly before the error function is
chosen. The indices $\rho_i$ may be chosen with the diagrams so
long as this bound holds at those indices. The approximation
$|h_0-\lambda(z)|\le\eps(0)$ is required at the corner after cutting
and passage by $\Phi$.

Apply the simultaneous
cut, transfer the polynomial conditions by the preceding
argument, and use Proposition~\ref{prop:rooted} and the end
class closure conditions. This gives exactly the diagram
estimates required in the corollary. The numerical corner
bounds, the numbers of multiplications and the twist and
mass constants in the resulting category must be fixed
independently of the requested precision. Constructing these
data starting from the two arithmetic classes is still a
geometric problem.

\section{Support ideals and simultaneous sections}\label{sec:grp3}

\sectionopening{In this section, we verify the support calculus of
\S\ref{sec:geo} for a system of tests, and construct the
simultaneous sections needed for its top-degree conclusion.
Subsection~\ref{sec:nullity} defines the support ideals by Euler
polynomials, proves their restriction, union and multiplication
rules, and reduces the numerical top degree to the strip
estimate~\eqref{eq:stripdeg} and then to the comparison of
Proposition~\ref{prop:jointsections}.
Subsection~\ref{sec:laurent} constructs sections with this
comparison from Laurent polynomials
(Theorem~\ref{thm:jointconstruction}), assuming two lifting
hypotheses that are proved for a model in \S\ref{sec:lifts}.}

\subsection{Support ideals and the numerical top degree}\label{sec:nullity}

\sectionopening{In this subsection, we verify the support calculus
of \S\ref{sec:geo} for a system of tests, starting with
multiplication maps and Euler polynomials
(Lemma~\ref{lem:eulerpoly}). The rules are proved in
Proposition~\ref{prop:testideals}, the top degree is reduced to a
strip estimate in Proposition~\ref{prop:stripdegree}, and that
estimate is reduced to a comparison of cohomology in
Proposition~\ref{prop:jointsections}. The terminal difference of
Corollary~\ref{cor:cubesupport} is automatic for diagrams in the
same system. The subsection is independent of the zero
calculations.}

The remaining task will include constructing the diagrams with the
correct numerical evaluation.

\subsubsection{Divisors and test objects}

Let $U$ be an additive abelian group and let $\mathcal V$ be
the real vector space of additive homomorphisms $U\to\R$.
Each element of $U$ acts on $\mathcal V$ as a linear function
by evaluation.
Let $\mathcal D$ be the group of differences of finite nonempty
maxima of linear functions; we call its elements divisors.
These functions are homogeneous
for positive real scaling of the argument. Sums of maxima are
maxima of sums, and by putting two differences over the same
subtracted maximum one sees that $\mathcal D$ is closed under
maxima and minima. Call $D\in\mathcal D$ effective if $D\ge0$.
Use the commutative unital real algebra on additive symbols
$[D]$, imposing $[D+D']=[D]+[D']$. Equivalently these are
polynomials in the symbols modulo the additive relations.
A real coefficient multiplying a symbol is distinguished from
multiplication of an underlying divisor by a real number.

Here are the data required for the tests.
\begin{enumerate}
\item Use a directed family of stages, each with a finitely
generated subgroup $G\subset\mathcal D$, with every finite list
of divisors contained in $G$ at all sufficiently late stages.
At a stage take any family of test categories with the triangle
rules of \S\ref{sec:cube}, commuting exact twists $S^g$ indexed
additively by $G$ and the multiplication maps of
Lemma~\ref{lem:liftkill}. All objects used in a test, including
cuts and cones below, must be admissible tests. We also require
that each admissible test has bounded phase range: it lies in
$(a,b]$ for some reals $a<b$, which may depend on the object. For each object
$M$ use a real polynomial $P_M$ on $G\otimes_{\mathbb Z}\R$,
additive on triangles, with
\[
                   P_{S^a M}(v)=P_M(v+a).
\]
Lemma~\ref{lem:eulerpoly} suffices on choosing generators.
For redundant generators, interpolation on the free lattice
gives a polynomial invariant under every relation by translation
on that lattice. A polynomial with period one is constant in
that direction, by comparing its highest nonconstant coefficient.
Hence it factors through the real quotient by the relations.
\item For effective $D\in G$ require multiplications
$x_D:\mathrm{Id}\to S^D$ with $x_0=1$ and
$x_{D+D'}=x_D x_{D'}$. The twist of any linear function in $G$
is isomorphic to the identity. For any fixed finite family of
effective divisors having no simultaneous positive locus the
corresponding multiplications have no common zero at all
sufficiently late stages.
\item For any two effective divisors $D,E$ in use and integer
$n\ge1$ require cuts as in \S\ref{sec:cube}, possibly chosen
anew, so that $S^{nD},S^{nE},S^{n(D+E)}$ lower phases by at
most $w=\pi/8$. Precisely, $M>t$ implies $TM>t-w$ for each
of these three twists $T$. No mass or charge hypothesis is
needed for this part. This is an assumption in each test
category, for every $n$, at the stages being used. It is
stronger than bounds for just the fixed directions of a
single diagram.
\end{enumerate}

Let $\partial_D$ mean differentiation in the direction $D$.
A polynomial expression $z$ in the symbols acts by
$z(\partial)$, well defined by additivity. Membership in the
following ideals means that the test holds at all sufficiently
late stages in \emph{every} category there:
\begin{align*}
 I_{\rm all}&=\{z:z(\partial)P_M=0\ \text{for every }M\},\\
 I_D&=\{z:z(\partial)P_M=0\ \text{whenever }(x_D)_M
                                      \text{ is nilpotent}\}.
\end{align*}
Nilpotent here means some positive power is the zero morphism
to the corresponding twist. Identities are polynomial identities
on the whole real space of twists at that stage. Thus these
sets are ideals since constant coefficient differential operators
commute. Finite lists of conditions may be imposed together
by directedness. In particular, changing a representative
using finitely many additive relations does not affect the tests.

\begin{lemma}\label{lem:dominates}
If $D,E$ are effective and $\{D>0\}\subseteq\{E>0\}$,
there is an integer $N\ge1$ with $D\le NE$.
For the no-common-zero condition on fixed $D_1,\ldots,D_r$
with no simultaneous positive locus, the following smaller
test suffices. Take $h=\max_i a_i$ with the $a_i$ linear and
$n h-D_j$ convex for some $n$ and every $j$. Require that
the $x_{h-a_i}$ have no common zero, with these divisors present
at sufficiently late stages.
\end{lemma}

\begin{proof}
Use coordinates given by all the finitely many linear functions
in the expressions, on the image of $\mathcal V$ in this
finite-dimensional space. The finitely many orderings of
the relevant linear forms cut this image into closed cones
on each of which the given functions are linear. Each cone
is generated by finitely many vectors. Indeed start with a
basis and its negatives. To impose $a\ge0$ keep the generators
with nonnegative value and add
$g/a(g)-h'/a(h')$ for $a(g)>0>a(h')$. To represent a given
nonnegative combination satisfying the inequality, allocate
its positive $a$-contributions to meet the negative ones
until all negative contributions are paired. The paired terms
are multiples of the displayed differences. This proves the
claim by induction. On the finite list of generators it now
suffices to dominate the ratios $D/E$ where $E>0$.
Where $E=0$ we have $D=0$, proving the first assertion.

One can take $h$ to be the sum of the maxima $P_j$
in expressions $D_j=P_j-Q_j$ with $P_j,Q_j$ maxima, so
$h-D_j$ is convex. On the cone $h=a_i$ each $D_j$ is
superadditive since $nh-D_j$ is subadditive and $h$ is linear
there. If every $D_j$ were positive somewhere on the cone,
adding the points would make all positive. Thus one $D_j$
vanishes throughout the cone and $D_j\le N(h-a_i)$ by the
first assertion. Hence $x_{h-a_i}^N$ is a multiple of $x_{D_j}$.
Simultaneous nilpotence for the given family would imply
nilpotence for every axis $x_{h-a_i}$, forcing the test
object to be zero.
\end{proof}

\subsubsection{Restriction, union and multiplication}

\begin{proposition}\label{prop:testideals}
Use $I_{\rm all}$ on $\mathcal V$ and $I_D$ on $\{D>0\}$
for effective $D$. They satisfy restriction, finite union,
the empty-set rule and~\eqref{eq:localmult} on these basic sets.
They descend
through the relations that linear functions have zero class and
that products with empty intersection of their nonzero loci
vanish.
\end{proposition}

\begin{proof}
\proofstep{Restriction}
Clearly $I_{\rm all}\subseteq I_D$. Also $I_0$ is the whole
algebra, since the identity can be nilpotent only on a zero
object. If $\{D>0\}\subseteq\{E>0\}$, then
$x_E^N=x_D x_{NE-D}$ by Lemma~\ref{lem:dominates}. Hence
$I_E\subseteq I_D$, proving in particular independence of
the chosen defining function.

\proofstep{Union}
Suppose $z\in I_D\cap I_E$, $(x_{D+E}^n)_M=0$.
Write $y=x_D^n$, $u=x_E^n$, $Y=S^{nD}$, $Z=S^{nE}$,
$v=uy$ and $V=ZY$. Fix cuts for these powers. For a cut
$L\to M\to H$ at $t$, naturality, $v_M=0$ and exactness give
factorizations of $v_L$ through $VH[-1]>t+\pi-w$ and $v_H$
through $L[1]\le t-\pi$. Since $L\le t$ and $VH>t-w$,
both maps are zero. Subdivide a bounded interval for $M$ into
intervals of length at most $w$. Repeated cuts and additivity
reduce to $M\in(\theta,\theta+w]$ with $v_M=0$.

Cut $C=C(y_M)$ at $\theta-\pi/2$, writing $L\to C\to H$
for this new cut. Factor $y_M=ip$ with triangles
\[
 K\longrightarrow M\xrightarrow{p}I\longrightarrow L,\qquad
 I\xrightarrow{i}YM\longrightarrow H,\qquad K=L[-1].
\]
Indeed take $I=C(YM\to C\to H)[-1]$ and apply the octahedral
rule to those two arrows. The other two cones are $M[1]$ and
$L[1]$. With the signs of rotation chosen compatibly this gives
the stated factorization. We have $K\le\theta+\pi/2$ and
$\theta-w<I\le\theta+w$. The lower bound for $I$ follows
from $H[-1]$ and $YM$, and the upper bound from $M$ and $L$,
by extension closure.
Now $y_M$ kills the map $K\to M$, so $y_K$ factors through
$YI[-1]>\theta+\pi-2w$, giving $y_K=0$. Also $u_{YM}ip=0$
so $u_{YM}i$ factors through $K[1]\le\theta-\pi/2$. Its
target $ZYM$ is $>\theta-2w$, so $u_{YM}i=0$. Consequently
$u_I$ factors through $ZH[-1]>\theta+\pi/2-w$, giving
$u_I=0$. Thus $z(\partial)$ kills the polynomials of $K,I$
and hence of $M$. This proves $I_D\cap I_E=I_{D+E}$, the
reverse inclusion being restriction.

If an admissible bounded
heart is available with exact twists, one can also take
the kernel and image of $y$ on each cohomology object of $M$.
The kernel is killed by $y$ and the image by $u$, so the
alternating sum gives the claim whenever these are admissible
tests and the polynomial is additive for the truncations.

\proofstep{Multiplication}
Take $D,E\ge0$, $m=\min(D,E)$ and $z\in I_m$.
Test on $M$ where $x_E$ is nilpotent. On $C=C((x_D)_M)$ both
$x_D,x_E$ act nilpotently by the cone facts in
Lemma~\ref{lem:liftkill}. Choose $n$ killing both. The two
successive multiplications by $x_m^n$ starting on $C$ are
killed respectively by $x_{D-m}^n$ and $x_{E-m}^n$, with the
appropriate twists. The latter two have no common zero since
$\min(D-m,E-m)=0$, so Lemma~\ref{lem:liftkill} yields
$(x_m^{2n})_C=0$. Stage thresholds here are for fixed divisors,
independent of $M,n$. Hence
\[
  0=z(\partial)P_C=(\exp\partial_D-1)z(\partial)P_M .
\]
Polynomial periodicity gives $\partial_D z(\partial)P_M=0$,
as required for $[D]z\in I_E$. On the whole space take
$z\in I_D$ and use the same cone directly on any object.
For arbitrary $D$ subtract the two results for $D^+,(-D)^+$.
This proves~\eqref{eq:localmult}.

\proofstep{Descent}
Iteration gives the claimed
empty-intersection relations. For a linear function $a$ each
polynomial has period $a$ by the twist isomorphism. Thus
$[a]\in I_{\rm all}$ as well, proving descent.
\end{proof}

Take basic sets to be the whole space and the positive loci
above. On an arbitrary subset let a class vanish when it
vanishes on some basic set containing it. Intersections of two
positive loci use the minimum, unions use the sum. This proves
the ideal and union rules with this extension, without changing
the ideals on basic sets. We only assert~\eqref{eq:localmult}
on basic sets. For example, the sole basic neighborhood of
the zero homomorphism is the whole space. Multiplication on
the singleton consisting of that point, with the stronger
rule for arbitrary subsets, would force every effective
class into $I_{\rm all}$.

On passing to $R$
modulo $I_{\rm all}$, a maximum $P=\max(a_1,\ldots,a_r)$ satisfies
\[
               [P]^r=\prod_{i=1}^r[P-a_i]=0.
\]
Differences of such classes are nilpotent by the binomial
formula. Thus exponentials of fixed finite linear combinations
of divisor classes are finite sums in $R$.

\subsubsection{Incidence and the numerical functionals}

Here is a sufficient test for~\eqref{eq:tropical}.

\begin{lemma}\label{lem:c06-incidence}
Let $a,b,c$ be linear functions and $Q=\max(a,b,c)$. Suppose that
under commuting identifications of the linear twists with the
identity the maps $x_{Q-a},x_{Q-b},x_{Q-c}$ of common twist $S^Q$
satisfy a linear relation with all three coefficients invertible
scalars. Then $1\in I_D$ for $D=(c-\max(a,b))^+$, and similarly
for the other two strict maxima.
\end{lemma}

\begin{proof}
The binomial formula applies to these transported maps.
For $D=(c-\max(a,b))^+$ we have $D\le Q-a,Q-b$.
If $x_D$ is nilpotent, the first two maps are nilpotent,
hence also the third by the relation. There is no common zero
since one of the three divisors $Q-a,Q-b,Q-c$ vanishes at every
point. The test object must be zero. Consequently $1\in I_D$.
The two other strict maxima are treated by exchanging the roles
of $a,b,c$.
\end{proof}

Together with the locus $\{D>0\}$ of
Lemma~\ref{lem:c06-incidence}, the loci of the two other strict
maxima have negligible union.
Applying the test at sufficiently late stages to $(0,y_j,g_j)$
for each fixed index gives the incidence required there.

Next we consider numerical functionals. The linear and
empty-intersection relations already give the nilpotence of the
classes $[P]$ shown after Proposition~\ref{prop:testideals}.

\begin{lemma}\label{lem:c06-descent}
Let $\chi$ be a linear functional on the algebra modulo just the
linear and empty-intersection relations. Suppose that on every
finite list of divisors there are, at arbitrarily late
stages, a test object $W$ or a finite real combination of them,
a nonzero scalar $c$, and fixed divisors $D_0,h$ at that stage
such that for all integral $a$ generated by the list and $D_0$
\[
 P_W(a+nh)=c\,\chi\big(\exp([D_0]+[a]+n[h])\big)
                          \quad (n\gg_a1).
\]
Then $\chi$ vanishes on the image of $I_{\rm all}$, also after
multiplication by any fixed polynomial cofactor.
\end{lemma}

\begin{proof}
Polynomiality first in $n$ and then in the lattice coordinates
gives by differentiation at zero
\[
        (z(\partial)P_W)(0)=c\,\chi(\exp([D_0])z)
\]
for every polynomial in these directions. Indeed the
coefficient of a multi-index in the exponential is its product
of divisor classes divided by the corresponding factorial.
If $z\in I_{\rm all}$, choose a stage beyond its threshold and
apply this formula to $z\exp(-[D_0])$, using any sufficiently
long finite truncation. The derivative still kills $P_W$,
so $\chi(z)=0$. This proves the required descent, including
with any fixed polynomial cofactor.
\end{proof}

To preserve a globally vanishing relation on adjoining copies,
it suffices, for each finite list in that copy and each old
stage threshold, that at all sufficiently late new stages
each new test polynomial restricted along these directions
after any translation be a linear combination of old test
polynomials restricted to those directions, possibly translated,
at stages beyond that threshold. Apply the differential relation
to those combinations at the origin. Since the translations
are arbitrary this gives the polynomial identity on the new
stage. No comparison of dimensions of the two algebras is needed.

Finally take $A,z$ as in Corollary~\ref{cor:cubesupport}, with
$Az\in I_{\rm all}$ before quotienting. A diagram made of tests
at a stage beyond this threshold satisfies the terminal
differential identity of that corollary with $Z=z(\partial)$
and twists corresponding to the factors of $A$. This also
holds with an exponential factor $\exp(-[D_0])$ in the test,
using its finite polynomial representative. All parameter
factors in $A$ must be retained. The argument supplies neither
the prescribed corner nor the mass estimates.

\paragraph{What the tests recover on a finite list.}
There is a converse to numerical descent at the level of finite
linear combinations. It distinguishes the existence of such
combinations from control of their errors.

\begin{proposition}\label{prop:lateevaluations}
Let $V$ be a finite-dimensional real space of expressions in
the additive symbols and $\bar V$ its image modulo $I_{\rm all}$.
Starting beyond a sufficiently late stage, take all evaluations
\[
       L_{M,a}(v)=(v(\partial)P_M)(a)
\]
from all stages beyond any prescribed further threshold, where
$a$ ranges over the integral twists at the stage of $M$.
These evaluations descend to $\bar V$ and span $\bar V^*$.
Thus at most $\dim\bar V$ evaluations suffice to express any
$\chi\in\bar V^*$, possibly using different stages.

Assign each evaluation $L$ a finite weight $d_L\ge0$. Then
\begin{equation}\label{eq:latecost}
 \inf_{\chi=\sum_L b_L L}\sum_L |b_L|d_L
   =\sup\{|\chi(v)|:v\in\bar V,\ |L(v)|\le d_L
                                      \text{ for every }L\},
\end{equation}
where the sums are finite. The identity also holds for any
spanning subfamily.
\end{proposition}

\begin{proof}
Choose representatives of a basis of $V$, and pass beyond the
thresholds for their divisors and for a basis of $V\cap I_{\rm all}$.
This proves descent simultaneously. If a vector is annihilated
by all the stated evaluations, its differential test vanishes on
the entire integral lattice for every object at every stage of
the prescribed tail. Polynomiality in lattice coordinates gives
vanishing on the real twist spaces. This is membership in
$I_{\rm all}$. A proper subspace of the finite-dimensional dual
would have a nonzero common annihilator, proving the spanning
claim. This argument makes no assertion about one common stage.

Write $p(\chi)$ for the infimum. It is a finite seminorm by
concatenating representations and scaling coefficients. Every
admissible $v$ on the right gives $|\chi(v)|\le p(\chi)$ by
the triangle inequality. If $p(\chi)>0$, take a real norm-one
functional on $\bar V^*/\ker p$ attaining $p(\chi)$ at the image
of $\chi$, by the real extension argument of Lemma~\ref{lem:lifts}.
Pulling back gives evaluation at some $v\in\bar V$ by finite
dimensionality. Now $|L(v)|\le p(L)\le d_L$ for each $L$,
which proves the reverse bound. If $p(\chi)=0$ the first
inequality suffices.
\end{proof}

\paragraph{Application to the simultaneous tests.}
In Proposition~\ref{prop:jointcube} fix the finite list, and
enlarge the prescribed threshold to include the index sets for
\eqref{eq:twice} and $F(l_j)\phi_j=0$. Suppose the global ideal
at the selected realization $T$ is the test ideal above. Use $V$
spanned by $Q_T Z$ and the $Q_Tu_j$. A functional killing
$\mathcal K_T$ and taking value one on $Q_T Z$ restricts to
$\bar V$ since $\mathcal K_T$ contains global vanishing.
For each $j$ put
\[
 A_j=Q_TF(l_j),\qquad B_j=Q_T[D_j]x_j,\qquad
                 Q_Tu_j=B_j\phi_j .
\]
Since $A_j\phi_j\in I_{\rm all}$, all sufficiently late tests
satisfy $(A_j B_j\phi_j)(\partial)P_M=0$ identically. Thus
the polynomial recursion of \S\ref{sec:c06-iter} with differential
test $(B_j\phi_j)(\partial)$ terminates for twists corresponding
to every factor of $A_j$. Here the evaluation point can be the
twist $a$ of $L_{M,a}$. This argument concerns the terminal
identity only.

For this particular choice of differential test even a
\emph{single} direction suffices. Indeed $0\le D_j\le l_j^+$
after clipping, so $(-l_j)^+$ and $D_j$ have disjoint positive
loci. The linear relation and the empty-intersection relation give
\[
 F(l_j)[D_j]=[(-l_j)^+][D_j]=0 .
\]
Consequently $\zeta(M)=((B_j\phi_j)(\partial)P_M)(a)$ is invariant
under $S^{l_j^+}$ at all sufficiently late stages. Its derivative
in direction $l_j^+$ vanishes identically, so translation does
not change its value. All factors of $Q_T$ remain in the
differential test. This differs from starting with the test
$\phi_j(\partial)$ alone, for which the relation
$Q_T F(l_j)\phi_j=0$ need not imply $F(l_j)\phi_j=0$.

For example suppose $M$ occurs as the positive end of a
one-direction diagram for this twist in the same category, with
all the phase and separation assumptions and
$|\zeta(E)|\le a_0m(E)$ on its objects and those used in the
descent. If both edge defects are at most $\eta$, then
\[
 |L_{M,a}(Q_Tu_j)|\le
 a_0\big(2\sqrt{1940\,m(M)\eta}+1940\,\eta\big).
\]
In fact~\eqref{eq:orderedcube} gives
$a_0(\delta m(M)+1940\eta/\delta)$. Choose
$\delta=\min(1,\sqrt{1940\eta/m(M)})$ when both inputs are
positive, take $\delta=1$ for zero mass and let $\delta$ decrease
to zero for zero error. No bound on the separation degree occurs.
Realizing the specified positive end and bounding the enlarged
differential test are additional requirements. A diagram for the
original test need not supply them.

Suppose for each evaluation in a spanning family and each $j$
one has the diagrams of Theorem~\ref{thm:cube} with the left side
of~\eqref{eq:jointbudget}, using $L(Q_Tu_j)$ as target, bounded
by $d_L$. One can take the maximum over the finite list.
In this case~\eqref{eq:orderedcube} gives $|L(Q_Tu_j)|\le d_L$. Hence
\[
                 |\chi(Q_Tu_j)|\le p(\chi|_{\bar V}) .
\]
If for every list, threshold and $\epsilon>0$ the same $T$ and
normalized $\chi$ can be chosen for the whole list with the
right side of~\eqref{eq:latecost} less than $\epsilon$, the
separation proof of Proposition~\ref{prop:jointcube} applies
directly. No direct sum of objects from different stages is
required. The size condition is substantive. Even in one dimension,
a sole evaluation $L(v)=t v$ of weight $t>0$ represents the functional
$v\mapsto v$ at weight one however small $t$ is. Thus small errors
on individual tests alone would not justify the normalized bound.

\subsubsection{A strip estimate for the top degree}

Work with the divisors of one copy. Let $d\ge1$, let $N_0$ be
linear on homogeneous expressions of degree $d$ modulo the
linear and empty-intersection relations, and assume
$N_0([D][L_1]\cdots[L_{d-1}])\ge0$ if $D$ is effective
and the $L_i$ are convex. In particular, $D$ may be any
convex divisor, after subtracting one linear term of its maximum.
Fix convex $H$ with $N_0([H]^d)>0$. For each list
$L_1,\ldots,L_{d-1}$ of divisors of the form $H+P$ with $P$
convex put
\[
     L_*=\prod_i [L_i],\qquad \lambda(g)=N_0([g]L_*),
        \qquad Q=\prod_i \Delta_{L_i}P_E ,
\]
where $\Delta_u P(v)=P(v+u)-P(v)$ and $E$ runs through the
test objects. Lists can contain repetitions. By expansion and
positivity $\lambda(H)\ge N_0([H]^d)>0$.

\begin{proposition}\label{prop:stripdegree}
Suppose that for each such list and each fixed finite set of
extra directions from this copy the following holds at every
sufficiently late stage. Use a finitely generated lattice $G_0$
of divisors of the copy in the stage containing these directions,
$H$ and the $L_i$. Suppose $G_0$ contains convex $h,e$ with
$\lambda(e)>0$ and $t+mh$ convex for each $t\in G_0$ and
all sufficiently large integers $m$ depending on $t$. For each
test require a finite constant $C_E$ such that
\begin{equation}\label{eq:stripdeg}
 \begin{gathered}
  |Q(a)-Q(b)|\le C_E\qquad (a,b\in G_0),\\
  \text{whenever }a-e-h,\ b-e-h\text{ are convex},\\
  \lambda(a),\lambda(b)\ge3\lambda(e),\qquad
              0\le\lambda(a-b)\le\lambda(e).
 \end{gathered}
\end{equation}
The tests include every integral translate in the full stage.
Then for every degree-$d$ expression $Z$ from this copy,
\[
           Z-\frac{N_0(Z)}{N_0([H]^d)}[H]^d\in I_{\rm all}.
\]
The constants in~\eqref{eq:stripdeg} may depend on the stage,
the list and the translate. They must be independent of $a,b$.
\end{proposition}

\begin{proof}
Take $g\in G_0$ with $0\le\lambda(g)\le\lambda(e)$. For any
$t\in G_0$ put $b=t+mh+ne$ and $a=b+g$. For every sufficiently
large $m$ and then every sufficiently large $n$ the conditions
in~\eqref{eq:stripdeg} hold. Indeed $t+(m-1)h$ and
$t+g+(m-1)h$ are then convex, and increasing $n$ supplies
the two lower bounds. The constant $C_E$ is independent of $m$ and $n$, although the threshold for $n$ can depend on $m$.
For each such $m$ the polynomial
$\Delta_g Q(b)$ in $n$ is bounded on a tail of the integers,
so it is constant. Set $n=0$ and do the same with $m$.
It follows that $|\Delta_g Q(t)|\le C_E$ for every $t$.
A polynomial bounded on a whole lattice is constant on
its real span, by taking one coordinate at a time. Thus
$\Delta_g Q$ is constant there, and $\partial_g Q$ equals
that constant, as is seen by restricting to lines of direction
$g$ and subtracting the corresponding linear function.

For arbitrary $g\in G_0$ apply this to
$g_n=ng-\lfloor n\lambda(g)/\lambda(e)\rfloor e$. Its
$\lambda$-value is in $[0,\lambda(e))$, so
$|\partial_{g_n}Q|\le C_E$ on the span. Divide by $n$ and
let $n\to\infty$ to obtain
\[
       \left(\partial_g-\frac{\lambda(g)}{\lambda(e)}
                    \partial_e\right)Q=0 .
\]
Now $\Delta_{L_i}=\partial_{L_i}V_i$ with
$V_i=\sum_{n\ge0}\partial_{L_i}^n/(n+1)!$. On polynomials
of any fixed degree $V_i-1$ is nilpotent, so $V_i$ is
invertible by a finite geometric series. All operators commute.
Cancel these $V_i$ and apply the result to $g$ and $H$ to
eliminate $e$. Since all lattice translates of the original
polynomial can be tested, the identity at the origin holds at
all lattice points of the full stage, hence everywhere on
its real span. For each fixed $g$ from the copy this proves
\[
       \left([g]-\frac{\lambda(g)}{\lambda(H)}[H]\right)
                       L_*\in I_{\rm all}.
\]
No dependence on $e$ remains in this expression.

The classes of divisors $H+P$ with $P$ convex span the classes
of all divisors by subtraction, using $P=0$ as well. In any
product of $d$ such classes replace one factor at a time by
a multiple of $[H]$ using the preceding relation. Each step
preserves numerical degree, by the definition of $\lambda$.
The result must be the stated multiple of $[H]^d$.
Extend by linearity to obtain the proposition.
\end{proof}

\subsubsection{A uniform cohomology comparison}

We give sufficient finite tests for~\eqref{eq:stripdeg}. Here we
use cohomology with values in modules, with lengths
as in Lemma~\ref{lem:eulerpoly}. Require for every test
object $M$, including all twists and iterated cones used
below, and every $g\in G$, that
\[
 P_M(g)=\sum_j(-1)^j\ell H^j(S^gM),\qquad
                  \sum_j\ell H^j(S^gM)<\infty .
\]
For an object $M$ and divisors
$A,B$ write $A\prec_M B$ when there exist two multiplications
$x,y$ of degree $A$, one $w$ of degree $B$, and a degree-$B$
action $q$ on the graded cohomologies of $M,C(x_M),C(y_M)$
with the following properties. At a fixed cohomological degree
$j$ write
\[
 F_g=H^j(S^gM),\quad U_g=H^j(S^g C(x_M)),\quad
 V_g=H^j(S^g C(y_M)),\qquad h_g^j=\ell F_g .
\]
Require that $q,w$ commute with the maps from $F_{A+g}$ to
$U_g,V_g$, meaning compatibility with the maps to the
corresponding groups at $g+B$. Require that $w$ induce
isomorphisms $U_g\to U_{g+B}$ and $V_g\to V_{g+B}$,
that $q:U_0\to U_B$ be zero, and that $q:V_0\to V_B$ be
surjective. These requirements hold for every $j$ with the
same choices of sections. The action of $q$ need not itself
come from a natural transformation on the test category.

\begin{lemma}\label{lem:cohcomp}
If $A\prec_M B$, then
\[
 h_A^j\le h_0^j+h_B^j+h_0^{j+1},\qquad
 h_{A+B}^j\le h_B^j+h_A^j+h_0^{j+1}.
\]
\end{lemma}

\begin{proof}
The map $F_A\to F_{A+B}/qF_A$ induced by $w$ has kernel
contained in $xF_0$. Indeed if $wu=qu'$ the images in $U_B$
give $w\bar u=q\bar u'=0$, so $\bar u=0$ in $U_0$ by
injectivity, and exactness gives the claim. The quotient of
$F_{A+B}/qF_A$ by the further image of $yF_B$ injects into
\[
                V_B/q\,\operatorname{im}(F_A\to V_0).
\]
Indeed any element mapping into the denominator can be changed
by $qF_A$ to lie in $\ker(F_{A+B}\to V_B)=yF_B$.
The displayed module is a quotient of
$V_0/\operatorname{im}(F_A\to V_0)$ by surjectivity. This last
module injects into $H^{j+1}(M)$ by the long exact sequence.
Taking lengths gives the first assertion. For the second use
the $x$ triangle twisted by $B$ to obtain
$h_{A+B}^j\le h_B^j+\ell U_B$. Here $\ell U_B=\ell U_0$
and the untwisted triangle gives $\ell U_0\le h_A^j+h_0^{j+1}$.
\end{proof}

\begin{proposition}\label{prop:jointsections}
In the setting of Proposition~\ref{prop:stripdegree} put $f=2e$.
For each $a,b$ in the strip suppose there is one iterated cone
$M$ on $E$ along multiplications of degrees $L_1,\ldots,L_{d-1}$
such that
\[
      a\prec_M b+f,\qquad b\prec_M a+f,\qquad
                   f\prec_M a,\qquad f\prec_M b.
\]
Then~\eqref{eq:stripdeg} holds; the cone can depend on the pair.
A sufficient simultaneous choice is that for every finite set
of convex divisors there is one such $M$ with $P\prec_M T+e$
for all $P,T$ in the set satisfying $\lambda(P)\le\lambda(T)$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:cohcomp} applied first to $a,b+f$ and then
to $f,b$ we have
\[
 h_a^j\le h_0^j+h_{b+f}^j+h_0^{j+1}
       \le h_b^j+h_f^j+h_0^j+2h_0^{j+1}.
\]
Interchanging $a,b$ gives the other inequality. The Euler
polynomial of $M$ is $Q$ by taking successive differences.
Hence $|Q(a)-Q(b)|\le L(S^f M)+3L(M)$, with $L$ denoting total
cohomology length. In detail, $Q(a)-Q(b)=\sum_j(-1)^j(h_a^j-h_b^j)$,
and the two inequalities bound each $|h_a^j-h_b^j|$ by
$h_f^j+h_0^j+2h_0^{j+1}$. Summing over $j$ gives the claim with an
absolute constant, independent of the cone $M$. For each $t\in\{0,f\}$ we have
\[
     L(S^t M)\le\sum_{I\subseteq\{1,\ldots,d-1\}}
                      L\big(S^{t+\sum_{i\in I} L_i} E\big).
\]
Indeed at every cone step the new length is at most the sum
of the previous length and its translate, by exactness.
This bound is independent of all the sections used.

For the last assertion choose
$a,b,a+e,b+e,2e,a-e,b-e$. They are convex by the conditions
on the strip. Moreover $\lambda(a)\le\lambda(b+e)$ and
$\lambda(b)\le\lambda(a+e)$, while
$\lambda(2e)\le\lambda(a-e),\lambda(b-e)$. These are exactly
the comparisons required.
\end{proof}

\paragraph{A sufficient condition on sections.}
Suppose the cones in Proposition~\ref{prop:jointsections} are
represented by ordinary complexes of graded left modules over
a graded algebra, with twists and cohomology compatible with
the testing category. Write $J$ for the homogeneous ideal of
the prior central sections defining $M$. Choose central
$x,y,w$ of the indicated degrees and a homogeneous $q$ of
degree $B$. Assume that the earlier sections together with
$x,w$, and separately with $y,w$, have no common zero and that
\begin{equation}\label{eq:sectionideals}
       q w^m\in J+(x),\qquad w^n-qc\in J+(y)
\end{equation}
for positive integers $m,n$ and $c$ of degree $(n-1)B$.
The homogeneous actions must be linear for the modules in
which length is taken. The maps to the cone cohomologies must
respect these actions.

Then $A\prec_M B$. In fact the additional cone of $w$ on
either final cone is zero by the cone nilpotence argument of
Lemma~\ref{lem:liftkill}, so $w$ is invertible there. Each
defining central section acts by zero on the cohomology of
its iterated cone. To check the stronger assertion needed
here than mere nilpotence, use the ordinary cochain cone of
$t:K\to S^g K$, whose differential on
$(b,a)\in (S^g K)^j\oplus K^{j+1}$ is
$(db+ta,-da)$. The degree-minus-one map to the $g$-twisted
cone given by $(b,a)\mapsto(0,b)$ has $dH+Hd=t$ on the cone.
An earlier such homotopy extends as $(Hb,-Ha)$, twisting the
first component, since the new central multiplication commutes
with $H$. This proves the assertion inductively.

Thus the first inclusion in~\eqref{eq:sectionideals} gives
$q U_0=0$ by writing an element of $U_0$ as $w^m$ times an
element of $U_{-mB}$. The second gives $V_B=qV_0$ by writing
an element of $V_B$ as $w^n$ times one of $V_{(1-n)B}$.
This argument keeps the order of $q,c$ even when they do
not commute. It requires the indicated model on complexes
or a direct verification of the cohomology actions.

\subsection{Simultaneous sections from Laurent polynomials}
\label{sec:laurent}

\sectionopening{In this subsection, we construct the sections
required in Proposition~\ref{prop:jointsections}
(Theorem~\ref{thm:jointconstruction}). The hypotheses are filtrations
of an algebra and a module, an exact count~\eqref{eq:polycount} of
module ranks, and two hypotheses on lifting equations, which are
proved for a model in \S\ref{sec:lifts}. All statements in this
subsection are conditional on the specified data. We keep the
algebra possibly noncommutative.}

\subsubsection{Polytopes, sections and the two lifting hypotheses}

Use a rational vector space $E$ for the group of linear functions.
All polytopes below are nonempty convex hulls of finitely many
rational points in a finite-dimensional part of $E\otimes_\Q\R$,
or of this space with finitely many extra real coordinates.
We identify a polytope $P$ with its support function
$\max_{v\in P}\xi(v)$ on linear forms $\xi$. These forms are
exactly the additive evaluations on $E$, restricted to the
coordinates in use. The identification is faithful. A point
outside a compact convex set is strictly separated by the
linear form in the direction from a nearest point to that
point, by differentiating squared distance along each segment
from the nearest point. Choose Euclidean coordinates in the
finite-dimensional span and extend the form by a basis.

Thus order is inclusion, addition is Minkowski sum and
$P-Q$ is used as a polytope when $P=Q+R$ for a polytope $R$.
In that event $Q$ is called a summand of $P$. Write a singleton
also as its point.

We use the following elementary facts. A rational slice of a
rational polytope is empty or a rational polytope. In barycentric
coordinates begin with the simplex of nonnegative coefficients
summing to one. To impose one rational half-space keep the
allowed vertices and all intersections of segments joining
opposite sides with the bounding hyperplane. Every allowed
combination is a combination of these points by the same
pairing of contributions as in Lemma~\ref{lem:dominates}.
Iterate, imposing equalities by opposite inequalities. The
same argument gives rational preimages of rational points in
rational linear images, using barycentric coordinates.

If $P\cup Q$ is convex, $P,Q$ intersect and the support of
$P\cap Q$ is the minimum of their supports. Indeed a segment
between maximizing points meets the intersection and the
linear function there is at least the smaller maximum.
Intersections are rational by imposing equality of two
barycentric combinations. These facts apply after adding a
common summand, since sums distribute over unions and the
two minima of support functions then differ by that summand.

Let $\mathcal A$ be a unital algebra over an uncountable
field $k$ of characteristic zero, acting on a left module $M$.
The action commutes with a further module structure on $M$
over a ring $R$ used to measure ranks. Assume an isomorphism
invariant nonnegative rank on the $R$-modules in use, additive
on short exact sequences including subquotients and finite
direct sums. We need finite real values on the filtered pieces of $M$
and their finite sums and subquotients. A module of rank zero
is allowed to be nonzero.

Suppose there are increasing filtrations $\mathcal A(P)$,
$M(P)$ by $k$-subspaces, the latter also $R$-submodules,
with zero piece at the empty set and
\[
 k\subseteq\mathcal A(0),\qquad
 \mathcal A(P)\mathcal A(Q)\subseteq\mathcal A(P+Q),\qquad
 \mathcal A(P)M(Q)\subseteq M(P+Q).
\]
Assume central units $u(v)\in\mathcal A(v)$ with
$u(v+w)=u(v)u(w)$ and $u(0)=1$. Multiplication by $u(v)$
then translates each filtration isomorphically.
Require for either filtration $F$, whenever $P\cup Q$ is
convex,
\begin{equation}\label{eq:polyexact}
 F(P\cup Q)=F(P)+F(Q),\qquad
 F(P\cap Q)=F(P)\cap F(Q).
\end{equation}
Finally use $N_0$ of Proposition~\ref{prop:stripdegree},
extended by zero on degrees different from $d$, and require
\begin{equation}\label{eq:polycount}
       \rank M(P)=N_0(\exp[P])=\frac{N_0([P]^d)}{d!}.
\end{equation}
One can simply truncate exponentials at degree $d$ throughout
this subsection.
The count is used for every rational polytope $P$, including
lower-dimensional slices and rational translates. In the
setting of \S\ref{sec:lifts} this is supplied by
\eqref{eq:polyup15} and~\eqref{eq:polylow15} of
Corollary~\ref{cor:polytopes15}, which hold for every rational $P$.

Here are the two lifting assumptions.
\begin{enumerate}
\item There is a sequence of polytopes $W_n$ with the following
property. Given a finite list $g_i\in\mathcal A(D_i)$,
$D=\sum_i D_i$ and $D'_n=D+W_n$, assume
\begin{equation}\label{eq:ontoA}
 \rank\left(M(D'_n)\Big/\sum_i g_i M(D'_n-D_i)\right)=0
                           \quad\text{for every }n .
\end{equation}
Then every element of $\mathcal A(D)$ is of the form
$\sum_i g_i b_i$ with $b_i\in\mathcal A(D-D_i)$.
\item Suppose vectors $v_i\in M(P_i)$ satisfy a finite
system of homogeneous linear equations with rational
coefficients and a specified rational linear combination
of them is nonzero. Then there are $a_i\in\mathcal A(P_i)$
satisfying these same equations for which the specified
combination is a unit of $\mathcal A$.
\end{enumerate}
The first passage from vanishing rank to actual equations is
a hypothesis even when the rank is faithful. It concerns equations
in the algebra obtained from actions on a different module.
The second involves a unit in the underlying algebra, with
no condition on the degree of its inverse.

\paragraph{The graded algebra used by the tests.}
Fix a lattice $G_0$ of divisors as in
Proposition~\ref{prop:stripdegree}, with $h,H,L_i$ in that
lattice. Assume complexes as at the end of
\S\ref{sec:nullity}, with action of the graded section algebra
whose piece at each polytope $P\in G_0$ is $\mathcal A(P)$
and whose products in those degrees are the specified products.
Only such degrees are used for the section identities. More
generally we can use a graded extension to all divisors in
$G_0$, provided these pieces and products act as indicated.
A central element of the underlying algebra used below acts
as a commuting multiplication of its assigned degree, and
the maps on cones and cohomology respect this action. Let
$h$ be generated as a convex hull by rational points
$r_1,\ldots,r_b$. Require that $u(r_j)$ in degree $h$ have
no common zero in the tests. This assumption concerns the
category in which the final cones are detected. An underlying
unit placed in a larger degree need not act invertibly there.

\begin{theorem}\label{thm:jointconstruction}
Given the filtrations, ranks, lifting properties and graded
actions above, including the numerical positivity in
Proposition~\ref{prop:stripdegree}, take $d-1$ polytopes $L_i$ of
the form $H+P$ with $P$ convex, as there, with $d\ge1$ and
$\lambda(H)=N_0([H]\prod_i[L_i])>0$. Set
\[
               e=H+h+\sum_i L_i.
\]
One can choose central sections of the $L_i$ simultaneously
for all polytopes in the fixed lattice $G_0$, giving an
iterated cone $M'$ on each test object with
\[
                P\prec_{M'} T+e
              \quad\text{whenever }\lambda(P)\le\lambda(T)
\]
for all polytopes $P,T\in G_0$. The auxiliary sections for
the comparison may depend on the pair.
In particular, under the numerical positivity in
Proposition~\ref{prop:stripdegree} these hypotheses for every
required list and stage imply its top-degree conclusion.
\end{theorem}

We prove the theorem in several steps. The first supplies
division with bounds on the coefficient polytopes. The next
two convert the rank formula and lifting hypotheses into
equations for one common choice of coefficients.

\subsubsection{Division by independent linear relations}

Introduce $s$ independent Laurent variables $t_1,\ldots,t_s$.
For $F=\mathcal A$ or $M$ and a rational polytope $B$ in the
space of $E$ with $s$ extra coordinates write
\[
 \mathcal T_F(B)=
       \bigoplus_{\alpha\in\mathbb Z^s} F(B_\alpha)t^\alpha,
      \qquad B_\alpha=\{v:(v,\alpha)\in B\}.
\]
There are only finitely many nonzero summands. Slicing
preserves unions and intersections, so~\eqref{eq:polyexact}
holds for this filtration as well. Multiplication of sections
respects addition of polytopes, by the inclusion
$B_\alpha+B'_{\alpha'}\subseteq(B+B')_{\alpha+\alpha'}$.
Translations in the last coordinates by integral vectors
act by monomials.

Partition the variables into disjoint blocks. In each block
$j$ distinguish one index $*_j$ and take a nonempty set of
other indices. Set
\[
 R_j=\sum_{\nu\in j,\ \nu\ne *_j} t_\nu-t_{*_j},\qquad
 \Sigma_j=\operatorname{conv}\{(0,e_\nu):\nu\in j\},
\]
with $e_\nu$ the coordinate vectors. For a set $J$ of blocks
let $S_J=\sum_{j\in J}\Sigma_j$. Denote the image of
$\mathcal T_F(B)$ in the Laurent module modulo
$\sum_{j\in J}R_j F[t_1^{\pm1},\ldots,t_s^{\pm1}]$ by
$\mathcal T_{F,J}(B)$.

\begin{lemma}\label{lem:strictdivision}
The filtration $P\mapsto\mathcal T_{F,J}(S_J+P)$ satisfies
\eqref{eq:polyexact}. For a fresh block $j\notin J$,
multiplication by $R_j$ on the unrestricted quotient is
injective and, whenever $B$ has summand $S_J$,
\[
       R_j f\in\mathcal T_{F,J}(B+\Sigma_j)
          \quad\Longrightarrow\quad f\in\mathcal T_{F,J}(B).
\]
In particular, for $f\in\mathcal T_F(B)$ with zero image
modulo $J$ and $B$ having summand $S_J$, one can write
\begin{equation}\label{eq:strictideal}
        f=\sum_{j\in J}R_j f_j,\qquad
                    f_j\in\mathcal T_F(B-\Sigma_j).
\end{equation}
\end{lemma}

\begin{proof}
\proofstep{Injectivity}
Induct on the number of blocks already used. Exactness for
the empty set was proved above. For a fresh block $j$, the
quotient by the earlier relations still separates by each
exponent in $j$ because those relations do not contain any
of its variables. The top exponent in one such variable
increases by one on multiplying a nonzero element by $R_j$,
with nonzero leading coefficient. This gives injectivity.

\proofstep{Division up to an excess}
Assume exactness with summand $S_J$. Write
$R_j=\sum_{\nu\in j}\sigma_\nu t_\nu$ with signs
$\sigma_\nu=\pm1$, and fix $\nu\in j$. Write $f_{\ge c}$
for truncation at exponent at least $c$ in $t_\nu$.
It preserves each filtered image because it respects the
relations in $J$. The identity
\[
 \sigma_\nu t_\nu f_{\ge c-1}
       =(R_j f)_{\ge c}-
              \sum_{\mu\in j,\ \mu\ne\nu}\sigma_\mu t_\mu f_{\ge c}
\]
shows that $f$ lies in the filtered image for
$B+n(\Sigma_j-(0,e_\nu))$ for some integer $n$.
Indeed start with zero truncation above the maximum exponent.
Each step down adds at most the indicated translated simplex,
since it contains zero and every $(0,e_\mu-e_\nu)$.
After finitely many steps the whole element is included. Use
one common $n$ for the finitely many choices of $\nu$.

\proofstep{Removal of the excess}
We remove all these excess summands explicitly. Orient each
pair of distinct indices of $j$ in either direction. For any
orientation take $\nu$ with most outgoing edges. Every other
index $\mu$ can be reached from $\nu$ in at most two directed
steps. Otherwise $\mu$ points to $\nu$ and to every outgoing
neighbor of $\nu$, contradicting maximality. Thus
\[
 n(\Sigma_j-(0,e_\nu))\subseteq
              \sum_{\alpha\to\beta}
                [0,n(0,e_\beta-e_\alpha)],
\]
where the brackets on the right denote segments. Indeed
each translated vertex is obtained by adding the appropriate
endpoints along such a path.

The filtered image for $B$ plus
this sum contains $f$ for \emph{every} orientation. Holding all
other choices fixed, the two choices for a single pair add
opposite segments. Their union is the doubled symmetric
segment and their intersection is zero. The same union and
intersection statements with a common summand follow from
the support-function observation above. By exactness for
the earlier blocks the intersection of the filtered images
removes the segment. Repeat over all pairs to obtain division
with no excess.

\proofstep{Exactness for the enlarged set}
It remains to pass exactness to the enlarged set $J\cup\{j\}$.
The sum identity descends to the quotient immediately. For
intersection take $P,Q$ with convex union and representatives
$u,v$ in the earlier quotient at $S_J+\Sigma_j+P$ and
$S_J+\Sigma_j+Q$ with $u-v=R_j f$. Division puts $f$ in the
piece for $S_J+(P\cup Q)$. Split $f=f_P+f_Q$ there by the
earlier sum identity. Now $u-R_j f_P=v+R_j f_Q$ belongs to
both earlier pieces, hence to the piece with $P\cap Q$ by
earlier exactness, with $\Sigma_j$ included in the common
summand. This gives the desired representative. Finally, to
prove~\eqref{eq:strictideal}, divide by the last relation
modulo its predecessors, lift the quotient within the smaller
polytope and subtract the product. Repeat on the remaining
relations.
\end{proof}

\subsubsection{Counting the free coordinates}

Choose $v_\nu\in E$ for each variable, allowing repetitions.
Use the projection
\[
    \pi(v,\alpha)=v+\sum_\nu\alpha_\nu v_\nu,\qquad
    D_j=\pi\Sigma_j,\qquad
    C_n=\sum_{\nu=1}^s[0,n(-v_\nu,e_\nu)] .
\]
Every prescribed polytope can occur as $D_j$ by using its
vertices for the ordinary indices and repeating a vertex at
the distinguished index. Use independent blocks even for
repeated polytopes. For an ordinary polytope $D$ write
$\iota D=D\times\{0\}$.

\begin{lemma}\label{lem:laurentcount}
If $B$ has summand $S_J$, then
\[
 \rank\mathcal T_{M,J}(B+C_n)
  = n^s N_0\left(\exp[\pi B]
                  \prod_{j\in J}(1-\exp(-[D_j]))\right)
                       +O_B(n^{s-1})
\]
as $n$ tends to infinity through positive integers, with
all other data fixed.
\end{lemma}

\begin{proof}
First $J=\varnothing$. The shear $(v,\alpha)\mapsto
(\pi(v,\alpha),\alpha)$ takes $C_n$ to the vertical box
$\{0\}\times[0,n]^s$. Choose an integer $b$ larger than
the absolute values of all the last coordinates in $B$.
At every integer height $\alpha$ with
$b\le\alpha_\nu\le n-b$ the sheared slice of $B+C_n$ is
exactly $\pi B$, since the vertical box can supply the
difference to the given height from any point of $B$.
Every other slice lies in $\pi B$ and only $O_B(n^{s-1})$
other integer heights occur, by enclosing them in
$[-b,n+b]^s$ and removing the interior box. Undoing the
shear translates each slice by a rational point and thus
preserves rank. Summing~\eqref{eq:polycount} gives the
claim. For no variables this calculation is exact.

Adding a relation replaces the rank at a polytope by its
earlier rank minus the earlier rank with the corresponding
simplex removed as a summand. Indeed the kernel of passage
to the new quotient within the piece is exactly the image
of that smaller piece by injectivity and division in
Lemma~\ref{lem:strictdivision}. Iterate over $J$. Each
subtraction replaces $[\pi B]$ in the subtracted term by
$[\pi B]-[D_j]$ and leaves $C_n$ unchanged. This yields
the product in the statement.
\end{proof}

\subsubsection{Equations for simultaneous specializations}

For $\alpha=(\alpha_\nu)\in(k^\times)^s$ let $a(\alpha)$
denote the specialization of a Laurent polynomial at
$t_\nu=\alpha_\nu u(v_\nu)$. The centrality of these units
makes specialization multiplicative, also for the action on
module-valued expressions. The images of
$\mathcal T_{\mathcal A}(B)$ and $\mathcal T_M(B)$ lie in
$\mathcal A(\pi B)$ and $M(\pi B)$ respectively, by translating
each slice and using inclusion. In this notation
$g_j=R_j(\alpha)$ is a central section in $\mathcal A(D_j)$.
We will also use ordinary evaluation at positive rational
tuples, without multiplying by units. We always specify which
evaluation is used.

\begin{lemma}\label{lem:rationalpts}
In the unrestricted Laurent module modulo $J$ an element is
zero if and only if its ordinary evaluations vanish at all
positive rational tuples satisfying the relations $R_j=0$,
$j\in J$. For a Laurent polynomial $a$ with coefficients in
$\mathcal A$, if its ordinary value at one such point is a unit,
then multiplication by $a$ on the unrestricted module with
coefficients in $M$ modulo $J$ is injective.
\end{lemma}
\begin{proof}
Eliminate each $t_{*_j}$, $j\in J$, by the sum of the other
variables in that block. The quotient for scalar Laurent
polynomials over $\Q$ is the polynomial algebra on the remaining
variables with those variables and the specified sums inverted.
Indeed these substitutions define mutually inverse homomorphisms
between this localization and the quotient. For vector
coefficients apply this description in a rational basis.
All the inverted factors are nonzero on the positive rational
orthant. After clearing denominators a polynomial vanishing
there is zero by successive univariate root bounds.

If $af=0$ in the quotient, take the finite rational span of
the coefficients of $f$. At the given point multiplication
by the value of $a$ is injective on this span. Its images
at all points lie in a fixed finite-dimensional rational
space, spanned by the products of coefficients. Choose a
maximal minor giving full column rank at the given point.
After clearing denominators it is a nonzero polynomial.
Where it is nonzero $f$ must evaluate to zero. Multiplying
each coordinate of $f$ by this polynomial thus gives zero
on the full positive rational orthant, and cancellation in
the rational polynomial ring proves the assertion.
\end{proof}

\begin{proposition}\label{prop:fullblocks}
Suppose $|J|=d$, $a\in\mathcal T_{\mathcal A}(\Lambda)$
and $a$ has a unit ordinary value at one positive rational
point satisfying $R_j=0$ for $j\in J$. Put $A=\pi\Lambda$
and $D=A+\sum_{j\in J}D_j$. There is a choice of $\alpha$
for which
\begin{equation}\label{eq:fullblocks}
       \mathcal A(D)=a(\alpha)\mathcal A(D-A)
                       +\sum_{j\in J}g_j\mathcal A(D-D_j).
\end{equation}
The same choice may be made for any prescribed countable
collection of such conditions on a countable set of variables,
each condition using only finitely many variables. Shared
variables have the same prescribed $v_\nu$.
\end{proposition}

\begin{proof}
\proofstep{Small quotient ranks}
Fix a polytope $W$ and put $D'=D+W$. For each $\alpha$
let
\[
  Z_\alpha=a(\alpha)M(D'-A)+\sum_{j\in J}g_j M(D'-D_j)
                                      \ \subseteq M(D').
\]
First we prove $\inf_\alpha\rank(M(D')/Z_\alpha)=0$.
Choose a rational polytope $C$ in $\ker\pi$ large enough that
for $B=S_J+\iota W+C$ we have $\iota D'\subseteq\Lambda+B$.
For instance, for each vertex of $\iota D'$ subtract a
rational preimage of its projection in $\Lambda+S_J+\iota W$
and take the convex hull of the resulting differences.
Then $\pi(\Lambda+B)=D'$. By Lemma~\ref{lem:rationalpts}
multiplication by $a$ gives an injection
\[
      \mathcal T_{M,J}(B+C_n)\longrightarrow
                      \mathcal T_{M,J}(\Lambda+B+C_n).
\]
Its cokernel has rank $O(n^{s-1})$. Indeed the two leading
coefficients in Lemma~\ref{lem:laurentcount} coincide since
$|J|=d$ and $N_0$ selects degree $d$.

Take a product grid $\mathcal G$ of $n$ distinct nonzero
elements of $k$ in each coordinate. On specializing at its
points, the cokernel maps onto
$\bigoplus_{\alpha\in\mathcal G} M(D')/Z_\alpha$.
For well-definedness, multiples of $a$ in the displayed map
land in the first summand of $Z_\alpha$. Relations among
representatives in the target piece are sums as in
\eqref{eq:strictideal}, with multipliers in the prescribed
pieces since $\Lambda+B+C_n$ has summand $S_J$.
They therefore land in the other summands of $Z_\alpha$.
For surjectivity even the piece over $\iota D'+C_n$ suffices.
Multiply any $m\in M(D')$ by the product of univariate
Lagrange polynomials for one grid point in the variables
$t_\nu u(-v_\nu)$. Each monomial lies over the indicated
polytope and under specialization these variables become the
scalar coordinates of $\alpha$. Thus the image has the
assigned value $m$ at the one point and zero at all others.
Additivity of rank gives a sum of the $n^s$ quotient ranks
bounded by $O(n^{s-1})$, proving the infimum statement.

\proofstep{One coordinate}
It remains to achieve zero exactly on a countable family.
For clarity consider one coordinate $t$ in the scalar tuple,
holding all others fixed, and write $r(t)=\rank Z_\alpha$.
This is finite and for each $t_0\ne0$ we claim that
$r(t)\ge r(t_0)$ outside a countable exceptional set.
Multiplying the maps defining $Z_\alpha$ by a power of $t$
removes negative exponents without changing the images on
$k^\times$. Let $V$ be the image of the direct sum of their
fixed source modules under the resulting polynomial map,
as a submodule of $M(D')[t]$ of degrees at most $b$.
Each coefficient belongs to the indicated module by the
filtration property, or by interpolation from $b+1$ distinct
nonzero values. Evaluation at any $t$ has image of rank $r(t)$.

For each positive integer $l$ form
\[
                   V_l=\sum_{i=0}^{l-1}(t-t_0)^i V .
\]
Filter by order of vanishing at $t_0$. The coefficient of
$(t-t_0)^i$ on the piece vanishing to order at least $i$
contains the evaluation of $V$ for $0\le i<l$.
On the other hand evaluation at any $b+l$ distinct nonzero
points is injective by the degree bound, with component
images of rank at most $r(t)$. Thus for any such set $F$
\[
                l r(t_0)\le\rank V_l\le\sum_{t\in F}r(t).
\]
In fact put $r_*=\sup_{t\ne0}r(t)\le\rank M(D')$. Taking the
supremum over $t_0$ gives
\[
       \sum_{t\in F}(r_*-r(t))\le b\,r_* .
\]
This holds for every finite $F\subset k^\times$, since we may
enlarge $F$ to size at least $b+1$ and use $l=|F|-b$ for the
enlarged set. Thus the number of points with loss at least
$\delta>0$ is at most $b r_*/\delta$. Taking the union for
$\delta=1/j$ proves that the supremum is attained outside a
countable set, even when ranks are not discrete.

\proofstep{Exact vanishing}
For each prescribed condition, each $W_n$ of the first
lifting hypothesis and each $j\ge1$, take a starting tuple
with quotient rank less than $1/j$, using the grid argument
only in that condition's finite set of variables. Keep this
countable list of tuples, generally all different. Enumerate the
union of their coordinate sets. At a coordinate, consider just the
tuples using it, with all their other entries at their current
values. For each such tuple the preceding argument excludes
at most countably many nonzero scalars if we require that its
image rank not decrease. Uncountability permits a common choice
outside this countable union. Make that replacement in all these
tuples and never change this coordinate again.

Every individual tuple stabilizes after its last coordinate has
been treated. Thus no continuity assertion for ranks under an
infinite sequence of substitutions is needed. For each condition
and $W_n$ the stabilized tuples for all $j$ agree, and the common
quotient rank is less than $1/j$ for every $j$. It is zero. Apply
\eqref{eq:ontoA} and the lifting hypothesis to obtain
\eqref{eq:fullblocks}.
\end{proof}

\subsubsection{The section that acts differently on two cones}

We now use $d-1$ initial blocks $J$, with polytopes the
prescribed $L_i$. Put $S=\sum_i L_i$ and
\[
 \kappa=N_0\!\left(\prod_i(1-\exp(-[L_i]))\right)
                                 =-\tfrac12\lambda(S).
\]
Indeed a term of degree $d$ requires one quadratic factor and
the remaining factors linear. For $d=1$ both sides vanish.
For polytopes $P,T$ with $\lambda(P)\le\lambda(T)$ put
$Q=T+e$, where $e=H+h+S$. Since the $L_i$ have the form required
in Theorem~\ref{thm:jointconstruction}, positivity of $N_0$ on
products of convex factors gives $\lambda(h),\lambda(S)\ge0$, and so
\begin{equation}\label{eq:marginblocks}
 \kappa+\lambda(Q)-\lambda(P)
     \ge \lambda(H)+\lambda(h)+\tfrac12\lambda(S)>0 .
\end{equation}
This margin is independent of $P,T$. Also $Q-S$ and $Q-h$
are polytopes.

Take two fresh independent blocks $b,c$ with
$D_b=D_c=P$. We construct a polytope $\Lambda$ with summand
$S_J$ and $\pi\Lambda=Q$ and an element
$a\in\mathcal T_{\mathcal A}(\Lambda)$ such that
\begin{enumerate}
\item $a$ has a unit ordinary value at a positive rational
point of the relations in $J\cup\{c\}$,
\item modulo $J$, $R_b a$ has a representative in
$\mathcal T_{\mathcal A}(\Lambda+(0,e_{*_b}))$.
\end{enumerate}

Start with $B=S_J+\iota(Q-S)$ and take $\Lambda=B+C_n$.
Inside $\mathcal T_{M,J}(\Lambda+\Sigma_b)$ consider
\[
          R_b\mathcal T_{M,J}(\Lambda),\qquad
          \mathcal T_{M,J}(\Lambda+(0,e_{*_b})).
\]
By Lemmas~\ref{lem:strictdivision} and~\ref{lem:laurentcount}
the two ranks have leading coefficient $\kappa+\lambda(Q)$.
The distinguished vertex projects to a linear function and
has class zero. The surrounding module has leading coefficient
$\kappa+\lambda(Q)+\lambda(P)$. By additivity of ranks the
intersection has rank at least
\[
           n^s(\kappa+\lambda(Q)-\lambda(P))+O(n^{s-1}),
\]
which is positive for sufficiently large $n$. Thus take
representatives $f\in\mathcal T_M(\Lambda)$ and
$g\in\mathcal T_M(\Lambda+(0,e_{*_b}))$ with $R_b f=g$
modulo $J$ and $f$ nonzero modulo $J$.

Retain in both $f$ and $g$ just the terms at one common
exponent of $t_{*_c}$, choosing it so $f$ remains nonzero
modulo $J$. This preserves the equality because $R_b$ and
the relations in $J$ omit that variable. The new $f$ is
nonzero even modulo $J\cup\{c\}$. Indeed its Laurent monomial
in $t_{*_c}$ becomes an invertible power of the sum of the
other variables in that block. In the rational description
of Lemma~\ref{lem:rationalpts}, localizing further at this
nonzero sum cannot kill the nonzero coefficient, as is seen
coordinatewise. There is consequently a positive rational
point of $J\cup\{c\}$ where the ordinary evaluation of $f$
is nonzero.

Apply the second lifting hypothesis to the joint finite
list of coefficients of $f,g$, each in its own slice.
Preserve a rational basis of all rational linear relations
on the list, using the just obtained evaluation of $f$ as
specified linear combination. We obtain $a,g'$ in the
corresponding filtered algebra pieces with that evaluation
of $a$ a unit. The equality $R_b a=g'$ modulo $J$ persists.
Indeed the substitution eliminating the relations, followed
by clearing common denominators, tests the original equality
by rational linear equations on those same coefficients.
This proves both required properties.

For any specialization set
\[
   r=R_b(\alpha),\quad x=\alpha_{*_b}u(v_{*_b}),\quad
   y=R_c(\alpha),\qquad q=a(\alpha).
\]
The first three are central of degree $P$ and the last is of
degree $Q$. In the graded algebra we have
\begin{equation}\label{eq:homogrel}
                      r q-xq'\in (g_j:j\in J)
\end{equation}
for some $q'$ of degree $Q$. To verify the degrees,
$t_{*_b}^{-1}g'$ belongs to $\mathcal T_{\mathcal A}(\Lambda)$.
Take its specialization for $q'$. Both terms of $R_ba-g'$
lie over $\Lambda+\Sigma_b$ with summand $S_J$.
Equation~\eqref{eq:strictideal} therefore supplies coefficients
of degrees $Q+P-D_j$ on specializing. These are polytopes in
$G_0$ since $Q-S$ is a polytope. This degree check is essential
even though the underlying element $x$ is invertible.

\subsubsection{Passing from equations to powers}

We give two elementary observations to make this passage
explicit. For homogeneous elements use the right ideal they
generate. Say that such a right ideal $I$ contains the
monomials of a polytope $D\in G_0$ if it contains $u(v)$
in degree $D$ for all rational $v\in D$. The distinction
from containment of $\mathcal A(D)$ is useful in the argument.

\begin{lemma}\label{lem:powersections}
Suppose $D\in G_0$ is a polytope and a homogeneous $q_0$
satisfies $q_0 u(v)\in I$ with $u(v)$ in degree $D$ for
every rational $v\in D$. Then
\begin{enumerate}
\item $q_0 u(r_i)^n\in I$ for all the degree-$h$ axes and
one common $n\ge1$,
\item for any $w\in\mathcal A(Q)$ with $Q-h$ a polytope and
$Q\in G_0$ we have $q_0 w^l\in I$ for some positive $l$.
\end{enumerate}
\end{lemma}
\begin{proof}
By the condition on $h$ in Proposition~\ref{prop:stripdegree}
take $n$ so that $C=nh-D$ is a convex divisor. Then $C$ is the
support function of a rational polytope in $G_0$ with $D+C=nh$.
Indeed its vertex in a generic direction is the difference of the
vertices of $nh$ and $D$ in that direction, hence rational, and
support functions determine compact convex sets. Each $nr_i$ can
be written $v+v'$ with $v\in D,v'\in C$ rational, by rational
preimages. Multiply by $u(v')$ of degree $C$ on the right.

For the second assertion choose $l\ge bn$ and consider
\[
  lQ=l(Q-h)+
       \left\{\sum_i t_i r_i:t_i\ge0,\ \sum_i t_i=l\right\}.
\]
Cut the simplex of the $t_i$ successively by $t_i\ge n$,
retaining the remainder $t_i\le n$ at each step. The last
remainder after $b-1$ cuts automatically has $t_b\ge n$.
At each cut the images under the displayed map, with
$l(Q-h)$ added, have convex union, namely the previous
polytope. By~\eqref{eq:polyexact} its sections are sums of
sections of the two pieces. Each final piece lies in
$nr_i+(lQ-nh)$ for some $i$, since we can remove $n$
of the $i$-th coordinate. Thus
\[
                \mathcal A(lQ)
                  \subseteq\sum_i u(r_i)^n\mathcal A(lQ-nh).
\]
The intermediate polytopes were used just for the filtration.
The final degrees are in $G_0$. Apply the inclusion to $w^l$
and multiply by $q_0$ on the left.
\end{proof}

\begin{lemma}\label{lem:axiscoh}
If every axis has a positive power killing all graded
cohomology of a test, that cohomology is zero. Consequently
if central sections generate a right ideal containing the
monomials of some $D$ as above, their iterated cone on any
of the given test complexes has zero graded cohomology.
\end{lemma}
\begin{proof}
For the first claim suppose there is a nonzero group.
Take a cone on a power of the first axis killing all groups.
An appropriate translate of the nonzero group injects into
the cohomology of the cone by the long exact sequence.
Moreover the other axes still act nilpotently on all graded
cohomology, with at most doubled exponents. Indeed each
group is an extension of a submodule of one old group by
a quotient of another, compatibly with the action across
twists by naturality of the cone triangles.
Continue through all the axes. The resulting object still
has nonzero cohomology, but every axis acts nilpotently on
the object itself by the cone argument in
Lemma~\ref{lem:liftkill}. This contradicts the assumed absence
of a common zero. For the consequence use the explicit
homotopies at the end of \S\ref{sec:nullity}. Each generating
section kills the graded cohomology of the iterated cone,
hence so does the right ideal. Use the first assertion of
Lemma~\ref{lem:powersections} with $q_0=1$ and apply the first
claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:jointconstruction}]
\proofstep{Choice of the blocks}
The lattice $G_0$ is finitely generated, hence its set of
ordered pairs of polytopes is countable. Fix the same initial
blocks $J$ and their vertex lists for the whole lattice. For each ordered
pair $P,T$ being compared use the fresh blocks $b,c$ just
constructed and one more fresh block $w_0$ with
$D_{w_0}=Q=T+e$. Write $w=R_{w_0}(\alpha)$.
For each pair apply Proposition~\ref{prop:fullblocks} to the
following four lists. The entries after the vertical line
are the extra elements, before specialization.
\[
 \begin{array}{c|c}
  J\cup\{w_0\} & t_{*_b}\\
  J\cup\{b\}   & t_{*_b}\\
  J\cup\{w_0\} & R_c\\
  J\cup\{c\}   & a
 \end{array}
\]
Each of the four lists has $d$ relation blocks. In the first
two lists give the monomial the polytope $\Sigma_b$. It evaluates
to a nonzero rational number at every positive rational
point, including when $R_b=0$.
For the third list give $R_c$ its own simplex and set the
other variables of $c$ equal to one, taking the distinguished
variable one larger than their sum. This gives a unit value
and leaves the indicated relations free to hold in their
own blocks. For the last list use the constructed unit value
on $J\cup\{c\}$ and the polytope $\Lambda$.
Construct the Laurent polynomial $a$ for each pair using only
$J,b,c,w_0$ for that pair, before choosing any scalar values.
In particular the box size needed for the positive intersection
rank is allowed to depend on $P,T$. No polytopes in an infinite
coordinate space are used. The four conditions per pair form
a countable collection in Proposition~\ref{prop:fullblocks},
so a single $\alpha$ works. The $g_j$ for $j\in J$ now agree
in every comparison, and hence one can use the same initial
iterated cone on a given test throughout.

\proofstep{The isomorphisms induced by $w$}
Let $I_x,I_y$ be the homogeneous right ideals generated by
the initial $g_j$ and respectively $x,y$. The first and third
lists give the full pieces of the summed degrees in the enlarged
ideals $I_x+w\mathcal A_{\rm gr}$ and $I_y+w\mathcal A_{\rm gr}$,
writing $\mathcal A_{\rm gr}$ for the graded algebra.
By Lemma~\ref{lem:axiscoh} the cone of $w$ on either of
the two iterated cones has zero graded cohomology. Thus $w$
induces isomorphisms on both cohomologies at all twists.

\proofstep{The relations~\eqref{eq:sectionideals}}
The second list gives expressions for the monomials in degree
$S+2P$ in terms of $I_x$ and $r$. Multiply on the left by
$q$ and commute past the central generators of $I_x$ and
past $r$. By~\eqref{eq:homogrel} the factor $rq$ belongs to
$I_x$, so $q$ times each such monomial belongs to $I_x$.
Lemma~\ref{lem:powersections} gives $qw^m\in I_x$ for some
$m\ge1$ since $Q-h$ is a polytope.
The fourth list gives the monomials in degree $S+P+Q$ in
$I_y+q\mathcal A_{\rm gr}$. Use the lemma here with $q_0=1$.
It gives $w^n-qc'\in I_y$ for some $n\ge1$, where we take
the homogeneous coefficient of degree $(n-1)Q$ for $c'$.
We have proved~\eqref{eq:sectionideals}, with the required
order of multiplication.

The zero and surjectivity deductions
following that equation apply verbatim, since the two
isomorphisms induced by $w$ were just proved. Thus the cone
on the common initial sections satisfies $P\prec_{M'}T+e$
for every required pair. Finally $\lambda(e)>0$ by
\eqref{eq:marginblocks} and positivity of $\lambda$ on
polytopes, so Propositions~\ref{prop:jointsections}
and~\ref{prop:stripdegree} apply.
\end{proof}

For a fixed test object and initial list, the strip differences
are therefore bounded by $L(S^{2e}M')+3L(M')$ for the same
$M'$ independently of the pair. The bounds by lengths on the
original test in Proposition~\ref{prop:jointsections} remain
valid. Neither the sizes of the auxiliary Laurent boxes nor
the powers in~\eqref{eq:sectionideals} enter this estimate.
No simultaneous choice across different stages is asserted.

\paragraph{Weaker lifting assumptions for the comparison.}
In the first lifting assumption it suffices to obtain the
displayed representations for $u(v)$ with $v$ any rational
point of $D$. Indeed the proof of Proposition~\ref{prop:fullblocks}
through the zero quotient ranks is unchanged. Its conclusion now
places just these monomials in the right side of~\eqref{eq:fullblocks}.
This suffices for the first and third lists by
Lemma~\ref{lem:axiscoh}, and for the second and fourth lists by
Lemma~\ref{lem:powersections}, with the same order of factors.
The full equality of pieces is not claimed under this weakening.

In the second lifting assumption it suffices that the specified
combination act injectively on $M$. In fact the proof of
Lemma~\ref{lem:rationalpts} only uses injectivity at the chosen
point on the finite span of coefficients of the element being
tested. Thus the lifted $a$ still gives the injection used for
the cokernel estimate. The identity~\eqref{eq:homogrel} uses
only the rational equations, and no subsequent step inverts
$a$ or $q$. Both weakenings may therefore be used together.

The rank calculation and generic scalar choices do not by
themselves prove either lifting assumption. Nor do they show
that an arithmetic family has the assumed filtration counts
or that the associated tests admit the required cuts.

\section{Lifting the equations by compression}\label{sec:lifts}

\sectionopening{In this section, we prove both lifting properties of
\S\ref{sec:laurent} in a model constructed from a sequence of finite
sets (Theorem~\ref{thm:lifts15}). Subsection~\ref{sec:c06-regular}
extends ranks on regular rings to dimensions of modules, and
Subsection~\ref{sec:c06-copies} introduces two commuting copies and
the choice of constants. Subsection~\ref{sec:c06-module} states the
two estimates on the finite sets and constructs the module.
Subsections~\ref{sec:c06-compress}--\ref{sec:c06-sampler} prove the
theorem, and Subsection~\ref{sec:c06-exact} gives conditions for the
exactness~\eqref{eq:polyexact} and the count~\eqref{eq:polycount}
(Corollary~\ref{cor:polytopes15}).}

Two estimates on the sets will suffice. One measures the
number of independent elements remaining when a small
right ideal is discarded. The other measures the effect
of multiplication on slightly enlarged sets. Both are
hypotheses here. In particular the proof does not require
the geometric interpretation of the count~\eqref{eq:polycount}.

\subsection{Ranks over regular rings}\label{sec:c06-regular}

\sectionopening{In this subsection, we recall ranks on regular
rings, extend them to an additive dimension for all right modules
(Lemma~\ref{lem:adddim}), and form metric ultraproducts. These
dimensions are the ranks used in
Subsections~\ref{sec:c06-copies}--\ref{sec:c06-exact}.}

On a unital ring $T$ let $\rho$
be a nonnegative real function with $\rho(1)=1$,
$\rho(x-y)$ a metric, $\rho(xy)\le\min(\rho(x),\rho(y))$
and
\[
 \rho(e+f)=\rho(e)+\rho(f)
 \quad(e^2=e,\ f^2=f,\ ef=fe=0).
\]
Assume regularity, so every $x$ has a generalized inverse
$y$ with $xyx=x$. The right ideal $xT$ equals $xyT$, where
$xy$ is idempotent of rank $\rho(x)$. The kernel of left
multiplication by $x$ is $(1-yx)T$. In particular $\rho(x)=1$
implies $xy=yx=1$ by the complementary ranks and faithfulness.

Every finitely generated right ideal is generated by an
idempotent. In adjoining $b$ to $eT$ first project to
$(1-e)bT=fT$ with $f^2=f$. Replace $f$ by $f(1-e)$,
which generates the same ideal since $(1-e)f=f$.
Now the two idempotents are orthogonal and we can add
them. The same statements hold with left and right reversed.

We supply details of the rank extension to right modules.
For an arbitrary right ideal $I$ put
$\lambda(I)=\sup_{a\in I}\rho(a)$, so that
$\lambda(aT)=\rho(a)$. For a submodule $Y$ and a vector $x$,
start with the cyclic increment
\begin{equation}\label{eq:cyclicinc}
 c(x:Y)=1-\lambda\{b:xb\in Y\}
       =\inf_{a\in T,\ x(1-a)\in Y}\rho(a).
\end{equation}
The triangle inequality gives one inequality. For the other
replace $b$ in the ideal by an idempotent generating $bT$
and take the complement.

\begin{lemma}\label{lem:adddim}
There is an additive isomorphism invariant dimension with
values in $[0,\infty]$ for all right $T$-modules, with
$\dim_T T=1$. For submodules write
$d_T(X:Y)=\dim_T((X+Y)/Y)$. Then $d_T(xT:Y)=c(x:Y)$,
\[
 d_T\Big(\sum_{j=1}^k x_jT:Y\Big)
   =\sum_{j=1}^k c\Big(x_j:Y+\sum_{l<j}x_lT\Big),
\]
and $d_T(X:Y)=\sup_{X_0}d_T(X_0:Y)$ over finitely generated
$X_0\subseteq X$.
\end{lemma}

\begin{proof}
\proofstep{Quotients of right ideals}
First $\lambda(I)-\lambda(J)$ depends only on the module
$I/J$ for right ideals $J\subseteq I$. Indeed
\[
 \lambda(I)-\lambda(J)
   =\sup_{e^2=e\in I}\big(\rho(e)-\lambda(eT\cap J)\big).
\]
To see the upper bound on each term, add any principal
subideal $aT$ of $J$ to $eT$. The increase in rank is
$\rho((1-e)a)$ by the orthogonal construction above.
It is at least $\rho(a)-\lambda(eT\cap J)$, since for an
idempotent $h$ generating the kernel of $(1-e)a$ we have
$ah\in eT\cap J$ and $\rho(1-h)=\rho((1-e)a)$.
Take the supremum over $a$. The reverse bound follows by
approximating $\lambda(I)$.

Given an isomorphism onto $I'/J'$, represent the image of
$e$ by $b\in I'$ with $be=b$, possible by multiplying on
the right by $e$. Multiplication by $b$ maps $eT$ onto
$bT$ with preimage of $bT\cap J'$ equal to $eT\cap J$.
For $byb=b$ take $y$ replaced by $ey$ and put $p=yb$.
Then $ep=pe=p$, $\rho(p)=\rho(b)$, and this map identifies
$pT$ with $bT$, with inverse left multiplication by $y$.
The two maps preserve ranks of elements by the product
inequality. Thus
\[
 \lambda(eT\cap J)=\rho(e)-\rho(b)+\lambda(bT\cap J').
\]
Indeed the kernel $(e-p)T$ is contained in $J$ and one can
add to it any principal subideal of the inverse image in $pT$,
using orthogonal generators as above. Conversely project onto
the two summands and use the triangle inequality. This proves
one comparison of the suprema. Apply it to the inverse
isomorphism to obtain equality.

\proofstep{Order independence}
In a quotient by the previous vectors, the decrease of the
increment of $x$ on adjoining $z$ is therefore the same as
that of $z$ on adjoining $x$. The two quotients of right
ideals just considered both identify with $xT\cap zT$
in this quotient. Adjacent exchanges prove order independence.
An appended vector in the span has increment zero, so two
generating lists have the same dimension by concatenation.
Inclusion gives monotonicity, and taking suprema gives
isomorphism invariance for arbitrary modules.

\proofstep{Additivity}
For $Y\subseteq X$, combine finite lists in $Y$ with lifts
of lists from $X/Y$. This gives
$\dim_T X\ge\dim_T Y+\dim_T(X/Y)$. Conversely for any
fixed finite list in $X$, its total increment modulo $Y$
is the infimum of its increments modulo finitely generated
submodules of $Y$. Each of the finitely many nearly optimal
choices in~\eqref{eq:cyclicinc} uses only a single element
of $Y$ in addition to the preceding vectors. Prepending
a list generating such a submodule proves the opposite
inequality. This also verifies all relative dimension formulas.
\end{proof}

\paragraph{Metric ultraproducts.}
Fix a nonprincipal ultrafilter $\mathcal U$ on the positive
integers. We also use $\mathcal D$ on pairs $(m,i)$, taking
the inner limit along $i$ and the outer limit along $m$,
both with $\mathcal U$. Thus a statement holds on a large
set of pairs precisely when for a large set of $m$ it holds
on a large set of $i$. Bounded real sequences have a unique
limit along either ultrafilter by repeatedly bisecting a
closed bounding interval and retaining a half containing
a large set of terms. Finite intersections of large sets
are large.

We will use the following diagonal observation.
Suppose for each $l$ the first $l$ conditions on some
coordinate variables can be met to precision $1/l$ on a
large set. At each coordinate use the largest such $l$
up to its index (up to $m$ for pairs), with an arbitrary
choice if none works. Then $l$ tends to infinity and every
fixed condition has limiting error zero. Membership in a
specified set can be one of the conditions, imposed exactly.

For either ultrafilter $\mathcal W$ let $T^{\mathcal W}$
denote sequences modulo those of limiting rank zero, with
rank given by the limit. This is a regular ring by choosing
generalized inverses coordinatewise. The metric and product
inequalities descend.

To check orthogonal additivity, one
can represent orthogonal idempotents by coordinatewise
orthogonal idempotents. For any representative $z$, let $p$
be a projection onto the right kernel of $1-z$. Then $zp=p$
and $pz$ is an idempotent with
\[
                 \rho(z-pz)\le\rho(z^2-z).
\]
Indeed $1-p$ kills that kernel, hence factors through
$1-z$ by a generalized inverse. This gives an idempotent
representative for the first class. Compress the second
representative on both sides by its complement, which does
not change the second class. The same correction $z\mapsto pz$
now stays in that complementary corner because $p=zp$.
This proves the assertion and lets us use
Lemma~\ref{lem:adddim} for both ultrapowers.

\subsection{Two independent copies and the choice of constants}\label{sec:c06-copies}

\sectionopening{In this subsection, we assume two embeddings
$\epsilon,\omega$ of $F$ in itself with commuting images and multiplicative
ranks~\eqref{eq:copies15}, show that these assumptions can be
realized with $K\ne F$, and choose constants of maximal rank
(Lemma~\ref{lem:constantchoice}). The matrix
units~\eqref{eq:matrix15} obtained at the end are used for
compression in Subsection~\ref{sec:c06-compress}.}

Let $K\subseteq F$ be unital rings as above, with the rank
on $K$ induced by $F$. Suppose $K$ is complete, contains
an idempotent of rank strictly between zero and one, and
contains a copy of $\Q$
central in $F$. Assume unital rank-preserving embeddings
$\epsilon,\omega$ of $F$ in itself carrying $K$ into $K$,
fixing $\Q$, such that
\begin{equation}\label{eq:copies15}
 \epsilon(x)\omega(y)=\omega(y)\epsilon(x),\qquad
 \rho(\epsilon(x)\omega(y))=\rho(x)\rho(y).
\end{equation}
Use a group $\mathcal G$ of rank-preserving $\Q$-automorphisms
of $F$ preserving $K$. Assume the following two properties.
\begin{enumerate}
\item On any finite subset of $F$, each embedding agrees
pointwise with one element of $\mathcal G$ and also with
conjugation by one unit of $K$.
\item For $g\in\mathcal G$ one can act on the first copy
alone, meaning there is $\widetilde g\in\mathcal G$ with
$\widetilde g\epsilon=\epsilon g$, $\widetilde g\omega=\omega$.
\end{enumerate}
These are assumptions on the model. They allow fresh copies
of finite sets without identifying the two copies globally
by an inner automorphism.

\paragraph{A realization of the two embeddings.}
These algebraic assumptions are consistent even with
$K\ne F$. Take $\Omega$ to be the set of infinite binary
sequences. For each of $k=\Q,\Q(T)$, where $T$ is an
indeterminate, put
\[
 R_k=\varinjlim_{\substack{S\subset\Omega\\S\ {\rm finite}}}
                       \bigotimes_{s\in S} M_2(k).
\]
The inclusions put identity matrices on new factors. At
stage $S$ this is a full matrix algebra of size $2^{|S|}$,
with ordinary matrix rank divided by that size; this is the
normalized rank metric on matrix algebras used in \cite{AP,EG}. The rank
is unchanged by the inclusions and by extension of scalars.
It satisfies the displayed rank properties by elementary
linear algebra. Generalized inverses can be taken at the
same stage by choosing a complement to the kernel and
inverting on the image.

Take $K=R_\Q^{\mathcal U}$ and
$F=R_{\Q(T)}^{\mathcal U}$ with the rank ultrapowers just
defined. They are complete. Indeed from a Cauchy sequence
take a subsequence $z_j$ with $d(z_i,z_j)\le2^{-i}$
for $j\ge i$. Apply the diagonal observation to the
conditions $d(x,z_i)\le2^{-i}$ using $z_l$ for the first
$l$ conditions at precision $1/l$. The resulting element
is the limit of the subsequence and hence of the sequence.
A diagonal projection in one tensor factor has rank $1/2$.
The constant scalar $T$ is a unit distance from $K$,
since $T I-A$ has nonzero monic determinant polynomial
for every rational matrix $A$.

Let $\epsilon,\omega$ put the digit $0,1$, respectively,
in front of each $s\in\Omega$. These embeddings have disjoint supports,
so commute on their images in the sense of
\eqref{eq:copies15}. Ranks multiply by the tensor product
formula for matrices, which persists under the ultralimit.
Let $\mathcal G$ act by the same permutation of $\Omega$
in every coordinate. Any finite family of representatives
uses at most countably many indices, forming a set $S\subset\Omega$.
The restriction of either of these maps to $S$ extends to
a permutation of $\Omega$. Indeed enlarge $S$ and its
image by their union and a disjoint countably infinite
set. The complements of $S$ and of its image inside this
enlargement are both countably infinite, so match them by
a bijection and fix the outside. Such a spare set exists
by the binary diagonal argument.

At each coordinate one
can instead extend the injection on its finite set of
indices to a permutation of a finite set. Permuting the
tensor factors is conjugation by the permutation matrix
on the tensor product basis, defined over $\Q$. The
sequence of these matrices gives a single unit of $K$
for the whole family. Finally a permutation $\sigma$ of
$\Omega$ acts on the first copy alone via
$0x\mapsto0\sigma(x)$, $1x\mapsto1x$. This verifies both
properties. No counting or transport assumption on the
arithmetic sets follows from this example.

For $\beta_1,\ldots,\beta_k\ge0$ with $\sum_j\beta_j\le1$ there
are orthogonal idempotents $e_1,\ldots,e_k\in K$ with
$\rho(e_j)=\beta_j$.
Take an idempotent $p$ of rank $a\in(0,1)$ and use the
commuting sequence $\epsilon^{j-1}\omega(p)$ for $j\ge1$.
The products formed by choosing each factor or its complement
partition $1$ into orthogonal idempotents at depth $n$,
of ranks at most $\max(a,1-a)^n$ by~\eqref{eq:copies15}.
Represent each partition by consecutive intervals in
$[0,1]$ of the specified lengths, refining each interval
at the next step. For disjoint target intervals use the
sums for cells lying wholly inside each interval, using
half-open endpoints. These sums are Cauchy, since later
increments have rank at most twice the maximum cell length.
Take limits using completeness and continuity of the operations.

\begin{lemma}\label{lem:constantchoice}
For $b,d\in F$ some $c\in K$ satisfies
$\rho(bcd)=\min(\rho(b),\rho(d))$. For $f_1,\ldots,f_k\in F$
some $c_1,\ldots,c_k\in K$ satisfy
$\big(\sum_jf_jc_j\big)F=\sum_jf_jF$. The same conclusions hold for
$K^{\mathcal U}\subseteq F^{\mathcal U}$.
\end{lemma}

\begin{proof}
\proofstep{A pencil inequality}
First, for $M,B\in F$ and $MyM=M$, set $P=1-My$,
$Q=1-yM$. We claim
\begin{equation}\label{eq:pencil15}
 \sup_{t\in\Q^\times}\rho(M+tB)\ \ge\
                        \rho(M)+\rho(PBQ).
\end{equation}
In any quotient $V$ of $F$ as a right module write
$\overline M,\overline B$ for the images. For $N\ge2$
consider in $V[t]$ the polynomials
\[
   (\overline M+t\overline B)\sum_{j=0}^{N-2}t^j z_j,
                         \qquad z_j\in F .
\]
Their dimension is at least $(N-1)\dim_F(\overline M F)$
by taking constant terms and observing that the kernel
contains $t$ times the space for $N-1$. Evaluation at $N$
distinct nonzero rationals is injective by interpolation.
Thus the supremum of the dimensions of the evaluated
cyclic modules is at least $\dim_F(\overline M F)$ on
letting $N$ increase.
Apply this to $V=F/BQF$. For $t\ne0$ the image of
$M+tB$ contains $BQF$, since $MQ=0$. Adding its dimension
back gives the lower bound $\dim_F(MF+BQF)$, equal to
$\rho(M)+\rho(PBQ)$ by projection along $MF$.

\proofstep{Improving the rank}
Now set $M=a+bxd$ for $x\in K$ in either of two cases.
For $a=0$ seek rank $r=\min(\rho(b),\rho(d))$.
For $d=1$ seek rank $r=\dim_F(aF+bF)$.
In both cases $r$ is an upper bound. If
$\delta=r-\rho(M)>0$, then $\rho(Pb),\rho(dQ)\ge\delta$.
For the first case use $\rho(1-P)=\rho(1-Q)=\rho(M)$.
For the second, $MF+bF=aF+bF$, and projection by $P$ gives
$\rho(Pb)=\delta$.

There is a unit $u\in K$ with
$\rho(Pb u dQ)=\rho(Pb)\rho(dQ)$. Conjugate $Pb$ and $dQ$
to their first and second copies respectively and use the
product of the inverse first conjugating unit and the second.
By~\eqref{eq:pencil15} with $B=bud$ we can improve the rank
by at least $\delta^2/2$. Iterating reaches arbitrary precision
for either problem.

\proofstep{Exact attainment}
To achieve the bound exactly choose
an idempotent $e\in K$ of rank $\delta$. The approximate
first case with $e,dQ$, then with $Pb,evdQ$, gives
$v,w\in K$ with
\[
                \rho(Pb w e v dQ)>3\delta/4 .
\]
Use the pencil again to replace $x$ by $x+tw e v$,
halving the shortfall by a change of at most $\delta$ in the
rank metric. Completeness and geometric summability give
attainment.

In the second case the right ideal generated by the result
is the full sum. Indeed projection along it leaves a principal
ideal of rank zero. Iterate over a finite list. The statements
pass to ultrapowers by choosing solutions and right ideal
expressions at each coordinate.
\end{proof}

For $e,f\in K$ idempotents of the same rank, the first
part applied to $e,f$ gives $z=ecf\in K$ of this rank.
A generalized inverse $y\in K$ can be replaced by $fye$.
Then $zy=e$ and $yz=f$, by comparing the ranks of the
subidempotents and their complements in $e,f$. This also
gives, for any positive integer $n$, elements $u_j,v_j\in K$
and an idempotent $p_n$ of rank $1/n$ such that
\begin{equation}\label{eq:matrix15}
 v_j u_l=\delta_{jl}p_n,\qquad
 u_jp_n=u_j,\qquad p_n v_j=v_j,\qquad
                 \sum_{j=1}^n u_jv_j=1.
\end{equation}
Use a partition into orthogonal idempotents of rank $1/n$,
with $p_n$ the first one, and the preceding identifications.

\subsection{The finite sets and the module}\label{sec:c06-module}

\sectionopening{In this subsection, we define the
excess~\eqref{eq:excess15}, state the two estimates~\eqref{eq:stable15}
and~\eqref{eq:narrow15} on the finite sets $\mathcal S_i(P)$, and
construct the module $M$ with its two filtrations. The main result
is Theorem~\ref{thm:lifts15}, proved at the end of
Subsection~\ref{sec:c06-sampler}.}

For finite $S,T\subset F$ let $\langle S\rangle$ be the
right $K$-span and put
\begin{equation}\label{eq:excess15}
 E_L(S:T)=\inf_{y\in F}
  \left(\rho(y)+L^{-1}d_K(\langle S\rangle:
                         \langle T\rangle+yF)\right),\qquad L>0 .
\end{equation}
Taking $y=1$ gives $0\le E_L(S:T)\le1$. It is nondecreasing
in $\langle S\rangle$ and nonincreasing in $\langle T\rangle$.
Moreover
\[
 E_L(S\cup S':T)\le E_L(S:T)+E_L(S':T),\qquad
 E_L(aS:aT)\le E_L(S:T)\quad(a\in F),
\]
the first since right ideals add with at most the sum of ranks,
the second by mapping the exceptional ideal and taking a quotient.

Each $g\in\mathcal G$ preserves this quantity by the cyclic
formula and change of variables. Hence so do the two
embeddings, using finite agreement.

Take $E$ finite dimensional over $\Q$, and let $B$ be a
rational polytope containing $0$ in its interior in $E_\R$.
Suppose given a homomorphism $x$ from the additive group of
$E$ to the central units of $F$, fixed pointwise by
$\mathcal G$ and hence by both embeddings. Let $G_i\subset E$
be discrete additive subgroups with each $v\in E$ belonging
to $G_i$ on a $\mathcal U$-large set. Take finite
$B_i\subset F$ and positive integers $\kappa_i$ tending
to infinity along $\mathcal U$. For rational polytopes put
\[
                   \mathcal S_i(P)=x(G_i\cap P)B_i .
\]
Juxtaposition of sets means all pairwise products.
Here are the two estimates, required for every rational
$t>0$.
\begin{align}
 &\text{For some }v_t>0,\quad
 \lim_{i\to\mathcal U}E_{\kappa_i L}(\mathcal S_i(tB):\varnothing)
      =\min(1,v_t/L) \qquad (L>0),\label{eq:stable15}\\
 &\lim_{i\to\mathcal U}\lim_{l\to\mathcal U}
 E_{\kappa_l}\big(\epsilon(B_i)\omega(\mathcal S_l(tB)):
                         \omega(\mathcal S_l(2tB))\big)=0 .
 \label{eq:narrow15}
\end{align}
The order of limits will matter in translating the second
estimate. Throughout, the right-hand side of
\eqref{eq:stable15} is for each fixed $L$.

For each $n\ge1$ put $C_n=\omega(p_n)$ and use the
seminorm
\[
              \nu_n(z)=n E_n(\{C_n z\}:\varnothing).
\]
Here seminorm means $\nu_n(z+z')\le\nu_n(z)+\nu_n(z')$ and
$\nu_n(-z)=\nu_n(z)$, by the span properties. We have
\begin{equation}\label{eq:size15}
 \begin{split}
 \nu_n(z)&\le \min(1,n\rho(C_n z)),\\
 \nu_n(za)&\le\min(\nu_n(z),\rho(a))\qquad(a\in K),\\
 \nu_n(\epsilon(b)z)&\le\min(\nu_n(z),\rho(b))\qquad(b\in F).
 \end{split}
\end{equation}
Use $y=C_nz$ or $y=0$ in~\eqref{eq:excess15}, the cyclic
bound for the image of $aK$, and
$\rho(C_n\epsilon(b))=\rho(b)/n$.

Define $M$ to consist of double sequences $z_{m,i}\in F$
modulo those of limiting size
$\nu(z)=\lim_{\mathcal D}\nu_{\kappa_i}(z_{m,i})$ zero.
It is a right $R=K^{\mathcal D}$-module and a left
$\mathcal A=F^{\mathcal U}$-module with
\[
              (az)_{m,i}=\epsilon^2(a_m)z_{m,i}.
\]
The actions commute and are well defined by~\eqref{eq:size15}.
We use $\rank=\dim_R$ on this module. Put
\begin{align*}
 V_i(P)&=\langle\epsilon\omega(\mathcal S_i(P))\rangle,\qquad
 V(P)=\{[z]:z_{m,i}\in V_i(P)\ \text{for all }m,i\},\\
 M(P)&=\bigcap_{t\in\Q_{>0}} V(P+tB),\\
 \mathcal A(P)&=\{a:a M(P')\subseteq M(P+P')
                              \ \text{for all polytopes }P'\}.
\end{align*}
Use zero pieces at the empty polytope. All the filtration and
product inclusions of \S\ref{sec:laurent} follow by definition.
The units $x(v)$ translate the spaces $V$ by $v$ since
$v\in G_i$ for almost all $i$, hence also translate both
filtrations. We have $K^{\mathcal U}\subseteq\mathcal A(0)$
since $\epsilon^2(c)$ for $c\in K$ commutes with
$\epsilon\omega(F)$ and belongs to $K$.

For the scalar field $k$ take the ordinary ultrapower
of $\Q$ on the outer index. Each nonzero rational has rank
one, hence this field embeds centrally in $\mathcal A$,
acting also via the same sequence in $R$ pulled back to
the pairs. It is uncountable. Given countably many sequences,
choose at coordinate $m$ a rational different from the
first $m$ values there. Its class is missing from the list.

\begin{theorem}\label{thm:lifts15}
Under the ring and copy assumptions above
and~\eqref{eq:stable15}--\eqref{eq:narrow15}, the pieces
$M(P)$ have finite rank and the two lifting properties of
\S\ref{sec:laurent} hold with $W_n=B/n$.
\end{theorem}

We prove the theorem without assuming the exactness
\eqref{eq:polyexact} or the polynomial count
\eqref{eq:polycount}. The additional hypotheses needed for
those conclusions must be checked separately.

\subsection{Compression and finite generation}\label{sec:c06-compress}

\sectionopening{In this subsection, we compare excesses before and
after compression by $C_n$, in~\eqref{eq:compress15}
and~\eqref{eq:uncompress15}, and deduce finite generation with the
dimension formula of Lemma~\ref{lem:compdim} and the support bound
of Corollary~\ref{cor:fullsupport15}.}

We write $\epsilon S$ for the image of $S$ and similarly
for $\omega$. The following two inequalities go in opposite
directions. For any finite $S,T\subset F$ and $y\in F$,
\begin{equation}\label{eq:compress15}
 d_K(\langle C_n\epsilon S\rangle:
          \langle C_n\epsilon T\rangle+C_n\epsilon(y)F)
 \le n^{-1}d_K(\langle S\rangle:\langle T\rangle+yF).
\end{equation}
Indeed order the elements of $S$. If $s(1-a)$ lies in
the previous span plus the denominator, then the correction
for $C_n\epsilon(s)$ can be taken to be $C_n\epsilon(a)$
of rank $\rho(a)/n$. Sum~\eqref{eq:cyclicinc}.
In particular if $z\in\langle\epsilon S\rangle$ then
\begin{equation}\label{eq:dist15}
 \inf_{w\in\langle\epsilon T\rangle}\nu_n(z-w)\le E_n(S:T).
\end{equation}
For fixed $y$ choose $a\in K$ of rank at most the right
side of~\eqref{eq:compress15} plus $\eta>0$ and
$C_nz(1-a)\in C_nw+C_n\epsilon(y)F$. Use that exceptional
ideal for $C_n(z-w)$ in~\eqref{eq:excess15}. This contributes
at most $\rho(y)+\rho(a)$ after scaling by $n$. Take infima.

Conversely for $L>0$,
\begin{equation}\label{eq:uncompress15}
 E_L(S:T)\le n E_L(C_n\epsilon S:C_n\epsilon T).
\end{equation}
For each $s\in S$ write
$\epsilon(s)=\sum_j\omega(u_j)C_n\epsilon(s)\omega(v_j)$
using~\eqref{eq:matrix15}. The right factors belong to $K$.
The same left multiplications of $C_n\epsilon T$ belong to
$\langle\epsilon T\rangle$. Use invariance under $\epsilon$,
subadditivity and the left multiplication inequality.

Here is a precise dimension interpretation. For sequences of
finite sets $S_i,T_i$ write $V_S,V_T$ for the spaces
represented pointwise by $\langle\epsilon S_i\rangle$,
$\langle\epsilon T_i\rangle$. Thus $V(P)=V_S$ for
$S_i=\omega(\mathcal S_i(P))$. Put
\[
 D(S:T)=\sup_{L>0} L\lim_{i\to\mathcal U}
                       E_{\kappa_i L}(S_i:T_i).
\]
The expression inside the supremum is nondecreasing in $L$.

\begin{lemma}\label{lem:compdim}
If $D(S:\varnothing)<\infty$, then $V_S$ is finitely
generated over $R$ and
\[
                    d_R(V_S:V_T)=D(S:T).
\]
One may choose a fixed finite number of generators
$\xi_a$ represented by $z_{ai}\in\langle\epsilon S_i\rangle$
independent of $m$, with the following additional property.
There are $y_i$ of rank tending to zero such that, writing
$n=\kappa_i$, for almost all $i$ we have
\begin{equation}\label{eq:fingen15}
 \langle C_n\epsilon S_i\rangle
 \subseteq\sum_a C_nz_{ai}K+C_n\epsilon(y_i)F .
\end{equation}
\end{lemma}

\begin{proof}
\proofstep{Upper bound}
First suppose $D(S:T)=b<\infty$. We may choose $y_i$ with
$\rho(y_i)=o_{\mathcal U}(1)$ and
\[
 n^{-1}d_K(\langle S_i\rangle:\langle T_i\rangle+y_i F)
                       \le b+o_{\mathcal U}(1).
\]
For each positive integer $l$ minimize the expression for
$l E_{nl}$ to within $1/l$ on the large set where it is
at most $b+1/l$, and diagonalize. For a finite list in
$V_S$ use representatives in $\langle\epsilon S_i\rangle$.
Their compressed list obtained by left multiplication by $C_n$
has total increment modulo
$\langle C_n\epsilon T_i\rangle+C_n\epsilon(y_i)F$ at most
$b+o_{\mathcal U}(1)$ by~\eqref{eq:compress15}.
Choose the successive corrections in~\eqref{eq:cyclicinc}
with total excess tending to zero. The resulting relations
pass to the limit in $M$. Indeed a residual whose compression
lies in $C_n\epsilon(y_i)F$ has size at most $\rho(y_i)$
by~\eqref{eq:size15}. All coefficients are allowed as
sequences in $R$. This proves $d_R(V_S:V_T)\le b$.

\proofstep{Finite generation}
Now take $T_i=\varnothing$ and use the same argument on
the whole finite list $\epsilon S_i$, whose size may depend
on $i$. The sum of correction ranks is bounded by
$D(S:\varnothing)+2$ for almost all $i$. Modulo the
exceptional ideal the compressed vectors $w_j$ are generated
by $w_j a_j$, where $a_j$ are the successive corrections.
Choose idempotents $f_j$ with $a_jK=f_jK$, so that
$\rho(f_j)=\rho(a_j)$ and $a_j=f_ja_j$. Then each $w_j$ lies in the
span of the earlier ones, plus $w_jf_jK$, plus the exceptional
ideal, and this is all that is used below.

Group
these idempotents consecutively into groups of total rank
at most one, beginning a new group when necessary. Any two
successive groups have combined rank greater than one, so
their number is bounded independently of $i$. In one group choose orthogonal idempotents $e_j'$ with
$\rho(e_j')=\rho(f_j)$ and elements $u_j\in f_jKe_j'$, $v_j\in e_j'Kf_j$ with
\[
       u_jv_j=f_j,\qquad v_j u_j=e_j',\qquad
                     u_j e_j'=u_j,\quad e_j'v_j=v_j
\]
as in the proof of~\eqref{eq:matrix15}. Then $\sum_j w_j u_j$ times
$v_l$ gives $w_lf_l$, and $w_lf_lK\supseteq w_la_lK$.
Each group therefore needs only one vector, of the form
$C_nz_{ai}$ in~\eqref{eq:fingen15}. Fill unused positions
with zero. This proves~\eqref{eq:fingen15} and gives
generation in the limit, since the exceptional ideal contributes
$o_{\mathcal U}(1)$ to the size.

\proofstep{Lower bound}
For the reverse comparison let $r=d_R(V_S:V_T)$.
For the fixed list $\xi_a$ choose successive corrections
$h_a\in R$ of total rank at most $r+\eta$. At a pair $(m,i)$
use representatives for these and the coefficients of the
relations. Thus, up to residuals $e_a$ of limiting size zero,
\[
    z_{ai}=z_{ai}h_a+\sum_{b<a}z_{bi}h_{ba}+t_a+e_a,\qquad
                         t_a\in\langle\epsilon T_i\rangle
\]
where the coefficients on the right are now coordinate
values. After compression, triangular substitution and
\eqref{eq:fingen15} give
\begin{align*}
 L E_{nL}(S_i:T_i)
 &\le nL E_{nL}(C_n\epsilon S_i:C_n\epsilon T_i)\\
 &\le L\rho(y_i)+\sum_a\rho(h_a)
                  +\max(1,L)\sum_a\nu_n(e_a).
\end{align*}
The first line is~\eqref{eq:uncompress15}. In the second
line the scaled contribution of $C_nz_{ai}h_a$ is at most
$\rho(h_a)$ by the cyclic formula, and the residuals use
$nL E_{nL}\le\max(1,L)n E_n$ directly from the definition.
For each fixed $L$ take the limit on pairs, then let
$\eta$ decrease to zero. Taking the supremum over $L$
proves the lemma.
\end{proof}

Every fixed $P$ is contained in $tB$ for a sufficiently
large rational $t$. Thus~\eqref{eq:stable15} and the lemma
give finite generation of $V(P)$, finite rank of $M(P)$
and $\rank V(tB)=v_t$.

\begin{corollary}\label{cor:fullsupport15}
For each rational $t>0$ there is a fixed finite family in
$V(tB)$ such that for \emph{any} representatives $z'_a(m,i)$
of that family and any elements $w=w_{m,i}$ with
$C_nz'_a(m,i)\in wF$ for every $a$, we have
\[
                 n\rho(w)\ge 1-o_{\mathcal D}(1),
                         \qquad n=\kappa_i .
\]
\end{corollary}

\begin{proof}
Take the generators in Lemma~\ref{lem:compdim} for
$S_i=\omega(\mathcal S_i(tB))$. In the last comparison of its
proof use $L=v_t$ and the common ideal $wF$ for the
representatives in place of the supported terms.
The errors are $z_{ai}-z'_a(m,i)$. After dividing by $L$
we get
\[
 E_{nL}(S_i:\varnothing)\le
 n\rho(w)+\rho(y_i)+\max(1,L^{-1})\sum_a\nu_n(z_{ai}-z'_a).
\]
By~\eqref{eq:stable15} and invariance under $\omega$ the
left side tends to one.
\end{proof}

\subsection{Exactness and limits of enlarged pieces}\label{sec:c06-sat}

\sectionopening{In this subsection, we prove that the pieces $V(P)$
and the finite sums $\sum_j g_jM(P_j)$ are saturated, and that rank
is continuous under small enlargements of the polytope
(Lemma~\ref{lem:sat15}). Both facts are used in
Subsections~\ref{sec:c06-sampler} and~\ref{sec:c06-exact}.}

Call a submodule $Y$ saturated if $d_R(zR:Y)=0$ implies
$z\in Y$. This condition converts zero relative dimension
into actual inclusion.

\begin{lemma}\label{lem:sat15}
Each $V(P)$ and every finite sum $\sum_j g_j M(P_j)$ with
$g_j\in\mathcal A$ is saturated. Moreover
\begin{equation}\label{eq:cont15}
  \rank M(P)=\lim_{l\to\infty}\rank V(P+B/l)
            =\lim_{l\to\infty}\rank M(P+B/l).
\end{equation}
\end{lemma}

\begin{proof}
For $V(P)$ the cyclic formula and~\eqref{eq:size15} imply
that a vector of zero relative dimension has representatives
at limiting distance arbitrarily small from the coordinate
spaces $V_i(P)$. Choose at each pair a point within $1/i$
of the infimum distance to obtain membership. For a sum,
take $a_l\in R$ of rank less than $1/l$ with
$z(1-a_l)=\sum_j g_j z_{jl}$, $z_{jl}\in M(P_j)$.
Use representatives of $z_{jl}$ in $V_i(P_j+B/l)$.
On a large set of pairs the residual in the equation for
$z$ has size less than $2/l$. Diagonalize in $l$ with
the fixed representatives for $z,g_j$. The chosen
representatives then lie eventually in every prescribed
enlargement, and the limiting equation is exact. This
argument also works for the empty sum.

For the first equality in~\eqref{eq:cont15} fix generators
of $V(P+B)$ and write $Y_l=V(P+B/l)$. The increments for
this list modulo $Y_l$ increase with $l$, and each limit
equals the corresponding increment modulo $M(P)$. Indeed
if the limit is $b$, choose for each $l$ a correction of
rank at most $b+1/l$ and a relation modulo $Y_l$ and the
earlier vectors. Diagonalize over these relations, requiring
at precision $2/l$ both the bound on the rank of the
correction and the bound on the size of the residual,
with the term from $Y_l$ represented in $V_i(P+B/l)$.
This realizes a correction of rank at most $b$ modulo
$M(P)$ and the earlier vectors. The converse inequality
is by inclusion. Sum the finitely many increments and
subtract from $\rank V(P+B)$. The second equality follows
by sandwiching $M(P+B/l)$ between $V(P+B/l)$ and
$V(P+2B/l)$.
\end{proof}

\subsection{Testing membership of a section}\label{sec:c06-testsec}

\sectionopening{In this subsection, we give a test $\Delta_{P,t}$ for
membership in $\mathcal A(P)$, and prove, using the
estimate~\eqref{eq:narrow15}, that it is uniformly small on the
spans~\eqref{eq:tinysec15} (Lemma~\ref{lem:testsec15}). We also
extend the test to arbitrary finite-valued divisors.}

For $a\in F$ and rational $t>0$ put
\[
 \Delta_{P,t}(a)=\lim_{l\to\mathcal U}
  \sup_{z\in V_l(tB)}\inf_{w\in V_l(P+4tB)}
                \nu_{\kappa_l}\big(\epsilon^2(a)z-w\big).
\]
Then $0\le\Delta_{P,t}(a)\le1$. For $a=[a_m]\in\mathcal A$
we have
\begin{equation}\label{eq:suptest15}
 \lim_{m\to\mathcal U}\Delta_{P,t}(a_m)
              \le d_R(a V(tB):V(P+4tB)).
\end{equation}
Choose vectors within $1/l$ of the displayed supremum at
each pair. Their class belongs to $V(tB)$, so the cyclic
formula applied to its image and~\eqref{eq:size15} give
the claim by letting the error in that formula tend to zero.

\begin{lemma}\label{lem:testsec15}
If $\lim_{\mathcal U}\Delta_{P,t}(a_m)=0$ for every rational
$t>0$, then $[a_m]\in\mathcal A(P)$. For each such $t$,
$\Delta_{P,t}(a)$ tends to zero along $i\to\mathcal U$
uniformly for
\begin{equation}\label{eq:tinysec15}
       a\in \langle g \mathcal S_i(P+hB)\rangle,\qquad
        g\in\mathcal G,\quad 0<h\le t/2,\quad h\in\Q .
\end{equation}
\end{lemma}

\begin{proof}
For any rational polytope $T$ and rational $\delta>0$
choose a finite subset $J\subset E\cap T$ with
$T\subseteq\bigcup_{v\in J}(v+\delta B)$.
For instance, round barycentric coordinates to multiples
of $1/N$ of sum one, incurring an error tending uniformly
to zero. This works because $B$ contains a neighborhood of
zero. For almost all $i$ the set $J$ lies in $G_i$.
With $T=P'$ and $\delta=t/2$ this gives
\[
               V(P'+(t/2)B)\subseteq\sum_{v\in J} x(v)V(tB)
\]
by grouping the generators and taking representatives.
The vanishing tests give $[a_m]V(tB)\subseteq V(P+4tB)$
by taking nearly optimal approximants coordinatewise.
Centrality now puts $[a_m]M(P')$ in $V(P+P'+4tB)$.
Intersect over $t$.

For the second assertion take $T=P$ and $\delta=t/2$.
Fix $i$ first. For almost all $l$, $G_l$ contains $J$
and every point of $G_i\cap(P+(t/2)B)$, a finite set.
Then for any $a$ in~\eqref{eq:tinysec15},
\[
 \epsilon(a)\omega(\mathcal S_l(tB))
 \subseteq
 \sum_{v\in J}
       \langle x(v)\epsilon(g B_i)\omega(\mathcal S_l(2tB))\rangle .
\]
Indeed assign the translating point of each summand of $a$
to a $v$ differing from it by an element of $tB$.
Move the difference into the second copy. Right coefficients
in $\epsilon(K)$ commute with $\omega(F)$.
Apply~\eqref{eq:dist15} with source generators as on the
right and target $\omega(\mathcal S_l(P+4tB))$. The excess is at most
\[
  |J| E_{\kappa_l}\big(\epsilon(B_i)\omega(\mathcal S_l(2tB)):
                                           \omega(\mathcal S_l(4tB))\big).
\]
Here $x(v)$ translates the target into the prescribed larger
one, and $\widetilde g$ acts only on the first copy.
The source after applying $\epsilon$ and taking span contains
$\epsilon^2(a)V_l(tB)$. The bound is uniform as claimed by
\eqref{eq:narrow15}, since $J$ depends only on $P,t$.
\end{proof}

One can equally well test $\mathcal A(P)$ on all
finite-valued divisors $D$ on the space of linear forms
on $E$. Use $v\in G_i$ with $\xi(v)\le D(\xi)$ for every
$\xi$ in defining $\mathcal S_i(D)$ and keep the same
definitions of $V(D),M(D)$. The points satisfying the
inequalities for $D+tB$ are bounded by the positive and
negative coordinate forms. Cover the rational points of
this set by finitely many translates $v+tB$ with centers
among those points, using a finite subdivision of a bounding
box.

Concretely, subdivide the box into finitely many cells
whose difference sets lie in $tB$, possible as $B$ contains a
neighborhood of the origin, and pick one rational point of the set
in each cell that contains one. No further property of the set is
needed, though for divisors built from rational data it is a
rational polytope. As before $V(D+tB)\subseteq\sum_v x(v)V(tB)$.
An element of $\mathcal A(P)$ therefore takes $M(D)$ into
$V(P+D+3tB)$ by its action on $M(tB)$ and translation.
Intersecting over $t$ proves the assertion.

\subsection{Simultaneous equations and a denominator}\label{sec:c06-sampler}

\sectionopening{In this subsection, we move solutions of homogeneous
equations from the module $M$ into the algebra
(Lemma~\ref{lem:sampler15} and Proposition~\ref{prop:strongonto15}),
using the tests of Subsection~\ref{sec:c06-testsec}, and prove
Theorem~\ref{thm:lifts15}.}

For a finite family of vectors
$\xi_a$ in $M$ say it has support at least $r\in[0,1]$
if for every choice of representatives $z_a$ and every
common right ideal $wF$ containing all $C_n z_a$ at each
pair, $n\rho(w)\ge r-o_{\mathcal D}(1)$, with $n=\kappa_i$.
Corollary~\ref{cor:fullsupport15} gives support one.
A single vector $\xi\ne0$ has support at least $\nu(\xi)>0$
by~\eqref{eq:size15}.

\begin{lemma}\label{lem:sampler15}
Let $g_{bj},p_j\in\mathcal A$ and $P_j$ be polytopes.
Suppose a finite family of solutions $\xi_{aj}\in M(P_j)$
to
\[
                   \sum_j g_{bj}\xi_{aj}=0\qquad(a,b)
\]
is such that the family $\big(\sum_jp_j\xi_{aj}\big)_a$ has support at least $r$.
All index sets here are finite. There exist
$c_j\in\mathcal A(P_j)$ with
\[
              \sum_j g_{bj}c_j=0\quad(b),\qquad
                          \rho\left(\sum_j p_jc_j\right)\ge r .
\]
\end{lemma}

\begin{proof}
First we record two operations at the coordinates.

\proofstep{Removal of small residuals}
For finitely many sequences
$z_b$ with $\nu_n(z_b)=o_{\mathcal D}(1)$ one can choose
a common idempotent $e=e_{m,i}\in K$ of rank
$o_{\mathcal D}(1)$ with
\begin{equation}\label{eq:trim15}
            n\rho(C_n z_b(1-e))=o_{\mathcal D}(1).
\end{equation}
In fact choose $y_b$ by~\eqref{eq:excess15} so both
$n\rho(y_b)$ and $d_K(C_nz_b K:y_bF)$ tend to zero.
By~\eqref{eq:cyclicinc} choose $a_b\in K$ of vanishing
rank with $C_n z_b(1-a_b)\in y_bF$. Choose $e$ generating
the sum of the left ideals $Ka_b$. Its rank is at most
the sum of their ranks by the left version of the orthogonal
construction. Since $a_b\in Ke$ and $e$ is idempotent, we have
$a_be=a_b$, which gives~\eqref{eq:trim15}.
Right multiplication by $1-e$ does not change the limiting
class of any sequence by~\eqref{eq:size15}.

\proofstep{A common additive map}
Fix $n$ and a tuple
$(z_a)$ in $F$. Put $wF=\sum_a C_nz_a F$.
Choose $h_{aj}\in K$ so that
\[
       T((z'_a))=\sum_{a,j}\omega(u_j)C_n z'_a h_{aj}
\]
at $z'=z$ generates the full right ideal of all the terms
$\omega(u_j)C_nz_a$ without the $h_{aj}$. This is possible
by Lemma~\ref{lem:constantchoice}, using~\eqref{eq:matrix15}.
The map commutes with left multiplication by $\epsilon(F)$.
It carries tuples in any $\langle\epsilon S\rangle$ into
the same span by commutation with $\omega(K)$. We have
\[
 \rho(T((z'_a)))\le\sum_a n\rho(C_nz'_a),\qquad
                 \rho(T((z_a)))=n\rho(w).
\]
For the equality the full ideal is the direct sum of
$\omega(u_j)wF$ over $j$, each isomorphic to $wF$.
Indeed apply $\omega(v_l)$ and use that $C_n$ acts as the
identity on $wF$.

\proofstep{Passage to sections}
Fix representatives for $g_{bj}$ and $p_j$. At a prescribed
precision require that the algebra equations hold within
that precision in rank, that the rank of the combination with
coefficients $p_j$ attain $r$ up to that precision, and that finitely many tests $\Delta_{P_j,t}$
be at most that precision. Take rational $h>0$ with
$h\le t/2$ in every test. Use representatives
$z_{aj}(m,i)\in V_i(P_j+hB)$ of $\xi_{aj}$. Apply the
first operation to all the residuals
$\sum_j\epsilon^2(g_{bj,m})z_{aj}$, and replace all $z_{aj}$
by $z_{aj}(1-e)$. Now take the common map of the second
operation for the tuple $\big(\sum_j\epsilon^2(p_{j,m})
z_{aj}\big)_a$ of these modified representatives.

Put $b_j=T((z_{aj})_a)$. They belong to $V_i(P_j+hB)$.
By commutation and~\eqref{eq:trim15} the equations with
coefficients $\epsilon^2(g_{bj,m})$ now have residual ranks
tending to zero. The combination with coefficients
$\epsilon^2(p_{j,m})$ has rank at least
$r-o_{\mathcal D}(1)$ by the support hypothesis.
Apply the inverse of an automorphism in $\mathcal G$ agreeing
with $\epsilon^2$ on this finite coefficient set, possible
by composition. The transformed $b_j$ then use the original
coefficients. Each transformed $b_j$ lies in the span in
\eqref{eq:tinysec15} for some $g\in\mathcal G$, since
$\epsilon\omega$ also agrees with such an automorphism on
each finite set of generators. The uniform assertion of
Lemma~\ref{lem:testsec15} applies even though these
automorphisms may depend on both indices.

For a large set of $m$ there is therefore an $i$ meeting
all prescribed tests and rank inequalities. Choose one
such tuple in $F$ for each such $m$. Diagonalizing in $m$
over precisions and the countably many rational tests
gives the required $c_j$, by the first assertion of
Lemma~\ref{lem:testsec15}.
\end{proof}

\begin{proposition}\label{prop:strongonto15}
Let $a$ and a finite list $g_j$ in $\mathcal A$ be arbitrary
and $P_j$ rational polytopes. Put
\[
 Y_l=\sum_j g_j M(P_j+B/l),\qquad
 d_l=d_R(aV(B/l):Y_l).
\]
If along an unbounded sequence of positive integers $l$ one has
\[
                 d_l=o\big(v_{1/l}\big),
\]
then $a=\sum_jg_j c_j$ with $c_j\in\mathcal A(P_j)$.
In particular it suffices that $a M(B/l)\subseteq Y_l$
for all sufficiently large $l$.
\end{proposition}

\begin{proof}
\proofstep{Removing the rank deficit}
Fix $l$, put $L=v_{1/l}>0$ and take the generators
$\xi_1,\ldots,\xi_k$ of $V(B/l)$ in
Corollary~\ref{cor:fullsupport15}. The number $k$ may depend on $l$.
For any $\tau>0$, Lemma~\ref{lem:adddim} and~\eqref{eq:cyclicinc}
give $h_i,h_{bi}\in R$ with
\[
 \sum_i\rho(h_i)\le d_l+\tau,\qquad
 \xi'_i=\xi_i(1-h_i)-\sum_{b<i}\xi_b h_{bi},
 \qquad a\xi'_i\in Y_l .
\]
Indeed use the successive increments of $a\xi_i$ modulo $Y_l$
and the preceding images, allowing total error $\tau$.

The modified family has support at least
\[
              r_l=\max\{0,1-L^{-1}(d_l+\tau)\}.
\]
To verify this for arbitrary representatives $z'_i$ of $\xi'_i$,
write $z_i$ for the fixed representatives of the original
generators. At the coordinates, denoting coefficients by the
same letters, we have
\[
 z_i=z'_i+z_i h_i+\sum_{b<i}z_b h_{bi}+e_i
                \qquad\text{with }\lim_{\mathcal D}\nu_n(e_i)=0 .
\]
Here $n=\kappa_{i_0}$ at inner coordinate $i_0$.
If all $C_n z'_i$ lie in $wF$, triangular substitution puts
the right span of the $C_nz_i$ in the sum of $wF$ and the
right spans over $K$ of the $C_nz_i h_i,C_ne_i$.
Thus the final comparison in Lemma~\ref{lem:compdim},
with empty target and the generators for
$S=\omega(\mathcal S_{i_0}(B/l))$, gives
\[
 E_{nL}(S:\varnothing)
 \le n\rho(w)+o_{\mathcal D}(1)
     +L^{-1}\sum_i\rho(h_i)
     +\max(1,L^{-1})\sum_i\nu_n(e_i).
\]
Indeed the discarded ideal in~\eqref{eq:fingen15} contributes
the vanishing term, and each $C_nz_i h_i K$ is an image of
$h_iK$. The left side tends to one by~\eqref{eq:stable15}.
This proves the stated support bound. All coordinate limits here are for
fixed $l$.

\proofstep{Passing the denominator to degree zero}
Choose $\tau=L/l$, so $r_l\to1$ along the sequence.
Express each $a\xi'_i$ in $Y_l$ and apply
Lemma~\ref{lem:sampler15} with an extra column of coefficient
$-a$, selecting that column for the support test. This gives
\[
 b_{jl}\in\mathcal A(P_j+B/l),\qquad
 \beta_l\in\mathcal A(B/l),\qquad
 \sum_j g_j b_{jl}=a\beta_l,\qquad \rho(\beta_l)\ge r_l .
\]
Keep this equation homogeneous while taking the limit. For
each rational $t>0$ and $1/l<t$,
\[
 b_{jl}V(tB)\subseteq M(P_j+(t+1/l)B)\subseteq V(P_j+4tB),
\]
and the same holds for $\beta_l$ with $P_j$ replaced by $0$.
By~\eqref{eq:suptest15} all corresponding tests have limit
zero on the outer coordinates. Given a finite list of tests and
a positive tolerance, first choose $l$ large enough for these
inclusions and $1-r_l$ smaller than half the tolerance.
Representatives then meet those tests, the equation in rank,
and the rank-one requirement to that tolerance on a large set.
Diagonalizing over the countable tests and tolerances gives
by Lemma~\ref{lem:testsec15}
\[
 b_j\in\mathcal A(P_j),\qquad \beta\in\mathcal A(0),\qquad
 \sum_j g_j b_j=a\beta,\qquad \rho(\beta)=1 .
\]
The last equality makes $\beta$ a unit of $\mathcal A$.
For every polytope $P$, $\beta M(P)\subseteq M(P)$ has the
same finite rank as $M(P)$ since multiplication by $\beta$
is an $R$-linear isomorphism onto its image. That image is
saturated by Lemma~\ref{lem:sat15}, so equality holds.
Hence $\beta^{-1}\in\mathcal A(0)$ and $c_j=b_j\beta^{-1}$
give the desired equation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lifts15}]
For~\eqref{eq:ontoA}, Lemma~\ref{lem:sat15} gives exact equality
of the image and $M(D+B/l)$. Use Proposition~\ref{prop:strongonto15}
with $P_j=D-D_j$. In fact the same conclusion holds if the
quotient ranks in~\eqref{eq:ontoA} are merely
$o(v_{1/l})$ along a subsequence for $W_l=B/l$,
since for $a\in\mathcal A(D)$ the module $aV(B/l)$ lies in
$M(D+B/l)$ and its relative dimension is bounded by that
quotient rank.

For the second lifting property, apply
Lemma~\ref{lem:sampler15} to the given single solution,
with the specified linear combination as $\sum_jp_jc_j$. Call
the elements $\sum_jp_jc_j$ obtained from solutions
$c_j\in\mathcal A(P_j)$ attainable values. We obtain an
attainable value $x$ of positive rank. The set of attainable
values is stable under addition and under left and right
multiplication by $K^{\mathcal U}$, by rationality and the
degree-zero inclusion. For any attainable value $y$ choose an idempotent
$e$ generating $y\mathcal A$. By Lemma~\ref{lem:constantchoice}
choose $c\in K^{\mathcal U}$ with
\[
          \rho((1-e)cx)=\min(1-\rho(y),\rho(x)).
\]
Choose a generator of $y\mathcal A+cx\mathcal A$ in the
right constant span of $y,cx$ by the same lemma. It is an
attainable value and its rank is $\min(1,\rho(y)+\rho(x))$ by projection
along $e\mathcal A$. Finitely many repetitions give rank one
and hence a unit.
\end{proof}

\paragraph{A simultaneous form of the second lift.}
For a finite list $\xi_j\in M(P_j)$ one can choose a single
list $c_j\in\mathcal A(P_j)$ preserving every rational linear
relation and taking every nonzero rational linear combination
of the $\xi_j$ to a unit. Indeed take a finite basis of the
space of rational relations. For any finite list of combinations
required to be units, choose one solution of the basis equations
for each individual requirement by the second lift.
Combine the solutions successively. If $b$ meets the earlier
requirements and $b'$ the next, use $b+t b'$ with $t\in k$.
For any earlier combination the rank at $t=0$ is one. For
the new one use $b'+t^{-1}b$ and the same assertion at zero
in the reciprocal parameter. The one-coordinate proof of
Proposition~\ref{prop:fullblocks} applies to the right ideals
generated by these linear pencils in $\mathcal A$: use the
dimension of Lemma~\ref{lem:adddim} on right modules over
$\mathcal A$ and interpolate at central scalars. The proof
allows the comparison point zero for polynomial pencils.
Thus outside countably many nonzero scalars all these ranks
are one. The pieces are $k$-linear, so the new tuple is allowed.

Finally there are only countably many rational combinations.
For each finite list the exact solution satisfies every
membership test~\eqref{eq:suptest15} with limiting value zero,
since $\mathcal A(P_j)V(tB)\subseteq V(P_j+4tB)$.
Diagonalize on the outer index over these tests, the basis
equations and the rank-one requirements as in
Proposition~\ref{prop:strongonto15}. The resulting tuple
belongs to the specified pieces and meets all requirements.
In particular all the unit values in this assertion are
obtained before any scalar specialization of Laurent variables.

\subsection{Exactness and the rank count in the model}\label{sec:c06-exact}

\sectionopening{In this subsection, we give conditions on the finite
sets under which the model of Subsection~\ref{sec:c06-module} also
satisfies the rank count~\eqref{eq:polycount} and the
exactness~\eqref{eq:polyexact} used in \S\ref{sec:laurent}
(Corollary~\ref{cor:polytopes15}).}

\begin{corollary}\label{cor:polytopes15}
In addition to the hypotheses of Theorem~\ref{thm:lifts15},
assume for every rational polytope $P$ that
$v(P)=N_0([P]^d)/d!\ge0$, and that for each fixed $L>0$
\begin{align}
 L\lim_{\mathcal U}E_{\kappa_i L}(\mathcal S_i(P):\varnothing)
             &\le v(P),\label{eq:polyup15}\\
 \lim_{\mathcal U}E_{\kappa_i L}(\mathcal S_i(P):\varnothing)
             &=1 \quad\text{if }L<v(P).
                    \label{eq:polylow15}
\end{align}
Use a common numerical functional with the linearity and
empty-intersection relations of \S\ref{sec:nullity}.
Then \eqref{eq:polycount} and \eqref{eq:polyexact} both
hold for this model.
\end{corollary}

\begin{proof}
For each $P$ the two estimates are equivalent to the single identity
\[
 h_P(L):=L\lim_{\mathcal U}E_{\kappa_i L}(\mathcal S_i(P):\varnothing)
          =\min(L,v(P))\qquad(L>0).
\]
Indeed $h_P$ is nondecreasing since multiplying~\eqref{eq:excess15}
by $L$ at scale $\kappa_i L$ gives an infimum of affine functions
of $L$ with nonnegative slopes. The upper bound follows from
$E_{\kappa_i L}\le1$ and~\eqref{eq:polyup15}. For $0<L<v(P)$
we have $h_P(L)=L$ by~\eqref{eq:polylow15}, so monotonicity gives
$h_P(L)\ge v(P)$ for $L\ge v(P)>0$ by approach from below.
For $v(P)=0$ use nonnegativity. The converse follows by division by $L$.
Hence for $S_i=\omega(\mathcal S_i(P))$ the supremum
$D(S:\varnothing)$ equals $v(P)$, since $\omega$ preserves the excess.
Thus $\rank V(P)=v(P)$ and
$\rank M(P)=v(P)$ by the squeeze between $V(P)$ and
$V(P+B/l)$ and polynomial continuity. In fact $V(P)=M(P)$
by saturation.

For convex $U=P\cup Q$ the pointwise spans in $V_i(U)$
are the sums of the corresponding spans for $P,Q$.
Thus $M(U)=M(P)+M(Q)$. Put $I=P\cap Q$. The support
identities of \S\ref{sec:laurent} give
\[
  [U]=[P]+[Q]-[I],\qquad
                    ([P]-[I])([Q]-[I])=0 ,
\]
the latter since the two differences have disjoint nonzero
loci. Expanding the $d$-th power about $[I]$ gives
$v(U)+v(I)=v(P)+v(Q)$. Thus $M(I)\subseteq M(P)\cap M(Q)$
has zero relative deficit and is saturated, proving equality.

The algebra intersection follows on applying the module
intersection to all translates by a common summand. For an
element $a\in\mathcal A(U)$ use
\[
        aM(B/l)\subseteq M(P+B/l)+M(Q+B/l)
\]
and Proposition~\ref{prop:strongonto15} with both
coefficients one. This proves the algebra union equality.
\end{proof}

For comparison, use the counters of \cite[Definition~51.524]{LiuGrand}
in the operator setting there, with tail $E_L(\,\cdot\,:\varnothing)$.
Suppose one base $(B_i,\lambda_i)$ reads the trivial family with
multiplicity zero and every family $x(G_i\cap P)$ with multiplicity
$w v(P)$ for a fixed $w>0$. Then, by \cite[Lemma~51.525]{LiuGrand},
$\kappa_i=\lceil w\lambda_i\rceil$
tends to infinity along $\mathcal U$ and gives exactly the identity
for $h_P$ above. A single base suffices by the bases axiom once these
multiplicities hold, since the finite-dimensional rational weight space
is countable and each rational polytope has finitely many vertices.

Applying \cite[Definition~51.479]{LiuGrand} gives fillings $W(P)$
of multiplicity $w v(P)$ when the volume functional there is $w v$
and the same counter is used. Here is a sufficient comparison
with the actual grids. Put $T_i(P)=W_i(P)B_i$. If
$E_1(\mathcal S_i(P):T_i(P))$ and its reverse tend to zero along
$\mathcal U$ for each $P$, the same counting identity holds for the grids.
Indeed for finite $S,T$ one has
\[
 E_1(S:T)=\inf\{\rho(y):y\in F,\ S\subseteq\langle T\rangle+yF\}.
\]
The inequality $\le$ follows from~\eqref{eq:excess15}. Conversely,
fix $z\in F$, list $S=\{s_1,\ldots,s_m\}$ and put $Y=\langle T\rangle+zF$.
By Lemma~\ref{lem:adddim} and~\eqref{eq:cyclicinc}, for each $\eta>0$
choose $a_j\in K$ with
\[
 s_j(1-a_j)\in Y+\sum_{k<j}s_kK,\qquad
 \sum_j\rho(a_j)\le d_K(\langle S\rangle:Y)+\eta .
\]
The ideal $zF+\sum_j s_ja_jF=yF$ has rank at most
$\rho(z)+\sum_j\rho(a_j)$. Induction gives $S\subseteq\langle T\rangle+yF$.
Taking infima proves equality. Adding such a $yF$ to any exceptional
ideal for $T$ therefore gives, for every $L>0$,
\[
 E_L(S:\varnothing)\le E_L(T:\varnothing)+E_1(S:T),
\]
since the image of $\langle S\rangle$ modulo the enlarged ideal lies in
that of $\langle T\rangle$. Apply this in both directions at $L\kappa_i$.

For the upper bound in~\eqref{eq:growth40} only the forward comparison
at $P=jB$ is needed, provided the arrays for $T_i(jB)$ satisfy
\eqref{eq:rich40} and~\eqref{eq:growth40} with tolerance $\xi/2$
and the same prescribed $\mathcal Z$. In the notation of that hypothesis,
$\epsilon(S)\omega(V_*)\subseteq
\langle\epsilon(T)\omega(V_*)\rangle+\epsilon(y)F$
since $\epsilon K\subseteq K$ commutes with $\omega F$.
As $\rho(\epsilon(y))=\rho(y)$, the defect is at most $E_1(S:T)$
independently of the array and $\mu$. Taking this defect below $\xi/2$
transfers the estimate with the very same array.

The inequalities on all polytopes carry substantially more
information than the growth function~\eqref{eq:stable15} on $tB$.
Bounds uniform as
$L$ approaches $v(P)$ are unnecessary. The construction of
a single system satisfying the stated inequalities with the
required numerical functional is a separate problem.

\section{Tensor products of the finite sets}\label{sec:finite16}

\sectionopening{In this section, we construct finite sets with the
estimates required in Section~\ref{sec:lifts}. We first prove a lower
bound for the excess of a tensor product with no loss of scale
(Theorem~\ref{thm:product16}, Subsection~\ref{sec:c07-concave}).
We then adjoin independent central monomials to a tower of rings
(Subsection~\ref{sec:c07-monomials}). Finally, from hypotheses on
families of coefficients (Subsection~\ref{sec:cover16}) we assemble
one common sequence of finite sets (Theorem~\ref{thm:cover16},
Subsection~\ref{sec:c07-sequence}). Theorem~\ref{thm:product16} is
used again for products of polytope systems in
Section~\ref{sec:productpv}.}

The argument separates a finite inequality from the construction
of the sets. At the finite level there is no loss of scale, which
is important when the two factors have very different dimensions
or their excesses are close to one. Tensor products in this section
are products in independent copies of a ring. They are distinct from
the tensor powers of local automorphic parameters in
\S\ref{sec:transfer}.

\subsection{A concave function of the scale}\label{sec:c07-concave}

\sectionopening{In this subsection, we introduce the concave
function $H_X^{T,U}$ of the scale and prove the product
inequality~\eqref{eq:mesh16} and its consequence~\eqref{eq:product16}
(Theorem~\ref{thm:product16}). They are used in
Subsection~\ref{sec:c07-monomials} and in the proof of
Theorem~\ref{thm:amalgampv}.}

Use a tower of unital regular rings $K\subseteq F\subseteq G$ with
compatible ranks as in \S\ref{sec:lifts}. For $T\subseteq U$ in the
tower and a finitely generated right $T$-submodule $X\subseteq U$
put
\[
 H_X^{T,U}(u)=\inf_{I\subseteq U}
      \big(u\dim_U I+d_T(X:I)\big),\qquad u\ge0,
\]
where $I$ ranges over the right ideals of $U$. For a finite set
$A\subseteq U$ we use the same notation with $X=\langle A\rangle_T$.
Write $E^{T,U}_u(A:D)$ for \eqref{eq:excess15} with these rings
and omit an empty second argument. For $u>0$,
\[
                     H_A^{T,U}(u)=u E^{T,U}_u(A).
\]
Indeed a finite list in $X\cap I$ accounts for all but an
arbitrarily small part of its $T$-dimension by
Lemma~\ref{lem:adddim}. It generates a principal $U$-ideal in $I$.
The same proof works in the relative formula by selecting a finite
list in $X\cap(\langle D\rangle_T+I)$ and using the $I$-components.
Thus all the infima allow arbitrary ideals.

The function $H=H_X^{T,U}$ is concave, $H(0)=0$, and
\[
 0\le H(v)-H(u)\le v-u\qquad(0\le u\le v).
\]
These assertions follow by taking the infimum of the displayed affine
functions $u\mapsto u\dim_U I+d_T(X:I)$, whose slopes $\dim_U I$ lie
in $[0,1]$, and using the competitor $I=U$ at zero.

For the rest of this subsection impose the assumptions on
$K\subseteq F$ and its two copies in \S\ref{sec:lifts}, and
extend the copies to unital rank-preserving embeddings
$\epsilon,\omega$ of $G$ with commuting images. Suppose each
embedding on $G$ agrees on any finite set with a rank-preserving
automorphism carrying $F$ and $K$ onto themselves. For $V\subset G$, $A\subset F$
finite, write
\[
 V\otimes A=\epsilon(V)\omega(A),\qquad
 B_*=\langle\epsilon(V)\rangle_F,\qquad
 X=\langle\omega(A)\rangle_K.
\]
Automorphisms preserving the coefficient ring preserve the
dimensions by \eqref{eq:cyclicinc}. Thus $B_*$ and $X$ have the
functions $H_V^{F,G}$ and $H_A^{K,F}$, respectively.

\begin{lemma}\label{lem:split16}
For every idempotent $p\in\omega(F)$ and $L\ge0$,
\[
            H_{pB_*}^{F,G}(L)=\rho(p) H_{B_*}^{F,G}(L).
\]
\end{lemma}
\begin{proof}
Fix $L$ and write $f(p)$ for the left side. For orthogonal
idempotents $p,q$ in the indicated ring, $(p+q)B_*=pB_*\oplus qB_*$
because both projections commute with the generators and the
coefficients are in $F$. Adding competing ideals gives
$f(p+q)\le f(p)+f(q)$. Conversely let $Y$ be a right ideal of $G$.
Projection by $p$ gives a surjection from the image of $(p+q)B_*$
modulo $Y$ to the image of $pB_*$ modulo $pY$, with kernel containing
the image of $qB_*$ modulo $Y\cap\ker p$. Hence
\[
 d_F((p+q)B_*:Y)\ge d_F(pB_*:pY)+d_F(qB_*:Y\cap\ker p).
\]
The $G$-dimensions of the two new ideals add to $\dim_G Y$.
Taking infima proves additivity.

If $\rho(p)=\rho(q)$, Lemma~\ref{lem:constantchoice} in a copy
of $F$ gives $a\in q\omega(F)p$ of rank $\rho(p)$. Choose a
generalized inverse $b\in p\omega(F)q$ by compressing one on
both sides. Then $ba=p$ and $ab=q$, since the complementary
idempotents have rank zero. Left multiplication by $a$ maps
$pB_*$ onto $qB_*$ with inverse multiplication by $b$. Applying
these maps also to competing ideals proves equality of the two
values of $f$. All partitions of $1$ into prescribed nonnegative
ranks exist in $\omega(K)$ by \S\ref{sec:lifts}. Thus $f$ is a
nonnegative additive function of rank on $[0,1]$. Its values on
rationals and monotonicity give the formula.
\end{proof}

\begin{theorem}\label{thm:product16}
With the above assumptions write
\[
 H(u)=H_A^{K,F}(u),\qquad
 \Phi(u)=uH_V^{F,G}(t/u)\quad(u>0),\qquad \Phi(0)=0
\]
for fixed $t>0$. For every finite mesh $0=u_0<u_1<\cdots<u_n$,
\begin{equation}\label{eq:mesh16}
 H_{V\otimes A}^{K,G}(t)\ \ge\
 \sum_{j=1}^n
 \frac{(H(u_j)-H(u_{j-1}))(\Phi(u_j)-\Phi(u_{j-1}))}{u_j-u_{j-1}} .
\end{equation}
In particular, for arbitrary $L,L'>0$,
\begin{equation}\label{eq:product16}
 E^{K,G}_{LL'}(V\otimes A)\ge
               E^{F,G}_{L}(V)\, E^{K,F}_{L'}(A).
\end{equation}
\end{theorem}

\begin{proof}
\proofstep{Nested ideals}
By the ideal formula,
\[
 \Phi(u)=\inf_Y\big(t\dim_G Y+u\,d_F(B_*:Y)\big)
\]
even at zero, so $\Phi$ is concave and nondecreasing with slopes
at most $\dim_F B_*$. We first produce nested ideals at the
interior mesh points. For a right ideal $R\subseteq F$ set
\[
 D_u(R)=u\dim_F R+d_K(X:R).
\]
For $u\le v$ we have
\begin{equation}\label{eq:nested16}
 D_u(P+R)+D_v(P\cap R)\le D_u(P)+D_v(R).
\end{equation}
Indeed the dimension terms with coefficients $u,v$ save
$(v-u)\dim_F(R/(P\cap R))$. For the other terms use
$(X\cap P)+(X\cap R)\subseteq X\cap(P+R)$ and dimension
additivity.

Initially let $n\ge2$. Fix $\eta>0$. For $1\le j<n$ choose a principal ideal $P_j$
with $D_{u_j}(P_j)\le H(u_j)+\eta$, generated by an idempotent
in $\omega(F)$. To do this take a competitor for $A$ first,
then apply an automorphism agreeing with $\omega$ on that
idempotent and $A$. Put $R_n=0$ and $R_j=P_j+R_{j+1}$ downwards.
We can take $R_j=p_jF$ with $p_j\in\omega(F)$ idempotent and
$p_j p_{j+1}=p_{j+1}p_j=p_{j+1}$. Use the orthogonal adjoining
construction in $\omega(F)$ and extend the finitely generated
ideals to $F$. By \eqref{eq:nested16}, applied at successive
points and using $D_{u_{j+1}}(P_j\cap R_{j+1})\ge H(u_{j+1})$,
\[
 0\le s_j=D_{u_j}(R_j)-H(u_j)\le(n-j)\eta\quad(1\le j<n).
\]
The induction starts with $R_{n-1}=P_{n-1}$.

\proofstep{A column estimate}
Put $q_j=p_j-p_{j+1}$ for $j<n$. For $1\le j\le n$ form
\[
 Z_j=\sum_{v\in\epsilon(V)}v(X\cap R_j),\qquad
 C_j=\sum_{v\in\epsilon(V)}vR_j=p_j B_* .
\]
The $Z_j$ are right $K$-modules of finite dimension and the $C_j$
are right $F$-modules. For every right ideal $Y\subseteq G$,
\begin{equation}\label{eq:columns16}
 d_K(Z_j:Y+Z_{j+1})\ \ge\
      u_j d_F(C_j:Y+C_{j+1})-|V|s_j\qquad (j<n).
\end{equation}
To see this, append the summands indexed by $v$ in the same
order to the two denominators. At each step the $K$-denominator
is contained in the $F$-denominator. Let $I\subseteq R_j$ be
the preimage of the current $F$-denominator under $r\mapsto vr$.
It is a right ideal of $F$. The $F$-increment is
$\dim_F R_j-\dim_F I$. The $K$-increment is at least
\[
 \begin{split}
 d_K(X\cap R_j:I)
    &=d_K(X:I)-d_K(X:R_j)\\
    &\ge u_j(\dim_F R_j-\dim_F I)-s_j ,
 \end{split}
\]
where the last line is $D_{u_j}(I)\ge H(u_j)$. Summation
proves \eqref{eq:columns16}.

\proofstep{Summation}
Let $Y_j=Y\cap p_jG$. Since $C_{j+1}\subseteq p_{j+1}G$,
projection by $q_j$ maps the image of $C_j$ modulo $Y+C_{j+1}$
onto the image of $q_jB_*$ modulo $q_jY_j$. Indeed if $c=y+c'\in C_j$ with $y\in Y$ and
$c'\in C_{j+1}$, then $y=c-c'\in Y_j$ and $q_j c=q_j y$.
The kernel of $q_j$ on $Y_j$ is $Y_{j+1}$, so
$\dim_G q_jY_j=\dim_G Y_j-\dim_G Y_{j+1}$.
It follows from Lemma~\ref{lem:split16} that
\[
 u_j d_F(C_j:Y+C_{j+1})
   +t(\dim_G Y_j-\dim_G Y_{j+1})\ge \rho(q_j)\Phi(u_j).
\]
Sum this and \eqref{eq:columns16} over $1\le j<n$. Use $Z_n=0$,
$Z_1\subseteq\langle V\otimes A\rangle_K$ and $\dim_G Y_1\le\dim_G Y$.
Taking the infimum over $Y$ gives
\[
 H_{V\otimes A}^{K,G}(t)
 \ \ge\ \sum_{j=1}^{n-1}\rho(p_j)\Delta\Phi_j
                     -|V|\sum_{j=1}^{n-1}s_j ,
 \qquad \Delta\Phi_j=\Phi(u_j)-\Phi(u_{j-1}),
\]
by summation by parts, since $p_n=0$.

\proofstep{Refinement of the mesh}
Write $h_j=(H(u_j)-H(u_{j-1}))/(u_j-u_{j-1})$ and set $h_{n+1}=0$.
Testing $R_j$ at $u_{j+1}$ gives
$\rho(p_j)\ge h_{j+1}-s_j/(u_{j+1}-u_j)$ for $j<n$.
Let $\eta$ decrease to zero with this mesh fixed. We obtain the
lower bound $\sum_{j=1}^n h_{j+1}\Delta\Phi_j$. As
$1\ge h_1\ge\cdots\ge h_n\ge0$, it differs from the right side of
\eqref{eq:mesh16} by at most
\[
 \sum_{j=1}^n(h_j-h_{j+1})\Delta\Phi_j
    \le (\dim_F B_*)\,\max_j(u_j-u_{j-1}).
\]
Refinement can only increase the right side of \eqref{eq:mesh16}.
In fact splitting an interval into lengths $a,b$ with successive
slopes $h',h''$ and $f',f''$ of $H$ and $\Phi$ increases the sum by
\[
            \frac{ab}{a+b}(h'-h'')(f'-f'')\ge0.
\]
Taking refinements of arbitrarily small maximum length proves
\eqref{eq:mesh16} on the original mesh. Finally take a single
interval of length $L'$ and $t=LL'$, and divide by $t$.
\end{proof}

In particular one may apply \eqref{eq:product16} at each stage
of a family with arbitrary positive scales, varying cardinalities
and even varying rings. The error involving $|V|$ was removed at
a fixed finite stage. No bound on its growth enters the conclusion.

\subsection{Adjoining independent central monomials}\label{sec:c07-monomials}

\sectionopening{In this subsection, we construct from one pair
$K\subseteq F$ as in Section~\ref{sec:lifts} a tower
$K_1\subseteq F_1\subseteq G$ satisfying the hypotheses of
Theorem~\ref{thm:product16} (Lemma~\ref{lem:c07-tower}), together
with central monomials $x(\alpha)$, and we compute the excess of
products with these monomials (Lemma~\ref{lem:free16},
Corollaries~\ref{cor:exact16} and~\ref{cor:c07-varied}). A
preliminary enlargement (Lemma~\ref{lem:change16}) avoids any
countable interpolation assumption on the original rings. The
results are used in Subsection~\ref{sec:c07-sequence}.}

\begin{lemma}\label{lem:change16}
For finite $A,D\subset F$ and $L>0$, taking a common metric
ultrapower of $K$ and $F$ leaves $E^{K,F}_L(A:D)$ unchanged on
diagonal sets. The same holds if just $F$ is replaced by its
metric ultrapower with $K$ kept diagonal.
\end{lemma}
\begin{proof}
Denote the new rings by $K',F'$. An upper bound for $E$ is
given by data consisting of $y\in F$ and, for an enumeration
$a_1,\ldots,a_r$ of $A$, elements $c_j\in K$ with
\[
 a_j(1-c_j)\in
 \langle D\cup\{a_1,\ldots,a_{j-1}\}\rangle_K+yF.
\]
The value of such data is $\rho(y)+L^{-1}\sum_j\rho(c_j)$. By
\eqref{eq:cyclicinc} and Lemma~\ref{lem:adddim} the infimum of
these values is $E$. Such data pass to the new rings.
Conversely take such data there, writing out the finitely many
relations with coefficients, and choose representatives. Given
$\eta>0$, choose one coordinate where the value is within
$\eta$ of its limit and the sum of the ranks of the residuals
of the relations is less than $\eta$. This is possible also for
diagonal $K$ because then the relevant coefficients are constant.
Enlarge the coordinate ideal generated by $y$ by all residuals.
The new ideal is principal with rank at most the coordinate
rank of $y$ plus $\eta$. This gives such data in the original
rings whose value is larger by at most $2\eta$, and proves equality.
\end{proof}

Fix two nonprincipal ultrafilters $\mathcal W,\mathcal V$ on the
positive integers and set
\[
 K_1=K^{\mathcal W},\qquad
 F_1=F^{\mathcal W},\qquad G=F_1^{\mathcal V}.
\]
We use $K_1$ and $F_1$ diagonally in $G$.

\begin{lemma}\label{lem:c07-tower}
The pair $K_1\subseteq G$ satisfies the ring and copy assumptions of
\S\ref{sec:lifts}, and the tower $K_1\subseteq F_1\subseteq G$
satisfies the hypotheses of Theorem~\ref{thm:product16}.
\end{lemma}

\begin{proof}
The ring $K_1$ is
complete. In fact a Cauchy sequence has a subsequence $a_j$
with $\rho(a_j-a_k)\le 2^{-j}$ for $k>j$. At the $n$-th
coordinate take the representative of $a_k$ for the largest
$k\le n$ for which all comparisons up to $k$ hold there with
$2^{1-j}$ in place of $2^{-j}$. Then $k$ tends to infinity on
the ultrafilter, giving the required limit.

The embeddings act coordinatewise. So do arbitrary sequences of
elements of $\mathcal G$ at the first enlargement, and we use
the resulting group diagonally at the second. They preserve ranks,
and \eqref{eq:copies15} passes to the limits. Each copy on $F_1$
agrees on every countable set with such an automorphism and also
with conjugation by one $K_1$-unit. In coordinate $n$ impose the
original finite agreement on the first $n$ representatives, taking
the inverses of the chosen units coordinatewise. Consequently
finite agreement holds on $G$ with the indicated diagonal group and
units, since a finite set there uses only countably many elements
of $F_1$. The action on the first copy alone also passes to both
enlargements by applying the original lifting property in each
coordinate. This verifies the ring and copy assumptions of \S\ref{sec:lifts}
for $K_1\subseteq G$ and of Theorem~\ref{thm:product16} for
$K_1\subseteq F_1\subseteq G$.
\end{proof}

For the finite-dimensional rational space $E$ fix a basis and
distinct positive primes $p_1,\ldots,p_e$, $e=\dim_\Q E$. For
$\alpha=(\alpha_1,\dots,\alpha_e)$ let $x(\alpha)\in G$ have
representatives in the second enlargement
\[
 x_n(\alpha)=\prod_{i=1}^e p_i^{n!\alpha_i}
\]
whenever all exponents are integral, with value $1$ at the
remaining finitely many indices. This gives an additive-to-multiplicative
homomorphism into central units, fixed by both copies and by the
diagonal group.

\begin{lemma}\label{lem:free16}
Let $S\subset E$ be finite of size $s>0$. For $y\in G$,
\[
 \dim_{F_1}\left\{(z_\alpha)\in F_1^S:
        \sum_{\alpha\in S} x(\alpha) z_\alpha\in yG\right\}
                        \le s\rho(y).
\]
In particular for $u_\alpha\in F_1$ arbitrary,
\[
 d_{F_1}\left(\sum_{\alpha\in S} x(\alpha)u_\alpha F_1:yG\right)
       \ge \sum_{\alpha\in S}\rho(u_\alpha)-s\rho(y).
\]
\end{lemma}
\begin{proof}
The rational rows $(x_n(\alpha))_{\alpha\in S}$ on every infinite
set of indices span $\Q^S$. The positive reals
$\prod_i p_i^{\alpha_i}$ are distinct by clearing denominators and
unique factorization. In a nonzero dependence of the columns,
divide by the $n!$-th power of the largest base having nonzero
coefficient and let $n$ tend to infinity along the chosen set.
This leaves its nonzero coefficient alone.

Take a finite list of vectors in the displayed preimage and
represent each relation in $G$ by coordinates in $F_1$ with a
common representative $y_n$ of $y$. For $\eta>0$ there is a
large set where $\rho(y_n)\le\rho(y)+\eta$ and the sum of
the residual ranks for the list is less than $\eta$.
Choose $s$ indices there with invertible evaluation matrix over
$\Q$. The matrix is also an $F_1$-module isomorphism on
$F_1^S$, since $\Q$ is central. It maps the list into a product
of $s$ right ideals, one at each selected coordinate, generated
there by $y_n$ and the residuals. Its span therefore has
dimension at most $s(\rho(y)+2\eta)$. Let $\eta$ tend to zero
and take the supremum over finite lists. Restriction of the
map modulo $yG$ to $\bigoplus_\alpha u_\alpha F_1$ proves
the second assertion.
\end{proof}

\begin{corollary}\label{cor:exact16}
Let $A,D\subset F$ be finite and $L>0$. For a list $Q$ of
$s>0$ elements of $G$,
\begin{equation}\label{eq:upper16}
 E_{sL}^{K_1,G}(Q\otimes A:Q\otimes D)\le E_L^{K,F}(A:D).
\end{equation}
If $Q=\{x(\alpha)u_\alpha:\alpha\in S\}$ with $S$ as in
Lemma~\ref{lem:free16} and $u_\alpha\in F_1^\times$, then
\begin{equation}\label{eq:exact16}
              E_{sL}^{K_1,G}(Q\otimes A)=E_L^{K,F}(A).
\end{equation}
\end{corollary}

\begin{proof}
For the upper bound use one choice of the data in the proof of
Lemma~\ref{lem:change16} for $A:D$, copying its relations by
$\omega$ and left multiplying by each $\epsilon(q)$. Since
$\epsilon(q)$ commutes with $\omega(y)$, one ideal $\omega(y)G$
serves for the entire list. Each cyclic increment occurs at most
$s$ times, at scale $sL$, giving \eqref{eq:upper16}.
For the lower bound in \eqref{eq:exact16}, Lemma~\ref{lem:free16}
gives $E_s^{F_1,G}(Q)=1$. Apply \eqref{eq:product16} and
Lemma~\ref{lem:change16}.
\end{proof}

One can also allow a different finite set $A_\alpha\subset F$
at each grade.

\begin{corollary}\label{cor:c07-varied}
Let $S$ be as in Lemma~\ref{lem:free16}, $L>0$, and for
$\alpha\in S$ let $A_\alpha\subset F$ be finite and
$u_\alpha\in F_1$ a unit. Then
\begin{equation}\label{eq:varied16}
 E^{K_1,G}_{sL}\left(\bigcup_{\alpha\in S} x(\alpha)u_\alpha A_\alpha\right)
       \ge \frac1s\sum_{\alpha\in S} E^{K,F}_L(A_\alpha).
\end{equation}
\end{corollary}

\begin{proof}
Fix $y$ and in Lemma~\ref{lem:free16} take the preimage
$R\subset F_1^S$ with coefficients first multiplied by $u_\alpha$,
an automorphism of the coefficient module. Order $S$ and let
$I_j$ be the image in coordinate $j$ of the vectors of $R$
with all earlier coordinates zero. Then
$\sum_j\dim_{F_1} I_j=\dim_{F_1}R\le s\rho(y)$.
The same successive projections on
$R\cap\bigoplus_\alpha\langle A_\alpha\rangle_{K_1}$ land in
$I_j\cap\langle A_j\rangle_{K_1}$. By additivity, the dimension
of the image of the direct sum modulo $R$ is at least
$\sum_j d_{K_1}(\langle A_j\rangle_{K_1}:I_j)$.

Adding $sL\rho(y)$, dividing by $sL$ and taking the infimum
proves \eqref{eq:varied16} by Lemma~\ref{lem:change16}.
\end{proof}

Only the empty relative denominator is asserted in
\eqref{eq:varied16}.

\subsection{Hypotheses on families of coefficients}
\label{sec:cover16}

\sectionopening{In this subsection, we state hypotheses on the
original rings $K\subseteq F$ (simultaneous changes of copies,
counting and continuity) that suffice for \eqref{eq:stable15},
\eqref{eq:narrow15}, \eqref{eq:polyup15} and \eqref{eq:polylow15}
over the single pair $K_1\subseteq G$ of
Subsection~\ref{sec:c07-monomials}, and we prove the comparison
Lemma~\ref{lem:relative16}. The hypotheses separate the counting and
continuity properties from the choice of the sequence, which is made in
Subsection~\ref{sec:c07-sequence}. The argument is a version of the
graded construction of \textit{constantterm} \cite{CT}.}

\paragraph{Simultaneous changes of copies.}
A word in $0,1$ denotes a composition of $\epsilon,\omega$, with
the first letter acting on the outside. Write $z_w$ for its value
on $z$. Sets will have the same subscript convention. A list of
distinct words with no word an initial segment of another gives commuting
copies in distinct positions. Require the following compatibility
in $F$. For two such lists of the same length and arbitrary
finite sets of entries at their respective positions, one element
of $\mathcal G$ takes each specified entry in its first position to
the same entry in the corresponding second position. This allows
permutations, changes of parentheses and insertion of identity
factors in finite products. These operations are performed
simultaneously in both arguments of a relative excess. For
coefficients from $F$ with central factors $x(\alpha)$ in $G$,
the same operations preserve the excess in $G$, by extending the
automorphism diagonally. No permutation of the $x(\alpha)$ is
involved.

\paragraph{Counting assumptions.}
Let $\mathcal U_0$ be an ultrafilter on an index set $\mathcal I$.
A family $A$ assigns to $n\in\mathcal I$ a finite subset $A(n)$
of $F$. Use an ultrafilter $\mathfrak L$ on triples
$j=(n_j,P_j,k_j)$ with $n_j\in\mathcal I$, $P_j\subset F$ finite
and $k_j$ a positive integer. Its projection to $\mathcal I$
is $\mathcal U_0$ and $k_j$ tends to infinity. For $L>0$ put

\[
 \tau_L(A:C)=
 \lim_{j\to\mathfrak L}
 E^{K,F}_{k_jL}\big(A(n_j)\otimes P_j:C(n_j)\otimes P_j\big).
\]
Again omit an empty denominator. We require the following data.
\begin{enumerate}
\item For every nonempty rational polytope $D$ in $E_\R$, a
family $W_D$ satisfies
\[
              \tau_L(W_D)=\min(1,v(D)/L)\qquad(L>0),
\]
where $v(D)=N_0([D]^d)/d!\ge0$ as in
Corollary~\ref{cor:polytopes15}. Use the same $B$ as in
\S\ref{sec:lifts}, and suppose $v(B)>0$.
\item For $\alpha\in E$ take families of units $u_\alpha(n)$
with $u_0(n)=1$. Assign support $D+\sum_i\alpha_i$ to
a product of $W_D$ and the singletons $u_{\alpha_i}$ in
distinct copies as above. The list of units can be empty.
Assign to a finite union of such expressions the union of
the supports, and to the empty union the empty set. For
expressions $A,C$ of this kind require
\begin{equation}\label{eq:support16}
   \operatorname{supp} A\subseteq\operatorname{supp} C
       \quad\Longrightarrow\quad
             \tau_L(A\cup C)=\tau_L(C)\qquad(L>0).
\end{equation}
Support here belongs to a specified expression. No uniqueness
of descriptions of the underlying sets is required.
\end{enumerate}
We write $u_\alpha$ also for the singleton family.
The common ultrafilter $\mathfrak L$ is fixed before choosing
any outer finite sets in the proof.

\paragraph{Obtaining the counting assumptions from fillings.}
There is a way to count the grids without comparing their spans with
those of fillings at scale one. Work in the unit setting of
\cite[Definition~51.479]{LiuGrand} with its conditions on the operator
and constant rings. Write $T_L(M)$ for the tail of its counter at $L$.
Use the same $K,F,\mathcal U_0$ and the finite tail
$E^{K,F}_L(\,\cdot\,:\varnothing)$. Suppose the volume of every
rational $D$ in this weight space is $w v(D)$ for one $w>0$.
Use copies with the following compatibility. Distinct positions in
an expression give apart copies, and an apart product of two finite
sets can be carried to their tensor product by a rank-preserving
automorphism preserving $K$. Here apart means that the two sets occupy
disjoint supports. We show that the two counting assumptions follow.

Applying \cite[Definitions~51.479 and~51.524]{LiuGrand}, choose
$W_D$ filling the rational points of $D$, with
$T_L(W_D)=\min(1,w v(D)/L)$. Take $u_\alpha$ to be a monomial
representing $\alpha$, with $u_0=1$. Applying
\cite[Lemma~38.11]{LiuGrand} to these monomials, each singleton fills
its point and the product and union rules show that each nonempty
expression fills the rational points of its assigned support.
Indeed each product here translates a polytope by a rational vector,
and rational points commute with these translations and finite unions.
In particular the trivial family fills the origin and has multiplicity
zero since $d>0$. Support inclusion
therefore gives $T_L(A\cup C)\le T_L(C)$ by the stable hull comparison.
The reverse inequality follows by monotonicity on a common base.
An empty numerator changes nothing.

It remains to read these tails on a single ultrafilter, including
families used later in the continuity estimates. For each finite
collection $\mathcal D$ of families, adjoin the trivial family.
Applying \cite[Theorem~51.549]{LiuGrand} gives finite sets
$P_{\mathcal D}(n)\ni1$ representing a negligible system and
$\lambda_{\mathcal D}(n)>0$ such that for $M\in\mathcal D$ and $L>0$
\[
 \lim_{n\to\mathcal U_0}
 E^{K,F}_{\lambda_{\mathcal D}(n)L}
       (M(n)\otimes P_{\mathcal D}(n))=T_L(M).
\]
Indeed the theorem gives apart products, so the stated compatibility
preserves the excess. The trivial family forces
$\lambda_{\mathcal D}(n)\to\infty$: on a set where the scale is
bounded by $b\ge1$, the excess at $L=1$ is at least $1/b$
by the presence of $1$. Put $k_{\mathcal D}(n)=
\lceil w\lambda_{\mathcal D}(n)\rceil$. Replacing the scale by this
integer changes the limit to $T_{wL}(M)$, since at fixed $L$ the
new excess lies between the old one at $wL$ and that value times
$w\lambda_{\mathcal D}(n)/k_{\mathcal D}(n)$ by~\eqref{eq:excess15}.

Take an ultrafilter on the finite collections containing every set
$\{\mathcal D:\mathcal D\supseteq\mathcal D_0\}$, possible since
finite collections are directed by union. Take the inner limit in
$n$ along $\mathcal U_0$, then the outer limit in $\mathcal D$ along
this ultrafilter. Push the resulting product ultrafilter forward by
\[
 (\mathcal D,n)\longmapsto
       (n,P_{\mathcal D}(n),k_{\mathcal D}(n)).
\]
Its first projection is $\mathcal U_0$ and $k_j\to\infty$.
For each fixed $M$ the outer ultrafilter contains the collections
including $M$, so $\tau_L(M)=T_{wL}(M)$ for every $L>0$.
This gives both the required normalization and~\eqref{eq:support16}.
Moreover any property of $(n,P(n))$ holding almost everywhere for
each such negligible base holds along $\mathfrak L$, without a
uniform threshold in $\mathcal D$.

\paragraph{Continuity assumptions.}
For each $\delta>0$ take a class of finite subsets of $F$,
called $\delta$-small. Require invariance under $\mathcal G$,
closure under subsets, and that $A\otimes C$ be $\delta$-small
if both factors are $\delta/3$-small. Require the following
four properties.
\begin{enumerate}
\item $P_j$ is $\delta$-small for $\mathfrak L$-almost all $j$.
\item For $h=1/(m+1)$ and all sufficiently large $m$, the set
$W_{hB}(n)$ is $\delta$-small for $\mathcal U_0$-almost every $n$.
\item For every fixed finite $S\subset E$ and $\mathcal U_0$-almost
every $n_0$, the set
\[
          \{u_\alpha(n)\otimes u_{-\alpha}(n_0):\alpha\in S\}
\]
is $\delta$-small for $\mathcal U_0$-almost every $n$.
The condition is on the whole paired set.
\item For $D=2tB$ with rational $t>0$, $L>0$ and $\xi>0$
there is a $\delta>0$ such that every family $Z$ with
$Z(n)$ $\delta$-small for $\mathcal U_0$-almost every $n$ satisfies
\begin{equation}\label{eq:cont16}
 \tau_L\big((1\otimes W_D)\cup(Z\otimes W_D)\big)
                    \le\tau_L(W_D)+\xi .
\end{equation}
\end{enumerate}
Here and below \emph{almost every} means on a member of the
indicated ultrafilter, and $1$ in a product means the singleton
consisting of the identity.

\paragraph{Continuity at a fixed scale.}
In the preceding unit setting take a set to be $\delta$-small if it
is contained in a finite representative containing $1$ of a system
$Y$ over the constants with $\tau_H(Y,1)\le\delta$, in the height
notation of \cite[Definition~51.554]{LiuGrand}. This gives the first
and fourth continuity properties. Indeed, the bases in the construction
of $\mathfrak L$ represent negligible systems, so the first follows
by taking the height parameter equal to one.

For the fourth, write $\Lambda=wL$ and let $X$ be represented by
$W_D$. Since $v(D)>0$, its tail is one at a sufficiently small
positive scale, so $W_D$ is nonzero almost everywhere and $X$ lies
over the constants there. Apply the smallness clause of
\cite[Definition~51.554]{LiuGrand} at $X,\Lambda$ with error
$\Lambda\xi$. Enlarge $Z(n)$ on the large set in question to
representatives $R(n)\ni1$ of systems $Y(n)$ satisfying the resulting
bound on $\tau_H(Y(n),1)$, and use $\{1\}$ elsewhere.
Then $(1\otimes W_D)\cup(Z\otimes W_D)$ is contained almost
everywhere in $R\otimes W_D$. Applying
\cite[Lemma~51.546(2)--(5)]{LiuGrand}, the latter represents $YX$
and its scale-one multiplicity factor equals that of $W_D$, say
$s\in[0,1]$, since $1\in R(n)$ and the copies commute. Hence
\[
 \tau_L(R\otimes W_D)
 =s\,\frac{\mathrm{hull}_{\mathcal S}(YX,\Lambda)}{\Lambda}
 \le s\,\frac{\mathrm{hull}_{\mathcal S}(X,\Lambda)}{\Lambda}
       +s\xi\le\tau_L(W_D)+\xi .
\]
Monotonicity proves~\eqref{eq:cont16}. 
\paragraph{Heights of shrinking and expanding boxes.}
Identify $\theta_T$ with $\tau_H(\,\cdot\,,T)$ in the system
model of \S\ref{sec:tower122}. By \eqref{eq:two122}, products
of two representatives containing $1$ of height at most $\delta/3$
at parameter one represent a system of height at most $\delta$.
This proves the required product closure with the stated copy rules.
If a bounded system $X$ has dilates $\psi_hX$ represented by fillings
of $hB$ containing $1$, \eqref{eq:flow122} gives, for one $C$,
\[
 \theta_T(\psi_h X(n))=h\theta_{T/h}(X(n))\le hC
\]
almost everywhere for each fixed $h,T>0$ under consideration.
Here we applied \cite[Definition~51.553]{LiuGrand} at $T/h$.

There is also a proof requiring only dyadic scaling. Work in the situation
of \cite[Theorem~38.36]{LiuGrand}, with its representations and the same
fillings, heights and copies as above, and $0\in B$.
Choose digits $D$ for $B$ by \cite[Proposition~38.12]{LiuGrand}.
For every rational $h>0$, $hD+hB=2hB$. Set
$C_0=1+2A\sum_{u\in D}s(u)$ in the notation of
\cite[(659)]{LiuGrand}. For each nonzero digit $u$ take the pair
for $hu$ there, in independent positions. Their product has limiting
height at most $(C_0-1)h$ at each fixed $T$ by \cite[(619)]{LiuGrand}.
Restricting to the union of the pairs preserves rank since it contains
$1$, as in the proof of \cite[Theorem~38.36]{LiuGrand}. The splitting
inequality there bounds the height of this digit row by that of the
product. Thus its system $D_h(n)$ has $\theta_T(D_h(n))\le C_0h$
almost everywhere for each fixed $T$.

Take independent rows at scales $2^{-i}$ for $1\le i\le l(n)$.
For fixed $h$ choose $l(n)$ tending to infinity slowly enough that
$\theta_{2^i q}(D_h(n))\le C_0h$ for $1\le i,q\le l(n)$ with
$i,q$ integral. Indeed intersect the first $l^2$ requirements
with the $l$th member of a decreasing sequence of large sets with
empty intersection and take the largest successful $l$, or zero
if none succeeds. Such sets exist already by the divergent scales
for the trivial family above. For fixed $T$ take $q=\lceil T\rceil$.
Applying \cite[(633), (619)]{LiuGrand} and monotonicity, the product
of the rows with $i>j$ has height at most
\[
             2C_0h\sum_{i>j}2^{-i}=2C_0h\,2^{-j}
\]
almost everywhere. The first $j$ rows fill the digit sum by
\cite[Lemma~38.11]{LiuGrand}. For a residual exponent $2^{-j}hu$
with $u\in B$, (659) gives limiting pair height at most
$A2^{-j}h\sup_B s$. Applying \cite[Theorem~38.35 and
Proposition~38.12]{LiuGrand} now gives a filling $W_{hB}$.
The estimate at $j=0$ proves the second continuity property
for $h=1/(m+1)$ and gives $b_Q=2C_0(p+1)$ in
Theorem~\ref{thm:rows123} for $Q=(p+1)B$. The choice of $l(n)$
can depend on $h$. The constant $C_0$ does not.

\paragraph{Height of a paired row.}
Here are the precise compatibility conditions for the third property.
For each height suppose the defect of a relation is subadditive under
direct sums and composition and zero on constant relations. Use the
row convention in which a row containing $1$ represents a system
over the constants whose height at parameter one is the sum of
the defects of its relation space over the finite set of heights.
For operators $a_i$ the space $\{\sum_i a_i x_i=0\}$ is obtained
by composing the direct sum of their graphs with the constant
relation $\sum_i y_i=0$. Thus the row height is bounded by the
sum of all individual graph defects, even for overlapping supports.

Use the iterated ultrafilter in $n_0$ and then, inside, in $n$.
Both projections give $\mathcal U_0$. In the setting of
\cite[Definition~51.557(T)]{LiuGrand} there is a direct way to
compare the two indices. Take a nonzero test $\alpha$ and define
a family indexed by all tests $\psi$ on the pair space by
\[
 v_\psi(n_0,n)=
 \begin{cases}
  1&\psi=0,\\
  u_{-\alpha}(n_0)&\psi=-\alpha,\\
  u_\psi(n)&\text{otherwise}.
 \end{cases}
\]
Here $u$ denotes the tracked classes before choosing representatives.
Every $v_\psi$ tracks $\psi$ at every positive rational scale,
by projection and the fact that the scalar at zero is the identity.
Applying \cite[Lemma~51.563]{LiuGrand} to this family and using
\cite[Definition~51.555]{LiuGrand} at $\alpha,-\alpha$ gives
agreement of $u_\alpha(n)u_{-\alpha}(n_0)$ with $1$ at every
height. No linearity of the index choice in $\psi$ is required.
For weights mapping to the zero test use the identity.
If the selected copies agree with the tracked classes in matrix
size and agreement respects multiplication, this passes to the
paired operator, since the two individual agreements pull back
along the respective projections. Use here the matrix size convention that
agreement with the identity gives graph defect at tilt $T$ at most
$\epsilon+T\epsilon$ eventually for every $\epsilon>0$.
For $S$ finite and $H$ the set of heights take
$\epsilon=\delta/(2(1+|S|)(1+|H|))$ and intersect the finitely
many estimates at $T=1$. Adjoining $1$ contributes zero, so the whole
row has height at most $\delta$. Reading the iterated ultrafilter
gives precisely the third property. Only agreement for
the chosen representatives and the defect conventions above are
needed in addition to tracking for this estimate.

\begin{lemma}\label{lem:relative16}
Support inclusion in \eqref{eq:support16} implies
$\tau_L(A:C)=0$ for every $L>0$. For $D$ as in
\eqref{eq:cont16}, any $L>0$ and any $\eta>0$ there is
$\delta>0$ such that every $Z$ as there satisfies
\[
               \tau_L(Z\otimes W_D:1\otimes W_D)<\eta.
\]
\end{lemma}
\begin{proof}
For finite sets in a common pair of rings, write $E$ for
their excess. For $c,H>0$,
\begin{equation}\label{eq:relative16}
 E_H(A:C)+c E_{cH}(C)\le(1+c)E_{cH}(A\cup C).
\end{equation}
Use the same ideal on the left for both terms. The two
dimensions then add to the dimension for the union, since we
can adjoin $C$ first. Their common coefficient $1/H$ is at
most $(1+c)/(cH)$. Take the infimum on the right. We also have
\[
 E_H(A:D)\le E_H(A:C)+E_H(C:D).
\]
For this use the sum of the two competing ideals, whose rank is
at most the sum of their ranks. In the quotient by that ideal and
the span of $D$, adjoin $C$ and then $A$. This bounds the dimension
of the image of $A$ by the sum of the two competing dimensions.
Both inequalities pass to $\tau$.

For support inclusion take $H=k_j L$ in \eqref{eq:relative16}
with the products by $P_j$. The limiting relative excess is at
most $\tau_{cL}(C)$. The support of $C$ lies in a fixed rational
polytope $D'$ and \eqref{eq:support16} bounds this by
$\tau_{cL}(W_{D'})\le v(D')/(cL)$. Let $c$ tend to infinity.

For the second assertion use $\tau_{cL}(1\otimes W_D)
=\tau_{cL}(W_D)$ by simultaneous change of copies.
Choose $c$ so that $v(D)/(cL)<\eta/2$, then apply
\eqref{eq:cont16} at $cL$ with $\xi=\eta/(2+2c)$ and use
\eqref{eq:relative16}.
\end{proof}

\paragraph{A test using only large scales.}
For fixed families $A,C$ suppose
$H\tau_H(C)$ stays bounded as $H\to\infty$. Then
\[
 \tau_L(A:C)=0\quad(L>0)
 \quad\Longleftrightarrow\quad
 \liminf_{H\to\infty} H\big(\tau_H(A\cup C)-\tau_H(C)\big)=0 .
\]
Indeed the forward implication follows from the triangle
inequality through $C$ and monotonicity under inclusion, since
adjoining $C$ to the numerator of a relative excess against $C$
has no effect. Conversely, for every $H,L>0$, \eqref{eq:relative16}
with $c=H/L$ gives
\[
 \tau_L(A:C)\le \tau_H(C)
       +(1+H/L)\big(\tau_H(A\cup C)-\tau_H(C)\big).
\]
The difference is nonnegative, so a sequence realizing the
zero lower limit proves the claim. In particular one may replace
\eqref{eq:support16} by this lower-limit test for each inclusion.
To check the boundedness assumption without using
\eqref{eq:support16}, apply the test first with numerator $C$
and denominator $W_{D'}$ for a polytope containing its support.
The counting formula bounds the latter, so the relative excess
vanishes and $H\tau_H(C)\le v(D')$ for every $H$. This also
shows why convergence of the unscaled difference alone would
give insufficient control in the displayed inequality.

\subsection{Construction of a common sequence}\label{sec:c07-sequence}

\sectionopening{In this subsection, we construct, under the hypotheses
of Subsection~\ref{sec:cover16}, one sequence of finite sets in $G$
with all four estimates required in Section~\ref{sec:lifts}
(Theorem~\ref{thm:cover16}). The proof uses
Corollary~\ref{cor:exact16} for the count and
Lemma~\ref{lem:relative16} for the comparisons.}

\begin{theorem}\label{thm:cover16}
Under the ring, copy, counting and continuity hypotheses of
Subsection~\ref{sec:cover16} there is a sequence of grids $G_i$, finite sets $B_i$
in $G$ and positive integers $\kappa_i\to\infty$ such that
$\mathcal S_i(P)=x(G_i\cap P)B_i$ satisfies
\begin{equation}\label{eq:all16}
 \lim_{i\to\infty} E^{K_1,G}_{\kappa_i L}(\mathcal S_i(P))
                   =\min(1,v(P)/L)
\end{equation}
for every rational polytope $P$ and $L>0$. For every $v\in E$
there is $i_0$ with $v\in G_i$ for all $i\ge i_0$. For every
rational $t>0$,
\begin{equation}\label{eq:narrow16}
 \lim_{i\to\infty}\limsup_{l\to\infty}
 E^{K_1,G}_{\kappa_l}\big(\epsilon(B_i)\omega(\mathcal S_l(tB)):
                        \omega(\mathcal S_l(2tB))\big)=0 .
\end{equation}
Thus any nonprincipal ultrafilter on this sequence gives all
four estimates required in \S\ref{sec:lifts}.
\end{theorem}

\begin{proof}
\proofstep{Stages and grids}
Use stages $a=(m,r,J,j)$, where the first three parameters are
positive integers. A property holds for late stages if it holds
for all sufficiently large $m$, then all sufficiently large $r$,
then all sufficiently large $J$, and then for $\mathfrak L$-almost
every $j$. Thresholds may depend on all earlier choices.
Finitely many late properties hold together at late stages.

Use the fixed basis of $E$ to form
\[
 h=1/(m+1),\quad G_r=(r!)^{-1}\mathbb Z^e,\qquad
 H_J=(r!)^{-1}\{-J,\ldots,J\}^e,\qquad b_J=(2J+1)^e .
\]
The grid is $G_r$. Set $\kappa_a=k_j b_J$ and
\begin{equation}\label{eq:base16}
 B_a=\bigcup_{\beta\in H_J} x(\beta)
     \big((u_{-\beta}(n_j)\otimes W_{hB}(n_j))\otimes P_j\big),
 \qquad \mathcal S_a(P)=x(G_r\cap P)B_a .
\end{equation}
Use empty sets for the empty polytope, of volume zero.

For any finite $S\subset E$ and $D$, write
\[
 \mathcal T_j(S,D)=
  \bigcup_{\gamma\in S}x(\gamma)
      \big((u_{-\gamma}(n_j)\otimes W_D(n_j))\otimes P_j\big).
\]
For every $H>0$,
\begin{equation}\label{eq:box16}
 \lim_{j\to\mathfrak L} E^{K_1,G}_{k_jH}(\mathcal T_j(S,D))
              =\min(1,|S|v(D)/H).
\end{equation}
When $S$ is nonempty, regroup the three positions so that
$u_{-\gamma}$ is first and $W_D\otimes P_j$ second, for every
$\gamma$ together. Apply \eqref{eq:exact16} at scale $k_j H/|S|$
with $Q=\{x(\gamma)u_{-\gamma}(n_j):\gamma\in S\}$, then the
counting assumption. The empty case is immediate.

\proofstep{The count for one polytope}
Keep $h$ fixed. For all sufficiently fine grids,
\[
                    P\subseteq(G_r\cap P)+hB .
\]
Indeed rational convex combinations of the vertices are dense
in $P$. The translates of the interior of $hB$ by these points
cover $P$ and admit a finite subcover by compactness. Its centres
belong to every sufficiently fine grid. Fix such $r$ and choose
$a_0$ so that $G_r\cap P\subseteq H_{a_0}$. Take $J\ge a_0$.

At grade $\gamma$, before adjoining $P_j$, the coefficient of
$x(\gamma)$ in the union for $\mathcal S_a(P)$ is the family
\[
 A_\gamma(n)=
   \bigcup_{\substack{v\in G_r\cap P\\\gamma-v\in H_J}}
             u_{v-\gamma}(n)\otimes W_{hB}(n).
\]
All grades belong to $H_{J+a_0}$ and each support lies in
$P+hB-\gamma$. For $\gamma\in H_{J-a_0}$ every $v\in G_r\cap P$
occurs and this support contains $P-\gamma$. By
Lemma~\ref{lem:relative16} the limiting relative excess of the
inner standard sets $\mathcal T_j(H_{J-a_0},P)$ against the given
set, and that of the given set against the outer standard sets
$\mathcal T_j(H_{J+a_0},P+hB)$, both vanish at scale $k_j b_J L$.
Indeed apply the lemma at $b_J L$ at each grade, pass from
$K\subseteq F$ to $K_1\subseteq G$ by Lemma~\ref{lem:change16},
multiply by the central unit $x(\gamma)$ and sum over finitely
many grades. Enlarging the denominator at any step only decreases
its excess.

The triangle inequality and \eqref{eq:box16} therefore place
the inner limit of the left side of \eqref{eq:all16} between
\[
 \min\left(1,\frac{b_{J-a_0}v(P)}{b_J L}\right)
 \quad\text{and}\quad
 \min\left(1,\frac{b_{J+a_0}v(P+hB)}{b_J L}\right).
\]
Here $b_{J\pm a_0}/b_J\to1$ as $J\to\infty$.
Finally $v(P+hB)\to v(P)$ as $h$ decreases to zero by the
polynomial formula for the volume. This proves the asserted
convergence in the order of late stages.

In particular the count~\eqref{eq:all16} alone needs no continuity
assumptions. To obtain a sequence for this assertion alone, enumerate
all pairs $(P,L)$ with $P$ rational and $L>0$ rational, and enumerate
$E$. At step $i$ impose error less than $1/i$ on the first $i$ pairs,
membership in the grid for the first $i$ vectors, and $\kappa_a\ge i$.
These finitely many late conditions hold together. Monotonicity in $L$
and continuity of $\min(1,v(P)/L)$ extend convergence to every real
$L>0$. For~\eqref{eq:narrow16} we retain the stages and make the
selection below.

\proofstep{Fixing an outer set}
Fix $t>0$ rational, $D=2tB$ and $\eta>0$. Choose $\delta$ by
the second part of Lemma~\ref{lem:relative16} at $L=1$ and
tolerance $\eta/2$. We claim that for late outer stages $a'$,
the set $B_{a'}$ can be written as
\[
 B_{a'}=\bigcup_{\alpha\in S_0} x(\alpha)Z_\alpha,\qquad
 Z(n)=\bigcup_{\alpha\in S_0}u_\alpha(n)\otimes Z_\alpha
          \quad\text{is $\delta$-small for almost every $n$.}
\]
Here $S_0$ is the box of that outer stage and $Z_\alpha$ is the
coefficient in \eqref{eq:base16}, with $h',j'$ in place of $h,j$.
Indeed after a change of positions, $Z(n)$ is the product in
distinct copies of the paired set in the third continuity
assumption at $n_0=n_{j'}$, of $W_{h'B}(n_{j'})$, and of $P_{j'}$.
Use tolerance $\delta/3$ on the paired set and $\delta/9$ on
each of the other two. The first two assumptions apply for late
$m',j'$ and the paired-set assumption applies because the entire
outer box is fixed before $j'$ varies. This proves the claim.

\proofstep{Comparing with a fixed outer set}
Fix any $N=B_{a'}$ satisfying the claim. In the inner stage
take $h\le t$, a grid containing $S_0$ and sufficiently fine
for the preceding covering of $D$. Choose $c,b\ge0$ integral
with
\[
 S_0+(G_r\cap tB)\subseteq H_c,\qquad
                 G_r\cap D\subseteq H_b.
\]
Take $J\ge b$. We compare
\[
       \epsilon(N)\omega(\mathcal S_a(tB))\quad\text{against}\quad
                               \omega(\mathcal S_a(D))
\]
at scale $k_j b_J$. Write $A_\beta$ for the preceding family at
grade $\beta$ for $P=tB$. Its support lies in $D-\beta$ since
$tB+hB\subseteq 2tB$.

We describe the positions explicitly. In both arguments move
the three occupied positions $0,10,11$ to $001,01,1$.
A term of the first set at $\gamma=\alpha+\beta$ then belongs to
\[
        x(\gamma)\, z_{001}\,(A_\beta(n_j))_{01}\,(P_j)_1,
                  \qquad z\in Z_\alpha .
\]
We use subscript $1$ here for the copy $\omega$, as distinct
from a stage index. Every such $\gamma$ lies in $H_{J+c}$.
Before adjoining the last factor, compare the family
$(A_\beta)_1$ in $F$ with
\[
            (u_\alpha)_ {00}\,(u_{-\gamma})_{10}\,(W_D)_{11}.
\]
The latter has support $\alpha-\gamma+D=D-\beta$.
Lemma~\ref{lem:relative16}, with these positions followed by a
common product with $P_j$, makes the relative excess zero in the
$j$-limit. Multiplying both sets on the left by the fixed
$x(\gamma)z_{001}$ does not increase this excess.

Consequently, at zero limiting relative excess, we can replace the
first set by the larger comparison family
\[
 \mathcal C_j(Z)=
 \bigcup_{\gamma\in H_{J+c}}x(\gamma)\,
  (Z(n_j))_{00}(u_{-\gamma}(n_j))_{010}
                  (W_D(n_j))_{011}(P_j)_1 .
\]
All unions and sums in this comparison are finite with $a',h,r,J$
fixed.

For $\mathcal C_j(Z)$ against $\mathcal C_j(1)$ move positions
$010,00,011,1$ to $0,100,101,11$ together in these two sets.
We obtain exactly the two sets
\[
 Q_j\otimes\big((Z(n_j)\otimes W_D(n_j))\otimes P_j\big),
 \qquad
 Q_j\otimes\big((1\otimes W_D(n_j))\otimes P_j\big),
\]
where $Q_j=\{x(\gamma)u_{-\gamma}(n_j):\gamma\in H_{J+c}\}$.
At scale $k_j b_{J+c}$ the limiting relative excess is thus at most
$\eta/2$ by \eqref{eq:upper16} and the choice of $\delta$.
At scale $k_j b_J$ multiply this bound by $b_{J+c}/b_J$, since
$L E_L(A:C)$ is nondecreasing in $L$ by its defining formula.

Undo the second change of positions and compare $\mathcal C_j(1)$
in positions $00,010,011,1$ with the target in positions $01,1$. Its coefficients before $P_j$ have support $D-\gamma$.
For the grades of $H_{J-b}$ this is contained in the support at
$\gamma$ of the target, so the corresponding relative excess vanishes
in the limit as before. On the remaining grades discard the
denominator and apply \eqref{eq:box16}, by regrouping the positions.

The triangle inequality now bounds the limiting relative excess
for the original comparison by
\[
       \frac{b_{J+c}}{b_J}\frac{\eta}{2}
           +\frac{b_{J+c}-b_{J-b}}{b_J}\,v(D).
\]
This tends to $\eta/2$ as $J\to\infty$. Thus for every late
outer choice, the inner relative excess is less than $\eta$ at
late inner stages. Neither offset needs to be bounded as the
outer choice varies.

\proofstep{Selecting one sequence}
Enumerate the one-stage conditions for \eqref{eq:all16} at
rational $L>0$ and positive rational tolerances, together with grid
membership for each element of $E$ and integer lower bounds on
$\kappa_a$. These conditions are countable and each holds at late
stages. Separately enumerate the two-stage conditions for rational
$t,\eta>0$. At step $i$ impose the first $i$ one-stage conditions,
the requirements on the outer stage for the first $i$ two-stage
conditions, and the inner inequalities for every earlier chosen
stage $p<i$ for the first $p$ two-stage conditions. This is
possible by the finite intersection property. For any fixed
two-stage condition, every sufficiently late index $i$, taken as
outer stage, now satisfies the inner inequality at every inner
stage $l>i$. This gives \eqref{eq:narrow16}. For the one-stage
limits at arbitrary positive $L$ use monotonicity in the scale
and continuity of $\min(1,v(P)/L)$ between rational bounds.
Finally $v(tB)=t^d v(B)>0$, giving \eqref{eq:stable15}.
\end{proof}

\begin{corollary}[Uniformity on bounded sets]\label{cor:triangular25}
For any sequence satisfying~\eqref{eq:narrow16}, prescribe finite
positive numbers $R_i,\sigma_i,\lambda_i,\eta_i$ in advance.
There is a subsequence, relabelled by $i$, such that simultaneously
for every $l>i$, $L\ge\lambda_i$ and every subset $P\subseteq R_i B$,
\begin{equation}\label{eq:triangular25}
 E^{K_1,G}_{\kappa_l L}
 \big(\epsilon(B_i)\omega(\mathcal S_l(P)):
           \omega(\mathcal S_l(P+\sigma_i B))\big)\le\eta_i .
\end{equation}
Here $\mathcal S_l$ is defined by the same grid formula for
arbitrary bounded sets. If the initial sequence also satisfies
\eqref{eq:all16} and eventual grid membership, these persist.
\end{corollary}

\begin{proof}
For each $i$ choose rational $t_i>0$ with $2t_i\le\sigma_i$.
Partition $R_iB$ into $N_i$ cells each having difference set
in $t_iB$, by subdividing a bounding box into sufficiently
small boxes. For fixed $i$, \eqref{eq:narrow16} allows every
sufficiently large original outer index $p$ to satisfy
\[
 E^{K_1,G}_{\kappa_q}
 \big(\epsilon(B_p)\omega(\mathcal S_q(t_iB)):
              \omega(\mathcal S_q(2t_iB))\big)
   < \eta_i\min(1,\lambda_i)/N_i
\]
for all sufficiently large $q$ depending on $p,i$. Indeed first
require the inner upper limit to be strictly below the displayed
threshold. Select the $i$-th outer index with this property,
strictly beyond the preceding indices and all their inner
thresholds. This proves the comparison for every later selected
index. At scale $\kappa_l L$ the defect increases by at most
$\max(1,L^{-1})$ by the defining infimum, leaving at most
$\eta_i/N_i$.

Now fix any such $i,l,L,P$. In each cell meeting $P\cap G_l$
choose one point $v$ of that intersection. The grid points of
$P$ in the cell lie in $v+t_i B$, while
$v+2t_iB\subseteq P+\sigma_i B$ since $0\in B$ and
$2t_iB\subseteq\sigma_i B$. Translating the comparison by $x(v)$
is exact: $v\in G_l$, the grid is a group, and the central unit
is fixed by both embeddings. Enlarge each translated denominator
to the one in~\eqref{eq:triangular25} and sum the at most $N_i$
bounds using subadditivity in the numerator. If there are no
grid points the numerator is empty. The one-index assertions
pass to every subsequence.
\end{proof}

For example one may take $R_i=i$ and
$\sigma_i=\lambda_i=\eta_i=1/i$. The small enlargement and
the error are prescribed in the new index. This gives no rate
in the original index or in $\kappa_i$, and makes no comparison
with the order of the two indices reversed.

The construction reduces the four estimates to a counting formula
on the original coefficient families, stability under inclusion
of their supports, and continuity for small products. It leaves
their simultaneous realization with the required arithmetic
functional as a hypothesis. A separate use of additional hypotheses
on unbounded degrees elsewhere in an intersection argument would
not follow from this theorem.

\section{Products of polytope systems}\label{sec:productpv}

\sectionopening{In this section, we show that admissibility of
polytope systems passes to products and that ranks multiply. After
elementary properties of the excess
(Subsection~\ref{sec:c07-elem}), we construct a common ambient ring
for two systems on site models
(Subsections~\ref{sec:c07-ambient} and~\ref{sec:c07-amalgam}) and
define the product system (Subsection~\ref{sec:c07-productsystem}).
The product is admissible (Theorem~\ref{thm:productadmpv},
Subsection~\ref{sec:c07-adm}), its ranks are products
(Theorem~\ref{thm:rankpv}, Subsection~\ref{sec:c07-ranks}), and the
construction iterates (Corollary~\ref{cor:powerpv},
Subsection~\ref{sec:c07-iterated}). In
Subsections~\ref{sec:c07-exactness}--\ref{sec:c07-numbers} we prove
that the product filtration is exact on all rational polytopes
(Theorem~\ref{thm:exactpv}) and construct the functional of the
product (Theorem~\ref{thm:numberspv}). The product rule is used in
Proposition~\ref{prop:box}.}

A \emph{polytope system} here means the data of \S\ref{sec:lifts}.
These are the rings $K\subseteq F$ with rank $\rho$, the copies
$\epsilon,\omega$, the group $\mathcal G$, the weight space $E$,
the polytope $B$ and the homomorphism $x$. They also include the
subgroups $G_i$, the finite sets $B_i$, the integers $\kappa_i$
and the polytope sets $\mathcal S_i(P)=x(G_i\cap P)B_i$. By definition the weights
$x(v)$ are central units of $F$, and in an amalgam they remain central
by Theorem~\ref{thm:amalgampv}(3). So the phrase ``with central weights''
in the statements below imposes no condition beyond the definition.

We call the system
\emph{admissible} if it satisfies the ring and copy assumptions
of \S\ref{sec:lifts} together with \eqref{eq:stable15} and
\eqref{eq:narrow15}. These are exactly the hypotheses of
Theorem~\ref{thm:lifts15}. We show that admissibility passes to
products and that the ranks of the pieces multiply. The second
fact gives the product rule for independent copies used in
Proposition~\ref{prop:box} on product polytopes.

Throughout,
$E_L$ is \eqref{eq:excess15}. When the rings matter we write
$E^{K,F}_L$ as in \S\ref{sec:finite16}. For finite sets in one
ring with copies $\epsilon,\omega$ we put
$S\otimes V=\epsilon(S)\omega(V)$ as in \S\ref{sec:finite16}.

\subsection{Elementary properties of the excess}\label{sec:c07-elem}

\sectionopening{In this subsection, we prove monotonicity in the
scale, the triangle inequality and functoriality of the excess
(Lemma~\ref{lem:elempv}), and the upper half of the product formula
(Lemma~\ref{lem:tensupperpv}). They are used throughout this
section.}

Let $K\subseteq F$ satisfy the ring and copy assumptions of
\S\ref{sec:lifts}. All sets are finite.

\begin{lemma}\label{lem:elempv}
\begin{enumerate}
\item $E_{L'}(S:T)\le E_L(S:T)$ for $L\le L'$. If $c\ge1$
then $E_{L/c}(S:T)\le cE_L(S:T)$.
\item $E_L(X:Z)\le E_L(X:Y)+E_L(Y:Z)$.
\item Let $\iota:F\to\widetilde F$ be a unital rank-preserving
ring embedding into a second ring with the same structure, and
suppose $\iota(K)\subseteq\widetilde K$. Then for all $y\in F$
\[
 d_{\widetilde K}\big(\langle\iota S\rangle:
          \langle\iota T\rangle+\iota(y)\widetilde F\big)
 \le d_K(\langle S\rangle:\langle T\rangle+yF),
\]
and hence $E^{\widetilde K,\widetilde F}_L(\iota S:\iota T)
\le E^{K,F}_L(S:T)$. In particular this applies to
$\iota=\epsilon,\omega$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) In \eqref{eq:excess15} the coefficient $L^{-1}$ decreases
with $L$. Also $\rho(y)+cL^{-1}d\le c(\rho(y)+L^{-1}d)$.

(2) Let $y_1,y_2\in F$ and choose $z$ with
$zF=y_1F+y_2F$. Then $\rho(z)\le\rho(y_1)+\rho(y_2)$. By the
relative formulas of Lemma~\ref{lem:adddim},
\[
 \begin{split}
 d_K(\langle X\rangle:\langle Z\rangle+zF)
 &\le d_K(\langle Y\rangle:\langle Z\rangle+zF)
   +d_K(\langle X\rangle:\langle Y\rangle+\langle Z\rangle+zF)\\
 &\le d_K(\langle Y\rangle:\langle Z\rangle+y_2F)
   +d_K(\langle X\rangle:\langle Y\rangle+y_1F).
 \end{split}
\]
Multiply by $L^{-1}$, add $\rho(z)$ and take infima over
$y_1,y_2$.

(3) Enumerate $S=\{s_1,\ldots,s_m\}$. If
$s_j(1-a)\in\langle T\rangle+yF+\langle s_1,\ldots,s_{j-1}\rangle$
with $a\in K$, apply $\iota$. This gives the same relation for
$\iota(s_j)$ with correction $\iota(a)\in\widetilde K$ of the
same rank. Sum \eqref{eq:cyclicinc} over $j$ using
Lemma~\ref{lem:adddim}. The bound for $E$ follows on replacing
$y$ by $\iota(y)$ in \eqref{eq:excess15}.
\end{proof}

The next lemma is the upper half of the product formula. It
uses only \eqref{eq:copies15}, and it complements
\eqref{eq:product16} and \eqref{eq:upper16}.

\begin{lemma}\label{lem:tensupperpv}
Let $S,T,V,U\subset F$ be finite and $y,y'\in F$. Choose
$z\in F$ with $zF=\epsilon(y)F+\omega(y')F$. Then
$\rho(z)\le\rho(y)+\rho(y')$ and
\begin{equation}\label{eq:tensdimpv}
 d_K\big(\langle S\otimes V\rangle:
   \langle T\otimes V\rangle+\langle S\otimes U\rangle+zF\big)
 \le d_K(\langle S\rangle:\langle T\rangle+yF)\,
     d_K(\langle V\rangle:\langle U\rangle+y'F).
\end{equation}
Consequently, for $L,L'>0$,
\begin{equation}\label{eq:tensexcpv}
 E_{LL'}\big(S\otimes V:(T\otimes V)\cup(S\otimes U)\big)
   \le E_L(S:T)+E_{L'}(V:U).
\end{equation}
\end{lemma}

\begin{proof}
Enumerate $S=\{s_j\}$ and $V=\{v_k\}$. Given $\eta>0$, choose
$a_j\in K$ and $b_k\in K$ with
\[
 s_j(1-a_j)\in\langle T\rangle+yF+\langle s_{j'}:j'<j\rangle,
 \qquad
 v_k(1-b_k)\in\langle U\rangle+y'F+\langle v_{k'}:k'<k\rangle.
\]
Choose them so that $\sum_j\rho(a_j)$ and $\sum_k\rho(b_k)$
exceed the two factors on the right of \eqref{eq:tensdimpv} by
at most $\eta$. This is possible by \eqref{eq:cyclicinc} and
Lemma~\ref{lem:adddim}. Order the products
$w_{jk}=\epsilon(s_j)\omega(v_k)$ lexicographically in $(j,k)$.
Put $c_{jk}=\epsilon(a_j)\omega(b_k)$. Then $c_{jk}\in K$, since
both copies carry $K$ into $K$, and
$\rho(c_{jk})=\rho(a_j)\rho(b_k)$ by \eqref{eq:copies15}. By the
commutation in \eqref{eq:copies15},
\[
 w_{jk}(1-c_{jk})=\epsilon\big(s_j(1-a_j)\big)\omega(v_k)
     +\epsilon(s_ja_j)\,\omega\big(v_k(1-b_k)\big).
\]
In the first term substitute the relation for $s_j$. A term
$\epsilon(t c)\omega(v_k)$ with $t\in T$, $c\in K$ equals
$\epsilon(t)\omega(v_k)\epsilon(c)\in\langle T\otimes V\rangle$.
A term $\epsilon(yf)\omega(v_k)$ lies in $\epsilon(y)F$. A term
$\epsilon(s_{j'}c)\omega(v_k)=w_{j'k}\epsilon(c)$ with $j'<j$ is
an earlier vector times an element of $K$. In the second term
substitute the relation for $v_k$. Then
$\epsilon(s_ja_j)\omega(u c)=\epsilon(s_j)\omega(u)\epsilon(a_j)\omega(c)$
lies in $\langle S\otimes U\rangle$. Next
$\epsilon(s_ja_j)\omega(y'g)=\omega(y')\epsilon(s_ja_j)\omega(g)$
lies in $\omega(y')F$. Finally
$\epsilon(s_ja_j)\omega(v_{k'}c)=w_{jk'}\epsilon(a_j)\omega(c)$
with $k'<k$ is an earlier vector times an element of $K$. Thus the
cyclic increment of $w_{jk}$ modulo the denominator of
\eqref{eq:tensdimpv} and the earlier vectors is at most
$\rho(a_j)\rho(b_k)$. Summation gives the bound
$(\sum_j\rho(a_j))(\sum_k\rho(b_k))$. Let $\eta$ tend to zero.
The bound on $\rho(z)$ holds since right ideals add with at most
the sum of ranks.

For \eqref{eq:tensexcpv} write $r=L^{-1}d_K(\langle S\rangle:
\langle T\rangle+yF)$ and $r'=L'^{-1}d_K(\langle V\rangle:
\langle U\rangle+y'F)$. By \eqref{eq:tensdimpv} the left side
of \eqref{eq:tensexcpv} is at most $\rho(y)+\rho(y')+rr'$. If
$r\le1$ or $r'\le1$, then $rr'\le r+r'$, so this is at most
$(\rho(y)+r)+(\rho(y')+r')$. If $r>1$ and $r'>1$, then for this
pair $y,y'$ the left side is at most $1<(\rho(y)+r)+(\rho(y')+r')$,
since every excess is at most one. Thus for every pair $y,y'$ the
left side is at most $(\rho(y)+r)+(\rho(y')+r')$. Take infima
over $y$ and $y'$ separately.
\end{proof}

\begin{lemma}[Relative product with both denominators]\label{lem:bothdenpv}
For finite sets $A,D,A',D'$ in the same ring, fix $k,k'>0$
and $\Lambda,\Lambda'>0$. Write
\[
 e=E_k(A:D),\qquad r=E_{k\Lambda}(D),\qquad h=\Lambda r
\]
and use primes for the corresponding quantities of the second
factor. Then
\begin{equation}\label{eq:bothdenpv}
 E_{kk'}(A\otimes A':D\otimes D')
 \le r+r'+\max(1,h')e+\max(1,h)e'+ee'.
\end{equation}
\end{lemma}

\begin{proof}
Take competitors within $\tau>0$ of $e,r$ and add their
exceptional right ideals to get $yF$. Write $p$ for the rank
of the first ideal, and set
\[
 b=k^{-1}d_K(\langle A\rangle:\langle D\rangle+yF),\qquad
 d=k^{-1}d_K(\langle D\rangle:yF).
\]
Then $\rho(y)\le p+r+\tau$, $p+b\le e+\tau$ and
$d\le\Lambda(r+\tau)$. Also
$k^{-1}d_K(\langle A\rangle:yF)\le b+d$ by adjoining $D$
first. Make the primed choices in the same way.
Use just one exceptional ideal
$zF=\epsilon(y)F+\omega(y')F$ throughout. Modulo it, pass
through $D\otimes A'$ as in the relative triangle inequality.
Apply~\eqref{eq:tensdimpv} first to $(A,D,A',\varnothing)$
and then to $(D,\varnothing,A',D')$. The resulting dimension
divided by $kk'$ is at most
\[
                  b(b'+d')+db'.
\]
The rank loss is at most $p+p'+r+r'+2\tau$. Bound
$p+bd'\le\max(1,d')(p+b)$ and similarly $p'+db'$.
Use the preceding bounds and let $\tau$ decrease to zero.
\end{proof}

\subsection{Product ambients and site models}\label{sec:c07-ambient}

\sectionopening{In this subsection, we list the properties that a
common ambient ring for two polytope systems must have
(Definition~\ref{hyp:ambientpv}), and we introduce site models
(Lemmas~\ref{lem:sitepv}--\ref{lem:pointedpv}), a class containing
the realization of Section~\ref{sec:lifts}. A product ambient for
site models is constructed in Subsection~\ref{sec:c07-amalgam}.}

Let $\Sigma$ and $\Sigma'$ be admissible polytope systems. Write
$K\subseteq F$, $E$, $B$, $x$, $G_i$, $B_i$, $\kappa_i$,
$\mathcal S_i$, $v_t$ for the data of $\Sigma$. Write
$K\subseteq F'$, $E'$, $B'$, $x'$, $G'_i$, $B'_i$, $\kappa'_i$,
$\mathcal S'_i$, $v'_t$ for those of $\Sigma'$. The two systems
have the same coefficient ring $K$, and $\mathcal G,\mathcal G'$
denote their groups.

\begin{definition}[Product ambient]\label{hyp:ambientpv}
A \emph{product ambient} for $(\Sigma,\Sigma')$ consists of rings
$\widetilde K\subseteq\widetilde F$ with copies $\epsilon,\omega$
and a group $\widetilde{\mathcal G}$, together with ring
embeddings $\iota:F\to\widetilde F$ and $\iota':F'\to\widetilde F$,
such that:
\begin{enumerate}
\item[(A1)] $\widetilde K\subseteq\widetilde F$,
$\epsilon,\omega$ and $\widetilde{\mathcal G}$ satisfy all ring
and copy assumptions of \S\ref{sec:lifts}.
\item[(A2)] $\iota,\iota'$ are unital, rank preserving, fix
$\Q$, and carry $K$ into $\widetilde K$. They intertwine the
copies: $\iota\epsilon=\epsilon\iota$, $\iota\omega=\omega\iota$,
and likewise for $\iota'$. The elements $\iota(x(v))$ and
$\iota'(x'(v'))$ are central units of $\widetilde F$ fixed
pointwise by $\widetilde{\mathcal G}$.
\item[(A3)] (Product excess inequality.) For finite $V\subset F$,
$V'\subset F'$, $L,L'>0$ and $0<t<1$,
\begin{equation}\label{eq:prodexcpv}
 E^{K,F}_L(V)\le
 E^{\widetilde K,\widetilde F}_{tLL'}(\iota V\otimes\iota' V')
   +\frac{1-E^{K,F'}_{L'}(V')}{1-t}.
\end{equation}
\item[(A4)] (Middle interchange.) For every finite
$Z\subset\widetilde F$ some $g\in\widetilde{\mathcal G}$
satisfies, for all $z\in Z$,
\[
 g(\epsilon^2 z)=\epsilon^2 z,\quad
 g(\epsilon\omega z)=\omega\epsilon z,\quad
 g(\omega\epsilon z)=\epsilon\omega z,\quad
 g(\omega^2 z)=\omega^2 z .
\]
\end{enumerate}
\end{definition}

\paragraph{Site models.}
The full ultrapower over an uncountable index set can fail
the finite agreement condition with diagonal $K$. For example,
in the matrix realization below take the index set $\Omega$ and
an ultrafilter containing every co-countable set (extend the
co-countable filter). At index $w$ use the diagonal rank-half
projection on the single site $w$. A fixed unit of $K$ has a
countable carrier, so conjugation leaves this family unchanged
on a large set. In contrast, the first copy moves the projection
to $0w$. Except for the constant zero sequence the two sites are
distinct, and the difference of these projections has normalized
rank $1/2$ by inspecting their four diagonal entries on the two
factors. Thus the first copy cannot be implemented on this element
by a diagonal unit. The
repair below has two parts. Families must have a common countable
carrier, and we pass to the subring of elements on which every site
permutation is implemented by an orthogonal unit of $K$.

Let $\Omega$ be the set of sites of \S\ref{sec:lifts} (infinite
binary sequences), and write $\mathcal G=\mathrm{Sym}(\Omega)$. Let
$j_0,j_1:\Omega\to\Omega$ be the maps $w\mapsto0w$ and
$w\mapsto1w$. A \emph{site model} is a ring pair $K\subseteq F$ with
copies $\epsilon,\omega$ and an action of $\mathcal G$, satisfying
the ring assumptions of \S\ref{sec:lifts}: rank function, regularity,
$K$ complete with an idempotent of rank strictly between $0$ and $1$,
$\Q$ central, $\mathcal G$ acting by rank preserving
$\Q$-automorphisms preserving $K$, and $\epsilon,\omega$ unital rank
preserving embeddings carrying $K$ into $K$. It carries in addition
a rank preserving involutive anti-automorphism $z\mapsto z^*$ of $F$
that preserves $K$, fixes $\Q$ and commutes with $\mathcal G$, a
subfield $\Lambda\subseteq K$ (the \emph{rational scalars}), and a
relation ``$z$ is carried by $C$'' between elements $z\in F$ and
countable sets $C\subseteq\Omega$. These must satisfy:
\begin{enumerate}
\item[(S1)] Every $z$ is carried by some countable $C$, and then by
every countable $C'\supseteq C$. The elements carried by $C$ form a
subring containing $\Q$, stable under ${}^*$.
\item[(S2)] If $z$ is carried by $C$ and $g\in\mathcal G$, then $gz$
is carried by $gC$. If moreover $g$ fixes $C$ pointwise, then
$gz=z$.
\item[(S3)] If $z$ is carried by $C$, $w$ by $D$ and $C\cap
D=\varnothing$, then $zw=wz$ and $\rho(zw)=\rho(z)\rho(w)$.
\item[(S4)] If $z$ is carried by $C$ and $h\in\mathcal G$ agrees
with $j_0$ (resp.\ $j_1$) on $C$, then $\epsilon(z)=hz$ (resp.\
$\omega(z)=hz$).
\item[(S5)] Every $z$ has a Moore--Penrose inverse $z^+$:
$zz^+z=z$, $z^+zz^+=z^+$, and $zz^+$, $z^+z$ are self-adjoint. If
$z$ is carried by $C$, so is $z^+$.
\item[(S6)] (Swaps.) Let $g\in\mathcal G$ fix pointwise a countable
set $T$, and let $Z\subseteq F$ be countable. Then there is
$\theta\in K$ with $\theta\theta^*=\theta^*\theta=1$, carried by a
countable set disjoint from $T$, such that $\theta z\theta^*=gz$ for
all $z\in Z$.
\item[(S7)] $\Lambda$ is central in $F$.
\end{enumerate}
A unit $\theta$ with $\theta\theta^*=\theta^*\theta=1$ is called
\emph{orthogonal}.

\emph{Points} of a site model are a set $J$ with an ultrafilter
$\mathcal V$ and maps $p_\varpi:F\to K$, $\varpi\in J$, with the
following properties. For all $s,s'\in F$, $a\in K$ and
$g\in\mathcal G$, the ranks of
\[
 p_\varpi(s+s')-p_\varpi(s)-p_\varpi(s'),\quad
 p_\varpi(ss')-p_\varpi(s)p_\varpi(s'),\quad
 p_\varpi(a)-a,\quad
 p_\varpi(gs)-gp_\varpi(s)
\]
tend to zero along $\mathcal V$, and $\rho(p_\varpi(s))\to\rho(s)$.
Moreover the points are \emph{nominal}: for each $s$ there is one
countable set carrying $p_\varpi(s)$ for every $\varpi\in J$.

\begin{lemma}\label{lem:sitepv}
In a site model the following hold.
\begin{enumerate}
\item If $g,g'\in\mathcal G$ agree on a carrier of $z$, then
$gz=g'z$.
\item \eqref{eq:copies15} and assumptions (1) and (2) of
\S\ref{sec:lifts} hold.
\item (Middle interchange.) The permutation $g$ of $\Omega$ that
exchanges $01w$ and $10w$ and fixes all other sites satisfies, for
every $z\in F$,
\[
 g(\epsilon^2 z)=\epsilon^2 z,\quad
 g(\epsilon\omega z)=\omega\epsilon z,\quad
 g(\omega\epsilon z)=\epsilon\omega z,\quad
 g(\omega^2 z)=\omega^2 z .
\]
\item Moore--Penrose inverses are unique. For $g\in\mathcal G$ and
an orthogonal unit $\theta$, $g(z^+)=(gz)^+$ and
$(\theta z\theta^*)^+=\theta z^+\theta^*$. Moreover
$\rho(z^+-w^+)\le3\rho(z-w)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $g^{-1}g'$ fixes the carrier pointwise, so (S2) applies.

(2) Let $z$ be carried by $C$ and $w$ by $D$. Then $\epsilon z$ is
carried by $0C$ and $\omega w$ by $1D$ by (S2) and (S4). These sets
are disjoint, so (S3) gives \eqref{eq:copies15}. For (1), let
$Z\subseteq F$ be finite with joint carrier $C$. The restriction of
$j_0$ to $C$ extends to a permutation $h$ of $\Omega$, by the
extension argument of \S\ref{sec:lifts}, and $\epsilon=h$ on $Z$ by
(S4). Then (S6) with $T=\varnothing$ gives an orthogonal unit
$\theta\in K$ with $\theta z\theta^{-1}=hz=\epsilon z$ on $Z$. The
same works for $\omega$. For (2), given $g$, let $\widetilde g$ act
as $j_0gj_0^{-1}$ on $j_0(\Omega)$ and as the identity elsewhere.
Take $z$ carried by $C$, and $h,h',h''$ agreeing with $j_0$ on $C$,
with $j_0$ on $gC$, and with $j_1$ on $C$. Then $\widetilde gh$ and
$h'g$ agree on $C$ with $j_0g$. So $\widetilde g\epsilon z=\epsilon
gz$ by (1). Also $\widetilde gh''$ agrees with $j_1$ on $C$, since
$\widetilde g$ fixes $j_1(\Omega)$. So $\widetilde g\omega z=\omega
z$.

(3) Let $z$ be carried by $C$. By (S4) applied twice,
$\epsilon\omega z=hz$ for any $h$ agreeing on $C$ with
$c\mapsto01c$, and similarly for the other three. The permutation
$g$ composed with such $h$ agrees on $C$ with $c\mapsto10c$. The
cases $\epsilon^2$ and $\omega^2$ hold because $g$ fixes $00\Omega$
and $11\Omega$ pointwise.

(4) Uniqueness is the usual argument: if $y,y'$ are both
Moore--Penrose inverses of $z$, then $zy=(zy)^*=y^*z^*
=y^*(zy'z)^*=(zy)^*(zy')^*=zyzy'=zy'$, and likewise $yz=y'z$. Hence
$y=yzy=yzy'=y'zy'=y'$. Automorphisms commuting with ${}^*$, and
conjugation by orthogonal units, carry Moore--Penrose inverses to
Moore--Penrose inverses. For the bound, put $d=w-z$. The identity
\[
 w^+-z^+=-w^+dz^++w^+w^{+*}d^*(1-zz^+)+(1-w^+w)d^*z^{+*}z^+
\]
holds in any ring with involution where both inverses exist. To
check it, use $w^{+*}w^*=ww^+$, $z^*(1-zz^+)=0$,
$(1-w^+w)w^*=0$ and $z^*z^{+*}=z^+z$. Each term has a factor $d$ or
$d^*$, and $\rho(d^*)=\rho(d)$.
\end{proof}

\begin{lemma}\label{lem:fixedcentralpv}
Let $\mathcal G=\mathrm{Sym}(\Omega)$ act on a ring $R$, with a relation
``$z$ is carried by $C$'' between elements $z\in R$ and countable sets
$C\subseteq\Omega$. Suppose every element is carried by some countable set,
(S2) holds, and elements carried by disjoint sets commute. Then every
$\mathcal G$-fixed element of $R$ is central.
\end{lemma}

\begin{proof}
Let $c$ be fixed and carried by $C$, and let $b$ be carried by $D$. Map $C$
injectively into the uncountable set $\Omega\setminus(C\cup D)$. The domain
and the image are countable, so this map extends to some $g\in\mathcal G$,
by the extension argument of \S\ref{sec:lifts}. Then $gC\cap D=\varnothing$.
By (S2), $c=gc$ is carried by $gC$, so $cb=bc$.
\end{proof}

\begin{lemma}\label{lem:pointedpv}
\begin{enumerate}
\item The realization $K=R_\Q^{\mathcal U}\subseteq
F=R_{\Q(T)}^{\mathcal U}$ of \S\ref{sec:lifts} is a site model. Its
copies are induced by $j_0,j_1$ and its group is the site permutation
group. The involution is transposition at each stage. The rational
scalars $\Lambda$ are the classes of sequences of rational multiples
of the identity. An element is carried by $C$ if it has a
representative whose terms all lie at stages $S\subseteq C$. This site model has nominal points $(J,\mathcal V,p)$, where $J$ is the set of sequences $(t_n)$ of rationals, such that $\mathcal V$ contains, for every finite list of sequences $(a^1_n),\ldots,(a^k_n)$ of matrices over $\Q(T)$ at finite stages, the set of $(t_n)\in J$ with $t_n$ good for $a^1_n,\ldots,a^k_n$ for every $n$. Here $t$ is good for a matrix $a$ if no entry of $a$ has a pole at $t$ and no nonzero minor of $a$ vanishes at $t$.
\item If $K\subseteq F$ is a site model with nominal points, so is
$K^{\mathcal W}\subseteq F^{\mathcal W}$ for any ultrafilter
$\mathcal W$ on a countable set. Everything acts coordinatewise,
the rational scalars are $\Lambda^{\mathcal W}$, and carriers are
countable unions of carriers of the terms. If $(J,\mathcal V,p)$
are points of $F$, the points of $F^{\mathcal W}$ are indexed by
$J^{\mathbb N}$ (the countable set identified with $\mathbb N$),
with the ultrafilter $\mathcal V^{\mathcal W}$ and the maps
$p_{(\varpi_m)}([s])=[p_{\varpi_m}(s_m)]_m$ described in the
proof. Their values lie in $K^{\mathcal W}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) (S1)--(S4) and (S7) hold stagewise and pass to classes. For the
rank product in (S3), use the tensor product formula for matrix rank
at disjoint sets of sites, which persists in the ultralimit.
Transposition is compatible with the inclusions, commutes with
permutation matrices and preserves $R_\Q$. (S5): $\Q(T)$ is formally
real, since a vanishing sum of squares of rational functions has all
terms zero. Hence $\operatorname{rank}(a^{\mathsf T}a)=
\operatorname{rank}(a)=\operatorname{rank}(aa^{\mathsf T})$ for
matrices over $\Q(T)$, and the classical Moore--Penrose inverse
exists at the same stage. Coordinatewise inverses descend to classes
by the bound in Lemma~\ref{lem:sitepv}(4), whose proof uses only the
identities.

(S6): let $g$ fix $T$ pointwise and enumerate $Z=\{z^1,z^2,\ldots\}$.
At coordinate $n$ let $S_n$ be the finite set of sites used by
fixed representatives of $z^1,\ldots,z^n$. Suppose $t\in T$ lies in
$S_n\cup gS_n$. If $t=gs$ with $s\in S_n$, then $s=t$, because $g$
is injective and fixes $t$. So $T\cap(S_n\cup gS_n)\subseteq S_n$,
and $g$ is the identity there. Extend $g|_{S_n}$ to a permutation
$\pi_n$ of $S_n\cup gS_n$. Any such extension fixes the points of
$T$ in this set. Let $\theta_n$ be the permutation matrix of
$\pi_n$ on these tensor factors. It is a rational orthogonal unit
acting trivially on the factors at $T$. Then $\theta=(\theta_n)$ is
carried by the countable set of sites moved by some $\pi_n$, which
misses $T$. Moreover $\theta z^k\theta^*=gz^k$ at every coordinate
$n\ge k$.

Points: let $J$ be the set of rational sequences $(t_n)$. Fix a
representative $(s_n)$ of each class, and put
$p_{(t_n)}(s)=(s_n(t_n))_n$, using $0$ at a pole. For each $n$ only
finitely many $t$ are bad for $s_n$: a pole, or a drop of rank on
some minor. Hence the sets of sequences that are good at every $n$
for finitely many given sequences have the finite
intersection property. Let $\mathcal V$ be an ultrafilter
containing all of them. Specialization never raises rank, so it
sends sequences of limiting rank zero to such sequences. On a good
set it is exactly additive and multiplicative, preserves rank, fixes
rational matrices and commutes with site permutations. Each defect
in the definition of points is therefore the specialization of a
difference of fixed representatives of the same class, and has
limiting rank zero. The point values $p_{(t_n)}(s)$ use only the
sites of the fixed representative of $s$, so the points are nominal.

(2) Coordinatewise. A countable family of terms has a countable
union of carriers. For (S6), choose $\theta$ coordinatewise for the
countably many terms of the members of $Z$.

Points. For a sequence $(A_m)$ of sets in $\mathcal V$ put
$\langle A_m\rangle=\{(\varpi_m)\in J^{\mathbb N}:\
\{m:\varpi_m\in A_m\}\in\mathcal W\}$. These sets have the finite
intersection property: $\langle A_m\rangle\cap\langle A'_m\rangle
\supseteq\langle A_m\cap A'_m\rangle$, and $\langle A_m\rangle$ is
nonempty since we may pick $\varpi_m\in A_m$. Let
$\mathcal V^{\mathcal W}$ be an ultrafilter containing all of them.
Fix a representative $(s_m)$ of each class $s\in F^{\mathcal W}$ and
put $p_{(\varpi_m)}(s)=[p_{\varpi_m}(s_m)]_m\in K^{\mathcal W}$.

Consider any one of the conditions in the definition of points,
say the additivity defect at $s,s'$. It involves finitely many
classes. Their fixed representatives differ coordinatewise from the
corresponding expressions in the terms by representative errors
$r_m$ with $\lim_{\mathcal W}\rho(r_m)=0$; for instance
$(s+s')_m=s_m+s'_m+r_m$. Fix $\delta>0$. Let $A_m$ be the set of
$\varpi$ at which the finitely many defects of $p_\varpi$ at the
terms with index $m$ are below $\delta$, and at which
$\rho(p_\varpi(r_m))<\rho(r_m)+\delta$ and
$|\rho(p_\varpi(s_m))-\rho(s_m)|<\delta$. Then $A_m\in\mathcal V$.
For $(\varpi_m)\in\langle A_m\rangle$ the defect of
$p_{(\varpi_m)}$ has rank at most
$\lim_{\mathcal W}(c\,\delta+c\,\rho(r_m))=c\,\delta$, where $c$
counts the terms involved. Likewise
$|\rho(p_{(\varpi_m)}(s))-\rho(s)|\le\delta$. This covers the
condition $p(a)\approx a$ for $a=[a_m]\in K^{\mathcal W}$: the
defect is $[p_{\varpi_m}(a_m)-a_m]$, which is small coordinatewise on
$\langle A_m\rangle$. The values $p_{\varpi_m}(s_m)$ are carried by the
nominal carriers of the $s_m$, and their countable union carries
every $p_{(\varpi_m)}(s)$. So the points are nominal.
\end{proof}

\subsection{The amalgam}\label{sec:c07-amalgam}

\sectionopening{In this subsection, we construct a product ambient
for two systems on site models that share $K$, the copies, the group
and the involution, the second one having nominal points
(Theorem~\ref{thm:amalgampv}). We also show that, on the realization
and its countable ultrapowers, point values of central weights are
rational scalars (Proposition~\ref{prop:centralpv}). The product
system of Subsection~\ref{sec:c07-productsystem} is formed in this
ambient.}

\begin{theorem}\label{thm:amalgampv}
Let $K\subseteq F$ be a site model carrying $\Sigma$. Let
$K\subseteq F'$ be a site model with the same $K$, copies, group,
involution and $\Lambda$, carrying $\Sigma'$ and having nominal points
$(J,\mathcal V,p)$. Let $P$ be the ring of families $(a_\varpi)_{\varpi\in
J}$ in $F$ carried by one countable set, modulo the families of
limiting rank zero, with $\rho([a])=\lim_{\mathcal V}\rho(a_\varpi)$.
Let
\[
 \widetilde F=\{a\in P:\ \text{for every }g\in\mathcal G\text{ some
 orthogonal unit }\theta\in K\text{ has }\theta a\theta^*=ga\},
\]
with $K$ embedded diagonally. Put $\widetilde K=K$, $\iota=$ the
diagonal and $\iota'(s)=[p_\varpi(s)]$. Let copies, $\mathcal G$ and
${}^*$ act coordinatewise. Then:
\begin{enumerate}
\item $\widetilde K\subseteq\widetilde F$ is a site model, with
$a\in\widetilde F$ carried by $C$ if some representative family
consists of elements carried by $C$. Points of $\widetilde K\subseteq\widetilde F$ are not needed for this item. If $F$ has nominal points that respect carriers (Definition~\ref{def:respectnd}, in Subsection~\ref{sec:nondegnd} below), then so does $\widetilde K\subseteq\widetilde F$, by Proposition~\ref{prop:amalgpointsnd}.
\item $\iota(F)$ and $\iota'(F')$ lie in $\widetilde F$, and
(A1)--(A4) hold. The centrality of $\iota'(x'(v'))$ in (A2) is
item~3.
\item The weights $\iota(x(v))$, $\iota'(x'(v'))$ and $x^\times$ of
$\Sigma\times\Sigma'$ below are central in $\widetilde F$.
\end{enumerate}
\end{theorem}

\begin{proof}
\proofstep{The ring $P$}
Families with a common countable carrier are
closed under sums, products, ${}^*$ and coordinatewise
Moore--Penrose inverses, by (S1) and (S5). Families of limiting rank
zero form a two-sided ideal. The rank properties pass to the limit
as in \S\ref{sec:lifts}. The orthogonal additivity argument there
uses only generalized inverses, which we take to be Moore--Penrose
inverses inside the carrier. By Lemma~\ref{lem:sitepv}(4),
${}^*$ and ${}^+$ descend to $P$, so $P$ is regular. Properties
(S1)--(S5) and (S7) for $P$ with diagonal $\Lambda$ hold
coordinatewise, and the rank product in (S3) passes to the limit.
The diagonal is a rank preserving embedding $F\to P$ commuting with
everything.

\proofstep{The map $\iota'$}
By nominality $[p_\varpi(s)]\in P$. The
defects vanish in $P$, so $\iota'$ is a unital ring homomorphism. It
is rank preserving, hence injective. It equals the diagonal on $K$,
and $\iota'(gs)=g\iota'(s)$. For the copies, let $C$ carry both $s$
and every $p_\varpi(s)$, and let $h$ agree with $j_0$ on $C$. Then
$\iota'(\epsilon s)=\iota'(hs)=h\iota'(s)=\epsilon\iota'(s)$ by (S4)
in $F'$ and in $P$. The same holds for $\omega$.

\proofstep{The images of $F$ and $F'$}
For $s\in F$ and $g\in\mathcal G$, (S6) in
$F$ with $T=\varnothing$ gives an orthogonal unit $\theta\in K$ with
$\theta s\theta^*=gs$, and the diagonal preserves this. So
$\iota(F)\subseteq\widetilde F$, and in particular
$K\subseteq\widetilde F$. For $s\in F'$, (S6) in $F'$ gives such a
$\theta$. Apply $\iota'$, which fixes $\theta$ and $\theta^*$ and
commutes with $g$, to get $\theta\iota'(s)\theta^*=g\iota'(s)$. So
$\iota'(F')\subseteq\widetilde F$.

\proofstep{Swap lemma}
Let $x_1,x_2,\ldots\in\widetilde F$ have joint
carrier $C$ in $P$, and let $g\in\mathcal G$ fix a countable set $T$
pointwise. We claim that some orthogonal unit $\theta\in K$, carried
off $T$, has $\theta x_n\theta^*=gx_n$ for all $n$. Let
$X=C\cup T\cup g(C\cup T)$. Choose $m\in\mathcal G$ with
$mC\cap X=\varnothing$: map $C$ injectively into the uncountable
complement of $X$ and extend as in \S\ref{sec:lifts}. Define $g'$
to be $g$ on $C\cup T$ and the identity on $mC$. The domains are
disjoint, and so are the images, since $mC\cap g(C\cup T)=
\varnothing$. Both complements are co-countable, so $g'$ extends to
a permutation of $\Omega$. It fixes $T\cup mC$ pointwise. Since
$x_n\in\widetilde F$, there are orthogonal units $\sigma_n\in K$
with $\sigma_nx_n\sigma_n^*=mx_n$. Apply (S6) in $F$ to $g'$, the
countable set $T\cup mC$ and $Z=\{\sigma_n\}$. This gives an
orthogonal unit $\theta\in K$, carried off $T\cup mC$, with
$\theta\sigma_n\theta^*=g'\sigma_n$. Now $g'x_n=gx_n$ by
Lemma~\ref{lem:sitepv}(1). Also $g'(mx_n)=mx_n$ by (S2), since
$mx_n$ is carried by $mC$. And $\theta$ commutes with $mx_n$ by
(S3). Apply $g'$ to $\sigma_nx_n\sigma_n^*=mx_n$:
\[
 gx_n=(g'\sigma_n)^*\,(mx_n)\,(g'\sigma_n).
\]
On the other hand
\[
 \theta x_n\theta^*=\theta\sigma_n^*(mx_n)\sigma_n\theta^*
 =(\theta\sigma_n\theta^*)^*\,\theta(mx_n)\theta^*\,
 (\theta\sigma_n\theta^*)=(g'\sigma_n)^*(mx_n)(g'\sigma_n).
\]
This proves the claim.

\proofstep{$\widetilde F$ is a site model}
By the swap lemma with
$T=\varnothing$, any two elements of $\widetilde F$ are conjugated by one
$\theta$. So $\widetilde F$ is closed under sums and products, and it
contains $1$. It is stable under ${}^*$, since
$\theta a^*\theta^*=(\theta a\theta^*)^*=(ga)^*=g(a^*)$. It is
stable under ${}^+$, since $\theta a^+\theta^*=(\theta
a\theta^*)^+=g(a^+)$ by Lemma~\ref{lem:sitepv}(4). Hence it is
regular, and the restricted rank is a rank function. It is
$\mathcal G$-stable: if $\theta a\theta^*=(m^{-1}gm)a$, then
$(m\theta)(ma)(m\theta)^*=g(ma)$. By (S4) in $P$, $\epsilon a=ha$ for
some $h\in\mathcal G$, so $\widetilde F$ is stable under the copies.

(S1)--(S5) and (S7) are inherited from $P$. (S6) is the swap lemma.
At the next stage, (S6) for $\widetilde F$ enters only through the
swap lemma there, where it is applied with $Z\subseteq K$. The
inclusion $\widetilde F\subseteq P$ can be strict. An element of $P$
has coordinates carried by one countable set, but a single unit of
$K$ must implement $g$ on all of them at once. Nothing forces this,
and we use no description of $P\setminus\widetilde F$. The swap
axiom with constants in $K$ is available exactly on the elements
of $\widetilde F$, which is why we restrict to them.

$K$ is complete with the required idempotent, and $\Q$ is central.
By Lemma~\ref{lem:sitepv}(2), $\widetilde F$ satisfies
\eqref{eq:copies15} and assumptions (1) and (2) of
\S\ref{sec:lifts}. This proves item~1 and (A1).

\proofstep{(A2)}
$\iota$ and $\iota'$ are rank preserving unital
embeddings into $\widetilde F$. They fix $\Q$, carry $K$ to $K$, and
intertwine the copies. $\iota(x(v))$ and $\iota'(x'(v'))$ are units
fixed by $\mathcal G$, by equivariance. Centrality is item~3,
proved below.

\proofstep{(A4)}
This is Lemma~\ref{lem:sitepv}(3) in $\widetilde F$.

\proofstep{(A3)}
Put $F_*=\iota'(F')$. We first prove the freeness
\begin{equation}\label{eq:freeprovedpv}
 E^{K,F}_L(V)\le E^{F_*,\widetilde F}_L(\iota V)
 \qquad(V\subset F\ \text{finite},\ L>0).
\end{equation}
For $V=\varnothing$ both sides vanish. Otherwise enumerate
$V=\{v_1,\ldots,v_m\}$. Let $y\in\widetilde F$, and take
corrections $c_j\in F'$ in \eqref{eq:cyclicinc} with
\[
 \iota(v_j)\big(1-\iota'(c_j)\big)
 =\sum_{j'<j}\iota(v_{j'})\iota'(c_{jj'})+yg_j,\qquad
 c_{jj'}\in F',\ g_j\in\widetilde F .
\]
Choose them so that $\sum_j\rho(c_j)$ exceeds
$d_{F_*}(\langle\iota V\rangle:y\widetilde F)$ by at most $\eta$.
Pass to representatives $y=[y_\varpi]$, $g_j=[g_{j\varpi}]$. Then
the residual
\[
 r_{j\varpi}=v_j\big(1-p_\varpi(c_j)\big)
   -\sum_{j'<j}v_{j'}p_\varpi(c_{jj'})-y_\varpi g_{j\varpi}
\]
has rank tending to zero along $\mathcal V$. Also
$\rho(p_\varpi(c_j))\to\rho(c_j)$ and $\rho(y_\varpi)\to\rho(y)$.
Fix $\varpi$ where all these quantities are within $\eta/m$ of their
limits. Let $zF=y_\varpi F+\sum_jr_{j\varpi}F$, so
$\rho(z)\le\rho(y)+2\eta$. The coefficients $p_\varpi(c_j)$ and
$p_\varpi(c_{jj'})$ lie in $K$. So the displayed relations bound
the cyclic increments of $v_j$ modulo $zF$ and the earlier vectors
by $\rho(p_\varpi(c_j))$. Hence
$d_K(\langle V\rangle:zF)\le
d_{F_*}(\langle\iota V\rangle:y\widetilde F)+2\eta$. Insert this
in \eqref{eq:excess15} and let $\eta\to0$.

Next apply Theorem~\ref{thm:product16} to the tower
$\widetilde K\subseteq F_*\subseteq\widetilde F$. The isomorphism
$\iota':F'\to F_*$ is the identity on $K$ and intertwines the copies
and $\mathcal G$. So $F_*$ inherits the assumptions of
\S\ref{sec:lifts} from $F'$. The copies of $\widetilde F$ extend
those of $F_*$ and have commuting images. By item~1, on a finite
subset of $\widetilde F$ each copy agrees with some $g\in\mathcal G$
and with conjugation by a unit of $K$. Such a $g$ carries $K$ and
$F_*$ onto themselves, since $g\iota'(c)=\iota'(gc)$. Thus
\eqref{eq:product16} holds:
\[
 E^{K,\widetilde F}_{LL'}(\iota V\otimes\iota'V')\ge
 E^{F_*,\widetilde F}_L(\iota V)\,E^{K,F_*}_{L'}(\iota'V')
 \ge E^{K,F}_L(V)\,E^{K,F'}_{L'}(V').
\]
The last step uses \eqref{eq:freeprovedpv}, and the fact that the
isomorphism $\iota'$ preserves excesses. Finally the multiplicative
inequality implies \eqref{eq:prodexcpv}. Apply it with $tL'$ in
place of $L'$, and use $E_{tL'}(V')\ge E_{L'}(V')$ from
Lemma~\ref{lem:elempv}(1). Then
$E_L(V)-E_{tLL'}(\iota V\otimes\iota'V')\le E_L(V)(1-E_{L'}(V'))
\le1-E_{L'}(V')\le(1-E_{L'}(V'))/(1-t)$.

\proofstep{Item 3}
Weights are fixed by $\mathcal G$, and $\iota,\iota'$
are equivariant, so $\iota(x(v))$ and $\iota'(x'(v'))$ are
$\mathcal G$-fixed elements of $P$. In $P$ every element has a
countable carrier, (S2) holds, and elements with disjoint carriers
commute coordinatewise. By Lemma~\ref{lem:fixedcentralpv} both
elements are central in $P$, hence in $\widetilde F$, and so is their
product $x^\times(v,v')$. (S7) is not used here.
\end{proof}

\paragraph{Point values of central weights.}
Say that a ring $F$ with a central subfield $Z$ (its
\emph{scalars}) has \emph{commutator control} if every $a\in F$
admits $b\in F$ and $\lambda\in Z$ with
\begin{equation}\label{eq:commcontrolpv}
 \rho(a-\lambda)\le4\rho(ab-ba).
\end{equation}

\begin{lemma}\label{lem:centerpv}
\begin{enumerate}
\item For a field $k$, the ring $R_k$ of \S\ref{sec:lifts} has
commutator control with scalars $k$.
\item Commutator control passes to metric ultrapowers along any
ultrafilter, with the ultrapower of the scalars as scalars.
\item If $F$ has commutator control, every central element of $F$
is a scalar.
\end{enumerate}
In particular, the center of $R_{\Q(T)}^{\mathcal U}$ and of its
ultrapowers along countable index sets, including $F_1$ and $G$ of
\S\ref{sec:finite16}, consists of scalar sequences.
\end{lemma}

\begin{proof}
(1) Let $a$ lie at a stage $M_N(k)$, $N=2^m$, acting on $V=k^N$.
Choose vectors $v_1,\ldots,v_r$, with $r$ maximal, such that the
$2r$ vectors $v_i,av_i$ are independent, and let $U$ be their span.
Define $b$ by $bv_i=v_i$, $b(av_i)=0$ and $b=0$ on a complement
$C$ of $U$. Then $(ab-ba)v_i=av_i$, so
$\rho(ab-ba)\ge r/N$. By maximality, for every $c\in C$ the
vectors $v_i,av_i,c,ac$ are dependent. If $c\ne0$, the coefficient
of $ac$ in a dependence is nonzero, so $ac\in kc+U$. Hence the
projection along $U$ of $a|_C$ maps every vector of $C$ to a
multiple of itself, and so it is a scalar $\lambda\in k$. Thus
$(a-\lambda)C\subseteq U$, and the image of $a-\lambda$ lies in
$U+(a-\lambda)U$, of dimension at most $4r$. So
$\rho(a-\lambda)\le4r/N\le4\rho(ab-ba)$.

(2) Choose $b$ and $\lambda$ coordinatewise. The ranks pass to the
limit.

(3) If $a$ is central then $\rho(ab-ba)=0$ for the $b$ of
\eqref{eq:commcontrolpv}, so $a=\lambda$.
\end{proof}

\begin{proposition}\label{prop:centralpv}
Let $F'$ be $R_{\Q(T)}^{\mathcal U}$, or its ultrapower along a
countable index set, with the points of Lemma~\ref{lem:pointedpv}.
Suppose its system $\Sigma'$ has weights $x'(v')$ that are central
units. This holds for the weights $x$ of \S\ref{sec:lifts}, and for
the monomials $x(\alpha)$ of \S\ref{sec:finite16}, which are
rational scalar sequences. Then
\begin{equation}\label{eq:centralpv}
 \text{for each }v',\qquad
 p_\varpi(x'(v'))\in\Lambda\quad
         \text{for $\mathcal V$-almost all }\varpi .
\end{equation}
\end{proposition}

\begin{proof}
For the realization, by Lemma~\ref{lem:centerpv} $x'(v')$ is a
scalar sequence $(\lambda_n)$ with $\lambda_n\in\Q(T)$. On the good set
for $(s_n)$, $(\lambda_n)$ and $(s_n-\lambda_n)$, where $(s_n)$ is the fixed
representative, specialization is additive and does not raise rank. So
$p_\varpi(x'(v'))=[\lambda_n(t_n)]$, a class of rational scalar
sequences, which lies in $\Lambda$. This good set lies in $\mathcal V$.

For the ultrapower $F^{\mathcal W}$, Lemma~\ref{lem:centerpv} shows
that $x'(v')=[\lambda_m]_m$ with each $\lambda_m$ a $\Q(T)$-scalar
sequence. For each $m$ let $s_m$ be the fixed representative term of
the weight. Choose $A_m\in\mathcal V$ by requiring good
specializations at every matrix coordinate for the fixed
representatives of $s_m$ and of $\lambda_m$ and a scalar
representative of $\lambda_m$. On this set the point value of
$\lambda_m$ is scalar by the preceding argument, and
\[
 \rho(p_\varpi(s_m)-p_\varpi(\lambda_m))\le\rho(s_m-\lambda_m)
\]
since specialization of the difference has no poles and cannot
increase matrix rank. Thus on $\langle A_m\rangle$ the point
value of the weight agrees with $[p_{\varpi_m}(\lambda_m)]_m$
in $K^{\mathcal W}$, since $\lim_{\mathcal W}\rho(s_m-\lambda_m)=0$.
This works also for principal $\mathcal W$. The resulting scalar
lies in $\Lambda^{\mathcal W}$, and the good set may depend on
the chosen weight. For rational monomials the same
argument gives $p_\varpi(x(\alpha))=x(\alpha)$ on a set in $\mathcal V$.
\end{proof}

Centrality of the weights holds in every amalgam, by
Theorem~\ref{thm:amalgampv}(3). Proposition~\ref{prop:centralpv}
records only that, on the realization and its countable ultrapowers,
the point values of central weights are rational scalars. It and
Lemma~\ref{lem:centerpv} are not used elsewhere. For an abstract model
satisfying only the assumptions of \S\ref{sec:lifts}, central
$\mathcal G$-fixed elements are not shown here to be scalars, and
\eqref{eq:centralpv} need not hold.

\emph{Scope.} Theorem~\ref{thm:amalgampv} constructs a product
ambient for $(\Sigma,\Sigma')$ when $\Sigma$ lives on a site model
and $\Sigma'$ lives on a site model with nominal points. Examples
are the realization and its ultrapowers along countable index sets
(Lemma~\ref{lem:pointedpv}). Both must share $K$, the copies, the
group and the involution; Proposition~\ref{prop:opsitend}(2) gives a
variant without the involution. For other models the product results
below are conditional on a product ambient
(Definition~\ref{hyp:ambientpv}).

\subsection{The product system}\label{sec:c07-productsystem}

\sectionopening{In this subsection, we define the product
$\Sigma\times\Sigma'$ of two polytope systems in a product ambient
(Definition~\ref{hyp:ambientpv}) and identify its polytope sets on
product polytopes (Lemma~\ref{lem:padpv}). These are used in
Subsections~\ref{sec:c07-adm}--\ref{sec:c07-numbers}.}

Fix a product ambient (Definition~\ref{hyp:ambientpv}), for instance the one of Theorem~\ref{thm:amalgampv}. Define $\Sigma\times\Sigma'$
over $\widetilde K\subseteq\widetilde F$, with the same
$\epsilon,\omega,\widetilde{\mathcal G}$, by
\[
 E^\times=E\oplus E',\quad B^\times=B\times B',\quad
 G^\times_i=G_i\times G'_i,\quad
 \kappa^\times_i=\kappa_i\kappa'_i,
\]
\[
 x^\times(v,v')=\iota(x(v))\,\iota'(x'(v')),\qquad
 B^\times_i=\iota B_i\otimes\iota'B'_i .
\]
Then $B^\times$ is a rational polytope with $0$ in its interior.
Each vector of $E^\times$ lies in $G^\times_i$ for
$\mathcal U$-almost all $i$, and $\kappa^\times_i\to\infty$. By
(A2), $x^\times$ is a homomorphism into central units fixed by
$\widetilde{\mathcal G}$, hence also by both copies.

\begin{lemma}\label{lem:padpv}
For nonempty rational polytopes $P\subset E_\R$ and
$P'\subset E'_\R$,
\[
 \mathcal S^\times_i(P\times P')=
     \iota\mathcal S_i(P)\otimes\iota'\mathcal S'_i(P').
\]
In particular
$\mathcal S^\times_i(tB^\times)=\iota\mathcal S_i(tB)\otimes
\iota'\mathcal S'_i(tB')$.
\end{lemma}

\begin{proof}
We have $G^\times_i\cap(P\times P')=(G_i\cap P)\times(G'_i\cap P')$.
For $v\in G_i\cap P$, $v'\in G'_i\cap P'$, $b\in B_i$, $b'\in B'_i$,
\[
 x^\times(v,v')\,\epsilon(\iota b)\omega(\iota'b')
 =\epsilon\big(\iota(x(v)b)\big)\,\omega\big(\iota'(x'(v')b')\big),
\]
since $\iota x(v)$ is central and fixed by $\epsilon$, and
$\iota'x'(v')$ is central and fixed by $\omega$.
\end{proof}

\subsection{Admissibility of the product}\label{sec:c07-adm}

\sectionopening{In this subsection, we prove that the product of two
admissible systems is admissible (Theorem~\ref{thm:productadmpv}).
The upper bounds use Lemmas~\ref{lem:elempv}
and~\ref{lem:tensupperpv}, the lower bound uses the product excess
inequality~(A3), and narrowness uses the middle interchange~(A4).}

\begin{theorem}\label{thm:productadmpv}
Let $\Sigma,\Sigma'$ be admissible and fix
a product ambient. Then $\Sigma\times\Sigma'$ is
admissible, with $v^\times_t=v_tv'_t$ in \eqref{eq:stable15}.
Hence Theorem~\ref{thm:lifts15} applies to $\Sigma\times\Sigma'$.
More precisely, for rational $t,t'>0$ and $L>0$,
\begin{equation}\label{eq:stablepv}
 \lim_{i\to\mathcal U}E_{\kappa^\times_iL}
   \big(\iota\mathcal S_i(tB)\otimes\iota'\mathcal S'_i(t'B')\big)
   =\min(1,v_tv'_{t'}/L).
\end{equation}
\end{theorem}

\begin{proof}
The ring and copy assumptions are (A1). The structural
requirements on the weights were checked in
Subsection~\ref{sec:c07-productsystem}.

\proofstep{Upper bound in \eqref{eq:stablepv}}
Write
$S_i=\mathcal S_i(tB)$, $S'_i=\mathcal S'_i(t'B')$, $v=v_t$,
$v'=v'_{t'}$. Fix $\delta>0$ and $L_0\ge v$. By
\eqref{eq:stable15}, $\lim_iE_{\kappa_iL_0}(S_i)=v/L_0$. So for
almost all $i$ there is $y_i\in F$ with
$\rho(y_i)\le(v+\delta)/L_0$ and
$d_K(\langle S_i\rangle:y_iF)\le\kappa_i(v+\delta)$. Choose
$y'_i$ similarly for $\Sigma'$ with $L'_0\ge v'$. Transport these
by Lemma~\ref{lem:elempv}(3) and apply \eqref{eq:tensdimpv} with
$T=U=\varnothing$. The result is
\[
 E_{\kappa_i\kappa'_iL}(\iota S_i\otimes\iota'S'_i)
 \le\frac{v+\delta}{L_0}+\frac{v'+\delta}{L'_0}
        +\frac{(v+\delta)(v'+\delta)}{L}.
\]
Let $i\to\mathcal U$, then $L_0,L'_0\to\infty$, then $\delta\to0$.
Since every excess is at most one, the limit is at most
$\min(1,vv'/L)$.

\proofstep{Lower bound}
Let $0<s<1$ and put $L_2=sv'$ and
$L_1=L/(s^2v')$. Apply \eqref{eq:prodexcpv} with $t=s$ to
$V=S_i$ at scale $\kappa_iL_1$ and $V'=S'_i$ at scale
$\kappa'_iL_2$. Then $sL_1L_2=L$ and
\[
 E_{\kappa_iL_1}(S_i)\le
 E_{\kappa^\times_iL}(\iota S_i\otimes\iota'S'_i)
   +\frac{1-E_{\kappa'_iL_2}(S'_i)}{1-s}.
\]
Since $L_2<v'$, \eqref{eq:stable15} gives
$E_{\kappa'_iL_2}(S'_i)\to1$. The limit of the left side is
$\min(1,v/L_1)=\min(1,s^2vv'/L)$. Let $s\to1$.

For $t=t'$, Lemma~\ref{lem:padpv} turns \eqref{eq:stablepv} into
\eqref{eq:stable15} for the product, with $v^\times_t=v_tv'_t>0$.

\proofstep{Narrowness}
Fix rational $t>0$ and $\delta\in(0,1)$. By
\eqref{eq:stable15} at $2t$ choose $\Lambda,\Lambda'\ge1$ with
$\min(1,v_{2t}/\Lambda)\le\delta$ and
$\min(1,v'_{2t}/\Lambda')\le\delta$. These depend only on $t$
and $\delta$. For indices $i,l$ put
\[
 a=\iota\big(\epsilon(B_i)\omega(\mathcal S_l(tB))\big),\qquad
 d=\iota\,\omega(\mathcal S_l(2tB)),
\]
and define $a',d'$ in the same way for $\Sigma'$ with $\iota'$.
Write $\kappa=\kappa_l$ and $\kappa'=\kappa'_l$.

Lemma~\ref{lem:padpv} and (A2) give
\begin{align*}
 \epsilon(B^\times_i)\omega(\mathcal S^\times_l(tB^\times))
 &=\epsilon^2(\iota B_i)\,\epsilon\omega(\iota'B'_i)\,
   \omega\epsilon(\iota\mathcal S_l(tB))\,
   \omega^2(\iota'\mathcal S'_l(tB')),\\
 \omega(\mathcal S^\times_l(2tB^\times))
 &=\omega\epsilon(\iota\mathcal S_l(2tB))\,
   \omega^2(\iota'\mathcal S'_l(2tB')) .
\end{align*}
Apply an element $g$ from
(A4) for the finitely many entries. The intertwining in (A2) and
the commutation of $\epsilon(\widetilde F)$ with
$\omega(\widetilde F)$ carry the pair of sets onto
$a\otimes a'$ and $d\otimes d'$. Since $g$ preserves excesses,
\[
 E_{\kappa\kappa'}\big(\epsilon(B^\times_i)
   \omega(\mathcal S^\times_l(tB^\times)):
   \omega(\mathcal S^\times_l(2tB^\times))\big)
 =E_{\kappa\kappa'}(a\otimes a':d\otimes d').
\]
Let $e_{il},e'_{il}$ be the relative excesses of the two
original comparisons in $F,F'$ at scales $\kappa,\kappa'$,
and let $r_l,r'_l$ be the excesses of $\mathcal S_l(2tB)$
and $\mathcal S'_l(2tB')$ at scales $\kappa\Lambda$ and
$\kappa'\Lambda'$. By Lemma~\ref{lem:elempv}(3) these numbers
bound their counterparts after applying the embeddings and,
for the denominators, the second copy. By~\eqref{eq:bothdenpv}
the last relative excess is at most
\[
 r_l+r'_l+\max(1,\Lambda'r'_l)e_{il}
       +\max(1,\Lambda r_l)e'_{il}+e_{il}e'_{il}.
\]
First take the inner ultralimit over $l$. Since the two scales
were chosen above the respective volumes, $\Lambda r_l$ and
$\Lambda'r'_l$ tend to $v_{2t},v'_{2t}$ by~\eqref{eq:stable15}.
The two unscaled limits are at most $\delta$ each. Thus if
$e_i,e'_i$ denote the inner limits of $e_{il},e'_{il}$, the
inner limit of the product comparison is at most
\[
        \max(1,v'_{2t})e_i+\max(1,v_{2t})e'_i+e_i e'_i .
\]
Indeed $\delta$ can decrease to zero after the inner limit
since the other quantities are independent of it. Now take
the outer ultralimit over $i$ and use~\eqref{eq:narrow15}
for each factor.

The same bound holds with inner upper limits if both factors
have ordinary convergence in~\eqref{eq:stable15}: all terms
are nonnegative and bounded for fixed $\Lambda,\Lambda'$.
Consequently the ordinary ordered comparison~\eqref{eq:narrow16}
passes to the product when both factors satisfy it and have
these ordinary scale limits. Corollary~\ref{cor:triangular25}
then applies to the product after subsequence selection. This
last deduction uses ordinary convergence, since passing to an
arbitrary subsequence need not preserve a given ultralimit.
\end{proof}

\paragraph{A common subsequence for the two factors and their product.}
Even with only the original ultralimit assumptions one can
select a subsequence on which all three systems have the
ordinary ordered comparison. Indeed, for each of the three
systems and rational $t>0$ denote the comparison in
\eqref{eq:narrow15} by $b_{il}(t)$ and set
$b_i(t)=\lim_{l\to\mathcal U}b_{il}(t)$. As sequences of one
index list all the rows $l\mapsto b_{il}(t)$ for every fixed
original $i$, together with $i\mapsto b_i(t)$. Include also
the stable excesses for rational scales and rational $t$, grid
membership indicators for the countable spaces of rational
vectors, and $1/\kappa_i$ for each system. Choose $n_j>n_{j-1}$
where the first $j$ sequences are within $1/j$ of their
ultralimits. Such indices exist by finite intersection and
nonprincipality. For each fixed $p$ we now have
\[
 \lim_{q\to\infty}b_{n_p n_q}(t)=b_{n_p}(t),\qquad
 \lim_{p\to\infty} b_{n_p}(t)=0 .
\]
Ordinary stable limits extend to all positive scales by
monotonicity and continuity as in Theorem~\ref{thm:cover16}.
The construction of Corollary~\ref{cor:triangular25} can now
be made simultaneously for the three systems by taking the
maximum of their finitely many thresholds at each step.
This preserves the stated numerical limits. It makes no
identification of the modules formed before and after selection.

\subsection{Multiplicativity of ranks}\label{sec:c07-ranks}

\sectionopening{In this subsection, we prove that the ranks of the
modules $V$ and $M$ of Section~\ref{sec:lifts} multiply on product
polytopes (Lemma~\ref{lem:relpv}, Theorem~\ref{thm:rankpv}). We
deduce the counting hypotheses for the product on product polytopes
(Corollary~\ref{cor:countpv}) and an intersection identity
(Proposition~\ref{prop:stairspv}), used in
Subsection~\ref{sec:c07-exactness}.}

For the product system write $V^\times(Q)$ and $M^\times(Q)$ for
the modules of \S\ref{sec:lifts}, over
$R^\times=\widetilde K^{\mathcal D}$. For $\Sigma$, $\Sigma'$
write $V,M$ and $V',M'$.

\begin{lemma}\label{lem:relpv}
Let $R\subseteq Q$ and $R'\subseteq Q'$ be rational polytopes,
where $R$ or $R'$ may be empty and the product with an empty
polytope is empty. Then
\[
 d_{R^\times}\big(V^\times(Q\times Q'):
    V^\times(R\times Q')+V^\times(Q\times R')\big)
 \le d(V(Q):V(R))\;d(V'(Q'):V'(R')).
\]
\end{lemma}

\begin{proof}
For sequences of finite sets put
$D(S:T)=\sup_{L>0}L\lim_{\mathcal U}E_{\kappa_iL}(S_i:T_i)$, as
before Lemma~\ref{lem:compdim}. Use $\kappa^\times_i$ for the
product. Every polytope involved lies in some $tB$, resp.\ $tB'$,
$tB^\times$. So all the $D(\,\cdot:\varnothing)$ in question are
finite by \eqref{eq:stable15} and \eqref{eq:stablepv}.
Lemma~\ref{lem:compdim} identifies each relative dimension with
the corresponding $D$. Here the polytope sets are put in the second copy,
which does not change excesses.

On the left use the pointwise
union of the two denominators: a sequence of pointwise sums splits
into two sequences, so $V_{T\cup U}=V_T+V_U$. By
Lemma~\ref{lem:padpv} it remains to show the following. Let
$D=D(\mathcal S(Q):\mathcal S(R))$ and
$D'=D(\mathcal S'(Q'):\mathcal S'(R'))$, both finite. Then for
every $L>0$,
\[
 L\lim_{\mathcal U}E_{\kappa^\times_iL}\big(\iota S_i\otimes\iota'S'_i:
   (\iota T_i\otimes\iota'S'_i)\cup(\iota S_i\otimes\iota'T'_i)\big)
 \le DD',
\]
where $S_i=\mathcal S_i(Q)$, $T_i=\mathcal S_i(R)$, and similarly
with primes.

Fix $L_0,L'_0>0$ and $\delta>0$. Since
$\lim_iE_{\kappa_iL_0}(S_i:T_i)\le D/L_0$, for almost all $i$
there is $y_i$ with $\rho(y_i)\le(D+\delta)/L_0$ and
$d_K(\langle S_i\rangle:\langle T_i\rangle+y_iF)\le\kappa_i(D+\delta)$.
Choose $y'_i$ in the same way. By Lemma~\ref{lem:elempv}(3) and
\eqref{eq:tensdimpv}, $L$ times the excess is at most
$L(D+\delta)/L_0+L(D'+\delta)/L'_0+(D+\delta)(D'+\delta)$. Let
$i\to\mathcal U$, then $L_0,L'_0\to\infty$, then $\delta\to0$.
\end{proof}

\begin{theorem}\label{thm:rankpv}
Under the hypotheses of Theorem~\ref{thm:productadmpv}, for all
rational polytopes $P\subset E_\R$, $P'\subset E'_\R$,
\begin{equation}\label{eq:rankVpv}
 \rank V^\times(P\times P')=\rank V(P)\,\rank V'(P'),\qquad
 \rank M^\times(P\times P')=\rank M(P)\,\rank M'(P').
\end{equation}
\end{theorem}

\begin{proof}
The empty case is trivial, so let $P,P'$ be nonempty. Choose
rational $t$ with $P\subseteq tB$ and $P'\subseteq tB'$. Write
$a=\rank V(P)$, $b=\rank V(tB)=v_t$, $a'=\rank V'(P')$,
$b'=\rank V'(tB')=v'_t$. By Lemma~\ref{lem:compdim},
\eqref{eq:stablepv} and Lemma~\ref{lem:padpv},
$\rank V^\times(tB\times tB')=bb'$. All ranks are finite and
additive by Lemma~\ref{lem:adddim}, and $V(\varnothing)=0$. Apply
Lemma~\ref{lem:relpv} three times:
\begin{enumerate}
\item $Q=P$, $Q'=P'$, $R=R'=\varnothing$ gives
$\rank V^\times(P\times P')\le aa'$.
\item $Q=tB$, $R=P$, $Q'=tB'$, $R'=\varnothing$ gives
$bb'-\rank V^\times(P\times tB')\le(b-a)b'$, so
$\rank V^\times(P\times tB')\ge ab'$.
\item $Q=P$, $R=\varnothing$, $Q'=tB'$, $R'=P'$ gives
$\rank V^\times(P\times tB')-\rank V^\times(P\times P')\le a(b'-a')$.
\end{enumerate}
Here we used $V^\times(P\times P')\subseteq V^\times(P\times tB')$.
Steps (2) and (3) give $\rank V^\times(P\times P')\ge aa'$. This
proves the first identity. For the second, note
$(P\times P')+B^\times/l=(P+B/l)\times(P'+B'/l)$ and apply
\eqref{eq:cont15} to all three systems.
\end{proof}

\begin{corollary}\label{cor:countpv}
Suppose in addition that $\Sigma$, $\Sigma'$ satisfy the
counting hypotheses \eqref{eq:polyup15}, \eqref{eq:polylow15} of
Corollary~\ref{cor:polytopes15}, with $v(P)=N_0([P]^d)/d!$ and
$v'(P')=N'_0([P']^{d'})/d'!$. Then for all nonempty rational $P$,
$P'$ the product polytope sets satisfy \eqref{eq:polyup15} and
\eqref{eq:polylow15} on $P\times P'$ with the value
$v^\times(P\times P')=v(P)v'(P')$. Also
\[
 \rank M^\times(P\times P')=\rank V^\times(P\times P')
                   =v(P)\,v'(P').
\]
\end{corollary}

\begin{proof}
Condition \eqref{eq:polyup15} says that
$D(\mathcal S(P):\varnothing)\le v(P)$. Lemma~\ref{lem:relpv}
with empty $R,R'$, read at the level of finite sets as in its
proof, gives \eqref{eq:polyup15} for the product. For
\eqref{eq:polylow15} let $L<v(P)v'(P')$, so $v(P),v'(P')>0$.
Choose $s<1$ with $L<s^2v(P)v'(P')$ and apply
\eqref{eq:prodexcpv} with $t=s$, $L_2=sv'(P')$ and
$L_1=L/(s^2v'(P'))<v(P)$. Both factor excesses tend to one by
\eqref{eq:polylow15}, so the product excess tends to one. The
rank statement is Theorem~\ref{thm:rankpv} together with the
first paragraph of the proof of Corollary~\ref{cor:polytopes15}.
\end{proof}

\begin{proposition}[Stairs]\label{prop:stairspv}
Under the hypotheses of Theorem~\ref{thm:productadmpv}, let
$D\subseteq D_1$ and $D'\subseteq D'_1$ be nonempty rational
polytopes. Then
\[
 V^\times(D\times D'_1)\cap V^\times(D_1\times D')
   =V^\times(D\times D').
\]
\end{proposition}

\begin{proof}
Monotonicity gives $\supseteq$. Let $d,d_1$ denote the ranks
of $V(D)$ and $V(D_1)$, and let $d',d'_1$ be the corresponding
ranks in the second factor. By
Theorem~\ref{thm:rankpv} the two modules on the left have ranks
$dd'_1$ and $d_1d'$, and $V^\times(D_1\times D'_1)$ has rank
$d_1d'_1$. Lemma~\ref{lem:relpv} with $(Q,R,Q',R')=(D_1,D,D'_1,D')$
bounds the rank of $V^\times(D_1\times D'_1)$ modulo the sum of
the two modules by $(d_1-d)(d'_1-d')$. By additivity the rank of
the intersection is at most
\[
 dd'_1+d_1d'-d_1d'_1+(d_1-d)(d'_1-d')=dd'.
\]
Thus the intersection has zero relative dimension over
$V^\times(D\times D')$. The latter is saturated by
Lemma~\ref{lem:sat15}, which proves equality.
\end{proof}

It follows that Lemma~\ref{lem:relpv} holds with equality.
Indeed the rank of the sum of its two denominator modules is
\[
 \rank V(R)\rank V'(Q')+\rank V(Q)\rank V'(R')
                      -\rank V(R)\rank V'(R')
\]
by the intersection just proved and Theorem~\ref{thm:rankpv}.
Subtract from $\rank V(Q)\rank V'(Q')$ and factor. This includes
empty lower polytopes, for which the corresponding terms vanish.
The same equality holds with $M$ in place of $V$ by
Proposition~\ref{prop:purepv}(1) below. Its proof uses only
the intersection for $V$ and the definition by enlargement.

\subsection{Iterated products and the product rule}\label{sec:c07-iterated}

\sectionopening{In this subsection, we iterate the product of
Subsection~\ref{sec:c07-productsystem} and prove the product
rule~\eqref{eq:powerrulepv} for the powers $\Sigma^{(p+1)}$ under
condition~(T) (Lemma~\ref{lem:classpv},
Corollary~\ref{cor:powerpv}). Condition~(T) is verified in
Corollary~\ref{cor:allpowerspv}.}

Let $\Sigma$ be an admissible system with central weights on the
realization $K\subseteq F$, or on an ultrapower
$K^{\mathcal W}\subseteq F^{\mathcal W}$ of it along a countable
index set, as for the rings of \S\ref{sec:finite16}. Put
$\Sigma^{(1)}=\Sigma$ on $F^{(1)}=F$. Let
$\Sigma^{(k+1)}=\Sigma^{(k)}\times\Sigma$ be formed in the ring
$F^{(k+1)}=\widetilde F$ of Theorem~\ref{thm:amalgampv}, with first
factor $\Sigma^{(k)}$ on $F^{(k)}$ and second factor $\Sigma$
embedded through its points (Lemma~\ref{lem:pointedpv}). By
Theorem~\ref{thm:amalgampv}(1), $F^{(k+1)}$ is again a site model
over the same $K$.

Only the second factor needs points for the construction, and it is always $\Sigma$ itself with the points of Lemma~\ref{lem:pointedpv}, so the construction iterates. The weights of
$\Sigma^{(k+1)}$ are central by Theorem~\ref{thm:amalgampv}(3). The weight
space of $\Sigma^{(p+1)}$ is $E^{\oplus(p+1)}$.

\paragraph{The class algebras.}
For a rational space $E$ let $\mathcal A_E$ be the algebra of
\S\ref{sec:nullity}, built on the symbols $[D]$ for differences $D$
of maxima of linear functions on $\mathrm{Hom}(E,\R)$, with
$[D+D']=[D]+[D']$ and no further relations; the relations of
Proposition~\ref{prop:testideals} are imposed only through the
functionals. Polytopes are identified with support
functions as in \S\ref{sec:laurent}. For the $i$-th coordinate inclusion
$\iota_i:E\to E^{\oplus(p+1)}$, pullback of functions $D\mapsto D\circ
\iota_i^{*}$ sends maxima of linear functions to maxima of linear
functions.

\begin{lemma}\label{lem:classpv}
Pullback induces algebra homomorphisms
$z\mapsto(z)_i:\mathcal A_E\to\mathcal A_{E^{\oplus(p+1)}}$, and
\[
 [P_0\times\cdots\times P_p]=\sum_i([P_i])_i .
\]
This is the compatibility of classes used in
Corollary~\ref{cor:powerpv}.
\end{lemma}

\begin{proof}
Pullback is additive on functions. It sends linear functions to
linear functions and effective functions to effective functions.
The support function of a product
polytope at a linear form $(\xi_0,\ldots,\xi_p)$ is
$\sum_i\max_{P_i}\xi_i$, which is the sum of the pulled back support
functions. Apply additivity of $[\cdot]$.
\end{proof}

\begin{corollary}\label{cor:powerpv}
$\Sigma^{(p+1)}$ is admissible with constants $v_t^{p+1}$. For
rational polytopes $P_0,\ldots,P_p\subset E_\R$,
\[
 \rank M^{(p+1)}(P_0\times\cdots\times P_p)=\prod_{i=0}^p\rank M(P_i).
\]
Assume moreover the counting hypotheses of
Corollary~\ref{cor:polytopes15} for $\Sigma$ with functional
$N_0$ of degree $d$. Let $\tau$ be a linear functional on
$\mathcal A_{E^{\oplus(p+1)}}$ that vanishes on all products of more
than some fixed number of symbols, so that $\tau(\exp z)$ is defined,
with
\begin{enumerate}
\item[(T)] $\tau(\exp[Q])=\rank M^{(p+1)}(Q)$ for every product
polytope $Q=P_0\times\cdots\times P_p$.
\end{enumerate}
Then for all $z_0,\ldots,z_p$ in the algebra generated by the
classes of rational polytopes,
\begin{equation}\label{eq:powerrulepv}
 \tau\Big(\prod_{i=0}^p(z_i)_i\Big)=\prod_{i=0}^pN_0(z_i),
 \qquad\text{in particular}\qquad
 \tau\Big(\prod_{i=0}^p(z)_i\Big)=N_0(z)^{p+1}.
\end{equation}
This is \eqref{eq:boxes} with all $n_u=0$.
\end{corollary}

\begin{proof}
Admissibility and the rank formula follow by induction from
Theorems~\ref{thm:productadmpv} and~\ref{thm:rankpv}, using
$B^{(k+1)}=B^{(k)}\times B$. Fix polytopes $P_{ij}$ and variables
$n_{ij}\in\mathbb Z_{\ge0}$, and put $Q_i=\sum_jn_{ij}P_{ij}$. By
Lemma~\ref{lem:classpv}, (T), the rank formula and
\eqref{eq:polycount} for $\Sigma$, which holds by
Corollary~\ref{cor:polytopes15},
\[
 \tau\Big(\exp\sum_{i,j}n_{ij}([P_{ij}])_i\Big)
   =\prod_iN_0\Big(\exp\sum_jn_{ij}[P_{ij}]\Big).
\]
With exponentials truncated at the top degree, both sides are
polynomials in the $n_{ij}$. They agree on all nonnegative
integers and hence coincide. The left side equals
$\tau(\prod_i(\exp\sum_jn_{ij}[P_{ij}])_i)$, since $(\cdot)_i$ is
an algebra map. Compare the coefficients of $\prod n_{ij}^{e_{ij}}$.
The factorials $\prod e_{ij}!$ cancel, which gives
\eqref{eq:powerrulepv} for monomials $z_i=\prod_j[P_{ij}]^{e_{ij}}$.
By multilinearity it holds in general.
\end{proof}

\subsection{Exactness of the product filtration}\label{sec:c07-exactness}

\sectionopening{In this subsection, we reduce the exactness of a
filtration to a rank identity (Proposition~\ref{prop:sumpv},
Corollary~\ref{cor:valexpv}), introduce condition~(X) on the
factors, and prove exactness for the product on boxes and on
segments in factor directions (Proposition~\ref{prop:purepv}). With
Proposition~\ref{prop:coverpv}, these are the ingredients of the gluing
argument in Subsection~\ref{sec:c07-gluing}.}

We now examine \eqref{eq:polyexact} for the product pieces on
\emph{all} rational polytopes of $W=E\oplus E'$. Write
$N(Q)=M^\times(Q)$ and $r(Q)=\rank N(Q)$. Translation by
$x^\times(w)$, $w\in W$, is an $R^\times$-isomorphism
$N(Q)\to N(Q+w)$, as in \S\ref{sec:lifts}. So $r(Q+w)=r(Q)$, and
$r(Q)\le r(Q')$ for $Q\subseteq Q'$.

\begin{proposition}[Sums]\label{prop:sumpv}
For any admissible system, if $P,Q$ are rational polytopes with
$P\cup Q$ convex then $M(P\cup Q)=M(P)+M(Q)$.
\end{proposition}

\begin{proof}
Lattice points of $(P\cup Q)+B/l=(P+B/l)\cup(Q+B/l)$ lie in one of
the two sets. So $V((P\cup Q)+B/l)=V(P+B/l)+V(Q+B/l)$ pointwise.
Hence $M(P\cup Q)\subseteq M(P+2B/l)+M(Q+2B/l)$, using
$V(X+B/l)\subseteq M(X+2B/l)$. The rank of the right side modulo
$M(P)+M(Q)$ is at most
$(\rank M(P+2B/l)-\rank M(P))+(\rank M(Q+2B/l)-\rank M(Q))$,
which tends to $0$ by \eqref{eq:cont15}. So $M(P\cup Q)$ has zero
relative dimension over $M(P)+M(Q)$. The latter is saturated by
Lemma~\ref{lem:sat15}, and the reverse inclusion is monotonicity.
\end{proof}

\begin{corollary}\label{cor:valexpv}
For an admissible system and $P\cup Q$ convex, the following are
equivalent: $M(P\cap Q)=M(P)\cap M(Q)$; and
$\rank M(P\cup Q)+\rank M(P\cap Q)=\rank M(P)+\rank M(Q)$.
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:sumpv} and additivity,
$\rank M(P\cup Q)=\rank M(P)+\rank M(Q)-\rank(M(P)\cap M(Q))$.
Also $M(P\cap Q)\subseteq M(P)\cap M(Q)$, and $M(P\cap Q)$ is
saturated.
\end{proof}

Say that an admissible system satisfies \emph{condition (X)} if
\begin{enumerate}
\item[(X1)] $M(P\cap Q)=M(P)\cap M(Q)$ for all rational polytopes
$P,Q$ with $P\cup Q$ convex, and
\item[(X2)] $\rank M(tB)=c\,t^d$ for all rational $t>0$, for some
$c\ge0$ and some integer $d\ge0$.
\end{enumerate}
Under the counting hypotheses of Corollary~\ref{cor:polytopes15},
(X1) holds by that corollary and (X2) by \eqref{eq:polycount}, with
$c=v(B)$. Condition (X) is all that the rest of this section uses
about the factors.

\begin{proposition}[Exactness on boxes and factor segments]
\label{prop:purepv}
Let $\Sigma,\Sigma'$ be admissible with a product ambient. Part~(1)
needs nothing more. Part~(2) assumes (X1) for the factor in whose
direction $u$ points.
\begin{enumerate}
\item For $D\subseteq D_1$, $D'\subseteq D'_1$:
$N(D\times D'_1)\cap N(D_1\times D')=N(D\times D')$.
\item For $\Pi=P\times P'$ and $u=(\varphi,0)$ or
$u=(0,\varphi')$, with $[0,u]$ the segment:
$N(\Pi+[0,u])\cap N(\Pi-[0,u])=N(\Pi)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Let $t>0$ be rational. Since $M^\times(Q)\subseteq
V^\times(Q+tB^\times)$ and
$(D+tB)\times(D'_1+tB')=D\times D'_1+tB^\times$, the left side lies
in
\[
 V^\times\big((D+tB)\times(D'_1+tB')\big)\cap
 V^\times\big((D_1+tB)\times(D'+tB')\big)
 =V^\times\big(D\times D'+tB^\times\big),
\]
by Proposition~\ref{prop:stairspv}. Intersecting over $t$ gives
$N(D\times D')$ by definition. The reverse inclusion is
monotonicity.

(2) Take $u=(\varphi,0)$. The four polytopes $\Pi$,
$\Pi\pm[0,u]$ and $\Pi+[-u,u]$ are products with second
factor $P'$. The union of $\Pi\pm[0,u]$ is $\Pi+[-u,u]$,
and their intersection is $\Pi$: if $p+a\varphi=q-b\varphi$
with $p,q\in P$ and $a,b\in[0,1]$, the point lies on the segment
$[p,q]$. By (X1) for $\Sigma$ and Proposition~\ref{prop:sumpv}, $\rank M$ is additive in the sense of
Corollary~\ref{cor:valexpv} for $P\pm[0,\varphi]$. Multiply by
$\rank M'(P')$ using Theorem~\ref{thm:rankpv}. This gives the rank
identity for $N$ on the four products. Conclude by
Corollary~\ref{cor:valexpv} applied to $N$.
\end{proof}

\begin{proposition}[Cover]\label{prop:coverpv}
For a rational polytope $Q$ and rational $s>0$ there is a finite
set $\Phi\subset Q$ of rational points with
$N(Q)\subseteq\sum_{u\in\Phi}N(u+sB^\times)$.
\end{proposition}

\begin{proof}
Choose a finite rational $\Phi\subset Q$ with
$Q\subseteq\Phi+(s/3)B^\times$. Every lattice point of
$Q+(s/3)B^\times$ lies in some $u+(2s/3)B^\times$. So
$N(Q)\subseteq V^\times(Q+(s/3)B^\times)\subseteq\sum_u
V^\times(u+(2s/3)B^\times)\subseteq\sum_uN(u+sB^\times)$.
\end{proof}

\subsection{The gluing argument}\label{sec:c07-gluing}

\sectionopening{In this subsection, we prove the gluing theorem for
the sums $\mathrm{tot}_t$ (Theorem~\ref{thm:gluepv}), by downward
induction on product subspaces, from
Proposition~\ref{prop:purepv} (through Lemma~\ref{lem:totpv}) and
two facts on lattices of submodules (Lemma~\ref{lem:latticepv}). It
is applied in Subsection~\ref{sec:c07-numbers}.}

We prove the intersection half of \eqref{eq:polyexact} for
$N=M^\times$ on all rational polytopes. Throughout this subsection
assume (X1) for $\Sigma$ and $\Sigma'$, so that
Proposition~\ref{prop:purepv} is available. Sets $A\subseteq W$ below consist of rational points.
Convexity means convexity over $\Q$. For $t>0$ put
\[
 n_t(u)=\sum_{0\le s<t,\ s\in\Q}N(u+sB^\times),\qquad
 \mathrm{tot}_t(A)=\sum_{u\in A}n_t(u).
\]
For convex $C$ let
$\operatorname{rec}C=\{w:\ c+qw\in C\ \text{for all }c\in C,\ q\in\Q_{\ge0}\}$.
Call a subspace $S\subseteq W$ a \emph{product subspace} if
$S=X\oplus Y$ with $X\subseteq E$ and $Y\subseteq E'$. Call
$w\in W$ a \emph{factor direction} if $w\in E\oplus0$ or
$w\in0\oplus E'$. Say that $C$ \emph{separates} $A_1$ and $A_2$ if
for all $a\in A_1$, $b\in A_2$ some $q\in[0,1]\cap\Q$ has
$qa+(1-q)b\in C$. Fix a basis of $W$ with coordinate functions
$\ell_1,\ldots,\ell_m$.

\paragraph{Basic properties of $n_t$.}
\begin{enumerate}
\item[(n1)] If $x\in n_t(u)$, then $x\in n_{t'}(u)$ for all $t'$
in a neighbourhood of $t$. Indeed $x\in N(u+s'B^\times)$ for some
rational $s'<t$.
\item[(n2)] For $s<t$ there is $\delta>0$ such that
$n_s(u)\subseteq n_t(v)$ whenever $|\ell_i(u-v)|\le\delta$ for all
$i$. Choose $\delta$ so that this coordinate box lies in
$\frac{t-s}2B^\times$, and use
$u+s'B^\times\subseteq v+(s'+\frac{t-s}2)B^\times$,
enlarging the radius on the right to a rational number below $t$
if necessary.
\item[(n3)] (Boxes.) If $0\ne x\in\mathrm{tot}_t(O\times O'+\mathrm{ray}(w))$,
where $O\subseteq E$, $O'\subseteq E'$ are convex,
$\mathrm{ray}(w)=\Q_{\ge0}w$ and $w$ may be $0$, then there are
polytopes $P\subseteq O$, $P'\subseteq O'$ (rational points
inside), a rational $s<t$ and an integer $k\ge0$ with
$x\in N((P+sB)\times(P'+sB')+[0,kw])$. Indeed write $x$ as a finite
sum of elements of $n_t(o_j+q_jw)$. Take $P,P'$ the convex hulls of
the coordinates of the $o_j$, $s$ the largest radius used, and
$k\ge\max q_j$. Monotonicity does the rest.
\item[(n4)] Conversely, if $P\subseteq O$, $P'\subseteq O'$ and
$s\in\Q$ with $0\le s<t$, then
$N((P+sB)\times(P'+sB'))\subseteq\mathrm{tot}_t(O\times O')$.
Apply Proposition~\ref{prop:coverpv} with rational radius
$0<\epsilon<t-s$. A rational point of $(P+sB)\times(P'+sB')$ is
$(\varphi+\beta,\varphi'+\beta')$ with $\varphi\in P$,
$\varphi'\in P'$ and $(\beta,\beta')\in sB^\times$ rational, so its
$\epsilon$-box lies in $(\varphi,\varphi')+(s+\epsilon)B^\times$.
\end{enumerate}

\begin{lemma}[Stairs and purity for $\mathrm{tot}$]\label{lem:totpv}
Let $O\subseteq E$ and $O'\subseteq E'$ be convex, and let $w$ be a
factor direction. Then
\[
 \mathrm{tot}_t(O\times E')\cap\mathrm{tot}_t(E\times O')
   \subseteq\mathrm{tot}_t(O\times O'),
\]
\[
 \mathrm{tot}_t(O\times O'+\mathrm{ray}(w))\cap
 \mathrm{tot}_t(O\times O'+\mathrm{ray}(-w))\subseteq\mathrm{tot}_t(O\times O').
\]
\end{lemma}

\begin{proof}
Both inclusions are immediate for $x=0$. Suppose $x\ne0$.
For the first inclusion, (n3) puts $x$ in
$N((P+sB)\times(P'+sB'))$ with $P\subseteq O$, and in
$N((Q+sB)\times(Q'+sB'))$ with $Q'\subseteq O'$. We may take a
common $s$ by monotonicity. Let $\hat P$ be the convex hull of
$P\cup Q$, inside $E$, and $\hat P'$ that of $P'\cup Q'$. By
monotonicity
$x\in N((P+sB)\times(\hat P'+sB'))\cap N((\hat P+sB)\times(Q'+sB'))$,
which equals $N((P+sB)\times(Q'+sB'))$ by
Proposition~\ref{prop:purepv}(1). Conclude with (n4).

For the second, (n3) gives
$x\in N(\Lambda_1+[0,kw])\cap N(\Lambda_2-[0,jw])$ with product
polytopes $\Lambda_1,\Lambda_2$ as in (n3), built from subsets of
$O$ and $O'$. Grow both to the product $\Lambda$ of the convex hulls
$\hat P\subseteq O$ and $\hat P'\subseteq O'$, with a common $s$
and $k=j$. Proposition~\ref{prop:purepv}(2) for the factor direction
$kw$ gives $x\in N(\Lambda)$. Conclude with (n4).
\end{proof}

\begin{lemma}[Two lattice facts]\label{lem:latticepv}
Let $a,b,c,d,Z$ be submodules of a module.
\begin{enumerate}
\item If $(a+b)\cap(c+d)\subseteq(a\cap c)+(b\cap d)$, then
$(a+c)\cap(b+d)\subseteq(a\cap b)+(c\cap d)$.
\item Let $(c_q)$ and $(r_q)$, $q\in A\cup B$ with $A,B$ finite, be
families of submodules each totally ordered by inclusion. Suppose
$c_a\cap c_b\cap r_a\cap r_b\subseteq Z$ for all $a\in A$,
$b\in B$. Then
\[
 \Big(\sum_{a\in A}c_a\cap r_a\Big)\cap
 \Big(\sum_{b\in B}c_b\cap r_b\Big)\subseteq Z .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $x=\alpha+\gamma=\beta+\delta$ with $\alpha\in a$,
$\gamma\in c$, $\beta\in b$, $\delta\in d$. Then
$\alpha-\beta=\delta-\gamma\in(a+b)\cap(c+d)$, so
$\alpha-\beta=e+f$ with $e\in a\cap c$ and $f\in b\cap d$. Now
$\alpha-e=\beta+f\in a\cap b$ and $\gamma+e=\delta-f\in c\cap d$.
Their sum is $x$.

(2) First the column inequality: for $p$ and finite $Q$,
\[
 c_p\cap\sum_{q\in Q}(c_q\cap r_q)\subseteq
 \sum_{q\in Q}r_q\cap c_p\cap c_q .
\]
Split $Q$ into $Q_1=\{q:c_p\subseteq c_q\}$ and its complement
$Q_2$, where $c_q\subseteq c_p$. Put
$R=\sum_{Q_2}c_q\cap r_q=\sum_{Q_2}r_q\cap c_p\cap c_q\subseteq c_p$.
If $Q_1$ is empty this proves the column inequality. Otherwise
by the modular law
$c_p\cap(\sum_{Q_1}c_q\cap r_q+R)\subseteq c_p\cap r_{q^*}+R$,
where $r_{q^*}$ is the largest $r_q$ with $q\in Q_1$. And
$c_p\cap r_{q^*}=r_{q^*}\cap c_p\cap c_{q^*}$.
Now induct on $A$. Let $\mathsf a=\sum_A c\cap r$,
$\mathsf b=\sum_Bc\cap r$, and adjoin $p$, with
$c_p\cap c_q\cap r_p\cap r_q\subseteq Z$ for $q\in B$. Apply the
column inequality to $c$ and then to the chains $r$ and
$c_p\cap c_q$, over $A\cup B$. This gives
\[
 c_p\cap r_p\cap(\mathsf a+\mathsf b)
 \subseteq\sum_{q\in A\cup B}c_p\cap c_q\cap r_p\cap r_q
 \subseteq\mathsf a+(Z\cap\mathsf b).
\]
Then by the modular law twice,
$(c_p\cap r_p+\mathsf a)\cap\mathsf b
\subseteq(\mathsf a+(Z\cap\mathsf b))\cap\mathsf b
=(\mathsf a\cap\mathsf b)+(Z\cap\mathsf b)\subseteq Z$, using the
induction hypothesis $\mathsf a\cap\mathsf b\subseteq Z$.
\end{proof}

\begin{theorem}[Gluing]\label{thm:gluepv}
If $C$ is convex and separates $A_1$ and $A_2$, then
$\mathrm{tot}_t(A_1)\cap\mathrm{tot}_t(A_2)\subseteq\mathrm{tot}_t(C)$.
\end{theorem}

\begin{proof}
For a product subspace $S$ let $\mathbf P(S)$ be the statement:
for all $t,A_1,A_2$ and all convex $C$ separating $A_1,A_2$ with
$S\subseteq\operatorname{rec}C$, the inclusion holds. We prove
$\mathbf P(S)$ assuming $\mathbf P(S')$ for every product subspace
$S'\supsetneq S$. This is a downward induction on $\dim S$, and the
theorem is $\mathbf P(0)$.

\proofstep{Step 1: the local case}
Let $A_1',A_2'$ be finite and separated by
a convex $O$. Suppose that for all $u,v\in A_1'\cup A_2'$ one of
$\pm(u_1-v_1,0)$ and one of $\pm(0,u_2-v_2)$ lies in
$\operatorname{rec}O$. Then
$\mathrm{tot}_t(A_1')\cap\mathrm{tot}_t(A_2')\subseteq\mathrm{tot}_t(O)$.
Put $X_u=\{\varphi:(\varphi-u_1,0)\in\operatorname{rec}O\}$ and
$Y_u=\{\psi:(0,\psi-u_2)\in\operatorname{rec}O\}$. These are convex
and, by hypothesis, totally ordered by inclusion. Put
$c_u=\mathrm{tot}_t(X_u\times E')$ and
$r_u=\mathrm{tot}_t(E\times Y_u)$. Since $u\in X_u\times Y_u$, we
have $\mathrm{tot}_t(A_1')\subseteq\sum_{a\in A_1'}c_a\cap r_a$, and
likewise for $A_2'$. For $a\in A_1'$, $b\in A_2'$ the chain property and
Lemma~\ref{lem:totpv} give
$c_a\cap c_b\cap r_a\cap r_b\subseteq
\mathrm{tot}_t((X_a\cap X_b)\times(Y_a\cap Y_b))$. Moreover
$(X_a\cap X_b)\times(Y_a\cap Y_b)\subseteq O$. For $(\varphi,\psi)$
in it, take $c=qa+(1-q)b\in O$. Then $(\varphi,\psi)-c$ is a
nonnegative combination of $(\varphi-a_1,0)$, $(\varphi-b_1,0)$,
$(0,\psi-a_2)$ and $(0,\psi-b_2)$, all in $\operatorname{rec}O$.
Conclude with Lemma~\ref{lem:latticepv}(2) and $Z=\mathrm{tot}_t(O)$.

\proofstep{Step 2: gluing in one direction}
Let $w$ be a factor direction
not in $S$, and put $S'=S+\Q w$, a product subspace. Let $O$ be
convex with $S\subseteq\operatorname{rec}O$, and put
$K_\pm=S+\mathrm{ray}(\pm w)$. Then
\[
 \mathrm{tot}_t(O+K_+)\cap\mathrm{tot}_t(O+K_-)\subseteq\mathrm{tot}_t(O).
\]

Let $x$ lie on the left. Write $Z=\mathrm{tot}_t(O)$ and
$O_L=O\cap\{|\ell_i|\le L\ \forall i\}$. By (n1) and finiteness
there are rational $s<t$ and $L$ with
$x\in\mathrm{tot}_s(O_L+K_+)\cap\mathrm{tot}_s(O_L+K_-)$. Take a
rational $\delta>0$ as in (n2). For integers $k_i\ge0$ we show by induction on $\sum_i k_i$
the following: for every convex $D\subseteq O_L$ with each
$\ell_i(D)$ in an interval $[\alpha_i,\alpha_i+\delta k_i]$ with
$\alpha_i$ rational,
$\mathrm{tot}_s(D+K_+)\cap\mathrm{tot}_s(D+K_-)\subseteq Z$.

The empty set contributes zero. If all $k_i\le1$ and
$D\ne\varnothing$, fix $o\in D$. By (n2),
$\mathrm{tot}_s(D+K_\pm)\subseteq\mathrm{tot}_t(o+K_\pm)$. Here
$o+S=(o_1+X)\times(o_2+Y)\subseteq O$ for $S=X\oplus Y$, so the
second inclusion of Lemma~\ref{lem:totpv} gives
$\mathrm{tot}_t(o+K_+)\cap\mathrm{tot}_t(o+K_-)\subseteq
\mathrm{tot}_t(o+S)\subseteq Z$.

Otherwise some $k_i\ge2$, with
$\ell_i(D)\subseteq[\alpha_i,\alpha_i+\delta k_i]$. Cut at the
rational value $r=\alpha_i+\delta$, so that the pieces below consist
of rational points: $D_\le=D\cap\{\ell_i\le r\}$,
$D_\ge=D\cap\{\ell_i\ge r\}$ and $D_==D\cap\{\ell_i=r\}$, all
convex. The first two fall under the induction hypothesis with
$k_i-1$. Put $a=\mathrm{tot}_s(D_\le+K_+)$,
$b=\mathrm{tot}_s(D_\le+K_-)$, $c=\mathrm{tot}_s(D_\ge+K_+)$ and
$d=\mathrm{tot}_s(D_\ge+K_-)$. Then
$\mathrm{tot}_s(D+K_+)=a+c$ and $\mathrm{tot}_s(D+K_-)=b+d$. Also
$a+b=\mathrm{tot}_s(D_\le+S')$ and $c+d=\mathrm{tot}_s(D_\ge+S')$,
since $K_+\cup K_-=S'$. The convex set $D_=+S'$ separates
$D_\le+S'$ from $D_\ge+S'$: for $p+k$ and $p'+k'$ choose $q$ with
$q\ell_i(p)+(1-q)\ell_i(p')=r$. Since $S'\subseteq\operatorname{rec}(D_=+S')$,
$\mathbf P(S')$ gives
\[
 (a+b)\cap(c+d)\subseteq\mathrm{tot}_s(D_=+S')
 =\mathrm{tot}_s(D_=+K_+)+\mathrm{tot}_s(D_=+K_-)\subseteq
 (a\cap c)+(b\cap d).
\]
By Lemma~\ref{lem:latticepv}(1),
$(a+c)\cap(b+d)\subseteq(a\cap b)+(c\cap d)\subseteq Z$. Since
$O_L$ is bounded, the claim applies to $D=O_L$, with rational
$\alpha_i\le-L$. Finally
$O+\mathrm{ray}(\pm w)\subseteq O+K_\pm$.

\proofstep{Step 3: assembly}
Let $C$ separate $A_1,A_2$ with
$S\subseteq\operatorname{rec}C$, and let
$x\in\mathrm{tot}_t(A_1)\cap\mathrm{tot}_t(A_2)$. Choose finite
$A_1'\subseteq A_1$ and $A_2'\subseteq A_2$ with
$x\in\mathrm{tot}_t(A_1')\cap\mathrm{tot}_t(A_2')$. Let $T$ be the finite
set of vectors $(u_1-v_1,0)$ and $(0,u_2-v_2)$ for
$u,v\in A_1'\cup A_2'$. For $F\subseteq T$ consider the statement
$\mathbf Q(F)$: for every convex $O\supseteq C$ with
$S\subseteq\operatorname{rec}O$ such that each $w\in T\setminus F$
has $w$ or $-w$ in $\operatorname{rec}O$, we have
$x\in\mathrm{tot}_t(O)$. $\mathbf Q(\varnothing)$ is Step 1. Suppose
$\mathbf Q(F)$ holds, and let $w\in T\setminus F$. Given $O$ as
in $\mathbf Q(F\cup\{w\})$, the sets $O_\pm=O+\mathrm{ray}(\pm w)$
are as in $\mathbf Q(F)$, so $x\in\mathrm{tot}_t(O_+)\cap\mathrm{tot}_t(O_-)$.
If $w\in S$ then $O_\pm=O$. Otherwise Step 2, which uses
$\mathbf P(S+\Q w)$, gives $x\in\mathrm{tot}_t(O)$. Thus
$\mathbf Q(T)$ holds. Apply it with $O=C$.
\end{proof}

\subsection{Exactness and the functional of the product}\label{sec:c07-numbers}

\sectionopening{In this subsection, we deduce from
Theorem~\ref{thm:gluepv} that the product filtration is exact on all
rational polytopes (Theorem~\ref{thm:exactpv}). We then construct the
functional $N^\times$ of the product by proving the polynomiality
needed in Theorem~\ref{thm:numberspv}, and iterate
(Corollary~\ref{cor:allpowerspv}), which completes the product rule
of Subsection~\ref{sec:c07-iterated}.}

\begin{theorem}[Exactness of the product]\label{thm:exactpv}
Assume (X1) for $\Sigma,\Sigma'$. For rational
polytopes $P,Q\subset W_\R$ with $P\cup Q$ convex,
\[
 N(P\cup Q)=N(P)+N(Q),\qquad N(P\cap Q)=N(P)\cap N(Q).
\]
Hence (V) holds: $r$ is a translation invariant valuation.
\end{theorem}

\begin{proof}
The sum is Proposition~\ref{prop:sumpv}. For the intersection we
may assume $P,Q\ne\varnothing$, and then $I=P\cap Q\ne\varnothing$.
The rational points of $I$ separate those of $P$ and $Q$. For
rational $a\in P$, $b\in Q$, the sets of $q\in[0,1]$ with
$qa+(1-q)b$ in $P$, resp.\ $Q$, are closed intervals with rational
endpoints, containing $1$, resp.\ $0$. Their union is $[0,1]$
because the segment lies in $P\cup Q$. So they share a rational
point. By Proposition~\ref{prop:coverpv},
$N(P)\subseteq\mathrm{tot}_t(P)$ and likewise for $Q$. By
Theorem~\ref{thm:gluepv},
$N(P)\cap N(Q)\subseteq\mathrm{tot}_t(I)\subseteq N(I+tB^\times)
\subseteq V^\times(I+2tB^\times)$ for every rational $t>0$. The
intersection over $t$ is $N(I)$ by definition. The reverse inclusion
is monotonicity. Then (V) follows from Corollary~\ref{cor:valexpv}.
\end{proof}

No zonotope step is needed: Theorem~\ref{thm:gluepv} applies
directly to $A_1=P$, $A_2=Q$, $C=P\cap Q$.

\begin{theorem}[Numbers for the product]\label{thm:numberspv}
Assume $\Sigma,\Sigma'$ have a product ambient and satisfy (X), with degrees $d,d'$ and constants
$c,c'$ in (X2), and put $n=d+d'$. There is a linear functional
$N^\times$ on the symbol algebra $\mathcal A_W$ of
\S\ref{sec:nullity}, vanishing off degree $n$ and on every product
containing the class of a linear function, with
\[
 \rank M^\times(Q)=N^\times(\exp[Q])=\frac{N^\times([Q]^n)}{n!}
 \qquad\text{for every rational polytope }Q\subset W_\R .
\]
Moreover, for $P\cup Q$ convex and $I=P\cap Q$,
\begin{equation}\label{eq:supportpv}
 N^\times\big(([P]-[I])([Q]-[I])\,z\big)=0\qquad(z\in\mathcal A_W).
\end{equation}
Consequently $\Sigma\times\Sigma'$ satisfies (X) with degree $n$ and
constant $cc'$, and \eqref{eq:polyexact} holds for both of its
filtrations. In place of \eqref{eq:polycount} it satisfies
\begin{equation}\label{eq:polycountpv}
 \rank M^\times(Q)=N^\times(\exp[Q])=\frac{N^\times([Q]^n)}{n!}
 \qquad\text{for every rational polytope }Q,
\end{equation}
with the functional $N^\times$ of this theorem in place of $N_0$ of
Proposition~\ref{prop:stripdegree}.
\end{theorem}

\begin{proof}
\proofstep{Valuation}
By Theorem~\ref{thm:exactpv}, $r$ satisfies
$r(P\cup Q)+r(P\cap Q)=r(P)+r(Q)$ whenever $P,Q,P\cup Q$ are
rational polytopes, with $r(\varnothing)=0$. It is defined on all
rational polytopes, not only those containing $0$, and is
invariant under translation by every rational vector of $W$.

\proofstep{Polynomiality}
We give a proof of the rational case of the polynomiality
principle associated with McMullen~\cite{McM77}. Use an auxiliary
real algebra with basis symbols $e_P$ for nonempty rational
polytopes, multiplication $e_P e_Q=e_{P+Q}$ and unit $e_{\{0\}}$.
Put $e_\varnothing=0$. Impose translation invariance under
rational vectors and the linear relations
\[
 e_{P\cup Q}+e_{P\cap Q}=e_P+e_Q\qquad(P\cup Q\text{ convex}).
\]
Their linear span together with the translation relations is an
ideal. Indeed adding a common polytope distributes over unions
and preserves the intersection in this formula, by the segment
argument at the end of this proof. Hence $r$ induces a linear
functional on the quotient. The function equal to one on
nonempty polytopes and zero on the empty set also descends,
since a convex union of two nonempty compact polytopes forces
them to meet.

\emph{Dissection.} Every finite linear relation among indicator
functions of rational polytopes holds among the $e_P$ as well.
To see this, enclose them in a rational box and cut it by the
finitely many rational hyperplanes defining them, including
equations for their affine spans. Such descriptions result by
eliminating the barycentric coefficients from the defining
equalities and inequalities: for each variable compare every
lower bound with every upper bound and keep the inequalities
independent of it. This preserves rationality and is equivalent
to existence of that variable.

For a nonempty relatively open cell of this partition use the
symbol of its closure minus the symbols already assigned to its
proper boundary cells, in increasing dimension. Equivalently,
these open-cell symbols can be constructed during the cuts.
Start with all relatively open faces of the box. When a cell is
cut across its relative interior, the three new open pieces
have symbols summing to the old symbol. Indeed apply the
two-piece relation to its closure and subtract the boundary
contributions, using the same assertion in lower dimensions.
On the cutting plane the two closed halves count each cell
twice and their intersection subtracts it once. Cells left
intact retain their symbols by the same boundary subtraction.
Applying the cuts to any of the original polytopes, starting
with its relatively open faces, therefore writes its symbol
as the sum over the cells it contains. These are the same
cells because all defining hyperplanes were included, and
their symbols depend only on their closures and boundary
partitions. The indicator relation now gives zero on each cell.

Consequently each $e_P$ is a finite linear combination of
simplex symbols. For detail, a positive-dimensional rational
polytope is covered by rational simplices with disjoint relative
interiors of full dimension in its affine span. Cone from the
average of its vertices to such covers of its facets, inducting
from points. The average lies strictly inside every proper
bounding inequality. In an irredundant inequality description
in the affine span, each inequality defines a facet: join the
average to a point violating that inequality alone to obtain
a boundary point strict in the other inequalities. Every ray
from the average through another point of the polytope reaches
a unique boundary point, proving coverage and disjointness of
the interiors. The faces have rational vertices by rational
slicing. Inclusion-exclusion for the cover now gives the
assertion by induction, since intersections of distinct simplices
have smaller dimension. The coefficients sum to one by the
constant valuation above.

\emph{Nilpotence.} For a simplex $P$ with $m$ vertices $v_i$,
the sets $v_i+(m-1)P$ cover $mP$: among the nonnegative
barycentric weights summing to $m$ at least one is at least one.
For a nonempty index set $J$ the intersection of the indicated
sets is $\sum_{i\in J}v_i+(m-|J|)P$, by uniqueness of these
weights. Inclusion-exclusion and translation invariance give
\[
       0=\sum_{j=0}^m(-1)^j\binom mj e_{(m-j)P}=(e_P-1)^m .
\]
For arbitrary $P$, $e_P-1$ is therefore a finite linear
combination of commuting nilpotents. It is nilpotent by
expanding a power larger than the sum of their nilpotence
indices.

For any fixed $P_1,\ldots,P_k$, expand
$\prod_i(1+(e_{P_i}-1))^{j_i}$ by the binomial theorem.
All sums truncate independently of the nonnegative integers
$j_i$. Applying the functional gives a polynomial for
$r(\sum_i j_iP_i)$. Applying the same proof to $P_i/m$
for a common positive denominator $m$ gives a polynomial in
the parameters $j_i/m$. It agrees with the first polynomial
on the nonnegative integer grid and hence identically, by
successive univariate root bounds. This proves polynomiality
on all nonnegative rational tuples.

\proofstep{Homogeneity}
Given $Q$, choose $w$ and an integer $k$ with
$Q\subseteq w+kB^\times$. For rational $t>0$,
$0\le r(tQ)\le r(tkB^\times)=cc'(tk)^n$, by monotonicity,
translation invariance, Theorem~\ref{thm:rankpv} and (X2). A polynomial in
$t$ bounded by $Ct^n$ for all small and all large $t$ is a
multiple of $t^n$. So $r(\sum\lambda_iP_i)$ is a form of degree
$n$ in the $\lambda_i$.

\proofstep{The functional}
When $n=0$ the constant value is $r(\{0\})$, by evaluating
at zero dilation, and we put $N^\times(1)=r(\{0\})$.
For $n>0$ put
$N^\times([P_1]\cdots[P_n])=\partial^n r(\sum\lambda_iP_i)/
\partial\lambda_1\cdots\partial\lambda_n$. This is symmetric and
additive in each argument under Minkowski sums, since the form in
$(\lambda_1,\lambda'_1,\ldots)$ restricts on the diagonal. It
therefore extends to differences of polytopes, which are the
elements of $\mathcal D$, and real-linearly to the degree $n$ part
of $\mathcal A_W$. Set $N^\times=0$ in other degrees. By
polarization, $N^\times([Q]^n)=n!\,r(Q)$. It vanishes when one
argument is linear, by translation invariance.

\proofstep{The support identity}
For any polytopes $\Delta_j$ and
$\Delta=\sum\lambda_j\Delta_j$, the sets $P+\Delta$ and $Q+\Delta$
have convex union $(P\cup Q)+\Delta$ and intersection $I+\Delta$.
Also $[P\cup Q]=[P]+[Q]-[I]$, since the support function of the
union is the maximum and that of $I$ the minimum
(\S\ref{sec:laurent}). With $\alpha=[P]-[I]$, $\beta=[Q]-[I]$ and
$x=[I]+[\Delta]$, (V) gives
$N^\times\big((x+\alpha+\beta)^n+x^n-(x+\alpha)^n-(x+\beta)^n\big)=0$.
Replace $P,Q,I$ by $sP,sQ,sI$; the union stays convex. Both sides
are polynomial in $s$ and in the $\lambda_j$. For $n<2$ the
support identity follows by degree alone. Otherwise put
$y=[\Delta]$, so after scaling $x=y+s[I]$. The coefficient
of $s^2$ in the identity is
$n(n-1)N^\times(y^{n-2}\alpha\beta)=0$, since terms involving
only one of $\alpha,\beta$ cancel. The polynomial identity
extends to arbitrary real $\lambda_j$, so $y$ ranges over the
whole real span of polytope classes. Polarization
gives \eqref{eq:supportpv}.

\proofstep{Consequences}
\eqref{eq:polycountpv} is the displayed
formula. (X1) for the product is Theorem~\ref{thm:exactpv}, and (X2)
follows from Theorem~\ref{thm:rankpv}:
$\rank M^\times(tB^\times)=\rank M(tB)\rank M'(tB')=cc't^n$. The
module half of \eqref{eq:polyexact} is Proposition~\ref{prop:sumpv}
with Theorem~\ref{thm:exactpv}.

For the algebra half, argue as in the
last paragraph of the proof of Corollary~\ref{cor:polytopes15}, which
uses only module exactness on rational polytopes and
Proposition~\ref{prop:strongonto15}. The product system satisfies
the hypotheses of Theorem~\ref{thm:lifts15} by
Theorem~\ref{thm:productadmpv}, so Proposition~\ref{prop:strongonto15}
applies to it.

Let $U=P\cup Q$ be convex and $I=P\cap Q$. For
every rational polytope $X$, $(P+X)\cup(Q+X)=U+X$ is convex and
$(P+X)\cap(Q+X)=I+X$. For the second identity, $\supseteq$ is clear.
Conversely let $z=p+x=q+x'$ with $p\in P$, $q\in Q$ and
$x,x'\in X$. The segment $[p,q]=[z-x,z-x']$ lies in $z-X$ by
convexity of $X$, and in $U$ by convexity of $U$. It is connected and
covered by the closed sets $P$ and $Q$, which it meets at $p$ and
$q$. So it meets $I$, at some $z-x''$ with $x''\in X$. Hence
$z\in I+X$.

If $a\in\mathcal A^\times(P)\cap
\mathcal A^\times(Q)$, then $aM^\times(X)\subseteq M^\times(P+X)\cap
M^\times(Q+X)=M^\times(I+X)$ for all such $X$, translates included.
So $a\in\mathcal A^\times(I)$ by the description of the algebra
filtration in \S\ref{sec:lifts}, which tests on all rational polytopes. If
$a\in\mathcal A^\times(U)$, then $aM^\times(B^\times/l)\subseteq
M^\times(P+B^\times/l)+M^\times(Q+B^\times/l)$ by
Proposition~\ref{prop:sumpv}. Proposition~\ref{prop:strongonto15}
with both coefficients one writes $a=c_1+c_2$ with
$c_1\in\mathcal A^\times(P)$ and $c_2\in\mathcal A^\times(Q)$.
\end{proof}

\begin{corollary}[All powers]\label{cor:allpowerspv}
Let $\Sigma$ be as at the start of Subsection~\ref{sec:c07-iterated}, with the
counting hypotheses of Corollary~\ref{cor:polytopes15} and functional
$N_0$ of degree $d$. Then for every $p\ge1$ the system
$\Sigma^{(p+1)}$ satisfies (X), \eqref{eq:polyexact} for both
filtrations and \eqref{eq:polycountpv} with a functional
$N^{(p+1)}$ of degree $(p+1)d$. Condition (T) of
Corollary~\ref{cor:powerpv} holds with $\tau=N^{(p+1)}$, which
vanishes above degree $(p+1)d$. Hence \eqref{eq:powerrulepv}
holds for all $p$.
\end{corollary}

\begin{proof}
$\Sigma$ satisfies (X) under the counting hypotheses. If
$\Sigma^{(k)}$ satisfies (X), apply Theorem~\ref{thm:numberspv} to
$\Sigma^{(k)}\times\Sigma$ in its product ambient. This gives (X)
for $\Sigma^{(k+1)}$, together with \eqref{eq:polyexact} and
\eqref{eq:polycountpv}. For (T), restrict \eqref{eq:polycountpv}
for $\Sigma^{(p+1)}$ to product polytopes.
\end{proof}

Theorem~\ref{thm:numberspv} does not need the inequalities
\eqref{eq:polyup15}, \eqref{eq:polylow15} for the factors on
non-product polytopes. It needs only (X), and (X) reproduces itself.
We do not claim those inequalities for $\Sigma^{(k)}$ on
non-product polytopes. Corollary~\ref{cor:countpv} gives them only
on product polytopes.

\paragraph{Later uses of the count.}
\eqref{eq:polycountpv} is \eqref{eq:polycount} with $N^\times$ in
place of $N_0$. Two uses of \eqref{eq:polycount} later in the
manuscript need only the displayed formula on all rational polytopes
and polynomiality in Minkowski parameters. They are the slice
summation in \S\ref{sec:laurent} and the monotonicity argument for
condition (P) in the section before \S\ref{sec:block30}. These apply
verbatim to $N^\times$.

The descent lemma before Corollary~\ref{cor:corner29}, the remark
following it, and Corollary~\ref{cor:corner29} itself require a
functional on the symbol algebra satisfying the linear and general
empty-intersection relations of \S\ref{sec:nullity}. By
Proposition~\ref{prop:relationsdgn} below, $N^\times$ satisfies these
relations. So these uses have the required relations; we
do not verify their remaining hypotheses for $N^\times$ here. Every use that requires $N_0$ to be the functional of Proposition~\ref{prop:stripdegree} is not covered. Condition (P) holds for $N^\times$ and $N^{(p+1)}$ by Remark~\ref{rem:mixedpowergl}.

\begin{remark}[Relations and citations]\label{rem:citepv}
McMullen's work~\cite{McM77} provides historical context.
The dissection argument above proves the polynomiality used
here directly. The growth bounds at zero and infinity select
the required homogeneous degree.

The relation used in Corollary~\ref{cor:polytopes15}, namely
$([P]-[I])([Q]-[I])=0$ under the functional, is
\eqref{eq:supportpv}. The vanishing on linear functions is translation
invariance. The general $k$-fold empty-intersection relations for $N^\times$
are not used for (X), for (T), or for \eqref{eq:polycountpv} and
\eqref{eq:polyexact}. They do hold: Proposition~\ref{prop:relationsdgn}
below derives them from Lemma~\ref{lem:shift30} applied to the product
module, using only (X1) for the factors, and that lemma does not depend
on this section. Condition (T)
holds for every $p$ by Corollary~\ref{cor:allpowerspv}. The cases of \eqref{eq:boxes} with some $n_u=1$ are not addressed. They are not needed: Theorem~\ref{thm:copiesgl} obtains \eqref{eq:powertop} through \eqref{eq:product30} and Proposition~\ref{prop:finite30}.
\end{remark}

\section{The supported implication for polytope systems}\label{sec:grp4}

\sectionopening{In this section, we prove the supported
implication~\eqref{eq:lefs116} of Corollary~\ref{cor:lefs116} for the
functionals $\chi_J$ attached to polytope systems, their products and their
iterated powers. Subsection~\ref{sec:degendgn} treats the case
where~\eqref{eq:nonzero104} fails; there one filtered module and the
positivity of lengths suffice. Subsections~\ref{sec:nondegnd}
and~\ref{sec:c08-products} treat the case where~\eqref{eq:nonzero104} holds.
The first isolates the ingredients of the argument of
\S\S\ref{sec:spec97}--\ref{sec:limit116} and verifies the one concerning the
coefficient ring. The second verifies the others for products and powers and
proves Theorem~\ref{thm:padnd} and Corollary~\ref{cor:padfullnd}.}

\subsection{The degenerate case of the supported implication}
\label{sec:degendgn}

\sectionopening{In this subsection, we prove the
implication~\eqref{eq:lefs116} when~\eqref{eq:nonzero104} fails, first for
an abstract numerical filtered pair (Theorem~\ref{thm:degenabsdgn},
Subsubsection~\ref{sec:c08-abstract}) and then for polytope systems
(Theorem~\ref{thm:paddgn}, Subsubsection~\ref{sec:c08-polysys}). The
hypotheses that remain are listed in Subsubsection~\ref{sec:c08-remaining};
the complementary case is treated in Subsections~\ref{sec:nondegnd}
and~\ref{sec:c08-products}.}

The implication \eqref{eq:lefs116} of Corollary~\ref{cor:lefs116} splits
according to the nonvanishing \eqref{eq:nonzero104}. If \eqref{eq:nonzero104}
fails, Corollary~\ref{cor:two106}(1) gives the conclusion without the growth
hypothesis. That corollary is stated under the hypotheses of
\S\ref{sec:eval101}: those of the final assertion of
Theorem~\ref{thm:base99}, namely the assumptions on rings and specializations of
\S\ref{sec:spec97}, the model of \S\ref{sec:lifts} with \eqref{eq:stable15},
and \eqref{eq:polyup15}--\eqref{eq:polylow15} under the hypotheses of
Corollary~\ref{cor:polytopes15}. These hypotheses are used there only to
produce the module $N$ of Proposition~\ref{prop:source101}, a single filtered
module whose lengths compute the functional.

We now isolate the ingredients of the degenerate case. It needs
one filtered module over the given algebra, with \eqref{eq:polyexact} and
finite lengths, whose length functional is the functional under test. It also
needs the nonnegativity of lengths in Proposition~\ref{prop:family106}. For the
polytope systems of \S\ref{sec:lifts}, their products and their iterated
powers (\S\ref{sec:productpv}), the module of the system itself has these properties.
The degenerate case then holds with none of the hypotheses of
\S\S\ref{sec:spec97}--\ref{sec:eval101} and without
Hypothesis~\ref{hyp:growth40}. The only hypotheses left are the defining
estimates of the model and the exactness condition~(X1) of
\S\ref{sec:productpv}.

\subsubsection{The abstract statement}\label{sec:c08-abstract}

Fix a nonzero rational vector space $E$ and an integer $r\ge0$. Put
$V=E\oplus\mathbb Z^r$, and let $J$ be a set of disjoint relation blocks as in
\S\ref{sec:block30}. Some coordinates may lie outside the blocks, and $J$ may be
empty. Write $\mathcal C(V)$ for the algebra of classes of divisors modulo the linear
and empty-intersection relations, as before Lemma~\ref{lem:shift30}.

\begin{definition}\label{def:pairdgn}
A \emph{numerical filtered pair} on $E$ is a filtered rational algebra
$\mathcal A$ on $E$ that satisfies the assumptions of \S\ref{sec:tests27} with
shift $\Delta$, together with a filtered $\mathcal A$-module $W$ that satisfies
the hypotheses of Lemma~\ref{lem:shift30} with $\Delta_W=0$. The lengths are
taken over a rational coefficient algebra $R$, which may act on the right. We
write $\mu_W$ for the functional of Lemma~\ref{lem:shift30}. Thus
$\mu_W(e^{[P]})=\ell W(P)$ for every rational polytope $P$ in $E$.
\end{definition}

Given such a pair, Theorem~\ref{thm:blocks30} gives the filtered algebra
$\mathcal A_J$ and module $W_J$ over $V$. They satisfy the multiplication and
translation rules, and \eqref{eq:polyexact} holds after the shifts
$\iota_*\Delta+S_J$ and $S_J$. By that theorem the functional of
Lemma~\ref{lem:shift30} for $W_J$, with $\Delta_{W_J}=S_J$, is the functional
$\chi_J$ of \eqref{eq:quot30} with $\mu=\mu_W$. Following
Proposition~\ref{prop:source101}, put
\begin{equation}\label{eq:shiftdgn}
   \chi(z)=\chi_J(e^{[S_J]}z),\qquad\text{so that}\qquad
   \ell W_J(S_J+P)=\chi(e^{[P]})
\end{equation}
for every polytope $P$ in $V$. For $r=0$ and $J=\varnothing$ we have $V=E$,
$\mathcal A_J=\mathcal A$, $W_J=W$, $S_J=0$ and $\chi=\chi_J=\mu_W$.

\begin{remark}\label{rem:family106dgn}
Proposition~\ref{prop:family106} holds for the algebra $\mathcal A_J$ of
Theorem~\ref{thm:blocks30} built from \emph{any} algebra $\mathcal A$ that
satisfies the assumptions of \S\ref{sec:tests27}, and for any family of
modules as in its statement. Its preamble and proof use only the following
ingredients:
\begin{itemize}
\item the assumptions of \S\ref{sec:tests27} for $\mathcal A_J$, which
Theorem~\ref{thm:blocks30} supplies;
\item the version of the tests for point groups in \S\ref{sec:map29};
\item the category construction in the proof of Theorem~\ref{thm:detect29};
\item Theorems~\ref{thm:enlarge20}, \ref{thm:support27} and \ref{thm:real19};
\item Proposition~\ref{prop:freyd19}.
\end{itemize}
The module $N$, the ring $D_3$ and the functional $\chi$ of
Proposition~\ref{prop:source101} first appear in \eqref{eq:lam106} and
Corollary~\ref{cor:two106}, after the proposition. Hence none of the
hypotheses of \S\S\ref{sec:spec97}--\ref{sec:eval101} enters the
proposition.
\end{remark}

Use the directions $\tau_1,\ldots,\tau_s$ of \S\ref{sec:degree104} with $s\ge1$,
the segments $I_j=[0,\tau_j]$, $f_j=[I_j]$, $Z=\sum_jI_j$ and
$A=\prod_jf_j$. Use the distinguished index $i$, effective divisors $D_0,D'_0$
with $D_0+D'_0=I_i$, and $\Theta=\prod_{j\ne i}f_j$ as in
Lemma~\ref{lem:label19} and \eqref{eq:local106}. The support ideals are those
of Theorem~\ref{thm:support27} for the algebra $\mathcal A_J$.

\begin{theorem}\label{thm:degenabsdgn}
Let $(\mathcal A,W)$ be a numerical filtered pair, and let $q$ be a polynomial
in divisors with
\begin{equation}\label{eq:premisedgn}
     \Theta q\in I_{D_0\wedge D'_0}(\mathcal A_J),\qquad \xi=\Theta[D_0]q .
\end{equation}
Suppose that \eqref{eq:nonzero104} fails for $\chi$, that is,
\begin{equation}\label{eq:degendgn}
     \chi(zA)=0\qquad\text{for every }z\in\mathcal C(V).
\end{equation}
Then $\chi(\xi z)=0$ and $\chi_J(\xi z)=0$ for every $z\in\mathcal C(V)$. In
particular the implication \eqref{eq:lefs116} holds for $\chi_J$, for every
$\phi$ whatsoever and not only for those with $A\phi\in I_{\rm all}(\mathcal A_J)$.
\end{theorem}

\begin{proof}
\proofstep{Step 1: one module for each translate} For a polytope $P$ in $V$, put
$W_P(Q)=W_J(S_J+P+Q)$. The pieces are submodules of the ambient module of
$W_J$. The inclusions, the action of $\mathcal A_J$ and the translations by
central units are inherited. Moreover \eqref{eq:polyexact} holds for $W_P$. If
$Q_1\cup Q_2$ is convex, then $(X+Q_1)\cup(X+Q_2)=X+(Q_1\cup Q_2)$ is convex and
$(X+Q_1)\cap(X+Q_2)=X+(Q_1\cap Q_2)$ for every polytope $X$. This is the
segment argument in the proof of Theorem~\ref{thm:numberspv}, and we apply it
with $X=S_J+P$. By \eqref{eq:shiftdgn},
\[
   \ell W_P(Q)=\mu_{W_P}(e^{[Q]}),\qquad
   \mu_{W_P}(z)=\chi(e^{[P]}z).
\]

All subquotients of finite sums of pieces of all the $W_P$ have finite length,
because they are subquotients of finite sums of pieces of $W_J$ (proof of
Theorem~\ref{thm:blocks30}). Thus the family $\{W_P\}$, closed under finite
direct sums, is a family of modules as in Proposition~\ref{prop:family106}. By
Remark~\ref{rem:family106dgn}, that proposition holds for the algebra
$\mathcal A_J$ built from any algebra as in \S\ref{sec:tests27}, with an
arbitrary rational coefficient algebra. For a right action take the
opposite algebra, which leaves submodules, maps and lengths unchanged.
The proposition uses \eqref{eq:local106} only
through \eqref{eq:premisedgn}.

\proofstep{Step 2: positivity for both signs} Proposition~\ref{prop:family106}
gives a polytope $H$, an integer $b\ge0$ and a real polynomial
$p(X)=\sum_{n=0}^ba_nX^n$. For every integer $\Lambda\ge1$ it also gives one
functor $\Phi$ on the family, with values in modules of nonnegative length, such
that
\begin{equation}\label{eq:posdgn}
 0\le\ell_{R'}\Phi W_P=\chi\big(e^{[P]}\nu_\Lambda\big),\qquad
 \nu_\Lambda=p(e^{[h_\Lambda]})+\Lambda^s\xi,\quad h_\Lambda=H+\Lambda Z .
\end{equation}
The premise \eqref{eq:premisedgn} also holds with $-q$ in place of $q$, since
the support ideals are ideals. So the same proposition gives data
$H',b',p'$ for which \eqref{eq:posdgn} holds with $-\xi$ in place of $\xi$. We
use only assertion~(1) of that proposition and the nonnegativity of length.
The injectivity and exactness assertions and the sign of $p(1)$ are not needed.

\proofstep{Step 3: the top coefficient} The symbols are additive, so
$[h_\Lambda]=[H]+\Lambda\sum_jf_j$. In $\mathcal C(V)$ we have $f_j^2=0$, since
the opposite segment has the same class and a disjoint positive locus
(Lemma~\ref{lem:label19}, or the first lines of the proof of
Proposition~\ref{prop:defect}). Hence
\[
  p(e^{[h_\Lambda]})=\sum_{n=0}^b a_ne^{n[H]}\prod_{j=1}^s(1+n\Lambda f_j).
\]
Therefore $\chi(e^{[P]}p(e^{[h_\Lambda]}))$ is a polynomial in $\Lambda$ of
degree at most $s$. Its coefficient of $\Lambda^s$ is
$\chi(e^{[P]}\gamma A)$ with $\gamma=\sum_na_nn^se^{n[H]}$, as in
\eqref{eq:lam106}. By \eqref{eq:degendgn}, applied to $z=e^{[P]}\gamma$, this
coefficient vanishes. The same holds for $H',b',p'$.

\proofstep{Step 4: the limit} Divide \eqref{eq:posdgn} by $\Lambda^s$. By Step 3,
\[
 0\le\Lambda^{-s}\chi\big(e^{[P]}p(e^{[h_\Lambda]})\big)+\chi(e^{[P]}\xi)
     =O(\Lambda^{-1})+\chi(e^{[P]}\xi),
\]
so $\chi(e^{[P]}\xi)\ge0$ as $\Lambda\to\infty$. The data for $-\xi$ give
$-\chi(e^{[P]}\xi)\ge0$. Hence
\[
            \chi(e^{[P]}\xi)=0\qquad\text{for every polytope }P\text{ in }V .
\]
This is the computation of Proposition~\ref{prop:limit19} in the degenerate
case, carried out for the translated family.

\proofstep{Step 5: spanning} Let $P_1,\ldots,P_k$ be rational polytopes and
$l_1,\ldots,l_k$ nonnegative integers. Then
$\chi(\xi e^{[\sum_ml_mP_m]})=0$. Since exponentials in finitely many directions
truncate in $\mathcal C(V)$, the left side is a polynomial in the $l_m$. Its
coefficient of $\prod_ml_m^{e_m}$ is $\chi(\xi\prod_m[P_m]^{e_m})/\prod_me_m!$,
so all these values vanish. Every divisor is a difference of maxima of finitely
many linear functions, that is, a difference of support functions of rational
polytopes. Hence the monomials in polytope classes span $\mathcal C(V)$, and
$\chi(\xi z)=0$ for all $z$. This is the interpolation used at the end of the
proof of Lemma~\ref{lem:shift30}. Finally
$\chi_J(\xi z)=\chi(\xi e^{-[S_J]}z)=0$, since $e^{[S_J]}$ is a unit.
\end{proof}

\begin{proposition}[A single box detects degeneracy]\label{prop:boxdgn}
Assume $V$ has finite rational rank $d$. Choose $v_1,\ldots,v_d$ in $V$
forming a basis of its rational span and put $B=\sum_{j=1}^d[-v_j,v_j]$.
For a numerical filtered pair set
\[
 c(P)=\chi(e^{[P]}A),\qquad
 C_B=\frac{1}{s!}\sum_{k=0}^s(-1)^{s-k}\binom{s}{k}
                 \ell W_J(S_J+B+kZ).
\]
Then $C_B=c(B)\ge0$, and for integers $m\ge1$,
\[
        0\le c(P)\le m^d C_B\qquad(P\subseteq mB).
\]
In particular \eqref{eq:degendgn} is equivalent to $C_B=0$.
If $C_B>0$, the same box satisfies \eqref{eq:nonzero104} and
$\ell W_J(S_J+P+kZ)\ge C_B k^s$ for every $P\supseteq B$ and
integer $k\ge0$.
\end{proposition}

\begin{proof}
For any list of segments $T_i$ in $V$ the function
\[
 (n_i)\longmapsto \ell W_J\Big(S_J+P+\sum_i n_iT_i\Big)
       =\chi\Big(e^{[P]}\prod_i(1+n_i[T_i])\Big)
\]
is affine in each variable separately by the square-zero calculation
of Step~3. Every coefficient is nonnegative. Indeed, to isolate the
coefficient indexed by a subset $F$, set all other variables to zero
and those in $F$ to $L$, divide by $L^{|F|}$ and let positive integers
$L$ tend to infinity. This also works for $F=\varnothing$.

With the $s$ segments $I_j$ and all variables equal to $k$, the coefficient
of $k^s$ is $c(P)$. Taking the $s$th forward difference at zero for $P=B$
gives $s!C_B=s!c(B)$, since each difference lowers a positive degree by
one and multiplies the leading coefficient by the old degree.
Inclusion of pieces and division by $k^s$ followed by passage to the
limit show that $c$ is increasing under inclusion. The nonnegative
coefficients give the asserted lower bound for $P\supseteq B$.

Now take $P=\{0\}$ and append the $d$ box segments to the list.
Extracting the product of the first $s$ variables and setting the
remaining variables to $m$ expresses $c(mB)$ as a polynomial of degree
at most $d$ with nonnegative coefficients. Thus $c(mB)\le m^d c(B)$.
Every polytope lies in some $mB$ by boundedness of the coordinates of
its finitely many vertices. If $C_B=0$, all $c(P)$ vanish, and Step~5
of Theorem~\ref{thm:degenabsdgn} with $A$ in place of $\xi$ gives
\eqref{eq:degendgn}. The converse follows by taking $z=e^{[B]}$.
\end{proof}

The test uses $s+1$ lengths with the shift $S_J$ retained throughout.
It decides which case applies to a given filtered pair. A positive
answer for $C_B$ supplies no normalized functional for the nondegenerate
implication.

\begin{remark}\label{rem:usesdgn}
The construction of the functors uses the filtered module structure.
Once \eqref{eq:posdgn} is available for both signs, the calculation uses
only numerical values on translates. It does not
use the detecting projections or the coefficient ring $D_3$ of
Theorem~\ref{thm:base99}, the evaluation of Laurent coordinates in
\S\ref{sec:eval101}, Theorem~\ref{thm:degree104}, or any growth estimate. In the
setting of \S\ref{sec:eval101} the module $N$ of
Proposition~\ref{prop:source101} has $\ell N(P)=\chi(e^{[P]})$ with the same
$\chi$. Theorem~\ref{thm:degenabsdgn} therefore contains
Corollary~\ref{cor:two106}(1) and the last sentence of
Corollary~\ref{cor:lefs116}, as soon as the filtered algebra $\mathcal A$ and
the module $M$ behind $W_0$ form a numerical filtered pair. The
representation $W_0=\Gamma(M(\cdot))$ in $D_3$ is not needed for this case.
\end{remark}

\subsubsection{Polytope systems}\label{sec:c08-polysys}

Use the notation of \S\ref{sec:productpv}. For a polytope system $\Sigma$, write
$\mathcal A_\Sigma=F^{\mathcal U}$ with the filtration $\mathcal A(P)$, and
$M_\Sigma$ with the pieces $M(P)$, both from \S\ref{sec:lifts}. The coefficient
ring is $R=K^{\mathcal D}$, acting on the right, and the length is
$\rank=\dim_R$.

\begin{lemma}\label{lem:padpairdgn}
Let $\Sigma$ be an admissible polytope system with nonzero weight space $E$ that
satisfies condition~(X1) of \S\ref{sec:productpv}. Then
$(\mathcal A_\Sigma,M_\Sigma)$ is a numerical filtered pair on $E$ with
$\Delta=0$. In particular there is a unique functional $\chi_\Sigma$ on
$\mathcal C(E)$ with
\[
     \chi_\Sigma(e^{[P]})=\rank M(P)\qquad\text{for every rational polytope }P,
\]
and $\chi_\Sigma$ vanishes on $I_{\rm all}(\mathcal A_\Sigma)$.
\end{lemma}

\begin{proof}
The structural assumptions of \S\ref{sec:laurent} other than exactness are verified
in the first paragraph of the proof of Proposition~\ref{prop:topnull}. These
are the following: the uncountable central scalar field
$k\subseteq K^{\mathcal U}\subseteq\mathcal A(0)$; the rank $\dim_R$, which is
additive by Lemma~\ref{lem:adddim} and finite on pieces by
Theorem~\ref{thm:lifts15}; the product inclusions; and the central units
$u(v)=x(v)$. Corollary~\ref{cor:polytopes15} is invoked there for
\eqref{eq:polyexact} and \eqref{eq:polycount}. Only \eqref{eq:polyexact} is
needed here, and we now deduce it from (X1).

For the module, the sum half of \eqref{eq:polyexact} is
Proposition~\ref{prop:sumpv} and the intersection half is (X1). For the
algebra, let $U=P\cup Q$ be convex and $I=P\cap Q$. If
$a\in\mathcal A(P)\cap\mathcal A(Q)$, then for every rational polytope $X$
\[
  aM(X)\subseteq M(P+X)\cap M(Q+X)=M(I+X).
\]
This uses (X1) for the convex union $(P+X)\cup(Q+X)=U+X$, whose intersection is
$I+X$. Hence $a\in\mathcal A(I)$, because the algebra filtration of
\S\ref{sec:lifts} is defined by testing on all polytopes. If
$a\in\mathcal A(U)$, then
$aM(B/l)\subseteq M(P+B/l)+M(Q+B/l)$ by Proposition~\ref{prop:sumpv}.
Proposition~\ref{prop:strongonto15}, with both coefficients equal to one,
writes $a=c_1+c_2$ with $c_1\in\mathcal A(P)$ and $c_2\in\mathcal A(Q)$. This
is the argument of the last paragraph of the proof of
Theorem~\ref{thm:numberspv}, which uses (X1) and nothing else. Thus the
assumptions of \S\ref{sec:tests27} hold with $\Delta=0$.

The module $M_\Sigma$ is a rational vector space, since $\Q$ is central in $F$.
The ring $R$ acts rationally linearly on the right, and right coefficients are
allowed by passing to the opposite ring, as in the proof of
Theorem~\ref{thm:detect29}. Subquotients of finite sums of pieces have finite
rank by additivity. Hence Lemma~\ref{lem:shift30} applies with $\Delta_W=0$ and
gives $\chi_\Sigma$ together with its vanishing on $I_{\rm all}$. Uniqueness is
part of that lemma.
\end{proof}

\begin{lemma}\label{lem:classdgn}
The hypotheses of Lemma~\ref{lem:padpairdgn} hold in each of the following
cases.
\begin{enumerate}
\item $\Sigma$ is admissible and satisfies \eqref{eq:polyup15} and
\eqref{eq:polylow15} with a common numerical functional $N_0$, as in
Corollary~\ref{cor:polytopes15}. In this case $\chi_\Sigma=N_0$ on
$\mathcal C(E)$.
\item $\Sigma\times\Sigma'$, where $\Sigma,\Sigma'$ are admissible, satisfy
(X1) and have a product ambient (Definition~\ref{hyp:ambientpv}). For site models,
Theorem~\ref{thm:amalgampv} supplies the ambient, with the following
conditions still required: $\Sigma'$ lives on a site model with nominal points,
and both factors satisfy (X1).
\item The iterated powers $\Sigma^{(p+1)}$, $p\ge1$, of a system $\Sigma$ as
at the start of Subsection~\ref{sec:c07-iterated} that satisfies (X1).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Corollary~\ref{cor:polytopes15} gives \eqref{eq:polyexact}, so (X1) holds.
Its functional satisfies the linear and empty-intersection relations, so it
descends to $\mathcal C(E)$. There it agrees with $\chi_\Sigma$ on all
$e^{[P]}$ by \eqref{eq:polycount}, and hence everywhere by the uniqueness in
Lemma~\ref{lem:shift30}.
(2) The product is admissible by Theorem~\ref{thm:productadmpv} and satisfies
(X1) by Theorem~\ref{thm:exactpv}, which assumes only (X1) for the factors.
(3) Use induction on $p$ with (2), as in Corollary~\ref{cor:powerpv}. The
product ambients are provided by Theorem~\ref{thm:amalgampv}, as in the
construction preceding Lemma~\ref{lem:classpv}. The second factor is always
$\Sigma$ embedded through its points (Lemma~\ref{lem:pointedpv}), and the
weights are central by the induction recorded there.
\end{proof}

\begin{theorem}\label{thm:paddgn}
Let $\Sigma$ be an admissible polytope system with nonzero weight space $E$ satisfying (X1), for instance in one of the cases of Lemma~\ref{lem:classdgn} or in case~(1$'$) of Theorem~\ref{thm:padnd}. Let $r\ge0$ and $J$ be as above. Let $\mathcal A_J$ and
$W_J$ be built by Theorem~\ref{thm:blocks30} from
$(\mathcal A_\Sigma,M_\Sigma)$, and let $\chi_J$ be given by \eqref{eq:quot30}
with $\mu=\chi_\Sigma$. Then for all data with \eqref{eq:premisedgn},
\[
  \chi_J(zA)=0\ \ \forall z\in\mathcal C(V)
  \quad\Longrightarrow\quad
  \chi_J(\Theta[D_0]q\,z)=0\ \ \forall z\in\mathcal C(V).
\]
In particular the conclusions of Corollary~\ref{cor:two106}(1) and of the last
sentence of Corollary~\ref{cor:lefs116} hold for this model. They are obtained
without the hypotheses of \S\S\ref{sec:spec97}--\ref{sec:eval101}, without
Hypothesis~\ref{hyp:growth40}, and in cases (2) and (3) without
\eqref{eq:polyup15}--\eqref{eq:polylow15} on non-product polytopes. For $r=0$
the statement reads: if $\chi_\Sigma(zA)=0$ for all $z\in\mathcal C(E)$ and
$\Theta q\in I_{D_0\wedge D'_0}(\mathcal A_\Sigma)$, then
$\chi_\Sigma(\Theta[D_0]q\,z)=0$ for all $z$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:padpairdgn} (whose hypotheses hold in each case of Lemma~\ref{lem:classdgn}), $(\mathcal A_\Sigma,M_\Sigma)$ is a numerical filtered pair with
$\mu_W=\chi_\Sigma$. Apply Theorem~\ref{thm:degenabsdgn}. Note that
\eqref{eq:degendgn} for $\chi=\chi_J(e^{[S_J]}\,\cdot\,)$ is equivalent to the
displayed hypothesis on $\chi_J$, because $e^{[S_J]}$ is a unit.
\end{proof}

\begin{proposition}\label{prop:relationsdgn}
Let $\Sigma,\Sigma'$ be admissible polytope systems with a product ambient, both
satisfying (X1), and write $W_\times=E\oplus E'$ for the weight space of the
product. Let $\nu_{\Sigma\times\Sigma'}$ be the functional of
Lemma~\ref{lem:padpairdgn} for $\Sigma\times\Sigma'$. It is defined on
$\mathcal C(W_\times)$, and therefore annihilates the linear and
empty-intersection relations. If moreover (X) holds for the factors, so that
the functional $N^\times$ of Theorem~\ref{thm:numberspv} is defined on the free
symbol algebra $\mathcal A_{W_\times}$, then $N^\times$ is the pullback of
$\nu_{\Sigma\times\Sigma'}$ to $\mathcal A_{W_\times}$. In particular
$N^\times$ annihilates the linear and empty-intersection relations of
\S\ref{sec:nullity}. The same holds for the functionals $N^{(p+1)}$ of
Corollary~\ref{cor:allpowerspv}.
\end{proposition}

\begin{proof}
The descent needs only (X1): by Lemmas~\ref{lem:padpairdgn}
and~\ref{lem:classdgn}(2), the product gives a numerical filtered pair, and
Lemma~\ref{lem:shift30} applied to it yields $\nu_{\Sigma\times\Sigma'}$ on
$\mathcal C(W_\times)$ with
$\nu_{\Sigma\times\Sigma'}(e^{[Q]})=\rank M^\times(Q)$. Condition (X2) is used
only to define $N^\times$.

Write $\pi:\mathcal A_{W_\times}\to\mathcal C(W_\times)$ for the quotient map.
Fix rational polytopes $P_1,\ldots,P_k$. For nonnegative integers $l_m$, both
$N^\times(\exp\sum_ml_m[P_m])$ and
$\nu_{\Sigma\times\Sigma'}(\pi\exp\sum_ml_m[P_m])$ equal
$\rank M^\times(\sum_ml_mP_m)$, by \eqref{eq:polycountpv} and by the defining
property of $\nu_{\Sigma\times\Sigma'}$. Both are polynomials in the $l_m$. The
first is a polynomial because $N^\times$ vanishes off degree $n$, and the
second because exponentials truncate by nilpotence in $\mathcal C(W_\times)$.
Comparing coefficients of $\prod_ml_m^{e_m}$, as in Step~5 of the proof of
Theorem~\ref{thm:degenabsdgn}, gives
$N^\times=\nu_{\Sigma\times\Sigma'}\circ\pi$ on monomials in polytope classes.
These monomials span $\mathcal A_{W_\times}$, since every divisor is a difference
of polytope support functions. Hence $N^\times$ vanishes on $\ker\pi$. For
powers use induction with Lemma~\ref{lem:classdgn}(3).

The argument is not circular: Lemma~\ref{lem:shift30},
Proposition~\ref{prop:testideals} and Theorem~\ref{thm:support27} do not depend
on \S\ref{sec:productpv}. The relations lie in $I_{\rm all}(\mathcal A^\times)$ by
Proposition~\ref{prop:testideals} and Theorem~\ref{thm:support27}, as used in
the proof of Lemma~\ref{lem:shift30}. 
\end{proof}

\subsubsection{The remaining hypotheses}\label{sec:c08-remaining}

Theorem~\ref{thm:paddgn} is independent of the construction of
\S\S\ref{sec:spec97}--\ref{sec:limit116}. It still assumes the following
properties of the given finite sets.
\begin{enumerate}
\item[(M1)] Admissibility: the ring and copy assumptions of \S\ref{sec:lifts},
and the estimates \eqref{eq:stable15} and \eqref{eq:narrow15}, with nonzero
weight space $E\ne0$. In cases (2) and (3) this is required for the factors,
together with a product ambient. For site models the ambient comes from
Theorem~\ref{thm:amalgampv}, and it still requires nominal points on the second
factor.
\item[(M2)] Exactness on intersections, condition~(X1) of
\S\ref{sec:productpv}, for $\Sigma$ or for the factors. In case (1) it follows
from \eqref{eq:polyup15}--\eqref{eq:polylow15}.
\end{enumerate}
The manuscript does not verify (M1) or (M2) for any arithmetic family of
finite sets. The realization in \S\ref{sec:lifts} verifies only the ring and
copy assumptions, and the remark after Corollary~\ref{cor:polytopes15}
records that constructing a system with the counting inequalities is a
separate problem.

Conditions (M1) and (M2) are the hypotheses under which the
polytope system gives a numerical filtered pair (Lemma~\ref{lem:padpairdgn}). They
are weaker than the requirements on a model in \S\S\ref{sec:laurent}
and~\ref{sec:lifts}, which also include the count \eqref{eq:polycount} with the
functional of Proposition~\ref{prop:stripdegree}. The degenerate case does not
use that count.

The premise \eqref{eq:premisedgn} is a hypothesis of the implication itself
and is not assumed separately. The nondegenerate case, where \eqref{eq:nonzero104} holds, is treated in \S\ref{sec:nondegnd} (Theorem~\ref{thm:padnd}), where Hypothesis~\ref{hyp:grid40}, used in Theorem~\ref{thm:grid40}, is derived and the remaining hypotheses are (N1)--(N3).

For the copy requirement before \eqref{eq:powertop}, the supported implication
\eqref{eq:rawline} is needed there only when \eqref{eq:onecase} holds
(Proposition~\ref{prop:onecase}). In the complementary degenerate case,
\eqref{eq:twice} already gives the required vanishing. Theorem~\ref{thm:paddgn}
shows that for a functional $\chi_J$ coming from a polytope system the degenerate
case of the full implication holds as well.

Identifying the functional $\chi_T$ of Proposition~\ref{prop:box} with such a $\chi_J$ requires the comparison of realizations in Corollary~\ref{cor:copytopnull}. Section~\ref{sec:gluegl} instead works with the functional $\chi_T$ of Proposition~\ref{prop:finite30} and supplies the comparison for the realizations of that proposition built on the powers of a polytope system (Corollary~\ref{cor:copycompatgl}, Theorem~\ref{thm:copiesgl}).

\subsection{The nondegenerate case: hypotheses and coefficient rings}
\label{sec:nondegnd}

\sectionopening{In this subsection, we begin the case
where~\eqref{eq:nonzero104} holds; Subsection~\ref{sec:degendgn} proved the
implication~\eqref{eq:lefs116} for polytope systems, their products and
their powers when it fails. We record what the argument of
\S\S\ref{sec:spec97}--\ref{sec:limit116} proves in this case and which of its
ingredients are hypotheses (Subsubsection~\ref{sec:c08-inputs}). The ingredient that
concerns the coefficient ring alone is Hypothesis~\ref{hyp:hardnd}
(Subsubsection~\ref{sec:c08-hard}). For the coefficient ring
$R_\Q^{\mathcal U}$ of the realization and its countable ultrapowers it is
supplied by Proposition~\ref{prop:amp97} (Proposition~\ref{prop:hardrealnd}).
Subsubsections~\ref{sec:c08-tests} and~\ref{sec:c08-opring} reduce its
stronger form for operator rings to a separation property in a lattice
(Lemma~\ref{lem:shtgroundnd}). The remaining ingredients are treated in
Subsection~\ref{sec:c08-products}.}

For coefficient rings other than these, Hypothesis~\ref{hyp:hardnd} remains a
hypothesis. All other ingredients are either proved in
Subsection~\ref{sec:c08-products} for products and powers or are stated as
explicit conditions on the given systems.

Throughout we use the notation of \S\ref{sec:degendgn}: the directions
$\tau_1,\ldots,\tau_s$ with $s\ge1$, $f_j=[[0,\tau_j]]$, $A=\prod_jf_j$, the
distinguished index $i$, effective divisors $D_0,D'_0$ with $D_0+D'_0=I_i$,
$\Theta=\prod_{j\ne i}f_j$, the point group $V=E\oplus\mathbb Z^r$ with blocks
$J$, the algebra $\mathcal A_J$, the shift $S_J$, the functional $\chi_J$ of
\eqref{eq:quot30} and $\chi(z)=\chi_J(e^{[S_J]}z)$ as in \eqref{eq:shiftdgn}.

\subsubsection{The ingredients of the argument}\label{sec:c08-inputs}

The statement to be proved is the following. Let $q$ satisfy the premise
\eqref{eq:premisedgn}, put $\xi=\Theta[D_0]q$, and suppose
\eqref{eq:nonzero104} holds for $\chi$. Then
\begin{equation}\label{eq:targetnd}
 A\phi\in I_{\rm all}(\mathcal A_J)\quad\Longrightarrow\quad
 \chi_J(\xi\phi)=0 .
\end{equation}
This is the second case of Corollary~\ref{cor:lefs116}. Its proof there has
four steps.
\begin{enumerate}
\item[(a)] Corollary~\ref{cor:two106}(2) reduces \eqref{eq:targetnd} to
$\lambda(e^{-[S_J]}\phi)=0$ for the limiting functional $\lambda$ of
\eqref{eq:lam106}. The reduction uses that $\chi_J$ vanishes on
$I_{\rm all}(\mathcal A_J)$ (Theorem~\ref{thm:blocks30}), so that the term
$\chi_J(\gamma A\phi)$ drops out. The data $H,b,p$ with $p(1)>0$ come from
Proposition~\ref{prop:family106}, and $\lambda$ is translation invariant along
every segment $I_j$.
\item[(b)] Theorem~\ref{thm:all116} constructs, from \eqref{eq:nonzero104}, a
representation of \S\ref{sec:reg39} for $\lambda$, including the rank lower
bound \eqref{eq:diff39}. It shows that this representation satisfies
Hypothesis~\ref{hyp:grid40}. The grid estimate is \emph{not} a hypothesis. It is
derived from Hypothesis~\ref{hyp:hard54} in the limiting ring $D_\infty$ by
Theorems~\ref{thm:hard54} and~\ref{thm:grid43}.
\item[(c)] Theorem~\ref{thm:grid40} combines Hypothesis~\ref{hyp:grid40} with
Hypothesis~\ref{hyp:growth40} for the given system. Via
Lemma~\ref{lem:growth40} it produces the auxiliary sets used in the proof of
Theorem~\ref{thm:window31}, and thus the conclusion of that theorem.
\item[(d)] The conclusion of Theorem~\ref{thm:window31}, applied as in the proof of
Corollary~\ref{cor:lefs116} with $z=e^{-[S_J]}\phi$, gives $\lambda(z)=0$.
\end{enumerate}

The ingredients of (a)--(d) are therefore of three kinds. The first kind is the
hypotheses of \S\ref{sec:eval101}, which produce the module $N$ of
Proposition~\ref{prop:source101}. The second is Hypothesis~\ref{hyp:growth40}
for the system. The third is Hypothesis~\ref{hyp:hard54} in the limiting ring.
We examine each in turn.

\paragraph{The hypotheses of \S\ref{sec:eval101}.} These are the hypotheses
of the final assertion of Theorem~\ref{thm:base99}. From the beginning of the
second subsection of \S\ref{sec:spec97} on, the construction uses only the
following:
\begin{enumerate}
\item[(R1)] the ring, copy and support assumptions of \S\S\ref{sec:lifts}
and~\ref{sec:prod36} for $K\subseteq F$;
\item[(R2)] the specialization property \eqref{eq:spec44} for $K\subseteq F$;
\item[(R3)] an equivariant embedding $\iota:K\to D_1$ as in the conclusion of
Proposition~\ref{prop:amp97};
\item[(R4)] the model of \S\ref{sec:lifts} with \eqref{eq:stable15} and
\eqref{eq:narrow15};
\item[(R5)] for the final assertion of Theorem~\ref{thm:base99},
\eqref{eq:polyup15}--\eqref{eq:polylow15} under the hypotheses of
Corollary~\ref{cor:polytopes15}.
\end{enumerate}
The particular matrix rings $K=R_\Q^{\mathcal U}$ and $F=R_{\Q(T)}^{\mathcal U}$
enter only through Proposition~\ref{prop:spec44}, which gives (R2), and
Proposition~\ref{prop:amp97}, which gives (R3). Lemma~\ref{lem:sourcend} below
shows that (R5) can be replaced by condition~(X1) of \S\ref{sec:productpv}.

\paragraph{Hypothesis~\ref{hyp:growth40}.} This is used in step~(c), and only
there. The passage to the limiting functional $\lambda$ in step~(a) does not
remove it. Lemma~\ref{lem:growth40} is the only source of the auxiliary set
$Z=V_*$ in the proof of Theorem~\ref{thm:grid40}, and the smallness
\eqref{eq:small40} of its products with copies of $N$ is what the grid
estimate is applied to. Hypothesis~\ref{hyp:array118} is \emph{not} used in
(a)--(d). It serves only in Theorem~\ref{thm:diag120} and
Corollary~\ref{cor:model120}, to verify Hypothesis~\ref{hyp:growth40} for the
counting model of \S\ref{sec:special117}. For a general polytope system,
Hypothesis~\ref{hyp:growth40} is a condition on the given finite sets of the
same kind as \eqref{eq:stable15} and \eqref{eq:narrow15}. We impose it on
the system and show below that it passes to products and powers.

\paragraph{Hard coefficients.} In \S\S\ref{sec:spec97}--\ref{sec:limit116},
Hypothesis~\ref{hyp:hard54} enters only through (R3). It is carried from
$D_1$ to $D_2$ (Lemma~\ref{lem:generic97}), to $D_3$
(Theorem~\ref{thm:base99}) and to $D_\infty$ by Corollary~\ref{cor:transfer54}.
It is consumed in step~(b), and nowhere else. We state (R3) as a single
hypothesis on the coefficient ring.

\subsubsection{Hard coefficients}\label{sec:c08-hard}

\begin{hypothesis}[Hard coefficients]\label{hyp:hardnd}
For the coefficient ring $K$ there are a complete ring $D_1$ satisfying the
assumptions of \S\ref{sec:reg39} and Hypothesis~\ref{hyp:hard54}, and an
equivariant unital rank-preserving embedding $\iota:K\to D_1$.
\end{hypothesis}

\begin{proposition}\label{prop:hardrealnd}
Hypothesis~\ref{hyp:hardnd} holds for $K=R_\Q^{\mathcal U}$, and for
$K^{\mathcal W}$ with $K=R_\Q^{\mathcal U}$ and $\mathcal W$ an ultrafilter
on a countable set.
\end{proposition}

\begin{proof}
For $K=R_\Q^{\mathcal U}$ this is Proposition~\ref{prop:amp97}. It rests on
Corollary~\ref{cor:ring96} and Theorem~\ref{thm:cross96}.

Let $\iota:K\to D_1$ be as there and $\mathcal W$ an ultrafilter on a
countable set $I$. For countable $I$ the restriction on families in the
definition of $D_1^{[\mathcal W]}$ is automatic, so
$D_1^{[\mathcal W]}=D_1^{\mathcal W}$. By Lemma~\ref{lem:extend44},
$D_1^{\mathcal W}$ satisfies the ring and support assumptions of
\S\ref{sec:reg39}. It is complete, since $D_1$ is. The diagonal
$D_1\to D_1^{\mathcal W}$ is unital, rank preserving and equivariant, because
permutations act coordinatewise and the rank is the $\mathcal W$-limit of the
coordinate ranks. Corollary~\ref{cor:transfer54} therefore transfers
Hypothesis~\ref{hyp:hard54} to $D_1^{\mathcal W}$ with the same $K_0$. Define
$\iota^{\mathcal W}:K^{\mathcal W}\to D_1^{\mathcal W}$ by
$[a_m]\mapsto[\iota(a_m)]$. It is well defined and rank preserving: the rank
of a class is the $\mathcal W$-limit of the coordinate ranks on both sides,
and $\iota$ preserves each coordinate rank. It is a unital ring homomorphism,
and it is equivariant, since $\iota$ is equivariant and permutations act
coordinatewise on both sides. A countable family $(\iota(a_m))$ has a common
countable support, the union of the supports of its terms.

For clarity, the same countable ultrapower also preserves the
specialization condition (R2) if it holds for $K\subseteq F$.
This is a separate assertion from the embedding just proved.
Write $s_j:F\to K$ and $\mathcal V$ on $J_0$ for the data of
\eqref{eq:spec44}. On $J_0^I$ choose an ultrafilter containing all
boxes $\prod_{m\in I}B_m$ with every $B_m\in\mathcal V$, possible since
finite intersections of boxes are nonempty. Choose one representative
$(x_m)$ per class $x\in F^{\mathcal W}$ and take the functions
\[
      x\longmapsto [s_{j_m}(x_m)]_{m\to\mathcal W},
         \qquad (j_m)\in J_0^I.
\]
For two lists, each coordinate rank distance after specialization
differs from the original distance by less than any prescribed
$\delta>0$ on a $\mathcal V$-large set. Taking their box bounds the
error after the $\mathcal W$-limit by $\delta$, proving isometry and
independence of representatives in the outer limit. The identical box
argument for ranks of the residuals for addition, multiplication, the
unit, fixing constants and each fixed permutation gives all identities
in \eqref{eq:spec44}. For each $x$, union over $m$ of the common
supports for $s_j(x_m)$ is countable and works for every tuple.
Thus no interchange of limits, or single specialization index working
at every coordinate, is required. This verifies only the specialization
part of (N1), and gives no growth bound (N2).
\end{proof}

The coefficient ring of the product ambient of Theorem~\ref{thm:amalgampv} is
$\widetilde K=K$. So for every iterated power of a system on the
realization, or on a countable ultrapower of it, the coefficient ring is
$R_\Q^{\mathcal U}$ or $(R_\Q^{\mathcal U})^{\mathcal W}$.
Proposition~\ref{prop:hardrealnd} then supplies Hypothesis~\ref{hyp:hardnd}.

\begin{lemma}\label{lem:siteregnd}
Let $K\subseteq F$ be a site model, with permutations acting on $K$ and
supports in the sense of \S\ref{sec:prod36}. Then $K$ satisfies the
assumptions of \S\S\ref{sec:reg39} and~\ref{sec:cell41}.
\end{lemma}

\begin{proof}
$K$ is regular with a rank function, complete, contains $\Q$ centrally and
carries a rank-preserving action of the permutations (\S\ref{sec:productpv}).
Every element has a countable carrier by (S1), and a carrier is a support by
(S2).

\emph{Assumption (1).} Let $z,w$ have disjoint countable supports $T,T'$
and carriers $C,C'$. Choose $g$ fixing $T$ pointwise and carrying $C\setminus
T$ into a countable set $X$. Choose $h$ fixing $T'$ pointwise and carrying
$C'\setminus T'$ into a countable set $Y$. Here $X,Y,T,T'$ are pairwise
disjoint, which is possible since $\Omega$ is uncountable. Then $gz=z$ is
carried by $gC\subseteq T\cup X$ and $hw=w$ by $hC'\subseteq T'\cup Y$, by
(S2). These carriers are disjoint, so (S3) gives $zw=wz$ and
$\rho(zw)=\rho(z)\rho(w)$.

\emph{Assumption (2).} The matrix units $e_{ij}=u_iv_j$ built from
\eqref{eq:matrix15} have size $n$ and satisfy $\sum_ie_{ii}=1$ and
$\rho(e_{ii})=\rho(p_n)=1/n$, because $v_iu_i=p_n$. They exist for every $n$
by Lemma~\ref{lem:constantchoice}. Here one uses the copy and conjugation properties of
Lemma~\ref{lem:sitepv}(2) as well as completeness and an idempotent of
rank strictly between $0$ and $1$.

\emph{Assumption (3).} This is (S6): the orthogonal unit $\theta\in K$ is
carried by a countable set disjoint from $S$, which is then a support
disjoint from $S$.

Completeness, required in \S\ref{sec:cell41}, is part of the definition of a
site model.
\end{proof}

\begin{remark}\label{rem:hardnd}
Hypothesis~\ref{hyp:hard54} asks for one constant $K_0\ge1$ and, for
arbitrarily large $n$, finite nonempty sets $I,\mathcal P$, permutations
$\pi_\alpha$ of $I$, words $s_j\in\{-1,1\}^n$ and a bounded flag $\nu$ on
$H^{\mathcal P}$ with $\mathcal N(\nu)\le1$. The flag must satisfy the
displacement bound \eqref{eq:word51} with $\xi=K_0/\sqrt n$ and the width
bound \eqref{eq:wide54}. The requirement that $\nu$ be fixed over a countable
set $T$, made before \eqref{eq:word51}, is vacuous. Every bounded flag has a
common countable set over which all its cuts are fixed (the subsection on
supports and closed conditions in \S\ref{sec:geo48}), and the
proof of Theorem~\ref{thm:hard54} chooses $T$ afresh. Allowing $I$ empty would
change nothing either: then $F_\epsilon\equiv0$ and \eqref{eq:wide54} fails.

A stronger form of Hypothesis~\ref{hyp:hardnd} takes $D_1=K$ and $\iota$ the
identity, that is, Hypothesis~\ref{hyp:hard54} for $D=K$. For a site-model
$K$ this makes sense by Lemma~\ref{lem:siteregnd}, and it implies
Hypothesis~\ref{hyp:hardnd}. The converse is not claimed.

This stronger form
follows from a separation property of the neutral scalars of $K$, namely the
power estimate of \S\ref{sec:twotest57}. In the ranked module $H=K_K$, there
is $a>0$ such that for every $\epsilon>0$ and arbitrarily large $l$ the
following holds. For every pair of integer matrix tests $g_1,g_2$ on $\{0,1\}^l$
with $k_j$ auxiliary binary coordinates, some admissible $X$ has $m_s(X)\ge a$ and
$a\,m_{g_j}(X)\le\epsilon+(k_j/l)^a$, with $m$ the normalized deficit of
\S\ref{sec:swap55}.

The intended argument is as follows. Theorem~\ref{thm:two57} assumes only
\S\S\ref{sec:reg39} and~\ref{sec:cell41}, so it applies to $D=K$ by
Lemma~\ref{lem:siteregnd}, or by Lemma~\ref{lem:shtgroundnd}(1) when $K$ is an operator ring as in Hypothesis~\ref{hyp:opringnd}. Lemma~\ref{lem:inttestsnd}(4) gives
Hypothesis~\ref{hyp:two57} with $c=a$, $\epsilon=a^3/256$ and $\eta^a\le\epsilon$.
The arithmetic gives $m_W\le a^2/256\le a/8$, $m_G\le(\epsilon+\eta^a)/a\le
a^2/128$ and $m_s\ge a$, and then $K_0=\max(1,2\sqrt M,2B/\kappa)$, with
$M$, $B$ and $\kappa$ as in the proof of Theorem~\ref{thm:two57}. The tests are those of Definition~\ref{def:testnd}. One caveat applies.
\begin{enumerate}
\item If the ring $K^\Sigma$ carrying $\Sigma$ (notation of Theorem~\ref{thm:padnd}) is not a site model (an abstract $K$ in case~(1), or
$\widetilde K\ne K$ in case~(2)), then the assumptions of \S\ref{sec:reg39}
for $K^\Sigma$ are an extra hypothesis.
\end{enumerate}
This stronger form is not needed in this section. Hypothesis~\ref{hyp:hardnd}
in the embedding form suffices, and Proposition~\ref{prop:hardrealnd}
supplies it in the cases of main interest.
\end{remark}

\subsubsection{Integer matrix tests}\label{sec:c08-tests}

The power estimate in Remark~\ref{rem:hardnd} and after
Theorem~\ref{thm:two57} quantifies over integer matrix tests. We fix the
meaning. Let $A=\{0,1\}^l$, $N=|A|=2^l$, and $k\ge0$. Put
$B=\{0,1\}^k$, so $|B|=2^k$ and $B$ is a single point when $k=0$.

\begin{definition}\label{def:testnd}
An \emph{integer matrix test on $\{0,1\}^l$ with $k$ auxiliary binary coordinates} is a
matrix $g\in M_{B\times A}(\mathbb Z)$ that is invertible over $\Q$. It
acts on $H^{B\times A}$ through the coordinates, so
$(gx)_{(b,u)}=\sum_{(b',v)}g_{(b,u),(b',v)}x_{(b',v)}$. More generally it
acts in the same way on $\mathcal L^{B\times A}$ for any abelian group $\mathcal L$. Its
deficit on an admissible $X\subseteq H^A$ is the normalized deficit
\[
 m_g(X)=\frac{d(gX^{[B]}:X^{[B]})}{|B|N},\qquad X^{[B]}=\bigoplus_{b\in B}X
\]
of \S\ref{sec:swap55}.
\end{definition}

The integer entries matter for two reasons. The action is defined over every
coefficient ring containing $\Q$ centrally, and over every ranked lattice.
It also commutes with any additive map applied coordinatewise. Invertibility
over $\Q$ makes \eqref{eq:motion55} available. The two tests used in
Theorem~\ref{thm:two57} are of this kind.

\begin{lemma}\label{lem:inttestsnd}
\begin{enumerate}
\item The Walsh matrix $W_{uv}=(-1)^{u\cdot v}$ on $A$ is an integer matrix
test on $\{0,1\}^l$ with $0$ auxiliary binary coordinates. Its deficit is the $m_W$ of
Hypothesis~\ref{hyp:two57}.
\item Every permutation $G$ of $\{0,1\}^{k}\times A$, acting on
$H^{\{0,1\}^k\times A}$ by permuting coordinates, is an integer matrix test
on $\{0,1\}^l$ with $k$ auxiliary binary coordinates. Its deficit is the $m_G$ of
Hypothesis~\ref{hyp:two57}.
\item The swap $s(u,v)=(v,u)$ on $A\times A$ satisfies $m_s(X)\le1$.
\item Suppose the power estimate holds with constant $a>0$. That is, for
every $\epsilon>0$ and arbitrarily large $l$, for every pair of integer
matrix tests $g_1,g_2$ on $\{0,1\}^l$ with $k_1,k_2$ auxiliary binary coordinates, some
admissible $X\subseteq H^A$ satisfies
\begin{equation}\label{eq:powernd}
 m_s(X)\ge a,\qquad a\,m_{g_j}(X)\le\epsilon+(k_j/l)^a\quad(j=1,2).
\end{equation}
Then $a\le1$, and Hypothesis~\ref{hyp:two57} holds with $c=a$ and any
$\eta>0$ such that $\eta^a\le a^3/256$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The entries are $\pm1$. Cancellation in pairs gives
$W^2=N\,\mathrm{id}$, so $W$ is invertible over $\Q$. Here $B$ is a point, so
$X^{[B]}=X$ and $m_W(X)=d(WX:X)/N$. This is the normalization of
\S\ref{sec:swap55} used in Lemma~\ref{lem:walsh55}.

(2) A permutation matrix has entries $0,1$, and its inverse is its transpose.
With $B=\{0,1\}^k$ the deficit is $d(GX^{[B]}:X^{[B]})/(2^kN)$. This is the
quantity in \eqref{eq:two57}, and the quantity to which
Lemma~\ref{lem:perm55} is applied in the proof of Theorem~\ref{thm:two57}.
There the auxiliary set of $G$ has $2^k$ elements and is identified with
$\{0,1\}^k$ in an arbitrary order. Changing the order conjugates $G$ by a
permutation of the $B$-coordinates. Such a conjugation maps $X^{[B]}$ to
itself, so the deficit does not change.

(3) $s$ is the permutation test on $A\times A$ with $B=A$, by (2) applied to
the identification $A=\{0,1\}^l$ as auxiliary set. Further
$d(Y:Z)\le\ell Y$, and $\ell(sX^{[A]})=\ell(X^{[A]})=N\ell X\le N^2$. So
$m_s(X)\le N^2/N^2=1$.

(4) By (3) and \eqref{eq:powernd}, $a\le m_s(X)\le1$. Fix
$\epsilon=a^3/256$ and $\eta>0$ with $\eta^a\le\epsilon$. Take $l$ from the
power estimate, $k_*=\lfloor\eta l\rfloor$, and a permutation $G$ of
$\{0,1\}^{k_*}\times A$. Apply \eqref{eq:powernd} to $g_1=W$ with $k_1=0$
and $g_2=G$ with $k_2=k_*$, which is legitimate by (1) and (2). The
resulting $X$ satisfies $m_s(X)\ge a=c$, and
\[
 m_W(X)\le\frac{\epsilon}{a}=\frac{a^2}{256}\le\frac a8,\qquad
 m_G(X)\le\frac{\epsilon+(k_*/l)^a}{a}\le\frac{\epsilon+\eta^a}{a}
 \le\frac{2a^3/256}{a}=\frac{a^2}{128}.
\]
Here we used $a\le1$ and $k_*/l\le\eta$. This is \eqref{eq:two57} with
$c=a$, for arbitrarily large $l$ and every permutation $G$.
\end{proof}

This verifies the numerical bounds in Remark~\ref{rem:hardnd}.
Its caveat about the ring assumptions still applies. The power-form paragraph
after Theorem~\ref{thm:two57} is carried out in full in
Lemma~\ref{lem:inttestsnd}(4).

\subsubsection{Operator rings}\label{sec:c08-opring}

Throughout, $\Omega$ is the set of sites of \S\ref{sec:lifts}, the infinite
binary sequences. It is uncountable, and $\mathcal G=\mathrm{Sym}(\Omega)$
as in \S\ref{sec:productpv}. A \emph{carrier} of an element on which
$\mathcal G$ acts is a countable $C\subseteq\Omega$ such that every
$g\in\mathcal G$ fixing $C$ pointwise fixes the element.

Let $\mathcal L$ be an abelian group. Suppose that for every finite set
$\mathcal J$ a family of \emph{admissible} subgroups of
$\mathcal L^{\mathcal J}$ is given, containing $\mathcal L^{\mathcal J}$
and $0$. The family is closed under finite sums and intersections, and under
images and inverse images by integer matrices. Suppose further that
admissible subgroups carry a real rank $\operatorname{rk}$ with
$\operatorname{rk}(X\times Y)=\operatorname{rk}X+\operatorname{rk}Y$ for direct
products and $\operatorname{rk}\mathcal L=1$. $\mathcal G$ acts on
$\mathcal L$ by additive automorphisms preserving admissibility and rank, and
every admissible subgroup has a carrier. We call such $\mathcal L$ a
\emph{ranked lattice}.

The \emph{operator ring} $\mathrm{Op}(\mathcal L)$ consists of the additive
maps $f:\mathcal L\to\mathcal L$ whose graph is admissible in
$\mathcal L^2$. Addition is pointwise, and the product is composition,
$fg=f\circ g$. Its rank is $\rho(f)=\operatorname{rk}(f\mathcal L)$, and
$\mathcal G$ acts by conjugation, $(gf)(x)=g(f(g^{-1}x))$.

For admissible
$X\subseteq\mathcal L^{\mathcal J}$ put
\[
 X^\sharp=\{(f_j)_{j\in\mathcal J}\in\mathrm{Op}(\mathcal L)^{\mathcal J}:\
 (f_j(x))_j\in X\text{ for all }x\in\mathcal L\}.
\]
With $fg=f\circ g$, $X^\sharp$ is a right $\mathrm{Op}(\mathcal L)$-submodule:
if $(f_j)\in X^\sharp$ and $h\in\mathrm{Op}(\mathcal L)$, then
$(f_j(h(x)))_j\in X$. For an integer matrix $g$,
$g(X^\sharp)\subseteq(gX)^\sharp$ holds automatically. The content of~(E)
below is the reverse inclusion, compatibility with sums, and
$\ell(X^\sharp)=\operatorname{rk}X$. Applied to $X=\mathcal L$, the last
condition is consistent with $\ell(K_K)=1$ only because
$\operatorname{rk}\mathcal L=1$.

For an admissible $X\subseteq\mathcal L^A$ and an integer matrix test $g$
with auxiliary set $B$, define the lattice deficit
\[
 m^{\mathcal L}_g(X)=\frac{\operatorname{rk}(gX^{[B]}+X^{[B]})
 -\operatorname{rk}(X^{[B]})}{|B|N},\qquad N=|A|.
\]
It uses only sums, images by integer matrices and rank.

\begin{hypothesis}\label{hyp:opringnd}
$K=\mathrm{Op}(\mathcal L)$ for a ranked lattice $\mathcal L$, and
$F\supseteq K$ is a second ring with a rank $\rho$ extending that of $K$ and
a $\mathcal G$-action extending that on $K$.
\begin{enumerate}
\item[(O1)] $K$ is a regular rank ring in the sense of \S\ref{sec:lifts}. It
is complete, contains $\Q$ centrally, and contains an element of rank
strictly between $0$ and $1$. $\mathcal G$ acts on $K$ by rank-preserving
ring automorphisms.
\item[(O2)] Every $z\in K$ has a carrier. Elements of $K$ with disjoint
carriers commute, and the rank of their product is the product of their
ranks.
\item[(O3)] If $g\in\mathcal G$ fixes a countable set $T$ pointwise and
$Z\subseteq K$ is countable, some unit $\theta\in K$, with a carrier
disjoint from $T$, satisfies $\theta z\theta^{-1}=gz$ for all $z\in Z$.
\item[(E)] For every finite $\mathcal J$, $X\mapsto X^\sharp$ maps admissible
subgroups of $\mathcal L^{\mathcal J}$ to admissible submodules of
$H^{\mathcal J}$, $H=K_K$. It commutes with finite sums and with images by
integer matrices, and $\ell(X^\sharp)=\operatorname{rk}X$.
\item[(i)] (Separation in the lattice.) The power estimate
\eqref{eq:powernd} holds with some $a>0$, with admissible
$X\subseteq\mathcal L^A$ and $m^{\mathcal L}$ in place of admissible
$X\subseteq H^A$ and $m$.
\item[(O1$_F$)] (The ring $F$.) $F$ is a regular rank ring containing $\Q$
centrally, and $\mathcal G$ acts on it by rank-preserving ring automorphisms.
\item[(O2$_F$)] (Carriers in $F$.) Every $z\in F$ has a carrier. Elements of
$F$ with disjoint carriers commute, and the rank of their product is the
product of their ranks.
\item[(ii$'$)] (Serving.) If $g\in\mathcal G$ fixes a countable set $T$
pointwise and $Z\subseteq F$ is countable, some unit $\theta\in K$, with a
carrier disjoint from $T$, satisfies $\theta z\theta^{-1}=gz$ for all
$z\in Z$. In addition, one of the following holds.
\begin{enumerate}
\item[(ii$'$a)] (Uniform serving.) The same holds with $Z$ replaced by the
set $F_C$ of all elements of $F$ carried by an arbitrary countable $C$.
\item[(ii$'$b)] (Involution.) $F$ has a rank-preserving involutive
anti-automorphism ${}^*$ that preserves $K$, fixes $\Q$ and commutes with
$\mathcal G$. Every element of $F$ has a Moore--Penrose inverse, and the
units $\theta$ above can be taken orthogonal.
\end{enumerate}
\item[(iv$_0$)] (Base points.) $K\subseteq F$ has nominal points
$(J,\mathcal V,p)$ in the sense of \S\ref{sec:productpv}, including
$\rho(p_\varpi(s))\to\rho(s)$, and these points respect carriers
(Definition~\ref{def:respectnd}). Nothing is assumed about points of rings
derived from $K\subseteq F$.
\end{enumerate}
\end{hypothesis}

\begin{lemma}\label{lem:shtgroundnd}
Assume (O1)--(O3), (E) and (i) of Hypothesis~\ref{hyp:opringnd}. Then:
\begin{enumerate}
\item $D=K$ satisfies the assumptions of \S\S\ref{sec:reg39}
and~\ref{sec:cell41}, with carriers as supports.
\item Hypothesis~\ref{hyp:two57} holds for $H=K_K$ with $c=a$ and any
$\eta>0$ such that $\eta^a\le a^3/256$.
\item Hypothesis~\ref{hyp:hard54} holds for $D=K$. Hence
Hypothesis~\ref{hyp:hardnd} holds for $K$ with $D_1=K$ and the identity
embedding.
\end{enumerate}
The hypotheses (O1$_F$), (O2$_F$), (ii$'$) and (iv$_0$) are not used.
\end{lemma}

\begin{proof}
(1) The ring part of \S\ref{sec:reg39} is (O1): a regular rank ring
containing $\Q$ centrally, with rank-preserving permutations. By (O2) every
element has a countable support, namely a carrier. Assumption~(1) of
\S\ref{sec:reg39} is the second sentence of (O2). Assumption~(3) is (O3)
applied to the finite list.

For assumption~(2) we first produce copies. Let $j_0,j_1:\Omega\to\Omega$
be the maps $w\mapsto0w$, $w\mapsto1w$ of \S\ref{sec:productpv}. For $z\in K$ with carrier $C$,
choose $h\in\mathcal G$ agreeing with $j_0$ on $C$. Such $h$ exists by the
extension argument of \S\ref{sec:lifts}, since $C$ is countable and $\Omega$
is uncountable. Put $\epsilon(z)=hz$, which has carrier $hC=j_0(C)$. If $h'$
also agrees with $j_0$ on $C$, then $h'h^{-1}$ fixes $j_0(C)$ pointwise, so
$h'z=hz$. Any two carriers lie in their union, so $\epsilon(z)$ does not
depend on the carrier either. For finitely many elements use a common
carrier and one $h$. Hence $\epsilon$ is a unital, rank-preserving ring
endomorphism of $K$. Define $\omega$ with $j_1$ in the same way. Then
$\epsilon(x)$ and $\omega(y)$ have the disjoint carriers $j_0(C)$ and
$j_1(D)$, so \eqref{eq:copies15} holds by (O2).

By construction the copies
satisfy (S4). The proof of Lemma~\ref{lem:sitepv}(2) uses only (S2), (S3),
(S4) and (S6), and it uses the unit of (S6) only through $\theta^{-1}$.
Here (S2) is the definition of a carrier, (S3) is (O2), (S4) holds by
construction, and (S6) is (O3). So that proof applies with $F=K$ and gives
assumptions~(1) and~(2) of \S\ref{sec:lifts} for $K\subseteq K$.

Lemma~\ref{lem:constantchoice} and the paragraph after it then apply to
$K=F$. They use completeness and an idempotent $xy$ of rank
$\rho(x)\in(0,1)$, which exists by regularity and (O1). They give the matrix
units \eqref{eq:matrix15}, hence assumption~(2), exactly as in
Lemma~\ref{lem:siteregnd}. Completeness, which \S\ref{sec:cell41} adds, is in
(O1).

(2) Let $g$ be an integer matrix test with auxiliary set $B$, and let
$X\subseteq\mathcal L^A$ be admissible. The subgroup $X^{[B]}$ is the sum
over $b\in B$ of the images of $X$ under the coordinate inclusions
$\mathcal L^A\to\mathcal L^{B\times A}$ at $b$. These inclusions are integer
matrices. By (E), $(X^{[B]})^\sharp=(X^\sharp)^{[B]}$ and
$(gX^{[B]})^\sharp=g(X^\sharp)^{[B]}$, and $\sharp$ carries the sum of these
two subgroups to the sum of the two submodules. Since
$\ell\circ\sharp=\operatorname{rk}$, and $d(Y:Z)=\ell(Y+Z)-\ell(Z)$ for
admissible submodules of finite length,
\[
 m_g(X^\sharp)=m^{\mathcal L}_g(X).
\]
So for every $X$ as in (i) the submodule $X^\sharp\subseteq H^A$ satisfies
\eqref{eq:powernd} in $H$, with the same tests and the same $a,\epsilon,l$.
Lemma~\ref{lem:inttestsnd}(4) gives Hypothesis~\ref{hyp:two57} for $H$.

(3) Theorem~\ref{thm:two57} assumes \S\S\ref{sec:reg39}
and~\ref{sec:cell41}, which hold by (1), and Hypothesis~\ref{hyp:two57},
which holds by (2). The permutation $G$ in its proof is a test in the sense
of Definition~\ref{def:testnd} by Lemma~\ref{lem:inttestsnd}(2), and $W$ is one
by Lemma~\ref{lem:inttestsnd}(1). So the theorem gives
Hypothesis~\ref{hyp:hard54} for $D=K$, with $K_0$ given by the constants of
its proof. The identity $K\to K$ is equivariant, unital and rank preserving,
so taking $D_1=K$ gives Hypothesis~\ref{hyp:hardnd}.
\end{proof}

\begin{proposition}[Transfer for images of operator matrices]\label{prop:imagentestnd}
Assume (O1)--(O3). Suppose the lattice rank of an image of a matrix
over $K$ is unchanged by invertible coordinate operations over $K$
on the ambient column space (acting by matrices on the left).
Suppose (i) holds with matrices $X=M\mathcal L^h$ for finite
rectangular matrices $M$ over $K$. Then the conclusions of
Lemma~\ref{lem:shtgroundnd} hold without assuming (E).
\end{proposition}

\begin{proof}
The graph of a finite matrix of operators is admissible. Impose each
entry's graph condition on the corresponding input and a new variable,
then impose the row sums and project away the new variables. These are
inverse images, intersections and images under integer matrices.
Thus all matrix images used below are admissible.

For $M$ with $r$ rows put $Y=M\mathcal L^h$. We claim
\[
       Y^\sharp=MK^h,\qquad \operatorname{rk}Y=\ell(MK^h).
\]
For the first equality choose a rectangular inverse $U$ with $MUM=M$
by splitting kernel and image over the regular ring
(Lemma~\ref{lem:split39}). Each column $f$ in $Y^\sharp$ satisfies
$MUf=f$ pointwise, and the reverse inclusion follows by evaluation.

For the second equality induct on $r$, starting with the zero module.
The first coordinate of $MK^h$ is a finitely generated right ideal
$eK$ with $e^2=e$. Take a column in the image with first entry $e$
and multiply on the right by $e$, obtaining $(e,v)$ with $ve=v$.
The invertible shear $(x,y)\mapsto(x,y-vx)$ sends the image onto
$eK\times NK^h$, where $N$ consists of the remaining rows of the
transformed matrix. Indeed $(e,0)$ is now in the image, so every first
entry can be removed independently. The same shear gives
$e\mathcal L\times N\mathcal L^h$ on the lattice side: the column
$(e,0)$ is a combination of transformed columns over $K$, and the
first row is fixed by left multiplication by $e$. By invariance and
product additivity the first factor contributes
$\operatorname{rk}(e\mathcal L)=\rho(e)=\ell(eK)$ on both sides.
Induction handles the other factor.

Apply the claim to the block diagonal repetition of $M$ over $B$,
to its left multiple by $g$, and to the horizontal concatenation of
these two matrices. Their images are the repeated subgroup, its
transform and their sum. The two ranks in the normalized deficit
therefore agree with the corresponding module lengths, including for
the swap. Lemma~\ref{lem:inttestsnd}(4) and Theorem~\ref{thm:two57}
now apply as before. Only invariance under the displayed shears was
used. Neither existence of such matrices nor this invariance is
part of the bare definition of a ranked lattice.
\end{proof}

\begin{remark}\label{rem:shtgroundnd}
In the intended application $\mathcal L$ and a second ranked lattice
$\mathcal S\supseteq\mathcal L$ are given. $K=\mathrm{Op}(\mathcal L)$ and
$F=\mathrm{Op}(\mathcal S)$, with $K$ embedded in $F$ by extending
operators. No matrix realization of $\mathcal L$ or $\mathcal S$ is assumed.

Item~(3) of Lemma~\ref{lem:shtgroundnd} supplies (N3) of
Theorem~\ref{thm:padnd} only when $K^\Sigma=K=\mathrm{Op}(\mathcal L)$,
that is, in cases~(1), (1$'$) and~(3), and in case~(2) only when
$\widetilde K=K$. It supplies neither (N1) nor (N2).

The lemma does not make $K\subseteq F$ a site model. That is done by
Proposition~\ref{prop:opsitend} below, from (O1)--(O3), (O1$_F$),
(O2$_F$), (ii$'$) and (iv$_0$). This paper does not prove (i), (O1$_F$),
(O2$_F$), (ii$'$) or (iv$_0$) for this pair.
\end{remark}

\begin{proposition}\label{prop:opsitend}
Assume (O1)--(O3), (O1$_F$), (O2$_F$), (ii$'$) and (iv$_0$) of
Hypothesis~\ref{hyp:opringnd}. Give $F$ the copies $\epsilon(z)=hz$ and
$\omega(z)=h'z$, where $h$ agrees with $j_0$ and $h'$ with $j_1$ on a
carrier of $z$, as in the proof of Lemma~\ref{lem:shtgroundnd}(1). Let
$\Sigma$ be a system on $K\subseteq F$.
\begin{enumerate}
\item Under (ii$'$b), $K\subseteq F$ is a site model with $\Lambda=\Q$ and
nominal points that respect carriers. Theorem~\ref{thm:amalgampv} and
Proposition~\ref{prop:amalgpointsnd} apply with $\Sigma$ as the second
factor and as the base system of the iterated construction. The proof of
Corollary~\ref{cor:powerpointsnd} applies, with (iv$_0$) in place of
Lemma~\ref{lem:realrespectnd} at $k=1$.
\item Under (ii$'$a), the same conclusions hold with the involution deleted
from the definition of a site model, with ``orthogonal unit'' read as
``unit'', $\theta^*$ as $\theta^{-1}$, (S5) omitted, and
$\widetilde F:=P$ in Theorem~\ref{thm:amalgampv}. Each $F^{(k)}$ of the
iterated construction with second factor $\Sigma$ on $K\subseteq F$ again
satisfies (ii$'$a) for the carriers of Theorem~\ref{thm:amalgampv}(1).
\end{enumerate}
\end{proposition}

\begin{proof}
\proofstep{Common part} (S1) and (S3) are (O2$_F$). The elements carried by $C$
form a subring containing $\Q$, because carriers are supports. (S2) holds
because carriers are supports. The copies are well defined, unital,
rank-preserving ring maps preserving $K$, by the argument in
Lemma~\ref{lem:shtgroundnd}(1). That argument used only that carriers are
supports. This gives (S4). (S6) is (ii$'$). (S7) holds for $\Lambda=\Q$.

The ring assumptions are (O1), (O1$_F$) and the standing assumption that $\rho$ and the $\mathcal G$-action on $F$ extend those on $K$ (so $\mathcal G$ preserves $K$). They
include completeness of $K$ and an idempotent of rank strictly between $0$
and $1$, both from (O1). The swap lemma of Theorem~\ref{thm:amalgampv} applies
(S6) only with $Z\subseteq K$, which is (ii$'$) for such $Z$ (under (ii$'$a) a unit as in (O3) suffices). The points and respect of
carriers are (iv$_0$).

(1) The involution, Moore--Penrose inverses and orthogonal units are given
by (ii$'$b). If $g$ fixes a carrier $C$ of $z$ pointwise, then
$g(z^*)=(gz)^*=z^*$, because ${}^*$ commutes with $\mathcal G$. So $C$
carries $z^*$, and the subring in (S1) is stable under ${}^*$.
Moore--Penrose inverses are unique, by the uniqueness argument of
Lemma~\ref{lem:sitepv}(4), which uses only the involution. Hence
$g(z^+)=(gz)^+$. If $g$ fixes $C$ pointwise, then $g(z^+)=z^+$, so $C$
carries $z^+$. This is the carrier clause of (S5).

(2) Replace $\theta^*$ by $\theta^{-1}$ throughout. Then the proofs of
Lemma~\ref{lem:sitepv}(1)--(3) and of the swap lemma go through
unchanged. Now let $P$ be as in Theorem~\ref{thm:amalgampv}.

\proofstep{$P$ is regular} Let $a=[a_\varpi]$ be carried by $C$, and fix a
countably infinite $C'\subseteq\Omega\setminus C$. By regularity of the
first factor ((O1$_F$) for $F$, item~1 of Theorem~\ref{thm:amalgampv} for
$F^{(k)}$) each $a_\varpi$ has a generalized inverse $y_\varpi$, carried by some countable
$D_\varpi$. Choose $h_\varpi\in\mathcal G$ that fixes $C$ pointwise and
maps $D_\varpi\setminus C$ injectively into $C'$. It exists by the
extension argument of \S\ref{sec:lifts}, since domain and image are
countable. Then $h_\varpi a_\varpi=a_\varpi$. So $h_\varpi y_\varpi$ is a
generalized inverse of $a_\varpi$ carried by $C\cup C'$, and
$[h_\varpi y_\varpi]$ is a generalized inverse of $a$ in $P$. The same
device supplies the generalized inverses used in the orthogonal-additivity
argument for the rank on $P$. Finitely many elements carried by $C$ get
generalized inverses with the common carrier $C\cup C'$.

\proofstep{$P$ satisfies (ii$'$a)} Let $g$ fix a countable $T$ pointwise, and
let $C$ be countable. Take $\theta$ from (ii$'$a) in $F$ for $(g,T,C)$.
Then $\theta a_\varpi\theta^{-1}=ga_\varpi$ for every family carried by
$C$, at every coordinate. So $\theta a\theta^{-1}=ga$ for every $a\in P$
carried by $C$. Hence every element of $P$ is served, and
$\widetilde F=P$.

The rest of the proof of Theorem~\ref{thm:amalgampv} is as written, with
the swap lemma no longer needed. This covers (S1)--(S4) and (S6) for $P$,
$\iota,\iota'$, (A1)--(A4) and item~3. The paragraph proving stability
under ${}^+$ is deleted. Proposition~\ref{prop:amalgpointsnd} already works
in $P$. By induction every $F^{(k)}$ is regular and satisfies (ii$'$a), with
``carried by $C$'' as in Theorem~\ref{thm:amalgampv}(1).
\end{proof}

\subsection{The nondegenerate case for products and powers}
\label{sec:c08-products}

\sectionopening{In this subsection, we verify the ingredients listed in
Subsection~\ref{sec:nondegnd} other than Hypothesis~\ref{hyp:hardnd}, and
prove the nondegenerate case. Lemma~\ref{lem:sourcend} replaces the counting
inequalities by condition~(X1) in the construction of the module $N$.
Proposition~\ref{prop:growthprodnd} and Corollary~\ref{cor:growthpowernd}
carry Hypothesis~\ref{hyp:growth40} to products and powers, and
Proposition~\ref{prop:amalgpointsnd} and Corollary~\ref{cor:powerpointsnd}
give the specialization property~\eqref{eq:spec44} for them. These combine
in Theorem~\ref{thm:padnd}, and, with Theorem~\ref{thm:paddgn} of
Subsection~\ref{sec:degendgn}, in Corollary~\ref{cor:padfullnd}.}

\subsubsection{The module without the counting inequalities}

\begin{lemma}\label{lem:sourcend}
Let $\Sigma$ be an admissible polytope system on $K\subseteq F$ with nonzero
weight space $E$. Suppose it satisfies (X1), (R1), (R2) and
Hypothesis~\ref{hyp:hardnd}. Then Theorem~\ref{thm:base99} holds, including
its final assertion: the pieces $W_0(P)=\Gamma(M(P))$ have lengths
$\rank M(P)$ and satisfy the convex-union exactness of \eqref{eq:polyexact}.
Proposition~\ref{prop:source101} holds with $\mu=\chi_\Sigma$ of
Lemma~\ref{lem:padpairdgn} in place of $\mu=N_0$. In case~(1) of
Lemma~\ref{lem:classdgn} this is the original statement, since
$\chi_\Sigma=N_0$ there.
\end{lemma}

\begin{proof}
Admissibility gives (R4), and Hypothesis~\ref{hyp:hardnd} is (R3). So the
constructions of \S\S\ref{sec:spec97}--\ref{sec:many100}, and with them
everything in Theorem~\ref{thm:base99} except its final assertion, are
available. In particular \eqref{eq:all99} gives
$\ell W_0(P)=\dim_RM(P)=\rank M(P)$ with no counting hypothesis.

The proof of the final assertion uses Corollary~\ref{cor:polytopes15} only
through two module identities: $M(P\cup Q)=M(P)+M(Q)$ and
$M(P\cap Q)=M(P)\cap M(Q)$ for a convex union. The first is
Proposition~\ref{prop:sumpv}, and the second is (X1). Put $U=M(P)$ and $U'=M(Q)$. Choose a common positive integer
$t$ with $(P\cup Q)+B\subseteq tB$, so $U,U'$ lie in $V(tB)$.
One initial projection in \eqref{eq:all99} detects all the images
inside $\Gamma(V(tB))$. The additivity of $\Phi$ gives $\Gamma(U+U')=\Gamma(U)+\Gamma(U')$.
Consequently
\[
\begin{aligned}
 \ell(\Gamma(U)\cap\Gamma(U'))
 &=\ell\Gamma(U)+\ell\Gamma(U')-\ell\Gamma(U+U')\\
 &=\dim_R U+\dim_R U'-\dim_R(U+U')\\
 &=\dim_R(U\cap U')=\ell\Gamma(U\cap U').
\end{aligned}
\]
Here the first equality can be computed in the finite projection.
By (X1) the last module is $W_0(P\cap Q)$, so it is finitely
generated by the finite generation assertion of
Theorem~\ref{thm:base99}. It lies in the intersection on the left,
which is admissible in the finite projection by Lemma~\ref{lem:split39}
applied to $W_0(P),W_0(Q)$. The inclusion is therefore an equality
by faithfulness of dimension on admissible quotients. This uses
finite generation explicitly, since an arbitrary quotient of
dimension zero need not vanish. The sum identity follows from
$\Gamma(U+U')=\Gamma(U)+\Gamma(U')$ and Proposition~\ref{prop:sumpv}.

In the proof of Proposition~\ref{prop:source101}, the functional $N_0$ enters
only as the functional $\mu$ with $\ell W_0(P)=\mu(e^{[P]})$ for which the
module part of Theorem~\ref{thm:blocks30} is applied to $W=W_0$. By
Lemma~\ref{lem:padpairdgn}, which needs only admissibility and (X1),
$\chi_\Sigma(e^{[P]})=\rank M(P)=\ell W_0(P)$, and $\chi_\Sigma$ is a
functional on $\mathcal C(E)$. Hence Lemma~\ref{lem:shift30} and
Theorem~\ref{thm:blocks30} apply with $\mu=\chi_\Sigma$ and give items
(1)--(3) of Proposition~\ref{prop:source101} with $\chi_J$ built from
$\chi_\Sigma$. In case~(1), Lemma~\ref{lem:classdgn}(1) gives
$\chi_\Sigma=N_0$.
\end{proof}

\begin{remark}\label{rem:usesnd}
Consider the text from Proposition~\ref{prop:source101} to
Corollary~\ref{cor:lefs116}. Nothing in it uses the counting
inequalities \eqref{eq:polyup15}--\eqref{eq:polylow15},
Corollary~\ref{cor:polytopes15}, the count \eqref{eq:polycount}, the
functional $N_0$, Proposition~\ref{prop:stripdegree}, condition~(P), or the
matrix rings $R_\Q^{\mathcal U}$ and $R_{\Q(T)}^{\mathcal U}$. Besides items
(1)--(3) of Proposition~\ref{prop:source101}, these sections use the
following.
\begin{enumerate}
\item The internal form of the action $\pi=[\pi_q]$ of \eqref{eq:phi99}, of
the maps $b_l$ and of the idempotents $e_{ql}$ from the proofs of
Theorems~\ref{thm:base99} and~\ref{thm:points100}. This happens in
Lemma~\ref{lem:piv101}, in Theorem~\ref{thm:joint108} through the proof of
Lemma~\ref{lem:many98}, and in Lemma~\ref{lem:across110}, on which
Lemma~\ref{lem:rank115} and Theorem~\ref{thm:all116} rely. These objects are
built in \S\S\ref{sec:spec97}--\ref{sec:many100} from (R1)--(R4) alone, before
the final assertion of Theorem~\ref{thm:base99}. They do not involve the
counting hypotheses.
\item The diagonal matrix units \eqref{eq:matrix15} of $K$ and
Lemma~\ref{lem:constantchoice}, in the rank-preservation part of
Theorem~\ref{thm:box102}. Both are consequences of the ring assumptions of
\S\ref{sec:lifts}, which are part of (R1).
\item The vanishing of $\chi_J$ on $I_{\rm all}(\mathcal A_J)$
(Theorem~\ref{thm:blocks30}), in Corollary~\ref{cor:two106}. With
$\mu=\chi_\Sigma$ this holds by Lemma~\ref{lem:padpairdgn} and
Theorem~\ref{thm:blocks30}.
\item Earlier results that do not concern $N$: the points of
Theorem~\ref{thm:points100}, \eqref{eq:narrow15} via
Theorem~\ref{thm:filter35}, Proposition~\ref{prop:cost100}, and the stated
supports and equivariance of $r$ in Theorem~\ref{thm:base99}.
\end{enumerate}
Thus Lemma~\ref{lem:sourcend} supplies the representation data with
$\chi_J$ built from $\chi_\Sigma$. The nonvanishing
\eqref{eq:nonzero104} remains a premise of
Theorems~\ref{thm:degree104} and~\ref{thm:all116}, and the latter
requires the supported data \eqref{eq:local106}. For the nondegenerate
conclusion of Corollary~\ref{cor:lefs116} one must still impose
Hypothesis~\ref{hyp:growth40}. The next argument transfers this
hypothesis from the factors.
\end{remark}

\subsubsection{Growth for products and powers}

Let $\Sigma,\Sigma'$ be admissible polytope systems with a product ambient
(Definition~\ref{hyp:ambientpv}), indexed by the same ultrafilter
$\mathcal U$. Write $\mathcal F_{\{0\}}$, $\mathcal F'_{\{0\}}$ and
$\mathcal F^\times_{\{0\}}$ for the filters of \S\ref{sec:prod36} attached to
$\Sigma$, $\Sigma'$ and $\Sigma\times\Sigma'$. Recall
$B^\times=B\times B'$, $\kappa^\times_i=\kappa_i\kappa'_i$ and
Lemma~\ref{lem:padpv}. Throughout, ``support'' has the meaning of
\S\ref{sec:prod36}: $T$ supports $f$ if every permutation fixing $T$ pointwise
fixes $f$. Besides (A1)--(A4) we use one condition on supports.

\begin{definition}\label{def:supportnd}
A product ambient satisfies \emph{(A5)} if the following two conditions hold.
\begin{enumerate}
\item For every countable $C\subseteq\Omega$, $\iota$ and $\iota'$ map
elements supported on $C$ to elements supported on $C$.
\item $\epsilon,\omega$ act on supports of elements of $\widetilde F$ through
the placements $e_0,e_1$ of \S\ref{sec:prod36}.
\end{enumerate}
\end{definition}

Condition (1) holds whenever $\iota$ and $\iota'$ are equivariant. If every
permutation fixing $C$ pointwise fixes $s$, it also fixes $\iota(s)$, since
$g\iota(s)=\iota(gs)=\iota(s)$. Condition (2) is part of the support
assumptions of \S\ref{sec:prod36} for $\widetilde F$.

\begin{lemma}\label{lem:sitesuppnd}
A site model satisfies the support assumptions of \S\ref{sec:prod36}, with
$e_0=j_0$ and $e_1=j_1$. In particular the ambient of
Theorem~\ref{thm:amalgampv} satisfies (A5).
\end{lemma}

\begin{proof}
By (S1) every element $f$ has a countable carrier $C$, and $C$ supports $f$
by (S2). Let $T$ be any countable support of $f$. Then $C\cap T$ is again a
support. This follows from the intersection argument of \S\ref{sec:prod36}
for two supports of the same element. Let $h$ agree with $j_0$ on $T$, and
let $h'$ agree with $j_0$ on $C$. Then $h$ and $h'$ agree on $C\cap T$. So
$h^{-1}h'$ fixes $C\cap T$ pointwise and therefore fixes $f$, which gives
$hf=h'f$. By (S4), $h'f=\epsilon f$. Thus $\epsilon$ acts on every support
through $j_0$, and likewise $\omega$ through $j_1$. For the ambient of
Theorem~\ref{thm:amalgampv} this gives (A5)(2), since $\widetilde F$ is a site
model by item~(1) of that theorem. For (A5)(1): $\iota$ is the diagonal, and
$\iota'(gs)=g\iota'(s)$ by the proof of that theorem, so both are equivariant.
\end{proof}

\begin{lemma}\label{lem:testsnd}
For every $\mathcal Z^\times\in\mathcal F^\times_{\{0\}}$ there are
$\mathcal Z\in\mathcal F_{\{0\}}$ and $\mathcal Z'\in\mathcal F'_{\{0\}}$ such
that $Y\in\mathcal Z^\times$ whenever $N\in\mathcal Z$, $N'\in\mathcal Z'$ and
$Y\subseteq\iota N\otimes\iota'N'$.
\end{lemma}

\begin{proof}
The tests defining $\mathcal F^\times_{\{0\}}$ pass to subsets, so it is enough
to treat $\iota N\otimes\iota'N'$ itself. A member of the filter contains a
finite intersection of basic sets $\{e^\times_{0,t}<\delta_0\}$, so it is
enough to treat one basic test. Fix rational $t>0$ and $\delta_0\in(0,1)$, and
write $u=\max(1,v_{2t})$, $u'=\max(1,v'_{2t})$. We have
\[
 e^\times_{0,t}(\iota N\otimes\iota'N')
 \le u'e_{0,t}(N)+u e'_{0,t}(N')+e_{0,t}(N)e'_{0,t}(N').
\]
Indeed, in the middle interchange of the proof of
Theorem~\ref{thm:productadmpv} replace the outer finite sets by
$N,N'$. The inner comparison at index $l$ now has numerator factors
$N\otimes\mathcal S_l(tB)$ and $N'\otimes\mathcal S'_l(tB')$,
and denominator factors $\omega\mathcal S_l(2tB)$ and
$\omega\mathcal S'_l(2tB')$, all taken through their embeddings.
By Lemma~\ref{lem:elempv}(3) each factor excess is bounded by its
original value. Apply \eqref{eq:bothdenpv} with $k=\kappa_l$,
$k'=\kappa'_l$ and fixed $\Lambda>u,\Lambda'>u'$. Taking the
$\mathcal U$-limit over $l$ gives the displayed bound with the extra
terms $v_{2t}/\Lambda+v'_{2t}/\Lambda'$ by \eqref{eq:stable15}
and \eqref{eq:defect35}. Let both parameters tend to infinity.
There is no outer limit in this application.

Require each factor defect to be less than
$\delta_0/(u+u'+1)$. Since both are at most one this suffices,
and intersecting the resulting factor tests over the finite list
gives the required two filter members.
\end{proof}

\begin{proposition}\label{prop:growthprodnd}
Suppose $F$, $F'$ and $\widetilde F$ satisfy the support assumptions of
\S\ref{sec:prod36}, the product ambient satisfies (A5), and $\Sigma$ and $\Sigma'$ both
satisfy Hypothesis~\ref{hyp:growth40}. Then $\Sigma\times\Sigma'$ satisfies
Hypothesis~\ref{hyp:growth40}. Precisely, if the factors admit constants
$e,c$ and $e',c'$ for the data $(\mathcal Z,j,\xi/3)$ and
$(\mathcal Z',j,\xi/3)$, then the product admits $e+e'$ and $2cc'$ for
$(\mathcal Z^\times,j,\xi)$, with $\mathcal Z,\mathcal Z'$ as in
Lemma~\ref{lem:testsnd}.
\end{proposition}

\begin{proof}
Fix $\mathcal Z^\times\in\mathcal F^\times_{\{0\}}$, an integer $j\ge1$ and
$\xi>0$. Choose $\mathcal Z,\mathcal Z'$ by
Lemma~\ref{lem:testsnd}. Apply Hypothesis~\ref{hyp:growth40} to $\Sigma$ with
$(\mathcal Z,j,\xi/3)$ and to $\Sigma'$ with $(\mathcal Z',j,\xi/3)$. This gives
$e,c\ge1$ and $e',c'\ge1$. For $\mathcal U$-almost all $l$ it also gives
$\mu,\mu'\ge1$ and arrays $(V_{l',k})$, $(V'_{l',k})$ satisfying
\eqref{eq:rich40} with errors $\xi/3$ and exponents $e,e'$, such that
\begin{equation}\label{eq:factorsnd}
 V_*\in\mathcal Z,\quad E_{c\mu}(\mathcal S_l(jB)\otimes V_*)\le\xi/3,
 \qquad
 V'_*\in\mathcal Z',\quad E_{c'\mu'}(\mathcal S'_l(jB')\otimes V'_*)\le\xi/3 .
\end{equation}
Intersecting two $\mathcal U$-large sets, both hold at the same $l$. Put
\[
 W_{l',k}=\iota V_{l',k}\otimes\iota'V'_{l',k},\qquad
 e^\times=e+e',\qquad c^\times=2cc',\qquad
 \mu^\times=\max(1,\mu\mu'/2).
\]

\proofstep{The array conditions} Each $W_{l',k}$ is finite and contains
$\epsilon(1)\omega(1)=1$. We have $W_{l',k}=\{1\}$ whenever
$V_{l',k}=V'_{l',k}=\{1\}$, hence for all but finitely many $(l',k)$. Let $V_{l',k}$ and $V'_{l',k}$ have
supports $C_{l',k}$ and $C'_{l',k}$, pairwise disjoint in each array. By
(A5) the entries of $W_{l',k}$ are supported on
$e_0(C_{l',k})\cup e_1(C'_{l',k})$. Indeed $\iota v$ is supported on
$C_{l',k}$ by (A5)(1), so $\epsilon(\iota v)$ is supported on
$e_0(C_{l',k})$ by (A5)(2), since the image of a support under a permutation
supports the image element; similarly for $\omega(\iota'v')$. Since $e_0,e_1$ are injective with
disjoint images, these sets are pairwise disjoint as $(l',k)$ varies.

For the richness \eqref{eq:rich40} fix a level $a$ and $k<2^a$. If
$\mu\mu'/2\le1$, the scale $\mu^\times/2^{e^\times a}$ is at most one. Then
$E_{\mu^\times/2^{e^\times a}}(W_{a,k})\ge E_{\mu^\times/2^{e^\times a}}(\{1\})=1$
by the remark before Hypothesis~\ref{hyp:growth40}, since the excess increases
with the first span. Otherwise apply \eqref{eq:prodexcpv} with $t=1/2$,
$L=\mu/2^{ea}$ and $L'=\mu'/2^{e'a}$, so that
$tLL'=\mu^\times/2^{e^\times a}$:
\[
 E_{\mu^\times/2^{e^\times a}}(W_{a,k})
 \ge E_{\mu/2^{ea}}(V_{a,k})-2\big(1-E_{\mu'/2^{e'a}}(V'_{a,k})\big)
 \ge1-\frac{\xi}{3\cdot2^a}-\frac{2\xi}{3\cdot2^a}=1-\frac{\xi}{2^a}.
\]
Thus $(W_{l',k})$ is an array as in \eqref{eq:rich40} with data
$(e^\times,\mu^\times,\xi)$, and $\mu^\times\ge1$, $e^\times,c^\times\ge1$.

\proofstep{The product lies in the filter} The nontrivial entries are finitely
many and have disjoint supports, so they commute. Since $\epsilon(\widetilde F)$
commutes with $\omega(\widetilde F)$ and $\epsilon,\omega,\iota,\iota'$ are
ring homomorphisms,
\[
 \prod_{(l',k)}\epsilon(\iota v_{l',k})\,\omega(\iota'v'_{l',k})
 =\epsilon\Big(\iota\prod_{(l',k)}v_{l',k}\Big)\,
  \omega\Big(\iota'\prod_{(l',k)}v'_{l',k}\Big).
\]
Conversely the choices of the two entries at each position are independent, so every pair of products occurs. Hence $W_*=\iota V_*\otimes\iota'V'_*$, and $W_*\in\mathcal Z^\times$
by Lemma~\ref{lem:testsnd}.

\proofstep{The growth bound} By Lemma~\ref{lem:padpv},
$\mathcal S^\times_l(jB^\times)=\iota\mathcal S_l(jB)\otimes\iota'\mathcal
S'_l(jB')$. Write $S=\mathcal S_l(jB)$ and $S'=\mathcal S'_l(jB')$. Then
\[
 \mathcal S^\times_l(jB^\times)\otimes W_*
 \subseteq(\iota S\otimes\iota'S')\otimes(\iota V_*\otimes\iota'V'_*)
 =\epsilon^2(\iota S)\,\epsilon\omega(\iota'S')\,
  \omega\epsilon(\iota V_*)\,\omega^2(\iota'V'_*).
\]
Take $g\in\widetilde{\mathcal G}$ as in (A4) for the finitely many elements
involved. It carries the right side onto
$\epsilon^2(\iota S)\,\omega\epsilon(\iota'S')\,\epsilon\omega(\iota V_*)\,
\omega^2(\iota'V'_*)$. Since the middle two factors lie in $\omega(\widetilde F)$
and $\epsilon(\widetilde F)$, they commute, and this set equals
$(\iota S\otimes\iota V_*)\otimes(\iota'S'\otimes\iota'V'_*)$. By (A2),
$\iota S\otimes\iota V_*=\iota(S\otimes V_*)$ and
$\iota'S'\otimes\iota'V'_*=\iota'(S'\otimes V'_*)$. The excess increases with
the first span and is preserved by $g$. It decreases with the scale
(Lemma~\ref{lem:elempv}(1)), and $c^\times\mu^\times\ge cc'\mu\mu'$. Using
\eqref{eq:tensexcpv} with $T=U=\varnothing$ and Lemma~\ref{lem:elempv}(3), we
get
\[
 E_{c^\times\mu^\times}\big(\mathcal S^\times_l(jB^\times)\otimes W_*\big)
 \le E_{c\mu\cdot c'\mu'}\big(\iota(S\otimes V_*)\otimes\iota'(S'\otimes V'_*)\big)
 \le E_{c\mu}(S\otimes V_*)+E_{c'\mu'}(S'\otimes V'_*)
 \le\tfrac{2\xi}3 .
\]
This is \eqref{eq:growth40} for $\Sigma\times\Sigma'$ at $(\mathcal
Z^\times,j,\xi)$, for $\mathcal U$-almost all $l$, with constants
$e^\times,c^\times$ fixed before $l$.
\end{proof}

\begin{remark}[Allocation of the errors]\label{rem:costgrowthnd}
For $0<\theta<1$ the same construction combines factor errors
$\alpha,\alpha'>0$ into $\alpha+\alpha'/(1-\theta)$ with
$e^\times=e+e'$ and $c^\times=cc'/\theta$. Indeed set
$\mu^\times=\max(1,\theta\mu\mu')$. When the maximum is one,
the singleton argument still applies. Otherwise
\eqref{eq:prodexcpv} with $t=\theta$ bounds the richness deficit
at level $a$ by $(\alpha+\alpha'/(1-\theta))/2^a$.
The upper excess is at most $\alpha+\alpha'$ since
$c^\times\mu^\times\ge cc'\mu\mu'$. Neither the support argument
nor the filter tests use $\theta$.
\end{remark}

\begin{corollary}\label{cor:growthpowernd}
Let $\Sigma$ be as at the start of Subsection~\ref{sec:c07-iterated}, and
suppose that it satisfies
Hypothesis~\ref{hyp:growth40}. Every product ambient $F^{(k+1)}$ of the
iterated construction is a site model (Theorem~\ref{thm:amalgampv}(1)), so it
satisfies the support assumptions of \S\ref{sec:prod36} and (A5) by
Lemma~\ref{lem:sitesuppnd}. Then every power
$\Sigma^{(p+1)}$, $p\ge1$, satisfies Hypothesis~\ref{hyp:growth40}.
\end{corollary}

\begin{proof}
Fix $n=p+1$ and the requested filter member, $j$ and $\xi$ at
the top of the iterated product. Apply Lemma~\ref{lem:testsnd}
backwards through the successive products to obtain $n$ base filter
members. Their intersection is again a filter member. Apply the base
growth hypothesis once for this intersection, the same $j$ and error
\[
        \delta=\frac{\xi}{1+2n(n-1)} .
\]
This fixes $e,c$ before $l$. At every good $l$ use the same base
array in each occurrence of $\Sigma$. This is allowed because (A5)
separates the two supports at each multiplication, even for identical
input arrays. Both factors at each step are admissible by
Corollary~\ref{cor:powerpv} and use the same ultrafilter.

Apply Remark~\ref{rem:costgrowthnd} with $\theta=1-1/(2n)$ to
$\Sigma^{(k)}\times\Sigma$ for $1\le k<n$. The first error starts
at $\delta$ and each new factor adds $2n\delta$. Hence the final
error is $\xi$, and the constants are
\[
      e_n=ne,\qquad c_n=c^n\theta^{-(n-1)}<2c^n ,
\]
since $\theta^{n-1}\ge1-(n-1)/(2n)>1/2$ by induction.
Only the overhead relative to $c^n$ is uniform here. The base
constants may depend on $n$ through the intersection and $\delta$.
\end{proof}

\subsubsection{Points for products and powers}

Here all rings are site models (\S\ref{sec:productpv}). Nominal points of a site model $K\subseteq F$ give
\eqref{eq:spec44} with $s_\varpi=p_\varpi$, since a common countable
carrier is a common countable support by (S2). The converse requires
care: \eqref{eq:spec44} alone asks only for common supports. We use
the carrier condition explicitly below.
Theorem~\ref{thm:amalgampv} uses points of the second
factor only. To obtain points of the amalgam we also use points of the first
factor, with one additional property.

\begin{definition}\label{def:respectnd}
Nominal points $(J,\mathcal V,p)$ of a site model $K\subseteq F$
\emph{respect carriers} if the following holds for every $s\in F$, every
countable $C$ carrying $s$ and every $\delta>0$: for $\mathcal V$-almost all
$\varpi$ there is $k\in K$ carried by $C$ with $\rho(p_\varpi(s)-k)<\delta$.
\end{definition}

If $(J,\mathcal V,p)$ respect carriers, so do the points
$(J\times\mathbb Z_{>0},\mathcal V^\natural,p\circ{\rm pr}_1)$. Here
$\mathcal V^\natural$ is any ultrafilter containing all sets
$A\times[n,\infty)$ with $A\in\mathcal V$; these sets have the finite
intersection property. Every defining property of points, nominality and
Definition~\ref{def:respectnd} is a statement along $\mathcal V$ about a
function of $\varpi$ alone, so each persists. For the new points,
$\vartheta(\varpi,n)=1/n$ is a positive function tending to zero along the
ultrafilter. We call these the \emph{extended} points.

\begin{lemma}\label{lem:realrespectnd}
The realization $K=R_\Q^{\mathcal U}\subseteq F=R_{\Q(T)}^{\mathcal U}$ has
nominal points that respect carriers, namely the points of
Lemma~\ref{lem:pointedpv}(1). If a site
model $K\subseteq F$ has nominal points that respect carriers, so does
$K^{\mathcal W}\subseteq F^{\mathcal W}$ with the points of
Lemma~\ref{lem:pointedpv}(2).
\end{lemma}

\begin{proof}
For the realization, take the points $(J,\mathcal V,p)$ of
Lemma~\ref{lem:pointedpv}(1). By that lemma, $\mathcal V$ contains, for every
finite list of sequences of matrices over $\Q(T)$ at finite stages, the set of
$(t_n)\in J$ good for all of them at every $n$. Let $s$ be carried by $C$. Take a representative $(c_n)$
with all terms at stages in $C$, and let $(s_n)$ be the fixed
representative. On the good set for $(s_n)$, $(c_n)$ and $(s_n-c_n)$,
specialization is additive and preserves rank. Hence
$\rho(p_{(t_n)}(s)-[c_n(t_n)])=\lim_{\mathcal U}\rho(s_n-c_n)=0$. Thus
$p_{(t_n)}(s)=[c_n(t_n)]$, which is carried by $C$, for $\mathcal V$-almost
all $(t_n)$.

For the ultrapower, let $s\in F^{\mathcal W}$ be carried by $C$, that is,
represented by terms $c_m$ carried by $C$. Let $(s_m)$ be the fixed
representative, with $r_m=s_m-c_m$ and $\lim_{\mathcal W}\rho(r_m)=0$. Fix
$\delta>0$. For each $m$ take the set $A_m$ of $\varpi$ on which
some $k$ carried by $C$ satisfies $\rho(p_\varpi(c_m)-k)<\delta/3$
and
\[
 \rho(p_\varpi(s_m)-p_\varpi(c_m))<\rho(r_m)+\delta/3.
\]
Both conditions hold on a $\mathcal V$-large set by respect of
carriers and the rank isometry in \eqref{eq:spec44}. By Lemma~\ref{lem:pointedpv}(2),
$\langle A_m\rangle\in\mathcal V^{\mathcal W}$. For $(\varpi_m)$ in this set
choose such $k_m$ when $\varpi_m\in A_m$ and put $k_m=0$ otherwise.
Then $[k_m]$ is carried by $C$. The estimates hold for $\mathcal W$-almost
every $m$, so the distance to $[k_m]$ is at most
$\lim_{\mathcal W}\rho(r_m)+2\delta/3<\delta$.
This argument includes principal ultrafilters and finite index sets.
\end{proof}

\begin{proposition}\label{prop:amalgpointsnd}
In the situation of Theorem~\ref{thm:amalgampv}, formed with the nominal
points $(J,\mathcal V,p')$ of $F'$, suppose $F$ has nominal points that
respect carriers. Replace them by the extended points $(J_1,\mathcal V_1,p)$,
with function $\vartheta_1$. Then $\widetilde K=K\subseteq\widetilde F$ has
nominal points, indexed by $J\times J_1$, that respect carriers. In
particular \eqref{eq:spec44} holds for $K\subseteq\widetilde F$. The amalgam
itself is unchanged: only the points of $F'$ enter its construction.
\end{proposition}

\begin{proof}
Let $\mathcal W$ be the ultrafilter $\mathcal V\ltimes\mathcal V_1$ on
$J\times J_1$:
\[
 A\in\mathcal W\iff
 \big\{\varpi:\{\eta:(\varpi,\eta)\in A\}\in\mathcal V_1\big\}\in\mathcal V .
\]
For each $a\in P$ fix a representative family $(a_\varpi)$
carried by one countable set $C_a$. For $(\varpi,\eta)$ choose
$q_{(\varpi,\eta)}(a)\in K$ carried by $C_a$ with
$\rho(p_\eta(a_\varpi)-q_{(\varpi,\eta)}(a))$ at most twice the infimum over
such elements plus $\vartheta_1(\eta)$. For fixed $\varpi$,
Definition~\ref{def:respectnd} for $p$ gives
$\rho(q_{(\varpi,\eta)}(a)-p_\eta(a_\varpi))\to0$ along $\mathcal V_1$, hence
along $\mathcal W$. All values $q_{(\varpi,\eta)}(a)$ are carried by $C_a$, so
the points are nominal.

For any finite expression $T$ in addition, multiplication, negation,
constants in $K$ and fixed permutations, write $\mathbf a$ for its
input list and $\mathbf a_\varpi$ for the chosen representatives.
For fixed $\varpi$, the inner limit satisfies
\[
 \lim_{\eta\to\mathcal V_1}
 \rho\big(T(q_{(\varpi,\eta)}(\mathbf a))\big)
       =\rho\big(T(\mathbf a_\varpi)\big).
\]
Indeed each input class in $K^{\mathcal V_1}$ equals the class
defined by $p_\eta$ at that row. Evaluation of the expression
commutes with this unital equivariant map fixing $K$, and the map
preserves rank. Now take the outer $\mathcal V$-limit. Its right
side is $\rho(T(\mathbf a))$ by the definition of $P$, and the
iterated limit on the left is the $\mathcal W$-limit by the displayed
definition of $\mathcal W$ (apply it to neighborhoods of radius
$\delta/2$ in each limit for a final tolerance $\delta$).
Taking $T$ to be a single variable gives rank preservation.
Taking it to be a defining relation, for instance $x+y-z$ on
$(a,b,a+b)$, gives vanishing defect even when the representatives
of the three inputs were chosen independently. This proves all
point conditions on $P$, hence on $\widetilde F$.

For respect of carriers, let $a\in\widetilde F$ be carried by $D$, with a
representative $(d_\varpi)$ carried by $D$ and
$\lim_{\mathcal V}\rho(a_\varpi-d_\varpi)=0$. Fix $\delta>0$. For
$\mathcal V$-almost all $\varpi$ we have $\rho(a_\varpi-d_\varpi)<\delta$. For
each such $\varpi$ and $\mathcal V_1$-almost all $\eta$, three things hold:
$\rho(q_{(\varpi,\eta)}(a)-p_\eta(a_\varpi))<\delta$;
$\rho(p_\eta(a_\varpi)-p_\eta(d_\varpi))<2\delta$; and some $k$ carried by $D$
has $\rho(p_\eta(d_\varpi)-k)<\delta$. So on a set in $\mathcal W$, some $k$
carried by $D$ is within $4\delta$ of $q_{(\varpi,\eta)}(a)$.
\end{proof}

\begin{remark}[Countably many outer indices]\label{rem:countpointsnd}
If $\mathcal V$ contains a countable set $J_0$, mere nominality of
the first factor's points suffices for nominal points of the amalgam.
Use $q_{(\varpi,\eta)}(a)=p_\eta(a_\varpi)$ on $J_0$ and zero off it.
The preceding rank calculation holds on $J_0$ and hence in the outer
limit. For each $a$ the union of the nominal carriers for the rows
in $J_0$ is countable and carries every value. This proves the point
condition even without respect of carriers, but does not prove that
the new points respect carriers. Nor is such a $J_0$ assumed for
the matrix specializations.
\end{remark}

\begin{corollary}\label{cor:powerpointsnd}
Let $\Sigma$ live on the realization of \S\ref{sec:lifts}, with the points of
Lemma~\ref{lem:realrespectnd}, or on an ultrapower of it along a countable
index set, with the points of Lemma~\ref{lem:pointedpv}(2) built from them.
Form the iterated construction of \S\ref{sec:productpv}, embedding the second
factor $\Sigma$ through these points at every step. Then every ambient
$F^{(k+1)}$ has nominal points that respect carriers, namely the points of
Proposition~\ref{prop:amalgpointsnd} built from the extended points of
$F^{(k)}$ and the points of $\Sigma$. It also satisfies the support
assumptions of \S\ref{sec:prod36} and (A5). In particular
\eqref{eq:spec44} holds for $K\subseteq F^{(p+1)}$ for all $p\ge1$.
\end{corollary}

\begin{proof}
Induction on $k$. For $k=1$ the first factor $F^{(1)}=F$ has points that
respect carriers by Lemma~\ref{lem:realrespectnd}. If $F^{(k)}$ has such
points, Proposition~\ref{prop:amalgpointsnd} applied to
$F^{(k)}$ and $F$ gives them for $F^{(k+1)}$, which is the amalgam formed with
the points of $\Sigma$. Passing to the extended points changes only the points
of the first factor, never the amalgam. The support assumptions and (A5) hold by
Theorem~\ref{thm:amalgampv}(1) and Lemma~\ref{lem:sitesuppnd}.
\end{proof}

\subsubsection{The nondegenerate case}

\begin{theorem}\label{thm:padnd}
Let $\Sigma$ be a polytope system with weight space $E$ and coefficient ring $K$,
either in one of the cases of Lemma~\ref{lem:classdgn} or in the following
case.
\begin{enumerate}
\item[(1$'$)] $\Sigma$ is admissible with nonzero weight space $E$ and
satisfies (X1), without \eqref{eq:polyup15}--\eqref{eq:polylow15}.
\end{enumerate}
Write $K^\Sigma\subseteq F^\Sigma$ for the ring pair carrying $\Sigma$. This
is $K\subseteq F$ in cases~(1) and~(1$'$), the product ambient
$\widetilde K\subseteq\widetilde F$ in case~(2), and $K\subseteq F^{(p+1)}$
in case~(3). Assume the following.
\begin{enumerate}
\item[(N1)] $K^\Sigma\subseteq F^\Sigma$ satisfies the support assumptions of
\S\ref{sec:prod36} and the specialization property \eqref{eq:spec44}. In
case~(2) with the ambient of Theorem~\ref{thm:amalgampv}, it suffices that
the first factor lives on a site model with nominal points that respect
carriers (Lemma~\ref{lem:sitesuppnd}, Proposition~\ref{prop:amalgpointsnd}).
In case~(3) with $\Sigma$ on the realization or a countable ultrapower of it,
formed with the points of Corollary~\ref{cor:powerpointsnd}, (N1) holds by
that corollary.
\item[(N2)] Hypothesis~\ref{hyp:growth40} holds for $\Sigma$. In case~(2) it
suffices that it holds for both factors, that $F,F',\widetilde F$ satisfy the
support assumptions of \S\ref{sec:prod36}, and that the product ambient
satisfies (A5). In case~(3) it suffices that it holds for the base system
(Corollary~\ref{cor:growthpowernd}).
\item[(N3)] Hypothesis~\ref{hyp:hardnd} holds for $K^\Sigma$. This is
automatic if $K^\Sigma$ is $R_\Q^{\mathcal U}$ or a countable ultrapower of
it (Proposition~\ref{prop:hardrealnd}). In particular it holds in case~(3)
for $\Sigma$ on the realization or a countable ultrapower of it, since the
amalgams keep the coefficient ring.
\end{enumerate}
Let $r\ge0$ and $J$ be as in \S\ref{sec:degendgn}. Let $\mathcal A_J$, $W_J$
be built from $(\mathcal A_\Sigma,M_\Sigma)$ by Theorem~\ref{thm:blocks30},
and let $\chi_J$ be given by \eqref{eq:quot30} with $\mu=\chi_\Sigma$. Suppose
$q$ satisfies \eqref{eq:premisedgn} and \eqref{eq:nonzero104} holds for
$\chi=\chi_J(e^{[S_J]}\,\cdot\,)$. Then for every $\phi$ with
$A\phi\in I_{\rm all}(\mathcal A_J)$,
\[
 \chi_J(\Theta[D_0]q\,\phi)=0 .
\]
\end{theorem}

\begin{proof}
\proofstep{Step 1: the hypotheses of \S\ref{sec:eval101}} In cases~(1)--(3),
Lemma~\ref{lem:classdgn} shows that $\Sigma$ is admissible and satisfies
(X1). In case~(1$'$) this is assumed. In every case
Lemma~\ref{lem:padpairdgn} provides $\chi_\Sigma$. In
case~(2) the ring and copy assumptions of \S\ref{sec:lifts} for
$\widetilde K\subseteq\widetilde F$ are (A1). In case~(3) they hold by
Theorem~\ref{thm:amalgampv}(1). Together with (N1) this gives (R1) and (R2)
for $K^\Sigma\subseteq F^\Sigma$, and (N3) is (R3). Lemma~\ref{lem:sourcend}
applies. It gives Theorem~\ref{thm:base99} with its final assertion and
Proposition~\ref{prop:source101} with $\mu=\chi_\Sigma$.

By Remark~\ref{rem:usesnd}, all later uses of the hypotheses of
\S\ref{sec:eval101} up to Corollary~\ref{cor:lefs116} are covered. The
functional $\chi$ of Proposition~\ref{prop:source101}(3) is
$\chi_J(e^{[S_J]}\,\cdot\,)$ with $\chi_J$ as in the statement, which is the
functional in \eqref{eq:nonzero104}.

\proofstep{Step 2: growth} In every case (N2) is the growth hypothesis for the system under
test. If one assumes instead the sufficient conditions on the factors
in case~(2) or on the base in case~(3), use
Proposition~\ref{prop:growthprodnd} or Corollary~\ref{cor:growthpowernd},
respectively, to obtain (N2).

\proofstep{Step 3: the reduction to the limiting functional} Let $H,b,p$ be given
by Proposition~\ref{prop:family106} for the premise \eqref{eq:premisedgn},
and let $\gamma,\lambda$ be as in \eqref{eq:lam106}. Put
$\xi=\Theta[D_0]q$ and $z=e^{-[S_J]}\phi$. Since the exponential
is a unit and the global relations form an ideal, both $Az$ and
$\gamma A\phi$ belong to $I_{\rm all}(\mathcal A_J)$. Thus
\[
 p(1)\lambda(z)=\chi((A\gamma+\xi)e^{-[S_J]}\phi)
 =\chi_J(\gamma A\phi)+\chi_J(\xi\phi)=\chi_J(\xi\phi),
\]
where the last step uses Theorem~\ref{thm:blocks30}. It remains to
show $\lambda(z)=0$.

\proofstep{Step 4: the grid estimate from hard coefficients} By (N3) and
Corollary~\ref{cor:transfer54}, Hypothesis~\ref{hyp:hard54} holds in $D_2$,
$D_3$ and in the limiting ring $D_\infty$ of \S\ref{sec:limit116}, with the
constant $K_0$ of $D_1$. By \eqref{eq:nonzero104} and Step~1,
Theorem~\ref{thm:all116} applies. It gives the representation of
\S\ref{sec:reg39} for $\lambda$, including \eqref{eq:diff39}, the detecting
projections on every finite range of degrees, and Hypothesis~\ref{hyp:grid40} for this
representation.

\proofstep{Step 5: conclusion} First fix a stage containing all
divisors in $z$ and all $I_j$, with $Az$ zero on its test polynomials.
This is possible since the exponential truncates by nilpotence and
membership in the global ideal imposes vanishing at all sufficiently
large stages. Enlarge the polarization to include each $I_j$ as a
summand and translate by the negative of a vertex to include zero.
The degree bound $c+d+1$ of Theorem~\ref{thm:window31} is now fixed,
independently of the degree of $p$. The detecting projections in
Step~4 are available on this finite range. Steps~2 and~4 therefore
allow Theorem~\ref{thm:grid40} at this stage, giving
Hypothesis~\ref{hyp:step37} and the conclusion of
Theorem~\ref{thm:window31} for $\mu=\lambda$. Since $Az$ acts as
zero, $\lambda(z)=0$. Step~3 gives $\chi_J(\xi\phi)=0$.
\end{proof}

\begin{corollary}\label{cor:realnd}
Let $\Sigma$ be an admissible polytope system with nonzero weight space and
central weights on the realization
$R_\Q^{\mathcal U}\subseteq R_{\Q(T)}^{\mathcal U}$, or on a countable
ultrapower of it, satisfying (X1) and Hypothesis~\ref{hyp:growth40}. Form its
powers $\Sigma^{(p+1)}$ with the points of Corollary~\ref{cor:powerpointsnd}.
Then the conclusion of Theorem~\ref{thm:padnd} holds for $\Sigma$ and for
every $\Sigma^{(p+1)}$. No hardness hypothesis is assumed.
\end{corollary}

\begin{proof}
(N3) holds by Proposition~\ref{prop:hardrealnd}. For $\Sigma$ itself, (N1)
holds by Lemma~\ref{lem:sitesuppnd}, Lemma~\ref{lem:pointedpv} and
Lemma~\ref{lem:realrespectnd}, the realization and its ultrapowers being site
models with nominal points. For the powers, (N1) holds by
Corollary~\ref{cor:powerpointsnd}. (N2) holds by assumption for $\Sigma$ and by
Corollary~\ref{cor:growthpowernd} for the powers. The system $\Sigma$ itself
is in case~(1$'$) of Theorem~\ref{thm:padnd}, so Lemmas~\ref{lem:padpairdgn}
and~\ref{lem:sourcend} apply to it directly, without
\eqref{eq:polyup15}--\eqref{eq:polylow15}. Since its weights are central, it is
as at the start of Subsection~\ref{sec:c07-iterated}. So the
powers are in case~(3) of Lemma~\ref{lem:classdgn}, with central weights by
Theorem~\ref{thm:amalgampv}(3).
\end{proof}

\begin{corollary}\label{cor:padfullnd}
Under the hypotheses of Theorem~\ref{thm:padnd} other than
\eqref{eq:nonzero104}, the supported implication \eqref{eq:lefs116} holds for
$\chi_J$:
\[
 \Theta q\in I_{D_0\wedge D'_0}(\mathcal A_J),\qquad
 A\phi\in I_{\rm all}(\mathcal A_J)
 \quad\Longrightarrow\quad
 \chi_J(\Theta[D_0]q\phi)=0 .
\]
\end{corollary}

\begin{proof}
If \eqref{eq:nonzero104} fails, apply Theorem~\ref{thm:paddgn}, which needs
none of (N1)--(N3). If it holds, apply Theorem~\ref{thm:padnd}.
\end{proof}

\begin{remark}\label{rem:notusednd}
The following are not used in Theorem~\ref{thm:padnd}.
\begin{enumerate}
\item Hypothesis~\ref{hyp:array118}, Theorem~\ref{thm:diag120} and
Corollary~\ref{cor:model120}. They give one way to satisfy (N2) for the
counting model of \S\ref{sec:special117}.
\item Hypothesis~\ref{hyp:grid40} as an assumption. It is a conclusion of
Theorem~\ref{thm:all116} under Hypothesis~\ref{hyp:hardnd}.
\item The inequalities \eqref{eq:polyup15}--\eqref{eq:polylow15} on
non-product polytopes in cases~(2) and~(3). Condition~(X1) for the factors
replaces them, by Lemma~\ref{lem:sourcend} and Theorem~\ref{thm:exactpv}.
\item The matrix realization, except through Proposition~\ref{prop:hardrealnd}
when (N3) is to be discharged.
\item The stronger form of Hypothesis~\ref{hyp:hardnd} with $D_1=K$
(Remark~\ref{rem:hardnd}).
\end{enumerate}
The following remain assumed in general: (M1) and (M2) of
\S\ref{sec:degendgn}, (N1), (N2) and (N3). For a system on the realization or
a countable ultrapower of it, and for its powers, (N1) and (N3) are proved
(Corollary~\ref{cor:realnd}). The only remaining hypotheses there are the following on the base system: admissibility (M1), (X1) (that is, (M2)), central weights and
Hypothesis~\ref{hyp:growth40}.

The points of the
amalgam use points of \emph{both} factors and the iterated ultrafilter,
whereas Theorem~\ref{thm:amalgampv} uses only those of the second factor. For this
amalgam, (N1) follows if the first factor has nominal points that
respect carriers, or under Remark~\ref{rem:countpointsnd} with nominal
points of the first factor. For an arbitrary product ambient (N1)
must be checked in that ambient. In
case~(2) with $\widetilde K\ne K$,
Hypothesis~\ref{hyp:hardnd} is needed for $\widetilde K$. For the ambient of
Theorem~\ref{thm:amalgampv}, $\widetilde K=K$.
\end{remark}

\paperpart{Generating series and toric models}\label{part:toric}

\section{Elementary lemmas for a generating-series argument}\label{sec:genlemmas}

\sectionopening{In this section, we prove elementary lemmas for a
generating-series argument. Subsection~\ref{sec:c08-prelim} collects
generation of $\GL_n(F)$, Fourier inversion and lattice sums.
Subsections~\ref{sec:c08-period} and~\ref{sec:c08-poisson} prove a converse
to the Poisson summation formula (Theorem~\ref{thm:poissonconverse}):
compatible systems of periodic functions with small discrete Fourier
transforms come from Schwartz functions. Subsection~\ref{sec:c08-families}
treats bounded, negligible and rapid families, and
Subsection~\ref{sec:c08-sizes} the Schwartz seminorms $\sigma_k$.
Subsections~\ref{sec:c08-adeles} and~\ref{sec:c08-testfns} treat the adeles
of $\mathbb Q$ and adelic test functions; these are used in
Section~\ref{sec:toric}. Nothing here bears on~\eqref{eq:target} by itself.}

Throughout,
$\iota$ is a finite set, $\|\cdot\|$ on $\R^\iota$ is the maximum norm,
and $e(x)=\exp(2\pi\ii x)$ for real $x$.

\subsection{\texorpdfstring{Generators of $\GL_n(F)$, Fourier inversion and lattice sums}{Generators of GL(n,F), Fourier inversion and lattice sums}}\label{sec:c08-prelim}

\sectionopening{In this subsection, we show that $\GL_n(\mathbb Z)$ and the
matrices $d_j(u)$ generate $\GL_n(F)$ (Lemma~\ref{lem:GLgen}), prove Fourier
inversion for continuous functions with rapidly decreasing transforms
(Lemma~\ref{lem:schwartzback}), and record the estimates of
Lemmas~\ref{lem:latsum} and~\ref{lem:expsums}, which are used in
Subsections~\ref{sec:c08-period} and~\ref{sec:c08-poisson}.}

\begin{lemma}\label{lem:GLgen}
Let $F$ be a field, $n\ge1$, and $j\in\{1,\dots,n\}$. For $u\in F^\times$
let $d_i(u)$ be the diagonal matrix with $u$ in position $i$ and $1$
elsewhere. A subgroup $G\subset\GL_n(F)$ containing the image of
$\GL_n(\mathbb Z)$ and all $d_j(u)$, $u\in F^\times$, is all of
$\GL_n(F)$.
\end{lemma}

\begin{proof}
Let $w\in\GL_n(\mathbb Z)$ be the permutation matrix of the transposition
of $i$ and $j$, or the identity if $i=j$. Then $d_i(u)=w\,d_j(u)\,w^{-1}\in G$. Every invertible
diagonal matrix is a product of such matrices, so it lies in $G$. For
$i\ne k$ and $c\in F$ let $E_{ik}(c)=1+c\,e_{ik}$, where $e_{ik}$ is the
matrix unit. The matrix $E_{ik}(1)$ has integer entries and determinant
one, so it lies in $G$. For $c\ne0$, conjugation by $d_i(c)$ multiplies
row $i$ by $c$ and column $i$ by $c^{-1}$, so
$d_i(c)E_{ik}(1)d_i(c)^{-1}=E_{ik}(c)$ since $k\ne i$. Hence every
$E_{ik}(c)$ lies in $G$.

It remains to see that the $E_{ik}(c)$ and the
invertible diagonal matrices generate $\GL_n(F)$. Left multiplication by
$E_{ik}(c)$ adds $c$ times row $k$ to row $i$, and right multiplication adds
$c$ times column $i$ to column $k$.

We induct on $n$; the case $n=1$ is
clear. Let $g\in\GL_n(F)$, $n\ge2$. Some entry of the first column is
nonzero. If $g_{11}=1$ do nothing. Otherwise, if $g_{k1}\ne0$ for some
$k\ne1$, add $(1-g_{11})/g_{k1}$ times row $k$ to row $1$. If $g_{k1}=0$ for
all $k\ne1$, first add row $1$ to row $2$ and then proceed. Now
$g_{11}=1$. Subtract multiples of row $1$ from the other rows and of column
$1$ from the other columns to make the rest of the first row and column zero.
The remaining block is invertible, and by induction it is a product of
elementary and diagonal matrices of size $n-1$, which embed in the lower
right corner. So $G=\GL_n(F)$.
\end{proof}

Call a function $f$ from $\R^\iota$ to a normed space \emph{rapidly
decreasing} if $\sup_x(1+\|x\|)^k\|f(x)\|<\infty$ for every $k\ge0$.

\begin{lemma}\label{lem:Dfalls}
Let $V$ and $E$ be real normed spaces. Let $f\colon V\to E$ be rapidly decreasing and differentiable, with
derivative $Df$ Lipschitz with constant $A$ for the operator norm. Then
$Df$ is rapidly decreasing.
\end{lemma}

\begin{proof}
Fix $k$ and let $M=\sup_y(1+\|y\|)^{2k}\|f(y)\|$. Fix $x$ and put
$r=(1+\|x\|)^{-k}\le1$. If $\|y-x\|\le r$ then $1+\|x\|\le2(1+\|y\|)$,
so $\|f(y)\|\le 2^{2k}M(1+\|x\|)^{-2k}=2^{2k}Mr^2$. For a unit vector $v$
the mean value inequality applied to $y\mapsto f(y)-Df(x)y$ on the segment
from $x$ to $x+rv$, where its derivative has norm at most $Ar$, gives
$\|f(x+rv)-f(x)-r\,Df(x)v\|\le Ar^2$. Hence
$r\|Df(x)v\|\le 2\cdot2^{2k}Mr^2+Ar^2$, and
$(1+\|x\|)^k\|Df(x)\|\le 2^{2k+1}M+A$.
\end{proof}

\begin{lemma}\label{lem:schwartzback}
Let $V=\R^\iota$ with the standard inner product and Lebesgue measure,
$E$ a complex Banach space, and
$\widehat h(\xi)=\int h(x)e(-x\cdot\xi)\dd x$,
$\check h(x)=\int h(\xi)e(x\cdot\xi)\dd\xi$. Let $g\colon V\to E$ be
continuous, and suppose $g$ and $\check g$ are rapidly decreasing. Then
$\check g$ is a Schwartz function and $\widehat{\check g}=g$.
\end{lemma}

\begin{proof}
In this lemma we may use any norm on $V$, since all norms are equivalent
and the conditions to be proved do not change under equivalent norms. For
every $k$ the function $\|x\|^k\|g(x)\|$ is integrable, being
continuous and bounded by a multiple of $(1+\|x\|)^{-|\iota|-1}$. Hence
$\check g$ is smooth, and its $j$-th derivative is obtained by
differentiating under the integral sign. That derivative is bounded by a constant multiple of
$\int\|\xi\|^j\|g(\xi)\|\dd\xi$. We show by induction on $j$
that $D^j\check g$ is rapidly decreasing. The case $j=0$ is the
hypothesis. If $D^j\check g$ is rapidly decreasing, its derivative
$D^{j+1}\check g$ has the bounded derivative $D^{j+2}\check g$, so it is
Lipschitz by the mean value inequality. Lemma~\ref{lem:Dfalls} then gives
the case $j+1$. Thus $\check g$ is a Schwartz function.

We verify inversion directly with the stated signs. Write $d=|\iota|$
and $G(x)=\exp(-\pi x\cdot x)$. In one dimension the integral of
$G$ is one: its square is $2\pi\int_0^\infty r e^{-\pi r^2}\dd r=1$
by polar coordinates. Differentiating the scalar Fourier integral
and integrating by parts using $G'(x)=-2\pi xG(x)$ gives
$\widehat G'(t)=-2\pi t\widehat G(t)$, with initial value one.
Thus $\widehat G=G$, also in $d$ dimensions by products.
For $\epsilon>0$ and $y\in V$ we have
\[
 \int G(\epsilon x)\check g(x)e(-x\cdot y)\dd x
 =\int g(\xi)\epsilon^{-d}G((y-\xi)/\epsilon)\dd\xi
 =\int G(u)g(y-\epsilon u)\dd u .
\]
The iterated integral is absolutely convergent in norm, bounded by
$\epsilon^{-d}\int\|g\|$, so the exchange is valid for Bochner
integrals. As $\epsilon$ decreases to zero, the left side tends to
$\widehat{\check g}(y)$ by domination by $\|\check g\|$.
Continuity at $y$ and domination by $G(u)\sup\|g\|$ give the limit
$g(y)$ on the right. This includes $d=0$ with empty products equal
to one.
\end{proof}

\begin{lemma}\label{lem:latsum}
The series $\sum_{m\in\mathbb Z^\iota}(1+\|m\|)^{-2|\iota|}$ converges.
\end{lemma}

\begin{proof}
For each coordinate $i$, $1+\|m\|\ge1+|m_i|$. So the term is at most
$\prod_i(1+|m_i|)^{-2}$, whose sum over $\mathbb Z^\iota$ is
$\big(\sum_{a\in\mathbb Z}(1+|a|)^{-2}\big)^{|\iota|}<\infty$.
\end{proof}

\begin{lemma}\label{lem:expsums}
\begin{enumerate}
\item $|e(x)-e(y)|\le2\pi|x-y|\le8|x-y|$, and
$|x\cdot y|\le|\iota|\,\|x\|\,\|y\|$ for $x,y\in\R^\iota$.
\item For an integer $L\ge1$ and $m\in\mathbb Z$,
$\sum_{c=0}^{L-1}e(cm/L)$ equals $L$ if $L\mid m$ and $0$ otherwise.
\item For $N>0$ and $m\in\mathbb Z^\iota$,
$\int_{\|x\|\le N/2}e(x\cdot m/N)\dd x$ equals $N^{|\iota|}$ if $m=0$ and
$0$ otherwise.
\item Let $B$ be a normed abelian group, $L\ge1$ an integer and
$f\colon\mathbb Z^\iota\to B$. Suppose that for each
$a\in\{0,\dots,L-1\}^\iota$ the family
$(f(Lc+a))_{c\in\mathbb Z^\iota}$ is unconditionally summable with sum
$s_a$. Then $f$ is unconditionally summable with sum $\sum_as_a$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $|e(x)-e(y)|=|e(x-y)-1|=2|\sin(\pi(x-y))|\le2\pi|x-y|$. Each term of
the dot product is at most $\|x\|\,\|y\|$ in absolute value. (2) If
$L\mid m$ every term is one. Otherwise $\zeta=e(m/L)\ne1$ and
$\zeta^L=1$, and the geometric sum is $(\zeta^L-1)/(\zeta-1)=0$. (3) The
domain is the cube $[-N/2,N/2]^\iota$ and the integrand is a product, so
the integral is $\prod_i\int_{-N/2}^{N/2}e(tm_i/N)\dd t$. A factor with
$m_i=0$ is $N$. For $m_i\ne0$ the primitive $e(tm_i/N)N/(2\pi\ii m_i)$
takes the same value at both endpoints, because they differ by
$e(m_i)=1$. (4) The map $c\mapsto Lc+a$ identifies $\mathbb Z^\iota$ with
the class $a$, and $\mathbb Z^\iota$ is the disjoint union of the $L^{|\iota|}$
classes. A finite sum of unconditionally summable families supported on
disjoint sets is unconditionally summable, with the sum of the sums.
\end{proof}

\subsection{Compatible periodisations}\label{sec:c08-period}

\sectionopening{In this subsection, we introduce weights of scale $R$ and the
notion of $(M,C)$-smallness, and show that a compatible family of periodic
functions converges with explicit decay (Proposition~\ref{prop:periodconv}).
For primal systems this gives the periodization identity
$\sum_mV(x+b^em)=V_e(x)$ of Corollary~\ref{cor:primal}(4).
Lemma~\ref{lem:cells} rearranges the resulting lattice sums. These results
are used in Subsection~\ref{sec:c08-poisson}.}

Fix an integer $b\ge2$ and a Banach space $B$. For $N>0$ say that
$x\in\R^\iota$ has \emph{denominator} $N$ if $x\in N^{-1}\mathbb Z^\iota$.
If $x$ has denominator $b^e$ it has denominator $b^{e'}$ for $e'\ge e$,
and so does $x+k$ for $k\in\mathbb Z^\iota$.

A \emph{weight of scale $R\ge1$} is a function $w\colon\R^\iota\to\R$ with
$w\ge1$, $2\|x\|\le Rw(x)$ for all $x$, and $w(x)\le2w(y)$ whenever
$R\|x-y\|\le1$. A weight of scale $R$ is one of every scale $R'\ge R$.
For $M\colon\mathbb Z_{\ge0}\to[0,\infty)$, an integer $C\ge0$, $N>0$ and $v\in B$, say
that $v$ is \emph{$(M,C)$-small at $x$ for $(w,N)$} if
$\rho^K\|v\|\le M(K)N^C$ for every integer $K\ge0$ and every $\rho\ge1$ with
$\rho\le w(x+Nm)$ for all $m\in\mathbb Z^\iota$.

\begin{lemma}\label{lem:weightfar}
Let $w$ be a weight of scale $R$.
\begin{enumerate}
\item If $2\|x\|\le N$ and $0\ne m\in\mathbb Z^\iota$, then $N\le Rw(x+Nm)$.
\item If $w(x)^K\|v\|\le A$, then $(1+\|x\|)^K\|v\|\le(2R)^KA$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $\|m\|\ge1$, so $\|x+Nm\|\ge N\|m\|-\|x\|\ge N-N/2=N/2$, and
$Rw(x+Nm)\ge2\|x+Nm\|\ge N$. (2) $1+\|x\|\le Rw(x)+Rw(x)/2\le2Rw(x)$,
since $1\le w(x)\le Rw(x)$ and $\|x\|\le Rw(x)/2$.
\end{proof}

\begin{proposition}\label{prop:periodconv}
Let $b\ge2$, an integer $C\ge0$ and $M$ be given. Put
$m(K)=b^{|\iota|}b^CM(2(K+1+C))$ and $M'(K)=2m(K)+b^CM(K+C)$. Let $w$ be a
weight of scale $R$, $x\in\R^\iota$, and $A_e\colon\R^\iota\to B$ for
$e\ge0$. Suppose that for every $e$ with $R\le b^e$,
\begin{enumerate}
\item[(S)] $A_e(x)=\sum_{c\in\{0,\dots,b-1\}^\iota}A_{e+1}(x+b^ec)$, and
\item[(P)] for every $k\in\mathbb Z^\iota$, $A_e(x+k)$ is $(M,C)$-small at
$x+k$ for $(w,b^e)$.
\end{enumerate}
Then $A(x)=\lim_eA_e(x)$ exists, and for every $K\ge0$:
\begin{enumerate}
\item[(i)] $b^{e(K+1)}\|A_e(x)-A(x)\|\le M'(K)$ whenever $R^2\le b^e$ and
$2\|x\|\le b^e$;
\item[(ii)] $w(x)^K\|A(x)\|\le M'(K)R^{2C}$.
\end{enumerate}
\end{proposition}

\begin{proof}
\proofstep{One step} Let $R^2\le b^e$ and $2\|x\|\le b^e$, and fix $K$. By (S),
$A_e(x)-A_{e+1}(x)=\sum_{c\ne0}A_{e+1}(x+b^ec)$. Fix $c\ne0$ and put
$\rho=b^e/R$. Then $\rho\ge R\ge1$. For $k\in\mathbb Z^\iota$ the point
$x+b^ec+b^{e+1}k$ equals $x+b^e(c+bk)$, and $c+bk\ne0$ because
$0\le c_i<b$ and $c\ne0$. By Lemma~\ref{lem:weightfar}(1) with $N=b^e$,
$\rho\le w(x+b^ec+b^{e+1}k)$. Apply (P) at level $e+1$, which satisfies
$R\le b^{e+1}$, to the point $x+b^ec$ with exponent $K'=2(K+1+C)$:
\[
 \|A_{e+1}(x+b^ec)\|\le M(K')b^{(e+1)C}\Big(\frac{R^2}{b^{2e}}\Big)^{K+1+C}
 \le M(K')b^Cb^{eC}b^{-e(K+1+C)}=M(K')b^Cb^{-e(K+1)},
\]
using $R^2\le b^e$. There are fewer than $b^{|\iota|}$ terms, so
$b^{e(K+1)}\|A_e(x)-A_{e+1}(x)\|\le m(K)$.

\proofstep{Convergence} Fix $e$ as above. For $n\ge0$ the level $n+e$ also
satisfies the conditions, and $b^{(n+e)(K+1)}\ge2^nb^{e(K+1)}$. So
$\|A_{n+e}(x)-A_{n+e+1}(x)\|\le m(K)b^{-e(K+1)}2^{-n}$. The sequence is
Cauchy, its limit $A(x)$ exists, and
$\|A_e(x)-A(x)\|\le2m(K)b^{-e(K+1)}$. This gives (i), and the limit does not
depend on the choice of $e$ or $K$.

\proofstep{Size of the limit} Choose $e$ with $R^2w(x)\le b^e\le bR^2w(x)$;
this is possible since $R^2w(x)\ge1$ and $b\ge2$. Then $R^2\le b^e$ and
$Rw(x)\le b^e$, hence $2\|x\|\le Rw(x)\le b^e$. We claim $w(x)\le w(x+b^em)$
for all $m$. This is clear for $m=0$. For $m\ne0$,
Lemma~\ref{lem:weightfar}(1) gives $w(x+b^em)\ge b^e/R\ge w(x)$. Apply (P)
with $k=0$, $\rho=w(x)$ and exponent $K+C$:
$w(x)^{K+C}\|A_e(x)\|\le M(K+C)b^{eC}\le M(K+C)b^CR^{2C}w(x)^C$, so
$w(x)^K\|A_e(x)\|\le b^CM(K+C)R^{2C}$. Since $w(x)\le b^e$,
$w(x)^K\|A_e(x)-A(x)\|\le b^{eK}\cdot2m(K)b^{-e(K+1)}\le2m(K)\le2m(K)R^{2C}$.
Adding the two bounds gives (ii).
\end{proof}

\begin{lemma}[Decay at the original scale]\label{lem:scaleperiod}
Under the hypotheses of Proposition~\ref{prop:periodconv}, set
$d=|\iota|$ and $D_K=b^{d+C}M(K+C+1)$. For $N=b^e\ge R$ with
$2\|x\|\le N$ one has
\[
 \|A_e(x)-A(x)\|\le 2D_K R^C(R/N)^{K+1}.
\]
In particular, for $L_K=2D_K+b^CM(K+C)$ one has
$w(x)^K\|A(x)\|\le L_K R^C$.
\end{lemma}

\begin{proof}
In the one-step estimate take $\rho=N/R$ and exponent $K+C+1$.
The same nonzero residue classes contribute in total at most
\[
 b^d M(K+C+1)(bN)^C(R/N)^{K+C+1}
       =D_K R^C(R/N)^{K+1}.
\]
When $N$ is replaced by $bN$ this bound decreases by a factor
$b^{K+1}\ge2$, giving the first claim by summation.
Choose the least $N=b^e\ge Rw(x)$, so $N<bRw(x)$ and
$N\ge2\|x\|$. Lemma~\ref{lem:weightfar}(1) allows $\rho=w(x)$ at
this level. Condition (P) with exponent $K+C$ bounds
$w(x)^K\|A_e(x)\|$ by $b^CM(K+C)R^C$. The tail after multiplication
by $w(x)^K$ contributes at most $2D_K R^C/w(x)$, proving the result.
\end{proof}

A \emph{primal system} for $(b,C,M,R,w)$ is a family
$V_e\colon\R^\iota\to B$, $e\ge0$, with $w$ a weight of scale $R$, such that
for all $e$, all $x$ of denominator $b^e$, all $m\in\mathbb Z^\iota$ and all
$f\ge0$:
\begin{enumerate}
\item[(a)] $V_e(x+b^em)=V_e(x)$;
\item[(b)] $V_e(x)=\sum_{c\in\{0,\dots,b^f-1\}^\iota}V_{e+f}(x+b^ec)$;
\item[(c)] if $R\le b^e$, then $V_e(x)$ is $(M,C)$-small at $x$ for
$(w,b^e)$.
\end{enumerate}
Write $V(x)=\lim_fV_f(x)$ where it exists.

\begin{corollary}\label{cor:primal}
Let $(V_e)$ be a primal system and $M'$ as in
Proposition~\ref{prop:periodconv}.
\begin{enumerate}
\item If $R\le b^e$ and $x$ has denominator $b^e$, then $V(x)$ exists. For
every $K$, $b^{f(K+1)}\|V_f(x)-V(x)\|\le M'(K)$ whenever $b^{2e}\le b^f$ and
$2\|x\|\le b^f$, and $w(x)^K\|V(x)\|\le M'(K)b^{2eC}$.
\item If $R\le b^e$, then for all $m\in\mathbb Z^\iota$ and all $K$,
$(1+\|m\|)^K\|V(b^{-e}m)\|\le2^KM'(K)b^{e(2K+2C)}$.
\item For every $e$, $\sum_{m\in\mathbb Z^\iota}\|V(b^{-e}m)\|<\infty$.
\item If $x$ has denominator $b^e$, then
$\sum_{m\in\mathbb Z^\iota}V(x+b^em)=V_e(x)$, the series converging
absolutely.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) Apply Proposition~\ref{prop:periodconv} with the weight $w$ regarded as
of scale $b^e$ and with $A_f=V_f$. For $f$ with $b^e\le b^f$ the point $x$
has denominator $b^f$, so (b) with exponent one gives (S). The points
$x+k$ also have denominator $b^f$, so (c) gives (P).

(2) Let $y=b^{-e}m$. By (1), $w(y)^K\|V(y)\|\le M'(K)b^{2eC}$, and by
Lemma~\ref{lem:weightfar}(2) for scale $b^e$,
$(1+\|y\|)^K\|V(y)\|\le(2b^e)^KM'(K)b^{2eC}$. Finally
$1+\|m\|=1+b^e\|y\|\le b^e(1+\|y\|)$.

(3) Choose $f$ with $R\le b^{f+e}$ and apply (2) at level $f+e$ with
$K=2|\iota|$. By Lemma~\ref{lem:latsum} the family
$(V(b^{-(f+e)}m'))_{m'}$ is absolutely summable. The family in question is
its subfamily $m'=b^fm$.

(4) Write $x=b^{-e}a$. Then $x+b^em=b^{-e}(a+b^{2e}m)$, so absolute
convergence follows from (3). Fix $e'\ge e$ with $R\le b^{e'}$. For
$f\ge0$ and each $i$ let $o_{f,i}$ be the least integer
$\ge-b^f/2-x_i/b^e$, and let $Q_f$ be the set of $m\in\mathbb Z^\iota$
with $o_{f,i}\le m_i<o_{f,i}+b^f$ for all $i$. By (a) and then (b),
\[
 V_e(x)=V_e(x+b^eo_f)=\sum_{c}V_{e+f}(x+b^eo_f+b^ec)
       =\sum_{m\in Q_f}V_{e+f}(x+b^em).
\]
For $m\in Q_f$ put $y=x+b^em$. Then $|y_i|=b^e|x_i/b^e+m_i|\le b^{e+f}/2$,
so $2\|y\|\le b^{e+f}$, and $y$ has denominator $b^{e'}$. If moreover
$b^{2e'}\le b^f$, then (1) at level $e'$ with $K=|\iota|$ gives
$\|V_{e+f}(y)-V(y)\|\le M'(|\iota|)b^{-(e+f)(|\iota|+1)}\le
M'(|\iota|)b^{-f(|\iota|+1)}$. Since $|Q_f|=b^{f|\iota|}$,
\[
 \Big\|V_e(x)-\sum_{m\in Q_f}V(x+b^em)\Big\|\le M'(|\iota|)b^{-f}.
\]
Every $m$ lies in $Q_f$ for all large $f$, so the $Q_f$ exhaust
$\mathbb Z^\iota$. Letting $f\to\infty$ and using absolute convergence gives
the claim.
\end{proof}

\begin{corollary}[Mesh dependence]\label{cor:meshperiod}
For a primal system let $N=b^e$, $T=\max(R,N)$ and
$x\in N^{-1}\mathbb Z^\iota$. Then
\[
 w(x)^K\|V(x)\|\le L_K T^C,\qquad
 (1+\|m\|)^K\|V(m/N)\|\le L_K(2NR)^K T^C
 \quad(m\in\mathbb Z^\iota).
\]
\end{corollary}
\begin{proof}
Apply Lemma~\ref{lem:scaleperiod} at scale $T$. Every tested level
has denominator divisible by $N$, so the primal identities apply at
$x$ and its integral translates. For the second bound use
$1+\|m\|\le N(1+\|m/N\|)\le 2NRw(m/N)$, keeping the original
scale in the last inequality. The factor $T^C$ can therefore be
taken as $N^C$ when $N\ge R$. The estimate alone gives no
mesh-independent bound for $C>0$.
\end{proof}

\begin{lemma}\label{lem:cells}
Let $N\ge1$ be an integer and $P,v\colon\R^\iota\to B$, where $B$ is a
complex Banach space. Suppose $\sum_mP(x+Nm)=v(x)$, unconditionally, for
every $x$ of denominator $N$. Let $H\colon\R^\iota\to\C$ satisfy
$H(x+Nm)=H(x)$ for such $x$. Then
\[
 \sum_{m\in\mathbb Z^\iota}H(m/N)P(m/N)
 =\sum_{a\in\{0,\dots,N^2-1\}^\iota}H(a/N)\,v(a/N),
\]
unconditionally.
\end{lemma}

\begin{proof}
For $m=N^2c+a$ with $a\in\{0,\dots,N^2-1\}^\iota$ one has $m/N=a/N+Nc$, so
$H(m/N)P(m/N)=H(a/N)P(a/N+Nc)$. Over $c$ this sums to $H(a/N)v(a/N)$.
Lemma~\ref{lem:expsums}(4) with $L=N^2$ gives the claim.
\end{proof}

\subsection{A converse to Poisson summation}\label{sec:c08-poisson}

\sectionopening{In this subsection, we consider dual pairs, that is, primal
systems whose discrete Fourier transforms $\delta_{b^e}V_e$ are again small.
We show that the limit $\Sigma$ of the Fourier series $S_{b^e}V$ exists and
decays (Proposition~\ref{prop:spectrum}), and that its inverse transform $I$
is a Schwartz function equal to $V$ at all points whose denominator is a
power of $b$ (Theorem~\ref{thm:poissonconverse}). We use
Subsection~\ref{sec:c08-period} and Lemma~\ref{lem:schwartzback}.}

From now on $B$ is a complex Banach space. For $N>0$ and $P\colon\R^\iota\to B$
with $\sum_m\|P(m/N)\|<\infty$ put
\[
 S_NP(\eta)=N^{-|\iota|}\sum_{m\in\mathbb Z^\iota}e(-\eta\cdot m/N)P(m/N),
\]
and for an integer $N\ge1$ and $v\colon\R^\iota\to B$ put
\[
 \delta_Nv(\eta)=N^{-|\iota|}\sum_{a\in\{0,\dots,N^2-1\}^\iota}
 e(-\eta\cdot a/N)\,v(a/N).
\]

\begin{lemma}\label{lem:Fseries}
Let $N>0$ and $\sum_m\|P(m/N)\|<\infty$.
\begin{enumerate}
\item If $L\ge1$ is an integer and $\sum_m\|P(m/(NL))\|<\infty$, then
$S_NP(\eta)=\sum_{c\in\{0,\dots,L-1\}^\iota}S_{NL}P(\eta+Nc)$.
\item There are $d,c_\iota\ge0$ depending only on $|\iota|$ such that, if
$N\ge1$ and $(1+\|m\|)^d\|P(m/N)\|\le A$ for all $m$, then
$\|S_NP(x)-S_NP(y)\|\le c_\iota A\|x-y\|$.
\item If $x$ has denominator $N$, then
$\int_{\|\eta\|\le N/2}e(\eta\cdot x)S_NP(\eta)\dd\eta=P(x)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $m\in\mathbb Z^\iota$, by Lemma~\ref{lem:expsums}(2) in each
coordinate,
\[
 \sum_ce\big(-(\eta+Nc)\cdot m/(NL)\big)
 =e(-\eta\cdot m/(NL))\prod_i\sum_{c_i=0}^{L-1}e(-c_im_i/L),
\]
which is $L^{|\iota|}e(-\eta\cdot m/(NL))$ if $L$ divides every $m_i$ and
$0$ otherwise. Interchanging the finite sum over $c$ with the absolutely
convergent sum over $m$, the right side of (1) is
$(NL)^{-|\iota|}L^{|\iota|}\sum_{m'}e(-\eta\cdot m'/N)P(m'/N)=S_NP(\eta)$,
where $m=Lm'$.
(2) Take $d=2|\iota|+1$. By Lemma~\ref{lem:expsums}(1),
$|e(-x\cdot m/N)-e(-y\cdot m/N)|\le8|\iota|\,\|x-y\|\,\|m\|/N\le
8|\iota|\,\|x-y\|(1+\|m\|)$. Since $N^{-|\iota|}\le1$,
$\|S_NP(x)-S_NP(y)\|\le8|\iota|\,A\|x-y\|\sum_m(1+\|m\|)^{1-d}$, which is
finite by Lemma~\ref{lem:latsum}.
(3) Write $x=a/N$. The integrand is
$N^{-|\iota|}\sum_me(\eta\cdot(a-m)/N)P(m/N)$. The domain is a compact cube
and $\sum_m\|P(m/N)\|<\infty$, so the sum and the integral may be
interchanged. By Lemma~\ref{lem:expsums}(3) only $m=a$ contributes, with
integral $N^{|\iota|}$.
\end{proof}

\begin{lemma}\label{lem:Fprimal}
Let $(V_e)$ be a primal system with limit $V$.
\begin{enumerate}
\item If $x$ has denominator $b^e$, then
$S_{b^e}V(x)=\delta_{b^e}V_e(x)$.
\item For all $e,f$ and $\eta$,
$S_{b^e}V(\eta)=\sum_{c\in\{0,\dots,b^f-1\}^\iota}S_{b^{e+f}}V(\eta+b^ec)$.
\end{enumerate}
\end{lemma}

\begin{proof}
The series $S_{b^e}V$ converge absolutely by Corollary~\ref{cor:primal}(3).
(1) Apply Lemma~\ref{lem:cells} with $N=b^e$, $P=V$, $v=V_e$, which is
allowed by Corollary~\ref{cor:primal}(4), and $H(t)=e(-x\cdot t)$. Since
$x\cdot Nm=a\cdot m\in\mathbb Z$ for $x=a/N$, the function $H$ has period
$N\mathbb Z^\iota$. Multiply by $N^{-|\iota|}$. (2) is
Lemma~\ref{lem:Fseries}(1) with $N=b^e$ and $L=b^f$.
\end{proof}

A \emph{dual pair} for $(b,C,M,R,w,w')$ is a primal system $(V_e)$ for
$(b,C,M,R,w)$ together with a second weight $w'$ of scale $R$ such that,
whenever $R\le b^e$ and $x$ has denominator $b^e$, $\delta_{b^e}V_e(x)$ is
$(M,C)$-small at $x$ for $(w',b^e)$. Put
\[
 \Sigma(\eta)=\lim_{e\to\infty}S_{b^e}V(\eta),\qquad
 I(x)=\int_{\R^\iota}e(\eta\cdot x)\Sigma(\eta)\dd\eta .
\]

\begin{proposition}\label{prop:spectrum}
Given $b,C,M$ and $|\iota|$ there are $C'\ge0$ and $M''$ such that for every dual pair,
every $x$ and every $K$, the limit $\Sigma(x)$ exists and
\begin{enumerate}
\item[(i)] $b^{e(K+1)}\|S_{b^e}V(x)-\Sigma(x)\|\le M''(K)$ whenever
$R^2\le b^e$ and $2\|x\|\le b^e$;
\item[(ii)] $w'(x)^K\|\Sigma(x)\|\le M''(K)R^{2C'}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $d,c_\iota$ be as in Lemma~\ref{lem:Fseries}(2), let $M'$ be the function
attached to $(b,C,M)$ by Proposition~\ref{prop:periodconv}, and put $A_0=2^dM'(d)$,
$C_0=2d+2C$, $k(K)=K+K(|\iota|+C)$ and
$M_1(K)=2^{k(K)}M(k(K))b^{|\iota|+C}+c_\iota A_0$. We apply
Proposition~\ref{prop:periodconv} to $A_e=S_{b^e}V$, the weight $w'$, the
constant $C+C_0$ and the function $M_1$. Condition (S) is
Lemma~\ref{lem:Fprimal}(2) with $f=1$. For (P), let $R\le b^e$, let $\eta$
be any point, and let $K\ge0$ and $\rho\ge1$ with $\rho\le w'(\eta+b^em)$ for
all $m$. We show $\rho^K\|S_{b^e}V(\eta)\|\le M_1(K)b^{e(C+C_0)}$.

Choose $f$ with $\rho^K\le b^f\le b\rho^K$, and $t$ of denominator
$b^{e+f}$ with $b^{e+f}\|\eta-t\|\le1$ (take $t_i=\lfloor b^{e+f}\eta_i\rfloor
/b^{e+f}$). Write $k=k(K)$.

\proofstep{Points near $t$} Let $a\in\mathbb Z^\iota$. The point $t+b^ea$ has
denominator $b^{e+f}$, and $R\le b^{e+f}$. For every $m$,
$R\|(t+b^ea+b^{e+f}m)-(\eta+b^e(a+b^fm))\|=R\|t-\eta\|\le1$, so
$\rho\le w'(\eta+b^e(a+b^fm))\le2w'(t+b^ea+b^{e+f}m)$. With
$\rho'=\max(1,\rho/2)$, Lemma~\ref{lem:Fprimal}(1) and the smallness of
the dual give
$\rho^{k}\|S_{b^{e+f}}V(t+b^ea)\|\le2^k\rho'^k\|\delta_{b^{e+f}}V_{e+f}(t+b^ea)\|
\le2^kM(k)b^{(e+f)C}$.

\proofstep{At $t$} By Lemma~\ref{lem:Fprimal}(2), $S_{b^e}V(t)$ is a sum of
$b^{f|\iota|}$ such terms. Adding their bounds gives
\[
 \rho^k\|S_{b^e}V(t)\|\le2^kM(k)b^{eC}b^{f(|\iota|+C)}
 \le2^kM(k)b^{eC}(b\rho^K)^{|\iota|+C}.
\]
Dividing by
$\rho^{K(|\iota|+C)}$ gives
$\rho^K\|S_{b^e}V(t)\|\le2^kM(k)b^{|\iota|+C}b^{eC}$.

\proofstep{From $t$ to $\eta$} By Corollary~\ref{cor:primal}(2),
$(1+\|m\|)^d\|V(b^{-e}m)\|\le A_0b^{eC_0}$. By Lemma~\ref{lem:Fseries}(2) with
$N=b^e$, $\|S_{b^e}V(\eta)-S_{b^e}V(t)\|\le c_\iota A_0b^{eC_0}\|\eta-t\|$, and
$\rho^K\|\eta-t\|\le b^{e+f}\|\eta-t\|\le1$.

Adding, and using $b^e\ge1$, gives (P). Proposition~\ref{prop:periodconv}
yields the limit and (i) and (ii) with $C'=C+C_0$, for $M''$ the function
it attaches to $M_1$ and $C+C_0$.
\end{proof}

\begin{theorem}\label{thm:poissonconverse}
Let $(V_e)$ be a dual pair. Then $\Sigma$ is continuous and rapidly
decreasing, $I$ is rapidly decreasing, $I$ is a Schwartz function with
Fourier transform $\widehat I=\Sigma$, and $I(x)=V(x)$ for every $x$ of
denominator a power of $b$. Moreover there is $C''$, depending only on
$b,C,M$ and $|\iota|$, such that for each $K$ there is $A$, also depending
only on these data and $K$, with $w(x)^K\|I(x)\|\le AR^{C''}$ for all $x$.
\end{theorem}

\begin{proof}
\proofstep{$\Sigma$ is rapidly decreasing and continuous} The first claim
follows from Proposition~\ref{prop:spectrum}(ii) and
Lemma~\ref{lem:weightfar}(2). Each $S_{b^e}V$ is continuous, being a
uniformly convergent series of continuous functions, its terms being
bounded by $\|V(m/b^e)\|$ (Corollary~\ref{cor:primal}(3)). On the ball
$\|y\|\le\|x\|+1$, Proposition~\ref{prop:spectrum}(i) with $K=0$ gives
$\|S_{b^e}V(y)-\Sigma(y)\|\le M''(0)b^{-e}$ once $b^e\ge R^2$ and
$b^e\ge2(\|x\|+1)$. So $\Sigma$ is a locally uniform limit of continuous
functions. Being continuous and rapidly decreasing, $\Sigma$ is integrable,
so $I$ is defined.

\proofstep{Values at $b$-adic points} Let $x$ have denominator $b^e$. By
dominated convergence $I(x)$ is the limit as $f\to\infty$ of the integrals
over the cubes $\|\eta\|\le b^f/2$. For $f\ge e$ with $b^f\ge R^2$,
Lemma~\ref{lem:Fseries}(3) with $N=b^f$ and $P=V$ gives
$\int_{\|\eta\|\le b^f/2}e(\eta\cdot x)S_{b^f}V(\eta)\dd\eta=V(x)$. On this
cube $2\|\eta\|\le b^f$, so by Proposition~\ref{prop:spectrum}(i) with
$K=|\iota|$ the two integrals differ by at most
$b^{f|\iota|}M''(|\iota|)b^{-f(|\iota|+1)}=M''(|\iota|)b^{-f}$. Hence
$I(x)=V(x)$.

\proofstep{A Lipschitz bound for $I$} Let $d'=|\iota|+1$, so that
$J=\int(1+\|\eta\|)^{-d'}\dd\eta<\infty$. By
Proposition~\ref{prop:spectrum}(ii) and Lemma~\ref{lem:weightfar}(2) for
$w'$,
$(1+\|\eta\|)^{d'+1}\|\Sigma(\eta)\|\le(2R)^{d'+1}M''(d'+1)R^{2C'}$. By
Lemma~\ref{lem:expsums}(1),
$|e(\eta\cdot x)-e(\eta\cdot y)|\le8|\iota|\,\|x-y\|(1+\|\eta\|)$. Therefore
$\|I(x)-I(y)\|\le A_1R^{d'+1+2C'}\|x-y\|$ with
$A_1=8|\iota|J2^{d'+1}M''(d'+1)$.

\proofstep{Decay of $I$} Fix $K$ and $x$. Choose $e$ with
$Rw(x)^K\le b^e\le bRw(x)^K$ and $t$ of denominator $b^e$ with
$b^e\|x-t\|\le1$. Then $R\le b^e$ and $R\|x-t\|\le1$, so $w(x)\le2w(t)$. Let
$k'=K+2CK$. By the values at $b$-adic points and
Corollary~\ref{cor:primal}(1), with $M'$ attached to $(b,C,M)$,
\[
 w(x)^{k'}\|I(t)\|\le(2w(t))^{k'}\|V(t)\|\le2^{k'}M'(k')b^{2eC}
 \le2^{k'}M'(k')b^{2C}R^{2C}w(x)^{2CK},
\]
so $w(x)^K\|I(t)\|\le2^{k'}M'(k')b^{2C}R^{2C}$. Since $w(x)^K\le b^e/R\le b^e$ (as $R\ge1$), the
Lipschitz bound gives $w(x)^K\|I(x)-I(t)\|\le A_1R^{d'+1+2C'}$. Adding, and
using $R\ge1$, gives the last assertion with $C''=2C+d'+1+2C'$ and
$A=2^{k'}M'(k')b^{2C}+A_1$. By Lemma~\ref{lem:weightfar}(2), $I$ is
rapidly decreasing.

\proofstep{Schwartz property} By definition $I=\check\Sigma$. The function
$\Sigma$ is continuous and rapidly decreasing, and so is $\check\Sigma=I$.
Lemma~\ref{lem:schwartzback} shows that $I$ is a Schwartz function with
$\widehat I=\Sigma$.
\end{proof}

\begin{proposition}[Dependence on the scale]\label{prop:poissonscale}
For every $\epsilon>0$ and integer $K\ge0$ a dual pair satisfies
\[
 w(x)^K\|I(x)\|+w'(x)^K\|\Sigma(x)\|
 \le A_{K,\epsilon}R^{C+\epsilon}.
\]
The constant depends only on $b,C,M,|\iota|,K,\epsilon$.
When $C=0$ the estimate holds with $\epsilon=0$.
\end{proposition}

\begin{proof}
Write $d=|\iota|$. For either $(F,u)=(I,w)$ or
$(F,u)=(\Sigma,w')$ we first have, for $N=b^e\ge R$,
\begin{equation}\label{eq:bothmesh}
 u(y)^j\|F(y)\|\le L_j N^C\qquad(y\in N^{-1}\mathbb Z^\iota).
\end{equation}
For $I$ this is Corollary~\ref{cor:meshperiod} and
Theorem~\ref{thm:poissonconverse}. For $\Sigma$ take the primal
system $U_e=S_{b^e}V$. It has period $b^e$ in each coordinate
by the exponential formula, satisfies compatibility by
Lemma~\ref{lem:Fprimal}(2), and on its mesh has the required
smallness by part~(1) of that lemma. Thus the same corollary
applies with the original $M,C$. For $C=0$ approximate $x$ by
mesh points $y\to x$ with $R\|x-y\|\le1$. Continuity of $F$ and
$u(x)\le2u(y)$ give the assertion.

For $C>0$ put $D=\max(C'',2C')$ from the preceding theorem and
proposition. Both Fourier partners are bounded at $z$ by
$A_j R^D(1+\|z\|/R)^{-j}$ for each $j$, since
$1+\|z\|/R\le 2u(z)$. Differentiating their respective inverse
and forward integrals gives, for every coordinate $i$ and $h\ge1$,
\[
 \sup_y\|\partial_i^h F(y)\|\le B_h R^{D+d+h}.
\]
Indeed the multiplier has modulus at most $(2\pi\|z\|)^h$.
Take $j=h+d+1$ and substitute $z=Rv$ to get the bound with a
finite constant.

Set $\alpha=\epsilon/C$ and choose an integer $h\ge1$ with
$\alpha h\ge D+d$ and $h\ge K$. Take the least $N=b^e$ with
$N\ge hR^{1+\alpha}u(x)$. In each coordinate use the $h$ nodes
$(\lfloor Nx_i\rfloor+r)/N$, $0\le r<h$, for interpolation at $x_i$.
The sum of the absolute Lagrange coefficients is bounded by a
constant $B'_h$ since after rescaling the nodes are $0,\ldots,h-1$
and evaluation is in $[0,1]$. This formula reproduces all polynomials
of degree below $h$ by the root count. Subtracting the Taylor polynomial
at $x_i$ therefore bounds the one-coordinate error by
$B'_h(h/N)^h\sup\|\partial_i^h F\|/h!$ by the integral remainder.
Telescope the $d$ coordinate replacements, each previous replacement
costing at most $B'_h$ in supremum norm. The resulting tensor product
formula has total absolute coefficient at most $(B'_h)^d$ and error
at most a constant times $N^{-h}R^{D+d+h}$. Multiplication by
$u(x)^K$ leaves this bounded by a constant by the choices of $N,h$.

Every node $y$ satisfies $R\|x-y\|\le Rh/N\le1$, so $u(x)\le2u(y)$.
Apply \eqref{eq:bothmesh} with $j=K+C$ and use
$N<bhR^{1+\alpha}u(x)$ to obtain
\[
 u(x)^K\|F(y)\|
 \le 2^{K+C}L_{K+C}N^C u(x)^{-C}
 \le 2^{K+C}L_{K+C}(bh)^C R^{C+\epsilon}.
\]
Summing with the interpolation coefficients proves the estimate.
\end{proof}

\begin{proposition}[Failure of the endpoint for positive $C$]\label{ex:poissonendpoint}
Fix $b\ge2$ and an integer $C>0$. Already in one dimension there
is a common $M$ and a sequence of scalar dual pairs for which
$\sup_x|I(x)|/R^C$ is unbounded.
\end{proposition}

\begin{proof}
Let $H=b^j$, $R=b^H$, $Q=RH$ for integers $j\ge1$, and take
$w(x)=w'(x)=2+2|x|/R$. These are weights since the change over
distance $1/R$ is at most $2/R^2\le2$. Choose a smooth function
$\psi$ supported in $[-1,1]$ with $\psi(0)=1$, for instance
$\exp(1-1/(1-t^2))$ inside and zero outside (all derivatives vanish
at the endpoints by exponential decay). Put
\[
 f(x)=Q^C\psi(\sqrt R\,x)\sin(2\pi Qx),\qquad
 V_e(x)=\sum_{m\in\mathbb Z}f(x+Nm),\quad N=b^e.
\]
The sums are locally finite and regrouping by residues gives primal
compatibility. On the mesh they vanish for $N\le Q$ since $Q/N$ is
then an integer. For $N>Q$ at most one translate contributes, its
weight is at most four and $Q^C\le N^C$, giving primal smallness.

For $N\ge R$ and a mesh frequency $\eta$, take its representative
$t$ modulo $N$ with $|t|\le N/2$. By Lemma~\ref{lem:cells} the
discrete transform equals
$N^{-1}\sum_m f(m/N)e(-tm/N)$. Its absolute value is at most a
constant times $Q^C/\sqrt R$, since at most $2N/\sqrt R+1$ terms
occur. For integer $k\ge1$, multiplication by
$(1-e(-t/N))^k$ replaces the sampled values by their $k$th backward
differences, by shifting the finite sum. Each difference is bounded
by $N^{-k}\sup|f^{(k)}|\le B_k N^{-k}Q^{C+k}$ by repeated integration
and the product rule. At most $2N/\sqrt R+k+1$ terms remain.
Since $|1-e(-t/N)|\ge4|t|/N$ by concavity of sine on $[0,\pi/2]$,
we obtain
\[
 (2+2|t|/R)^k|\delta_N V_e(\eta)|
 \le B'_k Q^C R^{-1/2}(1+H^k)
 \le B''_k N^C.
\]
Here one uses the undifferenced bound for $|t|\le R$ and
$H^C(1+H^k)b^{-H/2}$ is bounded independently of $j$.
Every permitted $\rho$ is at most $w'(t)$, so these bounds, including
$k=0$, give a single $M$ for both requirements.
The limit on the union of the meshes is $f$, as all nonzero
translates eventually disappear at each fixed point. Hence $I=f$
by Theorem~\ref{thm:poissonconverse}, continuity and density.
At $x=1/(4Q)$ we have $|I(x)|/R^C=H^C|\psi(\sqrt R/(4Q))|$,
which tends to infinity.
\end{proof}

\subsection{Bounded, negligible and rapidly decreasing families}\label{sec:c08-families}

\sectionopening{In this subsection, we define, for families indexed by a set
$I$ and scales on $I$, the notions bounded, negligible and rapid, and prove
their closure properties (Lemmas~\ref{lem:boundedfam}
and~\ref{lem:rapidfam}).}

Let $I$ be a set, called the index set. A \emph{scale} is a function
$R\colon I\to\R$. Put $\beta(r)=\max(2,|r|)$, so that $\beta\ge2$, $|r|\le\beta(r)$,
$\beta(r)=r$ if $r\ge2$ and $\beta(r)\le2r$ if $r\ge1$. For a family
$f=(f_i)_{i\in I}$ in a normed space, define:
\begin{itemize}
\item $f$ is \emph{bounded by $R$} if for some integer $C\ge0$,
$\|f_i\|\le\beta(R_i)^C$ for all $i$;
\item $f$ is \emph{negligible for $R$} if for every integer $K\ge0$ there is
$M$ with $\beta(R_i)^K\|f_i\|\le M$ for all $i$;
\item $f$ is \emph{rapid for $(H,w)$}, where $H$ and $w$ are scales, if for
some integer $C\ge0$ and every $K$ there is $M$ with
$\beta(w_i)^K\|f_i\|\le M\beta(H_i)^C$ for all $i$.
\end{itemize}

\begin{lemma}\label{lem:boundedfam}
Let $R,R',H,H',w,w'$ be scales on $I$.
\begin{enumerate}
\item Bounded families and negligible families are each closed under sums,
negatives and finite sums, and under passing to a family of smaller norms.
A negligible family is bounded. Products of bounded families are bounded,
and the product of a negligible family and a bounded family, in either
order, is negligible; here products are taken in a normed algebra (so
$\|xy\|\le\|x\|\|y\|$). These statements also hold for scalar multiplication
in a normed space, since $\|c_ix_i\|\le|c_i|\|x_i\|$ and the product argument
applies.
\item If $f$ is bounded by $R'$ and $R'$ is bounded by $R$, then $f$ is
bounded by $R$. If $f$ is negligible for $R'$ and $R$ is bounded by $R'$,
then $f$ is negligible for $R$.
\item If $a$ is real and negligible for $R$ and $s>0$, then $|a|^s$ is
negligible for $R$. If $a$ is bounded by $R$ and $s\ge0$, so is $|a|^s$.
\item If $T\ge0$, $R$ is bounded by $T$ and $c>0$, then $e^{-cT}$ is
negligible for $R$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For sums, take the larger exponent $C$ and the constant $2$, and use
$\beta\ge1$: $\|f_i+f'_i\|\le2\beta(R_i)^{\max(C,C')}\le\beta(R_i)^{1+\max(C,C')}$,
since $\beta\ge2$. For negligible families add the constants $M$. A
negligible family is bounded by $K=0$: $\|f_i\|\le M\le\beta(R_i)^{C}$ for
$C$ with $2^C\ge M$. Products of bounded families add exponents. If $f$ is
negligible and $g$ bounded with exponent $C$, then
$\beta(R_i)^K\|f_ig_i\|\le\beta(R_i)^{K+C}\|f_i\|\beta(R_i)^{-C}\|g_i\|$, which is
at most the constant for $f$ at $K+C$.

(2) If $|R'_i|\le\beta(R_i)^c$, then $\beta(R'_i)\le\beta(R_i)^{c+1}$, because
$2\le\beta(R_i)^{c+1}$ and $|R'_i|\le\beta(R_i)^{c}\le\beta(R_i)^{c+1}$. If
$\|f_i\|\le\beta(R'_i)^a$, then $\|f_i\|\le\beta(R_i)^{(c+1)a}$. Likewise, if $R$ is
bounded by $R'$, so that $\beta(R_i)\le\beta(R'_i)^{c'}$ for some $c'$, and $f$ is negligible for
$R'$, then $\beta(R_i)^K\|f_i\|\le\beta(R'_i)^{c'K}\|f_i\|\le M$, where $M$ is the
constant for $f$ at $c'K$.

(3) Let $K\ge0$. The family $\beta(R_i)^{K/s}$ is bounded by $R$, so by (1)
the family $\beta(R_i)^{K/s}|a_i|$ is negligible, hence at most some $M$.
Raising to the power $s$ gives $\beta(R_i)^K|a_i|^s\le M^s$. The bounded case
is similar, since $|a_i|^s\le\beta(R_i)^{Cs}\le\beta(R_i)^{\lceil Cs\rceil}$.

(4) We have $\beta(T_i)\le2+T_i$. For $K\ge0$ and $y\ge0$,
$y^K/K!\le e^y$; with $y=c\beta(T_i)$ this gives
$c^K\beta(T_i)^K\le K!\,e^{c\beta(T_i)}\le K!\,e^{2c}e^{cT_i}$. Hence
$\beta(T_i)^Ke^{-cT_i}\le K!e^{2c}/c^K$, so $e^{-cT}$ is negligible for $T$.
Since $R$ is bounded by $T$, (2) gives negligibility for $R$.
\end{proof}

\begin{lemma}\label{lem:rapidfam}
Let $H,w$ be scales on $I$ and $f$ a family.
\begin{enumerate}
\item $f$ is rapid for $(H,w)$ if and only if there are real families $a,b$,
with $a$ negligible for $w$ and $b$ bounded by $H$, such that
$\|f_i\|\le|a_i||b_i|$ for all $i$.
\item If $H\ge1$ and $w\ge1$, then $f$ is rapid for $(H,w)$ if and only if
for some $C$ and every $K$ there is $M$ with $w_i^K\|f_i\|\le MH_i^C$.
\item Rapid families for $(H,w)$ are closed under sums, finite sums,
negatives, passage to smaller norms, and multiplication by families bounded
by $H$. A rapid family is bounded by $H$. A family negligible for $w$ is
rapid. If $f$ is rapid for $(H,w)$, $H$ is bounded by $H'$, and $w'$ is
bounded by $w$, then $f$ is rapid for $(H',w')$. If $f$ is rapid and $H$ is
bounded by $w$, then $f$ is negligible for $w$. If $s>0$ then $\|f\|^s$ is
rapid.
\item If $I$ is covered by finitely many subsets $I_k$ and the restriction
of $f$ to each $I_k$ is rapid for the restricted scales, then $f$ is rapid.
\item If $f$ is rapid for $(H,w)$ and for $(H,w')$, then it is rapid for
$(H,w+w')$.
\item If $f$ is bounded by $H$ and $\beta(w_i)\le A$ for all $i$, then $f$
is rapid for $(H,w)$.
\item If $f$ is bounded by $H$ and, for every integer $C\ge0$, the
restriction of $f$ to $\{i:\beta(H_i)\le\beta(w_i)^C\}$ is negligible for $w$,
then $f$ is rapid for $(H,w)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) If $f$ is rapid with exponent $C$, take $a_i=\|f_i\|/\beta(H_i)^C$ and
$b_i=\beta(H_i)^C$. Conversely, if $\beta(w_i)^K|a_i|\le M$ and
$|b_i|\le\beta(H_i)^C$, then $\beta(w_i)^K\|f_i\|\le M\beta(H_i)^C$.

(2) Use $r\le\beta(r)\le2r$ for $r\ge1$, adjusting $M$ by factors $2^C$ and
$2^K$.

(3) Everything follows from (1) and Lemma~\ref{lem:boundedfam}. For sums,
$\|f_i+f'_i\|\le|a_i||b_i|+|a'_i||b'_i|\le(|a_i|+|a'_i|)(|b_i|+|b'_i|)$. A rapid
family is bounded, by taking $K=0$. If $f$ is negligible, take $a=\|f\|$ and
$b=1$. For the change of scales, apply Lemma~\ref{lem:boundedfam}(2) to $a$
and $b$. If $H$ is bounded by $w$, then $b$ is bounded by $w$, and $ab$ is
negligible for $w$. For powers, $\|f_i\|^s\le|a_i|^s|b_i|^s$, and
Lemma~\ref{lem:boundedfam}(3) applies.

(4) Let $g^{(k)}_i=f_i$ for $i\in I_k$ and $0$ otherwise. Each $g^{(k)}$ is
rapid, with the same $C$ as on $I_k$ and constants $\max(M,0)$. Also $\|f_i\|\le\sum_k\|g^{(k)}_i\|$.
Apply (3).

(5) By (4), it suffices to treat separately the two parts of $I$ given by whether $|w_i|\le|w'_i|$. Where it holds,
$|w_i+w'_i|\le2|w'_i|$, so $w+w'$ is bounded by $w'$ there, and (3) applies to
the rapid family for $(H,w')$. The other part is the same with $w$.

(6) $\beta(w_i)^K\|f_i\|\le A^K\beta(H_i)^C$.

(7) Let $f$ be bounded with exponent $C$. Fix $K$ and let $M$ be the
constant at $K$ for the restriction of $f$ to
$\{i:\beta(H_i)\le\beta(w_i)^K\}$. For such $i$,
$\beta(w_i)^K\|f_i\|\le M\le\max(M,1)\beta(H_i)^{C+1}$. Otherwise
$\beta(w_i)^K<\beta(H_i)$, so
$\beta(w_i)^K\|f_i\|\le\beta(H_i)\beta(H_i)^C\le\max(M,1)\beta(H_i)^{C+1}$. So $f$ is
rapid with exponent $C+1$.
\end{proof}

\begin{remark}[Uniformity in the weight exponent]\label{rem:rapidepsilon}
The condition in Lemma~\ref{lem:rapidfam}(7) is also necessary:
on each indicated set, $H$ is bounded by $w$, so part~(3) applies.
If the initial bound is $\beta(H_i)^C$, then for every fixed
$\epsilon>0$ the conclusion even gives
\[
 \beta(w_i)^K\|f_i\|\le M_{K,\epsilon}\beta(H_i)^{C+\epsilon}.
\]
Indeed use the restriction with exponent $\lceil K/\epsilon\rceil$.
Outside it $\beta(w_i)^K\le\beta(H_i)^\epsilon$.
The loss cannot simply be dropped: for positive integers $n$ take
$H_n=2^n$, $w_n=n$ and $f_n=H_n^C$. Each restriction is finite
since $2^n$ eventually exceeds any fixed power of $n$, whereas
$\beta(w_n)|f_n|/H_n^C$ is unbounded.
\end{remark}

\subsection{Schwartz seminorms}\label{sec:c08-sizes}

\sectionopening{In this subsection, we define the seminorms $\sigma_k$ on the
Schwartz space, $k$-bounds and decay to order $k$, and record their
elementary properties (Lemmas~\ref{lem:sizes} and~\ref{lem:bounds}). They are
used for adelic test functions in Subsection~\ref{sec:c08-testfns} and in
Section~\ref{sec:toric}.}

Here $V,W$ are finite-dimensional real normed spaces and $E,F$
are real normed spaces. Let $\mathcal S(V,E)$ be the Schwartz space and $D^jf$
the $j$-th Fr\'echet derivative. For an integer $k\ge0$ put
\[
 \sigma_k(f)=\sup_{0\le j\le k,\;u\in V}(1+\|u\|)^k\|D^jf(u)\| .
\]
We say that a smooth $g\colon V\to E$ has \emph{$k$-bound $w$}, for
$w\colon V\to\R$, if $\|D^jg(u)\|\le w(u)$ for all $j\le k$ and $u$. We say
that $g$ \emph{decays to order $k$ with constant $M$} if it has $k$-bound
$u\mapsto M(1+\|u\|)^{-k}$.

\begin{lemma}\label{lem:sizes}
\begin{enumerate}
\item $\sigma_k$ is finite on $\mathcal S(V,E)$. It is a seminorm,
$\sigma_k\le\sigma_{k+1}$, and $\sigma_k(f)\le M$ if and only if $f$ decays to
order $k$ with constant $M$. Each standard Schwartz seminorm
$p_{l,j}(f)=\sup_u\|u\|^l\|D^jf(u)\|$ with $l,j\le k$ satisfies
$p_{l,j}\le\sigma_k$. Conversely
$\sigma_k\le2^k\max_{l,j\le k}p_{l,j}$. Hence the $\sigma_k$ define the
Schwartz topology.
\item For every continuous seminorm $q$ on $\mathcal S(V,E)$ there are $l$
and $C>0$ with $q\le C\sigma_l$. For a continuous linear map
$T\colon\mathcal S(V,E)\to\mathcal S(W,F)$ and every $k$ there are $l$ and
$C>0$ with $\sigma_k(Tf)\le C\sigma_l(f)$. For a continuous linear map
$T\colon\mathcal S(V,E)\to F$ there are $l$ and $C>0$ with
$\|Tf\|\le C\sigma_l(f)$.
\item A smooth $g$ that, for every $k$, decays to order $k$ with some
constant $M_k$, lies in $\mathcal S(V,E)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Finiteness follows from $(1+\|u\|)^k\le2^k\max(1,\|u\|^k)$. This
inequality also gives the last bound. Subadditivity and homogeneity hold
pointwise in $(j,u)$. Monotonicity holds because $1+\|u\|\ge1$. The
equivalence is the definition. The bound $\|u\|^l\le(1+\|u\|)^k$ gives
$p_{l,j}\le\sigma_k$.
(2) Let $q$ be a continuous seminorm. The set $\{q<1\}$ is an open
neighbourhood of $0$. Since the topology is defined by the $p_{l,j}$, it
contains a set $\{p<\varepsilon\}$, where $p$ is the maximum of finitely
many $p_{l,j}$ and $\varepsilon>0$. By homogeneity $q\le\varepsilon^{-1}p$. Then (1) applies with $l$ the largest index that
occurs. The second statement applies this to
$q=\max_{l,j\le k}p_{l,j}\circ T$ and uses (1). The third uses
$q=\|T\cdot\|$.
(3) Let $l,j\ge0$, and let $g$ decay to order $l+j$ with constant $M$. Then
$\|u\|^l\|D^jg(u)\|\le(1+\|u\|)^{l+j}M(1+\|u\|)^{-(l+j)}=M$.
\end{proof}

\begin{lemma}\label{lem:bounds}
Let $g,g'\colon V\to E$ be smooth, with $k$-bounds $w$ and $w'$.
\begin{enumerate}
\item $\|g\|\le w$, and $w\ge0$. Any larger function is also a $k$-bound,
and $w$ is a $k'$-bound for $k'\le k$. A constant $c$ has $k$-bound $\|c\|$.
The sum $g+g'$ has $k$-bound $w+w'$.
\item For a continuous linear map $L\colon E\to F$, $L\circ g$ has $k$-bound
$\|L\|w$. Also $u\mapsto g(u+a)$ has $k$-bound $u\mapsto w(u+a)$.
\item If $L\colon W\to V$ is continuous linear and $1\le B$ with
$\|L\|\le B$, then $g\circ L$ has $k$-bound $B^kw\circ L$. In particular, if
$|c|\le B$, then $u\mapsto g(cu)$ has $k$-bound $B^kw(cu)$.
\item Let $\mathbb K$ be $\R$ or $\mathbb C$ and $E$ a $\mathbb K$-normed
space. If $c\colon V\to\mathbb K$ has $k$-bound $v$, then $cg'$ has
$k$-bound $2^kvw'$. For finitely many $c_a\colon V\to\mathbb K$ with
$k$-bounds $w_a$, the product $\prod_ac_a$ has $k$-bound
$\prod_a2^kw_a$.
\item If $L\colon V\to\R$ is linear with $\|L\|\le B$ and $B\ge1$, then
$u\mapsto e(L(u))$ has $k$-bound $(7B)^k$.
\item If $g$ decays to order $k$ with constant $M$, then $M\ge0$ and $g$ has
$k$-bound $M$. If $L\colon W\to V$ is linear, $a\in V$, $1\le B$, $\|L\|\le B$
and $1+\|u\|\le A(1+\|Lu+a\|)$ for all $u$, then $u\mapsto g(Lu+a)$ decays to
order $k$ with constant $(AB)^kM$. In particular $u\mapsto g(u-a)$ decays to
order $k$ with constant $(1+\|a\|)^kM$. If $1\le A$, $1\le B$,
$\|Lu\|\le B\|u\|$ and $\|u\|\le A\|Lu\|$, then $g\circ L$ decays to order $k$
with constant $(AB)^kM$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Take $j=0$. The rest is immediate. For constants, $D^jc=0$ for $j\ge1$.
(2) $D^j(L\circ g)=L\circ D^jg$, and translation commutes with $D^j$.
(3) $D^j(g\circ L)(u)=D^jg(Lu)\circ(L,\dots,L)$, which has norm at most
$\|L\|^j\|D^jg(Lu)\|\le B^kw(Lu)$, since $j\le k$, $B\ge1$ and $w\ge0$ by (1). For scaling use
$L=c\cdot\mathrm{id}$.
(4) By the Leibniz rule,
$\|D^j(cg')\|\le\sum_{i\le j}\binom ji\|D^ic\|\|D^{j-i}g'\|\le2^jvw'\le2^kvw'$.
The product follows by induction, starting from the constant $1$ with bound
$1$.
(5) The $j$-th derivative of $t\mapsto e(t)$ is $(2\pi i)^je(t)$, of absolute
value $(2\pi)^j\le7^j\le7^k$. By (3), applied to $g=e$ on $\R$ (in place of $V$) and to
$L\colon V\to\R$ (so that $V$ plays the role of $W$), the composite has $k$-bound $B^k7^k$.
(6) $M\ge0$ from $u=0$, and $M(1+\|u\|)^{-k}\le M$. For the affine map,
combine (2) and (3), so that the $k$-bound is
$B^kM(1+\|Lu+a\|)^{-k}\le B^kMA^k(1+\|u\|)^{-k}$. For translation by $-a$, take
$L=\mathrm{id}$, $B=1$, $A=1+\|a\|$, and use
$1+\|u\|\le1+\|u-a\|+\|a\|\le(1+\|a\|)(1+\|u-a\|)$. For the last statement,
take $a=0$, and use $\|L\|\le B$ and $1+\|u\|\le1+A\|Lu\|\le A(1+\|Lu\|)$.
\end{proof}

\begin{proposition}[Schwartz bounds for dual pairs]\label{prop:dualseminorm}
Let $(F,u)$ denote either $(I,w)$ or $(\Sigma,w')$ of
Theorem~\ref{thm:poissonconverse}. For $\epsilon>0$ and nonnegative
integers $j,K$,
\[
 \sup_x u(x)^K\|D^jF(x)\|\le A_{j,K,\epsilon}R^{C+j+\epsilon},
 \qquad
 \sigma_k(F)\le B_{k,\epsilon}R^{C+2k+\epsilon}\quad(k\ge0).
\]
Only the displayed indices and $b,C,M,|\iota|$ enter the constants.
Thus for fixed $j$ the exponent in the first estimate is independent
of $K$. For $C+k>0$ the second estimate generally fails at
$\epsilon=0$.
\end{proposition}

\begin{proof}
For $j=0$ use Proposition~\ref{prop:poissonscale}. Let $j>0$ and
put $d=|\iota|$, $\alpha=\epsilon/(2j)$. Differentiating the
Fourier integral in a direction $v$ with $\|v\|\le1$ gives
\[
 \sup_x\|\partial_v^m F(x)\|\le B_m R^{C+\epsilon/2+d+m}.
\]
Indeed the multiplier is bounded by $(2\pi d\|z\|)^m$.
Apply Proposition~\ref{prop:poissonscale} to the opposite partner
with exponent $m+d+1$ and loss $\epsilon/2$, and substitute $z=Ry$.
The remaining integral is bounded by a constant times
$\int(1+\|y\|)^{-d-1}\dd y$, since either weight at $Ry$ is
at least $(1+\|y\|)/2$. This argument also supplies smoothness
of the forward transform.

Choose an integer $m>j$ with $m-j\ge K$ and $\alpha(m-j)\ge d$.
Set $h=(mR^{1+\alpha}u(x))^{-1}$. There are real coefficients
$a_0,\ldots,a_{m-1}$ such that
$\sum_{r=0}^{m-1}a_r P(r)=P^{(j)}(0)$ for every polynomial of
degree less than $m$: take the derivatives at zero of the Lagrange
basis polynomials at these nodes. Apply this to the order $m-1$
Taylor polynomial of $t\mapsto F(x+thv)$ at zero. By the integral
remainder,
\[
 \left\|\partial_v^j F(x)-h^{-j}\sum_{r=0}^{m-1}a_r F(x+rhv)\right\|
 \le B_{m,j} h^{m-j}\sup_y\|\partial_v^m F(y)\|.
\]
After multiplication by $u(x)^K$, the error is bounded by a
constant times
\[
 R^{C+\epsilon/2+d+j-\alpha(m-j)}u(x)^{K-m+j}
 \le R^{C+j+\epsilon/2}.
\]
For each node $R\|rhv\|\le1$, so $u(x)\le2u(x+rhv)$.
Use Proposition~\ref{prop:poissonscale} with weight exponent $K+j$
and loss $\epsilon/2$ on the sum. Its weighted sum is at most
a constant times $R^{C+\epsilon/2+j(1+\alpha)}=R^{C+j+\epsilon}$.

For the symmetric multilinear map $T=D^j F(x)$, expansion gives
\[
 T(v_1,\ldots,v_j)=\frac{1}{2^j j!}
 \sum_{\delta\in\{-1,1\}^j}\Big(\prod_i\delta_i\Big)
 T\Big(\sum_i\delta_i v_i,\ldots,\sum_i\delta_i v_i\Big).
\]
Only terms using every index once survive. For unit inputs each
sum has norm at most $j$, so the diagonal bound contributes at most
$j^j/j!$ in operator norm. Taking $K=k$ and $0\le j\le k$ now
gives the seminorm estimate since $1+\|x\|\le 2Ru(x)$.

For sharpness translate the function in
Proposition~\ref{ex:poissonendpoint} by $R$, using $f(x-R)$
and its periodisations. This works also for $C=0$: the estimates
there use only $C\ge0$ before the final divergence argument.
Since $R$ is an integer the translation permutes each mesh and
changes the sampled Fourier transform only by a phase. At a
nonzero primal summand the translated support has $|x+Nm|\le
R+R^{-1/2}$, so its weight is at most six. Thus a common $M$
still works. Choose $a=0$ for odd $k$ and $a=1/4$ for even $k$.
At $x=R+a/Q$ the term differentiating only the sine has modulus
$(2\pi)^k Q^{C+k}|\psi(a\sqrt R/Q)|$. Terms putting $l\ge1$
derivatives on the envelope are bounded by constants times
$Q^{C+k}(\sqrt R/Q)^l$. As $\sqrt R/Q\to0$, the derivative
therefore has modulus at least a fixed positive multiple of
$Q^{C+k}$ for large $H$. Hence $\sigma_k(I)/R^{C+2k}$ is at
least a positive multiple of $H^{C+k}$, unbounded if $C+k>0$.
For $C=k=0$ the endpoint follows from Proposition~\ref{prop:poissonscale}.
\end{proof}

\subsection{\texorpdfstring{The adeles of $\mathbb Q$}{The adeles of Q}}\label{sec:c08-adeles}

\sectionopening{In this subsection, we record the facts on the adeles of
$\mathbb Q$ used below: the compact open subgroups $q\widehat{\mathbb Z}$,
their Haar measures and the additive character $\psi$
(Lemma~\ref{lem:adeles}), and the corresponding statements on
$\mathbb A^\iota$ (Lemma~\ref{lem:adelicvectors}). They are used in
Subsection~\ref{sec:c08-testfns} and in Section~\ref{sec:toric}.}

Let $\mathbb A_f$ be the ring of finite adeles of $\mathbb Q$, the
restricted product of the $\mathbb Q_p$ with respect to the $\mathbb Z_p$.
Let $\widehat{\mathbb Z}=\prod_p\mathbb Z_p\subset\mathbb A_f$ and
$\mathbb A=\R\times\mathbb A_f$. Embed $\mathbb Q$ diagonally. For
$q\in\mathbb Q$ put $q\widehat{\mathbb Z}=\{qz:z\in\widehat{\mathbb Z}\}$.
For $a\in\R$ write $e(a)=e^{2\pi ia}$.

\begin{lemma}\label{lem:adeles}
\begin{enumerate}
\item $\widehat{\mathbb Z}$ is a compact open subring of $\mathbb A_f$, and
$\mathbb A_f$ is a locally compact, Hausdorff, second countable topological
ring, and $\widehat{\mathbb Z}\cap\mathbb Q=\mathbb Z$. Every $y\in\mathbb A_f$ satisfies $y-r\in\widehat{\mathbb Z}$ for
some $r\in\mathbb Q$, and $Ny\in\widehat{\mathbb Z}$ for some integer
$N\ge1$. The image of $\mathbb Q$ is dense in $\mathbb A_f$.
\item For $q\ne0$, the set $q\widehat{\mathbb Z}$ is a compact open subgroup,
and $y\in q\widehat{\mathbb Z}$ if and only if $q^{-1}y\in\widehat{\mathbb Z}$.
Also $q\widehat{\mathbb Z}\cap\mathbb Q=q\mathbb Z$. If $q\mathbb Z\ni r$, then $r\widehat{\mathbb Z}\subset
q\widehat{\mathbb Z}$. The sets $N\widehat{\mathbb Z}$, $N\ge1$, form a base
of neighbourhoods of $0$. Every compact set lies in $N^{-1}\widehat{\mathbb Z}$
for every sufficiently divisible $N$.
\item Let $q\ne0$, $y\in q\widehat{\mathbb Z}$ and $N\ge1$. There is exactly
one $t\in\mathbb Z/N$ with $y-qt\in qN\widehat{\mathbb Z}$, (the condition does
not depend on the integer chosen to represent $t$).
\item Let $\mu$ be the Haar measure on $\mathbb A_f$ with
$\mu(\widehat{\mathbb Z})=1$. Then
$\mu(q\widehat{\mathbb Z})=|q|^{-1}$ for $q\in\mathbb Q^\times$.
\item There is a unique continuous character $\psi\colon\mathbb A\to\mathbb
C^\times$ with $\psi(x)=e(x_\infty-r)$ whenever $x_f-r\in\widehat{\mathbb
Z}$ with $r\in\mathbb Q$. It is trivial on $\mathbb Q$, has absolute value
$1$, and satisfies $\psi(a,y)=e(a)\psi(0,y)$. Moreover $\psi(0,y)=1$ if and only if
$y\in\widehat{\mathbb Z}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $\widehat{\mathbb Z}$ is compact: enumerate the
countably many congruences modulo prime powers. Successive subsequences
and a diagonal choice give eventual agreement on every congruence,
and the compatible residues define a limit in the product of the
$\mathbb Z_p$. This gives compactness in the product metric (sum of
the discrete residue distances weighted by successive powers of $1/2$).
The subgroup is open by the restricted product topology. Since $\widehat{\mathbb Z}$ is a compact open subgroup of
a Hausdorff topological group, $\mathbb A_f$ is locally compact. It is
second countable because $\widehat{\mathbb Z}$ is a countable product of
compact metrizable spaces and $\mathbb A_f$ is the union of the countably
many translates $r+\widehat{\mathbb Z}$, $r\in\mathbb Q$, as shown next. A rational in every
$\mathbb Z_p$ has no denominator. Given $y$, the set $S$ of primes $p$ with
$y_p\notin\mathbb Z_p$ is finite. For $p\in S$ choose $r_p\in\mathbb
Z[1/p]$ with $y_p-r_p\in\mathbb Z_p$, which is the principal part of
$y_p$. Put $r=\sum_{p\in S}r_p$. For $\ell\ne p$ we have $r_p\in\mathbb
Z_\ell$, so $y-r\in\widehat{\mathbb Z}$. Taking $N$ to be the product of the
denominators of the $r_p$ gives $Ny\in\widehat{\mathbb Z}$.

For density, let
$N\ge1$. Applying the previous statement to $y/N$ gives $r$ with
$y/N-r\in\widehat{\mathbb Z}$, so $y-Nr\in N\widehat{\mathbb Z}$. Since the
$N\widehat{\mathbb Z}$ form a base of neighbourhoods of $0$ by (2), $\mathbb Q$
is dense.

(2) Multiplication by $q\ne0$ is a homeomorphism. The criterion for
rationals follows from (1) applied to $r/q$. If $r=qm$ with
$m\in\mathbb Z$, then $r\widehat{\mathbb Z}=q(m\widehat{\mathbb Z})\subset
q\widehat{\mathbb Z}$. The sets $N\widehat{\mathbb Z}=\prod_pp^{v_p(N)}\mathbb
Z_p$ form a base at $0$ in $\widehat{\mathbb Z}$, hence in $\mathbb A_f$. A
compact set is covered by finitely many translates $y_j+\widehat{\mathbb Z}$.
If $N_jy_j\in\widehat{\mathbb Z}$, then every $N$ divisible by all $N_j$
works.

(3) Write $y=qz$ with $z\in\widehat{\mathbb Z}$. By (1) applied to $z/N$
there is $r\in\mathbb Q$ with $z-Nr\in N\widehat{\mathbb Z}$. Then
$Nr\in\widehat{\mathbb Z}\cap\mathbb Q=\mathbb Z$. So $m=Nr$ is an integer,
and $y-qm\in qN\widehat{\mathbb Z}$. If $a,b$ are integers, then
$qa-qb\in qN\widehat{\mathbb Z}$ if and only if $N\mid a-b$, by (2). This
gives existence and uniqueness of the class.

(4) For existence, give each $p$-adic digit of each coordinate
of $\widehat{\mathbb Z}$ the independent uniform distribution on
$\{0,\dots,p-1\}$. A coset of $N\widehat{\mathbb Z}$ has mass
$1/N$ by counting the prescribed initial digits at primes dividing
$N$. These cosets generate the Borel sets and are permuted by
translation, so the probability measure is invariant. Copy it onto
every coset of $\widehat{\mathbb Z}$ in $\mathbb A_f$ and sum
over the countably many cosets. This is independent of representatives
and translation invariant. It is finite on compact sets by (2).

By (3), $q\widehat{\mathbb Z}$ is the disjoint union of the $N$
translates $qt+qN\widehat{\mathbb Z}$, $t\in\mathbb Z/N$. So
$\mu(q\widehat{\mathbb Z})=N\mu(qN\widehat{\mathbb Z})$. Write
$q=\pm a/d$ in lowest terms, with $a,d\ge1$. Then
$a\widehat{\mathbb Z}=q d\widehat{\mathbb Z}$, since $\pm1$ is a unit.
Taking $q=1$ and $N=a$ gives $\mu(a\widehat{\mathbb Z})=1/a$. Taking $N=d$
gives $\mu(q\widehat{\mathbb Z})=d\mu(a\widehat{\mathbb Z})=d/a=|q|^{-1}$.

(5) Choose for each $y$ some $r(y)\in\mathbb Q$ with
$y-r(y)\in\widehat{\mathbb Z}$, and put $\psi(x)=e(x_\infty-r(x_f))$. If
also $x_f-r\in\widehat{\mathbb Z}$, then $r-r(x_f)$ is a rational in
$\widehat{\mathbb Z}$, hence an integer, so $e(x_\infty-r)=\psi(x)$. Thus
$\psi$ does not depend on the choices and satisfies the defining property.
Additivity follows by applying the property to $r(x_f)+r(x'_f)$, which works
for $x+x'$. Continuity holds because $\psi$ is given near $x$ by the
continuous function $x'\mapsto e(x'_\infty-r(x_f))$ on the open set
$x'_f\in x_f+\widehat{\mathbb Z}$. Uniqueness is clear. For $q\in\mathbb Q$
take $r=q$, so $\psi(q)=e(0)=1$. The formula $\psi(a,y)=e(a)\psi(0,y)$ follows from additivity and
$\psi(a,0)=e(a)$ (take $r=0$). If $y\in\widehat{\mathbb Z}$, take $r=0$, so
$\psi(0,y)=1$. Conversely, if $\psi(0,y)=1$, choose $r\in\mathbb Q$ with
$y-r\in\widehat{\mathbb Z}$. Then $1=\psi(0,y)=e(-r)$, so $r\in\mathbb Z$ and
$y\in r+\widehat{\mathbb Z}=\widehat{\mathbb Z}$.
\end{proof}

\begin{lemma}\label{lem:adelicvectors}
Let $\iota$ be a finite set and $n=|\iota|$. Give $\mathbb A^\iota$ the
product Haar measure, where $\R$ carries Lebesgue measure and $\mathbb A_f$
carries $\mu$. Write $x=(x_\infty,x_f)$ with $x_\infty\in\R^\iota$ and
$x_f\in\mathbb A_f^\iota$, and put $\Lambda_q=(q\widehat{\mathbb Z})^\iota$.
\begin{enumerate}
\item For $q\ne0$, $\Lambda_q$ is a compact open subgroup of volume
$|q|^{-n}$. If $y\in\Lambda_q$ and $N\ge1$, there is exactly one
$t\in(\mathbb Z/N)^\iota$ with $y-qt\in\Lambda_{qN}$. Every compact set lies
in $\Lambda_{1/N}$ for every sufficiently divisible $N$. Every neighbourhood
of $0$ contains $\Lambda_N$ for every sufficiently divisible $N$. The image
of $\mathbb Q^\iota$ is dense in $\mathbb A_f^\iota$.
\item If $y\in\Lambda_q$ and $z\in\Lambda_r$, then $y\cdot z\in qr\widehat{\mathbb
Z}$. For $q\ne0$, $z\in\Lambda_{q^{-1}}$ if and only if $\psi(0,z\cdot y)=1$ for
all $y\in\Lambda_q$.
\item For $q\ne0$ and $z\in\mathbb A_f^\iota$,
\[
 \int_{\Lambda_q}\psi(0,z\cdot y)\dd y=
 \begin{cases}|q|^{-n},&z\in\Lambda_{q^{-1}},\\0,&\text{otherwise.}\end{cases}
\]
\item $\psi(x\cdot x')=e(x_\infty\cdot x'_\infty)\psi(0,x_f\cdot x'_f)$.
For integrable $g$ on $\mathbb A_f^\iota$ and $f$ on $\R^\iota$, the function
$x\mapsto g(x_f)f(x_\infty)$ is integrable, with integral
$\int g\cdot\int f$. For integrable $F$ on $\mathbb A^\iota$,
$\int F=\int_{\mathbb A_f^\iota}\int_{\R^\iota}F(u,y)\dd u\dd y$.
\item Let $T=([0,1)\times\widehat{\mathbb Z})^\iota$. Every $x\in\mathbb A^\iota$
has exactly one $t\in\mathbb Q^\iota$ with $t+x\in T$, and $\mathrm{vol}(T)=1$.
Any measurable $S\subset\mathbb A^\iota$ with the same property has volume $1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Everything follows coordinatewise from Lemma~\ref{lem:adeles}. The volume
is $\mu(q\widehat{\mathbb Z})^n$. The neighbourhood statement holds because
the $N\widehat{\mathbb Z}$ form a base at $0$ and $\Lambda_M\subset\Lambda_N$
when $N\mid M$.
(2) The first claim is coordinatewise, using
$(qz)(rz')=qr(zz')$. If $z\in\Lambda_{q^{-1}}$ and $y\in\Lambda_q$, then
$z\cdot y\in\widehat{\mathbb Z}$, so $\psi(0,z\cdot y)=1$ by
Lemma~\ref{lem:adeles}(5). Conversely, take $y=q\,\epsilon_i$, the vector
with $q$ in coordinate $i$ and $0$ elsewhere. Then $\psi(0,qz_i)=1$, so
$qz_i\in\widehat{\mathbb Z}$, so $z_i\in q^{-1}\widehat{\mathbb Z}$.
(3) If $z\in\Lambda_{q^{-1}}$, the integrand is $1$ on $\Lambda_q$, which has
volume $|q|^{-n}$. Otherwise, by (2) there is $a\in\Lambda_q$ with
$c=\psi(0,z\cdot a)\ne1$. Translation by $a$ preserves $\Lambda_q$ and the
measure, so the integral $J$ satisfies $J=cJ$. Hence $J=0$.
(4) The first formula holds because $\psi$ is additive and
$x\cdot x'=(x_\infty\cdot x'_\infty,x_f\cdot x'_f)$, combined with
Lemma~\ref{lem:adeles}(5). The integral statements are Fubini's theorem for
the product measure $\mathbb A^\iota\cong\R^\iota\times\mathbb A_f^\iota$.
(5) Coordinatewise, let $a=(a_\infty,a_f)\in\mathbb A$. Choose $q\in\mathbb Q$
with $a_f-q\in\widehat{\mathbb Z}$, and put $t=-q-\lfloor a_\infty-q\rfloor$.
Then $t+a_\infty\in[0,1)$ and $t+a_f\in\widehat{\mathbb Z}$. If $t'$ also
works, then $t-t'\in\widehat{\mathbb Z}\cap\mathbb Q=\mathbb Z$ and
$t+a_\infty,t'+a_\infty\in[0,1)$, so $t=t'$. The volume is $1\cdot1$. If $S$
is another measurable set with unique translates, then $S$ and $T$ are both
fundamental domains for the countable group $\mathbb Q^\iota$ acting by
translations, which preserve the measure. So they have equal measure: cut
$S$ into the pieces $S\cap(T-t)$ and translate each by $t$.
\end{proof}

\subsection{Adelic test functions}\label{sec:c08-testfns}

\sectionopening{In this subsection, we define test functions on
$\mathbb A^\iota$ with values in a Banach space, their level and the
seminorms $\|\cdot\|_k$ and homogeneous sizes $\gamma_k$ (Lemma~\ref{lem:tests}), sums of
convergent series of test functions (Lemma~\ref{lem:testseries}), and the
action of $\GL_\iota(\mathbb A)$ on Haar measure (Lemma~\ref{lem:idelesGL}).
We use Subsections~\ref{sec:c08-sizes} and~\ref{sec:c08-adeles}. These test
functions are used in Section~\ref{sec:toric}.}

Keep the notation of Lemma~\ref{lem:adelicvectors}, and let $E$ be a real
Banach space. Here $\R^\iota$ carries the Euclidean norm and
Lebesgue measure, which overrides the convention of this section; all
statements hold verbatim for any norm. Scalars $c$ are real, or complex when
$E$ is a complex Banach space. For $u\in\R^\iota$ and $y\in\mathbb A_f^\iota$ write $(u,y)$ for
the point of $\mathbb A^\iota$ with these components.

A function
$f\colon\mathbb A^\iota\to E$ \emph{has level} a positive integer $N$ if two conditions hold:
$f(x)\ne0$ implies $x_f\in\Lambda_{1/N}$, and $f(x)=f(x')$ whenever
$x_\infty=x'_\infty$ and $x_f-x'_f\in\Lambda_N$. A \emph{test function} is an
$f$ that has some level and whose \emph{slices} $f_y=f(\cdot,y)$ are Schwartz
functions on $\R^\iota$ for every $y$.

Test functions form a vector space
$\mathcal T(\iota,E)$, by (1) below applied with a common multiple of the
levels, and because slices of sums and scalar multiples are the sums and
scalar multiples of the slices. They are exactly the finite sums of functions
$g(x_\infty)\mathbf 1_{a+\Lambda_N}(x_f)$ with $g$ Schwartz (for $E=\mathbb C$
these are the Schwartz--Bruhat functions on $\mathbb A^\iota$); we do not need
this description. For a test function $\varphi$ let $\ell(\varphi)$ be the least
level of $\varphi$, and put
\[
 \|\varphi\|_k=\sup_y\sigma_k(\varphi_y),\qquad
 \gamma_k(\varphi)=\ell(\varphi)^k\|\varphi\|_k .
\]

\begin{lemma}\label{lem:tests}
Let $f,g\colon\mathbb A^\iota\to E$, and let $\varphi,\varphi'$ be test functions.
\begin{enumerate}
\item If $f$ has level $N$ and $N\mid M$, then $f$ has level $M$. If $f$ has
levels $N$ and $M$, then it has level $\gcd(N,M)$. So the levels of
$\varphi$ are exactly the positive multiples of $\ell(\varphi)$. If $f$
and $g$ have level $N$, $F$ is a set with a distinguished element $0$, and
$\beta\colon E\times E\to F$ satisfies $\beta(0,0)=0$, then
$x\mapsto\beta(f(x),g(x))$ has level $N$. Consequently
$\ell(\varphi+\varphi')$ divides every common multiple of $\ell(\varphi)$ and
$\ell(\varphi')$, and $\ell(c\varphi)=\ell(\varphi)$ for $c\ne0$.
\item $y\mapsto\varphi_y$ is locally constant and takes finitely many
values. It vanishes off $\Lambda_{1/\ell}$ and is constant on cosets of
$\Lambda_\ell$, where $\ell=\ell(\varphi)$. Hence $\|\varphi\|_k$ is finite.
It is a seminorm, $\|\varphi\|_k\le\|\varphi\|_{k+1}$, and
$(1+\|x_\infty\|)^k\|\varphi(x)\|\le\|\varphi\|_k$. Also $\varphi$ is continuous.
\item If $f$ has a level and, for each $k$, there is $M_k$ such that every
slice decays to order $k$ with constant $M_k$, then $f$ is a test function.
\item $\gamma_k\le\gamma_{k+1}$, and
$\ell(\varphi)^j\|\varphi\|_k\le\gamma_l(\varphi)$ for $j,k\le l$. Also
$\gamma_k(c\varphi)=|c|\gamma_k(\varphi)$, and
$\|\varphi(x)\|\le\gamma_k(\varphi)$. If $N\ge1$, $\ell(\varphi)\mid N$ and
$\|\varphi\|_k\le M$, then $\gamma_k(\varphi)\le N^kM$. If $\varphi\ne0$,
then $\gamma_k(\varphi)>0$.
\item $\varphi$ is integrable. With $n=|\iota|$ and
$C=\max\big(1,\int_{\R^\iota}(1+\|u\|)^{-n-1}\dd u\big)$,
\[
 \int\|\varphi\|\le C\,\ell(\varphi)^n\|\varphi\|_{n+1},\qquad
 \Big\|\int\varphi\Big\|\le C\,\gamma_{n+1}(\varphi).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The first claim holds because $\Lambda_{1/N}\subset\Lambda_{1/M}$ and
$\Lambda_M\subset\Lambda_N$. For the gcd, let $d=\gcd(N,M)=aN+bM$ with
$a,b\in\mathbb Z$. If $f(x)\ne0$, then $Nx_f,Mx_f\in\Lambda_1$, so
$dx_f=aNx_f+bMx_f\in\Lambda_1$, that is, $x_f\in\Lambda_{1/d}$. If
$x_\infty=x'_\infty$ and $x_f-x'_f=dz$ with $z\in\Lambda_1$, put
$x''=(x_\infty,x'_f+bMz)$. Then $x_f-x''_f=aNz\in\Lambda_N$ and
$x''_f-x'_f=bMz\in\Lambda_M$, so $f(x)=f(x'')=f(x')$. The set of levels is
therefore closed under gcd and under passage to multiples. So it consists of
the positive multiples of its least element. For $\beta(f,g)$, if
$\beta(f(x),g(x))\ne0$ then $f(x)\ne0$ or $g(x)\ne0$, and periodicity is
inherited. The statements about sums and scalars follow, using
$c^{-1}(c\varphi)=\varphi$.

(2) The slices are constant on cosets of $\Lambda_\ell$ and vanish off
$\Lambda_{1/\ell}$. By Lemma~\ref{lem:adelicvectors}(1), $\Lambda_{1/\ell}$ is
a union of finitely many cosets $\ell^{-1}t+\Lambda_\ell$ with
$t\in(\mathbb Z/\ell^2)^\iota$. Since $\Lambda_\ell$ is open, the map is
locally constant. The supremum is over finitely many values. The seminorm
properties come from Lemma~\ref{lem:sizes}(1), and the pointwise bound from
the definition of $\sigma_k$ with $j=0$. Continuity at $x$ holds because,
near $x$, $\varphi(x')=\varphi_{x_f}(x'_\infty)$.

(3) The slices are Schwartz by Lemma~\ref{lem:sizes}(3).

(4) The claims follow from $\ell\ge1$ and (1)--(2), together with
$\ell\le N$ when $\ell\mid N$. For positivity, pick $x$ with
$\varphi(x)\ne0$.

(5) Let $\ell=\ell(\varphi)$. By (2),
$\|\varphi(x)\|\le\|\varphi\|_{n+1}\mathbf 1_{\Lambda_{1/\ell}}(x_f)(1+\|x_\infty\|)^{-n-1}$.
The right side is integrable by Lemma~\ref{lem:adelicvectors}(4), with
integral $\|\varphi\|_{n+1}\ell^n\int(1+\|u\|)^{-n-1}\dd u$, since
$\Lambda_{1/\ell}$ has volume $\ell^n$. The integral over $\R^\iota$ is
finite because $n+1>n$. The function $\varphi$ is continuous, hence
strongly measurable: its image is separable as the union of finitely
many continuous images of $\R^\iota$, so countable dense nets in the
image give pointwise approximation by simple functions (choose a nearest
point among the first $m$ points, breaking ties by order). The norm
bound therefore gives Bochner integrability. The second inequality follows from the
first and (4) with $j=n$, $k=l=n+1$.
\end{proof}

\begin{remark}[Dependence on the least level]\label{rem:leveltriangle}
At a fixed allowed level $N$ the seminorm $N^k\|\cdot\|_k$
dominates $\gamma_k$. Across levels the latter need not satisfy
the triangle inequality. In one dimension take a nonzero Schwartz
function $g$ and $f_p(u,y)=g(u)\mathbf 1_{\Lambda_{1/p}}(y)$ for
$p=2,3$. These have least levels $p$ by evaluating at $y=1/p$
and using the support condition. The same two evaluations force
the sum to have least level six. The slice at zero is $2g$, so
for $k>0$ the size of the sum is $2\cdot6^k\sigma_k(g)$, strictly
greater than $(2^k+3^k)\sigma_k(g)$. The common level in the
next lemma avoids this problem.
\end{remark}

\begin{lemma}\label{lem:testseries}
Let $E$ be a Banach space, $N\ge1$, and $(\varphi_a)_{a\in A}$ a countable
family of test functions with $\ell(\varphi_a)\mid N$ for all $a$ and
$\sum_a\|\varphi_a\|_k<\infty$ for every $k$.
\begin{enumerate}
\item There is a unique test function $\psi$ with
$\psi(x)=\sum_a\varphi_a(x)$ for all $x$. Moreover $\ell(\psi)\mid N$ and
$\|\psi\|_k\le\sum_a\|\varphi_a\|_k$.
\item For every $k$, $\|\psi-\sum_{a\in S}\varphi_a\|_k\to0$ and
$\gamma_k(\psi-\sum_{a\in S}\varphi_a)\to0$ as the finite set $S$ increases.
\item Let $T$ be an additive map from test functions to a normed group. Suppose
there are $k$ and $C$ with $\|T\varphi\|\le C\|\varphi\|_k$ whenever
$\ell(\varphi)\mid N$; for instance, this holds if $\|T\varphi\|\le
C'\gamma_k(\varphi)$ for all $\varphi$, with $C=|C'|N^k$. Then $\sum_aT\varphi_a$
converges unconditionally to $T\psi$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $\|\varphi_a(x)\|\le\|\varphi_a\|_0$, the series converges
absolutely. Its sum has level $N$: it vanishes when $x_f\notin\Lambda_{1/N}$,
and periodicity holds termwise. Fix $y$ and $k$. The slices
$(\varphi_a)_y$ decay to order $k$ with constants $\|\varphi_a\|_k$, which
are summable. For $0\le j\le k$ write $F_j$ for the uniform
sum of the $j$-th derivatives. These maps are continuous. For
$j<k$ integration along a line segment gives
\[
 F_j(x+h)-F_j(x)-F_{j+1}(x)h
 =\int_0^1 (F_{j+1}(x+th)-F_{j+1}(x))h\dd t .
\]
Indeed the identity for finite sums passes to the uniform
limit. Its right side is $o(\|h\|)$ by continuity at $x$.
Induction gives $D^j F_0=F_j$ for $j\le k$. Since $k$ is arbitrary, the
sum is smooth. It decays to order $k$ with constant
$\sum_a\|\varphi_a\|_k$. Lemma~\ref{lem:tests}(3) shows that the sum is a test
function, and Lemma~\ref{lem:tests}(1) gives $\ell(\psi)\mid N$.
(2) The family $(\varphi_a)_{a\notin S}$ satisfies the same hypotheses, with
sum $\psi-\sum_{a\in S}\varphi_a$. By (1), its $\|\cdot\|_k$ is at most
$\sum_{a\notin S}\|\varphi_a\|_k$, which tends to $0$. Its level divides $N$,
so its $\gamma_k$ is at most $N^k$ times this.
(3) $\|T\psi-\sum_{a\in S}T\varphi_a\|=\|T(\psi-\sum_S\varphi_a)\|\le
C\|\psi-\sum_S\varphi_a\|_k\to0$ by (2). For the example, use
Lemma~\ref{lem:tests}(4): if $\ell(\varphi)\mid N$, then
$\gamma_k(\varphi)\le N^k\|\varphi\|_k$.
\end{proof}

\begin{proposition}[Fourier transformation at fixed level]\label{prop:levelfourier}
For complex Banach coefficients and $\epsilon=\pm1$ put
\[
 \mathcal F_\epsilon f(z)=\int_{\mathbb A^\iota}
               f(x)\psi(\epsilon x\cdot z)\dd x .
\]
On test functions this preserves the least level, and
$\mathcal F_{-\epsilon}\mathcal F_\epsilon f=f$.
For every level $N$ of $f$ and every $k\ge0$,
\[
 \|\mathcal F_\epsilon f\|_k
     \le C_{n,k} N^n\|f\|_{2k+n+1},
 \qquad
 \gamma_k(\mathcal F_\epsilon f)\le C_{n,k}\gamma_{2k+n+1}(f).
\]
The power $n$ in the first inequality is optimal.
\end{proposition}

\begin{proof}
Let $G_N=(\mathbb Z/N^2)^\iota$ and $g_a(u)=f(u,a/N)$.
Write $T_\epsilon$ for the real transform with kernel
$e(\epsilon u\cdot v)$. By Lemma~\ref{lem:adelicvectors}(3),
the transform vanishes off $\Lambda_{1/N}$ in its finite variable.
For $z_f\in c/N+\Lambda_N$ it equals
\[
 (\mathcal F_\epsilon f)(v,z_f)
       =N^{-n}\sum_{a\in G_N}e(-\epsilon a\cdot c/N^2)
                            (T_\epsilon g_a)(v).
\]
Indeed translation of $\Lambda_N$ contributes the character at
$a/N$, and the finite character of a rational is the inverse of
its real character. Thus the positive real sign used after
\eqref{eq:squarepoisson} gives the negative finite sign. With
the convention of Lemma~\ref{lem:schwartzback} the signs reverse.

For a multi-index $\alpha$ of order at most $k$ the derivative
$\partial_v^\alpha T_\epsilon g$ is the transform of
$(2\pi\ii\epsilon u)^\alpha g(u)$ by dominated differentiation.
Multiplying by $v_i^k$ and integrating by parts $k$ times in $u_i$
transfers the derivatives to that product, introducing a factor of absolute value $(2\pi)^{-k}$.
All boundary terms vanish by rapid decay. Each resulting integrand
is bounded in norm by a constant times
$\sigma_{2k+n+1}(g)(1+\|u\|)^{-n-1}$, as is the undifferentiated
product. Since $(1+\|v\|)^k$ is bounded by a constant times
$1+\sum_i|v_i|^k$, and expanding multilinear derivatives on the
coordinate basis introduces only a dimension and order dependent factor,
$\sigma_k(T_\epsilon g)\le C_{n,k}\sigma_{2k+n+1}(g)$.
In particular the slices are Schwartz. The finite sum has $N^{2n}$
terms, giving the first estimate.

The two real transforms are inverse by Lemma~\ref{lem:schwartzback}
and reflection. The finite matrices with opposite signs multiply
to the identity since
$N^{-2n}\sum_{c\in G_N}e(\epsilon (a'-a)\cdot c/N^2)$
equals $\mathbf 1_{a=a'}$ by Lemma~\ref{lem:expsums}(2).
Thus inversion holds and the two functions have the same allowed
levels. Taking $N=\ell(f)$ and using $k+n\le2k+n+1$ yields the
second estimate. Finally $f(u,y)=g(u)\mathbf 1_{\Lambda_{1/N}}(y)$
for a fixed scalar Schwartz $g$ of integral one has
$\|f\|_{2k+n+1}=\sigma_{2k+n+1}(g)$ while its transform at zero is
$N^n$. This proves optimality.
\end{proof}

We give $\GL_\iota(\mathbb A_f)$ the topology induced by the pair
of matrices $(k,k^{-1})$ in the product of two matrix spaces, and
likewise at the full adeles. This specifies the topology in the
openness assertion below.

\begin{lemma}\label{lem:idelesGL}
Let $|\cdot|_{\mathbb A}\colon\mathbb A^\times\to\R_{>0}$ be the idele norm,
$|a|_{\mathbb A}=|a_\infty|\prod_p|a_p|_p$, and for $g\in\GL_\iota(\mathbb A)$
put $\|g\|_{\mathbb A}=|\det g|_{\mathbb A}$.
\begin{enumerate}
\item For every $k\in\GL_\iota(\mathbb A_f)$ there is $\gamma\in\GL_\iota(\mathbb Q)$
with $k\gamma\in\GL_\iota(\widehat{\mathbb Z})$. Hence every
$g\in\GL_\iota(\mathbb A)$ can be written $g=(h,k)\gamma$ with
$h\in\GL_\iota(\R)$, $k\in\GL_\iota(\widehat{\mathbb Z})$ and
$\gamma\in\GL_\iota(\mathbb Q)$. The group $\GL_\iota(\widehat{\mathbb Z})$ is
compact and open in $\GL_\iota(\mathbb A_f)$, and it preserves each
$\Lambda_q$.
\item $|q|_{\mathbb A}=1$ for $q\in\mathbb Q^\times$, and $|a|_{\mathbb A}=|a_\infty|$ if
$a_f\in\widehat{\mathbb Z}^\times$. For $t\in\R^\times$ and $q\in\mathbb
Q^\times$, the idele $(t,q)$ has norm $|t|/|q|$. Also $\|(h,k)\|_{\mathbb A}=|\det h|$
for $k\in\GL_\iota(\widehat{\mathbb Z})$.
\item For $g\in\GL_\iota(\mathbb A)$, the image of Haar measure under
$x\mapsto gx$ is $\|g\|_{\mathbb A}^{-1}$ times Haar measure. Hence, for integrable
$f$ on $\mathbb A^\iota$, $f\circ g$ is integrable and
$\int f(gx)\dd x=\|g\|_{\mathbb A}^{-1}\int f(x)\dd x$. In particular,
$\int f(ax)\dd x=|a|_{\mathbb A}^{-n}\int f$ for $a\in\mathbb A^\times$, and
$\int f(qx)\dd x=\int f$ for $q\in\mathbb Q^\times$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $L=\{t\in\mathbb Q^\iota:kt\in\Lambda_1\}$. This is a subgroup.
It is a lattice in $\mathbb Q^\iota$, for two reasons. First, choose $N\ge1$
with $N\,k^{-1}$ having entries in $\widehat{\mathbb Z}$
(Lemma~\ref{lem:adeles}(1)). Then $t=k^{-1}(kt)\in\Lambda_{1/N}\cap\mathbb
Q^\iota=N^{-1}\mathbb Z^\iota$, so $L\subset N^{-1}\mathbb Z^\iota$ is free of rank at most $n$.
Indeed multiply by $N$ and project the subgroup of $\mathbb Z^n$
onto the first coordinate. If the image is nonzero, lift its least
positive generator and split off the cyclic group on that lift.
In either case the kernel lies in $\mathbb Z^{n-1}$, giving the
claim by induction starting at $n=0$. Second, for any $t$ there is $M\ge1$ with $kt\in\Lambda_{1/M}$, so
$Mt\in L$; hence $L$ spans $\mathbb Q^\iota$. Thus $L$ has rank $n$, so it has a basis
$b_1,\dots,b_n$ that is also a $\mathbb Q$-basis of $\mathbb Q^\iota$. Let
$\gamma$ be the matrix with columns $b_i$, and $A=k\gamma$. For
$t\in\mathbb Q^\iota$ we have $At\in\Lambda_1$ if and only if $\gamma t\in L$,
if and only if $t\in\mathbb Z^\iota$. Taking $t$ a standard basis vector
shows that the entries of $A$ lie in $\widehat{\mathbb Z}$. For $A^{-1}$, fix
$j$, and by Lemma~\ref{lem:adeles}(1), applied coordinatewise, choose $t\in\mathbb Q^\iota$ with
$m=A^{-1}\epsilon_j-t\in\Lambda_1$. Then $Am\in\Lambda_1$, so
$At=\epsilon_j-Am\in\Lambda_1$, so $t\in\mathbb Z^\iota$, and
$A^{-1}\epsilon_j=t+m\in\Lambda_1$. So $A\in\GL_\iota(\widehat{\mathbb Z})$.

For $g\in\GL_\iota(\mathbb A)$, apply this to $k=g_f$, and put
$h=g_\infty\gamma$ and the new $\gamma$ equal to $\gamma^{-1}$. The group
$\GL_\iota(\widehat{\mathbb Z})$ is the image of the compact space of pairs
of matrices over $\widehat{\mathbb Z}$ with product $1$. It is open because
it is the set where the entries of $k$ and $k^{-1}$ lie in the open set
$\widehat{\mathbb Z}$. It preserves $\Lambda_q$ because $k$ and $k^{-1}$ have
integral entries.
(2) The product formula $\prod_v|q|_v=1$ for $q\in\mathbb Q^\times$ is
elementary: factor $q=\pm\prod p^{e_p}$. If $a_f\in\widehat{\mathbb
Z}^\times$, then $|a_p|_p=1$ for every $p$. The idele $(t,q)$ equals
$(tq^{-1},1)\cdot q$, which gives $|t|/|q|$. For $(h,k)$ with
$k\in\GL_\iota(\widehat{\mathbb Z})$, we have $\det k\in\widehat{\mathbb
Z}^\times$.
(3) To see uniqueness up to a constant in the spaces used here,
normalize a locally finite translation invariant measure by assigning
mass one to $\Lambda_1$ in the finite space or to $T$ in the full
space. For a nonzero measure this mass is positive since countably
many translates cover the space. Subdivision into translates forces
mass $N^{-n}$ on $\Lambda_N$, or $m^{-n}N^{-n}$ on
$[0,1/m)^\iota\times\Lambda_N$ for $m,N\ge1$. All translates
of these sets thus have prescribed measures. They determine the
Borel measure. Restrict the real translations to rational vectors.
Finite intersections then split into finitely many cells
by taking common multiples of the finite levels and, for real boxes
with rational endpoints, of the denominators. These rational boxes
and finite cosets give a countable generating family with a countable
cover by cells of finite measure. Hence uniqueness follows by
uniqueness of finite measures on each covering cell.

The measure identity is compatible with products, since
$\|\cdot\|_{\mathbb A}$ is multiplicative. By (1) it suffices to treat three cases separately. If
$g=(h,1)$, this is the change of variables formula for Lebesgue measure,
combined with Fubini (Lemma~\ref{lem:adelicvectors}(4)). If $g=(1,k)$ with
$k\in\GL_\iota(\widehat{\mathbb Z})$, then $x_f\mapsto kx_f$ carries Haar
measure on $\mathbb A_f^\iota$ to a translation invariant measure
since $k$ is an additive homeomorphism. This image measure gives $\Lambda_1=k\Lambda_1$ the
same volume, so the two measures are equal. If $g=\gamma\in\GL_\iota(\mathbb Q)$, then
$\gamma$ permutes $\mathbb Q^\iota$, so $\gamma^{-1}T$ is again a measurable set
with unique $\mathbb Q^\iota$-translates. By Lemma~\ref{lem:adelicvectors}(5)
it has volume $1$. As before, the image of Haar measure under $\gamma$ is a
multiple of Haar measure, and this computation shows that the multiple is
$1$. Combining these with (2) gives the formula, since
$\|(h,k)\gamma\|_{\mathbb A}=|\det h|$. For $a\in\mathbb A^\times$ use the scalar matrix
$a$, whose norm is $|a|_{\mathbb A}^n$, and for $q$ use $|q|_{\mathbb A}=1$.
\end{proof}

\section{Detection and orthogonality in a toric model}\label{sec:toric}

\sectionopening{In this section, we give sufficient conditions on a
numerical functional $\nu$ on an algebra generated by toric functions
under which limits of toric functions have nonnegative degrees and a
positive value at a distinguished point is detected by one product
(Proposition~\ref{prop:detect18}, Subsection~\ref{sec:c09-detect}). We
give a test for the condition $G_c\ne0$ used there
(Lemma~\ref{lem:atoms18}, Subsection~\ref{sec:c09-atoms}), and one
summable sequence of tests controlling all evaluations of high order
(Lemma~\ref{lem:dict18}, Subsection~\ref{sec:c09-dict}). The resulting
size estimate (Lemma~\ref{lem:c09-size}) is used to complete the
algebra in Section~\ref{sec:splitK2}. Sections~\ref{sec:splitK2}
and~\ref{sec:splitK3} then specify what is needed of the two classes
attached to a proposed zero.}

The argument for the two classes uses a common sequence of just four
polarizations. Keeping the degree of a small effective divisor in the
estimate allows us to shorten the argument of \S\ref{sec:gauge} to
three changes of polarization (Theorem~\ref{thm:three18}). The
construction of the arithmetic functional and of the required class
identities remains open.

\subsection{A detection criterion for limits of toric functions}\label{sec:c09-detect}

\sectionopening{In this subsection, we define polytope and toric
functions on the additive dual $\mathcal V$ of the tests of
Section~\ref{sec:genlemmas}, the graded algebra generated by their
symbols, and numerical functionals on it. Under
Hypothesis~\ref{hyp:toric18} we prove that limits of toric functions
have well-defined nonnegative degrees, and that a positive value at the
point $c_0$ is detected by one product
(Proposition~\ref{prop:detect18}). The proposition is used in the proof
of Proposition~\ref{prop:classes18}.}

Let $F$ have degree $d$ and let $r\ge2$, $n=rd$.
Identify $\A_F^r$ with $\A_\Q^n$ by a fixed rational basis.
Let $\mathcal E$ be the real adelic tests of
\S\ref{sec:genlemmas} in $n$ variables with
$\varphi(0)=\int\varphi=0$. On the additive dual
$\mathcal V=\operatorname{Hom}_{\mathbb Z}(\mathcal E,\R)$
a polytope function is
\[
        P_S(G)=\max_{\psi\in S}G(\psi)
        \qquad(\varnothing\ne S\subset\mathcal E\text{ finite}).
\]
Differences of two such functions are called toric.
We have
\[
 P_S+P_{S'}=P_{S+S'},\qquad \max(P_S,P_{S'})=P_{S\cup S'}.
\]
In particular positive and negative
parts of toric functions are toric. The additive dual is used
here so reference to real scalar multiplication of tests
inside $G$ requires real linearity of that particular $G$.

Form the graded $\R$-algebra, commutative without degree signs, generated in degree
one by symbols $[D]$ for toric $D$. Impose additivity,
$[G\mapsto G(\psi)]=0$, and
\[
       \prod_i[D_i]=0
       \quad\text{if each }D_i\ge0
          \text{ and }\bigcap_i\{D_i>0\}=\varnothing.
\]

In particular rational multiples are respected. A numerical
functional $\nu$ is real linear, zero outside degree $2r$,
and nonnegative on $[D]\prod_{j=1}^{2r-1}[\Delta_j]$ for
toric $D\ge0$ and polytope functions $\Delta_j$.
This includes products of polytope functions, by subtracting
one of the linear terms in the first factor.

For the group
action put $(h\psi)(x)=\psi(h^{-1}x)$,
$G_h(\psi)=G(h\psi)$ and $\Delta^h(G)=\Delta(G_h)$ for
$h\in\GL_r(\A_F)$. The equivariance sought in the application
is
\[
       \nu\left(\prod_{j=1}^{2r}[\Delta_j^h]\right)
        =|\det_F h|_{\A_F}^r
                 \nu\left(\prod_{j=1}^{2r}[\Delta_j]\right).
\]
The absolute value agrees with that of the determinant after
restriction of scalars, by the definition of the field norm
as the determinant of multiplication, applied to diagonal
matrices, and elimination. Pullback by the inverse element
uses the reciprocal factor.

For the detection argument only the following data of the
parameter space are needed. Take a set $\mathcal C$ with
$c\mapsto G_c\in\mathcal V$ and a function $z:\mathcal C\to
\R_{\ge0}$. Let $\mathcal P$ consist of the $c$ for which
$G_c$ is fixed by the scalar action of $F^\times$, and
specify a subset $\mathcal T\subseteq\mathcal P$. We will
give a concrete sufficient test on this subset below.
For a sequence $\phi=(\phi_i)$ in $\mathcal E$ set
\[
   W_\phi(c)=\sum_i|G_c(\phi_i)|,\qquad
   P_\phi=\{c\in\mathcal P:W_\phi(c)<\infty\}.
\]

\begin{hypothesis}\label{hyp:toric18}
There is an integer $k\ge0$ such that for each sequence
$\phi$ with $\sum_i\gamma_k(\phi_i)<\infty$ in the gauges
of \S\ref{sec:genlemmas} the following hold.
\begin{enumerate}
\item For some $C_\phi\ge0$, all toric $D$, polytope functions
$\Delta_1,\ldots,\Delta_{2r-1}$ and $\eps>0$, the inequalities
\[
 D(G_c)\ge-\eps W_\phi(c),\qquad
 |\Delta_j(G_c)|\le W_\phi(c)\qquad(c\in P_\phi)
\]
imply $\nu([D]\prod_j[\Delta_j])\ge-C_\phi\eps$.
\item There exists $c_0\in\mathcal T\cap P_\phi$ with the
following property. Take any $E:\mathcal C\to\R_{\ge0}$
and toric $D_j$ with
\begin{equation}\label{eq:rel18}
 |D_j(G_c)-E(c)|\le\eps W_\phi(c)\qquad(c\in P_\phi)
\end{equation}
eventually for every $\eps>0$, uniformly in $c$.
Suppose for every polytope function $Z$ and real $a$ with
$Z(G_c)=a z(c)$ on \emph{all} of $\mathcal C$, and every
choice of $2r-2$ polytope functions $\Delta_i$, that
\[
              \nu\left([Z][D_j]\prod_i[\Delta_i]\right)
                     \longrightarrow 0 .
\]
Then $E(c_0)=0$.
\end{enumerate}
\end{hypothesis}

The two orders of gauges may equivalently be chosen
separately by passing to their maximum. The point $c_0$
can depend on the sequence and must precede the choice of
$E$ and of the approximating functions.

\begin{proposition}\label{prop:detect18}
Under Hypothesis~\ref{hyp:toric18}, for a sequence as there
and $E,D_j$ satisfying~\eqref{eq:rel18}, the limits
\[
 \lim_j\nu\Big([D_j]\prod_{i=1}^{2r-1}[\Delta_i]\Big)
 \qquad(\Delta_i\text{ polytope functions})
\]
exist, depend only on $E|_{P_\phi}$ and are nonnegative.
If $E(c_0)>0$, there exist $Z$ as there with $a\ne0$ and a single
polytope function $H$ such that
\[
            \lim_j\nu([Z][D_j][H]^{2r-2})>0 .
\]
The zero functional satisfies Hypothesis~\ref{hyp:toric18}
if and only if $G_c=0$ at some $c\in\mathcal T$.
\end{proposition}

\begin{proof}
\proofstep{Existence and positivity of the limits}
Fix the polytope factors and augment $\phi$ by all their
finitely many vertices. The enlarged majorant $W'$ dominates
the absolute value of each factor on the same $P_\phi$,
and the new sequence is still summable in the required
gauge. Use part~1 with this new majorant, keeping the
\emph{original} $c_0$ in part~2. Since
$|D_j-D_l|\le2\eps W'$ there for large $j,l$, both signs
of the difference give the Cauchy criterion. Interleaving
two approximations gives independence, and $D_j\ge-\eps W'$
there gives nonnegativity of the limit. Now assume $E(c_0)>0$.
If all mixed limits with the specified $Z$ and all choices of
remaining factors were zero, part~2 for the original sequence
would force $E(c_0)=0$. At least one such limit is therefore
strictly positive.
Take $H$ to be the sum of its remaining $2r-2$ polytope
factors and expand. All terms have nonnegative limits and
the specified term occurs at least once.

\proofstep{The coefficient $a$}
In fact $a\ne0$ for this $Z$. If $Z$ vanishes throughout
$P_\phi$, split each fixed $D_j$ into a difference of
polytopes. Apply part~1 with $\pm Z$ as first factor,
augmenting by the vertices of the other factors separately
for each $j$. Letting $\eps$ decrease to zero shows
vanishing for each $j$.

\proofstep{The zero functional}
For $\nu=0$ apply part~2 to the zero sequence and
to the constant approximation $D_j(G)=|G(\psi)|$ for each
$\psi\in\mathcal E$, with $E(c)=|G_c(\psi)|$. The same $c_0$
serves every $\psi$, hence $G_{c_0}=0$. Conversely if such
a point belongs to $\mathcal T$, it has zero majorant for
every sequence. Each toric function vanishes at zero, so
\eqref{eq:rel18} forces $E$ to vanish at this point.
Part~1 is immediate with constant zero.
\end{proof}

\subsection{A test separating an atomic interval from zero}\label{sec:c09-atoms}

\sectionopening{In this subsection, we give a sufficient condition for
$G_c\ne0$, the condition on the points of $\mathcal T$ used in
Subsection~\ref{sec:c09-dict}, which avoids taking infima over families
of test functions (Lemma~\ref{lem:atoms18}).}

Write
$K_f=\widehat{\mathbb Z}^{\,n}$, of measure one. Suppose
$G_c$ is the restriction of a real linear functional $G$
on all the tests, normalized to vanish on two tests with
respective pairs of values $(\psi(0),\int\psi)=(1,0),(0,1)$.
Such tests can be formed from a nonnegative smooth compactly
supported real bump of value one at zero and its dilation
by two, each times $\id_{K_f}$, by inverting their $2$ by
$2$ matrix of values. The normalization determines $G$
uniquely from its restriction.

For definiteness one can
use the nonnegative parameter
\[
            z(c)=\max(0,-G(x\mapsto\psi_0(2x)))/\log 2
\]

where $\psi_0$ is the first normalizing test. Since
$|2|_{\A_\Q}=1$, the difference
$\psi_0-\psi_0(2\,\cdot)$ belongs to $\mathcal E$.
With common normalizing tests, the maximum of zero and
evaluation at this difference divided inside the test by
$\log 2$ therefore represents $z$ on these real linear
functionals.

\begin{lemma}\label{lem:atoms18}
Assume the preceding normalization. Suppose that whenever
$z(c)=0$ the following data exist.
\begin{enumerate}
\item For balanced tests $\varphi\in\mathcal E$ there is a
convergent representation
\[
          G(\varphi)=\int_\R \mu_t(\varphi)\dd t+L(\varphi).
\]
Here $\mu_t$ are positive measures and $L$ is real linear
on tests of integral zero. On tests in their domains with
nonnegative real part of the Fourier transform both
$\mu_t$ and $L$ are nonnegative. For $\mu_t$ this property
is required also on tests of integral zero that do not
vanish at the origin.
\item There exist $a<b$ and $x=(x_\infty,x_f)$ with
$x_\infty\ne0$. For $a<t<b$, $\mu_t$ has mass at least
one on $\{x_\infty\}\times(x_f+K_f)$. For all $t<b$, the
projection onto $\R^n$ of the restriction of $\mu_t$ to
$\R^n\times K_f$ is supported on a common set having only
finitely many points in each bounded ball.
\item For $t\ge b$, $\mu_t$ is invariant by translation by
$x$, as is $L$ on tests of integral zero.
\end{enumerate}
Then $G_c\ne0$.
\end{lemma}

\begin{proof}
If $G_c=0$, then $G=0$ by subtracting the two normalizing
tests with the indicated coefficients, so $z(c)=0$.
Choose $w>0$ small enough that $\|x_\infty\|>3w$ and the
common set of part~2 has no nonzero point in the closed
ball of radius $3w$. Take $y=(u,0)$ with $\|u\|=2w$.
Let $B$ be the autocorrelation of a nonzero nonnegative
smooth bump supported on the archimedean ball of radius
$w/2$, normalized to value one at zero and multiplied by
$\id_{K_f}$. Write $B_v=B(\cdot-v)$. Then $B\ge0$ and
$\widehat B\ge0$, since the first transform is an absolute
square times a positive scalar and the second is the
indicator of the annihilator of $K_f$. Translation multiplies
the transform by a character of absolute value one, so
$\Re\widehat{(B-B_v)}\ge0$ for every $v$.

Now $\varphi=B_x-B_y$ has zero value at zero and integral
zero. For $t<b$ one has $\mu_t(B_y)=0$ by the choice of $w$,
so $\mu_t(\varphi)\ge0$, and it is at least one for $a<t<b$.
For $t\ge b$, translation invariance gives
$\mu_t(\varphi)=\mu_t(B-B_y)\ge0$. For $L$ we cannot apply
invariance to $B$ itself. Instead both $B-B_x$ and $B-B_{-x}$
have integral zero and nonnegative real Fourier transform.
Translating the second by $x$ gives $B_x-B$, so
\[
 0\le L(B-B_x)=-L(B-B_{-x})\le0.
\]
Hence $L(\varphi)=L(B-B_y)\ge0$. Thus $G(\varphi)\ge b-a>0$,
a contradiction.
\end{proof}

In particular, whenever the interval data hold, the proof constructs
a balanced test with $G_c(\varphi)\ge b-a$ without assuming
$G_c=0$. The contradiction argument is needed only to invoke the
data when they are given solely for $z(c)=0$.

The lemma isolates a sufficient interval of positive mass.
It supplies neither the measures nor the exceptional point
of Hypothesis~\ref{hyp:toric18}. In particular existence of
a nonzero evaluation does not establish a nonzero numerical
functional.

\subsection{Two orders of adelic tests}\label{sec:c09-dict}

\sectionopening{In this subsection, we construct one summable
sequence of tests controlling all evaluations of a sufficiently high
order, together with finite polytope approximations of the next order
(Lemma~\ref{lem:dict18}). With it, part~1 of
Hypothesis~\ref{hyp:toric18} gives the size
estimate~\eqref{eq:toricsize18} (Lemma~\ref{lem:c09-size}), which is
used to complete the algebra in Section~\ref{sec:splitK2}.}

A functional on $\mathcal E$ will be
called continuous here if it is real linear and continuous for
the seminorms $\|\cdot\|_j$ on each fixed level. In the following
construction assume all $G_c$ are continuous.

Use the ordinary
adelic Fourier transform in the rational coordinates above with
self-dual measure. Put
\[
 p_j(\psi)=\ell(\psi)^j
       \big(\|\psi\|_j+\|\widehat\psi\|_j\big),\qquad
 w_j(G)=\sup_{\psi\in\mathcal E,\ p_j(\psi)\le1}|G(\psi)|.
\]
By Proposition~\ref{prop:levelfourier}, the transform has the
same least level. The sizes $p_j$ are homogeneous and nondecreasing
in $j$, so their unit sets shrink and $w_{j+1}(G)\le w_j(G)$,
allowing infinite values. At level dividing $N$, that proposition
also gives
\[
 \|\psi\|_j\le p_j(\psi)
 \le (1+C_{n,j}N^n)N^j\|\psi\|_{2j+n+1}.
\]
No triangle inequality across different levels is needed.
For instance the interval test above gives $w_j(G_c)\ge
(b-a)/p_j(\varphi)$ by rescaling, since the positive evaluation
forces $\varphi\ne0$.

\begin{lemma}\label{lem:dict18}
Given an integer $k\ge0$, take any integer $l\ge k+2n+2$.
There are $\phi_i\in\mathcal E$ with
$\sum_i\gamma_k(\phi_i)<\infty$ and
\[
           w_l(G)\le\sum_i|G(\phi_i)|
\]
for every continuous $G$. For every $\eps>0$ there is a
polytope function $P$ such that for all such $G$ with
$w_l(G)<\infty$,
\[
             0\le w_{l+1}(G)-P(G)\le\eps w_l(G).
\]
\end{lemma}

\begin{proof}
\proofstep{The tests}
Fix two level-one normalizing tests as above. Subtracting
the appropriate multiples of them defines a projection
$\Pi$ onto $\mathcal E$. It is continuous on each level by
Lemma~\ref{lem:tests}. Choose a smooth nonnegative $\chi$
supported inside $(-1,1)^n$ such that
$\sum_{a\in\mathbb Z^n}\chi(x-a)=1$. Divide a bump positive
on $[-1/2,1/2]^n$ by its positive periodization. Choose a
second bump $\eta$ equal to one on $[-1,1]^n$ and supported
inside $(-2,2)^n$.

For every level $N$ and every cell $C$ of
$N^{-1}K_f/NK_f$, take all real and imaginary parts of
\[
 \id_C(y)\eta(x-a)\exp(2\pi\ii b\cdot(x-a)/4),
             \qquad a,b\in\mathbb Z^n .
\]
Here $C$ also denotes the corresponding coset in $\A_f^n$.
Apply $\Pi$ to these real tests. Denoting the resulting tests by
$B_{N,C,a,b,\pm}$, put $A_a=1+\|a\|$, $D_b=1+\|b\|$.
Then
\[
             \gamma_k(B_{N,C,a,b,\pm})\ll_k N^k A_a^k D_b^k.
\]
Indeed the derivatives contribute $O_k(D_b^k)$ by the product rule
and the spatial weight contributes $O_k(A_a^k)$ on the support.
Both the value at zero and the integral
before projection are bounded independently of the indices,
since each cell has measure $N^{-n}$. Take all these tests
multiplied by $C_0N^{-l}A_a^{-l}D_b^{-l}$ as the sequence $\phi_i$,
with $C_0$ to be fixed. There are $N^{2n}$ cells. Thus the
sum of the gauges is bounded by a constant times
\[
  \sum_{N\ge1} N^{2n+k-l}
       \left(\sum_{a\in\mathbb Z^n}(1+\|a\|)^{k-l}\right)^2<\infty.
\]
Indeed $2n+k-l\le-2$ and Lemma~\ref{lem:latsum} applies to the
inner sum. For an integer cutoff $T\ge1$ the portion from levels
$N>T$ is $O(T^{2n+k-l+1})$ by integral comparison.

\proofstep{The first assertion}
For $\psi$ of least level $N$, in each cell take the Fourier
series of $\chi(v)\psi(a+v,y)$ on the cube of side four,
$y\in C$. Its coefficient at $b$ is
\[
       O_l\big(\|\psi\|_l(1+\|a\|)^{-l}(1+\|b\|)^{-l}\big)
\]
by integrating by parts $l$ times in the coordinate of
largest frequency if $b\ne0$. The same holds at any higher
order with the corresponding seminorm. The series recovers
the function by the product kernel argument following
\eqref{eq:squarepoisson}. Multiply by $\eta(v)$, translate
back and sum in $a$ and over the cells. The higher order
bounds show absolute convergence in every fixed seminorm
at this level, since differentiation of the localized
exponentials at order $j$ contributes at most a constant times
$A_a^jD_b^j$, while the coefficient bound is available at
order $j+2n+2$. Taking real
parts and applying $\Pi$ therefore recovers every
$\psi\in\mathcal E$ with $p_l(\psi)\le1$ as a convergent
sum of our $\phi_i$ with coefficients bounded by one,
choosing $C_0$ large enough depending only on the fixed
bumps, dimension and $l$. Indeed $\|\psi\|_l\le N^{-l}$,
and the two real coefficients before rescaling are the real
and negative imaginary parts of the Fourier coefficient.
Only the block indexed by this $N$ is used. The partial sums
after projection have level dividing $N$ and converge in each
slice seminorm by Lemma~\ref{lem:testseries}. Thus continuity on
this one level permits applying $G$ to the sum. Bound the resulting
absolute value by the sum of $|G(\phi_i)|$ in that block, then by
the full nonnegative series, and take the supremum. This argument
does not apply $G$ to a series of unbounded levels.

\proofstep{The second assertion}
Consider $p_{l+1}(\psi)\le1$.
If $\ell(\psi)>\eps^{-1}$ we may approximate by zero with
$p_l$ error at most $\eps$. On each remaining level $N$,
restrict first to tests of least level $N$. Both the function
and its transform have slices indexed by the same $N^{2n}$ cells,
bounded
in $\sigma_{l+1}$. For all derivatives through order $l$
the weighted tails of order $l$ are uniformly small outside
a sufficiently large ball. On that ball the derivatives
are uniformly bounded and Lipschitz by the next derivative.

Tabulate these finitely many derivatives on a sufficiently
fine finite grid, rounding each coordinate sufficiently
finely that two tests with the same table differ in both
seminorms of order $l$ by at most $\eps/(2N^l)$. This is
possible since the weights are bounded on the ball and the
tails can first be made smaller than $\eps/(8N^l)$.
The difference has level dividing $N$, so the $p_l$ error
is at most $\eps$. Select one test per attained table,
also use zero and include negatives. The maximum evaluation
on this finite set has the asserted property by real
linearity and the definition of $w_l$. Indeed each selected test
belongs to the $p_{l+1}$ unit set and every test in that set has
a selected representative $\psi_0$ with $p_l(\psi-\psi_0)\le\eps$.
Thus $|G(\psi)-G(\psi_0)|\le\eps w_l(G)$ by rescaling.
\end{proof}

Choose the sequence of Lemma~\ref{lem:dict18} for the order
of Hypothesis~\ref{hyp:toric18}. Assume $G_c\ne0$ for
$c\in\mathcal T$, for example by Lemma~\ref{lem:atoms18}.
Write
\[
 P=\{c\in\mathcal P:0<w_l(G_c)<\infty\},\qquad
 w(c)=w_l(G_c),\qquad w'(c)=w_{l+1}(G_c).
\]
Then $c_0\in P$, since $W_\phi(c_0)<\infty$ and every
nonzero continuous functional is nonzero on some rescaled
test. On $P$ we have $0<w'\le w$. Write $|D|_w=\sup_P
|D|/w$ for functions on $P$, viewing toric functions by
evaluation, and use $|D|_{w'}$ likewise. Each polytope
function has finite size for both weights, by taking the
maximum of the sizes of its finitely many vertices.

\begin{lemma}\label{lem:c09-size}
In this situation, part~1 of Hypothesis~\ref{hyp:toric18} implies
\begin{equation}\label{eq:toricsize18}
 \left|\nu\left([D]\prod_{j=1}^{2r-1}[\Delta_j]\right)\right|
 \le C_\phi |D|_w \prod_j|\Delta_j|_w
\end{equation}
for toric $D$ and polytope functions $\Delta_j$. If moreover
$D\ge0$ on $P$, then $\nu([D]\prod_j[\Delta_j])\ge0$.
\end{lemma}

\begin{proof}
Divide each $\Delta_j$ by a positive rational larger than its size
and use both signs of $D$ with $\eps>|D|_w$. Every point of
$P_\phi$ is either in $P$ with $w\le W_\phi$, or evaluates
all toric functions to zero. Take the infimum over the
rational bounds and $\eps$. The same argument with
arbitrarily small $\eps$ gives nonnegativity if $D\ge0$
on $P$.
\end{proof}

Lemma~\ref{lem:c09-size} is the required size estimate
\eqref{eq:size}, including the case of zero sizes.

\section{Classes, polarization and the quantitative sign}\label{sec:splitK2}

\sectionopening{In this section, we complete the toric model of
Section~\ref{sec:toric} to an algebra $\mathcal A$ and attach classes
to tame functions (Proposition~\ref{prop:classes18},
Subsection~\ref{sec:c09-classes}). From a finite sign hypothesis we
prove a quantitative sign inequality in $\mathcal A$
(Theorem~\ref{thm:sign18}, Subsection~\ref{sec:c09-sign}), and from it
an orthogonality criterion with three changes of polarization
(Theorem~\ref{thm:three18}, Subsection~\ref{sec:three18}). Finally we
show how local class identities produce the expansions this criterion
requires (Theorem~\ref{thm:clip18}, Subsections~\ref{sec:c09-moderate}
and~\ref{sec:clip18}). These results are applied to a proposed zero in
Corollary~\ref{cor:joint18}.}

\subsection{Construction of classes}\label{sec:c09-classes}

\sectionopening{In this subsection, we complete the toric model by the
argument of Subsection~\ref{sec:gauge}, using~\eqref{eq:toricsize18},
define convex and tame functions on $P$, and extend the class map to
tame functions (Proposition~\ref{prop:classes18}). We also show that
maps of the parameter space induced by bounded operators on tests act
on $\mathcal A$.}

Use the distances \eqref{eq:gauge} with $n$ there replaced
by $r$, $e=2r+2$, and with sizes measured using $w$. In the
finite algebra, convex functions are polytope functions on
the entire additive dual. We still distinguish two functions
there even if they have the same values on $P$.

Complexify, divide out distance zero and complete each
positive degree up to $2r$. Use the sum of these distances
and $|a|^{1/e}$ on scalars, setting higher products to zero.
For a top monomial in \eqref{eq:gauge}, expand the $2r-1$
ordinary factors as differences. By \eqref{eq:toricsize18} its
degree before multiplication by the coefficient has absolute value
at most $2^{2r-1}C_\phi J^{-e}$. Thus
$|\nu(X)|\le 2^{2r-1}C_\phi q_{2r}(X)^e$ by $J^{-e}\le J^{-2r}$
and the inequality $\sum t_i^e\le(\sum t_i)^e$ for $t_i\ge0$.
The product and conjugation argument in \S\ref{sec:gauge} now gives a complete commutative algebra
$\mathcal A$ with continuous degree $\nu$, isometric
involution $*$, and submultiplicative distance to zero $q$
with $q(aX)=|a|^{1/e}q(X)$. In particular for real and
imaginary parts taken with this involution, the $q$ error
in either part is at most twice the original error.
Only the size bound from part~1 of Hypothesis~\ref{hyp:toric18}
is used for this continuity argument. The finite sign estimate
\eqref{eq:toricsign18} of the next subsection is a separate hypothesis.

Call a real function $H$ on $P$ convex if it has finite
$w'$-size and is a limit of polytope functions in
$|\cdot|_w$. These functions are closed under addition,
maxima and nonnegative real multiples, by the corresponding
finite operations and rational approximation. They include
$w'$ by Lemma~\ref{lem:dict18} and are closed under
$|\cdot|_{w'}$ limits since $w'\le w$. As before, $H$
dominates $u$ if $H+u,H-u$ are convex.

A real function $u$
will be called tame if for every positive integer $k$ some
$M\ge1$ works for all $J\ge1$ in the following condition.
There are $v$ and a convex $H$ dominating $v$ with
\[
        |v|_{w'},|H|_{w'}\le MJ,\qquad
                  |u-v|_{w'}\le MJ^{-k}.
\]
This includes differences of convex functions, by taking
their sum as dominator. Tame functions form a real vector
space by adding dominators and multiplying them by absolute
scalars.

\begin{proposition}\label{prop:classes18}
There is a real linear map from tame functions to self-adjoint
classes of degree one in $\mathcal A$, extending the class
map for toric functions, with
\[
 [c\mapsto G_c(\psi)]=0\quad(\psi\in\mathcal E),\qquad
 \prod_{i=1}^m[u_i]=0\quad\text{if }u_i\ge0\text{ tame},\
 \bigcap_{i=1}^m\{u_i>0\}=\varnothing\text{ in }P.
\]
Moreover, if the displayed approximation condition holds at
$k=2e$ with constant $M$, then $q([u])\ll_r M^{1/e}$.
For tame $u\ge0$ and convex $H_1,\ldots,H_{2r-1}$,
$\nu([u]\prod_j[H_j])\ge0$. For every nonnegative tame
$u$ with $u(c_0)>0$, there are polytope functions $H,Z$
with $Z(G_c)=a z(c)$ on $\mathcal C$, $a\ne0$, such that
\[
                \nu([Z][u][H]^{2r-2})>0.
\]
\end{proposition}

\begin{proof}
\proofstep{Toric functions}
For a toric $D=A-B$ with both polytope functions of
$w$-size at most $L$ and $|D|_w\le\delta\le L$, take rational
$R>L$ and use $D/R$ as distinguished factor in
\eqref{eq:gauge}, at scale $(R/\delta)^{1/e}$. Letting
$R$ decrease to $L$ gives
\begin{equation}\label{eq:q18}
          q([D])\le L^{(e-1)/e^2}\delta^{1/e^2}.
\end{equation}
The zero cases follow by limits.

\proofstep{Existence and the bound}
Choose $J=2^a$, $a\ge0$, at $k=2e$. Approximate $H\pm v$
in $w$-size by polytopes to error $MJ^{-2e}$ and take
half their difference $D_a$. It has
$|D_a-u|_w\le2MJ^{-2e}$ and both pieces have size at most
$2MJ$. Thus \eqref{eq:q18} gives
\[
       q([D_{a+1}]-[D_a])\ll_r
                  M^{1/e}2^{-a(e+1)/e^2}.
\]
The same bound applies to two choices at the same $a$,
with the larger constant $M$. Since $q([D_0])\ll M^{1/e}$
by direct rescaling with a rational larger than $4M$ at gauge
scale one, this proves existence, independence
and the asserted bound.

More generally, any differences
with approximation error $O(J^{-2e})$ and pieces of
$w$-size $O(J)$ give the same limit. This proves additivity,
extension and real homogeneity, using rational approximations
to the scalar with error $O(J^{-2e})$, since $|D_a|_w$
is bounded. Linear evaluations vanish already at finite
level. For a convex function the classes of any approximating
polytopes converging in $w$-size converge to its class,
by \eqref{eq:q18} comparing them first with each other and
then with an approximation of the required accuracy.

\proofstep{Positivity and the support rule}
For finitely many nonnegative $u_i$ replace each $D_{i,a}$
by its positive part. The error does not increase and the
size bound for its two pieces persists, since
$(A-B)^+=\max(A,B)-B$. This gives positivity by passing
to the limit in the finite products. If there is no common
positive point, subtract the minimum of these positive
parts from each. On $P$ the minimum is bounded by the
largest error. The pieces still have size $O(J)$, since
a minimum is the negative of a maximum of negatives and
\[
           \max(A-B,C-D)=\max(A+D,C+B)-(B+D).
\]
On the whole additive dual the corrected functions are
nonnegative with no common positive point. Their product
of classes is zero by the defining relations. Continuity
of multiplication proves the assertion.

\proofstep{Detection}
Extend $u\ge0$ by zero outside $P$. On $P_\phi\cap P$ the error of
$D_a$ is at most $2MJ^{-2e}w\le 2MJ^{-2e}W_\phi$.
At points of $P_\phi$ outside $P$ both the extension and all
$D_a$ vanish since $G_c=0$. This proves \eqref{eq:rel18}
uniformly on the original $P_\phi$. Apply
Proposition~\ref{prop:detect18} with this $u$ as $E$.
Continuity of products and of the degree identifies its
positive limit with the required degree.
\end{proof}

\begin{proposition}[Quantitative support estimate]\label{prop:smallmeet18}
Let $1\le m\le2r$ and $k>e-1$ be integers. Suppose the real tame
functions $u_1,\ldots,u_m$ satisfy the approximation condition at
this $k$ with the same $M\ge1$. If for $0\le\delta\le M$ one has
$\min_i|u_i(c)|\le\delta w(c)$ for every $c\in P$, then
\[
 q_m\Big(\prod_{i=1}^m[u_i]\Big)
 \le C_{r,k} M^{m/e}
             (\delta/M)^{(k-e+1)/(ke^2)} .
\]
In particular the exact support rule holds also for signed functions
with no common nonzero point.
\end{proposition}

\begin{proof}
At $J=2^a$ construct toric $D_{i,a}$ as above with $k$ in place
of $2e$. Their errors in $w$-size are at most $2MJ^{-k}$ and the
two polytopes in each difference have sizes at most $2MJ$.
Writing $\tau=(k-e+1)/e^2>0$, \eqref{eq:q18} bounds each successive
class difference by a constant times $M^{1/e}J^{-\tau}$:
the two pieces contribute at most $6MJ$ each and the error is at most
$4MJ^{-k}$. The series of bounds converges. To identify the limit
with $[u_i]$, compare at the same $J$ with the approximants at
order $2e$, using the larger of the two constants. The class
difference tends to zero by the same calculation with
$\min(k,2e)>e-1$. Summing the geometric tail at order $k$ alone
therefore gives
\[
 q_1([D_{i,a}]-[u_i])\ll_{r,k}M^{1/e}J^{-\tau},
 \qquad q_1([u_i])\ll_{r,k}M^{1/e}.
\]
The bound is independent of the comparison constant at order $2e$.

Choose $J$ with $\delta\le MJ^{-k}$. On the entire additive dual set
$D_i=D_{i,a}$ and $B=\min_i|D_i|$. For each sign vector
$\sigma\in\{-1,1\}^m$ put $A_i=(\sigma_i D_i)^+$ and
$B_\sigma=\min_i A_i$. On $P$,
$0\le B_\sigma\le B\le(\delta+2MJ^{-k})w\le3MJ^{-k}w$.
By the maximum formula above each $B_\sigma$ is a difference of
polytopes of sizes $O_r(MJ)$. Thus
$q_1([B_\sigma])\ll_r M^{1/e}J^{-\tau}$ by \eqref{eq:q18}.
Also $q_1([A_i])\ll_{r,k}M^{1/e}$: the positive parts of the
approximants at successive dyadic scales have the same piece bounds
and their differences in $w$-size are at most the original differences.
Sum the same geometric series from scale one to $J$.

The functions $A_i-B_\sigma$ are nonnegative everywhere and at
least one vanishes at each point of the entire additive dual.
Hence $\prod_i[A_i-B_\sigma]=0$ by the finite relation.
Subtract this product from $\prod_i[A_i]$ one factor at a time.
Each difference has one factor $[B_\sigma]$ and $m-1$ factors of
size $O_{r,k}(M^{1/e})$. Submultiplicativity and subadditivity
give a bound $O_{r,k}(M^{m/e}J^{-\tau})$. Expand each $D_i$ as
the difference of its two signed positive parts and sum over the
$2^m$ choices. The same bound holds for $\prod_i[D_i]$ and then
for $\prod_i[u_i]$ by telescoping once more with the tail estimate.
If $\delta=0$ let $J$ tend to infinity. Otherwise the largest
dyadic $J\le(M/\delta)^{1/k}$ exceeds half this upper bound,
giving the assertion.
\end{proof}

There is also a direct covariance statement. Suppose
$f:P\to P$ satisfies $G_{f(c)}=G_c\circ U$ for an additive
operator $U:\mathcal E\to\mathcal E$ with
$p_j(U\psi)\le C p_j(\psi)$ for $j=l,l+1$, $C\ge1$.
For $j=l,l+1$, real linearity of $G_c$ gives
$|G_{f(c)}(\psi)|=|G_c(U\psi)|\le w_j(G_c)p_j(U\psi)$,
including the case of a zero test. Thus $w\circ f\le Cw$ and
$w'\circ f\le Cw'$. Pullback
takes polytopes to polytopes and preserves all finite
relations, since the map $G\mapsto G\circ U$ is defined on
the whole additive dual.

In degree $a$ it increases $q_a$ by at most $C^{a/e}$,
by dividing each pulled-back factor of~\eqref{eq:gauge}
by any rational greater than $C$, keeping the same $J$
and rescaling the coefficient. Thus the map extends to
$\mathcal A$. In fact $|\cdot|_w$ and $|\cdot|_{w'}$
increase by at most $C$ under composition. Thus convex limits
remain convex and the tame approximation condition passes to
the pullbacks with $CM$ in place of $M$. Composing the toric
approximants in the proof of Proposition~\ref{prop:classes18}
shows that the extended map sends $[u]$ to $[u\circ f]$.
Any finite equivariance identity for the degree extends by
density and continuity.

For example a fixed adelic linear change of variables has
the required bounds. At finite places both matrix and
inverse carry $K_f$ into $D^{-1}K_f$ for some positive
integer $D$, so a level $N$ goes to a divisor of $DN$.
Archimedean derivatives and weights change by bounded
factors at each fixed order, by the chain rule and the
operator norms of the matrix and inverse. The Fourier
transform uses the inverse transpose and a fixed Jacobian.
For real part of Fourier transformation the bounds follow
from inversion and averaging with the reflection of the
argument. In either application the existence of the map
$f$ on the indicated points requires separate verification.

\subsection{A quantitative sign}\label{sec:c09-sign}

\sectionopening{In this subsection, we state the finite sign
hypothesis~\eqref{eq:toricsign18} on $\nu$ and deduce from it a sign
inequality in $\mathcal A$ whose loss is polynomial in the number of
terms (Theorem~\ref{thm:sign18}). It is used in the proof of
Theorem~\ref{thm:three18}.}

At finite level suppose there is $C_*>0$ such that
\begin{equation}\label{eq:toricsign18}
 (-1)^r\nu(X^2)\ \ge\
    -C_*\left(\sum_a|\alpha_a|\sqrt{\deg_H D_a}\right)^2,
               \qquad \deg_H D=\nu([D][H]^{2r-1}),
\end{equation}
whenever $H$ is a polytope function and there is an exact
identity
\[
  [H]X=Y,\qquad
  X=\sum_b\beta_b\prod_{i=1}^r[v_{bi}],\qquad
  Y=\sum_a\alpha_a[D_a]\prod_{i=1}^r[u_{ai}]
\]

in the finite real algebra, with real coefficients, all
$D_a\ge0$ on the entire additive dual, and all the displayed
factors $D_a,u_{ai},v_{bi}$ dominated by $H$ there
($H\pm v$ polytope functions for each such $v$).
This is an additional hypothesis on $\nu$.

A sufficient condition is that for $\nu([H]^{2r})>0$
the hypotheses of Theorem~\ref{thm:finitecost} apply after
expanding each controlled
ordinary factor by the two half-sums of \S\ref{sec:gauge}.
If $\nu([H]^{2r})=0$, expand each factor of a monomial of
$X^2$ as $([H+v]-[H-v])/2$. Positivity bounds its absolute
degree by the degree of the all-plus expansion, namely
$\nu([H]^{2r})=0$, so the sign holds automatically.

\begin{theorem}\label{thm:sign18}
Under \eqref{eq:toricsign18} and the preceding assumptions
there is an integer $c\ge1$ with the following property in
$\mathcal A$. Use the expressions $X,Y$ above with real
coefficients, convex $H$ and the same dominance and
nonnegativity conditions now on $P$. For any
distinguished $D_a$ we may replace nonnegativity by
convexity of both $D_a$ and $H-D_a$.
Take $2\le N\le M$,
at most $N$ summands each in $X,Y$, $|H|_{w'}\le M$,
$|\alpha_a|,|\beta_b|\le M$ and $\gamma\ge M^{-1}$.
Then
\[
 \left.
 \begin{aligned}
     \alpha_a^2\deg_H D_a &\le\gamma\quad\text{for every }a,\\
     q([H]X-Y)&\le M^{-c}
 \end{aligned}\right\}
 \quad\Longrightarrow\quad
               (-1)^r\nu(X^2)\ge-N^c\gamma .
\]
\end{theorem}

\begin{proof}
\proofstep{A finite identity with controlled error}
We give the perturbation argument of Proposition~\ref{prop:stable}
with the coefficient sum and polarization size kept separate.
At finite level write
\[
 E=[H]X-Y,\quad W=1+|H|_w,\quad
 B=1+\sum_b|\beta_b|+\sum_a|\alpha_a|,\qquad
 S_H(Y)=\sum_a|\alpha_a|\sqrt{\deg_H D_a}.
\]
Suppose $q_{r+1}(E)<\eta\le1$. We claim
\begin{equation}\label{eq:toricperturb}
 (-1)^r\nu(X^2)\ge
 -C_*\big(S_H(Y)+C_r\sqrt{C_\phi}\,B W^{r-1/2}\sqrt\eta\big)^2 .
\end{equation}
Here the distinguished factors are nonnegative on the entire dual.
The error is taken in the finite algebra before dividing out distance
zero. The distance of its image in the completion is the same by
construction.

Choose a finite expression as in \eqref{eq:gauge} for $E$ with
total norm less than $\eta$. Taking real parts of its coefficients
preserves the identity since the factors are real, and cannot increase
the norm. For each nonzero term $\alpha[D]\prod_{i=1}^r[U_i]$ at
scale $J$, put $t=(|\alpha|/J^{r+1})^{1/e}$ and choose a rational
$t<p<2t$. Write $D=A_1-A_2$ with both polytopes of size at most
one. The functions $D^+=\max(A_1,A_2)-A_2$ and $D^-=\max(A_1,A_2)-A_1$
are nonnegative and have size at most $J^{-e}$. Each is a difference
of two polytopes of size at most one, as is every $U_i$.
Summing the two polytopes in each of these $r+2$ differences gives
a polytope $T$ of size at most $2(r+2)$ dominating all these factors.
Let $H'$ be the sum of $pT$ over the terms, and set $L=H+H'$.
Then $|H'|_w\le4(r+2)\eta$ and $|L|_w\ll_r W$.

Split the term into its two signs and replace each factor by $p$
times itself, with coefficient $\pm\alpha/p^{r+1}$. All factors
are now dominated by $L$. By \eqref{eq:toricsize18} their total
contribution to $S_L(E)$ is at most
\[
 C_r\sqrt{C_\phi}\,W^{r-1/2}
 t^e p^{-r-1/2}J^{r+1-e/2}
 \le C_r\sqrt{C_\phi}\,W^{r-1/2}t .
\]
Indeed $e=2r+2$, $t<1$ and $e-r-1/2\ge1$.
Summing contributes at most the same prefactor times $\eta$.

Put $m=2r-1$. Positivity gives
\[
 0\le\deg_L D_a-\deg_H D_a
 =\sum_{i=0}^{m-1}\nu([D_a][H'][L]^{m-1-i}[H]^i)
 \le m\nu([H'][L]^m).
\]
For the upper bound replace $D_a$ by $H$ using convexity of
$H-D_a$, then replace $H$ by $L$ using convexity of $H'$.
The last expression is $O_r(C_\phi W^m\eta)$ by
\eqref{eq:toricsize18}. Subtracting a vertex from $H'$ gives
a nonnegative representative dominated by $L$ with unchanged
degree. Thus $[H']X$ has norm at most
$C_r\sqrt{C_\phi}W^{m/2}\sqrt\eta\sum_b|\beta_b|$.
The increase from $S_H(Y)$ to $S_L(Y)$ has the same bound with
$\sum_a|\alpha_a|$, by subadditivity of the square root.
All original ordinary factors remain dominated by $L$.
Applying \eqref{eq:toricsign18} to the exact finite identity
$[L]X=Y+E+[H']X$ proves \eqref{eq:toricperturb}.

\proofstep{Approximation of the factors}
For each occurrence $v$ of a dominated factor, approximate
$H\pm v$ in $w$-size by polytope functions and use their
half-sum $B_j$ and half-difference $v_j$. Then $B_j\to H$,
$v_j\to v$ in size and their classes converge by
Proposition~\ref{prop:classes18} and its proof. If $v\ge0$
is a distinguished factor replace
\[
                    (B_j,v_j)\quad\text{by}\quad
                  (B_j+v_j^-,v_j^+).
\]
The new sum and difference are $\max(B_j+v_j,B_j-v_j)$
and $B_j-v_j$, both polytope functions, and the new
dominator is their half-sum, still converging to $H$.
This ensures nonnegativity on the entire additive dual.

For the convex alternative approximate $D_a,H-D_a$
separately by polytope functions $Q_j,R_j$. Take
$B_j=Q_j+R_j$ as dominator and use $Q_j-l_j$ for
the distinguished factor, where $l_j$ is one vertex of
$Q_j$. This factor is nonnegative on the whole dual
and $B_j\pm(Q_j-l_j)$ are polytope functions. Its class
is $[Q_j]$, so convergence of the class and degree
follows without a bound on the chosen linear function.
In every case $B_j\to H$ in $w$-size and each dominator
eventually has $w$-size at most $M+1$.

\proofstep{Passage to the completion}
Let $K$ be one plus the number of factor occurrences in $X,Y$.
Sum all their finite dominators and one extra polytope approximating
$H$ to obtain $H_j$. Each approximant is dominated by $H_j$, and
$H_j\to KH$ in $w$-size and in class. Write $X_j,Y_j$ for the
approximating expressions with unchanged coefficients. Put
\[
 W_0=1+K(1+|H|_{w'}),\qquad
 B_0=1+\sum_b|\beta_b|+K\sum_a|\alpha_a|,\qquad
 \rho=K^{1/e}q_{r+1}([H]X-Y).
\]
Eventually $1+|H_j|_w\le W_0$. If $\rho<1$, fix any
$\rho<\eta\le1$. The residual $[H_j]X_j-KY_j$ has distance
less than $\eta$ eventually, since it converges to $K([H]X-Y)$.
Apply \eqref{eq:toricperturb} with $KY_j$ in place of $Y$.
The limiting defect is $K^{r+1/2}S_H(Y)$, since the coefficient
is multiplied by $K$ and the degree by $K^{2r-1}$. All limiting
distinguished degrees are nonnegative by the finite approximations.
Letting $j$ tend to infinity and then $\eta$ decrease to $\rho$
gives, including at $\rho=0$,
\begin{equation}\label{eq:toricresidual}
 (-1)^r\nu(X^2)\ge
 -C_*\big(K^{r+1/2} S_H(Y)
       +C_r\sqrt{C_\phi}\, B_0 W_0^{r-1/2}\sqrt\rho\big)^2 .
\end{equation}
This estimate does not require a positive lower bound on $\gamma$.

\proofstep{Choice of the exponent}
Put $k(x)=1+(2r+1)x$. Then $K\le k(N)$,
$W_0\ll_r M^2$, $B_0\ll_r M^3$, and
$\rho\ll_r M^{1/e-c}$ under the stated error bound.
Consequently the second term in parentheses in
\eqref{eq:toricresidual} is at most
$C_{r,\phi}M^{2r+2+1/(2e)-c/2}$.
Choose an integer $c$ large enough that for every $M\ge2$
we have $\rho<1$ and this bound is at most $M^{-1/2}$.
This is possible since the implicit constants are independent of
$c$. Increase $c$ if necessary so that
\[
 C_*\big(k(N)^{r+1/2}N+1\big)^2\le N^c\qquad(N\ge2).
\]
Now $S_H(Y)\le N\sqrt\gamma$ and $M^{-1/2}\le\sqrt\gamma$,
so \eqref{eq:toricresidual} proves the assertion. The exponent
is fixed before $N,M$, and the final loss depends on $N$ even
when $M$ is much larger.
\end{proof}

\subsection{Three changes of polarization}\label{sec:three18}

\sectionopening{In this subsection, we deduce from
Theorem~\ref{thm:sign18} that $\nu(\xi\zeta)=0$ for classes $\xi,\zeta$
of degree $r$ with $\nu(\xi\xi^*)=0$ which have expansions along a
common sequence of four convex functions (Theorem~\ref{thm:three18}),
and we give variants with fewer changes
(Corollaries~\ref{cor:twochanges} and~\ref{cor:lastdegree}). The
expansions are produced from local class identities in
Subsection~\ref{sec:clip18}.}

We use the convex alternative of Theorem~\ref{thm:sign18} for the
distinguished factor: it lets us choose which of two factors carries
the degree. Otherwise the proof uses only the positivity and
monotonicity of degrees and the algebra estimates above.

For a convex $L$
let $g_a(L)$ be the set of products of $a$ classes of
real functions dominated by $L$, with $g_0(L)=\{1\}$.
A sequence has polynomial growth if it is $O((1+i)^A)$
for some $A$, and is negligible if it is
$O_B((1+i)^{-B})$ for every $B>0$. For classes these
estimates refer to $q$. An expansion in sets of products
depending on $i$ will mean a sum of terms from those
sets with complex coefficients, up to negligible error,
with both the number of terms and the largest absolute
coefficient of polynomial growth.

\begin{theorem}\label{thm:three18}
Assume the conclusion of Theorem~\ref{thm:sign18} in the
algebra with the bounds just described.
Let $\xi,\zeta$ be classes of degree $r$ with
$\nu(\xi\xi^*)=0$. Suppose $Z$ is nonnegative convex and
\[
               [Z]^2=[Z]\xi=[Z]\zeta=0 .
\]
Suppose there are common convex functions $L_{ij}$,
$0\le j\le3$, of polynomially growing $w'$-size.
Write $L_j=L_{ij}$ in the following conditions.
\begin{enumerate}
\item Both $\xi$ and $\zeta$ have expansions in $g_r(L_0)$.
\item At each $0\le j<3$ both $[L_j]\xi$ and $[L_j]\zeta$
have expansions in
\[
            [Z]\,g_1(L_{j+1})\,g_{r-1}(L_0).
\]
For $[L_j]\zeta$ the expansion may also contain terms in
\[
             [D]\,g_r(L_0),\qquad 0\le D\le Z,
                   \quad L_{j+1}\text{ dominates }D .
\]
\end{enumerate}
Then $\nu(\xi\zeta)=0$.
\end{theorem}

\begin{proof}
\proofstep{The polarization}
Fix $\beta\in\C$ before choosing a sequence $t=t_i$
with $0<t\le1$ and $1/t$ of polynomial growth. Put
\[
 b=(0,1,3,7),\qquad
 H=t^{-4}Z+\sum_{j=0}^3 t^{b_j}L_j,\qquad
                   X=\xi+t^2\beta\zeta^* .
\]
Use the first expansions for $X_i$ approximating $X$.
Each factor is dominated by $H$ and the error is negligible.
The classes $[L_j]$ have polynomial growth by
Proposition~\ref{prop:classes18}, since $L_j$ dominates
itself. In expanding $[H]^{2r-1}$ no term with two
copies of $[Z]$ remains. Consequently we can fix
$d_i\ge1$ of polynomial growth before choosing $(t_i)$
such that
\[
               \deg_H Z\le d_i,\qquad
         t^4\deg_H L_j\le d_i\quad(0\le j\le3).
\]
Only these fixed convex functions enter the bounds.
No bound for the sizes of separate representatives
of the factors in $g_a$ is used.

\proofstep{The defects of the terms}
Expand $[H]X$ by the second set of expansions and for
the last summand of $H$ use the first. The term with
$[Z]X$ vanishes. Calculate the squared defect
$|\alpha|^2\deg_H D$ of each term $\alpha[D]y$ with
$y\in g_r(H)$, at first omitting the external expansion
coefficient and the fixed $\beta$. Put $\lambda=0,2$
according as the term comes from $\xi,\zeta^*$.
\begin{enumerate}
\item For $[Z][u]y$ with $y\in g_{r-1}(L_0)$ and
$u$ dominated by $L_{j+1}$, put
\[
                V_\pm=(L_{j+1}\pm u)/2 .
\]
Both are convex, and their sum is $L_{j+1}$. Write
\[
  t^{\lambda+b_j}[Z][u]y
   = t^{\lambda+4+b_j-b_{j+1}}
       \big([t^{b_{j+1}}V_+]-[t^{b_{j+1}}V_-]\big)
                                 [t^{-4}Z]y .
\]

Take $t^{b_{j+1}}V_\pm$ as the distinguished factor.
Its degree is bounded by $d_i t^{b_{j+1}-4}$ because
each $\deg_H V_\pm$ is nonnegative and their sum
is $\deg_H L_{j+1}$.

For the nonnegativity, approximate $V_\pm$ in
$|\cdot|_w$ by polytope functions $P_l$ and subtract from each one of its
linear terms $\ell_l$. The difference $P_l-\ell_l$ is a nonnegative
difference of polytope functions, hence tame, with class $[P_l]$ since
linear evaluations have class zero. Proposition~\ref{prop:classes18}
gives $\nu([P_l][H]^{2r-1})\ge0$. By its proof $[P_l]\to[V_\pm]$, and the
degree and products are continuous. Its complement in $H$ is
convex. The large factor $t^{-4}Z$ is one of the
ordinary factors dominated by $H$. This gives squared
defect at most
\[
             d_i t^{2\lambda+4+2b_j-b_{j+1}}
                         =d_i t^{2\lambda+3}
\]
for each sign.
\item For an extra term of the second class write
\[
     t^{2+b_j}[D]y=t^{2+b_j-b_{j+1}}[t^{b_{j+1}}D]y,
                                     \qquad y\in g_r(L_0).
\]
The distinguished factor is nonnegative, dominated
by $H$ and has degree at most $d_i t^{b_{j+1}}$
since $D\le Z$. The squared defect is at most
$d_it^{4+2b_j-b_{j+1}}=d_it^3$. The coefficient
before the distinguished factor can grow as $t^{-2}$.
\item For the last term take $t^\lambda[t^7L_3]y$
with $y\in g_r(L_0)$. The distinguished factor is
convex with convex complement and has degree at most
$d_it^3$. The squared defect is again at most $d_it^3$.
\end{enumerate}

\proofstep{The sign inequality}
Let $Y_i$ be the resulting expression. The expansions
give negligible $q([H]X_i-Y_i)$ since $[H]$ has polynomial
growth for each admissible $(t_i)$ and all errors
are multiplied by quantities of polynomial growth.
Choose $N_i\ge2$ of polynomial growth bounding the term
counts in $X_i,Y_i$ after splitting and the moduli of all
external coefficients, each multiplied by $\beta$ where it occurs,
independently of $(t_i)$. Put $\gamma=N_i^2d_it^3$.
Now take $M_i\ge N_i$ of polynomial growth, allowed
to depend on $(t_i)$, bounding $1/\gamma$, $|H|_{w'}$
and all actual coefficients. This is possible since
$t^{-2}$ has polynomial growth.

Apply Theorem~\ref{thm:sign18} to the two real projections
\[
       P_\alpha(U)=(\alpha U+\bar\alpha U^*)/2,
                              \qquad\alpha=1,\ii ,
\]
of $X_i,Y_i$. All factors are self-adjoint, so the
coefficients are projected without increasing their
absolute values. The projected residual is the projection of the original residual
because $[H]$ is self-adjoint. By subadditivity, homogeneity and
isometry of the involution its distance is at most twice that of the
original. Thus both errors are eventually at most $M_i^{-c}$ by
negligibility. Since
$P_1(U)^2+P_{\ii}(U)^2=UU^*$, summing gives a lower bound
$-2N_i^{c+2}d_it^3$ for $(-1)^r\nu(X_i X_i^*)$.
Indeed $P_{\ii}$ takes the negative imaginary part and the
two cross terms in the sum of squares combine to $UU^*$.
Since $X_i-X$ is negligible and $q(X)$ is bounded for $t\le1$,
\[
 q(X_iX_i^*-XX^*)\le(q(X_i)+q(X))q(X_i-X)
\]
is negligible. By $|\nu(U)|\ll q(U)^e$ and polynomial growth of
$t^{-1}$, replacement by $X$ contributes at most $t^3$ eventually.
Thus
\[
       (-1)^r\nu(XX^*)\ge-A_i t^3,\qquad
              A_i=(2N_i^{c+2}+1)d_i .
\]
In particular $A_i$ is determined before $(t_i)$.

\proofstep{Conclusion}
By isotropy the left side equals $2xt^2+yt^4$ where
\[
 x=(-1)^r\Re(\bar\beta\,\nu(\xi\zeta)),\qquad
 y=(-1)^r|\beta|^2\nu(\zeta\zeta^*).
\]
If $x<0$ take $t_i=\min(1,-x/(A_i+|y|))$, an admissible
sequence. Division by $t_i^2$ gives
$0\le 2x+yt_i^2+A_it_i\le x<0$ eventually.
Taking $\beta=-(-1)^r\nu(\xi\zeta)$ proves the theorem.
\end{proof}

For comparison, Shunia \cite[Proposition~9.5,
pp.~30--31]{Shunia} uses five changes of polarization.
With $t^{-14}Z$, perturbation $t^5$ and $b_j=4j$,
letting $t^{-14}Z$ carry the degree gives ordinary exponent
$2(14-4)-14=6$. Retaining the degree of the scaled
extra divisor gives exponent $10+4j-4\ge6$, and
the terminal exponent is $20-14=6$.
This comparison uses only the numerical calculation
in that proposition. Here the ordinary error can
instead use the convex parts of $u$ with $Z$ among
the remaining factors.

\begin{remark}[Optimal margin for the displayed estimates]\label{rem:margin18}
Write $t^{-p}Z$ for the large factor and $t^w$ for the
perturbation, with $p,w>0$. For $m$ changes put $b_0=0$ and
$b_j\ge0$. If one requires a common squared defect exponent at
least $w+\delta$ from each of the ordinary, extra and terminal
bounds above, the precise inequalities are
\[
 b_{j+1}\le 2b_j+\min(p-w,w)-\delta\quad(0\le j<m),
 \qquad b_m\ge p+w+\delta .
\]
Indeed the ordinary terms from $\xi$ give
$p+2b_j-b_{j+1}$, those from $\zeta^*$ acquire an extra $2w$, the extra
terms give $2w+2b_j-b_{j+1}$, and the worst terminal bound is
$b_m-p$. Iteration yields
\[
 2^m\delta\le (2^m-1)\min(p-w,w)-p-w.
\]
For $m\ge2$ the right side increases up to $p=2w$ and then
decreases, giving $\delta\le(1-2^{2-m})w$.
Equality is attained with $p=2w$ and
$b_j=(2^j-1)2^{2-m}w$. Thus for three changes the choice in the
proof achieves the largest margin $w/2$ for these bounds.
For two the margin is at most zero. This calculation concerns
termwise estimates alone and leaves room for cancellations or
smaller mixed degrees.
\end{remark}

\begin{corollary}\label{cor:twochanges}
Use the hypotheses of Theorem~\ref{thm:three18} with
$0\le j\le2$ and expansions for $j<2$. Suppose every
extra term at $j=0$ satisfies
\[
                    \nu([D][L_0]^{2r-1})=0 .
\]
Then $\nu(\xi\zeta)=0$. In particular this holds
when the initial expansion has no extra terms.
\end{corollary}

\begin{proof}
Take $p=8$, $w=2$, $b=(0,5,11)$. The ordinary
exponents are at least $8-5=3$ and $8+10-11=7$.
The terminal exponent is $11-8=3$ and the second
extra exponent is $4+10-11=3$.

For an initial extra divisor $D$, every product
of $[D][Z]$ with $2r-2$ convex classes has degree
zero, by $0\le D\le Z$, positivity and $[Z]^2=0$.
In expanding $\deg_H D$ with the new polarization,
the pure $L_0$ term also vanishes by hypothesis.
Every remaining term carries a power of $t$ with
exponent at least five, and its mixed degree
is bounded by replacing $D$ with $Z$. Thus
$\deg_H D\le d_i t^5$ uniformly. The first extra
exponent increases from $4-5$ to $4-5+5=4$.
The actual coefficients are bounded by a polynomial in the index
times $t^{-3}$. Since $t^{-1}$ has polynomial growth, the order of
choices is unchanged.
\end{proof}

\begin{corollary}\label{cor:lastdegree}
Two changes also suffice with arbitrary extra terms
when $\nu([Z][L_2][L_0]^{2r-2})=0$. With one
change it suffices that $\nu([Z][L_1][L_0]^{2r-2})=0$
and that every initial extra term satisfies the
condition in Corollary~\ref{cor:twochanges}.
\end{corollary}

\begin{proof}
For two changes take $p=10$, $w=5$ and
$b=(0,4,12)$. Both ordinary exponents and both
extra exponents are six or greater. The expansion
of $\deg_H L_2$ has no term containing two copies
of $Z$, and the term with one $Z$ and only $L_0$
otherwise also vanishes. Every surviving term
containing $Z$ therefore has an additional factor
$t^4$ or smaller. Hence $\deg_H L_2\le d_i t^{-6}$,
which gives terminal exponent six.

For one change let $p=b_1=2$ and $w=1$. The
same reasoning gives $\deg_H L_1\le d_i$.
This also bounds $\deg_H V_\pm$ in the ordinary
term of the first step. The initial extra condition
gives $\deg_H D\le d_i t^2$ as in the preceding
proof. Now the ordinary and terminal squared defects
are at most $d_it^2$ after suppressing the external
coefficients, and the extra defect is at most
$t^{-2}t^2\deg_H D\le d_it^2$. In both cases the
strict improvement over the perturbation exponent permits
the same choice of $(t_i)$ as before.
\end{proof}

\begin{corollary}[A necessary lower bound for a nonzero pairing]\label{cor:twoweak18}
Use the two-change hypotheses of Corollary~\ref{cor:twochanges}
without its degree vanishing assumption. For the chosen expansions put
\[
 a_i=\max_D\nu([D][L_0]^{2r-1}),\qquad
 b_i^*=\nu([Z][L_2][L_0]^{2r-2}),
\]
where $D$ runs over the initial extra terms and the empty maximum
is zero. If $\nu(\xi\zeta)\ne0$, there is a fixed integer $A>0$
such that eventually
\[
              \min(a_i,b_i^*)>(1+i)^{-A}.
\]
In particular orthogonality follows if this minimum is at most
$(1+i)^{-A}$ infinitely often for every positive integer $A$.
\end{corollary}

\begin{proof}
Suppose the pairing is nonzero and fix
$\beta=-(-1)^r\nu(\xi\zeta)$, so $x=-|\nu(\xi\zeta)|^2<0$ in
the notation of Theorem~\ref{thm:three18}. We keep the two
polarizations of the preceding corollaries separate.

For $p=8$, $w=2$ and $(b_0,b_1,b_2)=(0,5,11)$ the argument
for the initial extra term gives
$\deg_H D\le a_i+d_i t^5$ even without vanishing.
Its squared defect before external coefficients is therefore
at most $t^{-1}a_i+d_i t^4$. When $a_i\le t^4$ this is
at most $(1+d_i)t^3$. All other estimates are unchanged.

For $p=10$, $w=5$ and $(b_0,b_1,b_2)=(0,4,12)$ the term omitted
in the second corollary contributes exactly
$(2r-1)t^{-10}b_i^*$ to $\deg_H L_2$. Thus the worst terminal
squared defect is at most
$(2r-1)t^2 b_i^*+d_i t^6$. When $b_i^*\le t^4$ this is at most
$(2r-1+d_i)t^6$. Again all other estimates are unchanged.

In either calculation the polynomial bounds $d_i$ on the remaining
mixed degrees and $N_i$ on counts and external coefficients can
be chosen before $t$, taking the larger of the two lists of bounds.
In the projection argument take
$\gamma=N_i^2(2r+d_i)t^{w+1}$. For each admissible sequence
$t_i$ all residual estimates hold eventually for both polarizations,
since the actual coefficients and $1/\gamma$ grow at most
polynomially. The degree bounds just verified are needed only at
indices satisfying the respective threshold. At every such index,
for all sufficiently large $i$, the sign conclusion divided by
$t_i^w$ gives
\[
       0\le 2x+yt_i^w+A_i t_i,\qquad
       A_i=(2N_i^{c+2}+1)(2r+d_i).
\]
Here $c$ is fixed by Theorem~\ref{thm:sign18} and the replacement
error is eventually at most $t_i^{w+1}$. Choose a positive integer
$B$ larger than a polynomial growth exponent for $A_i$ and set
$t_i=(1+i)^{-B}$. Both right sides tend to $2x<0$.
Hence eventually neither threshold holds, proving the claim
with $A=4B$.
\end{proof}

\subsection{Moderate functions and clipping}\label{sec:c09-moderate}

\sectionopening{In this subsection, we introduce moderate sequences of
functions, show that they have polynomially bounded classes and that
small functions have negligible products of classes
(Lemma~\ref{lem:mild18}), and show that regular approximations are
preserved by suprema of linear combinations, clipping and quotients
(Lemma~\ref{lem:clip18}). These are the operations used in
Subsection~\ref{sec:clip18}.}

We keep the index $i$ implicit. Call a sequence of real
functions \emph{moderate} if it satisfies the approximation
condition for tame functions before
Proposition~\ref{prop:classes18} with $M$ of polynomial
growth in $i$ for every fixed $k$. For a complex function
use its real and imaginary parts and extend the class
map by complex linearity. Here and in
Subsection~\ref{sec:clip18}, a negligible function has negligible
$w'$-size.
We use $\simeq$ for equality of classes up to negligible
$q$-distance. Multiplication by any polynomially bounded
class preserves this equivalence by submultiplicativity.
All class estimates below are uniform when the indicated
bounds are uniform.

\begin{lemma}\label{lem:mild18}
Moderate functions have polynomially bounded classes.
A negligible moderate function has negligible class.
If $u_1,\ldots,u_m$ are moderate, $m$ fixed, and
\[
 \min_j|u_j|\le\epsilon_i w'\qquad(\epsilon_i\text{ negligible}),
\]
then $q\big(\prod_j[u_j]\big)$ is negligible.
\end{lemma}
\begin{proof}
The first statement follows from
Proposition~\ref{prop:classes18}. For the other statements take
$1\le m\le 2r$, since higher degrees vanish. At $k=2e$ choose
a common polynomial bound $M_i\ge1$ for the approximation constants
of all real and imaginary parts. Each real product in the expansion
of $\prod_j[u_j]$ satisfies the hypothesis of
Proposition~\ref{prop:smallmeet18} with $\delta=\epsilon_i$ for
large $i$: at every point the index making $|u_j|$ small makes
either chosen component small, and $w'\le w$. Consequently
\[
 q_m\Big(\prod_j[u_j]\Big)
 \ll_r M_i^{m/e}
       (\epsilon_i/M_i)^{(e+1)/(2e^3)} .
\]
There are at most $2^{2r}$ products, with coefficients of modulus
one. A fixed positive power of a negligible sequence beats every
polynomial. This proves the product assertion, including the
single-factor case.
\end{proof}

We record a closure property with explicit uniformity. For each $i$
let $s=s_i\ge1$ be at most polynomial in $i$, let $u_1,\ldots,u_s$
be real moderate functions with uniform bounds, and let $B_i$
be any nonempty subset of $[-K_i,K_i]^s$ with $K_i\ge1$ of
polynomial growth. Then
\[
                   U=\sup_{b\in B_i}\sum_j b_j u_j
\]
is moderate. Indeed, for a fixed approximation order choose
approximants $v_j$ and dominators $H_j$ with the same constant
$M_i$ and parameter $J$. Set
$G=K_i\sum_jH_j$ and $V=\sup_{b\in B_i}\sum_j b_jv_j$.
The function $G+\sum_j b_jv_j$ is convex, since the coefficients
of $H_j\pm v_j$ in this expression are $(K_i\pm b_j)/2$.
Replacing $B_i$ by a finite $\eta$-net in the maximum norm
changes $V$ in $w'$-size by at most $\eta s M_iJ$.
Such nets exist by subdivision of the bounded cube, choosing
one vector in each occupied cell. For fixed $i,J$ let $\eta$
decrease to zero. Then $G+V$ is convex by closure under finite
maxima and $w'$-limits. Hence $2G+V$ dominates $V$, since the
sum and difference are $2(G+V)$ and $2G$. For order $k$,
\[
 |U-V|_{w'}\le sK_i M_i J^{-k},\qquad
 |V|_{w'},\,|2G+V|_{w'}\le 3sK_i M_i J .
\]
No bound on net cardinality is needed. In particular absolute
values, maxima and minima of real moderate functions are moderate.

For a nonnegative function $B$ write $u\preceq_S B$
if on a set $S=S_i$ we have
\[
                 |u|\le A_i B+\epsilon_i w'
\]
with $A_i\ge1$ of polynomial growth and
$\epsilon_i\ge0$ negligible. Without subscript take
$S=P$. Write $\operatorname{clip}(u,B)=
\max(-B,\min(B,u))$ for $B\ge0$.

Let $\mathcal S$ be a space of moderate real sequences,
closed under addition and multiplication by real scalars
of polynomial growth, containing every moderate $u$
with $u\preceq_S B$. Call $u$ regular for $\mathcal S$
if it is moderate and each $u_i$ is dominated by $H_i$
for some convex sequence $H\in\mathcal S$. Here and
below a convex sequence consists of convex functions
of polynomially bounded $w'$-size. Say $u$ has a
regular approximation if it is moderate and differs
from a regular sequence by a negligible function.
These two conditions on sequences are each preserved
by finite sums and polynomially growing scalars, by
adding the dominators after scaling by the absolute
values. One common dominator works for any fixed finite
list by taking their sum.

\begin{lemma}\label{lem:clip18}
If the $u_j$ have regular approximations, so does
$\sup_{b\in B_i}\sum_j b_j u_j$ for a fixed finite list
as above, provided the supremum is $\preceq_S B$.
In particular the following operations have regular
approximations.
\begin{enumerate}
\item $\operatorname{clip}(u,V)$, if $u,V$ have regular
approximations, $V\ge0$, $u^+\preceq_S B$ and
$V\preceq_S B$.
\item $du/V$, defined as zero for $V=0$, if $d,u,V$
have regular approximations, $V\ge0$,
$V\preceq_S B$ and $|d|+|u|\le K_i V$ everywhere
for $K_i$ of polynomial growth.
\end{enumerate}
\end{lemma}
\begin{proof}
In the closure argument above take $v_j$ to be the regular
approximations. Then $V_0=\sup_b\sum_j b_jv_j$
differs from the indicated supremum by a negligible
function and $V_0\preceq_S B$. Thus $V_0\in\mathcal S$
and the dominator $2G+V_0$ belongs to $\mathcal S$.
For clipping use
\[
     \operatorname{clip}(u,V)
        =-V+(u+V)^+-(u-V)^+.
\]
Both positive parts are bounded by $u^++V$. For
the quotient use
\[
 \frac{du}{V}=\frac{F_+-F_-}{4},\qquad
 F_\pm=\sup_{|b|\le K_i}\{2b(d\pm u)-b^2V\}.
\]
For $V>0$ completion of the square gives
$F_\pm=(d\pm u)^2/V$, and for $V=0$ both
suprema vanish. In particular $F_\pm\le K_i^2 V$.
This also proves moderateness of the quotient for
moderate $d,u,V$ satisfying the pointwise bounds,
without any regularity assumption.
\end{proof}

\begin{corollary}[Uniform regular approximations]\label{cor:regularlist18}
Apply Lemma~\ref{lem:clip18} to a polynomial number of given
functions and form a polynomial number of the resulting functions.
Assume common polynomial moderateness
bounds, uniform negligible approximation errors, and a single
convex sequence $H\in\mathcal S$ dominating all regular
approximants of the given functions. Assume all coefficient and
$\preceq_S$ bounds are uniform, including the negligible errors.
Then the resulting functions admit regular approximations with one
common convex dominator in $\mathcal S$. If all given functions are
regular with this dominator, the resulting functions themselves are
regular.
\end{corollary}

\begin{proof}
Extend the coefficient vectors by zeros so each supremum uses
the same list of $s_i$ given functions. For the regular approximants take
$G=s_i K_i H$, which belongs to $\mathcal S$. If
$\eta_i$ is the maximum $w'$-error of the approximations of the given
functions, the error of
each supremum is at most $s_iK_i\eta_i$ in $w'$-size.
Let $V_1,\ldots,V_{h_i}$ be the resulting suprema. Each $V_a$ has dominator
$2G+V_a$ as above. Take the sum
\[
                 2h_i G+\sum_{a=1}^{h_i} V_a.
\]
It dominates every $V_a$ by convexity of the other summands
$2G+V_b$. The first term is in $\mathcal S$ by scalar closure.
The second is moderate by the uniform estimates and is
$\preceq_S B$ since adding $h_i$ uniform bounds preserves the
polynomial and negligible conditions. Thus this sum belongs
to $\mathcal S$ without any assumption of closure under sums of
varying length. The clipping and quotient identities each use two
such suprema and a fixed linear combination. Adding their common
dominators with the absolute scalar coefficients, and including
the dominator of $V$ for clipping, proves the claim.

In particular the quotient step does not divide an error by
$V$. Write $Q_K(d,u,V)=(F_+-F_-)/4$ with the displayed suprema
over $|b|\le K$. On arbitrary real triples we have
\[
 |Q_K(d,u,V)-Q_K(\tilde d,\tilde u,\tilde V)|
 \le K(|d-\tilde d|+|u-\tilde u|)
                   +\tfrac12 K^2 |V-\tilde V|.
\]
Indeed the difference of each supremum is bounded by the
supremum of the absolute differences at a common $b$.
Only the original $d,u,V$ must satisfy the cone constraint
$|d|+|u|\le KV$ with $V\ge0$ to identify $Q_K$ with the
zero-extended quotient. The regular approximants need not satisfy
it. If $(\tilde d,\tilde u,\tilde V)=(d,u,V)$, every approximation
error here is zero.
\end{proof}

\subsection{Producing the expansions from local class identities}
\label{sec:clip18}

\sectionopening{In this subsection, we give a sufficient condition, in
terms of local class identities, for the expansions in
Theorem~\ref{thm:three18} (Theorem~\ref{thm:clip18}). It uses the
operations of Subsection~\ref{sec:c09-moderate}, and it is applied in
Corollary~\ref{cor:joint18}.}

The two classes play different roles. For the first one a vertical
term disappears to negligible order. For the reflected class we retain
a divisor bounded by $Z$. Its defect is precisely the second defect in
the proof of Theorem~\ref{thm:three18}. This distinction avoids any
assertion of a semidefinite pairing on the full algebra.

\paragraph{The two supports and the local formula.}
Suppose $\mathcal R$ is pullback by an involution
of $P$ preserving moderateness, negligible errors
and the class operations. Use nonnegative convex
$Z,Z'=\mathcal R Z$. Suppose that $[Z]=[Z^\circ]$
for a nonnegative tame $Z^\circ$ supported on
$\{Z=0\}$. This implies $[Z]^2=0$ by the support
rule. For instance a representative supported on
one fibre, scaled by the reciprocal of its degree,
suffices if it has the stated class.

Let $\Omega=\Omega_i$ be a sequence of sets and put
$\Omega'=\mathcal R^{-1}\Omega$, $S=\Omega\cup\Omega'$,
using the same notation for the involution of points.
Suppose $Z'\preceq_{\Omega'} Z$.
Use nonnegative functions $B_T$ indexed by integers
$T\ge0$, increasing in $T$ and satisfying
\begin{equation}\label{eq:overlap18}
                \min(B_T,Z+Z')\preceq Z .
\end{equation}
This follows, for example, if $B_T\preceq
Z+\mathcal R B_{T'}$ for some $T'$ and
$Z'\preceq_{\{\mathcal R B_{T'}>0\}}Z$.
Use the latter bound where $\mathcal R B_{T'}>0$
and the former one on the complement.

Let $\xi,\xi'$ have degree $r$ and put
$\zeta=\mathcal R\xi'$. Assume
\begin{equation}\label{eq:ann18}
 [Z]\xi=[Z']\xi=[Z]\xi'=[Z']\xi'=0.
\end{equation}
In particular $[Z]\zeta=[Z']\zeta=0$. Call a real moderate $v$ null if
$v\preceq Z+Z'$ and $[v]\xi\simeq0$. Fix two real
reference functions $x,x'$ and let $\mathcal S_T$
consist of the moderate real sequences $u$ with
\begin{equation}\label{eq:space18}
       u-cx-c'x'-v\preceq_S Z+B_T
\end{equation}
for some real scalars $c,c'$ of polynomial growth
and a null $v$. These spaces satisfy the conditions
before Lemma~\ref{lem:clip18} with $B=Z+B_T$.
They contain $Z$ and $Z'$ by \eqref{eq:ann18}.
Here $x,x'$ may simply be functions on $S$, as no
class of either is taken.

We first describe how separate local coefficients can be
combined in a single equation. Fix a class $X$ of degree
$k+1$ with $k\ge0$, and an index $T$. Use finitely
many moderate nonnegative functions $e_\alpha$
and complex coefficients $\lambda_\alpha$, which are functions
on the positive sets of the $e_\alpha$. Assume
\[
  E=\sum_\alpha e_\alpha\ge B_T,\qquad
  U=\sum_\alpha e_\alpha\lambda_\alpha,\qquad
  |\lambda_\alpha|\le K_i
\]
with $K_i$ of polynomial growth, and all sums
interpreted as zero off the respective positive
sets. The number of indices, $w'$-sizes and
moderateness bounds are assumed polynomial in $i$,
uniformly in $\alpha$. We require the specified
moderateness of $e_\alpha$, not an extension of
$\lambda_\alpha$ itself to $P$. Assume $E\preceq B_{T'}$
for some $T'\ge T$ and that $E,\Re U,\Im U$
admit regular approximations for $\mathcal S_{T'}$.

Suppose that for a real moderate $y_*$ we have the
following identities on the individual sets,
\begin{equation}\label{eq:chart18}
      [d_\alpha]X\simeq
        [Z][d_\alpha\lambda_\alpha][y_*]^k
\end{equation}
whenever $d_\alpha$ is real moderate and
$|d_\alpha|\le A_i e_\alpha$ for $A_i$ of
polynomial growth. This requires tameness of each
$d_\alpha\lambda_\alpha$ at each index $i$. Uniform
moderateness is needed only for the aggregate product
in the next lemma. All the
estimates for \eqref{eq:chart18} are required
uniformly for lists with common bounds.

We first separate exact support from estimates uniform in $i$.
The representative $Z^\circ$ need only be tame at each index.

\begin{lemma}[Restriction to the fibre]\label{lem:fibretransfer18}
Let $f$ be complex moderate and $h$ real moderate. If
$h\preceq_{\{Z=0,\ f\ne0\}}0$, then $[Z][f][h]\simeq0$.
\end{lemma}
\begin{proof}
Choose negligible $\epsilon_i\ge0$ with $|h|\le\epsilon_i w'$
on the indicated set. Put $h_0=\operatorname{clip}(h,\epsilon_i w')$.
Since $w'$ is convex of bounded $w'$-size, the maximum and minimum
rules make $h_0$ moderate. At each point where $Z^\circ>0$ and
$f\ne0$ we have $h-h_0=0$. Split both components of $f$ and the
difference $h-h_0$ into positive and negative parts. Each resulting
product with $Z^\circ$ has empty common positive set. Therefore
Proposition~\ref{prop:classes18} gives the exact equality
$[Z^\circ][f][h-h_0]=0$ at each index. It follows that
\[
                 [Z][f][h]=[Z][f][h_0]\simeq0,
\]
since $[Z]$ and $[f]$ have polynomial bounds and $[h_0]$ is
negligible by Lemma~\ref{lem:mild18}. No approximation constant
for $Z^\circ$ enters this estimate.
\end{proof}

\begin{lemma}\label{lem:chart18}
For any real moderate $d$ with $|d|\le A_i E$, where $A_i\ge1$
has polynomial growth, we have
\begin{equation}\label{eq:local18}
                [d]X\simeq [Z][dU/E][y]^k
\end{equation}
if $y$ is moderate and
$y-y_*\preceq_{\{Z=0,\ E>0\}}0$.
When $k=0$ no condition on $y$ is needed.
If $d$ has a regular approximation for
$\mathcal S_{T'}$ so do both components of $dU/E$.
\end{lemma}

\begin{proof}
Take $d_\alpha=d e_\alpha/E$ with the zero convention.
These are moderate by the quotient calculation in
Lemma~\ref{lem:clip18} and
$|d_\alpha|\le A_i e_\alpha$. Sum
\eqref{eq:chart18} using $\sum d_\alpha=d$,
$\sum d_\alpha\lambda_\alpha=dU/E$ and linearity
of the class map. The sum of the errors is
negligible by the polynomial bound on the number
of indices. Here the class map is applied to the sum at
each fixed index, where tameness of the individual products
suffices. The aggregate $f=dU/E$ is moderate by the quotient
calculation with bound $A_i+K_i$ on each component, since
$|U|\le K_i E$. This also gives the asserted regular approximations
when $d$ has one. For $k=0$ both powers are the unit. For $k>0$,
$f\ne0$ implies $E>0$, so Lemma~\ref{lem:fibretransfer18} gives
$[Z][f][y-y_*]\simeq0$. Multiply by the polynomially bounded
sum $\sum_{\ell=0}^{k-1}[y]^\ell[y_*]^{k-1-\ell}$ to obtain
the required change of powers.
\end{proof}

\paragraph{A change between the two fibre classes.}
There is a useful special application with $k=0$
and $X=[Z']$. Suppose $\eta$ of degree $r$ has
an expansion, modulo negligible error, in products
\[
                      [e][u_1]\cdots[u_{r-1}]
\]
with a polynomial number of terms and polynomial
coefficients. Suppose $e\preceq B_T$ and that all
the functions $e,u_j$ are real and moderate with regular approximations
for $\mathcal S_T$, with common bounds and dominators
for the whole list. Suppose also the local hypotheses
through \eqref{eq:chart18} for $[Z']$ at this $T$.
Then for some class sequence $Y$ of degree $r$
\begin{equation}\label{eq:trade18}
                   [Z']\eta\simeq[Z]Y ,
\end{equation}
where $Y$ has an expansion in $g_r(H)$ for a
convex $H\in\mathcal S_{T'}$.

In fact replace $e$ by
$d=\operatorname{clip}(e,A_i E)$ with $A_i$
from $e\preceq B_T$. This changes $e$ by a
negligible function and $[e]$ by a negligible
class. Since $e^+\preceq B_{T'}$, the clipped
function has a regular approximation. Now apply
Lemma~\ref{lem:chart18}, replacing the factor
$[e]$ in each product by $[dU/E]$ to form $Y$.
Replace the individual functions in this expression
for $Y$ by their regular approximations. The error
is negligible by Lemma~\ref{lem:mild18} and the
product estimate.

For uniformity, add the fixed common dominator for the
approximants to $e,u_j$ to those for $E,\Re U,\Im U$.
All belong to $\mathcal S_{T'}$ by monotonicity.
Apply Corollary~\ref{cor:regularlist18} first to the entire
list of clippings, using the common bound $A_i$ (increase it
if necessary), then to both lists of quotients with bound
$A_i+K_i$. At the second step include the original dominator
in the new one. The sum of the resulting dominator and the
original one serves as $H$. Thus no sum of a varying number
of unrelated null functions is required.

The result
also permits replacing the $u_j$ by regular
approximations only on the support of $e$, provided
the discrepancies there are negligible compared to
$w'$ and all functions remain moderate. Indeed
$[e]$ times the discrepancy is then negligible by
Lemma~\ref{lem:mild18}, before making the change
\eqref{eq:trade18}.

\paragraph{The two initial multipliers.}
Say a class $V$ is supported on a sequence of
sets $A$ if $[h]V\simeq0$ for every moderate
$h$ with $h\preceq_A 0$. We require the following
two properties,
\begin{align}
 [h]\xi&\simeq0
      &&\text{for moderate }h\preceq_\Omega Z,
                                              \label{eq:vert18}\\
 \zeta,\ \mathcal R\eta'&\text{ are supported on }\Omega',
                                              \label{eq:supp18}
\end{align}
where $\eta'$ is a further class of degree $r$.
For \eqref{eq:vert18} it suffices to know the
support condition for $\xi$ on $\Omega$ and the
vanishing for moderate $h$ satisfying
$|h|\le A_i Z$ everywhere. Indeed clip at $A_i Z$
and use the support condition on the difference.

For some initial integer $T_0$, let $a,b$ and
$a',b'$ be regular for $\mathcal S_{T_0}$.
Require for both $(u,v)=(a,b),(a',b')$ that
\[
        u-x-v_1\preceq_S Z+B_{T_0},\qquad
        v-x'-v_2\preceq_S Z+B_{T_0}
\]
for some null $v_1,v_2$. Suppose
\begin{equation}\label{eq:hodge18}
 \begin{aligned}
       {[a]}\xi &\simeq [Z]\eta,& [b]\xi &\simeq -[Z']\eta,\\
       [a]\xi'&\simeq [Z]\eta',&[b]\xi'&\simeq -[Z']\eta'
 \end{aligned}
\end{equation}
and that $a'-\mathcal R b,\ b'-\mathcal R a$
are negligible compared to $w'$ on $\Omega'$.
Using \eqref{eq:trade18} and \eqref{eq:supp18}
we get
\begin{equation}\label{eq:serve18}
 \begin{aligned}
        {[a]}\xi&\simeq [Z]\eta,& [b]\xi&\simeq -[Z]Y,\\
        [a']\zeta&\simeq -[Z]\mathcal R\eta',&
        [b']\zeta&\simeq [Z']\mathcal R\eta'.
 \end{aligned}
\end{equation}
Indeed the second line is obtained by reflecting
the second line of \eqref{eq:hodge18} and using
the support of $\zeta$. In the very last term we
may replace $Z'$ by $\operatorname{clip}(Z',J_i Z)$
with $J_i\ge1$ from $Z'\preceq_{\Omega'}Z$
by the support of $\mathcal R\eta'$. This divisor
divided by $J_i$ lies between zero and $Z$. It
is regular for $\mathcal S_{T_0}$. To see this,
clip $-Z'$ and negate the result. The positive
part of $-Z'$ is zero. By the proof of
Lemma~\ref{lem:clip18}, clipping regular functions
gives regular functions.
Clipping $+Z'$ instead would require a bound on
its positive part on the larger set $S$.

\begin{theorem}\label{thm:clip18}
Assume the algebra and sign hypotheses of
Theorem~\ref{thm:three18}, the conditions
\eqref{eq:overlap18}, \eqref{eq:ann18},
\eqref{eq:vert18}--\eqref{eq:supp18} and the
preceding hypotheses on $Z,Z^\circ,Z',a,b,a',b'$.
Assume \eqref{eq:trade18} and \eqref{eq:hodge18}.
Require expansions of
\[
                \xi,\ \zeta,\ \eta,\ Y,\ \mathcal R\eta'
\]
in $g_r(H_*)$ for a convex $H_*\in\mathcal S_{T_0}$.
For $X=\xi,\zeta$ require the local data through
\eqref{eq:chart18} with $k=r-1$ at every
$T\ge T_0$, allowing the next index $T'\ge T$
to depend on $T,X$. In each case assume that $y$
in Lemma~\ref{lem:chart18} can be chosen regular
for $\mathcal S_{T_0}$. The dominator may depend
on $T,X$. If $\nu(\xi\xi^*)=0$, then
$\nu(\xi\mathcal R\xi')=0$.
\end{theorem}

\begin{proof}
\proofstep{The first convex function}
For $j=0,1,2$, starting at $T_j$ take both
sets of local data and let $T_{j+1}$ be the
larger resulting index.
 By monotonicity both work
at $T_{j+1}$. Take $L_0$ to be the sum of
$H_*$ and the six dominators for the corresponding
$y$'s. This is in $\mathcal S_{T_0}$, since
all six were available at this same initial
index. Increasing a dominator by a convex
summand preserves domination.

\proofstep{Subtraction of the reference functions}
Suppose $L_j\in\mathcal S_{T_j}$ has been
chosen convex, $j<3$. Fix $X=\xi$ or $\zeta$
and put $(a_X,b_X)=(a,b)$ or $(a',b')$
respectively. Subtracting the corresponding
approximations to $x,x'$ in \eqref{eq:space18}
gives
\[
       u_0=L_j-ca_X-c'b_X,\qquad
       u_0-v_0\preceq_S Z+B_{T_j}
\]
for a null $v_0$. Choose $J\ge1$ of polynomial
growth such that $|v_0|\le J(Z+Z')$ up to
a negligible multiple of $w'$, and put
\[
                      u=u_0-J Z',\qquad v=v_0-J Z'.
\]
Then $v$ is null, $u$ is regular at $T_j$ and
\[
          u^+\preceq_S Z+B_{T_j},\qquad
          u-v\preceq_S Z+B_{T_j},\qquad
          [u]X=[u_0]X .
\]
The positive part estimate follows from
$v_0-JZ'\le J Z$ up to the negligible error.
The class identity uses both annihilations
in \eqref{eq:ann18}, including the reflected
one when $X=\zeta$.

\proofstep{The clipped part}
Take $E,U,y$ from the chosen local data.
With $A\ge1$ of polynomial growth sufficiently
large we have
\[
    |u-v|\le A(Z+E)+\epsilon_i w'\quad\text{on }S ,
         \qquad D=\operatorname{clip}(u,AE).
\]
Here $\epsilon_i$ is negligible.
Lemma~\ref{lem:clip18} gives a regular
approximation to $D$ at $T_{j+1}$. By
Lemma~\ref{lem:chart18}, $[D]X$ is, up to
negligible error, $[Z][DU/E][y]^{r-1}$.
Replace the two components of $DU/E$ by their
regular approximations at $T_{j+1}$. This is
an expansion of the ordinary type in
Theorem~\ref{thm:three18} once $L_{j+1}$
dominates the two approximations, since
$L_0$ dominates $y$.

\proofstep{The remainder}
It remains to handle $R=u-D$. For $p\in S$,
the fact that clipping is $1$-Lipschitz and
takes values in $[-AE,AE]$ gives, pointwise,
\begin{align*}
 |R-v|&\le
  |(u-v)-\operatorname{clip}(u-v,AE)|
       +|\operatorname{clip}(u-v,AE)-\operatorname{clip}(u,AE)|\\
      &\le AZ+\epsilon_i w'+\min(|v|,2AE).
\end{align*}
The minimum is $\preceq Z$ by $v\preceq Z+Z'$,
$E\preceq B_{T_{j+1}}$ and
\eqref{eq:overlap18}. Thus $R-v\preceq_S Z$.
For $X=\xi$ we obtain
\[
                  [R]\xi=[v]\xi+[R-v]\xi\simeq0
\]
by nullity and \eqref{eq:vert18}.
For $X=\zeta$ we use $v\preceq Z+Z'$ and
$Z'\preceq_{\Omega'} Z$ to conclude $R\preceq_{\Omega'}Z$
from $R-v\preceq_S Z$. We do not use nullity against $\zeta$. Take a regular
approximation $R_0$ to $R$ at $T_{j+1}$
and put $D_0=\operatorname{clip}(R_0,K Z)$
with $K\ge1$ of polynomial growth large enough
for $R-D_0\preceq_{\Omega'}0$.
Indeed $R=u-D$ has a regular approximation by subtraction,
and on $\Omega'$ we have
\[
 |R-D_0|\le (|R|-KZ)^++|R-R_0|.
\]
The first term is negligible there for the chosen $K$ and
the second is negligible everywhere. Since $R^+\le u^+$,
$R_0^+\preceq_S Z+B_{T_{j+1}}$, so $D_0$ is
regular at $T_{j+1}$. Now
\begin{equation}\label{eq:rem18}
    [R]\zeta\simeq[D_0]\zeta
        =2K\left[\frac{Z+D_0/K}{2}\right]\zeta .
\end{equation}
The first assertion uses \eqref{eq:supp18}.
The equality uses $[Z]\zeta=0$. The function
in brackets is regular and lies between zero
and $Z$, exactly as required for an extra term.

\proofstep{Restoring the multipliers}
For both $X$ restore the two subtracted
multipliers by \eqref{eq:serve18}. Every
ordinary term there has a factor $[Z]$ times
an expansion in $g_r(L_0)$. The clipped
term from $[b']\zeta$ and \eqref{eq:rem18}
have a regular factor between zero and $Z$
times such an expansion. All replacements
have negligible error by polynomial growth
of the class multipliers and
Lemma~\ref{lem:mild18}. Choose $L_{j+1}$
to be $L_0$ plus the finitely many convex
dominators just required for \emph{both}
calculations. It belongs to $\mathcal S_{T_{j+1}}$.
This choice permits one factor from $g_r(L_0)$
to be counted in $g_1(L_{j+1})$ in every
ordinary term. Iterating produces the common
four convex sequences of Theorem~\ref{thm:three18}.
That theorem proves the conclusion.
\end{proof}

One may even drop $[Z]\xi'=0$ from
\eqref{eq:ann18} if all the other hypotheses are
retained. Then $[Z]\zeta=0$ still follows from
$[Z']\xi'=0$. In restoring $[u_0]\zeta$ add the
term $J[Z']\zeta$. By the support of $\zeta$,
replace $Z'$ by its clipping at a polynomial
multiple of $Z$ just as after \eqref{eq:serve18}.
After division by that multiple this gives one
more allowed extra divisor.

The conclusion is local to this pair of classes.
The role of the local identities is to estimate the
failure of primitivity of both $\xi$ and $\zeta$ for a
common polarization. In particular neither the class in
\eqref{eq:rem18} nor its numerical defect has been
assumed to vanish. The support conditions, the
controlled representatives of the two reference
functions, and the uniform local coefficients still
have to be supplied for the actual theta series.

\section{Arithmetic identities, multiplicity and separation}\label{sec:splitK3}

\sectionopening{In this section, we state analytic conditions on
periods of theta series which a construction of the two classes
attached to a proposed zero would have to use, and we combine the
results of Section~\ref{sec:splitK2} into a criterion excluding a
realization of these classes (Corollary~\ref{cor:joint18},
Subsection~\ref{sec:c09-arith}). We then study a linear algebra
question about subspaces with large swap defect that arises for the
geometric route of
Sections~\ref{sec:cube}--\ref{sec:finite16}: explicit obstructions for
multiplicity one and an example showing that dimension expansion does
not force stability (Subsection~\ref{sec:multiplicity}), obstructions
for every bounded multiplicity (Subsection~\ref{sec:c09-bounded}), and
estimates independent of the multiplicity
(Subsection~\ref{sec:c09-swap}). Unbounded multiplicity is the subject
of Section~\ref{sec:splitK3b}.}

\subsection{The arithmetic identities required for a contradiction}\label{sec:c09-arith}

\sectionopening{In this subsection, we specify the analytic data which
a construction of the two classes of Hypothesis~\ref{hyp:geom} would
have to use: period conditions for theta series and conditions on their
leading coefficients. We then show that no realization of these classes
in the algebra $\mathcal A$ of Section~\ref{sec:splitK2} satisfies the
hypotheses of Theorem~\ref{thm:three18} or of Theorem~\ref{thm:clip18}
(Corollary~\ref{cor:joint18}).}

Keep $r,d,n$ as above and
$m$ for the positive multiplicity of a proposed standard
zero $\rho$ in $1/2<\Re\rho<1$. Write
\[
     z_*=r-\rho-(r-1)/2,\qquad o=m-1 .
\]
Thus $(r-1)/2<\Re z_*<r/2$ and $z_*-(r-1)/2=1-\rho$.

This is the $z$ of \S\ref{sec:construction}, distinct from
the real function $z(c)$ on the parameter set. The shift
is on the determinant variable. The functional equation
reflects the completed standard function to that of the
dual, preserving the order at the reflected point.

We state the analytic conditions precisely, as
hypotheses. Fix a rational basis of $F$ and the induced
matrix coordinates. For a test $D$ on matrices with $j$
columns in $\A_F^r$, set
\[
      \theta_D(g)=\sum_{X\in M_{r,j}(F)}D(Xg),\qquad
      g\in\GL_j(\A_F),\qquad \delta(g)=|\det g|_{\A_F}.
\]
Write $a_j(u)$ for the central element with all infinite
entries on the diagonal equal to $\exp(u/(jd))$ and finite
entries one, so $\delta(a_j(u))=\exp(u)$. Call $g$ \emph{normalized}
if $\delta(g)=1$ and the finite entries of $g,g^{-1}$ have
denominators dividing a fixed positive integer for this
rank. Take $S(g)$ equal to one plus the sum of the norms of
the archimedean entries of $g,g^{-1}$.

A convenient choice of rational basis is $e_1=1,e_2,\ldots,e_d$
with a rational linear functional $\ell_F$ for which
$\ell_F(e_i e_j)=\eps_i\delta_{ij}$, $\eps_1=1$,
$\eps_i\in\{1,-1\}$. Here is a construction. Choose a
primitive element $\alpha$ of $F$.

To see existence directly,
for two algebraic numbers $a,b$ choose nonzero $t\in\Q$
so all sums $a_i+t b_j$ for distinct pairs of roots of
their respective minimal polynomials are distinct. Only
finitely many choices are forbidden. The minimal polynomial
of $b$ and the polynomial obtained by substituting
$a+tb-tX$ into that of $a$ have exactly one common root,
$b$. The polynomials are separable by characteristic zero,
so their monic gcd over $\Q(a+tb)$ is $X-b$. Thus $a,b$
belong to this field, and induction works for a finite
generating set.

Take $\ell_0$ to be the coefficient of $\alpha^{d-1}$.
The symmetric form $B(x,y)=\ell_0(xy)$ in the power basis
has entries zero before the anti-diagonal and one on it.
In dimension at least two, with first and last vectors
$u,v$, replace the intervening vectors $w$ by
$w-B(v,w)u$. Their mutual pairings are unchanged and
they are perpendicular to $u,v$. The vectors
$v+(\pm1-B(v,v))u/2$ are orthogonal with squares $\pm1$.
Induct on the intervening basis, whose pattern is unchanged.
Dimension one has square one. The resulting orthogonal
vectors $w_i$ with squares $\delta_i=\pm1$ form a basis.
Put $e_i=w_i/w_1$ and
$\ell_F(x)=\delta_1\ell_0(w_1^2x)$, proving the assertion.

Use the pairing obtained by applying $\ell_F$ to the sum
of entrywise products, extended adelically. Thus the field
Fourier transform is the rational one evaluated after the
diagonal signs in each column. Multiplication by a scalar
from $F$ is self-adjoint for this pairing since the field
is commutative. The inverse adjoint for the left action of
$g\in\GL_r(\A_F)$ is $g^*={}^{t}g^{-1}$ over $F$, which
in the rational coordinates is the ordinary inverse
transpose conjugated by the sign matrix. The signs have
absolute determinant one and preserve the test levels.

\paragraph{The period conditions.}
Take a positive measure $\mu$ on the normalized elements of
$\GL_r(\A_F)$ with
$\int S(g)^K\dd\mu(g)<\infty$ for every $K\ge0$, and a
measurable complex function $f$ with $|f|\le1$. Write
\[
 B_f(D,u)=\int f(g)\theta_D(a_r(u)g)\dd\mu(g),\qquad
 M_j(P)=\int_\R u^j\e^{z_*u}P(u)\dd u .
\]
For each real $\sigma$ require some $k,C$ with
\[
           |B_f(D,u)|\le C\gamma_k(D)\e^{\sigma u}
                        \quad\text{for all square tests }D
                              \text{ and all }u\in\R.
\]
Require $M_j(B_f(D,\cdot))=0$ for every such $D$ and
$0\le j\le o$. These are ordinary derivatives with no
factorial. Indeed for $s$ in any compact set choose
$\sigma$ separately at either end of the $u$-axis to
retain exponential decay of $\e^{su}B_f(D,u)$, also
after multiplication by any fixed power of $u$.

For rectangular tests with $r+1$ columns use countable
families $D=(D_i)$ with common finite level bound by
divisibility and continuous totals $T_D=\sum_i\theta_{D_i}$.
For a pair $D,D'$ require
\[
       \sum_i|\theta_{D_i}(a_{r+1}(u)g)|
                      \le C\e^{\sigma u} S(g)^K
\]
on the normalized elements of $\GL_{r+1}(\A_F)$ and for all $u$,
for arbitrarily
negative $\sigma$, with $C,K$ depending on $\sigma$.
Require the analogous bound for $D'$ for arbitrarily
positive $\sigma$. The faces are
\[
  D_i^0(X)=D_i(X,0),\qquad
  D_i^1(X)=\int_{\A_F^r}D_i(X,v)\dd v ,
\]
with the self-dual measure in the indicated coordinates.
For any two such pairs $D,D'$ and $J,J'$ satisfying
\[
                T_D+T_{D'}=(\log\delta)(T_J+T_{J'}),
\]
require, for $\eta=0,1$ and both pairs, absolute convergence
of the face periods and the identities
\[
 P_D^\eta(u)=\sum_i B_f(D_i^\eta,u)
     =-\sum_i B_f((D'_i)^\eta,u),\qquad
             M_j(P_D^\eta)=0\quad(0\le j\le o)
\]
and likewise for $J,J'$ with convergent moments.
The point is the quantifier over related families.
Theorem~\ref{thm:face} provides a result of this kind for
the rational cusp periods and families satisfying the
hypotheses there. The square-test zeros alone allow no
interchange with an arbitrary infinite sum.

\paragraph{The leading coefficients.}
Use two sets of period data $(\mu,f),(\mu',f')$ with the
same $z_*,o$, and tests $\Psi,\Psi'$ of level dividing a
common $N\ge1$. For each test and its field Fourier transform
require full rank on the nonzero locus over every completion
of $F$ above two fixed distinct rational primes dividing
$N$. In rational coordinates this says the columns and
their multiples by the basis elements $e_i$ span at each
of the two rational primes. Indeed this span is the
$F\otimes_\Q\Q_p$-column module, and the product of the
completions is spanned precisely when every projection
is spanned, by multiplication by its idempotents.

For the two transformed tests require also a uniform
archimedean condition on their nonzero loci. In rational
coordinates require for some $C$ that each real row vector $y$
satisfy
\[
         \|y\|\le C\max_{1\le i\le d}
                       \|y\,\mathrm{mult}(e_i) X_\infty\|,
\]
where $\mathrm{mult}(e_i)$ is scalar multiplication on
$F^r$ in these coordinates.

The leading coefficients are
\[
    \lambda(g)=M_{o+1}(B_f(\Psi(g\,\cdot),\cdot)),
       \qquad
    \lambda'(g)=M_{o+1}(B_{f'}(\Psi'(g\,\cdot),\cdot)).
\]
Require $\lambda$ nonzero somewhere and
$\lambda'(g^*)=\delta(g)^{2\Re z_*}\overline{\lambda(g)}$.
The conditions record the analytic hypotheses of a construction
using two auxiliary primes. The terms from a single
nonvanishing test leave the uniform bounds for all tests
and the face identities as separate requirements. The alternative
scalar computation without such cuts in
Theorem~\ref{thm:nocuts} still requires a separate passage
to classes.

\begin{lemma}[Moving a nonzero leading coefficient]\label{lem:move31}
Under the square period conditions, $\lambda$ is continuous and
$\lambda(a_r(t)g)=\e^{-z_*t}\lambda(g)$. Suppose
$\lambda(g_0)\ne0$, and put
\[
 v_0=(25/26)\e^{2h},\qquad t_0=\log(v_0/\delta(g_0)),
 \qquad g_1=a_r(t_0)g_0 .
\]
If $I$ is integration against a positive measure having $g_1$ in
its support and the following integral is finite, then
\[
 I\big(K_{-2}(\delta)\delta^{2\Re z_*-r}|\lambda|^2\big)>0 .
\]
\end{lemma}
\begin{proof}
Write $\Psi_g(X)=\Psi(gX)$. At a fixed finite level $L$ the
linear functional $D\mapsto M_m(B_f(D,\cdot))$ is continuous.
Indeed take $\sigma=-\Re z_*-1$ on the positive half-line and
$\sigma=-\Re z_*+1$ on the negative one. The two integrals are
bounded in sum by
\[
             m!\sum_{\pm} C_\pm L^{k_\pm}\|D\|_{k_\pm},
\]
using $\int_0^\infty u^m\e^{-u}\dd u=m!$ by integration by parts.
Near any fixed $g$ the finite part of the substitution is locally
constant on the test. In rational coordinates a finite linear
map sufficiently close to the identity preserves the support
lattice $\Lambda_{1/N}$ and acts trivially on its quotient by
$\Lambda_N$. Apply this to the finite part of $\tilde g g^{-1}$
for $\tilde g$ close to $g$. The inverse image under $g$ of
the support lattice lies in some $\Lambda_{1/L}$ and that of
the period lattice contains $\Lambda_L$, by clearing denominators
of $g$ and $g^{-1}$. Thus one level and finitely many slices suffice.

At infinity the substitutions are invertible real linear maps
$A$ close to a fixed $A_0$. Shrink the neighborhood so that
$\|Ax\|\ge c\|x\|$ with $c>0$ throughout the ball. For each
slice $\phi$, the directional derivative of $\phi(Ax)$ in a
matrix direction $B$ is $D\phi(Ax)[Bx]$. Its derivatives in $x$
of order at most $k$ are bounded by a constant times
$\|B\|(1+\|x\|)$ times the maximum of the derivatives of $\phi$
through order $k+1$ at $Ax$, by the product and chain rules.
After multiplication by any fixed polynomial weight these bounds
are uniform for $\|B\|\le1$ by Schwartz decay. Integration along
the segment from $A_0$ to $A$ proves continuity in every needed
seminorm, hence continuity of $\lambda$.

Centrality gives $B_f(\Psi_{a_r(t)g},u)=B_f(\Psi_g,u+t)$.
After translation the polynomial in the moment is $(u-t)^m$.
All terms below degree $m$ vanish by the square period conditions,
leaving the asserted exponential factor. Consequently
$\lambda(g_1)\ne0$ and $\delta(g_1)=v_0$. Since
$K_{-2}(v_0)=1$, the continuous nonnegative integrand is bounded
below by a positive constant on a neighborhood of $g_1$ of positive
measure. This proves the assertion.
\end{proof}

\begin{corollary}\label{cor:joint18}
Assume Hypothesis~\ref{hyp:toric18}(1) and \eqref{eq:toricsign18}, and
suppose the classes of Hypothesis~\ref{hyp:geom} for a proposed zero are
realized in $\mathcal A$ with numerical functional $N=\nu$ and
conjugation $*$. If $\xi,\mathcal R\xi'$ and some $Z$, $L_{ij}$ satisfy the
hypotheses of Theorem~\ref{thm:three18}, or all hypotheses of
Theorem~\ref{thm:clip18}, then no such realization exists for that zero.
\end{corollary}

\begin{proof}
Proposition~\ref{prop:two} gives
$\nu(\xi\xi^*)=0$ and $\nu(\xi\,\mathcal R\xi')<0$.
Apply Theorem~\ref{thm:three18} with $\zeta=\mathcal R\xi'$.
It gives $\nu(\xi\,\mathcal R\xi')=0$. The same
vanishing follows directly from Theorem~\ref{thm:clip18}
under the local hypotheses.
\end{proof}

The same contradiction holds if in \eqref{eq:label} we only
require $\lambda(g_0)\ne0$ at some $g_0$ in place of
$\lambda(1)\ne0$, retaining the companion relation. Indeed, with
$v=\delta$ and $z=z_*$, the proof of Proposition~\ref{prop:two}
uses only the dilation law and positivity in \eqref{eq:cov}
from these nonvanishing data. Lemma~\ref{lem:move31} supplies
both under its support and integrability assumptions. The
covariance of $I$ and the layer identities remain separate
requirements. More generally, even an unspecified nonzero mixed
pairing contradicts the vanishing conclusion once isotropy and
the expansion hypotheses hold.

In particular the sign in this deduction is required on
finite toric identities independently of the zero. Its
extension uses the majorant bounds. The remaining conditions
on the two classes are substantive. For instance the
positive evaluation in Proposition~\ref{prop:classes18}
does not identify the mixed pairing of two class-valued
theta series with that evaluation. The period conditions
describe possible hypotheses of that construction, and the
corollary does not infer any class identity from them.
For the geometric route of \S\S\ref{sec:cube}--\ref{sec:finite16},
one issue is how to supply suitable families of linear
spaces. We examine the role of multiplicities in that question
next.

\subsection{Multiplicity and separation}\label{sec:multiplicity}

\sectionopening{In this subsection, we isolate a linear algebra
question that arises when constructing families with a large swap
defect and small defects for a prescribed list of matrices. We show
that it has a negative answer in multiplicity one
(Proposition~\ref{prop:sepfalse} and
Lemma~\ref{lem:discretemonotone}), and that dimension expansion alone
does not force stability (Proposition~\ref{prop:shift16}). Bounded
multiplicities are treated in Subsection~\ref{sec:c09-bounded}.}

In this subsection $F$ is any field, $V=F^N$,
$M=F^b$, and
\[
 \operatorname{exc}(U,W)=\dim(U+W)-\dim W,\qquad
 d(X,Y)=\frac{\dim(X+Y)-\dim(X\cap Y)}{Nb}
\]
for $X,Y\subseteq V\otimes M$. For $X$ such a subspace define
\[
 m_A(X)=\frac{\operatorname{exc}((A\otimes I_b)X,X)}{Nb},
 \qquad
 m_s(X)=\frac{\operatorname{exc}(s(V\otimes X),V\otimes X)}{N^2 b},
\]
where $A$ is an $N$ by $N$ matrix and $s$ exchanges the two
copies of $V$ in $V\otimes V\otimes M$. These definitions normalize
a single copy of $M$ to have rank one.

A necessary test for a proposed separation argument in this model is
the following. Fix $\delta>0$. For each fixed $J$ and arbitrarily
small $\eta>0$, can one find arbitrarily large $N=2^n$ such that
for \emph{every} choice of $J$ integer matrices of size $N$ there is
a subspace $X$ with
\[
                 m_s(X)\ge\delta,\qquad
                 \max_j m_{A_j}(X)\le\eta?
\]
The multiplicity may itself be a parameter. Further requirements
on $X$, or tests involving auxiliary coordinates, only make this
question harder. We first exhibit explicit obstructions for $b=1$,
then examine which obstructions persist when $b$ increases.

\begin{proposition}\label{prop:sepfalse}
Assume there are an integer $k\ge1$ and a constant $c_0>0$ such that for every
$N$ there exist strictly increasing maps $f_1,\dots,f_k$, each defined on a
subset of $\{1,\dots,N\}$ with values in $\{1,\dots,N\}$, with
$|\bigcup_i f_i(S)|\ge(1+c_0)|S|$ for every $S$ with $|S|\le N/2$. Then for
every field $F$ and every $c\in(0,\frac14]$ there are $J=2k$ matrices with
entries in $\{0,1\}$ of each size $N$ such that every subspace $X\subset
F^N$ with $m_s(X)\ge c$ satisfies
$\max_j c\,m_{A_j}(X)\ge c_0c^2/(2k)$. In particular the separating-subspace
hypothesis (in either form recalled in \S\ref{sec:unbounded}) fails in the model $b=1$ over any field, without any auxiliary coordinates.
\end{proposition}

\begin{proof}
Let $d=\dim X$ and $\delta=d/N$. The space $F^N\otimes X$ consists of the
$x$ all of whose rows lie in $X$; its image under $s$ consists of those all
of whose columns lie in $X$. Their intersection is $X\otimes X$. So
$\dim(s(F^N\otimes X)+F^N\otimes X)=2Nd-d^2$ and $m_s(X)=\delta(1-\delta)$.
Hence $m_s(X)\ge c$ implies $\min(d,N-d)\ge cN$.

Let $M_i$ be the matrix with $M_ie_j=e_{f_i(j)}$ for $j$ in the domain of
$f_i$ and $M_ie_j=0$ otherwise, and let $A_1,\dots,A_{2k}$ be the $M_i$ and
their transposes.

(a) If $V\subset F^N$, put a basis of $V$ in reduced echelon form, so that
the leading (first nonzero) coordinates of the basis vectors form a set $S$
with $|S|=\dim V$. If $v$ has leading coordinate $j$ in the domain of $f_i$,
then $M_iv$ has leading coordinate $f_i(j)$: since $f_i$ is strictly
increasing, coordinates of $v$ after $j$ go to positions after $f_i(j)$ or
to $0$. So the leading coordinates of vectors in $\sum_iM_iV$ include
$\bigcup_if_i(S)$, and $\dim\sum_iM_iV\ge(1+c_0)\dim V$ if $\dim V\le N/2$.
Since $\mathrm{exc}(U_1+U_2,W)\le\mathrm{exc}(U_1,W)+\mathrm{exc}(U_2,W)$,
we get $\sum_i\mathrm{exc}(M_iV,V)\ge\mathrm{exc}(\sum_iM_iV,V)\ge
c_0\dim V$.

(b) For any $N\times N$ matrix $A$ and $Y=X^\perp$ (for the standard
bilinear form), $\mathrm{exc}(AX,X)=\mathrm{exc}(A^{\rm t}Y,Y)$. Indeed
$(AX+X)^\perp=Y\cap(A^{\rm t})^{-1}Y$. The map $y\mapsto A^{\rm t}y$ from
$Y$ onto $(A^{\rm t}Y+Y)/Y$ has kernel $Y\cap(A^{\rm t})^{-1}Y$. Hence
$\dim(AX+X)=N-\dim Y+\dim(A^{\rm t}Y+Y)-\dim Y$, and
$\dim X=N-\dim Y$.

If $d\le N/2$, apply (a) to $X$ using just the $k$ forward
matrices. Otherwise apply (a) to $Y$ and use (b), now using just
the $k$ transposes on $X$. Thus in fact
\[
 \max_j m_{A_j}(X)\ge\frac{c_0}{k}\min(\delta,1-\delta)
   =\frac{c_0}{2k}\big(1-\sqrt{1-4m_s(X)}\big).
\]
For $0<c\le1/4$ and $m_s(X)\ge c$ this gives
$\max_j c\,m_{A_j}(X)\ge c_0c^2/k$, stronger than asserted.
Take $J=2k$ and no auxiliary coordinates. In the limit form choose
$\varepsilon<c_0c^2/k$, excluding every $n$. In the stage form
choose a single level $l\ge l_0$ so large that
$J\,2^{-l/2}<c_0c^2/k$ and take the list at size $2^{2^l}$.
This one request fails over every field. For $c>1/4$ the swap
condition itself is impossible.
\end{proof}

For the hypothesis of Proposition~\ref{prop:sepfalse} we use the
continuous monotone expander of Bourgain and Yehudayoff
\cite[pp.~4--5 of the preprint, construction and Theorem~1.2]{BY}. It consists of
finitely many increasing maps $\psi_i$ on subintervals $I_i$ of
$[0,1]$. Besides the identity and two translations, the maps
are restrictions of fractional linear transformations represented
by determinant-one matrices sufficiently close to the identity.
Their derivatives $(cx+d)^{-2}$ are bounded above and away from
zero on those intervals. Their expansion assertion is precisely
the measurable-set hypothesis below. The leading-coordinate
argument in part (a) is the reduction credited to Dvir and Shpilka
in Dvir and Wigderson \cite[p.~294, Theorem~1.2 and proof]{DW},
with the coordinate order reversed.

\begin{lemma}\label{lem:discretemonotone}
Let $\psi_1,\dots,\psi_k$ be strictly increasing maps $\psi_i\colon
I_i\to[0,1]$ on subintervals $I_i\subset[0,1]$, with
$\lambda|x-y|\le|\psi_i(x)-\psi_i(y)|\le\Lambda|x-y|$, such that
$|\bigcup_i\psi_i(A\cap I_i)|\ge(1+c_0)|A|$ for measurable $A$ with
$|A|\le\frac12$. Put $D=\max(\lceil\Lambda\rceil,\lceil1/\lambda\rceil)+2$.
Then for every $N$ there are $kD$ strictly increasing partial maps
$f\colon\{1,\dots,N\}\dashrightarrow\{1,\dots,N\}$ with
$|\bigcup_ff(S)|\ge(1+c_0)|S|$ whenever $|S|\le N/2$.
\end{lemma}

\begin{proof}
Let $C_a=[\frac{a-1}N,\frac aN)$ for $a<N$ and
$C_N=[\frac{N-1}N,1]$. Let $R_i$ be the set of pairs $(a,b)$ with
$\psi_i(C_a\cap I_i)\cap C_b\ne\emptyset$.

\proofstep{Expansion} For $S$ with $|S|\le N/2$, the set
$A=\bigcup_{a\in S}C_a$ has $|A|=|S|/N\le\frac12$. Moreover
$\psi_i(A\cap I_i)\subset\bigcup\{C_b:(a,b)\in R_i,\ a\in S\}$. So the set
$R(S)$ of all such $b$, over all $i$, has $|R(S)|/N\ge(1+c_0)|S|/N$.

\proofstep{Non-crossing and degrees} If $(a,b),(a',b')\in R_i$ and $a<a'$, choose
$x\in C_a$ and $x'\in C_{a'}$ in $I_i$ with $\psi_i(x)\in C_b$ and
$\psi_i(x')\in C_{b'}$. Then $x<x'$, so $\psi_i(x)<\psi_i(x')$ and $b\le
b'$. The set $\psi_i(C_a\cap I_i)$ is an interval of length at most
$\Lambda/N$, so it meets at most $\lceil\Lambda\rceil+2\le D$ cells.
Likewise $\psi_i^{-1}(C_b)$ is an interval of length at most $1/(\lambda N)$
and meets at most $D$ cells. So each $a$ occurs in at most $D$ pairs of
$R_i$, and so does each $b$.

\proofstep{Splitting} List $R_i$ as $e_1,e_2,\dots,e_m$ in lexicographic order.
By non-crossing, both coordinates are weakly increasing along the list. A run
of consecutive pairs with the same first coordinate has length at most $D$,
and likewise for the second coordinate. Hence $e_t$ and $e_{t+D}$ differ in
both coordinates, so both strictly increase. For $r=1,\dots,D$, the pairs
$e_t$ with $t\equiv r\pmod D$ therefore form the graph of a strictly
increasing partial map. These $kD$ maps together have all pairs of all
$R_i$ as their graphs, so $\bigcup_ff(S)=R(S)$.
\end{proof}

By Lemma~\ref{lem:discretemonotone} for the maps $\psi_i$,
Proposition~\ref{prop:sepfalse} applies with $kD$ in place of $k$.

\paragraph{A dimension expander need not force stability.}
Call a list a dimension expander of constant $c_1>0$ if
$\dim\sum_i A_i U\ge (1+c_1)\dim U$ for every subspace
$U\subseteq V$ of dimension at most $N/2$. If matrices
$A_i$ generate the full matrix algebra, an exactly invariant
subspace for all $A_i\otimes I_b$ has the form $V\otimes W$.
Indeed the matrix units extract any one coefficient and place it
in any position. All such subspaces have $m_s=0$. It is tempting
to expect a dimension expander and its transposes to force
approximate invariance to imply proximity to a subspace of this
form. The following example rules out this inference.

\begin{proposition}\label{prop:shift16}
For $N=2^n$, $n\ge2$, put $t=2^{\lfloor n/2\rfloor}$. There are
lists of bounded length consisting of monotone partial permutation
matrices and their transposes which are dimension expanders with a
common positive constant over every field. They generate the full
matrix algebra. For each list constructed below and every even $b\ge2$ there is
an $X$ with
\[
 \max_i m_{A_i}(X)\le 1/t,\qquad
 m_s(X)=\frac{1-1/t}{2},\qquad
 \inf_{W\subseteq F^b}d(X,V\otimes W)=\frac12 .
\]
\end{proposition}
\begin{proof}
\proofstep{The lists}
Let $m=N/t$, so $t\mid m$. Order $[m]\times\{0,\ldots,t-1\}$
lexicographically. Lift $k$ increasing partial maps of $[m]$
with expansion $c_0$ as above to this set by leaving the second
coordinate fixed, and include the partial inverses. Also include
the identity. In block $a$ let $r_a$ be the residue of $a$ in
$\{0,\ldots,t-1\}$ and put
\[
                      G(a,x)=(a,x+r_a\bmod t).
\]

Include the restrictions of $G$ to $x<t-r_a$ and $x\ge t-r_a$
and their partial inverses. Both restrictions are strictly
increasing. Use the associated zero-one matrices. Finally include
the partial successor $P$ in lexicographic order and its transpose,
so $P e_j=e_{j+1}$ for $j<N$ and $P e_N=0$. These maps are
increasing on their domains. Since
\[
             P^{i-1}(I-PP^{\rm t})(P^{\rm t})^{j-1}=E_{ij}
                   \qquad(1\le i,j\le N),
\]
the list generates all matrix units.

\proofstep{Dimension expansion}
For $|S|\le N/2$, let $H=|\bigcup_ff(S)\setminus S|$, the union
over the partial maps $f$ of the list. Round each column of $S$ to the nearer of
the full and empty columns to get $R=[m]\times D$, and put
$e=|S\triangle R|$. Expansion in a column occupied at most
halfway gives at least $c_0$ times its occupancy outside the
column subset. For larger occupancy apply expansion to the
complement, and reverse the arrows. At most $k$ reached points
can use the same starting point before reversal. Summing gives
$H\ge c_0 e/k$. As the $r_a$ are equidistributed,
\[
 H+2e\ \ge\ |G R\setminus R|
   =|R|(1-|R|/N)
   \ge \tfrac12\min(|R|,N-|R|)\ge (|S|-e)/2.
\]
Here changing both $R$ and $G R$ contributes at most $2e$,
and $|S|\le N/2$ gives the last inequality. Consequently
$H\ge |S|/(2+5k/c_0)$. The identity and the leading-coordinate
argument of Proposition~\ref{prop:sepfalse} give the asserted
dimension expansion.

\proofstep{The invariance defects}
Let $T$ permute basis vectors by $(a,x)\mapsto(a,x+1\bmod t)$.
First take $b=2$ and let $X$ be the graph of $T$ in $V\oplus V$. The quotient map
$(u,v)\mapsto v-Tu$ shows
\[
                 2N m_A(X)=\rank(AT-TA).
\]
The lifted maps commute with $T$. For each restricted rotation
and its inverse, only basis vectors crossing an endpoint of a
domain interval can contribute, at most two per block. This
bounds their defects by $1/t$. Also $P-T$ vanishes except
on the last basis vector of each block. Thus $P-T$ has rank at
most $m$, and the same holds for $P^{\rm t}-T^{-1}$ by transposition.
Since $T$ and $T^{-1}$ commute with $T$, both additional commutators
have rank at most $2m$, as required.

\proofstep{The swap and the distance}
For the swap, compare the graphs of $I_N\otimes T$ and
$T\otimes I_N$. Their difference has rank
$N^2-\dim\ker(I-T\otimes T^{-1})$. The permutation
$T\otimes T^{-1}$ has $N^2/t$ cycles of length $t$, with
one fixed vector dimension per cycle in every characteristic.
This proves the swap formula. Finally the intersection of $X$
with $V\otimes W$ for a line $W$ has dimension at most $m$.
It is either zero or isomorphic to an eigenspace of $T$, with
at most one free coordinate per cycle. The distance is therefore
at least $1-1/t$. The zero and full choices of $W$ give distance
$1/2$.

\proofstep{Arbitrary even multiplicity}
Write $b=2q$ and take $X_q$ to be the direct sum of $q$ copies
of the graph on consecutive coordinate pairs. Both excesses and
both normalizing denominators multiply by $q$. To allow $W$ to
mix different pairs, let $M_j$ consist of the first $j$ pairs,
and let $W_j$ be the image of $W\cap M_j$ in the $j$-th pair.
Then $\sum_j\dim W_j=\dim W$. Filter $X_q\cap(V\otimes W)$
by intersection with $V\otimes M_j$. Projection to pair $j$
has kernel the preceding step and image contained in
$X\cap(V\otimes W_j)$, using a basis of $V$ to take the
intersection coefficient by coefficient. The two-coordinate
distance bound gives $2\dim(X\cap(V\otimes W_j))\le N\dim W_j$.
Summing proves
\[
  2\dim(X_q\cap(V\otimes W))\le N\dim W,\qquad
  d(X_q,V\otimes W)\ge \frac{qN}{2qN}=\frac12 .
\]
Again $W=0$ gives equality.
\end{proof}

The estimates
apply to these particular lists. For instance adding the diagonal
projection onto even $x$ makes the commutator with $T$ have full
rank and spoils the example.

\subsection{Tests for all bounded multiplicities}\label{sec:c09-bounded}

\sectionopening{In this subsection, we use the quantifier over
\emph{every} list of matrices. The swap defect bounds from below the
rank of a linear map $\mathcal D_X$ (Lemma~\ref{lem:obstruction16}),
and a count of parameters gives, for each bound $B$ on the
multiplicity, lists of integer matrices for which separation fails
(Theorem~\ref{thm:bounded16}). We also record what passes to limits of
such models.}

We first relate the swap to the number of independent linear
constraints imposed on a test matrix.

\begin{lemma}\label{lem:obstruction16}
Write $U=(V\otimes M)/X$, and let
\[
 \mathcal D_X:\operatorname{End}(V)\longrightarrow
 \operatorname{Hom}(X,U),\qquad
 A\longmapsto ((A\otimes I_b)|_X\bmod X).
\]
If $m_s(X)\ge\delta>0$, then
$\rank\mathcal D_X\ge\delta N^2/b$ over any field.
\end{lemma}

\begin{proof}
Let $P_a:X\to V$ be the coordinate maps of the inclusion, and
$Q_a:V\to U$ the restrictions of the quotient to each copy of
$V$. Then
\[
 \mathcal D_X(A)=\sum_a Q_a A P_a,\qquad
 N^2b\, m_s(X)=\rank\left(\sum_a P_a\otimes Q_a\right).
\]
For the second identity apply the swap followed by the quotient
in the last two tensor positions, identifying its domain with $X\otimes V$.
Choose a basis $P_1,\dots,P_r$ of the span of the coordinate
maps successively by minimizing rank outside the span of the
previous choices. Express the original maps in this basis and
take the corresponding linear combinations of the $Q_a$,
denoting them by $Q_1,\dots,Q_r$ as well. Both sums retain
their form with the new lists. In particular $1\le r\le b$, and
\[
 \delta b N^2\le\sum_{i=1}^r \rank P_i\,\rank Q_i .
\]
Indeed the rank of a tensor product is the product of the
ranks, by choosing bases for the two images. Fix $i$ for which
$\rank P_i\,\rank Q_i\ge\delta N^2$.

Choose vectors $y_1,y_2,\ldots\in V$ as long as
\[
          Q_i y_h\notin U_{h-1}
          =\sum_{a\le r,\ l<h} F Q_a y_l .
\]
At termination the span contains the image of $Q_i$, so at
least $\rank Q_i/r$ vectors are chosen. For each step take a
linear functional $\gamma$ on $U$ vanishing on $U_{h-1}$ with
$\gamma(Q_i y_h)=1$. On the rank-one arguments $y_h\lambda$,
$\lambda\in V^*$, postcomposition by $\gamma$ gives
\[
          \gamma\mathcal D_X(y_h\lambda)
             =\lambda\left(\sum_{a=1}^r\gamma(Q_a y_h) P_a\right).
\]

The operator in parentheses lies outside the span of the first
$i-1$ choices and hence has rank at least $\rank P_i$.
The same functional kills all the contributions from earlier
vectors. Each step thus adds at least $\rank P_i$ dimensions
to the image of $\mathcal D_X$. This proves the bound.
\end{proof}

\begin{theorem}\label{thm:bounded16}
Fix $B\ge1$ integral and $0<\delta\le1$. Put
\[
       \eta=\frac{\delta}{2B^3},\qquad
       J=\left\lceil\frac{8B^3}{\delta}\right\rceil .
\]
For every $N$ there are $2J$ integer matrices of size $N$
such that, simultaneously for all fields of characteristic zero
and all prime fields, and for all $1\le b\le B$,
\[
        m_s(X)\ge\delta\quad\Longrightarrow\quad
                 \max_j m_{A_j}(X)>\eta.
\]
In fact $|\{j:m_{A_j}(X)>\eta\}|>J/16$
whenever $m_s(X)\ge\delta$. For characteristic zero alone $J$
matrices suffice with the same lower bound on the number of
positions. Thus even after discarding any $\lfloor J/16\rfloor$
positions the maximum bound still holds.
\end{theorem}

\begin{proof}
\proofstep{Charts}
Put $m=Nb$, $d=\dim X$ and $\ell=\lfloor\eta m\rfloor$.
Call a position bad at $X$ if $\rank\mathcal D_X(A_j)\le\ell$,
since this rank is $m\,m_{A_j}(X)$. In a block of $J$ positions,
fix a subset of $L=J-\lfloor J/16\rfloor$ positions required to be
bad at the same $X$ with $m_s(X)\ge\delta$. All remaining entries
are unrestricted.

On choosing $d$ pivot coordinates, $X$ is the graph of a
$(m-d)$ by $d$ matrix. In these coordinates its inclusion is
$\binom{I}{Z}$ and the quotient map is $(-Z,I)$, after the same
permutation of coordinates. Thus the matrix of $\mathcal D_X$
is polynomial in the $d(m-d)$ entries of $Z$, with integer
coefficients. Fix its rank $r$ and an invertible $r$ by $r$
minor. Lemma~\ref{lem:obstruction16} gives $r\ge\delta N^2/b$.

\proofstep{Counting parameters}
Every $(m-d)$ by $d$ matrix of rank at most $\ell$ factors through
$F^\ell$, by choosing a basis for the image and extending by zeros.
At each selected position write $\mathcal D_X(A_j)$ in this form
with $m\ell$ scalar parameters. For such $A_j$ choose the $N^2-r$ entries outside the selected
columns freely. Solve for the other entries by the selected rows,
using the invertible minor. This produces all bad tuples on the
given chart, possibly together with other tuples. The rational
formulas have integer coefficients, and use at most
\[
 \begin{split}
 d(m-d)+JN^2-L(r-m\ell)
 &\le JN^2+\frac{B^2N^2}4-\frac{15J}{16}\frac{\delta N^2}{2B}\\
 &\le JN^2-\frac72 B^2N^2
 \end{split}
\]
parameters. Indeed $m\ell\le\delta N^2/(2B)$, so the integer
$r-m\ell$ is at least $a=\max(1,\delta N^2/(2B))$.

\proofstep{A polynomial relation}
Fewer than $p$ parameters in a rational formula for
$p$ coordinates give a nonzero polynomial relation over $\mathbb Z$
valid wherever the denominators are nonzero, in every characteristic.
Over $\Q$ take all monomials of degree at most $D$ in the $p$ coordinates,
substitute the expressions and clear a common denominator to power
$D$. Their number grows as a positive constant times $D^p$, whereas
the resulting polynomials of degree $O(D)$ in fewer parameters span
a space of dimension $O(D^{p-1})$. A rational linear relation,
with coefficients cleared to integers, is an integer polynomial
identity after multiplication by the denominator. This proves the
assertion by reduction in each field. Charts with identically zero
minor are omitted.

\proofstep{Characteristic zero and almost all primes}
Multiply one such nonzero polynomial for each of the finitely many
choices of $b,d$, coordinates, rank, minor and selected positions. The product is
nonzero. By induction on the variables, using the finite root bound
in one variable, choose integer entries of a tuple where the product
has nonzero value $D_0$. The tuple works over all fields of
characteristic zero and in all characteristics not dividing $D_0$.

\proofstep{The remaining primes}
For a prime $q\mid D_0$ count directly over $\mathbb F_q$.
There are at most $2^{m}q^{m^2/4}$ choices of $X$ after
summing the pivot charts over all dimensions. For each such
$X$ with $m_s(X)\ge\delta$ choose just one minor. With $X$ fixed,
at most $q^{JN^2-La}$ tuples are bad on a prescribed subset of
$L$ positions. The number of subsets is at most $2^{J/2}$, since
\[
 \binom J{\lfloor J/16\rfloor}
 \le 16^{J/16}(1+1/16)^J<2^{J/2}
\]
by the binomial theorem and $(17/16)^4<2$. Summing over subsets,
charts and multiplicities, the fraction of excluded tuples is at most
\[
 B\,2^{NB}q^{B^2N^2/4+J/2-La}
 \le q^{5B^2N^2/4-7Ja/16}
 \le q^{-B^2N^2/2}<1 .
\]
Here $\log_2 B+NB\le (NB)^2$ since $B\le 2^{NB-1}$,
$La-J/2\ge 7Ja/16$ since $a\ge1$, and $Ja\ge4B^2N^2$.
Choose a good tuple
over each of these finitely many prime fields. Lift them to a
single tuple of integer matrices by the Chinese remainder theorem,
and append it to the first tuple. For each field in the statement
at least one block admits no set of $L$ bad positions at any
eligible $X$. That block has at least $J-L+1>J/16$ good positions.
The finite count makes this assertion over the exceptional prime
fields themselves, without quantifying over their algebraic closures.
\end{proof}

The same argument by restriction of scalars treats finite fields
of bounded extension degree if $B$ bounds the product of the
multiplicity and the degree, since every dimension including the
normalizing dimension is multiplied by that degree. There is no
size bound prescribed on the integer entries in this argument.

\paragraph{What passes to a limit.}
For fixed $N,b$ and fixed matrices, the defects are determined by
ranks of finite sums, images and inverse images under the coordinate
maps and the indicated matrices. In a limit preserving these
operations and taking normalized ranks to their limits, the
defects therefore converge. A lower bound on the swap at the limit
of $\delta>0$ permits use of Theorem~\ref{thm:bounded16} at
$\delta/2$ on a large set of indices if $b\le B$ there
and the approximating fields lie in the scope of the theorem.
For finite extensions use the bound on total multiplicity after
restriction of scalars. The resulting maximum of finitely many defects at the limit is at
least $\delta/(4B^3)$. In fact the $(\lfloor J/16\rfloor+1)$-st
largest defect has this lower bound, since it is the maximum over
subsets of that size of the minimum on the subset, a continuous
function of finitely many defects. For the stage condition in
\S\ref{sec:unbounded}, take $N=2^{2^l}$, no auxiliary coordinates,
and $J$ computed at $\delta/2$. The requirement
$\delta\,m_{A_j}(X)\le 2J/\sqrt{\log_2 N}$ on all tests is
impossible once $2J\,2^{-l/2}<\delta^2/(4B^3)$.

This restriction cannot be applied indiscriminately to a theory
with real-valued rank. For example suppose the object of rank one
admits, for every $r\ge1$, an isomorphism with the direct sum of
$r$ copies of a subobject $Q_r$. By additivity $Q_r$ has rank
$1/r$. A model with rank $\dim/b$ and bounded $b$ cannot even
supply those ranks, and neither can a rank limit with $b\le B$
on a large set, by taking $r>B$. The required matrix identities
are readily realized with growing multiplicities. In dimension
$l!$ and for $l\ge r$ use
\[
       F^{l!}=F^r\otimes F^{l!/r},\qquad
                        E_{ij}\otimes I_{l!/r}.
\]
The diagonal projections have rank $1/r$ in the normalized scale
and sum to the identity, and the off-diagonal units identify their
images. Every fixed $r$ works eventually. These identities alone
supply no separation estimate.

Thus Proposition~\ref{prop:shift16} disproves stability from
dimension expansion alone, and Theorem~\ref{thm:bounded16}
gives, for each bound $B$, a list for which separation fails at
every multiplicity $b\le B$ in the specified fields. Theorem~\ref{thm:balanced32} below removes the multiplicity
bound for ordinary characteristic-zero spaces. The general module
problem remains. In particular neither result constructs
the arithmetic models needed for the intersection argument.

\subsection{A swap estimate independent of multiplicity}\label{sec:c09-swap}

\sectionopening{In this subsection, we give two estimates that also
apply to real-valued module ranks: the swap defect is comparable to the
distance $D(X)$ from the subspaces $W^N$
(Proposition~\ref{prop:distance18}), and $D(X)$ is bounded by an
average of invariance defects over a suitable finite group
(Proposition~\ref{prop:averages18}). They quantify exactly what the
swap condition detects, and distinguish an argument with one level of a
flag from an argument requiring many copies.
Section~\ref{sec:splitK3b} replaces the group average by a bounded
list.}

Let $M$ be a module with additive nonnegative
isomorphism-invariant rank $r$ as in
Lemma~\ref{lem:adddim}, normalized by $r(M)=1$. More
generally the proofs use only additivity on sums,
intersections and the successive coordinate images and
kernels in question. Write
\[
 d_p(X,Y)=\frac{r(X)+r(Y)-2r(X\cap Y)}p
                  \qquad(X,Y\subseteq M^p).
\]
It satisfies the triangle inequality, since
$r(X\cap Z)\ge r(X\cap Y)+r(Y\cap Z)-r(Y)$ by
additivity inside $Y$. Rank-zero quotients can make it
a pseudometric.

Use the preceding definitions of $m_A$
and $m_s$, replacing dimensions by ranks and omitting $b$
in the denominator. Integer matrices always act on these
powers of $M$. In the ordinary case $M=F^b$ take
$r=\dim_F/b$.

\begin{proposition}\label{prop:distance18}
For every $X\subseteq M^N$ set
\[
 W_i=\{x_i:x\in X,\ x_1=\cdots=x_{i-1}=0\},
 \qquad D(X)=\inf_{W\subseteq M}d_N(X,W^N).
\]
Then
\[
      m_s(X)\le D(X)\le
        \frac1N\sum_{i=1}^N d_N(X,W_i^N)\le2m_s(X).
\]
\end{proposition}

\begin{proof}
Represent $X^N$ as matrices with rows in $X$. The space
$W^{N^2}$ is swap invariant. Apply the triangle inequality
to $X^N,W^{N^2},sX^N$, where $s$ transposes the array.
Since $d_{N^2}(X^N,sX^N)=2m_s(X)$, this gives the first
bound. The second follows from the infimum.

Successive coordinate projections on the kernel of the
preceding coordinates give $\sum_i r(W_i)=r(X)$. Apply
the same argument row by row to $Z=X^N\cap sX^N$.
If its first $i-1$ rows vanish, every entry of its next
row belongs to $W_i$, since each column lies in $X$.
That row also lies in $X$. Consequently
$r(Z)\le\sum_i r(X\cap W_i^N)$. Substitution gives
\[
  N\sum_i d_N(X,W_i^N)
     \le 2Nr(X)-2r(Z)=2N^2m_s(X),
\]
as required.
\end{proof}

For example a bound $D(X)\ge\delta$ implies the conclusion
of Theorem~\ref{thm:bounded16} with
$J=\lceil16B^3/\delta\rceil$ and $\eta=\delta/(4B^3)$
in its stated range.

\begin{proposition}\label{prop:averages18}
Suppose a finite group $G$ of invertible matrices acts on
$M^N$ preserving rank, and its invariant submodules are
exactly the $W^N$. Then
\[
                 D(X)\le\frac{2}{|G|}\sum_{g\in G}m_g(X).
\]
In particular, by Proposition~\ref{prop:distance18},
$m_s(X)\le\frac{2}{|G|}\sum_{g\in G}m_g(X)$, whatever the multiplicity.
\end{proposition}

\begin{proof}
Put $f(Y)=|G|^{-1}\sum_g d_N(Y,gX)$, $a=\inf_Y f(Y)$.
This invariant function satisfies
\[
               f(Y\cap Z)+f(Y+Z)\le f(Y)+f(Z).
\]
Indeed for any $A=gX$ the sum of $A\cap Y$ and $A\cap Z$
lies in $A\cap(Y+Z)$ and their intersection is
$A\cap Y\cap Z$. Apply rank additivity. If $f(Y)<a+\eps$,
successively intersect its translates by $G$. Each
intersection increases the upper bound by at most $\eps$,
since the value on the sum is at least $a$. The final
intersection is invariant, of the form $W^N$, and has
$f(W^N)=d_N(X,W^N)\le a+|G|\eps$. Thus
$D(X)\le a\le f(X)$ by letting $\eps$ decrease to zero with
$G$ fixed. Conversely $a\le f(W^N)=d_N(X,W^N)$ for each $W$,
so in fact $a=D(X)$. Neither infimum needs to be attained.
The equality $d_N(X,gX)=2m_g(X)$ proves the bound.
\end{proof}

\begin{corollary}\label{cor:groupfraction31}
Under the hypotheses of Proposition~\ref{prop:averages18},
\[
 \frac{D(X)}2\le\frac1{|G|}\sum_{g\in G}m_g(X)
                   \le\max_{g\in G}m_g(X)\le D(X).
\]
For $0\le\theta<1/2$,
$|\{g\in G:m_g(X)\ge\theta D(X)\}|\ge(1/2-\theta)|G|/(1-\theta)$.
In particular $|\{g\in G:m_g(X)\ge m_s(X)/4\}|\ge|G|/3$.

More generally, let $p\ge1$ and let $A$ be an endomorphism
of $M^{pN}$ preserving every $W^{pN}$ in the sense of inclusion.
Then
\[
        \frac{r((AX^p+X^p)/X^p)}{pN}\le D(X).
\]
This includes all integer matrices, with no invertibility
assumption or restriction on the auxiliary size $p$.
\end{corollary}
\begin{proof}
Write $Y=X^p$, $U=W^{pN}$ and $C=Y\cap U$. The map
$Y\to M^{pN}/Y$ induced by $A$ carries $C$ into $(U+Y)/Y$.
Hence the rank of its image on $C$ is at most $r(U)-r(C)$.
The quotient of the entire image by this part is an image
of $Y/C$, of rank at most $r(Y)-r(C)$. Adding and dividing
by $pN$ gives $d_{pN}(Y,U)=d_N(X,W^N)$ as an upper bound,
since $C=(X\cap W^N)^p$. Take the infimum over $W$.
For $p=1$ this applies to each $g\in G$. Combine with
Proposition~\ref{prop:averages18}. If $D(X)>0$ and
$\alpha=|\{g\in G:m_g(X)\ge\theta D(X)\}|/|G|$, division by $D(X)$ gives
$1/2\le\alpha+(1-\alpha)\theta$. If $D(X)=0$ every element
meets the weak threshold. Now take $\theta=1/4$ and use
Proposition~\ref{prop:distance18}.
\end{proof}

For vector spaces over any field of characteristic different
from two one may take the signed permutation group. Indeed
subtracting the sign change at one coordinate and dividing
by two gives the coordinate projection, and permutations
identify all the coordinate images. In characteristic two
one may take $\GL_N(\mathbb F_2)$ acting over the given
field. Subtracting the identity from a transvection gives
an off-diagonal matrix unit, and multiplying gives the
diagonal ones when $N\ge2$. For $N=1$ the assertion is
automatic. The averaging sets here grow with $N$.
The subset of good elements can depend on $X$, so the fraction
bound alone gives no fixed bounded list for all $X$.

\paragraph{Sharp constants.}
Over a field of characteristic different from two take $M=F$,
$G$ the signed permutation group and $X$ the coordinate space on
$d$ positions with $0<d\le N/2$. Write $\alpha=d/N$.
Since $W$ is zero or $F$, we have $D(X)=\alpha$. Each of the
$d$ positions lands outside the original set with probability
$1-\alpha$ under a uniform permutation. Thus
\[
 \frac1{|G|}\sum_g m_g(X)=\alpha(1-\alpha)=m_s(X),
 \qquad \max_g m_g(X)=\alpha,
\]
where the maximum uses a disjoint image. At $d=N/2$ this
attains both $D(X)=2m_s(X)$ and equality in the group average
bound of Proposition~\ref{prop:averages18}. At $d=1$ and
$N\to\infty$ the ratios of the mean and of $m_s(X)$ to $D(X)$
both tend to one. The latter ratio can also approach one with
$D(X)=1/2$ fixed, by Proposition~\ref{prop:shift16}.

\section{Bounded lists and unbounded multiplicity}\label{sec:splitK3b}

\sectionopening{In this section, we pass from the group averages of
Proposition~\ref{prop:averages18} to a bounded list of matrices, with a
loss of order $\log N$, and explain why this loss is the crux of the
case of unbounded multiplicity. We resolve the ordinary characteristic-zero
case of the Problem of
Subsection~\ref{sec:unbounded}. We then study special cases of the
Problem: bundles, for which no argument through an embedding into
$L^1$ applies (Proposition~\ref{prop:L1grass18},
Subsection~\ref{sec:c09-bundles}); coordinate subspaces for a list of
shears, for which the separating requirement fails
(Proposition~\ref{prop:coord18}, Subsection~\ref{sec:c09-coord});
bundles for the same list, for which we prove a conjecture in small
cases (Propositions~\ref{prop:conjB18} and~\ref{prop:conjB18l4},
Subsection~\ref{sec:c09-conj}); and a splitting bound which reduces the
case $b=2$ to a finite statement for each $l$
(Lemma~\ref{lem:splitB18}, Subsection~\ref{sec:c09-split}).}

\subsection{A bounded list with logarithmic loss}\label{sec:unbounded}

\sectionopening{In this subsection, we replace the average of
Proposition~\ref{prop:averages18}, over a group whose size grows with
$N$, by a bounded list of three signed permutation matrices, with a
loss of order $\log N$ (Lemma~\ref{lem:wordlength18} and
Proposition~\ref{prop:pauli18}). We recall the two forms of the
separating-subspace hypothesis, show that the coefficient from
Lemma~\ref{lem:wordlength18} alone cannot refute them, and prove a uniform estimate for ordinary
characteristic-zero spaces (Theorem~\ref{thm:balanced32}). We state the general Problem
examined in Subsections~\ref{sec:c09-bundles}--\ref{sec:c09-split}.}

Throughout this section, $M$ and $r$ are as before
Proposition~\ref{prop:distance18} (additive rank, $r(M)=1$), and we
assume in addition that $M$ is a $\mathbb Z[1/2]$-module and that the
submodules considered, of $M$ and of its powers, are
$\mathbb Z[1/2]$-submodules. (This does not follow from invertibility of $2$
on $M$ alone, as $\mathbb Z\subset\mathbb Q$ shows.)
For a group element $g$ and a finite generating set $S$ write $|g|_S$ for
the word length with respect to $S\cup S^{-1}$.

\begin{lemma}\label{lem:wordlength18}
Let $G$ be as in Proposition~\ref{prop:averages18}, generated by a finite
set $S$, and put $L=|G|^{-1}\sum_{g\in G}|g|_S$. Then for every
$X\subseteq M^N$
\[
      m_s(X)\le D(X)\le 2L\max_{t\in S}m_t(X).
\]
\end{lemma}

\begin{proof}
Each $g\in G$ preserves rank, sums and intersections, so $Y\mapsto gY$ is
an isometry for $d_N$. Hence $d_N(X,t^{-1}X)=d_N(tX,X)$, and for $g,h\in G$
\[
 d_N(X,ghX)\le d_N(X,gX)+d_N(gX,ghX)=d_N(X,gX)+d_N(X,hX).
\]
By induction on word length, $2m_g(X)=d_N(X,gX)\le 2|g|_S\max_{t\in S}m_t(X)$.
Insert this in Proposition~\ref{prop:averages18}, and use
Proposition~\ref{prop:distance18} for the first inequality.
\end{proof}

\begin{proposition}\label{prop:pauli18}
Let $n\ge2$ and $N=2^n$, and index the coordinates of $M^N$ by
$\{0,1\}^n$. Let $X_1$ be the permutation matrix that changes the first
binary coordinate, $Z_1$ the diagonal matrix with entries $(-1)^{x_1}$, and
$T$ the permutation matrix of the cyclic rotation of the binary coordinates. For every $X\subseteq
M^N$,
\[
  m_s(X)\le D(X)\le 4\,\log_2 N\,\max\bigl(m_{X_1}(X),m_{Z_1}(X),m_T(X)\bigr).
\]
\end{proposition}

\begin{proof}
Conjugating $X_1$ and $Z_1$ by powers of $T$ gives the matrices $X_i,Z_i$
acting on the $i$-th binary coordinate. They generate the group $P$ of the matrices
$\pm X^aZ^b$ with $a,b\in\{0,1\}^n$, which is normalised by $T$. Take $G=P$ for averaging. The diagonal matrix
$\prod_i\big((I+(-1)^{y_i}Z_i)/2\big)$ is the projection onto the coordinate $y$,
and $X^{x\oplus y}$ times it is the matrix unit $E_{xy}$. So the
$\mathbb Z[1/2]$-span of $G$ contains all matrix units. If $Y\subseteq M^N$ is
$G$-invariant, it is invariant under every $E_{xy}$. With
$W=\{w:e_0\otimes w\in Y\}$, the relations $E_{0z}Y\subseteq Y$ for all $z$ give $Y\subseteq W^N$, and
the relations $E_{x0}Y\subseteq Y$ for all $x$ give $W^N\subseteq Y$. Conversely,
every $W^N$ is invariant. So the hypothesis of
Proposition~\ref{prop:averages18} holds.

Choose the cyclic ordering so $T$ sends position $i$ to $i+1$
modulo $n$. The relations $Z_iX_i=-X_iZ_i$ and commutation
between different positions give the asserted normal form, including
both signs. The translation of the index determines $a$, and the
signs at the index $0$ and at the indices with exactly one nonzero
binary coordinate then determine the overall sign and $b$. Thus a
uniformly distributed group element has uniformly distributed binary
coordinates $a_i,b_i$. Put $Y_i=X_1^{a_i}Z_1^{b_i}$. We have
\[
 X^aZ^b=\prod_{i=1}^n T^{i-1}Y_iT^{-(i-1)}
       =Y_1TY_2T\cdots Y_nT ,
\]
since $T^n=I$. The overall sign preserves every submodule.
The triangle inequality in the proof of Lemma~\ref{lem:wordlength18}
applies to this word even though $T$ need not lie in $P$.
Taking the mean and applying Proposition~\ref{prop:averages18} gives
\[
 D(X)\le n\big(m_{X_1}(X)+m_{Z_1}(X)+2m_T(X)\big).
\]
\end{proof}

\begin{proposition}[Loss for the three signed permutations]\label{prop:pattern32}
For every $n\ge8$ and every field of characteristic different
from two, there is a coordinate subspace $X$ of multiplicity one
such that
\[
 m_{X_1}(X)=m_{Z_1}(X)=0,\qquad
 m_T(X)\le\frac1{2n},\qquad m_s(X)\ge\frac3{64}.
\]
Thus the order of the loss in Proposition~\ref{prop:pauli18}
is necessary for these particular matrices.
\end{proposition}
\begin{proof}
Put $h=\lceil\log_2 n\rceil+1$ and let $S$ consist of the
$x\in\{0,1\}^n$ containing the word $10^{h-1}$ wholly within positions
$2,\ldots,n$. Take $X$ spanned by their coordinate vectors.
Membership ignores the first binary coordinate, and $Z_1$ is diagonal. Rotating
the set of permitted starts $\{2,\ldots,n-h+1\}$ by one step
adds just one new start. Therefore every $x\in TS\setminus S$
has the word at that start, giving $m_T(X)\le2^{-h}$.

For uniformly distributed $x\in\{0,1\}^n$ the mean number of occurrences at permitted
starts is $\mu=(n-h)2^{-h}$. Two starts less than $h$ apart are incompatible, and disjoint
blocks are independent. Hence the density $\alpha$ of $S$
satisfies $\mu-\mu^2/2\le\alpha\le\mu$, by subtracting the
sum of pairwise intersection probabilities from the sum of
the single probabilities. Indeed an $x$ counted $k$ times
contributes $k-\binom k2\le\mathbf1_{k>0}$ to this lower bound.
For $n=8$ we have $\mu=1/4$. If $2^{j-1}<n\le2^j$, $j\ge4$,
then $n-h\ge2^{j-1}-j\ge2^{j-2}$ since $j\le2^{j-2}$ by induction.
Thus $1/8\le\mu\le1/2$ in all cases. It follows that
$3/32\le\alpha\le1/2$, and the multiplicity-one formula gives
$m_s(X)=\alpha(1-\alpha)\ge3/64$.
\end{proof}

The three matrices are signed permutation matrices with integer entries,
and the bound holds in every module of the kind above, whatever its rank
values. In particular it applies to models with
real-valued rank of the kind discussed above, provided $2$ acts invertibly
with inverse preserving the submodules considered. The models in the stage form below carry an action of
matrices over a number field, so $2$ acts invertibly there. We have not
checked that their subobjects are closed under this action.

We recall the two forms of the separating-subspace hypothesis in the
present normalisation: matrices with integer entries on
$\{0,1\}^{k}\times\{0,1\}^{n}$, with $m_A$ normalised by the size of the
index set, and a class of admissible subspaces.

\emph{Limit form:} there is $c>0$ such that for every $J$ and $\eps>0$ there
are infinitely many $n$ for which every list $A_1,\dots,A_J$, with $A_j$
acting on $\{0,1\}^{k_j}\times\{0,1\}^n$, admits an admissible
$X\subseteq M^{\{0,1\}^n}$ with $m_s(X)\ge c$ and
$c\,m_{A_j}(X)\le\eps+(k_j/n)^c$ for all $j$.

\emph{Stage form:} there are $c>0$ and $l_0$ such that for every finite set
of requests, each consisting of a level $l\ge l_0$, a length $J$ and integer
matrices $A_j$ on $\{0,1\}^{k_j}\times\{0,1\}^{2^l}$, some admissible model
(subject to further conditions not used here) contains, for each request, an
admissible $X$ with $m_s(X)\ge c$ and $c\,m_{A_j}(X)\le(J+\sqrt{k_j})/2^{l/2}$
for all $j$.

The bound does not refute the
separating-subspace hypothesis in either of its forms, because of the factor
$\log_2N$.
\begin{enumerate}
\item In the limit form (with $k_j=0$), a list of $J$ matrices on
$\{0,1\}^n$ with $m_s\le C_n\max_jm_{A_j}$ forces $c\le C_n\eps/c$. This
contradicts the hypothesis for small $\eps$ only if
$\limsup_nC_n<\infty$, since the hypothesis asserts its conclusion only for
infinitely many $n$ of its own choosing.
\item In the stage form at level $l$, the index set is $\{0,1\}^{2^l}$, so
$N=2^{2^l}$. Without auxiliary binary coordinates ($k_j=0$) the requirement
$c\,m_{A_j}(X)\le(J+\sqrt{k_j})/2^{l/2}$ becomes
$c\,m_{A_j}(X)\le J/2^{l/2}=J/\sqrt{\log_2N}$. A contradiction needs
$C_NJ<c^2\sqrt{\log_2N}$.
\end{enumerate}
The coefficient $2L$ in Lemma~\ref{lem:wordlength18} alone
cannot reach either rate for groups required to work at every
multiplicity. Indeed take $M=F^N$ over a field of characteristic
different from two, with normalized dimension. Identify $M^N$
with $N$ by $N$ matrices on which $G$ acts by left multiplication.
The linear span of $G$ is invariant and contains the identity.
If it equals $W^N$, every row of the identity belongs to $W$,
so $W=M$. Hence the span is the whole matrix space and
$|G|\ge N^2$. With $|S|=J$,
$|\{g\in G:|g|_S<\ell\}|\le\sum_{i<\ell}(2J)^i\le2(2J)^{\ell-1}$.
Take $\ell$ largest with $2(2J)^{\ell-1}\le|G|/2$. Then
$|\{g\in G:|g|_S\ge\ell\}|\ge|G|/2$, so
$L\ge\ell/2\ge(\log_2N-1)/\log_2(2J)$. Hence the constant $C_N=2L$
satisfies $C_NJ\ge2J(\log_2N-1)/\log_2(2J)$, which for fixed $J$ exceeds
$c^2\sqrt{\log_2N}$ for all large $N$.

For the limit form, a Poincar\'e inequality with a constant independent of
both $N$ and the multiplicity would suffice. For the stage form, a constant
$o(\sqrt{\log_2N})$, uniform in the multiplicity, would already do.

\emph{Problem.} Are there $J$ and $C$ and, for every sufficiently large
$n$, lists of $J$ integer matrices of size $2^n$ such that
\[
      D(X)\le C\max_jm_{A_j}(X)
\]
for every $X\subseteq M^{2^n}$ and every module $M$ with additive rank as
above (equivalently, by Proposition~\ref{prop:distance18}, with $m_s(X)$ in
place of $D(X)$)?

A positive answer refutes both forms of the hypothesis in every model of
the kind above, that is, with rank additive in the sense used here and $2$
acting invertibly on submodules. The limit form needs the lists for all
large $n$. The stage form needs them only for $n=2^l$ with $l$ large, where
$CJ<c^2\sqrt{2^l}$. Proposition~\ref{prop:sepfalse} gives a linear
bound in multiplicity one. Theorem~\ref{thm:bounded16} by itself gives
lists depending on the threshold $\delta$, which is weaker.
Proposition~\ref{prop:shift16} rules out dimension expansion alone.
We now solve the Problem for ordinary vector spaces in characteristic
zero with no bound on their finite multiplicity.

\begin{theorem}\label{thm:balanced32}
There are absolute constants $J,C$ such that for every even $N\ge4$
there are $J$ signed permutation matrices $A_j$ of size $N$ with
\[
 m_s(X)\le D(X)\le C\max_j m_{A_j}(X)
 \qquad (X\subset F^N\otimes F^b)
\]
simultaneously for every field $F$ of characteristic zero and every
positive integer $b$. Subspaces and ranks here are ordinary $F$-linear ones.
\end{theorem}

We construct the tests, then change coordinates in the multiplicity
space. This preserves every rank defect but can change angles.
Use the unnormalized norm $\|B\|_2^2=\operatorname{tr}(B^*B)$.

\begin{lemma}\label{lem:signedgap32}
For the indicated sizes there is a bounded list of signed permutation
matrices and an absolute $K$ such that for every complex block matrix
$B$ on $\mathbb C^N\otimes\mathbb C^b$,
\[
 \left\|B-I_N\otimes\frac{\operatorname{tr}_1 B}{N}\right\|_2
 \le K\max_j\|(A_j\otimes I_b)B(A_j^*\otimes I_b)-B\|_2 .
\]
Here $\operatorname{tr}_1$ sums the diagonal blocks.
\end{lemma}
\begin{proof}
By Kassabov \cite[Theorem~2, p.~2]{Kassabov32} the alternating
groups $G=\operatorname{Alt}(N)$ have generating sets of bounded
size with uniformly expanding Cayley graphs. Include inverses.
Thus for a symmetric set $S$ of size at most $L$ and edges
$g\to gs$, some absolute $\epsilon>0$ gives
$|\{(g,s)\in E\times S:gs\notin E\}|\ge\epsilon|E|$ for $E\subseteq G$,
$|E|\le|G|/2$. A vertex boundary bound also implies this edge bound.

For $u\ge0$ supported on at most half the group, integration over
the sets $\{u^2>t\}$ and symmetry give
\[
 2\epsilon\sum_g u(g)^2
 \le\sum_{g,s}|u(gs)^2-u(g)^2|
 \le\left(\sum_{g,s}|u(gs)-u(g)|^2\right)^{1/2}
       \left(4L\sum_g u(g)^2\right)^{1/2}.
\]
For a real function subtract a median and apply this to its
positive and negative parts. Their squared differences sum to
at most the original squared difference along each edge.
Replacing the median by the mean on the variance side only
decreases it. Sum over real coordinates for vector values.
For a unitary action $\pi$ apply this to $g\mapsto\pi(g)B$.
Its mean $B_0$ is the orthogonal projection onto the fixed space,
by invariance and preservation of inner products with fixed vectors.
Thus
\[
 \|B-B_0\|_2\le (L/\epsilon)\max_{s\in S}\|\pi(s)B-B\|_2 .
\]

Use conjugation by permutations on the first tensor factor.
The alternating group is doubly transitive for $N\ge4$ since
a permutation taking one ordered pair to another can have its
parity corrected by interchanging two unused points. Hence $B_0$
has constant diagonal block $H=\operatorname{tr}_1 B/N$ and
constant off-diagonal block $R$. Adjoin a diagonal matrix $Z$
with equally many signs of each kind. Conjugation by $Z$ changes
the sign of exactly $N^2/2$ off-diagonal blocks. Suppressing the
identity on the second factor, we obtain
\[
 \|B_0-I_N\otimes H\|_2^2=N(N-1)\|R\|_2^2
 \le \tfrac12\|ZB_0Z-B_0\|_2^2.
\]
The last displacement in norm is at most
$\|ZBZ-B\|_2+2\|B-B_0\|_2$. The triangle inequality proves
the claim. Extend shorter lists by identity matrices.
\end{proof}

\begin{lemma}\label{lem:scale32}
Write $V=\mathbb C^N$, $E=\mathbb C^a$. Suppose $H\subset V\otimes E$
satisfies
\[
             \dim(H\cap(V\otimes L))\le N\dim L/2
                        \qquad(L\subseteq E).
\]
There exists an invertible map $T$ on $E$ such that the orthogonal
projection $P$ onto $(I\otimes T)H$ satisfies
$\operatorname{tr}_1 P\le (3N/4)I_E$.
\end{lemma}
\begin{proof}
The zero space is immediate. Let $U$ be an isometric inclusion
with image $H$. On invertible contractions $T$ consider
\[
 F(T)=\log\det\big(U^*(I\otimes T^*T)U\big)
                   -\tfrac N2\log\det(T^*T).
\]
We show that its infimum is finite. Write
$T^*T=Q^*\operatorname{diag}(\e^{-s_1},\ldots,\e^{-s_a})Q$
with $Q$ unitary and $0\le s_1\le\cdots\le s_a$. Read the rows of
$(I\otimes Q)U$ in successive groups of $N$, ordered by the
multiplicity coordinate. Keep a row whenever it increases the
span. This selects a nonzero maximal minor. The number of
selected rows in groups $j,\ldots,a$ is the nullity of the
preceding groups, hence the dimension of the intersection of
$(I\otimes Q)H$ with the last $a-j+1$ coordinate groups.
It is at most $N(a-j+1)/2$ by the hypothesis applied after
pullback by $Q$. Thus if $n_j$ rows were selected in group $j$,
summing the tail bounds with weights $s_j-s_{j-1}$, $s_0=0$,
gives $\sum_j n_js_j\le (N/2)\sum_j s_j$.

Among all row selections satisfying these tail bounds the maximum
absolute minor is continuous in $Q$ and strictly positive by the
preceding argument. Its minimum on the unitary group is some
$c>0$. No uniform lower bound in $H,N,a$ is needed. Expanding
the Gram determinant by Cauchy--Binet, the term for a maximizing
selection alone gives at least $c^2\exp(-\sum_j n_js_j)$.
Consequently $F(T)\ge2\log c$.

Choose $T$ strictly within $N/48$ of the infimum.
For a unit $v\in E$, let $D$ act by $\sqrt{3/4}$ on $v$ and
by one on its orthogonal complement. Then $DT$ is admissible.
Write $(I\otimes T)U=U'R$ with $U'$ isometric onto the scaled
space and $R$ invertible, by orthonormalizing the columns.
Cancelling $|\det R|^2$ in the determinant ratio gives
\[
 \begin{split}
 F(DT)-F(T)
 &=\log\det\big(I-\tfrac14 U'^*(I\otimes vv^*)U'\big)
                      +\tfrac N2\log(4/3)\\
 &\le -\tfrac14 v^*(\operatorname{tr}_1 P)v+N/6 .
 \end{split}
\]
Indeed $P=U'U'^*$, the compression has spectrum in $[0,1]$,
and $\log(1+x)\le x$ for $x>-1$. If the quadratic form exceeded
$3N/4$, the decrease would exceed $N/48$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:balanced32}]
\proofstep{The half-dimension condition}
Work first over $\mathbb C$ and abbreviate
$e_j(H)=\operatorname{exc}((A_j\otimes I)H,H)$.
For $H$ as in Lemma~\ref{lem:scale32} these numbers are unchanged
by the scaling, since it commutes with every test. For the resulting
projection put $B=\operatorname{tr}_1 P/N$. Then $0\le B\le3I/4$
and $N\operatorname{tr}B=\dim H$. Thus
\[
 \tfrac14\dim H\le\|P-I\otimes B\|_2^2
 =\dim H-N\operatorname{tr}(B^2)
 \le 2K^2\max_j e_j(H).
\]
Indeed the last bound follows from Lemma~\ref{lem:signedgap32}.
The difference of two orthogonal projections onto spaces of the
same dimension has operator norm at most one since it lies between
$-I$ and $I$. It vanishes on their intersection and the orthogonal
complement of their sum, so its squared norm $\|\cdot\|_2^2$ is
at most twice the excess.

\proofstep{Splitting at a closest product}
For arbitrary $X$ let $f(W)=\dim(X\cap(V\otimes W))$. Choose $W$
maximizing $2f(W)-N\dim W$, possible since the values are bounded
integers. Put $Y=X\cap(V\otimes W)$ and let $Z$ be the image of
$X$ in $V\otimes(\mathbb C^b/W)$. Write $H$ for the orthogonal
complement of $Y$ inside $V\otimes W$. Then
\[
             NbD(X)=\dim H+\dim Z .
\]
For $W'\supseteq W$, the intersection of $Z$ with $V\otimes(W'/W)$
has dimension $f(W')-f(W)\le N\dim(W'/W)/2$. For $L\subseteq W$
write $W_0=W\ominus L$. The projection of $Y$ onto $V\otimes L$
has dimension $f(W)-f(W_0)\ge N\dim L/2$. Its orthogonal complement
there is $H\cap(V\otimes L)$. Thus both $H$ and $Z$ satisfy the
half-dimension condition.

For each $j$ we have $e_j(H)=e_j(Y)$ by unitarity and taking
orthogonal complements inside $V\otimes W$. Moreover
$e_j(Y)+e_j(Z)\le e_j(X)$. Indeed $(A_jX+X)/X$ surjects onto
$(A_jZ+Z)/Z$, and the kernel contains an injected copy of
$(A_jY+Y)/Y$ since $X\cap(V\otimes W)=Y$. Applying the preceding
estimate separately and adding gives
\[
 NbD(X)\le 8K^2\big(\max_j e_j(H)+\max_j e_j(Z)\big)
                 \le16K^2\max_j e_j(X).
\]

\proofstep{Changing the field}
A basis matrix for $X$ uses only finitely many field elements.
The field they generate over $\mathbb Q$ embeds in $\mathbb C$:
send a transcendence basis to algebraically independent complex
numbers, chosen successively outside countable algebraic closures,
then extend through the finite algebraic generators by choosing
roots of their minimal polynomials. Ranks of all concatenated
basis matrices computing the test and swap defects are preserved,
by minors. Denote the transported subspace by $X_{\mathbb C}$.
We need no descent of a minimizing $W$, since
Proposition~\ref{prop:distance18} gives
\[
 D_F(X)\le2m_s(X)=2m_s(X_{\mathbb C})\le2D_{\mathbb C}(X_{\mathbb C}).
\]
Thus $C=32K^2$ works.
\end{proof}

\begin{remark}\label{rem:direction18}
The change of coordinates is essential to this argument. For even
$N$ let $S$ exchange the two halves of the coordinate basis, and
let $X_t$ be the graph of $tS$ in $V\oplus V$ for real $t>0$.
Its projection is
\[
 P_t=(1+t^2)^{-1}
 \begin{pmatrix}I&tS\\tS&t^2I\end{pmatrix},
 \qquad \frac{\|P_t-P_0\|_2^2}{2N}=\frac{t^2}{1+t^2}.
\]
Yet the diagonal sign matrix with opposite signs on the halves
takes the graph to that of $-tS$, disjoint from it except at zero.
Its defect is $1/2$, so Corollary~\ref{cor:groupfraction31} gives
$D(X_t)=1/2$ (take $W=0$ for the upper bound), hence $m_s(X_t)\ge1/4$.
Closeness of projections alone cannot bound rank distance.

The theorem excludes both separation requirements for ordinary
characteristic-zero spaces even if multiplicities grow arbitrarily.
The swap bound also passes to limits preserving the finitely many
normalized defects at each fixed $N$. Application to a different
ranked module requires such a comparison or an independent argument.
In particular the determinant proof does not supply it for the
arithmetic models.
\end{remark}

\subsection{Bundles and embeddings in \texorpdfstring{$L^1$}{L1}}\label{sec:c09-bundles}

\sectionopening{In this subsection, we consider the bundles
$X=\bigoplus_xe_x\otimes U_x$, for which the Problem of
Subsection~\ref{sec:unbounded} becomes a Poincar\'e inequality for maps
into the subspaces of $F^b$ (Remark~\ref{rem:bundle18}). The subspace
metric is not of negative type, and in positive characteristic it
admits no embedding into $L^1$ with distortion bounded independently
of $b$ (Proposition~\ref{prop:L1grass18}).}

\begin{remark}\label{rem:bundle18}
The Problem already contains a purely metric question. Let $G$ act on the
index set by permutations, and take $X=\bigoplus_xe_x\otimes U_x$ with
subspaces $U_x\subseteq F^b$. Then $X\cap gX=\bigoplus_xe_x\otimes(U_x\cap
U_{g^{-1}x})$ and $X\cap W^N=\bigoplus_xe_x\otimes(U_x\cap W)$, so with
$\rho(U,V)=\dim U+\dim V-2\dim(U\cap V)$
\[
 d_N(X,gX)=\frac1{Nb}\sum_x\rho(U_x,U_{g^{-1}x}),\qquad
 \Delta(X)=\inf_{W}\frac1{Nb}\sum_x\rho(U_x,W).
\]
For such $X$ the Problem asks for a Poincar\'e inequality, with constant
independent of $b$, for maps from the Schreier graphs of the list into the
subspaces of $F^b$ with the metric $\rho/b$. For a metric of negative type
this would follow from a uniform spectral gap, by the Hilbert space case
($\rho=\|\iota(U)-\iota(V)\|^2$ gives
$\mathbb E_{x,y}\rho\le\lambda^{-1}\mathbb E_{\rm edges}\rho$ for spectral gap $\lambda$ of the normalised Laplacian, and
$\Delta(X)\le\mathbb E_{x,y}\rho(U_x,U_y)/b$ by choosing $W=U_y$ for a suitable
$y$).

But $\rho$ is not of negative type. In $F^3$, over any field, take the
lines $U_1=Fe_3$, $U_2=Fe_2$, $U_3=Fe_1$, the planes
$U_4=\langle e_2,e_3\rangle$, $U_5=\langle e_1,e_2+e_3\rangle$, and weights
$c=(-1,-1,2,2,-2)$, so that $\sum c_i=0$. The only nonzero intersections
between distinct members are $U_1\cap U_4$, $U_2\cap U_4$, $U_3\cap U_5$
and $U_4\cap U_5=F(e_2+e_3)$, all of dimension one. Hence
\[
 \sum_{i,j}c_ic_j\dim(U_i\cap U_j)=22-4-4-8-8=-2,\qquad
 \sum_{i,j}c_ic_j\,\rho(U_i,U_j)=4>0 .
\]
So Hilbert space methods do not apply to $\rho$ directly, even for bundles.
This does not decide the Poincar\'e inequality itself, which may hold for
metrics not of negative type.

Boundedness of the list is essential here. On the Grassmann graph of
$m$-dimensional subspaces of $\mathbb F_q^{2m}$, adjacent subspaces have
$\rho=2$. On the other hand, a fixed $m$-dimensional subspace has
$q^{m^2}$ complements among the
$\binom{2m}{m}_q\le q^{m^2}\prod_{i\ge1}(1-q^{-i})^{-1}$ subspaces of its
dimension.

So two random members meet trivially with probability at least
$\prod_{i\ge1}(1-q^{-i})>1/4$, and then $\rho=2m$. The identity map
therefore has average edge length $2/b$ and average spread at least
$m/(2b)=1/4$ in the metric $\rho/b$, $b=2m$. By the triangle inequality $\mathbb E_{x,y}\rho(U_x,U_y)\le2\,\mathbb E_x\rho(U_x,W)$ for every $W$, so also $\Delta(X)\ge1/8$ for $X=\bigoplus_Ue_U\otimes U$. So Poincar\'e inequalities
for these graphs, whose degrees grow with $m$, have constants at least of
order $m$. The Problem concerns lists of bounded length, whose Schreier
graphs have bounded degree.
\end{remark}

\begin{proposition}\label{prop:L1grass18}
Every embedding $\psi$ of the $m$-dimensional subspaces of
$\mathbb F_q^{2m}$ into $L^1$ with
$\rho(U,V)/C\le\|\psi(U)-\psi(V)\|_1\le\rho(U,V)$ has $C\ge m/8$. In
particular, for a field $F$ of positive characteristic $p$ (take $q=p$ and
extend scalars, which preserves dimensions of intersections), there is no
embedding of $(\{U\subseteq F^b\},\rho/b)$ into
$L^1$ with distortion bounded independently of $b$.
\end{proposition}

\begin{proof}
Let $\Gamma$ be the Grassmann graph on these subspaces, with degree $d$ and
normalised Laplacian $I-A/d$ with spectral gap $\lambda$. By the known
spectrum of the Grassmann graph \cite{BCN}, its eigenvalues are
$\theta_j=q^{j+1}[m-j]^2-[j]$ with $[k]=(q^k-1)/(q-1)$, and $d=\theta_0$.
Since $[m]>q[m-1]$, we get $\theta_1/\theta_0<q[m-1]^2/[m]^2<1/q$, hence
$\lambda>1-1/q\ge\frac12$. For $g$ the indicator of a set of vertices,
\[
 \mathbb E_{x\sim y}|g(x)-g(y)|=\frac2N\langle g,(I-A/d)g\rangle\ge
 2\lambda\operatorname{Var}g=\lambda\,\mathbb E_{x,y}|g(x)-g(y)| ,
\]
with $x\sim y$ a uniformly random ordered edge and $x,y$ independent uniform
vertices. Every map into $L^1$ is an integral of cut maps, so
$\mathbb E_{x,y}\|\psi(x)-\psi(y)\|_1\le\lambda^{-1}\mathbb E_{x\sim
y}\|\psi(x)-\psi(y)\|_1\le2\lambda^{-1}\le4$, since adjacent subspaces have
$\rho=2$. By the preceding remark, $\mathbb E_{x,y}\rho\ge 2m/4$, so
$m/2\le C\,\mathbb E_{x,y}\|\psi(x)-\psi(y)\|_1\le4C$.
\end{proof}

Thus, over fields of positive characteristic, no argument that passes
through a bi-Lipschitz embedding of the subspace metric into $L^1$ can prove
the bundle case with constants independent of the multiplicity, and no
argument using only a uniform spectral gap can do so either. Any proof must
use some further property of the Schreier graphs of the list that the
Grassmann graphs lack, such as their bounded degree.

\subsection{Coordinate subspaces and the zeta transform}\label{sec:c09-coord}

\sectionopening{In this subsection, we consider a bounded list of shears
$S^{\otimes l}$, $(S^{\mathsf T})^{\otimes l}$ together with
permutations of auxiliary copies (Remark~\ref{rem:coord18}). For
coordinate subspaces the separating requirement becomes a question on
ranks of submatrices of the zeta matrix of the Boolean lattice, which
we answer negatively over every field by an uncertainty principle
(Proposition~\ref{prop:coord18}); Lemma~\ref{lem:small18} treats small
sets. Bundles for this list are studied in
Subsection~\ref{sec:c09-conj}.}

\begin{remark}\label{rem:coord18}
A particular bounded list leads to a purely combinatorial question. Let
$N=2^l$, index the basis of $V=F^N$ by $\{0,1\}^l$, and put
$S=\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$. Consider a
list consisting of $S^{\otimes l}$, $(S^{\mathsf T})^{\otimes l}$ and,
acting on $C$ auxiliary copies, any permutations of $C\times\{0,1\}^l$ that
fix the second coordinate. For $A\subseteq\{0,1\}^l$ let
$X_A=\operatorname{span}\{e_a:a\in A\}$, in the model $b=1$, and put
$r=|A|/N$. Each such permutation maps $F^C\otimes X_A$ onto itself, so it
contributes nothing, and $m_s(X_A)=r(1-r)$ by the proof of
Proposition~\ref{prop:sepfalse}.

Since $S^{\otimes l}e_a=\sum_{z\subseteq
a}e_z$, with $Z=(\mathbf 1[z\subseteq a])_{z,a}$,
\[
 N\,m_{S^{\otimes l}}(X_A)=\rank Z[A^c,A],\qquad
 N\,m_{(S^{\mathsf T})^{\otimes l}}(X_A)=\rank Z[A,A^c].
\]
So, for coordinate subspaces and this list, the limit form of the
separating requirement becomes the following question over a field of
characteristic zero. The stage form, read with its own level, would also
require the rate $O(N/\sqrt{\log_2N})$.

\smallskip\noindent\emph{Question.} Given $\kappa>0$, is
$\rank Z[A^c,A]+\rank Z[A,A^c]=o(N)$ along some sequence $l\to\infty$ and
$A\subseteq\{0,1\}^l$ with $r(1-r)\ge\kappa$?
\smallskip

Proposition~\ref{prop:coord18} below answers the Question negatively, over
every field. We first record some simpler partial information.

(a) For $g,h$ invertible, $\operatorname{exc}(gU,gW)=\operatorname{exc}(U,W)$,
$\operatorname{exc}(U,W)\le\operatorname{exc}(U,V)
+\operatorname{exc}(V,W)$ and $\dim gX=\dim X$ give
$m_{gh}\le m_g+m_h$ and $m_{g^{-1}}=m_g$.

(b) Let $g=SS^{\mathsf T}=\left(\begin{smallmatrix}2&1\\1&1\end{smallmatrix}
\right)$, positive definite with positive entries, and $K=g^{\otimes l}$.
Split the coordinates into a set $T$ and its complement, write $a=(x,y)$
accordingly, and let $A_x=\{y:(x,y)\in A\}$. Then, for all $x,x'$,
\[
 N\,m_{K}(X_A)=\rank K[A^c,A]\ge|A_{x'}\setminus A_x| .
\]
Indeed the submatrix with rows $\{x\}\times A_x^c$ and columns
$\{x'\}\times A_{x'}$ is $g^{\otimes T}[x,x']\,g^{\otimes T^c}[A_x^c,A_{x'}]$,
a positive multiple of a matrix containing the principal submatrix of the
positive definite matrix $g^{\otimes T^c}$ on $A_{x'}\setminus A_x$. Ranks
of rational matrices do not depend on the field of characteristic zero.

(c) For $w=S(S^{\mathsf T})^{-1}S=\left(\begin{smallmatrix}0&1\\-1&0
\end{smallmatrix}\right)$ one has $w^{\otimes l}e_a=\pm e_{\bar a}$, with
$\bar a$ the complement. So $N\,m_w(X_A)=|\bar A\setminus A|$.

If both shear terms are at most $\eta$, then (a)--(c) give
$|A_{x'}\setminus A_x|\le2\eta N$ for every split and $|\bar A\setminus
A|\le3\eta N$. The first bound excludes sets depending on at most $t$
coordinates once $\eta<2^{-t-1}$: when $0<r<1$, some section is empty and
another is full. The second excludes Hamming balls once $\eta<r/3$: for
$A=\{a:|a|<l/2\}$ one has $\bar A\cap A=\emptyset$ and $|\bar A|=|A|$.

These
arguments do not reach sets invariant under complementation with small
coordinate influences, such as unions of middle levels. For a down-set $A$
the first rank vanishes, since $z\subseteq a\in A$ forces $z\in A$, so only
$\rank Z[A,A^c]$ matters.

These partial arguments do not settle the Question. For comparison, an exhaustive computation with exact arithmetic over
$\mathbb Q$ at $r=\frac12$ gives a minimum of $N/2$
for $l=3$ and $3N/8$ for $l=4$ for the sum of the two ranks. Over $\mathbb F_2$ some ranks are smaller, for example for the set of even
weights, although the minima at $r=\frac12$ are the same for $l=3,4$. All of these values satisfy the bound of
Proposition~\ref{prop:coord18}.
\end{remark}

\begin{proposition}\label{prop:coord18}
Let $F$ be any field and $A\subseteq\{0,1\}^l$, $N=2^l$. Then
\[
 \rank_F Z[A^c,A]+\rank_F Z[A,A^c]\ \ge\ \frac{|A|\,|A^c|}{N} .
\]
If $A$ is a down-set, then $\rank_FZ[A^c,A]=0$ and
$\rank_FZ[A,A^c]=|A\setminus\bar A|$, where
$\bar A=\{\bar a:a\in A\}$. Consequently, in Remark~\ref{rem:coord18},
$m_{S^{\otimes l}}(X_A)+m_{(S^{\mathsf T})^{\otimes l}}(X_A)\ge
m_s(X_A)$ for every $A$, and the Question has a negative answer for every $\kappa>0$.
\end{proposition}

\begin{proof}
The argument is an uncertainty principle for the zeta transform of the
Boolean lattice: a vector and its transform cannot both be supported in
$A$ on a large space. For $x\in F^{\{0,1\}^l}$ put $(\zeta x)(a)=\sum_{z\subseteq a}x_z$ and
$(\zeta^*x)(z)=\sum_{a\supseteq z}x_a$. For $A,B\subseteq\{0,1\}^l$ let
\[
 W(A,B)=\{x:\operatorname{supp}x\subseteq A,\
          \operatorname{supp}\zeta x\subseteq B\},
\]
and define $W^*(A,B)$ in the same way with $\zeta^*$. A row vector $x$ on
$A$ lies in the left kernel of $Z[A,A^c]$ exactly when $\zeta x$ vanishes on
$A^c$. A column vector $x$ on $A$ lies in the right kernel of $Z[A^c,A]$
exactly when $\zeta^*x$ vanishes on $A^c$. Hence
\[
 \rank Z[A,A^c]=|A|-\dim W(A,A),\qquad
 \rank Z[A^c,A]=|A|-\dim W^*(A,A).
\]

\proofstep{Splitting a coordinate} Write $a=(a',\alpha)$ with $\alpha$ the last
coordinate, and for a set $A$ let $A_\alpha=\{a':(a',\alpha)\in A\}$. For
$x=(x_0,x_1)$ one has $\zeta x=(\zeta'x_0,\zeta'(x_0+x_1))$, where
$\zeta'$ is the transform in $l-1$ variables. With $y=x_0+x_1$, the
conditions defining $W(A,B)$ read
\[
 x_0\in W'(A_0,B_0),\qquad y\in W'(A_0\cup A_1,B_1),\qquad
 y-x_0\in F^{A_1}.
\]
The projection $x\mapsto y$ maps $W(A,B)$ into $W'(A_0\cup A_1,B_1)$.
Its kernel consists of the $x_0\in W'(A_0,B_0)$ supported in $A_1$, that is
$W'(A_0\cap A_1,B_0)$. Therefore
\begin{equation}\label{eq:split18}
 \dim W(A,B)\le\dim W'(A_0\cup A_1,B_1)+\dim W'(A_0\cap A_1,B_0).
\end{equation}
If $A$ and $B$ are down-sets, then $A_1\subseteq A_0$ and $B_1\subseteq
B_0$. In that case equality holds in \eqref{eq:split18}: given
$y\in W'(A_0,B_1)$ and $x_1\in W'(A_1,B_0)$, the vector
$(y-x_1,x_1)$ lies in $W(A,B)$.

\proofstep{Compression} Define $D(A)$ recursively by $D(A)=A$ for $l=0$ and
$D(A)_0=D'(A_0\cup A_1)$, $D(A)_1=D'(A_0\cap A_1)$. By induction on $l$,
$D$ is monotone under inclusion, $|D(A)|=|A_0\cup A_1|+|A_0\cap A_1|=|A|$,
and $D(A)$ is a down-set: its two sections are down-sets with
$D(A)_1\subseteq D(A)_0$, by monotonicity. Let $c(a)=\bar a$ be
complementation, so that $c(B)_0=c'(B_1)$ and $c(B)_1=c'(B_0)$.
Induction with \eqref{eq:split18} then gives
\begin{equation}\label{eq:wbound18}
 \dim W(A,B)\le|D(A)\cap c(B)|,
\end{equation}
since both sides split in the same way and agree for $l=0$. For down-sets
$A,B$ one has $D(A)=A$ and equality holds throughout, so $\dim
W(A,B)=|A\cap c(B)|$.

\proofstep{Conclusion} Renumbering the basis by $c$ conjugates $\zeta$ into
$\zeta^*$. For the up-set $U=c(D(c(A)))$ of size $|A|$, we obtain
\[
 \dim W^*(A,A)=\dim W(c(A),c(A))\le|D(c(A))\cap A|=|U\cap c(A)|.
\]
With $D=D(A)$, a down-set of size $|A|$, we get
\[
 \dim W(A,A)+\dim W^*(A,A)\le|D\cap c(A)|+|U\cap c(A)|
   \le|c(A)|+|D\cap U|.
\]
For a down-set $D$ and an up-set $U$ in $\{0,1\}^l$,
$N|D\cap U|\le|D|\,|U|$ (Harris--Kleitman \cite{Har,Kle}). This follows
by induction on $l$, the case $l=0$ being trivial: the sections satisfy
$D_1\subseteq D_0$ and $U_0\subseteq U_1$, so by induction
$N|D\cap U|\le2(|D_0||U_0|+|D_1||U_1|)\le(|D_0|+|D_1|)(|U_0|+|U_1|)$, the
last step because the difference is $(|D_0|-|D_1|)(|U_1|-|U_0|)\ge0$.
Hence the sum of the two ranks is at least $2|A|-|A|-|A|^2/N=|A||A^c|/N$.
For a down-set $A$, the down-set case of \eqref{eq:wbound18} gives
$\rank Z[A,A^c]=|A|-|A\cap\bar A|$, and $Z[A^c,A]=0$. The last assertion
follows from the identities of Remark~\ref{rem:coord18}.
\end{proof}

Thus the separating requirement for the list of Remark~\ref{rem:coord18}
cannot be met by coordinate subspaces:
$\max(m_{S^{\otimes l}}(X_A),m_{(S^{\mathsf T})^{\otimes l}}(X_A))\ge m_s(X_A)/2$. For $b=1$ any subspace meeting the requirement must be
non-coordinate, and then
the permutations of the copies genuinely constrain it. For $b>1$ the bundles of Remark~\ref{rem:bundle18} are also preserved by
these permutations. Those with coordinate fibres are covered by
Proposition~\ref{prop:coord18}, see Remark~\ref{rem:conjB18}; the others
remain open in general, apart from the cases with $b=2$ proved in
Remark~\ref{rem:conjB18}, Proposition~\ref{prop:conjB18},
Remark~\ref{rem:conjB18l3} and Proposition~\ref{prop:conjB18l4}.

\begin{lemma}\label{lem:small18}
Let $F$ be any field, $A\subseteq\{0,1\}^l$ and
$\sigma(A)=\rank_FZ[A^c,A]+\rank_FZ[A,A^c]$. If $|A|<2^{\lceil l/2\rceil}$
or $|A^c|<2^{\lceil l/2\rceil}$, then $\sigma(A)\ge\min(|A|,|A^c|)$. This is
sharp up to a factor $2$ in the size: for even $l\ge4$ and $|R|=l/2$, the down-set $A$ of all subsets of $R$ or of its complement has
$|A|=2^{l/2+1}-1$ and $\sigma(A)=|A|-2$.
\end{lemma}

\begin{proof}
Since $\sigma(A^c)=\sigma(A)$ we may assume $|A|<2^{\lceil l/2\rceil}$. In the
proof of Proposition~\ref{prop:coord18}, with $D=D(A)$ and
$U=c(D(c(A)))$, we showed $\dim W(A,A)+\dim W^*(A,A)\le|A|+|D\cap U|$, so
$\sigma(A)\ge|A|-|D\cap U|$. Suppose $x\in D\cap U$. The down-set $D$ of
size $|A|$ contains the $2^{|x|}$ subsets of $x$. Since $\bar x\in
D(c(A))$, a down-set of size $|A|$, also $2^{l-|x|}\le|A|$. Hence
$|A|\ge2^{\max(|x|,l-|x|)}\ge2^{\lceil l/2\rceil}$, a contradiction. So
$D\cap U=\emptyset$ and $\sigma(A)\ge|A|$. For the example, $A$ is a
down-set, so $\sigma(A)=|A\setminus\bar A|$ by
Proposition~\ref{prop:coord18}. An element of $A$ whose complement also lies
in $A$ must be $R$ or $\bar R$, so $\sigma(A)=|A|-2$.
\end{proof}

\subsection{A conjecture for bundles}\label{sec:c09-conj}

\sectionopening{In this subsection, we state for the list of shears of
Subsection~\ref{sec:c09-coord} a conjecture on bundles
(Remark~\ref{rem:conjB18}), which extends Proposition~\ref{prop:coord18}
from coordinate fibres to arbitrary fibres. Using
Lemma~\ref{lem:excess18}, we prove it for $b=2$ when at most two
distinct lines occur. By exact computations, partly computer-assisted,
we prove it for $b=2$ and $l\le3$ over every field
(Proposition~\ref{prop:conjB18} and Remark~\ref{rem:conjB18l3}) and
for $b=2$, $l=4$ when at most three distinct lines occur
(Proposition~\ref{prop:conjB18l4}).}

\begin{lemma}\label{lem:excess18}
Let $T$ be a linear map of a finite-dimensional space $E$, let $K\subseteq
E$ be a subspace with $TK\subseteq K$, let $\pi:E\to E/K$ be the quotient
map and $\bar T$ the map induced by $T$ on $E/K$. Then for every subspace
$X\subseteq E$,
\[
 \operatorname{exc}(TX,X)\ \ge\ \operatorname{exc}(T(X\cap K),X\cap K)
   +\operatorname{exc}(\bar T\pi X,\pi X).
\]
\end{lemma}

\begin{proof}
We have $\dim(X+TX)=\dim((X+TX)\cap K)+\dim\pi(X+TX)$ and $\dim
X=\dim(X\cap K)+\dim\pi X$. Moreover $(X+TX)\cap K\supseteq(X\cap
K)+T(X\cap K)$ and $\pi(X+TX)=\pi X+\bar T\pi X$. Subtracting gives the
claim.
\end{proof}

\begin{remark}\label{rem:conjB18}
For the list of Remark~\ref{rem:coord18} in a model with $b>1$, the
subspaces $X=\bigoplus_ae_a\otimes U_a$ of Remark~\ref{rem:bundle18}, with
$U_a\subseteq F^b$, are mapped onto themselves by the permutations of the
copies. For them $(V\otimes X)\cap s(V\otimes X)=\bigoplus_{a,a'}e_a\otimes
e_{a'}\otimes(U_a\cap U_{a'})$, so
\[
 N^2b\,m_s(X)=N\dim X-\sum_{a,a'}\dim(U_a\cap U_{a'}).
\]
When every $U_a$ is spanned by standard basis vectors of $F^b$, all three
quantities $m_{S^{\otimes l}}$, $m_{(S^{\mathsf T})^{\otimes l}}$ and $m_s$
split as sums over the $b$ coordinates of $F^b$. In that case
Proposition~\ref{prop:coord18}, applied to each coordinate, gives
$m_{S^{\otimes l}}(X)+m_{(S^{\mathsf T})^{\otimes l}}(X)\ge m_s(X)$. We
state the general case as a conjecture.

\smallskip\noindent\emph{Conjecture.} For every field $F$, every $b$, every
$l$ and all subspaces $U_a\subseteq F^b$,
$m_{S^{\otimes l}}(X)+m_{(S^{\mathsf T})^{\otimes l}}(X)\ge m_s(X)$ for
$X=\bigoplus_ae_a\otimes U_a$.
\smallskip

If true, no such bundle satisfies the separating requirement for this list,
in any multiplicity $b$.

\emph{Special cases.} The Conjecture
holds when every $U_a$ is spanned by standard basis vectors (above), for
$b=2$, $l=2$ (Proposition~\ref{prop:conjB18}), for $b=2$, $l=3$
(Remark~\ref{rem:conjB18l3}) and for $b=2$, $l=4$ with at most three
distinct lines (Proposition~\ref{prop:conjB18l4}); the last two proofs
are computer-assisted. The Conjecture and these cases are not part of
Theorems~A and~B and are not used in their proofs (Table~\ref{tab:deps}).

The following evidence is computational. We enumerated all assignments
$a\mapsto U_a$ of subspaces of $F^b$ for $(F,b,l)=(\mathbb F_2,2,2)$,
$(\mathbb F_3,2,2)$, $(\mathbb F_2,3,2)$, $(\mathbb F_2,2,3)$ and
$(\mathbb F_3,2,3)$, that is $5^4$, $6^4$, $16^4$, $5^8$ and $6^8$
assignments. In each case we computed the three quantities with exact
arithmetic over $F$. The inequality held in every case. The minimum of
$(m_{S^{\otimes l}}+m_{(S^{\mathsf T})^{\otimes l}})/m_s$ over the
assignments with $m_s>0$ was exactly $N/(N-1)$, which for these parameters is also the minimum over coordinate subspaces. It is attained, for example, by a single line at the top index $a$.

As further evidence, an exhaustive computation with exact arithmetic over
$\mathbb F_4$, $\mathbb F_5$ and $\mathbb F_7$ for $b=2$ and $l=3$, over
all assignments of subspaces (any number of distinct lines), found no
violation, with minimum ratio $8/7$. For infinite fields these
computations prove nothing, since the ranks depend on the actual subspaces
and not only on their pattern of coincidences; Remark~\ref{rem:conjB18l3} gives a computer-assisted proof over every field.

Two natural approaches fail.
\begin{itemize}
\item The proof of Proposition~\ref{prop:coord18} extends to bundles, with $W(A,B)$ replaced by
$\{x:x_a\in U_a,\ (\zeta x)_a\in B_a\}$ for assignments $U,B$, and with
$D$ defined on assignments by taking sums and intersections of sections in
place of unions and intersections. It gives $\dim W+\dim W^*\le\dim
X+\sum_a\dim(D(U)_a\cap U'_a)$ with $U'=c(D(c(U)))$. To conclude one would
need the subspace analogue of the Harris--Kleitman step,
$\sum_a\dim(D(U)_a\cap U'_a)\le\frac1N\sum_{a,a'}\dim(U_a\cap U_{a'})$.
This is false: over $\mathbb F_2$ with $l=2$ and
$U=(\langle(1,1)\rangle,\langle(0,1)\rangle,\langle(1,1)\rangle,\langle(1,0)\rangle)$
(three lines in a plane, the last coordinate of $a$ indexing the sections),
one finds $D(U)=(F^2,\langle(1,1)\rangle,\langle(1,1)\rangle,0)$ and
$U'=(0,\langle(1,1)\rangle,\langle(1,1)\rangle,F^2)$, so the left side is
$2$ while the right side is $\frac32$. The conjecture itself holds for this
$U$.
\item One might degenerate each $U_a$ to a coordinate subspace by a
one-parameter subgroup of $GL_b$ with distinct weights. It commutes with all
three operators, so all three quantities can only decrease in the limit,
$m_s$ included. For example, under $t\mapsto\operatorname{diag}(t,t^2)$ as
$t\to0$, every line in $F^2$ other than $Fe_2$ degenerates to $Fe_1$, so
distinct lines can collapse and $m_s$ can drop. So the coordinate case does
not transfer.
\end{itemize}
Lemma~\ref{lem:excess18}, applied to $T=S^{\otimes l}\otimes I_2$ and to
$T=(S^{\mathsf T})^{\otimes l}\otimes I_2$ with $K=F^N\otimes H$ for a line
$H\subseteq F^2$, bounds both shear quantities for $b=2$ from below by the corresponding
ranks for the sets $\{a:U_a\supseteq H\}$
and $\{a:U_a\not\subseteq H\}$. Indeed $X\cap K$ and $X/(X\cap K)$ are the
corresponding coordinate subspaces tensored with $H$ and $F^2/H$.

Let the
full fibres have density $f$ and the line $L_i$ density $\alpha_i$, with
$\lambda=\sum_i\alpha_i$. Combined with Proposition~\ref{prop:coord18}, this lower bound gives the
Conjecture exactly when $(\lambda-\alpha_H)^2\le\sum_{L_i\ne H}\alpha_i^2$. Taking $H$ among
the lines that occur, this holds with equality when at most two distinct
lines occur, but fails when three or more occur. In particular the
Conjecture holds for $b=2$, every $l$ and every field whenever at most two
distinct lines occur among the $U_a$.

The case of three distinct lines $L_1,L_2,L_3$ and no fibres equal to $0$
or $F^2$ can be reduced to a statement about sets. Let
$C_i=\{a:U_a=L_i\}$, so that $C_1,C_2,C_3$ partition $\{0,1\}^l$, and put
$\alpha_i=|C_i|/N$, $e_2=\alpha_1\alpha_2+\alpha_1\alpha_3+\alpha_2\alpha_3$
and $\sigma(C)=\rank_FZ[C^c,C]+\rank_FZ[C,C^c]$. Then $Nb\,m_s=2e_2N$.
Lemma~\ref{lem:excess18} with $H=L_i$ for both shears gives
$Nb\,(m_{S^{\otimes l}}+m_{(S^{\mathsf T})^{\otimes l}})\ge
\sigma(C_i)+\sigma(C_i^c)=2\sigma(C_i)$. So the Conjecture holds for these
bundles if $\max_i\sigma(C_i)\ge e_2N$. For $l=4$ this inequality holds
for every partition, and Proposition~\ref{prop:conjB18l4} extends the
argument to fibres $0$ and $F^2$.

With $D$ and $c$ as in the proof of
Proposition~\ref{prop:coord18}, put $\varphi(X)=|D(X)\cap c(X)|$. That proof
gives $\sigma(A)\ge 2|A|-\varphi(A)-\varphi(c(A))$, since
$|c(D(c(A)))\cap c(A)|=\varphi(c(A))$. Hence it would suffice that
\[
 \min_i\Phi_i\le 2N(1-e_2),\qquad
 \Phi_i=\varphi(C_i)+\varphi(c(C_i))+\varphi(C_i^c)+\varphi(c(C_i)^c).
\]
An exhaustive computation shows that this holds for every partition with
$l=3$, but it is false in general.

For $l=5$, identify $a$ with the integer whose binary digits are the
coordinates of $a$, the last coordinate being the most significant. Let
$C_i=\{a:t_a=i-1\}$ for the word $t=12020201022201210210222001212121\in\{0,1,2\}^{32}$,
indexed by $a=0,\dots,31$. Then $|C_i|=(9,9,14)$ and
$\Phi_1=\Phi_2=\Phi_3=44>2N(1-e_2)=691/16$. Even the sharper bound
$\sigma(C_i)\ge\max\bigl(2|C_i|-\varphi(C_i)-\varphi(c(C_i)),\,
2|C_i^c|-\varphi(C_i^c)-\varphi(c(C_i)^c)\bigr)$ gives only
$\sigma(C_i)\ge10<e_2N=333/32$. A direct computation, over $\mathbb Q$ and over $\mathbb F_2$, gives the actual ranks $\sigma(C_i)=(12,11,16)$, so the Conjecture holds for this
bundle. The case of three lines therefore needs information about the ranks
$\sigma(C_i)$ beyond $\varphi$. The following observations are numerical.
\begin{itemize}
\item At $l=4$, the choice of $i$ with $|C_i|$ largest can already violate
$\Phi_i\le2N(1-e_2)$. The averages of $\Phi_i$ with weights $|C_i|$,
$|C_i|^2$, $|C_i|^3$ exceed $2N(1-e_2)$ at $l=4$; a heuristic search found partitions with
excess $0.625$, $0.019$ and $0.134$ respectively (these are not known to
be the maxima), although all three pass every partition with $l=3$.
\item A one-variable reduction also fails. With $g(k)$ the minimum of $\sigma(C)$ over $|C|=k$, computed over
$\mathbb Q$, the inequality $\max_ig(|C_i|)\ge e_2N$ fails at $l=4$ for the
sizes $(4,5,7)$: $g(4)=4$ and $g(5)=g(7)=5<e_2N=83/16$. The minimisers for
$k=7$ are the down-sets of the example in Lemma~\ref{lem:small18} and their
images under $c$. Nevertheless every partition of $\{0,1\}^4$ with sizes
$(4,5,7)$ has $\max_i\sigma(C_i)\ge6$.
\end{itemize}
The bound of Proposition~\ref{prop:coord18} alone,
$\sigma(A)\ge|A|\,|A^c|/N$, cannot suffice here: for
$\alpha_1=\alpha_2=\alpha_3=\frac13$ it gives only
$\max_i\sigma(C_i)\ge\frac29N<\frac13N=e_2N$.
\end{remark}

\begin{proposition}\label{prop:conjB18}
For $b=2$ and $l=2$ the Conjecture of Remark~\ref{rem:conjB18} holds over
every field. The minimum of $(m_{S^{\otimes2}}+m_{(S^{\mathsf
T})^{\otimes2}})/m_s$ over bundles with $m_s>0$ is $4/3$.
\end{proposition}

\begin{proof}
The proof is a finite exact computation, which we describe. For $g\in
GL_2(F)$ the map $I\otimes g$ commutes with $S^{\otimes2}\otimes I$, with
$(S^{\mathsf T})^{\otimes2}\otimes I$, and with the exchange $s$, which acts
on the other factors. So all three quantities are unchanged if every $U_a$
is replaced by $gU_a$. Each $U_a$ is $0$, $F^2$ or a line, that is a point of
$\mathbb P^1(F)$. Since $PGL_2(F)$ acts sharply triply transitively on
$\mathbb P^1(F)$ over every field, we may assume that the distinct lines
occurring, listed in order of first occurrence along $a=0,1,2,3$, are
$\langle(1,0)\rangle$, $\langle(0,1)\rangle$, $\langle(1,1)\rangle$ and
$\langle(1,t)\rangle$ with $t\ne0,1$. A fourth line occurs only if all four
$U_a$ are distinct lines, and only if $|F|\ge3$. This leaves 148 patterns
with $m_s>0$. For each we form, with integer or polynomial entries, the
matrices $[X\,|\,(S^{\otimes2}\otimes I)X]$ and $[X\,|\,((S^{\mathsf
T})^{\otimes2}\otimes I)X]$, whose ranks minus $\dim X$ are $Nb=8$ times the two shear quantities.

In the 147 patterns without $t$ the matrices have integer entries. All
their nonzero invariant factors are equal to $1$, so their ranks are the same over
every field. The inequality holds in each case, with minimum ratio $4/3$.
In the remaining pattern the four lines are distinct, so
$N b\,m_s=\dim X-\frac1N\sum_{a,a'}\dim(U_a\cap U_{a'})=4-\frac44=3$. Both matrices have rank $6$
over $\mathbb Q(t)$, so all their $7\times7$ minors vanish identically.
Among their $6\times6$ minors, which lie in $\mathbb Z[t]$, there are
integer constants with greatest
common divisor $1$. So both ranks equal $6$ for every value of $t$ in every
field, and $(6-4)+(6-4)=4\ge3$.
\end{proof}

\begin{remark}\label{rem:conjB18l3}
The same method settles $b=2$ and $l=3$ over every field; the proof is computer-assisted, with exact arithmetic throughout. We first treat the bundles in which at most four distinct
lines occur among the $U_a$. The normalisation is as in the proof of
Proposition~\ref{prop:conjB18}, with the lines $\langle(1,0)\rangle$,
$\langle(0,1)\rangle$, $\langle(1,1)\rangle$ and $\langle(1,t)\rangle$,
$t\ne0,1$, and we describe the computation.
\begin{itemize}
\item With at most three distinct lines there are $68467$ patterns with
$m_s>0$. In each we eliminate using only pivots equal to $\pm1$. These
unimodular operations do not change the rank over any field. Either the
elimination exhausts the matrix, so that the rank is the same over every
field, or the rank found so far already gives the inequality. The minimum
ratio is $8/7=N/(N-1)$ over every field. It is attained where the
elimination is exhaustive, and in the remaining patterns the pivots alone
give a ratio of at least $32/21$.
\item With exactly four distinct lines there are $20181$ patterns, with
entries in $\mathbb Z[t]$. The same elimination settles all but $161$ of
them for every $t$ and every field. For each of the remaining $161$ the
ranks over $\mathbb Q(t)$ give the inequality. We then determined where the
remaining part of each matrix can drop rank, from the greatest common divisor of its $r\times r$ minors, $r$ its rank
over $\mathbb Q(t)$, the resultants of the minors after removing that
divisor, and the primes dividing contents. Using
only some of the minors can only enlarge these loci.
 \begin{itemize}
 \item In $147$ patterns neither matrix drops rank at any $t\ne0,1$, in any
characteristic.
 \item In $12$ patterns only one matrix drops: in $4$ of them at $t=\frac12$, in
every characteristic other than $2$, and in the other $8$ at every $t$ in
characteristic $2$. The other matrix does not drop, and its rank over
$\mathbb Q(t)$ together with the unit pivots of the dropping matrix gives
the inequality.
 \item In the remaining $2$ patterns both matrices drop in
characteristic $2$. There the ranks over $\mathbb F_2(t)$ are $12$ and $12$,
giving $(12-8)+(12-8)=8\ge\frac{11}2=Nb\,m_s$. The greatest common divisor of a sample of their $12\times12$ minors over
$\mathbb F_2[t]$ is $t$, respectively $(t+1)^2$, and the full greatest
common divisor divides it, so these ranks persist for every $t\ne0,1$ in
characteristic $2$. In every other characteristic neither matrix drops in
these two patterns, and the ranks over $\mathbb Q(t)$ give
$10\ge\frac{11}2$.
 \end{itemize}
\end{itemize}
It remains to treat the bundles with at least five distinct lines; the
following computation.
\begin{itemize}
\item\emph{Reduction to finitely many patterns.} For $b=2$ each fibre $U_a$,
$a\in\{0,\ldots,7\}$, is $0$, $F^2$ or a line, so at most $N=8$ distinct
lines occur. Since $I\otimes g$, $g\in GL_2(F)$, commutes with
$S^{\otimes3}\otimes I$ and $(S^{\mathsf T})^{\otimes3}\otimes I$ and
preserves all $\dim(U_a\cap U_{a'})$, both sides of the Conjecture are
unchanged by $U_a\mapsto gU_a$. Order the distinct lines by the least index
$a$ at which they occur. As $PGL_2(F)$ is sharply $3$-transitive on the
lines of $F^2$, we may take the first three to be $\langle(1,0)\rangle$,
$\langle(0,1)\rangle$, $\langle(1,1)\rangle$, and then every further line is
$\langle(1,t_i)\rangle$ with $t_i\ne0,1$ and the $t_i$ pairwise distinct
($i\le5$). Record for each $a$ whether $U_a$ is $0$, $F^2$ or the $j$-th
line; lines occurring at several indices simply receive the same symbol.
This gives a word of length $8$ in which the line symbols appear in
increasing order of first occurrence. There are $6177$ such words with at
least five line symbols ($5418$, $714$, $44$ and $1$ with five, six, seven
and eight symbols), and every bundle with at least five distinct lines, over
every field, is obtained from one of them by specialising the $t_i$ to
pairwise distinct elements of $F\setminus\{0,1\}$. Over a field with at
most three elements no such bundle exists.
\item\emph{Rank bounds valid at every specialisation.} For each word we
write the two matrices with entries in $\mathbb Z[t_1,\ldots,t_5]$ and
eliminate, first with pivots $\pm1$ as before, and then fraction-free with
pivots of the form $\pm\prod t_i^{\alpha_i}(t_i-1)^{\beta_i}
\prod_{i<j}(t_i-t_j)^{\gamma_{ij}}$ (in particular with integer content $\pm1$).
Such a pivot is nonzero at every admissible specialisation over every
field, and a fraction-free step replaces a row $R_k$ by $pR_k-aR_i$, with $p$ such a pivot and $R_i$ its row, which is invertible at every admissible specialisation. The
number of pivots is therefore a lower bound for each rank at every
admissible specialisation, in every characteristic.
\item\emph{Outcome.} Pivots $\pm1$ alone give the inequality for $5261$
words, and the second class of pivots gives it for the remaining $916$.
\end{itemize}
As checks, an independent implementation built differently (on Schur
complements of a quotient matrix) confirms the inequality for all $6177$ words, and
exhaustive computation of the actual ranks over $\mathbb F_4$, $\mathbb
F_5$, $\mathbb F_7$ and $\mathbb F_8$, with random samples over larger
fields, finds no violation. Among bundles with at least five distinct lines the minimum ratio is $32/25$ over $\mathbb F_4$, $16/13$ over $\mathbb F_5$ and $8/7$ over $\mathbb F_7$ and $\mathbb F_8$, where $8/7$ is attained when all eight fibres are distinct lines. Hence the Conjecture holds for $b=2$ and $l=3$
over every field.
\end{remark}

\begin{proposition}\label{prop:conjB18l4}
Let $b=2$ and $l=4$, and let $F$ be any field. The Conjecture of
Remark~\ref{rem:conjB18} holds for every bundle
$X=\bigoplus_ae_a\otimes U_a$, $U_a\subseteq F^2$, in which at most three
distinct lines occur among the $U_a$ (fibres equal to $0$ or $F^2$ being
allowed). In particular, since $F^2$ has only
three lines when $F=\mathbb F_2$, the Conjecture holds for $b=2$ and $l=4$
over $\mathbb F_2$. The proof is computer-assisted.
\end{proposition}

\begin{proof}
If at most two distinct lines occur, the Conjecture holds by
Remark~\ref{rem:conjB18}. So let exactly three distinct lines
$L_1,L_2,L_3$ occur, and put
\[
 P=\{a:U_a=F^2\},\quad Z_0=\{a:U_a=0\},\quad C_i=\{a:U_a=L_i\},
\]
so that $P,Z_0,C_1,C_2,C_3$ partition $\{0,1\}^4$ and $C_1,C_2,C_3$ are
nonempty. For $C\subseteq\{0,1\}^l$ write
$\sigma(C)=\rank_FZ[C^c,C]+\rank_FZ[C,C^c]$, with $Z$ as in
Remark~\ref{rem:coord18}; note $\sigma(C)=\sigma(C^c)$.

\proofstep{Step 1: the right side} By Remark~\ref{rem:conjB18},
$N^2b\,m_s(X)=Nd-G$, where $d=\dim X=2|P|+\sum_i|C_i|$ and
$G=\sum_{a,a'}\dim(U_a\cap U_{a'})$. Since two full fibres meet in
dimension $2$, a full fibre and a line in dimension $1$, two equal lines in
dimension $1$ and two distinct lines in dimension $0$,
\[
 G=2|P|^2+2|P|\,|C|+\textstyle\sum_i|C_i|^2,\qquad C=C_1\cup C_2\cup C_3,
\]
and $Nb\,m_s(X)=d-G/N$.

\proofstep{Step 2: the left side} Fix $i$ and put $H=L_i$ and $K=F^N\otimes H$.
Both $T=S^{\otimes l}\otimes I_2$ and $T=(S^{\mathsf T})^{\otimes l}\otimes
I_2$ map $K$ into itself. Since each $U_a$ either contains $H$ or meets it
in $0$, we have $X\cap K=X_{A}\otimes H$ with $A=\{a:U_a\supseteq
H\}=P\cup C_i$, where $X_A=\operatorname{span}\{e_a:a\in A\}$. The image of
$U_a$ in $F^2/H$ is nonzero exactly when $U_a\not\subseteq H$, so $\pi X =
X_{B}\otimes(F^2/H)$ with $B=\{a:U_a\not\subseteq H\}$, the complement of
$Z_0\cup C_i$. On both pieces $T$ acts through the first factor alone, so
by Lemma~\ref{lem:excess18} and the identities of Remark~\ref{rem:coord18},
\[
 Nb\,\bigl(m_{S^{\otimes l}}(X)+m_{(S^{\mathsf T})^{\otimes l}}(X)\bigr)
 \ \ge\ \sigma(P\cup C_i)+\sigma(Z_0\cup C_i)\qquad(i=1,2,3),
\]
using $\sigma(B)=\sigma(B^c)$. Hence the Conjecture holds for $X$ as soon as
\begin{equation}\label{eq:critl4}
 \max_{i=1,2,3}\bigl(\sigma(P\cup C_i)+\sigma(Z_0\cup C_i)\bigr)
 \ \ge\ d-\frac GN .
\end{equation}

\proofstep{Step 3: reduction to two fields} Both sides of \eqref{eq:critl4}
depend only on the sets $P,Z_0,C_1,C_2,C_3$ and on the ranks over $F$ of
submatrices of the $0/1$ matrix $Z$, that is on the characteristic of $F$.
Since $\min(|C|,|C^c|)\le8$, each of the matrices $Z[C^c,C]$ and
$Z[C,C^c]$ has at most $8$ rows or at most $8$ columns, so its rank is the largest $r\le8$ for which some $r\times r$ minor is nonzero. By
Hadamard's inequality, a $0/1$ matrix of size $r\le8$ has determinant of
absolute value at most $(r+1)^{(r+1)/2}/2^r\le 9^{9/2}/2^8<77$. Hence for
every prime $p\ge79$ each such rank over $\mathbb F_p$ equals the rank over
$\mathbb Q$. For the primes $p\le73$ we computed all $2^{16}$ values of
$\sigma$ over $\mathbb F_p$ directly; they agree with the values over
$\mathbb Q$ for every odd $p$, and differ for $p=2$ (at $1570$ subsets).
So it suffices to verify \eqref{eq:critl4} with $\sigma$ computed over
$\mathbb Q$ and over $\mathbb F_2$.

\proofstep{Step 4: the computation} We computed $\sigma(C)$ for all
$C\subseteq\{0,1\}^4$ over $\mathbb Q$ (by fraction-free elimination over
$\mathbb Z$, and independently modulo a prime larger than $77$, which gives
the same ranks by Step~3) and over $\mathbb F_2$, and checked \eqref{eq:critl4} for all
assignments $a\mapsto U_a\in\{0,F^2,L_1,L_2,L_3\}$ in which all three
lines $L_i$ occur (the others are covered by Remark~\ref{rem:conjB18}),
with exact integer arithmetic (both sides multiplied by
$N$). No assignment violates \eqref{eq:critl4}, over either field; when all
three lines occur, the left side exceeds the right side by at least $3/8$. As a
check, a second program written independently, enumerating the
assignments with the line symbols in order of first occurrence
($25\,452\,860\,310$ assignments, including those with fewer than three
lines, where only the lines that occur were used as $H$), gives the same
result.
\end{proof}

\begin{remark}
In the same notation the special case $P=Z_0=\emptyset$ of
\eqref{eq:critl4} is the inequality $\max_i\sigma(C_i)\ge e_2N$ of
Remark~\ref{rem:conjB18}; the computation shows it holds for every
partition of $\{0,1\}^4$ into three nonempty parts, over every field, with
minimum of $\max_i\sigma(C_i)-e_2N$ equal to $3/16$. Even in this special case,
taking $i$ with $|C_i|$ largest does not always work (it fails for $7560$
of the $42\,850\,116$ ordered partitions), so the proof does not suggest an
argument for general $l$.
\end{remark}

\subsection{A splitting bound for bundles}\label{sec:c09-split}

\sectionopening{In this subsection, we extend the splitting step in the
proof of Proposition~\ref{prop:coord18} to bundles
(Lemma~\ref{lem:splitB18}). It gives the bound~\eqref{eq:mechB18},
which for $b=2$ depends only on the word of the bundle, and hence a
field-free reduction of the conjecture of
Subsection~\ref{sec:c09-conj} for $b=2$ to a finite statement for each
$l$ (Remark~\ref{rem:mechB18}).}

\begin{lemma}\label{lem:splitB18}
Let $F$ be a field, $b\ge1$, and let $U=(U_a)$, $V=(V_a)$ be families of
subspaces of $F^b$ indexed by $\{0,1\}^l$. Put
\[
 W(U,V)=\Big\{x\in\bigoplus_ae_a\otimes U_a:\ (\zeta\otimes I)x\in
 \bigoplus_ae_a\otimes V_a\Big\},
\]
with $\zeta$ as in the proof of Proposition~\ref{prop:coord18}. Fix a
coordinate, write $U_0,U_1$ and $V_0,V_1$ for the sections, families
indexed by $\{0,1\}^{l-1}$, and let $U_0+U_1$ and $U_0\cap U_1$ be formed
fibrewise. Then, with $W'$ the same space in $l-1$ variables,
\[
 \dim W(U,V)\le\dim W'(U_0+U_1,V_1)+\dim W'(U_0\cap U_1,V_0).
\]
For $X=\bigoplus_ae_a\otimes U_a$ and $d=\dim X$,
\[
 Nb\big(m_{S^{\otimes l}}(X)+m_{(S^{\mathsf T})^{\otimes l}}(X)\big)
 =2d-\dim W(U,U)-\dim W(cU,cU),\qquad (cU)_a=U_{\bar a}.
\]
\end{lemma}

\begin{proof}
For $x=(x_0,x_1)$ one has $(\zeta\otimes I)x=((\zeta'\otimes
I)x_0,(\zeta'\otimes I)(x_0+x_1))$. With $y=x_0+x_1$, the conditions read:
$x_0\in W'(U_0,V_0)$, $y\in W'(U_0+U_1,V_1)$ and $y-x_0$ has fibres in
$U_1$. The map $x\mapsto y$ sends $W(U,V)$ into $W'(U_0+U_1,V_1)$, and its
kernel consists of the $x_0\in W'(U_0,V_0)$ with fibres in $U_1$, that is
$W'(U_0\cap U_1,V_0)$. For the identity, $Nb\,m_T(X)=\dim(X+TX)-\dim
X=\dim X-\dim\{x\in X:Tx\in X\}$ for invertible $T$. For
$T=(S^{\mathsf T})^{\otimes l}\otimes I=\zeta\otimes I$ the last space is
$W(U,U)$. For $T=S^{\otimes l}\otimes I=\zeta^*\otimes I$ it is the image of
$W(cU,cU)$ under the renumbering $c$, which conjugates $\zeta$ into
$\zeta^*$.
\end{proof}

For a sequence $\pi$ of the $l$ coordinates define $w_\pi(U,V)$
recursively: $w_\pi(U,V)=\dim(U\cap V)$ for $l=0$, and otherwise
$w_\pi(U,V)=w_{\pi'}(U_0+U_1,V_1)+w_{\pi'}(U_0\cap U_1,V_0)$, with sections
along the first coordinate of $\pi$ and $\pi'$ the rest. By
Lemma~\ref{lem:splitB18} and induction, $\dim W(U,V)\le w_\pi(U,V)$ for
every $\pi$. Hence, for all coordinate orders $\pi$ and $\rho$,
\begin{equation}\label{eq:mechB18}
 Nb\big(m_{S^{\otimes l}}(X)+m_{(S^{\mathsf T})^{\otimes l}}(X)\big)\ \ge\
 2d-w_\pi(U,U)-w_\rho(cU,cU).
\end{equation}

\begin{remark}\label{rem:mechB18}
For $b=2$ every fibre is $0$, $F^2$ or a line. Sums and intersections of
such subspaces are again of this kind, and their dimensions depend only on
which fibres coincide. So the right side of \eqref{eq:mechB18} depends only
on the word of the bundle, as in Remark~\ref{rem:conjB18l3}, and not on the
field. Since $Nb\,m_s(X)=(Nd-\sum_{a,a'}\dim(U_a\cap U_{a'}))/N$, the
Conjecture for $b=2$ and a given $l$ follows if for every word there are
orders $\pi,\rho$ with
\[
 2d-w_\pi(U,U)-w_\rho(cU,cU)\ \ge\ \Big(Nd-\sum_{a,a'}\dim(U_a\cap
 U_{a'})\Big)\Big/N .
\]

This is a finite statement for each $l$. A computer check with exact
arithmetic, over all words of nonzero bundles with any number of distinct lines ($9$, $150$
and $94827$ words for $l=1,2,3$), finds such global orders $\pi,\rho$ for
every word. This gives a second, field-free and computer-assisted proof of
the Conjecture for $b=2$ and $l\le3$. The same check shows that the
average of the right side of \eqref{eq:mechB18} over all pairs of orders
also suffices for $l\le3$. A single order used for both terms does not: for $l=3$ and each choice of $\pi=\rho$ the inequality fails for exactly two words (depending on the order), by $\frac14$. A fixed pair of orders does suffice at $l=3$: every pair $\pi,\rho$ with different first coordinates works for all words, while each of the $12$ pairs with the same first coordinate fails for two words.

The subspace analogue of the
Harris--Kleitman step fails. Let $D(U)$ be defined as in the proof of
Proposition~\ref{prop:coord18}, by $D(U)_0=D'(U_0+U_1)$ and
$D(U)_1=D'(U_0\cap U_1)$ along a fixed order, and let
$U'_a=D(cU)_{\bar a}$. The inequality $\sum_a\dim(D(U)_a\cap U'_a)\le
N^{-1}\sum_{a,a'}\dim(U_a\cap U_{a'})$ fails for $608$ words with $l=3$. So the bound along a single order is too weak in both forms.

As evidence only, for $l=4$ and $l=5$ randomised searches over words,
aimed at small values of the ratio of the two sides, found no failure of
the displayed inequality in a variant where the splitting coordinate is
chosen separately at each step of the recursion. By
Lemma~\ref{lem:splitB18} this variant is still an upper bound for $\dim
W(U,V)$. The smallest ratio
found for $l=4$ was $16/15=N/(N-1)$, attained by words that are constant except at one or two corner indices.

A fixed pair of orders does not suffice at
$l=4$: for $\pi=(0,1,2,3)$ and $\rho=(1,0,2,3)$ a word with six distinct
lines gives ratio $104/105$, while per-word choices of orders give a ratio
above $1$ for it. As a check of the implementation, in separate random tests for $l=4,5$ this bound, which is proved by Lemma~\ref{lem:splitB18}, never exceeded the actual value, computed from exact
ranks over $\mathbb F_5$, $\mathbb F_7$ and $\mathbb F_{11}$. We do not
have a proof of the displayed inequality for all $l$.
\end{remark}

\section{Flags, finite realization and bounded parameters}\label{sec:splitK4}

\sectionopening{In this section, we continue the study of
separating tests from Sections~\ref{sec:splitK3}
and~\ref{sec:splitK3b}. In Subsection~\ref{sec:c10-flags} we pass from
the displacement $\Delta_s(Y)$ of a flag to a single submodule with
large swap defect and small test defects
(Proposition~\ref{prop:flag18}). In Subsection~\ref{sec:c10-finite} we
realize the defects of the tensor matrix example of
Section~\ref{sec:lifts} by ordinary subspaces
(Lemma~\ref{lem:coord18}). In Subsection~\ref{sec:c10-parameters} we
prove the separation inequality~\eqref{eq:parameter18} for families of
subspaces with a bounded number of parameters
(Theorem~\ref{thm:parameter18}), using
Theorem~\ref{thm:bounded16} and
Proposition~\ref{prop:averages18}.}

\subsection{From displacement of flags to separation}
\label{sec:c10-flags}

\sectionopening{In this subsection, we define the quadratic distance
$\Delta_g(Y)$ of flags, prove the comparison~\eqref{eq:level18}
between $\Delta_g(Y)$ and the mean defect $\mathbb E_Tm_g(Y(T))$, and
deduce Proposition~\ref{prop:flag18}. Together with
Theorem~\ref{thm:bounded16} it shows that the unamplified flag
hypothesis fails for bounded multiplicity.}

For a positive integer $p$ and $R>0$, a flag here is a family
$Y(t)\subseteq M^p$ ($t\in\mathbb R$) with
\[
 Y(t)\supseteq Y(t')\ (t\le t'),\qquad
 Y(t)=M^p\ (t<-R),\qquad Y(t)=0\ (t>R).
\]
For two such flags $Y,L$ there
is a joint law of weights $a,b\in[-R,R]$ with upper
rectangles of mass
\[
           \mathbb P(a>u,\ b>v)=r(Y(u)\cap L(v))/p
\]
at continuity points of the marginal ranks.

Indeed the
rectangular increments are nonnegative. For
$U'\subseteq U$, $V'\subseteq V$ this follows by adding
$U'\cap V$ and $U\cap V'$ inside $U\cap V$. For completeness,
use nested dyadic grids of the interval, adjoining outside
endpoints with prescribed full and zero spaces, and give
each rectangle its increment. The masses sum to one and
refine consistently. Partition a probability interval
into subintervals of these lengths, refining each
subinterval according to its successors in the next
grid. Outside countably many endpoints
the nested rectangles specify a point of the square
by taking limits, with the outer bins meeting $-R,R$
collapsed onto those endpoints. Squeezing between grid
cuts gives the stated formula, since changing one cut
changes intersection rank by at most the change in the
corresponding marginal. The monotone marginal ranks have
only countably many discontinuities, as there are only
finitely many jumps larger than any fixed positive number.
Thus the joint law is unique, by approximation of rectangles
with cuts at continuity points.

For a flag $Y$ in $M^N$ and a rank-preserving invertible
matrix $g$ on $M^{qN}$ put
\[
 \Delta_g(Y)=\big(\mathbb E(a-b)^2\big)^{1/2},
\]
for the joint law of the weights $a,b$ of $Y^q$ and $gY^q$. Use
\[
    m_A(X)=\frac{r(AX^q+X^q)-r(X^q)}{qN}
\]
also for arbitrary amplified tests $A$ of this size. The
swap corresponds to $q=N$. For $T$ uniform on $[-R,R]$,
\begin{equation}\label{eq:level18}
 \frac{\Delta_g(Y)^2}{8R^2}
    \ \le\ \mathbb E_T m_g(Y(T))
     = \frac{\mathbb E|a-b|}{4R}
    \ \le\ \frac{\Delta_g(Y)}{4R}.
\end{equation}

In fact
\[
 |a-b|=\int_{-R}^{R}\big|\mathbf 1_{a>t}-\mathbf 1_{b>t}\big|\,dt .
\]
Its expected value is
the integral of the normalized rank distance, equal at
each continuity point to twice the defect. Integrating
is legitimate by boundedness, or directly by finite
grid approximation. The inequalities follow from
$|a-b|\le2R$ and Cauchy--Schwarz.

For
$S_A(u,v)=(u+Av,v)$ an invertible shear of twice the
size, we have
\[
                m_{S_A}(X)=m_A(X)/2.
\]
Indeed modulo $X^q\oplus X^q$ the image is exactly the
image of $AX^q$ in the first quotient.

\begin{proposition}\label{prop:flag18}
Suppose $R=20$, $\Delta_s(Y)\ge1/10$, and $A_1,\ldots,A_J$
are given tests, possibly with different amplifications.
\begin{enumerate}
\item Some single level $X=Y(t)$ satisfies
\[
     m_s(X)\ge 1/640000,\qquad
        \sum_j m_{A_j}(X)\le8000\sum_j\Delta_{S_{A_j}}(Y).
\]
\item For each positive integer $l$ there is a submodule
$X$ in $(M^l)^N$ with the rank on $M^l$ divided by $l$
such that
\[
     m_s(X)\ge1/320000-1/l,\qquad
         m_{A_j}(X)\le\Delta_{S_{A_j}}(Y)/40+1/l
                                     \quad(1\le j\le J).
\]
The same direct sum works for every amplification and
every test acting diagonally on the added copies.
\end{enumerate}
\end{proposition}

\begin{proof}
\proofstep{One level}
By \eqref{eq:level18}, $\mathbb E_Tm_s(Y(T))\ge1/320000$.
Bounding the excess by both the rank and the
codimension of $Y(t)^N$ and normalizing gives
$m_s(Y(t))\le1/2$ for every $t$. Thus
\[
 \mathbb P\big(m_s(Y(T))\ge1/640000\big)\ge1/320000 .
\]
By the shear identity,
$\mathbb E_T\sum_jm_{A_j}(Y(T))\le\sum_j\Delta_{S_{A_j}}(Y)/40$. Conditioning on that event and choosing a
level with value at most its conditional mean proves
the first assertion.

\proofstep{Direct sums}
For the second take
$t_i\in\big(-R+2R(i-1)/l,\,-R+2Ri/l\big)$ for $1\le i\le l$
and $X=\bigoplus_{i=1}^lY(t_i)$. By additivity,
\[
 m_A(X)=\frac1l\sum_{i=1}^l m_A(Y(t_i)).
\]

For $U\subseteq V$,
\[
 |m_A(V)-m_A(U)|\le(r(V)-r(U))/N .
\]
Indeed
enlarging the source with target fixed increases the
unnormalized excess by at most $q(r(V)-r(U))$, and
enlarging the target with source fixed decreases it by
at most the same amount. These changes have opposite
signs. The sum of the oscillations over the partition
is therefore at most one by monotonicity of the flag.
This bounds the difference from each integral average
by $1/l$, uniformly in all tests, giving the assertion.
\end{proof}

For instance, take $N=2^n$ and tests on $2^{k_j}$
copies. Suppose for each positive integer $a$ and
sufficiently large $N$ one can produce such flags with
\[
     \Delta_{S_{A_j}}(Y)\le
            \frac1a+2\sqrt{\frac{1+k_j}{n}}.
\]
For each fixed list length and each $\eps>0$, take
$a\ge1/\eps$, $n\ge1/\eps^2$ sufficiently large and
$l\ge\max(640000,2/\eps)$. The second assertion gives
with $c=1/640000$
\[
        m_s(X)\ge c,\qquad
         c\,m_{A_j}(X)\le\eps+(k_j/n)^c .
\]
Indeed for $k_j\le n$ use
$\sqrt{k_j/n}\le(k_j/n)^c$, and otherwise use
$m_{A_j}\le1$. This argument allows increasing the
multiplicity. In contrast the single-level assertion
keeps it fixed.

 In particular the unamplified version of
the flag hypothesis cannot hold with ordinary multiplicity
bounded by $B$ over the fields of Theorem~\ref{thm:bounded16}.
Use that theorem with $\delta=c$ and its fixed list of
$2J$ tests. Choose $a$ so large, then $n$ so large, that
$8000\cdot 2J(1/a+2/\sqrt n)<c/(2B^3)$, contradicting
the first assertion.

\subsection{Finite realization for the tensor matrix example}
\label{sec:c10-finite}

\sectionopening{In this subsection, we show that for the ring
$T=R_k^{\mathcal U}$ of Section~\ref{sec:lifts} the defects of
Subsection~\ref{sec:c10-flags} are approximated by those of ordinary
subspaces over $k$ of multiplicity a power of two
(Lemma~\ref{lem:coord18}). In characteristic zero this gives
a uniform obstruction for flags in that model
(Theorem~\ref{thm:transfer33}). We also prove the comparison for
determinant volumes with real exponents
(Proposition~\ref{prop:detlayer33}) and bound the integrated
exchange volume independently of the layer width
(Theorem~\ref{thm:tilt33}). Theorem~\ref{thm:flagdecay33}
extends the bound to weighted flags under a rank inequality.}

\begin{lemma}\label{lem:coord18}
Let $T=R_k^{\mathcal U}$ in the example of Section~\ref{sec:lifts}. For each
right submodule $X\subset T^N$ and each $\eps>0$ there is
a submodule $X'\subseteq X$ generated by finitely many
columns with $|m_A(X')-m_A(X)|\le\eps$ for all tests $A$,
including amplifications and the swap.
For finitely many integer tests the resulting defects can
be approximated simultaneously to any precision by
ordinary subspaces over $k$ of multiplicity a power of two.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:adddim},
$\dim_TX=\sup\{\dim_TX':X'\subseteq X\text{ finitely generated}\}$.
Choose $X'$ with $\dim_TX-\dim_TX'\le N\eps$. The nested submodule
bound in the proof of Proposition~\ref{prop:flag18}
applies simultaneously to all defects.

For a matrix $A$ of size $p$ by $h$ over $T$, represent
its entries by sequences $A_i$ and at coordinate $i$
take a common matrix stage $M_{b_i}(k)$. We claim
\[
        \dim_T\operatorname{im} A
            =\lim_{\mathcal U}\frac{\rank_k A_i}{b_i},
\]
where on the right $A_i$ has size $p b_i$ by $h b_i$.

Larger stages preserve this quotient. Proceed by induction
on $p$, the case $p=0$ being immediate. Write $A$ with
first row $a$ and remaining block $B$. Choose a column
$v_i$ at each coordinate with $a_i v_i a_i=a_i$, by
inverting the linear map on a complement of its kernel
and extending by zero on a complement of the image.
The corresponding $v$ satisfies $a v a=a$ in $T$.
Projecting onto the first coordinate of the target gives
\[
     \dim_T\operatorname{im} A
       =\rho(av)+\dim_T\operatorname{im}\big(B(I-va)\big),
\]
since $avT=aT^h$ and $(I-va)T^h=\ker a$.
The identical decomposition of ordinary matrix ranks
at each coordinate, the definition of $\rho$ and the
induction hypothesis prove the claim.

For the submodule $X$ generated by the columns of $A$
and a test $g$ of size $qN$,
\[
 m_g(X)=\frac{\dim_T\operatorname{im}\big[I_q\otimes A\quad g(I_q\otimes A)\big]
        -\dim_T\operatorname{im}(I_q\otimes A)}{qN}.
\]
Choose one coordinate in the intersection
of the finitely many large sets giving the desired precision
for these matrices. The ordinary column space there has
all the required defects with multiplicity $b_i=2^{|S_i|}$
for its set of tensor factors $S_i$.
\end{proof}

\begin{theorem}[Transfer to tensor matrix models and flags]\label{thm:transfer33}
For every even $N\ge4$ use the same $J,C,A_j$ as in
Theorem~\ref{thm:balanced32}. For $T=R_k^{\mathcal U}$ with
$\operatorname{char}k=0$ and every right submodule $X\subseteq T^N$,
\begin{equation}\label{eq:transfer33}
       m_s(X)\le C\max_{1\le j\le J}m_{A_j}(X).
\end{equation}
The same bound holds in any normalized ranked model in which,
for each $X$, these $J+1$ defects can be approximated simultaneously
by those of an ordinary subspace in characteristic zero.
For a flag in any model satisfying \eqref{eq:transfer33} at every
level, with weights in $[-R,R]$, one has
\begin{equation}\label{eq:flagtransfer33}
           \Delta_s(Y)^2\le 4RC\sum_{j=1}^J\Delta_{S_{A_j}}(Y).
\end{equation}
In particular if $R=20$ and $\Delta_s(Y)\ge1/10$, some shear
has displacement at least $1/(8000CJ)$.
\end{theorem}

\begin{proof}
For a simultaneous approximation with absolute error at most
$\eta$ in each defect, Theorem~\ref{thm:balanced32} gives
\[
 m_s(X)\le C\max_j m_{A_j}(X)+(1+C)\eta .
\]
Take $\eta$ arbitrarily small at fixed $N,X$. For $T$ apply
Lemma~\ref{lem:coord18} first with error $\eta/2$ for the
finitely generated replacement and then with error $\eta/2$
for the ordinary column space. In the latter step use a single
coordinate for all tests, including the swap with amplification
$N$. The multiplicity can vary with $\eta$ since $C$ is absolute.

For a uniform level $t$ in $[-R,R]$, use \eqref{eq:level18} and
the shear identity to obtain
\[
 \frac{\Delta_s(Y)^2}{8R^2}
 \le \mathbb E_t m_s(Y(t))
 \le C\sum_j \mathbb E_t m_{A_j}(Y(t))
 \le \frac{C}{2R}\sum_j\Delta_{S_{A_j}}(Y).
\]
This uses only the inequality at each level. It requires neither
a simultaneous approximation of the entire flag nor a common
index attaining the maximum at different levels.
\end{proof}

\paragraph{Operations preserving the estimate.}
In fact \eqref{eq:transfer33} passes through certain changes of
model without requiring new finite approximants. Suppose it holds
on all submodules of $M^N$ and let $B\subseteq A\subseteq M$
with $\beta=r(A)-r(B)>0$. Give $A/B$ the quotient rank divided by
$\beta$. For a submodule $X$ in $(A/B)^N$ take its full preimage
$\widetilde X$ in $A^N$. For any integer test $g$ of size $qN$,
\[
  \frac{\widetilde X^q+g\widetilde X^q}{\widetilde X^q}
           \ \simeq\ \frac{X^q+gX^q}{X^q}.
\]
Indeed the quotient map carries the numerator onto the indicated
numerator, and $B^{qN}$ is already in the denominator. Thus
\[
 m_g(X)=m_g(\widetilde X)/\beta
\]
for every integer test $g$, including the swap. This proves the estimate on the
subquotient even for arbitrarily small positive $\beta$.
If only selected submodules are allowed, the argument requires
that the full preimages be allowed upstairs and that their rank
differences give the stated quotient ranks.

Similarly the estimate passes to limits whenever the tuple of
defects is a limit of tuples satisfying it, even if each tuple
is first multiplied by its own common positive scalar. This follows
by homogeneity and continuity of the finite maximum. In particular
one must control approximation errors \emph{after} rescaling.
A sum of rank contributions can instead use the weaker linear
bound $m_s\le C\sum_jm_{A_j}$, which is closed under nonnegative
linear combinations and gives the same flag estimate.

For clarity, one sufficient limit condition is that each $X$
have representatives $X_i$ in a common system along a filter,
that taking integer linear images, inverse images and finite
intersections preserve representation, and that ranks of represented
objects converge to their ranks in the limit. Indeed $X^q$ is the
intersection of the inverse images of $X$ under the $q$ block
projections. Sums are images under addition of products, which
are again intersections of inverse images. Consequently both
ranks in
\[
        qN m_g(X)=r(X^q+gX^q)-r(X^q)
\]
converge along the same filter for every fixed test, including
the swap. No control of a height function is needed once these
rank and representation properties are available.

\paragraph{Consequences and scope.}
In any such family satisfying \eqref{eq:transfer33} the limit
and stage requirements of \S\ref{sec:unbounded} fail already
for $k_j=0$. Indeed choose $\eps<c^2/C$ in the limit form,
or a single sufficiently large $l$ with $CJ2^{-l/2}<c^2$ in the
stage form. Either choice contradicts $m_s\ge c$ for the displayed
tests. More quantitatively, if $m_s\ge c$ and
$\max_jm_{A_j}\le c/(2C)$, every simultaneous approximation by
an ordinary characteristic-zero subspace has maximum absolute
error at least $c/(2(1+C))$, by the first inequality in the proof.
For the flag requirement following Proposition~\ref{prop:flag18},
choose $a$ and then $n$ so large that
$1/a+2/\sqrt n<1/(8000CJ)$.

A filtration alone gives no such transfer. For example let $N$ be
even and take the graph of the permutation interchanging the two
halves in $V\oplus V$, $V=\mathbb C^N$. Filter the multiplicity
space by its second coordinate line. The graph intersects that
layer trivially and projects onto the entire first copy. Thus its
associated graded subspace is a product and all its defects vanish.
The original swap defect is at least $1/4$ by
Remark~\ref{rem:direction18}. The missing comparison for a rank
defined by lattice volumes is therefore substantive. A scalar action
of a number field and additivity of rank do not themselves provide
the simultaneous approximations used in this proof.

\paragraph{A comparison for determinant volumes with real exponents.}
We give a case where the preceding obstruction applies even though
the initial data are volumes and the width of the layer may tend to
zero. We use the entire layer, including the action between its
different degrees.

Let $k$ be a field of characteristic zero. Form the ring of finite
sums $\sum_\gamma a_\gamma t^\gamma$ with $\gamma\in\mathbb R$,
$a_\gamma\in k$, and $t^\gamma t^\delta=t^{\gamma+\delta}$.
The least exponent of a nonzero sum is additive on products by
multiplication of the leading terms. In particular this is a domain.
Write $v$ for the resulting valuation on its fraction field (subtract
the denominator valuation), $v(0)=+\infty$, and $\mathcal O$ for
the ring of elements of nonnegative valuation. For $h>0$ and
$t^h\mathcal O^d\subseteq L\subseteq\mathcal O^d$ put
\[
  w(L)=\inf_{x_1,\ldots,x_d\in L} v(\det[x_1\ \cdots\ x_d]),
                  \qquad \operatorname{vol}(L)=-w(L).
\]
Here $L$ is an $\mathcal O$-submodule, possibly infinitely generated.
We have $0\le w(L)\le dh$. The same infimum can be taken on any
generating set by multilinearity and the valuation inequality.
In particular $w(L^q)=qw(L)$ by using generators supported in
individual factors, since a nonzero determinant needs exactly $d$
columns from each factor.

\begin{proposition}\label{prop:detlayer33}
Let $d=Nb$ with $b\ge1$. For an integer matrix $g$ of size $qN$
acting on $qN$ blocks of length $b$, set
\[
  E_g(L)=
  \frac{w(L^q)-w(L^q+gL^q)}{qNbh}.
\]
For any finite list of such $g$, possibly with different $q$,
the numbers $E_g(L)$ are simultaneous limits of the defects $m_g(X)$
of ordinary $k$-subspaces of multiplicities allowed to grow.
Consequently $E_s(L)\le C\max_j E_{A_j}(L)$ for the tests
in Theorem~\ref{thm:balanced32}.
\end{proposition}
\begin{proof}
Fix the list and $h$. First replace $L$ by a finitely generated
submodule containing $t^h\mathcal O^d$. Indeed choose determinants
within $\eta>0$ of each of the finitely many infima for $L$ and
$L^q+gL^q$. Each column in the latter sum uses just two tuples from
$L^q$. Include all their components, the columns used for $L$,
and the $d$ bottom generators. Each new infimum is between the
old one and that value plus $\eta$, so the defect error is at most
$(q+1)\eta/(qNbh)$. It suffices to treat the finite case.

Write $L$ as the column span of $B$ including $t^h I_d$.
In the matrices $B$ and
\[
             [\,I_q\otimes B\quad g(I_q\otimes B)\,]
\]
clear a common nonzero scalar denominator, recording its power
in every maximal minor. The entries and the determinants after
clearing are finite sums. Take the finite-dimensional rational span
of all exponents involved, including $h$. Choose rational-linear
maps from this span to $\mathbb Q$ converging pointwise to the
inclusion, by approximating a fixed basis by rationals. Replacing
exponents by their images respects sums and products, so all zero
minors stay zero. Eventually the ordering of the finitely many
distinct exponents in the entries, denominator and determinants
is unchanged. Thus the denominator remains nonzero and every
finite valuation becomes the image of its old value. Nonnegative
entry valuations remain nonnegative, including exact zeros of
the valuation. The new width $h'$ is positive and tends to $h$.
All relevant minima therefore converge, as do the normalized
differences.

For each such specialization take a common denominator $D$ for
all the finitely many specialized exponents, including the width,
and put $u=t^{1/D}$, $m=Dh'$. The
specialized entries belong to $R=k[u]_{(u)}$, since after cancelling
powers of $u$ the remaining denominator has nonzero constant term.
Use the same generators over $R$ and write $L'$ for their span.
The bottom is $u^mR^d$. For any one of the resulting column modules
$U\subset R^e$ containing $u^mR^e$ we have
\[
             \dim_k(U/u^mR^e)=em-Dw(U),
\]
where $w$ uses the specialized minors with $v(u)=1/D$.
Indeed move an entry of smallest order in $u$ to the first
position. It divides every entry, so invertible row and column
operations clear its row and column. Repeat to obtain diagonal
powers $u^{a_i}$ up to units, with $0\le a_i\le m$ by the bottom
inclusion. The minimum order of maximal minors is unchanged
by these operations by multilinearity in both directions and is
now $\sum_i a_i$. Each diagonal summand contributes $m-a_i$
dimensions since $1,u,\ldots,u^{m-1}$ form a basis modulo $u^m$
(invert a denominator recursively starting at its constant term).

Take $X=L'/u^mR^d$ with multiplicity $bm$. Integer tests act on
the $N$ blocks and preserve the bottom. Thus for each $g$ the
dimension difference for $X^q+gX^q$ and $X^q$ is exactly
$D(w((L')^q)-w((L')^q+g(L')^q))$. Division by $qNbm$ gives
the specialized defect. This realizes the whole finite list
at once. First approximate the infima and then specialize to
any prescribed precision. The last assertion follows by continuity.
\end{proof}

For comparison, let $V$ be an additive volume on an interval
$B\subseteq A$ of lattices, with width $\beta=V(A)-V(B)>0$.
Assume rank on the quotient is given by subtracting the volume
of the bottom and dividing by $\beta$, with product volumes
additive. For a lift $B^N\subseteq H\subseteq A^N$ the defect is
\[
      \frac{V(H^q+gH^q)-V(H^q)}{qN\beta}.
\]
Indeed $B^{qN}$ is contained in both lattices and its volume
cancels. To transfer the bound it is enough to match these
increments to determinant increments after scaling both widths
to one. More explicitly, if the same $L,b,h$ for the whole list
give errors at most $\epsilon qN\beta$ in approximating the
numerators by
\[
       \frac{\beta}{bh}\big(w(L^q)-w(L^q+gL^q)\big),
\]
then $m_s\le C\max_j m_{A_j}+(1+C)\epsilon$.
In particular convergence of unscaled volumes without an error
estimate relative to $\beta$ is insufficient when $\beta\to0$.
The proposition uses commutative determinants and a common
specialization. The volume axioms for lattices over a general
noncommutative order have not been shown here to supply this
comparison.

There is a concrete obstruction to using the ordinary determinant
volume of the standard coordinate lattice for the entire matrix
function in \eqref{eq:merge64}. With $I$ as there, flatten the
array $\tau=(E_{ji})_{i,j\in I}$ of matrix units. Its entry at
row $(i,u)$ and column $(j,v)$ is $\mathbf1_{u=j}\mathbf1_{v=i}$,
so it is the permutation exchanging the two coordinates.
For $a\ge0$ the columns of $[\,1,\ t^a\tau\,]$ are integral
and contain an identity basis. Their minimum determinant valuation
is exactly zero. Thus the standard determinant prescription, even
after positive normalization or taking pointwise limits of these
zero values, gives zero on every term of \eqref{eq:merge64}.
This rules out that prescription when $D_*>0$. It leaves open the
comparison of the particular layer increments in \eqref{eq:rank65}:
those use a different bottom and top and only finitely many tests.

\paragraph{Exchange volumes for a variable coefficient lattice.}
In the next result write $d$ for the size of the test matrices,
as in \eqref{eq:merge64}, and $b$ for the multiplicity.
Keep the valuation and the notation $w$ of
Proposition~\ref{prop:detlayer33}. The tests $A_j$ and constants
$J,C$ are those of Theorem~\ref{thm:balanced32} at size $d$.
The exchange $\tau$ acts on two indices of size $d$, leaving
the multiplicity coordinate unchanged.

\begin{theorem}\label{thm:tilt33}
Let $d\ge4$ be even, let $p\ge1$ be an integer, and let
$t^h\mathcal O^{db}\subseteq L\subseteq\mathcal O^{db}$ be an
$\mathcal O$-submodule for some real $h>0$. Suppose
$t^p A_j L\subseteq L$ for every $j$. Define for $a\ge0$
\[
 v_L(a)=\frac{w(L^d)-w(L^d+t^a\tau L^d)}{db}.
\]
Then
\[
 \frac1d\int_0^\infty v_L(a)\,da
 \le \frac1d\sum_{k\ge0}v_L(k)\le 2C(C+1)p^2 .
\]
The bound is independent of both $h$ and $b$.
\end{theorem}

\begin{proof}
By the two lattice inclusions,
\[
 v_L\ge0,\qquad v_L(a)\ge v_L(a')\ (a\le a'),\qquad
 v_L(a)=0\ (a\ge h).
\]
This proves the
first inequality. We first work with a finite set of generators
and rational exponents in their numerators and denominators,
including a rational width $h$. Use a common denominator $r_0$,
$u=t^{1/r_0}$, $m=r_0h$, and $R=k[u]_{(u)}$ as in
Proposition~\ref{prop:detlayer33}, where here $k$ in the definition
of $R$ denotes the coefficient field. Include the bottom generators.
Assume for now that the stated inclusions hold over $R$.
Write $E=(R/u^mR)^b$ and let $X\subseteq E^d$ be the reduced
column space. Let $S$ act on each copy of $E$ by $u^{r_0}$.
Put $n_0=dbm$ and measure dimensions over the coefficient field.
We have $SX\subseteq X$ and $S^p A_jX\subseteq X$. Hence
\[
 \operatorname{exc}(A_jX,X)\le\dim\ker S^p\le db r_0p
\]
on $E^d$, since $A_jX+X$ maps into $X$ under $S^p$.
Choose a closest product $P=W^d$ for $X$, possible by integrality
of dimensions. With $\rho(U,V)=\dim U+\dim V-2\dim(U\cap V)$,
Theorem~\ref{thm:balanced32} gives
\[
                  \rho(X,P)=n_0 D(X)\le Cdb r_0p .
\]

\proofstep{Two decreasing errors}
For integers $i\ge0$ let
\[
 U_i=P+S^iX,\qquad V_i=P\cap(S^i)^{-1}X,\qquad
 a_i=\dim U_i-\dim P,\quad b_i=\dim P-\dim V_i.
\]
The inverse denotes preimage. No stability of $P$ under $S$
is required. We have $U_{i+1}\subseteq U_i$ and $V_i\subseteq V_{i+1}$.
For every $Y$ between $P$ and $X+P$, or between $X\cap P$ and
$P$, we have
\[
             \rho(X,Y)+\rho(Y,P)=\rho(X,P).
\]
In the first case $X+Y=X+P$, and in the second
$X\cap Y=X\cap P$, proving the identity by dimensions.
Thus $P$ is closest also for $Y$, by the triangle inequality.
Both $U_i$ and $V_i$ lie in these intervals.

Every test preserves $P$ and commutes with $S$. Consequently
$A_jU_{i+p}\subseteq U_i$ and $A_jV_i\subseteq V_{i+p}$.
For the second inclusion use
$S^{i+p}A_j x=S^pA_j(S^ix)$ for $x\in V_i$.
Applying the same rank inequality to $U_{i+p}$ and $V_i$ gives
\[
 a_{i+p}\le C(a_i-a_{i+p}),\qquad b_i\le C(b_i-b_{i+p}).
\]
The right sides bound the respective excesses times $C$ by
nesting. By nilpotence, $a_i=b_i=0$ for all large $i$. Summing
over each residue class modulo $p$ and using monotonicity gives
\[
 \sum_{i\ge0}(a_i+b_i)\le p(C+1)(a_0+b_0)
                      =p(C+1)\rho(X,P).
\]

\proofstep{Passing through the product}
For $\ell\ge0$ let $i=\lfloor\ell/2\rfloor$.
The image of $S^i X^d$ modulo $P^d$ has dimension $d a_i$.
On its intersection with $P^d$, apply $\tau$ and then
$S^{\ell-i}$. Since $\tau P^d=P^d$, the image modulo $X^d$
has dimension at most $d b_{\ell-i}$ by the definition of
$V_{\ell-i}$. Since $S$ commutes with $\tau$, this proves
\[
 e_\ell=\operatorname{exc}(S^\ell\tau X^d,X^d)
                \le d(a_i+b_{\ell-i}).
\]
Each index occurs at most twice in either sum. The determinant
calculation of Proposition~\ref{prop:detlayer33} gives
$e_\ell=r_0db\,v_L(\ell)$. Thus
\[
 \frac1d\sum_{\ell\ge0}v_L(\ell)
 \le\frac{2dp(C+1)\rho(X,P)}{r_0d^2b}
 \le 2C(C+1)p^2 .
\]

\proofstep{Keeping the inclusions under specialization}
For arbitrary $L$ choose finite approximations for the determinant
infima of $L$ and $L^d+t^\ell\tau L^d$ for integers
$0\le\ell<h$, within any given positive error. As in
Proposition~\ref{prop:detlayer33}, include their component
generators and the bottom. Close this finite list under the
operators $t^p A_j$ up to word lengths strictly less than
$\lceil h/p\rceil$. The next images lie in the bottom because
all matrices are integral and the original columns lie in
$\mathcal O^{db}$. The enlarged span is contained in $L$,
so the same errors still suffice. It satisfies all required
inclusions.

Use the rational specialization in Proposition~\ref{prop:detlayer33}
including $1$ in the rational basis and fixing it. Preserve also
the order of $h$ relative to the finitely many integers up to
$p\lceil h/p\rceil$, with equality preserved. Thus the selected
words specialize to the same operations on the new columns,
and the last images still lie in the specialized bottom over $R$.
The integer shifts $\ell$ are unchanged. All the specified
determinant differences converge by the finite minor argument.
This proves the bound first for the enlarged span and then,
as the approximation errors tend to zero, for $L$.
\end{proof}

\begin{corollary}\label{cor:tilt33}
In the universal list requirement of Hypothesis~\ref{hyp:weighted61},
there are spanning lists of mass at most two for which the function
$v_k=v_L(k)$ of Theorem~\ref{thm:tilt33} cannot satisfy
\eqref{eq:merge64} with $D_*\ge\lambda\log_2 d$ for any fixed
$\lambda>0$ and arbitrarily large $d$.
Here the lattice must respect the weighted letters, meaning
$t^a gL\subseteq L$ for a letter $(g,a)$.
\end{corollary}
\begin{proof}
Assign each of the $J$ tests a common positive integer degree $p$
with $J2^{-p}\le1/4$, independent of $d$. Include all $d^2$
matrix units at degree $2\log_2 d+2$ for the dyadic sizes in
that hypothesis. Their total weight is $1/4$, so counting all
words separately gives mass at most two. The sum required in
\eqref{eq:merge64} divided by $d$ is at most $2C(C+1)p^2$ by
Theorem~\ref{thm:tilt33}, independently of the word bound used
to truncate it.
\end{proof}

The normalization here is the determinant volume of a column
image relative to the original lattice, divided by $db$ per
block, so a unit scalar shift contributes one per block. The same
upper bound holds for convex combinations and pointwise limits
of these functions, by first taking finite partial sums. This
does not identify an abstract volume satisfying the matrix
rules with such a function. For the different restriction to
prescribed permutations see Proposition~\ref{prop:selector61}.

\paragraph{A width-independent bound for weighted flags.}
The preceding decay argument can be made directly on cuts.
This removes the determinant hypothesis if the rank inequality
is available on the subspaces used in the argument. We include
an additive error to quantify the precision this replacement needs.

\begin{theorem}\label{thm:flagdecay33}
Let $r(M)=1$ and use the rank assumptions of
Proposition~\ref{prop:distance18}. One may restrict throughout
to distinguished submodules closed under products, intersections,
integer linear images and inverse images, with rank-nullity for
these maps. In that case take the infimum defining $D$ over
distinguished submodules. Suppose for fixed integer tests $A_j$
of size $d$ and constants $K>0$, $\epsilon\ge0$ that
\[
       D(X)\le K\max_j m_{A_j}(X)+\epsilon
                              \qquad (X\subseteq M^d).
\]
Let $Y$ be a decreasing flag in $M^d$, full below $l$ and
zero above $u$, with $H=u-l>0$. Assume
$A_jY(t)\subseteq Y(t-p)$ for every $j,t$ and some $p>0$.
For the exchange of the two indices of size $d$ one has
\[
                 \Delta_s(Y)^2\le 8K(K+1)p^2+4\epsilon H^2 .
\]
\end{theorem}

\begin{proof}
Write $e(U,V)=r(U+V)-r(V)$ and $f(t)=r(Y(t))/d$.
We have $e(U,W)\le e(U,V)+e(V,W)$ by inserting $V$
in $U+W$ and using modularity. Fix a real $t$, put $X=Y(t)$,
and choose a product $P=W^d$ with $d_d(X,P)\le D(X)+\eta$,
where $\eta>0$ is arbitrary. By the lowerings,
\[
       d_d(X,P)\le K\big(f(t-p)-f(t)\big)+\epsilon+\eta .
\]
For $i\ge0$ integral put
\[
 U_i=P+Y(t+ip),\quad V_i=P\cap Y(t-ip),\quad
 a_i=\frac{r(U_i)-r(P)}d,\quad b_i=\frac{r(P)-r(V_i)}d .
\]
Then $a_0+b_0=d_d(X,P)$. For $Z=U_i,V_i$ the interval
identity in the proof of Theorem~\ref{thm:tilt33} holds by
modularity, so
\[
 d_d(Z,P)=d_d(X,P)-d_d(X,Z)\le D(Z)+\eta .
\]
Here the infimum satisfies $D(X)\le d_d(X,Z)+D(Z)$ by the
triangle inequality. The product $P$ is preserved by the integer
tests in the sense of inclusion. Thus $A_jU_{i+1}\subseteq U_i$
and $A_jV_i\subseteq V_{i+1}$. Writing $e_0=\epsilon+\eta$
we obtain
\[
 a_{i+1}\le K(a_i-a_{i+1})+e_0,\qquad
 b_i\le K(b_i-b_{i+1})+e_0 .
\]
Since $b_{i+1}\le b_i$, also
$b_{i+1}\le K(b_i-b_{i+1})+e_0$. For $\gamma=K/(1+K)$ iteration gives
\[
 a_i+b_i\le\gamma^i(a_0+b_0)+2(1-\gamma^i)e_0
          \le\gamma^i K(f(t-p)-f(t))+2e_0.
\]

Insert $P^d$ between $sY(t+ip)^d$ and $Y(t-ip)^d$.
Since $sP^d=P^d$, the normalized directed excess is at most
$a_i+b_i$. Its left side is independent of the approximation,
so we can send $\eta$ to zero at this fixed $t$. The excess
vanishes unless $l+ip\le t\le u-ip$ up to endpoints. Thus
no measurable choice of $P$ is needed.

Let $Z$ now denote the difference of joint heights of
$sY^d,Y^d$, in that order, and set $T(x)=\mathbb E(Z-x)_+$.
By integrating the indicator that the first height exceeds
$t+ip$ and the second is at most $t-ip$, we obtain
\[
 \begin{split}
 T(2ip)&=\frac1{d^2}\int_{\mathbb R}
                e\big(sY(t+ip)^d,Y(t-ip)^d\big)\,dt\\
       &\le\gamma^i Kp+2\epsilon(H-2ip)_+ .
 \end{split}
\]
This uses $\int_{\mathbb R}(f(t-p)-f(t))\,dt=p$ by translation
and the constant tails of $f$. For a general $x\ge0$, take
$i=\lfloor x/(2p)\rfloor$. Replacing $ip$ by $x/2$ in the
two cuts can only decrease the directed excess, and restricts
the interval of possible nonzero values to length $(H-x)_+$.
Consequently $T(x)\le\gamma^i Kp+2\epsilon(H-x)_+$.
The law of $Z$ is symmetric since the exchange is an involution
preserving rank. Integrating yields
\[
 \Delta_s(Y)^2=4\int_0^\infty T(x)\,dx
       \le 8Kp^2\sum_{i\ge0}\gamma^i+4\epsilon H^2 ,
\]
as asserted.
\end{proof}

\begin{corollary}\label{cor:layergap33}
Use the list in Corollary~\ref{cor:tilt33}, and assume the volume
rules and \eqref{eq:merge64}. Let $h$ be the word bound of
\S\ref{sec:vol64}. Suppose that for every distinguished subspace
of $V^d$ in Lemma~\ref{lem:rank65} the swap and the $J$ test
defects can be simultaneously approximated within $\delta$ by
ordinary characteristic-zero defects. Then
\[
 D_*\le 16C(2C+1)p^2+200(1+C)\delta h^2 .
\]
\end{corollary}
\begin{proof}
The coordinate images and kernels in Proposition~\ref{prop:distance18}
are distinguished by Lemma~\ref{lem:rank65}. Thus
$D(X)\le2m_s(X)$ for the distinguished infimum. The approximation
and Theorem~\ref{thm:balanced32} give the hypothesis of
Theorem~\ref{thm:flagdecay33} with $K=2C$ and
$\epsilon=2(1+C)\delta$. Theorem~\ref{thm:layer65} provides a
flag of width $5h$ with the required lowerings and
$\Delta_s(Y)^2\ge D_*$. This proves the claim.
\end{proof}

In particular, taking $h=2\log_2 d+2$ from the matrix units,
even errors $o(1/\log_2 d)$ are incompatible with
$D_*\ge\lambda\log_2 d$ for a fixed $\lambda>0$ along unbounded
dyadic sizes. The approximation assumption concerns all the
distinguished subspaces, including the sums and intersections
used in the decay argument. Approximation only of the original
cuts does not supply it. This test concerns the universal choice
of lists and does not assert the approximation for the actual
volume function.

\subsection{Separation with a bounded number of parameters}
\label{sec:c10-parameters}

\sectionopening{In this subsection, we extend the obstruction for
bounded multiplicity of Subsection~\ref{sec:c10-flags} to families
of subspaces with a bounded number of parameters, in which
multiplicities are arbitrarily large. The key bound,
Lemma~\ref{lem:spread18}, concerns the set of all tests with small
defect at one fixed $X$ and is independent of $b$. It gives the
separation inequality~\eqref{eq:parameter18} of
Theorem~\ref{thm:parameter18}.}

An individual test is now a matrix $A\in M_N$ over
the base field.

We use the following elementary facts about the defects,
with all matrices of size $N$.
\begin{equation}\label{eq:submult18}
 \begin{aligned}
 m_{A+B}(X)&\le m_A(X)+m_B(X),\\
 m_{AB}(X)&\le m_A(X)+m_B(X),\\
 m_A(X)&\le\rank(A)/N.
 \end{aligned}
\end{equation}

For the first use the sum of images modulo $X$. For the
second, choose a complement to $BX\cap X$ in $BX$.
Its image by $A$ contributes at most its dimension, and
the rest lies in $AX$. Here and below $A$ acts on the
first tensor factor. The last bound follows from the rank
on the entire space.

Proposition~\ref{prop:averages18}
and the groups given there show that for $m_s(X)\ge\delta$
there exists $A_0$ with $m_{A_0}(X)\ge\delta/2$, over
every field.

\begin{lemma}\label{lem:spread18}
Fix $0<\delta\le1$, $\eta=\delta/128$, $d=N^2$.
Let $X$ be an ordinary subspace of multiplicity $b$ with
$m_s(X)\ge\delta$. Over a prime field $\mathbb F_q$,
\[
 q^{-d}\,\big|\{A\in M_N(\mathbb F_q):m_A(X)\le\eta\}\big|
     <q^{-\delta d/32}.
\]

In characteristic zero, if $X$ is defined over $K$ and
$A$ has entries in an extension field with $m_A(X)\le\eta$,
then $\operatorname{trdeg}_KK(A)\le(1-\delta/32)d$, where
$K(A)$ is the field generated over $K$ by the entries of $A$.
\end{lemma}

\begin{proof}
\proofstep{Prime fields}
Put $S=\{A:m_A(X)\le\eta\}$, $\alpha=|S|/q^d$ and
suppose $\alpha\ge q^{-\delta d/32}$. For $T$ of rank $r$
consider the character
$\psi_T(U)=\exp(2\pi\ii\tr(TU)/q)$ of the additive
matrix group, using any integer lift of the trace in
$\mathbb F_q$. These are all its frequencies, since
summing over any entry with nonzero coefficient gives
zero by the geometric sum. If $A,B$ are independent and
uniform in $S$, then
\[
                  |\mathbb E\psi_T(AB)|
                       \le \alpha^{-1}q^{-Nr/2}.
\]
Indeed sum over $A\in S$, use Cauchy--Schwarz and enlarge
the sum of squares to all $A$. For fixed $B,B'$,
\[
 \sum_{A\in M_N(\mathbb F_q)}\psi_T(AB)\overline{\psi_T(AB')}
      =q^d\,\mathbf 1_{(B-B')T=0}.
\]
For fixed $B$,
$|\{B':(B-B')T=0\}|\le q^{N(N-r)}$. Hence the unnormalized
double sum has squared modulus at most
$|S|^2 q^d q^{N(N-r)}$, as required.

\proofstep{Prime fields: a smoothing operator}
Take the distribution of a sum of eight independent such
products. Let $P$ act on signed measures by convolution
with the distribution of $uv^t$ for independent uniform
columns $u,v$ in $\mathbb F_q^N$. On frequency $T$ its
multiplier is $q^{-r}$, since summing first over $v$
requires $Tu=0$. Apply the operator
\[
              \prod_{j=1}^{h}
                \frac{P-q^{-j}I}{1-q^{-j}},
                    \qquad h=\lfloor\delta N/4\rfloor.
\]
On a frequency of rank $r$ its multiplier is
\[
 \prod_{j=1}^{h}\frac{q^{-r}-q^{-j}}{1-q^{-j}},
\]
which is $1$ for $r=0$ (so the total mass is preserved),
$0$ for $1\le r\le h$, and of absolute value at most one
for $r>h$, since $q^{-j}\le1/2$.
Also $r>\delta N/4$ gives $q^{-Nr/2}/\alpha\le q^{-3Nr/8}$.
Matrix factorization through $\mathbb F_q^r$ gives
$|\{T:\rank T=r\}|\le q^{2Nr}$.
The absolute sum of the nonconstant Fourier coefficients
is therefore at most
$\sum_{r=1}^N q^{2Nr-3Nr}<1$. By summing the character
orthogonality identity, the value $\mu(U)$ of the
resulting signed measure $\mu$ at each
$U\in M_N(\mathbb F_q)$ satisfies
\[
 |\mu(U)-q^{-d}|<q^{-d}.
\]

Thus $\mu(U)\ne0$ for every $U\in M_N(\mathbb F_q)$.
Its construction implies
\[
 M_N(\mathbb F_q)=\Big\{\sum_{k=1}^8A_kB_k+\sum_{j=1}^hR_j:
   A_k,B_k\in S,\ \rank R_j\le1\Big\}.
\]
By \eqref{eq:submult18} every defect
is at most $16\eta+h/N\le3\delta/8$. This contradicts
the choice of $A_0$.

\proofstep{Characteristic zero: a linear assertion}
We first prove a linear assertion. Suppose
$W\subseteq M_N$ is a subspace with
\[
 \operatorname{codim}W=c,\qquad m_B(X)\le2\eta\quad(B\in W).
\]
The same
holds after any scalar extension. Indeed the assertion
is the vanishing of minors of $\mathcal D_X(B)$, and a
polynomial vanishing on all coefficient vectors over an
infinite field vanishes identically. We claim
\begin{equation}\label{eq:codim18}
                         c\ge\delta d/32 .
\end{equation}

We count parameters. Over a field defining $W$
and $X$, take $B_1,\ldots,B_4$ in $W$ with $4(d-c)$
independent indeterminate coefficients in a fixed basis.
Work in the field of rational functions in them.
Let $H=\sum_i B_i W$ and take $T$ of maximal rank $r$
in its annihilator under the trace pairing.
Then $T B_i\in W^\perp$. Specifying $T$ requires at most
$2Nr$ parameters, by choosing $r$ independent columns
and the coefficients giving the others. Given $T$, each
$B_i$ requires at most $c+N(N-r)$ more. Its product $T B_i$
has $c$ coordinates in $W^\perp$, and solving for $B_i$
leaves $N(N-r)$ free entries. These rational expressions
recover all the independent coefficients, so
\[
              4(d-c)\le2Nr+4(c+N(N-r)),
                  \qquad r\le4c/N.
\]
The first inequality follows also by the monomial count
in Theorem~\ref{thm:bounded16} over the base field.

For every $T'\in H^\perp$ we have
$T'\ker T\subseteq\operatorname{im}T$. In bases making
$T$ the block matrix with identity of size $r$ and zeros
elsewhere, use the coefficient of $t$ in each minor
of size $r+1$ of $T+tT'$ extending that identity.
Maximality of $r$ and infinitude of the field give
vanishing, so the entire complementary block is zero.
Therefore $H$ contains each rank-one map $u\lambda$ with
$u\in\ker T$ and $\lambda$ vanishing on $\operatorname{im}T$,
since $\tr(T'u\lambda)=\lambda T'u=0$ for every $T'\in H^\perp$
and the trace pairing is nondegenerate. Hence
\[
 H\supseteq\{B:B(\operatorname{im}T)=0,\
       \operatorname{im}B\subseteq\ker T\},
\]
and for every matrix $A'$ some $B$ in this set has
$\rank(A'-B)\le2r$, by projecting the domain along
$\operatorname{im}T$ and projecting the target onto
$\ker T$. Each element of $H$ has defect at most $16\eta$
by \eqref{eq:submult18}. Applying the resulting estimate
to $A_0$ gives
\[
                    \delta/2\le16\eta+8c/d ,
\]
which implies~\eqref{eq:codim18}.

\proofstep{Characteristic zero: derivations}
Now suppose $m_A(X)\le\eta$ and pass to the field generated
by the entries of $A$ over $K$. Write
$L=\mathcal D_X(A)$, $s=\rank L\le\eta Nb$.
Take
\[
          W=\{B:\mathcal D_X(B)\ker L
                                  \subseteq\operatorname{im}L\}.
\]
Using a complement to the kernel,
$\rank\mathcal D_X(B)\le2s$ for $B\in W$, so \eqref{eq:codim18}
applies.

Choose a maximal algebraically independent subset of the
entries of $A$ over $K$. The partial differentiations
on the corresponding rational function field extend over
the remaining entries. Indeed when adjoining an algebraic
element $u$ of minimal polynomial $p$, set
$\partial u=-(\partial p)(u)/p'(u)$, where $\partial p$
differentiates coefficients. The denominator is nonzero
by characteristic zero. The product rule then kills the
defining relation, hence all multiples of it, giving a
well-defined derivation on the simple extension. Iterate.

Each resulting matrix $B=\partial A$ belongs to $W$,
since differentiating $Lv=0$ gives
$\mathcal D_X(B)v=-L\partial v$ for every $v\in\ker L$.
These matrices are independent by examining the chosen
entries. Hence, by \eqref{eq:codim18},
\[
 \operatorname{trdeg}_KK(A)\le\dim W=d-c\le(1-\delta/32)d .
\]
\end{proof}

\begin{theorem}\label{thm:parameter18}
Fix $C\ge0$ and $N^2\ge128/\delta$ with $0<\delta\le1$.
Prescribe a finite family of rational parameterizations
over $\mathbb Z$ of column matrices defining subspaces
$X\subseteq F^N\otimes F^b$, with $b$ any positive integer
specified by each parameterization. Require at most
$C N^2$ scalar variables per parameterization and at
most $q^{C N^2}$ distinct resulting subspaces, counting
their ambient multiplicities, over each prime field
$\mathbb F_q$. Evaluate only where all denominators are
nonzero. Put $l=\lceil64(C+1)/\delta\rceil$.
There are $4l$ integer matrices $A_j$ of size $N$ such
that simultaneously for all the specified subspaces in
characteristic zero and over prime fields,
\begin{equation}\label{eq:parameter18}
                m_s(X)\le\delta+
                   \frac{256}{\delta}\frac1{4l}
                                     \sum_{j=1}^{4l}m_{A_j}(X).
\end{equation}

This persists for direct sums on the multiplicity factor,
changes of basis on that factor and limits of the indicated
defects.
\end{theorem}

\begin{proof}
\proofstep{Generic tests}
As in Lemma~\ref{lem:spread18} put $d=N^2$ and
$\eta=\delta/128$. First take $2l$ matrices $A_1,\ldots,A_{2l}$ whose entries
are independent indeterminates over $\Q$. Over no extension
of that rational function field is there a prescribed $X$ with
\[
 m_s(X)\ge\delta,\qquad |\{j\le2l:m_{A_j}(X)\le\eta\}|\ge l .
\]
Indeed, adjoining the
parameters for $X$ requires at most $Cd$ algebraically
independent elements. Adjoin next the entries of each
of $l$ such matrices in turn and then the rest. By
Lemma~\ref{lem:spread18} the total number needed is at most
\[
       Cd+l(1-\delta/32)d+ld <2ld.
\]
This is impossible.

Here transcendence degrees in towers
of finitely generated fields are added by concatenating
transcendence bases. The concatenation is independent by
expanding a putative relation first in the later variables,
and generates up to algebraic extension by transitivity
of algebraicity. For the latter, each polynomial relation
uses only finitely many algebraic coefficients, generating
a finite extension.

To see that an algebraic extension of
a rational field in $h$ variables cannot contain $h+1$
independent elements, put the proposed elements in a
common finite subextension. Multiplication by them gives
matrices over the rational field. As in
Theorem~\ref{thm:bounded16} all products of degree at
most $D$ of these matrices have, after clearing one
denominator to power $D$, entries of degree $O(D)$.
Their span over the ground field has dimension $O(D^h)$.
Applying a dependence to the element one yields the
required polynomial relation.

\proofstep{Specialization}
To specialize, write a bad configuration as one of finitely
many polynomial systems over $\mathbb Z$. Choose the
parameterization, the $l$ bad positions and all relevant
ranks. Ranks of concatenated column matrices give the
defects, as in Lemma~\ref{lem:coord18}. Rank conditions
use the vanishing of larger minors and the nonvanishing
of one selected minor of the stated size. Clear the
permitted denominators and impose all nonvanishings by
adjoining variables for inverses.

For each resulting
system its equations generate the unit ideal over the
field of rational functions of the $2ld$ entries.
Otherwise a maximal ideal containing the equations gives
a solution in its residue field, contradicted above.
Existence of such a maximal ideal follows by taking a
maximal proper ideal among those containing the equations,
since every chain has proper union.
Clearing denominators in the unit relation gives a nonzero
integer polynomial in the matrix entries vanishing on
every solution over every field. Multiply these finitely
many polynomials and choose integer entries at which the
product is a nonzero integer $D_0$. This excludes all
bad configurations in characteristic zero and in
characteristics not dividing $D_0$.

\proofstep{The remaining prime fields}
Over each remaining prime field choose $2l$ independent
uniform tests $A_1,\ldots,A_{2l}$. Then
\[
 \mathbb P\big(\exists X:\ m_s(X)\ge\delta,\
   |\{j:m_{A_j}(X)\le\eta\}|\ge l\big)
            \le q^{Cd}2^{2l}q^{-l\delta d/32}<1
\]
by Lemma~\ref{lem:spread18} and the union bound.
Indeed $2l\le l\delta d/64$ and $l\delta/64\ge C+1$.
Lift a simultaneous choice avoiding this event by the
Chinese remainder theorem and append these tests,
completing the list arbitrarily if there are no such primes.

\proofstep{Conclusion}
Thus
\[
 m_s(X)\ge\delta\ \Longrightarrow\
  |\{j\le4l:m_{A_j}(X)>\eta\}|\ge l,\qquad
  \frac{256}{\delta}\frac1{4l}\sum_{j=1}^{4l}m_{A_j}(X)
     \ge\frac{256}{\delta}\frac{\eta}{4}=\frac12\ge m_s(X).
\]
If $m_s(X)<\delta$, \eqref{eq:parameter18} holds
immediately. For $X_1,X_2$ of multiplicities $b_1,b_2$
and every test $A$, including the swap,
\[
 m_A(X_1\oplus X_2)=\frac{b_1m_A(X_1)+b_2m_A(X_2)}{b_1+b_2}.
\]
The change of basis commutes
with the tests and the swap, and the limit assertion follows
by continuity of the finite sum.
\end{proof}

For all $b\le B$ the parameterizations in
Theorem~\ref{thm:bounded16} satisfy these conditions with
$C=3B^2$. Indeed $\sum_{b\le B} 2^{Nb}q^{(Nb)^2/4}
\le q^{3B^2N^2}$. Thus for sufficiently large $N$
the present proof gives a list $A_1,\ldots,A_{4l}$ of
size $O(B^2/\delta)$ with
\[
 m_s(X)\ge\delta\ \Longrightarrow\ \max_jm_{A_j}(X)>\delta/128
\]
even before taking direct sums.
For the direct sums use \eqref{eq:parameter18} with
$\delta/2$.

In the flag problem, suppose that at every level the
inequality~\eqref{eq:parameter18} applies to the same
tests and $R=20$, $\Delta_s(Y)\ge1/10$. Integrating and
using the shear identity in~\eqref{eq:level18} gives
\[
       \frac1{320000}\le\delta+\frac{32}{5\delta}
                           \frac1{4l}\sum_j\Delta_{S_{A_j}}(Y).
\]
This precludes uniformly small shear displacements in
such families for fixed $\delta<1/320000$. It does not
bound the parameter count of arbitrary flags or of
subspaces in the arithmetic rank construction.

\paperpart{Lengths, phase measures and tests}\label{part:lengths}

\section{Producing lengths from a supported class}
\label{sec:length19}

\sectionopening{In this section, we produce lengths of order $N^s$
from the supported implication of Subsection~\ref{sec:defect}, which
involves a product of $s$ segment classes. To use the filtered
modules of Subsection~\ref{sec:laurent} the length calculation must be
uniform as the segments are dilated by $N$, and differentiating in all
but one segment gives only $N^{s-1}$. The missing factor $N$ comes
from the phase control of a single long twist
(Proposition~\ref{prop:factor19}, Subsection~\ref{sec:c10-factor}),
applied to the differentiated Euler polynomials in
Proposition~\ref{prop:pre19} (Subsection~\ref{sec:c10-pre}).
Subsection~\ref{sec:c10-freyd} constructs the length category with its
correction~\eqref{eq:coker19} for cokernels.
Subsections~\ref{sec:kos19} and~\ref{sec:real19} give exact complexes
of sections and a sufficient realization criterion, and
Subsections~\ref{sec:onetwist19}--\ref{sec:ray19} reduce its
hypotheses to the phase bound~\eqref{eq:ray19} for one twist, with a
resolution whose twists are bounded independently of $N$
(Theorem~\ref{thm:resolve19}). The realization functor is
Theorem~\ref{thm:real19} (Subsection~\ref{sec:c10-real}).
Subsection~\ref{sec:lim19} computes the limiting length and the
action of the segment parameters, and Subsection~\ref{sec:interval19}
describes what the sections alone give.}

\subsection{The last factor from a single direction}
\label{sec:c10-factor}

\sectionopening{In this subsection, we show that a function $\beta$
additive on triangles and bounded by the mass of the cone $F(E)$ of
$x_E$ satisfies the improved bound~\eqref{eq:factor19}, with a factor
$N$, when $T^N$ lowers phases by at most $\pi/12$
(Proposition~\ref{prop:factor19}). It is applied in
Proposition~\ref{prop:pre19}.}

Use the phase data of \S\ref{sec:cube} for a triangulated
category. Use one direction as in~\eqref{eq:dir}, with
natural arrow $x_E:E\to TE$ and $F(E)=C(x_E)$.
For the following estimate all data can depend on the
positive integer $N$.

\begin{proposition}\label{prop:factor19}
Suppose $T^N$ lowers phases by at most $\pi/12$, in
the sense that $E>t$ implies $T^NE>t-\pi/12$.
Let $M,a\ge0$ and let $\beta$ be a real function
invariant under isomorphism and additive on triangles.
Suppose for every $E$ that
\[
 m(T^NE)\le M m(E),\quad
    |\beta(E)|\le a\,m(F(E)),\qquad
           x_E=0\ \Longrightarrow\ \beta(E)=0.
\]
Then
\begin{equation}\label{eq:factor19}
           N|\beta(E)|\le 4a(M+2)m(E)
\end{equation}
for every $E$.
\end{proposition}

\begin{proof}
\proofstep{The charge of the cone}
Set $w=(M+1)/N$. Additivity of the charge and
$F(T^lE)\simeq F(E)$ give
\[
  N Z(F(E))=Z(T^NE)-Z(E),\qquad |Z(F(E))|\le w\,m(E).
\]
If $E\le b$ then $F(E)\le b$ as seen after~\eqref{eq:dir},
so $TE\le b$ by the triangle. It follows by orthogonality
and full faithfulness that $T^nE>b$ implies $T^jE>b$
for every $0\le j\le n$.

\proofstep{Thin intervals}
Fix $\theta$, put $u=\pi/12$, and take $E$ in
$(\theta-u,\theta+u]$. Cut $F(E)$ at $\theta-\pi/2$,
writing the triangle as $P\to F(E)\to Q$. The phases of
$F(E)$ lie in $(\theta-u-\pi,\theta+u]$.
On the low part $p_\theta(P)\le0$.
The two parts are within $\pi/3$ of
$\theta-3\pi/4$ and $\theta-\pi/4$ respectively. Therefore
\begin{align*}
 m(F(E))&\le 2p_{\theta-3\pi/4}(P)+2p_{\theta-\pi/4}(Q)\\
        &=2p_{\theta-\pi/4}(F(E))-2\sqrt2\,p_\theta(P)\\
        &\le2|Z(F(E))|-4p_\theta(P).
\end{align*}

\proofstep{Induction on $n$}
For $0\le n\le N$ we claim
\begin{equation}\label{eq:thin19}
 n|\beta(E)|\le4a(1+nw)p_\theta(E)
 \quad\text{if}\quad
 E\le\theta+u,\quad T^nE>\theta-u .
\end{equation}
Such $E$ belongs to the thin interval just treated.
The case $n=0$ follows from $p_\theta(E)\ge0$.
For $n\ge1$ the octahedron for $TE\to F(E)\to Q$
gives triangles
\[
 E\longrightarrow I\longrightarrow P,\qquad
 I\longrightarrow TE\longrightarrow Q
\]
with composite $E\to I\to TE$ equal to $x_E$.
Thus $I\le\theta+u$ and $T^{n-1}I>\theta-u$.
For the latter use the triangle with ends
$T^{n-1}Q[-1]$ and $T^n E$. We have
$T^{n-1}Q>\theta-\pi/2-u$ by the bound for $T^N$
and the preceding observation on smaller powers.

Write $k:P[-1]\to E$ for the connecting map.
Naturality gives $Tk\circ x_{P[-1]}=x_E\circ k=0$.
Hence $x_{P[-1]}$ factors through $TI[-1]$ by the
rotated first triangle after applying $T$. But
\[
           P[-1]\le\theta+\pi/2,\qquad
           TI[-1]>\theta-u-\pi/6+\pi>\theta+\pi/2 .
\]
Thus $x_{P[-1]}=0$. In particular $\beta(P)=0$
by shift and $\beta(I)=\beta(E)$.

Use the induction hypothesis on $I$, and
$m(E)\le2p_\theta(E)$. We obtain
\begin{align*}
 n|\beta(E)|&\le 4a(1+(n-1)w)
                    (p_\theta(E)+p_\theta(P))+a\,m(F(E))\\
 &\le 4a(1+nw)p_\theta(E)+4a(n-1)w\,p_\theta(P)\\
 &\le 4a(1+nw)p_\theta(E),
\end{align*}
as claimed.

\proofstep{Conclusion}
Decompose any object by cuts into finitely many
slices in intervals $(\theta,\theta+u]$. Each satisfies
the requirements of~\eqref{eq:thin19} for $n=N$.
Use $Nw=M+1$ and sum by additivity of mass at the
cuts and the triangle inequality for $\beta$.
\end{proof}

\subsection{The estimate before amplification}
\label{sec:c10-pre}

\sectionopening{In this subsection, we fix the classes $A$ and
$B=\Theta[D]q$ attached to $s$ segments, prove the relations of
Lemma~\ref{lem:label19}, and keep the divisors fixed as $N$ varies by
passing to a doubled group. For test categories with cohomology
functors we bound the differentiated Euler polynomial
$\beta_N(E)$ by $a\,m(F(E))$ and, using
Proposition~\ref{prop:factor19}, deduce the estimate~\eqref{eq:full19}
of order $N^s$ (Proposition~\ref{prop:pre19}).}

Return to the divisors of Subsection~\ref{sec:nullity}. For
$\tau_1,\ldots,\tau_s\in U$, $s\ge1$, put
\[
 I_j=[0,\tau_j],\qquad f_j=[I_j],\qquad
 \Sigma=\sum_j I_j,\qquad A=\prod_j f_j .
\]
In $I_j$ the brackets denote a closed segment, identified
with its support function $\max(0,\tau_j)$. The outer
brackets in $f_j$ denote its class. Fix an index $i$ and
effective divisors $D,D'$ such that $D+D'=I_i$. Set
\[
 \Theta=\prod_{j\ne i} f_j,\qquad B=\Theta[D]q,\qquad
                         \Theta q\in I_{D\wedge D'}
\]
for a polynomial $q$ in divisors. We use the ideals of
Proposition~\ref{prop:testideals}, writing the subscript
as a function to distinguish it from the indexed segments.

\begin{lemma}\label{lem:label19}
One has $B\in I_{I_i}$, and $f_jA=f_jB=0$ for every
$j$ in the algebra with the linear and empty-intersection
relations.
\end{lemma}

\begin{proof}
The opposite segment $[0,-\tau_j]$ has the same class
as $I_j$ and disjoint positive locus. This gives
$f_j^2=0$ and also $f_i[D]=0$, since $D\le I_i$.
For the ideal statement, local multiplication
\eqref{eq:localmult} gives $[D]\Theta q\in I_{D'}$
and $[D']\Theta q\in I_D$. The opposite segment to
$I_i$ also gives $f_i\in I_D$ by the empty-set rule
and the same multiplication rule. Subtracting gives
$B\in I_D$ as well. Finite union proves the assertion.
\end{proof}

We keep the divisors fixed as $N$
varies as follows. Use $U\oplus U$ and specialize by
$(u,v)\mapsto u+Nv$. A divisor on the doubled group
restricts by composition of evaluations with this map.
Superscripts $(1),(2)$ indicate the two copies.
Consequently
\[
 H^{(1)}+\Sigma^{(2)}\longmapsto h_N=H+N\Sigma,
 \qquad
       \prod_{j\ne i}[I_j^{(2)}]\,[D^{(1)}] q^{(1)}
                              \longmapsto N^{s-1}B .
\]
For the second identity evaluate a segment on a linear
functional and use $N>0$. Old divisors in $q$ are unchanged.

One can use a single filtered algebra on the doubled
group for this purpose. At a divisor $P$ take the product,
over $N\ge1$, of the old section spaces at its restrictions
$P_N$. Multiplication, central units and monotonicity hold
coordinatewise. If the original exactness
\eqref{eq:polyexact} holds after addition of a fixed
polytope $\Delta$, the product has this property after
addition of $\Delta^{(1)}$.

Indeed linear images preserve unions. For a convex
union the support of the intersection is the minimum
of the two supports and hence also commutes with this
specialization. Sums of two product subspaces are
the products of the sums by choosing decompositions
in each coordinate. Evaluation at $N$ gives the
desired homomorphism of filtered algebras. This
construction fixes the directions in the estimates.
It supplies no bound on the masses of large twists.

Consider, at the specialized divisors, test categories
as in \S\ref{sec:nullity}, with the phases and masses
of \S\ref{sec:cube}. Take $T=S^{I_i}$ and $x=x_{I_i}$
satisfying~\eqref{eq:dir}. For a fixed doubled divisor
$L$ write $E(L)=S^{L_N}E$. Suppose that there are
cohomology functors to an abelian category with
nonnegative real length additive on short exact
sequences.

Use the convention
$H^j(E[1])=H^{j+1}(E)$. Require the long exact
sequence on triangles. Write
$h^j(E)=\ell(H^j(E))$, with only finitely many nonzero
terms for each $E$, and suppose
\[
        P_E(L_N)=\sum_j(-1)^j h^j(E(L)).
\]
As before the polynomials $P_E$ are additive on triangles.
On the fixed finite list of doubled directions in use
assume that their pullbacks have total degree at most
$r$ independent of $E$, of the coefficient category and
of $N$. For each fixed translation $L$ in their integral
span, enlarged by $(D')^{(1)}$, assume
\begin{equation}\label{eq:fibrefinite19}
       \sum_j h^j(F(E)(L))\le C_L\,m(F(E))
\end{equation}
with the same uniformity. Only finitely many such
translations, specified by the proof, are needed.

\begin{proposition}\label{prop:pre19}
Under these hypotheses
\[
       \beta_N(E)=N^{s-1}(B(\partial)P_E)(0)
\]
satisfies $|\beta_N(E)|\le a\,m(F(E))$ with a common
$a$. Suppose also that the tests at each $N$ respect
the relation $B\in I_{I_i}$ of Lemma~\ref{lem:label19},
and that $T^N$ has the phase and mass bounds of
Proposition~\ref{prop:factor19} with a common $M$.
Then
\begin{equation}\label{eq:full19}
          N^s |(B(\partial)P_E)(0)|\le c\,m(E)
\end{equation}
with $c=4a(M+2)$ or any larger number.
\end{proposition}

\begin{proof}
Use $t$ for any fixed doubled translation, suppressing
the first-copy superscript on $D,D'$.
The two factorizations $x_{I_i}=x_D x_{D'}=x_{D'} x_D$
give
\begin{equation}\label{eq:fibrediff19}
 -h^{j-1}(F(E)(t))\le
 h^j(E(t+D))-h^j(E(t))
                \le h^j(F(E)(t-D')) .
\end{equation}
For the left inequality the kernel of the map induced
by $x_{I_i}$ on $H^j(E(t))$ is an image from the
preceding cohomology group of $F(E)(t)$. Its image
in degree $j$ has length at most $h^j(E(t+D))$
by factorization. For the right inequality use $x_{I_i}$
starting at $E(t-D')$ and ending at $E(t+D)$, through
$E(t)$. The cokernel in degree $j$ embeds into the
indicated group of the cone.

For functions on the doubled divisors put
$\Delta_L P(t)=P(t+L)-P(t)$. In degree at most $r$
we have
\[
       \partial_L=\sum_{a=1}^{r}(-1)^{a-1}\Delta_L^a/a
\]
by composing the exponential of the nilpotent derivative
with the logarithm.

Apply this to every derivative in
$\prod_{j\ne i}[I_j^{(2)}]\,[D^{(1)}]q^{(1)}$,
retaining one $\Delta_D$ from the displayed $D$ factor.
Expand all other differences. The chain rule now writes
$\beta_N(E)$ as a fixed finite linear combination
of first differences
$P_E(t_N+D)-P_E(t_N)$. Its coefficients and doubled
translations are independent of $N$. By
\eqref{eq:fibrediff19} and summation in $j$ the term
at $t$ is bounded in absolute value by
$(C_t+C_{t-D'})m(F(E))$, proving the first claim.
For $x_E=0$ the ideal relation gives $\beta_N(E)=0$.
Apply Proposition~\ref{prop:factor19}.
\end{proof}

The requirement on the tests in this proposition concerns
each specialization. Eventual vanishing at each fixed
stage threshold does not imply a uniform estimate on
a changing list of directions. For example, the
requirement follows if the polynomial of each object
with $x_E=0$, restricted to the old directions, is a
linear combination of translated test polynomials with
nilpotent $x_{I_i}$ from stages beyond the fixed
threshold for $B$. This follows by differentiating each
summand. The bounds on $T^N$ and~\eqref{eq:fibrefinite19}
are separate requirements even in this case.

\subsection{An additive length on a category of functors}
\label{sec:c10-freyd}

\sectionopening{In this subsection, we construct, for an additive
function $\nu$ on the heart $\mathcal H$ close to $2c\Re Z$ in the
sense of~\eqref{eq:sector19}, a functor $\Phi$ to an abelian category
with a faithful length $\ell$ such that $\ell(\Phi X)=\nu^+(X)$
(Proposition~\ref{prop:freyd19}). This is how~\eqref{eq:full19} is
used when the charge is a fixed combination of Euler
characteristics, in Theorem~\ref{thm:real19}. We work without any
filtered algebra.}

Use an
essentially small $\Q$-linear triangulated category with
the phase data of \S\ref{sec:cube}. In this subsection set
\[
   \mathcal H=(-\pi/4,3\pi/4],\qquad
   \mathcal S=(-\pi/4,\pi/4],
\]
using intervals for the corresponding full subcategories.
The first is the heart of a bounded $t$-structure.
Indeed its two defining halves are the objects
$\le3\pi/4$ and $>-\pi/4$. Shift $[1]$ lowers phases
by $\pi$, so the cut at $3\pi/4$ is precisely the
required truncation triangle, and boundedness holds
by the phase hypothesis.

We use the abelian heart
and its cohomology sequence from
\cite[Definitions~3, 7 and Theorem~8, pp.~1--2]{Achar19}.
Triangles with three terms in the heart are short exact
sequences there. Conversely the cone of a monomorphism
in the heart has only its degree-zero cohomology, the
cokernel, by the long exact sequence. Bounded truncation
identifies it with that cokernel, giving the converse.
These heart cohomology functors need not be the
cohomology used in~\eqref{eq:fibrefinite19}.

The sector $\mathcal S$ is quotient closed in $\mathcal H$.
Indeed for a quotient $X\to Q$ with kernel $K$ use the
triangle $X\to Q\to K[1]$, with $K[1]\le-\pi/4$.

Let $\nu$ be any additive real function on $\mathcal H$
satisfying
\begin{equation}\label{eq:sector19}
            |\nu(X)-2c\Re Z(X)|\le c\,m(X)
                  \qquad(c>0).
\end{equation}
Define
\[
       \nu^+(X)=\sup_{U\subset X}\nu(U),
       \qquad \nu^-(X)=\nu^+(X)-\nu(X).
\]
We have $0\le\nu^\pm(X)<\infty$, and $\nu^-(X)=0$ for
$X\in\mathcal S$. Indeed on $\mathcal S$ we have
$2\Re Z(X)\ge\sqrt2\,m(X)$, giving nonnegativity
for all quotients.

For finiteness use $t=5\pi/24$.
If $U\subset X$ with quotient $Q$, then
$r_t(U)\le r_t(X)+r_t(Q[-1])=r_t(X)$ by~\eqref{eq:rk},
since $Q[-1]>3\pi/4>t+\pi/2$. On $[-\pi/4,2\pi/3]$
one has $\cos(u-t)\ge\cos(11\pi/24)>0$, and on
$[2\pi/3,3\pi/4]$ one has $2\cos u+1\le0$.
Integrating the upper bound in~\eqref{eq:sector19} gives
\[
       \nu(U)\le \frac{3c}{\cos(11\pi/24)}\,r_t(X).
\]

\begin{proposition}\label{prop:freyd19}
There is an additive $\Q$-linear functor $\Phi$ from
$\mathcal H$ to an abelian category with finite real
length $\ell$, additive on short exact sequences and
strictly positive on nonzero objects, satisfying
\begin{align*}
      \ell(\Phi X)&=\nu^+(X),\\
      \ell(\operatorname{im}\Phi f)&=
                \nu^+(X)-\nu^+(\ker f)\qquad (f:X\to Y).
\end{align*}
It preserves kernels. On $\mathcal S$ the length equals
$\nu$ and the functor takes short exact sequences with
all terms in $\mathcal S$ to short exact sequences.
For $X,Y\in\mathcal S$ one has
\begin{equation}\label{eq:coker19}
      \ell(\operatorname{coker}\Phi f)
        =\nu(\operatorname{coker} f)+\nu^-(\ker f).
\end{equation}
\end{proposition}

\begin{proof}
\proofstep{Finitely presented functors}
Pass to a small skeleton and put
$h_X=\operatorname{Hom}_{\mathcal H}(-,X)$.
Consider contravariant additive functors to rational
vector spaces admitting a presentation
$h_X\xrightarrow{h_f} h_Y\to V\to0$, with exactness
evaluated objectwise. Each $h_X$ is projective since
a map out of it is determined freely by the image of
$1_X$, which lifts under an objectwise surjection.
All such presentations have the resolution
\[
        0\to h_{\ker f}\to h_X\to h_Y\to V\to0 .
\]

We verify that the presented functors form an abelian
category. Given $V\to V'$ with presentations by $f,f'$,
lift the map on generators to $h_g:h_Y\to h_{Y'}$.
The cokernel is presented by $(g,f'):Y\oplus X'\to Y'$.
For the kernel take $L=\ker(g,-f')$ inside $Y\oplus X'$.
The projection gives an objectwise surjection of $h_L$
onto the kernel, by the meaning of the presentation.
Its relations are the image of $h_{L\times_Y X}$,
using $f:X\to Y$. Thus kernels and cokernels are
computed objectwise, proving the assertion.

\proofstep{The length}
We have $\nu^+(X\oplus Y)=\nu^+(X)+\nu^+(Y)$.
For a subobject of $X\oplus Y$, intersect with $X$
and project to $Y$ to get the upper bound by additivity
of $\nu$. Direct sums of subobjects approaching the two
suprema give the reverse inequality. Thus we can assign
representables the values $\nu^+(X)$ and use the alternating
sum on finite representable resolutions. In particular
\[
          \ell_0(V)=\nu^+(Y)-\nu^+(X)+\nu^+(\ker f).
\]
We have $\ell_0(V)\ge0$. For each $U\subset X$ split
its value into the values of $U\cap\ker f$ and $f(U)$
and take suprema.

\proofstep{Independence of the resolution and additivity}
Two surjections from projectives $P,P'$
onto $V$ with kernels $K,K'$ have isomorphic pullbacks
$K\oplus P'\simeq K'\oplus P$, since the two projections
split. Induction on resolution length, comparing the
shortened resolutions of these two sums, proves equality
of the alternating sums. In length zero it is just
invariance on isomorphic representables, since their
isomorphism is induced by one in the heart.

For a short
exact sequence with ends $V_1,V_3$, lift a projective
surjection onto $V_3$ to the middle term and add a
projective surjection onto $V_1$. This is a surjection
onto the middle term, with its kernel in a short exact
sequence between the two end kernels, as follows by
lifting an element and correcting its image in $V_1$.
Iterate on the kernels, extending the shorter resolution
by zeros. The middle resolution thus has in each degree
the sum of the two end projectives, proving additivity.

\proofstep{The Serre quotient}
Objects of value zero form a Serre subcategory by
nonnegativity and additivity. Take the abelian Serre
quotient as in \cite[Lemma~12.10.6]{Stacks19}.
The length descends. In fact every arrow is a fraction
$f s^{-1}$ in which $s$ has kernel and cokernel of value
zero. Exactness of the quotient functor shows that a
fraction which is an isomorphism also has $f$ of this
kind. Thus isomorphic objects in the quotient have
the same value.

For additivity there, represent the
inclusion of a short exact sequence by such a fraction.
Its kernel upstairs for $f$ has value zero, and its
cokernel downstairs is represented by the cokernel
of $f$. This proves the assertion. The quotient is
$\Q$-linear since nonzero integer multiples of the
identity remain invertible, and every object of
length zero becomes zero.

\proofstep{Conclusion}
Compose $X\mapsto h_X$ with this quotient. The first
functor preserves kernels and the quotient is exact.
This gives the length and image formulas, and direct
subtraction on $\mathcal S$ gives~\eqref{eq:coker19}.
For a short exact sequence in the sector the kernel
of the last map is in $\mathcal S$, so the last
cokernel after applying $\Phi$ has length zero.
This proves exactness there.
\end{proof}

The correction in~\eqref{eq:coker19} satisfies
\[
 \nu^-(\ker f)=0\iff \nu(Q)\ge0\ \text{for every quotient $Q$ of }\ker f.
\]
This follows by subtracting the
value of a subobject from $\nu(\ker f)$.

\subsection{Exact complexes of sections}
\label{sec:kos19}

\sectionopening{In this subsection, we prove that the complexes of
sections $W(P+|J|mh)$ with the differentials $u(mv_i)$ are exact
(Proposition~\ref{prop:kos19}), and pass to the direct limit in $m$.
This is the cohomology rule used in Subsection~\ref{sec:real19} and
in the proofs of Theorems~\ref{thm:resolve19} and~\ref{thm:real19}.}

Use filtered modules $W(P)$ over a filtered algebra
as in Subsection~\ref{sec:laurent}. For this argument only
the module needs to satisfy~\eqref{eq:polyexact}.
It is enough that each piece is a submodule of a
common module, with inclusions for ordered polytopes
and with $u(v)$ translating the pieces isomorphically.
The following exactness argument uses only finitely
many segment decompositions.

\begin{proposition}\label{prop:kos19}
Let $h$ be the convex hull of $v_1,\ldots,v_t$, $t\ge1$,
and $m\ge1$ an integer. For every polytope $P$ the
cochain complex with one summand
\[
             W(P+|J|mh)\qquad
             (J\subseteq\{1,\ldots,t\})
\]
in degree $|J|$, including $W(P)$ in degree zero, is
exact for the differential adding $i\notin J$ by
\[
            (-1)^{|\{j\in J:j<i\}|} u(mv_i).
\]
\end{proposition}

\begin{proof}
\proofstep{Contraction}
Call the complex $K(P)$. The differential is well defined
by $v_i\in h$ and squares to zero by cancellation of
the two orders of addition. For $0\in C$ denote by
$\mathcal Z(C)$ the assertion that for every polytope
$P$ the transition
\[
                 H^*(K(P))\to H^*(K(P+C))
\]
is zero. If $0\in C\subseteq C'$, then $\mathcal Z(C)$
implies $\mathcal Z(C')$.

If $m(h-v_i)\subseteq C$ for some $i$, then
$\mathcal Z(C)$ holds.
Indeed one contracts the $i$-th coordinate by deleting
$i$ with the same sign and acting by $u(-mv_i)$,
using zero on subsets missing $i$.
This lands in the required piece since
\[
       P+|J|mh-mv_i\ \subseteq\ P+C+(|J|-1)mh.
\]
In the sum of the composites with the differential,
terms adding an index different from $i$ cancel by
opposite signs. Adding and deleting $i$ in the possible
order gives exactly the inclusion.

\proofstep{Doubling}
For a segment $J=[0,w]$ put $J^*=-J$ and
$U=J+J^*=[-w,w]$. Then
\begin{equation}\label{eq:two19}
  \mathcal Z(C+J),\quad\mathcal Z(C+J^*),\quad
  \mathcal Z(C+U)\quad\Longrightarrow\quad\mathcal Z(2C).
\end{equation}
For any polytope $Q$ use the short exact sequence
\[
 0\to K(Q)\to K(Q+J)\oplus K(Q+J^*)\to K(Q+U)\to0
\]
given by diagonal inclusion and difference. This follows
in each degree from~\eqref{eq:polyexact}, since adding
the common polytope preserves the union and its
intersection formula by the support-function calculation
in \S\ref{sec:laurent}.

A class starting at $P$ maps to a class at $Q=P+C$
whose two restrictions vanish. It is therefore the
connecting image of a class at $P+C+U$ by
\cite[Lemma~12.13.12]{Stacks19}, applied in the
abelian category of modules. Map this short exact
sequence to the one with $Q'=P+2C$ and segment $2J$.
The right term now increases by $C+U$. The third
hypothesis kills the preimage under this increase,
so naturality of the connecting map kills the class
at $P+2C$. This proves~\eqref{eq:two19}. Enlarging
the segment as well as $Q$ in this step is important.

\proofstep{A tree of enlargements}
Begin at $C=\{0\}$. For each unordered pair $\{i,j\}$,
branch into the three enlargements in~\eqref{eq:two19}
with $w=m(v_j-v_i)$. At a leaf orient each edge
$i\to j$ if the corresponding summand contains
$[0,m(v_j-v_i)]$, choosing either orientation in a tie.

A vertex $i$ of greatest out-degree reaches every
other vertex in at most two steps. Otherwise an
unreached vertex beats $i$ and all its out-neighbors,
contrary to maximality. Summing the chosen vectors on
a path and taking zero from all other summands proves
that $C$ contains every $m(v_j-v_i)$. By convexity
it contains $m(h-v_i)$. Thus $\mathcal Z(C)$ holds
at every leaf.

Return up the tree. If at some depth the assertion
holds with each polytope multiplied by the same power
of two, apply~\eqref{eq:two19} to that multiple of
both $C$ and $J$. This doubles the multiplier at the
preceding depth. At the root every multiple of $\{0\}$
is $\{0\}$. Thus the identity of every cohomology
group is zero, as required.
\end{proof}

On passing from $m$ to $m'\ge m$, use on the $J$ term
the multiplier
\[
              u\left((m'-m)\sum_{j\in J}v_j\right).
\]
These maps commute with the differentials by the
character law. The direct limit is exact because
any cocycle is represented at a finite stage and its
differential vanishes at some later stage, where the
cocycle is a boundary. The empty term is unchanged.
Removing it and lowering degrees by one therefore gives
cohomology $W(P)$ in degree zero and zero otherwise.
This is natural for maps commuting with translations
and preserving the section spaces.

\subsection{A sufficient realization criterion}
\label{sec:real19}

\sectionopening{In this subsection, we state sufficient hypotheses
for the passage from filtered modules to a test category
(Hypothesis~\ref{hyp:c10-real}). They keep separate the cohomological
calculation and the existence of a stability with bounds independent
of $N$. Lemma~\ref{lem:c10-positive} and
Remark~\ref{rem:c10-sector} give sufficient conditions for parts of
its third condition. The hypotheses are used in
Subsection~\ref{sec:onetwist19} and in Theorem~\ref{thm:real19}.}

Fix $H$ and $b\in\mathbb Z_{\ge0}$, and
$h_N=H+N\Sigma$ as above. Fix an additive family of
filtered modules $W$ as in Proposition~\ref{prop:kos19},
with actions and central units as in \S\ref{sec:laurent}.
Maps are module maps commuting with the action and
preserving sections.

Say a sequence is \emph{sectionwise
short exact} if it is a complex and its restrictions to
all polytope pieces are short exact. On the objects use
a numerical functional $\mu_W$ with
\[
    \ell_R W(P)=\mu_W(e^{[P]}),\qquad
               \ell_R W(P)<\infty ,
\]
where $\ell_R$ is an additive real length of modules.
The functional acts on the algebra with the linear
and empty-intersection relations. All exponentials in
finite sets of directions truncate by the nilpotence
argument of Subsection~\ref{sec:nullity}.

\begin{hypothesis}\label{hyp:c10-real}
\begin{enumerate}
\item For each $N$ take a group of divisors $G$ containing
$h_N$ and the specialized test directions. Require that
$g+nh_N$ is a polytope for each fixed $g\in G$ and all
large $n$. For a finite set of generators this follows,
for example, if all are differences of sums of summands
of $h_N$. One can arrange the latter for the old generators
by including their finitely many summands in $H$.

\item Use the graded module with piece
\[
                 W^\#(g)=\sum_{P\le g} W(P)
\]
over polytopes $P$, assigning zero to an empty sum.
It agrees with $W(g)$ for polytopes. The analogous
graded section algebra acts by addition of divisors
since products of sections have the summed bounds.
Assume a triangle-preserving functor on bounded complexes
of these graded modules, their twists and the cones in
use, taking the ordinary mapping-cone triangles to
triangles in the test category. Denote the image of
$W^\#$ by $J W$. Require that cohomology after a twist
$g$ be computed by the direct limit of the complexes
of Proposition~\ref{prop:kos19} for $h=h_N$, with the
empty term omitted and degrees lowered by one, using
the pieces at $g+|J'|mh_N$ for nonempty index sets $J'$.
For complexes take the total complex with the usual
sign on one differential. The resulting cohomology
and maps may throughout be taken in the exact quotient
of modules by the Serre subcategory of length zero
\cite[Lemma~12.10.6]{Stacks19}. The length is well
defined there since maps inverted in the quotient
have kernel and cokernel of length zero. Require
objects with all these cohomologies zero at all
twists to be zero.
\item Assume the uniform hypotheses of
Proposition~\ref{prop:pre19} and take a common $c>0$
there. Suppose vanishing outside degree zero at all
$nh_N$, $0\le n\le b$, implies membership in
$\mathcal S$. Assume the real part of the charge is
\[
               \Re Z(E)=\sum_{n=0}^b p_n P_E(nh_N)
\]
with fixed coefficients $p_n$ satisfying
$\sum p_n>0$. The phase cuts and categories can
depend on $N$. These assumptions must hold for the
objects used at the same $N$.
\end{enumerate}
\end{hypothesis}

\begin{lemma}\label{lem:c10-positive}
Suppose that in a test using the same coefficients $p_n$
there is an object of constant Euler polynomial one in
$\mathcal S$ with positive mass. Then $\sum p_n>0$.
\end{lemma}

\begin{proof}
Let $E$ be such an object. Since $E\in\mathcal S$ and
$m(E)>0$, we have $\Re Z(E)>0$. By the third condition of
Hypothesis~\ref{hyp:c10-real} and $P_E=1$,
\[
 \Re Z(E)=\sum_{n=0}^bp_nP_E(nh_N)=\sum_{n=0}^bp_n .
\]
\end{proof}

\begin{remark}\label{rem:c10-sector}
The sector condition in the third part of
Hypothesis~\ref{hyp:c10-real} follows, for instance, if
mass detects the zero object and the masses below the
lower cut and above the upper cut are bounded by a
finite constant times
$\sum_{n=0}^b\sum_{j\ne0}h^j(E(nh_N))$.
The existence of these bounds and of the test in
Lemma~\ref{lem:c10-positive} is not deduced from
sectionwise exactness.
\end{remark}

\subsection{Reduction to the phase bound for one twist}
\label{sec:onetwist19}

\sectionopening{In this subsection, we remove the separate
assumptions on the mass of $T^N$ and on the cohomology of $F$ in
Hypothesis~\ref{hyp:c10-real} when the tests come from actual
complexes. The vanishing of iterated cones of vertex sections
(Lemma~\ref{lem:vertex19}) reduces both to the phase
bound~\eqref{eq:ray19} for one twist
(Proposition~\ref{prop:diagonal19} and
Corollary~\ref{cor:replace19}). It is important here that all
finitely many divisors used by a difference operator can be specified
before $N$.}

We can take $H$ to be a sum of finitely many segments
and a point, containing each of a fixed finite collection
of old polytopes as a Minkowski summand. Indeed if a
polytope has support $P=\max(v_1,\ldots,v_l)$, $l\ge2$,
then
\[
                \sum_{a<b}\max(v_a,v_b)-P
\]
is again a polytope support. On arranging the values
in increasing order the coefficients are
$0,1,\ldots,l-2,l-2$. This expression is the maximum
over all permutations of the coefficients, since
swapping an inverted pair can only increase the value.
Thus $P$ is a summand of the sum of the pair segments.
A point may be translated out, and adding the finitely
many constructions gives the assertion.

We include
both polytopes in each difference of old divisors to
be used and the segments $I_j$ themselves. We work
in a group of divisors containing the individual segment
summands, all differences under discussion and the
divisors of the necessary vertices. Thus with $h=h_N$ we have
$h\pm g$ polytopes for every such difference $g$
of two summands, including $I_i$ and $NI_i$.
Every fixed integral combination $g$ of these
directions has $ph\pm g$ polytopal for some fixed
positive integer $p$, uniformly in $N$.

Use the second condition of
Hypothesis~\ref{hyp:c10-real}, on graded complexes, for all test objects in this
argument. Precisely, suppose each is represented by
a complex to which the stated cohomology rule and
zero detection apply, also after the twists and finite
cones of central multiplications below. Take these
multiplications and twists from the graded complexes
themselves. A vertex $w$ of a polytope $P$ gives
the central section $u(w)$ in degree $P$, acting
from $E$ to $E(P)$. For effective divisors use
$x_D=1$ in degree $D$, since $0\le D$.

\begin{lemma}\label{lem:vertex19}
The iterated cone of the central multiplications by
any fixed positive powers of all the vertex sections of
$h$ vanishes on every such object. The same is true
using the vertex sections of any summand $P$ of $h$.
For a finite family of effective $D$ with $h-D$
polytopal and with no common positive locus, it holds
for the multiplications $x_D$ as well.
\end{lemma}

\begin{proof}
\proofstep{Inverted sections}
Use the vertex list of $h$ for the cohomology rule.
For a nonempty subset $J'$ of the vertices of $h$,
the associated direct-limit term in the cohomology
rule inverts, with the respective twists, every vertex
section indexed by $J'$. Indeed multiplication by their
product advances the direct system by one and hence
is an isomorphism on the limit, with inverse given by
passing a representative at stage $m$ to stage $m+1$
in the source. Each commuting factor is invertible,
using that inverse followed by the other factors.
These are identities of complexes before any quotient
by length zero.

Fix one such vertex $v$. For a summand $P$, choose a
linear form exposing $v$ uniquely in $h$. The maximizing
faces of the two summands in $h=P+(h-P)$ are single
vertices, since their sum is $\{v\}$. Thus $u(v)$
is a product of their vertex sections. This inverts
one of the sections of $P$. In the last case some
$D$ is zero on the chosen linear form. Since $h-D\le h$
with the same maximum there, $v$ belongs also to
$h-D$. The section $u(v)$ in degree $h$ then factors
as $x_D$ times $u(v)$ in degree $h-D$. This inverts
$x_D$.

\proofstep{Vanishing of the iterated cone}
On the direct-limit term the cone of the invertible
map is contractible. Commutativity allows this factor
to be taken last, by permuting the two-term factors
with the cochain signs. Thus the iterated cone gives
zero cohomology on every such term. Filtering the
total complex by the finitely many degrees of the
section complex gives zero cohomology at every twist.
Zero detection proves the lemma.

In particular each
of these lists has no common zero in the sense of
Lemma~\ref{lem:liftkill}. Otherwise choose powers killing
a nonzero object. Successive cones of these powers
are sums of twists and shifts of the object by naturality
and the split triangle, and cannot vanish.
\end{proof}

Lemma~\ref{lem:vertex19} also gives a uniform polynomial degree bound for
the directions in use. A summand $P$ with $q$ vertices
has $\Delta_P^q P_E=0$, by additivity applied to the
$q$-fold cone, all maps having degree $P$. By the leading term of a difference, $\deg_PP_E<q$
for each of the finitely many chosen summands $P$.

This gives a total
degree bound by adding the separate bounds and
substituting linear combinations for the variables.
The same conclusion for Euler functions initially
defined only on integral combinations follows from
one-variable interpolation successively in each
variable. Use the chosen old summands and the scaled
segments, whose vertex counts are bounded independently
of $N$. In particular include $h=H+N\Sigma$ itself
in this finite list of directions.

\begin{proposition}\label{prop:diagonal19}
Retain the phase data of \S\ref{sec:cube} and the
preceding realization by complexes. Assume only
that with $u=\pi/12$ we have
\begin{equation}\label{eq:ray19}
               E>t\ \Longrightarrow\ E(h)>t-u.
\end{equation}
Then for $h\pm g$ polytopal, the twist by $g$ lowers
and raises phases by at most $u$. For every $p\ge1$
there is an $M_p$, independent of $N$ and the coefficient
category, such that
\begin{equation}\label{eq:mass19}
  m(E(g))\le M_p m(E)\qquad\text{whenever }ph\pm g
                                      \text{ are polytopes}.
\end{equation}
In particular~\eqref{eq:dir} holds with
$T=S^{I_i}$ and the required large-twist bounds hold
for $T^N$.
\end{proposition}

\begin{proof}
\proofstep{An iterated cone}
List the vertex sections of $h$ as $x_1,\ldots,x_l$.
Then $l\le l_0$ for a fixed constant $l_0$,
since a vertex of a sum is a sum of vertices and the
number of segments in the description of $h$ is fixed.
For $p$ as in the statement put
\[
     Y_0=E,\qquad
     Y_{a+1}=C(x_{a+1}^{2p}:Y_a\to Y_a(2ph))[-1].
\]
Then $Y_l=0$ by Lemma~\ref{lem:vertex19}, and $Y_a$
is built by successive extensions from
$E(2pjh)[-j]$ with multiplicities $\binom aj$ for
$0\le j\le a$. This follows inductively by rotation of
the defining triangle.

\proofstep{Phase bounds}
By taking supporting faces for a form exposing the
corresponding vertex, each section $x_{a+1}^{2p}$
splits into central sections of degrees $ph-g$ and
$ph+g$. Thus the map on $Y_a(g)$ factors through
$Y_a(ph)$. First take $p=1$ and $E>t$. Then
$Y_a(h)>t-u$ since its factors have lower bounds
\[
      t-(2j+1)u+j\pi\ge t-u .
\]
Descending from $a=l$, assume $Y_{a+1}(g)>t-u$.
For any $L\le t-u$, postcomposition with the section
on $Y_a(g)$ is injective on maps from $L$ by the
triangle, and is zero by factorization through $Y_a(h)$.
Hence $Y_a(g)>t-u$.

This gives $E(g)>t-u$ and applies
also to $-g$. If $E\le t$ and $B>t+u$, then $B(-g)>t$
so $\operatorname{Hom}(E(g),B)=0$. This proves the
upper phase bound as well.

\proofstep{Mass bounds for segments}
Let $J=[0,w]$ be one of the segment summands, written
with endpoint zero using translation. Denote its
endpoint sections by $x,y$ and put $F_J(E)=C(x_E)$.
The twofold cone of $x,y$ vanishes by
Lemma~\ref{lem:vertex19}, so multiplication by $y$
gives an isomorphism
\[
              F_J(E)\simeq F_J(E)(J)=F_J(E(J)).
\]
For a point segment both cones are zero. Additivity
of charge gives
\[
             Z(E(J))+Z(E(-J))=2Z(E).
\]

If $E$ has phases in $(\theta-u,\theta+u]$, then
$E(\pm J)$ have phases within $2u$ of $\theta$. Take
the projection of the last equality at $\theta$.
It follows that $m(E(\pm J))\le2m(E)/\cos(2u)$. Cut any object into such slices.
The sum of the original masses is its mass, and after
the twist the triangle inequality applies. Since the
point twist is an isomorphism and the number of
segments is fixed, this bounds $m(E(h))\le C m(E)$
with $C\ge1$ uniform. This also proves all the stated
direction assertions for the individual segments,
including $I_i$ and $NI_i$.

\proofstep{Mass bounds for $g$}
For an arbitrary factorization $f=de:A\to B$
through $Q$, we have
\[
                   m(A)\le m(C(f))+m(Q).
\]
Indeed apply the triangle of cones to
$A\hookrightarrow A\oplus Q\xrightarrow{(f,d)}B$.
The last map has cone $A[1]\oplus C(d)$ by a
triangular change of variables, and the first map
has cone $Q$. Applying this bound to the factorizations
through $Y_a(ph)$ gives
\begin{align*}
 m(E(g)) &\le \sum_{a=0}^{l-1} m(Y_a(ph))\\
         &\le \sum_{a=0}^{l_0-1}
                    \sum_{j=0}^a \binom aj C^{(2j+1)p}m(E).
\end{align*}
This proves~\eqref{eq:mass19}.
\end{proof}

\begin{corollary}\label{cor:replace19}
Under the preceding realization by complexes and
\eqref{eq:ray19}, suppose the real charge has the
stated form $\Re Z(E)=\sum_{n=0}^b p_n P_E(nh)$,
with fixed coefficients and $\sum p_n>0$.
Then $|\beta_N(E)|\le a\,m(F(E))$ in
Proposition~\ref{prop:pre19} holds with a uniform
$a$, without~\eqref{eq:fibrefinite19}.
Thus the support condition on the tests there gives
\eqref{eq:full19}.
\end{corollary}

\begin{proof}
Put $F_D(E)=C(x_D:E\to E(D))$. On this cone $x_D$
is null-homotopic. In the cochain convention
$d(b,a)=(db+x_Da,-da)$ the homotopy into the twisted
cone sends $(b,a)$ to $(0,b)$. Since $x_{I_i}=x_Dx_{D'}$,
$F_D(E)[1]$ is a summand of $F(F_D(E))$. The two
cone functors commute by interchanging the factors
of the two-term complexes with the cochain signs.
Consequently, for a suitable fixed $p$,
\[
      m(F_D(E))\le m(F_D(F(E)))
                    \le (1+M_p)m(F(E)).
\]

Put $p_*(X)=\sum_{n=0}^b p_n X^n$. Invert this
polynomial modulo $(X-1)^{r+1}$ by the finite geometric
series at its nonzero constant term in $X-1$, writing
$\sum_j q_j X^j$ for a polynomial inverse. Translation
by $h$ minus the identity has $(r+1)$-st power zero
on the Euler functions in the relevant directions.
It follows for $Y=F_D(E)$ and every fixed translation
$t$ in the proof of Proposition~\ref{prop:pre19} that
\[
 P_E(t_N+D)-P_E(t_N)
       =P_Y(t_N)=\sum_j q_j\Re Z\big(Y(t_N+jh)\big).
\]
Each term is bounded by a fixed multiple of $m(F(E))$
by~\eqref{eq:mass19}, enlarging $p$ for the finitely
many divisors if necessary. The finite difference
expansion of that proposition proves the assertion.
\end{proof}

\subsection{One localization for all the dilations}
\label{sec:charts19}

\sectionopening{In this subsection, we make the support test in
Corollary~\ref{cor:replace19} independent of $N$: the localized
complexes computing cohomology with $h_N$ are the same for all $N$
(Proposition~\ref{prop:chart19}). We also produce central units of
every degree on the charts. The charts are used in
Subsection~\ref{sec:ray19}. We work with rational polytopes.}

Use a common
group of divisors $G$ in the original space containing
$H,\Sigma$, the specified directions, and the
vertices needed below. Take the same graded algebra
$\mathcal A^\#$ at every $N$, with piece at a divisor
$g$ equal to the sum of $\mathcal A(P)$ over
polytopes $P\le g$. We use complexes of graded
modules over this algebra. Twisting by $g$ reads
degree $g$ in degree zero. All localizations below
invert central homogeneous elements.

\begin{proposition}\label{prop:chart19}
For each complex and each twist, the complexes of
localized terms computing cohomology with $h_N$
are canonically the same for all $N\ge1$. This
identification is natural for maps, twists and
multiplication by homogeneous central sections.
In particular consider a category of such complexes
localized by inverting maps whose cones have zero
cohomology at all twists, with the coefficient
length and its zero convention fixed. The category,
its Euler functions and nilpotence tests for $x_D$
are unchanged by replacing $h_1$ by $h_N$.
\end{proposition}

\begin{proof}
\proofstep{Vertices of $h_N$}
Index the vertices of $h_N$ by pairs $(a_l,b_l)$
of vertices of $H,\Sigma$ simultaneously exposed
by a single linear form. The vertex is $a_l+Nb_l$.
For a positive dilation, uniqueness of the maximum
on the sum holds exactly when it holds on both
summands. Distinct such pairs remain distinct,
since any other decomposition of the same vertex
must maximize the same form in both summands.
Write $z_l=u(a_l)$ in degree $H$, $y_l=u(b_l)$
in degree $\Sigma$, $x_{N,l}=z_l y_l^N$.
For $J\ne\varnothing$ let $x_{N,J}$ be the product
over $l\in J$.

\proofstep{Localizations}
For a graded module $M$ the $J$ term in the
cohomology calculation at $g$ is
\[
       \varinjlim_m M_{g+m|J|h_N}
                  =\big(M[x_{N,J}^{-1}]\big)_g .
\]
Indeed an element at stage $m$ gives the fraction with
denominator $x_{N,J}^m$. The transition is multiplication
by $x_{N,J}$ and the eventual equality relation is
precisely equality of fractions, including when a
multiplier has a kernel. The arrows adding a vertex
are localization with the cochain signs, by the
differential of Proposition~\ref{prop:kos19}.
But
\[
 x_{N,l}=x_{1,l} y_l^{N-1},\qquad
 x_{1,l}^N=x_{N,l}z_l^{N-1}.
\]
Thus inverting either of $x_{N,l}$, $x_{1,l}$ inverts
the other, and $M[x_{N,J}^{-1}]=M[x_{1,J}^{-1}]$.
The unique reciprocal identifications respect all
the restriction maps. This proves the assertion
for complexes as well. The class of maps to be inverted
is the same, so the universal property of localization
identifies the two categories with their given actions.
\end{proof}

Consequently if a fixed stage for the old divisors tests
$B\in I_{I_i}$ on these categories for the allowed
coefficients, it suffices to use that stage at every
$N$. The nilpotent objects and the polynomial on the
old divisors are unchanged. If the coefficient category
can vary, the fixed stage must include each such choice.
The comparison has no implication for different
realizations with unrelated localizations.

On a chart indexed by $J$ suppose $ph\pm g$ are
polytopes for some $p>0$, and write $h=h_N$.
There is a central homogeneous unit of degree $g$.
Indeed take $l\in J$ and an exposing form for its
vertex $v_l$. Let $w_\pm$ be the corresponding
vertices of $ph\pm g$, so $w_++w_-=2pv_l$. Then
$u(w_+)x_{N,l}^{-p}$ and $u(w_-)x_{N,l}^{-p}$ are
inverse units of degrees $g,-g$.

If this holds for all $g$, modules on the chart can
be recovered from degree zero. For the localized
graded algebra $B$ and a graded module $M$ the map
\[
                    B_g\otimes_{B_0} M_0\to M_g
\]
is an isomorphism with inverse $m\mapsto u_g\otimes
u_g^{-1}m$ for any such unit $u_g$. The isomorphism
is natural under further localization since the
multiplication map is natural.

\subsection{A uniform resolution over a polynomial ring}
\label{sec:ray19}

\sectionopening{In this subsection, we give an explicit finite
resolution of the diagram $\mathcal B$ on the coordinate charts of
Subsection~\ref{sec:charts19}, with twists bounded by $2d+1$
independently of $N$ (Theorem~\ref{thm:resolve19}). It uses the
exactness of Proposition~\ref{prop:kos19} and Beilinson's resolution
of the diagonal, and applies also when the spaces of sections are
infinite-dimensional; there is no assertion of a finite bound on
their dimensions. The resolution is used in
Subsection~\ref{sec:ordered21}.}

Index the vertices of $h=h_N$ by $0,\ldots,d$,
where $d$ is fixed by Proposition~\ref{prop:chart19}.
Put $S=\Q[X_0,\ldots,X_d]$, with the usual grading.
On the graded vector space
\[
                  A=\bigoplus_{n\in\mathbb Z}
                                    \mathcal A^\#(nh)
\]
let $X_l$ act by the vertex section of index $l$.
For nonempty $J\subseteq\{0,\ldots,d\}$ put
$X_J=\prod_{l\in J}X_l$,
$R_J=(S[X_J^{-1}])_0$. On this system of rings
use the diagrams
\[
     \mathcal O(a)_J=(S[X_J^{-1}])_a,\qquad
      \mathcal B(a)_J=(A[X_J^{-1}])_a,\qquad
         \mathcal B=\mathcal B(0).
\]
All restriction maps are localization. For example
on a chart with $i\in J$ the ring is polynomial in
the coordinates $X_l/X_i$, $l\ne i$, with those
indexed by $J\setminus\{i\}$ inverted, and $X_i^a$
is a basis for $\mathcal O(a)_J$.

All diagrams used
below have the property that restriction to a
larger index set is obtained by extension of scalars.
Tensor products of diagrams are taken over the
respective $R_J$, and twisting by $a$ tensors by
$\mathcal O(a)$. Thus the notation $\mathcal B(a)$
agrees with twisting.

Write $\Gamma$ and $H^q$ for
the kernel in degree zero and the cohomology in degree
$q$ of the finite alternating restriction complex
with the singleton terms in degree zero. We use only
this definition, so short exact sequences of diagrams
give long exact sequences by the ordinary cochain
calculation.

For the coefficient algebra assume the exactness
\eqref{eq:polyexact} after addition of a fixed
polytope $\Delta$, included as a summand of $H$.
Thus $W(P)=\mathcal A(\Delta+P)$ has the required
exactness for all $P$, and $nh-\Delta$ is a polytope
for $n\ge1$. Applying Proposition~\ref{prop:kos19}
at $nh-\Delta$ and passing to the localized terms proves
\begin{equation}\label{eq:regular19}
    \Gamma(\mathcal B(n))=\mathcal A(nh),\qquad
            H^q(\mathcal B(n))=0\quad(q>0,\ n\ge1).
\end{equation}
Indeed all the terms in the unlocalized complexes read
$\mathcal A((n+|J|m)h)$, so their limits after omitting
the empty term are exactly the diagrams above.

Fix $V=\Q^{d+1}$ with its ordered basis. Let
$\mathcal L=\mathcal O(-1)$ be the line in
$V\otimes\mathcal O$ included by the column $(X_l)_l$.
On chart $i$ this gives the vector $(X_l/X_i)_l$.
Put $\mathcal Q=(V\otimes\mathcal O)/\mathcal L$,
locally free of rank $d$ since the $i$-th component
of this vector is one. A superscript $\vee$ denotes
the diagram of linear duals over the chart rings.

\begin{theorem}\label{thm:resolve19}
Put $m=d+1$ and
\[
      V_j=\Gamma(\mathcal B(m)\otimes
                  {\textstyle\bigwedge^j}\mathcal Q^\vee).
\]
The diagram $\mathcal B$ has a resolution exact on every
chart, with term
\[
                   V_j\otimes_{\Q}\mathcal O(-m-j)
       \qquad\text{in degree }-j,\quad 0\le j\le d.
\]
In particular all twist indices in its terms have
absolute value at most $2d+1$, independently of $N$.
\end{theorem}

\begin{proof}
\proofstep{Acyclicity}
We first verify that for $0\le j\le d$ the diagram
$\mathcal B(m)\otimes\bigwedge^j\mathcal Q^\vee$
has zero positive cohomology. For $j=0$ this is
\eqref{eq:regular19}. For $j\ge1$ the determinant
pairing and the chosen volume form on $V$ give
\[
          \bigwedge^j\mathcal Q^\vee\simeq
                     \mathcal O(-1)\otimes
                       \bigwedge^{d-j}\mathcal Q .
\]
For $a=d-j$ the latter exterior power has a resolution
with terms
\[
                \mathcal L^{\otimes i}\otimes_{\Q}
                              \bigwedge^{a-i}V ,
                               \qquad 0\le i\le a .
\]
The maps take one line factor and wedge it into the
exterior power. Indeed locally split off this line
in $V\otimes\mathcal O$. Each summand without a line
in its exterior factor maps isomorphically to the
summand with a line in the next term, leaving the
claimed quotient at the end. This verifies exactness
after arbitrary tensoring as well. Twisting by $-1$
and tensoring with $\mathcal B(m)$ leaves terms
with twists $m-1-i\ge j\ge1$. They are acyclic in
positive degrees by~\eqref{eq:regular19}. By the
successive short exact sequences of the resolution
the same holds at its quotient.

\proofstep{The Koszul complex on the product}
We use Beilinson's resolution of the diagonal,
as in \cite[Theorem~4.1, p.~24]{Beil19} over the field
$\Q$, with the two factors exchanged. In that notation
the twisted cotangent bundle is $\mathcal Q^\vee$,
the kernel of the evaluation $V^\vee\otimes\mathcal O
\to\mathcal O(1)$. We verify the construction directly
to include tensoring with arbitrary chart modules.

Use two copies of the chart system, with subscripts
$x,y$. Over the product chart indexed by $I,J$ take
the tensor product over $\Q$ of the two coordinate
rings. Project the line $\mathcal L_y$ to
$\mathcal Q_x$. The associated Koszul complex has
degree $-j$ term
\[
   \bigwedge^j\mathcal Q_x^\vee
                 \boxtimes\mathcal O_y(-j),
\]
with differential given by contraction with this
projection. Here $\boxtimes$ means the tensor
product over $\Q$ on the product chart.
Tensor on the $x$ side by $\mathcal B(m)$.
This complex is exact except in degree zero where
its quotient is $\mathcal B(m)_{I\cup J}$, with
both chart rings acting by restriction.

\proofstep{Exactness of the Koszul complex}
To check this directly take first $I=\{i\}$,
$J=\{l\}$, normalizing coordinates by $x_i=y_l=1$.
The equations for the projection to vanish are
\[
                    y_a-x_a y_i\qquad(a\ne i).
\]
If $i=l$ these simply eliminate the other $y$ variables.
If $i\ne l$, first eliminate $y_a$ for $a\ne i,l$
and then use $1-x_l y_i$. Each elimination by
a monic linear polynomial is injective on polynomial
modules, with quotient given by substitution. The last
multiplier $1-x_l y_i$ is injective even on polynomial
modules with torsion, by considering the lowest nonzero
coefficient. Its quotient inverts $x_l$, with $y_i$
acting as the inverse, by the two mutually inverse
substitutions.

These successive injections prove the
Koszul assertion by induction, taking the cone of the
next multiplication on the preceding complex and
using its cohomology sequence. The other charts follow
by localizing more coordinates, which preserves
exactness by clearing denominators. Everything is
compatible with restriction since the quotient map
is restriction to the diagonal $x=y$ in homogeneous
coordinates.

\proofstep{The double complex}
Fix a target chart $J$ and take the alternating
restriction complex in $x$ of each of the resulting
terms. The resulting finite double complex has two
descriptions. Computing in the Koszul direction leaves
the alternating complex on $\mathcal B(m)_{I\cup J}$.
Its augmentation by $\mathcal B(m)_J$ is exact, with
contraction given by inserting any fixed $l\in J$
in $I$, using the insertion sign and zero for a
repeated index. This works because adjoining $l$
does not change $I\cup J$. Computing instead in
the restriction direction leaves only degree zero,
by the acyclicity just proved and exactness of
tensoring vector spaces over $\Q$. The surviving
terms are $V_j\otimes_\Q\mathcal O(-j)_J$.

For the comparison, inclusion of the degree-zero
restriction kernels in the total complex, and projection
of the total complex to the degree-zero Koszul
quotients, both induce cohomology isomorphisms.
Indeed their cones are filtered by finitely many rows
or columns, each acyclic, so this follows from short
exact sequences of complexes. Use the usual minus sign
on alternate rows in forming the total differential.
The two identifications are natural on the target
charts. We obtain a resolution of $\mathcal B(m)$
and twisting back gives the asserted resolution.
\end{proof}

The bound is a bound for the degrees over the polynomial
ring of central coordinates. Neither the number of
generators nor the size of the cohomology of an arbitrary
module is bounded by this argument. In particular the
resolution alone gives no phase cuts.

\subsection{The realization functor}
\label{sec:c10-real}

\sectionopening{In this subsection, we combine
Proposition~\ref{prop:freyd19} with the estimate~\eqref{eq:full19}
to construct, for each $N$, an additive functor $\Phi_N$ on filtered
modules with length $\mu_W(z_N)$, $z_N=p(e^{[h_N]})+N^sB$
(Theorem~\ref{thm:real19}). Its limit as $N\to\infty$ is studied in
Subsection~\ref{sec:lim19}.}

In Theorem~\ref{thm:real19} one can use either
Hypothesis~\ref{hyp:c10-real} or its version
with the uniform estimates of
Proposition~\ref{prop:pre19} derived in
Subsection~\ref{sec:onetwist19}. In the
latter case the support requirement on the tests,
the phase data including~\eqref{eq:ray19}, the real
charge and the cohomology criterion for membership
in $\mathcal S$ remain hypotheses.

\begin{theorem}\label{thm:real19}
Under the preceding hypotheses put
\[
 p(X)=2c\sum_{n=0}^b p_n X^n,\qquad
          z_N=p(e^{[h_N]})+N^s B .
\]
There is for each $N$ an additive functor $\Phi_N$ of
the given filtered modules to an abelian category with
faithful finite real length such that
\begin{enumerate}
\item $\ell(\Phi_N W)=\mu_W(z_N)$,
\item $\Phi_N f$ is monic if $f$ is injective on the
single section space $W(bh_N)$ of its source,
\item sectionwise short exact sequences become short
exact sequences.
\end{enumerate}
The polynomial $p$, satisfying $p(1)>0$, and $H,b$
are fixed before $N$. The same conclusion holds with
$-B$ in place of $B$.
\end{theorem}

\begin{proof}
The direct-limit calculation gives
$H^0(JW(P))=W(P)$ and zero other cohomology for every
polytope $P$ in the group of divisors. Here $JW(P)$ denotes
the twist of $JW$. Hence
\[
                P_{JW}(g)=\mu_W(e^{[g]})
\]
for all divisors in the test, by polynomiality in $n$
after replacing $g$ by $g+nh_N$ and evaluating back
at zero. The identity holds on their real span by
polynomial interpolation on integral combinations.

\proofstep{The length}
In particular the objects $JW$ belong to $\mathcal S$.
Take
\[
           \nu(E)=2c\Re Z(E)+N^s(B(\partial)P_E)(0).
\]
It is additive on the heart by the triangle identity,
and~\eqref{eq:full19} gives~\eqref{eq:sector19}.
Thus we may take the composite of $J$ with the functor
of Proposition~\ref{prop:freyd19} on these objects.
The length formula follows by differentiating the
displayed exponential identity.

\proofstep{Monomorphisms}
If $f$ is injective on $W(bh_N)$ it is injective on
$W(nh_N)$ for $0\le n\le b$. Multiply by the unit
$u((b-n)v)$ for any vertex $v$ of $h_N$ to see this.
The cohomology exact sequence of its cone now gives
vanishing off degree zero at these twists. The cone
therefore lies in the sector and the map is monic
in the heart. Applying the kernel assertion proves
the second claim.

\proofstep{Exactness}
For a sectionwise short exact sequence, at every
fixed twist and in each nonempty subset of the
complexes computing cohomology, the three terms
are exact for all sufficiently large $m$. Indeed the
corresponding divisor is then a polytope. Thus the
total complex of the three-term sequence is acyclic
after passage to the limit. To see this directly,
filter it by the finitely many cochain degrees of the
section complex. The successive quotients are the
termwise exact sequences, shifted, so the assertion
follows by their cohomology sequences.

Up to shift this total complex computes the cohomology
of the cone of the natural map from the first cone to
the third object. The zero-detection assumption gives
a triangle on the three images. Exactness in the sector
proves the last claim. Finally changing the sign of
$B$ preserves all bounds.
\end{proof}

\subsection{The limiting length and the segment parameters}
\label{sec:lim19}

\sectionopening{In this subsection, we normalize the lengths of
Theorem~\ref{thm:real19} by $p(1)N^s$ and pass to the limit
(Proposition~\ref{prop:limit19}). On the limit objects $\mathcal W(P)$
the segments act by commuting endomorphisms $C_j$, and under the lower
bound~\eqref{eq:lower19} every nonzero polynomial in the $C_j$ acts
invertibly (Theorem~\ref{thm:unit19}). The limit objects are used in
Corollary~\ref{cor:field20}.}

For a fixed $W$ include all translates
$W_P(Q)=W(P+Q)$ in the given family, with central
translations, inclusions and the corresponding maps of
sums. These translates satisfy~\eqref{eq:polyexact}
by the support calculation, and we take
$\mu_{W_P}(v)=\mu_W(e^{[P]}v)$. Write $\mu=\mu_W$.
Use a single functor $\Phi_N$ for the whole family at
each $N$ and write
\[
   p(X)=\sum_{n=0}^b a_n X^n,\qquad
   \gamma=\sum_{n=0}^b a_n n^s e^{n[H]},
   \qquad
   \lambda(v)=\frac{\mu((A\gamma+B)v)}{p(1)} .
\]

\begin{proposition}\label{prop:limit19}
For every fixed polytope $P$,
\begin{equation}\label{eq:limit19}
     \lim_{N\to\infty}\frac{\ell(\Phi_N W_P)}{p(1)N^s}
                               =\lambda(e^{[P]})\ge0.
\end{equation}
The same calculation applies to $-B$. In particular
$\mu(A\mathcal R)=0$ implies $\mu(B\mathcal R)=0$, where $\mathcal R$
denotes the algebra of classes in use, generated by the
divisors of polytopes.
\end{proposition}

\begin{proof}
Since $f_i^2=0$,
\[
 p(e^{[h_N]})=\sum_{n=0}^b a_n e^{n[H]}
                                \prod_{j=1}^s(1+nN f_j).
\]
Its coefficient of $N^s$ is $A\gamma$. Divide the
length formula of Theorem~\ref{thm:real19} by
$p(1)N^s$ and pass to the limit. If $\mu(A\mathcal R)=0$,
use both signs to get $\mu(B e^{[P]})=0$ for every
$P$. Taking $P=\sum l_j P_j$ with arbitrary nonnegative
integers $l_j$ and extracting the coefficient of
$\prod l_j$ gives the last claim. This is the first
alternative of \S\ref{sec:defect} if
$\mu(v)=\chi(e^{D_0}v)$ since $e^{D_0}$ is a unit.
\end{proof}

Here and below a limit of objects has a precise categorical
meaning. Use the category of sequences $Y_N$ in the target
categories of $\Phi_N$ with
$\sup_N\ell(Y_N)/(p(1)N^s)<\infty$, and coordinatewise maps. This
is abelian since kernels and cokernels preserve the bound.
Give the sequences the length
\[
      \lim_{\mathcal U}\ell(Y_N)/(p(1)N^s)
\]
for a free ultrafilter $\mathcal U$ on the positive
integers.

A maximal proper filter extending the cofinite
one exists by the maximality principle applied to chains,
and selects one side of every partition into two parts.
Bisection of a bounded interval gives the unique limit.
Intersecting neighborhoods proves additivity of these
limits and agreement with ordinary limits when they
exist. Quotient by the Serre subcategory of length zero
as in Proposition~\ref{prop:freyd19}. In this quotient
write $\mathcal W(P)$ for the object represented by
$\Phi_N W_P$.

Inclusions of polytopes induce monomorphisms by
Theorem~\ref{thm:real19}. For a convex union the
sequence from the intersection to the direct sum
to the union is sectionwise short exact, hence
exact also on the limit objects. Moreover
\[
                \mathcal W(P)\longrightarrow
                        \mathcal W(P+I_j)
\]
is an isomorphism. Indeed the length difference is
$\lambda(e^{[P]}f_j)=0$ by Lemma~\ref{lem:label19}.
Use its inverse after multiplication by $u(\tau_j)$
to define the endomorphism $C_j$ of $\mathcal W(P)$.

The multiplication itself is injective on every
section and thus also an isomorphism in the limit.
We have $C_jC_l=C_lC_j$, by putting the two
orders of multiplication into $P+I_j+I_l$ and
using the same inclusion isomorphism. Likewise
they commute with the inclusions for increasing $P$.

A direct criterion for all rational polynomial
denominators is Lemma~\ref{lem:params}. We require
the following quantitative form of one side of the
sector condition. For cones $K=C(Jf)$ of filtered
module maps in use assume
\begin{equation}\label{eq:lower19}
    m(L_{-\pi/4}K)
            \le C_0\sum_{n=0}^b\sum_{j<0}
                              h^j(S^{nh_N}K)
\end{equation}
with $C_0$ independent of $N$. We will need only
$j=-1$. For each individual polynomial the constant
may also depend on that polynomial and on $P$.
There is no assumption on the values of the
endomorphisms $C_j$ in this estimate.

\begin{theorem}\label{thm:unit19}
Under~\eqref{eq:lower19}, every nonzero
$g\in\Q[X_1,\ldots,X_s]$ acts by an isomorphism
$g(C_1,\ldots,C_s)$ on $\mathcal W(P)$.
More precisely put $d=\max_j\deg_{X_j}g$ and
\[
        f_g:W_P\longrightarrow W_{P+d\Sigma},
        \qquad f_g=g(u(\tau_1),\ldots,u(\tau_s)).
\]
If $C_0$ is uniform over these maps, then
\[
 \frac{\ell(\ker\Phi_Nf_g)+\ell(\operatorname{coker}\Phi_Nf_g)}
      {p(1)N^s}=O_P(d/N)\qquad(1\le d\le N),
\]
independently of the coefficients.
\end{theorem}

\begin{proof}
\proofstep{Sections}
The map is a filtered module map since its terms
are central translations in $d\Sigma$. A nonzero
constant acts invertibly, so take $d\ge1$.
We first bound the defect of its restriction to
one of the original sections. Write $Q=P+nH$,
$L=nN$ and $D=L+d$. Then this map is
\[
                  W(Q+L\Sigma)\to W(Q+D\Sigma).
\]
The target is spanned by translates
\[
  \left(\prod_j u(\tau_j)^{e_j}\right) W(Q+\Sigma),
                      \qquad 0\le e_j<D .
\]
Indeed subdivide each $D I_j$ into unit segments one
direction at a time and apply~\eqref{eq:polyexact}
to successive convex unions. This argument is valid
also for dependent or zero directions.

Let $\alpha$ be the lexicographic leading exponent
of $g$. In the cokernel each translate indexed by
$\alpha+e$, $0\le e_j<L$, is a sum of earlier ones.
Indeed apply $g$ to the translate indexed by $e$ of
the same vector in $W(Q+\Sigma)$, which lies in the
source since $e_j+1\le L$. Divide by the nonzero
rational leading coefficient. All resulting indices
are in the target grid. Induction in this finite
order gives
\begin{equation}\label{eq:gridloss19}
 \ell_R(\operatorname{coker} f_g|_{nh_N})
           \le \big((nN+d)^s-(nN)^s\big)\ell_R W(P+nH+\Sigma).
\end{equation}
For $n=0$ no reduction is needed. The same bound
applies to the kernel, since the source is contained
in the target as a section space. In particular
each bound is $O_P(dN^{s-1})$ for $d\le N$.

\proofstep{The kernel}
For $K=C(J f_g)$ the group $H^{-1}(S^{nh_N}K)$
is the kernel just bounded and all lower groups vanish,
by Proposition~\ref{prop:kos19} and the cohomology
sequence. In the heart the kernel $U$ of $Jf_g$
satisfies $U[1]\simeq L_{-\pi/4}K$. In fact the
heart cohomology of $K$ consists of the kernel in
degree $-1$ and the cokernel in degree zero. Its
truncation triangle is this cut, by the defining
phase bounds and uniqueness. Hence
\[
  \ell(\ker \Phi_N f_g)=\nu^+(U)
       \le\frac{3c}{\cos(11\pi/24)}m(L_{-\pi/4}K)
       \ll_P dN^{s-1}
\]
by~\eqref{eq:lower19} and~\eqref{eq:gridloss19}.

\proofstep{The cokernel}
The cokernel length differs from this kernel length
by
\[
    \mu\big(e^{[P]}(e^{d\sum f_j}-1)z_N\big).
\]
Here $\mu\big(e^{[P]}(e^{d\sum f_j}-1)N^sB\big)=0$,
since $f_jB=0$ (Lemma~\ref{lem:label19}). In the $a_n$ term of the
polynomial, the coefficient of each product of $l$
distinct $f_j$ changes by
$(nN+d)^l-(nN)^l$, which is zero for $l=0$ and
at most $l d((b+1)N)^{l-1}$ for $1\le l\le s$.
This gives the same bound on the difference in
absolute value. Normalizing proves the estimate.

For a fixed polynomial both defects thus vanish in
the quotient. Identifying the target by the inclusion
isomorphism gives exactly $g(C_1,\ldots,C_s)$, by
additivity and the commuting multiplication diagrams.
\end{proof}

In particular every nonzero $\mathcal W(P)$ has an
action of the field $\Q(X_1,\ldots,X_s)$ by these
endomorphisms. For a matrix $M$ over this field,
\[
 \ell\big(\operatorname{im}(M:\mathcal W(P)^n\to\mathcal W(P)^m)\big)
     =\rank(M)\,\lambda(e^{[P]}).
\]
This
follows by row and column reduction, since invertible
elementary matrices give isomorphisms of the sums.

The same assertions hold if~\eqref{eq:lower19}
is replaced by the weaker test on the cones in the proof
\[
 r_{-19\pi/24}(K)\le
      C_0\sum_{n=0}^b\big(h^{-1}+h^0\big)(S^{nh_N}K).
\]
Indeed, the bound for $\nu^+(U)$ just before
Proposition~\ref{prop:freyd19} uses only $r_{5\pi/24}(U)$.
This equals $r_{-19\pi/24}(K)$ by the shift and cut
since the interval of the cosine bound ends at $-7\pi/24<-\pi/4$.
Both cohomology terms have the grid bound, and the
stronger test implies this one by positivity.

This proves a rational function calculation within
the category. It does not give independent translates
of coefficients in an ambient ranked ring.

\subsection{What can be obtained from sections alone}
\label{sec:interval19}

\sectionopening{In this subsection, we realize the lengths and the
sectionwise exact sequences of Theorem~\ref{thm:real19} directly by
interval quotients of sections, without phase data, and compute which
injections the construction preserves
(Proposition~\ref{prop:interval19}). This separates a numerical
positivity question from a functorial one. We also show that these
functors cannot be used for the segment parameters of
Subsection~\ref{sec:lim19}.}

Use the notation of Lemma~\ref{lem:label19}. Suppose
only that the filtered sections are increasing with
finite lengths
$\ell_R W(P)=\mu_W(e^{[P]})$ as in
Subsection~\ref{sec:real19}, in a common symbol algebra.
Keep the given class $B=\Theta[D]q$.
We do not need the support condition on $q$ for
Proposition~\ref{prop:interval19}. We use $f_j^2=f_i[D]=0$ and that
the exponential series truncate on the finite sets
of directions involved.

\begin{proposition}\label{prop:interval19}
There are a polytope $H$ and $c>0$, independent of
$N$ and $W$, such that both signs admit additive
functors $\Psi_N^\pm$ to abelian categories with
faithful finite length satisfying
\begin{equation}\label{eq:interval19}
        \ell(\Psi_N^\pm W)
          =\mu_W\big(c e^{[H+N\Sigma]}\pm N^s B\big).
\end{equation}
These functors preserve sectionwise short exact
sequences. In particular
\[
       |\mu_W(e^{[P]}B)|\le c\,\mu_W(A e^{[H+P]})
                       \quad\text{for all polytopes }P .
\]
They preserve injections on $W(H+N\Sigma)$ subject
to a further intersection condition specified below.
\end{proposition}

\begin{proof}
\proofstep{A difference expression}
Choose polytopes $P_0,Q_0$ with $D=P_0-Q_0$.
Then $Q_0\subseteq P_0\subseteq Q_0+I_i$. There is
a finite expression
\begin{equation}\label{eq:diffint19}
       [D]q=\sum_d a_d(e^{[P_d]}-e^{[Q_d]}),\qquad
       P_d=P_0+R_d,\qquad Q_d=Q_0+R_d
\end{equation}
with polytopes $R_d$.

Indeed $e^{[P_0]}-e^{[Q_0]}=[D]U$ where
\[
          U=e^{[Q_0]}\sum_{l\ge0}\frac{[D]^l}{(l+1)!}
\]
is a unit by nilpotence. Every polynomial in the
finitely many divisors is a finite linear combination
of exponentials of polytopes. For each polytope
$L$ use the terminating logarithm of $e^{[L]}$
to express $[L]$ in powers of $e^{[L]}$, write all
other divisors as differences, and multiply. Apply
this to $U^{-1}q$.

\proofstep{Chains of inclusions}
Choose $H$ containing every $Q_d$. It can also meet
the earlier summand requirements by adding to the
prescribed sum of segments a sufficiently large
rational box in the finite span. Put $h=H+N\Sigma$.
For each $d$ and each subset $S$ of the indices other
than $i$ set
\[
     V_S=N\sum_{j\in S}I_j,\qquad
     L_n=Q_d+V_S+nI_i,\qquad U_n=P_d+V_S+nI_i .
\]
Use the chain of inclusions
\[
       L_0\subseteq U_0\subseteq L_1\subseteq U_1
         \subseteq\cdots\subseteq U_{N-1}\subseteq L_N
         \subseteq h .
\]
As $f_i[D]=0$, we have
\[
 e^{[U_n]}-e^{[L_n]}=e^{[V_S]}(e^{[P_d]}-e^{[Q_d]}).
\]
Expanding $N^{s-1}\Theta=\prod_{j\ne i}(e^{N f_j}-1)$
gives
\[
  N^s B=\sum_{d,S}\alpha_{d,S}
             \sum_{n=0}^{N-1}(e^{[U_n]}-e^{[L_n]}),
       \qquad \alpha_{d,S}=(-1)^{s-1-|S|}a_d .
\]

\proofstep{The functors}
Set $c=1+\sum_{d,S}|\alpha_{d,S}|$. Include one
copy of $W(h)$ with weight one. For the desired
sign use $a=\pm\alpha_{d,S}$ in each chain. For
$a>0$ include, with weight $a$ on each entry,
\[
           W(h),\qquad W(U_n)/W(L_n)\quad(0\le n<N).
\]
For $a<0$ include, with weight $-a$ on each entry,
\[
        W(L_0),\qquad W(L_{n+1})/W(U_n)\quad(0\le n<N),
                 \qquad W(h)/W(L_N).
\]
Omit zero weights. Take the finite product of the
categories of modules of finite length for the given
length function, use the weighted sum of the lengths,
and quotient by its zero subcategory as in
Proposition~\ref{prop:freyd19}. A section-preserving
map acts on every displayed quotient. The sums of
lengths telescope to~\eqref{eq:interval19}.

Exactness
on sectionwise short exact sequences follows by
taking the quotients of the short exact sequences
at two nested pieces, using injectivity of the
three inclusions. Applying the formula to the
translated filtration $W_P$ and dividing by $N^s$
gives the inequality in the limit, since
$e^{[h]}=e^{[H]}\prod(1+N f_j)$.

\proofstep{Injections}
Suppose $f:X\to Y$ is injective on $X(h)$.
For each quotient indexed by $L\subseteq U$ in the
chosen list the kernel of its induced map is
\[
        \frac{f(X(U))\cap Y(L)}{f(X(L))} .
\]
The full kernel length is exactly the sum of the
lengths of these defects with the indicated weights.
Thus vanishing of each defect in length is necessary
and sufficient for the map to become monic.
\end{proof}

In particular the last implication of
Proposition~\ref{prop:limit19} for monotone section
lengths needs no phase assumption. The proposition
above does not settle vanishing of $\mu_W(Bz)$ for
every $z$ with $Az=0$ when $\mu_W(A\mathcal R)$
is nonzero.

There is an obstruction to using these functors for
the segment parameters. Consider the sectionwise
injection $W\to W_{I_i}$ induced by the inclusions.
On every summand $W(U_n)/W(L_n)$ its induced map
is zero since $U_n\subseteq L_n+I_i$. Likewise
$L_{n+1}\subseteq U_n+I_i$ kills each complementary
interval.

For the sign making $\pm\mu_W(B)>0$,
the positive-weight original intervals alone thus
give a kernel of length at least $N^s|\mu_W(B)|$,
by the signed sum formula and nonnegativity of
every interval length. This obstruction persists
after normalizing by $N^s$. It comes from the chosen
interval quotients. Other realizations of the same
object lengths could avoid this loss.

\section{Exact realization and ordered roots}\label{sec:grp5}

\sectionopening{In this section, we prepare two tools for the
segment parameters of Section~\ref{sec:length19}. In
Subsection~\ref{sec:ring20} we embed a small abelian category with a
finite length exactly into modules over an algebra, with a length
that is compatible with countable products and inverse limits
(Theorem~\ref{thm:enlarge20}); in particular the limit objects
$\mathcal W(P)$ become modules over an algebra over
$\Q(X_1,\ldots,X_s)$ (Corollary~\ref{cor:field20}). In
Subsection~\ref{sec:ordered21} we pass from the projective coordinates
of Subsection~\ref{sec:ray19} to ordered roots, with twists bounded
independently of $N$ (Theorem~\ref{thm:box21}).}

\subsection{Exact realization over a coefficient ring}
\label{sec:ring20}

\sectionopening{In this subsection, we pass from the abelian category
of Subsection~\ref{sec:lim19}, in which the endomorphisms $C_j$ act, to
modules (Theorem~\ref{thm:enlarge20}). Some of the subsequent
operations on parameters require arbitrary submodules of a given
module, products and inverse limits. Two issues of exactness arise.
Evaluation on a family of test objects preserves kernels, but its
failure to preserve cokernels must be removed before forming the
desired diagrams; this is done in
Subsubsections~\ref{sec:c10-family}--\ref{sec:c10-exact}. Separately
one has to control cokernels of maps between countable products
(Lemma~\ref{lem:towers20} and Proposition~\ref{prop:inverse20}).}

By a length here we mean a function $\ell$ on objects with
\[
 \ell(X)\in[0,\infty],\quad \ell(0)=0,\quad
 \ell(X)=\ell(X')\ (X\simeq X'),\quad
 \ell(Y)=\ell(X)+\ell(Z)
\]
for every short exact sequence $0\to X\to Y\to Z\to0$.
It is finite if $\ell(X)<\infty$ for every object under
discussion, and faithful if $\ell(X)=0$ implies $X=0$. We
work over a field $k$ and use left modules over unital
$k$-algebras, without a commutativity requirement.

\begin{theorem}\label{thm:enlarge20}
Let $\mathcal C$ be a small $k$-linear abelian category
with finite length function $\ell$. There are a
$k$-algebra $R$, a length $L$ on all $R$-modules and
an exact $k$-linear functor
\[
          J:\mathcal C\longrightarrow R\text{-}\mathrm{Mod},
                  \qquad L(JX)=\ell(X).
\]
If $\ell$ is faithful so is $J$. For all modules one has
\begin{align}
 L(M)&=\sup_{x\in M} L(Rx),                                      \label{eq:cyc20}\\
 L\Big(\prod_{n\ge0} M_n\Big)&=\sum_{n\ge0} L(M_n),              \label{eq:pi20}\\
 L\Big(M\big/\bigcap_{n\ge0} N_n\Big)
         &=\sup_n L(M/N_n)\quad(N_n\supseteq N_{n+1}).            \label{eq:down20}
\end{align}
For a tower $u_n:M_{n+1}\to M_n$ set
\[
    \Delta:\prod_{n\ge0}M_n\to\prod_{n\ge0}M_n,\qquad
           \Delta(x)_n=x_n-u_nx_{n+1}.
\]
Then
\begin{equation}\label{eq:lim20}
      L(\operatorname{coker}\Delta)
         \le\sum_{n\ge0} L(\operatorname{coker}u_n).
\end{equation}
\end{theorem}

The assertion about cyclic modules is a supremum, so
does not prescribe a generator. The length $L$ can vanish
on nonzero modules. In particular preserving length alone
would not imply exactness. We first construct an auxiliary
functor for which length is controlled even on a large
category.

\subsubsection{A family of objects and its algebra}
\label{sec:c10-family}

Let $\mathcal B$ be a locally small $k$-linear abelian
category with length $\ell$, now possibly infinite.
Write $c(f)=\ell(\operatorname{coker}f)$.
For composable maps $f,g$,
\begin{equation}\label{eq:cor20}
 c(gf)\le c(f)+c(g)
\end{equation}
since the kernel of the natural map from
$\operatorname{coker}(gf)$ onto $\operatorname{coker}g$
is an image of $\operatorname{coker}f$.

Use a nonempty set of objects $(P_a)_{a\in I}$.
Say it covers $Y$ if some $q:P_a\to Y$ has $c(q)=0$.
Suppose that every subobject of every $P_a\oplus P_b$
is covered. This includes the sum itself and the kernels
of maps with source $P_a$. For two maps
$f:P_a\to Y$, $g:P_b\to Y$ we can thus cover their
pullback and get maps $u:P_d\to P_a$, $v:P_d\to P_b$
with
\begin{equation}\label{eq:pull20}
          fu=gv,\qquad c(v)+c([f,g])\le c(f).
\end{equation}
Indeed the image of the pullback in $P_b$ is the kernel
of $P_b\to\operatorname{coker}f$.

The image of this last
map has length equal to the length of the cokernel of
the pullback projection. The remaining quotient of
$\operatorname{coker}f$ is $\operatorname{coker}[f,g]$.
Use~\eqref{eq:cor20} to precompose the projection with
the cover. These arguments never subtract two infinite
lengths.

Choose a nonprincipal ultrafilter $\mathcal U$ on the
positive integers, by maximizing a proper filter containing
the cofinite sets. For a family of vectors or maps brackets
denote equality classes under agreement on a member of
$\mathcal U$. Define
\[
       V(Y)=\left(\prod_{a\in I}
                 \operatorname{Hom}(P_a,Y)\right)^{\mathbb N_{>0}}
                            \big/\mathcal U .
\]
An arrow $f:a\to b$ between sequences of indices means
a family $f_i:P_{a_i}\to P_{b_i}$. It induces an operator
$\rho(f)$ on every $V(Y)$. In the $i$-th tuple it
reads the entry at $b_i$, precomposes with $f_i$ and
writes this in position $a_i$, setting all other entries
to zero.

Take $S$ to be the free unital $k$-algebra on
these symbols modulo the two-sided ideal of relations
holding on every $V(Y)$. This uses a set of generators
and an ideal in a set even when $\mathcal B$ is large.

In $S$ the rules include
\[
   \rho(gf)=\rho(f)\rho(g),\qquad
   \rho(f+f')=\rho(f)+\rho(f'),\qquad \rho(0)=0
\]
for composable or parallel sequences as appropriate.
Altering an arrow or its two index sequences off a
member of $\mathcal U$ leaves the operator unchanged.
Postcomposition gives a $k$-linear functor $V$ into
$S$-modules.

It preserves kernels. Indeed a vector
mapping to zero is represented on a member of
$\mathcal U$ by tuples of maps into the kernel, and
we may take the zero tuple elsewhere. More generally
exactness of a complex of the $\operatorname{Hom}(P_a,-)$
at a given position for every $a$ implies exactness of
its image under $V$ there, by choosing preimages on that
same set of indices.

For an arrow of sequences write
\[
     \bar c(f)=\lim_{\mathcal U}c(f_i).
\]
These limits exist in the compact extended interval and
addition is continuous there. For any $S$-module $M$ set
\begin{equation}\label{eq:order20}
   o_b(x)=\inf_{\substack{f:a\to b\\ \rho(f)x=0}}
                   \bar c(f),\qquad
   L(M)=\sup_{b,\ x\in M}o_b(x).
\end{equation}
The infimum includes the zero arrow. It depends only
on $b$ and the annihilator of $x$. In particular it
is unchanged on passing to the submodule generated by
$x$, and $o_b(\varphi(x))\le o_b(x)$ for a module map $\varphi$. The
identity arrow shows $o_b(0)=0$.

\begin{lemma}\label{lem:first20}
This defines a length on all $S$-modules. It satisfies
\eqref{eq:cyc20} with $S$ in place of $R$. For every
covered object $Y$ one has $L(V(Y))=\ell(Y)$.
\end{lemma}

\begin{proof}
\proofstep{Subadditivity}
Let $A\subset M$, let $D=M/A$ and denote residues by
a bar. For $x\in M$ and $f:a\to b$ with
$\rho(f)\bar x=0$, the vector $\rho(f)x$ belongs to $A$.
Composing $f$ with any arrow annihilating this last
vector and using~\eqref{eq:cor20} gives
\[
      o_b(x)\le \bar c(f)+ o_a(\rho(f)x)
                    \le\bar c(f)+L(A).
\]
Take the infimum over $f$, then the supremum over $b,x$.

\proofstep{Superadditivity}
For the reverse bound, fix sequences $a,b$ and vectors
$y\in A$, $x\in M$. Choose covers
$q_i:P_{d_i}\to P_{a_i}\oplus P_{b_i}$ and denote the
components by $q_1,q_2$ as sequences. Test the vector
\[
               z=\rho(q_1)y+\rho(q_2)x
\]
at $d$. Suppose $t:e\to d$ satisfies $\rho(t)z=0$.
Projection to $D$ gives $\rho(q_2t)\bar x=0$.
Apply~\eqref{eq:pull20} termwise to $qt$ and the first
summand inclusion $\iota_1$. We obtain $u,v$ such that
\[
     qtu=\iota_1v,\qquad
        \bar c(v)+\bar c(q_2t)\le\bar c(qt)\le\bar c(t),
\]
since quotienting out that summand leaves just the
second component. Applying $\rho(u)$ to $\rho(t)z=0$
gives $\rho(v)y=0$. Thus
$o_a(y)+o_b(\bar x)\le o_d(z)\le L(M)$. This proves
additivity, since the two arguments on the left are
independent. The cyclic formula follows directly
from the annihilator description.

\proofstep{Covered objects}
For $x\in V(Y)$ and fixed $b$, let $g_i:P_{b_i}\to Y$
be the selected entries of a representative. Covering
the kernels gives an arrow $f:a\to b$ with $g_if_i=0$
and $c(f_i)\le \ell(\operatorname{im}g_i)\le\ell(Y)$.
This proves the upper bound even for uncovered $Y$.
If $q:P_j\to Y$ is a cover take $b$ constant at $j$
and the constant tuple supported there with entry $q$.
Any annihilating $f$ has $qf_i=0$ on a member of
$\mathcal U$, where $\ell(Y)=c(qf_i)\le c(f_i)$.
This proves the other bound.
\end{proof}

\subsubsection{Countable towers}
\label{sec:c10-towers}

The following inequality controls the successive errors
without counting the earlier ones a second time.
Suppose $\varphi:M\to D$ is a module map and
$f:a\to b$ satisfies $\rho(f)\varphi(x)=0$. Then
\begin{equation}\label{eq:tel20}
          o_a(\rho(f)x)+o_b(\varphi(x))\le o_b(x).
\end{equation}
Indeed, let $t:e\to b$ annihilate $x$. Apply
\eqref{eq:pull20} to $t,f$ to obtain $tu=fv$ and
\[
      \bar c(v)+\lim_{\mathcal U}c([t_i,f_i])
                                    \le\bar c(t).
\]
Now $v$ annihilates $\rho(f)x$. Compose $[t_i,f_i]$
with a cover of its domain. The resulting arrow
annihilates $\varphi(x)$, by writing the composite as
a sum over the two components of the cover. Its limiting
corank is at most the second term on the left by
\eqref{eq:cor20}. Taking the infimum proves~\eqref{eq:tel20}.

We also need the following diagonal choice. Suppose
\[
   T_n:a(n)\to b,\qquad t_n:a(n+1)\to a(n),\qquad
   T_{n+1}=T_nt_n
\]
hold termwise for $n\ge0$, and $\bar c(T_n)<C$ for
all $n$, with $C<\infty$. Then there are an arrow $G:d\to b$
with $\bar c(G)\le C$ and elements $g_n\in S$ such that
\begin{equation}\label{eq:diag20}
        g_{n+1}\rho(t_n)=g_n,\qquad
        g_n\rho(T_n)=\rho(G).
\end{equation}

At index $i$ take the largest $j=j(i)\le i$ with
$c(T_{j,i})\le C$, using $j=0$ if there is none.
For every fixed $n$ the choice $n+1$ is permissible
on a member of $\mathcal U$. Thus $j$ tends to infinity
along $\mathcal U$ and the corank bound holds on a member.
Set $G_i=T_{j,i}$, $d_i=a(j)_i$ and let $g_n$ be
$\rho$ of the arrows from level $j$ down to level
$n$ given by the tower, using zero if $j<n$.
The identities hold because each uses only a fixed $n$.

\begin{lemma}\label{lem:towers20}
The length on $S$-modules satisfies
\eqref{eq:pi20}--\eqref{eq:lim20}. If the series
in~\eqref{eq:lim20} converges, its left side is zero.
\end{lemma}

\begin{proof}
\proofstep{Decreasing intersections and products}
For~\eqref{eq:down20} divide out the intersection.
Write $D=\sup_n L(M/N_n)$ and suppose $D<\infty$,
since the reverse inequality follows by monotonicity.
Fix $b$ and $x\in M$. Write $x_n=x+N_n$ and
$h_n=o_b(x_n)\le D$. Choose strictly positive
$\delta_j$ with $\sum_j\delta_j<\eps$.
We construct a tower as above with
\[
  \rho(T_n)x_n=0,\qquad
        \bar c(T_n)\le h_n+\sum_{j\le n}\delta_j.
\]

Choose $T_0$ by the infimum in~\eqref{eq:order20}.
For the next step apply~\eqref{eq:tel20} to the projection
$M/N_{n+1}\to M/N_n$ with $f=T_n$ to see that
\[
     o_{a(n)}(\rho(T_n)x_{n+1})\le h_{n+1}-h_n.
\]
Choose $t_n$ annihilating this vector to within
$\delta_{n+1}$ in the corank infimum. Then
$T_{n+1}=T_nt_n$ works by~\eqref{eq:cor20}.
Apply~\eqref{eq:diag20} with $C=D+\eps$.
Now $\rho(G)x$ belongs to every $N_n$ so is zero.
This gives $o_b(x)\le D+\eps$ as desired. Applying
the resulting identity to the kernels of projection
onto the initial finite products proves~\eqref{eq:pi20}.

\proofstep{Towers}
For~\eqref{eq:lim20} put
$D_n=L(\operatorname{coker}u_n)$, $D=\sum D_n$ and
again suppose $D<\infty$. Fix $b$ and a vector
$y\in\prod M_n$. Start with $T_0$ the identity
at $b$ and $z_0=0\in M_0$. At step $n$ choose $t_n$
with $\bar c(t_n)<D_n+\delta_n$ annihilating the
class of $z_n-\rho(T_n)y_n$ modulo $u_nM_{n+1}$.
Thus we can choose $z_{n+1}$ satisfying
\[
       u_n z_{n+1}=\rho(t_n)(z_n-\rho(T_n)y_n).
\]

Taking $T_{n+1}=T_nt_n$, all limiting coranks are
less than $D+\eps$. Use~\eqref{eq:diag20} once
more and put $w_n=g_n z_n$. Then
\[
        u_nw_{n+1}
             =g_nz_n-\rho(G)y_n,\qquad
        \Delta w=\rho(G)y .
\]
Thus the class of $y$ has order at $b$ at most
$D+\eps$. This proves the bound.

Deleting any finite
initial part of the tower induces an isomorphism on the
cokernels of the two difference maps. Surjectivity is
clear by extending a vector by zero. If a solution exists
on the tail it extends backwards one step at a time by
$x_n=y_n+u_nx_{n+1}$. Taking the infimum of the tail
bounds proves the vanishing assertion.
\end{proof}

\subsubsection{Making the functor exact}
\label{sec:c10-exact}

We give the module argument needed for the second use
of the construction. Call an $S$-module $I$ reduced if
$L(I')=0$ implies $I'=0$ for every submodule
$I'\subseteq I$. Every
$S$-module $M$ has a largest submodule $T(M)$ of length
zero. Indeed finite sums of such submodules have length
zero by additivity and monotonicity. Every cyclic
submodule of their sum lies in a finite sum, so use
\eqref{eq:cyc20}. Taking inverse images shows that
$M/T(M)$ is reduced.

\begin{lemma}\label{lem:inject20}
Every $S$-module maps to a reduced injective module
with kernel of length zero.
\end{lemma}

\begin{proof}
After the preceding quotient suppose $M$ reduced.
Embed $M$ into $J_0=\operatorname{Hom}_k(S,M)$ by
$x\mapsto(s\mapsto sx)$, using $(t\phi)(s)=\phi(st)$.
The target is injective since maps into $J_0$ are
exactly the $k$-linear maps into $M$ by evaluation at
one, with inverse $h\mapsto[x\mapsto(s\mapsto h(sx))]$,
and linear maps extend along vector space inclusions
by basis completion.

Put $T=T(J_0)$. Choose $A\supset M$ maximal disjoint
from $T$, then $B$ maximal disjoint from $A$. These
choices use the maximal principle since chains have
unions with the same disjointness. Extend the map on
$A\oplus B$ which fixes $A$ and kills $B$ to an
endomorphism $e$ of $J_0$. Its inverse image of $T$
is disjoint from $A$ and contains $B$, hence equals
$B$. Thus $\operatorname{im}e$ is disjoint from $T$
and contains $A$, so equals $A$. This makes $A$ an
injective direct summand, and it is reduced by its
choice.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:enlarge20}]
\proofstep{The first construction}
First take $\mathcal B=\mathcal C^{\mathrm{op}}$ with
the same length, using all objects for the family.
We obtain a contravariant functor
$H:\mathcal C\to S\text{-}\mathrm{Mod}$ preserving
length, sending a short exact sequence
$0\to X\to Y\to Z\to0$ to an exact sequence
\[
             0\to HZ\to HY\to HX\to D\to0
\]
where $D$ is the cokernel. Here $L(D)=0$ since all
three lengths are finite and $L(HY)=L(HZ)+L(HX)$.
Consequently, for any reduced injective $I$, applying
$\operatorname{Hom}_S(-,I)$ gives a short exact
sequence on the three terms. Indeed maps out of $D$
have image of length zero and vanish, and the required
extensions exist by injectivity.

\proofstep{The second construction}
Now take $\mathcal B=(S\text{-}\mathrm{Mod})^{\mathrm{op}}$
with the length $L$. By Lemma~\ref{lem:inject20} every
object can be covered by the opposite of a reduced
injective. We need only a set of these objects. First
choose one for each $HX$, then at each finite stage
adjoin one for every subobject of every sum of two
members already chosen. There is a set of such subobjects
up to equivalence since these are quotients of modules.
The union gives the required family.

The second
construction gives a $k$-algebra $R$ and a functor
$V'$ to its left modules with length as in
Lemmas~\ref{lem:first20} and~\ref{lem:towers20}.
For $JX=V'((HX)^{\mathrm{op}})$ we have the prescribed
length since $HX$ was covered. Its exactness follows
from the just proved exactness for each
$\operatorname{Hom}_S(-,I)$, by passage to tuples and
their classes. Both constructions are $k$-linear.
Finally exactness gives
$L(\operatorname{im}Jf)=\ell(\operatorname{im}f)$.
Thus if $\ell$ is faithful then $Jf=0$ implies $f=0$.
\end{proof}

\subsubsection{Exact limits measured by length}
\label{sec:c10-limits}

We sharpen the tower calculation for finite lengths.
This also records the order of the two limits one can
take when the lengths are not eventually constant.

\begin{proposition}\label{prop:inverse20}
For a tower of $R$-modules with each $L(M_n)<\infty$
write $u_{n,m}:M_m\to M_n$ for the composite,
$u_{n,n}=1$, and $M_\infty=\ker\Delta$. Then
\begin{align*}
 L(\operatorname{coker}\Delta)&=0,\\
 L(\operatorname{im}(M_\infty\to M_n))
         &=\inf_{m\ge n} L(\operatorname{im}u_{n,m}),\\
 L(M_\infty)&=\sup_n\inf_{m\ge n} L(\operatorname{im}u_{n,m}).
\end{align*}
No uniform bound on $L(M_n)$ is needed.
\end{proposition}

\begin{proof}
\proofstep{The stable images}
Set $Y_n=\bigcap_{m\ge n}\operatorname{im}u_{n,m}$.
By~\eqref{eq:down20} and finiteness, its length is
the indicated infimum. We have $u_n Y_{n+1}\subseteq Y_n$
and $L(Y_n/u_nY_{n+1})=0$. Indeed for $m>n$ it is
a submodule of the image of
$\operatorname{im}u_{n+1,m}/Y_{n+1}$ in
$M_n/u_nY_{n+1}$, of length tending to zero. Thus
the difference map for $Y$ has cokernel of length
zero by~\eqref{eq:lim20}.

\proofstep{The quotient tower}
On the quotient tower $Q_n=M_n/Y_n$,
\[
 \lim_{m\to\infty}L\big(\operatorname{im}(Q_m\to Q_n)\big)=0
 \qquad(n\ge0).
\]
Pass to a subsequence
$n_j$ starting at zero and increasing strictly so that the
transition $v_j:Q_{n_{j+1}}\to Q_{n_j}$ has image of
length at most $2^{-j}$. This leaves the cokernel of the
difference map unchanged. In fact a right hand side $y$
is sent on block $j$ to
\[
               \sum_{n_j\le i<n_{j+1}}
                            \bar u_{n_j,i}y_i
\]
where the bar denotes the induced map on quotients.
This is surjective by using only the first term of each
block. It sends differences to differences by telescoping,
and any solution at the block starts extends backwards
on each block using its terminal value and the recursion.

Each class on this subsequence has representative
$(v_j y_{j+1})_j$, by subtracting the difference of
$y$. Deleting an initial part also preserves the cokernel.
Hence by~\eqref{eq:pi20} its length is bounded by
$\sum_{j\ge J}2^{-j}$ for every $J$, and is zero.
The cokernel for $M$ maps to that for $Q$ with kernel
an image of the one for $Y$. Indeed a difference on
$Q$ lifts to a difference on $M$ by lifting the
solution componentwise. This proves the first assertion.

\proofstep{The limit}
We have $\operatorname{im}(M_\infty\to M_n)\subseteq Y_n$
for every $n$. To see that
it fills $Y_n$ up to length zero, keep $n$ fixed.
Put $K_m=\ker(Y_m\to Y_n)$ for $m\ge n$. The images
$I_m$ of $Y_m$ in $Y_n$ satisfy $L(Y_n/I_m)=0$, by
\eqref{eq:cor20}, and $I=\bigcap_{m\ge n}I_m$ satisfies
$L(Y_n/I)=0$ by \eqref{eq:down20}. For $x\in I$ choose lifts $z_m\in Y_m$
for all $m\ge n$. Their differences lie in $\prod K_m$
and their class modulo differences in this product is
independent of the choices. It depends linearly on
$x$, since sums and scalar multiples of lifts are
lifts.

Its vanishing is exactly the existence of a
compatible lift, which extends to lower levels by
projection. The first assertion for the tower $K_m$
applies since its individual lengths are finite.
It follows that the image of the limit has quotient
of length zero in $I$, proving the second assertion.
For the last, use~\eqref{eq:down20} on the decreasing
kernels of the projections from $M_\infty$.
\end{proof}

\begin{corollary}\label{cor:field20}
For the objects $\mathcal W(P)$ of Subsection~\ref{sec:lim19},
under the hypotheses of Theorem~\ref{thm:unit19},
one can perform these module calculations over an algebra
over $F=\Q(X_1,\ldots,X_s)$, preserving the image lengths
of maps commuting with the parameter action.
\end{corollary}

\begin{proof}
Use Theorem~\ref{thm:enlarge20} over $\Q$ on a small
abelian subcategory containing the objects, maps and
endomorphisms in question. One can obtain such a
subcategory by closing a set of objects under finite
sums, kernels and cokernels of all maps between the
objects so far, and taking the full subcategory on the
union over finite stages. Exactness preserves image
lengths and the parameter action passes to the
$R$-modules. These become $F\otimes_{\Q}R$-modules.
Measure arbitrary modules over this last algebra by
restriction to $R$. Restriction preserves the products,
quotients, intersections and differences used above,
and $Rx$ is contained in the new cyclic module on $x$.
Thus all four formulas still hold.
\end{proof}

This yields a common coefficient algebra for any one
such family. It supplies neither maps from unrelated
copies of a ranked ring nor control of the lengths of
products of their entries. Those require further arguments.

\subsection{A comparison on ordered roots}\label{sec:ordered21}

\sectionopening{In this subsection, we pass from the projective
coordinates of Subsection~\ref{sec:ray19} to a product of lines by the
map $\rho:(\mathbb P^1)^d\to\mathbb P^d$ to the coefficients of a
binary form. The point is to keep the bounds on the twists independent
of the growing parameter $N$. We compute $\rho_*$ on the line bundles
$\mathcal O_X(-e)$ (Theorem~\ref{thm:split21}), use the right adjoint
$\rho^!$ of $\rho_*$, whose direction determines the signs
in~\eqref{eq:coind21} and in the filtration of
Theorem~\ref{thm:graph21}, and combine these with
Theorem~\ref{thm:resolve19} in Theorem~\ref{thm:box21}.}

\subsubsection{Coordinates and cohomology}
\label{sec:c10-coordinates}

Let $d\ge1$, let $Y=\mathbb P^d$ be the space of binary
forms of degree $d$ up to scale over $\Q$, and put
$X=(\mathbb P^1)^d$. The morphism
\[
                      \rho:X\longrightarrow Y
\]
sends the ordered tuple to the product of the linear
forms vanishing at the respective points. Write
$\mathbf u=(1,\ldots,1)$ and use parentheses for
twists on either space. By the degrees of the product,
$\rho^*\mathcal O_Y(1)=\mathcal O_X(\mathbf u)$.
We use modules given on affine charts with the usual
localization and gluing, allowing an additional commuting
action of a fixed coefficient ring. All tensor products
over chart rings below involve central scalars.

Choose $d+1$ distinct rational points $t$ of the line.
Evaluations at them, each with a fixed choice of
homogeneous coordinates, are independent linear
coordinates on $Y$, since a form vanishing at every
one is zero. We may take these as the original
$X_l$ by a choice of identification of the two
projective spaces. The open $U_t$ of forms nonzero
at $t$ pulls back to the product of the affine lines
omitting $t$.

On taking $t$ to infinity we have
\[
  A=\Q[c_1,\ldots,c_d],\qquad B=\Q[y_1,\ldots,y_d],
  \qquad T^d+c_1T^{d-1}+\cdots+c_d=\prod_{i=1}^d(T-y_i)
\]
for the map of coordinate rings $A\to B$. It makes
$B$ free of rank $d!$ over $A$.

Indeed adjoin a root of
the monic polynomial, divide out its linear factor
and adjoin a root of the monic quotient, continuing
down to degree one. The successive powers below each
degree form a basis at that step by monic division.
The final algebra has precisely the displayed
relations, since in either presentation cancellation
of a monic factor gives the required remaining
polynomial. Eliminating the $c_i$ leaves the polynomial
ring in the ordered roots. The same description
commutes with any change of the coefficient algebra
on the base.

We spell out the cohomology convention to justify
using two different collections of charts. We take
the alternating complex of restrictions, starting at
the individual opens in degree zero.

On a product of
lines we can also take the total complex using the
two standard charts in each coordinate separately.
For a complex of modules the bounded directions
of restrictions are totalized with the original
cochain differential by the usual alternating signs.
A quasi-isomorphism on each chart remains one in
this total complex by the finite filtration by
restriction degrees.

\begin{lemma}\label{lem:c10-middle}
The two collections of charts give the same cohomology,
and $\rho_*$ preserves all these cohomology groups,
including the induced maps. For $e\in\{0,1\}^d$ and any
integer $n$,
\begin{equation}\label{eq:middle21}
 H^q(X,\mathcal O_X(n\mathbf u-e))=0\quad(0<q<d).
\end{equation}
\end{lemma}

\begin{proof}
\proofstep{Comparison of covers}
On an affine chart
covered by finitely many principal opens the
augmented complex with a module in degree $-1$ is
exact. After inverting any one of the defining
functions the index of that open can be inserted in
the alternating cochains to contract the complex.
These localizations detect zero, since the defining
functions, and likewise any positive powers of them,
generate the unit ideal. This also works for a total
complex of several such covers by applying the
argument in one direction at a time. Intersect the
cover by $\rho^{-1}U_t$ with the covers in the
individual coordinates. On each product of standard
charts or their intersections the remaining cover
is principal, by the product of the linear forms
for $t$. Conversely, on each intersection of the
$\rho^{-1}U_t$ use the affine coordinates for one of
these $t$. The two opens for each individual coordinate
are principal there, possibly with one equal to the
whole chart. Hence the two augmentation maps to the
common complex are quasi-isomorphisms.

For complexes
unbounded in the original direction the same reasoning
works. In a double complex with exact rows of uniformly
bounded width, a cocycle is eliminated successively
from the last column by subtracting boundaries,
using row exactness and proceeding leftwards. This
proves acyclicity of the augmented total complex.
In particular $\rho_*$, which on each of the above
charts forgets from $B$ to $A$, preserves all these
cohomology groups, including the induced maps.

\proofstep{Vanishing}
For a single line and twist $a$,
\[
 \dim H^0(\mathbb P^1,\mathcal O(a))=\max(0,a+1),\qquad
 \dim H^1(\mathbb P^1,\mathcal O(a))=\max(0,-a-1).
\]
In the Laurent polynomials
of the common chart the two subspaces are spanned
by powers with exponents $\ge0$ and $\le a$. Take their
intersection and the quotient by their sum. For a
line bundle on the product take the tensor product
of these two-term complexes. Over $\Q$ each complex
splits into its cohomology with zero differential
and contractible pairs, so only tensor products of
the cohomologies contribute. This
gives~\eqref{eq:middle21}, since two entries differing by at
most one cannot give both a nonzero degree-zero factor and
a nonzero degree-one factor.
\end{proof}

\subsubsection{Splitting at the corners of a unit cube}
\label{sec:c10-splitting}

\begin{theorem}\label{thm:split21}
Write $b=\sum_i e_i$ and define integers $a_{e,j}$ by
\begin{equation}\label{eq:descent21}
 \sum_{j\ge0}a_{e,j}z^j
   =(1-z)^{d+1}\sum_{n\ge0}n^b(n+1)^{d-b}z^n,
             \qquad 0^0=1.
\end{equation}
They satisfy
\[
 a_{e,j}\ge0,\qquad a_{e,j}=0\ (j>d),\qquad
 \sum_ja_{e,j}=d!,\qquad a_{0,0}=1,
\]
and there is a splitting
\[
         \rho_*\mathcal O_X(-e)\simeq
           \bigoplus_{j=0}^d\mathcal O_Y(-j)^{a_{e,j}} .
\]
\end{theorem}

\begin{proof}
\proofstep{A Koszul complex}
Let $S$ be the polynomial ring in the $d+1$ coordinates
on $Y$. Act by these coordinates on
\[
 M=\bigoplus_{n\in\mathbb Z}
       \Gamma(X,\mathcal O_X(n\mathbf u-e)).
\]
The preceding calculation gives dimension
$n^b(n+1)^{d-b}$ in degree $n\ge0$ and zero below
zero. Apply the Koszul complex of the pulled-back
coordinates at twist $n\mathbf u-e$. The term $K_i$ in
degree $-i$ consists of $\binom{d+1}{i}$ copies of
$\mathcal O_X((n-i)\mathbf u-e)$. The complex is exact
on the charts since a coordinate is invertible there,
so that wedging with its basis vector divided by
that coordinate contracts the complex.

\proofstep{Global sections}
Let $D_i$ be the image from $K_{i+1}$ in $K_i$, so
$D_0=K_0$, $D_d\simeq K_{d+1}$. Exactness of global
sections at $K_i$ for $i>0$ means that
$\Gamma(K_{i+1})\to\Gamma(D_i)$ is onto, with
$D_{d+1}=0$. This is immediate for $i\ge d$.
For $0<i<d$, use
$0\to D_{h}\to K_{h}\to D_{h-1}\to0$ and
\eqref{eq:middle21}. The obstruction group injects by
successive connecting maps as follows,
\[
       H^1(D_{i+1})\hookrightarrow H^2(D_{i+2})
         \hookrightarrow\cdots\hookrightarrow
            H^{d-i}(D_d)=H^{d-i}(K_{d+1})=0.
\]
These sequences in cohomology follow by taking the
short exact sequences of alternating complexes.
For $i=0$ the same argument ends in $H^d(K_{d+1})$,
which vanishes for $n>d$, since every entry of
$(n-d-1)\mathbf u-e$ is then at least $-1$.

\proofstep{A free module}
The cokernel at $K_0$ on global sections is
$(M/S_+M)_n$, where $S_+$ is the ideal generated by
the coordinates. The alternating sum of dimensions
now gives \eqref{eq:descent21} as the series for this
quotient. Lift a homogeneous basis. The resulting map
from the free graded $S$-module on the lifts to $M$
is onto by induction on the degree. Its source has
the same series as $M$ by \eqref{eq:descent21}, so this
is an isomorphism in each degree.

\proofstep{The splitting}
Localizing at an evaluation coordinate and taking
degree zero gives exactly the sections on
$\rho^{-1}U_t$. In its affine coordinates a homogeneous
section becomes a polynomial of degree at most $n-e_i$
in each variable $y_i$. Every polynomial occurs for
$n$ sufficiently large by separate homogenization,
and the dehomogenization is injective in each fixed
multidegree. Thus the isomorphism gives the asserted
splitting, compatible on intersections by localization.
Comparing ranks on the chart gives $\sum_j a_{e,j}=d!$.
For $e=0$ the constant term in \eqref{eq:descent21}
gives $a_{0,0}=1$.
\end{proof}

On the charts define
\[
                \rho^! E=\operatorname{Hom}_A(B,E),
       \qquad (b\varphi)(x)=\varphi(bx).
\]
These modules glue, as $B$ is finite free and Hom out
of $B$ therefore commutes with localization on the
base. This is the exact right adjoint to $\rho_*$.

Evaluation at one gives the adjunction in one
direction, and the inverse sends $g:\rho_*F\to E$
to $f\mapsto(b\mapsto g(bf))$. Both functors preserve
arbitrary direct sums. Applying the functors, unit
and counit termwise gives the adjunction also for
complexes with quasi-isomorphisms inverted, since
the same triangular identities hold there.

\begin{corollary}\label{cor:coind21}
For every integer $c$ and complex $E$ on $Y$ there is
an isomorphism, natural in $E$,
\begin{equation}\label{eq:coind21}
   \rho_*\big((\rho^!E)(c\mathbf u+e)\big)
      \simeq\bigoplus_{j=0}^d E(c+j)^{a_{e,j}} .
\end{equation}
Write $\lambda_q(f,a)$ for the length of the image
on cohomology in degree $q$ at twist $a$ of a map
$f$ of complexes, for any nonnegative additive
length on coefficient modules. Then
\begin{align*}
 \lambda_q(\rho^! f,c\mathbf u+e)
     &=\sum_{j=0}^d a_{e,j}\lambda_q(f,c+j)
         \le d!\sum_{j=0}^d\lambda_q(f,c+j),\\
 \lambda_q(f,c)&\le\lambda_q(\rho^! f,c\mathbf u).
\end{align*}
The same bounds hold for cohomology lengths.
\end{corollary}

\begin{proof}
On a base chart let $L$ denote the invertible
$B$-module of sections of $\mathcal O_X(-e)$. Pairing
with $L$ identifies the left side of
\eqref{eq:coind21} with
$\operatorname{Hom}_A(L,E(c))$ there. Indeed this is
the adjunction applied to
$\operatorname{Hom}_B(L,\rho^!(E(c)))$, and a base
line twist commutes with coinduction by local
trivialization. The identification is intrinsic,
hence Theorem~\ref{thm:split21} gives the isomorphism
after fixing a splitting. Take cohomology and images
using Lemma~\ref{lem:c10-middle} and the coefficient
$a_{0,0}=1$. Apply the result to identity maps for
the last assertion.
\end{proof}

\subsubsection{Two orderings of the same roots}
\label{sec:c10-orderings}

Write $x,y$ for the two copies of the ordered tuple.
For $\sigma$ a permutation let
$p_\sigma(y)=(y_{\sigma(1)},\ldots,y_{\sigma(d)})$
and write $\Gamma_\sigma$ for its graph
$x=p_\sigma(y)$. Put
\[
 r_k(\sigma)=\big|\{(i,l):i<l,\ \sigma(i)>\sigma(l),\
     k\in\{\sigma(i),\sigma(l)\}\}\big|
\]
and set
$r(\sigma)=(r_k(\sigma))_{1\le k\le d}$.

\begin{theorem}\label{thm:graph21}
The functor $\rho^!\rho_*$ on complexes on $X$
has a finite functorial filtration with one quotient
\[
                  (p_\sigma)_*\big(F(r(\sigma))\big)
\]
for each permutation $\sigma$. Here $0\le r_k(\sigma)
\le d-1$. The filtration is exact term by term, also
when some or all of the roots coalesce.
\end{theorem}

\begin{proof}
\proofstep{The first root}
First filter the algebra of the fiber product
$X\times_Y X$. On one base chart it is
\[
                    D=B_x\otimes_A B_y.
\]
Regard this as the tower which successively adjoins
$x_1,\ldots,x_d$ to $B_y$ as ordered roots of
$\prod_j(T-y_j)$. In its first stage put $u_l=
\prod_{h=1}^l(x_1-y_h)$. With $u_0=1$,
\[
 (u_0)\supseteq(u_1)\supseteq\cdots\supseteq(u_d)=0 .
\]

We have $(u_{l-1})/(u_l)\simeq B_y$ as $B_y$-modules,
with $x_1$ acting by $y_l$. In fact, in
$B_y[x_1]$, the relation defining the first stage
is a multiple of $u_l$. Cancel the monic polynomial
$u_{l-1}$ in testing membership in $(u_l)$. This
leaves exactly the ideal $(x_1-y_l)$ as the kernel.

\proofstep{The remaining roots}
Extending these ideals up the tower preserves the
quotients by freeness. On the $l$-th quotient the
remaining tower is the one for
$\prod_{h\ne l}(T-y_h)$, times the generator
$u_{l-1}$. Repeat with the remaining indices in
increasing order. Refining each quotient by the
resulting chain and taking inverse images gives a
filtration with one term on each graph.

\proofstep{Gluing}
To check gluing, each factor $x_i-y_h$ in a partial
product is the local expression of the determinant of
two homogeneous columns, a section of degree one in
each of the indicated coordinates. On overlaps of
affine coordinates its expression is multiplied by a
unit, as is also seen from
\[
 \frac{ax_i+b}{cx_i+d'}-\frac{ay_h+b}{cy_h+d'}
     =\frac{(ad'-bc)(x_i-y_h)}
              {(cx_i+d')(cy_h+d')}.
\]
All ideal steps are therefore intrinsic.

Multiplication
by the partial product identifies the quotient with
the remaining root algebra twisted by the negatives
of those coordinate degrees, by the same monic
cancellation. The equations for the remaining roots
glue since they express equality of the remaining
binary forms up to scale. On a final graph the factors
used at step $i$ are exactly the determinants with
$h=\sigma(l)$ for $l>i$ and $\sigma(l)<\sigma(i)$.
Their two degrees restrict to one at $\sigma(i)$
and one at $\sigma(l)$ in the $y$ coordinates. Thus
the graph term for $D$, viewed on the $y$ copy, is
$\mathcal O_X(-r(\sigma))$ with the $x$ action via
$p_\sigma$.

\proofstep{Coinduction}
On the same charts,
\[
 \operatorname{Hom}_A(B_x,F)
     \simeq\operatorname{Hom}_{B_y}(D,F),
 \qquad
   \varphi\longmapsto
       \big(b\otimes b'\mapsto b'\varphi(b)\big).
\]
All the filtration pieces and their successive
quotients are locally free over $B_y$ since the graph
terms are, and extensions split over the affine
$y$ chart as $B_y$-modules. Applying Hom in the first
variable therefore gives a filtration in reverse
order, with the twists changing sign. No splitting as
a bimodule is used. All maps commute with the
differential of an arbitrary $F$, giving the assertion
for complexes. The subfunctors and their quotients
preserve quasi-isomorphisms by the same local freeness.
\end{proof}

For $d=2$ the untwisted identity graph contributes
the subobject $F$ and the other term is the
interchange applied to $F(1,1)$. The two sections of
the finite map over a pair of distinct roots may meet
on the diagonal. Using a direct sum of the two
graphs in place of a filtration would miss that
phenomenon.

\subsubsection{A uniform bound for the free module}
\label{sec:c10-free}

Use the algebra $\mathcal B$ of
Theorem~\ref{thm:resolve19} on $Y$. Denote the
complex of that resolution, without the augmentation,
by $P^\bullet$. For a complex $F$ on $X$ consider the
following complex on $X$,
\[
                    T F =
      \rho^!\big(P^\bullet\otimes_{\mathcal O_Y}
                                    \rho_*F\big).
\]
Here and below this expression is used after forgetting
any extra $\mathcal B$-action. It computes the result
of derived tensoring over $\mathcal O_Y$ with
$\mathcal B$ between the two functors. Indeed the
resolution is bounded with flat terms, so tensoring
with it preserves quasi-isomorphisms by the column
filtration.

In general one cannot replace the derived
tensor product by the ordinary one.

\begin{theorem}\label{thm:box21}
There is a finite filtration of $T F$ with quotients
\[
 V_j\otimes_{\Q}(p_\sigma)_*
   \big(F(r(\sigma)-(d+1+j)\mathbf u)\big)[j],
      \qquad 0\le j\le d,\quad \sigma\in S_d .
\]
Our shift convention is $K[j]^n=K^{n+j}$. Each twist
coordinate lies in $[-2d-1,-2]$.

In particular, suppose classes $\mathcal L_\theta$
of complexes on $X$, indexed increasingly by real
$\theta$, are invariant under isomorphisms after
inverting quasi-isomorphisms. Suppose they are closed
under extensions, $[1]$, arbitrary direct sums and
permutations of coordinates. If for some $y>0$
\begin{equation}\label{eq:turn21}
      F\in\mathcal L_\theta\quad\Longrightarrow\quad
 F(a)\in\mathcal L_{\theta+4\sum_i|a_i|/y}
                 \qquad(a\in\mathbb Z^d),
\end{equation}
then
\[
           F\in\mathcal L_\theta
     \quad\Longrightarrow\quad
           TF\in\mathcal L_{\theta+4d(2d+1)/y}.
\]
For $\eps>0$, $v\ge2d+1$ and
$y=64(d+1)(v+1)/\eps$, the loss is at most
$\eps/16$, uniformly in $N$.
\end{theorem}

\begin{proof}
Filter first by the columns of $P^\bullet$,
starting with degree zero. In the quotient at
degree $-j$, pull the base line twist through
$\rho^!$ as in Corollary~\ref{cor:coind21}, using
$\rho^*\mathcal O_Y(1)=\mathcal O_X(\mathbf u)$.
Tensoring with $V_j$ also commutes with $\rho^!$
by preservation of direct sums. Now refine by
Theorem~\ref{thm:graph21}. This gives the claimed
terms as the diagonal twist commutes with every
permutation. The bounds follow from
$0\le r_k(\sigma)\le d-1$ and $0\le j\le d$.

Apply \eqref{eq:turn21} once to the joint twist
in each term, then use the closure properties.
Only the largest of the bounds for the terms is
needed in passing to successive extensions.
Finally $d(2d+1)\le(d+1)(v+1)$.
\end{proof}

The categorical clause of Theorem~\ref{thm:box21}
has as hypotheses the closure properties of the classes
$\mathcal L_\theta$ and~\eqref{eq:turn21}. In particular closure under direct sums
here concerns the ambient category. A finite length
or a finite mass requirement on individual objects
does not generally survive this operation. The
theorem computes the resulting defect if such classes and a
translation bound have been obtained. Establishing
appropriate classes for the coefficient category,
including the cuts on finite objects, is a
separate problem.

\section{Phase cuts through adjunctions}\label{sec:grp6}

\sectionopening{In this section, we transfer the phase data of a
triangulated category $\mathcal D$ to a category $\mathcal M$
through an exact adjunction $\mathsf F\dashv U$, and show that the
resulting cuts suffice for the length construction of
\S\ref{sec:length19}. In Subsection~\ref{sec:rough22} we construct
cuts $\rho$ on $\mathcal M_f$ whose images under $U$ are displaced
by at most $\eta$ (Theorem~\ref{thm:cut22}). In
Subsection~\ref{sec:slack23} we prove that this displacement is
harmless for the amplification and the heart
(Theorem~\ref{thm:slack23}). In Subsection~\ref{sec:c11-lines} we
reduce the remaining estimates to line bundles on a product of lines
(Proposition~\ref{prop:boxes23}). The reference phase data required
there are constructed in Section~\ref{sec:grp7}.}

\subsection{Transferring phase cuts through an adjunction}
\label{sec:rough22}

\sectionopening{In this subsection, we give an abstract construction
of the cuts needed for the length argument
(Theorem~\ref{thm:cut22}). We produce them without requiring that the
induced charge have the precise phases of the new cuts. In
Subsection~\ref{sec:slack23} we show that this weaker conclusion
suffices for the amplification and the abelian category of
\S\ref{sec:length19}.}

\subsubsection{The two categories}

Let $\mathcal D,\mathcal M$ be triangulated categories
with small direct sums preserving triangles. Use the
triangle conventions of \S\ref{sec:cube}. Take a
strictly full triangulated subcategory
$\mathcal D_f\subset\mathcal D$ with phase data as
in that section, denoted by $\tau$. We use $m_\tau$
for its mass and require $m_\tau(B)=0\Rightarrow B=0$.
Here \emph{finite} means belonging to the indicated
subcategory, without a compactness condition. Use
the following completeness assumption.

\begin{hypothesis}\label{hyp:tel22}
Let $B_n\to B_{n+1}$ be a sequence in $\mathcal D_f$
whose terms lie in a common bounded phase interval,
with
\[
  \sum_{n\ge0}m_\tau\big(C(B_n\to B_{n+1})\big)<\infty .
\]
Then the telescope
\[
  \operatorname{Tel} B_n=
    C\left(1-s:\bigoplus_{n\ge0}B_n
                         \longrightarrow\bigoplus_{n\ge0}B_n\right)
\]
belongs to $\mathcal D_f$. Here $s$ maps each summand
to the next by the specified arrow.
\end{hypothesis}

The following sufficient condition is used in
Proposition~\ref{prop:boxes23} and Lemma~\ref{lem:tel25}.

\begin{lemma}\label{lem:c11-telcrit}
Suppose finiteness for objects in question is detected
by the finiteness of a sum of lengths of cohomological
functors $H_i$ to modules, with each $H_i$ preserving
direct sums. Assume the lengths are nonnegative, additive
on short exact sequences and continuous on increasing
unions. Writing $\ell$ for the length, suppose that
there is a constant $K$, independent of the sequence,
with $\sum_i\ell H_i(C)\le K\,m_\tau(C)$ for the finite
cones $C$. Then Hypothesis~\ref{hyp:tel22} holds. If bounded
cohomological amplitude is also required for finiteness
it suffices that the common phase bounds give common
amplitude bounds.
\end{lemma}

\begin{proof}
We have
$H_i(\operatorname{Tel} B_n)=\varinjlim_n H_i(B_n)$.
In the long exact sequence, $1-s$ is injective on
the direct sums of modules in all degrees by examining
the components in order, and its cokernel gives the
stated colimit.

Write $C_k$ for the cone
of $B_k\to B_{k+1}$. By the cohomology sequences,
for every finite set $S$ of indices $i$ and every $n$,
\[
  \sum_{i\in S}\ell H_i(B_n)\le\sum_{i\in S}\ell H_i(B_0)
     +\sum_{k<n}\sum_{i\in S}\ell H_i(C_k).
\]
This bound passes to the limit using the increasing
images of the stages. Now take the supremum over $S$.
\end{proof}

Let $\mathcal L_t$ be generated in $\mathcal D$
by the finite objects $\le_\tau t$ using isomorphisms,
extensions, $[1]$ and small direct sums. It is
closed under cones of maps between its objects, by
rotation, and $\mathcal L_t[1]=\mathcal L_{t-\pi}$.
Write $\mathcal V_t=\mathcal L_t^\perp$ for its right
orthogonal.

Membership in $\mathcal V_t$ can be
tested on the generating finite objects,
\[
  N\in\mathcal V_t\iff\operatorname{Hom}(B,N)=0
     \text{ for every finite }B\le_\tau t,
\]
since their
class is closed under $[1]$ and one can then apply
the vanishing test with all nonnegative shifts
through the generating operations. Thus
$\mathcal V_t[-1]=\mathcal V_{t+\pi}$ and both
$\mathcal L_t$ and $\mathcal V_t$ restrict to the
respective finite halves of the cut. For the lower
half this uses orthogonality to every finite high
object.

Suppose there is an exact adjunction
$\mathsf F:\mathcal D\rightleftarrows\mathcal M:U$
with $\mathsf F$ on the left and $U$ preserving
small direct sums. Put $\mathcal M_f=U^{-1}\mathcal D_f$
and suppose $UE=0\Rightarrow E=0$. Given
$0\le\eta\le1$, we require
\begin{equation}\label{eq:free22}
     B\in\mathcal D_f,\ B\le_\tau t
          \quad\Longrightarrow\quad
             U\mathsf F B\in\mathcal L_{t+\eta}.
\end{equation}
It follows that $U\mathsf F(\mathcal L_t)
\subseteq\mathcal L_{t+\eta}$ since the left adjoint
preserves direct sums. In particular
Theorem~\ref{thm:box21} gives \eqref{eq:free22} for
the composite there whenever the functors act on
the designated categories and the finite lower
classes have the stated permutation and translation
properties. Indeed the translation estimate on
the finite generators passes to the generated
classes if the twists preserve sums and triangles.

\begin{theorem}\label{thm:cut22}
Under Hypothesis~\ref{hyp:tel22} and
\eqref{eq:free22} there are bounded functorial cuts
$\rho$ on $\mathcal M_f$ satisfying all the cut
rules of \S\ref{sec:cube} and
\begin{align}
    E>_\rho t &\quad\Longleftrightarrow\quad UE>_\tau t,
                                      \label{eq:high22}\\
    UE\le_\tau t &\quad\Longrightarrow\quad E\le_\rho t
        \quad\Longrightarrow\quad UE\le_\tau t+\eta .
                                      \label{eq:low22}
\end{align}
No charge or mass assertion on $\mathcal M_f$ is
included in this theorem.
\end{theorem}

\subsubsection{Finite factorizations}

We first work only in $\mathcal D$, fixing $t$.
Write $u\in\mathcal E_t$ if $C(u)\in\mathcal L_t$.
This condition is preserved by composites and direct
sums by the cone triangle and the sum of triangles.
For a map $j:J\to B$ between finite objects the
other condition we use is
\begin{equation}\label{eq:into22}
                     C(j)>_\tau t .
\end{equation}
If a map from $Y\in\mathcal L_{t+1}$ factors through
$j$, the factorization is unique because
$C(j)[-1]>_\tau t+\pi$.

For any $Y$ consider the following property
$\mathcal P(Y)$,
\[
  \begin{gathered}
    \text{every map from $Y$ to a finite $B$ factors as}\\
    Y\xrightarrow{u}J\xrightarrow{j} B,\qquad
                 J\text{ finite},\quad u\in\mathcal E_t .
  \end{gathered}
\]
We may always impose \eqref{eq:into22} as well.
In fact replace $C(j)$ by $H_t^\tau C(j)$, taking
the fiber $J'$ of the composite from $B$. The cone
of $J\to J'$ is $L_t^\tau C(j)$ by the octahedron.
Here $L_t^\tau,H_t^\tau$ are the low and high cuts.

The property holds for finite $Y$, by taking $u$
to be the identity. It also holds for
$Y\in\mathcal L_t$, by factoring through $L_t^\tau B$
and using closure under cones.

Furthermore the property is closed under extensions.
To see this, an equivalent
condition for $\mathcal P(Y)$ is that for each map
$Y\to B$ as above the cone $C$ admits a triangle
\[
                 L\longrightarrow C\longrightarrow B',
            \qquad L\in\mathcal L_t,\quad B'\text{ finite}.
\]
A factorization gives such a triangle by taking cones.
Conversely use the fiber of $B\to C\to B'$ and the
octahedron.

Now if $Y_1\to Y\to Y_2$ is a triangle
and $\mathcal P(Y_i)$ hold, the cone of $Y_1\to B$
has such a triangle $L\to C_1\to B'$. We have
$Y_2\to C_1\to C$ by the octahedron. The cone of
$Y_2\to C_1\to B'$ has the required form by
$\mathcal P(Y_2)$, and sits in a triangle with $L$
and $C$ in that order, $L$ first. Extension closure
of $\mathcal L_t$ gives the assertion by composing
the two triangles.

\begin{lemma}\label{lem:great22}
Assume Hypothesis~\ref{hyp:tel22}. Fix a finite
$B$ and a class $\mathcal C$ of maps to $B$ from
objects of $\mathcal L_{t+1}$. Suppose it is closed
under taking maps from direct sums, including the
empty sum, and satisfies
\[
  y u\in\mathcal C,\quad u\in\mathcal E_t
                 \quad\Longrightarrow\quad y\in\mathcal C .
\]
Then there is $j:J\to B$ in $\mathcal C$ with
$J$ finite and \eqref{eq:into22} such that every
$y:Y\to B$ in $\mathcal C$ with $\mathcal P(Y)$
factors through $j$.
\end{lemma}

\begin{proof}
Call the maps in $\mathcal C$ with finite source
satisfying \eqref{eq:into22} candidates. The
factorization just proved, with the descent
assumption on $\mathcal C$, gives a candidate
dominating each map with $\mathcal P(Y)$.
In particular there is one for the zero source.
Any two candidates are dominated by a third by
applying this to their sum.

For candidates $j=j'f$ put $K=C(f)$. The cone triangle
$K\to C(j)\to C(j')$ gives $K>_\tau t$, by rotation.
Also $K\le_\tau t+1$ by the bounds on its sources.
Projection of the charge in direction $t$ therefore
gives
\begin{equation}\label{eq:increase22}
    m_\tau(K)\le 2\big(p_t(J')-p_t(J)\big),
\end{equation}
since $\cos 1>1/2$. Every candidate factors through
$L^\tau_{t+1}B\to B$. This latter map need not belong
to $\mathcal C$, but the same comparison applies
since the only requirements for \eqref{eq:increase22}
were the phase bounds on the sources and cones.
Consequently the $p_t(J)$ have a finite supremum.

Choose candidates approaching that supremum and
replace them successively by common upper bounds
to get a sequence $j_n=j_{n+1}f_n$ still approaching
it. The $J_n$ lie in a common bounded interval.
For a lower bound, use $C(j_n)[-1]\to J_n\to B$
and any lower bound for $B$ and $t$. By
\eqref{eq:increase22} the cone masses are summable.
Thus $J_*=\operatorname{Tel}J_n$ is finite by
Hypothesis~\ref{hyp:tel22}.

The sum of the maps $j_n$
vanishes on $1-s$, so factors through the canonical
map $\bigoplus J_n\to J_*$. The latter map belongs
to $\mathcal E_t$ since its cone is
$(\bigoplus J_n)[1]\in\mathcal L_{t+1-\pi}$. The
resulting map $J_*\to B$ thus belongs to
$\mathcal C$ and is dominated by a candidate $j$.
This $j$ dominates every $j_n$ and attains the
supremum. By \eqref{eq:increase22} and detection of
zero by mass, any candidate dominating $j$ is
isomorphic to it over $B$. Taking a common upper
bound proves the lemma.
\end{proof}

\begin{lemma}\label{lem:factors22}
Under Hypothesis~\ref{hyp:tel22}, every
$Y\in\mathcal L_{t+1}$ satisfies $\mathcal P(Y)$.
\end{lemma}

\begin{proof}
The assertions for finite generators and extensions
were proved above. A shift by $[1]$ of any such
object belongs to $\mathcal L_t$, already treated.

Consider $Y=\bigoplus_iY_i$ with all $Y_i$ satisfying
the assertion, and let $y:Y\to B$ with $B$ finite.
Use Lemma~\ref{lem:great22} for the class of maps
$w:W\to B$ admitting a diagram
\[
 X\xrightarrow{u}W,\qquad
 X\xrightarrow{v}Y,\qquad
 X\in\mathcal L_{t+1},\quad u\in\mathcal E_t,\quad
                          w u=yv .
\]
The source $W$ belongs to $\mathcal L_{t+1}$
by extension. The class is closed under sums by
summing the diagrams and has the descent property
by composing the maps $u$. It contains the restriction
of $y$ to each summand.

Thus $y=jh$ for the map
$j:J\to B$ of the lemma, by assembling the
factorizations on summands. Use the diagram for $j$
itself. Then $jhv=ju$, whence $hv=u$ by
\eqref{eq:into22} and $X\in\mathcal L_{t+1}$.
The triangle
\[
              C(u)\longrightarrow C(h)
                               \longrightarrow C(v)[1]
\]
shows $h\in\mathcal E_t$, since $C(v)$ belongs to
$\mathcal L_{t+1}$. This proves the sum step and
hence the assertion.
\end{proof}

\subsubsection{Realizing the finite map by a module map}

Put
\[
 \mathcal W_t=U^{-1}\mathcal V_t,\qquad
 \mathcal A_t={}^{\perp}\mathcal W_t
                            \cap U^{-1}\mathcal L_{t+\eta}.
\]
We have $\mathcal A_s\subseteq\mathcal A_t$ for
$s\le t$, the $\mathcal A_t$ are closed
under extensions, sums and $[1]$, and satisfy
$\mathcal A_t[1]=\mathcal A_{t-\pi}$. These facts
follow from the corresponding bounds in $\mathcal D$
and orthogonality. In particular they are closed under
cones. By adjunction and \eqref{eq:free22},
\[
                  \mathsf F(\mathcal L_t)
                          \subseteq\mathcal A_t .
\]

\begin{proof}[Proof of Theorem~\ref{thm:cut22}]
\proofstep{The class $\mathcal C$}
Fix $N\in\mathcal M_f$, put $B=UN$, and let
$\mathcal C$ consist of maps $y:Y\to B$ with
$Y\in\mathcal L_{t+\eta}$ admitting a factorization
\[
            Y\longrightarrow UA\xrightarrow{Ua}UN
              \qquad(A\in\mathcal A_t,\ a:A\to N).
\]
Taking sums preserves this class. Suppose that $yu$
belongs to it with $u:X\to Y$ in $\mathcal E_t$.
Then $Y\in\mathcal L_{t+\eta}$ by extension. Use the
factorization through $Ua$ for $yu$. Writing
$q:N\to C(a)$, the map $(Uq)y$ vanishes on $u$, so
factors as
\[
            Y\longrightarrow C(u)
                                   \xrightarrow{z}UC(a).
\]
Let $f:\mathsf F C(u)\to C(a)$ be adjoint to $z$,
and $q':C(a)\to C(f)$. The fiber $A'$ of $q'q$
is an extension of $\mathsf F C(u)$ by $A$, by
the octahedron, so lies in $\mathcal A_t$.
Since $z$ factors through $Uf$ by the unit of
adjunction, $U(q'q)y=0$. Thus $y$ lifts to $UA'$,
as required.

\proofstep{A universal map}
By Lemmas~\ref{lem:great22} and~\ref{lem:factors22}
we have a finite $j:J\to UN$ in $\mathcal C$ with
$C(j)>_\tau t$ through which every map of
$\mathcal C$ factors. In particular $Ua$ factors
uniquely through $j$ for each $a:A\to N$ with
$A\in\mathcal A_t$. Choose $a_0:A_0\to N$ and
$s_0:J\to UA_0$ realizing $j$, and write
$Ua_0=jP_0$. Uniqueness gives $P_0s_0=1$.

\proofstep{Successive approximations}
We construct inductively $a_n,s_n,P_n$ of this form
and transitions $b_n:A_n\to A_{n+1}$ such that
\[
 a_{n+1}b_n=a_n,\qquad s_{n+1}=(Ub_n)s_n,\qquad
                        Ub_n=s_{n+1}P_n .
\]
Indeed $1-s_nP_n$ lifts through $Uk$ for
$k:K\to A_n$ the fiber of $a_n$. Take the adjoint
$f:\mathsf F UA_n\to K$ of this lift and use the
cone triangle
\[
       \mathsf F UA_n\xrightarrow{kf} A_n
                       \xrightarrow{b_n} A_{n+1}.
\]
Since $UA_n\in\mathcal L_{t+\eta}\subseteq
\mathcal L_{t+\pi}$, the first object shifted by
$[1]$ lies in $\mathcal A_t$. This puts $A_{n+1}$
there too. The map $a_n$ extends to $a_{n+1}$, and
$Ub_n$ kills $1-s_nP_n$ by adjunction. This gives
the identities with $s_{n+1}$ as displayed, and the
factorization defining $P_{n+1}$ again satisfies
$P_{n+1}s_{n+1}=1$.

\proofstep{The telescope}
Set $A_\infty=\operatorname{Tel} A_n$. It belongs
to $\mathcal A_t$ by closure under sums and cones.
The compatible maps induce a map
$a_\infty:A_\infty\to N$ by exactness on applying
$\operatorname{Hom}(-,N)$ to the telescope triangle.
After applying $U$, this telescope is just $J$, with
induced map $j$.

We check this identification even without functorial
cones. Split
$UA_n$ as $J\oplus K_n'$ by $s_n,P_n$. Such a split
is obtained from the triangle of $s_n$ since its
retraction makes the connecting arrow zero, and a
section of the quotient can be adjusted by $s_n$
to be killed by $P_n$. Now $Ub_n$ is the identity
on $J$ and zero on the complements.

The telescope
of the complements is zero. On $\bigoplus J$,
$1-s$ together with the inclusion of $J$ in position
zero gives an isomorphism
$(\bigoplus J)\oplus J\to\bigoplus J$.
Indeed its inverse on the $n$-th summand has first
component the negative sum of the inclusions of
indices $0$ to $n-1$ and second component the
identity. Hence the cone is $J$ and the quotient
map is the sum of the identities, proving the
assertion about $Ua_\infty$.

\proofstep{The cuts}
We have proved $A_\infty\in\mathcal M_f$ and
obtained a triangle
\[
          A_\infty\longrightarrow N\longrightarrow Q,
       \qquad A_\infty\in\mathcal A_t,\quad
                       Q\in\mathcal W_t\cap\mathcal M_f.
\]
On $\mathcal M_f$ define the high class to be
$\mathcal W_t\cap\mathcal M_f$ and the low class
to be its left orthogonal there. Both shift as
required. The displayed triangles are the cuts.

Indeed $A_\infty$ is low. If $N$ is low then
$\operatorname{Hom}(N,Q)=0$ and
$\operatorname{Hom}(A_\infty[1],Q)=0$, whence
$\operatorname{Hom}(Q,Q)=0$ by the triangle.
Therefore $N\simeq A_\infty$, proving the last
implication in \eqref{eq:low22}. Dually an object
right orthogonal to the low class is high, using
$\operatorname{Hom}(A_\infty,Q[-1])=0$.
Orthogonality gives uniqueness and functoriality
as in \S\ref{sec:cube}.

\proofstep{The bounds}
If $UN\le_\tau t$, rotate the image triangle.
Both $UN$ and $UA_\infty[1]$ are $\le_\tau t$,
the latter since $\eta\le1$. Thus $UQ$ is both
low and high, so $UQ=0$ and $Q=0$. This proves
the first implication in \eqref{eq:low22}.
Equation~\eqref{eq:high22} holds by definition,
and the two bounds give bounded intervals for
every finite object.
\end{proof}

\subsection{Length estimates with displaced cuts}
\label{sec:slack23}

\sectionopening{In this subsection, we show that the cuts $\rho$ of
Theorem~\ref{thm:cut22}, displaced by at most $\eta\le\pi/48$,
suffice for the length construction of \S\ref{sec:length19}. The
key estimate is a projection bound for short slices
(Lemma~\ref{lem:slack23}). With it we verify the twist bound, the
amplification and the heart argument with the new cuts
(Theorem~\ref{thm:slack23}). The hypotheses of
Theorem~\ref{thm:slack23} are reduced to line bundles in
Subsection~\ref{sec:c11-lines}.}

Suppose that $\mathcal M_f$ has the cuts $\rho$
of Theorem~\ref{thm:cut22}, with
$0\le\eta\le\pi/48$. In fact only
\eqref{eq:high22}--\eqref{eq:low22}, exactness of $U$
and the cut rules are used in this subsection. Put
\[
     Z(E)=Z_\tau(UE),\qquad m(E)=m_\tau(UE),\qquad
     p_t(E)=\Re\big(\exp(-\ii t) Z(E)\big),\quad
     r_t(E)=r_t^\tau(UE).
\]
Then \eqref{eq:rk} holds, and the mass is additive
on direct sums and invariant by shift, all by
application of $U$. We make no additivity assumption
for $m$ at the cuts $\rho$. We take advantage of
having only a small discrepancy at their upper ends.

\subsubsection{Summing short slices}

Use superscripts on the truncations to distinguish
the two categories. By
\eqref{eq:high22}--\eqref{eq:low22},
\[
  E>_\rho a,\ E\le_\rho b\quad\Longrightarrow\quad
      UE>_\tau a,\ UE\le_\tau b+\eta .
\]
The following projection estimate avoids summing an
error over the whole phase range.

\begin{lemma}\label{lem:slack23}
Write $E_{a,b}=H^\rho_a L^\rho_b E$ and
$B=UE$. If $[a,b+\eta]\subseteq
[\theta-\pi/2,\theta+\pi/2]$, then
\begin{equation}\label{eq:short23}
 0\le p_\theta(E_{a,b})
      \le m_\tau\big(H^\tau_a L^\tau_{b+\eta} B\big).
\end{equation}
Consequently, if $a_{k+1}=a_k+w$ $(k\in\mathbb Z)$
with $w>\eta$, and each $\theta_k$ is chosen as above
for $(a_k,a_{k+1}]$, then
\[
  \sum_k p_{\theta_k}(E_{a_k,a_{k+1}})\le 2m(E).
\]
\end{lemma}

\begin{proof}
For $A_t=UL_t^\rho E$ there are maps over $B$
\[
          L^\tau_t B\longrightarrow A_t
                        \longrightarrow L^\tau_{t+\eta}B .
\]
The first exists by $UH^\rho_tE>_\tau t$, the
second by $A_t\le_\tau t+\eta$. Each cone belongs to
$(t,t+\eta]$ for $\tau$. Indeed its upper bound
follows by rotation, and for the lower bound use the
cone triangle comparing the two maps to $B$, both
having cone $>_\tau t$. The charge of
$H^\tau_a L^\tau_{b+\eta}B$ minus that of $UE_{a,b}$
is the sum of the charges of the first cone at $a$
and the second cone at $b$. Both project nonnegatively
in direction $\theta$. This proves~\eqref{eq:short23}.
Since $w>\eta$, every $t\in\mathbb R$ lies in at most
two of the intervals $[a_k,a_{k+1}+\eta]$. The right side is bounded by
the mass assigned by $\mu_B^\tau$ to that closed
interval, including any boundary atoms. This proves
the sum bound.
\end{proof}

\subsubsection{Applying the estimate to the length construction}

\begin{theorem}\label{thm:slack23}
In the realization by complexes of
\S\ref{sec:onetwist19}, retain the hypotheses for
Theorem~\ref{thm:real19} using
Corollary~\ref{cor:replace19} with the following
changes.
\begin{enumerate}
\item Use the bounded cuts $\rho$ and the functions
$Z,m$ of this subsection in place of the full phase
data on the category of tests. Impose the stronger
one-twist bound, with $u=\pi/24$,
\[
           E>_\rho t\quad\Longrightarrow\quad
                                  E(h)>_\rho t-u .
\]
\item Require the same charge identity, support
test and cohomology criterion for
$\mathcal S=(-\pi/4,\pi/4]$ as before, now using
$Z$ and the cuts $\rho$.
\end{enumerate}
Then the conclusions of Theorem~\ref{thm:real19}
hold. In \eqref{eq:full19} one may take
$c=8a(M+2)$ or any larger positive constant, with
$a,M$ as in its proof for the bounds obtained below.
Theorem~\ref{thm:unit19} holds with the same additional
hypotheses, using the indicated functions on the
cones. Its weaker test with $r_{-19\pi/24}$ still
suffices.
\end{theorem}

\begin{proof}
We verify each point at which the compatibility of
mass with cuts was used. We suppress the superscript
$\rho$ in phase bounds on the tests.

\proofstep{Twists}
In Proposition~\ref{prop:diagonal19} the argument
by cones of vertex sections uses only the cuts,
orthogonality and triangles. It gives the two bounds
for twists by $g$ when $h\pm g$ are polytopes, with
the present smaller $u$.

For the mass argument cut
$E$ into consecutive intervals $(\theta,\theta+u]$
of width $u$ and write $E_i$ for a single slice.
For any segment summand $J$ of $h$, the objects
$U(E_i(\pm J))$
have phases in $(\theta-u,\theta+2u+\eta]$.
Consequently
\[
  \cos(2u+\eta)m(E_i(\pm J))\le p_\theta(E_i(\pm J))
                           \le 2p_\theta(E_i).
\]
The second inequality follows by projecting the
exact charge identity for the sum of the opposite
twists in Proposition~\ref{prop:diagonal19}.
Since $\cos(2u+\eta)>1/2$, summing with
Lemma~\ref{lem:slack23} and applying the triangle
inequality after twisting gives
$m(E(\pm J))\le8m(E)$. Only finitely many of the
slices are nonzero. Iteration for a bounded number
of segment summands gives the required uniform bound
for $h$.

The rest of the mass argument uses just
rotation, sums and subadditivity, proving
\eqref{eq:mass19}. Thus the proof of
Corollary~\ref{cor:replace19} still applies to give
$|\beta_N(E)|\le a\,m(F(E))$ uniformly.
Here $F(E)$ is the cone in the chosen direction,
unrelated to the left adjoint of \S\ref{sec:rough22}.

\proofstep{Amplification}
Take $T=S^{I_i}$ and write $\beta=\beta_N$.
Proposition~\ref{prop:factor19} first gives
$|Z(F(E))|\le w\,m(E)$ for $w=(M+1)/N$ from
the charge identity and the bound for $T^N$.
Also $F(E)\le b$ and $TE\le b$ if $E\le b$, by
the same cut argument as before. For
$E\in(\theta-u,\theta+u]$ now cut $F(E)$ at
\[
                     t_*=\theta-\pi/2-\eta
\]
into $P\to F(E)\to Q$. The phases of $UP$ lie
in $(\theta-u-\pi,\theta-\pi/2]$ and those of
$UQ$ in $(t_*,\theta+u+\eta]$. Thus
$p_\theta(P)\le0$. They lie within $\pi/3$ of
$\theta-3\pi/4$ and $\theta-\pi/4$, respectively,
since $\pi/4+u+\eta<\pi/3$. The same two projections
as in Proposition~\ref{prop:factor19}, now using
$m(F(E))\le m(P)+m(Q)$, yield
\[
            m(F(E))\le2|Z(F(E))|-4p_\theta(P).
\]

Suppose $1\le n\le N$, $E\le\theta+u$ and
$T^n E>\theta-u$. As before all intermediate
powers satisfy the lower bound by orthogonality.
The octahedron gives $E\to I\to P$ and
$I\to TE\to Q$. In particular $I\le\theta+u$,
and $T^{n-1}I>\theta-u$ since
$T^{n-1}Q[-1]>t_*-u+\pi>\theta-u$.
The same factorization of $x_{P[-1]}$ through
$TI[-1]$ vanishes, as
\[
            P[-1]\le\theta+\pi/2-\eta,\qquad
            TI[-1]>\theta-2u+\pi .
\]
Hence $\beta(I)=\beta(E)$ by the support test.

We have $m(E)\le2p_\theta(E)$ on the thin interval
because $u+\eta<\pi/3$. We give the induction
explicitly. Starting with the trivial bound for
$n=0$, use the bound for $n-1$ on $I$ and the
one-step estimate on $E$ to get
\begin{align*}
 n|\beta(E)| &\le
   4a(1+(n-1)w)(p_\theta(E)+p_\theta(P))
                 +a\,m(F(E))\\
 &\le 4a(1+nw)p_\theta(E)
                      +4a(n-1)w p_\theta(P)\\
 &\le 4a(1+nw)p_\theta(E).
\end{align*}
Apply this for $n=N$ to the consecutive slices
$(\theta,\theta+u]$. Each qualifies by the bound
for $T^N$. Summation using Lemma~\ref{lem:slack23}
gives $N|\beta(E)|\le8a(M+2)m(E)$ on all objects.

\proofstep{The heart and kernels}
The same cuts give the heart and the quotient-closed
sector of \S\ref{sec:length19}. On $\mathcal S$,
$2\Re Z(X)\ge2\cos(\pi/4+\eta)m(X)\ge m(X)$.
On the full heart the $\tau$-phases of the images
are in $(-\pi/4,3\pi/4+\eta]$. The proof of the
upper bound for $\nu^+$ preceding
Proposition~\ref{prop:freyd19} only needs
$2\cos u'+1\le0$ above $2\pi/3$ in this interval,
which still holds. For a subobject $V$ of $X$
with quotient $Q$ in the heart we still have
$r_{5\pi/24}(Q[-1])=0$ by the lower bound for
$UQ[-1]$. The proof thus gives exactly the same
finite upper bound. With \eqref{eq:sector19} proved
by the new amplification, the functor argument of
Proposition~\ref{prop:freyd19} and the section
argument of Theorem~\ref{thm:real19} apply unchanged.

Finally the identity for the kernel in the heart
of a cone $K$ in Theorem~\ref{thm:unit19} uses
only the cuts. For the weaker test set
$\alpha=-19\pi/24$. Then
\[
       r_\alpha(L_{-\pi/4}^\rho K)=r_\alpha(K)
\]
by applying \eqref{eq:rk} to the cut and its
rotation. Both $H_{-\pi/4}^\rho K$ and its shift
by $[-1]$ have $r_\alpha=0$ because of
\eqref{eq:high22}. This proves the last assertion.
\end{proof}

\subsection{Reduction to line bundles on a product of lines}
\label{sec:c11-lines}

\sectionopening{In this subsection, we reduce the cohomological
conditions of Theorem~\ref{thm:slack23} to tests on shifted line
bundles $G_{e,c}(M)$ with coefficients on the product $X$ of $d$
lines. Every complex on $X$ is an iterated extension of such bundles
(Lemma~\ref{lem:boxgen23}). Hence phase bounds for these bundles in
reference phase data $\tau$ give all the hypotheses of
Theorem~\ref{thm:slack23} except the support test
(Proposition~\ref{prop:boxes23}). The reference data are constructed
in Corollary~\ref{cor:reference26}.}

Write $H^j_X(E(a))$ for the cohomology of the total
complex of restrictions in \S\ref{sec:ordered21},
and $\chi_X(E(a))$ for its alternating sum of lengths.
For $e\in\{0,1\}^d$, $|e|=\sum e_i$, an integer $c$
and a coefficient module $M$, put
\[
  G_{e,c}(M)=
       M\otimes_{\Q}\mathcal O_X(e-(c+2)\mathbf u)
                                                [d-|e|].
\]
Coefficient modules here are rational vector spaces
with the prescribed auxiliary action. For
$e'\in\{0,1\}^d$ we have
\[
 H^j_X\big(G_{e,c}(M)(c\mathbf u+e')\big)=
  \begin{cases}
    M,& e=e',\ j=0,\\
    0,&\text{otherwise}.
  \end{cases}
\]
Indeed the degree in each factor before the shift
is $e_i+e'_i-2$, so a mismatch gives $-1$, two zeros
give $-2$, and two ones give zero.

\begin{lemma}\label{lem:boxgen23}
A complex $E$ on $X$ is obtained by finitely many
extensions from the complexes
\[
          G_{e,c}\big(\mathbf R\Gamma_X
                            (E(c\mathbf u+e))\big)
                    \qquad(e\in\{0,1\}^d),
\]
each used once, where $\mathbf R\Gamma_X$ denotes the
total restriction complex. If the coefficient complexes
in this formula have bounded cohomology, the terms can
be refined to
\[
      G_{e,c}\big(H^j_X(E(c\mathbf u+e))\big)[-j].
\]
The latter statement holds also after a triangulated
localization killing the terms from complexes having
only length-zero cohomology, provided only finitely
many of the lengths are nonzero.
\end{lemma}

\begin{proof}
Use the two copies of a line with coordinates $x,y$
and the complex in degrees $-1,0$
\[
 \mathcal O_x(c)\boxtimes\mathcal O_y(-c-2)
       \longrightarrow
 \mathcal O_x(c+1)\boxtimes\mathcal O_y(-c-1),
\]
the arrow being multiplication by the determinant
of their two homogeneous columns. Here $\boxtimes$
denotes the external tensor product of line bundles.
The restriction of the final line to the diagonal
is canonically trivial. The complex resolves the
structure sheaf of that diagonal. Tensor the $d$
complexes in the independent coordinates and then
tensor by $E$ in the $x$ variables. On a pair of
standard affine charts each determinant sets
$y_i=x_i$ or $x_i y_i=1$ in affine coordinates,
up to an invertible factor. The first equation
gives a monic elimination, the second an injection
with quotient obtained by inverting $x_i$, as in
Theorem~\ref{thm:resolve19}.

This proves exactness
away from the diagonal quotient, successively in
the coordinates, for arbitrary coefficient modules.
It continues to hold after further localizations.

Take the total restriction complex in $x$, keeping
a chart in $y$. Projection to the diagonal quotient
is a quasi-isomorphism, by this exactness and the
finite-width argument of \S\ref{sec:ordered21}.
On the diagonal we get $E$ itself up to
quasi-isomorphism by the augmented principal-cover
calculation there, compatibly on intersections in
$y$. Filtering by the resolution degree on the
other side gives the terms claimed, since choosing
the second term in the coordinates with $e_i=1$
leaves $d-|e|$ occurrences of degree $-1$. Terms
of equal degree are direct sums and can be treated
separately.

Finally truncate a coefficient complex
above and below its relevant degrees and then one
degree at a time. The consecutive quotients are
quasi-isomorphic to the cohomology modules in
their own degrees, by taking cycles in the final
degree of each lower truncation. The discarded
tails vanish under the indicated assumptions.
\end{proof}

For the next proposition suppose that the categories
of \S\ref{sec:rough22} are realized by complexes with
\[
    \mathsf F=\mathcal B\otimes_{\mathcal O_Y}^{\mathbf L}
                       \rho_*(-),\qquad
    U=\rho^!\circ\operatorname{For},
\]
where $\operatorname{For}$ forgets the algebra action
on $Y$. Require the stated exact adjunction and
detection and sum properties, a natural identification
$\operatorname{For}(E(h))\simeq(\operatorname{For}E)(1)$,
and that $U\mathsf F$ is given by $T$ of
Theorem~\ref{thm:box21}.

In using localizations
assume these identifications, the comparison in
Corollary~\ref{cor:coind21} on lengths, and
Lemma~\ref{lem:boxgen23} pass to them.

Let
$\mathcal D_f$ consist of objects of finite total
cohomology length on the unit cube at $0$, with
bounded range of nonzero lengths there, closed under
the twists and permutations. Assume the comparison
of coefficients makes
\[
    h^j(E(nh))=\ell H^j_Y((\operatorname{For}E)(n))
\]
for the cohomology used in \S\ref{sec:length19}.

Assume lengths are continuous on increasing unions
and the cube cohomology functors preserve sums, with
the telescope calculation of \S\ref{sec:rough22}
valid before any localization. In case of localization
assume finiteness and lengths can be tested on
representatives, the quotient functor preserves
countable direct sums and each map with prescribed
source representative is of the form $s^{-1}g$,
with $g$ a map on representatives and $s$ inverted
in the localization. We will use a fixed number $d$ independent
of $N$.

\begin{proposition}\label{prop:boxes23}
Fix $0<\eta\le\pi/48$, $y\ge 4d(2d+1)/\eta$
and an integer $c>2dy/\eta$. Put $z=c/2+\ii y$.
Suppose there are phase data $\tau$ on $\mathcal D_f$
as in \S\ref{sec:rough22} satisfying the following
conditions, uniformly in the coefficient category.
\begin{enumerate}
\item The finite lower classes are permutation
invariant and satisfy \eqref{eq:turn21}.
The charge is
\begin{equation}\label{eq:boxcharge23}
      Z_\tau(B)=\sum_e z^{|e|}(1-z)^{d-|e|}
                                         \chi_X(B(e)).
\end{equation}
\item With a fixed $C>0$ we have
$\sum_{e,j}\ell H^j_X(B(e))\le C m_\tau(B)$.
For every finite-length coefficient module $M$,
\begin{equation}\label{eq:linebound23}
   G_{e,0}(M)\le_\tau\eta,\qquad
   G_{e,c}(M)>_\tau-\eta,\qquad
                 m_\tau(G_{e,c}(M))\le C\ell(M).
\end{equation}
\item Common bounded phase intervals in $\mathcal D_f$
give a common bounded range of nonzero cohomology
lengths on the unit cube at zero.
\end{enumerate}
Then the cuts, one-twist bound, charge identity and
sector criterion in Theorem~\ref{thm:slack23} hold
with $b=c+d$. One can take $\sum_{n=0}^b p_n=d!$.
The weaker test following Theorem~\ref{thm:unit19}
holds, in fact with only the terms of negative
cohomological degree on the right. The support
test of Corollary~\ref{cor:replace19} is a separate
hypothesis.
\end{proposition}

\begin{proof}
\proofstep{The cuts and the one-twist bound}
The telescope criterion of
Lemma~\ref{lem:c11-telcrit} applies to the unit cube
by the second and third assumptions. Indeed in
a localization, lift an entire sequence successively,
using the prescribed source at each step and taking
the target of $g$ as the next representative. The
lifted cones represent the given cones. The telescope
of the representatives gives the desired telescope
by exactness and preservation of countable sums.

The bound on $y$ gives \eqref{eq:free22} by
Theorem~\ref{thm:box21}, and hence the cuts of
Theorem~\ref{thm:cut22}. From \eqref{eq:turn21}
for the inverse twist, orthogonality gives
$B>_\tau t\Rightarrow B(\mathbf u)>_\tau t-4d/y$.
As $U(E(h))=(UE)(\mathbf u)$,
\eqref{eq:high22} proves the required bound.

\proofstep{The coefficients $p_n$ and the sector criterion}
Corollary~\ref{cor:coind21} at the cube based at
zero now gives
\[
     p_n=\Re\sum_e z^{|e|}(1-z)^{d-|e|}a_{e,n}
           \quad(0\le n\le d),\qquad
     p_n=0\quad(d<n\le b).
\]
Since $\sum_{n=0}^d a_{e,n}=d!$ for every $e$, the
binomial theorem gives
\[
  \sum_{n=0}^b p_n=d!\,\Re\sum_e z^{|e|}(1-z)^{d-|e|}
     =d!\,\Re\big(z+(1-z)\big)^d=d!.
\]
The comparison at both $0$ and $c$
gives vanishing cohomology lengths outside degree
zero in the two cubes for $UE$ whenever the sector criterion's
vanishing assumption holds on $0\le n\le b$.

An object with all lengths zero on the unit cube
at zero vanishes. Indeed its countable direct sum
still has all those lengths zero, so is finite.
Adding one more copy does not change that sum up
to isomorphism, hence the original object has mass
zero. This also kills the zero-length coefficient
tails in Lemma~\ref{lem:boxgen23}, by first applying
$G_{e,0}$ and then twisting. Use
Lemma~\ref{lem:boxgen23} at zero for the upper
bound, and at $c$ for the lower bound. Extension
closure and \eqref{eq:linebound23} show
$UE\in(-\eta,\eta]$ for $\tau$, hence
$E\in\mathcal S$ by
\eqref{eq:high22}--\eqref{eq:low22}.

\proofstep{The weaker test}
Set $\alpha=-19\pi/24$. Apply the same
resolution at $c$ to $UK$. The terms of
cohomological degree $j\ge0$ have lower phase bound
$-\eta+j\pi>\alpha+\pi/2$, hence $r_\alpha^\tau=0$.
For the other terms bound this projection by mass.
Applying \eqref{eq:rk} to the successive extensions
and using Corollary~\ref{cor:coind21} gives
\[
  r_\alpha(K)\le C\sum_e\sum_{j<0}
                 \ell H^j_X\big((UK)(c\mathbf u+e)\big)
         \le C\,2^d d! \sum_{n=c}^{c+d}
                                  \sum_{j<0} h^j(K(nh)).
\]
For the cones of the polynomial maps in
Theorem~\ref{thm:unit19} only $j=-1$ occurs on the
right. This proves the claimed test.
\end{proof}

The parameters are chosen so that the upper bound
$d\arg z$ and the lower endpoint
$d\arg(1+c-z)$, with principal arguments, would
suffice in \eqref{eq:linebound23}. Indeed
\[
  |d\arg z|,\ |d\arg(1+c-z)|\le 2dy/c<\eta .
\]
This explains the two widely separated cubes.

We have reduced the estimates to a problem on the product
of lines, with no need to construct a second
phase measure on the category of modules over
$\mathcal B$. The existence of the reference phase
data with the properties of
Proposition~\ref{prop:boxes23} does not follow from
the calculation of the charge alone.

\section{Phase measures, diagram complexes and permutations}\label{sec:grp7}

\sectionopening{In this section, we construct the reference phase
data required in Proposition~\ref{prop:boxes23}. In
Subsection~\ref{sec:pair24} we state the main categorical step: a
stability is obtained from two evaluations $U_0,U_1$ with rotated
charges (Theorem~\ref{thm:pair24}). It is proved in
Subsection~\ref{sec:c11-pairproof} by minimizing an additive function
on a heart. In Subsection~\ref{sec:diagrams25} we apply it one
coordinate at a time to complexes of diagrams, obtaining stabilities
$\sigma_z$ with multilinear charge (Theorem~\ref{thm:family25}). In
Subsection~\ref{sec:angles26} we show that $\sigma_z$ does not depend
on the order of the coordinates, that a twist corresponds to a
translation of $z$ (Theorem~\ref{thm:twist26}), and that these data
satisfy the conditions of Proposition~\ref{prop:boxes23}
(Corollary~\ref{cor:reference26}).}

\subsection{Constructing a phase measure from two evaluations}
\label{sec:pair24}

\sectionopening{In this subsection, we give the main categorical
step for adding a coordinate to the reference charge
\eqref{eq:boxcharge23}, which is multilinear in the separate
coordinates. We show that a stability has a mass and phase measures
(Lemma~\ref{lem:measure24}), state the hypotheses for adjoining a
coordinate and the resulting stability (Theorem~\ref{thm:pair24}),
and set up the heart used in its proof. The proof is completed in
Subsection~\ref{sec:c11-pairproof}.}

The construction allows continuous lengths. In particular no
smallest positive jump in length is assumed in the minimization
argument.

\subsubsection{From angles to measures}

Call a system of bounded cuts with the rules of
\S\ref{sec:cube} a \emph{slicing}. For this term we
require just the triangle and cut rules. A stability
in this section is a slicing and a complex-valued
charge $Z$ additive on triangles and invariant under
isomorphisms, with the following property for
$0<b-a\le\pi$,
\begin{equation}\label{eq:strict24}
  0\ne E\in(a,b]\quad\Longrightarrow\quad
   Z(E)=r\exp(\ii u)\quad\text{for some }r>0,\quad a<u\le b .
\end{equation}

\begin{lemma}\label{lem:measure24}
A stability gives the phase data of \S\ref{sec:cube},
with mass detecting zero. For a stability,
\[
  \big(E\le t'\ \text{for all}\ t'>t\big)
     \ \Longrightarrow\ E\le t .
\]
\end{lemma}

\begin{proof}
\proofstep{Total variation}
For fixed $E$ consider $F(t)=Z(L_tE)$. It is zero
far to the left and constant far to the right. An
increment $F(b)-F(a)$ is the charge of the slice
on $(a,b]$. In an interval of length $w<\pi/2$
all subincrements have nonnegative projection onto
the first endpoint direction, at least $\cos w$
times their absolute values by \eqref{eq:strict24}.
Thus the total variation $V(a,b)$ of $F$ on
$[a,b]$ satisfies
\[
       \cos w\, V(a,b)\le |F(b)-F(a)|\le V(a,b).
\]
By inserting partition points variation adds on
adjacent intervals, so the full variation is finite.
In fact $V(a,b)$ is also the limit of the polygonal
sums on any meshes tending to zero, by the displayed
bounds.

Variation is additive for direct sums here,
as on each short interval the absolute value of the
sum of the two increments is between $\cos w$ times
the sum of absolute values and that sum itself.

\proofstep{The measure}
Let $v(t)$ be the variation up to $t$, with final
value $m$. Send Lebesgue measure on $(0,m)$ to
the line by the nondecreasing map
\[
                  q\longmapsto\inf\{t:v(t)\ge q\}.
\]
This gives a measure of mass $m$, supported in the
closure of any phase interval for $E$. The mass
through $t$ including its endpoint is $v(t+)$,
by taking right limits, so the measure is additive
for direct sums. At a cut $t$, the variations of
$L_tE$ and $H_tE$ up to $s$ are
$v(\min(s,t))$ and $\max(0,v(s)-v(t))$ by
the slice triangles. Thus the value at a jump
allocates the atom exactly as permitted there.

For a partition of a bounding interval, the portion
$v(a)<q<v(b)$ maps into $[a,b]$. The integral of
$\exp(\ii u)$ on this portion differs from the
increment of $F$ by at most
$(2w+1-\cos w)V(a,b)$ for $b-a\le w<\pi/2$,
by comparison with the left endpoint. Passing to
small meshes gives charge $Z(E)$.

\proofstep{Shift and detection of zero}
Shift translates
the variation by $-\pi$ since the charge changes
sign. If $m=0$, every sufficiently short slice
is zero by \eqref{eq:strict24}, hence so is $E$.
Finally if $E\le t'$ for every $t'>t$,
$H_tE$ belongs to every $(t,t']$. A nonzero
charge cannot satisfy all those strict lower
bounds with the indicated upper bounds.
\end{proof}

\subsubsection{Hypotheses for adjoining a coordinate}

Let $\mathcal T$ have a stability $\tau$. On another
triangulated category $\mathcal C$ suppose an initial
slicing $\rho$ is given by exact functors
$U_0,U_1:\mathcal C\to\mathcal T$, in the sense that
\[
  E\le_\rho t\iff U_0E,U_1E\le_\tau t,\qquad
  E>_\rho t\iff U_0E,U_1E>_\tau t .
\]
Then the cuts go to cut triangles by uniqueness, and
$U_0E=U_1E=0\Rightarrow E=0$ by orthogonality. Fix $a_0,a_1>0$
and $\phi_0\le\phi_1<\phi_0+\pi$. Put
\[
 \bar\phi=(\phi_0+\phi_1)/2,\qquad
 \alpha=(\phi_1-\phi_0)/2,
\]
\[
 \mu(E)=\sum_{i=0}^1 a_i m_\tau(U_i E),\qquad
 Z(E)=\sum_{i=0}^1 a_i\exp(\ii\phi_i) Z_\tau(U_i E).
\]
The function $\mu$ is additive at $\rho$-cuts and
on direct sums, invariant by shift and subadditive
on triangles by~\eqref{eq:rk}. Moreover
\[
  \mu(E)=0\ \Longrightarrow\ E=0,\qquad |Z(E)|\le\mu(E).
\]

\begin{hypothesis}\label{hyp:complete24}
For any sequence $A_n\to A_{n+1}$ bounded in a
common $\rho$-interval with
\[
  \sum_n\mu\big(C(A_n\to A_{n+1})\big)<\infty,
\]
there is an object $A$ with compatible maps
$A_n\to A$ such that $\mu(C(A_n\to A))\to0$. Any compatible family $A_n\to D$
factors through these maps by some $A\to D$.
For an inverse sequence $A_{n+1}\to A_n$ under the
same bounds there is an object $A$ with compatible
maps $A\to A_n$ such that $\mu(C(A\to A_n))\to0$.
\end{hypothesis}

\begin{theorem}\label{thm:pair24}
Under Hypothesis~\ref{hyp:complete24} there is a
stability $\sigma$ on $\mathcal C$ with charge $Z$
satisfying
\begin{align}
 (\forall i,\ U_iE\le_\tau t-\phi_i)
    &\ \Longrightarrow\ E\le_\sigma t
         \ \Longrightarrow\
          (\forall i,\ U_iE\le_\tau t-\phi_0),\label{eq:low24}\\
 (\forall i,\ U_iE>_\tau t-\phi_i)
    &\ \Longrightarrow\ E>_\sigma t
         \ \Longrightarrow\
          (\forall i,\ U_iE>_\tau t-\phi_1),\label{eq:high24}\\
     \mu(E)\cos\alpha &\ \le\ m_\sigma(E)
                     \ \le\ \mu(E).\label{eq:mass24}
\end{align}
\end{theorem}

We construct the cuts by minimizing an additive
function on a heart. The proof of existence will
use only monotone sequences of subobjects, first
increasing to obtain quotients with a strict sign
and then decreasing to approach the infimum.

Write $\lambda$ for the slicing obtained by adding
$\bar\phi$ to all $\rho$-phases. We use
$E\ge_\lambda s$ to mean $E>_\lambda u$ for every
$u<s$. For a fixed $t$ consider the heart
\[
                  \mathcal H_t=
                (t-\pi/2,t+\pi/2]_\lambda
\]
and the real additive functions
\[
 I(E)=\Im\big(\exp(-\ii t)Z(E)\big),\qquad
 R(E)=\sum_i a_i\Re\big(\exp(-\ii(t-\bar\phi))
                                         Z_\tau(U_i E)\big).
\]
For the use of hearts see the argument with
\cite[Theorem~8]{Achar19} in \S\ref{sec:length19}.
Within the heart lower phase bounds are preserved
by subobjects and upper bounds by quotients. For
the former assertion rotate the quotient triangle,
using that the quotient shifted by $[-1]$ is above
$t+\pi/2$. The latter follows by the opposite
rotation. Cuts inside the interval give subobjects
and quotients there.

Fix $\alpha<\beta<\pi/2$. We use the following
bounds for objects of $\mathcal H_t$.
\begin{enumerate}
\item $R(E)\ge0$. On the smaller closed interval
$E\ge_\lambda t-\beta$, $E\le_\lambda t+\beta$,
\begin{equation}\label{eq:cone24}
                  R(E)\ge\cos\beta\,\mu(E).
\end{equation}
\item For $E\ne0$,
\[
  E>_\lambda t+\beta\Rightarrow I(E)>0,\qquad
  E\le_\lambda t-\beta\Rightarrow I(E)<0 .
\]
\end{enumerate}
Indeed the first assertion follows by projecting
the two measures after shifting their angles by
$\bar\phi$. In the second, the further angular
changes $\pm\alpha$ keep the shifted phases
strictly in $(t,t+\pi)$ or $(t-\pi,t)$ respectively.

We also need the bounds $\le_\lambda u$ and
$\ge_\lambda u$ to persist in limits under maps
with $\mu$ of the cones tending to zero, in either
direction. To see this apply each $U_i$. In
$\mathcal T$ each $r_s$ changes by at most the
mass of the cone by \eqref{eq:rk} and rotation.
For every $b$,
\[
  E\le_\tau b\iff r_s(E)=0\ \text{for all}\ s\ge b+\pi/2 .
\]
Indeed the vanishing forces the measure to be supported on
$(-\infty,b]$, by the positivity of $\cos(u-s)$ for
$|u-s|<\pi/2$ in the definition of $r_s$. For every $b'>b$ this gives
$m_\tau(H_{b'}E)=0$ and one uses
Lemma~\ref{lem:measure24}. Similarly $E\ge_\tau b$ if and only if $r_s(E)=0$
for all $s\le b-\pi/2$, by
considering the low cuts at every $b'<b$. Applying
these tests with $b=u-\bar\phi$ proves the assertion.

\subsection{Proof of the stability theorem for two evaluations}
\label{sec:c11-pairproof}

\sectionopening{In this subsection, we prove
Theorem~\ref{thm:pair24}, using the heart $\mathcal H_t$ and the
functions $I,R$ of Subsection~\ref{sec:pair24}. Every object of the
heart has a subobject in $\mathcal T_t$ with quotient in
$\mathcal F_t$ (Lemma~\ref{lem:opt24}). From these decompositions we
build the new cuts and prove their order and the sector condition.
We then compare the masses. The same construction, with the
modifications of Theorem~\ref{thm:exact28}, gives an exact phase
measure on the tests in Subsection~\ref{sec:exact28}.}

\subsubsection{An optimum in the heart}

Put
\begin{align*}
  \mathcal T_t&=\{E\in\mathcal H_t:
     I(Q)\le0\text{ for every quotient $Q$ of $E$}\},\\
  \mathcal F_t&=\{E\in\mathcal H_t:
     I(S)>0\text{ for every nonzero subobject $S$ of $E$}\}.
\end{align*}
Both are extension closed
by taking the image of the first term in a quotient,
or intersecting a subobject with that term, and
using additivity. Taking the image gives
$\operatorname{Hom}(T,F)=0$ for $T\in\mathcal T_t$,
$F\in\mathcal F_t$.

\begin{lemma}\label{lem:opt24}
Every $E\in\mathcal H_t$ admits a short exact
sequence with subobject in $\mathcal T_t$ and
quotient in $\mathcal F_t$.
\end{lemma}

\begin{proof}
\proofstep{Admissible subobjects}
Call $A\subseteq E$ admissible if
\[
      A\le_\lambda t+\beta,\qquad E/A\ge_\lambda t-\beta .
\]
For $A\subseteq A'$ both admissible, the difference
$A'/A$ is in the smaller interval, being a quotient
of $A'$ and a subobject of $E/A$. Hence
\begin{equation}\label{eq:cost24}
 |I(A')-I(A)|\le\mu(A'/A)
                   \le\frac{R(A')-R(A)}{\cos\beta}.
\end{equation}
Here $0\le R(A)\le R(E)$, and $R(A)<R(A')$ if
$A\subsetneq A'$. Also $I$ is bounded
below on the admissible objects. In fact take
$\beta<\gamma<\pi/2$. The cut $L^\lambda_{t-\gamma}E$
is contained in every admissible $A$, by
orthogonality. The same inequality with denominator
$\cos\gamma$ bounds the change from this fixed
subobject to $A$.

Any subobject $X$ can be replaced by an admissible
one without increasing $I$. First remove its
quotient above $t+\beta$ using the $\lambda$-cut.
Then, for the resulting $X'$, add the low subobject
$L^\lambda_{t-\beta}(E/X')$ by taking its inverse
image in $E$. Both changes have the desired sign
by the bounds in the heart.

\proofstep{Monotone sequences}
An increasing sequence of admissible subobjects
of $E$, all contained in a fixed $D\subseteq E$,
admits an admissible upper bound in $D$ at which
$I$ and $R$ have their limiting values. Indeed
\eqref{eq:cost24} gives summability of the cone
sizes. Use the direct part of
Hypothesis~\ref{hyp:complete24}, factoring the maps
to $D$ to get $A\to D\to E$. Write $B$ for the
cone. Comparing with each $A_n\to E$ by the
octahedron gives a map $E/A_n\to B$ whose cone
is $C(A_n\to A)[1]$. The limit bounds proved
above give $A\le_\lambda t+\beta$ and
$B\ge_\lambda t-\beta$. It follows from the
triangle and $E\in\mathcal H_t$ that $A,B$ are
in the heart.

Indeed use $B[-1]\to A\to E$ for
the lower bound on $A$, and $E\to B\to A[1]$
for the upper bound on $B$. This gives the desired
subobject with the claimed inclusions. The limits
of both functions follow from additivity and
$|I|,|R|\le\mu$ on the cones.

A decreasing sequence
has an admissible lower bound with the analogous
limiting values. Use the inverse part of the same
hypothesis, composing $A\to A_n\to E$ and using
$B\to E/A_n$ this time.

\proofstep{Forcing the quotient condition}
Suppose $E/D\in\mathcal F_t$ and $X\subseteq D$
is admissible in $E$. We claim that there exists
an admissible $Y$ with
\[
       X\subseteq Y\subseteq D,\qquad I(Y)\le I(X),
                         \qquad E/Y\in\mathcal F_t .
\]
Among enlargements in $D$ at nonincreasing $I$,
there is a maximal one. Starting from $X$, at
step $n\ge1$ choose the next admissible enlargement
within $1/n$ in $R$ of the supremum for all
permitted enlargements of the current object.
Take the upper bound just proved. Any further
enlargement at nonincreasing $I$ was permissible
at every step and so cannot strictly increase
$R$. This proves maximality by \eqref{eq:cost24}.

For this $Y$, if $D/Y$ has a nonzero subobject
$V$ with $I(V)\le0$, its low part at $t+\beta$
is nonzero and still has $I\le0$, by strict
positivity on the part removed. Add this low part
to $Y$ to obtain $Y'\subseteq D$ with
$Y'\le_\lambda t+\beta$. Now add the low part at
$t-\beta$ of $E/Y'$ to restore admissibility.
This keeps the enlargement inside $D$, since the
part added has only quotients with $I\le0$ and
hence maps trivially to $E/D$. The result contradicts
maximality. Thus $D/Y\in\mathcal F_t$, and extension
closure gives the claim.

\proofstep{Attaining the infimum}
Let $m_*$ be the infimum of $I$ on admissible
subobjects. Start with $D=L^\lambda_{t+\beta} E$.
This is admissible and $E/D\in\mathcal F_t$, since
every nonzero subobject of the latter is above
$t+\beta$. Given such a $D$ and an admissible $C$
with $I(C)<m_*+1/n$, take $D\cap C$. Its value of
$I$ is at most $I(C)$ because $C/(D\cap C)$ embeds
in $E/D$. Its quotient in $E$ embeds in
$(E/D)\oplus(E/C)$, so is $\ge_\lambda t-\beta$.
Removing the part of $D\cap C$ above $t+\beta$
preserves this last property by extension and
produces an admissible $X\subseteq D$ with
$I(X)<m_*+1/n$. The claim gives a new $D$ inside
the previous one with quotient in $\mathcal F_t$
and $I<m_*+1/n$.

Iterating and taking the lower bound of the resulting
decreasing sequence gives an admissible minimizer.
Apply the claim once more, within $E$ itself, to
get a minimizer $A$ with $E/A\in\mathcal F_t$.
It minimizes over all subobjects by the replacement
argument. For every quotient $A/K$ this implies
$I(A/K)\le0$. Thus $A\in\mathcal T_t$.
\end{proof}

\subsubsection{The cuts and their order}

We continue with the proof of Theorem~\ref{thm:pair24}.
At $t$ put $l=t-\pi/2$, $h=t+\pi/2$. Define the
new lower and upper classes respectively by
\begin{align*}
 \mathcal P_t&=\{E:E\le_\lambda h,\
                         H^\lambda_l E\in\mathcal T_t\},\\
 \mathcal Q_t&=\{E:E>_\lambda l,\
                         L^\lambda_h E\in\mathcal F_t\}.
\end{align*}
We have $\operatorname{Hom}(P,Q)=0$ for
$P\in\mathcal P_t$, $Q\in\mathcal Q_t$.
By the original cuts such a map factors through
a map between the indicated heart terms.
Conversely every object has a triangle with these
two ends. Apply Lemma~\ref{lem:opt24} to
$H^\lambda_l L^\lambda_h E$. Compose the quotient
map onto its $\mathcal F_t$ part with the map from
$L^\lambda_h E$, and take the fiber. The octahedra
give this fiber as an extension of the $\mathcal T_t$
part by $L^\lambda_l E$, and its cone over $E$ as
an extension of $H^\lambda_h E$ by the $\mathcal F_t$
part. These are the two required objects.

Since
$\mathcal P_t[1]\subseteq\{E:E\le_\lambda l\}$
and $\mathcal Q_t[-1]\subseteq\{E:E>_\lambda h\}$, the same orthogonality argument as
in Theorem~\ref{thm:cut22} shows these are mutual
orthogonals and gives functorial cuts. Translation
by $[1]$ takes the classes at $t$ to those at
$t-\pi$ by the definition of $I$.

For $E\le_\lambda h$, membership in $\mathcal P_t$
is equivalent to $I(B)\le0$ for every triangle
$A\to E\to B$ with $A\le_\lambda h$, $B>_\lambda l$.
Indeed $B$ belongs to the heart by rotation, and
is a quotient of $H^\lambda_l E$ in the heart.
For the latter statement apply the degree-zero
heart cohomology sequence, since $A$ is in its
nonpositive half. Conversely all these quotients
occur by taking fibers. Dually for $E>_\lambda l$
membership in $\mathcal Q_t$ is equivalent to
$I(A)>0$ for every nonzero $A$ in the same tests.

It follows already that
\begin{equation}\label{eq:rough24}
   E\in\mathcal P_t\ \Longrightarrow\
            E\le_\lambda t+\alpha,\qquad
   E\in\mathcal Q_t\ \Longrightarrow\
            E>_\lambda t-\alpha .
\end{equation}
For the first take $B=H^\lambda_{t+\alpha}E$.
Its nonzero images would have, after the two
rotations by $\phi_i$, charges with arguments
strictly above $t$ and below $t+\pi$ by
\eqref{eq:strict24}. For the second use
$A=L^\lambda_{t-\alpha}E$, whose rotated charges
have nonpositive imaginary projection at $t$.
These bounds imply the second implications in
\eqref{eq:low24} and \eqref{eq:high24}. They
also give boundedness of the new cuts on each
object by orthogonality.

For the first implication in \eqref{eq:low24},
the two hypotheses imply $E\le_\lambda h$.
In each test triangle as above, rotation gives
$U_i B\le_\tau t-\phi_i$, since
$U_i A[1]\le_\tau l-\bar\phi$. Together with
$B>_\lambda l$ this gives $I(B)\le0$.
Dually in \eqref{eq:high24}, the hypotheses imply
$E>_\lambda l$. We have $U_i A>_\tau t-\phi_i$
using $U_i B[-1]>_\tau h-\bar\phi$. By $A\le_\lambda h$
and \eqref{eq:strict24} this gives $I(A)>0$ for
$A\ne0$.

We prove the order of the cuts and the sector
condition together. Write $p_t(E)=\Re(\exp(-\ii t)Z(E))$.
For $E\in\mathcal Q_t$ with $E\le_\lambda t+\beta$,
$\alpha<\beta<\pi/2$, we claim
\begin{equation}\label{eq:abel24}
        \cos\alpha\,\mu(E)
               \le p_t(E)+\tan\beta\,I(E).
\end{equation}
By \eqref{eq:rough24} cut $E$ in the original
$\lambda$-interval $(t-\beta,t+\beta]$. Take a
partition of $[-\beta,\beta]$ with endpoints $s_j$
in increasing order and mesh $w<\pi/2-\alpha$.
For consecutive slices $E_j$ ending at $t+s_j$,
\[
 \cos(w+\alpha)\mu(E_j)
      \le p_{t+s_j}(E_j)
      =\cos(s_j)\big(p_t(E_j)+\tan(s_j) I(E_j)\big).
\]
Indeed in the two images the deviations from the
endpoint after rotation are at most $w+\alpha$.
The bracket is nonnegative, so the cosine can
be replaced by one on the right. By the subobject test for $\mathcal Q_t$ on the
corresponding initial segments,
$\sum_{j\le k}I(E_j)\ge0$ for every $k$.
Summation by parts bounds the sum of
$\tan(s_j) I(E_j)$ by $\tan\beta\,I(E)$.
Additivity of $\mu$ at the old cuts and $w\to0$
give \eqref{eq:abel24}.

Choose $\delta=(\pi/2-\alpha)/3$ and now
$\beta=\alpha+2\delta$. Suppose
$0\ne E\in\mathcal Q_t\cap\mathcal P_s$ with
$|s-t|\le\delta$. By \eqref{eq:rough24} we have
$E\le_\lambda t+\beta$ and $E>_\lambda s-\pi/2$.
Thus $I(E)>0$ and
$\Im(\exp(-\ii s)Z(E))\le0$ by the two tests
applied to the identity. If $s\le t$, put $x=t-s$.
By \eqref{eq:abel24},
\[
 \Im(\exp(-\ii s)Z(E))
      =\cos x\, I(E)+\sin x\, p_t(E)
      \ge(\cos x-\sin x\tan\beta)I(E)
                                  +\sin x\cos\alpha\,\mu(E)>0 ,
\]
since $x+\beta\le\pi/2$ and $\mu$ detects zero.
Thus $s>t$. The two signs then force the argument
of $Z(E)$ into $(t,s]$.

In particular $\mathcal P_s\subseteq\mathcal P_t$
when $0\le t-s\le\delta$. Indeed for $E\in\mathcal P_s$
cut at $t$ into $A\to E\to B$. We have
$A[1]\le_\lambda t+\alpha-\pi\le s-\alpha$, so
$A[1]\in\mathcal P_s$ by \eqref{eq:low24}.
Extension closure, from orthogonality, now puts
$B$ in $\mathcal P_s\cap\mathcal Q_t$, hence $B=0$.
Subdivision proves the general inclusion.

This gives
the slicing $\sigma$. Cutting at intervals of length
at most $\delta$ proves \eqref{eq:strict24} on all
intervals of length at most $\pi$. Indeed all nonzero
summands have arguments in the same half-open sector,
which is closed under such addition. At width $\pi$
the projection on the inward normal is positive
unless every summand is on the included boundary.

\subsubsection{Comparison of masses}

To finish the proof of Theorem~\ref{thm:pair24}, use
Lemma~\ref{lem:measure24} for $\sigma$. Cut $E$ into
$\sigma$-slices $D$ of length $w<\delta$, with lower
endpoint denoted by $t$. For each slice
\eqref{eq:rough24} gives $D\le_\lambda t+w+\alpha$.
In \eqref{eq:abel24} use the same fixed
$\beta=\alpha+2\delta$. Since $0\le I(D)\le w m_\sigma(D)$
and $p_t(D)\le m_\sigma(D)$, we have
\[
       \cos\alpha\,\mu(D)
                   \le(1+w\tan\beta)m_\sigma(D).
\]
Sum using the triangle inequality for $\mu$ and
additivity for $m_\sigma$, then let $w\to0$.

Conversely cut into $\lambda$-slices $D$ on
$(t,t+w]$. By the first implications in
\eqref{eq:low24} and \eqref{eq:high24}, their
$\sigma$-phases lie in $(t-\alpha,t+w+\alpha]$.
Projection at $t$ thus gives
\[
  \cos(\alpha+w)m_\sigma(D)\le p_t(D)
                        \le(\cos\alpha+w)\mu(D).
\]
The last inequality follows from the two rotations
by $\pm\alpha$ from the original interval, and
$|\cos(x+u)-\cos x|\le |u|$. Sum with the two roles
interchanged and take $w\to0$. This proves
\eqref{eq:mass24} and the theorem.
\hfill$\square$

\subsection{Complexes of diagrams with a real length}
\label{sec:diagrams25}

\sectionopening{In this subsection, we verify the convergence and
gluing hypotheses of Subsection~\ref{sec:pair24} for a category
$\mathcal C_d$ of complexes of diagrams built directly from the
coefficients. We construct the length quotient and its sums and
products, prove Hypothesis~\ref{hyp:complete24} for direct and
inverse sequences (Lemma~\ref{lem:tel25}), glue slicings on the two
faces of the cube (Lemma~\ref{lem:glue25}), and obtain by induction
on the dimension a stability with multilinear charge
(Theorem~\ref{thm:family25}). Its dependence on the parameters is
studied in Subsection~\ref{sec:angles26}.}

Use a rational algebra $R$ and a length $L$ as in
Theorem~\ref{thm:enlarge20}. In particular we use
continuity on directed unions, countable product
additivity and Proposition~\ref{prop:inverse20}.
All modules are left modules. A diagram of dimension
$d$ has a module at each vertex $e\in\{0,1\}^d$ and
two arrows in each coordinate from its zero face
to its one face, with all squares in distinct
coordinates commuting for every choice of arrows.
For $d=0$ this means a single module. Kernels,
cokernels, sums and products are formed at each
vertex. Thus the diagram category is abelian.

\subsubsection{The quotient and its size}

Take the homotopy category of cochain complexes
of diagrams and quotient it by the complexes
with $L(H^j(E_e))=0$ for every vertex and degree.
Denote the result by $\mathcal D_d$. Set
\[
 n_{e,j}(E)=L(H^j(E_e)),\qquad
              n(E)=\sum_{e,j} n_{e,j}(E).
\]
Use the full subcategory $\mathcal C_d$ of objects
with $n(E)<\infty$ and $n_{e,j}(E)=0$ outside a
bounded range of $j$. The vanishing convention is
always by length.

Here are the localization details we use. The
homotopy category is triangulated by
\cite[Proposition~13.10.3]{Stacks19}. The class
being divided out is closed under shifts, triangles
and direct summands by the cohomology sequences
and additivity of $L$. By
\cite[Lemma~13.6.6, Definition~13.6.7,
Proposition~13.5.6 and Lemma~13.6.9]{Stacks19}
one inverts the maps whose cones are in that
class, the quotient is triangulated with triangles
isomorphic to images of triangles, and exactly
that class becomes zero.

The denominators form a multiplicative system
on both sides. Maps may be written as $s^{-1}g$
or $g s^{-1}$ with the denominator on the target
or source respectively. A map on representatives
becomes zero precisely when it is killed by
postcomposition by a denominator, or equivalently
by precomposition by one. These are
\cite[Definition~4.27.4 and Lemmas~4.27.6,
4.27.8]{Stacks19} applied also to the opposite
category. An isomorphism in the quotient has both
arrows in either presentation denominators, by
applying the kernel criterion to their cones.
The invariants $n_{e,j}$ therefore descend by the
cohomology sequence. It follows that $\mathcal C_d$
is triangulated and $n$ is subadditive on triangles
and invariant by shift.

Small sums and countable products in the quotient
are given by their ordinary constructions on complexes.
Indeed both operations preserve cohomology since
sums and products of short exact sequences of modules
are exact. The sum of any family of length-zero
modules has length zero by directed continuity and
the countable product does by~\eqref{eq:pi20}.
Thus sums and countable products of denominators
are denominators.

For maps from a sum, use fractions
with denominator on the source and sum their
denominators to obtain the required map. For
uniqueness, represent a map vanishing on all
summands with denominator on the target. On each
summand kill the numerator by precomposition by
a denominator and sum these denominators. The
original map is zero, proving uniqueness by
subtraction. The proof for countable products is
dual. On representatives the universal properties
in the homotopy category follow by taking maps
and homotopies componentwise. These operations
preserve triangles since they commute with cones.

For size conventions one may form the localization
in a larger universe. In fact $\mathcal C_d$ is
essentially small already over the given modules.
Set $\kappa=\max(\aleph_0,|R|)$. For a representative
of an object of $\mathcal C_d$, select at each vertex
and degree countably many cycles whose classes
generate a submodule of full length, using
\eqref{eq:cyc20} and approximation to the supremum.
Close the selected cycles under the operations of
a complex of diagrams. The size is at most $\kappa$.

For each cycle of this subcomplex which bounds
in the original, add one filler and close again,
repeating countably often. The union still has
size at most $\kappa$, its cohomology embeds in
the original and the quotient has length zero by
the initial choice. This inclusion is a denominator.

There is only a set of possibilities of this size
up to isomorphism. In a fraction between two such
representatives with denominator on the source,
the intermediate complex is again finite in our
sense, hence can be replaced by one of the same
size bound. This also gives a set of maps.

For arbitrary fixed source the same argument for the
intermediate complex can start instead with cycles
lifting all classes of its own cohomology when these
form a small set, or use the image of its cohomology
in the source, choosing one lift per image element.
The kernel of this last map has length zero, so
these choices suffice. The cardinal bound in the
last construction can be enlarged by the size of
the given source.

\subsubsection{Direct and inverse sequences}

\begin{lemma}\label{lem:tel25}
Suppose $A_i$ belong to $\mathcal C_d$ with a
common bounded range of nonzero cohomology lengths.
For either direction of a sequence let $D_i$ be
the cone of the transition between $i$ and $i+1$,
in the given direction. If $\sum_i n(D_i)<\infty$,
there is a comparison object in $\mathcal C_d$ with the
maps of Hypothesis~\ref{hyp:complete24}, with $n$
of each comparison cone at most
$\sum_{i\ge n_0}n(D_i)$ for the map at index $n_0$.
In particular Hypothesis~\ref{hyp:complete24} holds
if a common $\rho$-interval gives such a degree
range and $c\,n\le\mu\le C\,n$ with fixed constants
$0<c\le C$.
\end{lemma}

\begin{proof}
Choose representatives successively, using a
denominator on the target for a forward sequence
and on the source for an inverse sequence. At
each step the intermediate representative in the
fraction becomes the next object, with the
denominator giving its identification in the
quotient. This gives a sequence of chain maps
whose image identifies with the prescribed
sequence. All the cones at these steps represent
the given $D_i$. For a chain map $f$,
\begin{equation}\label{eq:defect25}
       n(C(f))=\sum_{e,j}
         \big(L(\ker H^j(f_e))+L(\operatorname{coker}H^j(f_e))\big)
\end{equation}
by the cohomology exact sequence, with one
reindexing. Each of the two lengths individually
is subadditive under composition, by factoring
the map on the kernel through the intermediate
kernel and using the corresponding quotient maps
for cokernels.

Fix $e,j$ and write $M_i=H^j((A_i)_e)$.
For a forward sequence use the telescope of
Hypothesis~\ref{hyp:tel22}. Any compatible maps
to another object in the quotient factor through
it by exactness of Hom on the telescope triangle.
On the chosen representatives the cohomology of
the telescope is $\varinjlim M_i$ as shown after
that hypothesis. For the map from $M_{n_0}$ the
kernel is an increasing union of kernels of finite
composites. The cokernel is the increasing union
of images of the finite-composite cokernels.
Thus each length is bounded by the corresponding
sum of transition defects from $n_0$ on.

For an inverse sequence take instead the fiber
of the difference map $\Delta$ on the product
of the complexes, with components as in
Theorem~\ref{thm:enlarge20}. The maps to the
individual stages are compatible by the triangle.
At the given vertex and degree the cohomology
surjects onto $M_\infty=\varprojlim M_i$, with
kernel the cokernel of $\Delta$ in the preceding
degree. That kernel has length zero by
Proposition~\ref{prop:inverse20}.

Use $u_{a,b}$
for the transitions from $b$ back to $a$. The image
length at $n_0$ is
$\inf_{b\ge n_0} L(\operatorname{im}u_{n_0,b})$
by that proposition, so the length of the cokernel
is bounded by the tail of the transition cokernel
lengths. For $n_0\le a\le b$,
\[
 L(\operatorname{im}u_{a,b})
    \le L(\operatorname{im}u_{n_0,b})
                          +L(\ker u_{n_0,a}).
\]
Take the infimum over $b\ge a$. On the right
the image lengths decrease in $b$, so the first
term gives the image length at $n_0$. The second
term is bounded by the tail sum of the transition
kernel lengths. Now take the supremum over
$a\ge n_0$. The left gives $L(M_\infty)$ by the
same proposition, since the image lengths of
$M_\infty$ at the stages increase. This proves
the kernel bound.

In either construction the cohomology lengths
vanish outside the same common range, and the
total length is finite by comparison with the
initial stage. Summing the bounds by
\eqref{eq:defect25} proves the lemma.
\end{proof}

\subsubsection{Cuts on the two faces}

The degree slicing on $\mathcal C_d$ places degree
$j$ at $j\pi$. Writing $\le_0,>_0$ for its phase bounds,
\[
  E\le_0 t\iff n_{e,j}(E)=0\ \ (j\pi>t),\qquad
  E>_0 t\iff n_{e,j}(E)=0\ \ (j\pi\le t),
\]
for all vertices $e$. The ordinary
cycle and quotient truncations at the vertices are
compatible with all arrows, and give cut triangles
since short exact sequences of complexes give
triangles in the quotient. Indeed the cone of the
first arrow maps to the quotient with contractible
kernel.

To see orthogonality replace a low object
by its ordinary low truncation, which maps to it
by a denominator. In a fraction into a high object
with denominator on the target, the intermediate
object is also high. Projection of that object onto
its high truncation is a denominator, and the
composite from the low truncation is zero by degrees.
The cuts are thus orthogonal. Rotation as in
Theorem~\ref{thm:cut22} gives both orthogonal
characterizations.

With charge
$\sum_{e,j}(-1)^j n_{e,j}$ this is a stability,
since a half-open phase interval of width at most
$\pi$ contains at most one of the indicated phases,
and its mass is $n$. Additivity of the charge
follows by the long exact sequences, which have
only a bounded range of nonzero lengths here.

For $d>0$ fix one axis, writing a complex as
$E=(X\rightrightarrows Y)$ in that direction.
Let $U_0 E=X$ and $U_1 E=Y$, complexes of diagrams
in the remaining coordinates. These functors have
exact left adjoints
\[
     i_0(B)=(B\rightrightarrows B\oplus B),\qquad
     i_1(B)=(0\rightrightarrows B)
\]
with the two summand inclusions in the first.
The adjunctions are immediate for maps and
homotopies of complexes. All four functors preserve
denominators and finiteness, so the unit and counit
identities descend.

\begin{lemma}\label{lem:glue25}
Any slicing on $\mathcal C_{d-1}$ gives a slicing
$\rho$ on $\mathcal C_d$ by imposing the respective
phase bound separately on each of the two faces as
required for Theorem~\ref{thm:pair24}.
\end{lemma}

\begin{proof}
If $X,Y$ are low at $t$, the triangle of
$i_0 X\to E$ exhibits $E$ as an extension of
$i_1 C(X\oplus X\to Y)$ by $i_0X$. Indeed the
first face of the cone is contractible, so inclusion
of its other face is an isomorphism in the quotient.
Both objects $X$ and $C(X\oplus X\to Y)$ to which
the left adjoints are applied here are low by rotation. Adjunction proves orthogonality
to any object with both faces high.

For arbitrary $E$ first take the cone $E'$ of
the map $i_0 L_t X\to E$ given by the low cut
of $X$. Its first face is now high. Next take the
cone $E''$ of $i_1 L_t(U_1 E')\to E'$. Its first
face is unchanged up to isomorphism and its
second face is high. The fiber of $E\to E''$ is
an extension of the two low contributions by the
octahedron, hence has both faces low. This gives
the cut. The shift, monotonicity and boundedness
rules are immediate on the two faces, and the
orthogonal characterizations follow as before.
\end{proof}

\begin{theorem}\label{thm:family25}
Give the $d$ axes any order and fix complex numbers
$z_i$ in the open upper half-plane. Write
\[
  l_i=\arg(1-z_i),\quad h_i=\arg z_i,\qquad
       l=\sum_i l_i,\quad h=\sum_i h_i
\]
with principal arguments in each coordinate. There
is a stability on $\mathcal C_d$ with
\begin{equation}\label{eq:charge25}
   Z_z(E)=\sum_e \prod_{i:e_i=0}(1-z_i)
                      \prod_{i:e_i=1}z_i
                                \sum_j(-1)^j n_{e,j}(E).
\end{equation}
Its mass satisfies
\begin{equation}\label{eq:mass25}
  \Big(\prod_i\min(|1-z_i|,|z_i|)\cos((h_i-l_i)/2)\Big)n(E)
     \le m_z(E)
     \le\Big(\prod_i\max(|1-z_i|,|z_i|)\Big)n(E).
\end{equation}
Writing $\le_0,>_0$ for the degree slicing, we have
\begin{align}
   E\le_0 t-h&\ \Longrightarrow\ E\le_z t
                            \ \Longrightarrow\ E\le_0 t-l ,
                                   \label{eq:low25}\\
   E>_0 t-l&\ \Longrightarrow\ E>_z t
                            \ \Longrightarrow\ E>_0 t-h .
                                   \label{eq:high25}
\end{align}
\end{theorem}

\begin{proof}
Use the degree stability in dimension zero.
Proceed by induction adjoining axes in the chosen
order. If $z_i=x+\ii y$, $y>0$, the difference
$h_i-l_i$ is in $(0,\pi)$ because it is in
$(0,2\pi)$ and
\[
                  |z_i||1-z_i|\sin(h_i-l_i)=y.
\]

Use Lemma~\ref{lem:glue25} for the slicing of
the previous dimension on both faces.
By induction its phase bounds give common bounded
degree ranges on each face for any common bounded
phase interval, and its mass is comparable to $n$
on each face. Thus Lemma~\ref{lem:tel25} applies
to the new dimension with weights $|1-z_i|,|z_i|$.
Theorem~\ref{thm:pair24} now gives a stability
with the two angles $l_i,h_i$. The charge identity
follows by grouping the vertices in the two faces,
and \eqref{eq:mass24} gives \eqref{eq:mass25}
since $n$ sums over the faces.

For the upper bound $E\le_z t$ it suffices that
both faces be low at $t-h_i$ in the preceding
slicing, and they must be low at $t-l_i$, by
\eqref{eq:low24}. Similarly the lower bound
$E>_z t$ follows from both faces being high at
$t-l_i$ and implies that both are high at $t-h_i$.
Induction gives the two implications stated.
\end{proof}

Thus the estimates for a fixed cube do not require
any discretization of the length. In order to reach
the other cube in Proposition~\ref{prop:boxes23} it
remains to control a change of twist, including its
effect on the cuts.

\subsection{Independence of order and the effect of a twist}
\label{sec:angles26}

\sectionopening{In this subsection, we compare the stabilities of
Theorem~\ref{thm:family25}. A comparison of charges controls the
distance between two slicings (Lemma~\ref{lem:rigid26}). From it we
prove that the cuts are unchanged by the order of construction, and
that translating one coordinate a real distance $u$ gives slicings
within $2|u|/\Im z_i$ (Proposition~\ref{prop:turn26}). Passing to
an integral twist also needs an identification of the diagrams with
complexes on a product of lines (Subsection~\ref{sec:reflect26},
Theorem~\ref{thm:twist26}). The resulting reference data satisfy the
conditions of Proposition~\ref{prop:boxes23}
(Corollary~\ref{cor:reference26}).}

\subsubsection{Comparing two charges}

Say that two slicings $\sigma,\sigma'$ on the same
category are within $b\ge0$ if, for every $t$,
\[
  E\le_\sigma t\Rightarrow E\le_{\sigma'}t+b,\qquad
  E\le_{\sigma'}t\Rightarrow E\le_\sigma t+b .
\]
By orthogonality this also gives
\[
  E>_\sigma t\Rightarrow E>_{\sigma'}t-b,\qquad
  E>_{\sigma'}t\Rightarrow E>_\sigma t-b .
\]
If $\sigma,\sigma'$ are within $b$ and
$\sigma',\sigma''$ are within $b'$, then
$\sigma,\sigma''$ are within $b+b'$.

\begin{lemma}\label{lem:rigid26}
If two stabilities $\sigma,\sigma'$ with the same
charge have slicings within $\pi$, their cuts agree.
More generally suppose the slicings are within
$b<\pi$ and for every $E$,
\begin{equation}\label{eq:closeness26}
              |Z(E)-Z'(E)|\le q\,m_\sigma(E).
\end{equation}
For $0<a\le\pi-b$, the slicings are within $a$
provided $q<\sin a\cos(b/2)$. In particular for
any fixed $\kappa>1$, and fixed $b<\pi$, they are
within $\kappa q$ for all sufficiently small $q\ge0$.
\end{lemma}

\begin{proof}
For equal charges suppose $E>_\sigma t$ and take
$A=L^{\sigma'}_t E$. It belongs to
$(t-\pi,t]_{\sigma'}$. In $\sigma$ its phases lie
in $(t,t+\pi]$, since $H^{\sigma'}_t E[-1]>_\sigma t$
and $A\le_\sigma t+\pi$. These two half-open sectors
are disjoint in argument modulo $2\pi$. Thus $A=0$
by \eqref{eq:strict24}, and reversing the roles
proves the assertion.

For the second assertion take $a<b$, the other
case being immediate. If $E\le_\sigma t$ set
$B=H^{\sigma'}_{t+a}E$. Then
\[
        B\in(t+a-b,t]_\sigma\cap(t+a,t+b]_{\sigma'}.
\]
Indeed the upper bound $t$ comes from the image
triangle since $L^{\sigma'}_{t+a} E[1]\le_\sigma
t+a+b-\pi\le t$. If $E>_\sigma t$ set
$B=L^{\sigma'}_{t-a}E$ instead. This time
\[
        B\in(t,t-a+b]_\sigma\cap(t-b,t-a]_{\sigma'},
\]
using $H^{\sigma'}_{t-a}E[-1]>_\sigma t-a-b+\pi$.
If $B\ne0$, in either case the angular distance
modulo $2\pi$ of $Z(B)$ and $Z'(B)$ is at least $a$
since the difference of lifted arguments in absolute
value is between $a$ and $2b-a$. The distance to
the second ray is therefore at least $|Z(B)|\sin a$,
by orthogonal projection, and projection at the
midpoint of the first sector gives
$|Z(B)|\ge m_\sigma(B)\cos(b/2)$. This contradicts
\eqref{eq:closeness26}. The two vanishing conclusions
give the required comparisons in both directions.

Finally first shrink the bound to a fixed $b'>0$
so small that $\kappa\cos(b'/2)>1$, using the
preceding implication if necessary. For $q>0$
small enough we then have
$\sin(\kappa q)\cos(b'/2)>q$ and
$\kappa q+b'<\pi$. Apply the implication again.
For $q=0$ use the first assertion.
\end{proof}

\subsubsection{Continuity and independence of order}

Let $\sigma_z$ denote a stability constructed as in
Theorem~\ref{thm:family25} for one fixed order of
axes, choosing one for every $z$. For any fixed $z$
and every $a>0$, $\sigma_{z'}$ and $\sigma_z$ are
within $a$ for all sufficiently close $z'$,
uniformly over the choices of cuts at the two
parameters. At equal parameters the choices agree.

Indeed induct on the axes. At equal parameters,
the cuts on the faces agree by induction, so
\eqref{eq:low24} bounds the discrepancy by
$h_i-l_i<\pi$ on adjoining axis $i$. The charge
is identical, so Lemma~\ref{lem:rigid26} gives
agreement on the full cube.

If the stabilities on
the two faces are within $u$, the comparisons
\eqref{eq:low24} give the crude bound
\[
            u+\max(h_i'-l_i,h_i-l_i')
\]
on the full cube, with $i$ the last axis. For
nearby parameters this is bounded by some fixed
$b<\pi$, by the strict inequality $h_i-l_i<\pi$
and the induction hypothesis. By \eqref{eq:charge25},
\[
  |Z_{z'}(E)-Z_z(E)|\le n(E)\max_e|w_e(z')-w_e(z)|,
  \qquad w_e(z)=\prod_{i:e_i=0}(1-z_i)\prod_{i:e_i=1}z_i .
\]
By \eqref{eq:mass25} this gives
\eqref{eq:closeness26} with $q$ tending to zero,
so Lemma~\ref{lem:rigid26} applies. The base of the
induction is constant in dimension zero.

Now compare any two orders or choices, also allowing
a simultaneous renumbering of axes and parameters.
Their charges are identical by \eqref{eq:charge25}.
The set of parameters giving identical cuts is both
open and closed.

Near a point of agreement both
slicings are within $\pi/3$ of the common one, so
agree by Lemma~\ref{lem:rigid26}. The same bound
relative to an arbitrarily close point of agreement
shows equality at any point of the closure. The
set is nonempty, since for all $z_i=1/2+\ii y$ with
$y>0$ small, \eqref{eq:low25} puts both slicings
within $\pi/3$ of the degree slicing. The parameter
space is convex and hence connected. This proves
independence and equivariance. At a constant tuple
every permutation preserves the cuts.

\begin{proposition}\label{prop:turn26}
Changing $z_i$ to $z_i+u$ for real $u$ with all
other coordinates fixed gives slicings within
$2|u|/\Im z_i$.
\end{proposition}

\begin{proof}
Add coordinate $i$ last. Abbreviate $z=z_i$,
$y=\Im z$, $A=|1-z|$, $B=|z|$ and
$\alpha=(h_i-l_i)/2$. Let $Z_0,Z_1$ denote the
two charges of the faces of a fixed object,
$D=Z_1-Z_0$, $Z=Z_0+zD$ and $m$ its full mass.
Then
\begin{align*}
       2AB|D|
          &\le (A+B)|Z|+A|Z_0|+B|Z_1|\\
          &\le (A+B+\sec\alpha)m .
\end{align*}
Indeed use both $Z_0=Z-zD$ and $Z_1=Z+(1-z)D$,
then apply \eqref{eq:mass24}. As $A,B\ge y$ and
$y=AB\sin(2\alpha)$, this gives
\[
                   y|D|\le(1+\sin\alpha)m\le2m.
\]

For an increment $u'$ the charge difference is
$u'D$. On the whole horizontal segment in question
one has a uniform crude comparison $b<\pi$ for
sufficiently short increments, by compactness and
the bound of the preceding continuity proof with
unchanged faces. Thus for each $\kappa>1$ the
slicings at those increments, taken sufficiently
small, are within $2\kappa |u'|/y$ by
Lemma~\ref{lem:rigid26}. Subdivide and add the
bounds. Let $\kappa$ decrease to one and apply
the last assertion of Lemma~\ref{lem:measure24}
to each upper phase bound.
\end{proof}

\subsubsection{Identifying the diagrams with complexes on lines}
\label{sec:reflect26}

We give an explicit equivalence to check which
change of coordinates represents twisting. Use
complexes of quasi-coherent modules on the product
$X$ with commuting $R$-action, in the chart
description of \S\ref{sec:ordered21}. Initially invert
the maps that are quasi-isomorphisms on the charts,
and initially use ordinary quasi-isomorphisms also
on the diagrams. We work with complexes of diagrams,
so the two maps in any axis and all the commuting
squares exist before passing to either quotient.

Use one coordinate at a time. Write $X_0,X_1$ for
the two homogeneous variables in this paragraph.
The functor $F$ takes the alternating restriction
complexes in twists zero and one on that line
and the two maps induced by multiplication by
$X_0,X_1$. Thus a single axis gives the two-arrow
diagram of those complexes. Its proposed inverse
on $(A\overset{a,b}\rightrightarrows B)$ is the
total complex $G$ of
\begin{equation}\label{eq:inverse26}
    A\otimes_{\Q}\mathcal O(-2)
       \xrightarrow{\ X_1 a-X_0 b\ }
    B\otimes_{\Q}\mathcal O(-1)
\end{equation}
in external degrees $-1,0$. These constructions
apply on each chart of the other axes, with tensor
products in \eqref{eq:inverse26} external in the
displayed variable. They commute with localization
in the remaining coordinates, and with any other
diagram arrows.

The bounded external directions show
they preserve quasi-isomorphisms. They are exact on
the resulting triangulated categories since taking
the cone before or after totalizing gives the same
complex up to the sign for interchanging cochain
directions.

The calculation with the diagonal in
Lemma~\ref{lem:boxgen23} gives $GF\simeq 1$ for
this axis, since the map in \eqref{eq:inverse26}
on the two copies of the line is the determinant
in that calculation. Both comparisons there,
to restriction on the diagonal and from the
augmented complex, are natural on complexes.

For $FG$ we check that the comparison can be made
with strict maps of diagrams. Use the restriction
differential equal to the second restriction minus
the first, and in restriction degree $p$ and
external degree $q$ take the total differential
\[
       \partial_{\rm res}+(-1)^p\partial_G
                                  +(-1)^{p+q}\partial_{\rm int}.
\]
At vertices zero and one respectively define maps
into $FG$ by
\[
    f_0(u)=\left(\frac{a u}{X_0},
                 \frac{b u}{X_1}\,;\,\frac{-u}{X_0X_1}\right),
         \qquad f_1(v)=(v,v).
\]
The last component of $f_0$ lies on the overlap in
external degree $-1$. The discrepancy between the
first two components on the overlap is
$b u/X_1-a u/X_0$, canceled by the external
differential on the last component. This proves the
chain map identity, the internal differential
commuting with the two arrows.

Both maps are
quasi-isomorphisms by the Laurent calculation for
degrees $-2,-1,0$. At the first vertex the class
of $-1/(X_0X_1)$ generates the remaining degree-one
cohomology of $\mathcal O(-2)$, and at the second
the constant generates the sections of $\mathcal O$.

The discrepancies $X_0 f_0-f_1a$ and $X_1 f_0-f_1b$
are $d h_i+h_i d$ with
\[
              h_0(u)=(0,-u/X_1),\qquad
              h_1(u)=(u/X_0,0)
\]
in external degree $-1$ on the two charts of the
second vertex. For instance the first has components
$0,X_0 b u/X_1-a u,-u/X_1$ after applying $d h_0+h_0 d$,
and the second has $X_1 a u/X_0-b u,0,-u/X_0$.

Use the comparison diagram with first vertex $A$,
second vertex $B\oplus C(1_{A\oplus A})$, and
arrows $a,b$ supplemented by the two inclusions
into the unshifted summand of the cone. Projection
to the original diagram is a quasi-isomorphism.
Set $h=(h_0,h_1)$. The map to $FG$ is $f_0$ at
the first vertex, $f_1$ on $B$ and
\[
                  (w,z')\longmapsto
                            (d h+h d)w+h z'
\]
on the cone, with differential $(dw+z',-dz')$.

Direct substitution shows that this is a chain
map, and the discrepancy identities give strict
commutation on both arrows. It is a quasi-isomorphism
at the vertices by contractibility of the extra
cone. These two maps are natural and hence give
$FG\simeq1$. Iteration gives the asserted equivalence
in all coordinates. Its forward functor records the
unit cube of cohomology complexes with their
multiplication maps. We continue to denote the
iterated functor by $F$.

Now on $X$ quotient by objects with all cohomology
lengths on that cube zero. Under $F$ this condition
is exactly the one defining $\mathcal D_d$.
Equivalently on each side one can go directly from
complexes up to homotopy to this last quotient,
since every quasi-isomorphism was already among
the denominators. This follows in both directions
from the universal property of localization. Thus
the equivalence descends. It respects small sums,
and carries the finite part in
Proposition~\ref{prop:boxes23} to $\mathcal C_d$.
It intertwines permutations with renumbering, using
the sign $(-1)^{pq}$ for interchange of degrees
$p,q$ in the restriction directions.

For the coordinate just considered let $E_j$ denote
the $j$-th evaluation, obtained by taking sections
in twist $j$ in this coordinate and the unit cubes
in the others. The two-variable Koszul sequence
gives triangles
\begin{equation}\label{eq:axes26}
         E_j\xrightarrow{(-X_1,X_0)}
           E_{j+1}^{\oplus2}\xrightarrow{(X_0,X_1)}E_{j+2}.
\end{equation}
Indeed the line sequence is split exact on each
of its two charts, so remains exact after tensoring
with any complex before taking sections. The triangle
holds in the diagram category of the other axes.
It shows by iteration in both directions that every
integral twist preserves the objects of zero lengths
on the unit cube, and the finite part as well. In
particular twists act as equivalences after localization.

\begin{theorem}\label{thm:twist26}
Under the above identification the twist by an
integral vector $a$ on $X$ satisfies, for either
phase bound of the stability of
Theorem~\ref{thm:family25},
\[
     E(a)\le_z t\ \Longleftrightarrow\ E\le_{z+a}t,
     \qquad
     E(a)>_z t\ \Longleftrightarrow\ E>_{z+a}t .
\]
In particular $\sigma_z$ and $\sigma_{z+a}$ are within
$2\sum_i (|a_i|/\Im z_i)$.
\end{theorem}

\begin{proof}
Add the given axis last. Use $z$ for its single
parameter, write $h(z)=\arg z$, $l(z)=\arg(1-z)$
and use the stability of the other axes on the
objects $E_j$. Compare the stability at $z$
with the one which first twists by one in this
axis and then uses $z-1$. Their charges agree by
\eqref{eq:axes26}, since for the three relevant
face charges $Z_2=2Z_1-Z_0$ and
\[
       (2-z)Z_1+(z-1)Z_2=(1-z)Z_0+zZ_1 .
\]

If $E\le_z t$, then $E_0,E_1\le t-l(z)$ by
\eqref{eq:low24}. Rotation of \eqref{eq:axes26}
gives $E_2\le t-l(z)$, so the twisted object
is low at $t+\pi$ for $z-1$, since
$h(z-1)=l(z)+\pi$. Conversely if the twisted
object is low at $t$ for $z-1$, we have
$E_1,E_2\le t-l(z-1)$, hence
$E_0\le t+\pi-l(z-1)$. Since $l(z-1)\ge l(z)$
and $h(z)<\pi+l(z)$, the first implication of
\eqref{eq:low24} gives $E\le_z t+\pi$. The
inequality on $l$ follows by moving $1-z$
one unit to the right in the lower half-plane.
Thus the cuts agree by Lemma~\ref{lem:rigid26}.
Replace $z$ by $z+1$ and iterate, using the inverse
twists for negative entries. The bound follows
from Proposition~\ref{prop:turn26}.
\end{proof}

\begin{corollary}\label{cor:reference26}
For the coefficient length of
Theorem~\ref{thm:enlarge20} on the localized
category on $X$ just constructed, the reference
data in conditions~1--3 of
Proposition~\ref{prop:boxes23} exist. All constants
there can be chosen using only $d,\eta,y,c$.
\end{corollary}

\begin{proof}
Take every coordinate equal to $z=c/2+\ii y$.
Theorem~\ref{thm:family25} supplies the charge,
the uniform comparison of mass with the unit cube
lengths, and the bounded range of degrees. The
permutation assertion and Theorem~\ref{thm:twist26}
give \eqref{eq:turn21}, even with constant two.

At the unit cube $G_{e,0}(M)$ is concentrated
in degree zero with total length $L(M)$, by the
calculation preceding Lemma~\ref{lem:boxgen23}.
Thus its upper phase bound is $d\arg z<\eta$
by \eqref{eq:low25}. For $G_{e,c}(M)$ use the
twist by $-c$ in every coordinate. Its phases
are those of $G_{e,0}(M)$ at parameter $z-c$.
Since $d\arg(1+c-z)>-\eta$,
\eqref{eq:high25} gives the desired strict lower
bound.

The charge comparison in the proof of
Theorem~\ref{thm:twist26} identifies the charges
as well as the cuts, hence the masses by the
variation formula of Lemma~\ref{lem:measure24}.
Apply \eqref{eq:mass25} at $z-c$ to get the
upper mass bound. This verifies \eqref{eq:linebound23}.
\end{proof}

In particular this construction takes countable
products on complexes of modules at vertices.
No exactness of products of quasi-coherent sheaves
has been assumed. The application to
$\mathcal B$ in Section~\ref{sec:grp8} constructs the adjunction
(Lemmas~\ref{lem:free27} and~\ref{lem:local27}); the identification
with the original tests is a separate requirement, not established here.

\section{Tests for a filtered algebra}\label{sec:grp8}

\sectionopening{In this section, we apply the constructions of
Sections~\ref{sec:grp6} and~\ref{sec:grp7} to a filtered rational
algebra $\mathcal A$. In Subsection~\ref{sec:tests27} we build the
category $\mathcal M_f$ of tests from modules over the algebra
$\mathcal B$ on projective space, with transferred cuts and the
estimates of Theorem~\ref{thm:slack23} (Corollary~\ref{cor:apply27}),
and show that these tests satisfy the support calculus
(Theorem~\ref{thm:support27}). In Subsection~\ref{sec:exact28} we
replace the displaced cuts by a stability whose mass is additive at
its own cuts (Theorem~\ref{thm:exact28}), and obtain the phase data
needed for Corollary~\ref{cor:cubesupport}
(Corollary~\ref{cor:control28}).}

\subsection{The category of tests for a filtered algebra}
\label{sec:tests27}

\sectionopening{In this subsection, we connect the constructions of
Sections~\ref{sec:grp6} and~\ref{sec:grp7} with the section spaces
of \S\ref{sec:real19}. We construct an adjunction between modules
over $\mathcal B$ and complexes on $Y=\mathbb P^d$
(Lemma~\ref{lem:free27}), the length quotient $\mathcal M$ with its
twists (Lemma~\ref{lem:local27}), and its graded description
(Proposition~\ref{prop:compare27}). The resulting tests satisfy the
estimates of Theorem~\ref{thm:slack23} (Corollary~\ref{cor:apply27})
and the assumptions of Proposition~\ref{prop:testideals}
(Theorem~\ref{thm:support27}).}

Throughout this
section take rational polytopes, the filtered rational
algebra $\mathcal A$ with its central units and
multiplication rules as in \S\ref{sec:laurent}, and
assume \eqref{eq:polyexact} for the filtration
$P\mapsto\mathcal A(\Delta+P)$ at a fixed polytope
$\Delta$. Coefficients are as in
\S\ref{sec:diagrams25}, acting on the left and
commuting with the action of $\mathcal A$. We use
$h$ in a finitely generated group $G$ of divisors,
with $\Delta$ a summand of $h$ and with $ph\pm g$
polytopes for each $g\in G$ and some positive
integer $p$ depending on $g$. Assume $h$ has $d+1$
vertices with $d\ge1$. In particular these assumptions
apply to the choices $h_N$ above when at least one
segment is nondegenerate.

\subsubsection{An adjunction on projective space}

Use $Y=\mathbb P^d$ and the algebra $\mathcal B$
of \S\ref{sec:ray19}. First use complexes of modules
on its standard affine charts, with the specified
localization isomorphisms on intersections. Kernels
and cokernels are computed on charts since the
central localizations are exact. We
allow the commuting $R$-action and work initially
up to quasi-isomorphism on the charts. Write
$\operatorname{For}$ for restriction of scalars
from $\mathcal B$ to $\mathcal O_Y$.

\begin{lemma}\label{lem:free27}
In these categories $\operatorname{For}$ has an
exact left adjoint $\mathsf G$. After forgetting
the algebra action, $\mathsf G E$ is given by
$P^\bullet\otimes_{\mathcal O_Y}E$, where $P^\bullet$
is the resolution of $\mathcal B$ in
Theorem~\ref{thm:resolve19}. This holds for arbitrary
complexes.
\end{lemma}

\begin{proof}
\proofstep{The restriction resolution}
Use $V=\operatorname{For}$ and $T=\mathcal B
\otimes_{\mathcal O_Y}(-)$ on complexes. For a
complex $E$ write $C E$ here for its sheaf
restriction resolution. On chart $J$ this is the
alternating complex on the $E_{I\cup J}$ with
$I\ne\varnothing$, totalized with the differential
of $E$. All restrictions commute with localization.
The natural map $s_E:E\to C E$ is a quasi-isomorphism
on the charts by inserting a fixed index of $J$.
We use $C$ also with the algebra action, so
$CV=VC$, $CT\simeq TC$ naturally, by localization
on the charts and finite sums.

\proofstep{The diagonal resolution}
Apply the diagonal construction of
Theorem~\ref{thm:resolve19} with $E$ in place
of $\mathcal B(m)$, keeping the entire restriction
complex. This gives a natural diagram
\[
                 P E\xrightarrow{q_E} C E
                                    \xleftarrow{s_E}E
\]
of quasi-isomorphisms on charts. Explicitly the
term of $P E$ in external degree $-j$ is
\[
       \mathbf R\Gamma_Y(E\otimes
                  {\textstyle\bigwedge^j}\mathcal Q^\vee)
                                   \otimes_{\Q}\mathcal O_Y(-j)
                    \qquad(0\le j\le d).
\]
The Koszul differential is the one on the two
copies of $Y$ used there. The map $q_E$ restricts
to the diagonal in degree zero of this resolution.
The chart eliminations work in each degree of $E$,
so give a quasi-isomorphism by finite width in
the external directions. This use of $P$ does not
require vanishing of higher cohomology. It follows
also by naturality that $P$ preserves chartwise
quasi-isomorphisms.

\proofstep{The underlying complex}
For clarity set $Q=P^\bullet$ for the fixed
resolution in the statement. Let $\mathcal W$
be the full class of complexes $H$ for which
\[
             Q\otimes H\longrightarrow V T H
\]
is a quasi-isomorphism on the charts. All such
tensor products here are over $\mathcal O_Y$.

The comparison is natural between functors
commuting with shifts and cones on complexes, so
$\mathcal W$ is closed under shifts and cones.
Every $P E$ belongs to $\mathcal W$. Filter by
the finitely many degrees $-j$ in its description.
For each term it suffices on any chart that the
quasi-isomorphism $Q\to\mathcal B$ remains one
after tensoring with a complex of rational vector
spaces. This follows by splitting complexes over
$\Q$, and exactness can be checked after forgetting
the $R$-action.

Also $C(\mathcal W)\subseteq
\mathcal W$ by localization and the finite
restriction filtration. On $\mathcal W$, $T$
preserves quasi-isomorphisms by comparison with
$Q\otimes(-)$, which does so on all complexes by
boundedness and flatness. Thus $TP$ gives an exact
functor on the chartwise derived categories, using
commutation of these total constructions with cones.
It has the asserted underlying complex by
\[
         VTP E \ \longleftarrow\ Q\otimes P E
                                  \ \simeq\ Q\otimes E.
\]

\proofstep{The adjunction}
We check the adjunction including its identities
with the algebra action. The inclusion of
$\mathcal W$ up to quasi-isomorphism into the
derived category of $\mathcal O_Y$-complexes
with coefficients is an equivalence, with inverse
$P$. In fact $\alpha_E=s_E^{-1}q_E:P E\to E$
is a natural isomorphism and the same zigzag
works inside $\mathcal W$ on restricting to it.
Consequently
\[
                     P\alpha_E=\alpha_{P E}
\]
in the localized $\mathcal W$, by applying the
inclusion, using naturality at $\alpha_E$, and
canceling $\alpha_E$.

Write $i_H:H\to VTH$ and $m_B:TVB\to B$ for the
ordinary unit and action on complexes. Use the
following unit and counit for $\mathsf G=TP$,
\[
     \eta_E=i_{P E}\alpha_E^{-1},\qquad
     \varepsilon_B=s_B^{-1}m_{C B}\,T q_{V B}.
\]
They are natural since the defining maps on
complexes are natural and the resulting composites
have functorial source and target in the
localizations. For instance $m_{C B}Tq_{V B}$
is a map to $C B$ before localization, so one
need not descend $TV$ on arbitrary complexes.

For the first identity,
\[
 V\varepsilon_B\,\eta_{V B}
       =s_{V B}^{-1}q_{V B}\alpha_{V B}^{-1}=1
\]
by naturality of $i$ and the ordinary unit law.
For $H\in\mathcal W$ one has
\[
     \varepsilon_{T H}\,TP i_H
           =(T s_H)^{-1}Tq_H=T\alpha_H .
\]
Indeed $q_{V T H} P i_H=C i_H\, q_H$, and under
$CT\simeq TC$ the map $C i_H$ is $i_{CH}$.
Now use the ordinary unit law with $C H$. Taking
$H=P E$ and composing with $TP\alpha_E^{-1}$
gives the second triangle identity by
$P\alpha_E=\alpha_{P E}$. This proves the adjunction.
\end{proof}

\subsubsection{The null class and all twists}

Before imposing length conditions, let
\[
                 \mathsf F=\mathsf G\rho_*,
             \qquad U=\rho^!\operatorname{For}.
\]
Their adjunction follows by composition. In this
subsection $\rho$ in a functor denotes the ordered
root map of \S\ref{sec:ordered21}.
Quotient the $\mathcal B$-category by the
objects with $UE$ zero in $\mathcal D_d$, i.e.\
with vanishing lengths on the unit cube.
Denote the quotient by $\mathcal M$ and its
finite part by $\mathcal M_f=U^{-1}\mathcal C_d$.

\begin{lemma}\label{lem:local27}
The two functors give an exact adjunction
$\mathsf F:\mathcal D_d\rightleftarrows
\mathcal M:U$ with $U$ preserving sums and
detecting zero objects. The null and finite
conditions on $\mathcal B$-complexes can be tested
using the cohomology lengths of $\operatorname{For}E$
in the twists $0,\ldots,d$ on $Y$, with a bounded
range of nonzero lengths in the finite case. They
are invariant under all $G$-twists. The cube and
projective cohomology comparisons hold for the
induced maps in the length quotients.
\end{lemma}

\begin{proof}
\proofstep{Adjunction and sums}
By Lemma~\ref{lem:free27}, $U\mathsf F$ is the
functor of Theorem~\ref{thm:box21}.
Its filtration proves that $\mathsf F$ sends null
objects to null objects. Indeed the twists preserve
the null class on $X$ by \eqref{eq:axes26} and so do
permutations and arbitrary direct sums. Thus the
unit and counit descend and $U$ detects zero by
definition, since the inverse image of a thick
subcategory under an exact functor is thick. Here
thick means closed under shifts, triangles and
direct summands.

Each null class is closed under
small sums by commutation of these cohomologies
with sums and continuity of $L$. The argument with
fractions in \S\ref{sec:diagrams25} proves that
small sums in the quotients are computed on
representatives. Consequently $U$ preserves them.

\proofstep{Cohomological tests}
By Corollary~\ref{cor:coind21} the projective
tests from $0$ to $d$ suffice. Conversely if
$UE$ is null or finite, all its diagonal twists
are so. Using the last inequality of the
corollary gives the respective condition for
every integral line twist on $Y$. We may take
cohomology in the Serre quotient of modules by
length zero as in \S\ref{sec:real19}. Inverted
arrows act by isomorphisms there by the cohomology
sequences, so all natural comparisons on complexes
hold on fractions.

\proofstep{Twists}
For $g\in G$ put
\[
    \mathcal B_{g,J}
         =\big(\mathcal A^\#[x_J^{-1}]\big)_g ,
      \qquad  E(g)=\mathcal B_g\otimes_{\mathcal B} E
\]
using the product $x_J$ of the chosen vertex
sections of $h$. The central homogeneous units
following Proposition~\ref{prop:chart19} show
that multiplication identifies
$\mathcal B_g\otimes_{\mathcal B}\mathcal B_{g'}$
with $\mathcal B_{g+g'}$ on each chart as
bimodules. Thus these are commuting exact twists,
and the natural maps for sums of twists satisfy
associativity by multiplication. The degree
$h$ twist gives precisely tensoring by
$\mathcal O_Y(1)$, by the coordinate
trivializations in \S\ref{sec:ray19}. In
particular $\operatorname{For}(E(h))$ is naturally
$(\operatorname{For}E)(1)$.

\proofstep{Invariance under twists}
Write $h^j(E)$ for the length of its cohomology
in degree $j$ on $Y$, temporarily allowing infinity.
Fix $p$ with $ph\pm g$ polytopes. As in the proof
of Proposition~\ref{prop:diagonal19} take
\[
    Y_0=E,\qquad
    Y_{a+1}=C(x_{a+1}^{2p}:Y_a\to Y_a(2ph))[-1]
                    \quad(0\le a\le d)
\]
numbering the vertices here from $1$ to $d+1$.
On each chart one factor in the last iterated
cone is invertible, so $Y_{d+1}=0$. At every
step the map after twisting by $g$ factors
through $Y_a(ph)$ by splitting the vertex into
vertices of $ph-g$ and $ph+g$. Its kernel on
cohomology is an image from $Y_{a+1}(g)$.
Hence
\[
        h^j(Y_a(g))\le h^j(Y_{a+1}(g))+h^j(Y_a(ph)).
\]
The rightmost terms are controlled by finitely many
shifts of integral line twists of $E$, by the
defining triangles.

Descending proves the desired
condition for $E(g)$. Apply the argument also to
$g+nh$ for $0\le n\le d$. This proves invariance
of the null and finite conditions, hence descent
of the twists and the asserted comparisons.
\end{proof}

\subsubsection{Passage between graded modules and charts}

Let $\mathcal R=\mathcal A^\#$ on $G$ as in
\S\ref{sec:charts19}. Use complexes of $G$-graded
$\mathcal R$-modules with the commuting $R$-action.
Form the quotient of the homotopy category by
complexes with all lengths zero on the localized
restriction complexes at all $g\in G$.

\begin{proposition}\label{prop:compare27}
This category is equivalent to $\mathcal M$ by
taking
\[
          M\longmapsto\widetilde M,\qquad
       \widetilde M_J=\big(M[x_J^{-1}]\big)_0 .
\]
The comparison respects all twists and multiplication
maps. The localized complexes of
\S\ref{sec:real19} compute the required cohomology
functors. The finite subcategory is essentially small.
\end{proposition}

\begin{proof}
On the chart of a single vertex $l$, inverting
the degree-zero functions $x_i/x_l$ for other
vertices gives the required intersections.
The central units in the localized grading identify
$\widetilde{M(g)}$ with $\widetilde M(g)$ by
multiplication. This proves the assertion about
the cohomology complexes by
Proposition~\ref{prop:chart19}, and the null
objects correspond by Lemma~\ref{lem:local27}.

For the other direction use the graded modules
\[
                S(E)_g=\Gamma(Y,E(g))
\]
of compatible chart sections, taken termwise on
complexes. The action is induced by multiplication
of sections. The evaluation $\widetilde{S(E)}\to E$
is an isomorphism before taking any quotient.

To verify it in twist $g$ on chart $l$, start with a
section $s$ of $E(g)$ on that chart. On each other
chart $i$ its restriction to the overlap can be
extended after multiplying by a power of $x_l/x_i$
since that overlap is principal. Taking one common
power $m$, and using $x_i^m$ as the trivializing
section for the twist $mh$, gives local sections
extending $x_l^m s$ in $E(g+mh)$ on every chart.
On pairwise overlaps their differences vanish
after localization at $x_l$, in these same
trivializations. A further common power of $x_l$
makes them agree, giving a global section. Conversely
a global section zero on chart $l$ is killed by
a common power of $x_l$ by the same localization
argument. This proves the assertion with the
specified maps.

These constructions are additive and preserve
homotopies and ordinary cones on complexes.
The comparison just proved ensures that $S$ also
sends inverted arrows to inverted arrows. Indeed
we may take the quotient at once by the null
class on complexes, as in \S\ref{sec:reflect26}.
The natural map $M\to S(\widetilde M)$ is an
isomorphism after passing to charts by the same
evaluation. This proves the equivalence.

For essential smallness use
$\kappa=\max(\aleph_0,|\mathcal R|,|R|)$.
The construction in \S\ref{sec:diagrams25}
applies to the cohomology of the total restriction
complexes at the countably many $g$.

In detail,
select cycles whose classes generate full length
there by \eqref{eq:cyc20} and Lemma~\ref{lem:local27}.
Each component of a cycle is represented by a
fraction of a graded element. Include the finitely
many numerators for each cycle, and close under the
module operations and differential. Localization
is injective on inclusions by the criterion with
a common power of the denominator. Thus these are
cycles also for the subcomplex.

Add the numerators
of fillers for all cycles in the smaller restriction
complexes which bound in the original, repeating
countably often. This uses at most $\kappa$ elements
at each step, since the smaller restriction
complexes have size at most $\kappa$. The resulting
subcomplex includes by a denominator, by injectivity
on each cohomology and the original full-length
condition. Replace also the intermediate complex in
each fraction between finite objects in the same
way. This proves the size assertion.
\end{proof}

\begin{corollary}\label{cor:apply27}
The tests on $\mathcal M_f$ just constructed have
bounded cuts satisfying the one-twist estimate of
Theorem~\ref{thm:slack23}, its charge and sector
conditions and the cohomology bound for the cosine
integral $r_{-19\pi/24}$ following Theorem~\ref{thm:unit19}. For
fixed $d$ the constants, $b$ and the coefficients
$p_n$ are independent of $h$ and of the coefficient
ring, and $\sum p_n=d!$.
\end{corollary}

\begin{proof}
Take $\eta=\pi/48$, $y=4d(2d+1)/\eta$ and any
fixed integer $c>2dy/\eta$. Use the equivalence
of \S\ref{sec:reflect26} for the product of lines
and the adjunction in Lemma~\ref{lem:local27}.
All the comparisons in Proposition~\ref{prop:boxes23}
hold by those results, since twists preserve the
respective null classes and the triangle decompositions
and comparisons were obtained on representatives.

On the product side compute sums and telescopes in
diagrams as in \S\ref{sec:diagrams25}. The finite
comparison and telescope assumptions follow there
and the reference estimates are
Corollary~\ref{cor:reference26}. Apply
Proposition~\ref{prop:boxes23}. The choices of
$\eta,y,c$ in this proof concern the angles and the
two cubes. The later constant multiplying the real
charge in \eqref{eq:sector19} is chosen separately.
\end{proof}

\subsubsection{Uniform choices of tests for support}

Here is one precise family of tests to which the
support argument applies. Work over a rational
weight space of positive dimension, whose points
give linear functions, with the divisors (differences
of maxima) as in \S\ref{sec:nullity}. Use stages
$(G,h)$ as above, with $G$ generated by finitely many
linear functions of points and polytopes which, up to
translations, are summands of $h$. Include $h$ and the
linear functions of its vertices. Use the order of inclusion of
groups and addition of polytope summands in the
polarization, allowing enlargements of both.
One may use a directed preorder and identify
mutually comparable stages when taking thresholds.
Adjoining finitely many divisors is always possible
by adjoining the maxima in their expressions, adding
these polytopes to $h$ as summands and adjoining
the finitely many required linear functions of points. This
also gives common upper bounds of stages.

At each stage use all the categories $\mathcal M_f$
just described for the chosen algebra and the
allowed coefficient rings of
Theorem~\ref{thm:enlarge20}. Use every object of
each category as a test. This quantification may be
made in a fixed larger universe. Let $I_{\rm all}$
and $I_D$ refer to this family.

\begin{theorem}\label{thm:support27}
These tests satisfy the assumptions of
Proposition~\ref{prop:testideals}. In particular
for $A,\Theta,B,D,D',I_i$ as in
Lemma~\ref{lem:label19}, assume
\begin{equation}\label{eq:starting27}
                  \Theta q\in I_{D\wedge D'}.
\end{equation}
Then for a fixed sum $H$ of finitely many segments
and a point, chosen sufficiently large as a summand,
the conclusions of Theorem~\ref{thm:real19} hold
for the modules of \S\ref{sec:real19} with these
coefficients, for $h_N=H+N\Sigma$ and every
$N\ge1$. The polynomial $p$ and $b$ can be chosen
independently of the modules, the coefficient ring
and $N$. For the limiting modules under the
additional numerical assumptions in the passage
to $\mathcal W(P)$ of \S\ref{sec:length19},
Theorem~\ref{thm:unit19} applies with its uniform
estimate for each fixed $P$.
\end{theorem}

\begin{proof}
\proofstep{Multiplications}
Twists and multiplications are those of graded
modules by Proposition~\ref{prop:compare27}.
For an effective divisor $D$ the point zero gives
the section $1$ in degree $D$ and the resulting
maps multiply as required. For the linear function
of a point the translation unit gives an isomorphism.
For a finite list of effective divisors with no common
positive locus enlarge the stage to contain the
maxima forming their differences, with the
positive maxima included as summands of $h$.
Then $h-D$ for each listed $D$ is a polytope
at this and all later stages. Apply
Lemma~\ref{lem:vertex19}.

\proofstep{Euler polynomials}
For a test object the Euler characteristic in
every twist is well defined by
Lemma~\ref{lem:local27} and additive on triangles.
For each generator that is a summand of $h$, the
iterated vertex cone in Lemma~\ref{lem:vertex19}
gives zero difference of order its vertex count.
Thus the Euler function is polynomial with the
required translation rule, by the interpolation
argument of \S\ref{sec:onetwist19}. The bounds
there apply unchanged to a fixed finite list of
summands with bounded vertex counts.

\proofstep{Cuts}
For the remaining condition on cuts take any of
the required $nD,nE,n(D+E)$ and make $p$ large
enough that $ph$ plus or minus each of the three
divisors is polytopal. Use $ph$ as polarization
on the same $G$. Its vertex sections are the
$p$-th powers of the old ones. Thus exactly the
same graded localization gives the category and
all cohomology tests. The finite condition is
unchanged by Lemma~\ref{lem:local27}, since it is
equivalent to the finite condition on each fixed
twist separately. The vertex count stays fixed.

Use Corollary~\ref{cor:apply27} at $ph$ and the
twist argument of Theorem~\ref{thm:slack23}.
Only the phase part of the argument in
Proposition~\ref{prop:diagonal19} is used here.
It uses vertex sections and applies to any
polytopal polarization. All three twists lower phases by at most
$\pi/24<\pi/8$. The cuts can depend on $n$.
This proves all the requirements for the support
calculus. In particular that calculus and
\eqref{eq:starting27} give $B\in I_{I_i}$ by
Lemma~\ref{lem:label19}.

\proofstep{Choice of the stage}
Now choose a stage beyond the threshold for this
last identity. Enlarge once more to include the
fixed directions in the finite difference argument
and the segments $I_j$. By the segment construction
of \S\ref{sec:onetwist19} choose $H$ as in the
statement, with all needed old polytopes including
the preceding polarization and $\Delta$ as
summands. Include a nondegenerate segment
in $H$ even when $\Sigma$ is a point, so $d\ge1$.
Take a single $G$ containing the added
segments, $H,\Sigma$, and all linear functions of
points required for the finitely many vertex pairs of
Proposition~\ref{prop:chart19}.

One may include the two separate linear functions in
each pair, so that all the vertices at every $N$
are present. Each $(G,h_N)$ lies beyond the required
threshold and $d$ is fixed. In particular if
$(x_{I_i})_E=0$, then $B(\partial)P_E=0$ on the
entire space of twists for this stage.

\proofstep{The modules of \S\ref{sec:real19}}
For the objects $W$ in \S\ref{sec:real19} use the
functor taking $W^\#$ into the graded quotient of
Proposition~\ref{prop:compare27}. This functor on
complexes is additive and takes mapping cones to
triangles. At every nonnegative multiple of $h_N$
the cohomology is concentrated in degree zero and
of finite length by Proposition~\ref{prop:kos19}
and the hypothesis on the sections. In particular
the object is finite by the test at $0,\ldots,d$
of Lemma~\ref{lem:local27}. The twists and finite
cones used subsequently are finite as well.

Polynomiality on the doubled divisors is uniform
by the same vertex argument, since the new
directions $NI_j$ are again segment summands.
Thus all the hypotheses of
Theorem~\ref{thm:slack23} hold by
Corollary~\ref{cor:apply27} and the support
identity just obtained. This proves the length
realization with one fixed polynomial, for either
choice of sign of $B$. The cohomological bound for
the cosine integral $r_{-19\pi/24}$ there is uniform. The grid estimate of
Theorem~\ref{thm:unit19} therefore gives the
asserted conclusion on the limiting modules.
\end{proof}

Condition~\eqref{eq:starting27} is still a relation
in the support ideals defined by these tests. It is
important to prove it in that system, or to show
that a different system used to derive it continues
to test every object occurring here. The construction
does not identify the arithmetic classes with the
resulting objects.

\subsection{An exact phase measure on the tests}
\label{sec:exact28}

\sectionopening{In this subsection, we construct, for the tests of
Subsection~\ref{sec:tests27}, a phase measure additive at its own
cuts, as needed for the diagram estimate of \S\ref{sec:cube}. The
displaced cuts of Theorem~\ref{thm:cut22} sufficed for the lengths.
We compare the reference mass with the size $n_h$ of the cohomology
\eqref{eq:size28}, verify Hypothesis~\ref{hyp:complete24} on the
tests (Lemma~\ref{lem:converge28}), and rerun the heart construction
of Subsection~\ref{sec:c11-pairproof} to obtain a stability $\sigma$
(Theorem~\ref{thm:exact28}). The consequences for the diagram
estimate are collected in Corollary~\ref{cor:control28}.}

Use the same $h,d$ and coefficient ring as in
Subsection~\ref{sec:tests27}.

\subsubsection{Countable limits after localization}

For $E\in\mathcal M_f$ put
\[
                n_h(E)=\sum_{a=0}^d\sum_j h^j(E(ah)).
\]
Recall that $U$ is the underlying complex on the
product of lines obtained by the right adjoint.
We have
\begin{equation}\label{eq:size28}
                 n_h(E)\le n(UE)\le 2^d d!\,n_h(E),
\end{equation}
and the same estimates in each degree. The upper
bound is Corollary~\ref{cor:coind21}. For the lower
one, each $a=0,\ldots,d$ occurs with positive
multiplicity in that formula at $c=0$ for at least
one $e$. Indeed write $A_d(z)$ for the polynomial
of \eqref{eq:descent21} for $e=0$. Applying
$1+z\,d/dz$ to the series before multiplying by
the denominator gives
\[
 A_1=1,\qquad A_d=(1+(d-1)z)A_{d-1}
                              +z(1-z)A'_{d-1}\quad(d\ge2).
\]
Writing $A_d=\sum_j A_{d,j}z^j$, this reads
\[
  A_{d,j}=(j+1)A_{d-1,j}+(d-j)A_{d-1,j-1}.
\]
It follows by induction that $A_{d,j}>0$ for
$0\le j\le d-1$. For the opposite
corner the polynomial is $zA_d$ by shifting the series.

\begin{lemma}\label{lem:converge28}
Suppose $A_i\in\mathcal M_f$ have a common bounded
range of nonzero cohomology lengths in the $d+1$
degrees of twist defining $n_h$. If
$\sum_i n_h(D_i)<\infty$ for the transition cones
of a forward or inverse sequence, there exist the
comparison object and maps of
Hypothesis~\ref{hyp:complete24}, with $n_h$ of
their cones bounded at each index by the corresponding
tail sum.
\end{lemma}

\begin{proof}
\proofstep{The restriction complex of a product}
Use the graded model of Proposition~\ref{prop:compare27}.
Write $K(M)$ for the graded complex whose $g$-piece
is the total restriction complex of $M$ localized
at the vertex sections. It has a natural augmentation
$M\to K(M)$. The differentials of the restriction
resolution use the alternating maps among localizations,
and the $G$-graded action is that on fractions.
After inverting any one vertex the augmentation is
a quasi-isomorphism, by insertion of that index.
Thus it gives an isomorphism in the category of
tests. We will use the stronger property
\begin{equation}\label{eq:prod28}
  P=\prod_i K(M_i)\quad\Longrightarrow\quad
   P\longrightarrow K(P)
      \text{ is a quasi-isomorphism in every grade}.
\end{equation}
In this display the product is taken among complexes
of graded modules.

For each fixed $m\ge1$ take the cochain Koszul
complex for $x_1^m,\ldots,x_{d+1}^m$, including
the empty term in degree zero, with terms twisted
by $|J|mh$ as in Proposition~\ref{prop:kos19}.
On $K(M_i)$ it is acyclic in every grade. Indeed
filter by the restriction degree. For each
nonempty chart index one of the multipliers is
invertible, so its factor contracts.

These finite Koszul complexes commute with the
graded product and a product of acyclic module
complexes is acyclic, by lifting boundaries in
each coordinate. Thus they are acyclic for $P$.
The directed limit over $m$ with the maps of
Proposition~\ref{prop:kos19} has the empty
term $P$ and remaining part the restriction
complex, giving the augmented total complex for
$P\to K(P)$. It is acyclic since any cycle and
the equalities making it a cycle occur at a finite
stage, after increasing the stage if necessary.
This proves \eqref{eq:prod28}, without interchanging
a localization and an infinite product. The same
augmentation property holds on cones between such
complexes, by exactness of taking $K$ on triangles.

\proofstep{The limits}
As in Lemma~\ref{lem:tel25} choose graded representatives
$M_i$ of the stages and chain maps for the transitions,
using the denominator on the new stage each time.
For an inverse sequence take the fiber of $\Delta$
on the product of the $K(M_i)$. The projections
give compatible maps in the quotient. By
\eqref{eq:prod28} the cohomology tests of the fiber
and of the comparison cones can be computed on
the graded pieces themselves. More explicitly,
the square of any projection with the augmentation
maps has vertical quasi-isomorphisms in every grade,
hence so does the induced map on cones.

For a forward sequence use the telescope. The
restriction construction commutes with sums,
and these descend on the graded side by the
fraction argument of \S\ref{sec:diagrams25}.
Consequently compatible maps to any one object
factor through the telescope as required.
Now the module calculations of Lemma~\ref{lem:tel25}
apply verbatim to each grade $ah$, $0\le a\le d$.
The lengths of transition cones there are exactly
those in $n_h(D_i)$. The comparison object therefore
belongs to $\mathcal M_f$ by Lemma~\ref{lem:local27},
with the asserted bounds.
\end{proof}

\subsubsection{Adjusting the transferred cuts}

Let $\tau$ be the reference stability used for
Corollary~\ref{cor:apply27} and $\rho$ the cuts
of Theorem~\ref{thm:cut22} on $\mathcal M_f$.
Write $\mu(E)=m_\tau(UE)$ and $Z(E)=Z_\tau(UE)$.
Repeat the construction of that corollary with
$0<\eta\le\pi/48$, $y=4d(2d+1)/\eta$ and a fixed
integer $c>2dy/\eta$, giving displacement $\eta$ in
\eqref{eq:high22}--\eqref{eq:low22}. The results
of \S\S\ref{sec:diagrams25}--\ref{sec:angles26}
and \eqref{eq:size28} give
\begin{equation}\label{eq:compare28}
                    c_1 n_h(E)\le\mu(E)\le c_2 n_h(E)
\end{equation}
with positive constants depending only on $d,z$.
A common bounded $\rho$-interval gives a common
bounded range of degrees for $n_h$, since the
image interval is enlarged at its upper end by
at most $\eta$, and we have
\eqref{eq:low25}--\eqref{eq:high25}. Thus
Lemma~\ref{lem:converge28} supplies
Hypothesis~\ref{hyp:complete24} for $\rho,\mu$.

\begin{theorem}\label{thm:exact28}
There is a stability $\sigma$ on $\mathcal M_f$
with charge $Z$ such that
\begin{align}
  E\le_\rho t-\eta &\ \Longrightarrow\
                E\le_\sigma t\ \Longrightarrow\ E\le_\rho t,
                                                   \label{eq:lo28}\\
  E>_\rho t &\ \Longrightarrow\
           E>_\sigma t\ \Longrightarrow\ E>_\rho t-\eta,
                                                   \label{eq:hi28}\\
       \mu(E)\cos\eta&\ \le m_\sigma(E)\le \mu(E).
                                                   \label{eq:mass28}
\end{align}
\end{theorem}

\begin{proof}
We give the changes to the heart construction of
Subsections~\ref{sec:pair24} and~\ref{sec:c11-pairproof}. They account for two differences.
The old mass need not add on $\rho$-cuts, and it is
the two phase bounds on $UE$ that have been proved
closed under small changes in $\mu$.

\proofstep{Admissible subobjects}
Take $\lambda=\rho$ in the definition of
$\mathcal H_t$ there, and use
\[
       I(E)=\Im\big(\exp(-\ii t)Z(E)\big),\qquad
       R(E)=\Re\big(\exp(-\ii t)Z(E)\big).
\]
We use the same classes $\mathcal T_t,\mathcal F_t$
defined by the signs on quotients and subobjects.
Take $\beta=1/4$, $b=1/2$, $\gamma=3/4$. For
$0\ne X\in\mathcal H_t$ with $X>_\rho t+\beta$
we have $I(X)>0$, by the $\tau$-interval
$(t+\beta,t+\pi/2+\eta]$ of its nonzero image.
For $X\le_\rho t-\beta$ nonzero we have $I(X)<0$
by the interval $(t-\pi/2,t-\beta+\eta]$.

For $A\subseteq E$ in this heart impose
\begin{equation}\label{eq:adm28}
            UA\le_\tau t+b,\qquad
                     U(E/A)\ge_\tau t-b .
\end{equation}
Both conditions are extension closed and persist
in limits under maps with vanishing cone sizes
by the cosine-integral argument preceding
Lemma~\ref{lem:opt24}. The second is equivalent
to $E/A\ge_\rho t-b$ by \eqref{eq:high22}.
The first implies $A\le_\rho t+b$ and is implied
by $A\le_\rho t+\beta$.

For two nested admissible subobjects $A\subseteq A'$
the image $U(A'/A)$ has both bounds in
\eqref{eq:adm28}. For the upper bound use
$UA'\to U(A'/A)\to UA[1]$, and for the lower
bound use the two quotients of $E$. Thus
\eqref{eq:cost24} holds with denominator $\cos b$.

For bounds on $R$ we do not use positivity on the
whole heart. Instead
\[
           L^\rho_{t-\gamma}E\subseteq A
                             \subseteq L^\rho_{t+b}E .
\]
These inclusions follow from the $\rho$-bounds on
$A$ and $E/A$. Both outside objects satisfy
\eqref{eq:adm28} with $b$ replaced by $\gamma$,
since $b+\eta<\gamma$. Thus comparison with them,
using $\cos\gamma$, bounds $R$ above and below and
also bounds $I$ on the admissible set.

\proofstep{Minimization}
For completeness we check that the order operations
in Lemma~\ref{lem:opt24} remain valid. Removing an
upper part above $t+\beta$ ensures the first condition
of \eqref{eq:adm28}, and the part removed has
positive $I$ if nonzero and satisfies the lower
condition. Adding a low part at $t-\beta$ of the
quotient ensures the second condition, preserves
the first by extension, and the addition has
negative $I$ if nonzero. Taking monotone limits
works by Hypothesis~\ref{hyp:complete24} just
verified, since these subobjects all lie in the
one heart and the successive cone sizes sum by
the projected bound for $R$. The new limits are
subobjects in the heart by the same rotations,
using $A\le_\rho t+b$, $E/A\ge_\rho t-b$ implied
by the two closed conditions.

For maximal enlargement inside $D$ with
$E/D\in\mathcal F_t$, the low part of a proposed
increment at $t+\beta$ has the first condition
and can be added by extension. The correction at
$t-\beta$ still maps to zero in $E/D$ by the
quotient sign test. For the decreasing sequence
of approximations start with $D=L^\rho_{t+\beta} E$,
which satisfies both conditions. The quotient by
an intersection satisfies the second condition,
since in its equivalent $\rho$-form that bound
is closed under subobjects of the heart. Removing
the high part then preserves it by extension.
These facts give every step of the proof of
Lemma~\ref{lem:opt24}, including attainment of
the infimum and the final maximal enlargement.

We obtain the same cut construction
$\mathcal P_t,\mathcal Q_t$ using $\rho$ in place
of $\lambda$, with mutual orthogonality, the
triangle tests and the shift rule proved there.

\proofstep{Order and charge}
If $E\in\mathcal P_t$, then $E\le_\rho t$.
Otherwise the quotient $H^\rho_t E$ is nonzero
and its image lies in $(t,t+\pi/2+\eta]$,
contradicting the quotient sign. If
$E\in\mathcal Q_t$ then $E>_\rho t-\eta$,
since the image of its low part at $t-\eta$
is in $(t-\pi/2,t]$, contradicting the strict
subobject sign unless that part is zero. This
gives \eqref{eq:lo28}--\eqref{eq:hi28} by
orthogonality, before proving monotonicity.

For $|s-t|\le1/4$ and
$0\ne E\in\mathcal Q_t\cap\mathcal P_s$,
the image lies in $(t-\eta,s+\eta]_\tau$.
Thus $Z(E)$ has strictly positive projection in
direction $t$. The triangle tests give
$I(E)>0$ and $\Im(\exp(-\ii s)Z(E))\le0$
by using the identity, since the $\rho$-bounds
just proved place $E$ in both testing intervals.
These facts force $s>t$ and place the argument in
$(t,s]$.

For $s\le t$ at distance at most $1/4$
cut an object of $\mathcal P_s$ by the new cut
at $t$. The low term shifted by $[1]$ belongs to
$\mathcal P_s$ since $t-\pi\le s-\eta$.
Hence the high term belongs to
$\mathcal P_s\cap\mathcal Q_t$ and is zero.
Subdivision gives monotonicity and the full
sector property exactly as in
Subsection~\ref{sec:c11-pairproof}.
Boundedness follows from \eqref{eq:lo28} and
\eqref{eq:hi28}. We have a stability $\sigma$.

\proofstep{Mass}
For a $\sigma$-slice $D$ in $(t,t+w]$,
$UD\in(t-\eta,t+w+\eta]_\tau$.
Hence $m_\sigma(D)\ge|Z(D)|\ge
\cos(w+\eta)\mu(D)$ for small $w>0$. Sum over
the $\sigma$-cuts and use subadditivity of $\mu$
on triangles, then take $w\to0$. This proves the
lower bound.

For the upper bound we prove a pointwise comparison
\begin{equation}\label{eq:rank28}
              r_t^\sigma(E)\le r_t^\tau(UE).
\end{equation}
Fix a cut $u$ and put $A=U L^\sigma_u E$ and $B=UE$,
so $A\le_\tau u+\eta$ and the given map $A\to B$
has cone $>_\tau u-\eta$. Factor the map
$L^\tau_u A\to B$ through $L^\tau_u B$ and set
$K=C(L^\tau_u A\to L^\tau_u B)$. Then
\[
              K\in(u-\eta,u]_\tau,\qquad
                 H^\tau_u A\in(u,u+\eta]_\tau .
\]

The upper bound on $K$ follows by rotation.
For the lower bound, the cone of $L^\tau_u A\to B$
is above $u-\eta$ by the triangle with ends
$H^\tau_u A$ and $C(A\to B)$. The triangle
comparing this cone to $H^\tau_u B$ gives the
required lower bound on $K$. Thus
\[
     Z_\tau(A)-Z_\tau(L^\tau_u B)
                      =Z_\tau(H^\tau_u A)-Z_\tau(K).
\]
Its projection in direction $t$ is nonpositive
for $u=t+\pi/2$ and nonnegative for $u=t-\pi/2$.
Subtract the lower endpoint comparison from the
upper one. Each resulting difference of projections
at the two cuts is the cosine integral $r_t$ of its
own stability, since the endpoints have cosine zero.
This proves \eqref{eq:rank28}. Integrating in $t$
gives the upper bound by the identity
$\int_{\R}r_t^\sigma(E)\dd t=2m_\sigma(E)$
and its analogue for $\tau$.
\end{proof}

\subsubsection{Consequences for the diagram estimate}

We collect the properties of $\sigma$ used with
Corollary~\ref{cor:cubesupport}.

\begin{corollary}\label{cor:control28}
In the setting of \S\ref{sec:tests27} fix
$0<\eta\le1/160$ and choose $y,z,c$ in
Proposition~\ref{prop:boxes23} using only $d,\eta$.
There are phase data on $\mathcal M_f$ with the
following properties, uniformly in the algebra
and coefficient ring. All divisors used for twists below,
including $g$, the segments $I_i$ and the
interpolation directions, are in $G$. For a fixed
finite list one may enlarge $G$ before constructing
the tests, retaining the hypotheses on $h$.
\begin{enumerate}
\item There are $c_3,c_4>0$ depending only on
$d,\eta$ with
$c_3n_h(E)\le m_\sigma(E)\le c_4n_h(E)$. If $h\pm g$ are polytopes, then
for every $t$,
\[
  E\le_\sigma t\Rightarrow E(g)\le_\sigma t+2\eta,\qquad
  E>_\sigma t\Rightarrow E(g)>_\sigma t-2\eta .
\]
For an integer $p\ge1$ with $ph\pm g$
polytopes we have
\[
              m_\sigma(E(g))\le C_{d,\eta,p}m_\sigma(E).
\]
\item If $I_i$ are segments with an endpoint
zero, each a summand of $h$, their twists and
multiplications give \eqref{eq:dir}. For a fixed
finite list of polytope summands of $h$ with
bounded numbers of vertices, the bounds in
Lemma~\ref{lem:eulerpoly} hold uniformly for
their interpolation box. The same applies to
fixed differences of these divisors by expressing
derivatives and translations in those coordinates.
\item For any arrow of tests, mass of its cone
is comparable with the sum of the lengths of
kernels and cokernels on cohomology at the twists
$0,h,\ldots,dh$ and all cohomological degrees.
\end{enumerate}
\end{corollary}

\begin{proof}
\proofstep{Mass, cones and phases}
The mass bounds follow from \eqref{eq:compare28}
and \eqref{eq:mass28}. The cone statement is
\eqref{eq:defect25} for the cohomology of these
twists in the length quotient. If $E>_\sigma t$,
then $UE>_\tau t-\eta$. By
Theorem~\ref{thm:twist26}, $U(E(h))>_\tau
t-\eta-2d/y$, hence $E(h)>_\sigma t-2\eta$
by \eqref{eq:high22} and \eqref{eq:hi28}.
Use the phase argument of
Proposition~\ref{prop:diagonal19} with $u=2\eta$.
It uses only the vertex sections and applies to
arbitrary $h$, yielding both phase bounds for $g$.

\proofstep{The mass after a twist}
For the mass bound we give a proof which also
allows $h$ to be an arbitrary polytope. Set
$L(E)=\sum_j h^j(E)$. The Koszul complex on all
$d+1$ vertices is acyclic on charts, since one
vertex is invertible there. Consequently
\[
  L(E((q+d+1)h))
   \le\sum_{j=0}^d\binom{d+1}j L(E((q+j)h)).
\]
In fact filter the complex with the final term
omitted by its columns. Up to a shift it gives
the final term by acyclicity, and $L$ is
subadditive on triangles by the long exact
cohomology sequences. Thus for every $Q\ge0$,
\[
  \sum_{q=0}^{Q}L(E(qh))\le C_{d,Q}\,n_h(E),
\]
with $C_{d,Q}$ depending only on $d$ and $Q$.

Apply the descending
argument of Lemma~\ref{lem:local27} after twisting
the entire calculation by $qh$ for $0\le q\le d$.
The contribution from $Y_a(ph+qh)$ to the sum
over all cohomological degrees is at most
\[
             \sum_{j=0}^a\binom aj
                       L(E(((2j+1)p+q)h))
\]
by its defining triangles. Summing for
$0\le a\le d$ and all these $q$ bounds $n_h(E(g))$
as required. This argument does not need a
decomposition of $h$ into segments.

\proofstep{Segments and interpolation}
For a segment use the zero endpoint as $x_E$.
Multiplication by the other endpoint gives an
isomorphism $F(E)\to F(TE)$, since its cone is
the iterated cone for the two vertices and hence
zero by Lemma~\ref{lem:vertex19}. For a degenerate
segment the first cone itself is zero. These
multiplications and cones are defined on complexes
and commute with the indicated twists. The first
part with $p=1$ gives the rest of \eqref{eq:dir}.

Finally, let $g=\sum_k n_kg_k$ with $n_k\in\mathbb Z$
and $g_k$ among the specified summands. Then $ph\pm g$
are polytopes whenever $p\ge\max\big(1,\sum_k|n_k|\big)$.
Apply $L(E(g))\le n_h(E(g))$ on the interpolation
box, then Lemma~\ref{lem:eulerpoly}. Substitution
of fixed linear combinations in the resulting
polynomial gives the assertion for differences.
\end{proof}

Thus we have the phase data and numerical test
bounds for using Corollary~\ref{cor:cubesupport}
in these categories. Producing small errors on
the required maps and the prescribed evaluations
on the corner objects are further conditions.

\section{Transported relations and Laurent evaluation}\label{sec:grp9}

\sectionopening{In this section, we study how the tests of
Subsection~\ref{sec:tests27} behave under maps of filtered algebras and
under adjoining Laurent variables. In Subsection~\ref{sec:map29} we
transport the ideals $I_{\rm all}$ and $I_D$ along a filtered map
(Theorem~\ref{thm:map29}) and realize a numerical functional by a test
(Theorem~\ref{thm:detect29}). In Subsection~\ref{sec:c12-topnull} we
apply this to the compressed model of Section~\ref{sec:lifts} and prove
the top-degree vanishing (Proposition~\ref{prop:topnull}). In
Subsection~\ref{sec:block30} we adjoin Laurent variables and construct
the realizations of Proposition~\ref{prop:finite30}, which are used in
Section~\ref{sec:gluegl}.}

\subsection{Transporting relations and realizing numerical tests}
\label{sec:map29}

\sectionopening{In this subsection, we verify the two polynomial
comparisons of Subsection~\ref{sec:nullity} for the categories of
Subsection~\ref{sec:tests27} (Theorems~\ref{thm:map29}
and~\ref{thm:detect29}). The construction of a filtration enters these
comparisons through precise functoriality and exactness assumptions. In
particular no assertion about the ranks of tensor products of finite
sets is implicit here.}

\subsubsection{Restriction along a map of filtered algebras}

Write $\mathcal A,\mathcal A'$ for two filtered
algebras as in Subsection~\ref{sec:tests27} over rational
point spaces $V,V'$. For a rational linear map
$f:V\to V'$ write $f_*g(\xi')=g(\xi'\circ f)$
for the map on divisors. For a polytope $P$,
$f_*P$ is the polytope $f(P)$, and for divisors $g_1,g_2$
\[
 g_1\le g_2\Rightarrow f_*g_1\le f_*g_2,\qquad
 f_*(g_1+g_2)=f_*g_1+f_*g_2,\qquad
 f_*\max(g_1,g_2)=\max(f_*g_1,f_*g_2),
\]
and likewise for $\min$. Use the same symbol
for the induced algebra map $[g]\mapsto[f_*g]$.
This is well defined for the linear and
empty-intersection relations, since for divisors
$g_1,\ldots,g_r$ and every $\xi'$
\[
 f_*g_1(\xi')\cdots f_*g_r(\xi')\ne0
 \quad\Longleftrightarrow\quad
 g_1(\xi'\circ f)\cdots g_r(\xi'\circ f)\ne0 .
\]

Assume a unital rational algebra homomorphism
$\psi:\mathcal A\to\mathcal A'$ satisfying
\begin{equation}\label{eq:map29}
  \psi(u(v))=u'(fv),\qquad
  \psi(\mathcal A(P))\subseteq\mathcal A'(f_*P)
                    \quad\text{for every polytope }P .
\end{equation}
It suffices to define $\psi$ on the increasing
union of the filtration pieces, directed using
convex hulls. Neither $f$ nor $\psi$ has to be
injective.

Consider stages $(G,h),(G',h')$ with
$f_*G\subseteq G'$. For fixed source stage this
condition holds at all sufficiently late target
stages, by finite generation.

\begin{theorem}\label{thm:map29}
For every $a\in G'$ and every allowed coefficient
ring there is an exact functor $\mathsf R_a$ from
the target tests to the source tests, using that
same coefficient ring. We have natural comparisons
\begin{align}
  \mathsf R_a(M(f_*g))&\simeq(\mathsf R_a M)(g),
                                                      \label{eq:twist29}\\
  H^j((\mathsf R_a M)(g))&\simeq H^j(M(a+f_*g)),
                                                      \label{eq:coh29}\\
             P_{\mathsf R_a M}(v)&=P_M(a+f_*v)
                               \quad(v\in G\otimes\R).
                                                      \label{eq:poly29}
\end{align}
Multiplications $x_{f_*D}$ for effective $D\in G$
correspond under \eqref{eq:twist29} to $x_D$.
In particular
\[
 f_* I_{\rm all}(\mathcal A)\subseteq I_{\rm all}(\mathcal A'),
 \qquad
 f_* I_D(\mathcal A)\subseteq I_{f_*D}(\mathcal A').
\]
A relation verified on all tests of a single
source stage, even one built from its divisors
alone, suffices for
its image at every target stage as above.
\end{theorem}

\begin{proof}
\proofstep{The functor on complexes}
Work first on complexes of graded modules.
By \eqref{eq:map29} there are multiplicative
maps of graded pieces
\[
  \mathcal A^\#(g)\longrightarrow
                       (\mathcal A')^\#(f_*g),
\]
since each summand with $P\le g$ goes to a
summand with $f_*P\le f_*g$. They define a ring
map by adding the images of homogeneous pieces
even when several have the same new degree.

In the notation of Lemma~\ref{lem:converge28}
define the graded complex $N$ by
\[
            N_g=K_{h'}(M)_{a+f_*g}.
\]
Here $K_{h'}$ is the restriction complex with
nonempty index sets, starting in degree zero.
Take the action via the preceding graded maps,
with separate copies of a piece for distinct
$g$ requiring that piece. This gives a complex
of graded $\mathcal A^\#$-modules with commuting
coefficient action. It preserves homotopies,
shifts, cones, the indicated twists, and the
multiplications by the distinguished sections
$1$ in degrees $D$.

\proofstep{The augmentation}
We claim the augmentation
\begin{equation}\label{eq:aug29}
                     N\longrightarrow K_h(N)
\end{equation}
is a quasi-isomorphism at every grade. Fix any
nonempty target chart intersection, choose one
of its vertex indices and write $w$ for that
vertex of $h'$.

Since $f_*h\in G'$, there is
$p>0$ with $P=ph'-f_*h$ a polytope. A linear
form exposing $w$ exposes $pw$ on $f_*h+P$.
Both summands have a unique maximizing point,
so $pw=fv+w'$ with $v$ a vertex of $h$ and
$w'$ a vertex of $P$. Indeed the first point
maximizes on the convex hull of the images of
the vertices of $h$, and hence is one of those
images. In the target graded ring this gives
\[
     (u'(w)\text{ in degree }h')^p
     =(u'(fv)\text{ in degree } f_*h)
          (u'(w')\text{ in degree }P).
\]
On this chart the left side is invertible,
and the two factors are central. In particular
the image of the source vertex section for $v$
is invertible there. Its inverse on the selected
pieces gives the degree $-h$ inverse map in the
source grading, including when $f_*h=0$.

For that term the augmented source restriction
complex is contractible by insertion of the
vertex for $v$. In detail, each localization map
adding $v$ is an isomorphism. Use its inverse
with the sign of that map on summands containing
$v$, and zero on the others. The two composites
adding or deleting another index cancel, and
adding and deleting $v$ give the identity.
This works also on complexes since the inverse
maps commute with the internal differentials.
Filter the cone of \eqref{eq:aug29} by the
finitely many target restriction degrees.
Each associated term is acyclic by the chart
calculation, proving the claim. No compatible
choice of $v$ among the charts was needed.

\proofstep{Cohomology and Euler polynomials}
By \eqref{eq:aug29}, cohomology in the source
at $g$ is just that of $N_g$ in the length
quotient. This proves \eqref{eq:coh29} on
complexes, so the construction preserves the
null class and passes to the localized categories
of Proposition~\ref{prop:compare27}. It preserves
finiteness by Lemma~\ref{lem:local27} applied
to the finitely many target twists $a+j f_*h$,
$0\le j\le d$ where $d+1$ is the source vertex
count. This proves the functor and both natural
comparisons.

The Euler polynomials agree on the
lattice by \eqref{eq:coh29}, hence everywhere.
Pull back along an integral generating list and
use successively that a polynomial vanishing at
all integers in one coordinate vanishes identically
in it.

\proofstep{The ideals}
Applying the functor to a vanishing power gives
\[
 x_{f_*D}^n=0\text{ on }M
 \quad\Longrightarrow\quad x_D^n=0\text{ on }\mathsf R_a M
 \qquad(n\ge1).
\]
For any expression $z$ in the source directions,
\eqref{eq:poly29} gives
\[
       ((f_*z)(\partial)P_M)(a)
          =(z(\partial)P_{\mathsf R_a M})(0)
\]
by the chain rule, also for zero or dependent
image directions. The right side is zero by the
source relation, with the nilpotence condition
omitted for $I_{\rm all}$. The freedom to vary
$a$ over all of $G'$ proves a polynomial identity
in \emph{all} target directions. Taking a source
stage beyond the threshold for a given relation
proves both ideal inclusions.
\end{proof}

\begin{corollary}\label{cor:stage29}
For fixed divisors and a fixed expression in them,
membership in either ideal of Subsection~\ref{sec:tests27}
is equivalent to the test on all coefficients
and objects at some single stage containing the
divisors. Such a test persists at every larger
stage. For any fixed finite set of maps as in
\eqref{eq:map29}, finitely many such relations
hold simultaneously in the common target at
every stage containing the images of the chosen
source groups.
\end{corollary}

\begin{proof}
Use the identity on points and on the algebra
for persistence. The converse is immediate from
the definition by thresholds. Apply the theorem
separately for each map.
\end{proof}

There is a quantitative version, which bounds
the defect introduced by the functor. Let $d'+1$ be the new vertex
count. Choose $p\ge1$ with
\[
       ph'\pm(a+jf_*h)\quad\text{polytopes}
                            \qquad(0\le j\le d).
\]
With phase measures as in Corollary~\ref{cor:control28}
on the two sides for the same $\eta$,
\begin{equation}\label{eq:cost29}
           m(\mathsf R_a M)\le C_{d,d',p,\eta}\,m'(M).
\end{equation}
Indeed, by~\eqref{eq:coh29},
\[
 n_h(\mathsf R_a M)=\sum_{j=0}^d L(M(a+jf_*h))
 \le \sum_{j=0}^d n_{h'}(M(a+jf_*h)).
\]
Apply the two mass comparisons and the twist bound. Since the functor is exact, the
same comparison holds for the defects of arrows,
measured by the masses of their cones. This
does not assert any preservation of cuts.

\subsubsection{Testing a numerical functional}

We give a condition under which ordinary module
ranks can be used at the start of the construction,
before the coefficient ring is changed.

\begin{theorem}\label{thm:detect29}
Let $W$ be a filtered $\mathcal A$-module as in
Subsection~\ref{sec:real19}, with \eqref{eq:polyexact}
on its pieces. Suppose the pieces have an
additional commuting module structure over a
ring $S$ and are rational vector spaces, with
$S$ acting rationally linearly. Let $\ell$
be an isomorphism-invariant finite nonnegative
length, additive on short exact sequences of
rational $S$-subquotients of finite sums of the
pieces. Suppose on every polytope
\[
                 \ell W(P)=\mu(e^{[P]})
\]
for a real linear functional on the symbol algebra
with the linear and empty-intersection relations.
Then at each stage of Subsection~\ref{sec:tests27} there
is an allowed test $E$ such that
\begin{equation}\label{eq:detect29}
     P_E(v)=\mu(e^{[v]}),\qquad
     (z(\partial)P_E)(v)=\mu(z e^{[v]})
            \quad(v\in G\otimes\R)
\end{equation}
for every polynomial $z$ in the stage directions.
Here $[v]$ denotes the linear extension from $G$.
In particular $\mu(zb)=0$ for every $z\in I_{\rm all}$
and every polynomial $b$ in divisors.
\end{theorem}

\begin{proof}
\proofstep{The coefficient ring}
Right coefficients are allowed by using the
opposite ring. Replace $S$ by $\Q\otimes_{\mathbb Z} S$
to work throughout with rational submodules.
Use the full category of subquotients of finite
sums of the $W(P)$, up to isomorphism. This is
essentially small since submodules of each such
sum form a set, and the sums themselves involve
only a set of choices. It is rational linear
and abelian, being closed under finite sums,
kernels and cokernels in modules.
Apply Theorem~\ref{thm:enlarge20} on a skeleton
and use the equivalence to write $J$ for the
resulting exact rational functor to modules over
an allowed coefficient ring $R$.

\proofstep{The filtered module $W_1$}
The modules $J(W(P))$ form an increasing system
by exactness. Embed them in their directed union,
where for each two polytopes we can go up to
the convex hull of their union. More explicitly,
identify elements which agree at a common larger
polytope. This is transitive by directedness, and
each map into the union is injective since the
transition maps are. Denote these submodules by
$W_1(P)$.

Each multiplication $W(P)\to W(P+Q)$
by an element of $\mathcal A(Q)$ gives an
$R$-linear map $W_1(P)\to W_1(P+Q)$. Their
compatibilities under enlargements of $P,Q$,
sums, products and scalar multiplication follow
from commutative diagrams and linear identities
in the original category, preserved by $J$.
This gives the action needed for the graded ring.
For $P\cup Q$ convex, exactness of $J$ gives
\[
 0\to W_1(P\cap Q)\to W_1(P)\oplus W_1(Q)\to W_1(P\cup Q)\to0 .
\]
Thus $W_1$ satisfies
\eqref{eq:polyexact} and the translation rules.
Each piece has length $\ell W(P)$.

\proofstep{The test $E$}
Take $E$ represented by $W_1^\#$ as in
Subsection~\ref{sec:real19}. At every polytope $P\in G$
we have in the length quotient
\[
 H^j(E(P))\simeq
 \begin{cases}
 W_1(P)&j=0,\\
 0&j\ne0 .
 \end{cases}
\]
This follows by
Proposition~\ref{prop:kos19} and its direct limit,
since $P+|J'|mh$ is a polytope at every step.
In particular $E$ is finite by
Lemma~\ref{lem:local27}.

For a fixed $g\in G$,
$g+nh$ is polytopal for all sufficiently large
integers $n$, so
\[
        P_E(g+nh)=\mu(e^{[g]+n[h]})
                    \qquad(n\gg_g1).
\]
Both sides are polynomials in $n$, by nilpotence
in the symbol algebra for the right side. Hence
the identity holds for $n=0$, and interpolation
on $G$ gives the first formula. The needed
truncations are simultaneous on the span of
a finite generating list, since every monomial
of sufficiently high degree in its classes
contains a vanishing power of some generator.
Differentiating gives the second formula.
Use a stage containing all divisors in $b,z$ and
beyond the threshold for $z$. Applying $b(\partial)$
to $z(\partial)P_E=0$ and evaluating at zero
gives the assertion.
\end{proof}

For example, if $\mu(v)=c\,\chi(e^{[D_0]}v)$,
$c\ne0$, take $b=e^{-[D_0]}b'$ to conclude
$\chi(zb')=0$. In particular the rank formula
\eqref{eq:polycount} implies descent of $N_0$ as
soon as its module and filtered algebra satisfy
the stated hypotheses.

\begin{corollary}\label{cor:corner29}
Use $A,B$ of Lemma~\ref{lem:label19}. Suppose
$\chi$ vanishes on $I_{\rm all}$ and $A\phi\in
I_{\rm all}$. If $W$ in Theorem~\ref{thm:detect29}
has numerical functional
\[
       \mu(v)=a\,\chi(e^{[D_0]}(A\gamma+B)v),
                  \qquad a\ne0,
\]
take $z=e^{-[D_0]}\phi$. One may fix a stage and
an object $E_+$ there with
\begin{align}
     h_0(E)&=(z(\partial)P_E)(0),&
             h_0(E_+)&=a\,\chi(B\phi),\label{eq:corner29}\\
     |h_0(E)|&\le C m(E),&
                  m(E_+)&\le M. \nonumber
\end{align}
The successive differences of $h_0$ for the
twists by $I_1,\ldots,I_s$ terminate in zero
on every test at this stage. The bounds are
uniform also for varying modules having this
same numerical functional.
\end{corollary}

\begin{proof}
Choose an actual finite representative of $z$
in divisors and take a stage beyond the threshold
for $Az$, including $h$ with summands all the
segments and all polytopes used in the chosen
differences. For an expression with coefficients
in the quotient, choose representatives before
forming the products. Put $E_+=E$ of
Theorem~\ref{thm:detect29} for $W$.

The value there is $\mu(z)=a\chi(B\phi)$
since $\chi(A\gamma\phi)=0$. For all tests the
terminal identity follows by the difference
calculation after Corollary~\ref{cor:cubesupport}
from $(Az)(\partial)P_E=0$. The test bound
follows from Corollary~\ref{cor:control28}.
That corollary also bounds the corner mass by
a fixed multiple of
\[
             n_h(E_+)=\sum_{j=0}^d\mu(e^{j[h]}),
\]
because these twists have cohomology only in
degree zero. All assertions follow with a fixed
$\eta$ there.
\end{proof}

This gives the precise numerical identity required
of the corner, including the factor $a$. It does
not give compatible arrows from the other faces
to this object. The choice of stage and the mass
bounds precede any choice of their error tolerances.

\subsubsection{Integral point coordinates and independent copies}

The arguments of Subsections~\ref{sec:tests27}--\ref{sec:map29}
continue to hold for point groups $V$ which are
additive subgroups of rational vector spaces,
with nonzero rational span. Here and below a
polytope for $V$ is the convex hull of a finite
nonempty list in $V$, and in taking summands
we require the complementary polytope also to
be of this kind. Restrict all assertions about
pieces and units accordingly. In particular the
algebra and module exactness conditions can be
required just for convex unions of such polytopes.

Indeed an additive form extends uniquely to the
rational span by division. An additive map of
point groups extends similarly. For a convex
union, the support of its intersection is the
minimum as in Subsection~\ref{sec:laurent}. Each vertex
of that intersection can be uniquely exposed on
an open set of forms in the finite-dimensional
span in use. Choose such a form away from all
hyperplanes of equality between distinct vertices
in the two lists and the intersection list.
The value of the minimum is attained at an
original vertex, so the vertex of the intersection
is in the original lists. Thus the intersection
is still an allowed polytope.

Differences of finite
maxima, generation of stages, their enlargements,
and the segment construction of Subsection~\ref{sec:onetwist19}
only use additions, subtractions and maxima of
divisors with vertices in the group. In particular
the complementary summand given by sorting the
values in that construction has integral
coefficients. The exactness argument of
Proposition~\ref{prop:kos19} uses segments with
endpoints in the group. In the localizations,
in \eqref{eq:aug29} and in the cohomology
estimates all factorizations split exposed
vertices of allowed summands. All remaining
scalar extensions for polynomials and charges
are made after passing to the additive group
of divisors. This verifies the extension. It
allows in particular the coordinates of
$E\oplus\mathbb Z^s$ with $E$ rational.

We may also allow $\psi(u(v))=c(v)u'(fv)$ in
\eqref{eq:map29}, with $c$ a character into
$\Q^\times$. In the chart calculation the only
change is a nonzero scalar on a factor already
shown invertible. The distinguished sections
$1$ in effective degrees are still preserved.

\begin{lemma}\label{lem:copies29}
In the construction of Section~\ref{sec:lifts} each
embedding $\epsilon,\omega$ on the outer
ultrapower $\mathcal A$ preserves the filtration
in both directions, in the sense that for either
embedding $\iota$,
\[
               \iota(a)\in\mathcal A(P)
                     \quad\Longleftrightarrow\quad
                           a\in\mathcal A(P).
\]
Its point map in \eqref{eq:map29} can be taken
to be the identity.
\end{lemma}

\begin{proof}
For each entry $a_m$ of a representative choose
$g_m\in\mathcal G$ agreeing with $\iota$ on
that entry. Apply the action on the first copy
twice to obtain $g'_m\in\mathcal G$ such that
\[
 g'_m\epsilon^2=\epsilon^2 g_m,\qquad
 g'_m\epsilon\omega=\epsilon\omega,\qquad
 g'_m\omega=\omega.
\]

Since $g'_m$ preserves $K$, it preserves the
spans $V_i(P)$ for all $i,P$ in the definition
of $M$. It fixes $C_n=\omega(p_n)$ and so
preserves every $\nu_n$ by invariance of ranks
and the definition by the infimum over $y\in F$
in \eqref{eq:excess15}, which just exchanges $y$
with $g'_m(y)$. The bijection on double sequences
$z_{m,i}\mapsto g'_m(z_{m,i})$ therefore descends
to an additive bijection on $M$, preserving
every $M(P)$ along with its inverse. It
intertwines the action by $a$ with that by
$\iota(a)$. This gives the equivalence.
Finally both embeddings fix each $x(v)$ by
the assumed finite agreement.
\end{proof}

This observation concerns two actions at the
same divisors. To insert point spaces as different
summands one needs maps with the corresponding
actions on units. Neither this lemma nor
\eqref{eq:cost29} proves multiplicativity of
the top numerical evaluations across independent
copies.

\subsection{Top-degree vanishing for the compressed model}\label{sec:c12-topnull}

\sectionopening{In this subsection, we derive from the model of
Section~\ref{sec:lifts} the strip hypothesis~\eqref{eq:stripdeg} and the
conclusion of Proposition~\ref{prop:stripdegree}
(Proposition~\ref{prop:topnull}), using the stages of
Lemma~\ref{lem:polylattice} and the test properties (T1)--(T4)
(Lemma~\ref{lem:canonicaltests}). We then compare this with the copy
requirement stated before~\eqref{eq:powertop}
(Corollary~\ref{cor:copytopnull}); the remaining parts of that
requirement are treated in Section~\ref{sec:gluegl}.}

The ring-theoretic hypotheses of
Subsection~\ref{sec:laurent} are supplied by Theorem~\ref{thm:lifts15} and
Corollary~\ref{cor:polytopes15}. Global vanishing $I_{\rm all}$ is
taken with respect to the canonical tests of Subsection~\ref{sec:tests27} for
the filtered algebra $\mathcal A$ of the model: complexes of graded
modules over the graded section algebra $\mathcal A^\#$, with
cohomology computed from the vertex sections of the polarization and
taken modulo length zero, restricted to the finite part
$\mathcal M_f$, at the stages $(G,h)$ of Subsection~\ref{sec:tests27} and for
all allowed coefficient rings of Theorem~\ref{thm:enlarge20}. We
write $I_{\rm all}(\mathcal A)$ for this ideal, as in
Theorem~\ref{thm:map29}. With this choice there is no hypothesis on
tests left over.

Throughout, divisors of the copy are the differences of finite
maxima of linear functions indexed by $E$, as in
Subsection~\ref{sec:nullity} with $U=E$. By Subsection~\ref{sec:laurent},
\[
 \max(a_1,\ldots,a_r)=h_{\operatorname{conv}\{a_1,\ldots,a_r\}}
 \qquad(a_i\in E).
\]
Hence every divisor is a difference $P-Q$ of
rational polytopes.

In this subsection $E$ is a finite-dimensional rational vector
space, as in Section~\ref{sec:lifts}, and $d$ denotes the top degree of
$N_0$. We write $d_h=\#\operatorname{Vert}(h)-1$ for the integer
called $d$ in Subsection~\ref{sec:tests27}.

\begin{lemma}\label{lem:polylattice}
Let $F_0$ be a finite set of divisors. There are rational polytopes
$P_1,\ldots,P_k$, at least one of them not a point, such that the
subgroup $G_0$ they generate is a finitely generated free group of
divisors containing $F_0$, and $h=P_1+\cdots+P_k$ satisfies: $t+mh$
is a rational polytope for every $t\in G_0$ and every integer
$m\ge m(t)$. In particular $nh\pm D$ is a rational polytope for
every $D\in G_0$ and all large $n$. Any finite set of further
polytopes may be included among the $P_j$. Adjoining the vertices
of $h$ as point divisors, the group $G$ generated by $G_0$ and
these points, with polarization $h$, is a stage in the sense of
Subsection~\ref{sec:tests27}; every $P_j$ is a summand of $h$.
\end{lemma}

\begin{proof}
Write each element of $F_0$ as $P-Q$ with $P,Q$ rational polytopes
and let $P_1,\ldots,P_k$ be all the polytopes so obtained,
together with any further polytopes prescribed and one
nondegenerate rational segment. The group $G_0$ of real functions
they generate is finitely generated and torsion-free, hence free.
Given $t\in G_0$ choose one expression $t=\sum_j n_jP_j$ with
$n_j\in\mathbb Z$. For $m\ge\max_j|n_j|$ both $mh\pm t=
\sum_j(m\pm n_j)P_j$ have nonnegative integral coefficients. A
Minkowski sum of rational polytopes is a rational polytope, and its
support function is the sum of the support functions. Each $P_j$
is a summand of $h$, with complement $\sum_{i\ne j}P_i$.

A point
divisor $v$ satisfies $mh\pm v$ polytopal for every $m\ge1$, being a
translate of $mh$. A general element of $G$ is $g=t+\sum_v c_vv$
with $t\in G_0$, integers $c_v$ and $v$ running over the vertices of
$h$; then $ph\pm g$ is the translate of the polytope $ph\pm t$ by the
point $\pm\sum_vc_vv$, hence a polytope for $p\ge m(\pm t)$. Since
$h$ is not a point it has at least two vertices, so $d_h\ge1$.
(A nondegenerate segment exists because $E\ne0$; under the
positivity (P) below this is automatic, since $[H]=0$ for a point
$H$.) These are the conditions on stages in
Subsection~\ref{sec:tests27} and before Theorem~\ref{thm:support27}, with
$\Delta=\{0\}$, a summand of $h$.
\end{proof}

The polytope $h$ is the convex hull of finitely many rational
points $r_1,\ldots,r_b$, its vertices. Let $u(v)=x(v)$ be the
central units of the model, so that
$u(r_j)\in\mathcal A(r_j)\subseteq\mathcal A(h)$.

We list the properties of a test system, relative to a lattice
$G_0$ and polarization $h$ as in Lemma~\ref{lem:polylattice}, that
are used below. They are the requirements of the paragraph on the
graded algebra used by the tests in Subsection~\ref{sec:laurent}, together
with the cohomological set-up of Proposition~\ref{prop:jointsections}.
Stages of Subsection~\ref{sec:tests27} are ordered by inclusion of groups and
addition of polytope summands to the polarization: $(G',h')$ is at
or after $(G,h)$ when $G\subseteq G'$ and $h$ is a summand of $h'$.
At every stage $(G',h')$ at or after the stage $(G,h)$ of
Lemma~\ref{lem:polylattice}:
\begin{enumerate}
\item[(T1)] tests are represented by complexes of graded left
modules over a graded algebra whose piece in each polytope degree
$P\in G_0$ is $\mathcal A(P)$, with the products of the model in
those degrees; twists and cones are those of complexes of graded
modules, natural comparisons on complexes hold for the tests, and
the twist by $g\in G_0$ of a test is a test; every homogeneous
element, central or not, acts linearly for the coefficients on
graded cohomology, and these actions commute with the maps from a
test to the cones of central multiplications on it;
\item[(T2)] a central element of $\mathcal A$ placed in a polytope
degree acts as a commuting multiplication of that degree, and
iterated cones of tests along such multiplications are tests,
with maps on cones and cohomology respecting the action;
\item[(T3)] for every test $M$ and every $g\in G_0$,
\[
 P_M(g)=\sum_j(-1)^j\ell H^j(S^gM),\qquad
                  \sum_j\ell H^j(S^gM)<\infty ,
\]
with $P_M$ a polynomial satisfying $P_{S^aM}(v)=P_M(v+a)$;
\item[(T4)] the multiplications by $u(r_1),\ldots,u(r_b)$ in
degree $h$ have no common zero on tests: for every test $X$,
\[
 u(r_j)^{n_j}=0\ \text{on }X\ \text{for some }n_j\ge1\ (1\le j\le b)
 \quad\Longrightarrow\quad X=0 .
\]
\end{enumerate}
The condition that $t+mh$ be convex for $t\in G_0$ and $m$ large
depends only on $G_0$ and $h$, and is unaffected by passing to later
stages.

\begin{lemma}\label{lem:canonicaltests}
Let $\mathcal A$ be the filtered algebra of the model of
Section~\ref{sec:lifts}, under the hypotheses of
Theorem~\ref{thm:lifts15} and Corollary~\ref{cor:polytopes15}.
Then the tests of Subsection~\ref{sec:tests27} at every stage at or after a
stage $(G,h)$ of Lemma~\ref{lem:polylattice} satisfy (T1)--(T4),
and also the assumptions of Proposition~\ref{prop:testideals}.
\end{lemma}

\begin{proof}
\proofstep{The standing assumptions}
The standing assumptions of Subsection~\ref{sec:tests27} are: a filtered
rational algebra with central units and multiplication rules as
in Subsection~\ref{sec:laurent}, the exactness~\eqref{eq:polyexact} for
$P\mapsto\mathcal A(\Delta+P)$ with $\Delta$ a summand of the
polarization, and a stage with $ph'\pm g$ polytopal and at least
two vertices. The model contains $\Q$ centrally, and its units and
products are recorded before Theorem~\ref{thm:lifts15}.
Corollary~\ref{cor:polytopes15} gives~\eqref{eq:polyexact} for
every polytope, in particular with $\Delta=\{0\}$. The stage
conditions for $(G,h)$ are Lemma~\ref{lem:polylattice}; later stages
are stages by definition. Fix a stage $(G',h')$ at or after $(G,h)$.

\proofstep{(T1)} This holds by construction. By Subsection~\ref{sec:charts19} and monotonicity,
\[
 \mathcal A^\#(g)=\sum_{\substack{P\le g\\P\text{ a polytope}}}\mathcal A(P),
 \qquad \mathcal A^\#(P)=\mathcal A(P)\quad(P\text{ a polytope}).
\]
Tests are complexes of
$G'$-graded $\mathcal A^\#$-modules with the commuting coefficient
action, in the quotient by complexes with all lengths zero
(Proposition~\ref{prop:compare27}). Inverted arrows act by
isomorphisms on cohomology, so natural comparisons on complexes
hold on fractions (Lemma~\ref{lem:local27}). Twists are those of
graded modules, and the finite part is invariant under all
$G'$-twists, by Lemma~\ref{lem:local27}.

For a homogeneous element
$q$, central or not, left multiplication by $q$ commutes with the
coefficient action, which commutes with $\mathcal A$, and with
localization at the central products $x_J$ of vertex sections of
$h'$. Hence $q$ acts linearly for the coefficients on the
localized complexes computing cohomology, hence on graded
cohomology, compatibly with the maps from a test to the cone of a
central multiplication, which are maps of graded modules.

\proofstep{(T2)} This holds by construction. A central homogeneous element of degree
$P$ gives a natural map $E\to E(P)$ of graded modules, commuting
with all other module maps. Its cone is a complex of graded modules,
and a finite cone of finite objects is finite, by the long exact
sequence of the length-additive cohomology. The localizations
computing cohomology invert central homogeneous elements, hence
commute with these maps.

\proofstep{(T3)} For objects of $\mathcal M_f$ all cohomology lengths in every
twist are finite with bounded range (Lemma~\ref{lem:local27}). The
Euler characteristic in every twist is well defined, additive on
triangles, and polynomial with the translation rule, by the proof
of Theorem~\ref{thm:support27}. This is a property of the tests;
the module $M$ of Section~\ref{sec:lifts} and its ranks do not enter.

\proofstep{(T4)} Suppose $u(r_j)^{n_j}:X\to X(n_jh)$ is zero for
$1\le j\le b$, with $n_j\ge1$. For $n=\max_j n_j$ we have
$u(r_j)^n=0$ on $X$ for all $j$. The cone of a zero morphism $X\to X(nh)$ is
$X(nh)\oplus X[1]$, and multiplication by each $u(r_i)^n$ is again
zero on it, componentwise. Iterating over all vertices of $h$, the
iterated cone is a finite direct sum of twists and shifts of $X$
containing $X$ itself as a summand up to twist and shift. Since $h$
is a summand of $h'$, the second assertion of
Lemma~\ref{lem:vertex19}, applied at the stage $(G',h')$ with the
summand $P=h$, shows that this iterated cone is zero. Twists and
shifts are autoequivalences, so $X=0$.

\proofstep{The ideals} The assumptions of Proposition~\ref{prop:testideals} are
Theorem~\ref{thm:support27}.
\end{proof}

\begin{proposition}\label{prop:topnull}
Assume the ring and copy assumptions of Section~\ref{sec:lifts} (the copies
there are the internal embeddings $\epsilon,\omega$),
the estimates \eqref{eq:stable15}--\eqref{eq:narrow15}, and the
hypotheses of Corollary~\ref{cor:polytopes15}, with numerical
functional $N_0$ and $d\ge1$. Assume moreover
\begin{enumerate}
\item[(P)] $N_0([D][L_1]\cdots[L_{d-1}])\ge0$ for effective $D$
and convex $L_1,\ldots,L_{d-1}$, and $N_0([H]^d)>0$ for a fixed
rational polytope $H$.
\end{enumerate}
Let $I_{\rm all}=I_{\rm all}(\mathcal A)$ be defined by the tests
of Subsection~\ref{sec:tests27} for the filtered algebra of the model. Then:
\begin{enumerate}
\item for every list $L_1,\ldots,L_{d-1}$ of the form $H+P$ with
$P$ a rational polytope and every finite set of extra directions,
the lattice $G_0$ of Lemma~\ref{lem:polylattice} generated by
polytopes for $H$, the $L_i$ and these directions, together with
$h$ as there and $e=H+h+\sum_iL_i$, satisfies the hypotheses of
Proposition~\ref{prop:stripdegree}, including~\eqref{eq:stripdeg},
at all sufficiently late stages;
\item for every degree-$d$ expression $Z$ in the classes of divisors
of the copy,
\[
   Z-\frac{N_0(Z)}{N_0([H]^d)}[H]^d\in I_{\rm all}(\mathcal A);
\]
in particular $N_0(Z)=0$ implies $Z\in I_{\rm all}(\mathcal A)$.
\end{enumerate}
The same conclusions hold for any other test system satisfying
(T1)--(T4) at every stage at or after a stage of
Lemma~\ref{lem:polylattice}.
\end{proposition}

\begin{proof}
\proofstep{The hypotheses of Subsection~\ref{sec:laurent}}
The
scalar field $k$ is the ultrapower of $\Q$ on the outer index; it
is uncountable, of characteristic zero, and central in
$\mathcal A$, as shown before Theorem~\ref{thm:lifts15}. The rank
is $\dim_R$ with $R=K^{\mathcal D}$; it is isomorphism invariant,
nonnegative and additive on short exact sequences by
Lemma~\ref{lem:adddim}. The pieces $M(P)$ have finite rank by
Theorem~\ref{thm:lifts15}, hence so do their finite sums and
subquotients, by additivity.

The filtrations $\mathcal A(P)$,
$M(P)$ are increasing, vanish at the empty polytope, satisfy
$K^{\mathcal U}\subseteq\mathcal A(0)$ and the two product
inclusions, and are translated by the central units
$u(v)=x(v)\in\mathcal A(v)$, which satisfy $u(v+w)=u(v)u(w)$;
all of this is recorded in the construction of $M$ before
Theorem~\ref{thm:lifts15}. Corollary~\ref{cor:polytopes15} gives
\eqref{eq:polyexact} for both filtrations and~\eqref{eq:polycount}
for every rational polytope, including slices and rational
translates. Theorem~\ref{thm:lifts15} gives the two lifting
properties, the first with $W_n=B/n$.

\proofstep{The first assertion}
Fix $L_1,\ldots,L_{d-1}$ and extra directions as in the
statement, and take $G_0$, $h$ from Lemma~\ref{lem:polylattice},
with $H$, $h$ and all $L_i$ among the generating polytopes so that
$e=H+h+\sum_iL_i$ lies in $G_0$ and is convex. The lemma gives the
condition on $h$ in Proposition~\ref{prop:stripdegree}. By
(P) and expansion,
$\lambda(H)=N_0([H]\prod_i[L_i])\ge N_0([H]^d)>0$, as noted before
Proposition~\ref{prop:stripdegree}.

By Lemma~\ref{lem:canonicaltests},
(T1)--(T4) hold at every stage at or after the stage $(G,h)$ of
Lemma~\ref{lem:polylattice}; these
are the graded actions and the no-common-zero condition required
before Theorem~\ref{thm:jointconstruction}. All hypotheses of
Theorem~\ref{thm:jointconstruction} are therefore met.

For each
finite set of polytopes in $G_0$ it provides one iterated cone $M'$
on each test along central sections of the $L_i$ with
$P\prec_{M'}T+e$ whenever $\lambda(P)\le\lambda(T)$, and
$\lambda(e)>0$ by~\eqref{eq:marginblocks}. By (T2) these cones are
tests, and by (T3) the cohomological set-up of
Proposition~\ref{prop:jointsections} holds for them. The last
assertion of Proposition~\ref{prop:jointsections} now
gives~\eqref{eq:stripdeg}, with a constant
\[
 C\ll\sum_{I}L\big(S^{f+\sum_{i\in I}L_i}E\big)
 +3\sum_{I}L\big(S^{\sum_{i\in I}L_i}E\big),
 \qquad I\subseteq\{1,\ldots,d-1\},\quad f=2e .
\]
The implied constant is absolute. For fixed $E$ and list this bound
is uniform in $a,b$ and the cone. Translates of tests are tests by (T1). This proves the first
assertion.

\proofstep{The second assertion}
This is the conclusion of
Proposition~\ref{prop:stripdegree}, whose hypotheses were just
verified for every list and every finite set of extra directions.
If $N_0(Z)=0$ the subtracted multiple of $[H]^d$ is zero. For
another test system only Lemma~\ref{lem:canonicaltests} is replaced
by the assumption (T1)--(T4).
\end{proof}

We now compare with the copy requirement stated
before~\eqref{eq:powertop}. There a realization $T$ is an
assignment of ideals $I_T(B)$ in the algebra of classes on the sum
of the index groups of the copies, with the restriction, union and
empty-set rules, and global vanishing means membership in
$I_T(\text{whole space})$. That notion is abstract. It agrees with
the canonical ideal of a filtered algebra exactly in the following
situation.

\begin{corollary}\label{cor:copytopnull}
Suppose the index space of each copy before~\eqref{eq:powertop} is a
finite-dimensional rational vector space $E_c$, rather than a real
one; equivalently, restrict to divisors drawn from finite-dimensional
rational subspaces. For each finite set $T$ of indices let the
realization $T$ be given by the tests of Subsection~\ref{sec:tests27} for a
filtered algebra $\mathcal A'_T$ over the sum $V'$ of the index
groups of the copies, so that
$I_T(\text{whole space})=I_{\rm all}(\mathcal A'_T)$. Suppose each
copy $c$ is realized by a model of Section~\ref{sec:lifts}, with algebra
$\mathcal A_c$ over $E_c$, satisfying the hypotheses of
Proposition~\ref{prop:topnull} with the numerical functional of
that copy, and that for every $T$ there is a unital rational
homomorphism $\psi_{c,T}:\mathcal A_c\to\mathcal A'_T$
satisfying~\eqref{eq:map29} for the summand inclusion
$f_c:E_c\to V'$, possibly with the rational character allowed in
Subsection~\ref{sec:map29}. Then for every $T$, every degree-$d$ expression
of numerical degree zero in any one copy vanishes globally in the
realization $T$. More generally the conclusion holds for abstract
realizations as soon as
\begin{equation}\label{eq:copycompat}
     f_{c*}I_{\rm all}(\mathcal A_c)\subseteq I_T(\text{whole space})
     \qquad\text{for every copy }c\text{ and every }T .
\end{equation}
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:topnull}, such an expression $Z$ lies in
$I_{\rm all}(\mathcal A_c)$. Its image in the algebra of the
realization is $f_{c*}Z$. For each $T$, Theorem~\ref{thm:map29}
applied to $\psi_{c,T}$ gives
$f_{c*}I_{\rm all}(\mathcal A_c)\subseteq I_{\rm all}(\mathcal A'_T)$,
which is~\eqref{eq:copycompat} in the first situation.
\end{proof}

Two different notions of copy occur. The copy assumptions of
Section~\ref{sec:lifts} concern the internal embeddings $\epsilon,\omega$
of one model; the copies before~\eqref{eq:powertop} are independent
systems of divisors placed in different summands of $V'$.
Lemma~\ref{lem:copies29} concerns only $\epsilon,\omega$: they
preserve the filtration, with point map the identity, so they place
two actions at the same divisors. Placing copies at different
summands of $V'$ needs maps with the corresponding action on units,
as noted after Lemma~\ref{lem:copies29}. For polytope systems and their
products such maps are constructed in Theorem~\ref{thm:filteredgl}.

Condition~\eqref{eq:copycompat} can be obtained, for example, via
such maps $\psi_{c,T}$, but it is not equivalent to their existence.

Condition~\eqref{eq:copycompat} closes only the clause of the copy
requirement that degree-$d$ expressions of numerical degree zero in
one copy vanish globally. The following four items are not given by
Corollary~\ref{cor:copytopnull}. Section~\ref{sec:gluegl} proves items
(2)--(4) for realizations built on the powers of a polytope system
(Proposition~\ref{prop:mixedgl}, Corollary~\ref{cor:copycompatgl},
Theorem~\ref{thm:copiesgl}); item (1) remains assumed:
\begin{enumerate}
\item the existence of finite sets and models satisfying
\eqref{eq:stable15}, \eqref{eq:narrow15}, \eqref{eq:polyup15}
and~\eqref{eq:polylow15} for the numerical functional of a given
copy, described after Corollary~\ref{cor:polytopes15} as a separate
problem;
\item the mixed case of the positivity (P);
\item condition~\eqref{eq:copycompat} itself, for example via maps
$\psi_{c,T}$;
\item the other clauses of the copy requirement:
\eqref{eq:powertop}, \eqref{eq:rawline} in the restricted form,
\eqref{eq:tropical}, and the pull-back of the initial function
expressions inducing algebra homomorphisms to the quotient by
global vanishing.
\end{enumerate}

Concerning (P), the case
$L_1=\cdots=L_{d-1}=L$ with $D=P-Q$, $Q\subseteq P$ polytopes and
$L$ a polytope, follows from the model: $M(L+tQ)\subseteq M(L+tP)$
for rational $t>0$, so $v(L+tQ)\le v(L+tP)$ by additivity of rank
and~\eqref{eq:polycount}; both sides are polynomials in $t$ equal at
$t=0$, and comparing the coefficients of $t$ gives
$N_0(([P]-[Q])[L]^{d-1})\ge0$. The mixed case with distinct $L_i$
is not obtained this way. It follows from the same monotonicity by the localization argument of Proposition~\ref{prop:mixedgl}, under the counting hypotheses of Corollary~\ref{cor:polytopes15}.

\subsection{Numerical evaluation after adjoining Laurent variables}
\label{sec:block30}

\sectionopening{In this subsection, we construct the auxiliary
coordinates of Proposition~\ref{prop:box}, including the incidence
relation and the functional descending through the global ideal
(Theorem~\ref{thm:blocks30} and Proposition~\ref{prop:finite30}). We
allow several initial copies as long as the underlying functional on
the initial point space has already been realized by section lengths.
These realizations are used in Section~\ref{sec:gluegl}.}

No auxiliary coordinate is needed for the
following converse to Theorem~\ref{thm:detect29}.

\subsubsection{A functional from the lengths alone}

Write $\mathcal C(V)$ for the algebra of classes
of divisors over a point group $V$, modulo the
linear and empty-intersection relations of
Subsection~\ref{sec:nullity}. For any fixed group of
finitely many directions, exponentials of linear
combinations of their classes are polynomials.

\begin{lemma}\label{lem:shift30}
Let $\mathcal A$ be as in Subsection~\ref{sec:tests27},
allowing integral coordinates as in
Subsection~\ref{sec:map29}. Suppose $W$ is filtered with
the action, translations and finite lengths of
Theorem~\ref{thm:detect29}, but with no given
numerical functional. It suffices that
$P\mapsto W(\Delta_W+P)$ satisfy
\eqref{eq:polyexact} for some fixed polytope
$\Delta_W$. There is a unique real linear
functional $\nu$ on $\mathcal C(V)$ with
\[
             \nu(e^{[\Delta_W]+[P]})
                     =\ell W(\Delta_W+P)
                         \quad\text{for every polytope }P.
\]
It vanishes on $I_{\rm all}(\mathcal A)$.
\end{lemma}

\begin{proof}
At each stage $X=(G,h)$ take the test of the
shifted module $W(\Delta_W+\cdot)$ as constructed
in the proof of Theorem~\ref{thm:detect29}.
No rank formula is needed for its construction
or finiteness. Its polynomial $P_X$ satisfies
\[
            P_X(P)=\ell W(\Delta_W+P)
                      \quad(P\in G\text{ polytopal}).
\]
For any larger stage $Y$ and any $g\in G$ we
have $P_X(g+nh)=P_Y(g+nh)$ for large positive
integers $n$ since the argument is polytopal.
Interpolate in $n$ and on $G$ to get
$P_X=P_Y|_{G\otimes\R}$.

Thus on any finite
expression $z$ we may put
\[
                    \nu_1(z)=(z(\partial)P_X)(0)
\]
at any stage containing its divisors. Common upper
bounds prove independence.

This definition
respects addition of divisors and kills the
linear and empty-intersection relations with
any cofactor, since they are in $I_{\rm all}$
by Proposition~\ref{prop:testideals} and we
may use a stage beyond their thresholds.
The same reasoning gives $\nu_1(I_{\rm all})=0$.
For a polytope $P$ this gives
$\nu_1(e^{[P]})=P_X(P)$ by Taylor's formula.
Indeed one may take the truncation past the
degree of $P_X$ on this line as well as past
a vanishing power in the algebra. Now set
$\nu(z)=\nu_1(e^{-[\Delta_W]}z)$.

Finally $e^{[P]}$ for polytopes $P$ span the
algebra. Use the interpolation in the proof
of Proposition~\ref{prop:box} and express a
general divisor as a difference of polytopes.
Multiplication by $e^{[\Delta_W]}$ is invertible,
so the stated values determine $\nu$.
\end{proof}

\subsubsection{The free and constrained Laurent modules}

Let $E$ be a nonzero rational vector space. Take
$\mathcal A$ on $E$ satisfying the assumptions
of Subsection~\ref{sec:tests27}, and $W$ as in
Lemma~\ref{lem:shift30} for $\Delta_W=0$.
Write $\mu$ for its numerical functional. In
particular $\mu$ can be given by \eqref{eq:polycount}.

Put $V=E\oplus\mathbb Z^r$, let $\iota$ be
the inclusion of $E$, and use $r$ independent
Laurent variables with disjoint relation blocks
as in Subsection~\ref{sec:laurent}. Some coordinates may
be outside the blocks. For $J$ a set of blocks
put
\[
 \mathcal A_J(\Lambda)=\mathcal T_{\mathcal A,J}(\Lambda),
 \quad W_J(\Lambda)=\mathcal T_{W,J}(\Lambda),
 \quad S_J=\sum_{j\in J}\Sigma_j .
\]
Thus, with $\Lambda_m=\{v:(v,m)\in\Lambda\}$,
\[
 \mathcal A_\varnothing(\Lambda)=\bigoplus_{m\in\mathbb Z^r}\mathcal A(\Lambda_m)\,t^m,
 \qquad
 W_\varnothing(\Lambda)=\bigoplus_{m\in\mathbb Z^r}W(\Lambda_m)\,t^m .
\]
The slices $\Lambda_m$ are rational polytopes when nonempty. For $J$
general take their images modulo the relations
$R_j=\sum_{\nu\ne *_j,\ \nu\in j}t_\nu-t_{*_j}$
for $j\in J$. We use the same symbols without a
polytope argument for the ambient algebra and
module, respectively.

\begin{theorem}\label{thm:blocks30}
These filtrations have the multiplication and
translation rules over $V$, and satisfy
\eqref{eq:polyexact} after addition of
$\iota_*\Delta+S_J$ for $\mathcal A_J$ and
$S_J$ for $W_J$. Here $\Delta$ is the shift
for $\mathcal A$. There is a linear functional
$\tau$ on $\mathcal C(V)$ satisfying
\begin{equation}\label{eq:slice30}
  \tau(e^{[\Lambda]})=
       \sum_{m:\Lambda_m\ne\varnothing}\mu(e^{[\Lambda_m]})
\end{equation}
for every polytope $\Lambda$ in $V$. The
functional of Lemma~\ref{lem:shift30} for
$W_J$ is
\begin{equation}\label{eq:quot30}
      \chi_J(z)=\tau\left(z\prod_{j\in J}
                             (1-e^{-[\Sigma_j]})\right).
\end{equation}
In particular $\chi_J$ vanishes on
$I_{\rm all}(\mathcal A_J)$. For both global
and supported relations, writing $I$ for the
corresponding ideal, we have
\begin{align}
 (\iota_*)^{-1} I_{\rm all}(\mathcal A_J)
      &= I_{\rm all}(\mathcal A), \nonumber\\
 (\iota_*)^{-1} I_{\iota_*D}(\mathcal A_J)
      &= I_D(\mathcal A) \qquad(D\ge0). \label{eq:reflect30}
\end{align}
\end{theorem}

\begin{proof}
\proofstep{Multiplication and translation}
The multiplication inclusions follow in the free
case from $\Lambda_m+\Lambda'_{m'}\subseteq
(\Lambda+\Lambda')_{m+m'}$ and hence hold for
the images. The point $(v,m)$ acts by the
central unit $u(v)t^m$. These are still units
in the quotient. Explicitly, eliminating the
distinguished variables of the imposed blocks
gives Laurent polynomials in the remaining
variables with their corresponding block sums
inverted, by the inverse substitution of each
$t_{*_j}$. All relations involve only central
polynomials with rational coefficients. Equivalently
the new algebra and module are the original
ones tensored over $\Q$ with this commutative
ring. They can also be embedded by extending
the latter to its field of fractions, as is
seen by taking rational bases. The section
images remain the same subspaces in that
description.

\proofstep{Exactness}
For the module apply Lemma~\ref{lem:strictdivision}
to $W$. Its proof uses only translations, the
exactness on convex unions and disjointness of
the relation blocks, so it applies over $\Q$
with unused variables. For the algebra apply
it to the filtration $\mathcal A(\Delta+\cdot)$.
The resulting images at $\Lambda$ are
$\mathcal A_J(\iota_*\Delta+\Lambda)$ since
$(\iota_*\Delta+\Lambda)_m=\Delta+\Lambda_m$
for all $m$, including the empty slices. This proves both exactness assertions.
Lengths are defined and finite since each
filtered image is a quotient of a finite sum
of original pieces, with the same property for
all required subquotients of sums.

\proofstep{The functionals}
For $J=\varnothing$ apply Lemma~\ref{lem:shift30}
to the module with shift zero. Additivity on
the finite direct sum gives \eqref{eq:slice30}.
Now take $j\in J$, write $J'=J\setminus\{j\}$
and take $\Lambda=S_J+P$. By strict division
there is a short exact sequence
\[
 0\longrightarrow W_{J'}(\Lambda-\Sigma_j)
 \xrightarrow{R_j} W_{J'}(\Lambda)
 \longrightarrow W_J(\Lambda)\longrightarrow0 .
\]
Here $\Lambda-\Sigma_j$ has summand $S_{J'}$.
Injectivity holds on the unrestricted quotient,
and the kernel of passage to the new image on
this piece consists exactly of multiples with
that smaller bound. Both arguments on the left
therefore have the required summand for the
induction hypothesis. Subtracting their lengths
gives \eqref{eq:quot30} on $e^{[\Lambda]}$.
The uniqueness in Lemma~\ref{lem:shift30}
gives the formula on the whole algebra as
well as the asserted annihilation.

\proofstep{The ideals}
The inclusion of constants gives
\eqref{eq:map29} for $\iota$. Conversely choose $t_\nu\in\Q_{>0}$ arbitrarily
for the ordinary and unused variables, and set
\[
 t_{*_j}=\sum_{\nu\in j,\ \nu\ne *_j}t_\nu>0 \qquad(j\in J).
\]
All values are nonzero rational numbers, so evaluation
defines an algebra retraction on the Laurent
quotient. Even when working inside the field
of fractions we only need it on the union of
the pieces just described. It is filtered for
the projection $\pi:V\to E$, since each
$\Lambda_m$ is contained in $\pi_*\Lambda$.
It sends $u(v)t^m$ to a nonzero rational
multiple of $u(v)$. Apply Theorem~\ref{thm:map29}
in both directions, in the scalar variant
for $\pi$, and use $\pi_*\iota_*=\mathrm{Id}$.
This proves \eqref{eq:reflect30}.
\end{proof}

\begin{corollary}\label{cor:c12-compat}
In the situation of Theorem~\ref{thm:blocks30},
$\chi_J(\iota_*z)=\mu(z)$ for every $z\in\mathcal C(E)$.
\end{corollary}

\begin{proof}
Take any
polytope $P$ of $E$ and positive integer $n$.
After eliminating each distinguished variable,
let $U_j$ be the ordinary indices of block $j$ and
$U=\bigcup_{j\in J}U_j$. Then
\[
 W_J(\iota_*P+nS_J)=
 \bigoplus_{\substack{\alpha\in\mathbb Z_{\ge0}^{U}\\
 \sum_{\nu\in U_j}\alpha_\nu=n\ (j\in J)}}W(P)t^\alpha .
\]
Indeed the substituted polynomials
are homogeneous of these degrees, every such
monomial already occurs, and localization at
the nonzero block sums and variables preserves
their independence. With $q_j=\#U_j$, this gives
\[
  \chi_J(e^{[\iota_*P]+n[S_J]})
        =\mu(e^{[P]})\prod_{j\in J}
                          \binom{n+q_j-1}{q_j-1}.
\]
Here
$\#\{\alpha\in\mathbb Z_{\ge0}^{U_j}:\sum_{\nu\in U_j}\alpha_\nu=n\}
=\binom{n+q_j-1}{q_j-1}$. The
identity is polynomial in $n$, so taking $n=0$
and using the spanning assertion gives the claim.
\end{proof}

\subsubsection{Realizations for the moving argument}

Take the initial point group $E$ and all the
formal pairs $y_j,g_j$ introduced before
\eqref{eq:tropical}. The resulting point group
is
\[
     V_\infty=E\oplus\bigoplus_j
                         (\mathbb Z y_j\oplus\mathbb Z g_j).
\]

For a finite set $T$ of indices, take one unused
coordinate $d_0$ and one block of three coordinates
$a_j,b_j,c_j$ for every $j\in T$, with $c_j$
distinguished. Thus $r=1+3|T|$, and the relations
in Laurent variables are
$t_{a_j}+t_{b_j}=t_{c_j}$. Define the point map
$\beta_T:V_\infty\to V$ to be inclusion on $E$,
zero on pairs outside $T$ and
\[
           y_j\longmapsto b_j-a_j,\qquad
           g_j\longmapsto c_j-a_j\quad(j\in T).
\]
Write $\beta$ for its action on expressions and
$B^T$ for the inverse image of a set $B$ of
evaluations under $\xi\mapsto\xi\circ\beta_T$.
With the block algebra $\mathcal A_T$ and
numerical functional $\chi_J$ of
Theorem~\ref{thm:blocks30} at $J=T$ put
\[
 \begin{aligned}
   I_T(B)&=\{z:\beta z\in I_{\mathcal A_T}(B^T)\},&
      L_T&=F(d_0)\prod_{j\in T}F(a_j),\\
   \chi_*(v)&=\chi_J(v),&
   \chi_T(z)&=\chi_*(L_T\,\beta z),\qquad
        \mathcal K_T=\ker\chi_T .
 \end{aligned}
\]
Here $I_{\mathcal A_T}$ is the support ideal
of Subsection~\ref{sec:tests27}, extended to sets as
in Subsection~\ref{sec:nullity}.

\begin{proposition}\label{prop:finite30}
This choice satisfies the support, incidence
and subspace conditions preceding
Proposition~\ref{prop:movingfamily}. For every
$z\in\mathcal C(E)$ it satisfies
\begin{equation}\label{eq:top30}
          \chi_T\left(z\prod_{j\in T}F(y_j)\right)=\mu(z).
\end{equation}
If the initial space has point maps $f_i:E_i\to E$
from copies of one space and
\begin{equation}\label{eq:product30}
  \mu\left(\exp\big(\textstyle\sum_i [(f_i)_*P_i]\big)\right)
                  =\prod_i N_0(e^{[P_i]})
\end{equation}
for all polytopes $P_i$, then
\eqref{eq:boxtop} and \eqref{eq:powertop} follow.
If the $f_i$ are accompanied by filtered algebra
maps as in \eqref{eq:map29}, all global relations of
the source test algebras persist in each realization.
\end{proposition}

\begin{proof}
\proofstep{Support and incidence}
Inverse images respect the set operations and
send basic sets to basic sets. Thus
Proposition~\ref{prop:testideals} gives the
ideal rules and \eqref{eq:localmult} by substituting
$\beta$ in a relation. In particular a class
vanishing globally belongs to $\mathcal K_T$
by \eqref{eq:quot30} and the ideal property.
For $j\notin T$ the two functions are zero
after substitution.

For $j\in T$, writing
$Q=\max(a_j,b_j,c_j)$, the three units
$t_{a_j},t_{b_j},t_{c_j}$ in degree $Q$ satisfy
the displayed relation in the graded algebra.
These are the maps $x_{Q-u}$ for $u=a_j,b_j,c_j$
under the degree translations. The incidence
argument of Subsection~\ref{sec:nullity} now applies to
the three strict maxima. Subtracting $a_j$
gives \eqref{eq:tropical}. In particular, for
each $j$ the single exceptional set where the
maximum of $0,y_j,g_j$ is unique is negligible
in every realization.

\proofstep{The block identity}
In $\mathcal C(V)$, for one such block we have
\[
     F(a_j)F(b_j-a_j)(1-e^{-[\Sigma_j]})
                     =F(a_j)F(b_j)F(c_j).
\]
This is the identity of Proposition~\ref{prop:box}
before any additional quotient. For clarity, split
$(b_j-a_j)^+-b_j^+$ into its positive and negative
parts. The positive part vanishes where $a_j>0$
and the negative part where $-a_j>0$, so both
are killed by $F(a_j)=F(-a_j)$. The analogous
replacement of $\Sigma_j$ by $c_j^+$ after
multiplication by $F(a_j)F(b_j)$ follows by
first replacing $a_j$ by zero inside the maximum
and then $b_j$ by zero, splitting each difference
in the same way. The exponential reduces by
$F(c_j)^2=0$.

\proofstep{The value \eqref{eq:top30}}
Using \eqref{eq:quot30}, the expression on the
left of \eqref{eq:top30} thus equals
$\tau(\iota_*z\prod_{u\in U}F(u))$ with
$U=\{d_0\}\cup\bigcup_{j\in T}\{a_j,b_j,c_j\}$.
For a polytope $P$ of $E$ and $n_u\in\{0,1\}$
the slices in \eqref{eq:slice30} of
$\Lambda=\iota_*P+\sum_{u\in U}n_u[0,u]$ are
\[
 \Lambda_m=
 \begin{cases}
 P,& 0\le m_u\le n_u\ \text{for all }u\in U,\\
 \varnothing,&\text{otherwise}.
 \end{cases}
\]
Thus
\[
 \tau\Big(\exp\big([\iota_*P]+\sum_{u\in U}n_u F(u)\big)\Big)
   =\mu(e^{[P]})\prod_u(n_u+1).
\]
Take the difference in each $n_u$ from zero to one. It inserts
$F(u)$ in the argument of $\tau$ and replaces
$n_u+1$ by one in the product. This proves
\eqref{eq:top30} on exponentials, hence on
every $z$ by spanning. The argument includes
$T=\varnothing$.

\proofstep{Products}
Under \eqref{eq:product30}, multilinearity and
the same spanning assertion give
$\mu(\prod_i(f_i)_*z_i)=\prod_iN_0(z_i)$.
Apply \eqref{eq:top30} to obtain the two product
claims. Finally apply Theorem~\ref{thm:map29}
to each filtered map followed by the inclusion
in the Laurent extension.
\end{proof}

There is a useful distinction between the two
numerical functionals just used. To prove
\eqref{eq:rawline} in this realization one must
obtain vanishing for $\chi_*$ with factors
\[
        \Theta_*=L_T\,\beta\Theta,\qquad
        A_*=\Theta_* F(\beta_T l),\qquad
        B_*=\Theta_*[\beta D]\,\beta q.
\]
Indeed the premises of \eqref{eq:rawline} imply
$A_*\,\beta\phi\in I_{\rm all}(\mathcal A_T)$ and
$\Theta_*\,\beta q\in I_{\beta(D\wedge D')}(\mathcal A_T)$
directly by the definition of $I_T$.
In this notation $\beta_T l$ is the image of
the point defining the linear function $l$.
The second premise gives the length construction
of Theorem~\ref{thm:support27}. Numerical descent
for $\chi_*$ holds by Theorem~\ref{thm:blocks30}.

Thus Corollary~\ref{cor:corner29} for this
functional, if the indicated filtered module
can be constructed, gives the value
$a\chi_*(B_*\,\beta\phi)=a\chi_T(\Theta[D]q\phi)$.
Corollary~\ref{cor:aux33} constructs that module
in the presence of two commuting actions. The
comparison diagrams require additional bounds. Also,
\eqref{eq:product30} is a condition on the
initial model before the Laurent variables
are adjoined.

\paperpart{The copy hypotheses and the sign inequality}\label{part:sign}

\section{The copy hypotheses from a polytope system}\label{sec:gluegl}

\sectionopening{In this section, we derive the copy hypotheses stated
before~\eqref{eq:powertop} from one polytope system for all $k\ge1$
and finite $T$. We use them in Proposition~\ref{prop:powercriterion}
to deduce the sign inequality~\eqref{eq:signedgl}. In
Subsection~\ref{sec:c12-hyp} we list the hypotheses (C1)--(C6). In
Subsections~\ref{sec:c12-sections} and~\ref{sec:c12-copymaps} we
construct filtered maps from a polytope system into its powers
(Theorem~\ref{thm:filteredgl}, Corollary~\ref{cor:powermapsgl}), and in
Subsection~\ref{sec:c12-copies} we prove (C1)--(C6)
(Theorem~\ref{thm:copiesgl}). Subsection~\ref{sec:c12-local} passes to
real index spaces (Corollary~\ref{cor:localgl}), and
Subsection~\ref{sec:c12-positivity} derives the positivity~(P) from the
counting hypotheses (Proposition~\ref{prop:mixedgl}).
Subsection~\ref{sec:c12-initial} treats the remaining assumptions on the
initial data, Subsection~\ref{sec:c12-sign} proves the sign inequality
(Theorem~\ref{thm:signedgl}), Subsection~\ref{sec:c12-steady} discusses
the bound~\eqref{eq:steady}, and Subsection~\ref{sec:c12-assumed}
lists what remains assumed.}

We need the system in the
situation of Corollary~\ref{cor:realnd}, together with the counting
hypotheses of Corollary~\ref{cor:polytopes15}. The positivity~(P) of
Proposition~\ref{prop:topnull} is not assumed: it follows from the
counting hypotheses (Proposition~\ref{prop:mixedgl}). The realizations
are those of Proposition~\ref{prop:finite30}, built on the iterated
powers of Section~\ref{sec:productpv}.

The new ingredient is the comparison \eqref{eq:copycompat}. As noted
after Corollary~\ref{cor:copytopnull}, placing copies in different
summands needs maps with the corresponding action on units. We supply
them in Theorem~\ref{thm:filteredgl}. The maps are not the
embeddings $\iota,\iota'$ of the product ambient themselves but their
composites with the copies, $\epsilon\iota$ and $\omega\iota'$. They are
filtered because the algebra filtration of Section~\ref{sec:lifts} can be
tested on single elements against the polytope sets
(Lemma~\ref{lem:sectiongl}), and this test is compatible with the
middle interchange (A4) (Lemma~\ref{lem:pushgl}).

\subsection{The copy hypotheses}\label{sec:c12-hyp}

\sectionopening{In this subsection, we state the copy hypotheses
(C1)--(C6) (Hypothesis~\ref{hyp:c12-copy}), which are proved in
Theorem~\ref{thm:copiesgl} and Corollary~\ref{cor:localgl}, and we
describe the model they define.}

Fix the index space $E$ of the initial data and its numerical
functional $N_0$ of top degree $d$. For a number $k\ge1$ of copies,
the copy hypotheses before~\eqref{eq:powertop} concern the point group
\[
  V^{(k)}_\infty=E^{\oplus k}\oplus\bigoplus_j(\mathbb Zy_j\oplus\mathbb Zg_j),
\]
which carries the auxiliary pairs of the paragraph
before~\eqref{eq:tropical}. Write $f_c:E\to E^{\oplus k}\subseteq
V^{(k)}_\infty$ for the inclusion of the $c$-th summand and $f_{c*}$
for the induced map on divisors and classes, as in Subsection~\ref{sec:map29}.
We separate the hypotheses as follows.

\begin{hypothesis}[Copy hypotheses]\label{hyp:c12-copy}
For every $k\ge1$ and every finite set $T$ of indices we require:
\begin{enumerate}
\item[(C1)] ideals $I_T(B)$ in the algebra of classes on
$V^{(k)}_\infty$, indexed by sets $B$ of evaluations, with the
restriction, union and empty-set rules and with~\eqref{eq:localmult}
for basic $B$, and a real subspace
$\mathcal K_T\supseteq I_T(\text{whole space})$;
\item[(C2)] the incidence~\eqref{eq:tropical} for every $j\in T$,
with one exceptional set for each $j$, negligible for every $I_T$, and
the vanishing of $y_j,g_j$ in the realization $T$ for $j\notin T$;
\item[(C3)] the supported implication~\eqref{eq:rawline}, at least in
the restricted form of Proposition~\ref{prop:onecase};
\item[(C4)] for each copy $c$, pull-back of the initial function
expressions by $f_c$, preserving inequalities between functions and
inducing an algebra homomorphism from the initial algebra to the
quotient by $I_T(\text{whole space})$ that respects all class relations
of the initial algebra;
\item[(C5)] every degree-$d$ expression of numerical degree zero in one
copy vanishes globally in the realization $T$;
\item[(C6)] the detection~\eqref{eq:powertop}.
\end{enumerate}
\end{hypothesis}

The remaining assumptions before Proposition~\ref{prop:powercriterion}
concern the initial data alone: the description of the cone, the
positivity of $N_0$ on a nonnegative divisor times $d-1$ convex
divisors, which is~(P), and the bound~\eqref{eq:steady}. They do not
involve the realizations. Condition~(P) is derived below
(Proposition~\ref{prop:mixedgl}); \eqref{eq:steady} is derived only for
rational $t$ (Proposition~\ref{prop:c12-rational}).

For fixed $k$ and $T$ with $|T|=r$, conditions (C1)--(C6) describe one
model on $V^{(k)}_\infty$ restricted to $E^{\oplus k}$ and to $r$
auxiliary pairs. The hypotheses specify support ideals, a real subspace
$\mathcal K_T$, $k$ additive maps from $E$ and $r$ pairs for which
the maximum of $0,y_j,g_j$ is attained at least twice off a
negligible set. Condition (C3) allows the restricted implication.

In the realization of Theorem~\ref{thm:copiesgl}, $\mathcal K_T$
is the kernel of $\chi_T$. Part~(2) gives the supported implication
for all parameter products. Part~(4) sends classes of numerical
degree zero in top degree in each copy to the global ideal.
Part~(5) gives $\chi_T(\prod_c(z)_c\prod_{j\in T}F(y_j))=N_0(z)^k$
for every top-degree class $z$, which implies (C6) for positive
products of the classes $F(u)$.

\subsection{Testing the algebra filtration on sections}\label{sec:c12-sections}

\sectionopening{In this subsection, we show that membership in the
algebra filtration of Section~\ref{sec:lifts} can be tested on single
representatives against the polytope sets (Lemma~\ref{lem:sectiongl}).
This test is used in Subsection~\ref{sec:c12-copymaps}.}

Let $\Sigma$ be an admissible polytope system, in the notation of
Section~\ref{sec:lifts}. For $b\in F$, a rational polytope $P\subset E_\R$
and rational $t>0$, put
\begin{equation}\label{eq:sigmagl}
 \sigma_{P,t}(b)=\lim_{l\to\mathcal U}
  E_{\kappa_l}\big(\epsilon(b)\,\omega(\mathcal S_l(tB)):
                   \omega(\mathcal S_l(P+4tB))\big),
\end{equation}
where $\epsilon(b)\,\omega(S)=\{\epsilon(b)\omega(s):s\in S\}$.
Thus $\sigma_{P,t}(b)\in[0,1]$. It is
the excess in~\eqref{eq:narrow15} with $B_i$ replaced by $\{b\}$ and the
target enlarged by $P$.

\begin{lemma}\label{lem:sectiongl}
Let $\Sigma$ be an admissible polytope system, $P$ a nonempty rational
polytope and $a=[a_m]\in\mathcal A=F^{\mathcal U}$. Then $a\in\mathcal A(P)$ if and
only if
\begin{equation}\label{eq:sectiongl}
   \lim_{m\to\mathcal U}\sigma_{P,t}(a_m)=0
   \qquad\text{for every rational }t>0 .
\end{equation}
In particular \eqref{eq:sectiongl} does not depend on the representative.
\end{lemma}

For $P=\varnothing$ the piece $\mathcal A(\varnothing)$ is zero, and
the filtered statements below are trivial; we assume $P\ne\varnothing$
throughout, as Lemma~\ref{lem:padpv} requires.

\begin{proof}
\proofstep{Sufficiency} Fix $t$ and $l$, and write
$X_l=\epsilon(b)\omega(\mathcal S_l(tB))$ and
$T_l=\omega(\mathcal S_l(P+4tB))$. Every $z\in V_l(tB)$ is a right
$K$-combination of elements $\epsilon\omega(s)$,
$s\in\mathcal S_l(tB)$. Then $\epsilon^2(b)z$ is the same combination
of the elements $\epsilon(\epsilon(b)\omega(s))$, so it lies in
$\langle\epsilon X_l\rangle$. Also
$\langle\epsilon T_l\rangle=V_l(P+4tB)$. By~\eqref{eq:dist15} with
$n=\kappa_l$,
\[
 \inf_{w\in V_l(P+4tB)}\nu_{\kappa_l}(\epsilon^2(b)z-w)
                    \le E_{\kappa_l}(X_l:T_l).
\]
Taking the supremum over $z$ and the limit in $l$ gives
$\Delta_{P,t}(b)\le\sigma_{P,t}(b)$, with $\Delta_{P,t}$ as before
Lemma~\ref{lem:testsec15}. If~\eqref{eq:sectiongl} holds, then
$\lim_m\Delta_{P,t}(a_m)=0$ for every $t$, and
Lemma~\ref{lem:testsec15} gives $a\in\mathcal A(P)$.

\proofstep{Necessity} Let $a\in\mathcal A(P)$ and fix $t$. Since
$V(tB)\subseteq M(tB)$ and $M(P+tB)\subseteq V(P+2tB)\subseteq
V(P+4tB)$, the definition of $\mathcal A(P)$ gives
\begin{equation}\label{eq:aVgl}
                     aV(tB)\subseteq V(P+4tB).
\end{equation}
Apply Lemma~\ref{lem:compdim} to $S_i=\omega(\mathcal S_i(tB))$. This
is allowed, since $D(S:\varnothing)=v_t<\infty$
by~\eqref{eq:stable15}. We obtain generators $\xi_1,\ldots,\xi_h$ of
$V(tB)$, with representatives $z_{\alpha,i}\in V_i(tB)$ independent of
$m$, and elements $y_i$ with $\rho(y_i)\to0$ such that, writing
$n=\kappa_i$, for almost all $i$
\begin{equation}\label{eq:fingengl}
 \langle C_n\epsilon S_i\rangle\subseteq
       \sum_\alpha C_nz_{\alpha,i}K+C_n\epsilon(y_i)F .
\end{equation}

\proofstep{A bound for $\sigma_{P,t}$}
We claim that for $b\in F$ and almost all $l$, with $n=\kappa_l$,
\begin{equation}\label{eq:sigmaboundgl}
 E_n(X_l:T_l)\le\rho(y_l)+\sum_\alpha\inf_{w\in V_l(P+4tB)}
       \nu_n\big(\epsilon^2(b)z_{\alpha,l}-w\big).
\end{equation}
By~\eqref{eq:uncompress15} with $L=n$, the left side is at most
$nE_n(C_n\epsilon X_l:C_n\epsilon T_l)$. Since $C_n=\omega(p_n)$
commutes with $\epsilon(F)$ by~\eqref{eq:copies15}, we have
$\langle C_n\epsilon X_l\rangle=\epsilon^2(b)\langle C_n\epsilon S_l\rangle$.
By~\eqref{eq:fingengl} this lies in
\[
 \sum_\alpha C_nx_\alpha K+Y_lF,\qquad
 x_\alpha=\epsilon^2(b)z_{\alpha,l},\quad
 Y_l=\epsilon^2(b)C_n\epsilon(y_l).
\]
Here $\rho(Y_l)\le\rho(C_n\epsilon(y_l))=\rho(y_l)/n$
by~\eqref{eq:copies15}.

Let $w_\alpha\in\langle\epsilon T_l\rangle$ and
$y_\alpha\in F$ be arbitrary, and choose $y$ with
$yF=Y_lF+\sum_\alpha y_\alpha F$. Then
$\rho(y)\le\rho(y_l)/n+\sum_\alpha\rho(y_\alpha)$. Moreover
$C_nw_\alpha\in\langle C_n\epsilon T_l\rangle$, and
$C_nx_\alpha K\subseteq C_n(x_\alpha-w_\alpha)K+C_nw_\alpha K$. By
monotonicity and additivity of $d_K$ (Lemma~\ref{lem:adddim}),
\[
 d_K\big(\langle C_n\epsilon X_l\rangle:\langle C_n\epsilon T_l\rangle+yF\big)
 \le\sum_\alpha d_K\big(C_n(x_\alpha-w_\alpha)K:y_\alpha F\big).
\]
Hence
\[
 nE_n(C_n\epsilon X_l:C_n\epsilon T_l)\le\rho(y_l)
 +\sum_\alpha\Big(n\rho(y_\alpha)
     +d_K\big(C_n(x_\alpha-w_\alpha)K:y_\alpha F\big)\Big).
\]
The infimum over $y_\alpha$ of the $\alpha$-th term is
$\nu_n(x_\alpha-w_\alpha)$, by the definition of $\nu_n$. Taking the
infimum over $w_\alpha$ proves~\eqref{eq:sigmaboundgl}.

\proofstep{Conclusion}
Take $b=a_m$ in~\eqref{eq:sigmaboundgl} and let $l\to\mathcal U$:
\[
 \sigma_{P,t}(a_m)\le\sum_\alpha\lim_{l\to\mathcal U}
   \inf_{w\in V_l(P+4tB)}\nu_{\kappa_l}\big(\epsilon^2(a_m)z_{\alpha,l}-w\big).
\]
The class $a\xi_\alpha$ is represented by
$\epsilon^2(a_m)z_{\alpha,l}$ at $(m,l)$. By~\eqref{eq:aVgl} it is
also represented by some $w_{\alpha,m,l}\in V_l(P+4tB)$. Since
$\mathcal D$ takes the limit along $l$ first and then along $m$, we get
$\lim_m\lim_l\nu_{\kappa_l}(\epsilon^2(a_m)z_{\alpha,l}-w_{\alpha,m,l})=0$.
Hence
\[
 0\le\lim_m\sigma_{P,t}(a_m)
 \le\sum_\alpha\lim_m\lim_l\nu_{\kappa_l}
   (\epsilon^2(a_m)z_{\alpha,l}-w_{\alpha,m,l})=0 .
\]
\end{proof}

\subsection{Copy maps into a product}\label{sec:c12-copymaps}

\sectionopening{In this subsection, we construct filtered maps
$\psi_1,\psi_2$ from two polytope systems into their product
(Theorem~\ref{thm:filteredgl}), using Lemma~\ref{lem:sectiongl} and the
estimate of Lemma~\ref{lem:pushgl}, and iterate them to maps into the
powers (Corollary~\ref{cor:powermapsgl}). This gives
condition~\eqref{eq:copycompat} (Corollary~\ref{cor:copycompatgl}).}

Let $\Sigma,\Sigma'$ be admissible polytope systems with a product ambient
$(\widetilde K\subseteq\widetilde F,\iota,\iota')$
(Definition~\ref{hyp:ambientpv}), and let $\Sigma\times\Sigma'$ be the
product system of Section~\ref{sec:productpv}. It is admissible by
Theorem~\ref{thm:productadmpv}. Write $\sigma,\sigma',\sigma^\times$
for the quantities~\eqref{eq:sigmagl} of the three systems.

\begin{lemma}\label{lem:pushgl}
Let $b\in F$, $b'\in F'$, nonempty rational polytopes $P\subset E_\R$,
$P'\subset E'_\R$, rational $t>0$ and $\Lambda\ge1$. Then
\begin{align}
 \sigma^\times_{P\times\{0\},t}\big(\epsilon\iota(b)\big)
   &\le\Lambda\,\sigma_{P,t}(b)+\min(1,v'_t/\Lambda),\label{eq:push1gl}\\
 \sigma^\times_{\{0\}\times P',t}\big(\omega\iota'(b')\big)
   &\le\Lambda\,\sigma'_{P',t}(b')+\min(1,v_t/\Lambda).\label{eq:push2gl}
\end{align}
\end{lemma}

\begin{proof}
We prove~\eqref{eq:push1gl}. Fix $l$ and write $\kappa=\kappa_l$,
$\kappa'=\kappa'_l$, $S=\mathcal S_l(tB)$, $S'=\mathcal S'_l(tB')$,
$T=\mathcal S_l(P+4tB)$, $T'=\mathcal S'_l(4tB')$. Since
$tB^\times=tB\times tB'$ and $P\times\{0\}+4tB^\times=(P+4tB)\times4tB'$,
Lemma~\ref{lem:padpv} gives
\[
 \mathcal S^\times_l(tB^\times)=\epsilon(\iota S)\,\omega(\iota'S'),\qquad
 \mathcal S^\times_l\big(P\times\{0\}+4tB^\times\big)
         =\epsilon(\iota T)\,\omega(\iota'T').
\]
So the excess in $\sigma^\times_{P\times\{0\},t}(\epsilon\iota(b))$ at
the index $l$ is that of the set of elements
$\epsilon^2(\iota b)\cdot\omega\epsilon(\iota s)\cdot\omega^2(\iota's')$
modulo the set of elements
$\omega\epsilon(\iota\tilde s)\cdot\omega^2(\iota'\tilde s')$, with
$s\in S$, $s'\in S'$, $\tilde s\in T$ and $\tilde s'\in T'$, at scale
$\kappa\kappa'$.

Apply (A4) to the finite set consisting of $\iota b$, $\iota S$,
$\iota T$, $\iota'S'$ and $\iota'T'$. It gives
$g\in\widetilde{\mathcal G}$ fixing $\epsilon^2(\iota b)$ and the
elements $\omega^2(\iota's')$, $\omega^2(\iota'\tilde s')$, and with
$g(\omega\epsilon(\iota s))=\epsilon\omega(\iota s)$ and
$g(\omega\epsilon(\iota\tilde s))=\epsilon\omega(\iota\tilde s)$. Since
$\iota,\iota'$ intertwine the copies, the images are
\[
 \epsilon^2(\iota b)\,\epsilon\omega(\iota s)\,\omega^2(\iota's')
   =\epsilon\big(\iota(\epsilon(b)\omega(s))\big)\,
    \omega\big(\iota'\omega(s')\big),\qquad
 \epsilon\big(\iota\omega(\tilde s)\big)\,\omega\big(\iota'\omega(\tilde s')\big).
\]
The automorphism $g$ preserves excesses.

With $\otimes$ as in
Section~\ref{sec:productpv}, put
\[
 X=\iota\big(\epsilon(b)\omega(S)\big),\quad X'=\iota\omega(T),\quad
 Y=\iota'\omega(S'),\quad Y'=\iota'\omega(T').
\]
Then the excess equals $E_{\kappa\kappa'}(X\otimes Y:X'\otimes Y')$.
Since $0\in B'$ and $B'$ is convex, $tB'\subseteq4tB'$, so
$Y\subseteq Y'$ and $X'\otimes Y\subseteq X'\otimes Y'$. By monotonicity
and~\eqref{eq:tensexcpv} with $(S,T,V,U)=(X,X',Y,\varnothing)$ at the
scales $\kappa/\Lambda$ and $\kappa'\Lambda$,
\[
 E_{\kappa\kappa'}(X\otimes Y:X'\otimes Y')
 \le E_{\kappa/\Lambda}(X:X')+E_{\kappa'\Lambda}(Y:\varnothing)
 \le\Lambda E_\kappa(X:X')+E_{\kappa'\Lambda}(Y:\varnothing).
\]
The second inequality is Lemma~\ref{lem:elempv}(1). By
Lemma~\ref{lem:elempv}(3), applied to $\iota$, $\iota'$ and $\omega$,
\[
 E_\kappa(X:X')\le E_\kappa\big(\epsilon(b)\omega(S):\omega(T)\big),
 \qquad
 E_{\kappa'\Lambda}(Y:\varnothing)\le
          E_{\kappa'\Lambda}(\mathcal S'_l(tB'):\varnothing).
\]
Now
\[
 \begin{aligned}
 \lim_{l\to\mathcal U}\Lambda E_\kappa\big(\epsilon(b)\omega(S):\omega(T)\big)
 &=\Lambda\sigma_{P,t}(b),\\
 \lim_{l\to\mathcal U}E_{\kappa'\Lambda}(\mathcal S'_l(tB'):\varnothing)
 &=\min(1,v'_t/\Lambda)
 \end{aligned}
\]
by definition and~\eqref{eq:stable15} for $\Sigma'$, respectively.

For~\eqref{eq:push2gl} the excess at $l$ is that of the elements
$\epsilon\omega(\iota'b')\cdot\omega\epsilon(\iota s)\cdot
\omega^2(\iota's')$ modulo the elements
$\omega\epsilon(\iota\tilde s)\cdot\omega^2(\iota'\tilde s')$, now with
$\tilde s\in\mathcal S_l(4tB)$ and
$\tilde s'\in\mathcal S'_l(P'+4tB')$. Take $g$ from (A4) for the
corresponding finite set. It sends $\epsilon\omega(\iota'b')$ to
$\omega\epsilon(\iota'b')$ and $\omega\epsilon(\iota s)$ to
$\epsilon\omega(\iota s)$, and fixes the factors $\omega^2(\cdot)$.
Since $\epsilon(\widetilde F)$ and $\omega(\widetilde F)$ commute, the
images are
\[
 \epsilon\big(\iota\omega(s)\big)\,
    \omega\big(\iota'(\epsilon(b')\omega(s'))\big),\qquad
 \epsilon\big(\iota\omega(\tilde s)\big)\,\omega\big(\iota'\omega(\tilde s')\big).
\]

With $X=\iota\omega(\mathcal S_l(tB))\subseteq X'=\iota\omega(\mathcal S_l(4tB))$,
$Y=\iota'(\epsilon(b')\omega(\mathcal S'_l(tB')))$ and
$Y'=\iota'\omega(\mathcal S'_l(P'+4tB'))$, we have
$X\otimes Y'\subseteq X'\otimes Y'$. Then~\eqref{eq:tensexcpv} with
$(S,T,V,U)=(X,\varnothing,Y,Y')$ at the scales $\kappa\Lambda$ and
$\kappa'/\Lambda$ gives
\[
 \begin{aligned}
 E_{\kappa\kappa'}(X\otimes Y:X'\otimes Y')
 &\le E_{\kappa\Lambda}(\mathcal S_l(tB):\varnothing)\\
 &\quad+\Lambda
 E_{\kappa'}(\epsilon(b')\omega(\mathcal S'_l(tB')):\omega(\mathcal S'_l(P'+4tB'))).
 \end{aligned}
\]
Let $l\to\mathcal U$.
\end{proof}

\begin{theorem}\label{thm:filteredgl}
Let $\Sigma,\Sigma'$ be admissible polytope systems with rings
$\widetilde K\subseteq\widetilde F$ and embeddings $\iota,\iota'$
satisfying (A1)--(A4) of Definition~\ref{hyp:ambientpv}. (For the
amalgam of Theorem~\ref{thm:amalgampv}, the centrality of the weights
$\iota'(x'(v'))$ in (A2) holds by its item~3.) Define
\[
 \psi_1:\mathcal A_\Sigma\to\mathcal A_{\Sigma\times\Sigma'},\quad
   [a_m]\mapsto[\epsilon\iota(a_m)],\qquad
 \psi_2:\mathcal A_{\Sigma'}\to\mathcal A_{\Sigma\times\Sigma'},\quad
   [a'_m]\mapsto[\omega\iota'(a'_m)].
\]
These are unital rational ring homomorphisms satisfying~\eqref{eq:map29}
for the summand inclusions $f_1:E\to E\oplus E'$ and
$f_2:E'\to E\oplus E'$:
\[
 \psi_1(x(v))=x^\times(v,0),\qquad
 \psi_1(\mathcal A_\Sigma(P))\subseteq\mathcal A_{\Sigma\times\Sigma'}(P\times\{0\}),
\]
and likewise for $\psi_2$ with $x^\times(0,v')$ and $\{0\}\times P'$.
If moreover $\Sigma$ and $\Sigma'$ satisfy (X1), then
\begin{equation}\label{eq:pushidealgl}
 f_{1*}I_{\rm all}(\mathcal A_\Sigma)\subseteq
         I_{\rm all}(\mathcal A_{\Sigma\times\Sigma'}),\qquad
 f_{1*}I_D(\mathcal A_\Sigma)\subseteq
         I_{f_{1*}D}(\mathcal A_{\Sigma\times\Sigma'})\quad(D\ge0),
\end{equation}
and likewise for $f_2$.
\end{theorem}

\begin{proof}
\proofstep{Ring homomorphisms}
The composite $\epsilon\iota:F\to\widetilde F$ is a unital rank
preserving ring embedding fixing $\Q$. Applied coordinatewise it sends
sequences of limiting rank zero to such sequences. So $\psi_1$ is a
well defined unital rational ring homomorphism of the ultrapowers. By
(A2), $\iota(x(v))$ is a unit fixed by $\widetilde{\mathcal G}$, hence
by the copies, since each copy agrees on finite sets with an element of
$\widetilde{\mathcal G}$. So
$\epsilon\iota(x(v))=\iota(x(v))=x^\times(v,0)$. For $\psi_2$ use the
assumed centrality of $\iota'(x'(v'))$ together with its
$\widetilde{\mathcal G}$-invariance from (A2).

\proofstep{Filtration}
Let $a=[a_m]\in\mathcal A_\Sigma(P)$. By Lemma~\ref{lem:sectiongl} for
$\Sigma$, $\lim_m\sigma_{P,t}(a_m)=0$ for every rational $t>0$. By
\eqref{eq:push1gl}, for every $\Lambda\ge1$,
\[
 \lim_{m\to\mathcal U}\sigma^\times_{P\times\{0\},t}\big(\epsilon\iota(a_m)\big)
                        \le\min(1,v'_t/\Lambda).
\]
Letting $\Lambda\to\infty$ shows that the left side is zero. Since
$\Sigma\times\Sigma'$ is admissible, Lemma~\ref{lem:sectiongl} for it
gives $\psi_1(a)\in\mathcal A_{\Sigma\times\Sigma'}(P\times\{0\})$. The
argument for $\psi_2$ uses~\eqref{eq:push2gl} and~\eqref{eq:stable15}
for $\Sigma$.

\proofstep{Ideals}
Under (X1), Lemma~\ref{lem:padpairdgn} and
Lemma~\ref{lem:classdgn}(2) show that $\mathcal A_\Sigma$,
$\mathcal A_{\Sigma'}$ and $\mathcal A_{\Sigma\times\Sigma'}$ satisfy
the assumptions of Subsection~\ref{sec:tests27}. Theorem~\ref{thm:map29} applied
to $\psi_1$ and $\psi_2$ gives~\eqref{eq:pushidealgl}.
\end{proof}

\begin{corollary}\label{cor:powermapsgl}
Let $\Sigma$ be as in Corollary~\ref{cor:realnd}, that is admissible,
with nonzero weight space and central weights on the realization or on a
countable ultrapower of it, satisfying (X1). Form the powers
$\Sigma^{(k)}$ as in Corollary~\ref{cor:powerpointsnd}. For every
$k\ge1$ and $1\le c\le k$ there is a unital rational ring homomorphism
$\psi^{(k)}_c:\mathcal A_\Sigma\to\mathcal A_{\Sigma^{(k)}}$
satisfying~\eqref{eq:map29} for the $c$-th summand inclusion
$f_c:E\to E^{\oplus k}$. Consequently
\[
 f_{c*}I_{\rm all}(\mathcal A_\Sigma)\subseteq
       I_{\rm all}(\mathcal A_{\Sigma^{(k)}}),\qquad
 f_{c*}I_D(\mathcal A_\Sigma)\subseteq I_{f_{c*}D}(\mathcal A_{\Sigma^{(k)}}).
\]
\end{corollary}

\begin{proof}
Put $\psi^{(1)}_1=\mathrm{Id}$. The system $\Sigma^{(k+1)}$ is the
product of $\Sigma^{(k)}$, embedded diagonally, and $\Sigma$, embedded
through its points, in the ambient of Theorem~\ref{thm:amalgampv}. That
ambient satisfies (A1)--(A4) by Theorem~\ref{thm:amalgampv}(2), and
the weights $\iota'(x(v))$ and those of $\Sigma^{(k+1)}$ are central by
Theorem~\ref{thm:amalgampv}(3). All $\Sigma^{(k)}$ are admissible by
Corollary~\ref{cor:powerpv}.

Let $\psi_1,\psi_2$ be the maps of
Theorem~\ref{thm:filteredgl} for this product. Put
$\psi^{(k+1)}_c=\psi_1\psi^{(k)}_c$ for $c\le k$ and
$\psi^{(k+1)}_{k+1}=\psi_2$. A composite of maps
satisfying~\eqref{eq:map29} satisfies it for the composite point map,
since $(gf)_*=g_*f_*$ on polytopes. The point maps compose to the
summand inclusions. By Lemma~\ref{lem:classdgn}(3) every
$\mathcal A_{\Sigma^{(k)}}$ satisfies the assumptions of
Subsection~\ref{sec:tests27}, so Theorem~\ref{thm:map29} applies.
\end{proof}

\begin{corollary}\label{cor:copycompatgl}
In the situation of Corollary~\ref{cor:powermapsgl}, let the
realization $T$ for $k$ copies be that of Proposition~\ref{prop:finite30},
built from the numerical filtered pair
$(\mathcal A_{\Sigma^{(k)}},M_{\Sigma^{(k)}})$ of
Lemma~\ref{lem:padpairdgn} with $\mu=\chi_{\Sigma^{(k)}}$. Then
\eqref{eq:copycompat} holds with $\mathcal A_c=\mathcal A_\Sigma$ for
every copy $c$ and every finite $T$.
\end{corollary}

\begin{proof}
Let $z\in I_{\rm all}(\mathcal A_\Sigma)$. In the notation of
Subsection~\ref{sec:block30}, $\beta(f_{c*}z)=\iota_*(f_{c*}z)$, where $\iota$ is
the inclusion of $E^{\oplus k}$ in $V=E^{\oplus k}\oplus\mathbb Z^{1+3|T|}$.
By Corollary~\ref{cor:powermapsgl},
$f_{c*}z\in I_{\rm all}(\mathcal A_{\Sigma^{(k)}})$. By
Theorem~\ref{thm:blocks30}, the inclusion of constants
satisfies~\eqref{eq:map29}, so Theorem~\ref{thm:map29} (or
\eqref{eq:reflect30}) gives
$\iota_*f_{c*}z\in I_{\rm all}(\mathcal A_T)$. This is
$f_{c*}z\in I_T(\text{whole space})$ by the definition of $I_T$.
\end{proof}

\subsection{The copy hypotheses}\label{sec:c12-copies}

\sectionopening{In this subsection, we prove the copy hypotheses
(C1)--(C6) of Hypothesis~\ref{hyp:c12-copy}, and the full supported
implication~\eqref{eq:rawline}, for the realizations of
Proposition~\ref{prop:finite30} built on the powers of one polytope
system (Theorem~\ref{thm:copiesgl}). We use
Corollaries~\ref{cor:copycompatgl} and~\ref{cor:padfullnd} and
Proposition~\ref{prop:mixedgl}.}

\begin{theorem}\label{thm:copiesgl}
Let $\Sigma$ be an admissible polytope system with central weights on the
realization $R_\Q^{\mathcal U}\subseteq R_{\Q(T)}^{\mathcal U}$, or on a
countable ultrapower of it, with nonzero finite-dimensional rational
weight space $E$. Assume:
\begin{enumerate}
\item[(H1)] the counting hypotheses \eqref{eq:polyup15},
\eqref{eq:polylow15} of Corollary~\ref{cor:polytopes15}, with a
numerical functional $N_0$ of degree $d\ge1$ satisfying the linear and
empty-intersection relations;
\item[(H2)] Hypothesis~\ref{hyp:growth40}.
\end{enumerate}
Take as initial algebra $\mathcal C(E)$, with numerical functional
$N_0$, and assume that the classes $x$, $S_0$, $D_j$, $L_{ji}$ and the
identities~\eqref{eq:errorlist} to which
Proposition~\ref{prop:powercriterion} is applied are defined in this algebra.
All conclusions below also hold for the quotient
$\mathcal C(E)/I_{\rm all}(\mathcal A_\Sigma)$, on which $N_0$ is well
defined by Lemmas~\ref{lem:padpairdgn} and~\ref{lem:classdgn}(1).
Here $T$ in $\Q(T)$ denotes the indeterminate; in this theorem and its proof $T$ otherwise denotes a finite set of auxiliary indices, as in Subsection~\ref{sec:c05-lines}. For $k\ge1$
copies and finite $T$, let $I_T$, $\chi_T$ and
$\mathcal K_T=\ker\chi_T$ be the realization of
Proposition~\ref{prop:finite30} for the point group $E^{\oplus k}$,
built from $(\mathcal A_{\Sigma^{(k)}},M_{\Sigma^{(k)}})$ with
$\mu=\chi_{\Sigma^{(k)}}$, and use the copy maps $f_c$. Then for every
$k\ge1$ and every finite $T$:
\begin{enumerate}
\item (C1) and (C2) hold;
\item \eqref{eq:rawline} holds in full, for all parameter products
$\Theta$, all linear $l$, all decompositions $l^+=D+D'$ into effective
divisors, and all classes $q,\phi$; in particular (C3) holds;
\item (C4) holds, and~\eqref{eq:copycompat} holds;
\item (C5) holds;
\item for every degree-$d$ class $z$ of the initial algebra,
\begin{equation}\label{eq:powernumgl}
 \chi_T\Big(\prod_{c=1}^k(z)_c\prod_{j\in T}F(y_j)\Big)=N_0(z)^k ,
\end{equation}
where $(z)_c=f_{c*}z$; in particular (C6) holds.
\end{enumerate}
\end{theorem}

\begin{proof}
\proofstep{The system and its powers} By (H1) and
Lemma~\ref{lem:classdgn}(1), $\Sigma$ satisfies (X1), and
$\chi_\Sigma=N_0$ on $\mathcal C(E)$. Since $\Sigma$ has central weights
on the realization or a countable ultrapower, satisfies (X1) and
(H2), Corollary~\ref{cor:realnd} applies to $\Sigma$ and to every
$\Sigma^{(k)}$. By Lemma~\ref{lem:classdgn}(3) and
Lemma~\ref{lem:padpairdgn}, each
$(\mathcal A_{\Sigma^{(k)}},M_{\Sigma^{(k)}})$ is a numerical filtered
pair on $E^{\oplus k}$, the weight space of $\Sigma^{(k)}$. So
Theorem~\ref{thm:blocks30} and Proposition~\ref{prop:finite30} apply
with $\mu=\chi_{\Sigma^{(k)}}$.

\proofstep{(1)} This is the first assertion of
Proposition~\ref{prop:finite30}. The subspace $\mathcal K_T$ contains
$I_T(\text{whole space})$, because $\chi_J$ vanishes on
$I_{\rm all}(\mathcal A_T)$ by Theorem~\ref{thm:blocks30}.

\proofstep{(2)} Let $\Theta=\prod_mF(u_m)$ be a parameter product, $l$
linear, $l^+=D+D'$ with $D,D'$ effective, and suppose
$\Theta F(l)\phi\in I_T(\text{whole space})$ and
$\Theta q\in I_T(\{D>0,\ D'>0\})$. The map $\beta$ of
Subsection~\ref{sec:block30} is the algebra map induced by the point map
$\beta_T$, so $\beta F(u)=F(\beta_Tu)$ for linear $u$, and
$\beta_*D+\beta_*D'=(\beta_Tl)^+$ with $\beta_*D,\beta_*D'$ effective.

The inverse image of $\{D>0,\ D'>0\}$ is the positive locus of
$\beta_*D\wedge\beta_*D'$, a basic set, whose ideal is
$I_{\beta_*D\wedge\beta_*D'}(\mathcal A_T)$. Indeed $I_{\mathcal A_T}$ is
extended from basic sets to arbitrary sets as in the paragraph after
Proposition~\ref{prop:testideals}: on the positive locus of an effective
divisor $m$ the ideal is $I_m$, the extension does not change the ideals
of basic sets, and $\{\beta_*D>0\}\cap\{\beta_*D'>0\}=\{m>0\}$ for the
effective divisor $m=\beta_*D\wedge\beta_*D'=\beta_*D+\beta_*D'-
\max(\beta_*D,\beta_*D')$. By the first paragraph of the proof of
Proposition~\ref{prop:testideals} (Lemma~\ref{lem:dominates}), $I_m$
depends only on the positive locus $\{m>0\}$, so no choice of defining
divisor is involved. For $\mathcal A_T$ these statements hold by
Theorem~\ref{thm:support27}, which supplies the assumptions of
Proposition~\ref{prop:testideals}.

By the definition of $I_T$, multiplication by
$L_T=F(d_0)\prod_{j\in T}F(a_j)$ gives
\[
 L_T\,\beta\Theta\,F(\beta_Tl)\,\beta\phi\in I_{\rm all}(\mathcal A_T),
 \qquad
 L_T\,\beta\Theta\,\beta q\in I_{\beta_*D\wedge\beta_*D'}(\mathcal A_T).
\]
If $\beta_Tl=0$, then $\beta_*D=0$ and the conclusion is trivial. If
some $\beta_Tu_m=0$, then $\beta\Theta=0$ and the conclusion is trivial.
Otherwise use the directions $d_0$, $a_j$ $(j\in T)$, $\beta_Tu_m$ and,
as distinguished direction, $\beta_Tl$. Then $s\ge1$,
$\prod_{j\ne i}f_j=L_T\,\beta\Theta$, $A=L_T\,\beta\Theta\,F(\beta_Tl)$,
$D_0=\beta_*D$ and $D'_0=\beta_*D'$. The two displayed memberships are
the premises of Corollary~\ref{cor:padfullnd} for $\Sigma^{(k)}$, with
blocks $J=T$ and $r=1+3|T|$, and with $\beta q$, $\beta\phi$ in place of
$q,\phi$.

Its hypotheses are verified in the proof of
Corollary~\ref{cor:realnd}. There, (N1)--(N3) are checked for $\Sigma$
and for every $\Sigma^{(k)}$. Moreover $\Sigma^{(k)}$ falls in a case of
Lemma~\ref{lem:classdgn}, as the degenerate case
(Theorem~\ref{thm:paddgn}) of Corollary~\ref{cor:padfullnd} requires:
case~(1) for $k=1$ by (H1), and case~(3) for $k\ge2$. Hence
\[
 \chi_T(\Theta[D]q\phi)=\chi_J\big(L_T\,\beta\Theta\,[\beta_*D]\,
          \beta q\,\beta\phi\big)=0 ,
\]
that is, $\Theta[D]q\phi\in\mathcal K_T$. This is~\eqref{eq:rawline} for
every $\Theta$. It implies the restricted form of
Proposition~\ref{prop:onecase}.

\proofstep{(3)} The pull-back $f_{c*}$ preserves pointwise inequalities
between functions and induces an algebra homomorphism
$\mathcal C(E)\to\mathcal C(V^{(k)}_\infty)$, by the remark preceding
\eqref{eq:map29}. The linear and empty-intersection relations of
$\mathcal C(V^{(k)}_\infty)$ lie in $I_T(\text{whole space})$, since
$\beta$ maps them to such relations, which lie in
$I_{\rm all}(\mathcal A_T)$ by Proposition~\ref{prop:testideals}. These
are all the relations of the initial algebra $\mathcal C(E)$.

For the
quotient $\mathcal C(E)/I_{\rm all}(\mathcal A_\Sigma)$ the further
relations, the ideal $I_{\rm all}(\mathcal A_\Sigma)$, are mapped into
$I_T(\text{whole space})$ by Corollary~\ref{cor:copycompatgl}, which is
\eqref{eq:copycompat}; this is also contained in the last sentence of
Proposition~\ref{prop:finite30}. Hence for either choice the composite
descends to an algebra homomorphism from the initial algebra to the
quotient by $I_T(\text{whole space})$.

\proofstep{(4)} Let $Z$ be a degree-$d$ expression in the classes of divisors
over $E$ with $N_0(Z)=0$. By (H1), the admissibility of $\Sigma$
and condition~(P), which holds by Proposition~\ref{prop:mixedgl},
Proposition~\ref{prop:topnull} applies, and its second
assertion gives $Z\in I_{\rm all}(\mathcal A_\Sigma)$. By (3),
$f_{c*}Z\in I_T(\text{whole space})$. This is the conclusion of
Corollary~\ref{cor:copytopnull}, obtained here from
\eqref{eq:copycompat}.

\proofstep{(5)} For $k=1$, $\mu=\chi_\Sigma=N_0$. For $k\ge2$, by
Corollary~\ref{cor:allpowerspv} the functional $N^{(k)}$ on the free
symbol algebra satisfies condition (T) of Corollary~\ref{cor:powerpv},
and it vanishes above degree $kd$. By
Proposition~\ref{prop:relationsdgn}, $N^{(k)}$ is the pull-back of
$\chi_{\Sigma^{(k)}}=\mu$. The maps $(\cdot)_i$ of
Lemma~\ref{lem:classpv} are the maps $f_{i*}$. Thus
\eqref{eq:powerrulepv} gives
\[
 \mu\Big(\prod_{c=1}^k f_{c*}z_c\Big)=\prod_{c=1}^kN_0(z_c)
\]
for all $z_c\in\mathcal C(E)$. Every divisor is a difference of polytope
support functions, so the classes of rational polytopes generate
$\mathcal C(E)$. In particular~\eqref{eq:product30} holds.
Then~\eqref{eq:top30} of Proposition~\ref{prop:finite30}, applied to
$\prod_cf_{c*}z$, gives~\eqref{eq:powernumgl}. The left side
of~\eqref{eq:powernumgl} depends only on the class of $z$ in the initial
algebra, by (3) and~(1).

If $Z_*$ is a $d$-fold product of classes
$F(u)$ with $N_0(Z_*)>0$, then
\[
 \chi_T\Big(\prod_c(Z_*)_c\prod_{j\in T}F(y_j)\Big)=N_0(Z_*)^k>0 .
\]
This gives~\eqref{eq:powertop} since $\mathcal K_T=\ker\chi_T$.
\end{proof}

\begin{remark}\label{rem:copiesgl}
The realization for $k$ copies and $T$ uses only the $k$-th power
$\Sigma^{(k)}$, its block algebra $\mathcal A_T$ with one coordinate $d_0$
and one block $\{a_j,b_j,c_j\}$ for each $j\in T$, and the factor
$L_T=F(d_0)\prod_jF(a_j)$ in front of $\chi_J$. The incidence comes from
the block relation $t_{a_j}+t_{b_j}=t_{c_j}$ and its two rearrangements
$t_{a_j}=t_{c_j}-t_{b_j}$, $t_{b_j}=t_{c_j}-t_{a_j}$. Outside a negligible set these give
\[
 0\le\max(y_j,g_j),\qquad y_j\le\max(0,g_j),\qquad g_j\le\max(0,y_j).
\]

Detection uses the identity $F(a_j)F(b_j-a_j)(1-e^{-[\Sigma_j]})=F(a_j)F(b_j)F(c_j)$
of Proposition~\ref{prop:box}. The numerical identity follows from
Theorem~\ref{thm:numberspv} through Corollary~\ref{cor:allpowerspv},
and the supported implication enters only through
Corollary~\ref{cor:padfullnd}. The positivity~(P) is used only for
$N_0$ itself, through Proposition~\ref{prop:topnull} for $\Sigma$. It
is never needed for $N^{(k)}$, because top-degree vanishing in one copy
is transported along the maps of Corollary~\ref{cor:powermapsgl}. It is
not proved again in the power.
\end{remark}

\subsection{Real index spaces}\label{sec:c12-local}

\sectionopening{In this subsection, we pass from the finite-dimensional
rational weight spaces of Theorem~\ref{thm:copiesgl} to the real index
spaces of Subsection~\ref{sec:onecase} (Corollary~\ref{cor:localgl}).}

In Subsection~\ref{sec:onecase} and the following subsection the linear
functions of the initial data are indexed by a real vector space $E$, and
evaluations need only be additive. Theorem~\ref{thm:copiesgl} needs a
finite-dimensional rational weight space. The passage is the
localization described after Proposition~\ref{prop:powercriterion}.

\begin{corollary}\label{cor:localgl}
Let $E$ be a real vector space whose evaluations are all additive maps
$E\to\R$, and let $N_0$ be a real linear functional on the algebra
$\mathcal C(E)$ of classes of divisors over $E$. Suppose that for every finite
set $A\subset E$ there are a finite-dimensional $\Q$-subspace
$E_A\subseteq E$ containing $A$, a polytope system $\Sigma_A$ with weight
space $E_A$ satisfying the hypotheses of Theorem~\ref{thm:copiesgl}, and
a real number $c_A\ne0$ with $N_{\Sigma_A}=c_AN_0$ on classes of divisors
over $E_A$. Here $N_{\Sigma_A}=\chi_{\Sigma_A}$ is the functional of
(H1) for $\Sigma_A$. We call this hypothesis on the data $E_A$,
$\Sigma_A$, $c_A$ the \emph{polytope clause}. It contains neither the
positivity required of the initial data of
Proposition~\ref{prop:powercriterion} nor~\eqref{eq:steady}. Take
$\mathcal C(E)$ as initial algebra. Then the copy hypotheses
(C1)--(C6) hold in the form with realizations indexed also by $A$,
described after Proposition~\ref{prop:powercriterion}. Only
$\mathcal C(E)$ is allowed here: the ideals
$I_{\rm all}(\mathcal A_{\Sigma_A})$ change with $A$.
\end{corollary}

\begin{proof}
\proofstep{The realizations}
For each $A$ choose a $\Q$-linear retraction $r_A:E\to E_A$. It induces
an algebra map $(r_A)_*$ on classes and an inverse image map on sets
of evaluations, which sends basic sets to basic sets
(Subsection~\ref{sec:map29}). Extend it by the identity on the auxiliary pairs.
Let $I^{A}_T$, $\mathcal K^{A}_T$ be the realization of
Theorem~\ref{thm:copiesgl} for $\Sigma_A$, and put
\[
 I_{T,A}(B)=\{z:(r_A)_*z\in I^{A}_T(B^{r_A})\},\qquad
 \mathcal K_{T,A}=\{z:(r_A)_*z\in\mathcal K^{A}_T\}.
\]
These are ideals and a subspace of one common algebra for each $T$, and
the support rules and~\eqref{eq:localmult} pull back.

\proofstep{(C2)--(C4)} The implication
\eqref{eq:rawline} holds for each $A$. Indeed $(r_A)_*$ commutes with
the formation of $\Theta$, $F(l)$ and the decomposition $l^+=D+D'$, so
the premises pull back to premises and the conclusion is pulled back.
The incidence involves only the pairs, on which $r_A$ is the identity.
For (C4), the pull-back by $f_c$ preserves inequalities, and
$(r_A)_*f_{c*}=f_{c*}(r_A)_*$. Moreover $(r_A)_*$ respects the relations
of $\mathcal C(E)$, by the remark before~\eqref{eq:map29}; that remark
uses only additivity of evaluations. Composing with the homomorphism of
Theorem~\ref{thm:copiesgl}(3) for $\Sigma_A$ gives an algebra
homomorphism from $\mathcal C(E)$ to the quotient by
$I_{T,A}(\text{whole space})$, for every $A$ and not only eventually.
\proofstep{(C5) and (C6)}
Every fixed condition in (C5) and (C6) involves finitely many points
of $E$. Once $A$ contains them, $(r_A)_*$ is the identity on them, and
Theorem~\ref{thm:copiesgl} for $\Sigma_A$ gives the condition. For
(C5) note that $N_{\Sigma_A}=c_AN_0$ and $N_0$ have the same zeros. For
(C6) the value~\eqref{eq:powernumgl} becomes $c_A^kN_0(z)^k\ne0$, and
$\mathcal K^A_T=\ker\chi^A_T$ does not depend on the normalization.
Thus each fixed condition holds for all sufficiently large $A$ under
inclusion, as required there.
\end{proof}

Different $A$ may use unrelated polytope systems. No compatibility between
$\Sigma_A$ and $\Sigma_{A'}$ is needed, because the construction after
Proposition~\ref{prop:powercriterion} only uses conditions holding for
all sufficiently large $A$.

\subsection{The positivity (P) from the count}\label{sec:c12-positivity}

\sectionopening{In this subsection, we prove that the counting
hypotheses (H1) imply the positivity~(P)
(Proposition~\ref{prop:mixedgl}), so that (P) need not be assumed in
Theorem~\ref{thm:copiesgl}. The proof passes from equal factors to
segments and then to arbitrary polytopes
(Lemmas~\ref{lem:massgl}, \ref{lem:triplegl} and~\ref{lem:seggl}).}

Condition~(P) of Proposition~\ref{prop:topnull} is used in
Theorem~\ref{thm:copiesgl} only for the base functional $N_\Sigma$. It also
appears among the assumptions on the initial data
before~\eqref{eq:powertop}. We show that it follows from the counting
hypotheses.

In this subsection $N_\Sigma$ denotes the functional of (H1) for
$\Sigma$, written $N_0$ in Theorem~\ref{thm:copiesgl}. Throughout, $\Lambda$
denotes a real linear functional on $\mathcal C(E)$, $E$ a
finite-dimensional rational vector space; points $x\in E$ are identified
with the linear functions $\xi\mapsto\xi(x)$, and $|x|=x^++(-x)^+$.
Divisors may be divided by positive integers, and $[D/m]=[D]/m$.

\begin{proposition}\label{prop:mixedgl}
Let $\Sigma$ be admissible and satisfy (H1) of
Theorem~\ref{thm:copiesgl}. Then $N_\Sigma$ satisfies~(P):
$N_\Sigma([H]^d)>0$ for $H=tB$, $t>0$ rational, and
\[
 N_\Sigma([D][L_1]\cdots[L_{d-1}])\ge0
\]
for every effective divisor $D$ and all rational polytopes
$L_1,\ldots,L_{d-1}$.
\end{proposition}

The proof occupies the rest of this subsection. It uses only two
consequences of (H1). Write $v(P)=N_\Sigma([P]^d)/d!=\rank M(P)$ for rational
polytopes $P$ (Corollary~\ref{cor:polytopes15}). Then
\begin{equation}\label{eq:monogl}
 0\le v(Q)\le v(P)\qquad(Q\subseteq P),
\end{equation}
since $M(Q)\subseteq M(P)$ and ranks are nonnegative.

\begin{lemma}\label{lem:localgl2}
\begin{enumerate}
\item If divisors $P,Q$ agree on $\{D\ne0\}$, then $[D]([P]-[Q])=0$ in
$\mathcal C(E)$.
\item $F(u)^2=0$ in $\mathcal C(E)$, and a segment $[a,a+u]$ has class
$F(u)$.
\item For a degree-$k$ product, $\prod_{i=1}^ka_i=\frac1{k!}
\sum_{t\subseteq\{1,\ldots,k\}}(-1)^{k-|t|}\big(\sum_{i\in t}a_i\big)^k$ in
any commutative algebra in which $k!$ is invertible. After multiplication
by $k!$ the identity holds in every commutative algebra.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $G=P-Q$ is a divisor, and so are $G^+=\max(P,Q)-Q$ and
$G^-=\max(P,Q)-P$: a maximum of two differences of maxima is again one.
The same holds for $D^\pm$. Since $G^\pm$ vanish on $\{D\ne0\}$,
the empty-intersection relations give
$[D^\varepsilon][G^\delta]=0$ for all $\varepsilon,\delta\in\{+,-\}$. Hence $[D][G]=0$, and $[G]=[P]-[Q]$ by additivity. (2) is
noted in the proof of Proposition~\ref{prop:movingfamily}: $[u^+]-[(-u)^+]$
is linear and $u^+$, $(-u)^+$ have disjoint positive loci. Also
$h_{[a,a+u]}=a+u^+$. For (3), expand the alternating sum before division by $k!$.
Each word missing an index $i$ cancels between the subsets differing
only at $i$. The remaining words use each index once and give
$k!\prod_{i=1}^k a_i$ by commutativity.
\end{proof}

\paragraph{Step 1: equal factors.} For every effective divisor $D$ and
rational polytope $L$,
\begin{equation}\label{eq:equalgl}
            N_\Sigma([D][L]^{d-1})\ge0 .
\end{equation}
Write $D=h_P-h_Q$ with $h_Q\le h_P$, so $Q\subseteq P$. By
\eqref{eq:monogl}, $v(L+sQ)\le v(L+sP)$ for rational $s>0$. Both sides
are polynomials in $s$ that agree at $s=0$, so the coefficients of $s$
satisfy $N_\Sigma([Q][L]^{d-1})\le N_\Sigma([P][L]^{d-1})$. This is the
argument at the end of the discussion after
Corollary~\ref{cor:copytopnull}. Also $N_\Sigma([tB]^d)=d!\,v(tB)$, and
the proof of Corollary~\ref{cor:polytopes15} identifies
$v(tB)=\rank M(tB)$ with $D(\mathcal S(tB):\varnothing)=v_t>0$
(by~\eqref{eq:stable15}).

This proves the second half of~(P). For
$d=1$ the first half is~\eqref{eq:equalgl}, so we assume $d\ge2$.

\paragraph{Step 2: a mass bound.} Say that $\Lambda$ \emph{has mass} if
for all divisors $A\ge0$ and $B$ there is $C$ such that
\begin{equation}\label{eq:massgl}
 |\Lambda([D][L])|\le Cmn\quad\text{whenever }|D|\le mA,\ L\le nB,
\end{equation}
for divisors $D$, rational polytopes $L$ and positive integers $m,n$.
Here $L\le nB$ is an inequality of functions.

\begin{lemma}\label{lem:massgl}
For rational polytopes $T_1,\ldots,T_{d-2}$, the functional
$\Lambda=N_\Sigma(\,\cdot\,\prod_j[T_j])$ has mass.
\end{lemma}

\begin{proof}
Let $H$ be a rational polytope containing $0$, so $H\ge0$. Put
$k=d-1$. First, if $Q\le kH$ is a polytope and $|D|\le H$, then
$H\pm D$ are effective, and~\eqref{eq:equalgl} gives
$|N_\Sigma([D][Q]^{k})|\le N_\Sigma([H][Q]^{k})$. Apply
Lemma~\ref{lem:localgl2}(3) to $N_\Sigma([H][Q]^k)$, viewed as a product of
$d$ polytope classes bounded by $H'=(k+1)H$. Every sum $R$ over a subfamily of these polytopes
satisfies $R\subseteq dH'$, so by~\eqref{eq:monogl}
$0\le N_\Sigma([R]^d)\le d!\,v(dH')$. Hence $|N_\Sigma([D][Q]^k)|\le C_1$
with $C_1$ depending only on $H$.

Now let $P_1,\ldots,P_k\le H$ be
polytopes. Lemma~\ref{lem:localgl2}(3) for $N_\Sigma([D]\,\cdot\,)$ expresses
$N_\Sigma([D]\prod_i[P_i])$ through at most $2^k$ terms
$N_\Sigma([D][Q]^k)/k!$ with $Q$ a sum of some $P_i$, so $Q\le kH$. Thus
\[
 |N_\Sigma([D]\textstyle\prod_{i=1}^{k}[P_i])|\le C_2
 \qquad(|D|\le H,\ P_i\le H).
\]
Given $A,B$, every divisor is bounded in absolute value by
$\sum_{\varphi\in S}|\varphi|$ for a finite $S\subset E$. So there is a
zonotope $H=\sum_{\varphi}[-\varphi,\varphi]$ with $A\le H$, $B\le H$ and
$T_j\le H$. If $|D|\le mA$ and $L\le nB$, then $|D/m|\le H$ and
$L/n\le H$. The bound above with $P=(L/n,T_1,\ldots,T_{d-2})$ gives
$|\Lambda([D][L])|=mn|\Lambda([D/m][L/n])|\le C_2mn$.
\end{proof}

\paragraph{Step 3: positivity below a bound.} For a rational polytope
$L$ and an effective divisor $A$, say that $\Lambda$ is \emph{positive for
$L$ below $A$} if $\Lambda([D][L])\ge0$ for every divisor $D$ with
$0\le D\le A$.
\begin{enumerate}
\item[(a)] If $\Lambda$ is positive for $L$ below $A$ and below $A'$, it
is positive below $A+A'$. Indeed, for $0\le D\le A+A'$, write
$D=\min(D,A)+(D-\min(D,A))$, where $0\le D-\min(D,A)\le A'$. Hence
positivity below $A$ gives positivity below $nA$, and below any
smaller effective divisor.
\item[(b)] If $L=\max(\varphi,L')$ with $\varphi\in E$ and $L'$ a polytope,
and $\Lambda([D][L'])\ge0$ for all effective $D$, then $\Lambda$ is
positive for $L$ below $L-\varphi$. Indeed, where $D>0$ we have
$L>\varphi$, so $L=L'$, and Lemma~\ref{lem:localgl2}(1) gives
$[D][L]=[D][L']$.
\end{enumerate}

\begin{lemma}[Triple ties]\label{lem:triplegl}
Let $\Lambda$ have mass, let $R$ be a rational polytope and
$w\in E$. Suppose $\Lambda$ is positive for $\max(x',y',R)$ below
$|x'-w|+|y'-w|$, for all $x',y'\in E$. Then $\Lambda$ is positive for
$\max(x,y,R)$ below $h^+$, for all $x,y,h\in E$.
\end{lemma}

\begin{proof}
Fix $x,y,h$, a divisor $D$ with $0\le D\le h^+$, and put
$P=\max(x,y,R)$. For an integer $N\ge1$ put $e=h/N^2$ and
$s=\{0,\ldots,N-1\}^2$. For $n=(n_1,n_2)\in s$ let
\[
 Q_n=\max(x-n_1e,\ y-n_2e,\ R),\qquad
 K_n=\big(D-4N^2(|x-w-n_1e|+|y-w-n_2e|)\big)^+ .
\]
These are a polytope and a divisor, and $0\le K_n\le D$.

\proofstep{Localization of $K_n$} If $K_n(\xi)>0$, then $D(\xi)>0$, so
$\xi(h)>0$ and $D(\xi)\le\xi(h)=N^2\xi(e)$. Hence, with $X=\xi(x-w)$,
$Y=\xi(y-w)$ and $\varepsilon=\xi(e)>0$,
\begin{equation}\label{eq:nearlgl}
 4|X-n_1\varepsilon|<\varepsilon,\qquad 4|Y-n_2\varepsilon|<\varepsilon .
\end{equation}
For integers $i,j$ with $4|X-i\varepsilon|<\varepsilon$ and
$4|X-j\varepsilon|<\varepsilon$ we get
$|i-j|\varepsilon<\varepsilon/2$, so $i=j$. Thus
$\{K_n>0\}\cap\{K_{n'}>0\}=\varnothing$ for $n\ne n'$ in $s$, and
$K=\sum_nK_n\le D$.

\proofstep{A selecting polytope} For integers $i$ put
$f_i(z)=4i(z-w)-2i^2e\in E$. If $4|X-i\varepsilon|<\varepsilon$, then
for every integer $j$
\begin{equation}\label{eq:quadgl}
 4jX-2j^2\varepsilon+|i-j|\varepsilon\le4iX-2i^2\varepsilon .
\end{equation}
Indeed the difference of the two sides of~\eqref{eq:quadgl} without
the term $|i-j|\varepsilon$ is
$2(i-j)^2\varepsilon+4(i-j)(X-i\varepsilon)
\ge|i-j|\varepsilon(2|i-j|-1)\ge|i-j|\varepsilon$ for $i\ne j$. Let
\[
 F=\max_{m\in s}\big(f_{m_1}(x)+f_{m_2}(y)+Q_m\big),
\]
a rational polytope. Since a maximum is $1$-Lipschitz in each entry,
$Q_m\le Q_n+|n_1-m_1|\,|\xi(e)|+|n_2-m_2|\,|\xi(e)|$. Combined
with~\eqref{eq:quadgl} for $X$ and for $Y$, this shows that on
$\{K_n>0\}$ the maximum defining $F$ is attained at $m=n$. There $F$
equals $Q_n$ plus the linear function $f_{n_1}(x)+f_{n_2}(y)$, so
Lemma~\ref{lem:localgl2}(1) gives
\begin{equation}\label{eq:selectgl}
                    [K_n][F]=[K_n][Q_n].
\end{equation}

\proofstep{Positivity} With $x'=x-n_1e$ and $y'=y-n_2e$ we have
$0\le D-K_n=\min\big(D,4N^2(|x'-w|+|y'-w|)\big)$. By the hypothesis and
(a), $\Lambda([D-K_n][Q_n])\ge0$. With~\eqref{eq:selectgl},
\[
 \Lambda([K_n][F])\le\Lambda([D][Q_n])
 =\Lambda([D][P])+\Lambda([D]([Q_n]-[P])).
\]
Summing over the $N^2$ elements of $s$ gives, with
$Z=\sum_n(Q_n-P)$,
\begin{equation}\label{eq:sumgl}
 \Lambda([K][F])\le N^2\Lambda([D][P])+\Lambda([Z][D]).
\end{equation}

\proofstep{Bounds} Since a maximum is $1$-Lipschitz,
$|Q_n-P|\le2N|e|=2|h|/N$, so $|Z|\le N\cdot2|h|$. Also
$f_i(x)\le4N|x-w|+2|h|$ for $0\le i<N$, and $Q_m\le|P|+2|h|$. Hence
$F\le N B_0$ with $B_0=4|x-w|+4|y-w|+6|h|+|P|$. Since $0\le K\le D$,
\eqref{eq:massgl} with $(A,B)=(D,B_0)$ gives $|\Lambda([K][F])|\le CN$.
Write $D=h_U-h_V$ with polytopes $U,V\le\max(U,V)$. Then
\eqref{eq:massgl} with $(A,B)=(2|h|,\max(U,V))$ gives
$|\Lambda([Z][U])|,|\Lambda([Z][V])|\le C'N$. The constants do not
depend on $N$. By~\eqref{eq:sumgl},
$\Lambda([D][P])\ge-(C+2C')/N$. Let $N\to\infty$.
\end{proof}

\begin{lemma}[From segments to polytopes]\label{lem:seggl}
Let $\Lambda$ have mass and satisfy $\Lambda([D]F(u))\ge0$ for all
effective $D$ and $u\in E$. Then $\Lambda([D][L])\ge0$ for all effective
$D$ and rational polytopes $L$.
\end{lemma}

\begin{proof}
Every rational polytope is $L=\max(w,z_1,\ldots,z_m)$ for points of
$E$. We induct on $m$, for all choices of points at once. For $m=0$,
$[L]=[w]=0$. For $m=1$, $L=w+(z_1-w)^+$ and $[L]=F(z_1-w)$. Let $m\ge2$
and put $R=\max(w,z_3,\ldots,z_m)$, so that $L=\max(z_1,z_2,R)$. We
verify the hypothesis of Lemma~\ref{lem:triplegl} for $R$ and $w$. Let
$x',y'\in E$ and $L'=\max(x',y',R)$. Each of the polytopes
\[
 T\in\{\max(y',R),\ \max(x',R),\ \max(x',y',z_3,\ldots,z_m)\}
\]
is a maximum of $m$ points. Thus $\Lambda([D][T])\ge0$ for every
$D\ge0$ by induction. By (b), $\Lambda$ is positive for $L'$ below $L'-x'$,
$L'-y'$ and $L'-w$. By (a) it is positive below
$2\big((L'-x')+(L'-y')+(L'-w)\big)$. This bound dominates
$|x'-w|+|y'-w|$, since $|x'-w|\le(L'-x')+(L'-w)$ and similarly for
$y'$. Lemma~\ref{lem:triplegl} shows that $\Lambda$ is positive for $L$
below $h^+$ for every $h\in E$. Every effective $D$ satisfies
$D\le\sum_{\varphi\in S}(\varphi^++(-\varphi)^+)$ for some finite $S$,
so (a) gives $\Lambda([D][L])\ge0$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:mixedgl}]
The second half and the case $d=1$ are Step~1. Let $d\ge2$. We prove
$N_\Sigma([D]\prod_{i=1}^{d-1}[L_i])\ge0$ by induction on the number of
indices $i$ for which $L_i$ is not a segment. If every $L_i$ is a
segment $[a_i,a_i+u_i]$, put $L=\sum_i[0,u_i]$. By
Lemma~\ref{lem:localgl2}(2), $[L]^{d-1}=(d-1)!\prod_iF(u_i)$, and
\eqref{eq:equalgl} gives the claim. Otherwise choose $i$ with $L_i$
not a segment and put $\Lambda=N_\Sigma(\,\cdot\,\prod_{j\ne i}[L_j])$. It has
mass by Lemma~\ref{lem:massgl}. By induction,
$\Lambda([D]F(u))\ge0$ for all effective $D$ and $u$, since $F(u)$ is
the class of a segment. Lemma~\ref{lem:seggl} gives
$\Lambda([D][L_i])\ge0$.
\end{proof}

\begin{remark}\label{rem:mixedpowergl}
The proof of Proposition~\ref{prop:mixedgl} uses only three facts:
\begin{enumerate}
\item the functional descends to $\mathcal C(E)$;
\item $N([P]^n)/n!$ is the rank of a monotone family of pieces, for
every rational polytope $P$;
\item this rank is positive at $tB$.
\end{enumerate}
For admissible $\Sigma,\Sigma'$ satisfying (X), the functional
$N^\times$ of Theorem~\ref{thm:numberspv} has all three. They are
Proposition~\ref{prop:relationsdgn}, \eqref{eq:polycountpv}, and
$\rank M^\times(tB^\times)=v_tv'_t>0$ by Theorem~\ref{thm:rankpv}.
Hence $N^\times$ satisfies~(P), with degree $d+d'$ and $H=tB^\times$. By
induction the same holds for the functionals $N^{(p+1)}$ of
Corollary~\ref{cor:allpowerspv}. Section~\ref{sec:gluegl} does not need
this.
\end{remark}

\subsection{The remaining assumptions on the initial data}\label{sec:c12-initial}

\sectionopening{In this subsection, we treat the assumptions of
Proposition~\ref{prop:powercriterion} on the initial data that are not
covered by Theorem~\ref{thm:copiesgl}: the choice of the initial algebra
(Remark~\ref{rem:c12-initial}), the bound~\eqref{eq:steady} for rational
$t$ and the positivity of $N_0$ (Proposition~\ref{prop:c12-rational}),
and the cone bounds of Hypothesis~\ref{hyp:models}
(Remark~\ref{rem:c12-cone}).}

\begin{remark}[The initial algebra]\label{rem:c12-initial}
Subsection~\ref{sec:onecase} and the
following subsection never fix the initial algebra. We fixed it in
Theorem~\ref{thm:copiesgl} as $\mathcal C(E)$, allowing for a fixed
finite-dimensional $E$ also its quotient
$\mathcal C(E)/I_{\rm all}(\mathcal A_\Sigma)$; in
Corollary~\ref{cor:localgl} only $\mathcal C(E)$. The classes $x$,
$S_0$, $D_j$, $L_{ji}$ must belong to this algebra and
the identities~\eqref{eq:errorlist} must hold there.

The algebra $\mathcal C(E)$ consists of the symbols $[D]$ modulo
additivity, the vanishing of linear functions and the empty-intersection
relations among effective divisors. A homomorphism from the quotient by
$I_{\rm all}(\mathcal A_\Sigma)$ gives one from $\mathcal C(E)$
by composition with the quotient map. So
Theorem~\ref{thm:copiesgl}(3) holds for either choice. The construction
needs no class relation of $E$ beyond these, except through~(C5), which
is proved separately.
\end{remark}

\begin{proposition}\label{prop:c12-rational}
In the setting of Corollary~\ref{cor:localgl}, suppose $N_0(H^d)>0$ for
some $H$, as in Proposition~\ref{prop:powercriterion}. Then for all
$a,u_2,\ldots,u_d\in E$ and every rational $t\in[0,1]$
\[
 N_0\Big(F(ta)\prod_{j=2}^dF(u_j)\Big)\le
 N_0\Big(F(a)\prod_{j=2}^dF(u_j)\Big);
\]
in particular the supremum in~\eqref{eq:steady} restricted to rational
$t\in[0,1]$ is finite. Moreover
\[
 N_0\Big([D]\prod_{i=1}^{d-1}[L_i]\Big)\ge0
 \qquad(D\ge0,\ L_i\text{ convex}).
\]
\end{proposition}

\begin{proof}
Let $a,u_2,\ldots,u_d\in E$. For each rational $t\in[0,1]$ choose $A$
containing $a$, $ta$, the $u_j$ and the vertices of $H$. Then
$c_AN_0(H^d)=N_{\Sigma_A}(H^d)\ge0$ by~\eqref{eq:monogl}, so $c_A>0$.

Since $t$ is rational, every additive evaluation $G$ has $G(ta)=tG(a)$,
so the divisor $a^+-(ta)^+=(1-t)a^+$ is effective, and the remaining
factors are classes of segments. So Proposition~\ref{prop:mixedgl} for
$\Sigma_A$, divided by $c_A$, gives the inequality, whose right side is
independent of $t$.

The positivity on a nonnegative divisor times $d-1$ convex divisors
follows in the same way: given finitely many divisors, take $A$
containing the points defining them and the vertices of $H$, so that
$c_A>0$, and divide Proposition~\ref{prop:mixedgl} for $\Sigma_A$ by
$c_A$.
\end{proof}

For irrational $t$ this argument fails: evaluations are only additive, so
if $a$ and $ta$ are linearly independent over $\Q$, some evaluation has
$G(a)=0$ and $G(ta)=1$, and $a^+-(ta)^+$ is not effective. The full
bound~\eqref{eq:steady} over real $t$ is therefore not derived here and
remains a hypothesis on the initial data
(Subsection~\ref{sec:c12-steady}).

\begin{remark}[The cone bounds of Hypothesis~\ref{hyp:models}]\label{rem:c12-cone}
Proposition~\ref{prop:powercriterion} still requires the bounds on
$S_0,D_j,L_{ji}$ in Hypothesis~\ref{hyp:models}(2): $H\pm v$ in the cone
for $v\in S_0$, convex representatives of $H$, $L_{ji}$, $H-L_{ji}$ and
$H-D_j$, and $D_j\ge0$. These are not properties of a model or of the
realizations. They are conditions on the classes $x$, $S_0$, $D_j$,
$L_{ji}$ of~\eqref{eq:errorlist} whose sign is being estimated.

They restrict the statement being proved and cannot be verified for a
polytope system, so they cannot be removed on this route either. They
remain hypotheses on the data of the final inequality, namely domination
of every class by $H$ in both directions and effectivity of $D_j$. The
realizations constructed here satisfy every condition of
Proposition~\ref{prop:powercriterion} that involves models.
\end{remark}

\subsection{The sign for arbitrary dominated factors}\label{sec:c12-sign}

\sectionopening{In this subsection, we prove the sign
inequality~\eqref{eq:signedgl} for an identity $[H]\xi=\sum_a\alpha_a[D_a]
\prod_i[u_{ai}]$ with factors dominated by $H$
(Theorem~\ref{thm:signedgl}), under the positivity~(N), the
bound~\eqref{eq:steady} and the polytope clause of
Corollary~\ref{cor:localgl}. The proof combines Lemma~\ref{lem:boundsgl},
Corollary~\ref{cor:localgl}, Proposition~\ref{prop:powercriterion} and
Theorem~\ref{thm:finitecost}.}

Let $E$ be a real vector space whose evaluations are all additive maps
$E\to\R$, $n\ge1$, $d=2n$, and let $\mathcal C(E)$ be as in
Corollary~\ref{cor:localgl}. Call a divisor $v$
\emph{dominated} by a convex $H$ if $H\pm v$ are convex. For a convex
$H$, the \emph{vertices of $H$} are the points of $E$ in an irredundant finite maximum representing $H$. We use the following condition on a real linear
functional $N_0$ on $\mathcal C(E)$:
\begin{enumerate}
\item[(N)] For divisors $D_i$, an effective divisor $D$ and convex $P_i$,
\[
 N_0\Big(\prod_{i=1}^k[D_i]\Big)=0\quad(k\ne 2n),
 \qquad N_0([D][P_1]\cdots[P_{2n-1}])\ge0 .
\]
\end{enumerate}

In the setting of Corollary~\ref{cor:localgl}, the positivity in~(N) is
derived in Proposition~\ref{prop:c12-rational}, provided some
convex $H_1$ has $N_0(H_1^d)>0$. Given finitely many divisors, take $A$
containing the points defining them and the vertices of $H_1$. Then $c_A>0$, and
Proposition~\ref{prop:mixedgl} for $\Sigma_A$, divided by $c_A$, gives the
inequality.

Under the polytope clause such an $H_1$ always exists up to the sign
of $N_0$. Indeed Proposition~\ref{prop:mixedgl} gives
$N_{\Sigma_A}([tB_A]^d)>0$ for the unit body $B_A$ of $\Sigma_A$ and rational
$t>0$, so $N_0([tB_A]^d)\ne0$, with the sign of $c_A$. If $A'\supseteq A$
contains the vertices of $B_A$, the same proposition for $\Sigma_{A'}$ (with
the convex class $[tB_A]$ written as a nonnegative divisor as in the remark
after~(N) below) gives
$c_{A'}N_0([tB_A]^d)=N_{\Sigma_{A'}}([tB_A]^d)\ge0$, so $c_A$ and $c_{A'}$
have the same sign. Any two finite sets $A_1,A_2$ lie in such an $A'$ for
both, so all $c_A$ have one sign. Thus, under the polytope clause, the
positivity in~(N) holds if and only if $c_A>0$ for one, equivalently every,
$A$; it is a normalization of the sign of $N_0$. We state~(N) separately
because Lemma~\ref{lem:boundsgl} uses it without polytope systems.

A convex $P$ is a finite maximum of linear functions. If $\varphi$ is one of them,
then $P-\varphi\ge0$ and $[P-\varphi]=[P]$. Hence (N) also gives
$N_0([P_1]\cdots[P_{2n}])\ge0$ for convex $P_i$.

\begin{lemma}\label{lem:boundsgl}
Assume~(N). Let $H$ be convex and let $v_1,\ldots,v_{2n}$ be dominated by $H$.
\begin{enumerate}
\item $|N_0(v_1\cdots v_{2n})|\le N_0(H^{2n})$, and
$|N_0([D]v_1\cdots v_{2n-1})|\le N_0([D]H^{2n-1})$ for every effective divisor $D$.
\item If moreover $H-D$ is convex, then $0\le N_0([D]H^{2n-1})\le N_0(H^{2n})$.
\item If $N_0(H^{2n})=0$, then $N_0$ vanishes on the span of products of $2n$
divisors dominated by $H$.
\end{enumerate}
\end{lemma}

\begin{proof}
Put $P_i^\pm=H\pm v_i$. These are convex, and by additivity
$[v_i]=\tfrac12([P_i^+]-[P_i^-])$ and $[H]=\tfrac12([P_i^+]+[P_i^-])$. Let $W$
be $[D]$, or the class of a further dominated factor written in the same way.
Expanding,
\[
 N_0\Big(W\prod_{i=1}^{2n-1}[v_i]\Big)=2^{1-2n}\sum_{s}\Big(\prod_i s_i\Big)
   N_0\Big(W\prod_i[P_i^{s_i}]\Big),\qquad s\in\{\pm\}^{2n-1}.
\]
For $W=[D]$ we have $N_0([D]\prod_i[P_i^{s_i}])\ge0$ by~(N). Hence
\[
 \left|N_0\Big([D]\prod_{i=1}^{2n-1}[v_i]\Big)\right|
 \le N_0\Big([D]\prod_i\tfrac12([P_i^+]+[P_i^-])\Big)
 =N_0([D]H^{2n-1}).
\]
For a product of $2n$ dominated factors expand all $2n$ of
them. The remark after~(N) and the same computation give the bound
$N_0(H^{2n})$. This proves~(1). In~(2) the lower bound is~(N). The upper bound
is $N_0([H-D]H^{2n-1})\ge0$, which is~(N) after subtracting a linear function
from the convex function $H-D$. Item~(3) follows from~(1) by linearity.
\end{proof}

\begin{theorem}\label{thm:signedgl}
Let $E$ and $N_0$ satisfy~(N) and~\eqref{eq:steady} with $d=2n$, and suppose
that the polytope clause of Corollary~\ref{cor:localgl} holds, including (H2) for each system.
Let $H$ be convex, $A'$ a
finite index set, $\alpha_a\in\R$, $D_a$ effective divisors dominated by $H$, and
$u_{ai}$ $(1\le i\le n)$ divisors dominated by $H$. Let
$\xi=\sum_l\beta_l\prod_{i=1}^n[v_{li}]$ be a finite real combination of
products of $n$ divisors $v_{li}$ dominated by $H$, with
\[
 [H]\xi=\sum_{a\in A'}\alpha_a[D_a]\prod_{i=1}^n[u_{ai}]
 \qquad\text{in }\mathcal C(E).
\]
Then, with $C_n$ as defined before Lemma~\ref{lem:correct},
\begin{equation}\label{eq:signedgl}
 (-1)^nN_0(\xi^2)\ \ge\ -\,nC_n2^{4n+1}
   \Big(\sum_{a\in A'}|\alpha_a|\sqrt{N_0([D_a]H^{2n-1})}\Big)^2 .
\end{equation}
\end{theorem}

\begin{proof}
\proofstep{Step 1: the initial data} Let $A_0\subset E$ be the finite set of points
consisting of:
\begin{itemize}
\item the vertices of $H$;
\item the points defining the divisors $D_a$, $u_{ai}$, $v_{li}$, $H\pm u_{ai}$,
$3H+u_{ai}$, $3H$, $H\pm D_a$, $H\pm v_{li}$ as differences of maxima.
Form the presentations of the sums and differences from those of
$H,D_a,u_{ai},v_{li}$ by adding maxima and interchanging the two
maxima for a negative sign.
\end{itemize}
Take $A\supseteq A_0$ in Corollary~\ref{cor:localgl}.
Thus $\Sigma_A$ satisfies (H1) and (H2) of Theorem~\ref{thm:copiesgl}.
Proposition~\ref{prop:mixedgl} for $\Sigma_A$ gives $N_{\Sigma_A}([tB]^d)>0$
for the unit body $B$ of $\Sigma_A$ and rational $t>0$. Also
$N_0([tB]^d)\ge0$ by~(N), applied to the vertices of $tB$, which lie in $E_A$.
Since $N_{\Sigma_A}=c_AN_0$ on divisors over $E_A$, we get $c_A>0$; this is
used in Step~4, where the realizations of Corollary~\ref{cor:localgl} are
compared with $N_0$ in~\eqref{eq:powertop}.

The positivity required of the initial data before~\eqref{eq:powertop} is~(N).
Corollary~\ref{cor:localgl} gives the copy hypotheses (C1)--(C6), with
realizations indexed also by $A$. We apply the bound~\eqref{eq:steady} (I5).

\proofstep{Step 2: the case $N_0(H^{2n})=0$} By the remark after~(N),
$N_0(H^{2n})\ge0$. If it vanishes, the class $\xi^2$ lies in the span of
products of $2n$ divisors dominated by $H$, so $N_0(\xi^2)=0$ by
Lemma~\ref{lem:boundsgl}(3). The square roots in~\eqref{eq:signedgl} are real
by~(N), since the $D_a$ are effective, and its right side is $\le0$. So
assume from now on that $h:=N_0(H^{2n})>0$.

\proofstep{Step 3: polarization by $2H$} Put $K=2H$; its vertices are twice the
vertices of $H$. For $a\in A'$ and $s\in\{0,1\}^n$ set $L^1_{ai}=H+u_{ai}$,
$L^0_{ai}=H$, and
\[
 C_{a,s}=[D_a]\prod_{i=1}^n[L^{s_i}_{ai}],\qquad
 \alpha_{a,s}=2(-1)^{n-|s|}\alpha_a .
\]
Since $[u_{ai}]=[L^1_{ai}]-[L^0_{ai}]$, expansion gives
\[
 [K]\xi=2[H]\xi=\sum_{a,s}\alpha_{a,s}C_{a,s}.
\]
This is an identity~\eqref{eq:errorlist} for $K$ with index set
$J=A'\times\{0,1\}^n$. Put
\[
 S_0=\{0,K,H\}\cup\{D_a\}_a\cup\{H+u_{ai}\}_{a,i}
                 \cup\{v_{li}\}_{l,i}.
\]
Then $\xi\in(\operatorname{span}S_0)^n$, and the
cone bounds of Hypothesis~\ref{hyp:models}(2) hold for $K$:
\begin{itemize}
\item $K\pm v=H+(H\pm v)$ is convex for every $v$ dominated by $H$, in
particular for $v=D_a,u_{ai},v_{li}$. Moreover $K\pm H\in\{3H,H\}$,
$K\pm(H+u)\in\{2H+(H+u),\,H-u\}$, $K\pm K\in\{2K,0\}$ and $K\pm0=K$.
\item $K$, $L^{s}_{ai}$, $K-L^1_{ai}=H-u_{ai}$, $K-L^0_{ai}=H$ and
$K-D_a=H+(H-D_a)$ are convex, and $D_a\ge0$.
\end{itemize}
Thus every element of $S_0$ is dominated by $K$.

Put
\[
 \delta_{a,s}=N_0([D_a]K^{2n-1})=2^{2n-1}N_0([D_a]H^{2n-1}),\qquad
 h_0=N_0(K^{2n})=2^{2n}h>0.
\]
By Lemma~\ref{lem:boundsgl}(1),(2) for $K$, applied to the factors of
$C_{a,s}$ and to $m\in S_0^{[n-1]}$, we have $|N_0(C_{a,s}m)|\le\delta_{a,s}\le h_0$.

\proofstep{Step 4: the finite estimate} By Step~1 and $N_0(K^d)>0$,
Proposition~\ref{prop:powercriterion} gives Hypothesis~\ref{hyp:models} for
these data, in the form with realizations indexed also by finite subsets of
$E$ (the paragraph immediately following its proof). The vertices of $K$ lie in
$E_A$ for $A\supseteq A_0$. The cone bounds are those of Step~3.
In Theorem~\ref{thm:finitecost}, replacing $nC_n/2$ by $nC_n$
weakens the lower bound in~\eqref{eq:costfree} and gives
\[
 (-1)^nN_0(\xi^2)\ge-nC_n\Big(\sum_{a,s}|\alpha_{a,s}|\sqrt{\delta_{a,s}}\Big)^2
 =-nC_n\Big(2^n\cdot2\cdot2^{(2n-1)/2}
     \sum_a|\alpha_a|\sqrt{N_0([D_a]H^{2n-1})}\Big)^2 .
\]
The square of the multiplier is $2^{2n}\cdot4\cdot2^{2n-1}=2^{4n+1}$. This
is~\eqref{eq:signedgl}.
\end{proof}

\begin{remark}\label{rem:signedgl}
The polarization by $2H$ in Step~3 gives the constant $nC_n2^{4n+1}$
of~\eqref{eq:signedgl}. The polarization by $H$ itself, as in Subsection~\ref{sec:gauge}, gives
a sharper constant. That route writes $u=(H+u)/2-(H-u)/2$ and uses the
halves as convex factors dominated by $H$. It gives~\eqref{eq:signedgl} with
$nC_n4^n$ in place of $nC_n2^{4n+1}$.

Theorem~\ref{thm:signedgl} is a statement about one finite identity in
$\mathcal C(E)$, and it does not by itself give Hypothesis~\ref{hyp:sign}.
The passage to limits of such identities is
Proposition~\ref{prop:stable} and the limit version after it. Both
assume~\eqref{eq:size}. As noted at the end of Subsection~\ref{sec:gauge}, applying
them to an independently constructed class space requires a comparison of the
distances~\eqref{eq:gauge} with its topology.
\end{remark}

\subsection{Bounds on real multiples and real structures}\label{sec:c12-steady}

\sectionopening{In this subsection, we show that~\eqref{eq:steady} is
equivalent to homogeneity of the functions $t\mapsto
N_0(F(ta)\prod_jF(u_j))$ (Lemma~\ref{lem:steadyforms},
Remark~\ref{rem:steadyforms}), that it cannot be derived from hypotheses
invariant under additive automorphisms of $E$
(Proposition~\ref{prop:steadynogo}), and that in
Theorem~\ref{thm:signedgl} it may be replaced by the existence of a
suitable real structure on $E$ (Corollary~\ref{cor:steadystructure}).}

\begin{lemma}\label{lem:steadyforms}
Let $\varphi:\R\to\R$ satisfy $\varphi(-t)=\varphi(t)$, $\varphi(s+t)\le \varphi(s)+\varphi(t)$ and
$\varphi(mt)=m\,\varphi(t)$ for all integers $m\ge1$. Then $\varphi\ge0$, and the following are
equivalent:
\begin{enumerate}
\item[(a)] $\sup_{0\le t\le1}\varphi(t)<\infty$;
\item[(b)] $\sup_{\alpha\le t\le\beta}\varphi(t)<\infty$ for some $\alpha<\beta$;
\item[(c)] $\varphi(t)=|t|\,\varphi(1)$ for every real $t$;
\item[(d)] $\varphi$ is Lebesgue measurable on $[0,1]$.
\end{enumerate}
In particular (a) holds if $\varphi$ is monotone on $[0,1]$ or continuous at one point.
\end{lemma}

\begin{proof}
\proofstep{Nonnegativity}
$\varphi(0)=\varphi(2\cdot0)=2\varphi(0)$, so $\varphi(0)=0$, and $0=\varphi(0)\le \varphi(x)+\varphi(-x)=2\varphi(x)$. By
subadditivity and evenness, $|\varphi(x)-\varphi(y)|\le \varphi(x-y)$.

\proofstep{(a)$\Rightarrow$(c)} Let $C$ bound $\varphi$ on $[0,1]$, $t\ge0$, $m\ge1$, and
$l=\lfloor mt\rfloor$. Since $0\le mt-l<1$,
\[
|m\,\varphi(t)-l\,\varphi(1)|=|\varphi(mt)-\varphi(l)|\le \varphi(mt-l)\le C .
\]
Divide by $m$ and let $m\to\infty$; since $l/m\to t$, $\varphi(t)=t\,\varphi(1)$. For $t<0$, evenness gives
$\varphi(t)=\varphi(-t)=|t|\varphi(1)$.
The implications (c)$\Rightarrow$(a), (c)$\Rightarrow$(d) and (a)$\Rightarrow$(b) are clear.

\proofstep{(b)$\Rightarrow$(a)} Let $\varphi\le M$ on $[\alpha,\beta]$ and $\delta=\beta-\alpha$.
For $0\le s\le\delta$, $\varphi(s)\le \varphi(\alpha+s)+\varphi(-\alpha)\le2M$. Choose an integer
$m\ge1/\delta$. For $t\in[0,1]$, $t/m\in[0,\delta]$, so $\varphi(t)=m\,\varphi(t/m)\le2mM$.

\proofstep{(d)$\Rightarrow$(b)} The measurable sets $\{t\in[0,1]:\varphi(t)\le M\}$, $M\in\mathbb N$,
cover $[0,1]$, so one of them, $S$, has positive measure. Write $|\,\cdot\,|$ for Lebesgue measure.
Cover $S$ by intervals of total length $<4|S|/3$.
Some interval $I$ satisfies $|I\cap S|>3|I|/4$ by subadditivity.
Put $\eta=|I|/2$. If $|h|<\eta$, then
\[
 |I\cup(I+h)|=|I|+|h|<2|I\cap S|.
\]
Thus $I\cap S$ meets its translate by $h$, and
$S-S\supseteq(-\eta,\eta)$. Now
$\varphi(s-s')\le \varphi(s)+\varphi(s')\le2M$ for $s,s'\in S$. Hence $\varphi\le2M$ on $[0,\eta/2]$.

\proofstep{The last assertion}
If $\varphi$ is monotone on $[0,1]$ it is bounded there by $\max(\varphi(0),\varphi(1))$. If it is
continuous at $t_0$ it is bounded near $t_0$, which is (b).
\end{proof}

\begin{remark}\label{rem:steadyforms}
Fix $a,u_2,\dots,u_d\in E$ and put $d_a(t)=N_0\big(F(ta)\prod_{j\ge2}F(u_j)\big)$.
Then $\varphi=d_a$ satisfies the hypotheses of Lemma~\ref{lem:steadyforms}, as in the proof
of Proposition~\ref{prop:powercriterion}.
\begin{itemize}
\item Subadditivity uses the positivity in~(N), which is~(P) there:
$P(sa)+P(ta)-P((s+t)a)$ is effective and the $F(u_j)$ are convex.
\item Evenness uses the relation $[\varphi]=0$ for linear functions $\varphi$, which
gives $[P(-x)]=[P(x)]$.
\item Integer homogeneity uses $P(mx)=mP(x)$ together with additivity of
evaluation.
\end{itemize}
So~\eqref{eq:steady} for $(a,u)$ is equivalent to each of (b)--(d). Each of these
conditions still refers to the real structure of $E$.
\end{remark}

\begin{proposition}\label{prop:steadynogo}
Call a family of hypotheses on pairs $(E,N_0)$ \emph{additive} if it holds for
$(E,N_0\circ\sigma_*)$ whenever it holds for $(E,N_0)$, for every automorphism
$\sigma$ of the abelian group $E$. Here $\sigma_*$ is the induced automorphism of
$\mathcal C(E)$, with $\sigma_*[D]=[D\circ\sigma^*]$ and $\sigma^*G=G\circ\sigma$.
The \emph{polytope clause} is the hypothesis of Corollary~\ref{cor:localgl} on the
data $E_A$, $\Sigma_A$, $c_A$ for finite $A\subset E$; it does not
contain~\eqref{eq:steady}.
Let $\mathcal H$ be an additive family that contains~(N). Suppose $(E,N_0)$ satisfies $\mathcal H$,
and $N_0(F(a)\prod_{j\ge2}F(u_j))>0$ for some $a,u_j\in E$. Then some pair
$(E,N_0')$ satisfying $\mathcal H$ violates~\eqref{eq:steady} for these $a,u_j$.
Conditions~(N), (C1)--(C6) and the polytope clause of Corollary~\ref{cor:localgl} are
additive. Condition~\eqref{eq:steady} is not.
\end{proposition}

\begin{proof}
\proofstep{Reduction}
If $N_0$ violates~\eqref{eq:steady} for $(a,u)$, take $N_0'=N_0$. Otherwise
Lemma~\ref{lem:steadyforms} and Remark~\ref{rem:steadyforms} give
$d_a(s)=|s|c$ for all real $s$, where $c=d_a(1)>0$.

\proofstep{A $\Q$-linear bijection of $\R$}
Write $E=\R a\oplus E'$ as real vector spaces and $u_j=b_ja+e_j$ with $b_j\in\R$,
$e_j\in E'$. Let $S=\operatorname{span}_\Q\{1,b_2,\dots,b_d\}\subset\R$. Since $S$
is countable, it has a nonzero $\Q$-complement $T$ in $\R$. Let $\tau:\R\to T$ be
the $\Q$-linear projection along $S$, so $\tau$ vanishes on $S$, and put
$L(x)=x+\tau(x)$. Then $L(s+t)=s+2t$ for $s\in S$, $t\in T$,
so $L$ is a $\Q$-linear bijection of $\R$.

If $|\tau|$ were bounded on $[0,1]$, Lemma~\ref{lem:steadyforms}
applied to $|\tau|$ would give $|\tau(x)|=|x|\,|\tau(1)|=0$ by
additivity of $\tau$, contradicting $T\ne0$.
Thus $\tau$ is unbounded on $[0,1]$.

\proofstep{The twisted functional}
Define $\sigma(xa+e')=L(x)a+e'$, so that $\sigma$ is the identity on $E'$. Then
$\sigma$ is an additive bijection of $E$, $\sigma(u_j)=u_j$ because $L(b_j)=b_j$,
and $\sigma(ta)=L(t)a$. Put $N_0'=N_0\circ\sigma_*$. It satisfies $\mathcal H$, and
\[
N_0'\Big(F(ta)\prod_{j\ge2}F(u_j)\Big)=d_a(L(t))=|L(t)|\,c\ \ge\ (|\tau(t)|-1)\,c ,
\]
which is unbounded on $[0,1]$.

\proofstep{Additivity of the listed conditions}
Effective, convex
and dominated divisors, and the vertices of $H$, are defined through the set of
additive evaluations, which $\sigma^*$ permutes. The realizations of (C1)--(C6)
are transported along $\sigma$. For the polytope clause of Corollary~\ref{cor:localgl}, use
$\sigma^{-1}(E_{\sigma A})$ with the transported polytope system.
This construction uses only the $\Q$-space $E_A$ and rational
polytopes in $E_A\otimes\R$.
\end{proof}

\begin{remark}\label{rem:steadyhonest}
The conclusion~\eqref{eq:signedgl} of Theorem~\ref{thm:signedgl} is itself
additive. It involves only convex and effective divisors, domination, real combinations
of their classes, an identity in $\mathcal C(E)$ and values of $N_0$, and all of
these are defined through additive evaluations. So if $N_0$ satisfies
Theorem~\ref{thm:signedgl}, then so does the twisted $N_0'$ of
Proposition~\ref{prop:steadynogo}, even though $N_0'$ violates~\eqref{eq:steady}.
Proposition~\ref{prop:steadynogo} therefore shows only that~\eqref{eq:steady}
cannot be \emph{derived} from additive hypotheses. It does not show that
Theorem~\ref{thm:signedgl} needs~\eqref{eq:steady}.
\end{remark}

\begin{corollary}\label{cor:steadystructure}
Let $(E,N_0)$ satisfy~(N) and the polytope clause of Corollary~\ref{cor:localgl}. Suppose
the abelian group $E$ carries some real vector space structure $\star$ for
which~\eqref{eq:steady} holds; equivalently, by Lemma~\ref{lem:steadyforms}, for
which $N_0\big(F(t\star a)\prod F(u_j)\big)=|t|\,N_0\big(F(a)\prod F(u_j)\big)$ for
all $a,u_j$ and all real $t$. Then~\eqref{eq:signedgl} holds for all data as in
Theorem~\ref{thm:signedgl}.
\end{corollary}

\begin{proof}
Any real structure on $E$ restricts to the unique $\Q$-structure of the uniquely
divisible group $E$. So~(N) and the polytope clause of Corollary~\ref{cor:localgl},
which are additive, are unchanged when $E$ is given the structure $\star$. Together
with~\eqref{eq:steady} for $\star$, they are the hypotheses of
Theorem~\ref{thm:signedgl} for $(E,\star)$. The real structure enters the
proof of Theorem~\ref{thm:signedgl} only through
Proposition~\ref{prop:powercriterion}, and there only through the classes
$F_c(ta)$ of real multiples in the function $d_a(t)$ of its proof, which become
$F_c(t\star a)$. The copy hypotheses, the cone bounds of Step~3 and the
identity~\eqref{eq:errorlist} involve only sums and rational multiples of divisors.
Theorem~\ref{thm:signedgl} for $(E,\star)$ gives~\eqref{eq:signedgl}. Neither the
data nor the conclusion~\eqref{eq:signedgl} refers to $\star$.
\end{proof}

\begin{remark}
Corollary~\ref{cor:steadystructure} replaces~\eqref{eq:steady} by the
weaker, additive condition that \emph{some} real structure $\star$ on $E$ makes
every function $x\mapsto N_0\big(F(x)\prod F(u_j)\big)$ $\star$-homogeneous.
Every twist $N_0\circ\sigma_*$ of a steady $N_0$ satisfies it, with $\star$
transported by $\sigma$.

We do not know whether it follows from~(N) and the polytope clause of
Corollary~\ref{cor:localgl}. A
necessary condition is that for every $u$ and every $x$ with
$p_u(x):=N_0(F(x)\prod F(u_j))>0$,
\[
 [0,\infty)\,p_u(x)\subseteq p_u(E).
\]
In particular $p_u(E)$ is uncountable. This rules out, for example,
any $p_u$ of the form $|\lambda|$ with $\lambda:E\to\Q$ additive and nonzero.
Whether a functional of that kind is compatible with the polytope systems of
Corollary~\ref{cor:localgl} is not settled here. The existence of $\star$ remains open.
\end{remark}

\subsection{What remains assumed}\label{sec:c12-assumed}

\sectionopening{In this subsection, we list the remaining hypotheses
of this section (Remark~\ref{rem:c12-assumed}).}

Proposition~\ref{prop:mixedgl} and Theorem~\ref{thm:copiesgl} prove items
(2), (3) and (4) of the list after Corollary~\ref{cor:copytopnull} for
polytope systems on the realization. These are the positivity~(P)
(Proposition~\ref{prop:mixedgl}), the condition~\eqref{eq:copycompat},
and the clauses~\eqref{eq:powertop}, \eqref{eq:rawline} (unrestricted),
\eqref{eq:tropical} and the pull-back homomorphisms.

\begin{remark}\label{rem:c12-assumed}
This section applies:
\begin{enumerate}
\item the existence of an admissible polytope system with central weights on
the realization or a countable ultrapower of it, satisfying
\eqref{eq:polyup15}, \eqref{eq:polylow15} for the given $N_0$ and
Hypothesis~\ref{hyp:growth40}. For real index spaces this means one such
system for each finite subset of $E$, as in Corollary~\ref{cor:localgl};
\item domination of the data by $H$ and effectivity of the $D_a$ (the
hypotheses on the data in Theorem~\ref{thm:signedgl}); Step~3 of its proof
derives the cone bounds of Hypothesis~\ref{hyp:models}(2) from these;
\item the choice of the initial algebra: $\mathcal C(E)$, or for fixed
finite-dimensional $E$ its quotient by $I_{\rm all}(\mathcal A_\Sigma)$.
The classes $x$, $S_0$, $D_j$, $L_{ji}$ and the
identities~\eqref{eq:errorlist} must be defined there. Class
relations of an abstract algebra beyond these are not covered.
\end{enumerate}
Hypothesis~\ref{hyp:hardnd} holds for the coefficient
rings in question by Proposition~\ref{prop:hardrealnd}.
Condition~(P) is derived. The bound~\eqref{eq:steady} is derived for
rational $t$ (Proposition~\ref{prop:c12-rational}) and applied as (I5)
for real $t$.
\end{remark}

\paperpart{From graded diagrams to the grid comparison}\label{part:diagrams}

\section{Finite tests and compatible tuples}\label{sec:grp10}

\sectionopening{In this section, we reduce the vanishing of a
numerical functional on a stage to the construction of a diagram of
graded modules with small errors in finitely many degrees, and we
construct such diagrams from compatible tuples. In
Subsection~\ref{sec:finite31} we attach finite tests to graded
modules through one auxiliary variable
(Lemma~\ref{lem:comparison31}). In
Subsection~\ref{sec:c13-criterion} we show that the endpoint
conditions survive this passage and obtain a criterion in the degrees
$0,\ldots,b$ (Theorem~\ref{thm:window31}), using
Corollary~\ref{cor:cubesupport}. In Subsection~\ref{sec:tuple32} we
bound the errors of the restriction maps of tuples
(Proposition~\ref{prop:face32}) and pass from approximate actions to
exact ones. In Subsection~\ref{sec:c13-pairs} we deduce the
hypotheses of Theorem~\ref{thm:window31} from a system of
two-coordinate relations (Theorem~\ref{thm:pairs32}). This system is
weakened in Section~\ref{sec:grp11}.}

\subsection{Finite tests attached to graded modules}
\label{sec:finite31}

\sectionopening{In this subsection, we give the finite comparison
needed for Corollary~\ref{cor:cubesupport}; note that a graded module
with finite pieces can have infinite cohomology on its charts. We
allow an arbitrary object on the target side of the cut construction
of Subsection~\ref{sec:rough22} (Lemma~\ref{lem:extend31}). The only
part of its image which has to be finite is a truncation in a diagram
category. We adjoin one variable (Lemma~\ref{lem:aux31}), restrict
back to the original category (Lemma~\ref{lem:restrict31}) and
compare finite lists of arrows (Lemma~\ref{lem:comparison31}). These
results are used in Subsection~\ref{sec:c13-criterion}.}

\subsubsection{A finite approximation from below}

Use the notation and hypotheses of
Theorem~\ref{thm:cut22}, in particular
$\mathcal L_t,\mathcal V_t$ in $\mathcal D$,
$\mathcal A_t,\mathcal W_t$ in $\mathcal M$,
and $0\le\eta\le1$. Write $\mathsf F\dashv U$
for the adjunction.

\begin{lemma}\label{lem:extend31}
Suppose $N\in\mathcal M$ and there is a map
$i:B\to UN$ with $B\in\mathcal D_f$ and
$C(i)\in\mathcal V_{r+\eta}$. Then there is
a triangle
\[
            A\longrightarrow N\longrightarrow Q,\qquad
    A\in\mathcal A_r\cap\mathcal M_f,\qquad
    Q\in\mathcal W_r .
\]
It is functorial on the full subcategory of
such $N$ in the sense of the low cut and
its natural map. Moreover $UA\to UN$ factors
as $UA\xrightarrow{k}B\xrightarrow{i}UN$
with $k$ unique, and $C(k)>_\tau r$. This factorization is natural
for squares on $i$ induced by the given maps
of $N$ and compatible maps of $B$.
\end{lemma}

\begin{proof}
For $Y\in\mathcal L_{r+\eta}$, right orthogonality gives
\[
 \operatorname{Hom}(Y,C(i)[-1])=\operatorname{Hom}(Y,C(i))=0,
 \qquad
 i_*:\operatorname{Hom}(Y,B)\xrightarrow{\sim}\operatorname{Hom}(Y,UN).
\]

In Lemma~\ref{lem:great22} take
$t=r$ and use the maps $y:Y\to B$ with
$Y\in\mathcal L_{r+\eta}$ such that $iy$ factors
through $Ua$ for some $a:A'\to N$ with
$A'\in\mathcal A_r$. This class is closed under
sums, including the empty sum. If $yu$ belongs
to it and $C(u)\in\mathcal L_r$, then
$Y\in\mathcal L_{r+\eta}$ by extension. The
factorization of $iyu$ through $Ua$ implies that
the composite of $iy$ with $UN\to UC(a)$ factors
through $C(u)$. Take the adjoint
$\mathsf F C(u)\to C(a)$ of the resulting map.
The fiber of $N$ mapping to the cone of this
adjoint is an extension of $\mathsf F C(u)$ by
$A'$, hence is in $\mathcal A_r$. As in the
proof of Theorem~\ref{thm:cut22}, the composite
of $iy$ with $U$ of the map into this last cone
vanishes by adjunction. Thus $y$ belongs to the
class.

Lemmas~\ref{lem:great22} and~\ref{lem:factors22}
now give a dominating $j:J\to B$ in the class
with $J$ finite and $C(j)>_\tau r$. Then
$C(ij)\in\mathcal V_r$ by the cone triangle. Consequently $Ua$ factors uniquely
through $ij$ for every such $a$. Indeed first
lift to $B$ and then factor by domination.
Uniqueness uses $C(ij)[-1]\in\mathcal V_{r+\pi}$.

Apply the telescope construction in the proof
of Theorem~\ref{thm:cut22} to $ij$. Its hypotheses
are exactly that this map factors through one
$Ua$ and that every $Ua$ factors uniquely through
it. Indeed these give $s_0,P_0$ with $P_0s_0=1$,
and the successive cones killing $1-s_nP_n$
use only the free turn bound and adjunction.
The telescope gives $A\in\mathcal A_r$ with
$UA\simeq J$ over $UN$, hence $A$ is finite.
This proves the triangle and identifies the
map into $B$ with $j$. For any other such
triangle the last term and its shift by $[-1]$
are right orthogonal to $\mathcal A_r$, so
every arrow of targets induces a unique arrow
of the first terms over it. This proves
functoriality, including linearity in the
presence of linear structures. The uniqueness
of the lift to $B$ proves the last assertion.
\end{proof}

\subsubsection{One extra variable}

Fix a stage $(G,h)$ of \S\ref{sec:tests27}
with $d+1$ vertices. Let $x_0,\ldots,x_d$ be
the corresponding sections in degree $h$.
Use the nonnegative graded ring and its central
polynomial extension
\[
           C=\bigoplus_{n\ge0}\mathcal A(nh),
                     \qquad \widehat C=C[t],\quad \deg t=1.
\]
These are graded direct sums, with separate
copies for different degrees. On $C$ use the
list $\mathbf x=(x_0,\ldots,x_d)$, and on
$\widehat C$ the list $(\mathbf x,t)$, all
of degree one. For a complex of graded modules
write $K_{\mathbf x}$ for the nonempty
restriction complex and $K^+_{\mathbf x}$ for
the augmented complex with original object in
restriction degree zero. Its vanishing in
cohomology means the augmentation into
$K_{\mathbf x}$ is a quasi-isomorphism.

For a nonnegatively graded $C$-module $M$ form
$\widehat M=M[t]$ with the total grading.
Say $M$ has no common kernel if
\[
 \ker\big(\mathbf x:M_j\to M_{j+1}^{\,d+1}\big)=0
 \qquad(j\ge0).
\]

\begin{lemma}\label{lem:aux31}
In every integer degree $n$ there is a natural
quasi-isomorphism
\[
      (K^+_{\mathbf x,t}(\widehat M))_n
        \simeq\bigoplus_{j>n}(K^+_{\mathbf x}(M))_j[-1].
\]
If $M$ has no common kernel then, for $n\ge0$,
\begin{equation}\label{eq:zero31}
       H^0(K_{\mathbf x,t}(\widehat M)_n)
            \simeq\widehat M_n
            =\bigoplus_{j=0}^{n} M_j t^{n-j}.
\end{equation}
If in addition $M_j\to K_{\mathbf x}(M)_j$
is a quasi-isomorphism for $j>n$, then
$H^q(K_{\mathbf x,t}(\widehat M)_n)=0$ for all $q\ge1$.
The algebra $\widehat C$ itself has the
augmentation quasi-isomorphism for all $n\ge0$.
\end{lemma}

\begin{proof}
Group the augmented terms according to whether
they involve the localization at $t$. This
gives two columns with horizontal arrow
\[
    K^+_{\mathbf x}(M)[t]\longrightarrow
                    K^+_{\mathbf x}(M)[t,t^{-1}],
\]
putting the second column one degree higher,
with the total complex signs. Indeed localization
at any of the $x_i$ commutes with forming
these sums by powers of $t$. In total degree
of grading $n$, separate by the exponent $n-j$
of $t$. For $j\le n$ the arrow is the identity,
so this part contracts. The remaining summands
occur only in the second column, as claimed.

If $v\in M_j$ restricts to zero on every chart, choose
$n_i\ge1$ with $x_i^{n_i}v=0$. Then
\[
 x_0^{a_0}\cdots x_d^{a_d}v=0
 \qquad\Big(a_i\ge0,\ \sum_i a_i=\sum_i n_i\Big),
\]
since some $a_i\ge n_i$. Injectivity of the tuple of maps at
each successive grade implies it is zero,
by descending the degree of such monomials
one step at a time. Hence $H^0(K^+_{\mathbf x}
(M)_j)=0$ for $j\ge0$. The splitting gives zero
in degrees zero and one of the augmented complex
for $\widehat M$ when $n\ge0$, proving
\eqref{eq:zero31}. The remaining vanishing
is immediate from the same splitting. For $C$
use \eqref{eq:regular19} in every grade $j\ge1$.
Discarding negative grades of the original
ray algebra has no effect on any localized
piece, since fractions can be represented with
arbitrarily high numerator degree.
\end{proof}

\subsubsection{Categories and the restriction to the original category}

Use for either ring the category of graded
complexes with commuting coefficient action,
localized by the null condition on the restriction
complex at every twist, as in
Proposition~\ref{prop:compare27}. Use
$\mathcal M_C,\mathcal M_{\widehat C}$ for the
two categories. In each let $D+1$ be the number
of listed sections, so $D=d$ for $\mathcal M_C$
and $D=d+1$ for $\mathcal M_{\widehat C}$. Use size
\[
         n_1(E)=\sum_{a=0}^D\sum_j h^j(E(a))
\]
and the finite part defined by this sum and
bounded cohomological range. Here $h^j$ means
the cohomology length of the appropriate
restriction complex. We record explicitly the
application of the earlier category construction
to these rings.

For $0<\eta\le1/160$ these categories admit
the adjunction and estimates of
\S\S\ref{sec:tests27}--\ref{sec:exact28},
with $\tau,\rho,\sigma$ and the integer twists,
using $D$ in place of $d$ and
\begin{equation}\label{eq:choice31}
               y=4D(2D+1)/\eta,\qquad
               c\in\mathbb Z,\quad c>2Dy/\eta,\qquad
               z=c/2+\ii y .
\end{equation}
We check the applicability.
\begin{enumerate}
\item Use the $D+1$ sections for the polynomial
ring map in \S\ref{sec:ray19}. The resolution
of Theorem~\ref{thm:resolve19} uses only the
regularity \eqref{eq:regular19}, verified above
for both algebras, and chart modules on projective
space. The verifications of the composition and
the adjunction, in particular
Theorem~\ref{thm:box21} and Lemma~\ref{lem:free27},
therefore apply.
\item On each nonempty localization one of the
listed sections is a central unit of degree one.
This gives units in every integral degree.
Twists preserve the null and finite conditions by
the same line argument as in Lemma~\ref{lem:local27}.
Alternatively use the Koszul recurrence of
Corollary~\ref{cor:control28} in both directions,
omitting the first or the last term. In
Proposition~\ref{prop:compare27} the evaluation
and inverse using compatible sections now use
only degrees in $\mathbb Z$. The proof by
clearing denominators is unchanged. This gives
the required comparisons for the categories of
graded complexes.
\item The free turn estimate and the reference
bounds therefore apply as in
Corollary~\ref{cor:apply27}. In
Lemma~\ref{lem:converge28} one uses the same
finite Koszul complexes with these sections.
Consequently Theorem~\ref{thm:exact28} applies,
including \eqref{eq:compare28} with $n_1$,
and the constants depend only on $D,\eta,c$.
\end{enumerate}

Identifying $\mathcal M_C$ with the original
$\mathcal M$ is especially simple. The degree
zero ring on an intersection indexed by $J$
consists of fractions with numerators in
$\mathcal A(m|J|h)$ over $(\prod_{i\in J}x_i)^m$.
It is the same ring on both sides. The terms
of twist $a$ on the ray and of twist $ah$ in
the original category likewise agree by allowing
arbitrarily large $m$. Consequently both graded
descriptions give the same chart category with
the same null class. Passing a graded module to
its nonnegative ray leaves every such chart
module unchanged. The comparison respects
multiplication by any central section of degree
$h$.

\begin{lemma}\label{lem:restrict31}
There is a linear exact functor
$\Phi:\mathcal M_{\widehat C}\to\mathcal M_C$
intertwining the integer twists and central
multiplications from $C$. It sends $\widehat M$
to $M$, preserves finiteness, and satisfies on
the finite parts
\begin{equation}\label{eq:restrict31}
                   m_\sigma(\Phi E)\le C_1 m_{\widehat\sigma}(E)
\end{equation}
for a constant depending only on $d$ and the
two choices of phase parameters. The left side
may use the stability on the original tests.
\end{lemma}

\begin{proof}
Before localization use the complex of graded
$C$-modules
\[
                 \Phi E=\operatorname{Cone}
                          \big(t:E(-1)\longrightarrow E\big).
\]
This is totalization with a two-term factor,
followed by forgetting the $t$-action.

More
explicitly the factor is the right
$\widehat C$-module complex
$[\widehat C(-1)\xrightarrow{t}\widehat C]$
in degrees $-1,0$, also a left $C$-module.
Tensoring it with complexes respects homotopies
and takes cone triangles to cone triangles, by
the usual sign $(-1)^i$ on the shifted complex in
factor degree $i$. All the stated compatibilities
on complexes follow from centrality.

On the cone before forgetting $t$, the
projection from the full restriction complex
to that for $\mathbf x$ is a quasi-isomorphism
at each twist. Its kernel is filtered by the
terms containing $t$ among the localized
variables. Each such term is a contractible
cone since $t$ is inverted. Hence
\[
  h^j((\Phi E)(a))
       \le h^j(E(a))+h^{j+1}(E(a-1)),
\]
using the full restriction complex on the right.
This proves preservation of null objects, hence descent, and gives
\[
 n_1(\Phi E)\le\sum_{a=0}^d\sum_j
 \big(h^j(E(a))+h^{j+1}(E(a-1))\big).
\]

The term $\sum_j h^{j+1}(E(-1))$ is bounded by a fixed
multiple of $n_1(E)$ by the Koszul recurrence
with the first term omitted. In detail, take
the full complex starting at $-1$ and ending at
$d+1$. The first term is, up to shift, the
complex of the remaining terms, with a finite
filtration by twists $0,\ldots,d+1$ of total
multiplicity $2^{d+2}-1$. The same argument
preserves a bounded range of cohomological
degrees. Thus \eqref{eq:restrict31} follows
from the mass comparisons. Finally the exact sequence
\[
 0\to\widehat M(-1)\xrightarrow{t}\widehat M\to M\to0
\]
gives $\Phi\widehat M\simeq M$.
\end{proof}

\subsubsection{The comparison for a finite list of arrows}

On both the original and auxiliary categories
use \eqref{eq:choice31}, with $D=d$ and $D=d+1$
respectively, fixing $\eta=1/160$ and the
smallest allowed $c$ in each. In what follows
$D,c,z$ refer to the auxiliary choice. Set $b=c+D$.
Let $M$ run through nonnegative graded
$C$-modules with no common kernel and
$L(M_j)<\infty$ for $0\le j\le b$.
Write $Y_M$ for $\widehat M$ in
$\mathcal M_{\widehat C}$. For arrows $f:M\to N$
define
\begin{equation}\label{eq:err31}
       e(f)=\sum_{j=0}^b
                 (L(\ker f_j)+L(\operatorname{coker} f_j)).
\end{equation}

\begin{lemma}\label{lem:comparison31}
There are functorial maps $a_M:A_M\to Y_M$
with $A_M$ finite and $U C(a_M)\in\mathcal V_3$.
For any $N_0$ designated arrows in a finite
diagram there is a common $u\in[2/5,3/5]$
such that for $Z_M=L^{\widehat\sigma}_u A_M$
we have
\begin{equation}\label{eq:arrow31}
        m_\sigma\big(\operatorname{Cone}(\Phi Z_f)\big)
                         \le C_{d,N_0}\,e(f)
\end{equation}
on those arrows. If $M_j\to K_{\mathbf x}(M)_j$
is a quasi-isomorphism for all $j\ge0$, then
the natural $Z_M\to Y_M$ is an isomorphism.
\end{lemma}

\begin{proof}
\proofstep{The truncation}
Use the diagram equivalence of \S\ref{sec:angles26}
after twisting $UY_M$ by $c$ on every
coordinate. This gives the cube of cohomology
complexes at $c\mathbf 1+e$. Truncate in
cohomological degrees $\le0$ in this diagram
category, then transport back, obtaining
\[
                         i_M:B_M\longrightarrow UY_M.
\]
The degree truncations descend on the whole
category because a denominator is an isomorphism
on cohomology in the length quotient. The
orthogonality proof of \S\ref{sec:diagrams25}
by fractions and truncations also needs no
finiteness of the high object.

There are no negative degrees of cohomology in
the translated diagram, by
\eqref{eq:coind21} and the restriction complex
for the module $\widehat M$. At vertex $e$,
the truncation therefore has just degree zero
cohomology
\[
          \bigoplus_{j=0}^D
             \left(\bigoplus_{k=0}^{c+j}M_k t^{c+j-k}
                        \right)^{a_{e,j}}
\]
by \eqref{eq:zero31}. This is a statement about
individual evaluations, natural in $M$. It does
not require diagonalizing the arrows of the cube.
Thus $B_M$ is finite. For the induced map
$B_f$ we obtain
\begin{equation}\label{eq:B31}
   m_\tau(\operatorname{Cone}(B_f))
        \le 2^D D!\max(|1+c-z|,|z-c|)^D e(f).
\end{equation}
Indeed the degree-zero calculation gives at vertex $e$
\[
 \sum_i h^i(\operatorname{Cone}(B_f)_e)
 =\sum_{j=0}^D a_{e,j}\sum_{k=0}^{c+j}
   \big(L(\ker f_k)+L(\operatorname{coker} f_k)\big)
 \le D!\,e(f),
\]
since $c+j\le b$ and $\sum_j a_{e,j}=D!$. Use \eqref{eq:mass25}
at $z-c$ on the translated diagram, which gives
the same mass by Theorem~\ref{thm:twist26} and
the charge comparison in its proof.

\proofstep{The finite approximation}
Every finite object $\le_\tau 3+\eta$ has
cohomology in degrees $\le0$ in these same
translated coordinates. In fact at $z-c$ we
have $D\arg(1+c-z)>-\eta$ and therefore the
degree upper bound is $3+2\eta<\pi$ by
\eqref{eq:low25}. It follows that
$C(i_M)\in\mathcal V_{3+\eta}$, by the above
orthogonality and the generator test defining
$\mathcal V$. Lemma~\ref{lem:extend31} with
$r=3$ gives $a_M$ and a natural map
$UA_M\to B_M$ with cone $>_\tau3$.

\proofstep{The common cut}
Apply Proposition~\ref{prop:low} with the
stabilities $\widehat\sigma,\tau$ and these
squares. The phase errors are at most $\eta$ by
\eqref{eq:lo28}, \eqref{eq:hi28},
\eqref{eq:high22} and \eqref{eq:low22},
and $c_0=1$ works by \eqref{eq:mass28}.
If $e(f)=0$, the same proof gives
$L_{3/4}^{\widehat\sigma}\operatorname{Cone}(A_f)=0$
before selecting the common cut. Hence the
induced cut arrow is an isomorphism throughout
the required range. Apply the simultaneous
estimate to the other arrows, then
\eqref{eq:restrict31}, to obtain \eqref{eq:arrow31}
with
\[
    C_{d,N_0}=16(30N_0+1)C_1\,
           2^D D!\max(|1+c-z|,|z-c|)^D .
\]

\proofstep{The case of exact augmentations}
In the last case of the lemma, $UY_M$ is
finite and has cohomology in degree zero on
the original unit cube by Lemma~\ref{lem:aux31}
and \eqref{eq:coind21}. Thus $UY_M\le_\tau\eta$
by \eqref{eq:low25} at $z$. The cone of
$Ua_M$ is then both $>_\tau3$ and
$\le_\tau3$, the latter by rotation since
$UA_M\le_\tau3+\eta$. Therefore $a_M$ is
an isomorphism as $U$ detects zero.
Moreover $Y_M\le_{\widehat\sigma}2\eta$ by
\eqref{eq:low22} and \eqref{eq:lo28}. Any of
the indicated cuts leaves it unchanged.
\end{proof}

\subsection{Endpoint conditions and a criterion in finite degrees}
\label{sec:c13-criterion}

\sectionopening{In this subsection, we show that the endpoint
identities survive the comparison of Subsection~\ref{sec:finite31}
(Lemma~\ref{lem:c13-survival}). We then deduce a criterion for the
vanishing of a numerical functional which uses errors only in the
degrees $kh$, $0\le k\le b$ (Theorem~\ref{thm:window31}). It is
proved with Corollary~\ref{cor:cubesupport}. Its hypotheses are
produced from compatible tuples in Subsections~\ref{sec:tuple32}
and~\ref{sec:c13-pairs}.}

\subsubsection{Survival of the endpoint conditions}

Suppose now the coefficient ring is an algebra
over a field $K$ of characteristic zero. Use
the natural $K$-linear structure.

\begin{lemma}\label{lem:c13-survival}
Let $x,y$
be central sections in $C_1$ and let $b_M$
be an endomorphism of a graded module as in
Lemma~\ref{lem:comparison31}. Assume
\[
                  p(b_M)=0,\qquad y_M=x_M b_M
\]
for $p\in K[X]$, the multiplications going to
the degree-one twist. The same assertions hold
simultaneously for any list of such pairs with
the same $b_M$. Then the induced endomorphism
on $\Phi Z_M$ satisfies the same conditions.
\end{lemma}

\begin{proof}
Scalar multiplication on complexes
descends to fractions and the comparison maps
and cuts are linear by their uniqueness. The
graded endomorphism therefore induces one on
$Z_M$ killed by $p$. Its multiplication
identities hold after composing with
$Z_M(1)\to Y_M(1)$. It suffices that, for
$Q$ the cone of $Z_M\to Y_M$,
\[
                     \operatorname{Hom}(Z_M,Q(1)[-1])=0.
\]

By the cone triangle, $Q$ has successive terms
$H^{\widehat\sigma}_u A_M$ and $C(a_M)$.
Their $U$-images belong to $\mathcal V_{u-\eta}$
and $\mathcal V_3$, respectively, by
\eqref{eq:hi28}, \eqref{eq:high22} and
Lemma~\ref{lem:comparison31}. Under $U$ the twist by one is the simultaneous twist
on the product of lines. Even for infinite objects,
$\mathcal V_v(\mathbf 1)\subseteq\mathcal V_{v-\eta}$. To see this, apply the inverse twist
to a finite test $\le_\tau v-\eta$ and use
$2D/y\le\eta$ in Theorem~\ref{thm:twist26},
where $y$ in the bound is the height in
\eqref{eq:choice31}. Thus $Q(1)[-1]\in
\mathcal W_{u-2\eta+\pi}\subseteq\mathcal W_u$.
But $Z_M\le_\rho u$ by \eqref{eq:lo28}, hence
belongs to $\mathcal A_u$ by the construction
of Theorem~\ref{thm:cut22}. This proves the
vanishing. Apply Lemma~\ref{lem:restrict31} to
pass the identities to $\Phi Z_M$.
\end{proof}

\subsubsection{A criterion entirely in finite degrees}

Return to the $s\ge1$ segments of
Lemma~\ref{lem:label19}. Take $h$ at a fixed
stage with each $I_i$ a summand, all required
divisors present and $b=c+d+1$ as above. Write
$u_i^0,u_i^1$ for the two endpoint sections
in degree $I_i$, using the zero endpoint
first.

A graded module in a $K$-linear abelian
category will mean an object at every grade
and a $K$-linear morphism for the action of
each homogeneous element to the corresponding
grade, rational linear in the element and
satisfying the unit and product identities.
Use a finite additive length on this category.
For a morphism $f$ write
$\operatorname{err}(f)=\ell(\ker f)+
\ell(\operatorname{coker}f)$.

\begin{theorem}\label{thm:window31}
Fix a numerical functional $\mu$ on
$\mathcal C(V)$, with $V$ the point group of
the filtered algebra. Suppose for every function
$\delta:\mathbb Z_{\ge0}\to(0,\infty)$ there
are a characteristic-zero field $K$, a small
$K$-linear abelian category as above and a
commuting $\{*,+,-\}^s$-diagram $N$ of $G$-graded
$\mathcal A^\#$-modules in it with the following
properties.
\begin{enumerate}
\item Writing $N_v(g)$ for a piece, we require
\[
 \ker\big((x_0,\ldots,x_d):N_v(jh)\to N_v((j+1)h)^{\oplus(d+1)}\big)=0
 \qquad(v\in\{*,+,-\}^s,\ j\ge0).
\]
\item The all-plus vertex has
$\ell(N_+(P))=\mu(e^{[P]})$ for every polytopal
$P\in G$. At each such $P$, for every $m\ge1$,
the augmented complex on the $m$-th powers of
the vertex sections as in
Proposition~\ref{prop:kos19} is exact.
\item For each $i$ there are disjoint finite
sets $J_i^+,J_i^-\subset K$. On each $N_v$
with sign $\epsilon$ in direction $i$ there is a
graded endomorphism $B$ such that
\[
          \prod_{\alpha\in J_i^\epsilon}(B-\alpha)=0,
              \qquad u_i^1=u_i^0 B
\]
as maps on that graded module.
\item There are nonnegative integers $r_i$
such that
\[
 r_i\ge |J_j^+|+|J_j^-|\quad(j<i),\qquad
 \operatorname{err}(f_{kh})\le\delta(r_i)
                  \quad(0\le k\le b)
\]
for each charged edge $f$ in direction $i$.
\end{enumerate}
Then for every expression $z$ in the divisors at this stage
such that $Az$ acts as zero on the test polynomials
at the stage, we have $\mu(z)=0$.
\end{theorem}

\begin{proof}
\proofstep{Change of coefficients}
The field, category, root sets and $r_i$ can all
depend on $\delta$. Apply Theorem~\ref{thm:enlarge20}
over $K$. The resulting exact linear functor
preserves kernels, cokernels, finite diagrams,
the endpoint identities, each stated length
and each finite exact complex. Thus we can
work over the allowed coefficient ring with
central $K$-action. The phase estimates are
independent of this ring.

\proofstep{The finite tests}
At vertex $v$ take the module
$M_v=\bigoplus_{k\ge0}N_v(kh)$ over $C$, in
the new coefficient modules. The first two
conditions give precisely the common kernel
and corner hypotheses in
Lemma~\ref{lem:comparison31}, by taking direct
limits of the finite exact complexes. For the
corner, discarding negative ray degrees has
no effect at any of the degrees used in the
augmented complexes at $kh$ with $k\ge0$.
Apply that lemma to the $3^s-1$ charged arrows.
We obtain a commuting diagram of finite tests
$E_v=\Phi Z_{M_v}$ in the original category,
with
\[
 m_\sigma(\operatorname{Cone}(E_f))
 \le C_{d,3^s-1}\sum_{k=0}^b\operatorname{err}(f_{kh})
 \le C_{d,3^s-1}(b+1)\delta(r_i)
\]
for every charged edge $f$ in direction $i$.
Its corner is the image of the original graded
corner, by the last assertion of that lemma,
Lemma~\ref{lem:restrict31}, and the identification
of the ray and the original chart categories.
At each polytopal twist $P\in G$ its cohomology
is the given piece in degree zero, by the exact
complexes and their direct limits. Thus
\[
          P_{E_+}(v)=\mu(e^{[v]}),\qquad
              n_h(E_+)=\sum_{j=0}^d\mu(e^{j[h]}).
\]
For the first equality interpolate at $g+nh$
for each $g\in G$ and all large $n$, then on
$G$ as in Theorem~\ref{thm:detect29}.

\proofstep{The endpoint identities}
For each $i$ take the $m_i$ vertex sections
$z_l$ of $h-I_i$. They form a list with no
common zero by Lemma~\ref{lem:vertex19}. On the
ray the pairs $z_l u_i^0,z_l u_i^1$ are central
sections of degree one, and they obey the same
endomorphism identities by assumption.
Lemma~\ref{lem:c13-survival} applies simultaneously
to them. Thus \eqref{eq:sep} holds on $E_v$ for
these multipliers and the given polynomial of
its sign. The two original endpoints have no
common zero by the same vertex lemma. By
Proposition~\ref{prop:rooted} and the polynomial
class argument of \S\ref{sec:cube}, the resulting
diagram is admissible with
\[
      R_i=m_i(|J_i^+|+|J_i^-|),\qquad
      \rho_i=m_*r_i,\qquad m_*=\max_j m_j .
\]
Indeed $\rho_i\ge R_j$ for all $j<i$. The
directions satisfy \eqref{eq:dir} by
Corollary~\ref{cor:control28}.

\proofstep{Conclusion}
Set $h_0(E)=(z(\partial)P_E)(0)$. As in the
proof of Corollary~\ref{cor:corner29}, its terminal
difference vanishes and
\[
 |h_0(E)|\le C m(E),\qquad h_0(E_+)=\mu(z),\qquad m(E_+)\le M .
\]
In the interpolation bound use the
generating polytopes of the stage, translating
by points as necessary. All constants here
are independent of $\delta$. For any error
function $\eps$ of Corollary~\ref{cor:cubesupport}
choose in advance
\[
          \delta(k)=\frac{\eps(m_* k)}
                         {(1+C_{d,3^s-1})(b+1)} .
\]
Then $m_\sigma(\operatorname{Cone}(E_f))\le\eps(\rho_i)$
for every charged edge $f$ in direction $i$. The corollary proves
the assertion. No uniform upper bound on the
$r_i$ is used.
\end{proof}

For a filtered module as in
Corollary~\ref{cor:corner29}, the exactness and
length conditions on the corner hold by
Proposition~\ref{prop:kos19}. The no common
kernel condition holds at every vertex given
by an action-stable subobject of tuples of
such filtered modules if the actions of vertex
units on the respective pieces are injective.
Indeed a single vertex section acts injectively
on the ambient tuples, by translation followed
by inclusion.

The remaining requirements concern
the compatible subobjects, the endomorphisms
over one field and the errors of the projection
maps. Theorem~\ref{thm:window31} requires, for each charged edge $f$ in direction $i$,
$\operatorname{err}(f_{kh})\le\delta(r_i)$ only for $0\le k\le b$.

\subsection{Tuples on faces and limits of approximate actions}
\label{sec:tuple32}

\sectionopening{In this subsection, we prepare a module construction
of the diagrams in Theorem~\ref{thm:window31}. The main point in
projecting from a face to one of its sides is to extend a tuple while
retaining the conditions along the other free directions. It suffices
that the new two-coordinate relations approximately preserve each
earlier relation separately (Proposition~\ref{prop:face32}). We prove
this directly with lengths, avoiding any splitting hypothesis on the
coefficient modules. We then pass from approximate actions to exact
ones in a quotient of sequences (Lemmas~\ref{lem:c13-induced}
and~\ref{lem:c13-localtest}). The construction itself is in
Subsection~\ref{sec:c13-pairs}.}

\subsubsection{Restriction of tuples to a face}

Let $H$ be a module of length one. We work
with a nonnegative real additive length $\ell$
on the subquotients of finite sums in use.
For submodules $A,B$ in a common module put
\[
          d(A:B)=\ell((A+B)/B)
                    =\ell(A/(A\cap B)).
\]

A relation is a submodule $R\subseteq H^2$
with coordinates $+,-$. For $K\subseteq H^J$
with $J$ finite and relations $R_j$, $j\in J$,
write
\[
  [K;(R_j)]=
     \{(x^+,x^-)\in K^2:
                    (x^+_j,x^-_j)\in R_j\text{ for all }j\}.
\]
Say the list preserves $K$ within $\varepsilon$
if for both coordinates $a$
\begin{equation}\label{eq:preserve32}
           \ell(K/\operatorname{pr}_a[K;(R_j)])
                   \le\varepsilon .
\end{equation}

When a single relation is used throughout we
mean the constant list. In particular, if $R$
preserves $H$ within $\varepsilon$, then
$\ell(H/\operatorname{pr}_a R)\le\varepsilon$ for $a=+,-$.
If also $\ell(R)\le1+\varepsilon$, additivity gives
\[
 \ell(\ker(\operatorname{pr}_a|_R))
 =\ell(R)-\ell(\operatorname{pr}_a R)
 \le (1+\varepsilon)-(1-\varepsilon)=2\varepsilon
 \qquad(a=+,-).
\]

\begin{lemma}\label{lem:local32}
Let $J_1,\ldots,J_{n_0}$ be subsets covering $J$,
let $K_l\subseteq H^{J_l}$, and
\[
 K=\{x\in H^J:\ x|_{J_l}\in K_l\ (1\le l\le n_0)\}.
\]
Suppose $\ell(R_j)\le1+\varepsilon$ and each $R_j$
preserves $H$ within $\varepsilon$, and that
$(R_j)_{j\in J_l}$ preserves $K_l$ within $\varepsilon$
for $1\le l\le n_0$. Then
the error of either projection
$[K;(R_j)]\to K$ satisfies
\begin{equation}\label{eq:local32}
   \ell(\ker)+\ell(\operatorname{coker})
        \le \left(2|J|+\sum_l(1+2|J_l|)\right)\varepsilon.
\end{equation}
\end{lemma}

\begin{proof}
Fix the sign $a$ and write $a'$ for the other sign. Put
$Z_j=\ker(\operatorname{pr}_a|_{R_j})$. Then
\[
 \ker(\operatorname{pr}_a|_{[K;(R_j)]})\hookrightarrow\prod_{j\in J} Z_j,
 \qquad \sum_{j\in J}\ell(Z_j)\le2|J|\varepsilon .
\]
For the image, put
\[
 K^0=\{x\in K:x|_{J_l}\in\operatorname{pr}_a[K_l;(R_j)_{j\in J_l}]
                         \text{ for every }l\}.
\]
Since
$K/K^0\hookrightarrow\bigoplus_l K_l/\operatorname{pr}_a[K_l;(R_j)_{j\in J_l}]$,
we get $\ell(K/K^0)\le\sum_l\varepsilon$. Since the $J_l$ cover $J$,
each coordinate of $x\in K^0$ lifts separately. Hence
\[
 D=\{z\in\prod_{j\in J}R_j:\operatorname{pr}_a z\in K^0\}
 \xrightarrow{\operatorname{pr}_a}K^0
\]
is surjective. For each $l$ let
$\psi_l:D\to H^{J_l}/K_l$ send $z$ to
$(\operatorname{pr}_{a'}z)|_{J_l}\bmod K_l$.
Subtract a local lift of $(\operatorname{pr}_a z)|_{J_l}$.
The difference belongs to $\prod_{j\in J_l}Z_j$, so
\[
 \ell(\operatorname{im}\psi_l)\le2|J_l|\varepsilon,\qquad
 \ell\Big(D\Big/\bigcap_l\ker\psi_l\Big)\le\sum_l2|J_l|\varepsilon .
\]
The image of this intersection in $K^0$ has at most the same colength
and lifts into $[K;(R_j)]$. Adding the three bounds gives~\eqref{eq:local32}.
\end{proof}

Fix $m\ge1$, $M\subseteq H^m$ and
$\kappa\in\{+,-\}^s$. For each direction $i$
let $R_{i,\kappa}$ be a relation depending only
on $\kappa_1,\ldots,\kappa_{i-1}$. Write
$\kappa[j=a]$ for replacement of the $j$-th
sign. For $v\in\{*,+,-\}^s$ put
\[
 F_v=\{\kappa\in\{+,-\}^s:\kappa_j=v_j\text{ whenever }v_j\ne *\}.
\]
Define
\begin{equation}\label{eq:face32}
 \begin{split}
 K_v=\{(\xi_\kappa)_{\kappa\in F_v}\in M^{F_v}:\quad&
    (\xi_{\kappa[j=+],l},\xi_{\kappa[j=-],l})\in R_{j,\kappa}\\
 & (v_j=*,\ \kappa\in F_v,\ 1\le l\le m)\}.
 \end{split}
\end{equation}
For $v,w\in\{*,+,-\}^s$ with $F_w\subseteq F_v$, restriction
$(\xi_\kappa)_{\kappa\in F_v}\mapsto(\xi_\kappa)_{\kappa\in F_w}$
maps $K_v$ to $K_w$, since every condition defining $K_w$
is among those defining $K_v$.

\begin{proposition}\label{prop:face32}
For every $i$ let $\varepsilon_i\ge0$ and
suppose for every $\kappa$ that
\begin{enumerate}
\item $\ell(R_{i,\kappa})\le1+\varepsilon_i$ and
$R_{i,\kappa}$ preserves both $H$ and
$M$ within $\varepsilon_i$,
\item for $j<i$ the two relations
$R_{i,\kappa[j=+]}$, $R_{i,\kappa[j=-]}$
as a list preserve $R_{j,\kappa}$ within
$\varepsilon_i$.
\end{enumerate}
Then for any charged edge $v\to w$ in direction
$i$ the restriction $K_v\to K_w$ has error at
most
\[
             B_{s,m}\varepsilon_i,\qquad
             B_{s,m}=2^s(1+4m+5sm).
\]
\end{proposition}

\begin{proof}
By the definition of a charged edge,
$\{j:w_j=*\}\subseteq\{1,\ldots,i-1\}$. The two
halves of $F_v$ at $i$ are copies of $F_w$.
The tests along earlier free indices are identical
in both halves since their relations use only
earlier signs. Thus $K_v$ consists of two copies
of $K_w$ subject to the coordinate relations
$R_{i,\kappa}$ between them. Use
Lemma~\ref{lem:local32} on $J=F_w\times
\{1,\ldots,m\}$. The conditions specifying $K_w$
are one copy of $M$ for each $\kappa\in F_w$
and at most $sm|F_w|$ two-coordinate conditions.
The hypotheses give the required local bounds. The coefficient in
\eqref{eq:local32} satisfies
\[
 2|J|+\sum_l(1+2|J_l|)
 \le |F_w|\big(2m+(1+2m)+5sm\big)\le B_{s,m},
\]
since $|F_w|\le2^s$.
\end{proof}

\subsubsection{Passing from approximate actions to exact ones}

We give the limiting argument used below. Work
over an arbitrary index set with an ultrafilter
$\mathcal U$. At index $n$ use modules over a
rational algebra $S_n$, with a finite additive
length $\ell_n$ on the subquotients of finite
sums of a specified family of modules. The rings
and modules may vary. Work up to isomorphism
within these small abelian categories. On
sequences of objects with bounded lengths use
the ultralimit length and quotient by the
objects of length zero, as in
\S\ref{sec:lim19}.

The quotient has a faithful
finite length. In fact a morphism of zero
image length is zero there since the quotient
is exact, and every object is represented by
a sequence. In particular an injective
endomorphism in the quotient is invertible,
since its cokernel has length zero.

Let $A_n,B_n$ be two such sequences of submodules,
possibly in larger ambient modules of infinite
length, and let $f_n$ be linear maps on the
ambient modules. Consider the condition
\begin{equation}\label{eq:leak32}
             \lim_{\mathcal U}d(f_n A_n:B_n)=0 .
\end{equation}

\begin{lemma}\label{lem:c13-induced}
Under \eqref{eq:leak32} the $f_n$ induce a
morphism from $A$ to $B$ in this quotient. If
$f_n$ is injective on $A_n$ the resulting map
is a monomorphism. All additive and
multiplicative identities holding on the
original modules are preserved on passage to
these induced maps. The same holds for
identities holding on a set of indices in
$\mathcal U$, and for differences of maps of
image length tending to zero.
\end{lemma}

\begin{proof}
Restrict the $f_n$ to
$A_n^0=A_n\cap f_n^{-1}B_n$. By~\eqref{eq:leak32},
\[
 \ell_n(A_n/A_n^0)=d(f_n A_n:B_n)\longrightarrow0,
\]
so the inclusion becomes invertible.

To check any
finite calculation, intersect the required
domains at the starting object and take
preimages for each subsequent operation. For $f:X\to Y$ and $Y'\subseteq Y$ we have
$X/f^{-1}(Y')\hookrightarrow Y/Y'$, so taking preimages cannot
increase colength. Thus we restrict to
a common domain of colength tending to zero.
The same argument works for identities holding
on a set of indices in $\mathcal U$, or for
differences of maps of image length tending
to zero. No extension of a partially defined
linear map is required.
\end{proof}

For diagonally acting maps there is a useful
test for \eqref{eq:leak32}.

\begin{lemma}\label{lem:c13-localtest}
Let the $f_n$ act diagonally. Suppose that for a
fixed finite list of coordinate sets $J_l$
\[
 A_n=\{x:\ x|_{J_l}\in A_{n,l}\text{ for all }l\},\qquad
 B_n=\{x:\ x|_{J_l}\in B_{n,l}\text{ for all }l\},
\]
and write $f_{n,l}$ for the map induced by $f_n$ on the
coordinates in $J_l$. If
$\lim_{\mathcal U}d(f_{n,l}A_{n,l}:B_{n,l})=0$ for every $l$,
then \eqref{eq:leak32} holds. This holds also if the
tuples are required first to belong to finite
length modules and the local conditions are
imposed on projections to finitely many of their
coordinates.
\end{lemma}

\begin{proof}
The map to the sum of the
local quotients has kernel $A_n\cap f_n^{-1}(B_n)$. Hence
\[
 d(f_n A_n:B_n)\le \sum_l d(f_{n,l}A_{n,l}:B_{n,l})\longrightarrow0 .
\]
In the second case include
the individual module constraints when estimating
the deficit.
\end{proof}

\subsection{A sufficient system of two-coordinate relations}
\label{sec:c13-pairs}

\sectionopening{In this subsection, we construct the diagrams of
Theorem~\ref{thm:window31} from tuples of sequences subject to
two-coordinate relations. Hypothesis~\ref{hyp:pairs32} lists the
required relations and actions, and Theorem~\ref{thm:pairs32} shows
that it implies the conclusion of Theorem~\ref{thm:window31}, using
Proposition~\ref{prop:face32} and Lemmas~\ref{lem:c13-induced}
and~\ref{lem:c13-localtest} of Subsection~\ref{sec:tuple32}. The
passage to the graded modules allows the linear conditions on the
action to hold with arbitrarily small errors on each fixed finite
list. Proposition~\ref{prop:cost32} shows that the root sets must
grow as the errors decrease. The hypothesis is weakened in
Section~\ref{sec:grp11}.}

Fix the situation and the range of degrees $0,\ldots,b$
of Theorem~\ref{thm:window31}. The following
hypotheses concern
the production of relations and actions before
the finite cut. Requiring exactness everywhere
in the limiting category will allow all test
directions, even though the numerical estimates
use only the degrees $kh$, $0\le k\le b$.

\begin{hypothesis}\label{hyp:pairs32}
There is a fixed $m\ge1$. For each function
$\varepsilon:\mathbb Z_{\ge0}\to(0,\infty)$
there are an index set with ultrafilter as
above and the following data.
\begin{enumerate}
\item At each index take a module $H_n$ of
length one over $S_n$ and submodules
$W_n(P)\subseteq H_n^{\mathbb N}$ for all
polytopes $P$ of the point group. Include
$H_n,W_n(P)$ in the specified family for the
length. Require $\sup_n\ell_nW_n(P)<\infty$ for
each fixed $P$, and
\[
                  \lim_{\mathcal U}\ell_n W_n(P)
                                        =\mu(e^{[P]}).
\]
These filtrations are increasing and satisfy
\eqref{eq:polyexact}. They have exact translations
$u_n(v)$, a character in invertible $S_n$-linear
operators on $H_n$ acting coordinatewise on
the sequences. The projection to the first
$m$ coordinates is injective on $W_n(kh)$
for $0\le k\le b$.
\item Use $S_n$-linear operators $a_n$ on $H_n$ for
each $a$ of the filtered algebra, including
the prescribed translations for its units,
and respecting the identity element. They
commute with the translations. For each finite
rational linear or product identity between
the elements, the difference of its two
operator expressions on $W_n(P)$ has image
length tending to zero for every fixed $P$.
Set $C_{i,n}=u_n(\tau_i)$ and assume every
nonzero rational polynomial in these commuting
operators is injective on $H_n$.
\item For each $i$ use nonempty disjoint finite
sets $T_i^+,T_i^-$ of positive integers and
nonnegative integers $r_i$ with
$r_i\ge|T_j^+|+|T_j^-|$ for $j<i$. These data
are fixed along the ultrafilter. On $H_n$ take
commuting operators $\Lambda_{i,n}^\pm$ linear over $S_n$,
commuting also with the $a_n$ and satisfying
\[
              \prod_{t\in T_i^\pm}
                         (\Lambda_{i,n}^\pm-t)=0.
\]
Put $U_{i,\kappa,n}=C_{i,n}\Lambda_{i,n}^{\kappa_i}$.
\item For each $P$ take relations
$R_{j,\kappa,n}(P)\subseteq H_n^2$ depending
on the signs only before $j$. For $P=kh$,
$0\le k\le b$, impose the two hypotheses of
Proposition~\ref{prop:face32} on the first $m$
coordinates of $W_n(P)$ and these relations,
with $\varepsilon_i=\varepsilon(r_i)$.
\item Require the following local action estimates.
For the indicated maps $D_{\kappa,n}:H_n\to H_n$
and polytopes $P,Q$ take
\begin{align*}
 &d(D_{\kappa,n} W_n(P):W_n(Q))\longrightarrow0,\\
 &d\left(
    (D_{\kappa[j=+],n}\oplus D_{\kappa[j=-],n})R_{j,\kappa,n}(P):
                   R_{j,\kappa,n}(Q)\right)\longrightarrow0
\end{align*}
along $\mathcal U$, with the first action
coordinatewise. Use all the following maps.
\begin{itemize}
\item The identity for $P\subseteq Q$, and
$a_n$ for $a\in\mathcal A(B)$, $B+P\subseteq Q$.
\item $U_{i,\kappa,n}$ for $Q=P$.
\item $\Lambda_{i,n}^\pm$ for $Q=P$. In this
last case the second estimate is required only
for $j\ne i$.
\end{itemize}
\end{enumerate}
\end{hypothesis}

The size of the root sets can depend on the
requested errors. If the sets and integers in
condition~3 are merely bounded along the
ultrafilter, with a bound also on the entries
of the sets, restrict to a member of the
ultrafilter on which the data are constant.
This uses only the fact that a finite partition
has a cell in the ultrafilter. All limits
in condition~5 outside the range of degrees
$0,\ldots,b$ are for a fixed choice of polytopes
and operators.

\begin{theorem}\label{thm:pairs32}
Hypothesis~\ref{hyp:pairs32} implies the
conclusion of Theorem~\ref{thm:window31}.
\end{theorem}

\begin{proof}
\proofstep{The tuple modules}
Given $\delta$ in that theorem, take
$\varepsilon(k)=\delta(k)/B_{s,m}$. Inside
$W_n(P)^{F_v}$ let $N_{v,n}(P)$ be the submodule
satisfying all the relations in
\eqref{eq:face32} on the first $m$ coordinates.
At the corner $N_{+,n}(P)=W_n(P)$. The restriction maps of tuples
are defined on these submodules and commute.
In the indicated range of degrees the first $m$
coordinates identify $N_{v,n}(P)$ with exactly
the module of Proposition~\ref{prop:face32},
using for $M$ the projected $W_n(P)$. Indeed
each projected tuple lifts componentwise and
the constraints use just those projections.
Hence, by Proposition~\ref{prop:face32}, for $0\le k\le b$
every restriction $N_{v,n}(kh)\to N_{w,n}(kh)$ along a
charged edge $v\to w$ in direction $i$ has error at most
$B_{s,m}\varepsilon(r_i)=\delta(r_i)$.

\proofstep{The quotient}
Pass to the quotient of sequences of finite
length modules above. The lengths are bounded since
\[
 \ell_n N_{v,n}(P)\le |F_v|\ell_n W_n(P)\le2^s\ell_n W_n(P).
\]
Denote the resulting objects by
$N_v(P)$. By Lemma~\ref{lem:c13-localtest},
all required operators in condition~5 induce
maps between the corresponding objects. For an
operator $\Lambda_{i,n}^\pm$ use this only
where $v_i$ is the indicated sign, so a
condition along $j=i$ never arises. Inclusions
for $P\subseteq Q$ induce monomorphisms.

The restriction maps, actions by filtered
elements, and inclusions satisfy all their
compatibilities. For the rational linear and
product identities, a difference of image
length tending to zero on a single $W_n(P)$
has the same property on the tuples by the
bound $2^s$ on their number of components.
The proof of Lemma~\ref{lem:c13-induced} then
applies on the common domain. In particular
these are genuine actions with their indicated
target pieces. All restrictions in the range of
degrees $0,\ldots,b$ retain their error bounds by exactness of
the quotient.

\proofstep{The coefficient field}
On each $N_v(P)$ take the commuting induced
$U_i$ from the $U_{i,\kappa,n}$. For any
nonzero $p\in\Q[X_1,\ldots,X_s]$, the polynomial
$p(U_1,\ldots,U_s)$ has zero kernel. Indeed at index
$n$ on each component decompose by the
commuting projections for $\Lambda_{i,n}^{\kappa_i}$
as in Lemma~\ref{lem:params}. The polynomial
acts on each simultaneous summand as
$p(t_1 C_{1,n},\ldots,t_s C_{s,n})$ with all
$t_i\ne0$, hence is injective. This applies on
the full sequence modules and hence on the
common domains in \eqref{eq:leak32}. In the
quotient it gives a monomorphism, therefore an
isomorphism by finite faithful length. We have
an action of
\[
                       K=\Q(X_1,\ldots,X_s)
\]
by $X_i\mapsto U_i$. The filtered multiplication
maps intertwine it because the $a_n$ commute with
the $C_{i,n}$ and $\Lambda_{i,n}^{\pm}$. The
restrictions also intertwine it since a retained
component keeps its signs. A map commuting with
invertible operators commutes with their inverses,
so these checks include the denominators.

On a sign $v_i=a$ we also have the induced
endomorphism $\Lambda_i^a$. It commutes with
the field, the inclusions and the action maps
for this vertex. It is invertible by the
annihilating polynomial with nonzero constant
coefficient. Set $B=U_i(\Lambda_i^a)^{-1}$.
This gives
\begin{equation}\label{eq:root32}
           \prod_{t\in T_i^a}(B-X_i/t)=0,
                         \qquad u_i^1=u_i^0 B .
\end{equation}
For the first identity multiply out using
$B=U_i(\Lambda_i^a)^{-1}$ and the annihilator
of $\Lambda_i^a$. For the second, the map by
$u_i^0$ to the piece at $P+I_i$ is inclusion
from $P$. After precomposition with
$\Lambda_i^a$, multiplication by $u_i^1$
is exactly this inclusion after $U_i$, as is
seen on the common domains from
$u_n(\tau_i)=C_{i,n}$. This proves both
identities. Since $X_i/t=X_i/t'$ implies $t=t'$ and
$T_i^+\cap T_i^-=\varnothing$, the sets
$\{X_i/t:t\in T_i^+\}$ and $\{X_i/t:t\in T_i^-\}$ are disjoint.

\proofstep{All grades}
Objects carrying a $K$-action in our quotient,
with intertwining morphisms, form an abelian
$K$-linear category. Indeed kernels and cokernels
inherit the actions by their universal properties,
and the induced isomorphism from coimage to
image intertwines them. Its underlying length
is still finite and additive. Take the small
full subcategory generated by the given objects
under finite sums, kernels and cokernels, using
representatives. Such a subcategory is obtained
in countably many steps, at each step adjoining
one choice for every finite sum and for the
kernel and cokernel of every current arrow.
All required diagrams and exact sequences
belong to it.

Apply Theorem~\ref{thm:enlarge20} over $K$
to this category, writing $J$ for its functor.
For each vertex form the increasing union of
$J(N_v(P))$ over all polytopes as in the proof
of Theorem~\ref{thm:detect29}. Define its
graded module by the piece
\[
                      \sum_{P\le g}J(N_v(P))
                             \qquad(g\in G)
\]
in this union, with the sum over polytopes.
Every such piece has finite length. Indeed, for $g=P_1-P_2$ and $v\in P_2$
a vertex, $g\le P_1-v$. The sum
is therefore in a single piece. It is exactly
$J(N_v(g))$ for $g$ polytopal.

Actions and endomorphisms extend by compatibility
with inclusions. In particular, for $a\in
\mathcal A(B)$ each summand at $P$ maps to the
one at $P+B$, compatibly for any larger choices
of bounds. For an element in a sum defining
$\mathcal A^\#(g')$ the result is independent
of its expression, by taking a common upper
bound on the finitely many polytopes and using
linearity there. Thus this gives the action
with target grade $g+g'$. Restrictions and
\eqref{eq:root32} pass to the sums, by checking
on their summands.

\proofstep{The hypotheses of Theorem~\ref{thm:window31}}
At the corner the convex-union sequences are
exact by condition~1, first in the category of
sequences and then after both exact functors.
The translations on these pieces are isomorphisms
to the translated pieces by the action of the
inverse unit. Proposition~\ref{prop:kos19}
therefore proves the exactness required by
Theorem~\ref{thm:window31}. At any vertex
multiplication by a vertex section on $kh$ is
injective even before passage to the quotient
on its domain of definition, since the ambient
translation acts injectively. The no common
kernel requirement follows.
All estimates on the prescribed grades survive
the last exact functor since it preserves lengths.
Use the small abelian subcategory generated by
these graded pieces as above. The hypotheses of
Theorem~\ref{thm:window31} have now been proved,
with $J_i^a=\{X_i/t:t\in T_i^a\}$. This gives
the conclusion.
\end{proof}

There is a quantitative obstruction to replacing
the approximate intertwining in this argument by
exact intertwining on the same pieces. It helps
explain the position of the error function in
Hypothesis~\ref{hyp:pairs32}.

\begin{proposition}\label{prop:cost32}
In the module diagrams just constructed let
$P=kh$, $0\le k<b$. Fix a direction $i$,
leaving all other signs $+$. Suppose that the
errors of the two edge maps from the free
vertex to its two ends at $P$ and $P+h$ are
each at most $\alpha$. Then
\begin{equation}\label{eq:cost32}
          \mu(e^{[P]})\le(1+2|T_i^-|)\alpha .
\end{equation}
The same inequality holds at the other end
with signs interchanged and with its own length
on the left. If $|T_i^-|\le b-k$, the stronger
bound $\mu(e^{[P]})\le2\alpha$ holds provided
the two errors are at most $\alpha$ throughout
the range of degrees $0,\ldots,b$. Under the same
bound on this range, if
$r=|T_i^-|\ge D=b-k$, then
\[
             \mu(e^{[P]})\le(1+2r/D)\alpha .
\]
\end{proposition}

\begin{proof}
\proofstep{The first bound}
Use actual coefficient modules after the exact
functor in the preceding proof. At $P$ write
$U,V$ for the two ends, $s,t$ for the maps
to them in order $+,-$, and $L$ for the image
of $(s,t)$ in $U\oplus V$. Use primes at $P+h$.
Multiply $u_i^0,u_i^1$ by any one vertex section
of $h-I_i$ to get $x,y$ of degree $h$. Then $x$
is injective on both ends, since it acts by
a translation into a larger piece. With
$B=B_+\oplus B_-$ the endomorphisms of
\eqref{eq:root32}, we have
\[
                   x(L+B L)\subseteq L'.
\]
The first containment for $xL$ follows from
commuting with $s,t$, and the second follows
from the same rule for $y$, since $y=x B$ on
the two ends. Thus
\begin{equation}\label{eq:leakcost32}
 d(BL:L)\le\ell(\ker t')+\ell(\operatorname{coker}t).
\end{equation}
Indeed project $x(L+BL)/xL$ to the second
component modulo $x\,\operatorname{im} t$.
The image is in $xV/x\,\operatorname{im}t$.
Each kernel class has a representative in
$L'$ with second component zero, so the kernel
is bounded in length by $\ell(\ker t')$.

We have $\ell(U)=\ell(V)$ because at a vertex with
all signs fixed the conditions on free coordinates
are vacuous, leaving one copy of the same module.
As $s,t$ have the same source, this implies
\[
   \ell(\operatorname{coker}s)+\ell(\ker t)
         =\tfrac12(\operatorname{err}(s)+\operatorname{err}(t))
         \le\alpha .
\]

Let $q$ be the minus polynomial of degree
$r=|T_i^-|\ge1$. For $L_j=\sum_{a=0}^j B^aL$ the surjections
\[
 B:L_j/L_{j-1}\twoheadrightarrow L_{j+1}/L_j
 \qquad(j\ge1)
\]
give $\ell(L_{j+1}/L_j)\le\ell(L_j/L_{j-1})$.
Thus $\ell(L_r/L)\le r d(BL:L)$. We have
$q(B)L\subseteq U\oplus0$ and
$\ell(q(B)L)=\ell(\operatorname{im}s)$,
since $q(B_-)=0$ and $q(B_+)$ is invertible
by coprimality with the plus polynomial. Moreover
$\ell(q(B)L\cap L)\le\ell(\ker t)$. We conclude that
\[
   \ell(U)\le\ell(\operatorname{coker}s)+\ell(\ker t)
             +r\big(\ell(\ker t')+\ell(\operatorname{coker}t)\big)
          \le (1+2r)\alpha .
\]
This proves \eqref{eq:cost32} and the proof for
the other sign is identical.

\proofstep{The short product bound}
If $k+r\le b$, commutation with the graded action gives
\[
 \prod_{\beta:\,q(\beta)=0}(y-\beta x)=
 \begin{cases}
 x^r q(B_+)&\text{on }U,\\
 0&\text{on }V .
 \end{cases}
\]
The first map is injective since $x$ is injective and $q(B_+)$
is invertible. By commutation
with the edge maps, the image of $\operatorname{im}s$
under this injection is an image of a submodule
of the kernel of the minus edge at $(k+r)h$.
Its length is at most $\alpha$, and adding
$\ell(\operatorname{coker}s)$ gives the short
product bound.

\proofstep{The last bound}
For the last assertion use the maps
$x^{D-j}y^j$ for $0\le j\le D$. Denote the
image of the two edge maps at $P+Dh$ by
$L^{(D)}$, and the minus edge there by $t_D$.
The maps from the two ends are $x^D B^j$,
so $x^DL_D\subseteq L^{(D)}$. As in
\eqref{eq:leakcost32}, projection to the minus
end now gives
\[
     \ell(L_D/L)\le\ell(\ker t_D)+
                      \ell(\operatorname{coker}t)\le2\alpha.
\]
Since the increments are nonincreasing,
$\ell(L_r/L)\le(r/D)\ell(L_D/L)$ for $r\ge D$.
Combining with the estimate via $q(B)L$ gives
the last assertion.
\end{proof}

For example, if $\mu(e^{[P]})=M>0$ for some
$P=kh$ with $0\le k<b$, the construction at
precision $\delta$ must satisfy
\[
            |T_i^-|\ \ge\
                 \tfrac{b-k}{2}\left(M/\delta(r_i)-1\right)
                  \quad\text{if }\delta(r_i)< M/2 .
\]
Such a $P$ necessarily exists if $\mu(z)\ne0$
for some expression on this stage and the stated
corner exists. Indeed zero lengths for
$0,h,\ldots,dh$ give a zero corner test by
Lemma~\ref{lem:local27}, hence a zero functional
on the stage by differentiation of its Euler
polynomial.

Thus a fixed bound on the lists
independent of precision would prevent this
construction in every nonzero case. Bounds
for each precision before passing to the
ultrafilter, as in condition~3, leave room for
the necessary growth.

\section{Commuting actions, finite projections and denominators}\label{sec:grp11}

\sectionopening{In this section, we replace
Hypothesis~\ref{hyp:pairs32} by conditions adapted to the modules of
\S\ref{sec:lifts}. In Subsection~\ref{sec:commute33} we use two
commuting copies of the filtered algebra to realize the functional
needed at the corner on a filtered module (Theorem~\ref{thm:module33},
Corollary~\ref{cor:aux33}), and we reduce the remaining condition to
relations between its pieces (Proposition~\ref{prop:piece33}). In
Subsection~\ref{sec:cuts34} we show that the action estimates may be
tested on each finite projection separately
(Theorem~\ref{thm:cuts34}), and we reduce them to a condition on
common denominators of finite sets (Theorem~\ref{thm:tests34}). In
Subsection~\ref{sec:den35} we prove this condition with a bound
independent of the number of elements (Theorems~\ref{thm:den35}
and~\ref{thm:filter35}).}

\subsection{Two commuting actions on one filtration}
\label{sec:commute33}

\sectionopening{In this subsection, we show that the change from
the original numerical functional to the one required at the corner
can be made with the full filtered algebra action
(Theorem~\ref{thm:module33}). In the model of \S\ref{sec:lifts} the
needed two actions come from the two embeddings which fix the point
units $u(v)$ (Corollary~\ref{cor:aux33}). The requirement of distinct
point copies in \eqref{eq:product30} is separate. We then reduce the
remaining condition to relations between the new pieces
(Proposition~\ref{prop:piece33}), and show that such relations cannot
be preserved by powers of the translations
(Lemma~\ref{lem:rigid33}).}

\subsubsection{Realizing the new functional}

Let $\mathcal A$ be as in \S\ref{sec:tests27},
also allowing integral coordinates as in
\S\ref{sec:map29}. Assume two endomorphisms
$\epsilon,\omega$ of the filtered rational
algebra, preserving its unit, satisfying
\begin{equation}\label{eq:twocopies33}
 \begin{gathered}
   \epsilon(\mathcal A(P)),\ \omega(\mathcal A(P))
                            \subseteq\mathcal A(P),\qquad
   \epsilon(u(v))=\omega(u(v))=u(v),\\
           \epsilon(x)\omega(y)=\omega(y)\epsilon(x)
                        \qquad(x,y\in\mathcal A).
 \end{gathered}
\end{equation}

For the module construction in this section we
replace $\mathcal A$ by the union of its pieces
throughout. This changes neither the graded ring
nor the support tests. No extension of a module
action beyond this union is asserted. In particular for commutative algebras
one can use the identity twice.

Use a filtered module $W$ as in
Theorem~\ref{thm:detect29} with functional
$\mu$. Use the divisors of Lemma~\ref{lem:label19}
and suppose \eqref{eq:starting27} for the
support ideals of this algebra. Put $s\ge1$.
The symbol $A$ denotes the product of all
$s$ segment classes.

\begin{theorem}\label{thm:module33}
There are $H,p=\sum_{n=0}^b a_n X^n$ as in
Theorem~\ref{thm:real19}, with $p(1)>0$,
and a filtered module $W'$ for $\mathcal A$
with commuting action of an allowed coefficient
ring and the following properties.
\begin{enumerate}
\item It satisfies the translation, multiplication
and inclusion rules and \eqref{eq:polyexact},
and its section lengths are
\begin{align}
   L(W'(P))&=\lambda(e^{[P]}),&
       \lambda(v)&=\frac{\mu((A\gamma+B)v)}{p(1)},
               \label{eq:length33}\\
       \gamma&=\sum_{n=0}^b a_n n^s e^{n[H]} . \nonumber
\end{align}
\item In the ambient module, taken to be the
union of the pieces, $W'(P+I_i)=W'(P)$ for
each $i$. Every nonzero rational polynomial
in $u(\tau_1),\ldots,u(\tau_s)$ acts invertibly
on every piece. The inverses on the pieces
agree on inclusions and commute on the union
with the action of $\mathcal A$.
\end{enumerate}
The construction applies also with $-B$ in
place of $B$.
\end{theorem}

\begin{proof}
\proofstep{Translated filtrations}
First pass to an allowed coefficient ring for
$W$ by the exact construction in the proof of
Theorem~\ref{thm:detect29}. It preserves all the
indicated structure and lengths. Keep the original
action of $\mathcal A$ for the moment and denote
it by juxtaposition. For each polytope $P$
take the translated filtration $W_P$ with
$W_P(Q)=W(P+Q)$, using as its algebra action
\[
                            a\cdot w=\epsilon(a)w .
\]
This is filtered and the translations remain
the given ones. The translated filtrations are
exact for convex unions as in \S\ref{sec:lim19}.
For $x\in\mathcal A(D_1)$ there is now a map
of filtered modules
\begin{equation}\label{eq:action33}
             W_P\longrightarrow W_{P+D_1},
                        \qquad w\longmapsto\omega(x)w .
\end{equation}
Indeed it respects every filtration bound by
the first condition in \eqref{eq:twocopies33}.
The second line of that equation gives
$\omega(x)(a\cdot w)=a\cdot(\omega(x)w)$.
This commutation is needed for a morphism in
Theorem~\ref{thm:real19}. Using the original
action for both purposes would require such
commutation for the elements themselves.
For a translation unit the map is exactly
multiplication by that unit.

\proofstep{The functors $\Phi_N$}
Apply Theorem~\ref{thm:support27} to the single
family consisting of all these filtrations, their
finite sums and the indicated maps, including
inclusions. In this application the functional
of $W_P$ is $v\mapsto\mu(e^{[P]}v)$.
There is a set of all the filtrations under
consideration. No common degree group has to
contain all $P$. Indeed each $W_P$ is defined on every polytope.
For its twists one uses the fixed
group in the proof of Theorem~\ref{thm:support27}
independently of $P$.

For each $N$ take one functor $\Phi_N$ for
this family. These functors are rational linear,
by Proposition~\ref{prop:freyd19}. In particular
after application of $\Phi_N$ the maps
\eqref{eq:action33} satisfy the original addition
and product identities over common target bounds.

\proofstep{The limit pieces}
Pass to $\mathcal W(P)$ of \S\ref{sec:lim19}.
To check boundedness of the normalized lengths
required there, apply Proposition~\ref{prop:limit19}
for each fixed $P$. This gives exactly
$\lambda(e^{[P]})$ in the limit. The same
proposition and the sectionwise exactness
argument there give the inclusions and
convex-union exactness in the quotient. The
maps \eqref{eq:action33} still satisfy the
same diagrams and identities.

\proofstep{Invertibility of the polynomials}
Since $f_i A=f_i B=0$, the inclusion
$\mathcal W(P)\to\mathcal W(P+I_i)$ is an
isomorphism by equality of lengths and
faithfulness. Thus the operators $C_i$ of
\S\ref{sec:lim19} are precisely the induced
translation actions after these identifications.
The uniform cosine-integral estimate at the end
of Proposition~\ref{prop:boxes23} for a cone of
a polynomial in the units holds by
Corollary~\ref{cor:apply27}. More explicitly, it
bounds $r_{-19\pi/24}$ by a constant times the
sum of the negative cohomology lengths at twists
$c,\ldots,c+d$ in the fixed range $0,\ldots,b$.
For our polynomial maps only degree $-1$ can
contribute since both ends have section cohomology
in degree zero there. Thus the weaker test
following Theorem~\ref{thm:unit19} holds, as
required by Theorem~\ref{thm:slack23}.
Consequently every nonzero rational polynomial
in the $C_i$ acts invertibly on $\mathcal W(P)$.
This holds separately for every $P$ and polynomial
in the same quotient. In particular no simultaneous
bound on the constants of \eqref{eq:gridloss19}
as $P$ varies is required.

\proofstep{The union}
Use the rational exact functor of
Theorem~\ref{thm:enlarge20} on a small abelian
subcategory containing the limit pieces, as
in the proof of Theorem~\ref{thm:pairs32}.
Form the directed union along the inclusions.
The maps \eqref{eq:action33} now give the desired
$\mathcal A$-action on this union. For two
bounds for $x$ use a third bound containing
both, so the resulting value in the union is
independent of the bound. The same comparison
preserves identities and gives the required
module structure. Isomorphic inclusions give
equality of submodules in the union. Inverses
of the polynomial actions are compatible on
inclusions by uniqueness and commute with the
action on the union by centrality. This proves
both assertions. Replace $q$ by $-q$ in the
support hypothesis for the last statement.
\end{proof}

\begin{corollary}\label{cor:aux33}
Suppose the initial filtered algebra on $E$
in Theorem~\ref{thm:blocks30} satisfies
\eqref{eq:twocopies33}. For every $T$ and
every case in which the two hypotheses of
\eqref{eq:rawline} in Proposition~\ref{prop:finite30}
hold, there exists a filtered module for the union of
the pieces of $\mathcal A_T$ satisfying
Theorem~\ref{thm:module33} with the segment
list of $A_*$ and numerical functional
\begin{equation}\label{eq:aux33}
        \lambda(v)=\frac{1}{p(1)}
           \chi_*\big(e^{[S_T]}(A_*\gamma+B_*)v\big).
\end{equation}
For $z=e^{-[S_T]}\beta\phi$ one has
\begin{equation}\label{eq:evaluate33}
    A_* z\in I_{\rm all}(\mathcal A_T),\qquad
         \lambda(z)=\frac{\chi_T(\Theta[D]q\phi)}{p(1)}.
\end{equation}
In particular these conclusions apply to the
initial filtration in Corollary~\ref{cor:polytopes15}
under its hypotheses.
\end{corollary}

\begin{proof}
Extend both endomorphisms fixing the Laurent
variables, hence preserving the relation ideal.
Each slice is preserved and the variables are
central, so \eqref{eq:twocopies33} continues
to hold. In the model of \S\ref{sec:lifts} the
two endomorphisms on the initial algebra are
the coordinatewise embeddings of
Lemma~\ref{lem:copies29}, with commuting ranges
by \eqref{eq:copies15}. Put
$W_*(P)=W_T(S_T+P)$ with $W_T$ as in
Theorem~\ref{thm:blocks30}. This shift gives
exactness on all convex unions and functional
$v\mapsto\chi_*(e^{[S_T]}v)$. The coefficient
length on all required subquotients is inherited
from the initial one by the finite slice
description.

By the calculation following
Proposition~\ref{prop:finite30}, the two hypotheses
of \eqref{eq:rawline} give the support hypothesis for $B_*$ and
$A_*\beta\phi\in I_{\rm all}(\mathcal A_T)$.
Apply Theorem~\ref{thm:module33} to $W_*$ to
obtain \eqref{eq:aux33}. The first part of
\eqref{eq:evaluate33} follows by multiplication.
For the second, cancel the shifts and use
$\chi_*(A_*\gamma\,\beta\phi)=0$ by numerical descent. Thus
\[
 p(1)\lambda(z)=\chi_*(B_*\,\beta\phi)=\chi_T(\Theta[D]q\phi).
\]
\end{proof}

\subsubsection{A condition on relations between the new pieces}

We give a version of the remaining condition
which does not require embedding a module into
a space of sequences with a fixed number of
coordinates detecting each piece in the range of
degrees $0,\ldots,b$. It can be applied directly to a module of
Theorem~\ref{thm:module33}.

Write $U(P)=W'(P)$ and let $U$ be their
union. Return to a fixed testing stage $(G,h)$
and its range of degrees $0,\ldots,b$ as in
Theorem~\ref{thm:window31}.
For a positive integer $l$ put $U_l=U^l$,
$U_l(P)=U(P)^l$, with normalized length $L/l$
on all subquotients of finite sums of pieces.
Write $C_i$ for the translation by $\tau_i$ on
$U_l$. Consider the following conditions for
each function $\delta:\mathbb Z_{\ge0}\to
(0,\infty)$.
\begin{enumerate}
\item Take an ultrafilter, a sequence of
multiplicities $l$ along this ultrafilter,
and $T_i^\pm,r_i,\Lambda_i^\pm$ as in
condition~3 of Hypothesis~\ref{hyp:pairs32},
using $U_l$ and its diagonal $\mathcal A$-action.
Indices along the ultrafilter are suppressed.
Here the $\Lambda_i^\pm$ are endomorphisms
linear over the coefficient ring, preserving
all $U_l(P)$.
\item Take $R_{i,\kappa}(P)\subseteq U_l(P)^2$
depending only on the signs before $i$.
For $P=kh$, $0\le k\le b$, require
\[
         (L/l)(R_{i,\kappa}(P))
              \le\lambda(e^{[P]})+\delta(r_i).
\]
Require that it preserve $U_l(P)$ within
$\delta(r_i)$ and that the two-relation
condition of Proposition~\ref{prop:face32}
hold with $\varepsilon_i=\delta(r_i)$. Use
normalized lengths in these requirements.
\item Require the second estimate of condition~5
of Hypothesis~\ref{hyp:pairs32} for all its
indicated actions with normalized lengths.
In particular for the parameters use
$D_\kappa=C_i\Lambda_i^{\kappa_i}$.
\end{enumerate}

\begin{proposition}\label{prop:piece33}
If these conditions hold for every such $\delta$,
then $\lambda(z)=0$ for each expression $z$
at the stage with $(Az)(\partial)$ zero on
all test polynomials there. In particular for
the construction of Corollary~\ref{cor:aux33},
using $A_*$ at a sufficiently late stage,
they imply the conclusion of \eqref{eq:rawline}.
\end{proposition}

\begin{proof}
Take one tuple entry per sign list, belonging
to $U_l(P)$. In the proof of
Proposition~\ref{prop:face32} at this $P$
take $m=1$, $M=H=U_l(P)$. The only use of
length one was to deduce the kernel estimate
$2\varepsilon_i$ from the bound on the length
of a relation and the lower bound on the length
of its image. Here, for $R=R_{i,\kappa}(P)$ and either sign $a$,
\[
 (L/l)(\ker(\operatorname{pr}_a|_R))
 \le(\lambda(e^{[P]})+\varepsilon_i)-(\lambda(e^{[P]})-\varepsilon_i)
 =2\varepsilon_i .
\]
The resulting error
on each charged edge is at most
$B_{s,1}\delta(r_i)$.

In Theorem~\ref{thm:pairs32} the individual
piece constraints are now preserved exactly.
For the parameter this follows from
Theorem~\ref{thm:module33} and preservation by
the $\Lambda_i^\pm$. All the algebra identities
are exact on $U_l$, and the polynomial injection
needed for the field action holds even on $U_l$
itself. The tuple and quotient construction of
that proof therefore applies without any
coordinate projection, using $U_l(P)$ in place
of the projected pieces for every $P$.
Given $\delta$ in Theorem~\ref{thm:window31}, use the
conditions with $\delta/B_{s,1}$ in place of $\delta$; then the error on each
charged edge in direction $i$ is at most $\delta(r_i)$. Apply that theorem
and then \eqref{eq:evaluate33} for the last
assertion.
\end{proof}

These conditions involve estimates on the
actual images of the relations. Commutation
of the two original actions, and the fact
that nonzero rational polynomials in the
$C_i$ are invertible, do not by themselves
give the estimates. Even at one direction
there is a restriction on how the new
relations can be chosen.

\begin{lemma}\label{lem:rigid33}
In the preceding conditions suppose, at a
single $P=kh$ with $0\le k\le b$, the relation
$R=R_{i,\kappa}(P)$ is in addition preserved
by the action $C_i^q\oplus C_i^q$ for some
fixed positive integer $q$, up to
a deficit tending to zero, meaning
\[
                 d((C_i^q\oplus C_i^q)R:R)\longrightarrow0
\]
in normalized length. Then
$\lambda(e^{[P]})\le3\delta(r_i)$.
\end{lemma}

\begin{proof}
In the quotient of sequences used above the
relation is preserved by this action and by
$(C_i\Lambda_i^+)\oplus(C_i\Lambda_i^-)$,
the latter by the third condition. The first
is an automorphism on the ambient sum and
injective on the relation, hence also an
automorphism on the relation by finiteness.

Take the $q$-th power of the second action
and compose with the inverse of the first.
Thus $(\Lambda_i^+)^q\oplus(\Lambda_i^-)^q$
preserves the relation. The polynomials $p_\pm(X)=\prod_{t\in T_i^\pm}(X-t^q)$
are coprime since the two sets of positive integers are disjoint.
They annihilate the respective actions since
$\prod_{t\in T_i^\pm}(X-t)$ divides $p_\pm(X^q)$.
A polynomial equal to one modulo the first
and zero modulo the second gives projection
onto the first coordinate, so the relation
splits as the sum of its coordinate images.
Each has length at least $\lambda(e^{[P]})-
\delta(r_i)$, whereas the total is at most
$\lambda(e^{[P]})+\delta(r_i)$. This gives
$\lambda(e^{[P]})\le3\delta(r_i)$.
\end{proof}

In particular, choosing a coefficient algebra
over $\Q(X_1,\ldots,X_s)$ with $C_i$ acting
by the central scalar $X_i$ on all pieces
would obstruct this method whenever a piece
$U(kh)$ with $0\le k\le b$ has positive length. Every coefficient
submodule would then be preserved by
$C_i\oplus C_i$, contradicting the lemma for
a sufficiently small constant error function.
This explains the use of a rational coefficient
embedding in Theorem~\ref{thm:module33}.
Constructing the required relations when
the parameters are noncentral remains a further
problem.

\subsection{Actions detected on finite projections}
\label{sec:cuts34}

\sectionopening{In this subsection, we show that for the action
estimates on the individual pieces it is enough to work with each
fixed finite projection separately (Theorem~\ref{thm:cuts34}).
Remark~\ref{rem:c13-quantifier} shows that the order of the limits
matters. In the model of \S\ref{sec:lifts} we then reduce the action
estimates to a condition on common denominators of finite sets
(Lemma~\ref{lem:den34}, Theorem~\ref{thm:tests34}), which is proved
in Subsection~\ref{sec:den35}.}

\begin{remark}\label{rem:c13-quantifier}
The order of the limits matters even in dimension two. Let $H=\Q^2$ with half the
ordinary dimension as length. In
$H^{\mathbb N}$, with coordinates numbered
from one, let $W_n$ consist of sequences
with $x$ in the first coordinate, $A x$
in the $(n+1)$-st coordinate and zero elsewhere,
where $n\ge1$ and $A=\operatorname{diag}(1,0)$.
The first coordinate detects $W_n$. Let $D$
interchange the two coordinates of $H$. For projection $\pi_k$ onto the first $k$ coordinates,
\[
 d(D\pi_k W_n:\pi_k W_n)=0\quad(1\le k\le n),
 \qquad d(DW_n:W_n)=1 ,
\]
since $DA-AD$ is invertible.
\end{remark}

\subsubsection{A second limit}

Let $\pi_k$ denote projection onto the first
$k$ sequence coordinates, and write $W_{n,k}(P)
=\pi_k W_n(P)$. Consider
Hypothesis~\ref{hyp:pairs32} with the following
changes.
\begin{enumerate}
\item In condition~1 keep a common $m$ for the
range of degrees $0,\ldots,b$. There it is enough that
$\lim_{n\to\mathcal U}\ell_n\ker(\pi_m|_{W_n(kh)})=0$ for $0\le k\le b$.
For every $P$ require
\begin{equation}\label{eq:cut34}
 \lim_{k\to\infty}\lim_{n\to\mathcal U}
       \ell_n\ker(\pi_k|_{W_n(P)})=0.
\end{equation}
Thus having a fixed detecting projection for
each $P$ on a member of $\mathcal U$ suffices.
\item In condition~2 test the identity defects
on $W_{n,k}(P)$ for each fixed $k$. It
suffices to test them on $H_n$ itself since
the length of the image of a diagonal operator
on $H_n^k$ is $k$ times its image length
on $H_n$.
\item In condition~5 replace the first estimate
by
\begin{equation}\label{eq:cutleak34}
 \lim_{n\to\mathcal U}
     d(D_{\kappa,n}W_{n,k}(P):W_{n,k}(Q))=0
                      \qquad(k\text{ fixed}).
\end{equation}
Keep the second estimate as stated.
\end{enumerate}

\begin{theorem}\label{thm:cuts34}
With these changes the conclusion of
Theorem~\ref{thm:pairs32} still holds.
\end{theorem}

\begin{proof}
\proofstep{The iterated ultrafilter}
Choose an ultrafilter $\mathcal V$ on the
integers $k\ge m$ containing all tails.
Use the ultrafilter on $(k,n)$ defined by
\[
 A\in\mathcal V\otimes\mathcal U
 \quad\Longleftrightarrow\quad
 \{k:\{n:(k,n)\in A\}\in\mathcal U\}\in\mathcal V .
\]
Indeed the ultrafilter axioms for complements
and intersections follow in this order from
those for the two given ultrafilters. For
bounded real quantities the limit is
$\lim_{\mathcal V}\lim_{\mathcal U}$, as is
seen by using a tolerance of half the given
size at each step. We have allowed arbitrary
index sets in \S\ref{sec:tuple32}.

\proofstep{The projected pieces}
Use $W_{n,k}(P)$ as pieces, extended by zeros
beyond coordinate $k$. In the quotient of
sequences the natural projection from the
untruncated family is an isomorphism, by
surjectivity and \eqref{eq:cut34}. It is
natural for the inclusions and translations.
Hence all convex-union sequences are exact
in this quotient, and the lengths are the
prescribed ones. These facts suffice at the
corner. Exactness for each projected family
before taking the quotient is unnecessary.

Form the tuple modules on these projected
pieces, testing the relations on the first
$m$ coordinates as before. Projection to $m$
maps the resulting module onto the module
of Proposition~\ref{prop:face32}. Indeed lift
its components separately to $W_{n,k}(P)$.
For $P=jh$, $0\le j\le b$, the kernel has length at most
$2^s\ell_n\ker(\pi_m|_{W_n(P)})$, tending
to zero. Hence for the restriction maps
in that range the commutative projection
squares have vertical isomorphisms in the
quotient. The errors are bounded there by
the same $B_{s,m}\varepsilon(r_i)$.

\proofstep{The estimates}
The first estimate in condition~5 for the
projected pieces follows from
\eqref{eq:cutleak34} and the order of the
limits. All image lengths to which this
argument is applied are bounded by the
lengths of the source pieces or a fixed
multiple thereof. The identity defects
tend to zero in the same way. The second
estimate, the annihilators and the
commutations are unchanged. In particular
the domains of the induced morphisms need
not work on a common set for infinitely
many values of $k$. The proof of
Theorem~\ref{thm:pairs32} from its construction
of the coefficient field onward now applies
unchanged. Injection of each polynomial
there holds on every $H_n^k$.
\end{proof}

\subsubsection{One estimate for a whole finite set}

Return to the model of \S\ref{sec:lifts},
including the ring, copy and polytope assumptions
of Theorem~\ref{thm:lifts15}. Use $\mathcal A
=F^{\mathcal U}$ and the full algebra $\mathcal A_J$
with the Laurent coordinates of
Theorem~\ref{thm:blocks30}. Write $j:F\to
\mathcal A$ for the constant embedding and
$R_J$ for the commutative Laurent quotient in
that theorem, so $\mathcal A_J=\mathcal A
\otimes_\Q R_J$. Use $u(v,m)=x(v)t^m$ for
the point units, with $j$ understood on $x(v)$.
Use $B$ for the absorbing polytope in $E$ and
$\bar D$ for the image of a polytope $D$ of
$E$ under $v\mapsto(v,0)$. We write
$\bar D+m$ for its translate by $(0,m)$.

Take a length-one module $H$ over a rational
algebra $S$ with length $\ell$ as in
\S\ref{sec:tuple32}. Suppose given commuting
unital rational actions
\[
     \pi:\mathcal A\longrightarrow\operatorname{End}_S(H),
 \qquad
     \theta:R_J\longrightarrow\operatorname{End}_S(H),
 \qquad
                   \ell(\pi(a)H)\le\rho(a).
\]
Thus $\pi(a)\theta(r)=\theta(r)\pi(a)$ for $a\in\mathcal A$,
$r\in R_J$. Take submodules
$W(P)\subseteq H^{\mathbb N}$ satisfying
\begin{align}
 \ell W(P)&=\lambda(e^{[P]}),\qquad
             P\subseteq Q\ \Longrightarrow\ W(P)\subseteq W(Q),
                      \label{eq:pieces34}\\
 \pi(a)\theta(t^m)W(P)&\subseteq W(Q)
  \quad(a\in\mathcal A(D),\
                        \bar D+m+P\subseteq Q). \label{eq:act34}
\end{align}
Here $\lambda$ is a linear functional on the
symbol algebra and the actions on sequences
are componentwise. In particular translations
are exact by the inverse unit. The assertions
below also hold for any family of such data
with common $\lambda$.

For a finite set $N\subset F$, a rational $u>0$
and a real $\zeta>0$ consider the condition
\begin{equation}\label{eq:den34}
 \begin{gathered}
   \sigma\in\mathcal A(uB)\cap\mathcal A^\times,\qquad
   y\in\mathcal A,\quad \rho(y)\le\zeta,\\
   \epsilon(j f)\omega(\sigma)\in
               \mathcal A(D+uB)+y\mathcal A\quad(f\in N)
 \end{gathered}
\end{equation}
for some $\sigma,y$ common to the whole set.
We retain the notation $j f=j(f)$.
Write $W_k(P)=\pi_k W(P)$, using $\pi_k$ for
projection as before, and put
$T(f,m)=\pi(j f)\theta(t^m)$.

\begin{lemma}\label{lem:den34}
Let $\bar D+m+P\subseteq Q$. If
\eqref{eq:den34} holds, then for every $g\in
\mathcal G$ and every $k\ge1$,
\begin{align}
 d\left(\sum_{f\in gN} T(f,m)W_k(P):W_k(Q)\right)
 &\le
  \lambda\big(e^{[Q]}(e^{u[\bar B]}-1)\big)
             +k\zeta . \label{eq:spread34}
\end{align}
Here $\lambda\big(e^{[Q]}(e^{u[\bar B]}-1)\big)\to0$ as $u\to0^+$,
and neither term on the right of \eqref{eq:spread34}
depends on $|N|$.
\end{lemma}

\begin{proof}
Each constant automorphism in $\mathcal G$
preserves the filtration of $\mathcal A$
by the proof of Lemma~\ref{lem:copies29}
with the same automorphism at all indices.
Choose $g_0\in\mathcal G$ agreeing with
$\epsilon$ on $N$, and apply $g g_0^{-1}$ to
\eqref{eq:den34}. We obtain a unit
$r\in\mathcal A(uB)$ commuting with $j(gN)$
and a single $y'$ of rank at most $\zeta$ such
that
\[
             r j(f)\in\mathcal A(D+uB)+y'\mathcal A
                                           \quad(f\in gN).
\]
The commutation before the automorphism follows
from the two copy embeddings. By \eqref{eq:act34},
the invertible operator $\pi(r)$ takes the sum
on the left of \eqref{eq:spread34}, together
with $W_k(Q)$, into
\[
             W_k(Q+u\bar B)+(\pi(y')H)^k .
\]
We have $\ell((\pi(y')H)^k)\le k\zeta$. Projection induces a
surjection on quotients, so
\[
 \ell W_k(Q+u\bar B)-\ell W_k(Q)
 \le \ell W(Q+u\bar B)-\ell W(Q).
\]
Now use \eqref{eq:pieces34} and the exponential
addition law. The powers of $[\bar B]$ vanish
beyond a fixed degree, proving the limit.
\end{proof}

\subsubsection{From finite tests to the action of the full algebra}

Fix the stage of Theorem~\ref{thm:window31}
for $\mathcal A_J$, with corner functional
$\lambda$. Write the directions as $\tau_i=(v_i,m_i)$
and put $C_i=T(x(v_i),m_i)$. In addition to
\eqref{eq:pieces34}--\eqref{eq:act34} suppose
the following.
\begin{enumerate}
\item The pieces $W(P)$ satisfy \eqref{eq:polyexact}
and \eqref{eq:cut34}, viewing them as constant
sequences. Choose an integer $m_0\ge1$ detecting
the pieces $W(kh)$, $0\le k\le b$, so $\pi_{m_0}$ is
injective on them. Require $C_i W(P)\subseteq W(P)$
for every $i,P$ and injection on $H$ of every
nonzero rational polynomial in the $C_i$.
\item For every $\varepsilon:\mathbb Z_{\ge0}
\to(0,\infty)$ there is a bound $L$ with
the following property. Take any finite list
of polytopes in $V=E\oplus\mathbb Z^r$, including
the polytopes $kh$, $0\le k\le b$. Take a finite list of tuples
\[
    (P,Q,D,m,a),\qquad
        \bar D+m+P\subseteq Q,\quad
        a=(a_l)_{l\ge1}\in F^{\mathbb N},\quad
                         [a_l]\in\mathcal A(D),
\]
with $P,Q$ on the list. For every $\xi>0$
and every member $A_0$ of $\mathcal U$ one
can choose $l\in A_0$, $g\in\mathcal G$ and
the following data.
\begin{itemize}
\item Take $T_i^\pm,r_i,\Lambda_i^\pm$
as in condition~3 of Hypothesis~\ref{hyp:pairs32}
with all root entries and $r_i$ at most $L$.
For commutation with algebra elements use
$\pi(j F)$ and $\theta(R_J)$. Each $\Lambda_i^\pm$
must preserve all $W_k(P)$, for every fixed
projection and every $P$.
\item Take the relations of condition~4 there
for just the listed polytopes, with $m_0$ in
place of $m$ and using $W_{m_0}(P)$.
\item Impose the second deficit of condition~5
there with bound $\xi$ for the operators
$T(g a_l,m)$ from every listed tuple, and also for
the operators $U_{i,\kappa}=C_i\Lambda_i^{\kappa_i}$
and $\Lambda_i^\pm$ at every listed polytope,
with the indicated exception for $j=i$.
\end{itemize}
\end{enumerate}
For any inclusion, $D=\{0\}$, $m=0$, $a_l=1$
give the identity. One may choose
$S,H,\pi,\theta,W$ after $\varepsilon$ provided
$\lambda$ and $m_0$ are fixed.

\begin{theorem}\label{thm:tests34}
Under the two conditions above, assume also
that for each $[a_l]\in\mathcal A(D)$ and every
$u,\zeta$ as in \eqref{eq:den34}, the set
$N=\{a_l\}$ satisfies \eqref{eq:den34} for
$\mathcal U$-almost every $l$. Then the
conclusion of Theorem~\ref{thm:window31} holds.
\end{theorem}

\begin{proof}
\proofstep{The ultrafilter}
Index the data by the finite lists, the
integer $q\ge1$ with $\xi=1/q$ and the set
$A_0$. Increase the lists and $q$, decrease
$A_0$.
This is directed, since two members of
$\mathcal U$ have intersection in $\mathcal U$.
Take an ultrafilter containing all tails.
Indeed the supersets of tails form a proper
filter by directedness. The union of any chain
of proper filters extending it is again a proper
filter. A maximal such filter by Zorn's lemma
is an ultrafilter, since adjoining any omitted
set would force it to have empty intersection
with a member, placing its complement in the
filter. Thus $l$ tends to $\mathcal U$ along that
ultrafilter. The bound $L$ permits restriction
to a member on which all the root sets and
the $r_i$ are constant. Extend the relations
by zero at any unlisted polytopes.

\proofstep{The operators}
We choose one operator for each
algebra element even when its expressions
in sections are not unique. Choose a rational
linear section $a\mapsto\widehat a$ of
$F^{\mathbb N}\to\mathcal A$ equal to the
constant lift on $j F$. This exists by
extending a basis. At the given index take
the operator for $a\otimes r$ to be
\[
                   \pi(j(g\widehat a_l))\theta(r).
\]
This is rational bilinear, hence defines
operators on the tensor product, respecting
the unit and the translations exactly. They
commute with translations by centrality
and with all $\Lambda_i^\pm$ by assumption.

\proofstep{Product identities}
The product defect for two simple tensors
has image length on $H$ at most
\[
              \rho(\widehat a_l\widehat b_l-
                                           \widehat{ab}_l)
\]
by the rank bound on $\pi$, commutation of
the two actions and rank preservation by
$g,j$. This tends to zero by the definition
of the rank ultrapower. The conclusion extends
to finite sums by subadditivity. For more
factors, insertion of a further operator on
either side of a difference cannot increase
its image length, so all fixed product
identities hold with vanishing error. The
same estimate using $\rho(a_l-\widehat a_l)$
allows the lift to be changed to any prescribed
representative for that element, with error
tending to zero.

\proofstep{The deficits}
Every element of $\mathcal A_J(B')$ for a
polytope $B'$ is a finite sum of $a\otimes
t^m$ with $a\in\mathcal A(D)$ and
$\bar D+m\subseteq B'$, by the slice description
in \S\ref{sec:block30}. For $B'+P\subseteq Q$
use the corresponding tuples for these terms.
The second deficit in condition~5 tends to zero since
$d(\sum_j X_j:Y)\le\sum_j d(X_j:Y)$. Changing the
operator by one of image length $e$ on $H$
changes this deficit by at most $2e$. On a
projection of length $k$ the change is at most
$ke$.

The first deficit on that projection tends to
zero for each term by Lemma~\ref{lem:den34}
and the singleton hypothesis, first choosing
$u,\zeta$ for the desired accuracy and then
using $l\to\mathcal U$. This proves
\eqref{eq:cutleak34}. For $U_{i,\kappa}$ and
$\Lambda_i^\pm$ this last condition follows
from the stated preservation properties.
Theorem~\ref{thm:cuts34} now applies.
\end{proof}

We next prove the singleton hypothesis and
a version for sets of unbounded cardinality.
The latter controls the growth of the pieces
under simultaneous actions, as needed in
constructing the finite relations.

\subsection{Common denominators with a rank bound}
\label{sec:den35}

\sectionopening{In this subsection, we prove the hypothesis
\eqref{eq:den34} of Lemma~\ref{lem:den34} when the number of elements
in $N$ is large compared with every fixed reciprocal error tolerance.
The point is a simultaneous choice of the exceptional ideal
(Theorem~\ref{thm:den35}), based on a rank inequality for a pencil
(Lemma~\ref{lem:pencil35}). Theorem~\ref{thm:filter35} and
Corollary~\ref{cor:spread35} then give the remaining hypothesis of
Theorem~\ref{thm:tests34} of Subsection~\ref{sec:cuts34}. We use only
the hypotheses of Theorem~\ref{thm:lifts15}.}

We write
$\langle A\rangle$ for right $K$-span in
$F$, $E_L(A)=E_L(A:\varnothing)$ and
$N\otimes A=\epsilon(N)\omega(A)$, with both
sets in $F$.

\subsubsection{A rank inequality for a pencil}

\begin{lemma}\label{lem:pencil35}
Let $f,g:X\to Y$ be homomorphisms of right
$K$-modules, $\dim_K X<\infty$. Then
\[
     \sup_{t\in\Q^\times}\dim_K (f+tg)X
        \ \ge\ \dim_K fX+d_K(g(\ker f):fX).
\]
\end{lemma}

\begin{proof}
Set $Z=g(\ker f)$. For every nonzero $t$,
$Z\subseteq(f+tg)X$. Pass to $Y/Z$, denoting
the two maps there by bars. As in the pencil
argument for Lemma~\ref{lem:constantchoice},
consider the space
\[
           (\bar f+T\bar g)\sum_{j=0}^{q-2}T^j X
                             \quad(q\ge2)
\]
of polynomials in a central variable. Its
dimension is at least $(q-1)\dim_K\bar f X$.
Indeed the constant terms fill $\bar f X$
and multiplication by $T$ embeds the preceding
space in their kernel, starting with the
zero space at $q=1$. Evaluation at $q$
distinct nonzero rationals injects this
space into the sum of the $q$ evaluated
images, by the ordinary Vandermonde inverse.
Divide by $q$, let $q\to\infty$ and restore
$\dim_K Z$. The resulting lower bound is
$\dim_K(fX+Z)$, as claimed. All dimensions
and additivity here are those of
Lemma~\ref{lem:adddim}.
\end{proof}

We also record an exact small perturbation.

\begin{lemma}\label{lem:c13-perturb}
For $a\in F$ there exists $b\in K$ of rank
$1-\rho(a)$ such that $a+b$ is a unit.
\end{lemma}

\begin{proof}
Take $aya=a$, $p=1-ay$, $q=1-ya$ and
an idempotent $e\in K$ of rank $1-\rho(a)$.
By Lemma~\ref{lem:constantchoice} choose
$v,w\in K$ successively with
\[
           \rho(evq)=\rho(pwevq)=1-\rho(a).
\]
Put $b=wev$. Then $bqF=bF$ by equality
of the ranks of the nested principal ideals,
and $aF+bF=F$ by projection with $p$. Since
$(a+b)q=bq$, the ideal of $a+b$ contains
$bF$ and therefore $aF$ as well. Use
regularity and rank one to conclude.
\end{proof}

\subsubsection{A finite estimate independent of the number of tests}

\begin{theorem}\label{thm:den35}
Let $N,A,B'$ be finite subsets of $F$,
$L>0$, $q$ a positive integer, and suppose
\[
                 E_L(N\otimes A:\omega B')<\theta .
\]
There are a unit $\sigma\in\langle A
\cup\{1\}\rangle$ and $y'\in F$ such that
\begin{align}
     \epsilon(s)\omega(\sigma)
          &\in\langle\omega B'\rangle+y' F
                                         &&(s\in N),\label{eq:den35}\\
          \rho(y') &<q\theta+q^{-1}
                                    +1-E_L(A). \nonumber
\end{align}
\end{theorem}

\begin{proof}
\proofstep{Choice of $f$}
Put $X=\langle\omega A\rangle$,
$Y=\langle\omega B'\rangle+yF$ where by
\eqref{eq:excess15} one can choose $y$ and $r$
with
\[
    d_K(\langle N\otimes A\rangle:Y)\le Lr,
                     \qquad \rho(y)+r<\theta .
\]
Use \eqref{eq:matrix15} with $n=q$, applying
$\epsilon$ to its entries. Denote the resulting
idempotent by $e$ and the entries by $u_j,v_j$.
They commute with $\omega F$ and
\[
               \rho(e)=q^{-1},\qquad
               u_j e=u_j,\qquad \sum_j u_j v_j=1 .
\]

Let $\mathcal P$ consist of all $f\in F$
such that
\[
                    fe=f,\qquad
                    fX\subseteq\langle N\otimes A\rangle .
\]
This is a rational vector space, and
$d_K(fX:Y)\le Lr$ for all $f\in\mathcal P$.
Choose $\eta>0$ so small that
\[
                     (1+2q|N|)\eta+\rho(y)<q(\theta-r).
\]
For example one may take
\[
 \eta=\frac{q(\theta-r)-\rho(y)}{2(1+2q|N|)}>0 ,
\]
since $q\ge1$ and $\rho(y)+r<\theta$.
Choose $f\in\mathcal P$ with
\[
 d_K(fX:Y)>\sup_{g\in\mathcal P}d_K(gX:Y)-\eta .
\]
For $Z=X\cap f^{-1}Y$ we have
\begin{equation}\label{eq:envelope35}
       d_K(gZ:fX+Y)\le\eta\qquad(g\in\mathcal P).
\end{equation}
Here $f^{-1}Y$ denotes preimage. Indeed
apply Lemma~\ref{lem:pencil35} to the two
left multiplications $X\to F/Y$, using that
$f+tg\in\mathcal P$.

\proofstep{The element $\sigma_0$}
The submodule $W=\sum_j u_j Z$ lies in $X$
since $u_j$ commutes with $\omega A$. Also
$X=\sum_j u_j X$ by the same commutation
and the formula for one. Consequently
\[
          d_K(X:W)\le q\dim_K(X/Z)
                   =q d_K(fX:Y)\le qLr.
\]
Choose a finitely generated $W_0\subseteq W$
with $\dim_K(W/W_0)<L\eta$.
This is possible by Lemma~\ref{lem:adddim}
since $X$ has finite dimension. Apply
Lemma~\ref{lem:constantchoice} to generators
of $W_0$ to find $\sigma_0\in W_0$ with
$W_0\subseteq\sigma_0 F$. Thus
\[
           E_L(A)=E_L(\omega A)\le
           \rho(\sigma_0)+L^{-1}d_K(X:\sigma_0F)
                     <\rho(\sigma_0)+qr+\eta.
\]
Write $\sigma_0=\sum_j u_j z_j$ with
$z_j\in Z$.

\proofstep{Conjugation}
To keep the target span fixed, take a unit
$c_0\in K$ implementing $\omega$ by conjugation
on $A$ and set $a=c_0^{-1}\sigma_0 c_0$.
Then $a\in\langle A\rangle$ since
$\sigma_0\in\langle\omega A\rangle$. Now
take $c_1\in K^\times$ implementing $\omega$
on $A\cup\{a\}$. Hence $h=c_1 c_0^{-1}$
commutes with $\omega A$ and
$h\sigma_0 h^{-1}=\omega(a)$. For each $s\in N$
and $j$ put
\[
                     g_{s,j}=\epsilon(s)h u_j .
\]
This lies in $\mathcal P$ since $u_j e=u_j$,
while $hu_j\in K$ commutes with
$\omega A$. By \eqref{eq:envelope35} and
\eqref{eq:cyclicinc} we may take $b_{s,j}\in K$
of rank at most $2\eta$ with
\[
               g_{s,j}z_j(1-b_{s,j})\in fX+Y.
\]

\proofstep{The common ideal}
Since $fe=f$, the right ideal
\[
 wF=yF+fF+\sum_{s\in N}\sum_{j=1}^q g_{s,j}z_j b_{s,j}F
\]
satisfies $\rho(w)\le\rho(y)+q^{-1}+2q|N|\eta$. Summing and then multiplying on the right
by $h^{-1}\in K$ gives
\[
          \epsilon(s)\omega(a)
               =\sum_j g_{s,j}z_j h^{-1}
                        \in\langle\omega B'\rangle+wF
                                     \qquad(s\in N).
\]
Take $b\in K$ with $\sigma=a+b$ a unit and
$\rho(b)=1-\rho(a)=1-\rho(\sigma_0)$ by
Lemma~\ref{lem:c13-perturb}. Since the copies commute,
$\epsilon(s)\omega(b)=\omega(b)\epsilon(s)\in\omega(b)F$.
Generate $y'F=wF+\omega(b)F$. Then
\[
 \rho(y')<\rho(y)+q^{-1}+2q|N|\eta+
                     1-E_L(A)+qr+\eta
      <q\theta+q^{-1}+1-E_L(A),
\]
as required.
\end{proof}

The size of $N$ enters only through the
accuracy with which we select $f$ and the
finite subspan $W_0$. The rank bound for
the common ideal is uniform in that size.

\subsubsection{The sets approximating a space of sections}

For a rational polytope $D$, $t>0$ rational
and a finite $N\subset F$ put
\begin{equation}\label{eq:defect35}
   e_{D,t}(N)=\lim_{i\to\mathcal U}
      E_{\kappa_i}(N\otimes\mathcal S_i(tB):
                         \omega\mathcal S_i(D+2tB)).
\end{equation}
We say a property holds eventually at $D$ if
there are finitely many pairs $(t_k,\delta_k)$, with
$t_k>0$ rational and $\delta_k>0$, such that it holds
for every finite $N$ with $e_{D,t_k}(N)<\delta_k$ for all $k$. This defines a filter
$\mathcal F_D$ on finite subsets of $F$.
Indeed the empty set passes all the tests,
and we will often arrange that $N$ contain
one when $0\in D$.

These tests are preserved
by passing to subsets or a copy $gN$ for
$g\in\mathcal G$. For the latter use the action
on the first copy alone in \S\ref{sec:lifts}.
The defects are subadditive for unions and
decrease under enlargement of $D$. All these
claims follow termwise from \eqref{eq:excess15}.
In particular $e_{D,t}$ is unchanged on
replacing $N$ by $\epsilon N$ or $\omega N$
by finite agreement. Taking finite subsets of
$\langle N\rangle$ can only decrease the
defect, since $\epsilon K$ commutes with
$\omega F$. The singleton $\{x(v)\}$ passes
all tests when $v\in D$, by the grid condition
and the definition of $\mathcal S_i$.

\begin{lemma}\label{lem:test35}
For $a=[a_l]\in\mathcal A$,
\begin{equation}\label{eq:test35}
   a\in\mathcal A(D)
      \quad\Longleftrightarrow\quad
      \lim_{l\to\mathcal U}e_{D,t}(\{a_l\})=0
                         \quad(t>0\text{ rational}).
\end{equation}
More generally for rational polytopes $P,Q$,
\begin{equation}\label{eq:actiondefect35}
 \lim_{l\to\mathcal U}\lim_{i\to\mathcal U}
     E_{\kappa_i}(\{a_l\}\otimes\mathcal S_i(P):
                 \omega\mathcal S_i(Q))
                 \le d_R(aV(P):V(Q)).
\end{equation}
Here $V(P),R$ have the meanings of
\S\ref{sec:lifts}.
\end{lemma}

\begin{proof}
\proofstep{The action defect}
We give the details for the dependence on
the first index in \eqref{eq:actiondefect35}.
Use \eqref{eq:fingen15} for
$S_i=\omega\mathcal S_i(P)$, and put
$T_i=\omega\mathcal S_i(Q)$, $n=\kappa_i$.
Left multiplication of \eqref{eq:fingen15}
by $\epsilon^2(a_l)$ commutes with $C_n$,
and yields
\[
 \langle C_n\epsilon(\epsilon(a_l)S_i)\rangle
   \subseteq\sum_j C_n\epsilon^2(a_l) z_{ji}K+
                  C_n\epsilon(\epsilon(a_l)y_i)F .
\]
The last ideal has rank at most $\rho(y_i)/n$.
In the limit the listed vectors before
compression represent the generators $a\xi_j$
of $aV(P)$. For any $\eta>0$ take successive corrections $h_j\in R$
for these generators modulo $V(Q)$ with
\[
 a\xi_j(1-h_j)\in V(Q)+\sum_{k<j}a\xi_kR,\qquad
 \sum_j\rho(h_j)\le d_R(aV(P):V(Q))+\eta .
\]
At a pair $(l,i)$ write the
corresponding relations with representatives.
Thus $\epsilon^2(a_l)z_{ji}$ is the sum of
its right multiple by the representative
of $h_j$, a combination of earlier vectors,
a vector of $\langle\epsilon T_i\rangle$ and
an error $z'_j$ with $\nu_n(z'_j)$ tending
to zero along the pairs.
By \eqref{eq:uncompress15} at scale $n$
and substitution of these finitely many
relations after compression,
\[
 E_n(\epsilon(a_l)S_i:T_i)
          \le \rho(y_i)+
           \sum_j\big(\rho(h_j(l,i))+\nu_n(z'_j)\big).
\]
Indeed in $nE_n$ the exceptional ideal
contributes at most $\rho(y_i)$, the right multiples
contribute at most the ranks of the coefficients
by \eqref{eq:cyclicinc}, and the residual contributions
are exactly bounded by the defining seminorms.
Take the two limits in the displayed order
of \eqref{eq:actiondefect35}, then decrease
$\eta$ to zero.

\proofstep{The test for $\mathcal A(D)$}
Now $a\in\mathcal A(D)$ implies
$aV(tB)\subseteq aM(tB)\subseteq M(D+tB)
\subseteq V(D+2tB)$, giving necessity in
\eqref{eq:test35}. Conversely use
\eqref{eq:dist15} with $S=\epsilon(a_l)
\omega\mathcal S_i(tB)$,
$T=\omega\mathcal S_i(D+2tB)$ and $n=\kappa_i$.
It bounds the distance from
$\epsilon^2(a_l)V_i(tB)$ to $V_i(D+2tB)$
in $\nu_n$ by the excess appearing in
\eqref{eq:defect35}. Since $D+2tB\subseteq
D+4tB$, the vanishing tests imply those
of Lemma~\ref{lem:testsec15}. This proves
sufficiency.
\end{proof}

\begin{theorem}\label{thm:filter35}
For each $D,u,\zeta$ as in \eqref{eq:den34},
that condition holds eventually at $D$.
Consequently Theorem~\ref{thm:tests34}
requires only its two numbered conditions
under the hypotheses of
Theorem~\ref{thm:lifts15}.
\end{theorem}

\begin{proof}
Take $t=u/2$ and $c=\min(1,v_t)>0$ from
\eqref{eq:stable15}. Choose $q\ge1$ and
$\theta>0$ with $q\theta+1/q<\zeta$. Suppose
$e_{D,t}(N)<c\theta$. Then for $\mathcal U$-almost
all $i$ we have
\[
  E_{c\kappa_i}\big(N\otimes\mathcal S_i(tB):
                  \omega\mathcal S_i(D+uB)\big)<\theta ,
\]
since $E_{cL}\le c^{-1}E_L$ for $c\le1$.
Moreover
$\lim_{i\to\mathcal U}E_{c\kappa_i}(\mathcal S_i(tB))
 =\min(1,v_t/c)=1$. Apply Theorem~\ref{thm:den35}
at these indices with $A=\mathcal S_i(tB)$,
$B'=\mathcal S_i(D+uB)$. In the rank
ultrapower the units give a unit $\sigma$,
taking the coordinatewise inverses, and the
common exceptions give $y$ with $\rho(y)\le
q\theta+1/q<\zeta$. For each fixed $s\in N$
take representatives of both terms in the
decomposition \eqref{eq:den35} and pass to
the ultrapower. The resulting error belongs
to $y\mathcal A$.

To check the remaining degrees, any sequence
in $\langle g_i\mathcal S_i(P)\rangle$ with
$g_i\in\mathcal G$ defines an element of
$\mathcal A(P)$ by \eqref{eq:tinysec15}
and Lemma~\ref{lem:testsec15}, enlarging
$P$ by arbitrarily small positive multiples
of $B$ there. This includes the image under
$\omega$ by finite agreement. An additional
term in $K$ is allowed when $0\in P$ since
$K^{\mathcal U}\subseteq\mathcal A(0)$.
Thus $\sigma\in\mathcal A(tB)\subseteq
\mathcal A(uB)$ and all the remaining terms
have degree in $D+uB$. This proves
\eqref{eq:den34}. The final assertion follows
from \eqref{eq:test35}.
\end{proof}

\begin{corollary}\label{cor:spread35}
For fixed $P,Q,D,m,k$ as in
Lemma~\ref{lem:den34} and every $\xi>0$ we
have eventually at $D$
\[
       \sup_{g\in\mathcal G}
       d\left(\sum_{f\in gN} T(f,m)W_k(P):
                                    W_k(Q)\right)<\xi .
\]
If $D=\{0\}$, $m=0$, $P=Q$ and $C_i W(P)
\subseteq W(P)$ for all $i$, we may replace
the sum by
\[
 \sum_{f\in gN}\sum_{(b_i)\in J}
 T(f,0)\prod_i C_i^{b_i}W_k(P)
 \qquad(J\subseteq\mathbb Z_{\ge0}^s\text{ finite})
\]
with the same threshold.
\end{corollary}

\begin{proof}
Choose $u,\zeta$ with the right side of
\eqref{eq:spread34} strictly smaller than
$\xi$. Apply Theorem~\ref{thm:filter35}
and Lemma~\ref{lem:den34}. For the last
assertion the new images are contained
in the original ones.
\end{proof}

\section{Finite test sets, relations and common evaluations}\label{sec:grp12}

\sectionopening{In this section, we reduce condition~2 of
Subsection~\ref{sec:cuts34} to one comparison in each direction, and
we construct the relations needed for it from common evaluations. In
Subsection~\ref{sec:prod36} we show that the filters of
Section~\ref{sec:grp11} are compatible with independent products of
finite sets (Theorem~\ref{thm:prod36}) and introduce finite products of
sets of terms (Lemma~\ref{lem:fit36}). In Subsection~\ref{sec:ind37}
we show that Hypothesis~\ref{hyp:step37}, a single comparison for each
direction, implies the conclusion of Theorem~\ref{thm:window31}
(Theorem~\ref{thm:ind37}). In Subsection~\ref{sec:gr38} we obtain the
relations required in Hypothesis~\ref{hyp:step37} from two values attached to
the same tuple of evaluations (Theorem~\ref{thm:match38}). We reduce
the hypotheses of this comparison to estimates on a grid in
Section~\ref{sec:grp13}.}

\subsection{Products and disjoint copies of finite test sets}
\label{sec:prod36}

\sectionopening{In this subsection, we prove the estimates for
independent products of several varying sets that are used in
Subsection~\ref{sec:ind37}. We first show that the condition
\eqref{eq:den34} on common denominators describes the whole filter
$\mathcal F_D$ (Lemma~\ref{lem:reverse36}). We then fix the
permutation structure used to form independent products, show that
the filters are compatible with such products
(Theorem~\ref{thm:prod36}), and record two consequences for finite
products of sets of terms (Lemma~\ref{lem:fit36}).}

\subsubsection{Recovering the tests from a denominator}

\begin{lemma}\label{lem:reverse36}
Suppose \eqref{eq:den34} holds for $N,D,u,\zeta$.
If $0<u<t/2$ and $P=D+(3t/2)B$, with rational
$u,t$, then
\begin{equation}\label{eq:reverse36}
        e_{D,t}(N)\le\zeta+
               \rank M(P+uB)-\rank M(P) .
\end{equation}
Thus for each member $\mathcal N$ of
$\mathcal F_D$ there are $u,\zeta>0$ such
that every finite $N$ satisfying
\eqref{eq:den34} lies in $\mathcal N$.
\end{lemma}

\begin{proof}
Use the data $\sigma,y$ of \eqref{eq:den34}.
Put $b=\omega(\sigma)$, $a=b^{-1}$,
$w=ay$ and $Q=D+2tB$. By
Lemma~\ref{lem:copies29}, $b\in\mathcal A(uB)$.
Since $\epsilon(j s)$ commutes with $b$,
for $s\in N$ we have
\[
       \epsilon(j s)=a\beta_s+w c_s,\qquad
          \beta_s\in\mathcal A(D+uB),\qquad
          c_s\in\mathcal A.
\]
Choose representatives, writing
\[
       \epsilon(s)=a_l\beta_{s,l}+w_l c_{s,l}+r_{s,l},
           \qquad\lim_{l\to\mathcal U}\rho(r_{s,l})=0 .
\]
For fixed $l,i$, set
$X=\mathcal S_i(tB)$, $Y=\mathcal S_i(P)$,
$Z=\mathcal S_i(Q)$ and $n=\kappa_i$.
The finite estimate we need is
\begin{align*}
 E_n((\epsilon N)\otimes X:\omega Z)
  &\le \rho(w_l)+\sum_{s\in N}\rho(r_{s,l})\\
  &\quad+\sum_{s\in N}
           E_n(\{\beta_{s,l}\}\otimes X:\omega Y)
            + E_n(\{a_l\}\otimes Y:\omega Z).
\end{align*}
Indeed discard the right ideals generated
by $\epsilon(w_l)$ and the individual
$\epsilon(r_{s,l})$. The remaining terms
are $\epsilon(a_l)$ times the terms with
$\beta_{s,l}$. Compare first with
$\epsilon(a_l)\omega Y$, then with $\omega Z$.
Here we used
\[
          E_n(S:T)\le E_n(S:U)+E_n(U:T).
\]
For this inequality add the two exceptional
ideals. Modulo their sum and $\langle T\rangle$
the dimension of the image of $\langle S\rangle$
is at most the dimension of the image of
$\langle U\rangle$ plus the dimension still
left after killing that image. The two
summands are at most the respective defects
in the original dimension terms. Take infima,
using also the left multiplication inequality
of \S\ref{sec:lifts}.

Take the inner limit in $i$ and outer limit
in $l$. The left side gives $e_{D,t}(N)$
by invariance under $\epsilon$. On the right
the first term gives $\rho(w)\le\zeta$.
All terms with $\beta_s$ give zero by
\eqref{eq:actiondefect35}, since
\[
         \beta_s V(tB)\subseteq
              M(D+(t+u)B)\subseteq V(P).
\]
The remaining term is at most
\[
 \begin{split}
 d_R(aV(P):V(Q))&\le d_R(aM(P):M(P))\\
   &=d_R(M(P):bM(P))
                \le\rank M(P+uB)-\rank M(P).
 \end{split}
\]
Here $M(P)\subseteq V(Q)$, and both $M(P)$
and the isomorphic $bM(P)$ are contained
in $M(P+uB)$. This proves \eqref{eq:reverse36}.

The two sums in the proof used only finiteness
of $N$. The resulting bound is independent
of its size. By \eqref{eq:cont15},
$\rank M(P+uB)-\rank M(P)\to0$ as $u\to0$. Choose
$u,\zeta$ for the finitely many tests defining
a subset of $\mathcal N$.
\end{proof}

\subsubsection{The permutations used for products}

From now on in the construction of finite
relations impose the following additional
structure on the copies. Take an uncountable
set $\Omega$ and two injections $e_0,e_1$
of $\Omega$ into itself whose images partition
$\Omega$. The group of permutations of
$\Omega$ acts on $F$ through $\mathcal G$.
We use these permutations for $g$ in
\S\ref{sec:cuts34}. Each $f\in F$ has a
countable support, where a support of $f$ is a set
$T\subseteq\Omega$ such that
\[
 gf=f\quad\text{for every permutation $g$ of $\Omega$ with }
 g|_T=\mathrm{id}_T .
\]

For these supports
the maps $\epsilon,\omega$ are the actions
of $e_0,e_1$, respectively. More precisely, if $T$ is a countable support of $f$, then
\[
 \epsilon(f)=gf\quad(g|_T=e_0|_T),\qquad
 \omega(f)=gf\quad(g|_T=e_1|_T)
\]
for every permutation $g$ of $\Omega$ with the indicated restriction. Such extensions exist since deleting a
countable subset does not change the infinite
cardinality of $\Omega$. Existence can also
be seen by adjoining a disjoint countably
infinite set to the union of the domain and
range of the partial bijection, extending
there and taking the identity outside.

We spell out how supports may be chosen simultaneously. The image of a support under
a permutation supports the image element,
by conjugation. Countable unions support
countable families, their sums and products
when defined by finite expressions. A
permutation agreeing with another on a
support gives the same value. Two countable
supports $T_1,T_2$ of the same tuple can be
replaced by their intersection $T$. Indeed
if $g$ fixes $T$ pointwise, choose $a$ fixing
$T_1$ pointwise and moving $T_2\setminus T$
off $gT_1\cup T_1$. Then $a^{-1}g$ on
$T_1$ extends to a permutation $b$ fixing
$T_2$ pointwise. Hence $ab$ fixes the tuple
and agrees with $g$ on $T_1$. This proves
the assertion and lets us shrink to common
supports when comparing two placements.

Thus compositions
of the two embeddings act by the corresponding
word of injections, on each support. If
$x,x'\in F$ have disjoint countable supports,
then $xx'=x'x$.
Indeed $x,x'$ are simultaneous permutation
images of a pair $\epsilon(f),\omega(f')$
by extending the two inverse injections on
the specified supports. The same reasoning
applies to any finite collection of disjoint
copies, using words of the same length with
distinct images.

On the four subsets $e_i e_j(\Omega)$ the rule
$e_i e_j(p)\mapsto e_j e_i(p)$ defines one
permutation. It acts on all of $F$ and on
$\mathcal A$ by the corresponding exchange
of the two middle embeddings, fixing the
other two. In particular it preserves all
pieces $\mathcal A(P)$ by the argument of
Lemma~\ref{lem:copies29}. These permutation
hypotheses only describe the positions of
the copies. They make no assertion about the
numerical product formula \eqref{eq:product30}.

\begin{theorem}\label{thm:prod36}
For any $\mathcal N\in\mathcal F_{D+D'}$
there are $\mathcal V\in\mathcal F_D$ and
$\mathcal V'\in\mathcal F_{D'}$ such that
\[
             N\otimes N'\in\mathcal N
                 \quad(N\in\mathcal V,\ N'\in\mathcal V').
\]
The same holds for the product of any
independently positioned copies of $N,N'$,
meaning their images under permutations with
disjoint resulting countable supports, and
for any subset of that product.
\end{theorem}

\begin{proof}
Choose $u,\zeta$ for a basic system of
tests contained in $\mathcal N$ by
Lemma~\ref{lem:reverse36}. By
Theorem~\ref{thm:filter35}, one can require
\eqref{eq:den34} for $N,N'$ separately at
$u/2,\zeta/2$, with data $\sigma,y$ and
$\sigma',y'$. Write
\[
       z_s=\epsilon(j s)\omega(\sigma)
                      =\beta_s+y c_s
                   \qquad (\beta_s\in\mathcal A(D+(u/2)B)),
\]
and similarly $z'_{s'}$. Then
\[
 \epsilon(z_s)\omega(z'_{s'})
       -\epsilon(\beta_s)\omega(\beta'_{s'})
           \in\epsilon(y)\mathcal A+\omega(y')\mathcal A.
\]
This follows by subtracting one term at a
time and using commutation of the two images.
The sum ideal is $e\mathcal A$ for some $e$ with
$\rho(e)\le\rho(y)+\rho(y')\le\zeta$, and the subtracted product is in
$\mathcal A(D+D'+uB)$ by
Lemma~\ref{lem:copies29}. Apply the permutation
exchanging the middle embeddings. The first
term becomes
\[
   \epsilon\big(j(\epsilon(s)\omega(s'))\big)
               \omega\big(\epsilon(\sigma)\omega(\sigma')\big).
\]
The new denominator $\epsilon(\sigma)
\omega(\sigma')$ is a unit of degree in
$uB$, so \eqref{eq:den34} holds for $N\otimes N'$.
Any other independent placement is a common
permutation of this product, by extension on
the two disjoint supports. The basic tests
are invariant under permutations and preserved
on subsets. This gives both conclusions.
\end{proof}

\subsubsection{Products of finite sets of terms}

Use $h,b$ from Theorem~\ref{thm:window31}.
For the rest of the construction take $0\in h$.
This can be imposed when selecting the testing
stage. Indeed translate by $-v$ for any vertex
$v$ of $h$. The vertex $v$ is already in the
stage group, the summand conditions up to
translation and the vertex count are unchanged,
and the two stages dominate each other since
the difference of polarizations in either
direction is a point. Thus all sufficiently
late requirements are preserved. The
pieces at the degrees $k(h-v)$, $0\le k\le b$,
are invertible translations
of the ones at $kh$ by the unit at $-kv$.
These translations act coordinatewise, so
the same projection detects the new pieces
and the two lengths agree.

Let $\Gamma$ be the additive monoid of
pairs $(D,m)$ of a rational polytope of $E$
and $m\in\mathbb Z^r$, with Minkowski addition
and zero $(\{0\},0)$. For a polytope $P$ of
$V$ put
\[
     B(P)=\{(D,m):\bar D+m\subseteq P\},\qquad
     \mathcal B=B(bh),\qquad
     D_*=\operatorname{pr}_E(bh).
\]
In particular $0\in B(kh)\subseteq\mathcal B$
for $0\le k\le b$ since $0\in h$. Every
$(D,m)\in\mathcal B$ satisfies $D\subseteq D_*$
and only finitely many such $m$ occur, by
boundedness of the projection on the real
span of the lattice.

A term is a triple $(f,\gamma,\nu)$ in
$F\times\Gamma\times\mathbb Z_{\ge0}^s$;
we call $\gamma$ its index.
Use the product
\[
 (f,\gamma,\nu)(f',\gamma',\nu')=(ff',\gamma+\gamma',\nu+\nu')
\]
with unit $(1,0,0)$. Move terms by moving their
coefficients. Given a finite list
\[
                      (U_a,q_a)_{a\in I}
\]
of finite sets of terms containing the unit
with integers $q_a\ge0$, form the product
of $q_a+1$ independently placed copies of
each $U_a$. This means the set of all
products, choosing one term from each copy.

Here a support for a set of terms is a common
support for its coefficients. Any two
placements on disjoint supports give the
same product up to a common permutation,
since the maps on the different supports
can be prescribed simultaneously. The
order is immaterial by commutation on
disjoint supports.

We say the list fits $(N,d)$ if there is
such a placement for which every product
term $(f,\gamma,\nu)$ with $\gamma\in
\mathcal B$ has $f\in N$ and $\nu_j\le d$
for all $j$. For $Z\subset F$ finite and
$d\ge0$ an integer write
\[
  U(Z,d)=\{(f,0,\nu): f\in Z,\ 0\le\nu_j\le d
                                     \text{ for every }j\}.
\]
We use two consequences of
Theorem~\ref{thm:prod36}.

\begin{lemma}\label{lem:fit36}
\begin{enumerate}
\item Fix $\mathcal N\in\mathcal F_{D_*}$.
Let $U(l)$ be a finite list of terms, including
the unit, with indices and exponents independent
of $l$, each term of index $(D,m)$ having
coefficient $f_l$ with $[f_l]\in\mathcal A(D)$.
Given $q\ge0$, for $\mathcal U$-almost all $l$
the single pair $(U(l),q)$ fits some $(N,d)$
with $N\in\mathcal N$.
\item For fixed $\mathcal N\in\mathcal F_{D_*}$
and $q\ge0$ there are
$\mathcal N'\in\mathcal F_{D_*}$ and
$\mathcal Z\in\mathcal F_{\{0\}}$ such that
whenever $N'\in\mathcal N'$, $Z\in\mathcal Z$
with $1\in Z$, and a list fits $(N',d)$,
one can adjoin $(U(Z,d),q)$ and the new
list fits some $(N,d')$ with $N\in\mathcal N$.
\end{enumerate}
\end{lemma}

\begin{proof}
For the first statement form the $q+1$
copies by a fixed binary tree of the two
embeddings, using identities in any unused
leaves. For each choice of one entry per
copy with resulting index $(D',m')$ in
$\mathcal B$, the singleton of the product
coefficient tends to $\mathcal F_{D'}$
along $\mathcal U$, by \eqref{eq:test35}
and repeated use of Theorem~\ref{thm:prod36}.
The placements for each $l$ are indeed
independent since each of the finitely
many injections can there be represented
on the required supports by a permutation.
As $D'\subseteq D_*$ the singleton passes
the tests for $D_*$ as well. There are
only finitely many choices of entries.
By subadditivity their union belongs to
$\mathcal N$ for $\mathcal U$-almost all $l$.
Take $d$ bounding the finitely many sums
of exponents.

For the second statement use
Theorem~\ref{thm:prod36} repeatedly, with
$q+1$ factors of degree $\{0\}$ and one
of degree $D_*$. Choose basic neighborhoods
for the factors, taking the intersection for
the repeated ones. Make the given placement
for the old list and include the supports
of $N'$ in its support. Place the $q+1$
new copies off this support and each other.
If a new product has index in $\mathcal B$
the old product already did, since the
adjoined indices are zero. Its coefficient
therefore lies in the product of $N'$ with
the $q+1$ copies of $Z$, which belongs to
$\mathcal N$. We can take this as $N$ and
$d'=(q+2)d$. The choice of neighborhoods
precedes the choice of $d$ and of the
original list.
\end{proof}

\subsection{Constructing the relations one direction at a time}
\label{sec:ind37}

\sectionopening{In this subsection, we reduce condition~2 of
Subsection~\ref{sec:cuts34} to a single comparison of two mixtures of
operators in each direction (Hypothesis~\ref{hyp:step37}). A
potentially large list of tests is needed to approximate the full
algebra action. It is handled by a selection argument
(Lemma~\ref{lem:smooth37}) based on the products of
Subsection~\ref{sec:prod36}. The number of coordinates in the single
comparison depends only on the already chosen root bounds and on the
fixed degrees $kh$, $0\le k\le b$. The order of these choices matters, since the desired error at a direction is a function of
the bounds for earlier directions. The induction over the directions
is Theorem~\ref{thm:ind37}. Subsections~\ref{sec:gr38} and~\ref{sec:grid40} give
sufficient conditions for this hypothesis.}

\subsubsection{The comparison in one direction}

Use \S\S\ref{sec:cuts34}--\ref{sec:prod36},
including condition~1 just before
Theorem~\ref{thm:tests34}, with the same
$H,\pi,\theta,W,C_i$. Fix a unital rational
subalgebra $\mathcal O$ of
$\operatorname{End}_S(H)$ commuting with
$\pi(j F)$ and $\theta(R_J)$ and preserving
all $W_k(P)$ by diagonal action. For use in
hypotheses about existence one may specify
a family of submodules of each $H^p$ as
admissible. Include the $W_{m_0}(kh)$ for
$0\le k\le b$, zero and whole modules, and
assume closure under finite sums in one
ambient module, finite direct sums, images
and inverse images under matrices with
entries in the rational algebra generated
by $\mathcal O,\pi(j F),\theta(R_J)$.

We may always state a sufficient condition
with all submodules admissible. The restriction
allows hypotheses verified only on a smaller
family.

Say a statement holds for all sufficiently
displaced copies $gN$ of a finite set $N$ if
there are a countable support $S_0$ of $N$
and a countable $A\subset\Omega$ such that
it holds whenever $gS_0\cap A=\varnothing$.
We allow the statement to depend on the
images of individual elements. We use this
also for finite sets of terms, by their
coefficients. Finitely many such requirements
for the same set hold simultaneously, by
taking unions of both kinds of countable
sets and displacing the support off the
other set. For the existence of the permutation
use a disjoint countable set as in
\S\ref{sec:prod36}.

For a commuting tuple $\Theta$ of $s$ units
of $\mathcal O$ and a term $z=(f,(D,m),\nu)$
write
\[
      A_\Theta(z)=T(f,m)\prod_{j=1}^s
                                         (C_j\Theta_j)^{\nu_j}.
\]
Then $A_\Theta(zz')=A_\Theta(z)A_\Theta(z')$
for all terms $z,z'$, even when their
coefficients do not commute, by the stated
commutations.

For a $p$-tuple of such parameters
$\boldsymbol\Theta=(\Theta_l)_{l=1}^p$, a
finite set $U$ of terms and $M\subseteq H^p$ put
\[
    S_{\boldsymbol\Theta}(U,M)
       =\sum_{z\in U}\operatorname{diag}_{l}
                                     (A_{\Theta_l}(z))M .
\]
Recall $U(N,d)$ from \S\ref{sec:prod36}.
Write
\begin{gather*}
 \Theta[i=L]=(\Theta_1,\ldots,\Theta_{i-1},L,\Theta_{i+1},\ldots,\Theta_s),
\\
 \Theta[i=L^\pm]=(\Theta[i=L^+],\Theta[i=L^-]).
\end{gather*}

\begin{hypothesis}\label{hyp:step37}
For every $1\le i\le s$, $p\ge1$ and
$\alpha>0$ there is $\delta>0$ with the
following property. For each
$\mathcal Z\in\mathcal F_{\{0\}}$ there is
an integer $R\ge1$ such that eventually at
$D_*$ for $N$ one can choose $Z\in\mathcal Z$
containing $1$ for which the following
implication holds.

Take any integer $d\ge0$, $p$ parameters
$\Theta_l$ as above with all entries
commuting and $(\Theta_l)_i=1$, and any
admissible $M\subseteq H^p$. Assume
\begin{equation}\label{eq:stepin37}
            d\big(S_{\boldsymbol\Theta}
                     (U(gZ,d),M):M\big)\le\delta
        \quad\text{for all sufficiently displaced }gZ .
\end{equation}
Here $d(\cdot:\cdot)$ denotes the length
deficit of \S\ref{sec:tuple32}, independently
of the integer $d$. Then there exist
\begin{enumerate}
\item commuting $L^\pm\in\mathcal O$,
annihilated respectively by
$\prod_{t\in T^\pm}(X-t)$ for disjoint
nonempty $T^\pm\subseteq\{1,\ldots,R\}$,
commuting with all the stated parameters,
\item an admissible relation $Y(\Theta)
\subseteq H^2$ for every parameter occurring
on the list.
\end{enumerate}
The list $(Y(\Theta_l))_l$ preserves $M$
within $\alpha$ in \eqref{eq:preserve32}.
For each parameter on the list,
\begin{equation}\label{eq:stepout37}
  \ell S_{\Theta[i=L^\pm]}
                (U(gN,d),Y(\Theta))\le1+\alpha
       \quad\text{for all sufficiently displaced }gN .
\end{equation}
One may in advance prescribe finitely many
elements of $\mathcal O$ with which both
$L^\pm$ must commute and finitely many
admissible submodules of finite powers of
$H$ which both must preserve diagonally.
These choices are made after $Z$ and do
not affect $R$.
\end{hypothesis}

The assertion for a fixed list of admissible
$M_c\subseteq H^{p_c}$, $1\le c\le a$, each
with its own $p_c$-tuple of parameters
$\boldsymbol\Theta^{(c)}$, follows from the
hypothesis applied with
\[
 p=p_1+\cdots+p_a,\qquad
 M=M_1\oplus\cdots\oplus M_a,\qquad
 \boldsymbol\Theta=(\boldsymbol\Theta^{(1)},\ldots,
                    \boldsymbol\Theta^{(a)}).
\]
Indeed
$S_{\boldsymbol\Theta}(U,M)\subseteq
\bigoplus_c S_{\boldsymbol\Theta^{(c)}}(U,M_c)$,
so for every finite set $U$ of terms
\[
 d\big(S_{\boldsymbol\Theta}(U,M):M\big)
 \le\sum_{c=1}^a
    d\big(S_{\boldsymbol\Theta^{(c)}}(U,M_c):M_c\big).
\]
Use the threshold $\delta/a$ on
each group. The module of pairs of lifts
in \eqref{eq:preserve32} is the direct sum
of the individual modules of pairs. Hence
each projection loss separately is at most
the joint loss. All modules use the same $L^\pm$,
and equal parameters give the same $Y$.

\subsubsection{A selection argument for a finite list}

We record how to add the action estimates
to \eqref{eq:stepout37}. We use two finite
nonempty collections $\mathcal T_0,\mathcal
T_1$ of subsets of $\Gamma$, keeping
$\mathcal T_0$ fixed and permitting
$\mathcal T_1$ to vary. For a pair of
parameters $\boldsymbol\Psi$, a family of
relations $X(B')$ indexed by subsets of
$\Gamma$, and a pair $(U,q)$ of the type
used in Lemma~\ref{lem:fit36}, consider the
estimates below for $a=0,1$, required for
all sufficiently displaced $gU$.
\begin{equation}\label{eq:smooth37}
 \begin{gathered}
   d\left(S_{\boldsymbol\Psi}
           (gU_{B',B''},X(B')):X(B'')\right)
                         \le\frac{4|\mathcal T_a|}{q+1}
                   \quad(B',B''\in\mathcal T_a),\\
   U_{B',B''}=\{(f,\gamma,\nu)\in U:
                                  \gamma+B'\subseteq B''\}.
 \end{gathered}
\end{equation}

\begin{lemma}\label{lem:smooth37}
Fix a list $(U_a,q_a)_{a\in I}$ fitting
$(N,d)$, a pair of parameters
$\boldsymbol\Psi$ and an admissible
relation $Y$. Suppose
\begin{equation}\label{eq:near37}
                \ell S_{\boldsymbol\Psi}
                       (U(gN,d),Y)\le1+\alpha
       \quad\text{for all sufficiently displaced }gN.
\end{equation}
Let $\mathcal I$ be a finite collection of
operators in $\mathcal O$ containing the
identity, with rational span a subalgebra,
and commuting with all entries of the two
parameters. Write $\gamma_0(D,m)=\theta(t^m)$.
Suppose the constant list of two copies of
$Y$ preserves the graph of each
$\gamma_0(\gamma)r$ for $\gamma\in\mathcal B$,
$r\in\mathcal I$, within $\alpha$.
There are admissible relations $X(B')$
such that
\begin{align*}
      &Y\subseteq X(B')\quad(0\in B'),\\
      &\ell X(B')\le
       1+(1+2|\gamma_0(\mathcal B)|\,|\mathcal I|)\alpha
                                    \quad(B'\subseteq\mathcal B).
\end{align*}
Every $X(B')$ is preserved diagonally by
$\mathcal I$, and \eqref{eq:smooth37} holds
for each listed pair with these relations.
\end{lemma}

\begin{proof}
\proofstep{The relations}
For a finite set $V'$ of terms containing
the unit write
\[
  Y_0=\sum_{r\in\mathcal I}(r\oplus r)Y,\qquad
  X_{V'}(B')=S_{\boldsymbol\Psi}
             (\{(f,\gamma,\nu)\in V':\gamma\in B'\},Y_0).
\]
These are admissible. Each $X_{V'}(B')$
is preserved by $\mathcal I$, by commutation
and the algebra property of the span.
It contains $Y$ when $0\in B'$.

\proofstep{Selection of copies}
Choose supports $S_0,A$ for the displacement
in \eqref{eq:near37}, with $A$ the set to
avoid. Form $V'$ from independently placed
copies of the $U_a$ supported off $A$, using
at most $q_a+1$ copies of each. The empty
product is the singleton unit.

Define
\[
     v(V')=\sum_{c=0}^1
          \sum_{B'\in\mathcal T_c}
                    \frac{\ell X_{V'}(B')}{4|\mathcal T_c|}.
\]
It lies in $[0,1]$ since $\ell(H^2)=2$.
Starting with the empty product, whenever
possible choose a listed pair and adjoin a
new independent copy of $U_a$ off $A$ with
\[
                v((gU_a)V')>v(V')+1/(q_a+1).
\]
In this rule one may test every pair even
without imposing the count limit. Indeed,
after $q_a+1$ successful steps for one pair
we would have $v(V')>1$. Thus the limit
can never be violated. Only finitely many
steps are possible, giving a final $V'$.

For each $a$ and all sufficiently displaced
$gU_a$,
\[
 v((gU_a)V')\le v(V')+1/(q_a+1),
\]
since displacement can ensure
disjointness from $A$ and all previously
used supports. The individual summands are
nondecreasing by the unit. For $B',B''\in
\mathcal T_c$, multiplicativity gives
\[
 S_{\boldsymbol\Psi}\big(g(U_a)_{B',B''},
                                X_{V'}(B')\big)
                       \subseteq X_{(gU_a)V'}(B'').
\]
The latter contains $X_{V'}(B'')$, and
\[
 \ell X_{(gU_a)V'}(B'')-\ell X_{V'}(B'')
     \le\frac{4|\mathcal T_c|}{q_a+1}.
\]
This proves
\eqref{eq:smooth37} with $X=X_{V'}$.

\proofstep{The length bound}
It remains to verify the length bound on
the box. Add unused copies to the product
temporarily, and take their unit terms.
By the fit assumption, a permutation $h_0$
takes all coefficients of $V'$ with index
in $\mathcal B$ into $N$, and their degrees
are at most $d$ in each coordinate. Let
$T$ support the coefficients of $V'$ off
$A$. Choose a permutation $h_1$ fixing $T$
pointwise and moving $h_0^{-1}S_0\setminus T$
off $A\cup T$. Then $g=h_1 h_0^{-1}$ meets
the displacement condition for $N$ and
$gN$ contains all the specified coefficients
of $V'$ in their actual positions. In
particular it contains $1$, since
$0\in\mathcal B$. Put
\[
                     Z'=S_{\boldsymbol\Psi}
                                (U(gN,d),Y).
\]
It contains $Y$ and has length at most
$1+\alpha$ by \eqref{eq:near37}.

For $Q=\gamma_0(\gamma)r$ as in the
hypothesis,
\[
 \ell\{y_1:\ \exists y_2,\ (y_1,y_2)\in Y,\ (Qy_1,Qy_2)\in Y\}
      \ge1-\alpha .
\]
This is exactly the
preservation bound for the graph, using its
first coordinate to identify it with $H$.
Hence $\ell(Z'\cap(Q\oplus Q)^{-1} Z')\ge1-\alpha$
and
\[
                    d((Q\oplus Q)Z':Z')\le2\alpha.
\]
When $B'\subseteq\mathcal B$, each term of
$X(B')$ is contained in one such image of
$Z'$. Indeed the coefficient and exponent
occur in $U(gN,d)$, and the operator
$\gamma_0(\gamma)$ of the index $\gamma$
and $r$ can be pulled to the left. There
are at most $|\gamma_0(\mathcal B)|\,
|\mathcal I|$ different operators $Q$.
Adding the deficits to $\ell Z'$ proves
the claimed bound.
\end{proof}

\subsubsection{Iteration and the bound on roots}

\begin{theorem}\label{thm:ind37}
Under the hypotheses of this subsection,
Hypothesis~\ref{hyp:step37} implies
condition~2 before Theorem~\ref{thm:tests34}
and therefore the conclusion of
Theorem~\ref{thm:window31}.
\end{theorem}

\begin{proof}
\proofstep{The inductive claim}
Fix the error function $\varepsilon$ of
\S\ref{sec:cuts34}. Take $\mathcal T_0$
to consist of $B(kh)$ for $0\le k\le b$.
Use $M_k=W_{m_0}(kh)$ and write
$\kappa\in\{+,-\}^s$ for a full sign list.
At an intermediate step $a$, $0\le a\le s$,
set
\[
  \Theta^\kappa_j=
       \begin{cases}
            \Lambda_j^{\kappa_j} & j\le a,\\
            1 & j>a.
       \end{cases}
\]
For $j\le a$ let $\boldsymbol\Psi_{j,\kappa}$
denote the pair of parameters
$(\Theta^{\kappa[j=+]},\Theta^{\kappa[j=-]})$.

We claim there is an integer $n\ge1$ and
a member $\mathcal N\in\mathcal F_{D_*}$
such that for every $N\in\mathcal N$, any
nonempty finite collection $\mathcal T_1$
as above and any list fitting $(N,d)$,
the following data exist.
\begin{enumerate}
\item For every $j\le a$ take commuting
$\Lambda_j^\pm\in\mathcal O$, sets $T_j^\pm$
and indices $r_j$ as in condition~3 of
Hypothesis~\ref{hyp:pairs32}, using the
commutations for $\pi(j F),\theta(R_J)$
from \S\ref{sec:cuts34}, with $r_j$
and every root entry at most $n$. All
operators across different $j$ also commute.
\item There are admissible relations
$X_{j,\kappa}(B')$ indexed by subsets of
$\Gamma$, depending on the signs only
before $j$. At $B'=B(kh)$ they satisfy
both conditions of Proposition~\ref{prop:face32}
through direction $a$ for $M_k$ and
$\varepsilon_j=\varepsilon(r_j)$.
\item For $B'\in\mathcal T_0\cup\mathcal T_1$,
each $\Lambda_l^\pm$, $l\le a$, $l\ne j$,
preserves $X_{j,\kappa}(B')$ diagonally.
The estimates \eqref{eq:smooth37} hold for
all listed pairs for the relations
$X_{j,\kappa}$ and the parameters
$\boldsymbol\Psi_{j,\kappa}$.
\end{enumerate}
At $a=0$ take $n=1$ and no restrictions on
$N$.

\proofstep{Choice of the constants at direction $i$}
Suppose the claim holds at $a=i-1$.
Fix the resulting $n,\mathcal N$ and put
\[
         m_1=n^{2(i-1)},\qquad
         \alpha=\frac{\varepsilon(n)}
                         {1+2|\gamma_0(\mathcal B)|m_1}.
\]
For any choice at the preceding step, the $m_1$ monomials
\[
 \prod_{j<i}(\Lambda_j^+)^{a_j}(\Lambda_j^-)^{b_j}
 \qquad(0\le a_j,b_j<n)
\]
span the rational algebra of the preceding $\Lambda_j^\pm$.
Each annihilator is monic of degree at
most $n$. Plain polynomial division in
each factor gives the assertion, and the
identity is among the monomials. Write
$\mathcal I$ for their collection, allowing
repetitions when counting tests.

The modules to be used for the simultaneous
version of Hypothesis~\ref{hyp:step37} have
the following fixed sizes. For each
$\kappa$ use all of
\begin{enumerate}
\item[(a)] $M_k$ for $0\le k\le b$, with the
constant parameter $\Theta^\kappa$,
\item[(b)] $X_{j,\kappa}(B(kh))$ for $j<i$,
$0\le k\le b$, with parameter pair
$\boldsymbol\Psi_{j,\kappa}$,
\item[(c)] graphs of
$\gamma_0(\gamma)r$, one for each element of
$\gamma_0(\mathcal B)$ and each of the $m_1$
listed $r$, with constant parameter
$\Theta^\kappa$.
\end{enumerate}
The graphs are admissible by taking images
of $H$. The number of coordinates in the
concatenation is
\[
   p=2^s\left((b+1)m_0+2(i-1)(b+1)
                                +2|\gamma_0(\mathcal B)|m_1\right).
\]
Take the resulting positive threshold
$\delta_0$ for each group at error $\alpha$
and choose $q$ with
$4|\mathcal T_0|/(q+1)\le\delta_0$.
This is the reason for keeping two collections
in \eqref{eq:smooth37}. The varying size of
$\mathcal T_1$ has no influence on $q$.

Use part~2 of Lemma~\ref{lem:fit36} with
$\mathcal N$ and this $q$, obtaining
$\mathcal N',\mathcal Z$. Shrink $\mathcal Z$
so Corollary~\ref{cor:spread35} applies
with $D=\{0\}$, $m=0$, $P=Q=kh$ for each
$0\le k\le b$, projection length $m_0$
and bound $\delta_0$. Obtain $R$ and a
neighborhood at $D_*$ from
Hypothesis~\ref{hyp:step37} for this
$\mathcal Z$. Intersect the latter
neighborhood with $\mathcal N'$.
The root bound at the next step will be
$\max(n,R)$.

\proofstep{Applying the hypothesis}
Only now choose $N$ in that intersection
and obtain $Z$ in the hypothesis. Given the
list fitting $(N,d)$ and $\mathcal T_1$,
adjoin $(U(Z,d),q)$. The fit lemma permits
the induction assumption for the enlarged
list, with some data in $\mathcal N$. Use
the resulting operators and relations for
the preceding directions. We check
\eqref{eq:stepin37} with threshold $\delta_0$
for the specified groups.
\begin{enumerate}
\item[(a)] For the constant parameter, powers
of the entries of $\Theta^\kappa$ preserve
$M_k$ on all coordinates together since
they belong to $\mathcal O$. Hence every
image is contained in the corresponding
one with these entries omitted. The choice
of $\mathcal Z$ gives the bound.
\item[(b)] Use \eqref{eq:smooth37} for the
adjoined pair and $B'=B''=B(kh)\in\mathcal
T_0$. All terms qualify since their indices
are zero. This gives exactly the desired
bound by the choice of $q$.
\item[(c)] Every term with index zero acts
on both coordinates by the same operator
commuting with $\gamma_0(\gamma)r$, since
$r$ is a monomial in the preceding commuting
operators. The deficit is zero.
\end{enumerate}
All parameters have identity in the $i$-th
place. In the hypothesis require that the
new operators commute with all earlier
$\Lambda_j^\pm$ and preserve the finitely
many earlier $X_{j,\kappa}(B')$ on both
collections. These requirements do not
enter the choice of $R$.

\proofstep{The data at direction $i$}
Use the resulting $L^\pm$ as $\Lambda_i^\pm$,
the new root sets $T^\pm$ for $T_i^\pm$,
and put $r_i=n$.

By disjointness,
\[
 |T_j^+|+|T_j^-|=|T_j^+\cup T_j^-|\le n=r_i\qquad(j<i).
\]
For each distinct old parameter
$\Theta=\Theta^\kappa$ choose once the
family of Lemma~\ref{lem:smooth37} for
$Y(\Theta)$, the pair $\Theta[i=L^\pm]$
and the original list. The hypotheses follow
from \eqref{eq:stepout37} and the graph
tests (c). Take this family as $X_{i,\kappa}$.
It depends only on signs before $i$ and is
preserved by all earlier operators, since
the rational span of $\mathcal I$ contains
them. Its length at $B'=B(kh)$,
$0\le k\le b$, is bounded
by $1+\varepsilon(n)$ by the choice of
$\alpha$.

There the new relations contain the original
$Y(\Theta)$ because $0\in B(kh)$. They
therefore preserve $M_k$ within $\alpha$
by (a), since enlarging relations can only
increase the projection images. The graph
of the identity occurs in (c) and its
preservation gives both projections onto
$H$ up to the same error. For $j<i$ the
two new relations at $\kappa[j=+]$ and
$\kappa[j=-]$ preserve the old relation in
direction $j$ within $\alpha$ by (b). This
uses both coordinates of the parameter
pair in (b). These errors are at most
$\varepsilon(r_i)$.

For each earlier relation the new diagonal
preservation was required in the application
of the hypothesis. Its estimates
\eqref{eq:smooth37} for the original list
still hold after replacing the $i$-th parameter.
Indeed for $j<i$ the $i$-th sign is the
same on both components. Each term now
acts by the old diagonal map precomposed
with $(L^{\kappa_i})^{\nu_i}$ on both
coordinates, preserving the source relation.
Each new term image is contained in the old
one. For the new direction the estimates
follow from the selection lemma. This
finishes the induction.

\proofstep{Conclusion}
At $a=s$ fix the resulting $n,\mathcal N$.
For the finitely many tuples of
\S\ref{sec:cuts34}, take $\mathcal T_1$
to consist of $B(P)$ for the listed polytopes,
and choose $q$ with $4|\mathcal T_1|/(q+1)
\le\xi$. Use the single list of terms
\[
       (a_l,(D,m),0),\qquad
       (1,0,e_i)\quad(1\le i\le s),\qquad
       (1,0,0),
\]
including one term of the first kind per
tuple. Here $e_i$ is the $i$-th standard
exponent. By part~1 of Lemma~\ref{lem:fit36}
this set paired with $q$ fits some $(N,d)$
with $N\in\mathcal N$ for an $l$ in the
prescribed $A_0$.

Apply the claim. Take a
single displacement $g$ satisfying all
cases of \eqref{eq:smooth37} for this
pair, possible by finiteness. The relations
needed at $P$ are $X_{j,\kappa}(B(P))$.
Each term of the first kind qualifies because
$(D,m)+B(P)\subseteq B(Q)$ follows from
$\bar D+m+P\subseteq Q$. The second kind
of term acts by $U_{i,\kappa}$ on the
corresponding component and qualifies
from $B(P)$ to itself. The individual
deficits are at most the joint deficits.
For $\Lambda_i^\pm$ on relations with
$j\ne i$ we have exact preservation.
The bound $L=n$ preceded all these choices.
This proves the required finite tests.
Apply Theorem~\ref{thm:filter35}.
\end{proof}

It is important that the graph tests use
operators constructed in the earlier
directions, together with the finitely
many lattice translations in the box.
The hypothesis on these tests does not
impose invariance under arbitrary diagonal
operators from the original algebra.
Lemma~\ref{lem:rigid33} explains one
obstruction to such a strengthening.

\subsection{Comparison by common evaluations}
\label{sec:gr38}

\sectionopening{In this subsection, we obtain the relation in
Hypothesis~\ref{hyp:step37} by pairing two values attached to the
same tuple of evaluations. An estimate on the preimages of the
prescribed module controls the loss of the two projections. A second
estimate, now on the preimages of zero for a larger set of
evaluations, controls the length after the prescribed action. The
finite tools are Lemmas~\ref{lem:eval38} and~\ref{lem:join38}. It is
important that the two estimates hold with the same change of
variables. The combined statement is Theorem~\ref{thm:match38}, and
we use its conclusions to construct the operators of
Hypothesis~\ref{hyp:step37}. Subsection~\ref{sec:grid40} verifies the
hypotheses of Theorem~\ref{thm:match38}.}

\subsubsection{Evaluation and its relation to another action}

Let $\Phi$ be a monoid and $C$ a nonempty
finite set. Work with $H$ and length $\ell$
as before. For every $v\in C$ let $p_v$ be
a monoid homomorphism from $\Phi$ to the
multiplicative monoid of endomorphisms of $H$.
Let $G\subseteq H$ be a submodule. For a
finite set $U\subseteq\Phi$ and another such
homomorphism $\psi$ put
\begin{align*}
  E(U)&=\sum_{f\in U}
             \{(p_v(f)x)_{v\in C}:x\in G\}\subseteq H^C,\\
  Z_\psi(U)&=\sum_{f\in U}
             \{((p_v(f)x)_{v\in C},\psi(f)x):x\in G\}
                                     \subseteq H^C\oplus H .
\end{align*}
Thus
\[
 \operatorname{pr}_{H^C}Z_\psi(U)=E(U),\qquad
 \operatorname{pr}_{H}Z_\psi(U)=\sum_{f\in U}\psi(f)G .
\]
For $Z\subseteq
H^C\oplus H$ denote the two kernels expressed
in the opposite coordinate by
\[
           B(Z)=\{x:(0,x)\in Z\},\qquad
           A(Z)=\{y:(y,0)\in Z\}.
\]
For $q\ge1$ relations $Z_l$ and
$M\subseteq H^q$ put
\[
  P((Z_l),M)=
     \{(y_l)_l:\ \exists(x_l)_l\in M,\
                       (y_l,x_l)\in Z_l\ \text{for every }l\}.
\]
Write $p(f)=\operatorname{diag}_{v\in C}p_v(f)$
and let $p(f)^{\oplus q}$ act on the $q$
copies of $H^C$.

\begin{lemma}\label{lem:eval38}
Suppose $1\in V$, $U_0\subseteq U_1$ and
$V U_0\subseteq U_1$. Take $q$
homomorphisms $\psi_l$. Suppose
\begin{equation}\label{eq:graph38}
     \ell E(U_1)-\ell E(U_0)\le\delta,\qquad
            \ell B(Z_{\psi_l}(U_1))\le\delta
                         \quad(1\le l\le q).
\end{equation}
Then
\[
           \ell Z_{\psi_l}(U_1)-\ell Z_{\psi_l}(U_0)
                                            \le 2\delta.
\]
For $P_0=P((Z_{\psi_l}(U_0)),M)$,
\[
 d\left(\sum_{f\in V}p(f)^{\oplus q} P_0:P_0\right)
        \le 2q\delta+
           d\left(\sum_{f\in V}
              \operatorname{diag}_l(\psi_l(f)) M:M\right).
\]
\end{lemma}

\begin{proof}
For the first assertion use inclusion and
\[
 \ell Z_{\psi_l}(U)=\ell E(U)+\ell B(Z_{\psi_l}(U))
 \qquad(U=U_0,U_1).
\]

For the second
write $M'$ for the sum in the final deficit.
Then $M\subseteq M'$. The sum on the left lies
in $P((Z_{\psi_l}(U_1)),M')$, since multiplying
a pair for a term in $U_0$ by the two actions
of $f$ gives a pair for a term in $U_1$.
Before projecting to $(H^C)^q$,
the colength of the old module of pairs in
the enlarged one is at most
\[
        \sum_l \ell\big(Z_{\psi_l}(U_1)/
                                  Z_{\psi_l}(U_0)\big)
                            +\ell(M'/M).
\]
Indeed its quotient embeds in the direct sum
of these quotients by sending a tuple to its
respective classes. Projection can only
decrease the colength.
\end{proof}

\subsubsection{Pairing values at common evaluations}

For $Z_l^\pm\subseteq H^C\oplus H$ define
\[
    Y_l=\{(x^+,x^-):\exists y\in H^C,\
                     (y,x^+)\in Z_l^+,\
                     (y,x^-)\in Z_l^-\}.
\]
Use the distance
$\operatorname{dist}_0(P,Q)=\max(d(P:Q),d(Q:P))$.
For the following lemma all lengths and
deficits concern the same coefficient
modules.

\begin{lemma}\label{lem:join38}
Suppose $\ell(\operatorname{pr}_H Z_l^\pm)\ge1-\delta$
for every $l$ and both signs, and
\[
        \operatorname{dist}_0\big(P((Z_l^+),M),
                         P((Z_l^-),M)\big)\le D.
\]
Then $(Y_l)_l$ preserves $M$ within $q\delta+D$.
Independently of these assumptions we have
\begin{equation}\label{eq:join38}
             \ell Y_l\le1+d(A(Z_l^+):A(Z_l^-))+
                                             \ell B(Z_l^-).
\end{equation}
\end{lemma}

\begin{proof}
Fix a sign $b$ and denote the other sign by $b'$. Put
\[
 M_b=M\cap\prod_l\operatorname{pr}_H Z_l^b,\qquad
 P_b=P((Z_l^b),M).
\]
The map to the direct sum of the projection cokernels gives
$\ell(M/M_b)\le q\delta$. Each $x\in M_b$ lifts to a tuple
$(y,x)$ with $(y_l,x_l)\in Z_l^b$ for all $l$. Requiring
$y\in P_{b'}$ cuts out a submodule of colength at most
$d(P_b:P_{b'})\le D$ in the module of lifts. The loss after projecting to $x$ is
at most as large. Each surviving $x$ has a
partner in $M$ by the common $y$.

For \eqref{eq:join38} consider the projection
$(x^+,x^-)\mapsto x^+$ on $Y_l$. Its image has
length at most $\ell H=1$. If $(0,x^-)\in Y_l$
is given by $y$ as in the definition of $Y_l$,
then $y\in A(Z_l^+)$. Modulo $B(Z_l^-)$
the minus coordinate defines a map
\[
 A(Z_l^+)\cap\operatorname{pr}_{H^C} Z_l^-
 \longrightarrow H/B(Z_l^-),\qquad y\longmapsto x^-\bmod B(Z_l^-)
 \quad((y,x^-)\in Z_l^-).
\]
Its kernel is $A(Z_l^+)\cap A(Z_l^-)$. Thus the kernel of the plus
projection has length at most $d(A(Z_l^+):A(Z_l^-))+\ell B(Z_l^-)$.
\end{proof}

\subsubsection{Two comparisons by the same projections}

For $t=1,\ldots,R$ take homomorphisms
$\psi_{l,t}$ as in Lemma~\ref{lem:eval38}.
For finite subsets $W,U,U',V,N$ of $\Phi$
suppose
\begin{equation}\label{eq:sets38}
       1\in V,\quad W\subseteq U,\quad
                            VU\cup NW\subseteq U'.
\end{equation}
Put $Z_{l,t}(J)=Z_{\psi_{l,t}}(J)$. Assume
\begin{equation}\label{eq:lengths38}
 \begin{gathered}
     \ell E(VW)-\ell E(W)\le\delta,\qquad
     \ell E(U')-\ell E(U)\le\delta,\\
     \ell B(Z_{l,t}(U'))\le\delta,\qquad
     \ell\sum_{f\in W}\psi_{l,t}(f)G\ge1-\delta,\\
         d\left(\sum_{f\in V}\operatorname{diag}_l
                    (\psi_{l,t}(f))M:M\right)\le\delta
 \end{gathered}
\end{equation}
for all relevant $l,t$.
For each $t$ define the two tests
\[
   P_t^1=P((Z_{l,t}(W))_l,M),\qquad
   P_t^0=P((Z_{l,t}(U))_l,0).
\]
By Lemma~\ref{lem:eval38} each satisfies
\begin{equation}\label{eq:pre38}
            d\left(\sum_{f\in V}
              p(f)^{\oplus q}P_t^a:P_t^a\right)
                                \le(2q+1)\delta .
\end{equation}
For the first use $VW\subseteq U'$ and
for the second use $VU\subseteq U'$.
Both use monotonicity of $B$.

Suppose given, for $b=+,-$, a family
$Q^b_t$ of pairwise orthogonal idempotents
on $H$ with sum one, and invertible maps
$\phi_v^b$ on $H$ for $v\in C$. We use
$Q^b_t$ diagonally on any number of
coordinates, and set
$\phi^b=\operatorname{diag}_{v\in C}\phi_v^b$.
Use the following conditions.
\begin{enumerate}
\item Each $Q^b_t$ preserves $M$ and all the
graphs $Z_{l,u}(J)$ for $J=W,U,U'$. If $X$
is one of these graphs, or $\operatorname{pr}_H$ or $B$ of one of them, then
\[
 \ell(Q^b_tX)=w^b_t\,\ell X,\qquad
 w^b_t=\ell(Q^b_t H).
\]
\item On $N$ these idempotents commute with
$p_v(f)$ and $\psi_{l,u}(f)$ for all $v,l,u$.
Also $\phi_v^b$ commutes with $p_v(f)$
for $f\in N$.
\item The two distances satisfy
\begin{equation}\label{eq:mix38}
    \operatorname{dist}_0\left(
       (\phi^+)^{\oplus q}\sum_t Q^+_t P_t^a,\
       (\phi^-)^{\oplus q}\sum_t Q^-_t P_t^a
                       \right)\le D\qquad(a=1,0).
\end{equation}
\end{enumerate}

\begin{theorem}\label{thm:match38}
Under \eqref{eq:sets38}, \eqref{eq:lengths38}
and these three conditions there are
relations $Y_l$ preserving $M$ within
$q\delta+D$, equal for indices with
the same list of homomorphisms. For
\[
            \psi_l^b(f)=\sum_t\psi_{l,t}(f)Q^b_t
                              \qquad(f\in N)
\]
we have, for every $l$,
\begin{equation}\label{eq:out38}
        \ell\sum_{f\in N}
                   (\psi_l^+(f)\oplus\psi_l^-(f))Y_l
                                   \le 1+D+3\delta.
\end{equation}
The relations are constructed using only
sums, direct sums, images and inverse
images by the indicated maps and coordinate
maps, and intersections.
\end{theorem}

\begin{proof}
\proofstep{The mixed graphs}
For $J=W,U,U'$ put
\[
    \widetilde Z_l^b(J)
       =(\phi^b\oplus1)\sum_t Q^b_t Z_{l,t}(J).
\]
The sum is direct by orthogonality, and
\[
 Q^b_tZ_{l,t}(J)=Z_{l,t}(J)\cap Q^b_t(H^C\oplus H).
\]
It follows that
for $F=\operatorname{pr}_H$ or $B$,
\[
 F(\widetilde Z_l^b(J))=\bigoplus_t Q_t^b F(Z_{l,t}(J)).
\]
Indeed projection to $H$ commutes with the idempotents.
Since $\phi^b$ is invertible, a zero $H^C$-coordinate forces
that coordinate to vanish in each summand.
Since $w^b_t\ge0$ and $\sum_tw^b_t=1$,
\eqref{eq:lengths38} and
Lemma~\ref{lem:eval38} give
\begin{align}
 &\ell\operatorname{pr}_H\widetilde Z_l^b(W)
          \ge1-\delta,\qquad
      \ell B(\widetilde Z_l^b(U'))\le\delta, \nonumber\\
 &\ell\widetilde Z_l^b(U')-\ell\widetilde Z_l^b(U)
                                        \le2\delta . \label{eq:moved38}
\end{align}

\proofstep{Preimages}
For $M'=M$ or $0$ we have
\begin{equation}\label{eq:mixed38}
  P((\widetilde Z_l^b(J))_l,M')
     =(\phi^b)^{\oplus q}
                       \sum_t Q^b_t P((Z_{l,t}(J))_l,M').
\end{equation}
Indeed before the common change of variables,
apply $Q_t^b$ to a tuple $(x_l)_l\in M'$ as in
the definition of $P$. It
separates the $t$-th component of every
relation and preserves $M'$. Conversely,
from such a tuple for a single
$t$ take its $Q_t^b$ component. These
projected tuples can be added since
their $H^q$-coordinates all belong to $M'$. The
change $\phi^b$ acts only on the $H^C$ factors.

\proofstep{The relations}
Apply Lemma~\ref{lem:join38} with the two
relations at $W$, using the first test of
\eqref{eq:mix38} and \eqref{eq:mixed38}.
The resulting $Y_l$ have the desired
preservation bound and the stated dependence
on the homomorphisms. By multiplicativity,
for $f\in N$ the map
\[
                   p(f)\oplus\psi_l^b(f)
\]
takes $\widetilde Z_l^b(W)$ into
$\widetilde Z_l^b(U')$. Indeed on the
$t$-th summand one moves $p(f)$ past
$\phi^b$ and uses $\psi_{l,t}(f)$ on
the $H$-coordinate, keeping the projection $Q_t^b$.
Since $p(f)$ is the same for both signs,
every image on the left of \eqref{eq:out38}
is contained in the join of the two
relations at $U'$.

\proofstep{Length of the join}
It remains to bound the length of this
larger join. For target zero,
\[
 P((\widetilde Z_l^b(U))_l,0)
    =\prod_l A(\widetilde Z_l^b(U)),
\]
so \eqref{eq:mixed38} and the second
test of \eqref{eq:mix38} give, by projection,
\[
        d(A(\widetilde Z_l^+(U)):A(\widetilde Z_l^-(U)))
                                                    \le D .
\]
Since $1\in V$ and $VU\subseteq U'$, we have
$U\subseteq U'$. Hence $\widetilde Z_l^b(U)\subseteq\widetilde Z_l^b(U')$ and
$A(\widetilde Z_l^b(U))\subseteq A(\widetilde Z_l^b(U'))$ for $b=\pm$,
and intersection with $H^C\oplus0$ and
\eqref{eq:moved38} give
$\ell A(\widetilde Z_l^+(U'))-\ell A(\widetilde Z_l^+(U))
\le2\delta$. Therefore
\[
 d(A(\widetilde Z_l^+(U')):A(\widetilde Z_l^-(U')))
  \le d(A(\widetilde Z_l^+(U)):A(\widetilde Z_l^-(U)))+2\delta
  \le D+2\delta .
\]
With $\ell B(\widetilde Z_l^-(U'))\le\delta$ from
\eqref{eq:moved38}, \eqref{eq:join38} for the
larger join gives at most $1+D+2\delta+\delta$. This proves
\eqref{eq:out38}. All the constructions
have the indicated form.
\end{proof}

For example, a bound in \eqref{eq:mix38}
by twice the right side of
\eqref{eq:pre38} plus
$\eta |C|\ell(G)$, with $\eta |C|\ell(G)
\le\delta$, permits
\[
           D=(4q+3)\delta,\qquad
           \max(q\delta+D,D+3\delta)
                                      \le(5q+5)\delta
\]
for $q\ge1$. With four times that right
side in place of twice, the last bound
becomes $(9q+7)\delta$. Neither calculation
requires any individual lower bound for
the nonzero weights.

\subsubsection{Recovering the separating operators}

We return to Hypothesis~\ref{hyp:step37} and
show how Theorem~\ref{thm:match38} gives the operators $L^\pm$ required there.

In the notation of Hypothesis~\ref{hyp:step37}
take $\Phi=F\times\mathbb Z_{\ge0}^s$ with
coefficient multiplication and exponent
addition. Identify its elements with the
terms of index zero. Fix $i$ and set
\[
          \psi_{l,t}(f,\nu)=
                     t^{\nu_i} A_{\Theta_l}(f,0,\nu)
                                    \qquad(1\le t\le R).
\]
These are homomorphisms. Suppose the
idempotents of Theorem~\ref{thm:match38}
belong to $\mathcal O$, commute across
the signs and with the parameter entries,
and for each $t$ at least one of $Q_t^+,Q_t^-$
is zero. Then
\[
        T^b=\{t:Q_t^b\ne0\},\qquad
                    L^b=\sum_t tQ_t^b
\]
give disjoint nonempty root sets and
commuting units with all the required
annihilators.

Indeed orthogonality gives
\[
 \prod_{t\in T^b}(L^b-t)=0,\qquad
 (L^b)^{-1}=\sum_{t\in T^b}t^{-1}Q_t^b .
\]
Because
$(\Theta_l)_i=1$, we have on all the
prescribed terms
\[
             \sum_t\psi_{l,t}(f,\nu)Q_t^b
                         = A_{\Theta_l[i=L^b]}(f,0,\nu).
\]
Consequently \eqref{eq:out38} for
$N=U(gN_0,d)$ has the exact form required
in \eqref{eq:stepout37} for this copy of
$N_0$. The corresponding $Y_l$ uses only
the parameter $\Theta_l$ among the indices
$l$ once all the common data have been
chosen.

To obtain \eqref{eq:stepout37} for
all sufficiently displaced copies we will
use invariance under further permutations.

\section{Regular rings and the uniform grid comparison}\label{sec:grp13}

\sectionopening{In this section, we specialize the construction of
Section~\ref{sec:grp12} to modules over a regular ring, and we give
sufficient conditions for Hypothesis~\ref{hyp:step37}. In
Subsection~\ref{sec:reg39} we describe admissible submodules over a
regular ring (Lemma~\ref{lem:split39}), the supports of the point
evaluations (Lemmas~\ref{lem:displace39} and~\ref{lem:interp39}) and
small generators obtained from ranks of tuples
(Proposition~\ref{prop:gen39}). In Subsection~\ref{sec:grid40} we show
that an assumption on the finite sets of the original filtration
(Hypothesis~\ref{hyp:growth40}) and a uniform grid estimate
(Hypothesis~\ref{hyp:grid40}) imply Hypothesis~\ref{hyp:step37}, and
hence the conclusion of Theorem~\ref{thm:window31}
(Theorem~\ref{thm:grid40}). The grid estimate is the subject of
Part~\ref{part:grid}.}

\subsection{Regular rings and finite projections}
\label{sec:reg39}

\sectionopening{In this subsection, we specialize
Subsection~\ref{sec:ind37} to a class of modules over a regular ring in
which disjoint supports give the length identities used for the
projections (Lemma~\ref{lem:split39}, Corollary~\ref{cor:push39}). We
also prove two consequences of the hypotheses on the point evaluations
and their ranks (Lemma~\ref{lem:interp39} and
Proposition~\ref{prop:gen39}). All additional structure on the
representation of the algebra in this subsection is explicit. The
results are applied in Subsection~\ref{sec:grid40}.}

\subsubsection{Matrices with prescribed supports}

Let $D$ be a regular ring with rank $\rho_D$
as in \S\ref{sec:lifts}, containing $\Q$
centrally. Write $H=D_D$ for the free right
module of rank one and $\ell=\dim_D$.
In particular endomorphisms are left
multiplications. Use finitely generated
submodules of finite free modules as
admissible submodules. On the set $\Omega$
of \S\ref{sec:prod36} suppose permutations
act by rank-preserving automorphisms of
$D$, each element having a countable
support. Impose the following assumptions.
\begin{enumerate}
\item Elements with disjoint countable supports
commute and the rank of their product is
the product of their ranks.
\item For every $n\ge1$ there is a system
of matrix units $e_{ij}$ in $D$ of size $n$
with $\sum_i e_{ii}=1$ and
$\rho_D(e_{ii})=1/n$.
\item For a finite list in $D$ and a
permutation $g$ fixing a given countable set
$S$ pointwise, its action on this list
agrees with conjugation by a unit admitting
a countable support disjoint from $S$.
\end{enumerate}
The second assumption only requires existence
somewhere.

We can move a common countable
support off any countable set. A submodule
is said to be supported on $T$ if it admits
a finite generating list with supports in $T$.
For a finite matrix the condition applies
to its entries. Supports may be enlarged.

\begin{lemma}\label{lem:split39}
An admissible submodule $X$ of $H^m$ is a
direct summand and is isomorphic to a sum
$\bigoplus_{j=1}^m a_jD$ with idempotents
$a_j$. Sums, intersections, images and
inverse images by finite matrices preserve
admissibility. These constructions preserve
the requirement that all data have supports
outside a fixed countable subset of $\Omega$.
If an idempotent $Q$ and $X$ have disjoint
countable supports, then $Q$ preserves $X$
diagonally and
\begin{equation}\label{eq:split39}
                     \ell(Q X)=\rho_D(Q)\ell X .
\end{equation}
\end{lemma}

\begin{proof}
Proceed by induction on $m$, starting with
the zero module. The last coordinate image
is a finitely generated right ideal $a_mD$
for some idempotent $a_m$, by
\S\ref{sec:lifts}. Lift $a_m$ to $x\in X$
with $x a_m=x$, by multiplying a lift by
$a_m$. The projection $v\mapsto x v_m$
on $X$ splits off a copy of $a_mD$. Its
complement, obtained by subtracting this
map from the identity on generators, is
finitely generated with zero last coordinate.
Apply induction to it in $H^{m-1}$. To
obtain a retraction onto $X$ from $H^m$,
use $x v_m$ plus the inductive retraction
of the first $m-1$ coordinates of $v-xv_m$.
This proves both claims about $X$.

Images and sums are generated by the stated
operations on finite lists. For a matrix
map take its finitely generated image. The
map onto this image splits by lifting the
idempotents of the decomposition as above.
Thus its kernel is a summand, in particular
finitely generated. For an inverse image
compose with complementary projection in
the target and take the kernel. For
intersections use the inverse image under
the diagonal of a direct sum.

Suppose the given data have a common
countable support off the forbidden set.
All choices for the above calculations
have countable supports as well. By a
permutation fixing this support move
the extra supports off the forbidden set.
The equations expressing the decompositions
and maps in both directions remain valid,
since the given matrices and generators are
unchanged.

For \eqref{eq:split39} take a
support of $Q$ as the forbidden set. All
matrices used in the decomposition commute
entrywise with $Q$. In particular $Q$ acts
on each $a_jD$ with image $Qa_jD$, of
length $\rho_D(Q)\rho_D(a_j)$ by disjointness.
Add the lengths.

More generally, if $c\in D$ has a support
disjoint from that of $X$, then $cX\subseteq X$
(diagonal action) by commutation with the
generators. If moreover $c$ is a unit, then
$c^{-1}$ has the same supporting set, so
$cX=X$.
\end{proof}

If $D_0\to D$ is a unital rank-preserving
homomorphism of regular rings, an admissible
submodule of $D_0^m$ gives a submodule of
$D^m$ by taking the right $D$-span of the
entrywise images. Its length is unchanged,
since the idempotents and splitting matrices
in Lemma~\ref{lem:split39} map to a splitting
by idempotents of the same ranks.

The lemma's
algebraic proof applies also to $D_0$ without
support assumptions. Sums and images are
preserved by construction. Intersections
and inverse images are also preserved. Indeed
a kernel is calculated by subtracting from
the identity the composition of a matrix
with a section of its image as above. Both
that section and the retraction onto the
image still satisfy their defining identities
after applying the homomorphism.

\begin{corollary}\label{cor:push39}
The same assertions on length and finite
sums and intersections apply to a family
of finitely generated submodules of
$D_0^{\mathbb N}$ provided each is detected
by a finite initial projection and every
finite sum is contained in a member of
the family. Here the extension uses the
span of the entrywise images in $D^{\mathbb N}$.
Every detecting projection remains detecting.
Thus increasing filtrations as in
\eqref{eq:pieces34}--\eqref{eq:act34} with
these properties retain them and
\eqref{eq:polyexact} whenever it holds over
$D_0$. The projected pieces are admissible.
\end{corollary}

\begin{proof}
On a piece detected by the first $k$ coordinates,
each further coordinate is a right linear
function on the projected module. It extends
to a row on $D_0^k$ by the retraction in
Lemma~\ref{lem:split39}. The row identities
hold on generators and hence on the extended
span, after mapping the entries to $D$. Thus
detection persists. In a common upper piece
one may now use a single detecting projection
and the finite calculation. Action inclusions
are checked on generators. The rank bound
for the action of $\mathcal A$ on the free
module of rank one is preserved because the
rank of each multiplier is preserved.
\end{proof}

\subsubsection{Supports for the parameters and the point evaluations}

To avoid conflict with the coefficient ring
$D$, write $D'$ for polytopes of the initial
point space $E$. Put $\Omega_j=e_j(\Omega)$
for $j=0,1$. Assume the representation
of \S\ref{sec:cuts34} with $H$ as above,
the additional requirements of its first
numbered condition, and the following
properties.

\begin{enumerate}
\item There is a countable $S_*\subset\Omega_1$
supporting every projected piece $W_k(P)$,
all $\theta(t^m)$ and all $C_i$. Each
$W_k(P)$ is admissible. Write $r(f)=\pi(j f)$
for $f\in F$. If $f$ is supported on $T$,
$r(f)$ is supported on $S_*\cup e_0(T)$.
For every permutation $g$ of $\Omega$,
let $\widehat g$ be the permutation on
$\Omega_0$ given by $e_0 g e_0^{-1}$, extended
by the identity on $\Omega_1$. Assume
$\widehat g\,r(f)=r(g f)$.
\item There are unital rational homomorphisms
$p_j:F\to D$ for $j\ge1$ with $p_j(f)$
supported on $e_0(T)$ whenever $f$ is
supported on $T$. For $n\ge1$ and a finite
$U\subset F$ let
\[
  E_n^0(U)=\sum_{f\in U}\{(p_j(f)x)_{1\le j\le n}:x\in H\},
\]
and put
\[
 B_n^0(U)=\left\{\sum_{f\in U}r(f)x_f:
      x_f\in H,\ 
      \sum_{f\in U}p_j(f)x_f=0\ (1\le j\le n)\right\}.
\]
We require
\begin{equation}\label{eq:kernel39}
       \ell E_n^0(U)\le n E_n(U),\qquad
                       \ell B_n^0(U)\le E_n(U).
\end{equation}
Here $E_n(U)$ on the right is the scalar
excess from \S\ref{sec:den35}. The left
sides use the first $n$ homomorphisms.
\end{enumerate}

Take $\mathcal O$ to consist of the elements
of $D$ with countable supports in $\Omega_1
\setminus S_*$. This is a unital rational
algebra. By disjointness and
Lemma~\ref{lem:split39} it satisfies all
requirements at the start of
\S\ref{sec:ind37}. In particular the
operators in a prescribed finite list of
$\mathcal O$, and the generators of any
prescribed finite list of admissible
submodules, have countable total support.
Idempotents chosen on $\Omega_1$ off this
set and $S_*$ give the extra commutations
and preservations required in
Hypothesis~\ref{hyp:step37}.

\begin{lemma}\label{lem:displace39}
Take a finite $N\subset F$ supported on a
countable $T$, a permutation $g_0$, and
an admissible $Y\subseteq H^2$ with a
countable support disjoint from $e_0(g_0 T)$.
For any finite family of pairs of operators
$D_\nu^\pm$ supported in $\Omega_1$, the
length
\[
          \ell\sum_{f\in N,\nu}
             \big(r(g f)D_\nu^+\oplus r(g f)D_\nu^-\big)Y
\]
is the same as at $g_0$ for all sufficiently
displaced copies $gN$.
\end{lemma}

\begin{proof}
Take $A$ the inverse image by $e_0$ of the
support of $Y$. Whenever $gT$ avoids $A$,
the bijection $g_0 t\mapsto g t$ for
$t\in T$ extends to a permutation $h$
fixing $A$ pointwise. Indeed both sets are
disjoint from $A$ and one may extend in its
uncountable complement. Then $\widehat h$
fixes the chosen generators of $Y$ and every
$D_\nu^\pm$, and takes $r(g_0 f)$ to $r(g f)$.
The induced coordinatewise bijection preserves
lengths by \eqref{eq:cyclicinc}.
\end{proof}

For $z\ge1$ use the grid
\[
                C=\{1,\ldots,n\}
                           \times\{0,\ldots,z-1\}^s ,
       \qquad p_{j,v}(f,\nu)=v^\nu p_j(f).
\]
Here $0^0=1$, so each evaluation is a
multiplicative map on $\Phi$ at the end of
\S\ref{sec:gr38}. We identify $U(U_0,d)$
with the corresponding pairs in $\Phi$,
allowing the exponent box $0\le\nu_i\le d$.
The first $U$ denotes the construction of
\S\ref{sec:prod36}.

\begin{lemma}\label{lem:interp39}
If $G\subseteq H$ is admissible and
supported in $\Omega_1$ then
$E(J)\subseteq G^C$ for all finite sets
of terms $J\subseteq\Phi$, in the notation
of \S\ref{sec:gr38}. Suppose $\psi(f,\nu)
=r(f)\tau_\nu$ is a homomorphism with
all $\tau_\nu$ supported in $\Omega_1$.
Then for $d<z$
\[
                 B(Z_\psi(U(U_0,d)))\subseteq B_n^0(U_0).
\]
In particular
$\ell B(Z_\psi(U(U_0,d)))\le E_n(U_0)$ for
every $d<z$ and every such family
$(\tau_\nu)_\nu$.
\end{lemma}

\begin{proof}
The grid entries preserve $G$ by disjointness.
For the second assertion take $x_{f,\nu}\in G$ with
\[
 \sum_{f,\nu} v^\nu p_j(f)x_{f,\nu}=0\qquad((j,v)\in C).
\]
For each $j$ interpolate in all $s$
variables to find
\[
                    \sum_f p_j(f)x_{f,\nu}=0
                                       \quad\text{for all }\nu .
\]
Indeed each separate Vandermonde matrix on
$0,\ldots,z-1$ is invertible over $\Q$,
and the exponent in every variable is
strictly less than $z$.
 Since $\tau_\nu$
commutes with every $p_j(f)$, setting
$x_f=\sum_\nu\tau_\nu x_{f,\nu}$ gives
\[
 \sum_f p_j(f)x_f=0,\qquad
 \sum_{f,\nu}\psi(f,\nu)x_{f,\nu}=\sum_f r(f)x_f\in B_n^0(U_0).
\]
Use \eqref{eq:kernel39}.
\end{proof}

\subsubsection{Small generators from ranks of tuples}

Here is the remaining rank hypothesis for
the original action in this section. For
each $\epsilon_0>0$ assume there is
$\beta>0$ such that eventually at $\{0\}$
for $V'\subset F$ finite, whenever
\[
      1\in V',\quad \mu\ge1,\quad E_\mu(V')\ge1-\beta,\quad
        d\ge0,\quad 1\le n\le \beta\mu(d+1)^s ,
\]
where $d,n$ are integers, there exist
permutations $g_j$ of $\Omega$ fixing
$\Omega_0$ pointwise for $1\le j\le n$
such that
\begin{equation}\label{eq:diff39}
 \ell\sum_{\substack{f\in V'\\0\le\nu_i\le d}}
   \left\{\big((g_j\cdot(r(f)C^\nu))x\big)_{j=1}^n:
                                 x\in H\right\}
                         \ge(1-\epsilon_0)n,
            \qquad C^\nu=\prod_i C_i^{\nu_i}.
\end{equation}
The action of $g_j$ is on the matrix entry
in $D$. By the extension argument after
Lemma~\ref{lem:split39}, the inequality is
preserved on extending the ring by an
equivariant rank-preserving homomorphism.

\begin{proposition}\label{prop:gen39}
For each $\epsilon_0>0$ there exists
$\gamma>0$ such that eventually at $\{0\}$
for $V'$, for every $\mu\ge1$ with
$1\in V'$ and $E_\mu(V')\ge1-\gamma$,
every $d\ge0$ and every countable $A$,
one can choose an admissible $G\subseteq H$
supported in $S_*\cup(\Omega_1\setminus A)$
such that
\begin{equation}\label{eq:gen39}
         \gamma\mu(d+1)^s\ell G\le1,\qquad
         \ell\sum_{\substack{f\in V'\\0\le\nu_i\le d}}
                              r(f)C^\nu G\ge1-\epsilon_0.
\end{equation}
\end{proposition}

\begin{proof}
Use $\gamma=\beta/2$ in terms of
\eqref{eq:diff39}, and put $n=\lfloor
\beta\mu(d+1)^s\rfloor$. If $n=0$ use
$G=H$ and the term $(1,0)$. Otherwise
$n\ge\gamma\mu(d+1)^s$. Denote the finite
list $r(f)C^\nu$ by $\mathcal L$ and choose
a countable support for it contained in
$S_*\cup T$, $T\subseteq\Omega_0$. For each
$j$ take a unit $u_j$ supported off $T$
such that
\[
              u_j(g_j\cdot a)=a u_j\qquad(a\in\mathcal L)
\]
by the permutation assumption on $D$ applied
to $g_j^{-1}$. Let $X\subseteq H^n$ be
$\{(u_j x)_j:x\in H\}$. Then $\ell X=1$.
The image of the submodule in
\eqref{eq:diff39} by $\operatorname{diag}_j u_j$
is $X'=\sum_{a\in\mathcal L}aX$, so
$\ell X'\ge n(1-\epsilon_0)$.

Take matrix units $e_{ij}$ supported off
$S_*,T$ and the supports of all $u_j$, and
use the map
\[
                     L:H^n\to H,\qquad
                          L(y)=\sum_j e_{j1}y_j .
\]
Since $e_{1k}L(y)=e_{11}y_k$ and $e_{j1}=e_{j1}e_{11}$,
$\ker L=\{y:e_{11}y_k=0\text{ for all }k\}$. For $Z=X$ or $X'$
we have $\ell L(Z)=\ell Z/n$
by \eqref{eq:split39}, since it is isomorphic
to $e_{11}Z$ by equality of kernels. Each
$a\in\mathcal L$ commutes with the matrix
entries, so $L(X')=\sum_a a L(X)$.

The generator $\sum_j e_{j1} u_j$ of $L(X)$
has countable support off $T$. Fixing $T$
and $S_*$ pointwise, move the remaining
support into $\Omega_1\setminus(A\cup S_*)$
by a permutation. It fixes all $a\in\mathcal L$.
The image $G$ of $L(X)$ satisfies
\[
 \ell G=\ell L(X)=1/n,\qquad
 \ell\sum_{a\in\mathcal L}aG
   =\ell\sum_{a\in\mathcal L}aL(X)
   =\ell L(X')\ge1-\epsilon_0 .
\]
This proves both bounds.
\end{proof}

In particular, given finitely many commuting
parameters $\Theta_l$ one may take $A$ to
include all their supports in $\Omega_1
\setminus S_*$. Then every product of them
is a unit preserving $G$ with its inverse.
In the second bound of \eqref{eq:gen39} one
can replace $r(f)C^\nu$ by
$t^{\nu_i}A_{\Theta_l}(f,0,\nu)$ for any
$l$ and positive integer $t$. Indeed each
individual image is unchanged.

\subsection{A uniform grid comparison and its application}
\label{sec:grid40}

\sectionopening{In this subsection, we give sufficient conditions for
Hypothesis~\ref{hyp:step37}, including the uniformity in the varying
degree $d$ and in the number of elements of $N$. We continue with the
hypotheses and notation of Subsection~\ref{sec:reg39}, including
\eqref{eq:diff39}. We use an assumption on the finite sets of
the original filtration (Hypothesis~\ref{hyp:growth40},
Lemma~\ref{lem:growth40}) and the grid estimate
(Hypothesis~\ref{hyp:grid40}). Theorem~\ref{thm:grid40} combines them
with Theorem~\ref{thm:match38} of Subsection~\ref{sec:gr38}. The grid
estimate itself is the subject of Part~\ref{part:grid}.
In order to distinguish the coefficient ring $D$ and the polytope
$D_*$ from a bound on a distance we use $D_0$ for such a bound here.}

\subsubsection{An assumption on the finite sets of the original filtration}

For an integer $e\ge1$, $\mu\ge1$, and
$\xi>0$, consider arrays of finite subsets
$V_{l,k}$ of $F$, $l=0,1,\ldots$,
$0\le k<2^l$, all containing $1$, with
pairwise disjoint countable supports, and
equal to $\{1\}$ except at finitely many
positions. Require
\begin{equation}\label{eq:rich40}
        E_{\mu/2^{el}}(V_{l,k})\ge1-\xi/2^l .
\end{equation}
The product $V_*$ of all their entries is
a finite set and contains every subproduct.
We may always increase $e$. The use of
$e\ge1$ permits the condition at all sufficiently
large levels with the singleton $\{1\}$.
Indeed $E_L(\{1\})=1$ for $L\le1$, since
$d_K(K:yF)\ge1-\rho(y)$ by
\eqref{eq:cyclicinc} applied to $1$ and
$\rho(1-a)\ge1-\rho(a)$.

\begin{hypothesis}\label{hyp:growth40}
For every $\mathcal Z\in\mathcal F_{\{0\}}$,
integer $j\ge1$ and $\xi>0$ there exist
$e\ge1$ and $c\ge1$ such that for
$\mathcal U$-almost all $l$ there are
$\mu\ge1$ and an array as above satisfying
\begin{equation}\label{eq:growth40}
        V_*\in\mathcal Z,\qquad
         E_{c\mu}(\mathcal S_l(jB)\otimes V_*)\le\xi .
\end{equation}
\end{hypothesis}

This concerns upper bounds in addition to
the lower bounds in \eqref{eq:rich40}.
For use below both have to hold on the
same array.

\begin{lemma}\label{lem:growth40}
Under Hypothesis~\ref{hyp:growth40}, for
$\mathcal Z,\xi$ as there one can choose
$e,c$ such that eventually at $D_*$ for
$N$ there exist $\mu\ge1$ and an array
satisfying \eqref{eq:rich40} with
\begin{equation}\label{eq:growthtest40}
              V_*\in\mathcal Z,\qquad
                      E_{c\mu}(N\otimes V_*)\le\xi .
\end{equation}
\end{lemma}

\begin{proof}
We first record a finite inequality. Suppose
$A,N,V$ are finite, $\sigma\in F$ is a unit
and
\[
            \epsilon(s)\omega(\sigma)
                       \in\langle\omega A\rangle+yF
                                          \quad (s\in N).
\]
Then for every $L>0$
\begin{equation}\label{eq:growthshift40}
       E_L(N\otimes V)\le \rho(y)+E_L(A\otimes V).
\end{equation}
Indeed left multiplication by the unit
$\epsilon(\omega(\sigma))$ preserves excess
with empty denominator. Apply it to the
terms of $(\epsilon N)\otimes V$. By
commutation the resulting terms are
\[
             \epsilon\big(\epsilon(s)\omega(\sigma)\big)
                                             \omega(v)
       \in \langle (\omega A)\otimes V\rangle+
                                          \epsilon(y)F.
\]
The inclusion uses $\epsilon K\subseteq K$
and its commutation with $\omega F$.
The added right ideal contributes at most
$\rho(y)$, and the two extra copies on the
first factors of the two products may be
removed by the permutation assumption.

Choose $j$ with $D_*+B\subseteq jB$.
Apply Hypothesis~\ref{hyp:growth40} for
$j,\xi/2$. The proof of
Theorem~\ref{thm:filter35} with $D_*$ in
place of its polytope, $u=1$ and
$\zeta=\xi/2$ gives the following stronger
finite statement. Eventually for $N$, for
$\mathcal U$-almost all $l$ one has the
hypothesis of \eqref{eq:growthshift40} with
$A=\mathcal S_l(D_*+B)$ and $\rho(y)\le\xi/2$.
Indeed the bound $q\theta+1/q$ is strictly
below $\xi/2$, and $1-E_{c'\kappa_l}
(\mathcal S_l(B/2))$ tends to zero for the
scale factor $c'$ there. Take a common
$l$ for this and \eqref{eq:growth40}.
By inclusion and \eqref{eq:growthshift40}
the array from that index satisfies
\eqref{eq:growthtest40}.
\end{proof}

\subsubsection{The grid estimate}

Take positive integers $q,m$ and a real
$\eta>0$. Here $q$ is the coordinate count
of the simultaneous modules in
Theorem~\ref{thm:match38} and $m$ is a
number of successive comparisons. Let $U$
be a finite subset of $F$, $n\ge1,d\ge0$,
and take the grid of Lemma~\ref{lem:interp39}
with $z=4m(d+1)$ and operators $p_v$ indexed
by $v\in C$. Write $p(f,\nu)$ for their
diagonal action.

For $R\ge1$ we call the following statement
the grid estimate for $U$. Suppose $S,T$
are countable subsets of $\Omega_0\cup\Omega_1$,
$T\subseteq S$, with all $p_v(f,\nu)$ for
$f\in U$ supported on $T$. Suppose $G\subseteq H$
and the two lists
\[
            P_t^a\subseteq (G^C)^q,\qquad
                  1\le t\le R,\quad a=1,0
\]
are admissible and supported off $T$. Assume
for $\Delta\ge0$
\begin{equation}\label{eq:gridin40}
        d\left(\sum_{\substack{f\in U\\0\le\nu_i\le d}}
                p(f,\nu)^{\oplus q}P_t^a:P_t^a\right)
                                      \le\Delta .
\end{equation}
The estimate
asserts that there exist two partitions of
the identity $Q_t^\pm\in D$ by orthogonal
idempotents, indexed by $1\le t\le R$, supported
off $S$, and units $\phi_v\in D$ supported
off $T$, such that at least one of $Q_t^+$,
$Q_t^-$ is zero for each $t$, and
\begin{equation}\label{eq:gridout40}
       \operatorname{dist}_0
          \left(\phi^{\oplus q}\sum_t Q_t^+ P_t^a,\
                                \sum_t Q_t^- P_t^a\right)
           \le4\Delta+\eta |C|\,\ell G
                                    \qquad(a=1,0)
\end{equation}
for $\phi=\operatorname{diag}_v\phi_v$.
Here $\operatorname{dist}_0$ is as in
\S\ref{sec:gr38}.

\begin{hypothesis}\label{hyp:grid40}
For fixed $q,m,\eta,e$ and $c_0\ge1$ there
is $R\ge1$ such that for every array as in
\eqref{eq:rich40} with $0<\xi\le1$ and
every $n,d$ as above with
\[
              n\le c_0\mu,\qquad
                              \ell E_n^0(V_*)\le n/4,
\]
there are sets $V_1,\ldots,V_m$ containing
one, with pairwise disjoint countable supports
also disjoint from a support of $V_{0,0}$,
such that
\[
                    V_1\cdots V_m V_{0,0}\subseteq V_* .
\]
The grid estimate \eqref{eq:gridin40}--\eqref{eq:gridout40}
holds with this $R$ for each $U=V_j$.
We require the sets to be subproducts of
disjoint groups of the given array entries,
avoiding position $(0,0)$.
\end{hypothesis}

We separate a point about positions. In
applying the estimate we can require that
$S$ support all the tests $P_t^a$ and can
include any further countable set in $S$.
Then we may take the two partitions supported
in $\Omega_1\setminus S$, on disjoint sets
of positions, provided \eqref{eq:gridout40}
uses units $\phi_v^\pm$ on both sides as
in \eqref{eq:mix38}.

Indeed move each family
of idempotents to the desired positions
by a permutation fixing $S$. Implement the
inverse on the new family by a unit $u^\pm$
supported off $S$ using \S\ref{sec:reg39}.
The units preserve all $P_t^a$ with their
inverses by Lemma~\ref{lem:split39}. If
$\widetilde Q_t^\pm$ denote the new projections,
\[
           u^\pm\sum_t\widetilde Q_t^\pm P_t^a
                           =\sum_t Q_t^\pm P_t^a .
\]
Use $\phi_v^+=\phi_v u^+$ and $\phi_v^-=u^-$.
They are still supported off $T$, and the
zero entries of the partitions are unchanged.
Disjointness of the two new supporting sets
gives commutation across signs.

\subsubsection{Construction for one direction}

\begin{theorem}\label{thm:grid40}
Assume the data of \S\ref{sec:reg39} and
Hypotheses~\ref{hyp:growth40} and
\ref{hyp:grid40}. Then
Hypothesis~\ref{hyp:step37} holds and the
conclusion of Theorem~\ref{thm:window31}
follows.
\end{theorem}

\begin{proof}
\proofstep{Choice of the constants}
Fix $i$, a number $q$ of coordinates and
$\alpha>0$. Set
\[
        \delta=\frac{\alpha}{9q+7}.
\]
Choose $\gamma$ for Proposition~\ref{prop:gen39}
at $\epsilon_0=\delta$ and put
$\xi=\min(\delta,\gamma,1/4)$.
Take $\mathcal Z\in\mathcal F_{\{0\}}$ as
in Hypothesis~\ref{hyp:step37}. Shrink it
to a system of basic tests such that the
conclusion of Proposition~\ref{prop:gen39}
applies to every member. Thus it is closed
under permutations and subsets.
Use Lemma~\ref{lem:growth40} with these
$\mathcal Z,\xi$ to obtain $e,c$ and put
\[
           c_0=c+1,\qquad B_0=c_0\,4^s/\gamma .
\]
Choose an integer $m\ge1$ with $2B_0\le m\delta$
and take $\eta=\delta/B_0$.
Choose $R$ from Hypothesis~\ref{hyp:grid40}.
These choices all precede $N,d$, the module
and the operators of the tests.

\proofstep{Making the auxiliary set}
For $N$ sufficiently late at $D_*$, take
$m$ independent copies of $N$ with disjoint
countable supports and form their union
with $\{1\}$. The union satisfies the
conclusion of Lemma~\ref{lem:growth40}
in place of $N$, since the basic tests
for that lemma can be passed by making the
individual defects smaller by a factor $m$.
Here $0\in D_*$ and copies preserve every
defect. We obtain $\mu\ge1$ and an array
with $Z=V_*\in\mathcal Z$, $1\in Z$.

By finite agreement the inequality on the
independent product in \eqref{eq:growthtest40}
holds also in any independent placement.
In particular, if $N_1,\ldots,N_m$ are
any independent copies of $N$, all supported
off $Z$, then
\begin{equation}\label{eq:small40}
     E_n\left((\{1\}\cup N_1\cup\cdots\cup N_m)Z\right)
                        \le\xi,\qquad n=\lceil c\mu\rceil .
\end{equation}
Indeed $n\ge c\mu$ and $E_{L'}\le E_L$ for
$L'\ge L$. Here and below
being supported off a finite set of elements
means using supports disjoint from a chosen
common support of that set.

\proofstep{Positioning the factors}
Now fix $d$, the $q$ parameters $\Theta_l$,
the admissible submodule $M\subseteq H^q$
satisfying \eqref{eq:stepin37} and the
finitely many additional commutations and
preservations. Take a countable support of
$M$ and the countable set to avoid for the
estimate in \eqref{eq:stepin37}.

Move the entire array by a common permutation
$g$ so that $gZ$ satisfies \eqref{eq:stepin37}
and the $e_0$-images of all its specified
supports avoid the support of $M$. We can
impose both conditions by moving a countable
set off a prescribed countable set. Use a
prime to denote the moved array and put
$W_0=V'_{0,0}$. Choose $N_j=g_jN$ independently
with supports disjoint from one another
and the moved array supports, their
$e_0$-images again avoiding the support of
$M$. Write
\[
              U_*=(\{1\}\cup N_1\cup\cdots\cup N_m)\,gZ .
\]
Equation~\eqref{eq:small40} applies to $U_*$
by simultaneous change of copies. Thus
\[
        \ell E_n^0(gZ)\le n E_n(gZ)\le n\xi\le n/4
\]
by \eqref{eq:kernel39}. Since $n\le c_0\mu$,
Hypothesis~\ref{hyp:grid40} applies to the
moved array.

Take the resulting $V_1,\ldots,V_m$, supported on their respective groups
of moved positions. For each $j$ there is
a countable set $T_j$ supporting $V_j$ and
$N_j$, with the $T_j$ pairwise disjoint and
disjoint from a support of $W_0$, and with
$e_0(T_j)$ disjoint from the support of $M$.

\proofstep{Two nested sequences}
Use Proposition~\ref{prop:gen39} at $V'=W_0$
with $\mu$ from the array and $d'=m(d+1)$
in place of $d$. Indeed $W_0\subseteq gZ$,
$1\in W_0$ and \eqref{eq:rich40} gives
$E_\mu(W_0)\ge1-\gamma$.
Choose $G$ as there with support disjoint
from all the parameter entries, which have
supports in $\Omega_1\setminus S_*$. Use
$z=4m(d+1)$ as in the grid estimate. We have
\begin{equation}\label{eq:gridmass40}
          |C|\ell G=n z^s\ell G
                   \le c_0\mu(4d')^s\ell G\le B_0 .
\end{equation}
By Lemma~\ref{lem:interp39}, in the notation
of \S\ref{sec:gr38},
\[
 \ell E(J)\le\ell(G^C)=|C|\ell G\le B_0
 \qquad(J\subseteq\Phi\text{ finite}).
\]

For $1\le j\le m+1$ put
\[
    P_j=V_j\cdots V_m W_0,\quad
    S_j=\{1\}\cup\bigcup_{a=j}^m N_a,\qquad
    d_j=d'+(m+1-j)d
\]
with empty product understood as the identity,
and set
\[
          A_j=U(P_j,d_j),\qquad
          A'_j=U(S_j P_j,d_j).
\]
For $1\le j\le m$ write $\mathcal V_j=U(V_j,d)$
and $\mathcal N_j=U(N_j,d)$. Then
\begin{equation}\label{eq:nest40}
        \mathcal V_j A_{j+1}\subseteq A_j,\qquad
        \mathcal V_j A'_{j+1}\cup
                     \mathcal N_j A_{j+1}\subseteq A'_j .
\end{equation}
Indeed $V_j$ commutes with the coefficients
in $S_{j+1}$ by disjointness, $1\in V_j$
and the exponents add. Both sequences
decrease since $1\in\mathcal V_j$.
Put $a_j=\ell E(A_j)+\ell E(A'_j)$. Then
\[
 \min_{1\le j\le m}(a_j-a_{j+1})
 \le\frac{a_1-a_{m+1}}m\le\frac{2B_0}m\le\delta .
\]
For a $j$ attaining the minimum, since
$A_{j+1}\subseteq A_j$ and
$A'_{j+1}\subseteq A'_j$,
\[
 0\le\ell E(A_j)-\ell E(A_{j+1})\le\delta,\qquad
 0\le\ell E(A'_j)-\ell E(A'_{j+1})\le\delta .
\]

\proofstep{The two tests on this grid}
Use the data of \S\ref{sec:gr38} with
\[
     W=A_{j+1},\quad U=A'_{j+1},\quad
     U'=A'_j,\quad V=\mathcal V_j,\quad
     N_{\rm test}=\mathcal N_j
\]
where $N_{\rm test}$ takes the place of $N$
in \eqref{eq:sets38}. Use the maps
$\psi_{l,t}$ from the end of that subsection.
Condition \eqref{eq:sets38} follows from
\eqref{eq:nest40}, and the decreases just
proved give both growth bounds of
\eqref{eq:lengths38}. To check the other
conditions, note first that
\[
                  d_j\le d'+md<z,\qquad S_j P_j\subseteq U_*.
\]
The kernel bound at $U'$ therefore follows
from Lemma~\ref{lem:interp39} and
\eqref{eq:small40}. At $W$ we have
$\ell(\operatorname{pr}_H Z_{l,t}(W))\ge1-\delta$ by
\eqref{eq:gen39} and the observation after
that proposition since $U(W_0,d')\subseteq W$.
For the last inequality in \eqref{eq:lengths38}
use $V_j\subseteq gZ$ and \eqref{eq:stepin37}.
The scalar factor $t^{\nu_i}$ is common to
all $q$ coordinates, so it does not change
the image of the submodule for a given term.

Put $T=e_0(T_j)$. All grid evaluation entries
for $\mathcal V_j$ or $\mathcal N_j$ are
supported on $T$. All the graphs at $W,U$
have generators supported off $T$, since
the coefficients for these sets are supported
off $T_j$, with $r(f)$ supported on the
corresponding $e_0$-image together with $S_*$,
and $G,C_i,\Theta_l$ are supported in
$\Omega_1$.

Since $M$ is supported off $T$,
Lemma~\ref{lem:split39} gives the same property
for the preimage tests $P_t^a$ in
\S\ref{sec:gr38}. They lie in $(G^C)^q$
by Lemma~\ref{lem:interp39}. Take a countable
$S$ containing $S_*,T$ and supports for the
finite lists below.
\begin{itemize}
\item the two tests, $G,M$, all the graphs
at $W,U,U'$, and all their submodules $B$
and projections onto the $H$ factor,
\item the parameters and the operators
$\psi_{l,t}(f,\nu)$ for $(f,\nu)\in\mathcal N_j$,
\item the extra operators and admissible
submodules specified in
Hypothesis~\ref{hyp:step37}.
\end{itemize}

Use the grid estimate for $V_j$. By
\eqref{eq:pre38} it applies with
$\Delta=(2q+1)\delta$. Position the two
partitions as above on disjoint supports
in $\Omega_1\setminus S$. The idempotents
belong to $\mathcal O$ and have every
required commutation and preservation.
In particular Lemma~\ref{lem:split39} gives
the length identities in the first condition
before Theorem~\ref{thm:match38}. The units
$\phi_v^b$ are supported off $T$ and hence
commute with the grid entries for
$\mathcal N_j$. Finally \eqref{eq:gridout40}
and \eqref{eq:gridmass40} give
\[
              D_0\le4(2q+1)\delta+\eta B_0
                                            =(8q+5)\delta
\]
in \eqref{eq:mix38}.

\proofstep{Returning to the displaced copies}
Apply Theorem~\ref{thm:match38} and the
construction following it in Subsection~\ref{sec:gr38}. It gives the
operators $L^\pm$ and relations $Y(\Theta_l)$
preserving $M$ within $\alpha$ and satisfying
\eqref{eq:stepout37} for $g_jN$ since
for $q\ge1$ we have
\[
 q\delta+D_0\le(9q+5)\delta\le\alpha,\qquad
 D_0+3\delta\le(8q+8)\delta\le\alpha .
\]
These relations are admissible with generators
supported off $T$. Indeed the join uses only
the graphs at $W$, with the new projections
and changes of variables also supported off
$T$. Apply Lemma~\ref{lem:split39} to the
construction of the join.

For clarity one may take a support of $N$
whose $g_j$-image is contained in $T_j$.
The terms multiplying $r(g_j f)$ on the
right in the last length estimate are products
of $C_i$, entries of the parameters and
$L^\pm$, all supported on $\Omega_1$.
Lemma~\ref{lem:displace39} therefore gives
the same estimate for all sufficiently
displaced copies of $N$, with the same
relations and operators. This establishes
Hypothesis~\ref{hyp:step37}, and
Theorem~\ref{thm:ind37} finishes the proof.
\end{proof}

\paperpart{The grid estimate}\label{part:grid}

\section{Point entries, projection ranks and scales}\label{sec:grp14}

\sectionopening{In this section, we reduce the grid estimate of
Hypothesis~\ref{hyp:grid40} to a comparison problem on the full free
module with a bounded number of tests (Hypothesis~\ref{hyp:smooth43}).
In Subsection~\ref{sec:cell41} we show that a comparison with one copy
of $H$ at every point suffices (Proposition~\ref{prop:cell41},
Theorem~\ref{thm:scalar41}). In Subsection~\ref{sec:gap42} we control
the variation of real weights on the grid by projection ranks of point
evaluations (Lemmas~\ref{lem:gap42} and~\ref{lem:axes42}), and we
construct the subproducts required in Hypothesis~\ref{hyp:grid40}
together with families of grid operators (Proposition~\ref{prop:grid42}).
In Subsection~\ref{sec:smooth43} we interpolate simultaneously for many
submodules and select common scales (Lemmas~\ref{lem:interp43}
and~\ref{lem:choose43}), and we prove that \eqref{eq:points42} and
Hypothesis~\ref{hyp:smooth43} imply Hypothesis~\ref{hyp:grid40}
(Theorem~\ref{thm:grid43}). The point estimates and
Hypothesis~\ref{hyp:smooth43} are treated from
Section~\ref{sec:grp15} on.}

\subsection{Reducing the grid estimate to one entry per point}
\label{sec:cell41}

\sectionopening{In this subsection, we show that a comparison on one
copy of $H$ at every point suffices for the grid estimate of
Subsection~\ref{sec:grid40}, with absolute error proportional to the
number of points (Theorem~\ref{thm:scalar41}). The factor $\ell G$ in
\eqref{eq:gridout40} must be recovered, since it can tend to zero. We
use an auxiliary module of reciprocal length, and then cancel it using
a second independent module (Proposition~\ref{prop:cell41}). The
algebraic facts needed for this change of scale are
Lemma~\ref{lem:equal41} and the tensor identities
\eqref{eq:tens41}--\eqref{eq:dtens41}. All tensor operations below are
on finite matrices with commuting entries across different factors.}

\subsubsection{Matching lengths and tensoring projections}

In addition to \S\ref{sec:reg39} suppose $D$
complete for its rank metric. We give the
algebraic details needed for the change
of scale.

\begin{lemma}\label{lem:equal41}
Admissible modules of the same length are
isomorphic. All finite lengths $r\ge0$ are
realized by admissible modules. For admissible $X,Y\subseteq H$, every isomorphism
$f:X\to Y$ has the form $f(x)=ux$ for some $u\in D^\times$.
\end{lemma}

\begin{proof}
The hypotheses in the copy argument of
\S\ref{sec:lifts} hold with $K=F=D$.
Indeed an injection of $\Omega$ into itself
acts on each element by extending the
injection on a countable support to a
permutation. The result is independent of
the support by using a common extension on
a union, and is a rank-preserving unital
homomorphism by the same argument. Apply
this to the two complementary injections.
The required product identities follow
from disjointness, finite agreement with
conjugation from the third assumption of
\S\ref{sec:reg39}, and a permutation on the
first copy alone is $\widehat g$ there.
A nontrivial idempotent is supplied by
matrix units of size two.

Consequently $H$ can be partitioned into
summands with any prescribed nonnegative
lengths adding to one, by the partition
argument before Lemma~\ref{lem:constantchoice}.
Idempotent summands of $H$ of equal length
are isomorphic by the argument following
that lemma. To subdivide $aD$ with an
idempotent $a$, partition one with the
desired lengths and remaining length
$1-\rho_D(a)$, and identify the sum of
the chosen summands with $aD$.

Now decompose
each of two modules of equal length using
Lemma~\ref{lem:split39}. Subdivide the lists
of lengths at the union of their partial
sums. Isomorphic subdivisions give the
claimed isomorphism. Adding whole summands
realizes lengths above one.

For the last
assertion choose complements of the two
submodules in $H$. The complements have
equal length and are isomorphic, so extend
by any such isomorphism on them.
\end{proof}

All the maps between admissible modules
here can be given by matrices in the ambient
free modules by composing with a retraction
on the source. If the given supports avoid
a countable set, the matrices of a chosen
decomposition or isomorphism and its inverse
can be taken to avoid it too, by moving the
extra positions as in
Lemma~\ref{lem:split39}. In particular the
conclusion applies to the unit extending
a specified isomorphism when the matrix
giving that isomorphism also avoids the set.

For $X\subseteq H^a$, $Y\subseteq H^b$
admissible on disjoint countable supports,
let $X\boxtimes Y$ be the image in
$H^{a\times b}$ of the Kronecker matrix
of two idempotent projections onto $X,Y$
with disjoint supports. Such projections
exist by choosing the first off the support
of the second set of generators, then the
second off all positions of the first.
In fact
\[
 X\boxtimes Y=\{(z_{ij})\in H^{a\times b}:
    (z_{ij})_i\in X\text{ for every }j,\ 
    (z_{ij})_j\in Y\text{ for every }i\}.
\]
The two coordinate projections commute,
and their product has image the intersection
of their images. Thus the result is independent
of choices. We will use
\begin{align}
       \ell(X\boxtimes Y)&=\ell X\,\ell Y,\label{eq:tens41}\\
 d(X\boxtimes Y:X'\boxtimes Y)&=d(X:X')\ell Y .
                                                 \label{eq:dtens41}
\end{align}
In the second assertion $Y$ has support
disjoint from common supports of $X,X'$.

To prove \eqref{eq:tens41}, take the decompositions
into idempotent summands as in
Lemma~\ref{lem:split39}, with all matrices
for one decomposition supported off those
for the other. This is possible by moving
the additional positions, since the original
supports are disjoint. For matrices supported
in two such disjoint sets, Kronecker products
preserve composition by ordinary matrix
multiplication. Thus the decomposition of
the product is by idempotents $a_i b_j$ of
rank $\rho_D(a_i)\rho_D(b_j)$, proving
\eqref{eq:tens41}. For \eqref{eq:dtens41}
use the intersection description for
$(X\cap X')\boxtimes Y$ and subtract lengths.

The same statements hold with the two
factors exchanged. Products distribute
over sums of submodules in one factor
with disjoint supports from the other.
Indeed project onto the second factor
in the array of columns from the first.
This projection is additive, preserves
each column condition by commutation with
a first-factor projection, and attains the
whole intersection. Products of three
mutually disjoint factors associate, by
the coordinate description. We will suppress
the reordering of coordinates.

\subsubsection{Changing the length of one coordinate}

For a finite nonempty set $C$ and a finite
set $\mathcal W\subset D^C$ containing the
constant identity tuple, put
\[
             \mathcal W X=\sum_{w\in\mathcal W}
                                   \operatorname{diag}_v(w_v)X .
\]
Use the same notation when the entries at
each $v$ are tuples, with the operator on
that entry acting diagonally. Assume for
fixed $R\ge2$, $J\ge1$ and $\epsilon_0>0$
the following comparison on $H^C$.
Whenever $\mathcal W$ is supported on a
countable set $T$, given admissible
$X_t^j\subseteq H^C$ supported off $T$
for $1\le t\le R$, $1\le j\le J$, and a
countable set $S$, one can choose
\begin{itemize}
\item two partitions $Q_t^\pm$ of the
identity by orthogonal idempotents supported
off $S$, at least one of $Q_t^+,Q_t^-$
zero for each $t$,
\item a diagonal map $\phi$ with unit entries
$\phi_v$ in $D$
\end{itemize}
such that for all $j$
\begin{equation}\label{eq:scalar41}
      \operatorname{dist}_0\left(
                \phi\sum_t Q_t^+ X_t^j,\sum_t Q_t^- X_t^j\right)
           \le 2\max_t d(\mathcal W X_t^j:X_t^j)
                                  +\epsilon_0 |C|.
\end{equation}
No support condition on $\phi$ is imposed
here. The same partitions and map must
work for all the tests, with the individual
bounds on the right.

\begin{proposition}\label{prop:cell41}
Let $E\subseteq H^q$ be admissible, supported
off $T$, and $X_t^j\subseteq E^C$ admissible
and supported off $T$. Under \eqref{eq:scalar41}
there are partitions as above and
isomorphisms $\Phi_v:E\to E$ such that with
$\Phi=\bigoplus_{v\in C}\Phi_v$
\begin{equation}\label{eq:cell41}
       \operatorname{dist}_0\left(
                \Phi\sum_t Q_t^+ X_t^j,\sum_t Q_t^- X_t^j\right)
        \le 2\max_t d(\mathcal W X_t^j:X_t^j)
                                   +\epsilon_0 |C|\ell E .
\end{equation}
The sums lie in $E^C$ and the maps $\Phi_v$
may be represented by matrices supported
off $T$.
\end{proposition}

\begin{proof}
\proofstep{Tensoring with an auxiliary module}
Enlarge $S$ to contain $T$ and the supports
of $E,X_t^j$. If $\ell E=0$ then $E=0$
by Lemma~\ref{lem:split39}. Use two distinct
indices for the identity in the partitions
and take all other idempotents zero.

Suppose
$\ell E>0$. Choose $A\subseteq H^p$ with
$\ell A=1/\ell E$ supported off $S$ by
Lemma~\ref{lem:equal41} and permutation.
Take an isomorphism
\[
                        h:E\boxtimes A\longrightarrow H
\]
with matrices for it and its inverse
supported off $T$. For $X\subseteq E^C$
supported off the support of $A$ let
$\widehat X=h^C(X\boxtimes A)$, using the
same isomorphism at all $v$. For the test
submodules and their enlargements by
$\mathcal W$ this is defined, and
\[
        \widehat{\mathcal W X}=\mathcal W\widehat X,
               \qquad
      d(\mathcal W\widehat X:\widehat X)
                        =d(\mathcal W X:X)/\ell E .
\]
Indeed each $w_v$ preserves $E$, commutes
with the entries of $h$ and the projection
onto $A$ taken off $T$ and the supports of
the tests, and acts on the corresponding
arrays entrywise.
Thus the images and their sums commute
with tensoring by $A$, and the deficit
formula is \eqref{eq:dtens41}. Auxiliary
projections and retractions for the tests
can always be fixed first and included
with their generators in $S$.

\proofstep{Applying the comparison}
Apply \eqref{eq:scalar41} to the $\widehat X_t^j$,
which have supports off $T$. Require the
partitions to be supported off the enlarged
$S$, the chosen matrices for the projection
onto $A$ and both matrices for $h$. It
follows by commutation that
\[
         \sum_t Q_t^b\widehat X_t^j
              =h^C\big((\sum_t Q_t^b X_t^j)\boxtimes A\big)
                         \qquad(b=+,-).
\]
In particular the two sums before tensoring
are in $E^C$.

\proofstep{Removing the auxiliary module}
Now take $E'$ of length $\ell E$ supported
off every position used so far, including
those of the $\phi_v$. Take an isomorphism
$k:A\boxtimes E'\to H$ supported off $T$
and the supports of $E,X_t^j,Q_t^\pm$.
This is possible since $A,E'$ have supports
disjoint from those data. Use $h,k$ to
form at each point $v$ the composition
\[
 \begin{split}
    E&\ \simeq\ E\boxtimes H
       \ \xrightarrow{\,1\boxtimes k^{-1}\,}\
                   E\boxtimes A\boxtimes E'
       \ \xrightarrow{\,h\boxtimes1\,}\ H\boxtimes E'\\
     &\ \xrightarrow{\,\phi_v\boxtimes1\,}\
         H\boxtimes E'
       \ \xrightarrow{\,h^{-1}\boxtimes1\,}\
                  E\boxtimes A\boxtimes E'
            \ \xrightarrow{\,1\boxtimes k\,}\ E .
 \end{split}
\]
This is an isomorphism.

The first two
arrows taken at all $v$ carry each
$\sum_t Q_t^b X_t^j$ onto
$(\sum_t Q_t^b\widehat X_t^j)\boxtimes E'$.
For the first arrow this follows because
$k^{-1}$ commutes with the matrices for the
first-factor conditions, and for the
second it is the identity for the mixed
sums above. The last two arrows undo these
identifications. Thus we have tensored
the comparison \eqref{eq:scalar41} by
$E'$ and transported it by isomorphisms,
so its two directed deficits are multiplied
by $\ell E$ by \eqref{eq:dtens41}. This
proves \eqref{eq:cell41}.

In taking all these
tensor products, a bare $H$ uses the
identity projection with empty support.
There is no demand that the support of
$h$ be disjoint from that of $k$.

\proofstep{Supports}
Finally move any extra positions of the
resulting matrices $\Phi_v$ off $T$, fixing
supports of $E,X_t^j,Q_t^\pm$ disjoint from
$T$. This preserves their action as
isomorphisms of $E$ and every length
comparison, since the two mixed submodules
are fixed. This proves the support assertion.
\end{proof}

\subsubsection{Forcing the same operator on all copies}

\begin{theorem}\label{thm:scalar41}
Suppose \eqref{eq:scalar41} holds for
$J=q+3$ and
\[
              \epsilon_0=\frac{\eta}
                                {q(1+q(q+1))}.
\]
Then the grid estimate
\eqref{eq:gridin40}--\eqref{eq:gridout40}
holds for any $U$ such that
$\mathcal W$ is a subset of its diagonal
grid operators and contains the identity.
In fact the factor four multiplying
$\Delta$ in \eqref{eq:gridout40} may be
replaced by two.
\end{theorem}

\begin{proof}
For the data of the grid estimate take
$E=G^q$, identifying $(G^C)^q$ with $E^C$.
Write $J_i:G\to G^q$ for insertion in a
single coordinate $i$, $1\le i\le q$,
and $J_0$ for diagonal repetition. Append
to the two tests the $q+1$ submodules
$(J_i G)^C$, independent of $t$. All are
supported off $T$. Each additional test
$X=(J_iG)^C$ satisfies $d(\mathcal WX:X)=0$,
since the entries of
the grid preserve $G$ and the same multiplier
acts on the $q$ coordinates at a given point.
Apply Proposition~\ref{prop:cell41}, including
the supports of the extra tests in the
set to be avoided by the partitions. For
a test $X$ independent of $t$ we then have
$\sum_tQ_t^\pm X=X$.

Put
\[
                           a=\epsilon_0 |C| q\ell G .
\]
The estimates for the added tests imply
\[
     \sum_{v\in C}d(\Phi_v(J_iG):J_iG)
                                  \le a\qquad(0\le i\le q)
\]
by additivity of the deficit on direct sums.
The admissible submodules
\[
 K_v=\bigcap_{i=0}^q(\Phi_v J_i)^{-1}(J_iG)
\]
satisfy $\sum_v\ell(G/K_v)\le(q+1)a$ by the maps to
the quotients $E/J_iG$.

On $K_v$ the maps in the individual
coordinates are all the same map $f_v$
into $G$, since applying $\Phi_v$ to
$J_0 x=\sum_{i=1}^q J_i x$ gives a diagonal
tuple. Thus on $K_v^q$ the map $\Phi_v$
acts on each coordinate by $f_v$. This
map on $K_v$ is injective because $\Phi_v$
is, and extends to a unit $\phi_v$ of $D$
by Lemma~\ref{lem:equal41}. Choose the
extensions off $T$ using the support
observation in that lemma.

For any submodule of $E^C$ the two images
by $\Phi$ and by the resulting repeated
diagonal operator have a common submodule of
colength at most $q(q+1)a$ in each. Indeed
restrict first to the product of the $K_v^q$,
which imposes at most this colength, and
the two injective maps agree there. It
suffices here to use the maximum of the
two directed deficits. The triangle
inequality for each follows by passing
to the quotient by the last submodule
and adding the image of the intermediate
one. For the two original tests
\eqref{eq:cell41} therefore gives
\[
            2\Delta+a+q(q+1)a
                            =2\Delta+\eta|C|\ell G
\]
as an upper bound in \eqref{eq:gridout40}.
This includes $\ell G=0$.
\end{proof}

Thus the problem of an error uniform even
as $\ell G\to0$ reduces to an estimate in
the full free module with the number of
tests bounded independently of the grid size.
The proof uses no restriction on the lengths
of the individual summands of a partition.

\subsection{Projection ranks and variation on the grid}
\label{sec:gap42}

\sectionopening{In this subsection, we isolate the assumptions
\eqref{eq:points42} on point evaluations needed in addition to
\eqref{eq:kernel39}. Two finite arguments turn these assumptions into
estimates on diagonal operators. One controls the variation of real
weights by lengths of intersections (Lemmas~\ref{lem:gap42}
and~\ref{lem:axes42}). The other gives interpolation on small boxes
with a bounded loss. We use the first level of a suitably reindexed
array to control variation, leaving every later level available for
interpolation (Proposition~\ref{prop:grid42},
Corollary~\ref{cor:sharp42}). We use these estimates in
Theorem~\ref{thm:grid43} in Subsection~\ref{sec:smooth43}.}

\subsubsection{A projection inequality on one finite set}

For $I$ finite nonempty, $N=|I|$, and
an admissible $Y\subseteq H^I$, put
\[
 Y[B]=Y\cap H^B,\qquad
 r_Y(B)=\ell\operatorname{pr}_B Y
                      =\ell Y-\ell Y[I\setminus B].
\]
Here and below the coordinates outside $B$
are zero in the copy of $H^B$ inside $H^I$.
For $w\in\R^I$ write $\bar w=N^{-1}\sum_iw_i$,
and use the finite integral
\begin{align}
 g_Y(w)&=\int_{\min w}^{\max w}
               \left(\frac{|U_t|}{N}\ell Y-\ell Y[U_t]\right)\,dt,
     & U_t&=\{i:w_i\ge t\}.\label{eq:gap42}
\end{align}
This integral is just a sum over consecutive
distinct values of $w$. It also equals
$\bar w\ell Y-\langle w,Y\rangle$, where
\[
 \langle w,Y\rangle
       =\sum_{\lambda\in w(I)}\lambda
                \big(\ell Y[\{w\ge\lambda\}]
                         -\ell Y[\{w>\lambda\}]\big).
\]
Indeed the corresponding sum without the
$\lambda$ factors telescopes to $\ell Y$.
Writing each weight as the minimum plus
the successive differences below it proves
the identity. For general $Y$, $g_Y$ can
have either sign.

\begin{lemma}\label{lem:gap42}
Suppose $r_Y(B)$ depends only on $|B|$,
$\ell Y\le N/4$, and for some $1\le k\le N$
and $p\ge2$ one has
\[
                   k\ge N/p,\qquad r_Y(k)\ge k/2,
\]
writing $r_Y(k)$ for the common rank. Then
for every $w$
\[
         \sum_{i\in I}|w_i-\bar w|\le8(p-1)g_Y(w).
\]
\end{lemma}

\begin{proof}
The projection ranks satisfy
\[
 r_Y(A)+r_Y(B)\ge r_Y(A\cap B)+r_Y(A\cup B).
\]
Indeed $Y[A]\cap Y[B]=Y[A\cap B]$ and
$Y[A]+Y[B]\subseteq Y[A\cup B]$ give
supermodularity for the lengths of the
intersections. Complementing and subtracting
from $\ell Y$ proves the assertion.

Applying
it to two $j$-sets meeting in $j-1$ elements
gives $2r_Y(j)\ge r_Y(j-1)+r_Y(j+1)$ for
$0<j<N$. Thus
\[
                   h(j)=r_Y(j)-j\ell Y/N
\]
has concave linear interpolation, vanishes
at $0,N$, and satisfies $h(k)\ge k/4$.
In particular $k<N$. For $0\le j\le k$
we have $h(j)\ge j/4$, and for $k\le j\le N$
we have $h(j)\ge k(N-j)/(4(N-k))$.
Since $N-k\le(p-1)k$, in both cases
\[
              h(j)\ \ge\ \frac{j(N-j)}{4(p-1)N}.
\]
The integrand in \eqref{eq:gap42} is
$h(N-|U_t|)$. On the other hand
\[
 \sum_i|w_i-\bar w|\le \frac1N\sum_{i,j}|w_i-w_j|
 =\frac2N\int_{\min w}^{\max w}|U_t|(N-|U_t|)\,dt
\]
by counting ordered pairs separated at
each threshold. This proves the result.
\end{proof}

\begin{lemma}\label{lem:axes42}
Let $C$ be a product of $s+1$ nonempty finite
sets, with axes numbered $0,\ldots,s$. For each
$i$ let $Y_i$ be the direct sum over all lines
parallel to axis $i$ of identical copies of
a module satisfying Lemma~\ref{lem:gap42}
on that axis, with the same $p$ throughout.
Then for all real $w$ on $C$
\[
       \sum_{v\in C}|w_v-\bar w|
             \le 8(p-1)\sum_{i=0}^s g_{Y_i}(w).
\]
\end{lemma}

\begin{proof}
Write $A_i$ for averaging along lines
parallel to axis $i$. The gaps over these
lines add up to $g_{Y_i}(w)$, since the
intersection lengths add and all copies
have the same length divided by line size.
In the integral the integrand for each line
vanishes beyond its own range of weights.
Therefore $\|(1-A_i)w\|_1\le8(p-1)g_{Y_i}(w)$,
with counting measure. Each $A_i$ contracts
this norm, and their product gives the
constant mean on $C$. The identity
\[
           1-A_0\cdots A_s
             =\sum_{i=0}^s A_0\cdots A_{i-1}(1-A_i)
\]
with the first empty product equal to one
gives the claim.
\end{proof}

\subsubsection{Two further assumptions on point evaluations}

Use the notation of \S\S\ref{sec:reg39}--\ref{sec:cell41}.
For a finite set $U\subset F$ write
$r_B(U)=r_{E_n^0(U)}(B)$ for
$B\subseteq\{1,\ldots,n\}$. Assume in this
subsection that for every such $U,n$
\begin{align}
 r_B(U)&=r_{B'}(U)\qquad (|B|=|B'|),\nonumber\\
 E_L(U)&\le r_B(U)(|B|^{-1}+L^{-1})
                 \qquad (B\ne\varnothing,\ L>0).
                  \label{eq:points42}
\end{align}
These conditions concern all subsets of the
point indices. We do not infer them from
the two upper bounds in \eqref{eq:kernel39}.

Fix $m,e,c_0$ as in Hypothesis~\ref{hyp:grid40}
and put $Q=4m$. Let $h_0$ be the smallest
integer at least two with $2^{h_0}\ge m$.
Fix a power $p=2^a$ satisfying
\begin{equation}\label{eq:p42}
            p\ge\max(8Q,\,2^{e+1},\,4c_0\,2^{e h_0}).
\end{equation}
Consider any array as in that hypothesis,
with $0<\xi\le1$, $n\le c_0\mu$,
$\ell E_n^0(V_*)\le n/4$, and the grid $C$
with $z=Q(d+1)$ and $N=|C|$.
For a set $\mathcal W$ of operators on $C$
as in \S\ref{sec:cell41} define
\[
     Y(\mathcal W)=\mathcal W\{(x)_{v\in C}:x\in H\}.
\]

\begin{proposition}\label{prop:grid42}
Choose an integer $M$ with $2^M>N$ and let
\[
       \mathcal K=\{(l,k):0\le l<M,\ 0\le k<2^l\}.
\]
There are $m$ subproducts $V_1,\ldots,V_m$
as required in Hypothesis~\ref{hyp:grid40}
apart from the grid estimate. For each
$U=V_j$ there are finite families
$\mathcal W_A$ of diagonal grid operators
indexed by $A\subseteq\mathcal K$, with
the following properties.
\begin{enumerate}
\item They increase with $A$, contain the
identity, and are contained in the operators
$p(f,\nu)$ with $f\in U$, $0\le\nu_i\le d$.
For disjoint $A,B$ the corresponding
families have disjoint countable supports
and $\mathcal W_A\mathcal W_B\subseteq
\mathcal W_{A\cup B}$. Each family may
use only the union of the supports for
its individual factors. These supports
may all be taken inside any common countable
support of the grid operators for $U$.
\item For $b=(l,k)$ the grid has a partition
into at most $2^{a(s+1)(l+1)}$ boxes $B$
on which
\begin{equation}\label{eq:box42}
       r_{Y(\mathcal W_{\{b\}})}(B)
               \ge \max\big(1/2,1-3\cdot 2^{-l}/4\big)|B|.
\end{equation}
\item Let $X_i$ consist of the tuples
constant separately on each line parallel
to axis $i$, with independent values on
different lines. For every $A$ containing
$(0,0)$ of $\mathcal K$,
\begin{equation}\label{eq:axes42}
       \sum_{v\in C}|w_v-\bar w|
         \le8(p-1)\sum_{i=0}^s g_{\mathcal W_A X_i}(w)
                  \qquad(w\in\R^C).
\end{equation}
\end{enumerate}
In (3) the index $(0,0)$ refers to the
new family, which avoids the original entry
$V_{0,0}$.
\end{proposition}

\begin{proof}
\proofstep{The factors}
For $j=1,\ldots,m$ use the factors
\[
       U_{l,k}=V_{l+h_0,(j-1)2^l+k},\qquad (l,k)\in\mathcal K.
\]
All the indices are valid and distinct
across all $j,l,k$. Let $U_A$ denote the
product for $A$ and take $V_j=U_{\mathcal K}$.
The disjoint supports give commutation,
and since all entries contain one, the
product of the $V_j$ and the original
$V_{0,0}$ is contained in $V_*$. Set
\[
       d_l=\left\lfloor\frac{d}{4^{l+1}}\right\rfloor,
       \quad D_A=\sum_{(l,k)\in A}d_l,
       \quad\mathcal W_A=\{p(f,\nu): f\in U_A,\ 0\le\nu_i\le D_A\}.
\]
The empty subproduct is $\{1\}$ and
$D_A\le\sum_{l\ge0}2^l d/4^{l+1}=d/2$.
Additivity on disjoint subsets and
multiplicativity of the evaluations give
the product inclusion.

The support assertion
follows from the support property of $p_j$
and the empty supports of rational scalars.
Indeed the images of the original factor
supports under $e_0$ are disjoint. Intersect
each with the given common support using
the support intersection argument of
\S\ref{sec:prod36} on the entries for the
individual factors with exponent zero.
All the other entries are products of such
entries and rational scalars.

\proofstep{Point projections on the first axis}
Fix $b=(l,k)$ and a subset $B_0$ of the first
axis of cardinality $u\le n/p^{l+1}+1$.
The projection rank of the point evaluations
of $U_{l,k}$ on $B_0$ is at least
$\max(1/2,1-3\cdot2^{-l}/4)u$. For $u\le1$
this follows from the identity. For $u\ge2$
we have $u\le2n/p^{l+1}$, so with
$L=\mu/2^{e(l+h_0)}$ and $\theta=2^{-l}$,
\[
   \frac uL\le \frac{2c_0\,2^{eh_0}}p
                  \left(\frac{2^e}p\right)^l
           \le\theta/2 .
\]
By \eqref{eq:rich40} and \eqref{eq:points42}
we have
\[
   \frac{r_{B_0}(U_{l,k})}{u}
           \ge\frac{1-\xi/2^{l+h_0}}{1+u/L}
           \ge\frac{1-\theta/4}{1+\theta/2}
           \ge\max(1/2,1-3\theta/4).
\]
In the last step $0<\theta\le1$.

\proofstep{Boxes}
Partition each axis by residues modulo
$p^{l+1}$, omitting empty parts, and take
product boxes $B=B_0\times\cdots\times B_s$.
The number of boxes is at most
$p^{(s+1)(l+1)}$ and $B_0$ satisfies the
preceding size condition.
For $i>0$,
\[
       |B_i|\le\left\lceil z/p^{l+1}\right\rceil
           \le\left\lceil (d+1)/4^{l+1}\right\rceil=d_l+1 .
\]
Consequently the projection of
$Y(\mathcal W_{\{b\}})$ on $B$ is the
product, over the tuples in $\prod_{i>0}B_i$,
of the point projection on $B_0$ just
estimated. The inclusion in this product
follows by restricting the monomials, and
the reverse inclusion by multiplying any
point tuple by the product of rational
Lagrange polynomials selecting the prescribed
tuple of nodes. The exponents in these
products are at most $d_l$ separately.
Adding lengths proves \eqref{eq:box42}.

\proofstep{Variation along the axes}
Finally fix $A$ containing $(0,0)$. For
axis zero each line summand of
$\mathcal W_A X_0$ is exactly $E_n^0(U_A)$.
Indeed exponent zero gives all the generators,
and the other exponents only multiply them
by scalars on this line. The module $X_0$ contains the constant tuples on each
line extended by zero on the other lines. On
each line, $\ell E_n^0(U_A)\le\ell E_n^0(V_*)\le n/4$
by $U_A\subseteq V_*$. Projection ranks are
symmetric by \eqref{eq:points42}. For
$k=\lceil n/p\rceil$ the lower bound
$k/2$ follows from the first-axis estimate
at $l=0$ and $U_{0,0}\subseteq U_A$.

For any other axis $i$, the line summand
of $\mathcal W_A X_i$ is the evaluation
of all polynomials of degree at most $D_A$
with coefficients in $H$. The point factor
and the remaining variables are constant
on the line. Conversely taking $f=1$ and
all other exponents zero supplies all the
powers allowed. Again the lines are independent.
The projection rank on any $k$ nodes is
$\min(k,D_A+1)$ by rational interpolation.
In particular the total length is at most
$d+1\le z/4$ and the projection on
$\lceil z/p\rceil$ nodes has full rank,
since $D_A\ge d_0$. Applying
Lemma~\ref{lem:axes42} proves \eqref{eq:axes42}.
\end{proof}

The dependence of this bound on $p$ is
linear. In particular the least admissible
$p$ in \eqref{eq:p42} grows at most
polynomially in $m$ for fixed $c_0,e$.
The parameters of the gap and box estimates
are independent of $n,\mu,d,\xi$ and the
individual sets in the array.

\begin{corollary}\label{cor:sharp42}
The coefficient in \eqref{eq:axes42} can
be reduced to $4(p-2)$.
\end{corollary}

\begin{proof}
On a line of size $n'$ use
$k=\lceil 2n'/p\rceil$. In the notation
of Lemma~\ref{lem:gap42}, we claim
\[
                  h(k)\ge n'/(2p),\qquad h(k)\ge k/8 .
\]
For $k=1$ the identity gives $h(k)\ge3/4$.
On any polynomial axis
$k\le\lceil(d+1)/4\rceil=d_0+1$, so the
projection has full rank, which again suffices.
On axis zero with $k>1$, put $x=pk/n'$,
so $2\le x<4$. The level-zero factor alone
has $L=\mu/2^{e h_0}\ge4n'/p$, and hence
\eqref{eq:points42} gives
\[
             \frac{h(k)}k\ge\frac3{4+x}-\frac14
                                \ge\frac18 .
\]
The other bound follows by multiplying by $k=xn'/p$, since
\[
 x\left(\frac3{4+x}-\frac14\right)-\frac12
       =\frac{(x-2)(4-x)}{4(4+x)}\ge0 .
\]

Consequently $k<n'$, and concavity gives
$h(j)\ge j/8$ for $j\le k$. For $j\ge k$
we have $h(j)\ge(n'-j)/(2(p-2))$ since
$n'-k\le n'(1-2/p)$. Thus in either range
$h(j)\ge j(n'-j)/(2(p-2)n')$, using $p\ge32$.
The integration and the telescoping arguments
of Lemmas~\ref{lem:gap42} and \ref{lem:axes42}
give the bound.
\end{proof}

\subsection{Simultaneous interpolation and selection of scales}
\label{sec:smooth43}

\sectionopening{In this subsection, we continue the reduction of
Hypothesis~\ref{hyp:grid40}, using the same interpolation operators for
a large family of submodules (Lemma~\ref{lem:interp43}). Two features
are important. First, the total error for the sum of all interpolants
must be bounded without an extra factor equal to the number of points.
Second, we must select the same indices for all the tests and all the
scales (Lemma~\ref{lem:choose43}). The remaining comparison problem is
Hypothesis~\ref{hyp:smooth43}. Theorem~\ref{thm:grid43} shows, using
Subsections~\ref{sec:cell41} and~\ref{sec:gap42}, that it implies
Hypothesis~\ref{hyp:grid40}.}

\subsubsection{Simultaneous interpolation}

Let $C$ be a nonempty finite set, $N=|C|$.
A scale on $C$ consists of a partition into
nonempty parts and a matrix $(u_{vw})_{v,w\in C}$
of elements of $D$ satisfying
\[
          u_{vw}=\delta_{vw}1
             \quad\text{whenever $v,w$ are in the same part}.
\]
For a submodule $X\subseteq H^C$ use the
enlargement
\[
      S_u(X)=X+\sum_{v\in C}
                   \{(u_{vw}x_w)_{w\in C}: x\in X\}.
\]
We continue to work with admissible submodules.

\begin{lemma}\label{lem:interp43}
Let $\mathcal W\subseteq D^C$ be finite,
contain the identity, and be supported off
a countable set $L$. For a given partition
suppose
\[
        \sum_B (|B|-r_{Y(\mathcal W)}(B))\le\epsilon N,
\]
where the sum is over its parts. There is
a scale with this partition and entries
supported off $L$ for which
\[
              d(S_u(X):\mathcal W X)\le\epsilon N
\]
simultaneously for all $X$ supported on $L$.
\end{lemma}

\begin{proof}
For each part $B$, write
$Y_B=\operatorname{pr}_B Y(\mathcal W)$.
Order its coordinates and put
\[
 I_w=\{y_w:y\in Y_B,\ y_{w'}=0\text{ for }w'<w\}.
\]
Choose
an admissible complement $Z_w$ to $I_w$
in $H$. Then
\[
       H^B=Y_B\oplus\bigoplus_{w\in B} Z_w .
\]
In fact, given a tuple, subtract sequentially
a vector of $Y_B$ vanishing on earlier
coordinates to put the current coordinate
in $Z_w$. Directness follows by considering
the first nonzero coordinate of a vector
in the intersection. Thus $Z=\bigoplus_{w\in C}Z_w$ satisfies
\[
 \ell Z=\sum_B\big(|B|-r_{Y(\mathcal W)}(B)\big)\le\epsilon N .
\]

For $v\in B$ apply this decomposition to
the tuple with $1$ at $v$ and zero elsewhere
in $B$. Choose $c_{v,b}\in D$ for
$b\in\mathcal W$ with
\[
        \delta_{vw}1-\sum_{b\in\mathcal W}b_wc_{v,b}
                        \in Z_w \qquad(w\in B).
\]
These choices are possible by the definition
of $Y_B$. All complements and coefficients
can be taken supported off $L$, since one
may simultaneously move the auxiliary
positions while fixing supports of
$\mathcal W$ off $L$, as in
Lemma~\ref{lem:split39}. For $w\notin B$
set $u_{vw}=\sum_b b_wc_{v,b}$, using
$u_{vw}=\delta_{vw}1$ on $B$.

For $x\in X$ the tuple $(c_{v,b}x_w)_w$
belongs to $X$, because each coefficient
acts on all coordinates by the same left
multiplication and commutes with the
entries of the generators of $X$. Thus
$(\sum_b b_wc_{v,b}x_w)_w$ belongs to
$\mathcal W X$. It differs from
$(u_{vw}x_w)_w$ by a tuple in $Z$, since
each $Z_w$ is a right ideal. As $X\subseteq
\mathcal W X$, this proves
$S_u(X)\subseteq\mathcal W X+Z$.
The same $Z$ works for every $v$ and
every such $X$.
\end{proof}

\subsubsection{Choosing several unused factors}

For a finite family of factors $\mathcal K$
write $l(b)$ for the nonnegative integer
level of $b\in\mathcal K$.

\begin{lemma}\label{lem:choose43}
Suppose $f_t$, $1\le t\le R$, are increasing
real functions of subsets of $\mathcal K$,
with $f_t(A)-f_t(\varnothing)\le M_0$
for a common $M_0>0$. Let $l_0,h\ge0$ be
integers. For each $0\le i<h$ assume at least
$2^{l_0+4i}$ factors of level $l_0+4i$.
There are a subset $A$, one $b_i\notin A$
of each such level and a set of at least
$R/2$ indices $t$ for which
\begin{equation}\label{eq:sum43}
       \sum_{0\le i<h}8^i
             (f_t(A\cup\{b_i\})-f_t(A))
                          \le 4 M_0\,2^{-l_0}.
\end{equation}
\end{lemma}

\begin{proof}
Take a maximizer of
\[
       \sum_t f_t(A)-R M_0\sum_{b\in A}2^{-l(b)}
\]
of smallest cardinality. It cannot contain
all the factors of any required level.
Otherwise $\sum_{b\in A}2^{-l(b)}\ge1$, so the value at
$A$ is at most $\sum_t f_t(\varnothing)$, contrary to minimality.
Choose any unused $b_i$ at each required
level. Comparison with $A\cup\{b_i\}$ gives
\[
    \sum_t(f_t(A\cup\{b_i\})-f_t(A))
                  \le R M_0\,2^{-l_0-4i}.
\]
Hence the average over $t$ of the left side
of \eqref{eq:sum43} is at most
$M_0\,2^{-l_0}\sum_{i<h}2^{-i}\le
2M_0\,2^{-l_0}$. As every summand is
nonnegative this proves the assertion.
\end{proof}

\subsubsection{The remaining comparison hypothesis}

We formulate a finite statement. Its only
quantitative requirements on the scales are
bounds on the number of parts and on the
increase in length. In particular they do
not have to refine one another.

\begin{hypothesis}\label{hyp:smooth43}
For every positive integer $E$ and every
$\epsilon>0$ there is an integer $R_0\ge2$
with the following property. Let $C$ be
nonempty finite of size $N$ and take $h\ge0$
with $N\le2^{E2^h}$. Take $h$ scales $u_i$,
$0\le i<h$, each having at most $2^{E2^i}$
parts and all supported on a common countable
set $U_0$. Take $R'\ge R_0$ lists of
admissible submodules
$Y_t^j\subseteq H^C$, $1\le t\le R'$,
$1\le j\le P$ with $P\le E$, all supported
off $U_0$. Assume that
\begin{align}
      d(S_{u_i}(Y_t^j):Y_t^j)&\le N/8^i
                        &&(i<h,\ t,j),\label{eq:smooth43}\\
      \sum_{v\in C}|w_v-\bar w|
             &\le \frac{E}{|I|}\sum_{j\in I}g_{Y_t^j}(w)
                        &&(t,\ w\in\R^C)\label{eq:vg43}
\end{align}
for some fixed nonempty subset $I$ of the
test indices. For any prescribed countable
set $S$ there exist two partitions
$Q_t^\pm$ and a diagonal map $\phi$ by
units as in \eqref{eq:scalar41}, with
partitions supported off $S$, such that
\begin{equation}\label{eq:match43}
        \operatorname{dist}_0
          \left(\phi\sum_t Q_t^+Y_t^j,\sum_t Q_t^-Y_t^j\right)
                                \le\epsilon N
                                 \qquad(1\le j\le P).
\end{equation}
As before at least one of $Q_t^\pm$ must
vanish for each $t$.
\end{hypothesis}

\begin{theorem}\label{thm:grid43}
Under the hypotheses on $D$ in
\S\S\ref{sec:reg39}, \ref{sec:cell41},
assume \eqref{eq:points42} and
Hypothesis~\ref{hyp:smooth43}. Then
Hypothesis~\ref{hyp:grid40} holds, with
the stronger bound
$\Delta+\eta|C|\ell G$ in \eqref{eq:gridout40}.
\end{theorem}

\begin{proof}
\proofstep{Choice of the constants}
Fix $q,m,\eta,e,c_0$ as in
Hypothesis~\ref{hyp:grid40}. Put $J=q+3$,
$P=J+s+1$ and take $p=2^a$ as in
\eqref{eq:p42}. Choose positive integers
$l_0,E$ with
\[
    2^{l_0}\ge4P+1,\qquad
    E\ge\max\{P,\,4(p-2)(s+1),\,a(s+1)(l_0+5)\}.
\]
Use Hypothesis~\ref{hyp:smooth43} with this
$E$ and $\epsilon=\eta/[q(1+q(q+1))]$.
Set $R=2R_0$. In particular $R$ is chosen
before the array, $n,d$ and the tests.

\proofstep{Reduction to one product}
Given the array and $n,d$, use
Proposition~\ref{prop:grid42} for each of
the $m$ products. Fix one of these products
and write $\mathcal W=\mathcal W_{\mathcal K}$.
We first prove \eqref{eq:scalar41} for this
family with the stronger bound
\begin{equation}\label{eq:single43}
           \max_t d(\mathcal W X_t^j:X_t^j)+\epsilon N .
\end{equation}
Thus let $X_t^j$, $1\le j\le J$, be as there,
supported off a common countable support $T$
of $\mathcal W$. The support conclusion of
Proposition~\ref{prop:grid42} still applies
with this $T$, since each individual point
evaluation in its proof already occurs with
exponent zero in $\mathcal W$. Append the
$s+1$ line tests $X_i$ of that proposition
to each list. They have generators with
entries in $\{0,1\}$ and hence empty support.

\proofstep{Selection of factors}
Let $h$ be the smallest nonnegative integer
with $N\le2^{E2^h}$. For $i<h$ put
$L_i=l_0+4i$. We have
\[
       a(s+1)(L_i+1)\le E2^i,\qquad
       2^{L_i}\le2^{E2^i}<N<2^M ,
\]
since $l_0+4i+1\le(l_0+5)2^i$. Thus each
required level $L_i$ contains $2^{L_i}$
factors. For $A\subseteq\mathcal K$ put
\[
    A^*=A\cup\{(0,0)\},\quad
    Y_t^j(A)=\mathcal W_{A^*}X_t^j,\qquad
    f_t(A)=\sum_{j=1}^P\ell Y_t^j(A).
\]
These functions are increasing, with values
in $[0,PN]$. Apply Lemma~\ref{lem:choose43}
with $M_0=PN$ and retain $R'\ge R_0$
indices for which \eqref{eq:sum43} holds.
Fix its $A,b_i$ and write $Y_t^j=Y_t^j(A)$.
Since $L_i>0$, $b_i$ is outside $A^*$.
In particular
\begin{equation}\label{eq:inc43}
 d(\mathcal W_{\{b_i\}}Y_t^j:Y_t^j)
     \le \ell Y_t^j(A\cup\{b_i\})-\ell Y_t^j(A)
     \le 4PN\,2^{-l_0}8^{-i}
\end{equation}
for every retained $t$ and every test,
using the product inclusion and nonnegativity
of all the other increments.

\proofstep{The scales}
Let $L$ be the union of the chosen supports
of the $X_t^j$ off $T$ and of the individual
factors in $A^*$ inside $T$. This is a
countable support for all $Y_t^j$. The
operators in each $\mathcal W_{\{b_i\}}$
are supported off $L$. Apply
Lemma~\ref{lem:interp43} with the boxes
of \eqref{eq:box42}. Their number for $b_i$
is at most $2^{a(s+1)(L_i+1)}\le2^{E2^i}$.
Let $U_0$ be a countable union of supports
of the resulting entries off $L$. The
deficit for the scale $u_i$ satisfies
\[
   d(S_{u_i}(Y_t^j):Y_t^j)
      \le \tfrac34 2^{-L_i}N+4PN\,2^{-l_0}8^{-i}
      \le N/8^i .
\]
Indeed the first inequality follows from the triangle inequality and
\eqref{eq:inc43}. For the second use
\[
 8^i\big(\tfrac34 2^{-L_i}+4P\,2^{-l_0}8^{-i}\big)
   =2^{-l_0}\big(\tfrac34 2^{-i}+4P\big)
   \le 2^{-l_0}(1+4P)\le1 .
\]
For $h=0$ use
$U_0=\varnothing$ and there are no estimates
on scales to check. Condition \eqref{eq:vg43}
holds for the appended tests by
Corollary~\ref{cor:sharp42} and the choice of $E$.

\proofstep{Applying the hypothesis}
Apply Hypothesis~\ref{hyp:smooth43} with
the prescribed set $S$ enlarged to contain
$L$. Extend each partition to all the indices
by zeros. For any one of the original tests
write
\[
       A^\pm=\sum_t Q_t^\pm X_t^j,\qquad
       B^\pm=\sum_t Q_t^\pm Y_t^j,\qquad
       \Delta_j=\max_t d(\mathcal W X_t^j:X_t^j).
\]
Only retained indices enter these sums.
Since $X_t^j\subseteq Y_t^j\subseteq
\mathcal W X_t^j$ there, $A^\pm\subseteq
B^\pm$. The summands are independent by
orthogonality. Using \eqref{eq:split39} and
$\sum_t\rho_D(Q_t^\pm)=1$ gives
\[
       \ell B^\pm-\ell A^\pm
         =\sum_t\rho_D(Q_t^\pm)(\ell Y_t^j-\ell X_t^j)
         \le\Delta_j
\]
where the sum ranges over the retained
indices. Now
\begin{align*}
 d(\phi A^+:A^-)&\le d(\phi B^+:B^-)+d(B^-:A^-),\\
 d(A^-:\phi A^+)&\le d(B^-:\phi B^+)+d(\phi B^+:\phi A^+).
\end{align*}
Since $A^\pm\subseteq B^\pm$ and $\phi$ is an
isomorphism,
\[
 d(B^-:A^-)=\ell B^--\ell A^-\le\Delta_j,\qquad
 d(\phi B^+:\phi A^+)=\ell B^+-\ell A^+\le\Delta_j .
\]
Hence \eqref{eq:match43} gives \eqref{eq:single43}.

\proofstep{Conclusion}
In Proposition~\ref{prop:cell41} the
change of length multiplies both directed
deficits by the same factor and leaves the
coefficient of the expansion term unchanged.
In Theorem~\ref{thm:scalar41} the auxiliary
axes and diagonal incur zero expansion.
Thus the proof there using \eqref{eq:single43}
gives $\Delta+\eta N\ell G$. The inclusion
of $\mathcal W$ in the full grid family
is enough since it only decreases expansion.
This proves the theorem.
\end{proof}

The last argument requires a uniform $R_0$
only for the parameter $E$ fixed before the
grid. A bound for fixed $N$, with $R_0$
depending on $N$, would not give the uniform choice required by
Hypothesis~\ref{hyp:grid40}.

\section{Point estimates and selection of right ideals}\label{sec:grp15}

\sectionopening{In this section, we prove the point estimates
\eqref{eq:kernel39} and \eqref{eq:points42} by specialization to a
larger ring (Subsection~\ref{sec:points44},
Theorem~\ref{thm:points44}). We then turn to the comparison problem of
Hypothesis~\ref{hyp:smooth43}. Subsection~\ref{sec:hall45} selects right
ideals of prescribed lengths which work in many quotients at once
(Theorem~\ref{thm:hall45}), and Subsection~\ref{sec:pack46} uses this
selection to turn two weight inequalities into a comparison by units
(Theorem~\ref{thm:pack46}). Section~\ref{sec:grp16} derives the two
weight inequalities from a single flag.}

\subsection{The point estimates by specialization}
\label{sec:points44}

\sectionopening{In this subsection, we prove the point estimates
\eqref{eq:kernel39} and \eqref{eq:points42} together
(Theorem~\ref{thm:points44}). We first pass to a larger ring
$D^{[\mathcal V]}$ which keeps the support hypotheses of
Subsection~\ref{sec:reg39} (Lemma~\ref{lem:extend44}); countable supports
must be respected, since the interpolation and copy arguments use them
even for elements of the larger ring. We then use a succession of
independent specializations of one row (Proposition~\ref{prop:spec44}
and \eqref{eq:p44}). The same construction identifies the rank of the
image of the kernel in \eqref{eq:kernel39} with a successive difference
of ranks.}

\subsubsection{An enlargement preserving the support assumptions}

For a ring $D$ with the permutation and
support hypotheses of \S\ref{sec:reg39}
and an ultrafilter $\mathcal V$ on an
arbitrary nonempty set $I$, use
$D^{[\mathcal V]}$ for the following
subring of its rank ultrapower. Take only
families $(x_i)_{i\in I}\in D^I$ for which some
countable $T$ supports $x_i$ for all $i\in I$, and
identify $(x_i)_{i\in I}$ with $(y_i)_{i\in I}$ when
$\lim_{i\to\mathcal V}\rho_D(x_i-y_i)=0$. A permutation
$g$ acts by $g[(x_i)_{i\in I}]=[(gx_i)_{i\in I}]$. The constant embedding
is unital, equivariant and rank preserving.
The restriction on families is automatic
for countable $I$.

\begin{lemma}\label{lem:extend44}
$D^{[\mathcal V]}$ satisfies the ring and
support hypotheses of \S\ref{sec:reg39}.
If $D$ is complete for its rank metric, so
is $D^{[\mathcal V]}$. If a finite matrix
over $D^{[\mathcal V]}$ is the class $[M_i]$ of
matrices $M_i$ over $D$, then
\[
 \rank[M_i]=\lim_{i\to\mathcal V}\rank M_i ,
\]
where the rank on the left is the length of
the image on columns.
\end{lemma}

\begin{proof}
\proofstep{Common supports}
We use the following elementary observation
for choices at each $i$. Suppose the data
have one countable support $T$ and that a
permutation fixing these data carries any
solution of the required equations to a
solution. At each index, move the auxiliary
positions outside $T$ into a fixed countably
infinite set disjoint from $T$. This is
possible by extension of a bijection on
countable subsets of the uncountable set
$\Omega$. Thus the solutions can be chosen
with one common countable support. If a
countable set $S$ is forbidden and solutions
supported off $S$ already exist at each
index, fix $S\cup T$ and use an auxiliary
countable set off that union. The moved solutions are still
supported off $S$.

\proofstep{The ring and support hypotheses}
This gives generalized inverses in the
restricted ring. The metric, product
inequality and orthogonal additivity of
rank descend as in \S\ref{sec:lifts}. In
the correction of approximate idempotents
there, the kernel projections are available
with common support by the observation just
proved. The constant matrix units have the
required ranks. For a finite list and a
permutation $g$ fixing $S$ pointwise, include
both the list and its $g$-image in the data.
At each coordinate use the implementing unit
of \S\ref{sec:reg39} supported off $S$,
and move the unit and its inverse as above
while fixing both lists and $S$. It is the
equations of conjugation on the list that
must be preserved. No commutation of the
moving permutation with $g$ is needed.
This proves the implementation assertion.

\proofstep{Disjoint supports}
Suppose two classes admit disjoint countable
supports $A,B$. A common support of their
respective coordinate representatives may
be much larger. For the first family use
one permutation fixing $A$ and moving its
extra positions outside $A\cup B$ into an
auxiliary set. For the second use one fixing $B$
and moving its extra positions outside
$A\cup B$ into a disjoint auxiliary set. Here
all positions of the first family outside
$A$ are moved, including any in $B$, and
likewise for the second. Neither class is
changed. Now the representatives have
disjoint supports at every index, giving
commutation and rank multiplication in
the limit.

\proofstep{Completeness}
For a Cauchy sequence in the enlarged
ring, take a subsequence with consecutive
distances less than $2^{-j}$ at step $j$.
Beginning with a representative of the first
term, take one of each next term and replace
it by the preceding representative wherever
their distance exceeds $2^{-j}$. This
changes no class. The resulting representatives
converge at every index if $D$ is complete,
with tail errors bounded by the corresponding
geometric sums. Their limits are supported
on the countable union of the supports,
since permutations act by isometries. They
give the required limit in the enlarged
ring.

\proofstep{Matrix ranks}
For the matrix assertion take a matrix $M_i$
with $a$ rows. By the coordinate splitting
in Lemma~\ref{lem:split39}, its image is
isomorphic to that of a diagonal matrix
$P_i$ of $a$ idempotents, allowing zeros.
The two matrices factor through one another,
in the sense that
\[
                  M_i=A_iP_i B_i,\qquad
                  P_i=C_i M_i D_i .
\]
Indeed choose sections onto the two images
and extend the isomorphisms on their images
to the free modules by retractions.
Take all these matrices with a common
countable support using the initial observation.
The limiting matrices satisfy the same
factorizations and so have equal image
lengths. Writing $P_i=\operatorname{diag}(p_{i1},\ldots,p_{ia})$, we obtain
\[
 \rank [M_i]=\rank [P_i]=\sum_{j=1}^a\lim_{i\to\mathcal V}\rho_D(p_{ij})
 =\lim_{i\to\mathcal V}\rank M_i .
\]
\end{proof}

For the same matrix conclusion without
permutation hypotheses in the ordinary
rank ultrapower, use the proof with
unrestricted representatives. In particular
it applies to the rings of \S\ref{sec:lifts}.
Also a unital homomorphism of regular rings
which preserves ranks of elements preserves
finite matrix ranks, by the same pair of
factorizations.

\subsubsection{Specializations and ordered limits}

Keep $K\subseteq F$ and the action of
permutations from \S\S\ref{sec:lifts}
and \ref{sec:prod36}. In this subsection
assume the following specialization property.
For some nonempty set $I$ and ultrafilter
$\mathcal V$ on it, there exist functions
$s_i:F\to K$ such that
\begin{equation}\label{eq:spec44}
       f\longmapsto [s_i(f)]_{i\to\mathcal V}
               \quad\text{in }K^{\mathcal V}
\end{equation}
is a rank-preserving, permutation-equivariant
unital ring map fixing $K$ under the diagonal
embedding. For each $f\in F$ some countable
set is to support $s_i(f)$ for all $i\in I$.
The individual functions $s_i$
need not be homomorphisms.

\begin{proposition}\label{prop:spec44}
The rings $K=R_\Q^{\mathcal U}$ and
$F=R_{\Q(T)}^{\mathcal U}$ of the matrix
example in \S\ref{sec:lifts} satisfy
\eqref{eq:spec44}.
\end{proposition}

\begin{proof}
Take $I=\mathbb Z_{>0}^{\mathbb N}$ with the pointwise order. Choose
an ultrafilter containing every upper cone
$\{\alpha\in I:\alpha_b\ge n_b\text{ for all }b\}$, $n\in I$.
These cones have nonempty finite intersections
by pointwise maxima. To see the extension
using choice, well order the subsets of $I$
and adjoin each in turn if this preserves
the finite intersection property, otherwise
its complement. In the latter case a finite
intersection already lies in the complement.
At limit stages take the union of the
families. The resulting choices generate an
ultrafilter.

Represent $f$ by matrices $f_b$ over
$\Q(T)$, each at a finite stage, and for
$\alpha\in I$ evaluate $f_b$ at
$T=\alpha_b$. Use the zero matrix at a pole.
The class in $K$ of these matrices is
$s_\alpha(f)$. It is supported on the union
of the finite stages chosen for $f$, a
countable set independent of $\alpha$.
For any fixed finite list of matrix expressions
in the representatives, at each $b$ first
pass to a common stage. All expressions are
defined and have their original ranks for
every sufficiently large integer value of
$T$. Indeed one can avoid the finitely many
poles and the roots of one nonzero maximal
minor per positive-rank expression. The
identically vanishing minors continue to
vanish.
The lower thresholds for the successive
$b$ specify an upper cone in $I$. Thus on
a member of $\mathcal V$ the evaluations
preserve these ranks at all $b$ and hence
preserve their $\mathcal U$-limits. Applying
this to differences proves independence
of representatives in $K^{\mathcal V}$.
It also proves the ring identities by
comparison with representatives formed
by the operations themselves. Constants
in $K$ can be represented by rational
matrices, and every permutation of positions acts
by permuting tensor factors, which
commutes with evaluation wherever defined.
This gives all the assertions.
\end{proof}

This example verifies specialization, with
no conclusion about the existence of the
required geometric filtrations in these
particular rings.

For general data satisfying \eqref{eq:spec44}
let $D$ be as in Lemma~\ref{lem:extend44}.
Suppose $r:F\to D$ is the map of
\S\ref{sec:reg39}, prior to choosing points.
We impose an additional condition on
constants:
\begin{equation}\label{eq:const44}
 \text{if $k\in K$ is supported on $T$, then $r(k)$
 is supported on $e_0(T)$.}
\end{equation}
Here $T$ is countable. For other elements
of $F$ we allow the additional support $S_*$
as in \S\ref{sec:reg39}.

The map $r$ preserves
ranks: $\rho_D(r(f))=\rho(f)$ for all $f\in F$.
Indeed $\rho_D(r(f))\le\rho(f)$ by
the action bound in \S\ref{sec:cuts34}.
For $e^2=e$ this gives
\[
 \rho(e)\ge\rho_D(r(e))=1-\rho_D(r(1-e))\ge1-\rho(1-e)=\rho(e).
\]
Every principal right ideal has an idempotent
generator, and the equality of the two
principal ideals persists after mapping the
generators and taking right spans. This
proves the claim.

Use the index set $\coprod_{m\ge1} I^m$
and ultrafilter $\mathcal W$ specified by
the following rule on bounded real functions.
\[
        \lim_{\mathcal W} b
             =\lim_{m\to\mathcal U}
                 \lim_{i_1\to\mathcal V}\cdots
                 \lim_{i_m\to\mathcal V} b(i_1,\ldots,i_m).
\]
On characteristic functions this gives
zero or one and respects finite products
and complements, so the rule defines an
ultrafilter. For a bounded real function
the formula follows first on functions with
finite range, then by uniform approximation.
Consequently, for all integers $1\le k_1<\cdots<k_n$
and every bounded real function $b_0$ on $I^n$,
\[
 \lim_{\mathcal W}b_0(i_{k_1},\ldots,i_{k_n})
  =\lim_{j_1\to\mathcal V}\cdots\lim_{j_n\to\mathcal V}b_0(j_1,\ldots,j_n),
\]
where the function on the left is given
arbitrary bounded values on $I^m$ for $m<k_n$.
The unused variables drop out
and the finitely many lengths $m<k_n$ can be
ignored. We call this the ordered limit rule.

Use $D'=D^{[\mathcal W]}$ and regard $r$
also as a map into $D'$ by the diagonal
embedding. For $j\ge1$ put
\begin{equation}\label{eq:p44}
   p_j(f)=[r(s_{i_j}(f))]_{\mathcal W},
\end{equation}
using zero for lengths less than $j$.
The common support condition and
\eqref{eq:const44} give an element of the
restricted ring. By \eqref{eq:spec44}
and the one-coordinate limit rule these
are rank-preserving homomorphisms agreeing
with $r$ on $K$. Also $\widehat g p_j(f)=
p_j(g f)$ for every permutation $g$ of
$\Omega$. This follows by applying the
equivariance of $r$ before taking the limits
and that of \eqref{eq:spec44} afterwards.

If $f$ is supported on $T$, take $A$ a
common countable support for $s_i(f)$.
Then $p_j(f)$ is supported on $e_0(A)$.
Choose $g$ fixing $T$ and moving
$A\setminus T$ off $A$. Equivariance gives
the further support $e_0(gA)$. Intersection
of the two supports shows that $e_0(T)$
supports $p_j(f)$, as required.

\subsubsection{One rank sequence for both point estimates}

For a finite $U\subset F$ enumerate its
elements in a row $u=(u_1,\ldots,u_c)$,
and put $a_0=0$ and
\[
       a_b=\rank_{D'}
        \begin{pmatrix}
            p_1(u)\\ \vdots\\ p_b(u)
        \end{pmatrix}
           \qquad(b\ge1).
\]
All maps act on rows entrywise, for example
$p_j(u)=(p_j(u_1),\ldots,p_j(u_c))$.
Write $E_L(U)=E_L(U:\varnothing)$ as in
\eqref{eq:excess15}.

\begin{theorem}\label{thm:points44}
Assume \eqref{eq:spec44} and
\eqref{eq:const44} in the setting just
described. Then the points \eqref{eq:p44}
satisfy \eqref{eq:points42} and
\eqref{eq:kernel39} over $D'$. More precisely,
for $b=|B|\ge1$, $L>0$, and $k\ge0$,
\begin{align}
     r_B(U)&=a_b\le b E_b(U),\nonumber\\
     \ell B_b^0(U)&=a_{b+1}-a_b\le a_b/b,\nonumber\\
     E_L(U)&\le a_k/L+a_{k+1}-a_k. \label{eq:rec44}
\end{align}
Here all lengths on the left refer to
$D'$, while the excess is calculated using
the original $K\subseteq F$.
\end{theorem}

\begin{proof}
\proofstep{The ranks $a_b$}
The assertion for $U=\varnothing$ is
immediate. By Lemma~\ref{lem:extend44}
and the ordered limit rule,
\[
     a_b=\lim_{i_1\to\mathcal V}\cdots\lim_{i_b\to\mathcal V}
                 \rank_K M_b,\qquad
         M_b=\begin{pmatrix}
            s_{i_1}(u)\\ \vdots\\s_{i_b}(u)
         \end{pmatrix}.
\]
The same calculation in increasing order
for $B$ gives $r_B(U)=a_b$, since this is
the rank of the selected rows. By monotonicity and the submodularity argument of
Lemma~\ref{lem:gap42} on arbitrarily long finite lists of rows,
\[
 0\le a_{b+1}-a_b\le a_b-a_{b-1}\qquad(b\ge1).
\]

\proofstep{The kernel estimate}
For each fixed $M_k$, with $M_0$ empty,
we have
\begin{equation}\label{eq:fresh44}
  \rank_F\binom{M_k}{u}
     = \lim_{i\to\mathcal V}\rank_K\binom{M_k}{s_i(u)} .
\end{equation}
Indeed \eqref{eq:spec44} preserves matrix
ranks and fixes every entry of $M_k$.
Equivalently we may calculate the left
side in $D$ after applying $r$. Taking the
ordered limit on $i_1,\ldots,i_k$ therefore
gives
\[
 a_{k+1}=\rank_{D'}
   \begin{pmatrix}
     p_1(u)\\ \vdots\\ p_k(u)\\ r(u)
   \end{pmatrix}.
\]
No interchange of limits
is being used. The image of the stacked
matrix projects onto the image of its first
$k$ rows, with kernel identified with
$B_k^0(U)$ when $k>0$. Subtracting ranks
and using monotonicity of increments gives
\[
       \ell B_k^0(U)=a_{k+1}-a_k\le a_k/k .
\]

\proofstep{The upper bound for $a_b$}
To bound $a_b$ above, take $y\in F$ and
quotient $(D')^b$ by
$Z=\bigoplus_{j=1}^b p_j(y)D'$, where
$\ell Z=b\rho(y)$. The map
\[
               f\longmapsto (p_j(f))_{1\le j\le b}\bmod Z
\]
kills $yF$ and is right $K$-linear via
$r|_K$. The length over $D'$ of the span
of the images of $U$ is at most
$d_K(\langle U\rangle:yF)$. To see this,
use the cyclic increments \eqref{eq:cyclicinc}
in the order of $u$. Any $a\in K$ for which
$u_i(1-a)$ belongs to the previous span
plus $yF$ gives $r(a)$ admissible in the
corresponding infimum in the quotient,
at exactly the same rank. Adding the
increments proves the comparison. Hence
\[
               a_b\le b\rho(y)+d_K(\langle U\rangle:yF).
\]
Taking the infimum over $y$ proves the
upper bound in \eqref{eq:rec44}.

\proofstep{The recursion}
For the last inequality fix $M_k$ as in
\eqref{eq:fresh44}. The image by $u$ of
the kernel of $M_k:F^c\to F^k$ is a
principal right ideal $yF$, since the
kernel is a finitely generated summand.
Projection of the stacked image gives
\[
          \rho(y)=\rank_F\binom{M_k}{u}-\rank_K M_k .
\]
On $K^c$ the map $x\mapsto ux\bmod yF$
kills the kernel of $M_k:K^c\to K^k$,
so $d_K(\langle U\rangle:yF)\le\rank_K M_k$.
Using this $y$ in \eqref{eq:excess15}, we get
\[
       E_L(U)\le L^{-1}\rank_K M_k
                     +\rank_F\binom{M_k}{u}-\rank_K M_k .
\]
Take the ordered limits in the $k$ variables
and use \eqref{eq:fresh44}. This proves the
recursion. Summing it over $0\le k<b$ gives
\[
        b E_L(U)\le L^{-1}\sum_{k<b}a_k+a_b
                     \le b a_b/L +a_b ,
\]
which is \eqref{eq:points42}. The other two
estimates in \eqref{eq:rec44} imply
\eqref{eq:kernel39}.
\end{proof}

\begin{corollary}\label{cor:rec44}
For $L\ge1$ and $b\ge1$,
\[
     \frac{a_b}b\ge
       \frac{L}{b}\left(1-\left(1-\frac1L\right)^b\right)E_L(U)
          \ \ge\ \left(1-\frac{b-1}{2L}\right)E_L(U).
\]
In particular for the points constructed
here one may replace $4(p-2)$ in
Corollary~\ref{cor:sharp42} by $3p-8$.
\end{corollary}

\begin{proof}
In \eqref{eq:rec44} we have
$a_{k+1}\ge(1-1/L)a_k+E_L(U)$.
Iterating from $a_0=0$ and using $(1-1/L)^i\ge1-i/L$ gives
\[
 a_b\ge E_L(U)\sum_{i=0}^{b-1}(1-1/L)^i
 \ge E_L(U)\left(b-\frac{b(b-1)}{2L}\right).
\]

For the variation estimate take
$k=\lceil 8n'/(3p)\rceil$ on a line of
size $n'$. We show $r_Y(k)\ge k/2$ for
each line module $Y$ occurring in
\eqref{eq:axes42}. On axis zero $k=1$
is immediate. For $k>1$, at level zero
we have $L\ge4n'/p>1$,
$k-1<8n'/(3p)\le 2L/3$ and
$E_L(U_{0,0})\ge3/4$, with $U_{0,0}$ as
in Proposition~\ref{prop:grid42}. The
geometric sum bound for this one factor
proves the claim. On a polynomial axis
\[
      k\le\lceil(d+1)/3\rceil
              \le2\lceil(d+1)/4\rceil\le 2(D_A+1),
\]
so interpolation proves it as well.
Apply Lemmas~\ref{lem:gap42} and
\ref{lem:axes42} with $3p/8$ in place of
$p$, using $p\ge32$.
\end{proof}

The diagonal embedding of $D$ in $D'$
preserves all finite projected lengths by
\S\ref{sec:reg39}. In particular elements
satisfying \eqref{eq:diff39} still satisfy it
after extension, as matrix ranks and the action
of the same permutations are preserved.
The point construction does not itself
give such elements. Nor do we deduce
Hypothesis~\ref{hyp:smooth43} for the
enlarged ring from its assertion for the
smaller ring. The tests over the enlarged
ring are allowed to use its new elements.
The conditions \eqref{eq:spec44} and
\eqref{eq:const44} must still be checked
in any model where this construction is used.

\begin{lemma}\label{lem:seq44}
If $D$ is complete, the preservation of
lengths, intersections and sums in
Corollary~\ref{cor:push39} holds for arbitrary
right submodules of $D^{\mathbb N}$, without
the finite detection assumption. Here the
map of rings can be any rank-preserving
unital homomorphism into another regular ring
with rank, and the enlarged submodule is the
right span of the entrywise images.
\end{lemma}

\begin{proof}
Write $D_1$ for the target ring. Given $c$
columns in $D^{\mathbb N}$, let $K_j$ be the
kernel on $D^c$ of the first $j$ rows.
These are nested admissible modules. Choose
idempotent matrices $P_j$ onto $K_j$ with
$P_{j+1}P_j=P_jP_{j+1}=P_{j+1}$. Indeed
one may take $P_{j+1}=Q_{j+1}P_j$ for any
projection $Q_{j+1}$ onto $K_{j+1}$.
For $l\ge j$ the same identities hold
between $P_l$ and $P_j$, so
\[
            \rank(P_j-P_l)=\ell K_j-\ell K_l.
\]
The decreasing lengths are bounded below.
Every entry of a matrix has rank at most
that of the matrix. Thus the $P_j$ converge
entrywise to a matrix $P$ over $D$. This
matrix is idempotent by continuity, has
image in every $K_j$ and fixes every element
of the intersection by passage to the limit
in $P_jx=x$.

After applying the homomorphism all finite
kernels are still the images of the
corresponding $P_j$ by \S\ref{sec:reg39}.
The same convergence holds in $D_1$, since
the image of $P$ is already a limit. The
same argument with each vector of $D_1^c$
now proves that every relation on the new
columns is generated over $D_1$ by the old
relations. Thus the spans of a finite list
have equal lengths over the two rings, by
subtracting the rank of $P$ from $c$.
Taking suprema over such lists proves length
preservation, since each finite list in an
extended span uses only finitely many old
generators. Sums are preserved by definition.
For intersections, a common element of the
two extended spans can be expressed in two
ways using finite lists. Subtract these
expressions and apply the relation assertion
to the concatenation of the lists. Each old
relation gives a common element of the two
old spans, proving that these elements
generate the intersection after extension.
\end{proof}

\subsection{Simultaneous selection of right ideals}
\label{sec:hall45}

\sectionopening{In this subsection, we turn to the comparison problem of
Hypothesis~\ref{hyp:smooth43}. One of its algebraic ingredients asks for
right ideals of specified lengths which work well in many quotients at
once. We give a direct proof (Theorem~\ref{thm:hall45}), using only the
complete regular ring $D$ and its support assumptions from
Subsections~\ref{sec:reg39} and~\ref{sec:cell41}, together with the
matrix identity \eqref{eq:matrix45}. The result is applied in
Subsection~\ref{sec:pack46}.}

An approximation is made in the inequalities,
while the lengths of the chosen ideals are
exact. As before $H=D_D$ and the right ideals
in the proof are finitely generated.

\subsubsection{A matrix identity}

Take a system $(f_{\alpha\beta})$ of matrix
units of size $m$, with diagonal sum one
and diagonal ranks $1/m$. Suppose matrices
$A_{\alpha\beta}:H^a\to H^b$ and modules
$X\subseteq H^a$, $Y\subseteq H^b$ have
a common countable support disjoint from
one for the matrix units. Then
\begin{equation}\label{eq:matrix45}
 d\left(\Big(\sum_{\alpha,\beta} f_{\alpha\beta}
                 A_{\alpha\beta}\Big) X:Y\right)
    =\frac1m d\left((A_{\alpha\beta})X^m:Y^m\right).
\end{equation}
Multiplication by $f_{\alpha\beta}$ acts
on every coordinate of $H^b$, and on the right
$(A_{\alpha\beta})$ denotes the block matrix.

Indeed $H\to(f_{11}H)^m$, $x\mapsto
(f_{1\alpha}x)_\alpha$, is an isomorphism
with inverse $(x_\alpha)\mapsto\sum_\alpha
f_{\alpha1}x_\alpha$. Applied coordinatewise
it sends $X$ onto $f_{11}X^m$, and similarly
for $Y$, since all the matrix units preserve
both modules. It intertwines the two maps
by the matrix unit identities and commutation
with their coefficients. For the image
$Z=(A_{\alpha\beta})X^m$, we thus compute
the left side as
$\ell f_{11}(Z+Y^m)-\ell f_{11}Y^m$.
Both lengths scale by $1/m$ by
\eqref{eq:split39}, giving the assertion.

\subsubsection{The selection inequality}

\begin{theorem}\label{thm:hall45}
Let $S_0,S$ be disjoint countable sets of
positions. For a finite set $I$ let
$P_i\in D$, $i\in I$, be idempotents
supported on $S$, repetitions allowed.
Choose $0\le r_i\le\rho_D(P_i)$. A finite
set of tests $t$ consists of subsets
$I_t\subseteq I$ and right ideals $Y_t$
of $D$, with no restriction on the supports
of $Y_t$. For every $\zeta>0$ there exist
right ideals
\[
             B_i\subseteq P_i H,\qquad
             \ell B_i=r_i,\qquad
             B_i\text{ supported off }S_0
\]
such that for every $t$ there are right
ideals $X_i$, $i\in I_t$, supported off $S$
with
\begin{equation}\label{eq:hall45}
     \sum_{i\in I_t}r_i(1-\ell X_i)
         +d\left(\sum_{i\in I_t}P_iX_i:Y_t\right)
         \le d\left(\sum_{i\in I_t}B_i:Y_t\right)+\zeta .
\end{equation}
\end{theorem}

\begin{proof}
Empty $I_t$ give no condition. Choose
positive integers $n,h$ and $\delta>0$ so
that
\[
      |I|/n+1/h+L\delta<\zeta,\qquad
      L=\sum_{j=0}^h (|I|n^2)^j .
\]
One may first take $n,h$ large and only
then choose $\delta$. Take matrix units
$E_{ab}$ of size $n$ supported on a countable
set $T$ off $S\cup S_0$ and put
\[
 e_i=\sum_{a=1}^{\lfloor n r_i\rfloor}E_{aa},\qquad
 r_i'=\rho_D(e_i)=\frac{\lfloor n r_i\rfloor}{n}.
\]

\proofstep{A nearly maximal choice}
For elements $b_i$ supported off $S_0$ consider
\[
 F_t:\bigoplus_{i\in I_t}e_i H\longrightarrow H/Y_t,
          \qquad x\longmapsto\sum_{i\in I_t}P_i b_i x_i\bmod Y_t .
\]
Choose one list $(b_i)$ within $\delta$
of the supremum of $\sum_t\ell\operatorname{im} F_t$.
This supremum is at most the number of
tests, since $\ell\operatorname{im}F_t\le1$. For now set
$B_i'=P_i b_i e_i H$. These ideals are
supported off $S_0$ and have lengths at most
$r_i'\le r_i$.

\proofstep{The inverse images}
Fix a nonempty test $I_t$. Write $F=F_t$
in this proof and $W=\operatorname{im}F$.
Put $Z_0=0$ in $H/Y_t$. At step $j=1,\ldots,h$
let
\[
        U_j=F^{-1}(Z_{j-1}),\qquad
        A_{ij}=\operatorname{pr}_i U_j\subseteq e_i H .
\]
All modules here are admissible, identifying
quotients with complementary summands. Choose
a unit $v_j$ supported off $S_0\cup T$
such that all $v_j A_{ij}$ are supported
off $S$. Indeed take a permutation fixing
$S_0\cup T$ and moving all remaining
positions of the generators of these
ideals off $S$. Implement this permutation
on the generators by conjugation as in
\S\ref{sec:reg39}. The right ideals generated
by the conjugates are the left translates
$v_j A_{ij}$, since right multiplication of
a generator by a unit preserves its right
ideal.

Put
\[
        X_{ij}=\sum_{a,b=1}^n E_{ab}v_j A_{ij},\qquad
        Z_j=\left(\sum_{i\in I_t}P_i X_{ij}+Y_t\right)/Y_t.
\]
Then $X_{ij}$ is supported off $S$, and
\[
 v_jA_{ij}\subseteq X_{ij},\qquad
 E_{ab}X_{ij}\subseteq X_{ij},\qquad
 E_{aa}X_{ij}\cong E_{bb}X_{ij}
 \qquad(1\le a,b\le n),
\]
the isomorphisms given by the matrix units. As
$v_j$ commutes with $e_i$, we obtain
$v_j A_{ij}\subseteq e_i X_{ij}$ and
\begin{equation}\label{eq:proj45}
       \ell U_j\le\sum_{i\in I_t}\ell A_{ij}
                \le\sum_{i\in I_t}r_i'\ell X_{ij}.
\end{equation}

\proofstep{Bounding the new image}
We claim
\begin{equation}\label{eq:tree45}
                        d(Z_j:W)\le L\delta
                               \qquad(0\le j\le h).
\end{equation}
It suffices to prove this at $j>0$.
Use a rooted tree of height $j$ with one
successor at each vertex other than a leaf for every triple
$(i,a,b)$, $i\in I_t$, $1\le a,b\le n$.
Write $m\le L$ for the number of vertices
and order them with parents first. At each vertex $\alpha$ take $x^\alpha\in\bigoplus_{i\in I_t}e_i H$.
For remaining height $l>0$ put
\[
         y^\alpha=F x^\alpha-
              \sum_{i,a,b}P_iE_{ab}v_l
                       x_i^{\alpha(i,a,b)}\bmod Y_t ,
\]
where $\alpha(i,a,b)$ denotes the indicated
successor, and the subtraction takes place in
$H/Y_t$. At each leaf put $y^\alpha=F x^\alpha$.

On a subtree of remaining height $l<j$ with root $\alpha$,
impose $y^\beta=0$ at every vertex $\beta$ of the subtree.
Then $x^\alpha$ ranges over $U_{l+1}$. For $l=0$ this is
$\ker F=U_1$. For $l>0$ the vectors at the successors of $\alpha$
vary independently in $U_l$ by induction. The sum subtracted
at the root thus has image exactly $Z_l$,
because there is a separate successor for
every triple. Thus $x^\alpha$ ranges over $F^{-1}Z_l=U_{l+1}$.

Consequently, if $o$ denotes the root of the full tree, then
\[
 \{y^o:y^\beta=0\text{ for all }\beta\ne o\}=W+Z_j .
\]
The projection of the image onto the remaining coordinates
has length at least $(m-1)\ell W$,
by triangularity. Indeed after discarding
the root the last row has image $W$, and
setting the last variable to zero leaves the same
triangular form on the earlier rows. Induct
using additivity of length. Hence the full
image has length at least
\[
                   m\ell W+d(Z_j:W).
\]

\proofstep{Increasing the sum of the image lengths}
For each $i\in I$ take $m$-by-$m$ coefficient
matrices $B^{(i)}$ with $b_i$ on the diagonal.
In row $\alpha$ at remaining height $l>0$
and column $\alpha(i,a,b)$ place $-E_{ab}v_l$
when the indicated successor exists. Put zeros
in the remaining positions. For every test
$t'$ use the block map with components
\[
        \sum_{\beta}\sum_{i\in I_{t'}}
             P_i B^{(i)}_{\alpha\beta}x_i^\beta\bmod Y_{t'} .
\]
For the chosen $t$ this is the tree map.
For all other tests triangularity gives
image length at least
$m\ell\operatorname{im}F_{t'}$ even with
the same coefficient matrices.

Take fresh matrix units $f_{\alpha\beta}$
of size $m$ supported off $S_0$ and off
all positions used for the block maps,
their domains, every $P_i$ and
every $Y_{t'}$. Put
\[
             b_i^*=\sum_{\alpha,\beta}
                    f_{\alpha\beta} B^{(i)}_{\alpha\beta}.
\]
These elements are supported off $S_0$.
Since $P_i$ commutes with the fresh matrix
units, \eqref{eq:matrix45} applies to every
test, with $X=\bigoplus_{i\in I_{t'}}e_i H$
and $Y=Y_{t'}$. It shows that the image
lengths with coefficients $b_i^*$ are
the block image lengths divided by $m$.
Writing $F_{t'}^*$ for the maps with coefficients $b_i^*$,
we obtain by near maximality
\[
 \frac{d(Z_j:W)}m\le\sum_{t'}\big(\ell\operatorname{im} F_{t'}^*
                  -\ell\operatorname{im} F_{t'}\big)\le\delta .
\]
Since $m\le L$, this proves \eqref{eq:tree45}.

\proofstep{Recovering the lengths}
Since $\ell Z_h\le1$ and $Z_0=0$, there
is $1\le j\le h$ with
$\ell Z_j-\ell Z_{j-1}\le1/h$. This uses
only telescoping and does not require nesting.
For this $j$ we have
\[
 \ell U_j=\sum_{i\in I_t}r_i'-\ell W+
                    \ell Z_{j-1}-d(Z_{j-1}:W)
\]
by taking the inverse image of $Z_{j-1}$.
Combining with \eqref{eq:proj45} and
\eqref{eq:tree45} gives
\[
       \sum_{i\in I_t}r_i'(1-\ell X_{ij})+\ell Z_j
                        \le\ell W+1/h+L\delta .
\]
Replacing $r_i'$ by $r_i$ increases the left
side by at most $|I|/n$. With $X_i=X_{ij}$
we have obtained \eqref{eq:hall45} for
$B_i'$ in place of $B_i$, since
$\ell W=d(\sum_{i\in I_t}B_i':Y_t)$.
The $X_i$ may depend on the test, while
the $B_i'$ are common to all of them.

Finally enlarge $B_i'$ inside $P_iH$ to
length $r_i$ by splitting off the required
length in a complement. This is possible
by the subdivisions in Lemma~\ref{lem:equal41},
and the choices can be made off $S_0$ by
fixing the supports of $P_i$ and $B_i'$
off $S_0$. The enlargements can only increase
the right side of \eqref{eq:hall45}.
\end{proof}

The dependence on the number of tests in
this proof is confined to finite choices
of supports and a bounded supremum. The
number of vertices needed to detect a rank
increase in one test depends only on
$|I|,n,h$. In particular the ideals can be
selected before the particular quotient in
which they will be used is singled out,
provided it belongs to the given finite list.

\subsection{From two weight inequalities to a comparison by units}
\label{sec:pack46}

\sectionopening{In this subsection, we show how Theorem~\ref{thm:hall45}
converts inequalities \eqref{eq:upper46} and \eqref{eq:lower46} for two
vectors of weights into one comparison \eqref{eq:matched46} by units
(Theorem~\ref{thm:pack46}). The upper inequality only involves separate
choices of one right ideal per coordinate and index. The lower one is
needed only for the specified tests; in particular we need no lower
estimate at the full module. Subsection~\ref{sec:flag47} derives both
inequalities from one flag.}

Let $C$ be nonempty finite, $N=|C|$.
Consider a finite set of indices $a\in A$
and finitely many tests $P_a^j\subseteq H^C$,
all admissible and supported on a countable
set $S_0$. For a partition of the identity
$Q=(Q_a)$ into orthogonal idempotents write
\[
     M_Q(X)=\sum_{a\in A}Q_a X_a,\qquad
     q_a=\rho_D(Q_a),\qquad
     [Y]=\bigoplus_{v\in C}Y_v\subseteq H^C
\]
for $X_a\subseteq H^C$ and right ideals
$Y_v\subseteq H$. The action of each $Q_a$
on tuples is coordinatewise. For $X_a$
supported off a common support of $Q$,
\[
 M_Q(X)=\bigoplus_{a\in A}Q_aX_a,\qquad
 \ell(Q_aX_a)=q_a\ell X_a .
\]

\begin{theorem}\label{thm:pack46}
Suppose $Q$ is supported on a countable
$S$ disjoint from $S_0$. Suppose given
right ideals $Y_v$, numbers $w_a^\pm$
and $\varepsilon\ge0$, $\gamma>0$ with
\begin{equation}\label{eq:weights46}
   0\le w_a^\pm\le q_a,\qquad
   \sum_a w_a^+=\sum_a w_a^-,\qquad
   \varepsilon<\gamma\sum_a|w_a^+-w_a^-|.
\end{equation}
Require for $s=+,-$ the inequalities
\begin{align}
       \ell([Y]\cap M_Q(X))
           &\le\sum_a w_a^s\ell X_a+\varepsilon N,
                         \label{eq:upper46}\\
       \sum_a w_a^s\ell P_a^j
           &\le\ell([Y]\cap M_Q(P^j))+\varepsilon N
                                      \qquad(\text{all }j).
                         \label{eq:lower46}
\end{align}
In \eqref{eq:upper46} it suffices to take
$X_a=\bigoplus_{v\in C} X_{va}$ with finitely
generated right ideals $X_{va}$ supported
off $S$.

Then there are partitions $Q^\pm$ supported
off $S_0$ with at least one of $Q_a^+$,
$Q_a^-$ zero at each $a$, and a diagonal
map $\phi$ with unit entries such that
\begin{equation}\label{eq:matched46}
    \operatorname{dist}_0
       \big(\phi M_{Q^+}(P^j),M_{Q^-}(P^j)\big)
                         \le 6\gamma N \qquad(\text{all }j).
\end{equation}
\end{theorem}

\begin{proof}
\proofstep{Reduction to finitely generated $Y_v$}
We may take all $Y_v$ finitely generated.
Indeed if necessary choose $\delta>0$ so
that \eqref{eq:weights46} remains true with
$\varepsilon+\delta$ and for each $v$ take
a principal subideal of $Y_v$ of colength
at most $\delta$ by Lemma~\ref{lem:adddim}.
The upper estimate persists and the lower
one loses at most $N\delta$ by projection
to the quotient of the two direct sums.
Use the new ideals and error, retaining
the same names.

Put
\[
 m_a=\max(w_a^+,w_a^-),\qquad
 b_a=q_a-m_a,\qquad e_a^s=m_a-w_a^s .
\]
Since the two total weights agree,
\[
        \sum_a e_a^+=\sum_a e_a^-=\sigma
            =\tfrac12\sum_a|w_a^+-w_a^-|>0 .
\]
We put $A_0=2\gamma\sigma N$ and choose
$\zeta>0$ with $(\varepsilon+\zeta)N<A_0$.

\proofstep{Simultaneous selection}
Apply Theorem~\ref{thm:hall45} with three
indices $(a,0),(a,+),(a,-)$ for each $a$,
all using $Q_a$, and prescribed lengths
$b_a,e_a^+,e_a^-$. For test $(v,s)$ use
$Y_v$ and the indices $(a,0),(a,s)$ for
all $a$. Obtain right ideals $B_a,E_a^s$
of these lengths in $Q_aH$ supported off
$S_0$. Write
\[
                B=\bigoplus_a B_a,\qquad
                E_s=\bigoplus_a E_a^s .
\]
Directness here is only asserted across
distinct $a$, so that $\ell E_s=\sigma$.
For a fixed $s$, at each $(v,s)$ take
$X_{va}$ to be the sum of the two right
ideals $X_i$ in \eqref{eq:hall45} indexed
by $(a,0),(a,s)$. It is supported off $S$.
Replacing each by its sum can only decrease
the first term of that inequality. The
second term is unchanged. Thus
\begin{align*}
 d(B+E_s:Y_v)+\zeta
    &\ge\sum_a(q_a-w_a^s)(1-\ell X_{va})
                    +d\left(\sum_a Q_a X_{va}:Y_v\right).
\end{align*}
Using \eqref{eq:upper46} with these $X_{va}$
gives
\[
    \sum_v d\left(\sum_a Q_a X_{va}:Y_v\right)
         \ge \sum_{v,a}(q_a-w_a^s)\ell X_{va}-\varepsilon N .
\]
Indeed the direct sum of the coordinate
images has length $\sum_{v,a}q_a\ell X_{va}$,
and the deficit subtracts its intersection
with $[Y]$. Adding the inequalities therefore
gives
\[
       \sum_v d(B+E_s:Y_v)
           \ge N(\ell B+\sigma-\varepsilon-\zeta).
\]
Let $Z_v=B+Y_v$ and put
\[
       b=\sum_v\ell(B\cap Y_v),\qquad
       e_s=\sum_v\ell(E_s\cap Z_v).
\]
Adjoining first $B$ and then $E_s$ to $Y_v$ gives
\[
 \sum_v d(B+E_s:Y_v)=N(\ell B+\sigma)-b-e_s ,
\]
so
\begin{equation}\label{eq:meet46}
               b+e_s\le(\varepsilon+\zeta) N<A_0 .
\end{equation}
The term $e_s$ accounts also for any overlap
of $B$ and $E_s$.

\proofstep{One quotient for all the tests}
Use the coordinate quotient
$\pi:H^C\to\bigoplus_v H/Z_v$. For a test
$j$ write
\[
       L=M_Q(P^j),\qquad
       L_B=\sum_a\big(P_a^j\cap B_a^C\big),\qquad
       X_s=\sum_a\big(P_a^j\cap (E_a^s)^C\big).
\]
Each of $L_B,X_s$ lies in $L$, since $Q_a$
acts as the identity on $Q_a H$. Disjointness
of supports from $P_a^j$ gives
\[
   \ell L_B=\sum_a b_a\ell P_a^j,\qquad
   \ell X_s=\sum_a e_a^s\ell P_a^j .
\]
Indeed each intersection is the tensor
product described in \eqref{eq:tens41}
and distinct $a$ use independent summands.
The kernel of $\pi$ on $L$ contains both $L_B$ and
$L\cap[Y]$. Since $L_B\subseteq B^C$,
\[
 \ell(L_B\cap[Y])\le\ell(B^C\cap[Y])=b .
\]
Subtract their joint length
and use \eqref{eq:lower46}. This gives for
either $s$
\begin{equation}\label{eq:quot46}
 \begin{split}
       \ell\pi L
         &\le \sum_a(q_a-b_a-w_a^s)\ell P_a^j
                                +\varepsilon N+b\\
         &=\ell X_s+\varepsilon N+b .
 \end{split}
\end{equation}

\proofstep{Comparison before changing the length}
At each $v$ take the common image submodule
\[
 ((E_++Z_v)/Z_v)\cap((E_-+Z_v)/Z_v)\subseteq H/Z_v .
\]
These
images and their intersection are admissible
after identifying the quotient with a
summand of $H$. Lift the common submodule
by a section to each $E_s$. Identify the
two lifts by their common projection and
extend this identification to an isomorphism
$u_v:E_+\to E_-$, using complements of the
same length as in Lemma~\ref{lem:equal41}.
No test index $j$ enters this choice.

Put $u=\bigoplus_v u_v$. The relation
\[
     \mathcal R=\{(x,y)\in E_+^C\oplus E_-^C:
                                          \pi x=\pi y\}
\]
contains a submodule of colength $e_++e_-$
contained in the graph of $u$. Indeed
the chosen pairs of lifts give a section
onto the common image, with the two
projection kernels accounting for the
remaining length. More explicitly, the map
from $\mathcal R$ to the common image has
kernel
\[
    \bigoplus_v(E_+\cap Z_v)\ \oplus\
    \bigoplus_v(E_-\cap Z_v).
\]

Restrict to $X_+\oplus X_-$ for a test $j$.
Since $\pi(x-y)$ lies in $\pi L$, its
kernel on this sum has length at least
$\ell X_++\ell X_--\ell\pi L$. Intersecting
with the pairs of lifts loses at most
$e_++e_-$ in length. Projection to the
second factor is injective on the graph
and yields elements of $u X_+\cap X_-$.
Consequently
\begin{align*}
   \ell(uX_+\cap X_-)
     &\ge\ell X_++\ell X_--\ell\pi L-e_+-e_- ,\\
   \operatorname{dist}_0(uX_+,X_-)
     &\le\varepsilon N+b+e_++e_-\le 3A_0 .
\end{align*}
For the second line use \eqref{eq:quot46}
with the opposite sign for each directed
deficit, and then \eqref{eq:meet46}.

\proofstep{Returning to length one}
Choose an admissible module $T$ of length
$1/\sigma$ supported off $S_0$ and off the
supports of all the finite data just used,
including matrices for the $u_v$ and their
inverses. For $s=+,-$ take isomorphisms
\[
                      h_s:E_s\boxtimes T\longrightarrow H
\]
with matrices and inverses supported off
$S_0$. They exist by Lemma~\ref{lem:equal41}
and \eqref{eq:tens41}. The direct summands
$h_s(E_a^s\boxtimes T)$ of $H$ give a
partition of the identity by projections
$Q_a^s$ onto them along the other summands.
The projections are supported off $S_0$,
since each summand has generators supported
there and the projections are uniquely
determined by their action on these generators.
Since $\min(e_a^+,e_a^-)=0$ for each $a$,
one of $Q_a^+,Q_a^-$ is zero.

For each $s$ the coordinatewise application
of $h_s$ carries $X_s\boxtimes T$ onto
$M_{Q^s}(P^j)$. In fact the summand indexed
by $a$ is the product of $P_a^j$ with
$E_a^s\boxtimes T$. The isomorphism on the
latter factor commutes with a projection
onto $P_a^j$ taken off the supports of its
matrices. Equivalently one can apply the
coordinate description of \S\ref{sec:cell41}
to get $P_a^j\cap(Q_a^sH)^C=Q_a^sP_a^j$.
Thus we may use the diagonal units
\[
                   \phi_v=h_-(u_v\boxtimes 1_T)h_+^{-1}.
\]
By \eqref{eq:dtens41} the two deficits have
been multiplied by $1/\sigma$, so the final
bound is $3A_0/\sigma=6\gamma N$. This proves
\eqref{eq:matched46}.
\end{proof}

\section{Flags and metric estimates}\label{sec:grp16}

\sectionopening{In this section, we derive the two weight inequalities
of Theorem~\ref{thm:pack46} from inequalities for one flag
(Subsection~\ref{sec:flag47}, Theorem~\ref{thm:flag47}), and we develop
the metric theory of bounded flags used to construct such flags
(Subsection~\ref{sec:geo48}). Subsection~\ref{sec:slot49} bounds a sum
of intersection means over many coordinate lines, with square-root
dependence on the number of directions (Theorem~\ref{thm:line49}).
Subsection~\ref{sec:select50} combines these results into a sufficient
separation condition for the comparison (Theorem~\ref{thm:select50});
its lower bound \eqref{eq:subset50} is established in
Section~\ref{sec:grp17}.}

\subsection{Weight inequalities from one flag}
\label{sec:flag47}

\sectionopening{In this subsection, we derive the two weight
inequalities of Subsection~\ref{sec:pack46} from one flag and two
assignments of real numbers to its columns (Theorem~\ref{thm:flag47}),
and we reformulate Hypothesis~\ref{hyp:smooth43} accordingly
(Corollary~\ref{cor:target47}). The proof uses finite sampling. It
requires of the flag only monotonicity in the parameter and the bound
\eqref{eq:tails47} on its tails; in particular there is no need for
compatible splittings of the sampled submodules.}

\subsubsection{Mean on a submodule}

For $J$ finite let a flag $z$ in $H^J$
mean a decreasing family of admissible
submodules $z(t)$ for $t\in\R$, with
\begin{equation}\label{eq:tails47}
   \int_{-\infty}^0 (|J|-\ell z(t))\,dt+
                     \int_0^\infty\ell z(t)\,dt<\infty .
\end{equation}
Endpoints of intervals in simple flags can
be chosen either way when computing integrals.
Use the notation
\[
      m_z(X)=\int_{\R}
         \left(\ell(z(t)\cap X)-{\bf1}_{t<0}\ell X\right)\,dt,
        \qquad m_z=m_z(H^J).
\]
The integrals may be taken as improper
Riemann integrals since the lengths are
monotone. They converge absolutely by
\eqref{eq:tails47}, using the inequality
$\ell X-\ell(X\cap z(t))\le |J|-\ell z(t)$.
For $w\in\R^J$ let $z(t)$ be the coordinate
submodule on $\{k\in J:w_k\ge t\}$. Then
$m_z(X)=\langle w,X\rangle$, with
$\langle w,X\rangle$ as in \S\ref{sec:gap42},
by summing over the successive levels.

Keep $C,A,N,S_0$ and $P_a^j$ from
\S\ref{sec:pack46}. Take a nonempty finite
set $B$ and a map $\lambda:B\to A$.
For $X_a\subseteq H^C$ write
\[
       \mathcal X(X)=\bigoplus_{b\in B}X_{\lambda(b)}
                                        \subseteq H^{C\times B}.
\]
Thus the entries in one column form a
tuple indexed by $C$. Say a flag $z$ on
$H^{C\times B}$ splits by rows if for all $t\in\R$
\[
 z(t)=\bigoplus_{v\in C}z_v(t),\qquad
 z_v(t)\subseteq H^{\{v\}\times B},
\]
where the row $H^{\{v\}\times B}$ is identified
with $H^B$.

\begin{theorem}\label{thm:flag47}
Suppose a flag $z$ on $H^{C\times B}$
splits by rows and that there are two
lists of reals $w_b^s$, $s=+,-$, with
equal sums. Let $S$ be countable, disjoint
from $S_0$. Suppose for some $\varepsilon
\ge0$ and $\gamma>0$ we have
\begin{align}
       \varepsilon
           &<\gamma\sum_{a\in A}
              \left|\sum_{\lambda(b)=a}(w_b^+-w_b^-)\right|,
                                        \label{eq:diff47}\\
       m_z(\mathcal X(X))
           &\le\sum_{b\in B} w_b^s\ell X_{\lambda(b)}
                                +\varepsilon N,
                                        \label{eq:up47}\\
       \sum_{b\in B} w_b^s\ell P_{\lambda(b)}^j
           &\le m_z(\mathcal X(P^j))+\varepsilon N
                                  \qquad(\text{all }j).
                                        \label{eq:lo47}
\end{align}
As in Theorem~\ref{thm:pack46}, in
\eqref{eq:up47} we only require $X_a$ of
the form $\bigoplus_v X_{va}$ for arbitrary
admissible right ideals $X_{va}$ supported
off $S$. Then the joint comparison
\eqref{eq:matched46} holds with partitions
supported off $S_0$.
\end{theorem}

\begin{proof}
\proofstep{Sampling}
Write $d=|B|$. Take $\delta>0$ small enough
that \eqref{eq:diff47} holds with
$\varepsilon+\delta$ on the left. Choose
$R>0$ at least as large as every $|w_b^s|$
and large enough that the tails of
\eqref{eq:tails47} outside $[-R,R]$ total
at most $\delta N/2$. Then for some positive
integer $m$ and $t_i=-R+2Ri/m$, $1\le i\le m$,
\begin{equation}\label{eq:sum47}
      \left|m_z(V)+R\ell V-\frac{2R}m
                        \sum_i\ell(z(t_i)\cap V)\right|
                              \le\delta N
                  \qquad(V\subseteq H^{C\times B}).
\end{equation}
Indeed the difference of the two endpoint
sums for the decreasing intersection lengths
is at most $2RNd/m$, so taking
$m\ge4Rd/\delta$ suffices simultaneously
for all $V$.

\proofstep{Representing the sum by a single intersection}
Choose matrix units $f_{\alpha\beta}$
indexed by the $md$ pairs $\alpha=(i,b)$,
supported on a countable $T$ off $S_0\cup S$
and off the supports of all finitely many
sampled row submodules $z_v(t_i)$. Put
\[
             Q_a=\sum_{i,b:\lambda(b)=a} f_{(i,b),(i,b)}.
\]
Using a fixed pair $\alpha_0$ write
$f=f_{\alpha_0\alpha_0}$, and identify
\[
       h:H\xrightarrow{\sim}(fH)^{md},\qquad
           h(x)=(f_{\alpha_0\alpha}x)_\alpha
\]
as in the proof of \eqref{eq:matrix45}.
Define
\[
             Y_v=h^{-1}\left(f\bigoplus_{i=1}^m z_v(t_i)\right).
\]
The expression inside the inverse image
uses the $m$ consecutive blocks of $d$
coordinates. For $X_a$ supported off $T$,
application of $h$ at all coordinates
takes $M_Q(X)$ onto
$f\bigoplus_i\mathcal X(X)$. Indeed $Q_a$
selects precisely those pairs $(i,b)$ with
$\lambda(b)=a$, and the matrix units preserve $X_a$.
It takes $[Y]$ onto $f\bigoplus_i z(t_i)$
since the flag splits by rows. Each of
the two submodules before applying $f$ is
preserved by $f$, so intersection commutes
with its application. Both are supported
off $T$, and so is their intersection,
by the support choices in Lemma~\ref{lem:split39}.
Hence \eqref{eq:split39} gives the identity
\begin{equation}\label{eq:identity47}
       \ell([Y]\cap M_Q(X))=
          \frac1{md}\sum_{i=1}^m\ell(z(t_i)\cap\mathcal X(X)).
\end{equation}
No disjointness between the supports of
$X_a$ and the sampled submodules is needed.

\proofstep{Changing the weights}
Use
\[
   q_a=\rho_D(Q_a)=\frac{|\lambda^{-1}(a)|}{d},\qquad
   \widetilde w_a^s=\frac{\sum_{\lambda(b)=a}(w_b^s+R)}{2Rd},
   \qquad \widetilde\varepsilon=
                              \frac{\varepsilon+\delta}{2Rd}.
\]
Thus $0\le\widetilde w_a^s\le q_a$ and
$\sum_a\widetilde w_a^+=\sum_a\widetilde w_a^-$. The absolute differences of the
sums over the fibres of $\lambda$ in \eqref{eq:diff47} are divided
by $2Rd$. This proves \eqref{eq:weights46}
for the new weights and error. For the upper
bound take $X_{va}$ supported off $S\cup T$.
Use \eqref{eq:sum47} and \eqref{eq:identity47}
with $V=\mathcal X(X)$, and note that
$\ell V=\sum_b\ell X_{\lambda(b)}$. Adding
$R\ell V$ in \eqref{eq:up47} and dividing
by $2Rd$ gives \eqref{eq:upper46} with
these weights and error. The same calculation
on the specified tests, which are supported
on $S_0$, gives \eqref{eq:lower46} by
\eqref{eq:lo47}. Thus Theorem~\ref{thm:pack46}
applies with $S\cup T$ and proves the result.
\end{proof}

\begin{corollary}\label{cor:target47}
Fix $E$ as in Hypothesis~\ref{hyp:smooth43}.
To prove the hypothesis it suffices, for
every $\gamma>0$, to have a threshold on the
number of lists, depending only on $E$ and
$\gamma$ for the given ring, above which
the data of Theorem~\ref{thm:flag47} exist
for every system satisfying \eqref{eq:smooth43}
and \eqref{eq:vg43}. Here $a$ numbers the
lists, $P_a^j$ are their entries, and one
may take a countable support $S_0$ of all
the lists disjoint from the support $U_0$
of the scales.
\end{corollary}

\begin{proof}
Take $\gamma=\epsilon/6$. Theorem~\ref{thm:flag47}
gives \eqref{eq:match43} with the partitions
supported off $S_0$. If an additional
countable set is prescribed, apply one
permutation fixing $S_0$ and moving the
chosen supports of both partitions off
that additional set. Apply it to $\phi$
as well. Every $P_a^j$ is unchanged and
all the lengths are preserved.
\end{proof}

The difficulty in this criterion is that
the positive separation in \eqref{eq:diff47}
must survive summation over each fibre of $\lambda$.
Separation of the ungrouped weights does
not suffice. To use the criterion one must
still construct these data uniformly in the
number of grid points.

\subsection{Metric estimates for bounded flags}
\label{sec:geo48}

\sectionopening{In this subsection, we give the metric facts over the
regular ring of Subsection~\ref{sec:cell41} which are used, toward
Corollary~\ref{cor:target47}, for simultaneous comparisons of many
submodule means. We define the pairing $(x,y)$ and the distance $d_2$
on flags, prove that $d_2$ is a metric (Lemma~\ref{lem:metric48}),
and establish the midpoint and four-point estimates
(Lemma~\ref{lem:mid48}) and completeness for bounded flags
(Lemma~\ref{lem:complete48}). Completeness justifies the optimization
over flags in Subsection~\ref{sec:min52}, where finite generation
alone gives no compactness.}

\subsubsection{Joint lengths and successive quotients}

Let $V$ be an admissible module of finite
length $m$. We use flags in $V$ as in
\S\ref{sec:flag47}, now with $z(t)=V$ for
all sufficiently negative $t$ and $z(t)=0$
for all sufficiently positive $t$. Identify
flags equal away from a null set of heights.
A step flag has only finitely many distinct
cuts. We use the joint law of the two flags
in the sense of the displacement argument
leading to \eqref{eq:level18}, here with
total mass $m$ instead of mass one. More
explicitly for step flags $x,y$, a mass
at heights $a,b$ is
\begin{equation}\label{eq:mass48}
   \ell(x_a\cap y_b)-\ell(x_{>a}\cap y_b)
      -\ell(x_a\cap y_{>b})+\ell(x_{>a}\cap y_{>b}),
\end{equation}
where $x_a,x_{>a}$ are the cuts just below
and just above $a$, and similarly for $y$.
The masses are nonnegative by the length
of a sum in the intersection $x_a\cap y_b$.
Their marginals are the jumps in length: the
sum of \eqref{eq:mass48} over $b$ is
$\ell x_a-\ell x_{>a}$, and the sum over $a$ is
$\ell y_b-\ell y_{>b}$.

Every pair has a simultaneous splitting.
For each $(a,b)$ choose a complement
$V_{ab}$ in $x_a\cap y_b$ to
\[
          (x_{>a}\cap y_b)+(x_a\cap y_{>b}).
\]
All these choices exist by regularity.
Descending induction on the levels gives
\[
 x_a\cap y_b=\sum_{a'\ge a,\ b'\ge b}V_{a'b'} .
\]
The
lengths of these summands are the masses
\eqref{eq:mass48}, adding to the length of
the intersection by telescoping, so the
sums are direct. In particular the two
flags are given on one decomposition by
weights $a,b$.

Write $\mu_{xy}$ for the joint masses. Set
\[
  (x,y)=\int ab\,d\mu_{xy},\qquad
  \|x\|_2^2=(x,x),\qquad
  d_2(x,y)^2=\int(a-b)^2\,d\mu_{xy}.
\]
We use $(x,y)$ for the flag pairing, without
assuming linearity in a flag. Write
$\mathbf 1_X$ for the flag with weights one
on a submodule $X$ and zero on a complement.
The only intermediate cut is $X$, so this
does not depend on the complement. From
the masses we obtain
\[
            (x,\mathbf 1_X)=m_x(X),\qquad
            (x,\mathbf 1_V)=m_x .
\]
A constant flag of weight $a$ on $V$ will
be denoted by $[a]$.

For a chain $0=V_0\subseteq\cdots\subseteq
V_k=V$ of admissible submodules, denote
the induced flag on $V_j/V_{j-1}$ by
$x^{(j)}$. Its cut at $t$ is
$x^{(j)}(t)=((x(t)\cap V_j)+V_{j-1})/V_{j-1}$.
All quotients here can be realized as
admissible summands, and
$\sum_{j=1}^k\ell x^{(j)}(t)=\ell x(t)$.
For the induced flags of a pair we have
\[
 \ell(x(t)\cap y(u))\le
      \sum_j\ell\big(x^{(j)}(t)\cap y^{(j)}(u)\big)
\]
because each induced cut of the intersection
lies in the corresponding intersection of
induced cuts. Thus
\begin{equation}\label{eq:grade48}
    (x,y)\le\sum_j(x^{(j)},y^{(j)}),\qquad
    \sum_j d_2(x^{(j)},y^{(j)})^2\le d_2(x,y)^2 .
\end{equation}
Indeed first translate both weights by a
constant making them nonnegative. The
integral of the product of the new weights
is the integral over $t,u\ge0$ of the
intersection length of the translated cuts,
as follows by integrating one rectangle
for each atom. On undoing the translation
all the extra terms cancel by equality
of the marginal sums. Expanding the squares
gives the second inequality.

If $x$ is
constant on the successive quotients with
weights decreasing in the order $1,\ldots,k$
and constructed by taking the corresponding
initial segments of this chain, then both
inequalities are equalities. Each cut of $x$
is a chain member, so the intersection
identity in this case is just telescoping
on that member.

\begin{lemma}\label{lem:metric48}
The quadratic distance on step flags is a
metric, and
\[
                |(x,z)-(y,z)|\le d_2(x,y)\|z\|_2 .
\]
\end{lemma}

\begin{proof}
If the distance vanishes, the joint mass is
on $a=b$. Hence at every height off the
jumps both cuts have intersection of full
length in each of them. They are equal by
faithfulness. For the triangle inequality
between $x,z$ through $y$, take a simultaneous
splitting of $x,z$ and form a chain by adding
its summands one by one in any order. On
the successive quotients $x,z$ have constant
weights $a_j,c_j$ and the distance between
them is preserved in the sum of squares.
Using the marginal mass of $y^{(j)}$ on
each quotient, apply the Euclidean triangle
inequality to the differences
$a_j-c_j=(a_j-b)+(b-c_j)$ with these masses.
By \eqref{eq:grade48} the two resulting
norms are bounded by $d_2(x,y)$ and
$d_2(y,z)$. This proves the triangle
inequality.

For the pairing estimate instead use the
chain of cuts of $z$, in increasing order
of submodules. The two pairings with $z$
are preserved by \eqref{eq:grade48}. On
each quotient they are integrals against
the constant weight of $z$. Use the joint
masses of $x^{(j)},y^{(j)}$ on these
quotients. Cauchy--Schwarz applied to the
integrals of $(a-b)c_j$ and
\eqref{eq:grade48} give the assertion.
\end{proof}

\subsubsection{Midpoints and the four-point estimate}

Define $x+y$ on a simultaneous splitting
by adding the weights. By the splitting construction,
\[
 (x+y)(t)=\sum_{a+b\ge t}(x_a\cap y_b).
\]
Thus it is
independent of the choices. Multiplication
by a nonnegative real number scales weights.
Only binary sums will be used, with their
order specified when necessary.

\begin{lemma}\label{lem:mid48}
On step flags,
\begin{align}
     (x+y,z)&\ge(x,z)+(y,z),\label{eq:super48}\\
     d_2(x+z,y+z)&\le d_2(x,y).\label{eq:add48}
\end{align}
For $0\le t\le1$ write $x_t=(1-t)x+t y$.
Then
\begin{align}
     d_2(x_t,x_u)&=|t-u|d_2(x,y),\nonumber\\
     d_2(z,x_t)^2
       &\le(1-t)d_2(z,x)^2+t d_2(z,y)^2
                              -t(1-t)d_2(x,y)^2.\label{eq:mid48}
\end{align}
For any four flags the following inequality
also holds.
\begin{equation}\label{eq:quad48}
 \begin{split}
    d_2(x,z)^2+d_2(y,w)^2
       &\le d_2(x,y)^2+d_2(y,z)^2\\
       &\hspace{12mm}+d_2(z,w)^2+d_2(w,x)^2 .
 \end{split}
\end{equation}
\end{lemma}

\begin{proof}
Order the simultaneous summands for $x,y$
by decreasing $a+b$, resolving ties
arbitrarily. In the resulting chain,
the pairings of $x$ and $y$ with $z$ can
only increase on passing to the successive
quotients. The pairing of $x+y$ with $z$
is preserved. On each quotient the weights
of $x,y$ are constants, where the pairing
is additive. This proves \eqref{eq:super48}.
Now
\[
 \|x+z\|_2^2=\|x\|_2^2+2(x,z)+\|z\|_2^2
\]
by simultaneous splitting. Expand
$d_2(x+z,y+z)^2$ with this identity and
apply \eqref{eq:super48} in both entries
of the pairing to obtain \eqref{eq:add48}.
The same norm identity and
\eqref{eq:super48} yield \eqref{eq:mid48},
the distance along the segment following
directly from the common splitting.

Let $p$ be the midpoint of $x,z$.
By the triangle inequality,
$d_2(y,w)^2\le2d_2(y,p)^2+2d_2(w,p)^2$.
Use \eqref{eq:mid48} at $t=1/2$ to bound
each term, proving \eqref{eq:quad48}.
\end{proof}

\subsubsection{Completeness with a uniform height bound}

Use the distance
$\partial(X,Y)=\ell X+\ell Y-2\ell(X\cap Y)$
on admissible submodules of $V$. Thus
$\partial(X,Y)=d(X:Y)+d(Y:X)\le m$, and for
every admissible $Z\subseteq V$
\[
 \partial(X+Z,Y+Z)\le\partial(X,Y),\qquad
 \partial(X\cap Z,Y\cap Z)\le\partial(X,Y).
\]
In the case
of sums use the quotient by that submodule,
and for intersections use the injection
of $(X\cap Z)/(X\cap Y\cap Z)$ into
$X/(X\cap Y)$, and its reverse counterpart.

\begin{lemma}\label{lem:complete48}
The lattice of admissible submodules of
$V$ is complete in $\partial$. For each
$R>0$ the flags with weights in $[-R,R]$
are complete in $d_2$, with step flags dense.
All the assertions of Lemmas~\ref{lem:metric48}
and \ref{lem:mid48} and the successive
quotient bounds \eqref{eq:grade48} extend
to bounded flags.
\end{lemma}

\begin{proof}
\proofstep{Submodules}
For the first claim we can work in a
finite free module containing $V$ as a
summand, using the continuity of intersection
with $V$. Given a projection $P$ onto $X$,
write $K=\ker P$. Choose $K'\subseteq K$
complementary to $K\cap Y$ there. Then
$K'\cap Y=0$, so a projection $Q$ onto $Y$
can be chosen to kill $K'$. Since $P-Q$
vanishes on $K'\oplus(X\cap Y)$, we get
\[
    \rank(P-Q)\le\ell X-\ell(X\cap Y)+\ell(K\cap Y)
                \le\partial(X,Y).
\]
For the last inequality use that $K\cap Y$
is disjoint from $X\cap Y$ inside $Y$.
Take a subsequence of a Cauchy sequence
of submodules with summable consecutive
distances and choose its projections
successively by this construction. They
converge entrywise by completeness of $D$,
and hence in matrix rank, since the rank
of a matrix is at most the sum of the ranks
of its entries. The limit is a projection
and the images converge to its image since
each directed deficit between two images
is at most the rank of the difference of
their projecting matrices. This proves the
first claim.

\proofstep{Step approximation}
For flags set
\[
                d_1(x,y)=\int_{-R}^R
                         \partial(x(t),y(t))\,dt .
\]
The joint measure of \eqref{eq:level18},
with total mass $m$ here, gives
$d_1(x,y)=\int|a-b|\,d\mu_{xy}$. The
construction by rectangles applies verbatim
with $m$ in place of the length of a free
module. For $m=0$ all statements are
immediate. Consequently,
\[
       d_1(x,y)\le\sqrt m\,d_2(x,y),\qquad
       d_2(x,y)^2\le 2R d_1(x,y).
\]
Sampling a decreasing flag on a uniform
mesh with endpoints included gives a step
approximation of $d_1$ error at most $m$
times the mesh width. This follows by
telescoping the length differences.
For a pair of flags the joint second
moments of such approximations converge to
the respective moments by the rectangle
formula, equivalently by rounding both
weights within the mesh width. In the
latter argument one may use continuity
points as internal grid cuts and a mesh
of vanishing maximum width. The step
inequalities for the metric, pairing and
successive quotients therefore pass to
bounded flags. Each successive quotient
operation is continuous also in $d_1$ by
the submodule contraction inequalities.

\proofstep{Completeness for flags}
To prove completeness choose a subsequence
with summable successive $d_1$ distances.
At almost every $t$, the successive
$\partial$ distances are summable. Indeed, if $S_j$ are the partial sums, increasing union gives
\[
 \operatorname{meas}\{t:\sup_j S_j(t)>A\}
 \le A^{-1}\sup_j\int_{-R}^R S_j(t)\,dt\qquad(A>0).
\]
Thus at those $t$ the cuts have
limits, ordered by inclusion because
intersection is continuous.
Extend monotonically over the exceptional
set by limits from below. For nested cuts
$X\subseteq Y$ we have $\partial(X,Y)=\ell Y-\ell X$,
so the one-sided limits
exist, are independent of the approximating
sequence and give admissible cuts. Keep
the original limits on the good set.

This flag is the limit in $d_1$. For
example, on a fine partition by good
points each flag differs from its corresponding
step approximation by at most $m$ times the
mesh, and the finitely many sampled values
converge. One can use fixed endpoints
outside $[-R,R]$ for this argument. This
gives the $d_2$ limit as well.

\proofstep{Sums and scaling}
Positive scaling multiplies distances by
the scale and the addition in \eqref{eq:add48}
is contractive in either argument. Thus
these operations extend from step flags by
limits, keeping heights within the respective
scaled or summed bounds. The limits agree
for different initial bounds, by the metric
identities, and passing to them proves
Lemma~\ref{lem:mid48} for all bounded flags.
\end{proof}

\subsubsection{Supports and closed conditions}

We spell out some support conventions for
these limits. Say a cut $X$ is fixed over a
countable set $T$ if $gX=X$ for every
permutation $g$ of positions fixing $T$ pointwise.
A choice of generators supported on $T$
implies this condition. Conversely for a
cut fixed over $T$ one may choose generators
avoiding any prescribed countable set
disjoint from $T$, by moving the extra
positions of an arbitrary list while
fixing $T$. We do not require generators
supported on $T$ itself. If a cut is fixed
over countable sets $T_1$ and $T_2$, then it is
fixed over $T_1\cap T_2$, by the
permutation argument of \S\ref{sec:prod36}.

We may always use representatives with
left limits as their values. Two monotone
representatives equal almost everywhere
then give the same one. For bounded flags
on a fixed interval of heights the condition
that all cuts be fixed over a specified
countable $T$ is closed. Indeed each such
permutation acts isometrically, and
invariance of the flag forces invariance
of all its left limits. The condition that
all cuts have supports avoiding a given
countable $U$ is closed as well.

For each
flag in a convergent sequence collect
supports avoiding $U$ on countably many
dense cuts, and take their union over
the sequence. Every flag, then its limit,
is fixed over this countable union by
one-sided limits. Use the preceding
choice of generators off $U$. In the same
way any bounded flag has a common countable
set over which its cuts are fixed.

Both conditions are preserved under
addition and nonnegative scaling. For step
flags this follows from the description
by sums and intersections of cuts, choosing
a common set of positions over which the
flags are fixed. For arbitrary bounded flags
approximate by step flags and use closedness.
Likewise the condition that every cut
split as a direct sum over a specified
partition of the coordinates is closed and
preserved by these operations. In fact
the corresponding coordinate projections
must preserve the submodule. For a fixed
matrix $P$, the image map contracts the
submodule distance since
$PX\cap PY\supseteq P(X\cap Y)$ and
$\ell(PX/P(X\cap Y))\le\ell(X/(X\cap Y))$.
This proves closedness of $PX\subseteq X$.
Sums and intersections preserve this
inclusion, proving the rest.

\subsection{A sum of intersection means on many coordinate lines}
\label{sec:slot49}

\sectionopening{In this subsection, we first estimate a family of right
ideals at a single coordinate (Lemma~\ref{lem:ind49}). Then we apply the
estimate to many lines through each point of a product set, with a
permutation choosing which direction is used for each term of the sum
(Theorem~\ref{thm:line49}). The distribution of the permutation gives
square-root dependence on the number of directions, through the
variance bound of Lemma~\ref{lem:var49}. The results are used in
Subsections~\ref{sec:select50} and~\ref{sec:reflect51}.}

\subsubsection{Disjoint positions at one coordinate}

For a finite set $J$ and $w\in\R^J$ write
$[w]$ for the coordinate flag with weights
$w_p$ in $H^J$. This agrees with the
notation for constant weights.

\begin{lemma}\label{lem:ind49}
Let $y,z$ be bounded flags in $H$ and
$X_1,\ldots,X_r\subseteq H$ admissible
right ideals with pairwise disjoint countable
supports, also disjoint from a countable
set over which all cuts of $y$ are fixed.
Put $p_i=\ell X_i$. Then, for every
$\lambda\in\R$,
\begin{equation}\label{eq:ind49}
 \begin{split}
     \sum_i m_z(X_i)
       &\le m_y\sum_i p_i+\lambda(m_z-m_y)\\
       &\quad+d_2(z,y)
          \sqrt{\sum_i p_i(1-p_i)+(\sum_i p_i-\lambda)^2}.
 \end{split}
\end{equation}
\end{lemma}

\begin{proof}
Choose idempotents $e_i$ with $X_i=e_iH$
on pairwise disjoint supports avoiding the
positions of $y$. One may choose them
successively, moving the extra positions
off all the other given supports and all
previous choices. They commute. For
$\theta\in\{0,1\}^r$ put
\[
 e_\theta=\prod_{i=1}^r e_i^{\theta_i}(1-e_i)^{1-\theta_i}\qquad(x^0=1).
\]
These are orthogonal idempotents with
$\sum_\theta e_\theta=1$, and by disjointness
\[
 \rho_D(e_\theta)=\prod_{i=1}^r p_i^{\theta_i}(1-p_i)^{1-\theta_i}.
\]
Let $w$ be the step flag with weight
$\sum_i\theta_i-\lambda$ on $e_\theta H$
for every $\theta$. The joint weights are those of independent Bernoulli
variables. The moments in~\eqref{eq:ind49} are
\[
 m_w=\sum_i p_i-\lambda,\qquad
 \|w\|_2^2=\sum_i p_i(1-p_i)+\left(\sum_i p_i-\lambda\right)^2 .
\]

On a common decomposition adding step
flags adds the weights. Hence
\eqref{eq:super48} gives
$\sum_i m_z(X_i)-\lambda m_z\le(z,w)$.
On the other hand $(y,w)=m_y m_w$.
Indeed each cut of $w$ is the image of
an idempotent $e$ supported off the given
positions of $y$. For each fixed cut $U$
of $y$ choose generators off the support
of $e$. Then $e$ preserves $U$ and
$U\cap eH=eU$ has length $\ell U\,\rho_D(e)$
by \eqref{eq:split39}. Thus the joint
measure factors. Apply Lemma~\ref{lem:metric48}
to $(z,w)-(y,w)$.
\end{proof}

\subsubsection{The permutation and the lines}

Let $I,\mathcal P,C$ be finite nonempty
sets, of which $|I|=r$, $|C|=N$. Suppose
given permutations $\pi_\alpha$ of $I$
for $\alpha\in\mathcal P$, such that
\[
 |\{\alpha\in\mathcal P:\pi_\alpha=\sigma\}|=|\mathcal P|/r!
\]
for every permutation $\sigma$ of $I$. Put
\[
       \mathcal B=C^I\times\mathcal P,\qquad
       M=|\mathcal B|,\qquad
       j_i(p)=\pi_\alpha(i),\quad v_i(p)=x_{\pi_\alpha(i)}
                                 \quad(p=(x,\alpha)).
\]
For fixed $i$, partition $\mathcal B$
into lines by fixing $\alpha$ and all
coordinates of $x$ except $x_{\pi_\alpha(i)}$.
For a list $X=(X_j)_{j\in I}$ of submodules
of $H^C$ let $L_i(X)$ consist of the tuples
whose restriction to each such line belongs
to $X_{\pi_\alpha(i)}$. Values along a line
are ordered by the free coordinate $v_i(p)$,
and different lines are independent. Thus
\begin{equation}\label{eq:line49}
                \ell L_i(X)
                  =\sum_{p\in\mathcal B}\frac{\ell X_{j_i(p)}}{N}.
\end{equation}
These submodules split over the sets of
constant $v_k$ for every $k\ne i$.

\begin{lemma}\label{lem:var49}
Take numbers $a_{ijv}\in[0,1]$ for
$i,j\in I$, $v\in C$. Write
$t_i(p)=a_{i,j_i(p),v_i(p)}$ and let
$\lambda=M^{-1}\sum_{p\in\mathcal B}\sum_i t_i(p)$. Then
\begin{equation}\label{eq:var49}
     \sum_{p\in\mathcal B}
       \left(\sum_i t_i(p)(1-t_i(p))
                       +\left(\sum_i t_i(p)-\lambda\right)^2\right)
                       \le Mr/2 .
\end{equation}
\end{lemma}

\begin{proof}
Choose $p$ uniformly and conditionally
independent Bernoulli variables with
parameters $t_i(p)$. The left side divided
by $M$ is the variance of their sum, by
expanding the square conditionally on $p$.
Each variable has variance at most $1/4$.
For $r\ge2$ and $i\ne k$ put
$a_{ij}=N^{-1}\sum_v a_{ijv}$.
The covariance of the two Bernoulli variables
is
\[
             -\frac1{r-1}
                \operatorname{Cov}_{j\in I}(a_{ij},a_{kj}).
\]
Indeed the two selected positions form a
uniform ordered pair of distinct indices,
and their two free coordinates in $x$ are
independent and uniform. Thus the expected
product is
\[
       \frac{(\sum_j a_{ij})(\sum_j a_{kj})
                    -\sum_j a_{ij}a_{kj}}{r(r-1)},
\]
giving the displayed covariance after
subtracting the product of the means.
The covariance on the uniform index $j$
has absolute value at most $1/4$ by
Cauchy--Schwarz, since a variable in
$[0,1]$ has mean square deviation from
$1/2$ at most $1/4$. Summing the $r(r-1)$
ordered off-diagonal bounds gives at most
$r/4$ in addition to the sum of variances.
For $r=1$ the variance bound alone suffices.
\end{proof}

\subsubsection{A simultaneous bound for all the directions}

Take pairwise disjoint countable supports
$T,S_j$ for $j\in I$, with $T$ disjoint
from each $S_j$, all contained in a
countable set $V$. Let $y,z$ be bounded
flags in $H^{\mathcal B}$ fixed over $T,V$
respectively and assume $m_y=m_z$.
Here the convention on left limits at
the end of \S\ref{sec:geo48} applies.

Given a total order of $\mathcal B$,
take the successive quotients for the
chain of coordinate submodules on initial
segments. For any flag $y$ write $y_p$
for the induced flag in $H$ at position
$p$. Its cut at $t$ is
\[
 y_p(t)=\{\eta_p:\ \eta\in y(t),\ \eta_q=0
          \text{ for all }q>p\},
\]
with $q>p$ in the given total order.
We use the same subscript on a submodule
for its induced right ideal. For $w$ on
$\mathcal B$, \eqref{eq:grade48} gives
\begin{equation}\label{eq:order49}
       (y,[w])\le\sum_p m_{y_p} w_p ,
\end{equation}
with equality if the order is decreasing
in $w$. Indeed $[w]$ then uses initial
segments.

\begin{theorem}\label{thm:line49}
Suppose $y$ splits by the first coordinate
$x\in C^I$ of $\mathcal B$. For any
$f:\mathcal P\to\R$ there are weights
$\omega_p$ with
\[
       \sum_p\omega_p=m_y,\qquad
       (y,[(x,\alpha)\mapsto f(\alpha)])
                      =\sum_{p=(x,\alpha)} f(\alpha)\omega_p .
\]
Define the vectors on $C$
\[
            W_{ij}(v)=
                 \sum_{\substack{p:\ j_i(p)=j\\v_i(p)=v}}\omega_p .
\]
For arbitrary admissible $X_{ij}\subseteq H^C$
having countable supports that meet $V$
only in $S_j$,
\begin{equation}\label{eq:lineup49}
  \sum_{i\in I}m_z(L_i(X_{i\cdot}))
     \le \sum_{i,j\in I}\langle W_{ij}, X_{ij}\rangle
                       +d_2(z,y)\sqrt{Mr/2}.
\end{equation}
The same $\omega$ works for all $z$ and
all these tests.
\end{theorem}

\begin{proof}
\proofstep{The weights $\omega_p$}
Choose a total order of $\mathcal P$
decreasing in $f$, fixing a tie convention.
Order $\mathcal B$ first by this order of
the $\alpha$'s. Then $\omega_p=m_{y_p}$
is independent of the order used within
each $\alpha$. Indeed $y$ is the sum of its
parts on the different slices $x$, and the
induced cut at $(x,\alpha)$ is obtained
by applying the fixed order on $\mathcal P$
to the part on this $x$ alone. No other
component on that slice has the same
$\alpha$. The asserted sums follow by
telescoping and \eqref{eq:order49}.

\proofstep{Orders on the lines}
Order each copy of $C$ indexed by $i,j$
decreasingly in $W_{ij}$, with ties
resolved arbitrarily. Within each $\alpha$
use an order on $x$ which restricts on
each $i$-line to the order for
$(i,\pi_\alpha(i))$. For example use
lexicographic order in the directions
$\pi_\alpha(i)$ in some sequence of the $i$,
using the specified order of values for
each direction. This is possible because
$\pi_\alpha$ is bijective.

\proofstep{Disjoint supports}
We may arrange that the supports of all
$X_{ij}$ outside $V$ are disjoint across
distinct $i$. For each $i$ use one
permutation fixing $V$ to move their union
outside $V$ into a separate countable
auxiliary set. The mean on the $i$-th line
submodule is unchanged since $z$ is fixed
over $V$, and all pairings on the right
are unchanged because the coordinate flags
are fixed by every such permutation.

\proofstep{Induced ideals}
Write $R_{ijv}$ for the induced right
ideal of $X_{ij}$ at $v$ in its chosen
order, and $a_{ijv}=\ell R_{ijv}$. At
$p=(x,\alpha)$ the $i$-th line submodule
has induced right ideal
\[
                 R_{i,j_i(p),v_i(p)} .
\]
In fact the vanishing conditions at later
coordinates reduce to those on this one
line, since the other lines can be set
to zero. At this $p$ the ideals for
different $i$ have disjoint supports
avoiding $T$. More precisely the original
supports are disjoint because $j_i(p)$
are distinct, and the passage to induced
ideals preserves being fixed over these
supports. As in Lemma~\ref{lem:ind49}
their generators can be chosen on disjoint
supports avoiding $T$. The same induced
cut operation shows $y_p$ is fixed over $T$.

\proofstep{Conclusion}
Apply \eqref{eq:grade48} to each pairing
of $z$ with the indicator flag of a line
submodule and then Lemma~\ref{lem:ind49}
at every $p$, using the same $\lambda$
from Lemma~\ref{lem:var49} throughout.
The equality of the total means gives
$\sum_p\lambda(m_{z_p}-m_{y_p})=\lambda(m_z-m_y)=0$. The sum of the error terms is at
most $d_2(z,y)\sqrt{Mr/2}$ by
Cauchy--Schwarz, \eqref{eq:grade48} and
\eqref{eq:var49}.
The other terms give
\[
 \sum_p\omega_p \sum_i a_{i,j_i(p),v_i(p)}
     =\sum_{i,j,v}W_{ij}(v)a_{ijv}
     =\sum_{i,j}\langle W_{ij},X_{ij}\rangle .
\]
For the last equality apply \eqref{eq:order49}
on $C$ with the indicator flag of $X_{ij}$,
using the order decreasing in $W_{ij}$.
This gives \eqref{eq:lineup49}.
\end{proof}

\begin{corollary}\label{cor:rep49}
If $y$ is the direct sum of identical flags
$\nu$ on $H^{\mathcal P}$ for each $x\in C^I$,
put
\[
                    f(\alpha)=
                \sum_{i\in I}\frac{\ell X_{i,\pi_\alpha(i)}}{N}.
\]
Then
\[
      \sum_i m_z(L_i(X_{i\cdot}))
        \le (y,[(x,\alpha)\mapsto f(\alpha)])
                         +d_2(z,y)\sqrt{Mr/2}.
\]
\end{corollary}

\begin{proof}
Use Theorem~\ref{thm:line49} with this $f$.
In its proof $\omega_{(x,\alpha)}$ depends
only on $\alpha$, so $W_{ij}$ is constant
in $v$. The pairing for a constant vector
is its value times the length. Therefore
the main term is $\sum_p\omega_p f(\alpha)$,
as claimed.
\end{proof}

The symmetry of the permutation distribution
was used in the variance bound. In contrast,
the freedom to choose the orders separately
on the lines used only that each $\pi_\alpha$
is a permutation.

\subsection{Selecting one direction for the comparison}
\label{sec:select50}

\sectionopening{In this subsection, we use the choice of orders in
Theorem~\ref{thm:line49} twice. Opposite orders distinguish the two
weight vectors even after grouping by a prescribed map $a:I\to A$, and
the selection of one direction reduces the comparison to
Theorem~\ref{thm:flag47} (Theorem~\ref{thm:select50}). The variation
estimate \eqref{eq:vg43} allows us to replace weights varying along
lines by their means when obtaining the upper inequalities. The lower
bound \eqref{eq:subset50} is the subject of Section~\ref{sec:grp17}.}

\subsubsection{A sufficient separation}

Keep the notation of \S\ref{sec:slot49}.
The data for comparison are $P_a^t\subseteq
H^C$, $a\in A$, $1\le t\le J$, supported
on $S_0$ as in \S\ref{sec:pack46}. Suppose
for a nonempty set $J_0$ of tests and
a number $E\ge1$ that
\begin{equation}\label{eq:g50}
      \sum_v|w_v-\bar w|\le
                   \frac E{|J_0|}\sum_{t\in J_0}g_{P_a^t}(w)
                        \qquad(a\in A,\ w\in\R^C).
\end{equation}
Assume that $V$, containing $T$ and the
pairwise disjoint $S_j$ of \S\ref{sec:slot49},
is disjoint from $S_0$, and that for each
$j\in I$ we have a permutation $g_j$ of
positions with $g_j S_0=S_j$.

Choose a map $a:I\to A$, and put
\[
                U_j^t=g_j P_{a(j)}^t .
\]
For these lists \eqref{eq:g50} still holds,
because the coordinate submodules in
\eqref{eq:gap42} are fixed by the permutations.

Take flags $y,z$ as in Theorem~\ref{thm:line49}.
Assume in addition that the cuts of $z$
split over the values of $v_i$ for every
$i$. Given $f:I\times A\to\R$ with
$|f|\le B$, $B>0$, put
\[
   F(\alpha)=\sum_{i\in I}f(i,a(\pi_\alpha(i))),\qquad
   D_0=-(y,[F])-(y,[-F]).
\]
In coordinate flags we view functions of
$\alpha$ as functions of $p=(x,\alpha)$.
The number $D_0$ is nonnegative by
\eqref{eq:super48} because $[F]+[-F]=[0]$.
Use the weights $\omega^+$ of
Theorem~\ref{thm:line49} for $-F$ and
$\omega^-$ for $F$, with $W_{ij}^s$ the
associated vectors for $s=+,-$. For lists
$X=(X_j)_{j\in I}$ put
\[
           A_i^s(X)=\sum_p\omega_p^s\,
                         \ell X_{j_i(p)}/N
                    =\sum_j\overline{W_{ij}^s}\,\ell X_j .
\]

\begin{theorem}\label{thm:select50}
Suppose $L\ge d_2(z,y)\sqrt{Mr/2}$ and
\begin{equation}\label{eq:subset50}
     \sum_{i\in D}\big(A_i^s(U^t)-m_z(L_i(U^t))\big)\le L
                     \quad(D\subseteq I,\ s=+,-,\ 1\le t\le J).
\end{equation}
If
\begin{equation}\label{eq:sep50}
                   2(E+1+J)B L<\gamma D_0
\end{equation}
for $\gamma>0$, then the comparison
\eqref{eq:matched46} holds for the original
lists with partitions supported off $S_0$.
\end{theorem}

\begin{proof}
\proofstep{Bounds for the discrepancies}
Fix one sign $s$. By \eqref{eq:lineup49}
applied to $X_{ij}=U_j^t$ and
\eqref{eq:subset50} with $D=I$, we have
\begin{align*}
 \sum_{i,j}g_{U_j^t}(W_{ij}^s)
   &=\sum_i A_i^s(U^t)-\sum_{i,j}\langle W_{ij}^s,U_j^t\rangle\\
   &\le 2L .
\end{align*}
Average over $t\in J_0$ and apply
\eqref{eq:g50}. This gives
\[
          \sum_{i,j,v}|W_{ij}^s(v)-\overline{W_{ij}^s}|
                                        \le 2E L .
\]
For any $X_j\subseteq H^C$ and $w\in\R^C$,
\begin{equation}\label{eq:half50}
     \langle w,X_j\rangle-\bar w\ell X_j
                        \le\tfrac12\sum_v|w_v-\bar w|.
\end{equation}
Indeed order coordinates decreasingly in
$w$. The left side is the sum of the
centered weights times the lengths of the
corresponding induced ideals, by
\eqref{eq:order49}. Each length belongs to
$[0,1]$, so retaining the positive deviations
bounds this by half the sum of absolute
deviations.

For each $i$ put
\[
 \delta_i^s=\sup_X\big(m_z(L_i(X))-A_i^s(X)\big),
\]
the supremum over lists $X=(X_j)_{j\in I}$ with
$X_j$ supported on countable sets meeting
$V$ only in $S_j$. These suprema are
nonnegative by the zero list and bounded
by finiteness of the weights and heights.
Each direction can be tested independently
in \eqref{eq:lineup49}. Taking a list within
arbitrary tolerance of the supremum in
each direction and applying \eqref{eq:half50}
therefore gives
\[
                      \sum_i\delta_i^s\le (1+E)L .
\]
Put
\[
        \epsilon_i^s=\delta_i^s+
             \sum_{t=1}^J
                  \big(A_i^s(U^t)-m_z(L_i(U^t))\big)_+ ,
\]
where $x_+=\max(x,0)$. The sum over $i$
of the positive parts at fixed $t$ is at
most $L$, by using just the indices of
positive discrepancy in \eqref{eq:subset50}.
Hence
\begin{equation}\label{eq:sum50}
         \sum_i(\epsilon_i^++\epsilon_i^-)
                                    \le 2(E+1+J)L .
\end{equation}

\proofstep{Finding one direction}
For $i\in I$ let
\[
           \Delta_i=\sum_{a'\in A}
                   \left|\sum_{p:\ a(j_i(p))=a'}
                                      (\omega_p^+-\omega_p^-)\right| .
\]
By the pairing equalities of
Theorem~\ref{thm:line49},
\[
 D_0=\sum_{p=(x,\alpha)}F(\alpha)(\omega_p^+-\omega_p^-)
   =\sum_{i,a'} f(i,a')
         \sum_{p:\ a(j_i(p))=a'}(\omega_p^+-\omega_p^-)
                                      \le B\sum_i\Delta_i .
\]
Consequently \eqref{eq:sep50} and
\eqref{eq:sum50} imply that some $i$ satisfies
$\epsilon_i^++\epsilon_i^-<\gamma\Delta_i$.
Fix this $i$.

\proofstep{Returning to the original tests}
For each $j\in I$ there exists a unit
$\theta_j$ supported off $V\setminus S_j$
such that
\[
                \theta_j P_{a'}^t=g_jP_{a'}^t
                            \qquad(a'\in A,\ 1\le t\le J).
\]
Indeed extend $g_j|_{S_0}$ to a permutation
fixing $V\setminus S_j$ pointwise. This is
possible since its domain and range are
both disjoint from that countable set.
Use an implementing unit of
\S\ref{sec:reg39} on all entries of
generators of the indicated submodules.
The right spans of conjugated generators
are the left translates by this unit.

Let $\mathcal L$ be the set of $i$-lines,
giving a bijection $C\times\mathcal L\to
\mathcal B$, $(v,b)\mapsto p(v,b)$.
Write $j(b)$ for the value of $j_i$ on
the line $b$. Use the map
$\lambda(b)=a(j(b))$ and the weights
\[
                      w_b^s=N^{-1}\sum_{v\in C}
                                               \omega^s_{p(v,b)} .
\]
Thus the quantities in~\eqref{eq:diff47} satisfy
\[
 \sum_b w_b^s=m_y/N,\qquad
 \sum_{a'\in A}\left|\sum_{\lambda(b)=a'}(w_b^+-w_b^-)\right|=\Delta_i/N.
\]
Identify arrays on $C\times\mathcal L$ with
those on $\mathcal B$ by the above bijection,
multiplying each entry in column $b$ by
$\theta_{j(b)}$ on the way. Pull $z$ back
by this isomorphism to get a flag $z'$.
Its cuts split by rows since those of $z$
split over the values of $v_i$.

For a list $X=(X_{a'})$ on the original
indices put $X'_j=\theta_j X_{a(j)}$. Then
\[
     m_{z'}(\mathcal X(X))=m_z(L_i(X')),\qquad
         \sum_{b\in\mathcal L}w_b^s\ell X_{\lambda(b)}
                                                =A_i^s(X').
\]
The first equality follows by taking the
images of the intersections of the cuts
with the column submodule. The second uses
preservation of lengths by the units.
If $X_{a'}$ are supported off $V$, the
$X'_j$ satisfy the support constraint used
for $\delta_i^s$. For $X=P^t$ they are
exactly $U^t$. Thus Theorem~\ref{thm:flag47}
applies with $S=V$ and
$\varepsilon=(\epsilon_i^++\epsilon_i^-)/N$.
This proves the result.
\end{proof}

The normalization by $N$ in the weights
is forced by restriction to lines. The
same division occurs in the permissible
error, so \eqref{eq:sep50} has no further
factor of $N$.

\section{Reflections, minimization and splitting}\label{sec:grp17}

\sectionopening{In this section, we construct flags satisfying the
lower bound \eqref{eq:subset50} of Theorem~\ref{thm:select50}, in two
stages. Subsection~\ref{sec:reflect51} uses commuting involutions to
make a flag nearly compatible with all the tests and their complements
(Proposition~\ref{prop:split51}), and states what a subsequent
splitting must achieve (Lemma~\ref{lem:combine51}).
Subsection~\ref{sec:min52} gives a minimization with a penalty for
enlargement (Theorem~\ref{thm:min52}), and Subsection~\ref{sec:multi53}
applies it at all the scales of Hypothesis~\ref{hyp:smooth43} to split
the flag over the values of each $v_i$ (Theorem~\ref{thm:multi53} and
Corollary~\ref{cor:input53}).}

\subsection{Controlling several families of reflections}
\label{sec:reflect51}

\sectionopening{In this subsection, we take the first of two stages
toward the lower estimate \eqref{eq:subset50}: we make a flag
approximately compatible with all the tests and the chosen complements
(Lemmas~\ref{lem:reflect51} and~\ref{lem:word51},
Proposition~\ref{prop:split51}). A separate operation, constructed in
Subsections~\ref{sec:min52} and~\ref{sec:multi53}, is still needed to
split the flag over the values of each $v_i$;
Lemma~\ref{lem:combine51} states what it must achieve.}

Throughout we work with bounded
flags. Isomorphisms of the ambient module
act isometrically on them since intersections
and lengths are preserved. They also respect
midpoints, first by simultaneous splitting
for step flags, then by limits.

\subsubsection{An estimate using commuting involutions}

Let $\mathcal B$ have size $M$ and $I$ size
$r\ge1$. Take involutive automorphisms $R_i^t$
of $H^{\mathcal B}$, $i\in I$, $1\le t\le J$,
$J\ge1$, with
\[
              R_i^t R_k^u=R_k^u R_i^t
                          \qquad (i\ne k,\ t,u\text{ arbitrary}).
\]
For a bounded flag $x$ write
$D_i^t(x)=d_2(x,R_i^t x)$. We use the
involutions also for their action on flags.

\begin{lemma}\label{lem:reflect51}
Suppose for each $t$ there is a flag $x_t$
fixed by all $R_i^t$ with
$d_2(x,x_t)\le\delta$. There is a bounded
flag $z$ of the same mean as $x$ such that
\begin{equation}\label{eq:reflect51}
 d_2(x,z)\le2\sqrt J\,\delta,\qquad
         \sum_{i\in I}\left(\max_t D_i^t(z)\right)^2
                                     \le16J\delta^2 .
\end{equation}
The new flag can be obtained from $x$
by applications of the involutions and
midpoints alone.
\end{lemma}

\begin{proof}
\proofstep{The midpoint map}
For an involution $R$ use the map
$P_R y=\tfrac12(y+Ry)$. It is a contraction
by \eqref{eq:add48}, homogeneity and the
triangle inequality. The flag $P_R y$ is
fixed by $R$, and has the same mean as $y$
by simultaneous splitting and passage to
limits. For any $u$ fixed by $R$ we have
\begin{equation}\label{eq:energy51}
       d_2(P_R y,u)^2\le d_2(y,u)^2-d_2(y,P_R y)^2
\end{equation}
by \eqref{eq:mid48}.

\proofstep{The successive steps}
Order $I$ arbitrarily. Begin with
$y=x$. At index $i$ choose $t_i$ maximizing
$D_i^t(y)$ and replace $y$ by $P_{R_i^{t_i}}y$.
Write $h_i$ for the distance of this step,
so $2h_i=\max_t D_i^t(y)$ before the step.
We claim
\[
                               \sum_i h_i^2\le J\delta^2.
\]
Indeed keep auxiliary flags $u_t$ initially
$x_t$, each fixed by all involutions of its
family at the remaining indices. At step
$i$ leave $u_{t_i}$ unchanged and apply
$P_{R_i^{t_i}}$ to every other $u_t$.
Commutation with the remaining involutions
preserves the stated fixed point property.
The distances to the current $y$ for these
other flags cannot increase. The squared
distance for $u_{t_i}$ decreases by at
least $h_i^2$ by \eqref{eq:energy51}.
Summing proves the claim.

Immediately after step $i$ every $D_i^t$
is at most $4h_i$ by the triangle inequality.
Later operations commute with $R_i^t$ and
are contractions, so the terminal flag $z$
satisfies the second inequality of
\eqref{eq:reflect51}. This argument does
not require different midpoint operations
to commute.

\proofstep{The distance from $x$}
For the first inequality, once the choices
$t_i$ are made, successive use of the
midpoint bound gives
\[
 d_2(x,z)^2\le 2^{-r}\sum_{w\in\{0,1\}^I}
             d_2\left(x,\prod_{i\in I}(R_i^{t_i})^{w_i}x\right)^2 .
\]
In detail the squared distance from any
fixed flag $u$ to a new midpoint is at
most the average of the preceding squared
distances to $u$ and $R_i^{t_i}u$.
Iterate backwards starting at $u=x$.

The involutions in any given product commute.
For two commuting involutive isometries
$G,H_1$ we have
\[
       d_2(x,GH_1x)^2\le d_2(x,Gx)^2+d_2(x,H_1x)^2.
\]
Indeed apply \eqref{eq:quad48} to
$x,Gx,GH_1x,H_1x$. Its two diagonals have
the same length and opposite sides agree.
Group the product by the values of $t_i$.
The subproduct for each $t$ fixes $x_t$
and therefore moves $x$ by at most $2\delta$.
Iterating the last inequality gives a bound
of $4J\delta^2$ for every squared distance
in the average, proving the result.
\end{proof}

\subsubsection{A single displacement on binary words}

Use the permutations and notation of
\S\ref{sec:slot49}. Let $\nu$ be a bounded
flag on $H^{\mathcal P}$ fixed over $T$.
Write $\nu^{[D]}$ for its direct sum indexed
by any finite set $D$. When $D=C^I$ put
$x=\nu^{[C^I]}$. Write
$\mathcal W=\{0,1\}^I$ and define a
permutation of $\mathcal W\times\mathcal P$
by
\[
                   Q(w,\alpha)=(w\circ\pi_\alpha,\alpha).
\]
A permutation $\sigma$ of a finite set $\mathcal E$ acts
on $H^{\mathcal E}$ by $(\sigma\eta)_{\sigma(q)}=\eta_q$ for
$\eta\in H^{\mathcal E}$ and $q\in\mathcal E$.
Suppose
\begin{equation}\label{eq:word51}
       d_2(\nu^{[\mathcal W]},Q\nu^{[\mathcal W]})
                        \le\xi\sqrt{|\mathcal W|\,|\mathcal P|}.
\end{equation}
We need no assumption on a simultaneous
action on several words at this stage.

\begin{lemma}\label{lem:word51}
Let $G_j$ for $j\in I$ be commuting
involutions on $H^{C^I}$, with matrices
supported off $T$. Use on $H^{\mathcal B}$
the involution $R_i$ acting on the block
at $\alpha$ by $G_{\pi_\alpha(i)}$.
Then
\[
       \frac1{|\mathcal W|}\sum_{w\in\mathcal W}
             d_2\left(x,\prod_i R_i^{w_i}x\right)^2
                                   \le4M\xi^2.
\]
In particular there is a bounded flag fixed
by every $R_i$ at distance at most
$2\sqrt M\,\xi$ from $x$.
\end{lemma}

\begin{proof}
On the module with coordinates $(w,u,\alpha)$,
$u\in C^I$, use $\mathcal Y=x^{[\mathcal W]}$
and let $Q$ act on $(w,\alpha)$ alone.
Let $G$ on a block of fixed $w,\alpha$ act
in the $u$ variable by $\prod_j G_j^{w_j}$.
It preserves $\mathcal Y$. In fact every
entry of its matrix on this block acts by
a common multiplier on the $\mathcal P$
variable, independently of $\alpha$.
Each cut of $\nu$ admits generators off
the matrix supports, so the multiplier
preserves it. Since $G$ is invertible and
involutive this gives equality. Therefore
\[
       d_2(\mathcal Y,QGQ^{-1}\mathcal Y)
           \le 2d_2(\mathcal Y,Q\mathcal Y)
           \le 2\xi\sqrt{|\mathcal W| M},
\]
where the first inequality follows through
$Q\mathcal Y$, and the second by repetition
of \eqref{eq:word51}. In the block at
$w,\alpha$ the conjugate acts by
$\prod_jG_j^{w_{\pi_\alpha^{-1}(j)}}$,
which is the corresponding block of
$\prod_i R_i^{w_i}$. The squared distances
add over the words by the joint length
formula. This proves the average estimate.

Apply $P_{R_i}$ to $x$ successively over
all $i$. Commutation of the involutions
means that previously acquired symmetries
persist. The reverse midpoint estimate in
Lemma~\ref{lem:reflect51} gives the asserted
distance bound.
\end{proof}

\subsubsection{A bound for each test and its complement}

Use $U_j^t$ from \S\ref{sec:select50}. Choose
admissible complements $V_j^t$ in $H^C$,
with the projections onto the $U_j^t$
along them supported on $S_j$. This support
requirement can be imposed in choosing the
copies. First choose projections onto all
original tests off the countable set of
positions used for the scales, by
Lemma~\ref{lem:split39}. Include supports
of these projections in $S_0$ before
forming the copies, and use their images
under $g_j$.

\begin{proposition}\label{prop:split51}
Under \eqref{eq:word51} there is a bounded
flag $z_0$ in $H^{\mathcal B}$ fixed over
$V$, with $m_{z_0}=m_x$ and
\begin{equation}\label{eq:near51}
                    d_2(x,z_0)\le4\sqrt{JM}\,\xi ,
\end{equation}
such that for every $D\subseteq I$ and
$1\le t\le J$,
\begin{equation}\label{eq:loss51}
    \sum_{i\in D}
       \left(m_{z_0}-m_{z_0}(L_i(U^t))-m_{z_0}(L_i(V^t))\right)
                          \le4M\sqrt{rJ}\,\xi .
\end{equation}
\end{proposition}

\begin{proof}
On $H^C$ use the involution acting as
$1$ on $U_j^t$ and $-1$ on $V_j^t$.
Its matrix is twice the indicated projection
minus the identity. Apply it along the
$j$-direction on $H^{C^I}$, identically
on each line in that direction, to obtain
$G_j^t$.
The matrices of $G_j^t$ and $G_k^u$ commute
for $j\ne k$, since the two coordinates
are different and the entries of their
respective line matrices have disjoint
supports. Explicitly composing on a
two-dimensional slice sums the products
of entries of the two matrices over the
two column indices, and reversing their
order leaves each product unchanged.
All entries are supported off $T$.

Use the resulting $R_i^t$ of
Lemma~\ref{lem:word51}. They commute for
distinct $i$ even across different tests.
For each $t$ the lemma produces the common
fixed flag required in Lemma~\ref{lem:reflect51}
with $\delta=2\sqrt M\,\xi$. That lemma
now gives $z_0$ of mean $m_x$, satisfying
\eqref{eq:near51}. Its cuts are fixed over
$V$ since those of $x$ are, the involutions
have matrices supported on $V$, and
midpoints preserve this condition.

For $R=R_i^t$ the two eigenspaces are
$L_i(U^t)$ and $L_i(V^t)$ by construction.
For any cut $Z$ of $z_0$,
\[
       Z\cap RZ=(Z\cap L_i(U^t))\oplus(Z\cap L_i(V^t)).
\]
Indeed if $a,Ra\in Z$ then the projections
$(a+Ra)/2,(a-Ra)/2$ belong to $Z$. The
reverse inclusion follows from the signs
of $R$ on these two parts. Since
$\ell RZ=\ell Z$, each summand inside
the sum in \eqref{eq:loss51} is exactly
\[
       \tfrac12\int_\R\partial(z_0(u),R z_0(u))\,du
                    \le\tfrac12\sqrt M\, D_i^t(z_0).
\]
The constant terms in the integrals cancel
because the eigenspaces are complementary.
Sum and use Cauchy--Schwarz and
\eqref{eq:reflect51} to obtain
$\frac12\sqrt{Mr}\,4\sqrt J\,\delta
=4M\sqrt{rJ}\,\xi$.
\end{proof}

\subsubsection{What is required of the splitting operation}

\begin{lemma}\label{lem:combine51}
Let $x,z_0$ be as in Proposition~\ref{prop:split51}.
Take bounded flags $y,z$ as in
Theorem~\ref{thm:select50}, with
$m_y=m_z=m_x$. Suppose
\[
 d_2(y,z)\le d_2(x,z_0),\qquad
 (x,[w])\le(y,[w])\quad (w\in\R^{\mathcal B}).
\]
If $L_0\ge0$ is such that
\begin{equation}\label{eq:splitcost51}
    \sum_{i\in D}\left(m_{z_0}(L_i(U^t))-m_z(L_i(U^t))\right)
        \le L_0 \qquad(D\subseteq I,\ 1\le t\le J),
\end{equation}
then the lower bound requirement
\eqref{eq:subset50} and the distance
requirement there hold with
\[
                 L=L_0+(4+2\sqrt2)M\sqrt{rJ}\,\xi .
\]
\end{lemma}

\begin{proof}
Fix $D,t$. Apply Corollary~\ref{cor:rep49}
with $x,z_0$ to the lists $V_j^t$ for
$i\in D$, and zero lists for $i\notin D$.
Put
\[
       w_p=\sum_{i\in D}\ell V_{j_i(p)}^t/N
            =|D|-\sum_{i\in D}\ell U_{j_i(p)}^t/N .
\]
The error is at most $2\sqrt2 M\sqrt{rJ}\,\xi$
by \eqref{eq:near51}, which also proves the
distance requirement. For either order used
to produce $\omega^s$ in \S\ref{sec:select50},
\[
       (x,[w])\le(y,[w])\le \sum_p\omega_p^s w_p
                              =|D|m_x-\sum_{i\in D}A_i^s(U^t).
\]
The second inequality holds by
\eqref{eq:order49}, regardless of whether
the order decreases in this particular
$w$. Hence
\[
   \sum_{i\in D}m_{z_0}(L_i(V^t))
       \le |D|m_x-\sum_{i\in D}A_i^s(U^t)
                                +2\sqrt2 M\sqrt{rJ}\,\xi .
\]
Use \eqref{eq:loss51} to eliminate the
complementary means and \eqref{eq:splitcost51}
to replace $z_0$ by $z$ in the surviving
terms. This gives exactly \eqref{eq:subset50}.
\end{proof}

\subsection{Minimization with a penalty for enlargement}
\label{sec:min52}

\sectionopening{In this subsection, we give the minimization argument
used in Subsection~\ref{sec:multi53} to split flags while preserving the
test bounds. For a general finite family of matrices, the minimizer
controls the change in the mean on a test in terms of the increase in
its length under the family (Theorem~\ref{thm:min52} and
\eqref{eq:pay52}). Existence and uniqueness of the minimizer rest on
the completeness in Lemma~\ref{lem:complete48} and the midpoint
estimate \eqref{eq:mid48}; Lemma~\ref{lem:common52} compares distances
to flags split over several partitions.}

\subsubsection{Motion under enlargement}

Let $V=H^M$ and $A$ a finite set of
endomorphisms of $V$ containing the identity.
Write $A X=\sum_{a\in A}aX$ and let $A x$
denote the flag with cuts $A(x(t))$. This
is again a bounded flag for bounded $x$,
since the zero and full submodules are
preserved. Left limits are respected by
continuity of images and finite sums.
Set $D_A(x)=d_2(A x,x)$.

\begin{lemma}\label{lem:motion52}
We have
\[
      d_2(A x,A y)\le\sqrt{|A|}\,d_2(x,y),\qquad
      D_A(x+y)\le D_A(x)+D_A(y).
\]
Moreover $D_A(c x)=c D_A(x)$ for $c\ge0$.
\end{lemma}

\begin{proof}
The two-weight formula gives
\begin{equation}\label{eq:layer52}
     d_2(x,y)^2
       =2\int_{t<s}
          \big(d(x(s):y(t))+d(y(s):x(t))\big)\,dt\,ds .
\end{equation}
Indeed the first deficit counts joint
mass with first weight at least $s$ and
second below $t$, apart from immaterial
endpoint conventions. For weights $a>b$
the set $b<t<s<a$ has area $(a-b)^2/2$.
The other deficit supplies the reversed
order.
One can first integrate the finite steps and pass to the limit.
For a uniform mesh, changing
one cut changes the corresponding deficit
by at most its $\partial$ distance, so the
integrals over the bounded square are
continuous in $d_1$. All contributions
outside that square vanish.

The inequality
$d(A X:A Y)\le |A|d(X:Y)$ follows by
summing the deficits of the images of $X$
modulo $A Y$. Thus \eqref{eq:layer52}
implies the Lipschitz estimate. The formula
also implies that if $x\le u\le v$ cutwise
then $d_2(x,u)\le d_2(x,v)$, since
$d(x(s):u(t))=0$ when $t<s$, and the
other deficit is increasing in $u$.

For step flags,
\[
                  x+y\le A(x+y)\le A x+A y .
\]
The first inclusion uses the identity.
For the second, use the formula for the
sum by cuts in \S\ref{sec:geo48}, noting
that $A$ preserves sums and that
$A(X\cap Y)\subseteq A X\cap A Y$.
By distance monotonicity and
\eqref{eq:add48},
\[
 D_A(x+y)\le d_2(x+y,A x+A y)
        \le d_2(x,A x)+d_2(y,A y).
\]
This extends by step approximation and
the Lipschitz estimate. Homogeneity follows
from scaling heights.
\end{proof}

\subsubsection{The minimizer}

Use one of the following classes $\mathcal D$
of bounded flags.
\begin{enumerate}
\item All cuts have countable supports off
a fixed countable set $U$.
\item All cuts split over a given partition
of the $M$ coordinates.
\end{enumerate}
Take any finite list $A_i$ as above,
possibly empty, and $c>0$. For a bounded
flag $x$ put
\begin{equation}\label{eq:cost52}
    J_x(z)=d_2(x,z)^2+c^2\sum_i D_{A_i}(z)^2,
                      \qquad z\in\mathcal D .
\end{equation}
We do not require $A_i z$ to belong to
$\mathcal D$.

\begin{theorem}\label{thm:min52}
There is a unique minimizer $P x$ of
\eqref{eq:cost52}, with
\begin{equation}\label{eq:min52}
       J_x(P x)+d_2(P x,z)^2\le J_x(z)
                              \qquad(z\in\mathcal D).
\end{equation}
The map $P$ contracts distances, preserves
the mean, fixes each member of $\mathcal D$
with all $D_{A_i}=0$, and satisfies
\begin{equation}\label{eq:pay52}
       (x,t)-(P x,t)\le
             c^2\sum_i D_{A_i}(P x)D_{A_i}(t)
                              \qquad(t\in\mathcal D).
\end{equation}
The height bound may depend on $x$.
\end{theorem}

\begin{proof}
\proofstep{Bounded heights}
Take $R>0$ bounding the heights of $x$
and truncate heights by $T_R(a)=\max(-R,\min(a,R))$.
This leaves interior cuts unchanged, so $T_R z\in\mathcal D$
for $z\in\mathcal D$. Since $A_iT_R z=T_R(A_i z)$ and
$|T_R(a)-T_R(b)|\le|a-b|$, the joint weights or~\eqref{eq:layer52}
give $d_2(T_R u,T_R v)\le d_2(u,v)$. As $T_R x=x$,
$J_x(T_R z)\le J_x(z)$ term by term. It suffices to minimize over
the closed complete class with this height
bound, by Lemma~\ref{lem:complete48}.
The constant zero flag is a candidate.

\proofstep{Existence and uniqueness}
For $u_t=(1-t)u+t v$ and $0\le t\le1$,
by \eqref{eq:mid48}, Lemma~\ref{lem:motion52}
and convexity of the square on nonnegative
reals,
\[
         J_x(u_t)\le(1-t)J_x(u)+tJ_x(v)
                                -t(1-t)d_2(u,v)^2 .
\]
Here $u_t$ stays in the class by the
closure observations in \S\ref{sec:geo48}.
If $a$ denotes the infimum, applying this
at $1/2$ gives
$d_2(u,v)^2\le 2(J_x(u)-a)+2(J_x(v)-a)$.
A minimizing sequence is therefore Cauchy
and the continuous objective attains its
minimum at a unique flag. The midpoint
argument also excludes any other minimizer
with greater height bound. With $u=P x$
and arbitrary $v\in\mathcal D$, use
$J_x(u)\le J_x(u_t)$ in the display,
divide by $t>0$ and let $t$ tend to zero.
This gives \eqref{eq:min52}.

\proofstep{Contraction}
For $u=P x$ and $v=P y$ apply
\eqref{eq:min52} twice and add. The penalties
cancel, giving
\[
        d_2(x,u)^2+d_2(y,v)^2+2d_2(u,v)^2
                         \le d_2(x,v)^2+d_2(y,u)^2 .
\]
Apply \eqref{eq:quad48} in the order
$x,y,v,u$ and cancel to get
$d_2(u,v)^2\le d_2(x,y)^2$. Each
$z\in\mathcal D$ with all $D_{A_i}(z)=0$
is fixed by $P$, since then $J_z(z)=0$.

\proofstep{The first variation}
For $t\in\mathcal D$ and $\lambda>0$,
$u+\lambda t$ is an allowed competitor.
Expansion of the norm on a simultaneous
splitting, \eqref{eq:super48} and
Lemma~\ref{lem:motion52} give
\begin{align*}
   0&\le J_x(u+\lambda t)-J_x(u)\\
    &\le 2\lambda\left((u,t)-(x,t)+
                   c^2\sum_i D_{A_i}(u)D_{A_i}(t)\right)
            +\lambda^2\left(\|t\|_2^2+c^2\sum_i D_{A_i}(t)^2\right).
\end{align*}
Divide by $2\lambda$ and let $\lambda$
decrease to zero. This proves
\eqref{eq:pay52}. Using both constant
flags $[1],[-1]$ shows $m_u=m_x$.
\end{proof}

\subsubsection{Two choices of the class}

For a partition $\Pi$ write $P_\Pi$ for
the minimizer with the second class and
no penalty terms. Use the normalized
distance to this class
\[
               \delta_\Pi(x)=M^{-1/2}d_2(x,P_\Pi x)
                         \qquad(M\ge1).
\]
If $\Pi'$ refines $\Pi$ then
$\delta_\Pi\le\delta_{\Pi'}$.
Any isometry induced by an automorphism
of modules or a permutation of positions
which preserves the class in both directions
commutes with $P_\Pi$ by uniqueness. Thus
$P_\Pi$ preserves fixed supports and
preserves splitting over every other
partition. For the latter assertion, being
split over a partition is equivalent to
invariance under the sign changes on the
individual parts. Indeed a coordinate
projection onto one part is half the
difference of the identity and the sign
change there. Each such sign change preserves
the class of flags split over $\Pi$ and
is its own inverse.

For the first class suppose that all the
matrices in the $A_i$ are diagonal with
entries supported on $U$. Then $P$ also
preserves every splitting by coordinate
parts. Indeed the diagonal actions commute
with sign changes, so these preserve the
penalties, and the preceding argument
applies. If $x$ is fixed over $T$ disjoint
from $U$, then $P x$ is fixed over $T$.
To see this, every permutation fixing
$T\cup U$ preserves the objective and
the class. Thus $P x$ is fixed over
$T\cup U$. It is fixed also over a countable
set disjoint from $U$, by its membership
in the class and the support argument in
\S\ref{sec:geo48}. Intersect the two sets
of positions to obtain the assertion.

For either map $P$ and any partition $\Pi$, the flag
$P(P_\Pi x)$ remains split over $\Pi$. Hence
\[
 \sqrt M\,\delta_\Pi(Px)\le d_2(Px,P(P_\Pi x))
 \le d_2(x,P_\Pi x)=\sqrt M\,\delta_\Pi(x).
\]
For the first map in this assertion we
retain the diagonal hypotheses above.

\begin{lemma}\label{lem:common52}
For any finite family $\Pi_i$ with common
refinement $\Pi$ into all nonempty intersections
of parts,
\[
                 \delta_\Pi(x)^2\le4\sum_i\delta_{\Pi_i}(x)^2.
\]
\end{lemma}

\begin{proof}
Use all sign changes on individual parts
of all these partitions. They are commuting
involutions, and simultaneous invariance
is equivalent to splitting over $\Pi$ by
multiplying the individual coordinate
projections. Applying the corresponding
midpoint operations of \S\ref{sec:reflect51}
successively gives a flag split over $\Pi$.
Its squared distance from $x$ is bounded
by the average squared displacement of the
products over all subsets of the sign
changes. In each product, group the signs
by partition. The group for $\Pi_i$ fixes
$P_{\Pi_i}x$, so its displacement on $x$
is at most $2\sqrt M\,\delta_{\Pi_i}(x)$.
Use squared displacement subadditivity
for commuting involutions as in
Lemma~\ref{lem:reflect51}, then divide by
$M$.
\end{proof}

\subsection{Splitting the flag at several scales}
\label{sec:multi53}

\sectionopening{In this subsection, we prove the estimate required in
\eqref{eq:splitcost51}. At one scale the matrix of interpolation
operators separates coordinates in any one part, while outside the part
it may have arbitrary entries; the minimization of
Subsection~\ref{sec:min52} allows us to use all directions in one step
(Lemma~\ref{lem:one53}). Iterating over the scales of
Hypothesis~\ref{hyp:smooth43} and finishing by exact splitting gives
Theorem~\ref{thm:multi53}. Lemma~\ref{lem:bits53} and
Corollary~\ref{cor:input53} verify its hypotheses for the flags of
Subsection~\ref{sec:reflect51}.}

\subsubsection{One scale}

Use $\mathcal B,M,r,I,v_i$ from
\S\ref{sec:slot49}. Write $\Pi_i$ for the
partition of $\mathcal B$ by values of $v_i$,
and $\Pi$ for the common refinement. A
scale $u$ on $C$ as in \S\ref{sec:smooth43}
has entries supported on a countable set
$U_0$. Denote its partition by $\mathcal C$.
Let $\Pi(\mathcal C)$ group the points $p$
by all the parts of $v_i(p)$ for $i\in I$.
For each $i$ let $A_i$ contain the identity
and the diagonal actions
\[
                  (x_p)_p\longmapsto
                    (u_{v,v_i(p)}x_p)_p\qquad(v\in C).
\]
In the rest of this subsection, flags and
submodules under consideration have supports
off $U_0$, except for the scale operators
and the images by $A_i$.

If $X$ splits by the parts of $v_i$ in
$\mathcal C$, then
\begin{equation}\label{eq:split53}
             A_i X=\sum_{v\in C}\operatorname{pr}_{v_i=v} X ,
\end{equation}
where the projections set all other entries
to zero.
For one inclusion, each constant multiplier
$u_{vw}$ preserves $X$ by its support. Thus
each image lies in the sum on the right.
Conversely, for $v\in B\in\mathcal C$ and $x\in X$, put
$x'=\operatorname{pr}_{v_i\in B}x\in X$. The scale identity gives
\[
 (u_{v,v_i(p)}x'_p)_p=\operatorname{pr}_{v_i=v}x.
\]
In particular
$A_i X=X$ whenever $X$ already splits over
$\Pi_i$.

Set $c=4\sqrt2$ in Theorem~\ref{thm:min52}
and use the first class with $U=U_0$,
obtaining a map $P$ for the $A_i$ above.
It fixes every flag in this class split
over $\Pi$, by \eqref{eq:split53}.

\begin{lemma}\label{lem:one53}
For $x$ supported off $U_0$ we have
\begin{equation}\label{eq:one53}
   \delta_\Pi(P x)\le \frac2c\,\delta_\Pi(x)
                                    +\delta_{\Pi(\mathcal C)}(x).
\end{equation}
For a list of submodules $X_i$ supported
off $U_0$ such that $X_i$ splits over every
$\Pi_k$, $k\ne i$, and
$d(A_i X_i:X_i)\le\theta^2 M$ with
$\theta\ge0$, we also have
\begin{equation}\label{eq:pay53}
      \sum_i\big(m_x(X_i)-m_{P x}(X_i)\big)
                         \le c\theta M\sqrt r\,\delta_\Pi(x).
\end{equation}
\end{lemma}

\begin{proof}
Use $P_\Pi x$ as a competitor in
\eqref{eq:min52}. This is allowed since
the nearest split flag preserves the
support condition. Its penalty vanishes,
so
\begin{equation}\label{eq:penalty53}
           c^2\sum_i D_{A_i}(P x)^2\le M\delta_\Pi(x)^2 .
\end{equation}
For $x$ split over $\Pi(\mathcal C)$,
$P x$ retains this splitting by
\S\ref{sec:min52}. Thus $A_i P x$ splits
over $\Pi_i$ by \eqref{eq:split53}.
It follows that
$\sqrt M\,\delta_{\Pi_i}(P x)\le D_{A_i}(P x)$.
By Lemma~\ref{lem:common52} and
\eqref{eq:penalty53} we get
$\delta_\Pi(P x)\le(2/c)\delta_\Pi(x)$
in this case. For arbitrary $x$ apply
the special case to $x'=P_{\Pi(\mathcal C)}x$.
We have $\delta_\Pi(x')\le\delta_\Pi(x)$,
and the distance from $P x$ to $P x'$ is
at most that from $x$ to $x'$. This proves
\eqref{eq:one53} by the triangle inequality.

For \eqref{eq:pay53} apply \eqref{eq:pay52}
with $t=\mathbf 1_{X_i}$. The terms indexed
by $k\ne i$ vanish since $A_k X_i=X_i$.
Moreover
\[
            D_{A_i}(\mathbf 1_{X_i})^2
              =\ell(A_i X_i)-\ell X_i\le\theta^2 M
\]
by nesting. Thus Cauchy--Schwarz and~\eqref{eq:penalty53} bound the left side of
\eqref{eq:pay53} by
\[
 c^2\theta\sqrt M\sum_i D_{A_i}(P x)
 \le c^2\theta\sqrt{Mr}\Big(\sum_i D_{A_i}(P x)^2\Big)^{1/2}
 \le c\theta M\sqrt r\,\delta_\Pi(x).
\]
\end{proof}

\subsubsection{Finishing by exact splitting}

For a fixed ordering of $I$ let $P_*$
be the successive application of $P_{\Pi_i}$
in that order. Every step retains each
previous splitting, so $P_* x$ splits over
$\Pi$. If $X_i$ splits over every $\Pi_k$
for $k\ne i$, then
\begin{equation}\label{eq:end53}
      \sum_i\big(m_x(X_i)-m_{P_* x}(X_i)\big)
                            \le M\sqrt r\,\delta_\Pi(x) .
\end{equation}
Indeed at the step $y\mapsto P_{\Pi_i}y$
the means on the $X_k$ for $k\ne i$
cannot decrease, by \eqref{eq:pay52} for
their indicator flags without any penalty.
The decrease of the mean on $X_i$ is at most $\sqrt M$
times the length of the step, by
Lemma~\ref{lem:metric48}. By \eqref{eq:min52}
with the original $P_\Pi x$ as competitor
at every step, the sum of the squared
step lengths is at most $M\delta_\Pi(x)^2$.
Use Cauchy--Schwarz to conclude.

\subsubsection{Summation over the scales}

Let the scales be as in
Hypothesis~\ref{hyp:smooth43} and denote
their partitions by $\mathcal C_l$,
$0\le l<h$. Write $A_{i,l}$ for the
corresponding families and $P_l$ for the
maps of Lemma~\ref{lem:one53}. The operator
on flags used below is
\[
                 \mathcal T=P_* P_0P_1\cdots P_{h-1},
\]
with the largest index applied first.
For $h=0$ take $\mathcal T=P_*$.

\begin{theorem}\label{thm:multi53}
The map $\mathcal T$ contracts distances,
preserves means, sends flags into flags
split over $\Pi$, and fixes any flag
supported off $U_0$ already split over
$\Pi$. It preserves every existing splitting
by coordinate parts and every condition
of being fixed over a countable set disjoint
from $U_0$. For every vector of weights $w$,
\begin{equation}\label{eq:pair53}
                       (x,[w])\le(\mathcal T x,[w]).
\end{equation}
Suppose $x$ is supported off $U_0$ and
for some $\mu\ge0$,
\begin{equation}\label{eq:in53}
      \delta_\Pi(x)\le 2^{h/2}\mu,\qquad
      \delta_{\Pi(\mathcal C_l)}(x)\le2^{l/2}\mu
                                       \quad(0\le l<h).
\end{equation}
If the $X_i$ are supported off $U_0$,
each split over every $\Pi_k$ for $k\ne i$,
and $d(A_{i,l} X_i:X_i)\le M/8^l$
for every $i,l$, then
\begin{equation}\label{eq:total53}
          \sum_i\big(m_x(X_i)-m_{\mathcal T x}(X_i)\big)
                                  \le34M\sqrt r\,\mu .
\end{equation}
\end{theorem}

\begin{proof}
The assertions about the map follow step
by step from \S\ref{sec:min52} and
\eqref{eq:split53}. In \eqref{eq:pair53}
each step uses \eqref{eq:pay52}, since
a coordinate flag lies in each class and
has zero motion under all the diagonal
enlargements.

Put $x_h=x$, $x_l=P_l x_{l+1}$ in descending
order, and $d_l=\delta_\Pi(x_l)$.
All the distances to splitting by coarser
partitions are nonincreasing along the
iteration, even if the $\mathcal C_l$ are
not nested. Thus \eqref{eq:one53} gives
\[
         d_l\le(2/c)d_{l+1}+2^{l/2}\mu,\qquad
                             d_l\le 2\cdot2^{l/2}\mu .
\]
The second estimate follows by downward
induction from $d_h\le2^{h/2}\mu$, since
$2\sqrt2/c=1/2$. For step $l$ the loss
in \eqref{eq:pay53}, divided by $M\sqrt r$,
is at most
\[
                  c\,8^{-l/2}d_{l+1}
        \le 2c\,8^{-l/2}2^{(l+1)/2}\mu=16\cdot2^{-l}\mu.
\]
The sum is at most $32\mu$. The final
operation loses at most $d_0\le2\mu$
in the same units by \eqref{eq:end53}.
This proves \eqref{eq:total53}.
\end{proof}

\subsubsection{Verifying the distance hypotheses}

\begin{lemma}\label{lem:bits53}
Let $x=\nu^{[C^I]}$ under \eqref{eq:word51}.
If $\mathcal C$ is a partition of $C$ into
at most $2^k$ parts, then
\[
              \delta_{\Pi(\mathcal C)}(x)\le 2\sqrt{k}\,\xi .
\]
\end{lemma}

\begin{proof}
Choose an injection $\beta:\mathcal C\to\{0,1\}^k$ and
write $B(v)$ for the part containing $v$. For each binary coordinate
$l$ use in Lemma~\ref{lem:word51} the diagonal signs
\[
 G_j(u)=(-1)^{\beta_l(B(u_j))}\quad(u\in C^I),\qquad
 R_i(p)=(-1)^{\beta_l(B(v_i(p)))}\quad(p\in\mathcal B).
\]
Here the formulas give the diagonal entries of $G_j$ and the induced
$R_i$. These matrices have empty support.
Apply the midpoint operations for all $l$ and all $i$. The result splits over
$\Pi(\mathcal C)$, because invariance
under the signs implies preservation by
the coordinate projections onto all
joint parts. Its squared distance from
$x$ is bounded by the average squared
displacement over products of these signs,
as in Lemma~\ref{lem:word51}. For each
product the squared displacement is at
most the sum of those of its $k$ subproducts
grouped by binary coordinate, by the commuting involution
inequality. The average of each summand
is at most $4M\xi^2$ by that lemma. Divide
by $M$ and take the square root. This
also covers $k=0$.
\end{proof}

\begin{corollary}\label{cor:input53}
Consider the lists and scales in
Hypothesis~\ref{hyp:smooth43}. Use the
set of directions and permutations from
\S\ref{sec:slot49} and a bounded flag $\nu$
satisfying \eqref{eq:word51}. Put
$x=\nu^{[C^I]}$ and $y=\mathcal T x$.
Arrange the positions as in
\S\S\ref{sec:select50}--\ref{sec:reflect51}
with $V$ disjoint from $U_0$, and each
$g_j$ fixing $U_0$ pointwise. Then
\begin{equation}\label{eq:close53}
                    M^{-1/2}d_2(x,y)\le4\sqrt N\,\xi .
\end{equation}
For every map $a:I\to A$ there
is a flag $z$ satisfying the requirements
of Theorem~\ref{thm:select50} up to the
separation condition \eqref{eq:sep50}, with
\begin{equation}\label{eq:L53}
                         L=211M\sqrt{rE}\,\xi .
\end{equation}
In particular this choice of $y$ is
independent of $a$.
\end{corollary}

\begin{proof}
The projection $P_\Pi x$ has supports off
$U_0$ and is fixed by $\mathcal T$, so
$d_2(x,y)\le2\sqrt M\,\delta_\Pi(x)$.
Use Lemma~\ref{lem:bits53} on the partition
into singletons with $k=N$, since $N\le2^N$.
This gives \eqref{eq:close53}. Also $y$
remains fixed over $T$ and split over the
slices indexed by $C^I$, as $x$ has these
properties.

Use Proposition~\ref{prop:split51} to
construct $z_0$ for the given map $a$, and
put $z=\mathcal T z_0$. In particular $z$
is fixed over $V$ and split over each
$v_i$. By Lemma~\ref{lem:bits53} with
$k=E2^l$, the distance of $x$ to splitting
over $\Pi(\mathcal C_l)$ is at most
$2\sqrt E\,2^{l/2}\xi$ in normalized units.
For $\Pi$ use $k=E2^h$ by the size bound
on $N$. In each case the normalized
distance for $z_0$ is at most that for
$x$ plus $4\sqrt J\,\xi$, by \eqref{eq:near51}
and the triangle inequality. Since $J\le E$,
\eqref{eq:in53} holds for $z_0$ with
$\mu=6\sqrt E\,\xi$.

Fix $t$ and $D\subseteq I$. Use
$X_i=L_i(U^t)$ for $i\in D$, and $X_i=0$ otherwise.
Each $X_i$ splits over every $\Pi_k$
with $k\ne i$ by the observation after
\eqref{eq:line49}. To see the enlargement
bound, decompose $X_i$ over its $M/N$
lines. On a line with direction $j$ the
increase is precisely that of $U_j^t$
under $S_{u_l}$ for the scale at $l$.
Indeed the actions are diagonal and the
vectors on distinct lines can be chosen independently.
The permutation $g_j$ fixes the operators
since it fixes $U_0$. Thus \eqref{eq:smooth43}
bounds this increase by $N/8^l$ and
$d(A_{i,l}X_i:X_i)\le M/8^l$.

Theorem~\ref{thm:multi53} now gives
\eqref{eq:splitcost51} with
\[
 L_0=34M\sqrt r\,(6\sqrt E\,\xi)=204M\sqrt{rE}\,\xi .
\]
Its pairing
and contraction properties give the other
requirements of Lemma~\ref{lem:combine51},
which proves the assertion since
$4+2\sqrt2<7$. The same $z$ works for
all the orders used in \S\ref{sec:select50}.
\end{proof}

Thus to establish the uniform comparison by
this route we still need flags with small
binary displacement and sufficient separation
for a suitable map $a$. The constants
above have not used the size or the number
of the coordinate parts except through the
injections into $\{0,1\}^k$.

\section{Binary permutations and two tests for separation}\label{sec:grp18}

\sectionopening{In this section, we reduce the comparison problem of
Hypothesis~\ref{hyp:smooth43} to a separation estimate with two tests.
Subsection~\ref{sec:hard54} formulates a hypothesis on binary words
and one family of permutations (Hypothesis~\ref{hyp:hard54}) and shows
that it implies the comparison (Theorem~\ref{thm:hard54}).
Subsection~\ref{sec:swap55} relates the swap to a Walsh matrix and
constructs, by iterated projection, a permutation test whose small
displacement forces a nearly invariant flag
(Lemmas~\ref{lem:walsh55} and~\ref{lem:perm55}).
Subsection~\ref{sec:width56} converts one wide cut into an average
over random signs (Proposition~\ref{prop:signs56}), and
Subsection~\ref{sec:twotest57} combines these steps into
Theorem~\ref{thm:two57}. Section~\ref{sec:grp19} reduces the two-test
estimate further to a single flag.}

\subsection{A binary permutation hypothesis for the grid comparison}
\label{sec:hard54}

\sectionopening{In this subsection, we give a condition on the
coefficient ring alone, Hypothesis~\ref{hyp:hard54}, that suffices for
the comparison problem of Subsection~\ref{sec:smooth43}
(Theorem~\ref{thm:hard54}). It involves flags in varying numbers of
coordinates, a single permutation displacement \eqref{eq:word51} on
binary words and an average \eqref{eq:wide54} of real-valued widths.
The proof combines Lemma~\ref{lem:block54} with
Corollary~\ref{cor:input53} and Theorem~\ref{thm:select50}. We also
show that the hypothesis passes to extensions of the ring
(Corollary~\ref{cor:transfer54}).}

\subsubsection{Widths}

On flags in $H^J$ for $0<|J|<\infty$
use the normalized quantities
\[
       \mathcal D(y,z)=d_2(y,z)/\sqrt{|J|},\qquad
       \mathcal N(y)=\|y\|_2/\sqrt{|J|},\qquad
       \|f\|_{\rm av}^2=\frac1{|J|}\sum_{p\in J}f(p)^2 .
\]
For $f:J\to\R$ define
\[
       \mathcal W_y(f)=
                   -\frac{(y,[f])+(y,[-f])}{|J|} .
\]
By \eqref{eq:super48} and $[f]+[g]=[f+g]$
this is a seminorm: it is nonnegative,
even, homogeneous in absolute value and
subadditive. Lemma~\ref{lem:metric48}
gives
\begin{equation}\label{eq:width54}
   \mathcal W_y(f)\le2\mathcal N(y)\|f\|_{\rm av},
     \qquad
   |\mathcal W_y(f)-\mathcal W_z(f)|
                            \le2\mathcal D(y,z)\|f\|_{\rm av}.
\end{equation}

Identical repetition of both flags and
weights leaves the normalized quantities
unchanged. If $J=\bigsqcup_{k\in K}J_k$ for a finite
family of nonempty sets $J_k$ and $y=\bigoplus_{k\in K}y_k$
with $y_k$ a flag in $H^{J_k}$, then
\[
       \mathcal W_y(f)=\sum_{k\in K}\frac{|J_k|}{|J|}\,
                        \mathcal W_{y_k}(f|_{J_k})
       \qquad(f:J\to\R).
\]

\begin{hypothesis}\label{hyp:hard54}
There is a fixed real $K_0\ge1$ such that
for arbitrarily large positive integers $n$
the following data exist.
\begin{enumerate}
\item Nonempty finite sets $I,\mathcal P$,
with $r=|I|$, permutations $\pi_\alpha$ of
$I$ indexed by $\alpha\in\mathcal P$, and
a word $s_j\in\{-1,1\}^n$ for each $j\in I$.
\item A bounded flag $\nu$ on
$H^{\mathcal P}$ with $\mathcal N(\nu)\le1$
satisfying \eqref{eq:word51} for
$\xi=K_0/\sqrt n$.
\item For independent uniform random signs
$\epsilon_{il}$, $i\in I$, $1\le l\le n$,
put
\[
         F_\epsilon(\alpha)=
         \frac1{\sqrt r}
               \sum_{i\in I}\sum_{l=1}^n
                       \epsilon_{il}s_{\pi_\alpha(i),l}.
\]
Require
\begin{equation}\label{eq:wide54}
                   \mathbb E_\epsilon \mathcal W_\nu(F_\epsilon)
                                         \ge\sqrt n/K_0 .
\end{equation}
\end{enumerate}
\end{hypothesis}

We may suppose the permutation distribution
uniform. Replace $\mathcal P$ by
$\operatorname{Sym}(I)\times\mathcal P$,
repeating the flag and using
$\pi'_{\tau,\alpha}=\pi_\alpha\circ\tau$.
Then $\pi'$ is uniform. On each $\tau$-block
the new binary permutation is the old one
followed by $w\mapsto w\circ\tau$, and this
last permutation fixes the repeated flag.
Hence \eqref{eq:word51} persists.
On each $\tau$-block the new function is
$F_{\epsilon^\tau}(\alpha)$ with
$\epsilon^\tau_{il}=\epsilon_{\tau^{-1}(i),l}$.
Since $\epsilon^\tau$ has the law of $\epsilon$, averaging
the widths over the blocks preserves \eqref{eq:wide54}.

\subsubsection{Restriction to one block of binary coordinates}

\begin{lemma}\label{lem:block54}
Take data of Hypothesis~\ref{hyp:hard54}
for one $n$, and let $b\ge1$ be an integer with $4b\le n$.
Suppose $|A|\ge2^b$ and $y$ is any bounded
flag in $H^{C^I\times\mathcal P}$ with
\[
                \mathcal D(y,\nu^{[C^I]})\le 1/(8K_0).
\]
There are a map $a:I\to A$ and
numbers $f(i,a')$ ($i\in I$, $a'\in A$) with
\begin{equation}\label{eq:block54}
      |f(i,a')|\le 2\sqrt{b\log(32K_0)/r},\qquad
      \mathcal W_y\left(\sum_{i\in I}f(i,a(\pi_\alpha(i)))\right)
                                      \ge \frac b{2K_0\sqrt n}.
\end{equation}
Here the argument of $\mathcal W_y$ is the function
$(\gamma,\alpha)\mapsto\sum_{i\in I}f(i,a(\pi_\alpha(i)))$
on $C^I\times\mathcal P$.
\end{lemma}

\begin{proof}
\proofstep{Truncation}
Partition the $n$ binary coordinates into
$\lceil n/b\rceil$ consecutive blocks of
size at most $b$. Set $\tau=2\sqrt{b\log(32K_0)}$
and $c_\tau(x)=\max(-\tau,\min(x,\tau))$. Put
\[
              T_{i,B}(\alpha)=
                 \sum_{l\in B}\epsilon_{il}s_{\pi_\alpha(i),l},
 \qquad F'=\frac1{\sqrt r}\sum_{i,B}c_\tau(T_{i,B}),
 \qquad F''=F_\epsilon-F'.
\]

\proofstep{Second moments}
For a fixed $\alpha$ the block sums are
independent over the pairs $(i,B)$, each
a symmetric sum of $k=|B|$ random signs.
The maps $c_\tau$ and $x\mapsto x-c_\tau(x)$ are odd, and
$\mathbb E\,c_\tau(T_{i,B}(\alpha))^2\le\mathbb E\,T_{i,B}(\alpha)^2=k$.

For $T$ such a sign sum we have
$\mathbb E e^{sT}=(\cosh s)^k\le e^{ks^2/2}$,
by $(2j)!\ge 2^j j!$ in the series expansion.
For $u>0$, using $s=u/k$ and the same
bound for $-T$ gives
$\mathbb P(|T|\ge u)\le2e^{-u^2/(2k)}$.
The residual second moment is at most
\[
        \mathbb E(T^2-\tau^2)_+
              =\int_\tau^\infty 2u\,\mathbb P(|T|>u)\,du
              \le4k e^{-\tau^2/(2k)}
              \le \frac{k}{256K_0^2}.
\]
Summing the second moments, dividing by
$r$ and averaging over $\alpha$, we get
by Cauchy--Schwarz
\[
           \mathbb E\|F'\|_{\rm av}\le\sqrt n,\qquad
           \mathbb E\|F''\|_{\rm av}\le\sqrt n/(16K_0).
\]
This calculation uses independence in
the signs for each fixed $\alpha$ and
requires none between different $\alpha$.

\proofstep{One block}
Write $x=\nu^{[C^I]}$. By subadditivity,
\eqref{eq:width54} and $\mathcal N(x)\le1$,
\[
      \mathcal W_x(F_\epsilon)
        \le \mathcal W_y(F')+
            (4K_0)^{-1}\|F'\|_{\rm av}
                       +2\|F''\|_{\rm av}.
\]
Taking expectations gives
$\mathbb E\mathcal W_y(F')\ge 5\sqrt n/(8K_0)$.
Fix signs attaining at least this value.
Write $F'=\sum_{B'}F'_{B'}$, the sum over the blocks $B'$, with
$F'_{B'}=r^{-1/2}\sum_{i\in I}c_\tau(T_{i,B'})$.
There are at most $5n/(4b)$ blocks, so by
subadditivity some block, which we call $B$, satisfies
\[
      \mathcal W_y(F'_B)\ge\frac{4b}{5n}\cdot\frac{5\sqrt n}{8K_0}
                        =\frac b{2K_0\sqrt n}.
\]
Since $|A|\ge2^b\ge2^{|B|}$, there is an
injection $\iota:\{-1,1\}^B\to A$; put
$a(j)=\iota(s_j|_B)$. Define
\[
 f(i,\iota(w))=\frac1{\sqrt r}\,c_\tau\left(\sum_{l\in B}\epsilon_{il}w_l\right),
 \qquad f(i,a')=0\quad(a'\notin\iota(\{-1,1\}^B)).
\]
This gives both conclusions.
\end{proof}

\subsubsection{The uniform comparison}

\begin{theorem}\label{thm:hard54}
Assume the ring conditions of
\S\S\ref{sec:reg39} and \ref{sec:cell41}
and Hypothesis~\ref{hyp:hard54}. Then
Hypothesis~\ref{hyp:smooth43} holds.
More precisely, for integral $b\ge1$ and at least
$2^b$ lists one can take the error in
\eqref{eq:match43} to be
\begin{equation}\label{eq:error54}
             30600\, E^{3/2}K_0^2
                           \sqrt{\frac{\log(32K_0)}b}\,N .
\end{equation}
\end{theorem}

\begin{proof}
\proofstep{Placement of the data}
Fix data as in
Hypothesis~\ref{hyp:smooth43}, using $A$ to
index the lists and $J\le E$ to denote the
number of tests in each. Choose the original
support $S_0$ for the lists and their
projections disjoint from $U_0$ as in
\S\ref{sec:reflect51}. Take data as in
Hypothesis~\ref{hyp:hard54} with
\[
                         n\ge\max(4b,1024K_0^4N)
\]
and with uniform permutation distribution.
By a permutation of positions take $\nu$
fixed over a countable $T$ disjoint from
$S_0\cup U_0$. This preserves all the
displacement and width conditions by
preservation of intersection lengths and
commutation with reindexing. Take distinct
copies $S_j$ of $S_0$ on pairwise disjoint
sets off $S_0\cup U_0\cup T$, using
permutations fixing $U_0$ pointwise, and
let $V=T\cup\bigcup_j S_j$. The total
number of copies is finite. For empty
$S_0$ all copies may be empty.

\proofstep{The separation estimate}
Corollary~\ref{cor:input53} gives a flag
$y$ with
\[
               \mathcal D(y,x)\le4\sqrt N\,K_0/\sqrt n
                                           \le1/(8K_0).
\]
Use Lemma~\ref{lem:block54} for this $y$,
then take $z$ as in that corollary for the
resulting map $a$. The bound in \eqref{eq:g50}
is precisely \eqref{eq:vg43}. With $B$ the
first bound in \eqref{eq:block54} we have
\[
           D_0\ge\frac{bM}{2K_0\sqrt n},\qquad
           L=211 M\sqrt{rE}\,K_0/\sqrt n .
\]
As $E+1+J\le3E$,
\[
       \frac{2(E+1+J) B L}{D_0}
        \le5064 E^{3/2}K_0^2
                                    \sqrt{\frac{\log(32K_0)}b}.
\]
Thus \eqref{eq:sep50} holds with $\gamma$
given by the same expression with $5100$
in place of $5064$. Theorem~\ref{thm:select50}
gives the bound $6\gamma N$, exactly
\eqref{eq:error54}.

\proofstep{Conclusion}
Move the partitions
off any additional prescribed set as in
Corollary~\ref{cor:target47}. Choosing $b$
so that the coefficient of $N$ is at most
$\epsilon$ gives $R_0=2^b$, independent of
$N$. The later choice of $n$ can depend on
$N$ because arbitrarily large $n$ are
available with the same $K_0$.
\end{proof}

\begin{corollary}\label{cor:transfer54}
A unital rank-preserving homomorphism
between the regular rings under consideration
transfers Hypothesis~\ref{hyp:hard54} from
its source to its target with the same $K_0$.
In particular, with \eqref{eq:spec44} and
\eqref{eq:const44}, the enlargement of
\S\ref{sec:points44} gives the points of
\eqref{eq:kernel39} and \eqref{eq:points42}
and satisfies Hypothesis~\ref{hyp:grid40}
if the original $D$ satisfies the ring
conditions above and
Hypothesis~\ref{hyp:hard54}.
\end{corollary}

\begin{proof}
Extend every cut by taking the span of
entrywise images. The calculations following
Lemma~\ref{lem:split39} preserve all
intersection lengths, and extension
commutes with taking finite direct sums
and permutations of coordinates. Thus the
pairings, normalized distances and widths
are identical. If necessary take left limits
on both sides, which does not change any
integrals. This proves transfer.

For the
second assertion use Lemma~\ref{lem:extend44},
Theorem~\ref{thm:points44} and the first
assertion applied to the constant embedding
of $D$ into $D'$. Now apply
Theorems~\ref{thm:hard54} and \ref{thm:grid43}
over $D'$.
\end{proof}

In particular there is no need to transfer
a statement about all tests over $D$ to
all tests over $D'$. It suffices to transfer
the data $(I,\mathcal P,\pi_\alpha,s_j,\nu)$
of Hypothesis~\ref{hyp:hard54}.
This remains an additional existence
hypothesis, even in the matrix example of
\S\ref{sec:lifts}. The simultaneous projection
and matching arguments prove consequences
of such flags.

\subsection{From a swap to a wide cut and small displacement}
\label{sec:swap55}

\sectionopening{In this subsection, we begin the reduction of
Hypothesis~\ref{hyp:hard54} to a separation problem of the kind
considered in Subsection~\ref{sec:multiplicity}, with two tests. One is
the Walsh matrix $W$ on the original coordinates; by
Lemma~\ref{lem:walsh55}, a large swap deficit $m_s(X)$ and a small
$m_W(X)$ give a cut of large width. The other is a permutation $G$ on an
amplified module, constructed by iterating the projection $R_B$ onto
repeated flags; by Lemma~\ref{lem:perm55}, a small $m_G(X)$ gives a flag
with small displacement \eqref{eq:still55}. Both are combined in
Theorem~\ref{thm:two57}.}

\subsubsection{Normalization and the Walsh calculation}

For a finite set $A$ of size $N>0$ take
$X\subseteq H^A$ admissible. If $g$ is a
matrix acting on $H^{B\times A}$ for
a finite nonempty $B$, write
\[
       m_g(X)=\frac{d(g X^{[B]}:X^{[B]})}{|B|N},
        \qquad X^{[B]}=\bigoplus_{b\in B}X .
\]
In this subsection $s$ denotes the swap
$(u,v)\mapsto(v,u)$ when $B=A$. The
normalization reproduces that of
\S\ref{sec:multiplicity} when $H$ is a
multiplicity space endowed with length one.
For invertible $g$,
\begin{equation}\label{eq:motion55}
     m_{g^{-1}}(X)=m_g(X),\qquad
     \mathcal D\left(\mathbf 1_X^{[B]},g\mathbf 1_X^{[B]}\right)^2
                                                    =2m_g(X).
\end{equation}
Indeed the two submodules have equal
length, and the two weights in the
indicator flags are zero and one.

For matrices acting on the same amplified
module, $m_{gh}(X)\le m_g(X)+m_h(X)$ by
passing through $g X^{[B]}$ and using
contraction of deficits under a linear map.
If $a$ is a rational $B\times B$ matrix, then
$(a\otimes1)X^{[B]}\subseteq X^{[B]}$.

Let $A=\{0,1\}^l$ with addition modulo two.
The Walsh matrix is
\[
                W_{uv}=(-1)^{u\cdot v}\qquad(u,v\in A).
\]
Here $u\cdot v$ is the binary dot product.
Cancellation in pairs for any nonzero
character gives $W^2=N\,\mathrm{id}$, so
$W$ is invertible over the rational algebra
$D$. In $m_W$ we take $|B|=1$.

\begin{lemma}\label{lem:walsh55}
For $S_u=\{v:u\cdot v=1\}$,
\begin{equation}\label{eq:walsh55}
     m_s(X)\le
          3\,\mathbb E_{u\in A}\mathcal W_{\mathbf 1_X}
                         ({\bf1}_{S_u}) + 2m_W(X).
\end{equation}
\end{lemma}

\begin{proof}
Let $C$ send $(u,v)$ to $(u+v,v)$, and
$C'$ send it to $(u,u+v)$. Then
$s=C C' C$. Put $W_1=W\otimes1$ and
$W_2=1\otimes W$. Let $D_0$ be the diagonal
sign with entries $(-1)^{u\cdot v}$.
By evaluating on each basis column,
\[
                     W_1 C W_1^{-1}=D_0=W_2 C' W_2^{-1}.
\]
Indeed translation by $v$ in the first
argument becomes multiplication by its
character $(-1)^{u\cdot v}$ on the rows
of $W$, and similarly for the other
argument.

The first factor change $W_1$
preserves $X^{[A]}$, while $W_2$ acts by
$W$ on each copy. Thus
\[
                   m_C(X)=m_{D_0}(X),\qquad
                   m_{C'}(X)\le m_{D_0}(X)+2m_W(X).
\]
On the block at $u$ the sign is negative
on $S_u$ and positive on $S_u^c$. As in
Proposition~\ref{prop:split51}, the
intersection of $X$ with its image by this
sign is $X[S_u]\oplus X[S_u^c]$. Also
for any $S\subseteq A$,
\begin{equation}\label{eq:cut55}
     \mathcal W_{\mathbf 1_X}({\bf1}_S)=
          \frac{\ell X-\ell X[S]-\ell X[S^c]}{N}.
\end{equation}
Indeed the positive indicator pairs to
$\ell X[S]$, and the negative one to
$\ell X[S^c]-\ell X$ by translation of
the complementary indicator. Therefore
$m_{D_0}(X)$ is exactly the average in
\eqref{eq:walsh55}. Use the three factors
of the swap to conclude.
\end{proof}

\subsubsection{Projection onto repeated flags}

For a bounded flag $Y$ on $H^{B\times A}$
let $R_B Y$ be the flag on $H^A$ for which
$(R_B Y)^{[B]}$ is nearest to $Y$ among
the $B$-fold repetitions. To justify existence,
the repetition class is exactly the class
fixed by all sign changes of individual
$B$-blocks and all permutations of $B$.
The signs give splitting as in
\S\ref{sec:min52} and the permutations give
equal summands. This class is thus closed
at bounded heights, preserved under clipping,
and closed under sums and nonnegative
scalings. The proof of Theorem~\ref{thm:min52}
with no penalties applies. In particular,
if $Y$ has heights in $[-M,M]$ then so does $R_BY$;
$\mathcal D(R_BY,R_BY')\le\mathcal D(Y,Y')$ for bounded flags
$Y,Y'$ on $H^{B\times A}$; and
\begin{equation}\label{eq:forget55}
  \mathcal D(Y,(R_B Y)^{[B]})^2+\mathcal D(R_B Y,z)^2
                 \le\mathcal D(Y,z^{[B]})^2 .
\end{equation}
By the normalization,
$\mathcal D(y^{[B]},z^{[B]})=\mathcal D(y,z)$ for bounded flags
$y,z$ on $H^A$.

The map $R_B$ commutes with coordinate
permutations in the remaining factor,
because they act isometrically and preserve
the repetition class. It also commutes
with identical repetition in another factor,
under the evident reordering of factors:
\[
                    R_B(Y^{[C]})=(R_B Y)^{[C]} .
\]
Indeed uniqueness forces the nearest
repetition to be fixed also by the $C$-block
sign changes and permutations. Hence it
is a repetition in both factors, and the
minimization reduces to the corresponding
one before the $C$ repetitions.

\begin{lemma}\label{lem:perm55}
Given a permutation $Q$ of $B\times A$
and an integer $m\ge1$, there is a permutation
$G$ of $B'\times A$ with $|B'|=(4|B|)^m$
such that for every bounded flag $y$ on
$H^A$ there is a flag $z$ with the same
height bound and $\mathcal N(z)\le\mathcal N(y)$
satisfying
\begin{align}
        \mathcal D(y,z)&\le
              \mathcal D(y^{[B']},G y^{[B']}),\nonumber\\
        \mathcal D(z^{[B]},Q z^{[B]})
                           &\le 2\mathcal N(y)/\sqrt m .
                              \label{eq:still55}
\end{align}
\end{lemma}

\begin{proof}
\proofstep{The construction}
Set $D_1=\{0,1\}^2\times B$ and use the
involution $g$ on $D_1\times A$ given by
\[
                (a,b,p)\mapsto(b,a,Q^{a-b}p)
              \qquad(p\in B\times A).
\]
Put $T u=R_{D_1}(g u^{[D_1]})$. Let
$B'=D_1^m$ and $g_i$ act by $g$ on the
$i$-th factor and $A$, fixing the other
factors. Take $G=g_m\cdots g_1$.
Starting from $G y^{[B']}$, project out
the first $D_1$ factor by $R_{D_1}$.
All the permutations $g_m,\ldots,g_2$
involve only the remaining coordinates,
so the result is
$g_m\cdots g_2(Ty)^{[D_1^{m-1}]}$. In
fact after taking these permutations
outside the projection we have an identical
repetition of $g y^{[D_1]}$ on the other
$m-1$ factors. Repeat for $2,\ldots,m$ to
get $z=T^m y$.

Projecting $y^{[B']}$ in
the same order returns $y$. Contraction
at each step proves the first inequality.
The height bound persists, and since $T0=0$,
contraction gives $\mathcal N(z)\le\mathcal N(y)$.

\proofstep{Decrease of the displacement}
Write
\[
        D(u,v)=\mathcal D(g u^{[D_1]},v^{[D_1]})^2,
        \qquad e(u)=D(u,Tu).
\]
Then $D$ is symmetric since $g$ is an
involution. By \eqref{eq:forget55},
\[
              e(u)+\mathcal D(Tu,v)^2\le D(u,v).
\]
Thus $e(Tu)\le D(Tu,u)=e(u)$. Taking
$v=0$ and summing over the first $m$
steps gives
\[
       m e(z)\le\sum_{i=0}^{m-1}e(T^i y)\le\mathcal N(y)^2.
\]

\proofstep{The displacement under $Q$}
Put
\[
    a=\mathcal D(z,Tz),\qquad
    b_\pm=\mathcal D(Q^{\pm1} z^{[B]},(Tz)^{[B]}).
\]
The four blocks for the first two coordinates give
$4e(z)=2a^2+b_+^2+b_-^2$. As
$\mathcal D(z^{[B]},Qz^{[B]})=\mathcal D(z^{[B]},Q^{-1}z^{[B]})$,
the triangle inequality gives
\[
     \mathcal D(z^{[B]},Q z^{[B]})
         \le a+\min(b_+,b_-)\le2\sqrt{e(z)} .
\]
This proves \eqref{eq:still55}.
\end{proof}

\subsection{From one cut to sums of random signs}
\label{sec:width56}

\sectionopening{In this subsection, we convert a wide cut, as produced
by Lemma~\ref{lem:walsh55}, into the average over signs required in
\eqref{eq:wide54} (Proposition~\ref{prop:signs56}). We use the
submodularity \eqref{eq:lattice56} of the width, a comparison for
Gaussian variables (Lemma~\ref{lem:compare56}) and two finite packings
(Lemma~\ref{lem:packing56}). In the second packing we use bounded real
words first and round them to binary words only at the end. Then only
one Gaussian family has to be truncated, independently of the number of
permutations. The result is applied in Theorem~\ref{thm:two57}.}

\subsubsection{A comparison by interpolation}

Let $A$ be a nonempty finite set and let
$\nu$ be a bounded flag in $H^A$.
Write $W(f)=\mathcal W_\nu(f)$ in this
subsection. We first prove
\begin{align}
 W(f+a)&=W(f)\qquad(a\in\R),\nonumber\\
 W(f\wedge g)+W(f\vee g)&\le W(f)+W(g),
                                             \label{eq:lattice56}
\end{align}
where $\wedge,\vee$ are coordinatewise
minimum and maximum.

For $S\subseteq A$, write $V_S=H^S$
embedded in $H^A$. From the pairing of
an indicator and its negative,
\[
           |A|W({\bf1}_S)=m_\nu-m_\nu(V_S)-m_\nu(V_{S^c}).
\]
The function $S\mapsto m_\nu(V_S)$ is
supermodular:
\[
   m_\nu(V_{S\cup T})+m_\nu(V_{S\cap T})\ge m_\nu(V_S)+m_\nu(V_T).
\]
Indeed for every cut $Z=\nu(t)$, $t\in\R$,
\[
 (Z\cap V_S)\cap(Z\cap V_T)=Z\cap V_{S\cap T},\qquad
 (Z\cap V_S)+(Z\cap V_T)\subseteq Z\cap V_{S\cup T}.
\]
Integrate the resulting length
inequality; the subtractions
for negative $t$ cancel since
$|S|+|T|=|S\cup T|+|S\cap T|$. The same
argument applies to the complementary
sets with the roles of union and
intersection exchanged.
Thus
\[
 W({\bf1}_{S\cup T})+W({\bf1}_{S\cap T})\le W({\bf1}_S)+W({\bf1}_T)
 \qquad(S,T\subseteq A).
\]

To pass to real vectors use
\begin{equation}\label{eq:coarea56}
             W(f)=\int_\R W({\bf1}_{\{f\ge t\}})\,dt .
\end{equation}
Indeed if $a_0<\cdots<a_h$ are the
distinct values of $f$, then
\[
        (\nu,[f])=a_0 m_\nu+\sum_{i=1}^h(a_i-a_{i-1})
                               m_\nu(V_{\{f\ge a_i\}}).
\]
This follows by telescoping the lengths
on successive quotients for the chain of
coordinate sets, using \eqref{eq:grade48}
with equality. In the same way
\[
        (\nu,[-f])=-a_h m_\nu+\sum_{i=1}^h(a_i-a_{i-1})
                               m_\nu(V_{\{f<a_i\}}).
\]

These formulas first hold for step
flags and pass to bounded flags by rounding
heights. This proves \eqref{eq:coarea56},
since $W({\bf1}_\varnothing)=W({\bf1}_A)=0$.
Translation changes only the variable
of integration. For $t\in\R$,
\[
 \{f\wedge g\ge t\}=\{f\ge t\}\cap\{g\ge t\},\qquad
 \{f\vee g\ge t\}=\{f\ge t\}\cup\{g\ge t\},
\]
proving \eqref{eq:lattice56}.

\begin{lemma}\label{lem:compare56}
Suppose $U,V$ are random vectors in
$\R^A$, each given by linear combinations
of independent standard real Gaussian
variables. If
\[
    \mathbb E(U_a-U_b)^2\le\mathbb E(V_a-V_b)^2
                           \qquad(a,b\in A),
\]
then $\mathbb E W(U)\le\mathbb E W(V)$.
\end{lemma}

\begin{proof}
\proofstep{Smoothing}
We may make the two families independent
since only the individual laws matter.
Convolve $W$ with a nonnegative smooth
density supported on the ball of radius
$\delta$ about zero, obtaining $\psi$.
For example one can normalize the function
$\exp(-1/(\delta^2-|x|^2))$ inside this ball,
extended by zero outside.
Since $W$ is a seminorm with
\eqref{eq:width54}, this convolution
converges uniformly to $W$ as $\delta$
decreases to zero. For fixed $\delta$
the first and second derivatives are
bounded. Indeed, after differentiating
the kernel one may subtract the value
$W(x)$ from $W(x-u)$ inside the integral
against any kernel derivative, with an
error bounded in terms of $\delta$ and the
Lipschitz constant.

Translation invariance
and the inequality \eqref{eq:lattice56}
persist by averaging translates. Thus
the Hessian $H_{ab}=\partial_a\partial_b\psi$
satisfies $\sum_{b\in A}H_{ab}=0$ for every $a\in A$, by differentiating
translation invariance. Also $H_{ab}\le0$
for $a\ne b$, by taking the two arguments
$x+h e_a,x+h e_b$ in the lattice
inequality, dividing the resulting mixed
difference by $h^2$ and letting $h$
decrease to zero.

\proofstep{Interpolation}
For $0<t<1$ write
$Z_t=\sqrt t\,V+\sqrt{1-t}\,U$ and
$C_{ab}=\mathbb E V_aV_b-\mathbb E U_aU_b$.
Then
\begin{align*}
    \frac{d}{dt}\mathbb E\psi(Z_t)
       &=\frac12\sum_{a,b}C_{ab}\,
                                      \mathbb E H_{ab}(Z_t)\\
       &=-\frac14\sum_{a,b}(C_{aa}+C_{bb}-2C_{ab})
                                      \mathbb E H_{ab}(Z_t)\ \ge0.
\end{align*}

For the first identity differentiate
inside the expectation, justified on
compact subintervals by the gradient bound
and the finite first moments. For a single
standard Gaussian $G$, integration against
the density $(2\pi)^{-1/2}\exp(-x^2/2)$
gives $\mathbb E G h(G)=\mathbb E h'(G)$
by parts when $h,h'$ are bounded and
continuous.
Apply this successively to the independent
variables in each linear combination,
holding the others fixed. For example, if
$V_a=\sum_i v_{ai}G_i$ then
\[
  \mathbb E V_a\partial_a\psi(Z_t)
     =\sqrt t\sum_{i,b}v_{ai}v_{bi}\mathbb E H_{ab}(Z_t)
     =\sqrt t\sum_b(\mathbb E V_aV_b)\mathbb E H_{ab}(Z_t).
\]
The $U$ term has $\sqrt{1-t}$ and its
own covariance. This proves the first
identity.

The second uses the zero row
and column sums, and the sign follows
from the assumed increment comparison
and the off-diagonal signs of the Hessian.
Continuity at the endpoints follows from
the gradient bound and convergence of the
vectors in first mean. Now let $\delta$
decrease to zero.
\end{proof}

\subsubsection{Two packings}

\begin{lemma}\label{lem:packing56}
Let $n\ge3$, $r_0\ge1$ be integers,
$L=2^{4n}$, $I=\{1,\ldots,r_0\}\times
\{1,\ldots,L\}$ and $r=r_0L$. Suppose
$1\le |A|\le2^{nr}$. There exist
permutations $\pi_\alpha$ of $I$
indexed by $A$ and real numbers
$y_{jl}\in[-1,1]$ for $j\in I$, $1\le l\le n$,
such that the vectors
\[
               v_\alpha=r^{-1/2}(y_{\pi_\alpha(i),l})_{i,l}
\]
satisfy
\begin{equation}\label{eq:packed56}
     |v_\alpha|^2\le n,\qquad
     |v_\alpha-v_\beta|\ge \frac{\sqrt n}{63\sqrt3}
                                  \quad(\alpha\ne\beta)
\end{equation}
in ordinary Euclidean norm.
\end{lemma}

\begin{proof}
\proofstep{The permutations}
Among the $(L!)^{r_0}$ permutations
preserving each first coordinate,
a ball of Hamming radius $r/2$ contains
at most $2^r L^{r/2}$ elements. To see
this, choose the positions changed, then
their values within the corresponding
blocks, ignoring collisions. Since
$L^L/L!\le e^L$ by the exponential
series, the ratio of the total number
to this bound is at least
\[
               \left(\frac{\sqrt L}{2e}\right)^r
                         \ge 2^{nr}.
\]
The last inequality uses $2^n\ge8>2e$.
A maximal family of mutual distances
greater than $r/2$ covers the space by
its balls of radius $r/2$. It thus supplies
the required number of permutations.

\proofstep{The real words}
Take all words in $\{-1+2i/63:i=0,\ldots,63\}^n$.
Balls of Hamming radius $n/6$ have size
at most $2^n64^{n/6}$ by the same count.
A maximal family of mutual distances
greater than $n/6$ has size at least
$64^n/(2^n64^{n/6})=L$. Assign distinct
such words to the $L$ positions in a
block and use the same assignment in
every block, writing $y_{jl}$ for the
entries. At each position $i$ on which
two permutations disagree, their image
words differ in more than $n/6$ entries,
each by at least $2/63$. Hence the
squared distance after normalization
is at least
\[
              \frac1r\frac r2\frac n6\frac{4}{63^2}
                                =\frac n{3\cdot63^2} .
\]
Since $|y_{jl}|\le1$, the norm bound follows from
$|v_\alpha|^2=r^{-1}\sum_{i\in I}\sum_{l=1}^n y_{\pi_\alpha(i),l}^2\le n$.
\end{proof}

\subsubsection{One truncation and two sign choices}

\begin{proposition}\label{prop:signs56}
Use the permutations of Lemma~\ref{lem:packing56}.
Suppose $\mathcal N(\nu)\le1$ and some
$S\subseteq A$ satisfies
$\mathcal W_\nu({\bf1}_S)\ge c_0$ for
$0<c_0\le1$. Put
\[
             \kappa=\frac{c_0}{63}\sqrt{\frac2{3\pi}},
              \qquad B=2\sqrt{\log(4/\kappa)}.
\]
There are sign words $s_j$ of length $n$
such that the functions $F_\epsilon$ of
Hypothesis~\ref{hyp:hard54} with
$\mathcal P=A$ satisfy
\begin{equation}\label{eq:signs56}
        \mathbb E_\epsilon\mathcal W_\nu(F_\epsilon)
                                \ge\frac{\kappa}{2B}\sqrt n.
\end{equation}
\end{proposition}

\begin{proof}
\proofstep{Gaussian comparison}
Take independent standard Gaussians $G_0$
and $G_{il}$, and use $v_\alpha$ from
\eqref{eq:packed56}. Define
\[
     U_\alpha=\frac{\sqrt n}{63\sqrt3}
                    {\bf1}_S(\alpha)G_0,\qquad
     V_\alpha=\sum_{i,l}v_{\alpha,il}G_{il}.
\]
For $\alpha\ne\beta$ we have
\[
 \mathbb E(U_\alpha-U_\beta)^2\le\frac n{3\cdot63^2}
   \le |v_\alpha-v_\beta|^2=\mathbb E(V_\alpha-V_\beta)^2 .
\]
Therefore by
Lemma~\ref{lem:compare56},
\[
       \mathbb E\mathcal W_\nu(V)\ge
       \mathbb E\mathcal W_\nu(U)\ge\kappa\sqrt n ,
\]
using $\mathbb E|G_0|=\sqrt{2/\pi}$ by
direct integration.

\proofstep{Truncation}
Put
\[
 G'_{il}=\max(-B,\min(B,G_{il})),\qquad
 V'_\alpha=\sum_{i,l} v_{\alpha,il}G'_{il}.
\]
The differences $G_{il}-G'_{il}$ are centered and
independent, of second moment
\[
      \frac{2}{\sqrt{2\pi}}\int_0^\infty
                      u^2 e^{-(B+u)^2/2}\,du
              \le e^{-B^2/2}=(\kappa/4)^2 .
\]
For this inequality use
$(B+u)^2\ge B^2+u^2$ and the unit second
moment. By the norm bound in
\eqref{eq:packed56},
$\mathbb E(V_\alpha-V'_\alpha)^2\le n(\kappa/4)^2$
for each $\alpha$. Averaging over
$\alpha$ and applying Cauchy--Schwarz and
\eqref{eq:width54} gives
\[
         \mathbb E\mathcal W_\nu(V-V')
             \le 2\mathbb E\|V-V'\|_{\rm av}
             \le\kappa\sqrt n/2.
\]
Hence $\mathbb E\mathcal W_\nu(V')\ge
\kappa\sqrt n/2$.

\proofstep{Random signs}
Conditionally on all Gaussians choose
independent signs $\epsilon_{il}$ of
means $G'_{il}/B$. This uses probability
$(1+G'_{il}/B)/2$ for the positive sign.
Unconditionally the signs are independent
and uniform since these probabilities
are independent with mean $1/2$. Separately
and independently choose all signs
$s_{jl}$ of means $y_{jl}$ by the same
rule. Then
\[
          \mathbb E(F_\epsilon\mid (G_{il})_{i,l})=V'/B,
\]
where both sign choices are being averaged.

By convexity of the seminorm $\mathcal W_\nu$,
\[
 \mathbb E\big(\mathcal W_\nu(F_\epsilon)\mid (G_{il})_{i,l}\big)
   \ge\mathcal W_\nu(V'/B)=\mathcal W_\nu(V')/B .
\]
Taking expectations
and then fixing one choice of the $s_{jl}$
at least as good as the average proves
\eqref{eq:signs56}. The permutations
were chosen before the flag and the cut.
Only the final sign words need depend
on them.
\end{proof}

\subsection{Two tests for separation}
\label{sec:twotest57}

\sectionopening{In this subsection, we state the remaining separation
requirement for the grid argument, Hypothesis~\ref{hyp:two57}, and prove
that it implies Hypotheses~\ref{hyp:hard54} and~\ref{hyp:smooth43}
(Theorem~\ref{thm:two57}), using
Lemmas~\ref{lem:walsh55}, \ref{lem:perm55}, \ref{lem:packing56} and
Proposition~\ref{prop:signs56}. The size of the second test may
increase with the size of the swap; we need only one fixed ratio
$\eta>0$ of the numbers of binary coordinates, which can be arbitrarily small. We
compare the hypothesis with the separation problems for unrestricted
matrices at the end. Hypothesis~\ref{hyp:two57} is reduced to a single
flag in Section~\ref{sec:grp19}.}

\begin{hypothesis}\label{hyp:two57}
There are $0<c\le1$ and $\eta>0$ such
that for arbitrarily large integers $l$
the following holds. Put $A=\{0,1\}^l$,
$k_*=\lfloor\eta l\rfloor$, and let $W$
be the Walsh matrix on $A$. For every
permutation $G$ of $\{0,1\}^{k_*}\times A$
there is an admissible $X\subseteq H^A$
such that
\begin{equation}\label{eq:two57}
     m_s(X)\ge c,\qquad m_W(X)\le c/8,\qquad
     m_G(X)\le c^2/128 .
\end{equation}
Here $s$ exchanges the two copies of $A$,
and $m$ is the normalized deficit of
\S\ref{sec:swap55}.
\end{hypothesis}

The same statement then holds for every
$0\le k\le k_*$ in place of $k_*$. Indeed,
repeat the permutation unchanged over the
remaining $k_*-k$ binary coordinates.
This multiplies the numerator and denominator of its
normalized deficit by $2^{k_*-k}$. Thus it suffices
to treat $k_*$ even when $k$ is chosen after $l$.

\begin{theorem}\label{thm:two57}
Under the ring assumptions of
\S\S\ref{sec:reg39} and \ref{sec:cell41},
Hypothesis~\ref{hyp:two57} implies
Hypotheses~\ref{hyp:hard54} and
\ref{hyp:smooth43}. If \eqref{eq:spec44}
and \eqref{eq:const44} hold as well, the
enlargement of \S\ref{sec:points44} satisfies
Hypothesis~\ref{hyp:grid40}.
\end{theorem}

\begin{proof}
\proofstep{The test $G$}
Fix an integer $M\ge3$ with $3/M\le\eta$.
For each positive integer $m$ set
$n=Mm$, $L=2^{4n}$ and choose $l\ge nL$
from Hypothesis~\ref{hyp:two57}. Set
\[
          r_0=\left\lceil\frac l{nL}\right\rceil,
         \qquad r=r_0L,\qquad l\le nr\le2l .
\]
Take $I,\pi_\alpha$ as in
Lemma~\ref{lem:packing56} for this $r_0$
and $A$. The size condition holds by
$|A|=2^l\le2^{nr}$. With $B_1=\{0,1\}^I$
use the permutation
\[
             Q(w,\alpha)=(w\circ\pi_\alpha,\alpha)
                       \quad\text{on }B_1\times A .
\]
Apply Lemma~\ref{lem:perm55} to $Q,m$
to obtain $G$. Its auxiliary set has
$2^k$ elements where
\[
                  k=(r+2)m\le\tfrac32 rm
                    \le 3l/M\le\eta l ,
\]
since $r\ge4$. Identify this set with $\{0,1\}^k$ in any order. Thus $G$
is a permitted test and has been fixed
independently of the submodule.

\proofstep{A wide cut and a nearly invariant flag}
Take $X$ given by \eqref{eq:two57}, and
put $y=\mathbf 1_X$. By Lemma~\ref{lem:walsh55}
some cut $S$ has
\[
       \mathcal W_y({\bf1}_S)\ge(c-2c/8)/3=c/4 .
\]
Since $\mathcal N(y)^2=\ell X/|A|\le1$,
Lemma~\ref{lem:perm55} and \eqref{eq:motion55}
give a bounded flag $\nu$ with
$\mathcal N(\nu)\le1$ and
\[
    \mathcal D(y,\nu)\le\sqrt{2m_G(X)}\le c/8,
    \qquad
    \mathcal D(\nu^{[B_1]},Q\nu^{[B_1]})\le2\sqrt M/\sqrt n.
\]
To compare widths subtract $1/2$ from
$\mathbf 1_S$. This leaves both widths
unchanged by \eqref{eq:lattice56} and
gives $\|{\bf1}_S-1/2\|_{\rm av}=1/2$. Hence by
\eqref{eq:width54},
\[
             \mathcal W_\nu({\bf1}_S)\ge c/4-c/8=c/8.
\]

\proofstep{Conclusion}
Apply Proposition~\ref{prop:signs56}
with $c_0=c/8$ and its $\kappa,B$.
Then all conditions in
Hypothesis~\ref{hyp:hard54} hold with
\[
                   K_0=\max(1,2\sqrt M,2B/\kappa).
\]
This constant depends only on $c$ and
the original choice of $M$. As $m$ was
arbitrary the required $n$ are unbounded.
Now use Theorem~\ref{thm:hard54} and
Corollary~\ref{cor:transfer54}.
\end{proof}

\subsubsection{Comparison with separation for unrestricted matrices}

A sufficient stronger assumption is the
following power estimate. For some $a>0$,
for every $\epsilon>0$ and arbitrarily
large $l$, suppose that for every pair
of integer matrix tests $g_j$ on
$\{0,1\}^{k_j}\times\{0,1\}^l$ with $k_j$ auxiliary coordinates there is
an $X$ satisfying
\[
      m_s(X)\ge a,\qquad
      a\,m_{g_j}(X)\le\epsilon+(k_j/l)^a
                                    \quad(j=1,2).
\]
Here $a\le1$ follows from the swap bound.
Use $c=a$, $\epsilon=a^3/256$ and any
$\eta>0$ with $\eta^a\le\epsilon$.
Taking $W$ with no auxiliary coordinates and $G$ with $k_*$ gives \eqref{eq:two57}. Definition~\ref{def:testnd} fixes the tests, and Lemma~\ref{lem:inttestsnd}(4) carries out this step in full.
The test $W$ has integer entries, with
no need to divide by $\sqrt{|A|}$.

Theorem~\ref{thm:two57} in fact uses only
the permutations explicitly constructed in
its proof. The obstructions in
Theorems~\ref{thm:bounded16} and
\ref{thm:parameter18} concern families of
unrestricted matrix tests and subspaces
of limited multiplicity or with limited
parameterizations. They do not decide
\eqref{eq:two57} in the general ranked
module. Conversely, a proof of the two-test
estimate alone would suffice for this grid
comparison, without any statement about
arbitrary matrix tests.

\paperpart{Flags, volumes and exchange inequalities}\label{part:flags}

\section{Coordinate exchanges and nested tests}\label{sec:grp19}

\sectionopening{In this section, we reduce the two-test estimate of
Hypothesis~\ref{hyp:two57} to the existence of single bounded flags on
nested sets of binary coordinates. Subsection~\ref{sec:tail58} bounds the second
moment of a coordinate exchange by its first moment
(Theorem~\ref{thm:tail58}). Subsection~\ref{sec:quot59} uses this first
moment to extract one quotient on which several tests are small at once
(Theorem~\ref{thm:quot59}). Subsection~\ref{sec:dyad60} applies both
results on all scales of one flag (Proposition~\ref{prop:lower60}) and
passes to a limit ring (Theorem~\ref{thm:limit60}). The hypothesis on
the flags is reformulated in Section~\ref{sec:grp20}.}

\subsection{A first moment bound for coordinate exchanges}
\label{sec:tail58}

\sectionopening{In this subsection, we bound the loss in extracting a
separating submodule from an exchange of flags. A quadratic
displacement does not in general control a first moment from below
independently of the height range. We prove such a bound,
\eqref{eq:moment58}, at the natural scale under a sequence of local
conditions (Theorem~\ref{thm:tail58}). The proof applies the quadratic
estimate of Lemma~\ref{lem:dyadic58} twice, first to a flag and then to
its clipping relative to a second copy of that flag
(Lemma~\ref{lem:clip58}). The result is used in
Subsections~\ref{sec:quot59} and~\ref{sec:dyad60}.}

\subsubsection{Moving and repeating binary coordinates}

For a finite set $P$ of binary coordinates put
$\mathcal B(P)=\{0,1\}^P$. Use bounded flags
on $H^{\mathcal B(P)}$. An injection
$e:P\to R$ places a flag $Y$ on the coordinates
$e(P)$ inside $R$, denoted by $Y_e$.
Specifically, a cut requires the given
submodule condition on the $P$ coordinates for
every fixed choice of the other coordinates. The
result is a repetition and a reindexing.
It preserves the normalized joint law for
two flags placed by the same injection, as
well as sums and intersections of cuts.
For injections $e:P\to R$, $f:R\to Q$ we have
$(Y_e)_f=Y_{f\circ e}$.

To exchange $S\subseteq P$, compare two
placements by $e,f$ with
\[
            e(i)=f(j)\quad\Longleftrightarrow\quad
                            i=j\ \text{ and }\ i\notin S .
\]
Thus $e=f$ on $P\setminus S$ and
$e(S)\cap f(P)=\varnothing=e(P)\cap f(S)$.
Denote by $Z_Y(S)$ the difference
of the two heights with respect to their
normalized joint law, in the sense of
\S\ref{sec:geo48}. This is a notation for
a law. No simultaneous joint law for all
exchanges is assumed.

Reindexing the used coordinates and dropping
unused coordinates give the same law for any
such placements. Interchanging the two
copies makes it symmetric. Write
\[
    D_Y(S)=\big(\mathbb E Z_Y(S)^2\big)^{1/2},\qquad
    T_Y(S;b)=\mathbb E\big(Z_Y(S)-b\big)_+
                                   \qquad(b\ge0),
\]
where $u_+=\max(u,0)$. In particular
$D_Y(S)=\mathcal D(Y_e,Y_f)$ and
$2T_Y(S;0)$ is the normalized $d_1$
distance by symmetry. Also $D_Y(\varnothing)=0$ and
$T_Y(\varnothing;b)=0$ for $b\ge0$.

Write $x\simeq_q y$ for closeness with
shift $q\ge0$, meaning
\[
       x(t)\subseteq y(t-q),\qquad
       y(t)\subseteq x(t-q)\qquad(t\in\R).
\]
It suffices to require the inclusions almost
everywhere, taking left limits as in
\S\ref{sec:geo48}. They ensure that the
joint heights differ by at most $q$ almost
surely. Indeed, for each $t$ at which the
ranks are continuous the first inclusion
excludes the event that the first height
is above $t$ and the second below $t-q$.
Use a countable dense set of such $t$ and
the other inclusion. In particular
$\mathcal D(x,y)\le q$.

For two flags $x,y$ on $H^J$ let
$T(x,y;b)=\mathbb E(u-v-b)_+$ with
$u,v$ their joint heights in that order.
Then
\begin{equation}\label{eq:tail58}
       T(x,y;b)=\frac1{|J|}\int_\R
                         d(x(t):y(t-b))\,dt .
\end{equation}
This follows by integrating the indicator
of $v+b<t<u$, using the joint law at
continuity points of the two marginal
lengths.

If $x\simeq_q x'$ and $y\simeq_q y'$,
then
\begin{equation}\label{eq:close58}
                  T(x,y;b+2q)\le T(x',y';b).
\end{equation}
Indeed enlarge the first cut on the right
of \eqref{eq:tail58} to $x'(t-q)$ and
shrink the second to $y'(t-q-b)$, then
translate the integration variable. Also
$T(x,y;0)=\mathcal D_1(x,y)/2$ when the
means are equal, where $\mathcal D_1=d_1/|J|$.

\begin{lemma}\label{lem:ex58}
For $S,T\subseteq P$,
\begin{equation}\label{eq:square58}
       D_Y(S\mathbin\triangle T)^2
                             \le D_Y(S)^2+D_Y(T)^2 .
\end{equation}
For flags $Y,Y'$ on the same coordinates,
\[
            |D_Y(S)-D_{Y'}(S)|\le2\mathcal D(Y,Y').
\]
\end{lemma}

\begin{proof}
Use two available copies for each coordinate.
For a set $U$ place $Y$ using the second
copy exactly at the positions of $U$.
The distance between the placements for
$U,V$ is $D_Y(U\mathbin\triangle V)$.
Apply the quadrilateral inequality
\eqref{eq:quad48} to the four placements
for $\varnothing,S,S\mathbin\triangle T,T$
in this order, dividing by the common
length. The diagonals have equal lengths
and opposite sides have equal lengths,
giving \eqref{eq:square58}. For the second
claim use the triangle inequality on the
two placements for $Y$ and the corresponding
ones for $Y'$.
\end{proof}

\subsubsection{The quadratic estimate}

Fix an ordered subset $P_*\subseteq P$
of size $N=2^h$ with $h\ge0$ integral.
Let $P_j$ consist of its first $2^j$ coordinates,
$0\le j\le h$. Write $\sigma_j$ for the
permutation exchanging $P_{j-1}$ and the
other half of $P_j$ in order and fixing
all remaining coordinates, for $1\le j\le h$.

\begin{lemma}\label{lem:dyadic58}
Suppose $L\ge0$ and
\[
         D_Y(P_0)\le L,\qquad
         \mathcal D(Y,Y_{\sigma_j})\le jL
                                      \quad(1\le j\le h).
\]
Then
\begin{equation}\label{eq:dyadic58}
                   D_Y(P_j)\le18L\sqrt{2^j}
                                    \qquad(0\le j\le h).
\end{equation}
\end{lemma}

\begin{proof}
Put $d_j=D_Y(P_j)$. Exchange of the other
half of $P_j$ has displacement
$D_{Y_{\sigma_j}}(P_{j-1})\le d_{j-1}+2jL$
by Lemma~\ref{lem:ex58}. Hence
\[
        d_j\le\sqrt{d_{j-1}^2+(d_{j-1}+2jL)^2}
                    \le \sqrt2\, d_{j-1}+2jL
\]
using \eqref{eq:square58} and the Euclidean
triangle inequality. With $r=1/\sqrt2$ we obtain
\[
 2^{-j/2}d_j\le d_0+2L\sum_{i=1}^j ir^i
 \le L\left(1+2\sum_{i\ge1}ir^i\right)
 =L\left(1+\frac{2r}{(1-r)^2}\right)\le18L.
\]
\end{proof}

\subsubsection{Clipping one flag relative to another}

For two flags $x,y$ on $H^J$ and $a\ge0$
let
\[
     C_a(x,y)(t)=
                  (x(t)+y(t+a))\cap y(t-a).
\]
This is also $(x(t)\cap y(t-a))+y(t+a)$,
since $y(t+a)\subseteq y(t-a)$. It is a
bounded flag, and
$C_a(x,y)\simeq_a y$. If $y\simeq_q z$
then
$C_a(x,y)\simeq_q C_a(x,z)$, by monotonicity
in both arguments and the inclusions at
shift $q$. For flags $x,y$ on $H^{\mathcal B(P)}$ and every injection $e:P\to R$ of sets of binary
coordinates, $C_a(x_e,y_e)=C_a(x,y)_e$.

\begin{lemma}\label{lem:clip58}
One has
\begin{equation}\label{eq:clip158}
          \mathcal D_1(C_a(x,y),x)
                         =T(x,y;a)+T(y,x;a).
\end{equation}
If $b\ge0$, $u>0$, $0\le q\le u$,
$y\simeq_q z$, and $T(x,y;b)=T(y,x;b)=T_b$,
then
\begin{equation}\label{eq:clip258}
          \mathcal D(C_{b+u}(x,y),C_{b+u}(x,z))^2
                                     \le4q^2 T_b/u.
\end{equation}
\end{lemma}

\begin{proof}
At each $t$ the intersection of the cut
of $C_a(x,y)$ with $x(t)$ is
$x(t)\cap y(t-a)$. The two deficits are
therefore $d(x(t):y(t-a))$ and
$d(y(t+a):x(t))$. Integrating each and
using \eqref{eq:tail58} proves
\eqref{eq:clip158}.

For the second claim put $a=b+u$ and
$y^\pm(t)=y(t\mp q)$. Both $y,z$ are
between $y^-$ and $y^+$ cutwise. Thus
both clipped flags lie between
$C_a(x,y^-)$ and $C_a(x,y^+)$. At a
given height their sum lies in the larger
one and their intersection contains the
smaller one. Their $\partial$ distance
is at most the difference of these two
enclosing lengths. Integrate and divide
by $|J|$. By the two deficit formulas just
proved, now taking their difference to
compute length relative to $x(t)$, the
resulting bound for $\mathcal D_1$ is
\begin{align*}
      &T(y,x;a-q)-T(y,x;a+q)\\
      &\qquad{}+T(x,y;a-q)-T(x,y;a+q).
\end{align*}
For a height difference $v$ use
\[
             (v-a+q)_+-(v-a-q)_+
                        \le 2q(v-b)_+/u .
\]
Indeed below $a-q$ the left side vanishes.
Between $a-q$ and $a+q$ the two sides
are affine since $a-q\ge b$, and the
inequality holds at both endpoints. Above
$a+q$ the left side remains $2q$.
Thus $\mathcal D_1\le4qT_b/u$.
Since $C_a(x,y)\simeq_qC_a(x,z)$, their joint heights
differ by at most $q$, so
\[
 \mathcal D(C_a(x,y),C_a(x,z))^2\le q\,\mathcal D_1(C_a(x,y),C_a(x,z))
   \le4q^2T_b/u .
\]
This proves \eqref{eq:clip258} without
using a joint law for three flags.
\end{proof}

\subsubsection{Integration of the tail estimate}

\begin{theorem}\label{thm:tail58}
Use $P_*,P_j,\sigma_j$ as above.
Assume $L>0$ and
\begin{enumerate}
\item the two placements of $Y$ exchanging
$P_0$ are close with shift $L$,
\item $Y_{\sigma_j}\simeq_{jL}Y$ for
$1\le j\le h$.
\end{enumerate}
Write $B=18L\sqrt N$ and $T(b)=T_Y(P_*;b)$.
Then
\begin{equation}\label{eq:step58}
       T(2b+4u)\le\frac{B^2 T(b)}{4u^2} \qquad(b\ge0,\ u\ge B/2)
\end{equation}
and
\begin{equation}\label{eq:moment58}
         D_Y(P_*)\le B,\qquad
         D_Y(P_*)^2\le16 B T(0).
\end{equation}
The constants are independent of the
remaining coordinates and of the height range.
\end{theorem}

\begin{proof}
\proofstep{The quadratic bound}
The quadratic upper bound follows at
once from Lemma~\ref{lem:dyadic58}.

\proofstep{The clipped flag}
To prove \eqref{eq:step58}, add a new
copy of the $P_*$ coordinates. Let $y$ be the
original placement of $Y$ and $x$ the one
using the new coordinates in place of $P_*$,
on the enlarged set of coordinates. Thus
$T(x,y;b)=T(y,x;b)=T(b)$.
For $b\ge0$, $u\ge B/2$ form $Z=C_{b+u}(x,y)$.
We apply Lemma~\ref{lem:dyadic58} to $Z$
on the \emph{original} $P_*$ coordinates.

\proofstep{Hypotheses of Lemma~\ref{lem:dyadic58} for $Z$}
The flag $x$ ignores these original coordinates.
Under $\sigma_j$ it is unchanged and the
second argument $y$ of the clipping
changes by a shift at most $jL$. For an
exchange of $P_0$, add one further coordinate
and compare the two placements using the
original first coordinate and this additional coordinate,
respectively. The first arguments $x$ in
the two placements coincide, and the
two placements of $y$ are close with shift
$L$. All these shifts are at most $u$,
since
\[
 h2^{-h/2}\le\sum_{j\ge1}j2^{-j/2}
   =\frac{2^{-1/2}}{(1-2^{-1/2})^2}=4+3\sqrt2<9 .
\]
Thus \eqref{eq:clip258} verifies the
hypotheses of Lemma~\ref{lem:dyadic58}
for $Z$ with $L$ replaced by
$2L\sqrt{T(b)/u}$. We obtain
\[
                     D_Z(P_*)^2\le4B^2 T(b)/u .
\]

\proofstep{The tail recursion}
On the other hand $Z\simeq_{b+u}y$. Use
\eqref{eq:close58} on the two placements
exchanging the original $P_*$ coordinates. As
$y$ ignores the added copy, this gives
\[
       T(2b+4u)\le T_Z(P_*;2u)
                  \le D_Z(P_*)^2/(16u)\le B^2 T(b)/(4u^2).
\]
The middle inequality uses
$(v-2u)_+\le (v_+)^2/(8u)$ and
$\mathbb E\big[(Z_Z(P_*)_+)^2\big]=\tfrac12D_Z(P_*)^2$,
by symmetry of the law of $Z_Z(P_*)$.

\proofstep{The first moment}
In particular $T(s)\le4B^2T(0)/s^2$ for
$s\ge2B$, by taking $b=0$ and $u=s/4$.
Finally integrate $(v-b)_+$ in $b$ and
use symmetry again, obtaining
\[
        D_Y(P_*)^2=4\int_0^\infty T(b)\,db
         \le4T(0)\left(2B+\int_{2B}^\infty
                              \frac{4B^2}{b^2}\,db\right)
         =16B T(0).
\]
This proves \eqref{eq:moment58}.
\end{proof}

\subsection{Selecting a single quotient for several tests}
\label{sec:quot59}

\sectionopening{In this subsection, we extract from a flag a single
submodule on which the swap deficit is large and the deficits of
several tests are small at once (Theorem~\ref{thm:quot59}). The first
moment from Theorem~\ref{thm:tail58} may be small compared with the
full height range of the flag. We therefore use only an interval of
heights of prescribed length $2a$ and one value $t$ of its center,
through the clipping $C_a$ of Lemma~\ref{lem:clip58}. We continue with
the complete ring of Subsection~\ref{sec:cell41}. The theorem is
applied in Proposition~\ref{prop:lower60}.}

\subsubsection{The extraction estimate}

Let $Y$ be a bounded flag on the binary coordinates $P$.
Distinguish a subset $A\subseteq P$ as
the main coordinates. A test $g_j$ is a rational
matrix acting on the coordinates indexed
by $\mathcal B(B_j)\times\mathcal B(A)$
for $B_j\subseteq P\setminus A$.
The different $B_j$ may overlap. Say
that $g_j$ lowers $Y$ by at most $q_j\ge0$
when, acting identically on the other coordinates,
\begin{equation}\label{eq:lower59}
                  g_jY(t)\subseteq Y(t-q_j)\qquad(t\in\R).
\end{equation}
This condition is one-sided, and does not
require $g_j$ invertible. The auxiliary
coordinates in the final normalized deficit of
$g_j$ are $B_j$.

\begin{theorem}\label{thm:quot59}
Suppose a finite family of tests satisfies
\eqref{eq:lower59} and $a,c,\epsilon>0$
satisfy
\begin{equation}\label{eq:choice59}
\begin{split}
        T_Y(A;0)-2T_Y(A;a)&\ge4ac,\\
        \sum_j\big(q_j+2T_Y(B_j;0)\big)&\le ac\epsilon .
\end{split}
\end{equation}
Then there is an admissible
$X\subseteq H^{\mathcal B(A)}$ with
\[
                       m_s(X)> c,\qquad
                       \sum_j m_{g_j}(X)<\epsilon .
\]
Here $s$ exchanges two copies of the main
coordinates and the normalized deficits are as
in \S\ref{sec:swap55}.
\end{theorem}

\begin{proof}
\proofstep{The clipped flag}
Write $U=\mathcal B(A)$, $I=\mathcal B(P)$
and $M=|I|$. Add one extra copy of the
main coordinates, indexing the whole by $U\times I$.
Let $y$ be the original placement of $Y$
on the $P$ coordinates, and $x$ the placement
using the extra copy in place of $A$.
Thus $y(t)=Y(t)^{[U]}$ and $x,y$ differ
by an exchange of $A$. Take
\[
  Z=C_a(x,y),\qquad E_t=Y(t+a),\qquad F_t=Y(t-a),\qquad
  w(t)=\frac{\ell F_t-\ell E_t}M .
\]
In particular $E_t^{[U]}\subseteq Z(t)
\subseteq F_t^{[U]}$. We have
\begin{equation}\label{eq:window59}
            \int_\R w(t)\,dt=2a.
\end{equation}
Indeed each weight contributes to the
difference for an interval of length
$2a$.

\proofstep{Upper bounds for the deficits}
For a rational matrix $g$ on $K\times U$
with any finite auxiliary set $K\ne\varnothing$,
write
\[
  p_g(V)=\frac{d(g V^{[K]}:V^{[K]})}
                          {|K||U|M}
      \qquad (V\subseteq H^{U\times I}),
\]
where $g$ leaves the $I$ coordinate
untouched.
We have $gE_t^{[K\times U]}\subseteq E_t^{[K\times U]}$ and
$gF_t^{[K\times U]}\subseteq F_t^{[K\times U]}$.
Consequently
\begin{equation}\label{eq:slip59}
           p_g(Z(t))\le w(t),\qquad
           p_g(Z(t))\le p_g(x(t)).
\end{equation}
For the first bound compute the deficit
inside $F_t^{[K\times U]}$ modulo
$E_t^{[K\times U]}$. For the second, after
repetition of all cuts, $gZ(t)$ lies in
$(gx(t)+E_t^{[K\times U]})\cap F_t^{[K\times U]}$.

For submodules $V,V',E'$ of a common module,
\[
 d(V+E':V'+E')\le d(V:V'),\qquad d(V\cap E':V'\cap E')\le d(V:V').
\]
Indeed the first
operation passes to a quotient, while for
the second the new quotient of the first
submodule by the intersection embeds into
the original one.

\proofstep{A lower bound}
For a lower bound use instead
\begin{equation}\label{eq:lowerclip59}
        p_g(x(t))\le p_g(Z(t))+
                      \frac{\partial(x(t),Z(t))}{|U|M}.
\end{equation}
This is the triangle inequality for
deficits, passing from $gx(t)$ to $x(t)$
through $gZ(t),Z(t)$, with repetitions
understood. The first term is bounded by
the deficit of $x(t)$ relative to $Z(t)$
by contraction under $g$, and the last
is the reverse deficit.

All functions
here are measurable and integrable.
Indeed the bounded flags have left-limit
representatives and constant extreme cuts,
and image, intersection and addition of
submodules are continuous for $\partial$.
The deficits in question vanish outside
a bounded interval.

\proofstep{The swap}
Take $K=U$ for the swap. Placing $x$ with
these further auxiliary coordinates and then
swapping them with its active $U$ coordinates
compares two placements of $Y$ exchanging
$A$. Thus \eqref{eq:tail58} gives
$\int_\R p_s(x(t))\,dt=T_Y(A;0)$.
By \eqref{eq:lowerclip59} and
\eqref{eq:clip158} we have
\begin{equation}\label{eq:sw59}
         \int_\R p_s(Z(t))\,dt\ge
                        T_Y(A;0)-2T_Y(A;a).
\end{equation}

\proofstep{The tests $g_j$}
For $g_j$ put $K=\mathcal B(B_j)$.
In addition to the repeated placement
$x^{[K]}$, take the placement $z$ of $Y$
that uses the new $K$ coordinates in place of
$B_j$ as well as the $U$ coordinates in place
of $A$. Then the two placements differ
by an exchange of $B_j$, and
$g_j z(t)\subseteq z(t-q_j)$ by
\eqref{eq:lower59}. Applying the same
triangle inequality with the intermediate
cuts $g_j z(t),z(t)$ gives
\[
     p_{g_j}(x(t))\le
        \frac{\partial(x(t)^{[K]},z(t))+
                    \ell z(t-q_j)-\ell z(t)}{|K||U|M}.
\]
Integrating the first term gives
$2T_Y(B_j;0)$ by symmetry. The second
integrates to $q_j$ as in \eqref{eq:window59}.
Together with \eqref{eq:slip59} this gives
\begin{equation}\label{eq:up59}
         \int_\R p_{g_j}(Z(t))\,dt\le q_j+2T_Y(B_j;0).
\end{equation}

\proofstep{Choice of the height}
By \eqref{eq:choice59}, \eqref{eq:window59},
\eqref{eq:sw59} and \eqref{eq:up59},
\[
 \int_\R\left(p_s(Z(t))-c w(t)-\epsilon^{-1}
 \sum_j p_{g_j}(Z(t))\right)dt
 \ge 4ac-2ac-ac=ac>0.
\]
Choose $t$ where the integrand is positive.
By \eqref{eq:slip59} necessarily $w(t)>0$
and
\[
       p_s(Z(t))>c w(t),\qquad
                     \sum_j p_{g_j}(Z(t))<\epsilon w(t).
\]

\proofstep{Realization in $H$}
Realize $F_t/E_t$ as an admissible
summand $V$ and take $\bar Z$ to be
$Z(t)/E_t^{[U]}$ in $V^{[U]}$. The length
of $V$ is $Mw(t)$. For $g=s$ and for $g=g_j$
with every $j$, we have
\[
        d(g\bar Z^{[K]}:\bar Z^{[K]})
                                =|K||U|M\,p_g(Z(t)).
\]
Indeed the quotient maps commute with
the rational matrices and the submodule
in the second argument already contains
the repeated kernel.

Choose a module
$R$ of length $1/(Mw(t))$ on fresh
positions, away from the supports of the
finite data and their matrices. By
Lemma~\ref{lem:equal41} and
\eqref{eq:tens41} take an isomorphism
$V\boxtimes R\to H$. Apply it to
$\bar Z\boxtimes R$ in all $U$ positions
to obtain $X$. By \eqref{eq:dtens41}
the deficits are multiplied by
$1/(Mw(t))$. The isomorphism commutes
with the test actions since it is the same
on each coordinate. Hence
$m_g(X)=p_g(Z(t))/w(t)$, proving both claims.
\end{proof}

\subsection{One family of tests on nested sets of coordinates}
\label{sec:dyad60}

\sectionopening{In this subsection, we reduce the hypothesis on the
coefficient ring to the existence of one bounded flag at a time
(Hypothesis~\ref{hyp:dyad60}); the ring may vary with the number of
coordinates. The key point is a lower bound \eqref{eq:half60} on all
sufficiently large smaller scales of the same flag, obtained from
Theorem~\ref{thm:tail58}; Theorem~\ref{thm:quot59} then gives the
submodules of Proposition~\ref{prop:lower60}. It is important here that
the submodule $X_j$ obtained at a fixed scale $j$ lies in
$H^{\mathcal B(A_j)}$, whose size does not depend on the top scale $J$.
This allows the passage to a limit ring in Theorem~\ref{thm:limit60}.}

\subsubsection{The flag condition}

Let $P_j=\{1,\ldots,2^j\}$ for each integer
$j\ge0$. For $j\ge1$ set
\[
      l_j=2^{j-1},\qquad A_j=P_j\setminus P_{j-1}.
\]
Use the natural ordering of the coordinates. Fix
a nonnegative integer $t_0$ and let
$\eta=2^{-t_0}$. Put $k_j=\lfloor\eta l_j\rfloor$
and let $B_j$ be the first $k_j$ coordinates of
$P_{j-1}$. Prescribe one permutation $G_j$
of $\mathcal B(B_j)\times\mathcal B(A_j)$
for each $j$. Write $W_j$ for the Walsh
matrix on $\mathcal B(A_j)$ and $\sigma_j$
for the exchange of $P_{j-1}$ with $A_j$.
On a larger set $P_J$ every test acts as
the identity on the remaining coordinates.

\begin{hypothesis}\label{hyp:dyad60}
There are constants $0<\alpha\le1$ and
$L\ge1$ such that for every $t_0$ and
sequence of prescribed permutations as
above there are arbitrarily large $J$
with the following property.
There are a complete ring $D_J$
as in \S\S\ref{sec:reg39} and \ref{sec:cell41}
on the same set of positions $\Omega$,
and a bounded flag $Y$ on the $P_J$ coordinates
over that ring such that
\begin{equation}\label{eq:far60}
                      D_Y(P_J)\ge\alpha\sqrt{2^J}
\end{equation}
and the following lowerings hold in the
sense of \eqref{eq:lower59}.
\begin{enumerate}
\item For $a,b\in\{0,1\}$, the elementary matrix $E_{ab}$ on
the first coordinate, sending the entry at $b$
to $a$ and all other entries to
zero, lowers $Y$ by at
most $L$.
\item For $1\le j\le J$, the matrices
$\sigma_j,W_j,G_j$ each lower $Y$ by at
most $jL$. For $\sigma_j$ this means its
permutation matrix acting on binary words.
\end{enumerate}
The height range of $Y$ may depend on
all the data.
\end{hypothesis}

\begin{lemma}\label{lem:lower60}
Under the first lowering condition the
two placements exchanging the first coordinate
are close with shift $L$. If $\sigma_j$
lowers by at most $jL$ then
$Y_{\sigma_j}\simeq_{jL}Y$.
\end{lemma}

\begin{proof}
For the first assertion index the two
copies of the coordinate by $b,a$, respectively.
An element in the first placement at
height $t$ has, for each fixed $a$, a
vector $v_a$ in $Y(t)$ with the first coordinate
indexed by $b$. To check membership in the
second placement at height $t-L$, fix $b$.
The required vector is
$\sum_a E_{ab}v_a$, where $E_{ab}$
is the indicated elementary matrix.
Each term belongs to $Y(t-L)$. Interchange
the two copies for the reverse inclusion.
The second claim holds because $\sigma_j$
is its own inverse.
\end{proof}

\subsubsection{Descent from the top scale}

\begin{proposition}\label{prop:lower60}
Given $\alpha,L$ in the indicated ranges
there are $0<c\le1$, $t_0\ge0$ and
$j_0\ge1$ independent of the ring and
permutations with the following property.
For this $t_0$, any $J\ge j_0$ and any
flag satisfying \eqref{eq:far60} and the
two lowering conditions, each
$j_0\le j\le J$ has an admissible
$X_j\subseteq H^{\mathcal B(A_j)}$ over
the same ring satisfying
\begin{equation}\label{eq:descend60}
       m_s(X_j)>c,\qquad
       m_{W_j}(X_j)+m_{G_j}(X_j)<c^2/128 .
\end{equation}
The swap in this formula uses just two
copies of the $l_j$ main coordinates.
\end{proposition}

\begin{proof}
\proofstep{Lower bounds at smaller scales}
Write $d_i=D_Y(P_i)$. By
Lemma~\ref{lem:lower60} we may use the
estimates of \S\ref{sec:tail58}. The
recursion in Lemma~\ref{lem:dyadic58}
and \eqref{eq:far60} give
\[
        \frac{d_j}{2^{j/2}}\ge
             \frac{d_J}{2^{J/2}}
                         -2L\sum_{i=j+1}^J i2^{-i/2}
             \ge\alpha/2
\]
for all sufficiently large $j\le J$,
since the infinite series converges.
For the rest of the proof put $l=l_j$ and
\[
                        d=\frac{\alpha^2}{4608L}.
\]
Apply \eqref{eq:moment58} with
$P_*=P_j$ inside the entire set of coordinates.
It gives
\[
         T_Y(P_j;0)\ge
            \frac{d_j^2}{16\cdot18 L\sqrt{2^j}}
          \ge \frac{\alpha^2\sqrt{2^j}}{1152 L}=4d\sqrt{2^j}.
\]

By the triangle inequality for
$\mathcal D_1$, exchanging first $P_{j-1}$
and then $A_j$,
\[
         T_Y(P_j;0)\le T_Y(P_{j-1};0)+T_Y(A_j;0).
\]
Also
\[
 |T_Y(P_{j-1};0)-T_Y(A_j;0)|\le jL.
\]
Indeed,
replace $Y$ by $Y_{\sigma_j}$ in the
exchange of $P_{j-1}$. Each of the two
placements changes by at most $jL$ in
$\mathcal D_1$, and $T$ at zero is half
their first distance. Correspondingly
\[
                 D_Y(A_j)\le18 L\sqrt l+2jL
\]
by \eqref{eq:dyadic58} and
Lemma~\ref{lem:ex58}. Since
$j/\sqrt{l_j}\to0$, these estimates give
simultaneously for all sufficiently large $j$
\begin{equation}\label{eq:half60}
       T_Y(A_j;0)\ge d\sqrt l,\qquad
       D_Y(A_j)\le20 L\sqrt l .
\end{equation}
The bounds are uniform in $J\ge j$.

\proofstep{The main coordinates}
Choose
\[
        K=\frac{200 L^2}{d},\qquad
        a=K\sqrt l,\qquad c=\frac d{8K},\qquad
        \epsilon=\frac{c^2}{128}.
\]
By symmetry and $(v-a)_+\le(v_+)^2/(4a)$,
\[
          2T_Y(A_j;a)\le \frac{D_Y(A_j)^2}{4a}
                        \le\frac{100L^2}K\sqrt l
                        =\tfrac12 d\sqrt l .
\]
The first line of \eqref{eq:choice59}
follows from \eqref{eq:half60}, since
$4ac=d\sqrt l/2$.

\proofstep{The tests}
Take $t_0$ so large that
$18L\sqrt\eta\le Kc\epsilon/2$. For
$j\ge t_0+1$, $k_j=\eta l=2^{j-1-t_0}$,
so $B_j=P_{j-1-t_0}$ and
\[
       2T_Y(B_j;0)\le D_Y(B_j)\le18L\sqrt{\eta l}.
\]
The first inequality is Cauchy--Schwarz
and symmetry. The two tests for $A_j$
are $W_j$ with no auxiliary coordinates and
$G_j$ with auxiliary coordinates $B_j$. Their total
contribution to the second line of
\eqref{eq:choice59} is at most
\[
        2jL+18L\sqrt{\eta l}
                     \le Kc\epsilon\sqrt l=ac\epsilon
\]
for all sufficiently large $j$. Choose
$j_0\ge t_0+1$ meeting this and all
preceding requirements. Now
Theorem~\ref{thm:quot59} gives
\eqref{eq:descend60} at each $j$.
\end{proof}

\subsubsection{Choosing the permutations once}

If a fixed ring $D$ works throughout
Hypothesis~\ref{hyp:dyad60}, then $D$
satisfies Hypothesis~\ref{hyp:two57}.
Indeed, for the $t_0$ and $c$ of
Proposition~\ref{prop:lower60}, if a
required permutation failed at any fixed
$j\ge j_0$, prescribe it at $j$ and
extend arbitrarily to the other indices.
Taking $J\ge j$ gives a contradiction
by \eqref{eq:descend60}. Here
$c^2/128\le c/8$. For varying rings we
will prove the needed consequence directly.

\begin{theorem}\label{thm:limit60}
Under Hypothesis~\ref{hyp:dyad60} there
exists a complete ring $D$ satisfying
\S\S\ref{sec:reg39} and \ref{sec:cell41}
and Hypotheses~\ref{hyp:hard54} and
\ref{hyp:smooth43}.
\end{theorem}

\begin{proof}
\proofstep{The prescribed permutations}
Fix $c,t_0,j_0$ and $\eta$ as above.
Take $M$ as in Theorem~\ref{thm:two57}.
For each $m\ge1$ put $n_m=Mm$ and choose
strictly increasing indices $j_m\ge j_0$
such that
\[
                     l_{j_m}\ge n_m2^{4n_m}.
\]
At $j_m$ prescribe the single permutation
of the proof of Theorem~\ref{thm:two57}
with $l=l_{j_m}$ and $n=n_m$, repeated
over the unused coordinates up to $k_{j_m}$.
At all other indices prescribe the identity.
The choices in the permutation packing
and the orderings are fixed at this stage.

\proofstep{The limit ring}
For these prescriptions choose
$J_1<J_2<\cdots$ as in Hypothesis~\ref{hyp:dyad60}. Form the rank
ultraproduct $D$ of the corresponding
rings $D_J$ along a nonprincipal ultrafilter
on the sequence. Thus a sequence of elements
represents zero precisely when its ranks
tend to zero along the ultrafilter. The
permutations of $\Omega$ act componentwise.
Lemma~\ref{lem:extend44} applies also to
this product.

To see this, representatives
automatically have a common countable
support by countability of the sequence.
Use the same proof with inverses,
idempotent corrections, and matrix units
chosen in the individual rings, in place
of constant matrix units. The common
copy of $\Q$ is faithful since every
nonzero rational has rank one at each
index. For disjoint supports of two
classes move the extra supports of their
representatives as in that lemma. The
individual conjugating units for a finite
list can be chosen off the prescribed
countable set at every index, hence give
such a unit in the product. Completeness
uses the same choice of representatives
Cauchy at each index, and the proof that
matrix ranks are ultralimits uses only
factorizations at the individual indices.
This verifies the ring and support
assertions.

\proofstep{The submodules over $D$}
Fix $m$ for the moment. At every sufficiently
late index $J$, Proposition~\ref{prop:lower60}
gives $X_{j_m}$ over $D_J$. Represent it
by an idempotent projection on the free
module with coordinates $\mathcal B(A_{j_m})$.
Use zero at earlier indices. The projection
size is fixed, so the sequence gives an
idempotent matrix over $D$. Let its image
be $X$.

Every required normalized deficit
is the limit of the corresponding deficits.
Indeed for a projection $P$ and a test $g$
the numerator is the difference of the
ranks of the juxtaposed matrix
$[P^{[K]},gP^{[K]}]$ and $P^{[K]}$, where
$P^{[K]}$ denotes repetition on its
auxiliary set $K$. This applies also to the
swap. Thus \eqref{eq:descend60} holds for
$X$ with non-strict inequalities. Removing
the unused auxiliary coordinates preserves the
deficit. In particular \eqref{eq:two57}
holds for the specific permutation needed
at $m$.

\proofstep{Conclusion}
The argument of Theorem~\ref{thm:two57}
now gives the data for $n_m$ with the same
$K_0$ for every $m$. The limit ring is
common to all these applications, proving
Hypothesis~\ref{hyp:hard54}. Apply
Theorem~\ref{thm:hard54} to finish.
\end{proof}

This construction gives no prescribed
embedding of an additional coefficient
algebra into $D$. To apply
Corollary~\ref{cor:transfer54} for such
an algebra one must also arrange the
specializations and the constant-space
bounds there.

\section{Weighted matrices and complete regular rings}\label{sec:grp20}

\sectionopening{In this section, we reformulate the flag hypothesis of
Section~\ref{sec:grp19}. Subsection~\ref{sec:weighted61} describes the
lowering conditions of Hypothesis~\ref{hyp:dyad60} by one list of
weighted matrices (Hypothesis~\ref{hyp:weighted61}) and compares the
exchange displacement with the distance from repeated flags
(Proposition~\ref{prop:dist61}, Corollary~\ref{cor:stable61}).
Subsections~\ref{sec:rel62} and~\ref{sec:op63} show that the complete
ring may be replaced by a system of subspaces with ranks: such a system
has complements (Theorem~\ref{thm:comp62}), and its graphs form a
complete regular ring (Proposition~\ref{prop:ring63}) which embeds into
a ring with all the assumptions of Subsection~\ref{sec:reg39}
(Theorem~\ref{thm:take63}, Corollary~\ref{cor:rank63}).}

\subsection{Weighted matrices and distance from repeated flags}
\label{sec:weighted61}

\sectionopening{In this subsection, we describe the lowering conditions
of Hypothesis~\ref{hyp:dyad60} by one finite list of matrices with
degrees, leading to Hypothesis~\ref{hyp:weighted61}. Proposition~\ref{prop:selector61}
realizes the characteristic-zero tests as blocks of the prescribed permutations.
We also give two
ways to verify the quadratic lower bound \eqref{eq:mass61}. One uses a
nearest repeated flag (Proposition~\ref{prop:dist61}); the other uses a
single flag on $H$ with a matrix algebra acting on it
(Lemma~\ref{lem:turn61}, Corollary~\ref{cor:stable61}).}

\subsubsection{A finite list with bounded total weight}

On a finite nonempty index set $I$ a
letter is a pair $(g,p)$ of an integer
matrix $g$ on $I$ and a positive integer $p$,
its degree. For $k\ge0$ a word
$(g_1,p_1)\cdots(g_k,p_k)$ gives the pair
$(g_1\cdots g_k,\,p_1+\cdots+p_k)$; for $k=0$ this is $(1,0)$.
For a finite list $\mathcal T$ put
\[
    \mathfrak m(\mathcal T)=
        \sum_{(g,p)\ \mathrm{obtained\ by\ words}}2^{-p},
\]
counting each pair once. Say the list
spans if for every $i,j\in I$ some word
has product the matrix unit $E_{ij}$.
A flag $Y$ on $H^I$ respects the list if
\[
                     gY(t)\subseteq Y(t-p)
               \quad ((g,p)\in\mathcal T,\ t\in\R).
\]
Then it respects every word by composition.

If $\sum_{(g,p)\in\mathcal T}2^{-p}\le1/2$,
counting even repetitions in the list,
then $\mathfrak m(\mathcal T)\le2$.
Indeed, counting all words separately
only enlarges the sum, giving the geometric
series with ratio at most $1/2$.

Take $N=2^J$, $I=\mathcal B(P_J)$,
$d=|I|=2^N$. For the data of
\S\ref{sec:dyad60} use the following list.
\begin{itemize}
\item Take the four elementary matrices
on the first coordinate with degree $5$.
\item Take $\sigma_j,W_j,G_j$ with degree
$j+5$ for $1\le j\le J$.
\item Include all $d^2$ matrix units on
$I$ with degree $2N+2$.
\end{itemize}
The last group ensures spanning. The sum
of $2^{-p}$ over the letters is at most
\[
             4\cdot2^{-5}+3\sum_{j\ge1}2^{-j-5}
                              +2^{2N}2^{-2N-2}
                       =15/32 .
\]
The first two groups give exactly the
needed lowerings with $L=6$, since
$j+5\le6j$. Thus the following sufficient
condition for Hypothesis~\ref{hyp:dyad60}
uses a fixed bound on word mass.

\begin{hypothesis}\label{hyp:weighted61}
There is a constant $\lambda>0$ such
that for arbitrarily large $J$, for each
spanning list on $I=\mathcal B(P_J)$
with $\mathfrak m(\mathcal T)\le2$, there
are a complete ring as in
\S\S\ref{sec:reg39} and \ref{sec:cell41}
on the given $\Omega$ and a bounded flag
$Y$ on $H^I$ respecting the list with
\begin{equation}\label{eq:mass61}
                       D_Y(P_J)^2\ge\lambda N .
\end{equation}
\end{hypothesis}

In fact, for each prescribed sequence it
suffices to have this assertion for the
lists just constructed and an unbounded
set of $J$ depending on the sequence,
with $\lambda$ common. Take
$\alpha=\min(1,\sqrt\lambda)$ in
Hypothesis~\ref{hyp:dyad60}. Theorem~\ref{thm:limit60}
then gives its conclusions. An assertion
about a flag in a module with only a rank
function would need a separate argument to
yield the required complete ring.

\subsubsection{The tests as blocks of the prescribed permutations}

The distinction between universal lists and the particular lists
above can be removed for the obstruction in characteristic zero.
We give one sequence $G_j$ for each fixed $t_0$. It uses only
a fixed number of the $k_j$ auxiliary binary coordinates once $j$ is large.
In particular the construction does not require $t_0=0$.

\begin{proposition}\label{prop:selector61}
There are absolute $m\ge1$ and $B>0$ with the following property.
For each fixed $t_0$ one can prescribe the sequence $G_j$ in
Hypothesis~\ref{hyp:dyad60} so that, for all sufficiently large $J$,
the list $\mathcal F_J$ consisting of
\begin{itemize}
\item the four matrix units on the first binary coordinate,
\item $\sigma_1,\ldots,\sigma_m$ and $\sigma_J,G_J$
\end{itemize}
satisfies, with $d=2^{2^J}$,
\[
              m_s(X)\le B\max_{F\in\mathcal F_J}m_F(X)
                     \qquad (X\subseteq k^d\otimes k^b)
\]
over every characteristic-zero field $k$ and every finite
multiplicity $b\ge1$. Here $s$ exchanges two copies of the
entire index set $I=\mathcal B(P_J)$.
\end{proposition}

\begin{proof}
Use the tests of Lemma~\ref{lem:signedgap32} and
Theorem~\ref{thm:balanced32}. They consist of a bounded number
of permutations, extended by identities, and one diagonal sign
which we may choose to be $(-1)^{w_1}$ at each word $w$, with $w_1$ the first binary coordinate.
Choose $r\ge1$ with $2^r$ at least the number of permutations,
and fix $m\ge1$ with $2^m\ge r$. At each $j>m$ with $k_j\ge r$
and $l_j\ge2$, assign the permutations at size $2^{l_j}$ to
distinct words $a$ on the first $r$ binary coordinates of $B_j$, using identities
at unused words. Write $U_a$ for the assigned permutation.
On $\mathcal B(B_j)\times\mathcal B(A_j)$ put
\[
                 G_j(a,c,x)=(a,c,U_a x)
\]
where $c$ comprises the other binary coordinates of $B_j$. This is a permutation
since it preserves the first two entries and is bijective on each
remaining fibre. Use identity permutations at all earlier levels.
For fixed $t_0$ the conditions hold eventually since
$k_j=\lfloor 2^{j-1-t_0}\rfloor$. Each choice is made at its own
level, independently of the eventual top level.

\proofstep{Recovering the separate tests}
Fix such a top level $J$ and put
$\beta=\max_{F\in\mathcal F_J}m_F(X)$.
Every position of $P_m$ is reached from position one by a product
of at most $m$ of the swaps $\sigma_1,\ldots,\sigma_m$.
Indeed at step $i$ the swap sends the first $2^{i-1}$ positions
onto the next $2^{i-1}$. By conjugation any matrix
unit on one binary coordinate of $P_m$ has defect at most $(2m+1)\beta$ by
\eqref{eq:submult18}. Each matrix unit $E_{ca}$ on the first
$r$ binary coordinates, extended by the identity, is a product of $r$ such
units and has defect at most $Q\beta$, where $Q=r(2m+1)$.
For any fixed selector $a$ we have the matrix identity
\[
           \sum_{c\in\{0,1\}^r} E_{ca}G_J E_{ac}
                        = I\otimes U_a .
\]
The rightmost unit annihilates the basis vectors whose first word
is not $c$ and changes the first word $c$ to $a$, and the leftmost restores $c$ after the
permutation. Here and below the two tensor factors index
$P_{J-1}$ and $A_J$, and the multiplicity is suppressed.
The recovered test therefore has defect at most
$2^r(2Q+1)\beta$. Conjugating by $\sigma_J$ gives $U_a\otimes I$
at an additional defect of at most $2\beta$.
The sign $(-1)^{w_1}$ is the difference of the two diagonal matrix
units, so it contributes at most $2\beta$ and its conjugate contributes at most
$4\beta$. Thus all required tests on each half have defects
at most $R\beta$ for $R=2^r(2Q+1)+4$.

\proofstep{Exchanging the two halves separately}
Put $n=2^{l_J}$, so $d=n^2$. On two copies of the index set
let $s_1$ exchange the two first halves and $s_2$ the two
second halves. The full exchange is $s_1s_2$. In computing
the defect of $s_1$ on $X^d$, fix the auxiliary second half.
The resulting $n$ identical summands each compute the ordinary
swap on the first factor with multiplicity $nb$, since the
original second half is untouched. The normalization is
$d^2 b=n\cdot n^2(nb)$, so this defect equals the normalized
first-factor swap defect. The same holds for $s_2$ after
reindexing. Theorem~\ref{thm:balanced32} at size $n$ bounds
each by $CR\beta$. The triangle inequality for displacements
of $X^d$ under these permutations gives the assertion with
$B=2CR$.
\end{proof}

\begin{corollary}\label{cor:selector61}
Use this sequence for fixed $t_0$. Suppose the rank system
satisfies the closure and rank conditions of
Theorem~\ref{thm:flagdecay33}, and for each distinguished $X$
the defects for $s$ and $\mathcal F_J$ can be approximated
simultaneously within $\delta$ by ordinary characteristic-zero
defects. For a flag of width $H$ satisfying the lowerings in
Hypothesis~\ref{hyp:dyad60} one has
\[
 D_Y(P_J)^2\le 16B(2B+1)J^2L^2+8(1+B)\delta H^2 .
\]
In particular exact approximation to arbitrary precision excludes
\eqref{eq:far60} for all sufficiently large $J$ at fixed $\alpha,L$,
regardless of the finite height range at each level.
\end{corollary}
\begin{proof}
Proposition~\ref{prop:selector61} gives
$m_s(X)\le B\max_{F\in\mathcal F_J}m_F(X)+(1+B)\delta$ by
comparison of the finite tuple. By Proposition~\ref{prop:distance18}
the distance to products is at most twice this bound. All matrices
in $\mathcal F_J$ lower by at most $JL$ since $J>m$.
Apply Theorem~\ref{thm:flagdecay33} to the full exchange,
which gives $D_Y(P_J)$ by definition. When approximation is
arbitrarily accurate, let $\delta$ decrease to zero at fixed
$J,Y$ and then use $J^2/2^J\to0$.
\end{proof}

For the particular weighted list above one may take $L=6$.
In the construction of Theorem~\ref{thm:layer65} take
$h=2N+2$ and $H=5h$. Its lower bound $D_*\ge\lambda N$,
$N=2^J$, is therefore incompatible even with errors
$\delta=o(1/N)$ for these prescribed permutations. Only the
original tests in $\mathcal F_J$ and the full swap need to be
compared, but the comparison must hold on all distinguished
subspaces used in the flag estimate. We have not established
it for the volume rank in \eqref{eq:rank65}.

For the determinant functions of Theorem~\ref{thm:tilt33} the same
obstruction holds directly for this particular weighted list.
Indeed every member of $\mathcal F_J$ has degree at most $J+5$
for $J>m$. A lattice respecting the list thus satisfies
$t^{J+5}FL\subseteq L$ for every $F\in\mathcal F_J$, where $L$
here denotes the lattice. Proposition~\ref{prop:selector61} and
Proposition~\ref{prop:distance18} give the ordinary rank inequality
with constant $2B$ for this list. The proof of
Theorem~\ref{thm:tilt33} uses only that inequality, the preservation
of products by inclusion, and the weighted lattice inclusions.
In particular its kernel estimate uses
$S^p(FX+X)\subseteq X$ and requires no inverse of $F$.
Applying it with $p=J+5$ gives
\[
           \frac1d\sum_{k\ge0}v_L(k)\le
                         4B(2B+1)(J+5)^2 .
\]
This is $o(N)$, ruling out the required growth for these
functions without any assumption about the other distinguished
subspaces.

\begin{corollary}\label{cor:sparse61}
Fix the indices $j_m$ and all the permutations there as in the proof
of Theorem~\ref{thm:limit60}. At the remaining levels use the
permutations of Proposition~\ref{prop:selector61}. For large $J$ let
$i$ be the last remaining level at or below $J$, and set
\[
 g=J-i,\qquad B_J=(B+2)2^g-2,\qquad
 \mathcal E_J=\mathcal F_i\cup\{\sigma_{i+1},\ldots,\sigma_J\},
\]
extending every test by the identity on later binary coordinates. Then
$g\le J/(4M)$ and the bounds of Proposition~\ref{prop:selector61}
and Corollary~\ref{cor:selector61} hold at size $2^{2^J}$ with
$\mathcal E_J,B_J$ in place of $\mathcal F_J,B$.
In particular arbitrary precision still excludes \eqref{eq:far60}
at all sufficiently large levels.
\end{corollary}
\begin{proof}
Since $2^{j_m-1}\ge Mm\,2^{4Mm}$, at most $J/(4M)$ indices
$j_m$ lie below or at $J$. This bounds the final run of selected
indices and shows that $i$ tends to infinity. Thus the proposition
applies at $i$, since it uses no earlier prescribed permutation.

For the induction from level $a-1$ to $a$, write
$n=2^{2^{a-1}}$. Let $\beta$ bound the defects of the tests
through level $a$ in the displayed list on any ordinary subspace
$X\subseteq k^n\otimes k^n\otimes k^b$. If the constant at
$a-1$ is $C$, the first-half exchange $s_1$ on $X^{n^2}$ contributes
at most $C\beta$. Indeed grouping the second factor into the
multiplicity leaves all earlier normalized defects unchanged,
and repeating over the auxiliary second factor gives precisely
the normalization in Proposition~\ref{prop:selector61}.
Let $T$ interchange the halves in both copies. The auxiliary
interchange preserves $X^{n^2}$, so $T$ has defect
$m_{\sigma_a}(X)\le\beta$. The second-half exchange is $Ts_1T$.
The product inequality therefore bounds the full exchange
$s_1Ts_1T$ by $(2C+2)\beta$. Iterating from $B$ gives $B_J$.

Every test used lowers by at most $JL$. The proof of
Corollary~\ref{cor:selector61} now applies verbatim at fixed $J$.
After letting the error tend to zero the squared bound is
$O_L(J^2 2^{J/(2M)})=o(2^J)$ since $M\ge3$.
\end{proof}

For $H=O(N)$ the same conclusion follows if
$\delta=o(2^{-g}/N)$, by the error term in
Corollary~\ref{cor:selector61}. Choosing the $j_m$ nonconsecutively
from the outset is permitted by their lower bounds and gives
$g\le1$. The determinant estimate above also carries over with
$B_J$ in place of $B$, since every test used has degree at most
$J+5$. Its right hand side is again $o(N)$.

This alternative prescription is allowed by the universal quantifier
in Hypothesis~\ref{hyp:dyad60}. Proposition~\ref{prop:lower60}
still gives \eqref{eq:descend60} at every required $j_m\le J$,
which is all the limit argument uses from the permutations.
The obstruction concerns this alternative prescription under the
stated comparison assumptions. It does not exclude flags satisfying
only the original prescription with identities at all unused levels.

\begin{proposition}\label{prop:joint61}
Fix $\alpha,L$ and take $c,t_0,\eta$ as in the proof of
Proposition~\ref{prop:lower60}. One can choose a single sequence
of permutations for which both of the following hold.
\begin{enumerate}
\item At every selected level $j_m\le J$ the conclusion
\eqref{eq:descend60} holds for the packed permutation of
Theorem~\ref{thm:two57} whenever the flag satisfies
\eqref{eq:far60} and the prescribed lowerings.
\item At every sufficiently large top level $J$, the ordinary
rank bound of Proposition~\ref{prop:selector61} holds with an
absolute constant for the actual prescribed tests there.
\end{enumerate}
Thus the first assertion retains the limit argument of
Theorem~\ref{thm:limit60} if such flags exist for arbitrarily
large $J$. The second gives the obstruction of
Corollary~\ref{cor:selector61} with a constant independent of
the gaps between selected levels.
\end{proposition}

\begin{proof}
Choose $M$ with $3/M\le\eta/2$. At $j=j_m$ the packing uses
at most $3l_j/M\le k_j/2$ binary coordinates once $j\ge t_0+2$.
Put these coordinates immediately after the first binary coordinate of $B_j$,
extending the packed permutation $R_j$ by identities on the
rest of $B_j$ except for that first coordinate. At other levels let
$R_j$ be the identity. Use the next $r$ binary coordinates after the first
as the selector word for the permutations $U_a$ in the proof
of Proposition~\ref{prop:selector61}. These coordinates may overlap
those used by the packing. Indeed, writing $z$ for the remaining coordinates
of the argument after the first binary coordinate, including the main word, prescribe
\[
 G_j(0,z)=(0,R_jz),\qquad
 G_j(1,a,u,x)=(1,a,u,U_a x).
\]
Here $x$ is the main word and $u$ contains the auxiliary binary coordinates
after $a$. The branches are bijections of disjoint fibres.
Use identities at the finitely many early levels before
$k_j\ge r+1$ and $l_j\ge2$, and start the selected sequence
sufficiently late as specified below.

\proofstep{Recovery before taking the quotient}
With $E_{ab}$ acting on the first binary coordinate, the packed test repeated
over that coordinate is
\[
             I_2\otimes R_j=\sum_{b=0}^1 E_{b0}G_jE_{0b}.
\]
On each basis vector only the summand indexed by its first binary coordinate is nonzero.
By \eqref{eq:lower59} each summand lowers by at most $(j+2)L$,
and so does the sum since the target is a submodule.
Use this test and $W_j$ in Theorem~\ref{thm:quot59}.
The estimates through \eqref{eq:half60} use only the matrix
units on the first binary coordinate, the swaps and the displacement bound. The only change
in the final estimate for \eqref{eq:choice59} is
\[
 (2j+2)L+18L\sqrt{\eta l_j}\le Kc\epsilon\sqrt{l_j}.
\]
Indeed the second term already consumes at most half the right
side, and $(2j+2)L/\sqrt{l_j}\to0$. Thus one increases only
$j_0$ before choosing the $j_m$, retaining $c,t_0$ and
$\epsilon=c^2/128$. Removing the repeated auxiliary binary coordinates
multiplies numerator and denominator by the same factor in
the reverse operation. This proves the first assertion without
any loss in the deficit threshold.

\proofstep{Recovery in ordinary rank}
Use $r+1$ binary coordinates in the matrix-unit argument of
Proposition~\ref{prop:selector61}, increasing the fixed number $m$
of small swaps so that the initial segment $P_m$ contains these coordinates.
For $w=(1,a)$ the sum
\[
             \sum_{v\in\{0,1\}^{r+1}} E_{vw}G_J E_{wv}
                         = I\otimes U_a
\]
uses only the second branch, even at a packed level.
The preceding proof therefore applies with $r$ replaced by
$r+1$ in its defect bounds. The sign and the two half exchanges
are unchanged. This proves the second assertion.
\end{proof}

One may instead keep identities at all unselected levels.
The first assertion still holds, but the second argument then
gives a uniform bound only at selected top levels. The existence
quantifier for $J$ alone does not ensure any such top levels.

\begin{theorem}\label{thm:triple61}
In Proposition~\ref{prop:joint61} one can arrange that at every
sufficiently large selected level $j\le J$ there is an admissible
$X_j$ on the main words for which
\[
               (m_s(X_j),m_{W_j}(X_j),m_{G_j}(X_j))
\]
has distance at least $\delta_0>0$ in the maximum norm from the
closed convex hull of all ordinary characteristic-zero triples
for these same matrices, with arbitrary finite multiplicity.
Here $G_j$ is the actual two-branch permutation. The number
$\delta_0$ depends only on $\alpha,L$. The conclusion assumes
the flag and lowerings in the first assertion of that proposition.
It still holds with identities at the unselected levels.
\end{theorem}

\begin{proof}
\proofstep{An inequality on three ordinary defects}
Include among the $U_a$ the translation $T$ by the first binary
basis vector $e$ on the main words, increasing the absolute $r$
if necessary. In the normalization of \S\ref{sec:swap55},
\[
           m_{G_j}(X)=\tfrac12 m_{R_j}(X)
                       +2^{-r-1}\sum_a m_{U_a}(X).
\]
Indeed the repeated submodule splits across the two branches,
then across the selector words on the second branch. Images
and intersections split along the same summands, and unused
binary coordinates repeat identical contributions. This identity requires
only additivity on direct sums. In particular
$m_{U_a}(X)\le2^{r+1}m_{G_j}(X)$ for every $a$.

Write $W=W_j$ and $Z_{uu}=(-1)^{u\cdot e}$ for the balanced
diagonal sign. Since $(WT)_{uv}=(-1)^{u\cdot(v+e)}$,
$Z=WTW^{-1}$. Thus \eqref{eq:motion55} and the product
inequality give $m_Z\le 2m_W+m_T$. The permutation list
and $Z$ are the tests in the proof of Theorem~\ref{thm:balanced32}.
Consequently every ordinary triple $(x,y,z)$ in the stated order
satisfies
\[
           x\le A(y+z),\qquad A=\max\{1,2^{r+1}C\},
\]
where $C$ is the constant there. This closed linear inequality
persists under convex combinations and limits. Only this use
of Theorem~\ref{thm:balanced32} requires ordinary subspaces.

\proofstep{One quotient for both tests}
Keep $d,K,c$ from the proof of Proposition~\ref{prop:lower60}
and set
\[
       \epsilon_*=\min\{c^2/128,c/(2A)\}.
\]
Choose $t_0$ before the packing so large that
$36L\sqrt\eta\le Kc\epsilon_*/2$, then choose $M$ as in
Proposition~\ref{prop:joint61}. At a selected level take the
three tests $W_j,G_j,I_2\otimes R_j$ in Theorem~\ref{thm:quot59}.
The latter two may both use $B_j$. Counting its contribution
twice, the total defect is at most
\[
 (3j+2)L+36L\sqrt{\eta l_j}
                      \le Kc\epsilon_*\sqrt{l_j}
\]
for all sufficiently large $j$. The first condition of
\eqref{eq:choice59} is unchanged. Hence the same $X_j$ has
$m_s>c$ and the sum of all three test defects less than
$\epsilon_*$. This retains the packed conclusion and gives
$x-A(y+z)>c/2$ for the displayed triple of the theorem.
Changing all three coordinates by at most
$\delta_0=c/(2(1+2A))$ cannot bring it into the ordinary
half-space. All choices precede the choice of $J$.
\end{proof}

In particular one may fix a single sufficiently late selected
$j$ and use it for every available top level $J\ge j$. The
three matrices then have fixed sizes. The separated inequality
$x-A(y+z)\ge c/2$ persists for any coordinatewise limit of
these triples, including the rank limit of the corresponding
projections in Theorem~\ref{thm:limit60}. This test of ordinary
approximation involves only one extracted submodule per flag
and no bound on the height range. It does not establish such
approximation for abstract ranks.

\paragraph{Four matrix ranks and a direct volume test.}
For an index set of size $n$ and an auxiliary set of size $b_g$
write $P^{[b_g]}$ for the block repetition of an $n$ by $n$
matrix $P$. Define
\[
 \rho_0(P)=\frac{\rank P}{n},\qquad
 \rho_g(P)=
 \frac{\rank[\,P^{[b_g]}\ \ gP^{[b_g]}\,]}{nb_g}.
\]
The rank of the identity on one coefficient coordinate is one.
Thus for ordinary blocks of size $b$ the matrix ranks in these
formulas are ordinary ranks divided by $b$. For $X=\operatorname{im}P$,
the two block images sum to $X^{[b_g]}+gX^{[b_g]}$, whence
$m_g(X)=\rho_g(P)-\rho_0(P)$. This identity uses no idempotence.

For the projection onto the submodule in
Theorem~\ref{thm:triple61} take $n=2^{l_j}$ and
$(b_s,b_{W_j},b_{G_j})=(n,1,2^{k_j})$. With $A$ as there,
\[
 \rho_s+(2A-1)\rho_0-A\rho_{W_j}-A\rho_{G_j}>c/2.
\]
On every ordinary block substitution for the same $n^2$ entries
the expression is nonpositive, since the three-defect inequality
applies to its image. Hence the four normalized ranks cannot be
simultaneously approximated within $c/(8A)$, by the sum $4A$
of the absolute coefficients. The matrix expressions are linear
in the entries, and their sizes are fixed once $j$ is fixed.
Conjugating the coefficient blocks simultaneously by a change
of basis preserves all four ranks, since it commutes with the
scalar tests.

The representation in Corollary~\ref{cor:layer65} does not
require lifting this projection back to a distinguished graph.
There is a separate test directly on the volume, with sizes
now depending on the top level.

\begin{proposition}\label{prop:volumetest61}
Use the weighted list of this subsection with the permutations of
Proposition~\ref{prop:selector61}, and assume the volume rules
and \eqref{eq:merge64} with $D_*\ge\lambda N$ for fixed
$\lambda>0$, $N=2^J$. Put $d=2^N$, $h=2N+2$, $w=4h$.
List the tests of $\mathcal F_J$ as $F_1,\ldots,F_q$ and form
$Q=\operatorname{diag}(F_1,\ldots,F_q)$ on $q$ copies.
For all sufficiently large such $J$ there is a distinguished
$X\subseteq V^d$ in Lemma~\ref{lem:rank65} for which, writing
$B$ as in Proposition~\ref{prop:selector61},
\[
 m_s(X)-qB\,m_Q(X)>\frac{\lambda N}{400h^2}.
\]
Thus three normalized volume values already violate an inequality
valid for every ordinary characteristic-zero subspace.
\end{proposition}

\begin{proof}
For $g=s,Q$ let $b_s=d$, $b_Q=q$, and define
\[
 R_0=\frac{\nu(\widetilde X)-\nu(\mathcal Z^d)}{wd},
 \qquad
 R_g=\frac{\nu(\widetilde X^{[b_g]}+
            g\widetilde X^{[b_g]})-\nu(\mathcal Z^{db_g})}{wdb_g}.
\]
The sum contains $\mathcal Z^{db_g}$ and lies in
$\mathcal C^{db_g}$ since the matrices are integral. It is
the preimage of the sum of the two images in the quotient.
By \eqref{eq:rank65}, $m_g=R_g-R_0$. Equivalently the common
baseline $\nu(\mathcal Z)/w$ cancels in each difference.
By direct sums $q m_Q=\sum_i m_{F_i}$, so ordinary subspaces
satisfy $m_s\le qB m_Q$ by Proposition~\ref{prop:selector61}.

Put $e=\lambda N/(400h^2)$. If every distinguished $X$
satisfied $m_s\le qB m_Q+e$, then
\[
 D(X)\le 2m_s(X)\le 2qB\max_i m_{F_i}(X)+2e
\]
by Proposition~\ref{prop:distance18}, whose coordinate kernels
and images are distinguished by Lemma~\ref{lem:rank65}.
Use Theorem~\ref{thm:flagdecay33} with $K=2qB$ on the flag
of Theorem~\ref{thm:layer65}. Its width is at most $5h$ and
each test lowers by at most $J+5$. Hence
\[
 \lambda N\le 8K(K+1)(J+5)^2+8e(5h)^2
             =8K(K+1)(J+5)^2+\lambda N/2,
\]
impossible for large $J$ since $q,B$ are bounded. This proof
uses neither the representation of the cuts nor the realization
of any quotient as a summand.
\end{proof}

In fact only three evaluations of the original function $v$
are needed. Present $\widetilde X=X(P,S)$ as in \eqref{eq:cut64}.
For $g=0,s,Q$ take $b_0=1$ and write $P_b=P^{[b]}$,
$S_b=S^{[b]}$ with $b=b_g$. Set
\[
       M_g=\begin{pmatrix}P_b&gP_b\\ S_b&0\\0&S_b\end{pmatrix}.
\]
These matrices are full. For prescribed values $(u,v_1,v_2)$
first solve $S_b y=v_2$ by a right inverse, then solve
$(P_b x,S_b x)=(u-gP_b y,v_1)$ by the repeated right inverse
of the stack. The top row subject to the last two equations
with $v_1=v_2=0$ presents exactly the sum in $R_g$, or
$\widetilde X$ for $g=0$. Proposition~\ref{prop:measure64}
subtracts $2b\,v(S)$ in every case. Hence
\[
                m_g(X)=
       \frac{v(M_g)/b_g-v(M_0)}{wd}\qquad(g=s,Q).
\]
The common presentation matters. The proposition gives an
existential choice of $P,S$ and no uniform bound on the number
of auxiliary variables in that choice.

\begin{theorem}\label{thm:threevol61}
Increase $B$ to at least one if necessary and put $D=qB$.
For a function $f$ on the three matrices above set
\[
 \mathcal L(f)=\frac{f(M_s)}d+(D-1)f(M_0)-D\frac{f(M_Q)}q .
\]
The inequality $\mathcal L(f)\le0$ holds in each of the following
models, allowing a common positive rescaling.
\begin{enumerate}
\item Use ordinary ranks after substituting arbitrary common
characteristic-zero blocks for the entries of $P,S$, with each
target coordinate expanded to the same size $a$. Form the three
matrices from these substituted arrays, letting the scalar tests
act identically on the added coordinates.
\item Over the valued field of Proposition~\ref{prop:detlayer33},
make such a substitution with $\binom P S$ surjective.
Use the determinant volume of the image of a common bounded
full lattice $L$ in the source, repeated on all source copies. Here
bounded full means lying between two scalar shifts of the
standard lattice, and the same convention is used on the
target for all three volumes.
\end{enumerate}
One may add any common multiple of the number of block rows
to $f$. The inequality persists for closed convex combinations.
In contrast, the presentation of Proposition~\ref{prop:volumetest61}
satisfies
\[
                \mathcal L(v)>wd\,\frac{\lambda N}{400h^2}.
\]
\end{theorem}

\begin{proof}
The last assertion is the difference of the two formulas for
$m_s$ and $D m_Q$. The row counts are $b_g$ times the count
for $M_0$, so the row term cancels. Closure and convexity
follow from linearity and continuity in the three values.

For ordinary ranks put $U=P(\ker S)$ after substitution.
Projection onto the two lower blocks of the image of $M_g$
has image $(\operatorname{im}S)^{2b_g}$ and kernel
$U^{b_g}+gU^{b_g}$ in the top block. Thus
\[
       f(M_g)/b_g-f(M_0)=da\,m_g(U)\qquad(g=s,Q).
\]
The ordinary inequality in the proof of
Proposition~\ref{prop:volumetest61} proves the claim.
No preservation of a right inverse under substitution was used.

For determinant volumes first take $L$ finitely generated
over the valuation ring. Write $U=P(L\cap\ker S)$ and $T=SL$.
Both are bounded full lattices in their respective target spaces.
Indeed the upper bounds follow from the matrices, and applying
a right inverse of the stack to sufficiently shifted standard
generators gives the lower bounds. To see finite generation,
diagonalize $S$ applied to a generating matrix of $L$ by
successively pivoting on a nonzero entry of least valuation.
Each pivot divides all remaining entries, so the operations
are invertible over the valuation ring. The zero columns in
the transformed array give generators for the kernel on the
coefficient module, whose images in $L$ generate $L\cap\ker S$.
This also gives a basis of $T$ from the nonzero pivots.

Project the image lattice of $M_g$ onto its two lower blocks.
The image is $T^{2b_g}$ and the kernel is $U^{b_g}+gU^{b_g}$.
Lift a basis of the image and adjoin a basis of the kernel,
obtained by the same diagonalization. These vectors form a
basis by projection and subtraction. Its determinant factors
by block triangularity. With $\operatorname{vol}$ the negative
least determinant valuation, this gives
\[
 f(M_g)=2b_g\operatorname{vol}(T)
                   +\operatorname{vol}(U^{b_g}+gU^{b_g}).
\]
The determinant of a basis attains the least valuation by
multilinearity. A common scalar shift puts $U$ between the
standard lattice and its shift by some $H>0$ and cancels in
$f(M_g)/b_g-f(M_0)$. By Proposition~\ref{prop:detlayer33}
the latter differences divided by $daH$ are simultaneous
limits of ordinary defects for $s,Q$. This proves the inequality.

For arbitrary bounded full $L$ choose determinants approaching
the three image infima. Include in a single finite generating
list all components of their lifts to the source and a shifted standard
basis contained in $L$. The three new infima lie between the
old infima and the chosen valuations. Taking limits proves the
claim without having to commute a kernel with a limiting process.
\end{proof}

\paragraph{A necessary inequality before passage to the limit.}
Keep the presentation fixed and put $e=\lambda N/(400h^2)$.
Even joint approximation of the three values $v(M_g)/b_g$
within $wde/(2D)$ by the models of Theorem~\ref{thm:threevol61}
is impossible, since the absolute coefficients sum to $2D$.
Suppose more generally that on these matrices $v$ belongs to
the closure of limits, as $\theta\downarrow0$, of functions
\[
       f_\theta(M)=
       \frac{r_\theta(M(\theta))-\#\{\text{block rows of }M\}}
            {\theta},
\]
where $M(\theta)$ uses the same substitution in $P,S$ for
all three matrices and fixes the scalar tests.
Then at arbitrarily small positive scales one must have
\[
            \mathcal L\big(r_\theta(\,\cdot\,(\theta))\big)
                                  >\theta wde .
\]
Indeed the strict half-space $\mathcal L>wde$ is open and
contains a limiting triple, so it contains approximants at
arbitrarily small scales. Multiply by $\theta$ and cancel the
row counts. This conclusion also holds for ultrafilter limits
along scales tending to zero, by intersecting the corresponding
two sets in the ultrafilter. It requires no assertion that the
functions $r_\theta$ are ordinary ranks. Precisely that
identification would contradict the inequality.

\begin{proposition}\label{prop:exponential61}
The inequality $\mathcal L\le0$ also holds for the following
exponentially weighted ranks. Over the valued field of
Proposition~\ref{prop:detlayer33} choose two full free lattices
$L_-,L_+$ of the same finite positive rank in a common vector
space. Use the same pair on every coordinate. For a rectangular
block matrix $F$ take the nonzero diagonal entries after valuation
ring elimination in bases of the source copies of $L_-$ and target
copies of $L_+$. Write their valuations as $\gamma_i(F)$ and put
\[
      R(F)=\sum_i\exp(-\gamma_i(F)),\qquad
      r(F)=R(F)/R(1),
\]
where $1$ denotes the identity on one coordinate. Then $r$ is
nonnegative, normalized, additive on block sums and satisfies
\[
 r(t^a F)=e^{-a}r(F),\qquad
 r\begin{pmatrix}F&C\\0&G\end{pmatrix}\ge r(F)+r(G).
\]
Left multiplication by matrices preserving the target lattices
and right multiplication by matrices preserving the source lattices
cannot increase $r$. In particular the two preservation conditions
can refer to different orders.
\end{proposition}

\begin{proof}
Successive pivots of minimum valuation work even for negative
valuations since the clearing multipliers have nonnegative
valuation. The sum of the first $j$ pivot valuations in increasing
order is the minimum valuation of a nonzero $j$-rowed minor:
this is true on the diagonal and invertible integral row and
column operations preserve the minimum by multilinearity in
both directions. Thus these valuations are intrinsic.
Normalization, scaling and additivity follow immediately.
The minors of a product with an integral matrix on either side
are integral linear combinations of minors of the other factor
of the same size, by determinant expansion. Hence
\[
 T_u(F)=\sum_i(u-\gamma_i(F))_+
       =\max_{j\ge0}\left(ju-\sum_{i=1}^j\gamma_i(F)\right)
\]
cannot increase under either allowed multiplication. The maximum
uses $0\le j\le\rank F$. In the triangular matrix, combine a
minor of $F$ and one of $G$ on the corresponding disjoint rows
and columns. The determinant is their product, including for
empty minors. Taking the two maximizing sizes proves the
triangular inequality for $T_u$. It transfers to $R$ since
\[
           \int_{\mathbb R} e^{-u}(u-\gamma)_+\,du=e^{-\gamma}
\]
by integration by parts.

It remains to show $\mathcal L(T_u)\le0$ for each fixed $u$.
In the chosen bases the three matrices still have the form
$M_g$ with common substituted arrays, because the scalar tests
mix identical target copies. First suppose their entries are
rational functions of $x=t^{1/m}$ for some positive integer
$m$, with $mu$ integral. Pick a nonnegative multiple $a$ of
$1/m$ large enough that all $t^aM_g$ are integral and
$n=m(u+a)>0$. Reduce the shifted matrices modulo $x^n$ over
$k[x]_{(x)}$. Their ordinary $k$-ranks are exactly
\[
         \sum_i(n-m(\gamma_i(M_g)+a))_+=mT_u(M_g).
\]
Indeed elimination can be performed over this discrete valuation
ring, the invertible operations remain invertible on reduction,
and multiplication by $x^j$ has image dimension $(n-j)_+$
on the quotient for $j\ge0$. The shift is common to the arrays
$P,S$, and reduction expands each scalar coordinate into $n$
coordinates over $k$. The ordinary part of
Theorem~\ref{thm:threevol61} therefore applies, without any
surjectivity requirement on the reduced matrices.

For real exponents apply the rational specialization in the proof
of Proposition~\ref{prop:detlayer33} to the common arrays and
$u$, including the exponents of the cleared minors of every
size in the three matrices. All zero minors stay zero, and
each finite minimum converges to its original value. The
maximum formula gives convergence of all three truncated sums.
This proves the required inequality at every $u$. Integration
and division by the positive $R(1)$ finish the proof.
\end{proof}

Consequently even exact exponential scaling together with the
two order conditions does not explain the required positive
value of $\mathcal L$. In this model one may, for example, take
$L_+$ standard and require $t^{\theta p}F L_-\subseteq L_-$
for each weighted letter $(F,p)$, with nonnegative scalar
shifts also preserving $L_-$. The rings generated by the
respective preserving maps then act on the indicated sides.
The inequality for three values holds independently of any upper
bound. Whether an abstract rank selected under such a bound
has such a simultaneous representation is a separate question.

\paragraph{A common extra block in the value comparison.}
For finite matrices up to separate row and column permutations
write $+$ for block sum in the following lemma. Suppose a
nonnegative function $C$ is subadditive, satisfies $C(nx)=nC(x)$
for integer $n\ge0$, and $C(z)\le C(x+z)$.

\begin{lemma}\label{lem:context61}
At any prescribed matrix $m$ one can choose an additive
$0\le r\le C$ with $r(m)=C(m)$ such that
\[
    r(x)-r(y)\le\sup_z\{C(x+z)-C(y+z)\}.
\]
\end{lemma}
\begin{proof}
For a function $f$ with these properties put
$f_u(x)=\lim_{n\to\infty}(f(nu+x)-nf(u))$.
The terms decrease by subadditivity and lie in $[0,f(x)]$.
Monotonicity persists, homogeneity follows by taking multiples
of the desired integer in the limit, and subadditivity follows
by splitting $2nu+x+y$ into $nu+x$ and $nu+y$.
Every comparison $f(x+z)\le f(y+z)+b$ valid for all $z$
persists by inserting $nu+z$. Also $f_u(u+x)=f(u)+f_u(x)$
by shifting the index. Any previous identity
$f(v+x)=f(v)+f(x)$ persists with the same value at $v$,
by taking the limit first at $x=0$ and then at general $x$.
Starting at $C$, perform this operation first at $m$ and then
at every member of any given finite set. This achieves all
the required comparisons and additivity in the indicated
directions. To pass to all directions, take an ultrafilter on
finite sets containing each tail of supersets. Such a filter
exists by extending the tail filter to a maximal proper filter
by Zorn's lemma. Each coordinate has a limit in $[0,C(x)]$
by successive bisection, choosing a closed half whose inverse
image belongs to the filter. Finite sums and weak inequalities
pass to the limits. This proves the lemma.
\end{proof}

Mere domination is insufficient. On pairs of nonnegative
integers take $C(a,b)=a+b$ and $r(a,b)=a$. There is equality
at $(1,0)$, but for every pair $z$ of nonnegative integers
\[
 C((1,0)+z)-C((0,1)+z)=0,\qquad r(1,0)-r(0,1)=1 .
\]

\begin{theorem}\label{thm:costgap61}
Fix a sufficiently large level as in Proposition~\ref{prop:volumetest61},
with $B$ increased to a positive integer before applying that
proposition. Use $\Lambda,\Lambda_+,\mathcal O,\tau$ of
\S\ref{sec:vol64}. Suppose that along a sequence $\theta\downarrow0$
there are unital substitutions $M\mapsto M_\theta$ on matrices
over $\Lambda$, induced by ring maps sending $z$ to a central
shift $t^\theta$. Suppose that the following conditions hold.
\begin{enumerate}
\item Nonnegative functions $r_\theta$ on the substituted
matrices are additive on block sums, take value one at the
one-coordinate identity and satisfy the upper triangular
lower bound \eqref{eq:tri64}. They do not increase under left
and right multiplication by substituted matrices over
$\Lambda_+$ and $\mathcal O$, respectively. Multiplication
by $t^{k\theta}$ scales the value by $e^{-k\theta}$ for integers $k$.
\item For the $d$-row matrices $H_k=[\,1,z^k\tau\,]$ one has
\[
       \sum_{k=0}^{h-1}\big(r_\theta((H_k)_\theta)-d\big)
                                  \ge\theta d\lambda N .
\]
\item Each $r_\theta$ satisfies the comparison of
Lemma~\ref{lem:context61} with a function $C_\theta$.
The ambient matrices allowed for the extra block can be larger
than the substituted family.
\end{enumerate}
Then for one fixed full presentation as in
Proposition~\ref{prop:volumetest61}, put $D=qB$, $p=dq$ and form
\[
 A_+=M_s^{[p/d]}\oplus M_0^{[p(D-1)]},\qquad
 A_-=M_Q^{[pD/q]} .
\]
The two matrices have equal row counts. At arbitrarily small
scales there is a single finite matrix $Z$ such that
\[
 C_\theta((A_+)_\theta\oplus Z)-
 C_\theta((A_-)_\theta\oplus Z)>
                   p\theta wd\,\frac{\lambda N}{400h^2}.
\]
The matrix $Z$ may depend on the scale.
\end{theorem}

\begin{proof}
Abbreviate $r_\theta(M_\theta)$ to $R(M)$. For any full
$m$-row $M$ choose an integer $a\ge0$ clearing both its
entries and those of one right inverse into $\mathcal O$
by multiplication by $z^a$, using \eqref{eq:order64}.
Thus $z^a I_m$ is a right multiple of $M$ over $\mathcal O$,
and $M$ is such a multiple of $z^{-a}I_m$. Consequently
\[
                  me^{-a\theta}\le R(M)\le me^{a\theta}.
\]
The quotients $(R(M)-m)/\theta$ are bounded separately for
each full matrix. There are countably many matrices over
$\Lambda$, so successive subsequences and a diagonal choice
give simultaneous limits $v(M)$.

For the row shift rule, let $F$ be diagonal with entries
$z^{a_i}$ for integers $a_i\ge0$. If $Y$ is a right multiplier
over $\mathcal O$, then
\[
 R(MY)-R(FMY)\le R(M)-R(FM).
\]
Indeed multiply $\operatorname{diag}(M,FMY)$ on the right by
$\left(\begin{smallmatrix}Y&I\\I&0\end{smallmatrix}\right)$
and on the left by
$\left(\begin{smallmatrix}I&0\\F&-I\end{smallmatrix}\right)$.
The result has top row $(MY,M)$ and bottom row $(0,FM)$.
Apply monotonicity and the triangular bound. The two right
factorizations above now bound $R(M)-R(FM)$ from below and
above by
\[
      e^{-a\theta}\sum_i(1-e^{-a_i\theta})
       \quad\text{and}\quad e^{a\theta}\sum_i(1-e^{-a_i\theta}).
\]
Dividing by $\theta$ gives the required difference $\sum_i a_i$
in the limit. Negative exponents follow by adding a common
integer to all the exponents and undoing that shift.
All other volume rules follow immediately by cancellation
of row counts and passage to the limit. The finite sum in the
second hypothesis gives \eqref{eq:merge64} with $D_*=\lambda N$.

Apply Proposition~\ref{prop:volumetest61} to this very limit.
For the resulting presentation Theorem~\ref{thm:threevol61}
gives $\mathcal L(v)>wd\lambda N/(400h^2)$.
By additivity $R(A_+)-R(A_-)=p\mathcal L(R)$.
The equal row counts cancel, so dividing by $\theta$ gives
limit $p\mathcal L(v)$. Along the subsequence the strict
inequality therefore holds eventually for the rank difference.
The comparison with the supremum gives the stated extra block.
\end{proof}

The finite sum hypothesis also follows from an integral bound.
If $b\mapsto r_\theta([\,1,t^b\tau_\theta\,])-d$ is nonnegative,
decreasing and zero for $b\ge h\theta$, its integral on the
positive axis is at most $\theta$ times that sum by the left
endpoint estimate. Thus a lower bound $\theta^2 d\lambda N$
on the integral suffices. No selection of a second limiting
volume is required. The theorem is a necessary condition and
does not supply the values or the integral lower bound.

\begin{proposition}\label{prop:costrank61}
Let the ambient ring have central units $t^a$ for $a\in\R$,
with $t^0=1$ and $t^at^b=t^{a+b}$. Fix unital left and right
orders, with $t^a$ in the right order for $a\ge0$.
Suppose a nonnegative function $C$ on finite rectangular matrices
satisfies the following conditions.
\begin{enumerate}
\item Multiplication on the left and right by matrices over
the respective orders cannot increase $C$.
\item $C(X\oplus Y)\le C(X)+C(Y)$, and inserting any
upper off-diagonal block into a two-block diagonal matrix
cannot decrease $C$.
\item $C(1)\le1$, and $C(1\oplus Z)\ge1+C(Z)$ if $C(Z)>0$.
\item $C(t^a X)=e^{-a}C(X)$, and for every integer $n\ge1$
and every $Z$,
\[
 C\big((t^{\log n}X)^{[n]}\oplus Z\big)=C(X\oplus Z).
\]
\end{enumerate}
If $C$ is not identically zero, at each prescribed matrix there
is a minorant as in Lemma~\ref{lem:context61} satisfying all
the rank laws in the first hypothesis of
Theorem~\ref{thm:costgap61} whenever the substituted orders
are contained in the indicated orders. Its shift law holds
for every real exponent.
\end{proposition}

\begin{proof}
The empty matrix has value zero by scaling. Row and column
permutations preserve value since their inverses are allowed.
Coordinate projections and inclusions give
$C(X)\le C(X\oplus Y)$. The copies identity with empty
$Z$ and $t^{-\log n}X$ in place of $X$ gives
$C(X^{[n]})=nC(X)$. Thus Lemma~\ref{lem:context61} applies.

Fix its minorant $r$. For any allowed multiplication extend
the multiplier by the identity on the extra block. The value
comparison now holds for every extra block and therefore
passes to $r$. Likewise the triangular comparison persists
after adjoining $Z$ to the second diagonal block and appending
zero columns to the upper off-diagonal block. Additivity of $r$
gives the triangular rank lower bound. Taking one $Z$ of positive
value in the unit condition and using subadditivity gives
$C(1)=1$. Hence $C(1\oplus Z)\ge1+C(Z)$ also for zero-value
$Z$, by deletion. Comparing the empty matrix with $1$ in
Lemma~\ref{lem:context61} yields $r(1)\ge1$, and domination
gives equality.

Apply the comparison in both directions to the copies identity.
For $f(a)=r(t^a X)$ it gives $nf(a+\log n)=f(a)$.
Thus $f(\log(m/n))=(n/m)f(0)$ for all positive integers
$m,n$. Right multiplication by nonnegative shifts makes $f$
nonincreasing. Squeezing between logarithms of positive
rationals proves $f(a)=e^{-a}f(0)$ everywhere.
\end{proof}

\begin{corollary}\label{cor:samplecost61}
Use the substitutions and matrices $H_k$ of
Theorem~\ref{thm:costgap61}. Suppose at each scale the function $C_\theta$ satisfies Proposition~\ref{prop:costrank61} with the indicated
order inclusions. Write
\[
             U_\theta=\bigoplus_{k=0}^{h-1}(H_k)_\theta .
\]
For a nonzero function the exact formula is
\[
 C_\theta(U_\theta)-hd
   =\max_r\sum_{k=0}^{h-1}\big(r((H_k)_\theta)-d\big),
\]
where $r$ ranges over the dominated ranks with the comparison
of Lemma~\ref{lem:context61}. Thus the conclusion of
Theorem~\ref{thm:costgap61} follows from the single value bound
$C_\theta(U_\theta)\ge hd+\theta d\lambda N$ along the sequence.
\end{corollary}
\begin{proof}
Domination and additivity give the upper bound on the maximum.
Choosing $U_\theta$ itself as the prescribed matrix realizes
equality by Proposition~\ref{prop:costrank61}. The lower bound implies $C_\theta\ne0$ and supplies all three rank hypotheses
simultaneously.
\end{proof}

There is also a sufficient condition involving just one
summand. Fix $0\le j<h$, and suppose
$C_\theta((H_j)_\theta)=d(1+\delta)$ with $\delta\ge0$.
Choose a rank attaining this value. The quantities
$u_k=r((H_k)_\theta)/d$ satisfy $u_k\ge u_{k+1}\ge1$ for $0\le k<h$,
by right multiplication on the second block and by deletion, and
$u_h=1$ by \eqref{eq:order64}. For $k\ge j$ right multiplication
of $(H_k)_\theta$ by
$\operatorname{diag}(t^{(k-j)\theta}I,I)$ gives
$t^{(k-j)\theta}(H_j)_\theta$. Consequently
$u_k\ge(1+\delta)e^{-(k-j)\theta}$ and
$\log(1+\delta)\le(h-j)\theta$. Using the first $j$ terms
and then the left endpoint sums gives
\[
 \frac{C_\theta(U_\theta)-hd}{d}
 \ge j\delta+\frac1\theta\int_0^{\log(1+\delta)}
                  ((1+\delta)e^{-x}-1)\,dx
 =j\delta+\frac{\delta-\log(1+\delta)}{\theta}.
\]
In particular at $j=0$ it suffices that
$\delta^2/(2(1+\delta))\ge\theta^2\lambda N$, by integrating
$x/(1+x)$ from zero to $\delta$.
All these comparisons concern a common substituted family.
A lower bound for a different exchange on a larger set of
coordinates still requires a comparison with this family.

\subsubsection{From a larger exchange to the sampled value}

We give the comparison for one tensor factor with no residual factor.
Write $I$ for the enlarged coefficient index set. Assume the
rank laws obtained in Proposition~\ref{prop:costrank61} on the
ambient matrices, with the right order contained in the left.
Both orders contain the rational scalars and all $t^a$ for
$a\ge0$, and the left contains the constant matrix units on $I$.
Here and below the shifts are central. For a permutation $g$
of $X\times I$ with $X$ finite nonempty let $P_g$ be its
permutation matrix read in $X$ by $X$ blocks, so the $(x,y)$
entry is the sum of $E_{ij}$ for $g(y,j)=(x,i)$.
Matrix-unit multiplication gives $P_gP_f=P_{gf}$.
Define
\[
 b_g(a)=\frac{r([\,1,t^aP_g\,])}{|X|}-1,\qquad
 L(g)^2=\frac12\int_0^\infty (b_g(a)+b_{g^{-1}}(a))\,da,
\]
taking the nonnegative root.

\begin{lemma}\label{lem:permlength61}
These lengths satisfy
\[
 L(gf)\le L(g)+L(f),\qquad
 L(gf)^2\le L(g)^2+L(f)^2
       \quad\text{for commuting involutions}.
\]
If $t^uP_g$ and $t^uP_{g^{-1}}$ have entries in the right
order for $u\ge0$, then $L(g)\le2u$.
\end{lemma}
\begin{proof}
For $a\ge0$ deletion and left multiplication of the identity
give $0\le b_g(a)\le1$. The function is nonincreasing by
right multiplication on the second block. For $s\ge0$,
right multiplication on the first block gives
$1+b_g(a+s)\ge e^{-s}(1+b_g(a))$. Thus the function is
continuous and $2$-Lipschitz. Under the right order condition
$b_g(a)=0$ for $a\ge u$, by factoring through the identity
on the right. Integrating $2(u-a)_+$ in each direction gives
even $L(g)\le u$.

\proofstep{A modular rank on the required cuts}
Use the construction of \eqref{eq:cut64} with the left order
as the ring and the right order as the ring of allowed right coefficients.
Explicitly take the product of all quotients of finite free
left modules by submodules, and let $\mathcal U$ be the
product of the images of the right-order spans of their
specified generators. Allow all presentations $X(P,S)$ with
entries in the left order, without any fullness condition.
Give them rank
\[
        \rho(X(P,S))=r\binom P S-r(S).
\]
The proof of Lemma~\ref{lem:generic64} uses only the free
quotient by the rows of $S$, so gives \eqref{eq:generic64}
here. The inclusion calculation of
Proposition~\ref{prop:measure64} applies: the shear by $-B$
and its inverse have entries in the left order and the column
shear by $-A$ and its inverse in the right. Thus $\rho$ is
well defined and monotone. The two matrices in the proof of
\eqref{eq:exact64} with $F=1$ give closure under sums and
intersections and the modular identity, since every matrix
has a rank and no right inverses are needed. Zero matrices
have rank zero by the shift law. This argument uses only the
indicated algebraic calculations, independently of the later
volume assumptions.

For $a>0$ put $Y_g(a)=t^aP_g\mathcal U^{|X|}$. These cuts
decrease since positive shifts preserve the allowed right coefficients.
Use $\rho/|X|$ as length on subspaces of the sum of the
finitely many $P_g\mathcal U^{|X|}$ under consideration.
Write $e(V,W)$ for the length of $V+W$ minus that of $W$.
For $a\ge b>0$ we have
\[
 e(Y_g(a),Y_f(b))=e^{-b} b_{f^{-1}g}(a-b).
\]
Indeed the sum is the image of the juxtaposed matrices.
Multiply on the left by $P_{f^{-1}}$, which preserves rank
by its allowed inverse, and remove the common scalar shift.

\proofstep{Finite flags suffice}
The triangle and quadrilateral inequalities of
Lemmas~\ref{lem:metric48} and~\ref{lem:mid48} hold for finite
flags of these subspaces even if length is not strict.
Here are the details needed when complements are not among
the presentations. For two finite chains split the underlying
rational vector space by choosing, in each intersection of
cuts, a complement to the sum of its two immediate smaller
intersections. Induction along the two chains gives a direct
sum in each rectangle, since the two smaller rectangles meet
in their common smaller rectangle. Order the resulting cells
by decreasing sum of the two weights, breaking ties arbitrarily.
Each partial sum is a sum of intersections since it is closed
under increasing either weight. It is therefore presented,
even though the individual complements need not be.
The increase of length on adding a cell is its joint mass by
modularity, since the previous sum intersects its rectangle
in exactly the two smaller rectangles taken together.
On each chain interval use lengths relative to its bottom.
The induced cuts and their intersections are computed by sums
and intersections as in \eqref{eq:grade48}. Marginals telescope
by modularity, and the induced intersection is contained in
the intersection of induced cuts. Hence \eqref{eq:grade48}
holds. The two original flags have constant weights on each
interval, preserving their squared distance in the sum.
The triangle proof of Lemma~\ref{lem:metric48} now applies.
Their midpoint has cuts given by these partial sums at the
corresponding average weights. Its pairing with a third flag
is preserved on passage to the intervals because its cuts
belong to the chain. Thus averaging the two constant weights
there and applying \eqref{eq:grade48} gives \eqref{eq:mid48}
at the midpoint. The triangle inequality through the midpoint
gives \eqref{eq:quad48}. No separation of zero distances is used.

Take the common ambient space below height zero and zero
above height $R$. On $(0,R]$ round heights up on a uniform
mesh of size $R/m$ and use the cuts just constructed.
For the resulting finite flags the squared distance is
\[
 2\int_{0<b<a<R}
  \big(e(Y_g(a),Y_f(b))+e(Y_f(a),Y_g(b))\big)\,da\,db
\]
with rounded arguments in the cuts. Indeed each pair of joint
heights contributes twice the area of the triangle between
them. As $m\to\infty$ the formula for $e$ and continuity give
convergence on this bounded triangle. Then let $R\to\infty$.
Writing $a=b+s$ and integrating $e^{-b}$ gives
$4L(f^{-1}g)^2$. Finiteness follows also before taking the
limit, uniformly in $R,m$, since each marginal tail at positive
height $a$ has length at most $e^{-a}$, giving second moment
at most two. Passing the triangle inequality to $1,g,gf$
and the quadrilateral inequality to $1,g,gf,f$ proves the
claims, since for commuting involutions both diagonals have
the same length.
\end{proof}

\begin{theorem}\label{thm:largeexchange61}
Fix $0<c\le1$ and an integer $l\ge1$. Let $B$ be the original
index set of size $d=2^N$, $N=2^J$. Take $n>N$ and choose
$k$ by $2^{k-1}N<n\le2^kN$. Set
$I=B^{\{0,1\}^k}$ and identify $I$ with $K\times K'$ where
$|K|=2^n$. Use a function as in Proposition~\ref{prop:costrank61}
with the order assumptions above. Suppose the following hold.
\begin{enumerate}
\item The original substitutions at scale $\theta>0$ act on
the word at position $0^k$ of $I$, identically elsewhere,
with the order inclusions of Corollary~\ref{cor:samplecost61}.
For each $0\le i<k$ the permutation of $I$ induced by flipping
the binary coordinate $p_i$ of the positions $p\in\{0,1\}^k$ has matrix in the right order after
multiplication by $t^{\theta(i+l)}$.
\item For the exchange $g$ of an external $K$ with the $K$
factor of $I$, the value of $[\,1,P_g\,]$ is at least
$(1+c)|K|$, and $c\theta^2 n\le1$.
\end{enumerate}
For all sufficiently large $N$ depending only on $c,l$,
\[
            C_\theta(U_\theta)-hd\ge
                        \theta d\,\frac{c^3}{128}N ,
\]
where the value is evaluated on the enlarged matrices.
\end{theorem}

\begin{proof}
Choose the rank attaining the given exchange value by
Proposition~\ref{prop:costrank61}. Since $g$ is an involution,
the inequality $1+b_g(a)\ge e^{-a}(1+c)$ gives
$L(g)^2\ge c-\log(1+c)\ge c^2/4$.

Repeating an external index by an idle factor preserves length:
both block rows in the definition of $b$ repeat as a direct
sum after reordering and the denominator increases by the same
factor. Use the external set $K\times I$, keeping the new
external $I$ idle for $g$. For $0\le i\le k$ let $S_i$ fix the
external $K$ and exchange between the external and internal
copies of $I$ precisely the positions $p\in\{0,1\}^k$ with
$p_{i'}=0$ for all $i'$ with $i\le i'<k$. Then $S_k$ exchanges the two entire $I$
factors. On a tuple $(x,y,z)\in K\times I\times I$ with
$y=(y_1,y_2)\in K\times K'$ one has
\[
                S_k g S_k(x,y,z)=(y_1,(x,y_2),z).
\]
This acts only externally, hence has length zero by
Lemma~\ref{lem:permlength61} at $u=0$. Thus $c/2\le2L(S_k)$.
We may now drop the idle external $K$ for the $S_i$.

Let $T_i$ flip the binary coordinate $p_i$ of the positions
$p\in\{0,1\}^k$ in both copies.
Every nonzero external block of $P_{T_i}$ is the internal
flip matrix, so $L(T_i)\le2\theta(i+l)$. The involutions
$S_i$ and $T_i S_i T_i$ exchange disjoint sets of positions
and their product is $S_{i+1}$. With $a_i=L(S_i)$ the lemma
gives
\[
 a_{i+1}\le\sqrt{a_i^2+(a_i+4\theta(i+l))^2}
             \le\sqrt2\,(a_i+4\theta(i+l)).
\]
Divide by $2^{(i+1)/2}$ and sum. Since
$\sum_{i\ge0}2^{-i/2}=2+\sqrt2$ and
$\sum_{i\ge0}i2^{-i/2}=4+3\sqrt2$, we obtain
\[
 \frac c{4\,2^{k/2}}\le a_0+\theta(16l+40).
\]
Now $2^k<2n/N$ and $n\le1/(c\theta^2)$, so
$a_0\ge\theta(c^{3/2}\sqrt N/(4\sqrt2)-16l-40)$.
For sufficiently large $N$ this gives
$a_0^2\ge\theta^2 c^3 N/128$.

Finally $S_0$ exchanges exactly the original word and its
external copy. Removing idle external positions identifies
its block matrix with the substituted $\tau$ because the
$(i,j)$ block acts by $E_{ji}$ on that word. The gap
$b_{S_0}$ vanishes from $h\theta$ onwards by \eqref{eq:order64}.
Its integral is $a_0^2$, so the left endpoint estimate gives
$\sum_{j<h} b_{S_0}(j\theta)\ge a_0^2/\theta$.
Multiply by $d$ and use additivity and domination on the
substituted block sum to finish.
\end{proof}

\begin{corollary}\label{cor:scalarcost61}
Suppose Hypothesis~\ref{hyp:cost75} holds just for the word
mass bound $Z=2$. For the lists of \S\ref{sec:weighted61}
at every sufficiently large $J$ there is a volume satisfying
the rules of \S\ref{sec:vol64} and \eqref{eq:merge64} with
\[
                    D_*=\frac{c^3}{128}N .
\]
For the selector sequence of Proposition~\ref{prop:selector61}
the extra-block value difference of Theorem~\ref{thm:costgap61}
holds at arbitrarily small scales, with $\lambda=c^3/128$.
The values in this assertion are on the enlarged index sets.
\end{corollary}
\begin{proof}
Fix $N=2^J$ first. Use $n>N$ tending to infinity from the
hypothesis, writing $\theta$ for its parameter $q$.
As $c\theta^2n\le1$ we can pass to a sequence decreasing to
zero in $\theta$. Choose $k$ and $I$ as in
Theorem~\ref{thm:largeexchange61} and set $m=2^kN$.
Concatenating the binary words identifies $I$ with
$\mathcal B_n\times\mathcal B_{m-n}$, including the singleton
second factor if $m=n$.

Lift each original letter to act on the word at position $0^k$,
with its old degree. Add the position flips at degrees $i+7$
for $0\le i<k$, and all matrix units on $I$ at degree $2m+6$.
The sum of the letter weights is at most
\[
              \frac{15}{32}+\sum_{i\ge0}2^{-i-7}
                   +2^{2m}2^{-2m-6}=\frac12.
\]
Counting even all distinct words gives word mass at most two.
The last letters ensure spanning. Thus the hypothesis gives a
function with the required exchange excess on this product set.

In detail the ambient ring consists of matrices on $I$ over
finite sums of rational multiples of the $t^a$, $a\in\R$.
Use the nonnegative-exponent subring on the left. On the right
use the ring generated by nonnegative scalar shifts with
rational coefficients and the $t^{\theta p}F$ for enlarged
letters $(F,p)$. These are precisely the two orders in
\S\ref{sec:cost75} before its restriction of exponents.
Equivalently, for the trivial absolute value on $\Q$, a
nonzero rational coefficient satisfies
$|x|\le\exp(b's)$ for all $b'>b$ and all sufficiently large
positive integers $s$ exactly when $b\ge0$. Thus allowing
coefficients of growth at most the exponent gives the same
left order and the same scalar generators on the right.
A single trivial absolute value has product one on every
nonzero element of $\Q$.

Acting at position $0^k$ embeds the constant matrix ring
unitally, since products there compose and all other factors
are identities. Sending $z$ to $t^\theta$ therefore gives a
unital substitution. It takes $\Lambda_+$ into the left order,
and each generator of $\mathcal O$ into the right order by
the lifted letters and the scalar shifts. The added flips
give the other required inclusions with $l=7$. The size
threshold in Theorem~\ref{thm:largeexchange61} is now independent
of $n$ and of the prescribed permutations.

Apply that theorem and choose the rank attaining the sampled
block sum as in Corollary~\ref{cor:samplecost61}. The proof
of Theorem~\ref{thm:costgap61} through its finite sum limit
uses no selector assumption. In particular, although $I$ varies,
the limits are on the same original Laurent matrices, and
$h=2N+2$ stays fixed. This proves the volume assertion.
For the selector sequence the rest of that theorem gives the
value difference, with the extra block in the ambient ring.
\end{proof}

This calculation uses only one tensor factor. It does not give
\eqref{eq:powers74} uniformly in the number of tensor factors from
the single mass bound $Z=2$. The separate argument of
Theorem~\ref{thm:zoom78} treats those powers. The lower
bound on values used here is addressed by
Proposition~\ref{prop:cost80} and Corollary~\ref{cor:cross86},
together with the crossing theorem, Theorem~\ref{thm:cross96}.
In particular the value difference is a necessary consequence
of that argument, independent of any identification of the
volume with ordinary determinants.

There is a useful distinction between the hypothesis and the
construction. Under the assumptions of
Proposition~\ref{prop:cost80} one may take the extra block
$Z$ in Theorem~\ref{thm:costgap61} to be empty for the values
constructed there. Indeed Lemma~\ref{lem:normalize79} supplies
an additive weight, and Lemma~\ref{lem:excess80} gives the
exchange bound for that very weight. Apply the corollary to
these choices. Additivity cancels $C_\theta(Z)$ on both sides
of the value comparison. We do not assume additivity of
the function $H$ before normalization in \S\ref{sec:gauge79}.

\subsubsection{The distance criterion}

For any bounded flag $Y$ on $H^I$ define
\[
    \rho(Y)=\inf_z\mathcal D(Y,z^{[I]}),
        \qquad
    \Delta(Y)=\mathcal D(Y^{[I]},sY^{[I]})
\]
with $z$ a bounded flag on $H$ and $s$
the swap of the two indices. When
$I=\mathcal B(P)$ we have
$\Delta(Y)=D_Y(P)$.

\begin{proposition}\label{prop:dist61}
For every such flag,
\[
                   2\rho(Y)^2\le\Delta(Y)^2
                                         \le4\rho(Y)^2 .
\]
\end{proposition}

\begin{proof}
Set $U=Y^{[I]}$, $V=sU$ on the pair of
indices. For $P=z^{[I\times I]}$ we have
\[
 \Delta(Y)\le\mathcal D(U,P)+\mathcal D(P,V)=2\mathcal D(Y,z^{[I]}).
\]
Taking the infimum gives the upper bound.

For the lower
bound project $V$ onto repetitions over
the first index as in \S\ref{sec:swap55}.
The flag $V$ is invariant under permutations
and individual sign changes of the second
index. Those symmetries preserve the class
of repetitions over the first index.
By uniqueness of the nearest point the
projected flag has the same symmetries.
Consequently it is repeated over both
indices, say $P=z^{[I\times I]}$, since
sign invariance splits every cut into its
coordinate submodules and permutations
identify them. As $U$ is repeated over
the first index, \eqref{eq:forget55} gives
\[
  \mathcal D(U,V)^2\ge\mathcal D(V,P)^2+\mathcal D(U,P)^2
            =2\mathcal D(Y,z^{[I]})^2\ge2\rho(Y)^2 .
\]
\end{proof}

\subsubsection{Moving the matrix action to the coordinates}

Suppose $e_{ij}\in D$ form a system of
matrix units indexed by $I$ with diagonal
sum one. Write $\widehat g=\sum g_{ij}e_{ij}$
for a rational matrix $g$. Call a submodule
$E\subseteq H$ invariant if $e_{ij}E\subseteq E$ for all $i,j\in I$,
and a flag $u$ invariant if $u(t)$ is invariant for every $t\in\R$.
Define
\[
           \tau=(e_{ji})_{i,j\in I}\in\operatorname{Mat}_I(D),
           \qquad Y=\tau u^{[I]}
\]
for a bounded flag $u$ on $H$.

\begin{lemma}\label{lem:turn61}
The operator $\tau$ is an involution.
For all $i,j\in I$ and $t\in\R$,
$\operatorname{diag}(e_{ij})Y(t)\subseteq Y(t)$, and if
$\widehat g u(t)\subseteq u(t-p)$ then
$gY(t)\subseteq Y(t-p)$. Also
\begin{align}
  \rho(Y)&=\inf_{z\ \mathrm{invariant}}\mathcal D(u,z),
                                         \label{eq:invar61}\\
  \Delta(Y)&=\mathcal D(\tau u^{[I]},u^{[I]}).
                                         \label{eq:turn61}
\end{align}
\end{lemma}

\begin{proof}
We have
\[
     (\tau^2)_{ik}=\sum_j e_{ji}e_{kj}
                     ={\bf1}_{i=k}\sum_j e_{jj},
       \qquad
     g\tau=\tau\operatorname{diag}(\widehat g).
\]
For the latter equality both entries at
$i,k$ are $\sum_j g_{ij}e_{kj}$. This
proves the lowering assertion. Conjugating
the identity also gives
$\operatorname{diag}(\widehat g)\tau=\tau g$.
Since $g$ preserves any repeated submodule,
this proves invariance of $Y$ under the
diagonal matrix units.

The nearest repeated flag to $Y$ is of
the form $z^{[I]}$ with $z$ invariant.
Indeed it is fixed by all diagonal actions
of $\widehat g$ with $g$ a signed permutation.
These are isometries fixing $Y$ and
preserving the class of repetitions.
Taking differences of the identity and
individual sign changes and dividing by
two shows invariance under $e_{ii}$.
Applying permutations then gives every
$e_{ji}$. Conversely for any invariant
$z$ we have $\tau z^{[I]}=z^{[I]}$, since
$\tau$ has entries preserving all the cuts
and is an involution. Hence
$\mathcal D(Y,z^{[I]})=\mathcal D(u,z)$,
which proves \eqref{eq:invar61}.

Finally compare $U=Y^{[I]}$ and $V=sU$.
Apply $\tau$ along the second index for
each fixed first index. It sends $U$ to
$u^{[I\times I]}$ and preserves $V$.
For the latter assertion a vector in a
cut of $V$ has each first-index slice
in the corresponding cut of $Y$. Every
new such slice is a sum of diagonal
$e_{ij}$ actions on the old slices, hence
lies in that cut. The reverse inclusion
follows from the involution. This proves
\eqref{eq:turn61} by invariance of distance.
\end{proof}

\begin{corollary}\label{cor:stable61}
Suppose $m_u=0$ and $m_u(E)\le0$ for
every invariant admissible submodule
$E\subseteq H$. Then
\[
                 \Delta(Y)^2\ge2\mathcal N(u)^2.
\]
More generally if $m_u=0$ and
$m_u(E)\le\epsilon$ on this class, where
$\epsilon\ge0$ and $u$ has heights in
$[-R,R]$, then
\begin{equation}\label{eq:stable61}
          \Delta(Y)^2\ge2\mathcal N(u)^2-8R\epsilon .
\end{equation}
\end{corollary}

\begin{proof}
The minimizing $z$ in \eqref{eq:invar61}
can be taken with heights in $[-R,R]$
by the height bound for the nearest
repetition. Pairing by integration over
its cuts gives
\[
                (u,z)=-R m_u+\int_{-R}^R m_u(z(t))\,dt
                                \le 2R\epsilon .
\]
This identity follows by integrating
the second height in the joint law as a
constant plus indicators of half-lines.
Since $\ell H=1$,
\[
            \rho(Y)^2=\mathcal D(u,z)^2
                  =\mathcal N(u)^2+\mathcal N(z)^2-2(u,z)
                  \ge\mathcal N(u)^2-4R\epsilon.
\]
Use Proposition~\ref{prop:dist61}.
\end{proof}

In particular, for the lists constructed
above it would suffice to obtain
$u$ with heights in $[-R,R]$ such that $m_u=0$,
$\widehat gu(t)\subseteq u(t-p)$ for every letter $(g,p)$ of the list
and every $t\in\R$, $\mathcal N(u)^2\ge\lambda N$, and
$m_u(E)\le\epsilon$ for every invariant admissible
submodule $E\subseteq H$, where $8R\epsilon\le\lambda N$. The entire
lowering and exchange conclusion would
then hold in the same ring. These inequalities
involve the specified matrix algebra, so
a bound only on scalar subspaces needs
further justification.

\subsection{Complements in systems of linear relations}
\label{sec:rel62}

\sectionopening{In this subsection, we change the setting of the flag
problem: it suffices to construct a flag in a system of subspaces with
ranks, provided the system has the copy and permutation properties
specified below (including \eqref{eq:swap62}). A regular ring is built
from such a system in Subsection~\ref{sec:op63}. For this we need
complements inside the system (Theorem~\ref{thm:comp62}), obtained from
packings (Lemma~\ref{lem:pack62}) and a shear
(Lemma~\ref{lem:near62}). Algebraic complements chosen arbitrarily in
an ambient vector space need not be distinguished.}

\subsubsection{The subspaces and their ranks}

Let $V$ be a nonzero rational vector space.
For each finite coordinate set $I$ suppose
we have a collection of subspaces of $V^I$
called distinguished subspaces. Require
the following.
\begin{enumerate}
\item The zero and full spaces belong.
The collections are closed under finite
intersections, direct products, images
and inverse images under rational matrices
acting on the coordinate sets.
\item There is a nonnegative real rank
$r$ with $r(V)=1$, $r(0)=0$, $r(X)<r(Y)$
for distinguished $X\subsetneq Y$, and
$r(X\times Y)=r(X)+r(Y)$. For a rational matrix $A$ and
distinguished $X$,
\[
                 r(X)=r(AX)+r(X\cap\ker A).
\]
\item Each collection is complete for
the distance
$\partial(X,Y)=r(X)+r(Y)-2r(X\cap Y)$.
\end{enumerate}
In particular coordinate permutations
preserve rank. Applying rank-nullity to
addition on $X\times Y$ gives
$r(X+Y)+r(X\cap Y)=r(X)+r(Y)$, since
the kernel is the graph of negation on
$X\cap Y$.

Thus $\partial$ is a metric.
For example the triangle inequality follows
by adding $X\cap Y$ and $Y\cap Z$ inside
$Y$ with intersection contained in
$X\cap Z$. By the same
dimension identities, for a fixed distinguished $F$ the
directed deficit $r(X)-r(X\cap Y)$ does not increase when $(X,Y)$
is replaced by $(X+F,Y+F)$ or by $(X\cap F,Y\cap F)$, so these operations
are continuous.

A distinguished linear map between
distinguished subspaces is one whose
graph is distinguished. Such maps can
be composed, added when source and target
agree, and inverted for isomorphisms.
Images and inverse images of distinguished
subspaces under these maps are distinguished.
These facts follow by imposing the graph
conditions in a finite product and projecting
onto the required coordinates. For example, for $f:X\to Y$ and $g:Y\to Z$,
\[
 \Gamma_{g\circ f}=\operatorname{pr}_{13}
 \big((\Gamma_f\times Z)\cap(X\times\Gamma_g)\big).
\]
Applying rank-nullity to the
two projections of a graph also proves
rank-nullity for distinguished maps and
rank preservation for isomorphisms.

Equivalently the starting data may use
subgroups of a uniquely divisible abelian
group and closure under integer matrices.
Indeed the group has the rational action
$(m/n)v$ defined by $nw=mv$, with the
vector space identities following by
clearing denominators. For a distinguished
subgroup $X$, multiplication by a positive
integer $n$ is injective and gives $nX$
distinguished of the same rank as $X$.
Since $nX\subseteq X$, strictness gives
equality. Thus $X$ is a rational subspace,
and the image and inverse-image conditions
for rational matrices follow by clearing a
common denominator.

\subsubsection{Copies and permutations}

Use the uncountable set $\Omega$ of
positions from \S\ref{sec:reg39}.
Suppose its permutations act on these
collections, preserving ranks, intersections,
products and the rational matrix operations.
Supports mean pointwise stabilizer
conditions on this action, as before.
Every distinguished subspace must have
a countable support. The support condition
for a map concerns its graph. Make the
following three assumptions.
\begin{enumerate}
\item For $X\subseteq V^I$, $Y\subseteq V^K$
distinguished with disjoint countable
supports, the subspace in $V^{I\times K}$
requiring each $I$-slice to be in $X$
and each $K$-slice in $Y$ has rank $r(X)r(Y)$.
In particular this gives
$r(X\cap Y)=r(X)r(Y)$ in $V$.
\item For each positive integer $n$ there
is a distinguished subspace $U\subseteq V$
and a distinguished isomorphism
$P:U^n\to V$. We call this a packing.
\item For a countable $S\subseteq\Omega$,
a permutation $g$ fixing $S$ pointwise,
any distinguished $X\subseteq V^I$ and
any $\epsilon>0$, there is a distinguished
automorphism $T$ of $V$ supported off $S$
satisfying
\begin{equation}\label{eq:swap62}
              \partial(T^{[I]}X,gX)<\epsilon ,
\end{equation}
where $T^{[I]}$ acts on each coordinate.
\end{enumerate}

By moving a common countable support, any
packing can be chosen off any given countable
set. The defining properties of the graph
are preserved because they are expressed by
intersections and projections. In particular,
totality refers to the first projection,
and the kernel of this projection on the
graph is zero. The same assertions for
the second projection give invertibility.
Also $r(U)=1/n$, and
$r\big(P(U^k\times\{0\}^{n-k})\big)=k/n$ for $0\le k\le n$.
Thus every rational number in $[0,1]$ is the rank of a
distinguished subspace of $V$.

\begin{lemma}\label{lem:pack62}
Take a packing $P:U^n\to V$ supported
off common countable supports of
$X\subseteq V$ and $Z\subseteq V^n$.
For $C=P(Z\cap U^n)$,
\[
         r(C)=r(Z)/n,\qquad
         r(C\cap X)=r(Z\cap X^n)/n.
\]
\end{lemma}

\begin{proof}
By the first copy assumption
$r(Z\cap U^n)=r(Z)r(U)=r(Z)/n$,
giving the first formula. Intersect the
graph of $P$ with $X^{n+1}$. Its rank is
$r(X)$, the graph having rank one.
Its first projection lies in $X^n\cap U^n$
of rank $r(X)$, again by the first copy
assumption. Its last projection lies in $X$.
Both projections are injective, hence
both images fill the indicated spaces by
strictness of rank. This gives
$P(X^n\cap U^n)=X$.
Now $C\cap X=P(Z\cap X^n\cap U^n)$
and the same calculation gives the second
formula. Here $Z\cap X^n$ is supported
on the union of the supports of $Z,X$.
\end{proof}

\subsubsection{A shear and passage to the limit}

\begin{lemma}\label{lem:near62}
For each distinguished $X\subseteq V$
and $\epsilon>0$ there is a distinguished
$C\subseteq V$ such that
\begin{equation}\label{eq:near62}
          r(X\cap C)<\epsilon,\qquad
                    1-r(X+C)<\epsilon .
\end{equation}
\end{lemma}

\begin{proof}
Fix a rational $p\in[0,1]$ and let $C$
range over the distinguished subspaces
of rank $p$. Set
\[
       h=r(X\cap C),\qquad b=1-r(X+C),\qquad
                         h-b=r(X)+p-1 .
\]
We show that both $h$ and $b$ can be
decreased whenever their product is
bounded below by a positive number.

Move a common countable support of $X,C$
to a disjoint set by a permutation $g$.
For any $\delta>0$ take $T$ from
\eqref{eq:swap62} for $X\cap C$ with
error $\delta$ and no forbidden positions.
Then
\[
       r\big(T(X\cap C)\cap(X+C)\big)\le h(1-b)+\delta .
\]
Indeed the corresponding intersection with
$g(X\cap C)$ has rank exactly $h(1-b)$,
and intersection contracts distance.
Now take in $V^2$ the distinguished
subspace
\[
                Z=\{(x,y):x\in C,\ y-Tx\in C\}.
\]
It has rank $2p$ by projection onto $x$.
In $Z\cap X^2$ the first coordinate must
lie in $X\cap C$ with $Tx\in X+C$.
The kernel of the projection onto $x$
has rank $h$. Thus
\[
                  r(Z\cap X^2)\le 2h-hb+\delta .
\]
Choose a fresh packing with $n=2$ in
Lemma~\ref{lem:pack62}. It supplies a new
$C'$ of rank $p$ with
\[
                 r(C'\cap X)\le h-\tfrac12 hb+\delta/2 .
\]

Let $h_*$ be the infimum of $h$ at fixed
$p$ and $b_*=h_*-(r(X)+p-1)$ the
corresponding infimum of $b$. Let
$\delta$ tend to zero and $h$ to $h_*$
in this inequality. Since the left side
is at least $h_*$ we get $h_*b_*=0$.
Both are nonnegative. Choose $p$ with
$|r(X)+p-1|<\epsilon/2$ and then $C$
with $h<h_*+\epsilon/2$. The fixed
difference gives \eqref{eq:near62}.
\end{proof}

\begin{theorem}\label{thm:comp62}
Every distinguished $X\subseteq V^I$
has a distinguished complement.
\end{theorem}

\begin{proof}
\proofstep{One coordinate}
First work in $V$. For any $C$ put
\[
                 E(C)=r(X\cap C)+1-r(X+C).
\]
Given $\delta>0$ take $B$ satisfying
\eqref{eq:near62} for $X\cap C$ with
error $\delta$ and set $C_0=C\cap B$.
We have $r(X\cap C_0)\le\delta$ and,
writing $h=r(X\cap C)$ and
$b=1-r(X+C)$,
\[
         r(C)-r(C_0)\le 1-r(B)\le h+\delta .
\]
Consequently
\[
         1-r(X+C_0)= b+r(C)-r(C_0)-h+r(X\cap C_0)
                        \le b+2\delta .
\]
Take $D_0$ satisfying \eqref{eq:near62}
for $X+C_0$ with error $\delta$, and put
$C'=C_0+D_0$. Then $r(D_0)\le b+3\delta$
and $1-r(X+C')\le\delta$.

Also
\[
          r(X\cap C')\le r(X\cap C_0)+
                              r((X+C_0)\cap D_0)\le2\delta .
\]
Indeed $X\cap C'$ is contained in
$C_0+((X+C_0)\cap D_0)$ and the first
term bounds the rank in $C_0$. It follows
that
\[
             E(C')\le3\delta,\qquad
             \partial(C,C')\le E(C)+4\delta ,
\]
the distance bound being obtained through
$C_0$. Start at zero and denote the successive choices by
$C^{(n)}$ with $\delta=2^{-n}$ at step $n\ge1$. Then
\[
 \partial(C^{(n)},C^{(n+1)})\le 3\cdot2^{-n}+4\cdot2^{-n-1}
 =5\cdot2^{-n}\qquad(n\ge1).
\]
Completeness gives a limit $C_\infty$
and continuity gives $E(C_\infty)=0$.
Strictness implies $X\oplus C_\infty=V$.

\proofstep{Several coordinates}
Now split off one coordinate of $V^I$.
Choose a complement $B$ to the image of
$X$ in the first coordinate and, by
induction, a complement $C$ to
$\{w:(0,w)\in X\}$ on the remaining
coordinates. Then $(B\times C)\cap X=0$. Its rank is $|I|-r(X)$ by
rank-nullity for the projection, so it
is a complement. The empty coordinate set
is immediate.
\end{proof}

\subsection{From linear relations to a complete regular ring}
\label{sec:op63}

\sectionopening{In this subsection, we continue with the data of
Subsection~\ref{sec:rel62} and carry the flag, its prescribed lowerings
and its exchange displacement into the setting of
Hypothesis~\ref{hyp:weighted61}. The endomorphisms with distinguished
graphs form a complete regular ring $R$
(Proposition~\ref{prop:ring63}); distinguished subspaces give
admissible submodules over $R$ (Lemma~\ref{lem:phi63}); and an
ultrapower of $R$ satisfies all the ring and support assumptions
(Theorem~\ref{thm:take63}). We use approximation of permutations only
on finite lists. Corollary~\ref{cor:rank63} states the resulting form
of Hypothesis~\ref{hyp:weighted61}.}

\subsubsection{The ring defined by graphs}

Let $R$ consist of the endomorphisms
of $V$ with distinguished graphs. This
is a ring by the graph operations in
\S\ref{sec:rel62}. Rational multiples of
the identity belong to its center since
the corresponding graphs are distinguished
and the endomorphisms are rational linear.
Write
\[
                  \rho(f)=r(fV).
\]
For a matrix with entries in $R$ the
induced map on powers of $V$ is
distinguished, since it is a sum of maps
factoring through coordinate projections
and inclusions. Conversely, any such
distinguished map is given by a matrix over
$R$ by taking its separate entries.

\begin{proposition}\label{prop:ring63}
The ring $R$ is regular and complete with
the rank $\rho$ of \S\ref{sec:lifts}.
The permutations of $\Omega$ act by
rank-preserving automorphisms with countable
supports for the elements, and the first
two ring assumptions in \S\ref{sec:reg39}
hold.
\end{proposition}

\begin{proof}
\proofstep{Regularity}
If $V=X\oplus Y$ with both summands distinguished,
the projection $P$ onto $X$ along $Y$ has distinguished graph
\[
 \Gamma_P=\{(v,w)\in V^2:w\in X,\ v-w\in Y\}.
\]
By Theorem~\ref{thm:comp62}
this gives projections onto $fV$ and
$\ker f$ for $f\in R$.
Invert $f$ on a distinguished complement
of $\ker f$, composing the inverse with
the projection onto $fV$. This gives
$a\in R$ with $faf=f$.

\proofstep{Rank and completeness}
Rank is faithful by strictness, subadditive
because $(f+h)V\subseteq fV+hV$, and
$\rho(fh)\le\min(\rho(f),\rho(h))$ by
rank-nullity and inclusion. Also
$\rho(1)=1$, and orthogonal idempotents
have disjoint images with sum equal to the
image of their sum. Thus their ranks add.

For the graphs $\Gamma_f,\Gamma_h$ the
intersection projects isomorphically to
$\ker(f-h)$ on the first factor. Hence
\begin{equation}\label{eq:graph63}
                     \partial(\Gamma_f,\Gamma_h)
                                      =2\rho(f-h).
\end{equation}
Graphs are closed among distinguished
subspaces for this distance. Indeed, rank
one and intersection zero with $0\times V$
are closed conditions, which ensure that
the first projection is injective and
has image of rank one, necessarily $V$.
This proves completeness.

\proofstep{Permutations and supports}
The action of a permutation on the graph
of $f$ is a graph by the same projection
test. The action preserves all graph
operations, since these use intersections,
products and rational matrices. It thus
defines an action by ring automorphisms
preserving $\rho$. Every graph has a
countable support.

If $\Gamma_f$ and a distinguished
$X\subseteq V^I$ have disjoint countable
supports, then $f^{[I]}$ preserves $X$.
Indeed the subspace of the graph of
$f^{[I]}$ with both vectors in $X$ has
rank $r(X)r(\Gamma_f)=r(X)$ by the first
copy assumption. Its first projection
therefore fills $X$. Apply this with
$X=\Gamma_h$ for $h$ supported off $f$.
Preservation of the graph gives $fh=hf$.
Further, the subspaces $\ker f$ and $hV$
have disjoint supports, so
\[
    \rho(fh)=r(hV)-r(hV\cap\ker f)
              =\rho(h)-\rho(h)(1-\rho(f))=\rho(f)\rho(h).
\]

\proofstep{Matrix units}
Conjugate the ordinary matrix
units on $U^n$ by any packing $P:U^n\to V$.
Their conjugates are distinguished by
composition of graphs. They give a system
of matrix units with diagonal sum one and
diagonal ranks $r(U)=1/n$.
\end{proof}

\subsubsection{Transporting all the cut ranks}

For a distinguished $X\subseteq V^I$
put
\[
      \Phi(X)=\{\,f\in R^I:
              (f_i(v))_{i\in I}\in X\text{ for every }v\in V\,\}.
\]
This is a right $R$-submodule since right
multiplication composes all entries on
the source.

\begin{lemma}\label{lem:phi63}
The submodule $\Phi(X)$ is admissible
and has length $r(X)$. This construction
preserves intersections, products, and
images and inverse images under matrices
over $R$.
\end{lemma}

\begin{proof}
If $P$ projects onto $X$ along a
distinguished complement, the image
condition is $Pf=f$, so
$\Phi(X)=P R^I$. Intersections, products
and inverse images follow from the
definition. For a matrix $A$ we have
$A\Phi(X)\subseteq\Phi(AX)$. For the
reverse inclusion choose a distinguished
complement to $\ker A\cap X$ inside $X$
by intersecting $X$ with a distinguished
complement in $V^I$. Inverting $A$ on
this complement gives a distinguished
section $AX\to X$. Composing that section
with any column from $\Phi(AX)$ gives a
column of operators with distinguished
graphs, providing the required lift.

For one coordinate we have $P\in R$, and the length
of $P R$ is $\rho(P)=r(X)$ by
\S\ref{sec:lifts}. For more coordinates
project to the first. Both the image and
the kernel are transported to the
corresponding submodules by what we just
proved. The kernel identifies with a
subspace on the remaining coordinates.
Induction, rank-nullity and additivity
of length prove the result.
\end{proof}

\subsubsection{Exact implementation in the limit}

\begin{theorem}\label{thm:take63}
There is a complete ring $D$ with the
ring and support assumptions of
\S\ref{sec:reg39} and
a unital rank-preserving embedding
$R\to D$. The map taking $X$ to the
submodule of $D^I$ generated by $\Phi(X)$
preserves the assertions of
Lemma~\ref{lem:phi63}, with the matrices
mapped by this embedding. In particular
it preserves the lowering conditions and
all normalized exchange distances of
bounded flags.
\end{theorem}

\begin{proof}
\proofstep{The ultrapower}
Let $D$ be the rank ultrapower of $R$
along a nonprincipal ultrafilter on the
positive integers. For all assertions
except implementation use the proof of
Lemma~\ref{lem:extend44}. Indeed regularity
uses coordinate inverses, completeness
uses coordinate Cauchy representatives,
and disjoint supports can be arranged on
representatives by two permutations fixing
the respective classes. None of these
steps needs the implementing units.
The constant inclusion preserves rank.
In particular each element of $D$ has
a countable support by taking a countable
union over its representative.

\proofstep{Implementing units}
To check implementation, take a finite
list represented by operators $f_{i,n}$
in $R$, a countable set $S$ and a
permutation $g$ fixing $S$ pointwise.
At coordinate $n$ apply \eqref{eq:swap62}
to the product of the graphs of all the
$f_{i,n}$, with accuracy $1/n$. This
gives a single distinguished automorphism
$T_n$ of $V$ supported off $S$. Acting
on both coordinates of a graph gives the
graph of $T_n f_{i,n} T_n^{-1}$. As the
permutation preserves products and
$\partial$ adds on products, we get
\[
      2\rho(T_n f_{i,n}T_n^{-1}-g f_{i,n})<1/n
\]
for every $i$, by \eqref{eq:graph63}.
Consequently the class of $(T_n)$ is an
implementing unit in $D$. It is supported
off $S$ by taking the union of the chosen
supports.

\proofstep{Transport of submodules and flags}
Extension of a column image over $R$ is
the column image of the extended matrix.
Its length is unchanged by the matrix
assertion of Lemma~\ref{lem:extend44},
applied to a constant matrix. For kernels,
any matrix $A$ over $R$ has a matrix $B$
over $R$ with $ABA=A$, by the same
distinguished complements and inversion
used for a single operator. Thus the kernel
is the image of $1-BA$ before and after
extension. Inverse images of a projected
module with projection $P$ are kernels of
$(1-P)A$. Intersections are inverse images
of products along the diagonal. These
calculations prove the transport claims.

For bounded flags transport the cuts.
Their monotonicity persists, and all
individual and intersection lengths agree,
so their joint laws agree after the same
normalization. The construction commutes
with repetition and the permutations of
coordinates used to define the exchange.
\end{proof}

\begin{corollary}\label{cor:rank63}
In Hypothesis~\ref{hyp:weighted61} one
can replace the complete rings by systems
of distinguished subspaces satisfying
\S\ref{sec:rel62}, using $r$ in place of
module length in all joint laws. The same
holds in the sufficient version requiring
only the specified lists. In particular,
the systems and the height bounds can
both vary with $J$.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:take63} separately
at each scale to the system and flag for
the prescribed list. The lowerings involve
integer matrices, and \eqref{eq:mass61}
depends only on joint laws. The ring
assertion follows with the same $\lambda$.
\end{proof}

\section{Matrix volumes and bounded flags}\label{sec:grp21}

\sectionopening{In this section, we construct a bounded flag with the
exchange bound of Subsection~\ref{sec:weighted61} from a function $v$ on
full matrices over $M_d(\Q[z,z^{-1}])$, called a matrix volume.
Subsection~\ref{sec:vol64} states the volume rules and attaches to $v$
a monotone function $\nu$ on lattices
(Proposition~\ref{prop:measure64}). Subsection~\ref{sec:layer65} turns
$\nu$ into a rank (Lemma~\ref{lem:rank65}) and builds a step flag $Y$
with $\Delta(Y)^2\ge D_*$ (Theorem~\ref{thm:layer65});
Corollary~\ref{cor:layer65} states what is still needed to reach
Theorem~\ref{thm:limit60}. Subsection~\ref{sec:clean66} makes the rank
strict and the system complete (Lemma~\ref{lem:strict66},
Theorem~\ref{thm:limit66}, Corollary~\ref{cor:clean66}), as required in
Section~\ref{sec:grp22}.}

\subsection{A matrix volume and the subspaces it measures}
\label{sec:vol64}

\sectionopening{In this subsection, we give a more concrete reduction for
the bounded flag of Subsection~\ref{sec:weighted61}. It starts with a
function $v$ of finite matrices satisfying the volume rules below and
the lower bound \eqref{eq:merge64}. Lemma~\ref{lem:generic64} tests
inclusions of lattices, and Proposition~\ref{prop:measure64} attaches
to $v$ a monotone function $\nu$ on lattices with the exactness
identity \eqref{eq:exact64}. Subsection~\ref{sec:layer65} uses $\nu$ to
obtain a flag with the required exchange bound using only an interval
of integer shifts. We separate the matrix inequalities from the
problem of realizing the resulting system with the additional
structure of Subsection~\ref{sec:rel62}.}

\subsubsection{Two rings and a volume condition}

Let $I$ have size $d\ge1$ and let
$\mathcal T$ be a spanning list as in
\S\ref{sec:weighted61}. Take a central
indeterminate $z$ and put
\[
        \Lambda=M_d(\Q[z,z^{-1}]),\qquad
        \Lambda_+=M_d(\Q[z]).
\]
In $\Lambda_+$ let $\mathcal O$ be the
subring generated by $\Q[z]\,1$ and the
matrices $z^p g$ for $(g,p)\in\mathcal T$.
Choose an integer $h\ge1$ so that each
matrix unit occurs as a word of degree at
most $h$. Then
\begin{equation}\label{eq:order64}
                     z^h\Lambda_+\subseteq\mathcal O
                                          \subseteq\Lambda_+,
\end{equation}
by multiplying the words by further
scalar powers and taking linear combinations.
Every finite list of elements of $\Lambda$
can therefore be put in $\mathcal O$
by a common nonnegative shift.

Call a rectangular matrix over $\Lambda$
full if it has a right inverse over
$\Lambda$. This includes matrices with
an empty row set. Use a real function $v$ on full
matrices of all finite sizes satisfying
the following conditions.

\begin{enumerate}
\item $v(1)=0$ for the $1\times1$ identity
matrix, and
\[
 v\begin{pmatrix} M&0\\0&M'\end{pmatrix}=v(M)+v(M')
 \qquad(M,M'\ \text{full}).
\]
\item $v(FM)\le v(M)$ for square $F$ over
$\Lambda_+$, and $v(MG)\le v(M)$ for any
compatible rectangular $G$ over $\mathcal O$,
whenever both matrices being evaluated
are full.
\item For full $M$ and integers $a_i$, one
for each row $i$ of $M$,
\[
                 v\big(\operatorname{diag}(z^{a_i})M\big)
                                =v(M)-\sum_i a_i .
\]
\item For full $A,B$ and every $C$ of the
appropriate size,
\begin{equation}\label{eq:tri64}
        v\begin{pmatrix} A&C\\0&B\end{pmatrix}
                                  \ge v(A)+v(B).
\end{equation}
The block matrix is full, as one sees by
first solving the second row and then
the first with the given right inverses.
\end{enumerate}

These rules imply $v(\Pi M\Pi')=v(M)$ for
full $M$ and permutation matrices $\Pi,\Pi'$
of the appropriate sizes, by applying
the corresponding inequalities in both
directions. Also $v(M)=0$ for every full
$M$ with empty row set. Indeed such matrices map to
one another by right multiplication,
and their common value is additive under
direct sums. Row shears by arbitrary
matrices over $\Lambda$ preserve $v$.
For shears over $\Lambda_+$ this follows
by using the inverse shear. In general
multiply the rows receiving the additions
by a common positive power of $z$ so the
scaled coefficients belong to $\Lambda_+$,
then undo the row scaling. The two changes
of value cancel.

Inside matrices over $\Lambda$ define
$\tau=(E_{ji})_{i,j\in I}$ from the
constant matrix units in $\Lambda$.
For an integer $k\ge0$ put
\[
                      v_k=v\big([\,1,\ z^k\tau\,]\big),
\]
with $d$ rows. Right multiplication by
$\operatorname{diag}(1,z)$ and restriction to the first
block of columns give
\[
 v_k\ge v_{k+1}\ge0\qquad(k\ge0).
\]
For $k\ge h$ all entries lie in $\mathcal O$, so the matrix
is a right multiple of the identity over $\mathcal O$ and $v_k=0$.

We impose the additional bound
\begin{equation}\label{eq:merge64}
                           \sum_{k=0}^{h-1}v_k\ge dD_*
\end{equation}
for some $D_*>0$. For the flag problem
of \S\ref{sec:weighted61} one needs
$D_*\ge\lambda N$, where $N=\log_2 d$ and
$\lambda>0$ is a constant independent of $d$.

For comparison, suppose these volume rules
hold with real exponents in the group
algebra of $(\R,+)$, using finite sums,
nonnegative exponents for the positive
ring and all nonnegative scalar shifts
in the generating set of the right order.
The restriction gives the rules above,
since right inverses and ring containments
are preserved under inclusion. The
integral lower bound
\[
           \int_0^\infty v\big([\,1,\ z^a\tau\,]\big)\,da
                                               \ge dD_*
\]
implies \eqref{eq:merge64}. The integrand
$a\mapsto v([\,1,\ z^a\tau\,])$ is nonincreasing
and vanishes for $a\ge h$, so
\[
 \int_0^\infty v\big([\,1,\ z^a\tau\,]\big)\,da
 \le\sum_{k=0}^{h-1}v_k .
\]

\subsubsection{Linear conditions with auxiliary variables}

Let $\mathcal V$ be the product of the
left $\Lambda$-modules $\Lambda^m/L$
over integers $m\ge0$ and left submodules
$L\subseteq\Lambda^m$. Use the left action
on all components. Let $\mathcal U$ be
the product in $\mathcal V$ of the images
of $\mathcal O^m$ in these quotients.
It is a $\Q$-subspace with
$\mathcal O\,\mathcal U\subseteq\mathcal U$. We use the product so that
a relation can be tested on the tuple
given by free generators subject to exactly
the equations under consideration.

For matrices $P,S$ over $\Lambda$ with
the same number $m$ of columns define
the subspace
\begin{equation}\label{eq:cut64}
        X(P,S)=\{\,P x:x\in\mathcal U^m,\ Sx=0\,\}
                                        \subseteq\mathcal V^n ,
\end{equation}
where $n$ is the number of rows of $P$.
Entries act by left multiplication, in the
displayed order. Use the word \emph{lattice}
for a subspace with such a presentation
for which the stacked matrix
$\binom P S$ is full. Then $S$ is full as
well, by taking the corresponding columns
of a right inverse of the stack. We include
$X(P,\varnothing)=P\mathcal U^m$ for
a full matrix $P$, with the empty system
of equations.

\begin{lemma}\label{lem:generic64}
For two such presentations with $P,Q$ both having $n$ rows,
\[
          X(P,S)\subseteq X(Q,T)
\]
if and only if there are matrices $A$
over $\mathcal O$ and $B$ over $\Lambda$
of appropriate sizes with
\begin{equation}\label{eq:generic64}
                  \binom P0=\binom Q T A+B S .
\end{equation}
\end{lemma}

\begin{proof}
Given the equation, for $x$ as in
\eqref{eq:cut64} take $y=Ax$. Then
$y$ has entries in $\mathcal U$,
$Ty=0$ and $Qy=Px$.

Conversely, form the quotient of the free
left module on $m$ generators by the left
span of the rows of $S$. Use the images
of its generators as the entries of $x$
at this factor of $\mathcal V$, with zero
at every other factor. Thus
$x\in\mathcal U^m$ and $Sx=0$. By the
inclusion there is $y$ with entries in
$\mathcal U$ satisfying $Ty=0$ and
$Qy=Px$. At the chosen factor the entries
of $y$ are given by combinations of the
generators with coefficients in $\mathcal O$.
Place these coefficients in the rows of
$A$. The difference between the left
side of \eqref{eq:generic64} and its first
right-hand term has rows giving zero
in this quotient. Each row is therefore
a left combination of rows of $S$. These
combinations give $B$.
\end{proof}

\begin{proposition}\label{prop:measure64}
There is a well-defined monotone function
on these lattices given by
\begin{equation}\label{eq:measure64}
          \nu\big(X(P,S)\big)=v\binom P S -v(S).
\end{equation}
For lattices $X\subseteq\mathcal V^n$,
$X'\subseteq\mathcal V^{n'}$ and every integer $a$,
\[
 \nu(X\times X')=\nu(X)+\nu(X'),\qquad
 \nu(z^a X)=\nu(X)-na .
\]
For $X\subseteq\mathcal V^n$ and
$Y\subseteq\mathcal V^m$ lattices, and
any $m$ by $n$ matrix $F$ over $\Lambda$,
both $FX+Y$ and $X\cap F^{-1}Y$ are
lattices and
\begin{equation}\label{eq:exact64}
         \nu(FX+Y)+\nu(X\cap F^{-1}Y)=\nu(X)+\nu(Y).
\end{equation}
\end{proposition}

\begin{proof}
\proofstep{Independence of the presentation}
For the inclusion of Lemma~\ref{lem:generic64}
consider the matrix
\[
                   \begin{pmatrix}
                       Q&P\\ T&0\\ 0&S
                    \end{pmatrix}.
\]
In block triangular form the upper left
diagonal block is $\binom Q T$ and the
lower right block is $S$. By
\eqref{eq:generic64} the off-diagonal
block can be removed by a row shear using
$-B$ and a column shear using $-A$. The
latter and its inverse are over $\mathcal O$.
Thus the value is $v\binom Q T+v(S)$.
Permuting the column blocks and the
last two row blocks instead, we obtain
the diagonal blocks $\binom P S$ and
$T$. By \eqref{eq:tri64},
\[
                 v\binom P S+v(T)
                              \le v\binom Q T+v(S).
\]
This proves monotonicity of the proposed
difference, hence independence of the
presentation by using both inclusions.
Direct products use block diagonal
presentations with row permutations, and
shifts use the row scaling rule on just
the rows of $P$.

\proofstep{The identity \eqref{eq:exact64}}
Write
$X=X(P,S)$, $Y=X(Q,T)$ and consider
\[
      A=\begin{pmatrix}
            P&0\\ FP&-Q\\ S&0\\0&T
         \end{pmatrix},
      \qquad
      B=\begin{pmatrix}
            FP&-Q\\ S&0\\0&T
         \end{pmatrix}.
\]
The matrix $A$ is full by a row shear
using $-F$, a sign change and a permutation
reducing it to the block sum of
$\binom P S,\binom Q T$. This also gives
$v(A)=v\binom P S+v\binom Q T$.
The row submatrix $B$ is full. Reading
its top block as the defining map gives $FX+Y$,
while reading $B$ as the equations in
$A$ gives $X\cap F^{-1}Y$. Hence the
two values on the left of
\eqref{eq:exact64} are
$v(B)-v(S)-v(T)$ and $v(A)-v(B)$.
This proves the identity.
\end{proof}

Taking $F=1$ gives
\[
 \nu(X+Y)+\nu(X\cap Y)=\nu(X)+\nu(Y)
 \qquad(X,Y\subseteq\mathcal V^n\ \text{lattices}).
\]
Also
$\nu(P\mathcal U^m)=v(P)$ for full $P$.
In particular $\nu(\mathcal U)=0$.

The test for inclusion concerns the existence
of solutions $y$ with entries in
$\mathcal U$. Testing only on a free
module can lose that condition. For
example take $d=2$ and include all matrix
units with degree one, giving
$\mathcal O=\Q[z]1+z\Lambda_+$. Put
$F=E_{11}$ and use $P=(z^{-1},0)$,
$S=(-F,1)$ in \eqref{eq:cut64}.
Compare the result with the lattice
$\sum_{i,j}E_{ij}\mathcal U$, presented
by the block row of all matrix units.
Both presentations are full.

On the free factor $\Lambda$ with one
generator, $x,Fx\in\mathcal O$ implies
$x\in z\Lambda_+$. Indeed the constant
coefficient of $x$ must be scalar and so
must its product on the left by $F$.
Hence $z^{-1}x\in\Lambda_+=
\sum_{i,j} E_{ij}\mathcal O$, giving the
proposed inclusion there. But the quotient
on two generators by the row $(-F,1)$
identifies with $\Lambda$ with the specified
generators $1,F$. The allowed entries in
that factor are $\mathcal O+\mathcal O F
\subseteq\Lambda_+$. The pair $1,F$
satisfies the equation and maps to
$z^{-1}$, which is outside
$\sum_{i,j}E_{ij}(\mathcal O+\mathcal O F)$.
Extending by zero in all other factors
disproves the inclusion in $\mathcal V$.

\subsection{A bounded flag from an interval of integer shifts}
\label{sec:layer65}

\sectionopening{In this subsection, we use the two rings and the matrix
volume of Subsection~\ref{sec:vol64} to define a rank $r$ on
distinguished subspaces of the powers of $V=\mathcal C/\mathcal Z$
(Lemma~\ref{lem:rank65}) and a step flag $Y$ on $V^I$ with
$\Delta(Y)^2\ge D_*$ (Theorem~\ref{thm:layer65}). The constructions
involve only a fixed number of shifts for each given list; the vector
spaces themselves may be infinite dimensional.
Corollary~\ref{cor:layer65} states the representation property that
would give Theorem~\ref{thm:limit60}, and
Subsection~\ref{sec:clean66} secures two parts of it.}

\subsubsection{A quotient with a nonnegative rank}

Put
\[
       \mathcal C=\sum_{i,j\in I} E_{ij}\mathcal U,\qquad
       w=4h,\qquad \mathcal Z=z^w\mathcal C,
       \qquad V=\mathcal C/\mathcal Z.
\]
Here $\mathcal C$ is a lattice, since the
block row of the $E_{ij}$ has a right
inverse using the diagonal units. It is
stable under $\Lambda_+$ by multiplication
of matrix units and stability of
$\mathcal U$ under $\Q[z]$. Moreover,
\begin{equation}\label{eq:contain65}
                 z^h\mathcal C\subseteq\mathcal U
                                \subseteq\mathcal C
\end{equation}
by \eqref{eq:order64} and the identity
$\sum_i E_{ii}=1$.
Thus $\mathcal Z\subseteq\mathcal C$
and the action of $\Lambda_+$ descends
to $V$.

For a subspace $X\subseteq V^n$ write
$\widetilde X$ for its preimage in
$\mathcal C^n$. Take as distinguished
those $X$ whose preimages are lattices.
Define
\begin{equation}\label{eq:rank65}
           r(X)=\frac{\nu(\widetilde X)-\nu(\mathcal Z^n)}w .
\end{equation}

\begin{lemma}\label{lem:rank65}
These subspaces contain $0$ and $V^n$ for every
$n\ge0$, and are closed under intersections,
products, images and inverse images for
matrices over $\Lambda_+$. For distinguished
$X\subseteq X'\subseteq V^n$ and
$X''\subseteq V^{n''}$, and every $m$ by $n$
matrix $F$ over $\Lambda_+$,
\[
 \begin{gathered}
 0\le r(X)\le r(X'),\qquad r(0)=0,\qquad r(V)=1,\\
 r(X\times X'')=r(X)+r(X''),\qquad
 r(FX)+r(X\cap\ker F)=r(X).
 \end{gathered}
\]
\end{lemma}

\begin{proof}
The two extreme preimages are
$\mathcal Z^n$ and $\mathcal C^n$.
Their $\nu$ values differ by $nw$.
Monotonicity and the product assertions
follow from Proposition~\ref{prop:measure64}.
Intersections are computed on the
preimages, which are closed under this
operation by \eqref{eq:exact64}.
For an $m$ by $n$ matrix $F$ over
$\Lambda_+$ the preimages of an image
and an inverse image are given by
\[
          \widetilde{FX}=F\widetilde X+\mathcal Z^m,\qquad
          \widetilde{F^{-1}Y}=
                       \mathcal C^n\cap F^{-1}\widetilde Y .
\]
In the second formula $Y\subseteq V^m$
is distinguished. Both right sides are
lattices. In particular the lift of
$X\cap\ker F$ is
$\widetilde X\cap F^{-1}\mathcal Z^m$.
Use \eqref{eq:exact64} for $\widetilde X$
and $\mathcal Z^m$, subtract the two
normalizing terms in \eqref{eq:rank65}
and divide by $w$. This gives
$r(FX)+r(X\cap\ker F)=r(X)$.
\end{proof}

Strictness for $r$ is not assumed.
Nevertheless rank-nullity for the sum map
gives
\[
 r(X+Y)+r(X\cap Y)=r(X)+r(Y)
 \qquad(X,Y\subseteq V^n\ \text{distinguished}),
\]
so two step
flags have nonnegative joint masses by
\eqref{eq:mass48}. For a space of positive
rank divide by that rank to obtain the
joint probability law. In particular the
normalized $\mathcal D$ and $T$ of
\S\ref{sec:tail58} can be used for the
following calculation.

\subsubsection{The exchange bound}

\begin{theorem}\label{thm:layer65}
Let $\mathcal T$ span and assume the
volume rules and \eqref{eq:merge64}.
In the system of Lemma~\ref{lem:rank65}
there is a step flag $Y$ on $V^I$ with
integer heights in $[-h,4h]$ respecting
all letters of $\mathcal T$ and satisfying
\[
                            \Delta(Y)^2\ge D_* .
\]
Here $\Delta$ is the normalized exchange
of \S\ref{sec:weighted61}.
\end{theorem}

\begin{proof}
\proofstep{The cuts}
For every integer $j$ put
\[
     u_j=\big((z^j\mathcal U\cap\mathcal C)+\mathcal Z\big)/
                                 \mathcal Z\ \subseteq V,
        \qquad u(t)=u_{\lceil t\rceil}.
\]
Each cut is distinguished since shifts,
intersections and sums give lattices.
We have $u_{j+1}\subseteq u_j$ because
$z\mathcal U\subseteq\mathcal U$. By \eqref{eq:contain65},
$u_j=V$ for $j\le-h$ and $u_j=0$ for
$j\ge w$. For $(g,p)\in\mathcal T$ its
constant matrix $\widehat g\in\Lambda_+$
acts on $V$, and $z^p\widehat g\in\mathcal O$.
Consequently
$\widehat g z^j\mathcal U\subseteq
z^{j-p}\mathcal U$. As $\widehat g$
also preserves $\mathcal C,\mathcal Z$,
it sends $u_j$ into $u_{j-p}$.

\proofstep{The flag $Y$}
Set $Y=\tau u^{[I]}$, regarding the
entries $E_{ji}$ of $\tau$ as operators
on $V$. The matrix identities of
Lemma~\ref{lem:turn61} give the required
lowerings and
\begin{equation}\label{eq:turn65}
               \Delta(Y)=\mathcal D(\tau u^{[I]},u^{[I]}).
\end{equation}
Indeed the proof of \eqref{eq:turn61}
only uses the matrix-unit identities,
invariance under the corresponding
operators, preservation of rank by the
involution and the definition of the joint
law. All hold here by Lemma~\ref{lem:rank65}.

\proofstep{The directed deficits}
For integers $0\le k<h$ and
$1\le j\le w-h-k$, the preimages of
$u_j,u_{j+k}$ are exactly
$z^j\mathcal U,z^{j+k}\mathcal U$.
For $i\in\{j,j+k\}$ we have $i\ge0$
and $w-i\ge h$, giving
$\mathcal Z\subseteq z^i\mathcal U
\subseteq\mathcal C$ by \eqref{eq:contain65}.
The matrix $\tau$ satisfies
$\tau\mathcal Z^{d}=\mathcal Z^{d}$.
The directed deficit at these levels is
therefore
\begin{align}
 &r\big(\tau u_{j+k}^{[I]}+u_j^{[I]}\big)
                       -r\big(u_j^{[I]}\big)\nonumber\\
 &\qquad =\frac{\nu\big(z^j(\mathcal U^d+
                              z^k\tau\mathcal U^d)\big)
                          -\nu(z^j\mathcal U^d)}{w}
            =\frac{v_k}{w} .                         \label{eq:diff65}
\end{align}
The last equality uses cancellation of the shifts and
\[
 \mathcal U^d+z^k\tau\mathcal U^d=[\,1,\ z^k\tau\,]\mathcal U^{2d}.
\]

\proofstep{Integration}
Write $T(b)=T(\tau u^{[I]},u^{[I]};b)$.
The identity \eqref{eq:tail58} for step
flags is just a sum over the joint masses.
At $b=k$ its integral, with variable
translated by $k$, includes
\eqref{eq:diff65} on each unit interval
$(j-1,j]$ above, divided by the total
rank $d$. All other contributions are
nonnegative. Hence
\[
             T(k)\ge \frac{w-h-k}{wd}\,v_k
                                \ge\frac{v_k}{2d}.
\]
The difference of the joint heights is
symmetric by the involution $\tau$ and
takes integer values. Thus $T$ is affine
on every interval $[k,k+1]$ and eventually
zero. As in Theorem~\ref{thm:tail58},
\[
        \Delta(Y)^2=4\int_0^\infty T(b)\,db
          =2T(0)+4\sum_{k\ge1}T(k)
          \ge\frac1d\sum_{k=0}^{h-1}v_k\ge D_*.
\]
This proves the assertion.
\end{proof}

\begin{corollary}\label{cor:layer65}
Suppose there is a $\lambda>0$ such that
for every $t_0$ and sequence of permutations
in \S\ref{sec:dyad60}, an unbounded set
of $J$ has the following property. The
volume rules and \eqref{eq:merge64} hold
for the list of \S\ref{sec:weighted61} at
$J$ with $D_*=\lambda N$. The cuts of $Y$
in Theorem~\ref{thm:layer65} can also be
represented in a system as in
\S\ref{sec:rel62} on the fixed $\Omega$,
preserving their
inclusions, the lowerings, their ranks
and the ranks of intersections of their
two placements for the exchange. Then
the conclusion of Theorem~\ref{thm:limit60}
holds.
\end{corollary}

\begin{proof}
Use the represented cuts to form the
same step flag, with the same full and
zero extreme cuts. Indeed the extreme
ranks force these two cuts by strictness
in the receiving system. The joint masses
of the exchange are unchanged by
\eqref{eq:mass48}. Now use
Corollary~\ref{cor:rank63}.
\end{proof}

The representation assumption in this
corollary is substantial. A monotone
rank can identify different subspaces at
distance zero. Even a strict rank system
requires the completeness, independence,
packing and permutation assumptions for
the passage through \S\ref{sec:op63}.
The argument proves the displacement
inequality before that passage.

\subsection{Removing zero distances and completing the system}
\label{sec:clean66}

\sectionopening{In this subsection, we secure two of the requirements
of Subsection~\ref{sec:rel62} for the flag of
Theorem~\ref{thm:layer65} without any further hypothesis: strict rank
(Lemma~\ref{lem:strict66}) and completeness
(Theorem~\ref{thm:limit66}); Corollary~\ref{cor:clean66} combines
them. We give the construction for general systems, because it is also
useful when a family of cut inequalities is known only up to errors
tending to zero. Both results are used again in
Subsections~\ref{sec:proj67} and~\ref{sec:mark71}.}

\subsubsection{Removing zero distances}

Start with the first two requirements
on distinguished subspaces from
\S\ref{sec:rel62}, allowing the rank to
be merely monotone. In particular these
are the requirements on rational linear
operations and rank-nullity, before the
conditions on copies and permutations.
As before $\partial$ satisfies the triangle
inequality but may vanish between distinct
subspaces.

\begin{lemma}\label{lem:strict66}
There is another such system with strictly
increasing rank and maps on distinguished
subspaces of every finite power, preserving
ranks, all finite sums and intersections,
products, images and inverse images under
rational matrices. Every distinguished
subspace of the new system occurs in this
way. Two subspaces of the same power have
the same image exactly when their distance
$\partial$ is zero.
\end{lemma}

\begin{proof}
\proofstep{A category of subquotients}
Form a category of subquotients. Its
objects are pairs $B\subseteq A$ of
distinguished subspaces of finite powers
of $V$, represented by the rational spaces
$A/B$. Use only finite ordinal coordinate
sets here to obtain a small category.
For objects $A/B,C/D$ take as morphisms
the linear maps $f:A/B\to C/D$ for which
\[
       G_f=\{(x,y)\in A\times C:f(x+B)=y+D\}
\]
is distinguished.

This is a rational linear abelian category.
To check it, identities use the relation
$x-y\in B$, and composition uses one
intermediate coordinate satisfying both
graph relations, followed by projection.
For $a,b\in\Q$ we have
\[
 G_{af+bg}=\{(x,y):\exists y_1,y_2,\ (x,y_1)\in G_f,\
 (x,y_2)\in G_g,\ y-ay_1-by_2\in D\}.
\]
Direct sums use products in the
numerators and denominators. All the
conditions just used are distinguished.

For a morphism $f$ let
\[
          K=\{x:(x,0)\in G_f\},\qquad
          L=\operatorname{pr}_2 G_f .
\]
They give kernel $K/B$, image $L/D$ and
cokernel $C/L$, with the ordinary inclusions
and quotient maps. These have distinguished
lifted graphs by differences and membership.
The kernel universal property follows by
restricting the target to $K$ in a lifted
graph with image in the kernel. For a
map killing $L/D$ its lifted graph on $C$
already describes its factor through $C/L$.
These factor maps are unique since all
morphisms are actual linear maps. The
induced map from coimage $A/K$ to $L/D$
is an isomorphism, its inverse having the
same lifted graph with coordinates
interchanged. This verifies the assertion.

\proofstep{Length}
Put $\ell(A/B)=r(A)-r(B)$. Applying
rank-nullity to the two projections of
$G_f$ gives
\[
           r(A)+r(D)=r(G_f)=r(L)+r(K).
\]
Thus $\ell(A/B)=\ell(K/B)+\ell(L/D)$.
This also proves invariance under
isomorphisms and additivity in exact
sequences. The length is finite and
nonnegative by the assumptions.

\proofstep{The quotient category}
Take the quotient by the full subcategory
of length zero. It is a Serre subcategory
by additivity and nonnegativity. The
quotient is abelian and the quotient
functor exact by
\cite[Lemma~12.10.6]{Stacks19}
(\href{https://stacks.math.columbia.edu/tag/02MS}{Tag~02MS}). The length
descends to a faithful length and the
quotient is rational linear by the argument
of Proposition~\ref{prop:freyd19}. It is
small, since one uses the same objects
and fractions of arrows of a small category.
Apply Theorem~\ref{thm:enlarge20} over
$\Q$ to this quotient. Composing with the
quotient functor gives an exact rational
linear functor $F$ to modules, for which
$F(A/B)=0$ exactly when $r(A)=r(B)$.

\proofstep{The new system}
Take the underlying rational vector space
$V'=F(V)$ and give it the distinguished
subspaces $F(X)\subseteq (V')^n$ for
$X\subseteq V^n$, identifying a monomorphism
with its image. Here and below $X$ as an
object denotes $X/0$. Exactness preserves
sums, intersections, images and inverse
images, since they are formed by kernels
and images of maps on finite direct sums.
The functor takes a rational matrix to the
same matrix on $V'$ by rational linearity
and preservation of the direct sum maps.

For any two original subspaces $X,Y$ of the
same power,
\[
 F(X)\subseteq F(Y)\iff F(X\cap Y)=F(X)
 \iff r(X\cap Y)=r(X),
\]
the second equivalence by exactness. In particular equality
of the images is equivalent to
$\partial(X,Y)=0$. The rule
$r'(F(X))=r(X)$ is well-defined and
strictly increasing, and all rank
identities descend. This proves the lemma.
\end{proof}

\subsubsection{Limits of subspace systems}

\begin{theorem}\label{thm:limit66}
For each $i$ in a nonempty set $J$ let
$(V_i,r_i)$ have distinguished subspaces
as in Lemma~\ref{lem:strict66}, allowing
non-strict rank. Let $\mathcal F$ be an
ultrafilter on $J$ containing sets
$J_1\supseteq J_2\supseteq\cdots$ with
$\bigcap_nJ_n=\varnothing$. There
is a system with strict rank, complete in
each finite power, whose distinguished subspaces
in $m$ coordinates are exactly the classes
$[X_i]$ of families of distinguished
subspaces in $V_i^m$ under identification
at distance tending to zero along
$\mathcal F$. The rank is
\[
                      r([X_i])=\lim_{\mathcal F} r_i(X_i)
\]
and all operations of
Lemma~\ref{lem:strict66} are computed on
representatives.
\end{theorem}

\begin{proof}
\proofstep{The product system}
First use $V=\prod_i V_i$ with distinguished
subspaces $\prod_i X_i$ and the rank in
the display. This rank is defined, since
all ranks lie in $[0,m]$, and the product
subspace determines each $X_i$ by projection.
A rational matrix acts coordinatewise,
and its image on a product of subspaces
is the product of the images by choosing
preimages separately. All other required
operations also commute with products.
The rank conditions follow by taking
limits, as does the identity
\[
       \partial\big(\prod_i X_i,\prod_i Y_i\big)
                          =\lim_{\mathcal F}\partial_i(X_i,Y_i).
\]
Apply Lemma~\ref{lem:strict66}. This gives
the stated system with the required
equivalence relation.

\proofstep{Completeness}
From a Cauchy sequence
in a fixed power select a subsequence
$[X_i^n]$, $n\ge1$, with
$\partial([X_i^n],[X_i^{n+1}])<2^{-n}$ for
$n\ge1$. Take sets
$A_1\supseteq A_2\supseteq\cdots$ in $\mathcal F$
with $A_n\subseteq J_n$ such that for $i\in A_n$
\[
         \partial_i(X_i^a,X_i^{a+1})<2^{-a}
                                        \quad(1\le a<n).
\]
This uses only finite intersections at each
step. Set
$n(i)=\max(\{1\}\cup\{n:i\in A_n\})$,
finite since $\bigcap_n A_n=\varnothing$. Then
$\partial([X_i^{n(i)}],[X_i^n])\le2^{1-n}$
for every $n\ge1$, since on $A_n$ the triangle
inequality gives an error of at most
$\sum_{a\ge n}2^{-a}$. This proves
convergence of the subsequence and hence
of the original Cauchy sequence.
\end{proof}

This limit also transports families of
linear maps with distinguished graphs and
fixed numbers of source and target coordinates. Indeed,
for a graph $G\subseteq X\times Y$ the conditions
\[
 \operatorname{pr}_1G=X,\qquad G\cap(0\times Y)=0
\]
persist in the limit. The same graph calculus as in
\S\ref{sec:rel62} then gives composition
and the action of such a map on subspaces.

\begin{corollary}\label{cor:clean66}
Under the hypotheses of
Theorem~\ref{thm:layer65}, one obtains a
step flag with all the conclusions of that
theorem in a system with strict ranks and
complete spaces of distinguished subspaces.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:limit66} to the
constant family of systems of
Lemma~\ref{lem:rank65}, using a nonprincipal
ultrafilter on the positive integers and
$J_n=\{i:i\ge n\}$. Use the constant
families of cuts. The containments
expressing the lowerings and the rank
identities for the relative positions of
the exchange cuts persist. Hence so does
the normalized quadratic displacement.
\end{proof}

The remaining distinction from
Corollary~\ref{cor:layer65} is the need
for an action with countable supports,
independence of disjoint copies, packings
and approximation of permutations.
Completeness and strict rank alone provide
none of those constructions.

\section{Tensor coordinates and successive quotients}\label{sec:grp22}

\sectionopening{In this section, we work in a system with strict rank
and completeness, as provided by Subsection~\ref{sec:clean66}, and
extract from one flag on a tensor power $I^m$ a bounded number of flags
on $I$ in controlled relative position. Subsection~\ref{sec:proj67}
studies projection at one tensor coordinate
(Lemma~\ref{lem:lower67}, Proposition~\ref{prop:sites67}).
Subsection~\ref{sec:site68} selects several coordinates with small
losses and obtains flags $a_1,\ldots,a_n$ close to a common flag $C$
(Lemma~\ref{lem:select68}, Proposition~\ref{prop:common68}).
Subsection~\ref{sec:arms69} rounds $C$ and passes to successive
quotients (Lemma~\ref{lem:round69}, Proposition~\ref{prop:arms69});
Section~\ref{sec:grp23} uses the resulting flags.}

\subsection{Projecting one tensor coordinate in a ranked system}
\label{sec:proj67}

\sectionopening{In this subsection, we study the simultaneous use of
many coordinates of one flag. We assume strict rank and completeness as
obtained in Subsection~\ref{sec:clean66}, but not distinguished
complements, packings or an action on positions. We first check which
metric results of Subsection~\ref{sec:geo48} remain available. We then
show that projection at one coordinate preserves lowerings
(Lemma~\ref{lem:lower67}) and bound its effect on the exchange
(Proposition~\ref{prop:sites67}).}

\subsubsection{Successive quotients without distinguished complements}

A distinguished subquotient $A/B$ carries
the subspaces $X/B$ for distinguished $X$ with
$B\subseteq X\subseteq A$, of rank $r(X)-r(B)$.
Finite direct sums of such subquotients
are subquotients by taking products.

For an object $E=A/B$ of positive rank,
its powers thus give a system of
distinguished subspaces with ranks divided
by $r(A)-r(B)$. Indeed preimages identify
these spaces with the closed intervals
between $B^n$ and $A^n$, and the distance
on each is the original distance divided
by $r(A)-r(B)$. This proves completeness
and strictness. A rational matrix between
powers gives a distinguished lifted graph,
and the rank calculation with the two
graph projections in
Lemma~\ref{lem:strict66} proves the required
rank-nullity. Products and intersections
are preserved by the preimage description.

The bounded flag metric results of
\S\ref{sec:geo48} hold in this setting
with rank in place of length, except for
any claims of distinguished splittings or
support conditions. Here are details of
the point concerning splittings. For step
flags $x,y$ choose ordinary rational
complements in the double intersections
as in \eqref{eq:mass48}, with no membership
requirement on these complements.
Write the chains in increasing order as
$X_i,Y_j$, starting at zero. For
$K_{ij}=X_i\cap Y_j$, choose $L_{ij}$
complementary in $K_{ij}$ to
$K_{i-1,j}+K_{i,j-1}$. Then
\[
                   K_{ij}=\bigoplus_{a\le i,\ b\le j}L_{ab}.
\]
This follows by induction since the two
smaller rectangles intersect in
$K_{i-1,j-1}$, already the sum over their
common indices. It works also in infinite
algebraic dimension.

Order the cells so that each rectangle
preceding a cell in the coordinatewise
order is taken first. At each stage the
sum of the $L_{ij}$ taken so far is the
sum of the corresponding $K_{ij}$, hence
distinguished. The intersection of the
previous sum with the next $K_{ij}$ is
exactly $K_{i-1,j}+K_{i,j-1}$ by the direct
sums above. The rank increment is therefore
the joint mass by the modular identity,
without assigning a rank to an arbitrary
$L_{ij}$. The induced $x,y$ on that
successive quotient have the two constant
weights of the cell. This proves all
simultaneous chain assertions used for
the triangle and pairing estimates in
Lemma~\ref{lem:metric48}. It also applies
to the ordering by decreasing nonnegative
linear combinations of the weights,
breaking ties compatibly with rectangles.
This proves the assertions used in
Lemma~\ref{lem:mid48}, since the cuts of
the weighted sum are again sums of double
intersections.

For any distinguished chain, the
successive quotients of a subspace still
sum in rank to its own rank by telescoping,
and intersections can only enlarge after
passing to these quotients. This proves
\eqref{eq:grade48} as before. The extension
to bounded flags and metric completeness
on a bounded interval of heights use only
completeness for $\partial$, monotonicity
and the two comparisons between $d_1$ and
$d_2$ in \S\ref{sec:geo48}. Thus the
repetition class of \S\ref{sec:swap55}
has the same nearest point construction,
using the rational sign changes and
permutations there.

\subsubsection{How projection acts on lowerings}

For a factor $B$ of a finite product of index sets,
let $P$ take a flag to the nearest flag repeated on $B$,
retaining the original number of coordinates. Thus
$Px=(R_Bx)^{[B]}$ with $R_B$ as in \S\ref{sec:swap55}.

\begin{lemma}\label{lem:lower67}
Let $x,y$ be two bounded flags, and $P,Q$
the projections at specified factors of their
respective coordinate sets. Let $F$ be a
rational matrix from the coordinates of
$x$ to those of $y$. Suppose that whenever
$U$ is repeated at the first specified factor
and $W$ at the second, the subspaces
\[
              U'=U\cap F^{-1}W,\qquad W'=W+FU
\]
are again repeated at the respective factors.
If $Fx(t)\subseteq y(t-p)$ for all $t$,
then
\[
                       F(Px)(t)\subseteq(Qy)(t-p)
                                       \qquad(t\in\R).
\]
\end{lemma}

\begin{proof}
\proofstep{The function $G_a$}
For a flag $a$ define the relative mass at level $t$
of a distinguished subspace $E$ by
\[
                    G_a(t,E)=m_a(E)-t r(E).
\]
For the cut $a(t)$, taken by left limits,
and every distinguished $E$,
\[
 G_a(t,E)\le G_a(t,a(t)),\quad\text{with equality only if }E\subseteq a(t).
\]
Indeed
\[
   G_a(t,E)=\int_{s>t} r(a(s)\cap E)\,ds
           -\int_{s<t}\big(r(E)-r(a(s)\cap E)\big)\,ds .
\]
The first term is at most
$\int_{s>t}r(a(s))\,ds$, and the subtracted
term is nonnegative. The cut attains the
bound. Equality requires $E\subseteq a(s)$
for almost all $s<t$ by strict rank, hence
$E\subseteq a(t)$ by left limits.

\proofstep{Projected flags}
Put $A=Px$. For every repeated $E$ one
has
\begin{equation}\label{eq:mean67}
                       m_x(E)\le m_A(E)
\end{equation}
with equality at every $E=A(t)$.
Indeed minimizing along multiples of $A$
gives $(x,A)=\|A\|_2^2$ by expanding the
quadratic in the multiple. For any repeated
flag $z$, expand the projection inequality
\eqref{eq:forget55} to obtain
$(x,z)\le(A,z)$. Taking $z=\mathbf 1_E$
gives \eqref{eq:mean67}, and positive and
negative constant flags give $m_x=m_A$.
Since $(x,A)=(A,A)$, the integrated
difference in \eqref{eq:mean67} for the
cuts of $A$ is zero by the same pairing
formula as in Corollary~\ref{cor:stable61}.
Equality almost everywhere gives equality
at every cut by left limits and continuity
of $m_x(E),m_A(E)$ in $E$, which follows
by integrating the intersection ranks over
a common bounded height interval.
Consequently, by applying the preceding
argument for $G_A$ to $A$,
\[
 G_x(t,E)\le G_x(t,A(t))\ \ (E\ \text{repeated}),
 \quad\text{with equality only if }E\subseteq A(t).
\]
The same description
holds for $Qy$.

\proofstep{The lowering}
Since projection commutes with adding a
constant to all heights by isometry, we
can replace $y(t)$ by $y(t-p)$ and suppose
$p=0$. Set $U=(Px)(t)$ and $W=(Qy)(t)$,
and take $U',W'$ in the statement. Then
$r(U)+r(W)=r(U')+r(W')$ by the rank of
the image of $U$ modulo $W$. For each
height $s$ we have
\[
    r(x(s)\cap U)+r(y(s)\cap W)
          \le r(x(s)\cap U')+r(y(s)\cap W').
\]
Indeed the map induced by $F$ from
$x(s)\cap U$ modulo $x(s)\cap U'$ to
$y(s)\cap W'$ modulo $y(s)\cap W$ is
injective. Integrate using the rank sum
identity to cancel the constant terms.
This proves
\[
      G_x(t,U)+G_y(t,W)\le G_x(t,U')+G_y(t,W').
\]
Both original terms were maximal among the
corresponding repeated subspaces, so $W'$
is a maximizer as well. Thus $W'\subseteq W$,
proving the lemma.
\end{proof}

\subsubsection{Projections on products of finite index sets}

Let $I$ have size $d$ and let $\mathcal T$
be a list spanning by words of degree at
most $h$, meaning that every matrix unit
is a word of degree at most $h$. On $I^m$
use the list $\mathcal T^{(m)}$ obtained
by putting each letter on each single
factor, with its original degree. These
placements act on separate indices and
commute for different factors.
For a bounded flag $x$ on $V^{I^m}$
put
\[
                    e_s(x)=\mathcal D(x,P_s x)^2 ,
\]
where $P_s$ projects at factor $s$. Normalize
by total rank as in \S\ref{sec:hard54}.

\begin{proposition}\label{prop:sites67}
Suppose $x$ respects $\mathcal T^{(m)}$.
Then each $P_s x$ respects this list,
and
\begin{align}
       x&\simeq_h P_s x,\qquad e_s(x)\le h^2,
                                                    \label{eq:site67}\\
       e_s(P_t x)&\le e_s(x)\qquad(1\le s,t\le m).
                                                    \label{eq:drop67}
\end{align}
For $s'\ne s$ and bounded flags $x',x''$ on $V^{I^m}$: if $x'$ is repeated
at factor $s'$ then so is $P_sx'$, and
$x'\simeq_q x''$ implies $P_sx'\simeq_qP_sx''$
for every $q\ge0$. Finally
\begin{equation}\label{eq:total67}
                       \Delta(x)^2\le4\sum_{s=1}^m e_s(x).
\end{equation}
\end{proposition}

\begin{proof}
\proofstep{Lowerings and order}
For a matrix acting on another factor,
images and inverse images of repeated
subspaces are repeated, since it acts
identically within each slice. Thus
Lemma~\ref{lem:lower67} preserves its
lowering. For a matrix acting on $s$,
every $s$-repetition is preserved already,
which suffices since the degree is
nonnegative. With $F=1$ the lemma gives
order preservation, as well as preservation
of closeness in both directions.
Projections preserve repetitions at other
factors by uniqueness under the corresponding
permutations and sign changes.

\proofstep{The bounds \eqref{eq:site67} and \eqref{eq:drop67}}
Write $U(t)$ for the subspace of a single
slice whose insertion at any one value
of the $s$-index, with zero elsewhere,
lies in $x(t)$. It is distinguished by
intersecting the inverse images under
these insertions. It gives a bounded flag.
The matrix units at $s$ lower heights by
at most $h$ by the word condition, so
\[
                  U(t)^{[I]}\subseteq x(t)
                                     \subseteq U(t-h)^{[I]} .
\]
The first inclusion follows by summing
insertions and the second by applying each
unit separately. The same two enclosing
flags bound $P_s x$ by order preservation.
This proves \eqref{eq:site67}. Since
$P_t P_s x$ is repeated at $s$, contraction
of $P_t$ gives
\[
       \sqrt{e_s(P_t x)}
          \le\mathcal D(P_t x,P_t P_s x)
          \le\sqrt{e_s(x)} .
\]

\proofstep{The exchange}
Lemma~\ref{lem:ex58} applies to $m$ factors with any
finite index set $I$ in place of $\{0,1\}$, since its proof
uses only two copies of each factor and coordinate permutations.
Write $D_s$ for the exchange distance at $s$ alone. The two
placements of $P_s x$ agree, so the triangle inequality gives
\[
 D_s\le2\sqrt{e_s(x)},\qquad
 \Delta(x)^2\le\sum_{s=1}^mD_s^2\le4\sum_{s=1}^m e_s(x).
\]
This proves \eqref{eq:total67}.
\end{proof}

\subsection{Extracting several coordinates from a tensor power}
\label{sec:site68}

\sectionopening{In this subsection, we start from a flag $x$ on a tensor
power with large exchange \eqref{eq:tensor68} and select $n$ factors at
which projections interact only slightly (Lemma~\ref{lem:select68}).
Projecting at these factors gives flags $a_1,\ldots,a_n$ on $I$ close to
a common flag $C$ and almost orthogonal to one another relative to $C$
(Proposition~\ref{prop:common68}). Subsection~\ref{sec:arms69} rounds
$C$.}

Fix the index set $I$ of size $d$,
the spanning list $\mathcal T$ with bound
$h\ge1$ for the matrix units, and a real
number $D_*>0$. Take a flag $x$
as in Proposition~\ref{prop:sites67}
satisfying
\begin{equation}\label{eq:tensor68}
                   \Delta(x)^2\ge D_* m
             \qquad\text{on the coordinates }I^m .
\end{equation}
Here $m$ counts tensor factors, independently of
the number of binary coordinates used to represent an element of $I$. We will use large $m$ to obtain
any fixed number of flags on the same
system, indexed by just one copy of $I$.
In particular \eqref{eq:tensor68} is a
hypothesis on tensor powers of the matrix
list. It is distinct from existence of
automorphic tensor powers.

\subsubsection{Choosing factors with small losses}

Write $P_w$ for successive projections onto repetitions in individual factors
in the order of a finite list $w$, and put
$P_\varnothing x=x$. An index may occur
several times. The order will be specified
in each comparison.

\begin{lemma}\label{lem:select68}
Let $n\ge1$ and $0<\delta<D_*/64$.
For all sufficiently large $m$, any flag
as in \eqref{eq:tensor68} gives a flag
$y=P_w x$ and distinct factors $s_1,\ldots,s_n$
such that
\begin{equation}\label{eq:stable68}
 e_{s_i}(y)\ge D_*/32,\qquad
      e_{s_i}(P_u y)>e_{s_i}(y)-\delta
\end{equation}
for every $i$ and every ordered sublist
$u$ of the other selected factors, with
arbitrary order and no repetitions. The
threshold on $m$ depends only on
$n,\delta,D_*,h$.
\end{lemma}

\begin{proof}
\proofstep{Short words}
Set $a=D_*/32$ and write
\[
       F(z)=\frac1m\sum_s e_s(z).
\]
For every $z$ respecting $\mathcal T^{(m)}$
and $1\le s\le m$,
\[
 F(P_sz)\le F(z),\qquad 0\le F(z)\le h^2
\]
by Proposition~\ref{prop:sites67}. For any
word $w$ of length at most $J$, to be
fixed, $\mathcal D(x,P_w x)\le Jh$.
The triangle inequality for the two
placements of the exchange gives
\[
       \Delta(P_w x)\ge\sqrt{D_*m}-2Jh\ge\tfrac12\sqrt{D_*m}
\]
if $m\ge16J^2 h^2/D_*$. In particular
$F(P_w x)\ge D_*/16=2a$ by
\eqref{eq:total67}.

\proofstep{A stopping point}
Set
\[
        B_n=n\sum_{j=0}^{n-1}\frac{(n-1)!}{(n-1-j)!},
        \qquad \theta=\frac{\delta a}{2B_n h^2},
        \qquad J=n\big(1+\lceil h^2/\theta\rceil\big).
\]
We assume $m$ above the threshold just
given for this $J$. Beginning at $x$,
whenever possible take a further word of
length at most $n$ decreasing $F$ by
at least $\theta$.
After at most $h^2/\theta$ such words
this must stop. The resulting $y$ has
$F(y)\ge2a$ since the total length is at
most $J$, and
\[
                 F(y)-F(P_u y)<\theta\qquad(|u|\le n).
\]

For $S=\{s:e_s(y)\ge a\}$ we have
\[
 2a\le F(y)\le a+h^2|S|/m,\qquad |S|/m\ge a/h^2 .
\]

\proofstep{Random choice of the factors}
Choose $n$ independent uniform elements
$s_1,\ldots,s_n$ of $S$. For any $i$
and any ordered list of distinct indices
from $\{1,\ldots,n\}\setminus\{i\}$
form $u$ from the corresponding choices.
Condition on those choices. Since $s_i$
is still uniform on $S$ and every loss
is nonnegative, we get
\[
   \mathbb E\big(e_{s_i}(y)-e_{s_i}(P_u y)\mid u\big)
             \le \frac m{|S|}\big(F(y)-F(P_u y)\big)
             \le \frac{h^2\theta}{a}.
\]
There are $B_n$ such choices of $i$ and
ordered index list. Thus the expected sum of the losses
is at most $B_nh^2\theta/a=\delta/2$. Some
choice thus has every loss less than
$\delta$. The chosen factors must be distinct,
since $s_i=s_j$ with $i\ne j$ gives
loss at least $a>\delta$ for the
one-element list using $j$. This proves
\eqref{eq:stable68}.
\end{proof}

\subsubsection{Flags with a common reference}

For a flag $a$ on $I$ define its depth
by
\[
             E(a)=\min_z\mathcal D(a,z^{[I]})^2 ,
\]
where $z$ runs through bounded flags in
the coefficient space of rank one. For
two such flags $a,b$ let $a^{(1)},b^{(2)}$
on $I\times I$ use the first and second
coordinate respectively, repeated over
the other.

\begin{proposition}\label{prop:common68}
With $n,\delta,m,x$ as in
Lemma~\ref{lem:select68}, there is a system
with strict rank and completeness and a
bounded flag $C$ in its coefficient space
of rank one, together with bounded flags
$a_1,\ldots,a_n$ on $I$ over that space.
Each $a_i$ respects $\mathcal T$ and
\begin{align}
     a_i&\simeq_h C^{[I]},\qquad
                          E(a_i)\ge D_*/64,                 \label{eq:one68}\\
     \mathcal D(a_i,C^{[I]})^2&\le E(a_i)+\delta,           \label{eq:two68}\\
     \mathcal D(a_i^{(1)},a_j^{(2)})^2
                    &\le E(a_i)+E(a_j)+4\delta\qquad(i\ne j).
                                                               \label{eq:three68}
\end{align}
\end{proposition}

\begin{proof}
\proofstep{Projections at the selected factors}
Use $y$ and the selected factors from
Lemma~\ref{lem:select68}. For
$U\subseteq\{1,\ldots,n\}$ write $y_U$
for the result of projecting $y$ at each
$s_i$ with $i\in U$, in increasing order
of $i$. It is repeated at all these factors,
since each later projection preserves
earlier repetitions.
Write $b_i=e_{s_i}(y)$. If $i\in U$,
\begin{equation}\label{eq:edge68}
  y_U\simeq_h y_{U\setminus\{i\}},\qquad
  \mathcal D(y_U,y_{U\setminus\{i\}})^2\le b_i .
\end{equation}
Indeed the two projection lists have
identical initial segments until the insertion
of $s_i$. At that step
\eqref{eq:site67} gives closeness, and
\eqref{eq:drop67} bounds the squared
step by $b_i$. The common final segment preserves
closeness and contracts distance.

\proofstep{The flags $C$ and $a_i$}
Use the coefficient space $V^R$ where
$R=I^{\{1,\ldots,m\}\setminus\{s_1,\ldots,s_n\}}$. Normalize its rank by $|R|$ as
in \S\ref{sec:proj67}. Put $U=\{1,\ldots,n\}$.
Discarding the repeated factors in $y_U$
gives the coefficient flag $C$. Discarding
the factors of $U\setminus\{i\}$ in
$y_{U\setminus\{i\}}$ gives $a_i$, with
the active factor $s_i$ as index. These
flags have distinguished cuts, recovered
by inserting just one slice with other
slices zero. They respect the stated
lowerings by Proposition~\ref{prop:sites67}.
Identical repetition does not change the
normalized joint law. Further,
\[
      E(a_i)=e_{s_i}(y_{U\setminus\{i\}})> b_i-\delta .
\]
For the equality, the nearest repetition
at $s_i$ is also repeated at all the other
selected factors by invariance. Thus minimizing
on the full space reduces exactly to
minimizing on the remaining factors. The
inequality is \eqref{eq:stable68}.
With $b_i\ge D_*/32$ and
$\delta<D_*/64$ this proves
\eqref{eq:one68} and \eqref{eq:two68}
using \eqref{eq:edge68}.

\proofstep{Two selected factors}
For $i\ne j$ let $z=y_{U\setminus\{i,j\}}$.
As $y_U$ is repeated at both $s_i,s_j$,
the projection inequality gives
\begin{align*}
   \mathcal D(z,y_U)^2
       &\ge e_{s_i}(z)+\mathcal D(P_{s_i}z,y_U)^2\\
       &\ge e_{s_i}(z)+e_{s_j}(P_{s_i}z)
         \ge b_i+b_j-2\delta.
\end{align*}
The last step uses \eqref{eq:stable68}
for the two indicated orders of projections.
Apply the quadrilateral inequality to
\[
       z,\quad y_{U\setminus\{i\}},\quad y_U,\quad
                      y_{U\setminus\{j\}}
\]
in that order. The four squared sides
sum to at most $2b_i+2b_j$ by
\eqref{eq:edge68}. Subtract the diagonal
just bounded below. Dropping the common repetitions and ordering the two
active factors gives the other squared diagonal
\[
 \mathcal D(a_i^{(1)},a_j^{(2)})^2
 \le b_i+b_j+2\delta<E(a_i)+E(a_j)+4\delta,
\]
since $b_k<E(a_k)+\delta$. This proves \eqref{eq:three68}.
\end{proof}

\subsection{Rounding a common flag and taking successive quotients}
\label{sec:arms69}

\sectionopening{In this subsection, we turn
Proposition~\ref{prop:common68} into a statement about the relative
positions of flags whose heights have a bound independent of the tensor
power. We first round the common flag $C$ to a step flag $M$
(Lemma~\ref{lem:round69}); a common rounding matters, because different
choices of successive quotients could destroy the comparison between
two flags. Passing to the successive quotients of $M$ gives the flags
$z_i$ of Proposition~\ref{prop:arms69}, whose limits are taken in
Subsection~\ref{sec:orth70}.}

\subsubsection{A simultaneous rounding}

Let $a_i,C$ be as in
Proposition~\ref{prop:common68} and take
$\sigma>0$ with
$\delta=\sigma^2<D_*/64$.
Use $\mathcal N$ and $\mathcal D$ with
the rank normalization of
\S\ref{sec:hard54}.

\begin{lemma}\label{lem:round69}
There is a step flag $M$ in the coefficient
space with heights on a translate of
$\sigma\mathbb Z$ such that
$M\simeq_{\sigma/2} C$ and
\begin{equation}\label{eq:round69}
        \mathcal D(a_i,M^{[I]})^2
                           \le E(a_i)+2n\sigma^2
                             \qquad(1\le i\le n).
\end{equation}
\end{lemma}

\begin{proof}
Choose $\theta$ uniformly on $[0,\sigma)$
and round a real height $u$ to
\[
        R_\theta(u)=\theta+
                    \sigma\left\lfloor\frac{u-\theta}\sigma
                                      \right\rfloor+\sigma/2 .
\]
This uses the midpoint of the interval
containing $u$. Rounding the heights of
$C$ by this nondecreasing function gives
a step flag $M_\theta$. At a midpoint
its cut is the cut of $C$ at the left
endpoint of that interval. This realizes
the indicated change of heights also in
the joint law with any fixed flag, by
the upper rectangle formula including
left limits.
Since $|R_\theta(u)-u|\le\sigma/2$ for all
$u\in\R$, this gives the shift bound.

For fixed $u$, $e=R_\theta(u)-u$ is uniform on
$[-\sigma/2,\sigma/2]$ up to endpoints. Thus
$\mathbb E_\theta e=0$ and $\mathbb E_\theta e^2=\sigma^2/12$.
Expanding the square for the two joint
heights and integrating first in $\theta$
therefore yields
\[
    \mathbb E_\theta\mathcal D(a_i,M_\theta^{[I]})^2
             =\mathcal D(a_i,C^{[I]})^2+\sigma^2/12 .
\]
All integrands are bounded, and
$\mathcal D(a_i,M_\theta^{[I]})^2-E(a_i)\ge0$
for all $i$ and $\theta$. By \eqref{eq:two68} the
expected sum satisfies
\[
 \mathbb E_\theta\sum_{i=1}^n
 \big(\mathcal D(a_i,M_\theta^{[I]})^2-E(a_i)\big)
 \le 13n\sigma^2/12.
\]
Choose a single $\theta$
with sum at most $2n\sigma^2$.
\end{proof}

\subsubsection{Leading subspaces on the successive quotients}

Let the distinct heights of $M$ be
$c_1>\cdots>c_l$ and put $V_j=M(c_j)$,
$V_0=0$, so $V_l=V$. Here $V$ denotes
the coefficient space of
Proposition~\ref{prop:common68}. Put
\[
                 H_j=V_j/V_{j-1},\qquad
                 V'=\bigoplus_{j=1}^l H_j .
\]
The construction of \S\ref{sec:proj67}
gives $V'$ a complete strict system of
rank one. Each $H_j$ keeps its inherited
rank $r(V_j)-r(V_{j-1})$, and these
ranks telescope. Only the entire
coefficient space is normalized to
rank one. For a bounded flag $a$ on
$V^I$, write $a^{\langle j\rangle}$ for
its induced flag on $H_j^I$. Form the
flag $Z(a)$ on $(V')^I$ by
\[
        Z(a)(t)=\bigoplus_j a^{\langle j\rangle}(t+c_j).
\]
It follows from \eqref{eq:grade48} that
\begin{align}
       \mathcal N(Z(a))^2&=\mathcal D(a,M^{[I]})^2,
                     &m_{Z(a)}&=m_a-dm_M,                   \label{eq:grade69}\\
       \mathcal D(Z(a),Z(b))&\le\mathcal D(a,b).             \label{eq:contract69}
\end{align}

For the first equality, the cuts of the
second flag are chain members, so the
squared distances on successive quotients
sum to the full squared distance. Subtracting
$c_j$ on each quotient computes just this
sum. The mean identity follows by summing
the induced means and subtracting
$d\sum_j c_j r(H_j)$. For the last
inequality subtracting the same height
from both flags on a given quotient
leaves their distance unchanged. This
procedure commutes with repetition over
other indices, applying the same chain
on each copy. Every lowering by a matrix
on the $I$ index persists, since the
matrix preserves the chain, acts on its
quotients and commutes with the translations
of the heights there.

For a distinguished $U\subseteq V'$ define
$U_j\subseteq H_j$ as the image in $H_j$
of $U\cap(\bigoplus_{b\le j}H_b)$.
Then
\begin{equation}\label{eq:leading69}
        r(U)=\sum_j r(U_j),\qquad
        m_{Z(a)}(U^{[I]})
                 \le \sum_j m_{Z(a)|_{H_j^I}}(U_j^{[I]}) .
\end{equation}
Here the restrictions of $Z(a)$ use
its displayed direct sum. The first
identity is rank-nullity along the
initial segments. Applying the same
calculation to the intersection of
$U^{[I]}$ with a cut of $Z(a)$ bounds
its rank by the sum of the ranks of the
intersections on the right. Indeed each
projection of that intersection lies in
both corresponding projections. The
terms subtracted at negative heights
cancel by the first identity. Integrating
gives the inequality.

\begin{proposition}\label{prop:arms69}
Put $z_i=Z(a_i)$ and
$\epsilon=(n+1)\sigma$. Then $z_i$
respects the list, has heights in
$[-h-\sigma/2,h+\sigma/2]$ and satisfies
\begin{align}
     \mathcal N(z_i)^2&\ge D_*/64,\qquad
                       |m_{z_i}|/d\le\epsilon,               \label{eq:norm69}\\
     m_{z_i}(U^{[I]})/d&\le\epsilon
                 \qquad(U\subseteq V'\ \text{distinguished}),\label{eq:stable69}\\
     (z_i^{(1)},z_j^{(2)})/d^2&\ge-2\sigma^2
                                          \quad(i\ne j).    \label{eq:cross69}
\end{align}
\end{proposition}

\begin{proof}
\proofstep{Heights, norm and mean}
Closeness of $a_i$ to $C^{[I]}$ with
shift $h$ and of $C$ to $M$ with shift
$\sigma/2$ gives the asserted height
bound on each quotient. The lower norm
bound follows from \eqref{eq:grade69} and
\eqref{eq:one68}. For the mean, translating
all heights of $M$ by $t$ changes the
squared distance from $a_i$ to $M^{[I]}$
by
\[
                          t^2-2t\,m_{z_i}/d .
\]
Thus
\[
 (m_{z_i}/d)^2\le\mathcal D(a_i,M^{[I]})^2-E(a_i)\le2n\sigma^2 ,
\]
the last inequality by \eqref{eq:round69}.

\proofstep{The bound \eqref{eq:stable69}}
Take $U$ as in \eqref{eq:stable69}.
Within $V_j$ let $W_j$ be the preimage
of $U_j$ under projection to $H_j$.
Refine the chain by
$V_{j-1}\subseteq W_j\subseteq V_j$.
Give $W_j/V_{j-1}$ weight $c_j+\sigma$
and $V_j/W_j$ weight $c_j$, producing
a new flag $M'$ in the coefficient space.
These weights are nonincreasing since
$c_j-c_{j+1}\ge\sigma$ for $1\le j<l$. On each quotient $H_j$
we have raised precisely the subspace
$U_j$ by $\sigma$. Computing distances
on the chain, we get
\begin{align*}
    \mathcal D(a_i,(M')^{[I]})^2
                      -\mathcal D(a_i,M^{[I]})^2
       &=\sigma^2 r(U)
           -\frac{2\sigma}{d}
              \sum_j m_{z_i|_{H_j^I}}(U_j^{[I]}) .
\end{align*}
Indeed both coefficient flags have only
chain members for cuts, so \eqref{eq:grade48}
holds with equality on the refined chain.
On the raised pieces the change in the
square of a height difference $v$ from
the old weight is $\sigma^2-2\sigma v$.
The induced flag on $W_j/V_{j-1}$
is the restriction of that on $H_j$ to
$U_j$, since $W_j$ contains $V_{j-1}$.
This proves the equality including the
case of ties.

The first distance squared is at least
$E(a_i)$, so the displayed difference is
at least $-2n\sigma^2$. Using $r(U)\le1$
and \eqref{eq:leading69} gives
$m_{z_i}(U^{[I]})/d\le(n+1/2)\sigma$.

\proofstep{The pairing}
Use \eqref{eq:contract69} on the
two placements in \eqref{eq:three68}.
Expanding the square and using $\mathcal N(z_k)^2\ge E(a_k)$ gives
\[
 \frac{2(z_i^{(1)},z_j^{(2)})}{d^2}
 \ge E(a_i)+E(a_j)-\big(E(a_i)+E(a_j)+4\sigma^2\big)
 =-4\sigma^2,
\]
which proves \eqref{eq:cross69}.
\end{proof}

\section{Orthogonal flags, rational cuts and independence}\label{sec:grp23}

\sectionopening{In this section, we pass to the limit in the estimates
of Section~\ref{sec:grp22} and obtain the flag required in
Subsection~\ref{sec:weighted61} from a uniform hypothesis on tensor
powers. Subsection~\ref{sec:orth70} produces a symmetric family of
semistable flags with vanishing mixed means
(Theorem~\ref{thm:orth70}). Subsection~\ref{sec:mark71} records this
family, with its rational cuts and added matrix units, as a marked
system (Proposition~\ref{prop:add71}). Subsection~\ref{sec:split72}
restricts and takes quotients along subspaces defined by other
positions (Proposition~\ref{prop:split72}). Subsection~\ref{sec:ext73}
chooses extremal ranks; they force independence at disjoint positions
(Corollary~\ref{cor:c17-ind73}) and give a system as in
Subsection~\ref{sec:rel62} (Theorem~\ref{thm:ext73}).
Subsection~\ref{sec:join74} combines these steps into
Theorem~\ref{thm:join74} and Corollary~\ref{cor:join74}.}

\subsection{A symmetric family of orthogonal flags}
\label{sec:orth70}

\sectionopening{In this subsection, we take the limit of the estimates
of Subsection~\ref{sec:arms69}. The limit flags are centered and
semistable in the sense of \eqref{eq:semi70}, whose consequences are
recorded in Lemma~\ref{lem:semi70}. They form a family indexed by an
infinite set and permuted by a group action
(Theorem~\ref{thm:orth70}). Corollary~\ref{cor:vol70} gives a
sufficient condition in terms of the matrix volumes of
Subsection~\ref{sec:vol64}.}

For a bounded flag $z$ on $V^I$
call the following two conditions
semistability of the centered flag.
\begin{equation}\label{eq:semi70}
              m_z=0,\qquad m_z(U^{[I]})\le0
                        \quad(U\subseteq V\ \text{distinguished}).
\end{equation}
Only repetitions of subspaces on the
coefficient space occur in this condition.
For such flags we need a consequence for
larger matrices of coordinates.

\begin{lemma}\label{lem:semi70}
If \eqref{eq:semi70} holds and $K$ is a
nonempty finite set, repeat $z$ over $K$
on $I\times K$, writing the result as $x$.
For every distinguished $W\subseteq V^K$
one has
\[
                              m_x(W^{[I]})\le0 .
\]
Here $W^{[I]}$ is required on each
$K$-slice separately. Moreover, if $z$
and $y$ are flags on $V^I$, $z$ satisfies
\eqref{eq:semi70} and
$(z^{(1)},y^{(2)})\ge0$, then
\begin{equation}\label{eq:bias70}
              m_{z^{(1)}}(y^{(2)}(t))=0\qquad(t\in\R).
\end{equation}
\end{lemma}

\begin{proof}
Choose an ordering of $K$ and apply the
leading-subspace inequality
\eqref{eq:leading69} to the direct sum
of the equal flags indexed by $K$ and to
$W$. The summands in the resulting upper
bound are $m_z(U_j^{[I]})$ for distinguished
subspaces of $V$, hence are nonpositive.
For the second claim put $K=I$ and
$W=y(t)$. The resulting left side is
nonpositive at each $t$ and its integral
is the pairing, since $m_{z^{(1)}}=0$.
The integrand vanishes outside a bounded
interval. Thus it must vanish almost
everywhere. It is continuous from the
left by the corresponding property of
the cuts and continuity of the mean on
subspaces, so it vanishes everywhere.
\end{proof}

\subsubsection{Symmetries of the finite approximations}

For $n$ flags $z_i$ satisfying the
conclusions of Proposition~\ref{prop:arms69},
let $\mathfrak S_n$ act by left translation
of the summands in the coefficient space
\[
                       V''=\bigoplus_{\pi\in\mathfrak S_n}V'.
\]
Divide all ranks by $n!$, so $V''$ again
has rank one. Set
\[
              \bar z_i=\bigoplus_{\pi\in\mathfrak S_n}
                                        z_{\pi^{-1}(i)}.
\]
The resulting action $\theta$ has
distinguished graphs and
$\theta(g)\bar z_i=\bar z_{g(i)}$
by reindexing in each coordinate. All
conclusions of Proposition~\ref{prop:arms69}
hold with the same constants.
Indeed heights and lowerings are preserved
on summands, and the means, squared norms
and pairings are averages. For
\eqref{eq:stable69}, which must hold even
on subspaces mixing the summands, take
leading subspaces in any order of
$\mathfrak S_n$. The proof of
\eqref{eq:leading69} gives the average of
the individual bounds as an upper bound.

\begin{theorem}\label{thm:orth70}
Let $\mathcal T$ span on $I$ with degree
bound $h$ for the matrix units. For
arbitrarily large $m$ assume there exists
a bounded flag respecting
$\mathcal T^{(m)}$ with
\eqref{eq:tensor68} in some complete
strict system of distinguished subspaces.
Use the same $D_*>0$ for all $m$.
Then for any infinite set $\Omega$
there is one such system with a family
$(z_s)_{s\in\Omega}$ of flags on $V^I$
satisfying the following.
\begin{enumerate}
\item Each $z_s$ respects $\mathcal T$,
has heights in $[-h-1,h+1]$, satisfies
\eqref{eq:semi70}, and has
$\mathcal N(z_s)^2\ge D_*/64$.
\item For every $s\ne t$ and every
$u\in\R$,
\[
                   m_{z_s^{(1)}}(z_t^{(2)}(u))=0 .
\]
\item The group of permutations of
$\Omega$ moving only finitely many points
acts by distinguished automorphisms
$\theta(g)$ on $V$, sending $z_s$ to
$z_{g(s)}$ by diagonal action.
\end{enumerate}
\end{theorem}

\begin{proof}
\proofstep{The approximations}
Index approximations by the nonempty finite
subsets $A\subset\Omega$ and choose an
ultrafilter containing the upper cone
$\{A':A\subseteq A'\}$ of every $A$. Such cones have the finite
intersection property. For each index $A$ put $n=n(A)=|A|$. The sets
$J_j=\{A:|A|\ge j\}$, $j\ge1$, belong to this
ultrafilter, and $J_1\supseteq J_2\supseteq\cdots$
with $\bigcap_jJ_j=\varnothing$.
Choose
\[
              \sigma_n=\min\big((n+1)^{-2},\sqrt{D_*}/16\big),
              \qquad \delta_n=\sigma_n^2 .
\]
Then
\[
 0<\delta_n\le D_*/256<D_*/64,\qquad
 (n+1)\sigma_n\le (n+1)^{-1}\to0 .
\]
Take $m$ sufficiently large from the
hypothesis for Proposition~\ref{prop:common68}
with $n,\delta_n$. Apply
Proposition~\ref{prop:arms69} and the
preceding symmetrization, indexing the
$n$ flags by $A$. For the purpose of
taking limits assign the zero flag to
indices outside $A$. All heights have the
common bound $B=h+1$.

\proofstep{The limit flags}
Use Theorem~\ref{thm:limit66} on the
coefficient systems. For each $s$ and
each height take the class of its cuts.
These classes form a decreasing family by
order preservation, full below $-B$ and
zero above $B$. Take its left limits as
values, obtaining a bounded flag $z_s$.
These limits exist since the distance
between nested cuts is the difference of
their ranks. The new cuts differ from the
original classes at most at the countably
many discontinuities of the rank function.
The lowerings hold on the classes, since
$s\in A$ on an upper cone, and persist on
taking left limits by continuity of images
and intersections. For images use the
contraction of directed deficits under a
linear map, which follows from rank-nullity
as in \S\ref{sec:geo48}.

\proofstep{Integrals in the limit}
The integrals defining the
means, norms and pairings pass to this limit
without interchanging an ultralimit and
an arbitrary integral. For any finite set
of flags under comparison choose a finite
mesh covering $[-B,B]$ with endpoints
outside the height range and internal cuts
at continuity points of all the limiting
marginal ranks. At these cuts all intersection
ranks are the corresponding ultralimits.
This also holds after repetitions and
permutations of coordinates. For the step
approximations using these cuts the joint
masses are finite differences of those
ranks, so means and quadratic quantities
converge along the ultrafilter.

The approximation errors are uniformly small
as the mesh size decreases. Indeed the
$d_1$ error divided by total rank is at
most the mesh size, and the squared $d_2$
error divided by rank is at most this
times twice the common height bound
enlarged by one for the endpoints. Apply
Lemma~\ref{lem:metric48} and the triangle
inequality. The same reasoning treats
$m_z(U^{[I]})$ by taking the other flag
to be the indicator of $U^{[I]}$.
Every distinguished $U$ in the limit
has representatives at all indices by
Theorem~\ref{thm:limit66}. Thus the bound
in \eqref{eq:stable69} passes to all such
$U$.

\proofstep{The first two assertions}
It follows from \eqref{eq:norm69} and
\eqref{eq:stable69} that the first assertion
holds. For $s\ne t$ the upper cone of sets
containing both ensures
$(z_s^{(1)},z_t^{(2)})\ge0$ by
\eqref{eq:cross69}. Lemma~\ref{lem:semi70}
now gives the second assertion.

\proofstep{The permutation action}
For each permutation $g$ moving
only finitely many points, use its restriction
to $A$ when $A$ contains all moved points,
and the identity otherwise. Take the
graphs of the resulting automorphisms
under the finite symmetrizations. They
give distinguished automorphisms on $V$
by the graph observation following
Theorem~\ref{thm:limit66}. For each $g,g'$
the group law holds on a common upper
cone and thus holds in the limit. The
identity on the flags holds first on the
classes of cuts and then on their left
limits, since automorphisms act by
isometries. This proves the third assertion.
\end{proof}

\begin{corollary}\label{cor:vol70}
In Theorem~\ref{thm:orth70} it suffices
that for arbitrarily large $m$ the matrix
volume rules of \S\ref{sec:vol64} hold
for $\mathcal T^{(m)}$ with the bound
\begin{equation}\label{eq:powers70}
            \sum_{k=0}^{mh-1}v_k^{(m)}\ge d^m mD_*,
\end{equation}
where $v_k^{(m)}$ is the block-row value
in dimension $d^m$.
\end{corollary}

\begin{proof}
For $\mathbf i,\mathbf j\in I^m$, write $E^{(s)}_{i_sj_s}$
for the indicated matrix unit acting in factor $s$. Then
\[
 E_{\mathbf i\mathbf j}=\prod_{s=1}^m E^{(s)}_{i_sj_s},
\]
a word of degree at most $mh$. Apply
Corollary~\ref{cor:clean66} with that
degree bound and $mD_*$ in place of $D_*$
to obtain \eqref{eq:tensor68}. The
subsequent projections at a single factor
use only the original degree bound $h$.
\end{proof}

For the word mass one has the useful bound
\[
          \mathfrak m(\mathcal T^{(m)})
                                 \le\mathfrak m(\mathcal T)^m.
\]
Collect a word into its subsequences at
the separate factors. Their pairs consisting
of product and degree determine the full
product and the sum of the degrees, since
operators on distinct factors commute. Every pair on
the left arises in this way, and its
weight is the product of the corresponding
weights. Summing proves the bound.

Even if $\mathfrak m(\mathcal T)\le2$, this
estimate grows with $m$. The lower bound
\eqref{eq:powers70} must be justified
with $D_*$ independent of $m$ for the
fixed original list.

The second assertion of
Theorem~\ref{thm:orth70} concerns means
on the individual cuts of other flags.
Independence in \S\ref{sec:rel62} requires
product identities on a system closed under
all the indicated subspace operations.
This difference must be addressed in
applying the theorem.

\subsection{Keeping track of rational cuts and matrix units}
\label{sec:mark71}

\sectionopening{In this subsection, we begin to pass from the vanishing
of the means in Theorem~\ref{thm:orth70} to a product identity for
ranks. The idea is to restrict and to take quotients along subspaces
formed using other positions (Subsection~\ref{sec:split72}); a choice
of extremal ranks (Subsection~\ref{sec:ext73}) will force both
operations to preserve the expressions defining those subspaces. Here
we set up the marked system conditions, show that they survive limits
(Lemma~\ref{lem:limit71}) and follow from Theorem~\ref{thm:orth70}
(Proposition~\ref{prop:add71}), and prove the vanishing
Lemma~\ref{lem:zero71} for values of finite expressions.}

\subsubsection{Data at each position}

Fix an uncountable $\Omega$, a finite
index set $I$ of size $d\ge1$, a list
$\mathcal T$ as before and a finite
height bound $B>0$. For this subsection and
the next two we consider the following
data in a strict complete system of
distinguished subspaces.

\begin{enumerate}
\item For each $s\in\Omega$ and rational
$q$ there is a distinguished subspace
$Z_s(q)\subseteq V^I$, with
\[
 Z_s(q')\subseteq Z_s(q)\ \ (q\le q'),\qquad
 Z_s(q)=V^I\ \ (q<-B),\qquad Z_s(q)=0\ \ (q>B)
\]
for rationals $q,q'$. For each letter
$(g,p)$ it satisfies
\[
                     gZ_s(q)\subseteq Z_s(q-p).
\]
We call these subspaces marked cuts.
Use the bounded flag
\begin{equation}\label{eq:marks71}
                 z_s(u)=\lim_{\substack{q\uparrow u\\q\in\Q}}
                                              Z_s(q).
\end{equation}
The limit exists by completeness and
monotone ranks. The resulting flag is
continuous from the left by cofinality.
It respects the list by continuity of
images and integrality of the degrees.
At a rational height $q$ the mark can
differ from the left limit, but
$z_s(q+a)\subseteq Z_s(q)\subseteq z_s(q)$
for all $a>0$.

\item Each $z_s$ satisfies \eqref{eq:semi70}.
For all distinct $s,t$ and rational $q$
we require
\begin{equation}\label{eq:cross71}
                  m_{z_s^{(1)}}(Z_t(q)^{(2)})=0 ,
\end{equation}
where the superscript on a subspace denotes
the same placement as on a flag.
\item There is an action $\theta$ of the
group of finitely supported permutations
of $\Omega$ by distinguished automorphisms
of $V$, with $\theta(\pi)Z_s(q)=Z_{\pi s}(q)$
under diagonal action.
\item At each $s$ and for each integer
$n\ge1$, there is a system
$(e_{ab}^{s,n})_{1\le a,b\le n}$ of
distinguished endomorphisms of $V$ with
\[
     e_{ab}^{s,n}e_{cd}^{s,n}={\bf1}_{b=c}e_{ad}^{s,n},
                 \qquad\sum_a e_{aa}^{s,n}=1 .
\]
For $s\ne t$, all $n,n'\ge1$, $1\le a,b\le n$
and $1\le a',b'\le n'$,
\[
 e_{ab}^{s,n}e_{a'b'}^{t,n'}=e_{a'b'}^{t,n'}e_{ab}^{s,n}.
\]
Each unit preserves every $Z_t(q)$
diagonally. Also
$\theta(\pi)e_{ab}^{s,n}\theta(\pi)^{-1}
=e_{ab}^{\pi s,n}$.
\end{enumerate}
We refer to these four conditions as
the marked system conditions. A common
invariant of such a system is
\[
                       b=\mathcal N(z_s)^2\in[0,B^2],
\]
independent of $s$ by the permutation
action.

\subsubsection{Limits with prescribed cuts}

\begin{lemma}\label{lem:limit71}
These conditions are preserved by the
construction of Theorem~\ref{thm:limit66}
with the marks and graphs taken coordinatewise,
and $b$ is the ultralimit of the respective
values. It suffices also that each of the
listed conditions on fixed indices hold on
a set in the ultrafilter, provided the
marked chains and their height bounds hold
at every index. For semistability at a
position it suffices to have the condition
for every distinguished subspace in the
system at each index in such a set.
\end{lemma}

\begin{proof}
\proofstep{Subspaces and maps}
All the conditions involving just subspaces,
maps and their compositions follow from
Theorem~\ref{thm:limit66} and its graph
observation. To handle the means and squared
norms we can approximate the flags uniformly
using only the marks.

\proofstep{Means and norms}
Choose a finite rational mesh on
an interval strictly containing $[-B,B]$,
of maximum gap $\gamma$. Use the marks
at successive left endpoints $q_i$ on
$(q_i,q_{i+1}]$, with
the extreme cuts beyond the mesh. Between
two endpoints the flag \eqref{eq:marks71}
lies between their marks. Thus the
normalized $d_1$ error is at most $\gamma$
by telescoping the intervening ranks,
irrespective of jumps at mesh points.
As in Theorem~\ref{thm:orth70}, the
normalized $d_2$ error tends to zero
uniformly, taking a fixed bounded interval.
For a fixed mesh every pairing of such
step approximations, or of one of them
with the indicator of a given family of
subspaces, is computed by finite differences
of intersection ranks. These pass to the
ultralimit. Letting $\gamma$ tend to zero
and using the pairing estimate proves the
claims for $b$, the means and
\eqref{eq:cross71}. In particular the
second flag in this last calculation can
be the indicator of the mark itself even
when that mark differs from the limiting
flag cut at the given height. Every
distinguished subspace needed to test
semistability has representatives by
Theorem~\ref{thm:limit66}.
\end{proof}

\begin{proposition}\label{prop:add71}
The conclusion of Theorem~\ref{thm:orth70}
supplies a system satisfying the marked
system conditions with $B=h+1$ and
$b\ge D_*/64$.
\end{proposition}

\begin{proof}
\proofstep{Enlarging the coefficient space}
Mark the actual rational cuts in that
theorem. To add matrix units, first take
a nonempty finite $A\subset\Omega$ and
an integer $l\ge1$. Replace $V$ by
$V^F$ with ranks divided by $|F|$, where
\[
                  F=\prod_{s\in A}\prod_{n=1}^l
                                             \{1,\ldots,n\}.
\]
Repeat every mark and flag over $F$.
The means, squared norms and pairings in
the required normalizations are unchanged,
as is \eqref{eq:cross71}. Semistability
for subspaces of $V^F$ follows from
Lemma~\ref{lem:semi70}. The system is
strict and complete by the normalization
argument in \S\ref{sec:proj67}.

\proofstep{Matrix units and permutations}
At $(s,n)$ with $s\in A$ and $n\le l$ use
the ordinary coordinate matrix units of
that factor of $F$. They have distinguished
graphs and preserve all the repetitions.
For $\pi$ moving only elements of $A$ take
the given $\theta(\pi)$ on every copy,
composed with the reindexing of $F$ that
moves the factor $(s,n)$ to $(\pi s,n)$.
These two actions commute. Their product
acts as required on the marks and conjugates
the matrix units as claimed. Assign zero
operators to the missing units and the
identity to the remaining permutations in
this approximation. In the limit over
$(A,l)$ along an ultrafilter containing
every upper cone, each fixed group law
or matrix-unit requirement holds since
it uses only finitely many positions and
sizes. The sets where $l\ge j$ give
countable incompleteness. Apply
Lemma~\ref{lem:limit71} to conclude.
\end{proof}

\subsubsection{Subspaces defined by finite expressions}

Consider the following expressions in
a system satisfying these conditions.
The initial subspaces are zero, the full
spaces, the marked cuts, and the graphs
of the matrix units and of $\theta(\pi)$.
Use finite products, intersections and
images by rational matrices, in arbitrary
finite compositions. These operations
include sums by applying addition. They
also give rational inverse images. In
fact the graph of a rational matrix $A$
is an image by $\binom1A$, and $A^{-1}X$
is a projection of the intersection of
that graph with the product of the full
source and $X$. We take finite ordinal
coordinates and fix once an ordering of $I$.

The set of positions of an expression
consists of the positions written in its
marks and matrix units, together with the
moved points of the permutations used in it.
This is a finite set. For a permutation
$\pi$ of finite support, applying
$\theta(\pi)$ in all coordinates to the
value of an expression gives the value
after reindexing by $\pi$. Indeed this
holds on the initial spaces by equivariance,
using conjugation for the graphs, and
$\theta(\pi)$ commutes with the rational
matrices and preserves intersections
and products. Thus corresponding ranks
agree. In particular any finite reindexing
by an injection preserves ranks, since a
bijection between finite subsets of equal
size extends to a finitely supported
permutation by matching the remaining
points in their union.

For a distinguished $X\subseteq V^K$ set
\[
        \beta_s(X)=m_{z_s^{[K]}}(X^{[I]}),
\]
with $z_s$ acting on the $I$-slices
and $X$ imposed on the $K$-slices.
Thus $\beta_s(X)\le0$ by
Lemma~\ref{lem:semi70}. For $K=\varnothing$
put $\beta_s(X)=0$.

\begin{lemma}\label{lem:zero71}
If $Y$ is the value of an expression
with positions in $A$ and $s\notin A$,
then
\[
                    \beta_s(Y)=0 .
\]
Every $e_{ab}^{s,n}$ preserves $Y$ by
diagonal action, and $\theta(\pi)$
preserves $Y$ for any permutation of
finite support fixing $A$ pointwise.
\end{lemma}

\begin{proof}
\proofstep{Invariance}
The last assertion follows from reindexing.
For the matrix-unit assertion observe that
a unit at $s$ preserves every mark and
commutes with each operator whose graph
is used in the expression. Thus it preserves
all initial subspaces. This property is
preserved under the three operations,
by linearity and commutation with rational
matrices.

\proofstep{Initial subspaces}
We have $\beta_s(0)=\beta_s(V^K)=0$ by centering. It is zero
on each mark at a position different from
$s$ by \eqref{eq:cross71}. Every operator
whose graph is used here preserves all
cuts of $z_s$, by the action on the
marks and passage to left limits. For its
graph the intersection at a height $u$
is therefore the graph on $z_s(u)$,
of rank $r(z_s(u))$. This gives zero
mean by centering.

\proofstep{The three operations}
Products add $\beta_s$. For $X,Y$ in
the same finite power, adding the intersections
with any fixed cut gives
\[
       \beta_s(X)+\beta_s(Y)
                  \le \beta_s(X\cap Y)+\beta_s(X+Y).
\]
This follows by integration since the
subtracted ranks for negative heights
agree by modularity. For a rational
matrix $F$ one has
\[
           \beta_s(X)\le \beta_s(X\cap\ker F)+\beta_s(FX).
\]
Indeed apply $F$ to the $K$-slices of the
intersection defining the integrand.
The kernel is the intersection for
$X\cap\ker F$ and the image is contained
in the intersection for $FX$, because the
matrix preserves the repeated cut in
the other direction. The constant terms
agree by rank-nullity. Since all values of
$\beta_s$ are nonpositive, these inequalities give
\[
 \beta_s(X)=\beta_s(Y)=0\Rightarrow\beta_s(X\cap Y)=0,
 \qquad
 \beta_s(X)=0\Rightarrow\beta_s(FX)=0 .
\]
This proves the lemma.
\end{proof}

\subsection{Restriction and quotient at a subspace defined by other positions}
\label{sec:split72}

\sectionopening{In this subsection, we split a system satisfying the
marked system conditions of Subsection~\ref{sec:mark71} along the value
$Y$ of a finite expression, into a restriction $V_-$ and a quotient
$V_+$. Ranks and the invariant $b$ are weighted means of the new ones
(\eqref{eq:mix72}, \eqref{eq:bsplit72}), and both new systems again
satisfy the marked system conditions
(Proposition~\ref{prop:split72}). This is the main tool of
Subsection~\ref{sec:ext73}.}

Let $Y\subseteq V^K$ be the value of
a finite expression with positions in $A$.
Write $k=|K|$ and $a=r(Y)$. Suppose
$0<a<k$. Form the two coefficient spaces
\[
       V_-=Y,\qquad V_+=V^K/Y,\qquad \lambda=a/k ,
\]
using the normalized systems of
\S\ref{sec:proj67}. We keep the positions
outside $A$. For a distinguished
$X\subseteq V^L$ put
\begin{equation}\label{eq:split72}
 \begin{split}
      X_-&=X^{[K]}\cap Y^{[L]}\ \subseteq V_-^L,\\
      X_+&=(X^{[K]}+Y^{[L]})/Y^{[L]}\ \subseteq V_+^L.
 \end{split}
\end{equation}
The repetitions are in $V^{L\times K}$,
with the convention of
\S\ref{sec:mark71}. Thus $X_+$ is the
image under the coordinatewise quotient.
Write $r_-,r_+$ for the new ranks.
By modularity,
\begin{equation}\label{eq:mix72}
               r(X)=\lambda r_-(X_-)+(1-\lambda)r_+(X_+).
\end{equation}
Indeed the numerators of the two new
ranks add to $k r(X)$, and their
denominators are $a,k-a$, respectively.
The following bounds give continuity in \eqref{eq:split72}.
\[
 \lambda\,\partial_-(X_-,X'_-)\le\partial(X,X'),\qquad
 (1-\lambda)\,\partial_+(X_+,X'_+)\le\partial(X,X').
\]
For $X\subseteq X'$ these bounds follow from \eqref{eq:mix72}
and monotonicity. In general insert $X\cap X'$ and use the
triangle inequality.

Both operations commute with products
and with reindexing, in particular with
repetition. For intersections and for a
rational matrix $F$ acting on the $L$
coordinates we have
\begin{equation}\label{eq:order72}
         (X\cap X')_\pm\subseteq X_\pm\cap X'_\pm,
                  \qquad F(X_\pm)\subseteq(FX)_\pm .
\end{equation}
The first inclusions follow by monotonicity.
For the second, $F$ preserves the requirement
that all $K$-slices belong to $Y$ and
commutes with taking their residue classes.

For a distinguished endomorphism $T$ of
$V$ whose repetition preserves $Y$, the
two operations on its graph give exactly
the graphs of its restriction and induced
map on the quotient. Indeed the graph
over $V^K$ restricts to a graph with
full source $Y$ and passes to a
single-valued graph with full source
$V^K/Y$.

\begin{proposition}\label{prop:split72}
Suppose the marked system conditions hold.
For $s$ outside $A$ use the new marks
$Z_s(q)_\pm$. Use the induced operators
on both spaces for the matrix units at
such $s$ and for the permutations of
finite support fixing $A$ pointwise.
Then both systems satisfy all the marked
system conditions on $\Omega\setminus A$,
with the same height bound and list.
Moreover their invariants satisfy
\begin{equation}\label{eq:bsplit72}
                       b=\lambda b_-+(1-\lambda)b_+ .
\end{equation}
\end{proposition}

\begin{proof}
\proofstep{Operators, marks and the invariant}
Lemma~\ref{lem:zero71} assures preservation
of $Y$ and hence gives the induced
operators. Their graphs are distinguished
by the graph calculation above. All the
required operator identities pass to the
two spaces. The marks are equivariant
under permutations, preserved by the
units, and obey the lowering conditions,
using \eqref{eq:order72}.
The chains, extreme values and height
bounds are preserved. By continuity the
new flags have cuts $z_s(u)_\pm$ at every
height. Thus \eqref{eq:mix72} applied to
those cuts gives a mixture identity for
the marginal law of heights, with the
same coordinate normalization $d$ in all
three spaces. Taking second moments proves
\eqref{eq:bsplit72}.

\proofstep{Semistability}
Put $C(u)=z_s(u)^{[K]}$ and
$H=Y^{[I]}$. For a distinguished
$E\subseteq Y$ the mean of the restricted
flag on $E^{[I]}$ is $\beta_s(E)/a$,
since $E^{[I]}\subseteq H$. For the
quotient and a distinguished subspace
$\widetilde E/Y\subseteq V^K/Y$ the
corresponding mean equals
\[
         \frac{\beta_s(\widetilde E)-\beta_s(Y)}{k-a}.
\]
Indeed, since $H\subseteq\widetilde E^{[I]}$,
\[
    (C(u)+H)\cap\widetilde E^{[I]}
                 =(C(u)\cap\widetilde E^{[I]})+H .
\]
Taking the rank modulo $H$ therefore
subtracts $r(C(u)\cap H)$ from
$r(C(u)\cap\widetilde E^{[I]})$,
before division by $k-a$. The subtracted
constant term in the mean has the same
difference formula. Lemma~\ref{lem:zero71}
gives $\beta_s(Y)=0$.
All the new means just computed are
therefore nonpositive and vanish for
the full coefficient spaces, proving
\eqref{eq:semi70}.

\proofstep{The condition \eqref{eq:cross71}}
It remains to prove \eqref{eq:cross71}
on both sides. More generally for any
distinguished $X\subseteq V^L$ one has
\[
    \beta_s(X)\le
           \lambda\beta_s^-(X_-)+(1-\lambda)\beta_s^+(X_+),
\]
where the superscript refers to the new
system. Indeed apply \eqref{eq:mix72} to
$z_s(u)^{[L]}\cap X^{[I]}$, use the
intersection inclusion in \eqref{eq:order72}
and commutation with repetition. Subtract
the constant term, using \eqref{eq:mix72}
for $X^{[I]}$, and integrate. Both new
quantities on the right are nonpositive
by Lemma~\ref{lem:semi70}. For $X=Z_t(q)$
with $t\notin A\cup\{s\}$ the left side
is zero. Both weights are positive, so
both new means vanish, as required.
\end{proof}

We may identify the remaining positions
with the original $\Omega$ by a bijection.
The expression ranks up to finite
reindexing are independent of this
identification. In what follows we
always make such an identification when
comparing the new systems with the
original one.

\subsection{Extremal ranks give independence at disjoint positions}
\label{sec:ext73}

\sectionopening{In this subsection, we keep $\Omega$, $I$, $\mathcal T$
and $B$ fixed and assume that some system satisfies the marked system
conditions of Subsection~\ref{sec:mark71}. Choosing extremal ranks
step by step, and using the splittings of Subsection~\ref{sec:split72}
(Lemma~\ref{lem:opt73}), we obtain a system in which the independence
identity \eqref{eq:ind73} holds for expression values with disjoint
sets of positions (Corollary~\ref{cor:c17-ind73}). Its completion is a
system as in Subsection~\ref{sec:rel62} carrying a flag with large
exchange (Theorem~\ref{thm:ext73}).}

We will choose a system satisfying the marked
system conditions in which
\begin{equation}\label{eq:ind73}
           r(X^{[K]}\cap Y^{[L]})=r(X)r(Y)
\end{equation}
for all expression values $X\subseteq V^L$
and $Y\subseteq V^K$ with disjoint sets
of positions. In particular, the choice must
account for intersections and rational
images of the given cuts, including
iterated applications of these operations.

\subsubsection{A simultaneous extremum}

First maximize $b$ over all systems
satisfying the marked system conditions.
A maximum exists. Choose a sequence of
competitors approaching the supremum and
take a limit as in Lemma~\ref{lem:limit71},
using a nonprincipal ultrafilter on the
positive integers. The bound $b\le B^2$
makes the supremum finite. Throughout,
these choices concern sets of possible
real values. To select systems attaining
them when the class of systems is large,
for each of countably many requirements
restrict to systems of least set-theoretic
rank satisfying it, then use choice on this
family of nonempty sets.

There are only countably many finite
expressions up to reindexing. Indeed one
can always use positions among the positive
integers, and the remaining data use
rational numbers, finite sizes and finite
lists. Enumerate the expressions up to
reindexing with each proper subexpression
earlier, for example by inserting the
finitely many missing predecessors, in
order of size, just before an expression
is listed and omitting duplicates.

At step $j\ge1$, keeping all earlier
extrema including that of $b$, choose
the rank of the $j$th expression according
to the following rule.
\begin{itemize}
\item If its last operation is a rational
matrix image, choose the minimum.
\item For intersections, products and
initial subspaces choose the maximum.
\end{itemize}
By \S\ref{sec:mark71} the rank is independent of the
choice of distinct positions, and $r(X)\le |L|$ for $X\subseteq V^L$. Each extremum exists by the same
limit argument as for $b$, since evaluation
of any fixed expression commutes with the
limit by Theorem~\ref{thm:limit66}.
Taking a limit of a sequence optimal
through successively more steps produces
a system attaining all the specified
extrema, since any given step is imposed
on a cofinite set of indices.

\begin{lemma}\label{lem:opt73}
For any system optimal through step $j$
and any splitting as in
Proposition~\ref{prop:split72}, both
resulting systems are optimal through
step $j$. For every expression through
that step with positions outside the set $A$
of the splitting, its evaluation on each
side agrees with applying \eqref{eq:split72}
to its original value.
\end{lemma}

\begin{proof}
Step zero concerns only $b$. The two
new systems are competitors, so their
invariants are at most the maximum.
By \eqref{eq:bsplit72} their average with
positive weights is that maximum, proving
optimality of both.

Assume the assertion through step $j-1$.
Reindex the expression at step $j$ so that
its positions lie outside $A$, which is
always possible. Write
$X$ for its value and $U_\pm$ for the
values of the same expression in the
new systems. All proper subexpressions
commute with both operations by the
inductive assertion for the given
splitting.

For initial spaces one has $X_\pm=U_\pm$
by construction, including for graphs by
the observation after \eqref{eq:order72}.
For products this follows by commutation
with products. For intersections we have
$X_\pm\subseteq U_\pm$ by \eqref{eq:order72}.
In all these cases we are maximizing, so
\[
    r_\pm(X_\pm)\le r_\pm(U_\pm)\le r(X).
\]
Here the second inequality uses optimality
of both systems through the preceding
step, so their ranks are eligible at
the current step. For an image the
inclusion is $U_\pm\subseteq X_\pm$,
and we are minimizing, hence
\[
    r_\pm(X_\pm)\ge r_\pm(U_\pm)\ge r(X).
\]
In either case the weighted average
of the left sides is $r(X)$ by
\eqref{eq:mix72}. Positivity of both
weights forces equality throughout.
Strictness of rank gives $X_\pm=U_\pm$
in the respective spaces. This proves
both claims, with the same argument for
every permitted choice of positions.
\end{proof}

\begin{corollary}\label{cor:c17-ind73}
In a system attaining all the extrema
above, \eqref{eq:ind73} holds for all
expression values $X\subseteq V^L$ and
$Y\subseteq V^K$ with disjoint sets of
positions.
\end{corollary}

\begin{proof}
For $0<r(Y)<|K|$ split along $Y$, with
$A$ the set of positions of the expression
for $Y$. By Lemma~\ref{lem:opt73},
$r_-(X_-)=r(X)$, which by the definition
of $r_-$ gives \eqref{eq:ind73}.
If $Y$ has zero or full rank, strictness
makes $Y$ zero or full and the formula
holds directly.
\end{proof}

\subsubsection{Completion and supports}

\begin{theorem}\label{thm:ext73}
If a system satisfying the marked system
conditions has invariant $b_0$, there is
a system as in \S\ref{sec:rel62} with a
bounded flag $z$ on $V^I$ respecting
$\mathcal T$, of heights in $[-B,B]$,
such that
\begin{equation}\label{eq:out73}
                      \Delta(z)^2\ge2b_0 .
\end{equation}
\end{theorem}

\begin{proof}
\proofstep{The complete system}
In a simultaneous optimum keep, for
each finite power, precisely the metric closure
of all expression values. Transport
these collections from ordinals to
arbitrary finite sets by bijections.
Rational permutation matrices ensure
independence of the chosen bijections.
This gives a complete strict system. Indeed products
add distances, and intersections are
continuous. Images under a rational matrix
are contractions, since for nested spaces
the rank difference of the images is at
most the original difference by
rank-nullity. Insert the intersection to
get the claim for all pairs. Thus these
operations preserve the closures, as do
inverse images by their description using
graphs. All remaining rank identities
are inherited. In particular the graphs of
the stipulated operators and all marks
remain distinguished. Every actual flag
cut belongs by \eqref{eq:marks71}.

\proofstep{Reindexing}
Every permutation $g$ of $\Omega$ acts
by reindexing on expression values.
For any finite list of expressions one
may replace $g$ on their positions by a
permutation of finite support. Its
action on values is given by a single
distinguished isomorphism in all
coordinates. Thus reindexing is well
defined even when the same space has
several expressions, preserves ranks
and distances, and commutes with the
operations. Composition and inversion
hold on expressions and these isometries
extend uniquely to an action on the
closures, preserving all the same
operations by continuity. The action
required here is on subspaces. Only the
permutations of finite support need
implementing operators on $V$.

\proofstep{Supports and the product identity}
For any distinguished space, the union
of the finite sets of positions in an
approximating sequence is a countable
support. To check the product identity,
suppose $X,Y$ have any disjoint countable
supports $S,T$. Approximate both to
within $\epsilon$ by expression values.
Choose disjoint finite sets outside
$S\cup T$ and all positions of the two
expressions, with sizes equal to the
numbers of positions of the first outside
$S$ and of the second outside $T$,
respectively. Move those extra positions
to the respective new sets by separate
permutations fixing $S$ and $T$,
respectively. The errors are unchanged
because the targets are fixed by these
permutations. The approximants now
have disjoint sets of positions, so satisfy
\eqref{eq:ind73} by Corollary~\ref{cor:c17-ind73}.
Taking $\epsilon$
to zero and using continuity of
intersection, repetition and rank
gives the product identity for $X,Y$.

\proofstep{Packings}
For a packing of size $n$ choose one
position and suppress $s,n$ on its
matrix units. Use $U=e_{11}V$ and
\[
           P:U^n\longrightarrow V,\qquad
                 (x_a)_a\longmapsto\sum_a e_{a1}x_a .
\]
The inverse sends $v$ to $(e_{1a}v)_a$,
since $e_{1a}e_{b1}={\bf1}_{a=b}e_{11}$
and $\sum_a e_{a1}e_{1a}=1$. Both
graphs are distinguished by the graph
operations.

\proofstep{Permutations fixing a countable set}
Given $g$ fixing a countable $S$
pointwise and a distinguished $X$ as
in \eqref{eq:swap62}, choose an expression
value $X'$ with
$\partial(X,X')<\epsilon/2$. Choose a
finitely supported permutation $\pi$
fixing $S$ and agreeing with $g$ on the
positions of this expression. This is
possible by extending the finite matching
outside $S$. Then $T=\theta(\pi)$ has
graph supported off $S$, since its
expression uses only the moved points.
It takes $X'$ to $gX'$ by diagonal action.
The two isometries therefore agree on
$X$ to within $2\partial(X,X')<\epsilon$.
All the assumptions of \S\ref{sec:rel62}
now hold.

\proofstep{The flag}
Take $z=z_s$ for any position. Its
normalized squared norm is $b\ge b_0$
and its mean is zero. On $I\times I$
use Lemma~\ref{lem:semi70} with
$W=z(u)$ in the other position of the
array. It gives
$m_{z^{(1)}}(z^{(2)}(u))\le0$ for every
$u$, even for the two placements of
this single flag. Integrating as in the
proof of Lemma~\ref{lem:semi70} yields
$(z^{(1)},z^{(2)})\le0$. Consequently
\[
           \Delta(z)^2
                =2b-2(z^{(1)},z^{(2)})/d^2\ge2b_0 ,
\]
proving \eqref{eq:out73}.
\end{proof}

\subsection{A uniform tensor-power criterion for the grid argument}
\label{sec:join74}

\sectionopening{In this subsection, we combine the preceding steps
without assuming in advance a rank system with independent copies.
Theorem~\ref{thm:join74} treats one finite index set, using
Corollary~\ref{cor:vol70}, Proposition~\ref{prop:add71},
Theorem~\ref{thm:ext73} and Theorem~\ref{thm:take63}.
Hypothesis~\ref{hyp:powers74} states the sufficient volume bound for
the matrices of the binary coordinate tests, and Corollary~\ref{cor:join74} derives
from it Hypotheses~\ref{hyp:hard54} and~\ref{hyp:smooth43}.
Section~\ref{sec:grp24} returns to the volume bound
\eqref{eq:powers74}.}

Fix the uncountable set of positions of
\S\ref{sec:reg39}.

\begin{theorem}\label{thm:join74}
Let $\mathcal T$ be a spanning list of
weighted matrices on an index set $I$ of size
$d$ and let $h$ bound the degrees of words
realizing its matrix units. Suppose
\eqref{eq:powers70} holds with a common
$D_*>0$ for arbitrarily large $m$, using
a volume as in \S\ref{sec:vol64} for
$\mathcal T^{(m)}$ at each such $m$.
Then there is a complete ring as in
\S\S\ref{sec:reg39} and \ref{sec:cell41}
and a flag $Y$ on $H^I$ respecting
$\mathcal T$, with heights in $[-h-1,h+1]$
and
\[
                             \Delta(Y)^2\ge D_*/32 .
\]
\end{theorem}

\begin{proof}
Apply Corollary~\ref{cor:vol70} and
Proposition~\ref{prop:add71}. This gives
the marked system conditions with
$b_0\ge D_*/64$. By Theorem~\ref{thm:ext73}
the flag $z$ in a system as in \S\ref{sec:rel62} satisfies
$\Delta(z)^2\ge 2b_0\ge D_*/32$. Transport the
flag by Theorem~\ref{thm:take63}, which
preserves all required joint laws and
lowerings.
\end{proof}

For clarity, the sufficient volume
hypothesis for a common ring can be
stated entirely for the particular
matrices of the binary coordinate tests.

\begin{hypothesis}\label{hyp:powers74}
There is a $\kappa>0$ with the following
property. For every $t_0$ and sequence
of permutations of \S\ref{sec:dyad60},
for arbitrarily large $J$ use the list
of \S\ref{sec:weighted61} with $N=2^J$,
$d=2^N$ and $h=2N+2$.
For arbitrarily large $m$ there is a
volume on the full matrices for
$\mathcal T^{(m)}$ satisfying the rules
of \S\ref{sec:vol64} and
\begin{equation}\label{eq:powers74}
 \frac{1}{d^m}\sum_{k=0}^{mh-1}
                       v^{(m)}([1,z^k\tau])\ge\kappa mN .
\end{equation}
Here $\tau$ exchanges the two copies of
$I^m$, in the block notation of
\S\ref{sec:vol64}.
\end{hypothesis}

\begin{corollary}\label{cor:join74}
Under Hypothesis~\ref{hyp:powers74} there
is a complete ring $D$ satisfying
\S\S\ref{sec:reg39} and \ref{sec:cell41}
and Hypotheses~\ref{hyp:hard54} and
\ref{hyp:smooth43}.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:join74} applies separately
to each selected list with $D_*=\kappa N$.
For those lists it gives \eqref{eq:mass61} with
$\lambda=\kappa/32$, since
\[
 D_Y(P_J)^2=\Delta(Y)^2\ge D_*/32=\kappa N/32 .
\]
Thus Hypothesis~\ref{hyp:dyad60} holds
with $\alpha=\min(1,\sqrt{\kappa/32})$
and $L=6$. Apply Theorem~\ref{thm:limit60}.
\end{proof}

In particular the constant in
\eqref{eq:powers74} is required before
the choices of scales and permutations.
For a fixed $J$ it is permissible to
use a new volume as $m$ grows. A bound
with a coefficient tending to zero with
$m$ would lose the positive lower bound
in Theorem~\ref{thm:orth70}. A coefficient
uniform in $m$ but tending to zero with
$J$ need not yield the fixed smaller
scale tests in Theorem~\ref{thm:limit60}.

\section{Additive functions, exchange lengths and the volume bound}\label{sec:grp24}

\sectionopening{In this section, we show that a lower bound for one
subadditive weight on matrices, Hypothesis~\ref{hyp:cost75}, implies
the uniform volume bound \eqref{eq:powers74} of
Hypothesis~\ref{hyp:powers74}. Subsection~\ref{sec:cost75} states the
hypothesis and replaces the weight by an additive function $R$
(Lemma~\ref{lem:add75}). Subsection~\ref{sec:len76} uses $R$ to define
lengths of permutations satisfying the triangle inequality
(Proposition~\ref{prop:len76}) and bounds them
(Lemma~\ref{lem:bounds76}). Subsection~\ref{sec:half77} compares the
exchange lengths for nested sets of block indices
(Lemma~\ref{lem:half77}) and obtains \eqref{eq:half77}, and
Subsection~\ref{sec:zoom78} passes to a limit on full matrices
(Theorem~\ref{thm:zoom78}, Corollary~\ref{cor:cost78}).
Sections~\ref{sec:grp25} and~\ref{sec:grp26} reduce
Hypothesis~\ref{hyp:cost75} to Hypothesis~\ref{hyp:square85}.}

\subsection{From subadditive matrix weights to an additive function}
\label{sec:cost75}

\sectionopening{In this subsection, we give a sufficient condition for
Hypothesis~\ref{hyp:powers74} of Section~\ref{sec:grp23}. Its
quantifiers allow an arbitrarily large word mass bound, provided that
this bound is fixed before choosing the number $n$ of binary coordinates. The condition,
Hypothesis~\ref{hyp:cost75}, concerns the weight of one matrix, with
no sum over shifts. Lemma~\ref{lem:add75} replaces the weight by an
additive function; it is used in Subsections~\ref{sec:len76}
and~\ref{sec:gauge79}.}

\subsubsection{Weights on matrices}

Use a nonempty finite index set $A$.
For $t\in\R$ let $T^t$ denote the formal
basis element of the group algebra of
$(\R,+)$, so $T^s T^t=T^{s+t}$.
Use the rings
\[
          \mathcal L=M_A(\Q[\R]),\qquad
          \mathcal P=M_A(\Q[\R_{\ge0}]).
\]
Sums in these algebras are finite.
Given a list $\mathcal S$ of weighted
integer matrices on $A$ and $q>0$, let
$\mathcal O_q$ be the subring of
$\mathcal P$ generated by
$\Q[\R_{\ge0}]\,1$ and $T^{qp}g$ for
$(g,p)\in\mathcal S$.

A weight $C$ assigns a nonnegative real
number to each finite rectangular matrix
over $\mathcal L$, with the following
properties. No fullness condition is
imposed.
\begin{enumerate}
\item $C(FM)\le C(M)$ and $C(MG)\le C(M)$
for all compatible $F$ over $\mathcal P$
and $G$ over $\mathcal O_q$.
\item Writing $\oplus$ for block diagonal
sum, one has
\[
         C(M\oplus N)\le C(M)+C(N),\qquad
         C(M\oplus N)\le
               C\begin{pmatrix}M&X\\0&N\end{pmatrix}.
\]

\item For the one-entry identity,
$C(1)\le1$ and $C(1\oplus Z)\ge1+C(Z)$
whenever $C(Z)>0$.
\item For any real $t$ and integer $r\ge1$,
\begin{align*}
               C(T^t M)&=e^{-t}C(M),\\
    C\left(\bigoplus_{j=1}^r T^{\log r}M\oplus Z\right)
                        &= C(M\oplus Z).
\end{align*}
In the second line the block $Z$ occurs
once. All logarithms of this form are
natural.
\end{enumerate}

Suppose $A=\mathcal B_n\times A'$ with
$\mathcal B_n=\{0,1\}^n$. Write $\tau_n$
for the permutation of $\mathcal B_n\times A$
exchanging the first two $\mathcal B_n$
factors and fixing $A'$. Its permutation
matrix is viewed as a square matrix on
$\mathcal B_n$ with entries in $M_A(\Q)$.
We make the following hypothesis on weights.

\begin{hypothesis}\label{hyp:cost75}
There exists $0<c\le1$ such that for
every positive integer $Z$ there are
arbitrarily large $n$ with a real
$q>0$ satisfying $cq^2 n\le1$ and the
property below. For every such product
set $A$ and every spanning list
$\mathcal S$ on $A$ with
$\mathfrak m(\mathcal S)\le Z$, there
exists a weight for $\mathcal S,q$ with
\begin{equation}\label{eq:exp75}
                       C([1,\tau_n])\ge(1+c)2^n .
\end{equation}
\end{hypothesis}

\subsubsection{Averaging in direct sums}

Fix $q$ and restrict exponents throughout
to the countable additive subgroup
\[
                    G=q\mathbb Z+\log\Q_{>0}.
\]
Take the corresponding subrings by using
only these exponents in the preceding
definitions. In this section and the next
we keep the same notation for the rings
so restricted.

\begin{lemma}\label{lem:add75}
For a matrix $D$ with $C(D)>0$ over the
restricted ring there is a function $R$
on all matrices over this ring satisfying
the conditions on $C$ there, with
\[
         R(1)=1,\qquad R(M\oplus N)=R(M)+R(N),
              \qquad 0\le R(M)\le C(M),\qquad R(D)=C(D).
\]
\end{lemma}

\begin{proof}
\proofstep{Elementary properties}
Reindexing rows and columns preserves
$C$ by the two multiplication inequalities.
The weight $C$ vanishes on zero matrices by homogeneity,
since they are unchanged by scalar shifts.
Zero rows and columns can be added and
removed at will by the same multiplication
inequalities. By the copies rule with an
empty additional block, followed by
homogeneity,
\[
              C(D^{\oplus r})=r C(D)\qquad (r\ge1).
\]

\proofstep{Averaging}
List the matrices of all finite sizes
on ordinal coordinates as $A_1,A_2,\ldots$.
At stage $j$ choose an integer $L\ge j$
so large that $j\sum_{i\le j} C(A_i)\le L$.
Independently choose $m_i$ uniformly from
$0,\ldots,L-1$ for each $i\le j$ and
$m$ uniformly from $1,\ldots,L^2$.
Define
\[
      W=\bigoplus_{i\le j} A_i^{\oplus m_i},\qquad
      Z_j=W\oplus D^{\oplus m},\qquad
      R_j(M)=\mathbb E[C(Z_j\oplus M)-C(Z_j)] .
\]
The expectations are just finite averages.

Projecting out the last block and applying
subadditivity give $0\le R_j(M)\le C(M)$.
Every $Z_j$ has positive weight by projection
onto a copy of $D$. Hence $R_j(1)=1$.
Both multiplication inequalities hold
with $Z_j$ present, by extending the
multipliers by an identity. The
triangular inequality also holds in
this context, by adjoining $Z_j$ to the
first diagonal block. The copies rule
holds with any further block present,
by putting that block and $Z_j$ together.

\proofstep{Approximate additivity}
For fixed $M=A_i$ and $j\ge i$,
\[
      |R_j(M\oplus N)-R_j(M)-R_j(N)|\le C(N)/L .
\]
Indeed the difference compares the average
increment from adjoining $N$ when $m_i$
is first increased by one with the original
average increment. With all other choices
fixed just the two endpoints remain, with
increments in $[0,C(N)]$.

On the other
hand summing the increments for $D$ over
$m$ gives
\begin{align*}
 R_j(D)
    &=\frac{\mathbb E_W[C(W\oplus D^{\oplus(L^2+1)})
                       -C(W\oplus D)]}{L^2}\\
    &\ge C(D)-\mathbb E_W[C(W)]/L^2
     \ge C(D)-L^{-1}\sum_{i\le j} C(A_i).
\end{align*}
Here $L^{-1}\sum_{i\le j}C(A_i)\le1/j$ by the choice of $L$.

\proofstep{The limit}
By taking a convergent subsequence for
one matrix at a time and then the diagonal
subsequence, obtain limits $R(M)$
simultaneously. These are additive, agree
with $C$ at $D$, and satisfy the indicated
multiplication, triangular and copies
conditions. The value on the identity
and additivity give the unit condition.

\proofstep{Homogeneity}
It remains to prove homogeneity, since a
shift of $M$ in an increment does not
shift $Z_j$. By additivity and the copies
rule,
$R(T^{\log r}M)=R(M)/r$. Applying this
also to $T^{-\log r}M$ gives the rule for
negative logarithms. Composition proves
it for logarithms of positive rationals.
For $t\in G$ the value $R(T^t M)$ is
nonincreasing in $t$ by the multiplication
inequality for nonnegative shifts. Bounding
$t$ on both sides by logarithms of positive
rationals tending to $t$ proves the rule
for all $t\in G$.
\end{proof}

\subsection{Exchange lengths from one additive weight}
\label{sec:len76}

\sectionopening{In this subsection, we define lengths of permutations
by the additive function $R$ of Lemma~\ref{lem:add75}, using the
subspaces and step flags of Section~\ref{sec:grp21}. The length $L$ in
\eqref{eq:len76} satisfies the triangle inequality and a quadratic
inequality for commuting involutions (Proposition~\ref{prop:len76}),
and Lemma~\ref{lem:bounds76} gives an upper and a lower bound for it.
Both are applied in Subsection~\ref{sec:half77}.}

Continue with $R$ of Lemma~\ref{lem:add75},
and assume $\mathcal S$ spans. Write
\[
             u=T^q,\qquad \beta=e^{-q},\qquad
             \delta=1-\beta.
\]
We will construct lengths for permutations
of $X\times A$, where $X$ is any finite
nonempty set of additional coordinates.
The normalization divides squared distances
by $|X|$.

\subsubsection{Subspaces over the nonnegative exponents}

Use \eqref{eq:cut64}, now with the
ambient ring $\mathcal P$ itself and
right order $\mathcal O_q$. More explicitly,
take the product $\mathcal V$ of all
$\mathcal P^m/L$ with $L$ a left
$\mathcal P$-submodule and the product
$\mathcal U$ of the images of
$\mathcal O_q^m$ in these quotients.
Allow arbitrary matrices $P,S$ over
$\mathcal P$ with the same number of
columns, and take the subspaces
\[
           X(P,S)=\{Px:x\in\mathcal U^m,\ Sx=0\}.
\]
We use $X$ without arguments for an index
set. Define
\[
                     \nu(X(P,S))=R\binom P S-R(S).
\]
Then $\nu\ge0$, since deleting rows
cannot increase $R$. It is well defined,
monotone, additive on products and
satisfies \eqref{eq:exact64} for arbitrary
$F$ over $\mathcal P$.

Indeed Lemma~\ref{lem:generic64} applies
using the quotient by the left row span
over $\mathcal P$. Its matrix $B$ then
has entries in $\mathcal P$, so the
row shear and its inverse preserve $R$.
All other steps of the block calculations
in Proposition~\ref{prop:measure64} for
monotonicity and \eqref{eq:exact64}
apply verbatim, since the values exist
on every matrix.

In particular
\[
                  \nu(0)=0,\qquad \nu(\mathcal U)=1,\qquad
                  \nu(P\mathcal U^m)=R(P).
\]
The last formula uses the empty set of
equations. We only apply the shift
rule for $R$ directly to presentations
without equations.

Use the subspace
\[
                     \mathcal C=\sum_{a,b\in A} E_{ab}\mathcal U
\]
with constant matrix units. Then
$\mathcal U\subseteq\mathcal C$ and
$\mathcal P\mathcal C\subseteq\mathcal C$, since nonnegative scalar
shifts preserve $\mathcal U$. The
presented subspaces in $\mathcal C^X$
are closed under sums and intersections
by \eqref{eq:exact64}. The function $\nu$
on these subspaces is finite, monotone and
modular. A permutation $g$ of $X\times A$
acts by its matrix with entries in
$M_A(\Q)$ on $\mathcal C^X$, preserving
the collection and $\nu$. In fact both
$g$ and its inverse preserve $\mathcal C^X$,
and both act by allowed row operations on the matrix
defining the image in a presentation.

In particular the quadratic distances of
step flags here satisfy the triangle and
quadrilateral inequalities
of Lemmas~\ref{lem:metric48} and
\ref{lem:mid48}. For precision, use the
argument of \S\ref{sec:proj67} with the
joint masses from $\nu$. Modularity and
monotonicity give nonnegative masses,
and passing to a chain of successive
quotients contracts squared distances
by \eqref{eq:grade48}, with quotient
values defined by subtraction.

The simultaneous chain constructed there
uses sums of intersections of the cuts,
hence lies in the collection. Strictness
was needed for a distance of zero to
imply equality and completeness for
limits of flags. Neither is needed for
these two inequalities on step flags.

\subsubsection{A discrete distance formula}

Put $x=|X|$. For each permutation $g$
of $X\times A$ and integer $k\ge0$ let
\begin{equation}\label{eq:gamma76}
               \gamma_g(k)=R([1,u^k g])/x-1 .
\end{equation}
Retaining the identity block and right
multiplication give
\[
        \gamma_g(k)\ge\gamma_g(k+1)\ge0\qquad(k\ge0).
\]
If $k$ is at least the degree bound on
words giving the matrix units on $A$, then
$\gamma_g(k)=0$, since all entries of
$u^kg$ then belong to $\mathcal O_q$.

\begin{proposition}\label{prop:len76}
Define $L(g)\ge0$ by
\begin{equation}\label{eq:len76}
 L(g)^2=
     \frac{1}{\delta}\sum_{\epsilon=\pm1}
       \left(\gamma_{g^\epsilon}(0)
                   +2\sum_{k\ge1}\gamma_{g^\epsilon}(k)\right).
\end{equation}
Then $L(g^{-1})=L(g)$ and
\begin{equation}\label{eq:triangle76}
           L(gh)\le L(g)+L(h),\qquad
           L(gh)^2\le L(g)^2+L(h)^2
                \quad\text{if $g,h$ are commuting involutions},
\end{equation}
where the first inequality holds for
all permutations. Repeating a permutation
over further external coordinates leaves
its length unchanged. Every permutation
acting only on the external set $X$ has
length zero.
\end{proposition}

\begin{proof}
\proofstep{The step flag}
For an integer $H\ge1$ use the step flag
$y$ with cut $\mathcal C^X$ at $t\le0$,
cut $u^j\mathcal U^X$ on $j<t\le j+1$
for $0\le j<H$, and cut zero for $t>H$.
This is a flag by stability under $u$.
We claim that
\[
                 L(g)^2=\lim_{H\to\infty}
                                      d_2(y,gy)^2/x .
\]

\proofstep{Computation of the limit}
Let $a,b$ be the heights for $y,gy$ in
their joint law of total mass
$\nu(\mathcal C^X)$. For $j,k\ge0$ with
$j+k<H$, the mass of $b>j+k,\ a\le j$
is the value of the sum of
$u^{j+k}g\mathcal U^X$ and
$u^j\mathcal U^X$ minus the value of the
latter. Indeed the difference is the
value of the first space minus that of
the intersection. By the formula for
presentations without equations this is
\[
          R(u^j[1,u^kg])-R(u^j1)=x\beta^j\gamma_g(k).
\]

For each pair of integer heights, summing
the indicator over $j$ gives
$(b-a-k)_+$. Using the identity
\[
             v_+^2=v_++2\sum_{k\ge1}(v-k)_+
                            \qquad(v\in\mathbb Z)
\]
therefore computes the integral of
$(b-a)_+^2$. For the opposite order use
$g^{-1}$ by acting on both flags with
that isometry. For each fixed $k$,
\[
 \sum_{0\le j<H-k}\beta^j=\frac{1-\beta^{H-k}}{1-\beta}
 \longrightarrow\frac1\delta\qquad(H\to\infty).
\]
Only finitely
many $k$ contribute, independently of
$H$. This proves the claim.

\proofstep{The inequalities}
The triangle inequality through $gy$
gives the first inequality of
\eqref{eq:triangle76} after normalization
and passage to the limit. For commuting
involutions the quadrilateral
$y,gy,ghy,hy$ has diagonals of equal
length $d_2(y,ghy)$ and opposite sides
of equal length. Apply \eqref{eq:quad48}
and take limits again. Invariance under
repetition follows by block additivity
in \eqref{eq:gamma76} and the divisor
$x$. A permutation of $X$ alone preserves
$y$, proving the last claim.
\end{proof}

\begin{lemma}\label{lem:bounds76}
For an involution $g$, if $u^pg$ has
entries in $\mathcal O_q$ for an integer
$p\ge0$, then
\[
                       L(g)\le\sqrt{2}\,p.
\]
If $g$ is an involution with
$R([1,g])\ge(1+c)x$ for $c>0$, then
\[
                       L(g)\ge\sqrt{2}\,c/\delta .
\]
\end{lemma}

\begin{proof}
For $0\le k\le l$,
\[
 u^lg\,\mathcal U^X\subseteq u^kg\,\mathcal U^X,\qquad
 \nu(u^kg\,\mathcal U^X)=x\beta^k,\qquad
 \gamma_g(k)-\gamma_g(l)\le\beta^k-\beta^l\le(l-k)\delta,
\]
since adding $\mathcal U^X$ contracts
the rank difference by modularity. In
the first case $\gamma_g(p)=0$ and
$\gamma_g(k)\le(p-k)_+\delta$.
Inserting this in \eqref{eq:len76}
gives
\[
            L(g)^2\le 2\left(p+2\sum_{k=1}^{p-1}(p-k)\right)
                     =2p^2
\]
for $p\ge1$, with the zero case immediate.

In the second case
$\gamma_g(k)\ge(c-k\delta)_+$.
The piecewise linear interpolant of
this lower bound at integer points lies
above the convex function
$t\mapsto(c-t\delta)_+$. The integral
of that function on $[0,\infty)$ is
$c^2/(2\delta)$. Consequently
\[
           \tfrac12\gamma_g(0)+\sum_{k\ge1}\gamma_g(k)
                              \ge c^2/(2\delta).
\]
Equation \eqref{eq:len76} for an involution
gives the result.
\end{proof}

\subsection{Halving the set of exchanged blocks}
\label{sec:half77}

\sectionopening{In this subsection, we apply the length estimates of
Subsection~\ref{sec:len76} to obtain the uniform dependence on $m,N$
in \eqref{eq:powers74}. Here $m$ is fixed before
Hypothesis~\ref{hyp:cost75} is used, which permits a mass bound
exponential in $m$. We use $2^k$ blocks in each factor,
compare exchange lengths for nested sets of block indices
(Lemma~\ref{lem:half77}), and return to the original list in
\eqref{eq:half77}, which Subsection~\ref{sec:zoom78} passes to the
limit.}

\subsubsection{Enlarging the index set}

Take the particular list $\mathcal T$
of \S\ref{sec:weighted61} on $I$ with
$N=2^J$ binary coordinates, $d=2^N$. Fix a positive
integer $m$. Take $n\ge mN$ and put
\[
    k=\left\lceil\log_2\frac{n}{mN}\right\rceil,\qquad
    W=\{0,1\}^k,\qquad
    A_0=I^W,\qquad A=A_0^m.
\]
Thus
\begin{equation}\label{eq:many77}
                n\le mN2^k<2n .
\end{equation}
Write an element of $A$ as
$(x_{s,w})_{1\le s\le m,\ w\in W}$ with
$x_{s,w}\in\{0,1\}^N$. Choose any $n$ of the $mN2^k$
binary coordinates to identify $A$ with $\mathcal B_n\times A'$.

On $A_0$ use the following list
$\mathcal S_0$.
\begin{enumerate}
\item Act by $\mathcal T$ on the block
with index $w=0$ and by the identity
elsewhere, retaining the degrees.
\item For $0\le t<k$ include the
permutation of degree $t+4$ induced by
$w\mapsto w+e_t$ on $W=(\mathbb Z/2\mathbb Z)^k$.
Coordinates are numbered from zero.
\item Include all matrix units on $A_0$
with degree $2N2^k+3$.
\end{enumerate}
The letter weights sum to at most
$15/32+1/8+1/8=23/32$. Even counting
all words gives
$\mathfrak m(\mathcal S_0)\le32/9<4$.
Use $\mathcal S=\mathcal S_0^{(m)}$ on
$A$. It spans since its words include
products of an arbitrary matrix unit at
each factor. Collecting words by factor
as in \S\ref{sec:orth70} gives
$\mathfrak m(\mathcal S)\le4^m$.

\subsubsection{Lengths across the successive scales}

Take $c,n,q$ as in Hypothesis~\ref{hyp:cost75}
with $Z=4^m$ and $n\ge mN$. Apply
Lemma~\ref{lem:add75} to the corresponding
weight with $D=[1,\tau_n]$, and use its
function $R$ for the length of
\S\ref{sec:len76}. For $0\le t\le k$
let
\[
                  W_t=\{w:w_i=0\ \text{for }i\ge t\}.
\]
Use an external copy $X$ of $A$, and
let $g_t$ exchange the internal and
external blocks indexed by $W_t$ in all $m$ factors.
Put $L_t=L(g_t)$.

\begin{lemma}\label{lem:half77}
If $c^{3/2}\sqrt N\ge256$, then
\[
                      L_0\ge \tfrac14 c^{3/2}\sqrt{mN}.
\]
\end{lemma}

\begin{proof}
\proofstep{The full exchange}
The full exchange $g_k$ gives
$L(\tau_n)\le2L_k$. Indeed introduce
$n$ further external binary coordinates and let $P$
interchange these with the selected $n$ coordinates of $X$.
Then $L(P)=0$, and $g_k P g_k^{-1}$ exchanges the new
coordinates with the selected internal coordinates,
repeating $\tau_n$ over $X$.
External reindexing preserves length by
the triangle inequality and vanishing on
external permutations. The claimed bound
follows from Proposition~\ref{prop:len76}.
Thus by \eqref{eq:exp75} and
Lemma~\ref{lem:bounds76},
\begin{equation}\label{eq:top77}
        2L_k\ge\sqrt{2}\,c/\delta
               \ge\sqrt{2}\,c/q\ge\sqrt{2c^3n}.
\end{equation}

\proofstep{One scale}
For $0\le t<k$ let $P_t$ act by $w\mapsto w+e_t$
in every internal and external factor. Its internal part is a product
of $m$ commuting involutions, each of
length at most $\sqrt2(t+4)$ by the second
group of letters and Lemma~\ref{lem:bounds76}.
Applying \eqref{eq:triangle76} successively
to partial products, themselves involutions,
gives
\[
                         L(P_t)\le\sqrt{2m}(t+4)
\]
since the external part has length zero.

The conjugate $P_tg_tP_t^{-1}$ exchanges the blocks
indexed by $W_t+e_t$. Hence
\[
 W_{t+1}=W_t\sqcup(W_t+e_t),\qquad
 g_{t+1}=g_t(P_tg_tP_t^{-1}).
\]
The involutions commute and their lengths are $L_t$ and
$L(P_tg_tP_t^{-1})\le L_t+2L(P_t)$. Applying both inequalities
of \eqref{eq:triangle76} yields
\[
                   L_{t+1}\le\sqrt2(L_t+2\sqrt{2m}(t+4)).
\]

\proofstep{Summation}
Divide by $2^{(t+1)/2}$ and sum.
With $\rho=2^{-1/2}$ the error is
bounded using
\[
  2\sqrt2\sum_{t\ge0}(t+4)\rho^t
       =2\sqrt2\left(\frac4{1-\rho}
                       +\frac{\rho}{(1-\rho)^2}\right)
       =28+24\sqrt2<64.
\]
Together with \eqref{eq:top77} and
\eqref{eq:many77} we get
\[
        L_0\ge2^{-k/2}L_k-64\sqrt m
              \ge\tfrac12 c^{3/2}\sqrt{mN}-64\sqrt m .
\]
Since $c^{3/2}\sqrt N\ge256$, we have
$64\sqrt m\le c^{3/2}\sqrt{mN}/4$, as required.
\end{proof}

\subsubsection{Returning to the original list}

Set $B=I^m$ and identify $A=B\times A''$
by splitting off the blocks with $w=0$.
Embed matrices on $B$ into matrices on
$A$ by tensoring with $1_{A''}$. For a
matrix $M$ over $M_B(\Q[z,z^{-1}])$
write $\widehat M$ for the matrix obtained
by this entrywise embedding and $z\mapsto u$,
and put
\[
                             R_q(M)=R(\widehat M).
\]
The dependence of $R_q$ on the other
choices is suppressed. The positive ring
of \S\ref{sec:vol64} maps to $\mathcal P$
and the right order for $\mathcal T^{(m)}$
maps to $\mathcal O_q$. The latter holds
by the first group of letters in each factor. Thus the multiplication inequalities,
additivity, triangular bound and
$R_q(z^a M)=\beta^a R_q(M)$ hold, also on
matrices that are not full.

The exchange $g_0$ just exchanges the
two copies of $B$, repeated over the
external $A''$ and acting trivially on
the internal $A''$. Consequently, for
the block swap $\tau$ of $B$,
\[
             \gamma_{g_0}(j)
                    =R_q([1,z^j\tau])/d^m-1 .
\]
Indeed the extra external coordinates
multiply the numerator and denominator
of the normalized value by $|A''|$ by
block additivity. With $h=2N+2$ the right
side is zero for $j\ge mh$, since the
matrix units on $B$ are realized with
degree at most $mh$. The formula
\eqref{eq:len76} and Lemma~\ref{lem:half77}
now give
\begin{equation}\label{eq:half77}
 \frac{1}{d^m}\sum_{j=0}^{mh-1}
       \frac{R_q([1,z^j\tau])-d^m}{\delta}
        \ \ge\ \frac{L_0^2}4
        \ \ge\ \frac{c^3 mN}{64}
                \qquad(c^{3/2}\sqrt N\ge256).
\end{equation}
The first inequality follows by counting
the nonnegative term at $j=0$ with the
full weight instead of half weight.
No factor depending on $q$ or on the
number of blocks in each factor occurs in
the lower bound.

\subsection{A limit on full matrices and the uniform volume bound}
\label{sec:zoom78}

\sectionopening{In this subsection, we prove that
Hypothesis~\ref{hyp:cost75} implies Hypothesis~\ref{hyp:powers74}
(Theorem~\ref{thm:zoom78}). The function $v$ of
Subsection~\ref{sec:vol64} is obtained in \eqref{eq:zoom78} as a limit
of the functions $R_q$ of Subsection~\ref{sec:half77} as $q\to0$. The
point requiring care is a shift of just some rows, while homogeneity of
the additive function refers to a simultaneous shift of the entire
matrix; Lemma~\ref{lem:loss78} handles it.
Corollary~\ref{cor:cost78} combines Theorem~\ref{thm:zoom78} with
Corollary~\ref{cor:join74}.}

\begin{lemma}\label{lem:loss78}
For the function $R_q$ of \S\ref{sec:half77}
and any compatible matrices $F,M,G$
with $F$ over the positive ring and $G$
over the right order,
\[
          R_q(MG)-R_q(FMG)\le R_q(M)-R_q(FM).
\]
\end{lemma}

\begin{proof}
The block product
\[
 \begin{pmatrix}1&0\\F&-1\end{pmatrix}
 \begin{pmatrix}M&0\\0&FMG\end{pmatrix}
 \begin{pmatrix}G&1\\1&0\end{pmatrix}
      =\begin{pmatrix}MG&M\\0&FM\end{pmatrix}
\]
has value at most $R_q(M)+R_q(FMG)$ by
the multiplication inequalities and
additivity. The triangular lower bound
gives at least $R_q(MG)+R_q(FM)$.
\end{proof}

\begin{theorem}\label{thm:zoom78}
Hypothesis~\ref{hyp:cost75} implies
Hypothesis~\ref{hyp:powers74} with
$\kappa=c^3/64$. In fact \eqref{eq:powers74}
then holds for every $J$ with
$c^{3/2}\sqrt{2^J}\ge256$ and every
positive integer $m$.
\end{theorem}

\begin{proof}
\proofstep{The sequence}
Fix the tests, $J$ and $m$ as stated.
Apply Hypothesis~\ref{hyp:cost75} with
$Z=4^m$ along a sequence $n\to\infty$
with $n\ge mN$. For each index take
$R_q$ as in \S\ref{sec:half77}.
The constraint $cq^2n\le1$ gives
$q\to0$ and hence $\beta\to1$,
$\delta=1-\beta\to0$ through positive
values. The ring of the matrices being
evaluated by $R_q$ is fixed, despite the
changes of index set used to define $R_q$.

\proofstep{The limit $v$}
For a full matrix $M$ with $l$ rows and
right inverse $H$, choose an integer
$b\ge0$ such that both $z^bM$ and
$z^bH$ have entries in the right order.
This is possible by \eqref{eq:order64}
with the degree bound $mh$. The factorizations
\[
             z^b1_l=M(z^bH),\qquad
             M=(z^{-b}1_l)(z^b M)
\]
give
\[
             l\beta^b\le R_q(M)\le l\beta^{-b}.
\]
Thus $(R_q(M)-l)/\delta$ is bounded
along the sequence, since
$(\beta^a-1)/(1-\beta)\to-a$ for any
integer $a$. There are only countably
many such matrices over the Laurent
polynomial ring with rational coefficients
on fixed finite indices, up to reindexing.

Take a common subsequence on which the
limits defining $v$ exist, and set
\begin{equation}\label{eq:zoom78}
                     v(M)=\lim\frac{R_q(M)-l}{\delta}.
\end{equation}
Reindexing does not affect any values.
The identity, block sum and triangular
conditions of \S\ref{sec:vol64} follow
directly. The multiplication inequalities
there hold because the number of rows is
unchanged in each allowed comparison.

\proofstep{Shifts of rows}
Let $F$ be diagonal with entries $z^{a_i}$
for nonnegative integers $a_i$. Apply
Lemma~\ref{lem:loss78} to the two displayed
factorizations. For $z^{\pm b}1_l$ the
difference on multiplication by $F$ is
$\beta^{\pm b}\sum_i(1-\beta^{a_i})$
by additivity. Therefore
\[
  \beta^b\sum_i(1-\beta^{a_i})\le
             R_q(M)-R_q(FM)
            \le\beta^{-b}\sum_i(1-\beta^{a_i}).
\]
Divide by $\delta$ and take limits to get
$v(FM)=v(M)-\sum_i a_i$. For arbitrary integer shifts choose $b'\ge0$ integral
with $a_i+b'\ge0$ for all $i$. Then
\[
 v(FM)-lb'=v(z^{b'}FM)=v(M)-\sum_i(a_i+b').
\]
All shifted matrices
remain full because every power of $z$
is invertible.

\proofstep{Conclusion}
Finally \eqref{eq:half77} passes to the
limit by \eqref{eq:zoom78}. Each block
row in it is full and the number $mh$
of terms is fixed before taking the
limit. This gives \eqref{eq:powers74}
with the claimed $\kappa$.
\end{proof}

\begin{corollary}\label{cor:cost78}
Hypothesis~\ref{hyp:cost75} implies the
conclusion of Corollary~\ref{cor:join74}.
For the prescribed lists with $J$ as in
Theorem~\ref{thm:zoom78}, the lower bound
in \eqref{eq:mass61} can be taken with
$\lambda=c^3/2048$.
\end{corollary}

\begin{proof}
Use Theorem~\ref{thm:join74} with
$D_*=c^3 N/64$ and apply the proof of
Corollary~\ref{cor:join74}.
\end{proof}

\section{Rational decompositions, permutations and symmetric weights}\label{sec:grp25}

\sectionopening{In this section, we reduce Hypothesis~\ref{hyp:cost75}
to a lower bound for exact rational decompositions, and set up a
symmetric form of that problem. Subsection~\ref{sec:gauge79}
constructs, from decompositions of tensor powers, functions satisfying
the matrix inequalities of Subsection~\ref{sec:cost75}
(Proposition~\ref{prop:raw79}, Lemma~\ref{lem:normalize79}).
Subsection~\ref{sec:array80} applies them to the matrix $Y$ formed by
the permutations of $2h$ tensor factors, and shows that
Hypothesis~\ref{hyp:cost75} follows from the failure of the
decompositions \eqref{eq:one80}--\eqref{eq:budget80}
(Proposition~\ref{prop:cost80}). Subsection~\ref{sec:form81}
introduces the logarithmic weights $L_{\tau,\rho}$, which treat both
ends of a factorization equally, with their rules for tensor products,
sums and composition (Lemmas~\ref{lem:basic81}, \ref{lem:sum81},
\ref{lem:type81} and Proposition~\ref{prop:comp81}).
Subsection~\ref{sec:price82} replaces $L_{1,\rho}$ by additive prices on
tensors (Lemma~\ref{lem:price82}), which give a pseudometric on the
vertices. These tools are used in Section~\ref{sec:grp26}.}

\subsection{A weight defined by exact rational decompositions}
\label{sec:gauge79}

\sectionopening{In this subsection, we begin the proof of the excess
\eqref{eq:exp75}. We construct functions which obey the matrix
inequalities of Subsection~\ref{sec:cost75}, using the rational
coefficients there but permitting all real exponents: $w_k$ in
\eqref{eq:gauge79}, its normalized limit $C_0$
(Proposition~\ref{prop:raw79}), and the function $H$, which satisfies
the copies rule with equality. Lemma~\ref{lem:normalize79} turns $H$
into an additive weight. In particular it will suffice, in
Subsection~\ref{sec:array80}, to give a lower bound on exact rational
decompositions of an auxiliary matrix.}

\subsubsection{Tensor products of words}

Fix the list $\mathcal S$ on $A$ and
$q>0$. For $k\ge1$ and $l\ge0$ integral,
let $P_k(l)$ be the rational span of
\[
       g_1\otimes\cdots\otimes g_k,\qquad
       (g_j,p_j)\ \text{given by words of }\mathcal S,
              \qquad\sum_j p_j\le l .
\]
These are subspaces of $M_{A^k}(\Q)$.
The empty word gives $1\in P_k(0)$.
Concatenating words in each factor, and
forming tensor products, give
\[
 P_k(l)P_k(l')\subseteq P_k(l+l'),\qquad
 P_i(l)\otimes P_j(l')\subseteq P_{i+j}(l+l'),
\]
the latter in any ordering of the tensor positions. If
$\mathfrak m(\mathcal S)\le Z$, then
\begin{equation}\label{eq:words79}
                          \dim P_k(l)\le 2^l Z^k .
\end{equation}
Indeed the tuples of word pairs displayed
above have weights at least $2^{-l}$ and
the sum of weights of all tuples is at
most $Z^k$.

For a rectangular block matrix $F$ with
entries in $M_{A^k}(\Q)$ put
\begin{equation}\label{eq:gauge79}
 w_k(F)=\inf\left\{\sum_i p_i e^{q l_i}:
             F=\sum_i O_i U_i,\quad
             (U_i)_{ab}\in P_k(l_i)\right\}.
\end{equation}
Here $p_i\ge1$ is the number of block
rows of $U_i$, all $l_i$ are nonnegative
integers and each $O_i$ is an arbitrary
rational block matrix with $p_i$ block
columns. The sums are finite and may be
empty for the zero matrix. The value
is finite since we can take $U_1$ to be
the identity.

Concatenation of decompositions, and
multiplication of each $O_i$ on the left,
or of each $U_i$ on the right, give
\[
 w_k(F+F')\le w_k(F)+w_k(F'),\qquad
 w_k(OF)\le w_k(F),\qquad
 w_k(FV)\le e^{ql}w_k(F),
\]
for every rational block matrix $O$ and every
block matrix $V$ with entries in $P_k(l)$.
In particular projections onto and
inclusions of external coordinates are
allowed on either side without loss.
For tensor products the upper bound
is the product of the two values,
since the inner dimensions multiply
and the degrees add. This remains true
if the tensor positions are shuffled
simultaneously on source and target,
by the ordering property of $P_k(l)$.

\subsubsection{Taking powers}

For $M$ over $\mathcal L$ use tensor powers
over $\Q[\R]$, viewing the entries of $M$
as blocks on $A$. The external row and
column indices are collected separately
from $A^k$. Put
\[
 W_k(M)=\sum_{t\in\R} e^{-t}
                     w_k([T^t]M^{\otimes k}),\qquad
 C_0(M)=\lim_{k\to\infty} W_k(M)^{1/k}.
\]
Here $[T^t]$ takes the rational coefficient
of the specified basis element. The sum
is finite after omission of zeros, and
\[
 C_0(M)=\inf_{k\ge1}W_k(M)^{1/k}.
\]
Indeed coefficient convolution and the
tensor bound show
$W_{i+j}(M)\le W_i(M)W_j(M)$.
Take $W_0(M)=1$. For fixed $i\ge1$ and $k=ai+r$ with $0\le r<i$,
\[
 W_k(M)\le W_i(M)^a\max_{0\le j<i}W_j(M),\qquad
 \limsup_{k\to\infty}W_k(M)^{1/k}\le W_i(M)^{1/i}.
\]
Taking the infimum over $i$ proves the assertion.

\begin{proposition}\label{prop:raw79}
The nonnegative function $C_0$ satisfies
all the conditions on $C$ in
\S\ref{sec:cost75} except that we omit
the lower bound on the increment by $1$
and require only
\begin{equation}\label{eq:inflate79}
 C_0\left((T^{\log r}M)^{\oplus r}\oplus Z\right)
                           \le C_0(M\oplus Z)
\end{equation}
in the copies rule.
\end{proposition}

\begin{proof}
\proofstep{Identity and homogeneity}
The empty words give $C_0(1)\le1$. A shift of $M$ by $t$
shifts all exponents in the $k$th power
by $kt$, so $W_k(T^tM)=e^{-kt}W_k(M)$ and
$C_0(T^tM)=e^{-t}C_0(M)$.

\proofstep{Multiplication inequalities}
For any fixed matrix over $\mathcal L$
the number of possible exponents in its
$k$th tensor power is polynomially bounded
in $k$. Indeed each exponent is a sum
of $k$ terms from a fixed finite set, so
their multiplicities suffice. For a left
multiplier $F$ over $\mathcal P$ every
coefficient of $F^{\otimes k}$ can act
on the left without increasing $w_k$,
and its exponent is nonnegative.
Convolution therefore gives
$W_k(FM)\le P(k) W_k(M)$ with $P$ a
fixed polynomial.

For a right multiplier
$G$ over $\mathcal O_q$, its entries are
finite rational combinations of $T^a g$
where $g$ is a word matrix of degree $p$
with $a\ge qp$. Hence each block of
$[T^b]G^{\otimes k}$ lies in
$P_k(\lfloor b/q\rfloor)$ for $b\ge0$.
Its possible factor $e^{q\lfloor b/q\rfloor}$
is cancelled by the coefficient weight
$e^{-b}$. The same polynomial bound
follows for multiplication on the right.
Taking roots proves both inequalities.

\proofstep{Subadditivity}
For $M\oplus N$, expand the tensor power
on its direct summands, indexed by the
choices of summand in each position. On
each choice use the tensor bound in the
corresponding order and then sum the
values for the embedded blocks. This gives
\[
       W_k(M\oplus N)
          \le\sum_{i=0}^k\binom ki W_i(M)W_{k-i}(N).
\]
For each $\epsilon>0$ one has
$W_i(M)\le B(C_0(M)+\epsilon)^i$ with
a finite $B$ independent of $i$, and
the same holds for $N$ after increasing
$B$. The binomial theorem followed by
taking roots and letting $\epsilon$
decrease to zero proves subadditivity.

\proofstep{The triangular inequality}
Consider now
$H=\left(\begin{smallmatrix}M&X\\0&N\end{smallmatrix}\right)$.
Group the rows of $H^{\otimes k}$ by
the number of positions using the second
row block, and likewise for columns.
A nonzero entry requires the row subset
of second choices to be contained in the
column subset. With equal counts these
subsets must agree. Hence keeping the
$k+1$ matched counts, by projecting and
then summing, gives $(M\oplus N)^{\otimes k}$.
For every coefficient the value of $w_k$
on each projection is at most the original value. Thus
$W_k(M\oplus N)\le(k+1)W_k(H)$, proving
the triangular inequality after taking roots.

\proofstep{The copies inequality}
For \eqref{eq:inflate79} project
$(M\oplus Z)^{\otimes k}$ onto the
part with $i$ occurrences of $M$ in
both rows and columns. In the expanded
matrix on the left of \eqref{eq:inflate79}
this part occurs in $r^i$ copies shifted
by $i\log r$. Indeed the ordered choices
of copies must agree in rows and columns.
For any subset of $i$ positions, list
the copy indices in increasing position
order, then group by those lists using
only external reindexing. The bound for $w_k$
on the copies is $r^i$ times the original,
while the coefficient weights acquire a
factor $r^{-i}$. Summing over the $k+1$
counts increases the bound by at most
$k+1$, which disappears on taking roots.
\end{proof}

\subsubsection{Restoring both directions of the copies rule}

Put
\[
             H(M)=\lim_{r\to\infty}\frac{C_0(M^{\oplus r})}{r}
                   =\inf_{r\ge1}\frac{C_0(M^{\oplus r})}{r}.
\]
The equality follows by writing $r$ as a
multiple of a fixed positive integer plus
a remainder and using subadditivity on
direct sums. In particular $H(M^{\oplus r})
=r H(M)$. Every property in
Proposition~\ref{prop:raw79} holds for
$H$ by taking copies and reindexing,
using repeated multipliers in the two
multiplication bounds. For the triangular
bound first collect all copies of the
first diagonal block together, and all
of the second together.

Write $M'=(T^{\log r}M)^{\oplus r}$ and
likewise for $Z'$. Homogeneity and the
copy identity just obtained show
\[
          H(M\oplus Z)=H(M'\oplus Z')
                 \le H(M'\oplus Z)\le H(M\oplus Z)
\]
by applying \eqref{eq:inflate79} for
$H$ to the two summands in turn. Thus
the copies rule holds with equality.

\Needspace{8\baselineskip}
\begin{lemma}\label{lem:normalize79}
If $D$ is over $\mathcal P$ with $l$ block columns and $H(D)>0$,
there exists an additive weight $C$ on all matrices over
$\mathcal L$ satisfying $C(D)\ge H(D)$. One can arrange that
for some $H(D)/l\le\beta\le1$,
\[
 \beta C(D)=H(D),\qquad
 \beta(C(X)-C(Y))\le
        \sup_Z\{H(X\oplus Z)-H(Y\oplus Z)\}
\]
for every pair of matrices $X,Y$.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:context61} to $H$ at $D$.
Indeed deletion of a summand uses allowed projections and
inclusions, and integer homogeneity and subadditivity were
verified above. The resulting additive $R$ satisfies the
comparison in the statement with $R$ in place of $\beta C$.
The proof of Proposition~\ref{prop:costrank61} for the two
multiplication inequalities, the triangular inequality, copies
and real shifts uses only the comparisons with common extra
blocks and does not use the unit increment. It therefore gives
all these properties for $R$.

Since $D=D1_l$ is an allowed left multiplication,
\[
             0<H(D)=R(D)\le lR(1),\qquad R(1)\le H(1)\le1 .
\]
In particular $l>0$. Set $\beta=R(1)$ and $C=R/\beta$.
Additivity gives the unit increment with equality, and division
by $\beta$ preserves the other weight laws.
\end{proof}

\subsection{A matrix of permutations of tensor factors}
\label{sec:array80}

\sectionopening{In this subsection, we pass to rational matrices on
pairs of index sets, which separates the lower bound problem from the
list of integer matrices. For the matrix $Y=Y_{h,X}$ defined below,
Lemma~\ref{lem:word80} shows that a small value of the function $H$ of
Subsection~\ref{sec:gauge79} gives decompositions
\eqref{eq:one80}--\eqref{eq:budget80}, and Lemma~\ref{lem:excess80}
compares excesses. Proposition~\ref{prop:cost80} concludes that the
failure of these decompositions implies Hypothesis~\ref{hyp:cost75}.
Section~\ref{sec:grp26} derives this failure from the quadratic lower
bound \eqref{eq:seed84}.}

Fix the following conventions.
A bipartite matrix represents a map
$V_1\otimes V_2\to W_1\otimes W_2$ in product bases. Its tensor rank in
this section, denoted $\operatorname{trank}$,
is the least number of summands $F\otimes G$
needed to represent it, with $F:V_1\to W_1$ and $G:V_2\to W_2$.
It is the ordinary matrix rank after
collecting the row and column indices for the first factor
as one index and those for the second as the other, by rank
factorization over $\Q$.

In a tensor product we group the factors
in each of the two positions together. Write $I_a,I_c$
for identity matrices of sizes $a,c$,
and use
\[
                       Y[a,c]=Y\otimes(I_a\otimes I_c)
\]
for extending $Y$ by two identity maps,
one for each factor.

Take $b,h\ge1$, $X=\{0,1\}^b$,
$K=X^h$, $d=|K|$ and
$G=\mathfrak S_{2h}$. The map
\[
        Y=Y_{h,X}:\Q^{G\times K}\otimes\Q^K
                               \longrightarrow \Q^K\otimes\Q^K
\]
takes the basis vector with indices
$(g,x),y$ to the basis vector indexed by
$g(x,y)$, using the permutation of the
$2h$ positions in the two words. Thus $Y$ is a horizontal
juxtaposition of permutation matrices indexed by $g$ in the first source factor.

\subsubsection{An exact decomposition with a bound on the first map}

For $\lambda>0$ and $\epsilon>0$ consider
the following condition. For a sequence
of integers $k\to\infty$ there are positive
integers $a,c$ and decompositions
\begin{equation}\label{eq:one80}
          (Y^{\otimes k})[a,c]=\sum_{i=1}^{M} O_i U_i
\end{equation}
over $\Q$ with $\log M=o(k)$, using
intermediate dimensions $p_i,d^kc$ at
the two tensor factors. Each summand is nonzero,
$O_i$ is unrestricted, and
\begin{equation}\label{eq:budget80}
       \log\frac{p_i}{d^ka}+\lambda\log s_i\le\epsilon k,
                \qquad s_i=\operatorname{trank} U_i .
\end{equation}
All dimensions and summands may depend
on $k$. We will derive Hypothesis~\ref{hyp:cost75}
from failure of this condition.

\begin{lemma}\label{lem:word80}
Let $A=K\times A'$ with $A'$ nonempty
and finite. Let $\mathcal S$ be a spanning
list on $A$ of word mass at most $Z$,
$Z\ge1$, and take $q=\lambda\log 2$.
Use $H$ of \S\ref{sec:gauge79} for this
list. As a matrix over $M_A(\Q)$ let
$\widetilde Y$ have the external indices
of the first factor and the blocks of $Y$
extended by the identity on $A'$.
If
\begin{equation}\label{eq:low80}
                 H(\widetilde Y)<d\exp(\epsilon-\lambda\log Z),
\end{equation}
then \eqref{eq:one80}--\eqref{eq:budget80}
hold.
\end{lemma}

\begin{proof}
Choose $r\ge1$ with
$C_0(\widetilde Y^{\oplus r})<rd\exp(\epsilon-\lambda\log Z)$.
Since all entries have exponent zero,
the definition of $C_0$ gives a fixed
integer $k_0\ge1$ and a decomposition
as in \eqref{eq:gauge79} of
$(\widetilde Y^{\oplus r})^{\otimes k_0}$
with total weight
\[
                W<\left(rd\exp(\epsilon-\lambda\log Z)\right)^{k_0}.
\]
Fix one such finite decomposition and take
its $l$th tensor power, with $k=lk_0$.
Group summands by the sum $v$ of their
integer degrees $l_i$. There are at most
$1+l\max_i l_i$ groups. Within each group
stack the matrices of the first maps vertically and
juxtapose the matrices of the second maps. This
represents the sum in the group as
$O_v U_v$ with $p_v$ intermediate block
rows, where
\[
                         p_v e^{qv}\le W^l .
\]
This follows by expanding the $l$th power
of the original sum of weights.

Here the second factor's intermediate
dimension is $|A|^k=d^k|A'|^k$, and the
blocks of $U_v$ are in $P_k(v)$. Expanding
each block in a common basis of $P_k(v)$
expresses the full matrix as a sum of
coefficient matrices on the first factor tensored
with these basis elements. Thus by
\eqref{eq:words79},
\[
                   \operatorname{trank}U_v\le 2^v Z^k .
\]
The target after local reorderings is
$(Y^{\otimes k})[r^k,|A'|^k]$. Omit
vanishing summands. Since $q=\lambda\log 2$,
\[
          \log\frac{p_v}{d^kr^k}
                     +\lambda\log\operatorname{trank}U_v
             \le l\log W-k\log(dr)+k\lambda\log Z<\epsilon k.
\]
The number of groups is at most $1+l\max_i l_i=O(k)$,
so its logarithm is $o(k)$, as required.
\end{proof}

\subsubsection{Comparing excesses}

\begin{lemma}\label{lem:excess80}
Let $C$ be an additive weight with $C(1)=1$
and let $Z$
be any rational bipartite matrix whose
first source and target factors have dimensions
$a,l$ and whose second factors are both indexed by $K$.
Extend the second factor by $A'$ as above, giving
$\widetilde Z$. Denote by $\tau$ the swap
of an external $K$ with the internal $K$,
leaving $A'$ unchanged. Then
\begin{equation}\label{eq:excess80}
     d\big(C(\widetilde Z)-l\big)
                   \le a\big(C([1,\tau])-d\big).
\end{equation}
\end{lemma}

\begin{proof}
First let $S$ be any $j$ by $i$ matrix
with entries in both orders and let $P$
be any matrix with $i$ rows. We have
\[
                        i+C(SP)\le j+C([1_i,P]).
\]
Indeed, from the block sum of $1_j$
and $[1_i,P]$ one obtains
$\left(\begin{smallmatrix}1_i&P\\0&SP\end{smallmatrix}\right)$
by precomposition and postcomposition with the allowed maps
\[
 (v,w)\mapsto(-Sv,v,w),\qquad (y,z)\mapsto(z,y+Sz),
\]
respectively. The desired inequality follows by
the triangular bound and additivity.

Now take $i=da$, $j=dl$ and introduce an
external $K$ alongside the first source factor.
Let $P$ exchange this $K$ with the internal
one, repeating $\tau$ over the $a$
indices of the first factor. Then $[1_i,P]$
has value $aC([1,\tau])$ by reindexing.
Let $S$ act by the original matrix $Z$
on the indices of the first factor and of the external $K$,
leaving the internal coordinates
alone. Its entries are rational multiples
of the identity, hence in both orders.
After $SP$ interchange the external and
internal copies of $K$ again. This gives
$d$ copies of $\widetilde Z$ up to external
reindexing. The last interchange and its
inverse are allowed left multipliers,
since they are constant matrices. Thus
$C(SP)=d C(\widetilde Z)$. Substitution
proves \eqref{eq:excess80}.
\end{proof}

\begin{proposition}\label{prop:cost80}
Suppose there are a fixed $h\ge1$,
$\epsilon>0$ and $C_* >0$, and a sequence
of $b\to\infty$, $\lambda\to0$ with
$0<\lambda$, $\lambda^2 b\le C_*$
such that for every pair in the sequence
\eqref{eq:one80}--\eqref{eq:budget80}
fail for $Y_{h,X}$ with $X=\{0,1\}^b$.
Then Hypothesis~\ref{hyp:cost75} holds.
\end{proposition}

\begin{proof}
Choose
\[
      c=\min\left(1,\ \frac{1}{hC_*(\log2)^2},\
                       \frac{e^{\epsilon/2}-1}{(2h)!}\right).
\]
Given a positive integer mass bound $Z$,
take pairs sufficiently late that
$\lambda\log Z\le\epsilon/2$. Put $n=bh$
and $q=\lambda\log 2$, so $cq^2 n\le1$.
Identify $K$ with $\mathcal B_n$ by
concatenation. For any permitted index set
and list, Lemma~\ref{lem:word80} gives
$H(\widetilde Y)\ge de^{\epsilon/2}$.
Apply Lemma~\ref{lem:normalize79} to
$\widetilde Y$ and use the resulting
additive weight in Lemma~\ref{lem:excess80}.
With $a=(2h)!d$ and $l=d$ this gives
\[
               C([1,\tau_n])\ge
                       d\left(1+\frac{e^{\epsilon/2}-1}{(2h)!}\right).
\]
This is \eqref{eq:exp75}, and $n$ is
arbitrarily large. The loss by $(2h)!$
is harmless precisely because $h$ is
fixed before taking the sequence.
\end{proof}

\subsubsection{A necessary comparison of finite rational decompositions}

\begin{proposition}\label{prop:finitegap80}
Assume the hypotheses of Proposition~\ref{prop:cost80}.
Use the selector lists, the enlargements of
Corollary~\ref{cor:scalarcost61}, and a fixed sufficiently
large $J$. Write $h_0$ for the fixed $h$ in
Proposition~\ref{prop:cost80}, and $\theta=\lambda\log 2$
for its scale. Put $\lambda_0=c^3/128$ with $c$ as in its proof.
Use $p,w,d,N,h$ from Theorem~\ref{thm:costgap61} and put
\[
              G_\theta=\frac{e^{\epsilon/2}}{(2h_0)!}
                        \frac{p\theta wd\,\lambda_0 N}{400h^2}.
\]
There is one fixed pair $A_+,A_-$ of that theorem such that at
arbitrarily small scales, with $X_\pm=(A_\pm)_\theta$, some
finite block $Z$ satisfies for all sufficiently large $k$
\[
         W_k(X_+\oplus Z)^{1/k}
          -W_k(X_-\oplus Z)^{1/k}>G_\theta.
\]
Moreover at each such scale there is an $\eta>0$ such that for
every sufficiently large $k$ one can find an array $V$ over the
other $k-1$ tensor positions and an exponent $u$ with
\[
 w_k\big([T^u]((X_+\oplus Z)\otimes V)\big)>
 (1+\eta)\,w_k\big([T^u]((X_-\oplus Z)\otimes V)\big).
\]
The coefficient matrices here are rational. The block $Z$ and
$\eta$ may depend on the scale, and $V,u$ may also depend on $k$.
\end{proposition}

\begin{proof}
At each enlargement use Lemma~\ref{lem:normalize79} at
$D=\widetilde Y$ as in Proposition~\ref{prop:cost80}.
Its column count is $(2h_0)!\,2^{bh_0}$ and
$H(D)\ge2^{bh_0}e^{\epsilon/2}$. Thus
$\beta\ge e^{\epsilon/2}/(2h_0)!$ independently of $b$.
The additive weight conclusion following
Corollary~\ref{cor:scalarcost61} and the strengthened comparison
give a block $Z_0$ with
\[
         H(X_+\oplus Z_0)-H(X_-\oplus Z_0)>G_\theta .
\]
All gauges in what follows use this one enlarged list and scale.

By the definition of $H$, for some common positive integer $r$
the difference of $C_0$ on the two $r$-fold sums exceeds
$rG_\theta$. Replace the $r$ copies of $X_-$ by $X_+$ one at
a time, leaving the $r$ copies of $Z_0$ unchanged. One increment
exceeds $G_\theta$. Collecting the unchanged summands into $Z$
gives $C_0(X_+\oplus Z)-C_0(X_-\oplus Z)>G_\theta$.
Convergence of both roots proves the first assertion.

Put $B_\pm=X_\pm\oplus Z$. Choose $\eta>0$ with
$C_0(B_+)>(1+\eta)C_0(B_-)$. This is possible also when
$C_0(B_-)=0$. For all large $k$ we have
$W_k(B_+)>(1+\eta)^kW_k(B_-)$.
For a $k$-position array $F$ abbreviate
$\sum_u e^{-u}w_k([T^u]F)$ by $D_k(F)$.
Apply this function to the $k+1$ arrays
\[
             B_+^{\otimes i}\otimes B_-^{\otimes(k-i)}
                         \qquad(0\le i\le k).
\]
For some $1\le i\le k$,
\[
 D_k\big(B_+^{\otimes i}\otimes B_-^{\otimes(k-i)}\big)
   >(1+\eta)\,D_k\big(B_+^{\otimes(i-1)}\otimes B_-^{\otimes(k-i+1)}\big),
\]
since otherwise the endpoint inequality would fail.
A single simultaneous permutation of the tensor positions
brings the changed factor first in both arrays. This preserves
$w_k$ by permuting the positions in every matrix of a
decomposition and then applying the inverse permutation.
The remaining factors give the common $V$.
Since $D_k$ uses the same positive weights in both sums,
the strict comparison holds for at least one coefficient.
This reasoning retains the common summand $Z$ in the changed
factor. Subadditivity alone would not justify cancelling it.
\end{proof}

\paragraph{The row spaces in the finite comparison.}
Write $a=|A|^k$ for the internal size and regard a block row
$U$ of external width $b$ as an ordinary $a$ by $ab$ matrix.
Assign it degree $l$ if its blocks are required to lie in
$P_k(l)$, allowing a larger degree than necessary.
Then
\begin{equation}\label{eq:rowcover80}
 w_k(F)=\min\left\{\sum_i e^{q l_i}:
   \operatorname{row}(F)\subseteq\sum_i\operatorname{row}(U_i),
       \quad U_i\text{ of degree }l_i\right\}.
\end{equation}
Indeed, split every $U_i$ in \eqref{eq:gauge79} into individual
block rows. Conversely ordinary rational row combinations give
the unrestricted left multipliers by grouping the coefficients
in blocks of size $a$. The identity cover contributes $b$, so for a
nonzero matrix only lists of at most $b$ rows with
$l_i\le(\log b)/q$ need be considered. There are finitely many
possible weights even though the coefficients range over $\Q$.
The zero matrix uses the empty list.

\begin{corollary}\label{cor:rowcover80}
Under the hypotheses of Proposition~\ref{prop:finitegap80},
at each of its indicated scales and all sufficiently large $k$
there are rational block matrices $F_+,F_-$ such that
\[
   w_k(F_+)>(1+\eta)w_k(F_-),\qquad
   \rank\Phi[F_+]\le\rank\Phi[F_-]
\]
for every rational linear map $\Phi$ from $M_a(\Q)$ to
rectangular matrices of any fixed positive dimensions, applied
to each block. The same pair works for all these maps.
\end{corollary}
\begin{proof}
Write $A_\pm=\sum_{j\in E}z^j A_{\pm,j}$ with one fixed
finite set $E\subset\mathbb Z$, allowing zero coefficients. Denote the
action on the distinguished word in the enlarged coefficient
set by a hat. For $V,u,Z$ of Proposition~\ref{prop:finitegap80}
the coefficient arrays there are, up to external reindexing,
\[
 F_\pm=
 \left(\sum_{j\in E}\widehat A_{\pm,j}\otimes V_j\right)
             \oplus F_0,\qquad
 V_j=[T^{u-j\theta}]V,\qquad F_0=[T^u](Z\otimes V).
\]
The direct summand is identical on both sides. Each entry of
the three matrices $M_s,M_0,M_Q$ used to build $A_\pm$ is a
rational linear combination of entries of the same two arrays
$P,S$. Thus the operation on each Laurent entry
$\sum_j z^j B_j$ given by
\[
       \sum_j z^j B_j\longmapsto
                  \Phi\left(\sum_j\widehat B_j\otimes V_j\right)
\]
is a common block substitution in those arrays. One can enlarge
$E$ to contain their supports. Even for rectangular blocks the
projection argument of Theorem~\ref{thm:threevol61} applies:
it uses the common target size and allows an arbitrary common
source size. The direct sums in Theorem~\ref{thm:costgap61}
multiply the resulting linear rank inequality by $p$.
Adding the rank of $\Phi[F_0]$ proves the assertion.
\end{proof}

In particular the reversal disappears at both extremes of
the row restrictions. With only degree zero allowed, the
minimum number of block rows equals the rank after replacing
each block by the column of its $a^2$ entries in a fixed order.
Indeed the ordinary rows of this substituted matrix are the
external coefficient vectors that must be spanned, since a
degree-zero row consists of scalar multiples of $I_a$.
With arbitrary blocks allowed at a common unit weight the answer
is $\lceil\rank F/a\rceil$, by grouping a row basis into
sets of at most $a$ vectors and completing with zero vectors.
Both quantities are ordered by the corollary.

\paragraph{A strict reversal at one tensor degree.}
The linear rank comparisons alone cannot imply the same ordering
in \eqref{eq:rowcover80}. Take $k=1$, internal size two, and
\[
 P=E_{11},\qquad Q=E_{12}+E_{21},\qquad R=E_{21}.
\]
Use $P,Q$ at degree four and all four matrix units at degree
eight. This spans and the letter weights sum to
$2/16+4/256<1/2$. Put
\[
       F_+=\begin{pmatrix}P&0\\0&R\end{pmatrix},
       \qquad F_-=\begin{pmatrix}P&Q\\0&R\end{pmatrix}.
\]
For every linear substitution as above the triangular matrix
has rank at least that of the block sum, by projection onto
the lower target block. Yet for $0<q<(\log 2)/4$ one has
\[
        w_1(F_-)=e^{4q},\qquad
        w_1(F_+)=\min(2,e^{8q})>e^{4q}.
\]
Indeed $[P,Q]$ covers $F_-$ since its bottom row supplies
the only nonzero row of $[0,R]$. A single degree-zero row
cannot cover either matrix: both row spaces have dimension
two and contain $(0,e_1)$, where $e_1$ denotes the first standard
row vector. A scalar block row containing this vector must
vanish on the first block. Two rows require at least two.

For $F_+$ a single covering row must have row space exactly
$\langle(e_1,0),(0,e_1)\rangle$. Below degree eight its
blocks are in the span of $I_2,P,Q$, consisting of matrices
\[
              \begin{pmatrix}x+y&z\\z&x\end{pmatrix}.
\]
Both blocks must have second column zero. This forces
$x=z=0$ in each, so both bottom rows vanish, contradicting
rank two. At degree eight $[P,R]$ works, and the two rows
of the block identity always work at degree zero.
This example concerns a single finite comparison. In fact
Proposition~\ref{prop:raw79} gives $C_0(F_+)\le C_0(F_-)$
for this triangular pair. It does not exhibit the persistent
inequality of Proposition~\ref{prop:finitegap80}.

\paragraph{A test using polynomial changes of external coordinates.}
For matrices $U,V$ over $\mathcal L$ consider the condition
\begin{equation}\label{eq:degenerate80}
       L(x)U R(x)=x^a V+\sum_{j=a+1}^{a+b}x^j V_j ,
\end{equation}
where $x$ is an independent indeterminate, $a,b\ge0$ are integers
and the rectangular matrices $L,R$ have entries in $\Q[x]$
acting only on the external coordinates. Thus the same changes
act on all internal entries and all exponents of $T$. Laurent
polynomials in $x$ can also be used by clearing powers of $x$.

\begin{lemma}\label{lem:degenerate80}
Condition \eqref{eq:degenerate80} implies, for every common
extra block $Z$ and every $k\ge1$,
\[
 W_k(V\oplus Z)\le (kb+1) W_k(U\oplus Z).
\]
If the condition holds from $U^{[r]}\oplus E$ to
$V^{[r]}\oplus E$ for some $r\ge1$ and common matrix $E$,
then $H(V\oplus Z)\le H(U\oplus Z)$ for every $Z$.
\end{lemma}
\begin{proof}
Extend the left multiplier by $x^a I$ and the right by $I$
on $Z$. After division by $x^a$ the resulting polynomial
has constant term $V\oplus Z$ and degree at most $b$.
Its $k$th tensor power has degree at most $kb$.
Evaluate at $kb+1$ distinct nonzero rationals. Each evaluation
has $W_k$ at most $W_k(U\oplus Z)$, since the left multiplier
is unrestricted for $w_k$ and the right one uses only degree-zero
blocks. The scalar division can be included on the left.
For each $T$-coefficient, the constant term in $x$ is a rational
linear combination of the evaluations by polynomial interpolation.
Subadditivity of $w_k$ and invariance under nonzero rational
scalars prove the bound after summing with weights $e^{-t}$.
Taking roots and limits gives the comparison for $C_0$.
For the second assertion, start with $mr$ copies of $U$,
$mr$ copies of $Z$ and just one copy of $E$. Change $r$
copies of $U$ to $V$ at each step, using the same $E$ and
leaving every other block as a common summand. The $C_0$
comparison applies at each of the $m$ steps. Deleting $E$
at the end and using subadditivity at the start gives
\[
 C_0((V\oplus Z)^{[mr]})
        \le C_0((U\oplus Z)^{[mr]})+C_0(E).
\]
Divide by $mr$ and let $m$ tend to infinity.
\end{proof}

For the triangular example take $L=\operatorname{diag}(x,1)$
and $R=\operatorname{diag}(1,x)$ on the external coordinates.
The product is $xF_+$ plus the upper off-diagonal block at
degree two. Hence $W_k(F_+\oplus Z)\le(k+1)W_k(F_-\oplus Z)$.
For the fixed Laurent pair in Proposition~\ref{prop:finitegap80}
the opposite conclusion holds under its hypotheses. No positive
number of copies of $A_-$ can satisfy \eqref{eq:degenerate80}
with target the same number of copies of $A_+$, even after
adjoining a fixed common summand to the two sides.
Indeed the substitution at any indicated scale commutes with
the external changes. The lemma would then contradict the
strict $H$ inequality with the block $Z_0$ in that proof.

\begin{proposition}\label{prop:exactpair80}
There is also an unconditional obstruction for exact changes.
Use $d>\max(4,2q)$ and the matrices $A_\pm$ of
Theorem~\ref{thm:costgap61} with $Q$ the block sum of $q$
tests. There exists a full presentation for which
$L A_-^{[r]}R=A_+^{[r]}$ is impossible for rational external
matrices $L,R$ and any $r\ge1$.
\end{proposition}
\begin{proof}
Take no equations $S$ and put
\[
       P=[\,v,\ z I_d\,],\qquad v_i=E_{i1}\in M_d(\Q)
                       \quad(1\le i\le d).
\]
The second block gives a Laurent right inverse. Take the
constant coefficient in $z$ and apply the same rational linear
functional on the internal matrices to each entry, sending
$E_{i1}$ to $y_i$. The resulting $y\in\Q^d$ is arbitrary.
Discarding zero source columns, each source block now has the
form $[y,F_j y]$ for one of the $q$ tests $F_j$, since the
auxiliary block matrix $Q$ is diagonal in its test index.
Each target block over $s$ has first columns
$w\mapsto w\otimes y$ and second columns $w\mapsto y\otimes w$
on the auxiliary vector space $\Q^d$. A target block over
$0$ has first column $y$.

As $y$ varies, the first columns span the entire target.
Hence $L$ must be onto and is square by the matched row counts.
Multiply by $L^{-1}$ and choose one target swap block.
For each source block the corresponding component of $L^{-1}$
on this target block is a map $B:\Q^d\otimes\Q^d\to\Q^d$.
The two sets of columns give linear forms $a,b,c,e$ with
\[
 B(w\otimes y)=a(w)y+b(w)F_j y,\qquad
 B(y\otimes w)=c(w)y+e(w)F_j y.
\]
These forms come from the fixed right multiplier and so
are independent of $y$. For fixed $y$ the second expression
has image in the span of $y,F_jy$ as $w$ varies. Interchanging
$y,w$ in the first expression therefore gives
$\rank(a(y)I+b(y)F_j)\le2$ for every $y$.

For each distinct test all matrices of rank at most two in
$\operatorname{span}(I,F_j)$ span at most a line. Otherwise
two of them would span the identity, of rank greater than four.
The intersection of their kernels thus has codimension at most
two per test, regardless of the repetitions. Choose a nonzero
$w$ common to these kernels for all $q$ tests. Then every
component $B(y\otimes w)$ vanishes for every $y$, contradicting
injectivity of $L^{-1}$.
\end{proof}

This last argument requires an actual inverse at the target.
It does not rule out a polynomial family with singular leading
multipliers. Nor is this particular presentation assumed to be
the one selected by the volume argument.

\begin{corollary}\label{cor:universalpair80}
Under the hypotheses of Proposition~\ref{prop:finitegap80},
one may specify a single full presentation obstructing
\eqref{eq:degenerate80} for all positive copy counts and all
common extra blocks. With the same $d$ and tests, use
\[
  \binom{P_*}{S_*}
    = [\,v_*,z I_{d+1}\,],\qquad
  v_*=(E_{11},E_{21},\ldots,E_{d1},E_{12})^{\mathsf T},
\]
where the last block row is the equation.
\end{corollary}
\begin{proof}
The last $d+1$ columns give a right inverse after scaling.
Suppose a polynomial comparison existed for this presentation.
Take the constant Laurent coefficient of the entire comparison,
including any common extra block. This commutes with the changes
since their coefficients are rational polynomials in $x$.
For the presentation chosen in Proposition~\ref{prop:finitegap80}
write $P_i$ for its $i$th block row and let $S$ have $s$ rows.
Put $b=\max(1,s)$. Apply entrywise a rational linear map on
$M_d(\Q)$ sending $E_{i1}$ to $P_i$ and $E_{12}$ to $S$,
completing each value by zero rows at the bottom to $b$ rows.
This is possible since the specified matrix units are distinct.
The values have width equal to the common column count of $P,S$. The
values are rectangular arrays over the original Laurent ring.
The change of rows now repeats on $b$ coordinates and the
change of columns on the common width, by linearity.

In each $M_g$ the first group of rows now contains $P$ and
$gP$ with the stipulated repetitions and added zero rows, since
$g$ acts by scalars. The lower groups contain the repeated
$S$ with added zero rows. The columns from $z I_{d+1}$ have
vanished. Thus up to permutations the resulting source and
target are precisely the desired copies for $P,S$ with zero
rows and columns, together with the same transformed extra
block. The added zero rows and columns of the source can be supplied by constant
inclusions and projections before the changes, and those of
the target can be removed afterwards. This would give the
excluded comparison for the selected presentation.
\end{proof}

\paragraph{Eliminating the extra equation.}
Without extra direct summands there is an exact description
of the possible singular limits. Reorder the coordinates of
the two sides for a fixed positive copy count $r$. Write
$W=\Q^d$ and $U=\Q^m$, where $m=rpD$ in the notation of
Theorem~\ref{thm:costgap61}. On $U\otimes W$ let $F$ be
block diagonal with the source tests $F_j$ repeated as in
$A_-^{[r]}$. Let $G$ be the corresponding block sum of swaps
and zero maps in $A_+^{[r]}$. For $y\in W$ put
\[
 J_y:U\longrightarrow U\otimes W,\quad u\longmapsto u\otimes y,
 \qquad B_F(y)=[\,J_y,FJ_y\,],
\]
and define $B_G$ similarly. Use $\operatorname{ord}$ for the
order at $x=0$ on $\Q(x)$, taking the minimum over entries
for matrices and assigning $+\infty$ to zero. Write $O(x^n)$
for a matrix of order at least $n$.

\begin{proposition}\label{prop:pencil80}
For this $r$ the following conditions are equivalent.
\begin{enumerate}
\item The polynomial comparison \eqref{eq:degenerate80} holds
from $A_-^{[r]}$ to $A_+^{[r]}$ for the presentation of
Proposition~\ref{prop:exactpair80}.
\item It holds for every full presentation $P,S$ of the same
target size $d$ for $P$, including that of
Corollary~\ref{cor:universalpair80}.
\item There are $m$ by $m$ matrices $A,B,C,D'$ over $\Q(x)$
such that, with $I=I_W$,
\[
      H=A\otimes I+F(B\otimes I),\qquad
      K=C\otimes I+F(D'\otimes I),
      \qquad H\text{ invertible},\qquad H^{-1}K=G+O(x).
\]
\end{enumerate}
\end{proposition}
\begin{proof}
Rational multipliers giving the target up to $O(x)$ suffice
for \eqref{eq:degenerate80}. Clear their scalar denominators,
factor out the order of the product of the denominators, and
divide by its leading coefficient. Conversely divide by $x^a$
in \eqref{eq:degenerate80}.

In the first condition take constant Laurent coefficients
and apply the functionals of Proposition~\ref{prop:exactpair80}.
Selecting the active source columns and omitting zero source
columns gives, simultaneously in $y$,
\[
       L B_F(y)R=B_G(y)+O(x),\qquad
       R=\begin{pmatrix}A&C\\ B&D'\end{pmatrix}.
\]
The coefficient of each $y_i$ satisfies the same error bound.
The left side is $[LHJ_y,LKJ_y]$. Concatenation over basis
vectors $y$ gives $LH=1+O(x)$ and $LK=G+O(x)$ up to the
same column ordering. This proves the third condition.

Conversely take $L=H^{-1}$ and the displayed $R$.
We may assume $R$ invertible over $\Q(x)$. Indeed add
$\xi x^b I_{2m}$ to it with $b+\operatorname{ord}L\ge1$.
Only finitely many rational $\xi$ annul the determinant,
and the resulting errors are still $O(x)$. Keep $L$ fixed.
For any $P,S$ the reordered matrix has two source groups
indexed together by $\Q^{2m}$ and the column index of $P$.
Its top part on the column with index $j$ is
$\sum_i B_F(e_i)P_{ij}$, with scalar entries of $B_F(e_i)$
multiplying the internal blocks. Its equation part is
$I_{2m}\otimes S$. Apply $R$ on the source groups, repeated
over the column index, and $L$ to the top target group. On the
equation part of the target apply $R^{-1}$ repeated over the rows of $S$.
The equation part is restored exactly, while the top part
has the required limit by linearity. The two target groups
are separate, so poles in $R^{-1}$ do not affect the top
error. This proves the second condition, which includes the
first. The one-equation presentation alone also implies the
first by taking constant coefficients and killing $E_{12}$
in the functional, then projecting away the zero equation
rows and source columns.
\end{proof}

\begin{corollary}\label{cor:singular80}
Suppose $d>\max(4,2q)$ and $H^{-1}K=G+O(x^n)$ with $n\ge1$.
Scale each block row of $H,K$ together by a power of $x$
so the minimum order of that block row of $H$ is zero.
With this normalization and $s_0=rp/d$ swap blocks,
\[
     \operatorname{ord}\det H\ge n s_0 d(d-2q),
              \qquad \operatorname{ord}H^{-1}\le -n .
\]
\end{corollary}
\begin{proof}
The row scalings preserve the quotient and the indicated
block forms. We now have $K=HG+O(x^n)$. For any one swap
block and any target block row of test type $F_j$, each
coefficient of $H$ of order $0,\ldots,n-1$ on that block
is a map $B_0$ satisfying
\[
 B_0(w\otimes y)=a(w)y+b(w)F_jy,\qquad
 B_0(y\otimes w)=c(w)y+e(w)F_jy.
\]
Indeed the first assertion follows from the block form of
$H$ and the second from that of $K$ by coefficient comparison.
These forms can depend on the row and order. The common
kernel argument of Proposition~\ref{prop:exactpair80} gives
one subspace $W_0\subseteq W$ of dimension at least $d-2q$
such that all these maps vanish on $W\otimes W_0$.
It depends only on the test list. Thus in a constant basis
adapted to these subspaces in every swap block at least
$s_0d(d-2q)$ columns have order at least $n$ and all other
columns have nonnegative order. The determinant bound follows
by expansion. For any nonzero constant vector $v$ in one
of the indicated subspaces, $Hv=O(x^n)$ and
$H^{-1}Hv=v$, giving the inverse bound.
\end{proof}

Thus the additional equation does not force regular limiting
multipliers. The bounds specify the singularity required of
any such comparison without asserting its existence.

\paragraph{Realizing singular limits at a fixed level.}
Consider a computation on $d$ given vectors $v_1,\ldots,v_d\in W$.
Its step $a$ stores
\[
 h_a=F_{j_a}\Big(\sum_{i=1}^d c_{a,i}v_i+\sum_{a'<a}b_{a,a'}h_{a'}\Big),
 \qquad c_{a,i},b_{a,a'}\in\Q,\quad 1\le j_a\le q,
\]
and $j_a$ is the type of the step. The $d$ final vectors are
arbitrary elements of $\sum_i\Q v_i+\sum_a\Q h_a$.
Count a step once, even if its result is
used several times.

\begin{proposition}\label{prop:register80}
Suppose such a computation gives the exchange on $W\otimes W$,
using at most $dB$ steps of each type and at most $d(D-1)$
steps altogether. Then condition~3 of
Proposition~\ref{prop:pencil80} holds for every copy count.
For accuracy $O(x^n)$ with $n\ge1$ one can take polynomial
$H,K$ with row orders of $H$ zero after normalization and
\[
       \operatorname{ord}\det H\le n s_0d^2,\qquad
       \operatorname{ord}H^{-1}\ge -n .
\]
In particular the inverse bound of Corollary~\ref{cor:singular80}
is attained whenever its size hypothesis also holds.
\end{proposition}
\begin{proof}
Group the source rows into $s_0$ sets with $dB$ rows of
each type, possible since $rpD/q=s_0dB$. For each swap use
its $d$ active source vectors $v_i$, ignoring the other source positions.
Assign the steps injectively to rows of their types and to
distinct zero target positions. Write $y_a$ for the unknown in
the position assigned to step $a$. For step $a$, with
coefficients $c_{a,i}$ on the $v_i$ and $b_{a,a'}$ on the earlier stored vectors $h_{a'}$,
impose
\[
      y_a-F_{j_a}\sum_{a'<a} b_{a,a'} y_{a'}=x^n F_{j_a}\sum_i c_{a,i} v_i .
\]
Induction gives $y_a$ equal to $x^n$ times the stored vector.
Use $d$ remaining rows of arbitrary types for the final vectors,
each with its own coefficients, imposing
\[
      x^n y_{\rm out}-\sum_a e_a y_a=x^n\sum_i e'_i v_i ,
      \qquad e_a,e'_i\in\Q .
\]
For each remaining unused position impose $y=0$ on a fresh row.
All equations have the required form $Hy=Kv$. In step order
followed by unused positions and final vectors the left matrix is block
lower triangular with identity diagonal except for the $s_0d$
blocks $x^n I$ of the final vectors. Forward substitution divides by $x^n$
only at the last stage. Its determinant thus has order
$n s_0 d^2$ and its inverse has order at least $-n$.
Removing common row powers on the left can only decrease the
determinant order and increase the inverse order. The right
side remains polynomial since every row of a final vector there is
divisible by $x^n$. This proves the claims.
\end{proof}

\begin{corollary}\label{cor:halfregister80}
There is an absolute integer $C\ge1$ such that for the selectors constructed in Proposition~\ref{prop:selector61}
at every sufficiently large level, the comparison holds for
all full presentations if $B\ge 2C(d-1)+1$.
\end{corollary}
\begin{proof}
Write $d=N^2$ for the two halves. The unital rational algebra
generated by the tests contains all alternating permutations
on either half separately, by the selector identity in
Proposition~\ref{prop:selector61}, the generating sets of
Lemma~\ref{lem:signedgap32} and conjugation by $\sigma_J$.
It also contains the projection on the first binary coordinate of each half.
Conjugating yields projections onto every subset of size $N/2$,
since parity can be corrected inside a subset for $N\ge4$.
Subtract two projections differing by one replacement to get
each difference of coordinate projections. Together with the
identity these span all diagonal matrices. Multiplying a
coordinate projection by a permutation now gives any matrix
unit on that half.

To count steps one must account for the work of recovering
these operators. The
identity recovering a permutation on the second half is a sum
of a bounded number of words of bounded length in the original
tests. The same holds on the first half and for both projections.
Let $C$ bound the total word length for any one of these
generators. It is absolute since the parameter $m$ of
Proposition~\ref{prop:selector61} and the selector length are fixed. On either half start with the identity and successively
adjoin a product of a generator on the left and an existing
basis element on the right, choosing the product outside the span.
Until the dimension reaches $N^2$ this is possible, since
otherwise the span contains every word. Applied to one source vector,
this constructs the action of a basis in at most $C(N^2-1)$
steps. Arbitrary scalar mixtures give every matrix unit action.

For the exchange of one half, each block between source and
target positions is either zero or a matrix unit on that half
tensored with identity on the other. Indeed for auxiliary
indices $(a,b)$ and $(c,e)$ the first exchange has block
$\delta_{be} E_{ac}$ from the former to the latter. Thus
$d$ basis computations suffice. Repeat for the other half,
substituting the scalar mixtures for intermediate source vectors.
The total is at most $2Cd(d-1)$, so
Proposition~\ref{prop:register80} applies under the stated bound.
\end{proof}

This construction allows the integer $B$ to grow with the
level. It gives no comparison for the fixed absolute $B$
chosen before taking large levels in the weight argument.

\paragraph{Lower bounds for computations of the exchange.}
Give each step a vertex and draw edges from the earlier
vectors used with nonzero coefficient. Depth counts step
vertices on a path; the given vectors and the final linear
combinations are not counted.

\begin{proposition}\label{prop:cutregister80}
Let $d\ge2$. Any computation as in
Proposition~\ref{prop:register80} giving the exchange with
$g$ steps of $q\ge1$ available types satisfies
\[
 g\ge 2d-2+\left\lceil\frac{d-1}{q}\right\rceil,
 \qquad d^2\le M_L:=\sum_{i=0}^L q^i
\]
where $L$ is its depth. For the selector tests, if setting
$k$ stored vectors to zero leaves depth at most $\ell$, then
for each integer $0\le a\le d$,
\[
                   kd\ge a(d-aM_\ell).
\]
\end{proposition}
\begin{proof}
Write the source vector as $u\otimes y$ with $u$ fixed and $y$
variable in $W$. First choose $u\ne0$ annihilating the
coefficient rows on the given vectors of the first
$\min(g,d-1)$ steps. These steps give zero by induction.
Since the final value $y\otimes u$ has component maps spanning
\[
             R=\{u\alpha:\alpha\in W^*\}\subseteq\operatorname{End}(W),
\]
the identity alone cannot suffice. Thus $g\ge d$.
Let $V$ be the span of the identity and all stored maps
on this source vector. Then $R\subseteq V$. Fix $f\in W^*$ with $fu=1$.
The map $A\mapsto fA$ takes $R$ isomorphically onto $W^*$,
so its kernel $T$ in $V$ has dimension
$t=\dim V-d\le g-2d+2$, since only $g-d+1$ steps can
contribute besides the identity.

Every available map has a unique expression $A+u\alpha$
with $A\in T$. For a step of type $j$ write
\[
 A'+u\alpha'=F_j(A+u\alpha),\qquad
 \alpha'=fF_j A+(fF_j u)\alpha .
\]
The functional component of the identity is $f$.
By induction all functional components, including those
of the final vectors, lie in
$\Q f+\sum_{j=1}^q fF_j T$. Since the components of the final vectors
span $W^*$, we have $d\le 1+qt$, proving the first bound.
In fact $q$ here may be replaced by the dimension of the
span of the $fF_j$ modulo $\Q f$, since $fT=0$.

Expanding along paths places every block of the resulting
operator in the span of words of length at most $L$.
The exchange has all $d^2$ matrix units as blocks, proving
the second bound. For the last assertion let $P$ be the
operator after the indicated changes. The difference from
the exchange factors through the $k$ original stored values,
since feeding these back at the cut restores the computation
and all operations are linear. Its rank is at most $kd$.
Each selector test sends a coordinate vector to a coordinate
vector or zero. Thus from any $a$ internal source coordinates
the words of length at most $\ell$ reach at most $aM_\ell$
internal coordinates. Denote the chosen set by $X$ and the
unreached set by $Y$. On the subspace of the source spanned by
$e_i\otimes e_j$ with $i\in Y$, $j\in X$, projection of
$P$ onto internal coordinates $Y$ vanishes. The projected
exchange is injective there, giving rank at least $a|Y|$.
\end{proof}

For $d=2$ the step bound is sharp. Take the two tests
$E_{12},E_{21}$ and given vectors $v_1=(a,b)^t$, $v_2=(c,e)^t$.
Store
\[
 h_1=E_{12}v_1,\qquad h_2=E_{21}(v_2-h_1),\qquad h_3=E_{12}h_2 .
\]
Then $h_2=(0,c-b)^t$ and $h_3=(c-b,0)^t$, so
$v_1+h_2,v_2-h_3$ are exactly the exchanged vectors.

These bounds permit unrestricted reuse of stored vectors.
Depth alone cannot be summed over layers in this model.
For example, if every step uses every earlier step, deleting
$k$ vertices leaves a path of length $g-k$. Thus a small cut
to bounded depth would require further information about
the computation. The bounds leave open linear size with
a large absolute constant and do not apply to arbitrary
implicit systems in Proposition~\ref{prop:pencil80}.

\paragraph{Comparisons with at most a simple pole.}
Call a rational matrix admissible if in each block row of
type $j$ every block belongs to $\Q I+\Q F_j$. This is the
coefficient condition on both matrices in
Proposition~\ref{prop:pencil80}. Column restrictions below
retain whole blocks.

\begin{proposition}\label{prop:jet80}
For a fixed copy count, a comparison in condition~3 of
Proposition~\ref{prop:pencil80} with normalized inverse of
order at least $-1$ exists if and only if there are admissible
constant matrices $H_0,H_1,K_0,K_1$ such that, writing
$\pi$ for projection onto the cokernel of $H_0$,
\[
 K_0=H_0G,\qquad \pi K_1=\pi H_1G,\qquad
 \pi H_1:\ker H_0\longrightarrow\operatorname{coker}H_0
 \ \text{is bijective}.
\]
In that case one may use $H_0+xH_1,K_0+xK_1$ before
row normalization.
\end{proposition}
\begin{proof}
After normalization $H$ is regular at zero and so is
$K=H(G+O(x))$. Write subscripts for Taylor coefficients.
For $v\in\ker H_0$ with $H_1v=H_0w$ one has
$H(v-xw)=O(x^2)$. The inverse bound forces $v=0$.
The two spaces have equal dimension, giving bijectivity.
The two other conditions follow by comparing coefficients.

Conversely choose a basis of the domain ending in a basis of
$\ker H_0$. Divide the corresponding last columns of
$H_0+xH_1$ by $x$. The resulting matrix is invertible at
zero by the bijectivity condition. Undoing this division
gives an inverse with at most a simple pole. Choose $Z$ with
$H_0 Z=K_1-H_1G$. Then
\[
 (H_0+xH_1)(G+xZ)=K_0+xK_1+O(x^2).
\]
Applying the inverse gives the required comparison.
Row normalization can only improve the inverse bound.
\end{proof}

\begin{corollary}\label{cor:jetselector80}
For the tests constructed in Proposition~\ref{prop:selector61}
at sufficiently large levels, the determinant bound of
Corollary~\ref{cor:singular80} improves to
$\operatorname{ord}\det H\ge n s_0 d^2$.
Write $G=S\oplus0$ on the active and unused spaces
$E\oplus U_0$, with $\dim E=s_0d^2$.
For a normalized comparison with at most a simple pole
and this minimum determinant order at $n=1$, the following
is an equivalent existence test. There are admissible
column groups $A,B,C$ on $E,U_0,E$, respectively, with
\[
              [\,A,B\,]\ \text{invertible},\qquad
              C=AS+BZ
\]
for some unrestricted $Z:E\to U_0$.
\end{corollary}
\begin{proof}
Every nonzero member of $\Q I+\Q F_j$ has rank greater
than two. For the matrix units on the first binary coordinate the rank is a positive
multiple of $d/2$. A swap of two equal nonempty words
moves at least half the indices. The controlled permutation
$G_J$ repeats each selected action at least $2^{k_J-r_*}$
times, with $r_*$ the fixed selector length, and $k_J$
tends to infinity. For any permutation moving $b$ points,
a nonzero combination with nonzero permutation coefficient
has rank at least $b/2$, since the kernel on each nontrivial
cycle has dimension at most one. Identity permutations cause
no exception.

Thus the rank-at-most-two calculation in
Proposition~\ref{prop:exactpair80} forces every coefficient
of $H$ below order $n$ to vanish on all active columns,
by the same coefficient comparison as in
Corollary~\ref{cor:singular80}. Factoring $x^n$ from those
columns proves the determinant bound. For $n=1$ this gives
$H_0=[\,0,B\,]$ and $K_0=0$. Put $A=H_1|_E$ and
$C=K_1|_E$. Equality of determinant orders means precisely
that the matrix after column division is invertible at zero,
or equivalently that $[\,A,B\,]$ is invertible.
The projected equality in Proposition~\ref{prop:jet80}
then gives $C=AS+BZ$.

Conversely use $H=[\,xA,B\,]$, $K=[\,xC,0\,]$.
On active source vectors the solution is $(S,xZ)$ and on unused
source vectors it is zero. The inverse has at most a simple pole.
The determinant order before normalization is $\dim E$,
so normalization cannot lower it by the bound just proved.
\end{proof}

In particular the construction of
Proposition~\ref{prop:register80} for these tests attains
the minimum at every accuracy for which its bounds on the number of steps
hold. The constant system in Corollary~\ref{cor:jetselector80}
also allows simultaneous equations among the unused vectors.
For larger determinant order one must still account for
the extra kernel in the unused space.

\paragraph{Removing a small excess in the determinant order.}
In this paragraph write $\beta$ for the integer parameter
previously denoted by $B$, and keep $B$ for the unused
columns. Increasing $\beta$ by one adds $s_0d$ rows of
each type and $s_0dq$ unused vector positions, keeping the
number of exchanges fixed.

\begin{proposition}\label{prop:pivot80}
For the selectors of Corollary~\ref{cor:jetselector80},
suppose a normalized comparison with at most a simple
pole has determinant order $\dim E+k$. A minimum-order
comparison exists at the same copy count with parameter
\[
          \beta+\left\lceil
             \frac{2C(d-1)k}{s_0d}\right\rceil ,
\]
where $C$ is the absolute constant in
Corollary~\ref{cor:halfregister80}. No increase is necessary
if the kernel of the unused columns at zero is a tensor
product $Y\otimes W$ for a subspace $Y$ of the rational space
with basis the unused positions.
\end{proposition}
\begin{proof}
Write $H_0=[\,0,B\,]$, $H_1=[\,A,D_1\,]$ and
$C_1=K_1|_E$. By Proposition~\ref{prop:jet80},
\[
 C_1=AS+BZ,\qquad
 E\oplus\ker B\longrightarrow\operatorname{coker} B,
 \quad (e,u)\longmapsto [Ae+D_1u]
\]
defines, in the second formula, an isomorphism.
The column division in that proof gives
$\dim\ker B=k$. Thus $A$ is injective modulo
$\operatorname{im}B$. Write $Q$ for the quotient map
modulo $\operatorname{im}[\,A,B\,]$ and $J$ for a matrix
whose columns form a basis of $\ker B$. Then $QD_1J$ is
invertible in any basis of the $k$-dimensional quotient.

Choose a coordinate projection $P$ on $U_0$ of rank $k$
such that $QD_1PJ$ is invertible. Indeed, expanding
$\det(QD_1J)$ by Cauchy--Binet gives a sum of these
determinants over all $k$-element coordinate sets.
In particular $P$ carries $\ker B$ isomorphically onto
$\operatorname{im}P$, and $QD_1$ is injective there.
Consequently
\[
     [\,A,B+D_1P\,]\ \text{is invertible},\qquad
      C_1=AS+(B+D_1P)Z'
\]
for some $Z'$. For injectivity first apply $Q$ to a
homogeneous equation to obtain $Pu=0$ for its unused
unknown $u$. Then $Ae+Bu=0$ gives $e=0$ and
$u\in\ker B\cap\ker P=0$. For the second assertion
subtract from $Z$ a map into $\ker B$ with projection $PZ$.
If $\ker B$ has the stated tensor form, take instead
a projection onto it acting on positions alone. The same
proof works and $D_1P$ is already admissible.

For a general coordinate projection the product need
not be admissible. To implement $Pu$, compute each
selected scalar coordinate in its own position, zeroing
all other coordinates of that vector. This takes two
successive half-coordinate projections. The basis
construction in Corollary~\ref{cor:halfregister80} requires
at most $C(d-1)$ steps for each half. Add the resulting
vectors within each position. In total at most $2C(d-1)k$
steps suffice. Introduce a new unused vector for each
step and impose its defining equation with identity
coefficient on that vector. In the original equations
use the resulting scalar mixtures in place of $Pu$.
This keeps every row admissible, since multiplication
by $D_1$ now acts only on scalar mixtures of unknowns.
The added system is triangular for fixed $u$, so eliminating
it recovers exactly the invertible system above. Its new
variables on the required solution are obtained by running
the same steps on $Z'$. The parameter increase supplies enough
rows even if all steps use one type. Pair any excess rows
with the remaining positions by identity equations with zero
right side. Corollary~\ref{cor:jetselector80} now applies
to the enlarged constant system.
\end{proof}

Thus bounded excess per exchange can be absorbed at bounded
additional size. The estimate does not give a uniform
increase when $k/s_0$ grows, and it assumes the simple
pole condition throughout.

\paragraph{A choice of selectors with short coordinate projections.}
Put $N=\log_2 d=2^J$ and $l=N/2$. The following choice
is made before the level is fixed.

\begin{proposition}\label{prop:rotate80}
One can choose the selectors of Proposition~\ref{prop:selector61}
with absolute constants $m,B,L_*$ so that at every sufficiently
large level the following hold.
\begin{enumerate}
\item A single coordinate projection on $W$ takes at most
$L_*N$ steps. Hence in Proposition~\ref{prop:pivot80}
the increase in parameter may be taken to be
$\lceil L_*Nk/(s_0d)\rceil$.
\item The exchange takes at most $L_*dN$ steps. In particular
the comparison of Proposition~\ref{prop:register80} holds
for integer parameters $\beta\ge L_*N+1$.
\end{enumerate}
\end{proposition}
\begin{proof}
Use one more selector word for cyclic left rotation
of the $l_j$ places of the second half at level $j$.
Choose the selector length $r_*$ and the parameter $m$
once to accommodate the enlarged list. The original
permutations are still recovered by the same sums, so the
ordinary rank proof retains an absolute constant $B$.
For each fixed $t_0$ use the enlarged list whenever
$j>m$, $k_j\ge r_*$ and $l_j\ge2$, using identities
at earlier levels. This prescribes one sequence, as allowed
by Hypothesis~\ref{hyp:dyad60}, independently of the eventual
top level. No new primitive operation is added to the list
after this choice.

By the selector identity a rotation of the second half
requires at most $2^{r_*}(2r_*(2m+1)+1)$ applications of
primitive tests. Conjugating by $\sigma_J$ gives the
first-half rotation for two more steps. Denote this larger
bound by $R$. A matrix unit on the leading binary coordinate of either
half requires at most three steps, again by conjugation.

For a prescribed coordinate word, project onto its first
binary coordinate and rotate that half one place to the left. Continue
with the successive prescribed binary coordinates of the half. After
$l$ rotations the order is restored, and a basis vector
has survived precisely when its half agrees with the word.
Repeat on the other half. This requires at most $(R+3)N$.
Apply this computation to each of the $k$ coordinates in
the proof of Proposition~\ref{prop:pivot80}.

For the exchange, pair the auxiliary positions differing only
in the binary coordinate currently being processed. For their two vectors
$v_0,v_1$ form the new vectors
\[
              w_b=E_{0b}v_0+E_{1b}v_1,\qquad b=0,1,
\]
where the units act on the leading internal binary coordinate of the
current half. Indeed a source vector with auxiliary binary coordinate $a$
and internal binary coordinate $b$ goes to position $b$ with internal binary coordinate $a$.
This uses at most twelve steps per pair. Rotate the internal
half on every position, then pair by the next auxiliary binary coordinate.
The auxiliary places stay in their original order.
After $l$ stages all exchanged internal binary coordinates have returned
to their own places. Processing both halves therefore
requires at most $(R+6)dN$. Take $L_*=R+6$. Since $q\ge1$,
the stated parameter supplies both the per-type and total
bounds of Proposition~\ref{prop:register80}.
\end{proof}

The first conclusion gives a bounded increase for
$k=O(s_0d/N)$. The second still uses a growing parameter.
In particular the contradiction in
Proposition~\ref{prop:volumetest61} requires
$8K(K+1)(J+5)^2<\lambda N/2$ with $K=2q\beta$.
The sufficient parameter in the second conclusion exceeds
this range for large $J$. Neither computation is asserted
for an arbitrary earlier choice of the permutations.

\paragraph{Distance travelled by the exchanged coordinates.}
On the $d$ internal coordinates join $a$ to $b$ whenever
some selector test sends $e_a$ to $e_b$. Use undirected
distance $\rho$. The graph is connected since the tests
generate the full matrix algebra by the two half-algebra
constructions in Corollary~\ref{cor:halfregister80}.
Its degree is at most $2q$ since each test is a partial
permutation. Put
\[
                 T_d=\sum_{a,b}\rho(a,b).
\]
Allowing stationary steps gives
\[
 |\{b:\rho(a,b)\le h\}|\le(2q+1)^h\qquad(a\ \text{a vertex},\ h\ge0).
\]
Taking
$h=\lfloor\log_{2q+1}(d/2)\rfloor$ gives $T_d\ge d^2 h/2$.

\begin{proposition}\label{prop:travel80}
In any computation of the exchange by the selector tests,
the sum over all stored scalar entries of the sizes of their
supports as linear forms in the original source scalars is
at least $T_d$. In particular if these sizes are at most $b$,
the number of steps is at least $T_d/(bd)$. If all scalar
mixtures have nonnegative coefficients, the bound holds
with $b=1$ even without a support assumption.
For the selectors of Proposition~\ref{prop:rotate80} the
order $d\log d$ is sharp in this nonnegative class.
\end{proposition}
\begin{proof}
Trace the source scalar in position $i$ at coordinate $j$ back
from its required value in position $j$ at coordinate $i$.
At any mixture where its coefficient is nonzero choose
a contributing predecessor with nonzero coefficient.
At a test there is a unique predecessor coordinate.
The indices of steps decrease backwards, and only tests
can move the internal coordinate. The trace therefore
uses at least $\rho(i,j)$ stored scalar entries, each
containing that source scalar in its support. A given entry is
counted at most once for each source scalar. This proves the sum
bound despite possible cancellations.

With nonnegative coefficients every other source scalar present
in a traced entry would propagate along the same final part of the trace
to the target entry, which involves only one source scalar. Thus the traced
entries alone have support size one. Conversely the rotation
construction uses only nonnegative mixtures. Its selector
sums have disjoint supports in the target indexed by the restored
initial segment, and the two terms in each exchange of a binary coordinate
have disjoint target binary coordinates. All its stored scalar entries therefore have
support size at most one.
\end{proof}

There is also a distance bound for simultaneous equations,
which does not require choosing paths through an inverse.
Use Euclidean norms, writing $\|\cdot\|_{\rm F}$ for the
square root of the sum of squares of the entries.

\begin{proposition}\label{prop:travelimplicit80}
In the constant system of Corollary~\ref{cor:jetselector80}
write $M=[\,A,B\,]$, $X=M^{-1}C$, and let $L$ be the active
rows of $M^{-1}$. Separate the scalar matrices on positions from
the tests by writing
\[
 M=M_0+F M_1,\qquad C=C_0+F C_1,\qquad V=C_1-M_1X,
\]
where each subscripted matrix acts on positions alone, tensored
with $I_W$, and $F$ is the block diagonal list of tests.
Then
\[
 s_0 T_d\le \|L\|_{\rm F}\|V\|_{\rm F}
        \le s_0 d^2\|L\|_{\rm op}\|V\|_{\rm op}.
\]
\end{proposition}
\begin{proof}
For each active source vector $v$ in the standard basis,
let $j$ be its internal coordinate. On every position
use the same diagonal internal multiplier
$\Delta e_a=\rho(j,a)e_a$. In particular $\Delta v=0$.
Commuting $\Delta$ through $MX=C$ on this vector gives
\[
 M\Delta Xv=(\Delta F-F\Delta)Vv .
\]
Indeed the scalar maps on positions commute with the corresponding
multipliers on their two spaces. The commutator has operator
norm at most one since each partial permutation entry is
multiplied by a difference of distances along one edge.
Multiplying by $L$ and taking the coordinate of the required
value $w=Sv$ gives
\[
       \rho(j,i)=w^{\mathsf T}\Delta Sv
          \le \|L^{\mathsf T}w\|\,\|Vv\|,
\]
where $i$ is the internal coordinate of $w$. Sum over $v$
and apply Cauchy--Schwarz, using that the $w$ also enumerate
the active basis. Each sum of squares has $s_0d^2$ terms
bounded by the corresponding squared operator norm.
\end{proof}

In particular even with unrestricted signs, a constant
system of this form must have
$\|L\|_{\rm op}\|V\|_{\rm op}\ge h/2$. This bounds a product
of norms, not the number of variables. The comparison
conditions impose no upper bound on this product.

\paragraph{A bound independent of the choice of rows.}
Use the selectors of Corollary~\ref{cor:jetselector80} and
the notation of Proposition~\ref{prop:pencil80}. Let
$\iota$ include the active space $E$ and put
\[
 X=H^{-1}K\iota,\qquad L=\iota^{\mathsf T}H^{-1},\qquad
 V=(D'\otimes I)\iota-(B\otimes I)X .
\]
For a test type $j$ and an internal coordinate $a$, let
$P_{ja}$ extract coordinate $a$ from each row position of
that type, in a fixed order independent of $a$.
For each move $F_j e_a=e_b$ with $b\ne a$ define
\[
       R_{jba}=[x^0]\, L P_{jb}^{\mathsf T}P_{ja} V .
\]
Here $[x^0]$ takes the Laurent constant of the product.
The matrices act on $E$. Write $\|R\|_*$ for the sum
of the singular values.

\begin{proposition}\label{prop:traveljet80}
The matrices $R_{jba}$ are unchanged by arbitrary invertible
rational changes of row positions within each type, acting on
$H,K$ together. For any normalized comparison with
$H^{-1}K=G+O(x^n)$, $n\ge1$, put $p_*=-\operatorname{ord}H^{-1}$.
Then for every diagonal internal multiplier $\Delta$ with
diagonal $(\delta_a)$, repeated on all active positions,
\[
 \Delta S-S\Delta=\sum_{j,b,a}(\delta_b-\delta_a) R_{jba},
 \qquad
 s_0T_d\le\sum_{j,b,a}\|R_{jba}\|_* .
\]
If $\Gamma=\max_{j,b,a}\|R_{jba}\|_{\rm op}$ and the
integer parameter is $\beta$, then
\[
             q\beta(p_*-n+1)\Gamma\ \ge\ T_d/d^2 .
\]
\end{proposition}
\begin{proof}
A change $U_j$ over $\Q(x)$ among positions of type $j$
multiplies $P_{ja}V$ on the left by $U_j$ and
$LP_{jb}^{\mathsf T}$ on the right by $U_j^{-1}$.
They cancel before coefficient extraction. For a moving
type the scalar and test coefficients are unique since
$F_j$ is nonscalar. Types without moves contribute nothing.

Extend $\Delta$ to all positions. Commuting it through
$HX=K\iota$ gives
\[
 \Delta\iota^{\mathsf T}X-\iota^{\mathsf T}X\Delta
             =L(\Delta F-F\Delta)V .
\]
Taking constant terms gives the first assertion about $S$.
For each active basis vector $v$ with internal coordinate
$c$, choose $\delta_a=\rho(c,a)$ and evaluate between
$v$ and $Sv$. The left side gives the distance of the
corresponding move of the exchange. Each coefficient on
the right has modulus at most one. For any $R$ one has
\[
 \sum_v |(Sv)^{\mathsf T}Rv|\le\|R\|_* .
\]
Indeed for a rank-one term $u w^{\mathsf T}$ with unit
vectors this sum is at most one by Cauchy--Schwarz on
the two orthonormal bases. Apply this to a singular value
decomposition and sum over the moves to obtain the bound.

As in Corollary~\ref{cor:jetselector80}, $H\iota=O(x^n)$.
Hence $K\iota=HX=O(x^n)$ since $X=\iota S+O(x^n)$.
On each moving type, linear independence of $I,F_j$
gives the same order bound separately on both scalar
coefficient arrays of the active columns of $H,K$.
The coefficient arrays on unused columns of $H$ are
regular there by normalization. Thus $P_{ja}V=O(x^n)$
and
\[
 R_{jba}=\sum_{t=n}^{p_*}
      \big([x^{-t}]LP_{jb}^{\mathsf T}\big)
      \big([x^t]P_{ja}V\big).
\]
Each product factors through $s_0d\beta$ coordinates,
the number of positions of this type. Consequently its sum
has rank at most $(p_*-n+1)s_0d\beta$. There are at most
$qd$ moves, and the sum of singular values of each matrix
is at most its rank times $\Gamma$. This proves the claim.
\end{proof}

In particular bounded pole order and bounded $\Gamma$
force a parameter of order at least $\log d$ for fixed $q$.
The norm restriction concerns the combined contribution
of all copies of each move. It cannot be achieved merely
by rescaling the equations. The comparison itself gives
no bound here on $\Gamma$.

\paragraph{Cancellation between moves.}
Orient each undirected edge once, say from $a$ to $b$
for $a<b$, and set
\[
       U_{ba}=\sum_j(R_{jba}-R_{jab}),\qquad
       \Gamma_{\rm net}=\max_{a<b}\|U_{ba}\|_{\rm op},
\]
taking missing terms to be zero. Denote by $E_{ba}$ the
internal matrix unit sending $e_a$ to $e_b$.

\begin{proposition}\label{prop:cycle80}
Under the assumptions of Proposition~\ref{prop:traveljet80},
\[
 s_0T_d\le\sum_{a<b}\|U_{ba}\|_*,
 \qquad q\beta(p_*-n+1)\Gamma_{\rm net}\ge T_d/d^2 .
\]
Adding a scalar multiple of a two-step return by an
involution minus the identity to a final vector of a computation
leaves all $U_{ba}$ unchanged. Nevertheless for the
selectors of Proposition~\ref{prop:rotate80}, at each
sufficiently large fixed level there are simple-pole
comparisons with the same parameter, copy count and minimum
determinant order for which $\Gamma_{\rm net}$ is
arbitrarily large.
\end{proposition}
\begin{proof}
Group the commutator by undirected edges. Its coefficient
on $U_{ba}$ is $\delta_b-\delta_a$. The distance proof
therefore applies unchanged, and the sum of ranks of
the $U_{ba}$ is at most the sum of ranks of the original
terms. This gives both inequalities.

To compute the effect of an added operation, vary the
entry $(b,a)$ in every occurrence of test $j$ by the
same parameter $z$, keeping the scalar coefficients
fixed. Differentiating $HX=K\iota$ at $z=0$ gives
\[
 \left.\frac{d}{dz}\iota^{\mathsf T}X\right|_{z=0}
      =L P_{jb}^{\mathsf T}P_{ja}V .
\]
Only the constant in $x$ of this derivative is used.
For the triangular construction of
Proposition~\ref{prop:register80} the active value is
exactly the computed polynomial in the tests even after
variation, by the same forward substitution. Row scaling
by fixed powers of $x$ leaves that value unchanged.

Choose one source position and one target position. To the latter
add $\xi(P^2-I)$ applied to the former, where $P$ is a
permutation test with $P^2=I$ and $\xi\in\Q$. This requires
two steps. For $Pe_a=e_b$, $b\ne a$, the derivative in
that block is
\[
       \xi(E_{ba}P+PE_{ba})=\xi(E_{bb}+E_{aa}).
\]
The reverse move gives exactly the same derivative.
Thus the individual responses can grow without bound
while the differences are unchanged.

For a longer return use $P=\sigma_1$ and $Q=\sigma_J$.
On an internal word $(u,v)$ of two halves, $P$ interchanges
the first two binary coordinates of $u$ and $Q$ interchanges the halves.
Thus $(QP)^2$ interchanges the first two binary coordinates in both halves
and $(QP)^4=I$. Add $\xi((QP)^4-I)$ on the same pair of
positions, using eight steps. Choose an internal word $c$
whose halves have different tails after the first two
binary coordinates and whose first two binary coordinates in each half are unequal.
Along the walk starting at $c$ and applying $P,Q$ alternately,
the eight vertices before return are distinct. Indeed
the tails determine the order of the halves, and in each
order all four choices of which original halves have
been flipped occur exactly once.

For any directed test entry, the derivative of this word
product on $e_c$ is the number of traversals of that entry
times $e_c$. This follows by differentiating one factor
at a time, since the replacement matrix unit either kills
the current vector or performs the original move.
Consequently the chosen block of the change in $U_{ba}$
has $(c,c)$ entry $\pm\xi$ for each edge of the walk.
This proves unboundedness. Start with one exchange from
Proposition~\ref{prop:rotate80}, repeat the construction
on each exchange block, and allow eight extra steps per
exchange before choosing $\xi$. An increase of eight in
the integer parameter suffices by Proposition~\ref{prop:register80}.
Use accuracy $n=1$. Corollary~\ref{cor:jetselector80} and
the determinant upper bound of that construction give
the same minimum order throughout.
\end{proof}

The two examples concern particular realizations. They do
not exclude choosing another realization with bounded
responses. The longer return changes the edge matrices by
a circulation, meaning that the signed sum of changes at
each vertex vanishes, as follows also by taking $\Delta$
to be a single coordinate projection.

\paragraph{Which changes of the responses are possible?}
Keep the directed moves separate, including the test index
on each edge. Write $e:a\to b$ for such a move, and $R_e$
for its matrix. A circulation $(Z_e)$ means a family with
\[
           \sum_{e:a\to b}(\delta_b-\delta_a)Z_e=0
               \quad\text{for all }(\delta_a),
\]
where the sum runs over all directed edges with their
indicated endpoints.

\begin{proposition}\label{prop:allcycles80}
For the selectors of Proposition~\ref{prop:rotate80} fix a
sufficiently large level and a copy count. With unrestricted
integer parameter the possible rational families $(R_e)$ are
exactly the solutions of
\[
       \sum_{e:a\to b}(\delta_b-\delta_a)R_e
                  =\Delta S-S\Delta
               \quad\text{for every diagonal }\Delta .
\]
Every such family can be attained with a simple pole and
minimum determinant order. A parameter $O(d^2\log d)$ suffices
uniformly in the copy count and the entries of the family.
\end{proposition}
\begin{proof}
Necessity follows from Proposition~\ref{prop:traveljet80}.
Start with the repeated exchange computation of
Proposition~\ref{prop:rotate80}. It suffices to add an
arbitrary rational circulation to its responses.

Fix an internal coordinate $o$. Every matrix unit $E_{ba}$
can be computed in at most $L_*N$ steps on one vector.
In the projection procedure of Proposition~\ref{prop:rotate80}
replace the projection on a binary coordinate at each place by the unit
sending the value of that binary coordinate prescribed for $a$
to the value prescribed for $b$. This also gives a directed walk from $a$ to $b$ of
length at most $L_*N$. Indeed expand the computation into
words and choose a word with nonzero $(b,a)$ entry, omitting
stationary moves. Choose walks $P_a$ from $o$ to $a$
and $Q_a$ from $a$ to $o$ with this length bound.

For a walk $D$ write $[D]$ for its vector of edge
counts, each edge carrying its test index. With walks written in traversal order, every
circulation satisfies
\[
 Z=\sum_{e:a\to b}[P_a e Q_b] Z_e
        -\sum_a[P_a Q_a]\left(\sum_{e:a\to b} Z_e\right),
\]
where the inner sum in parentheses is over edges leaving
the fixed vertex $a$. Here multiplication by an edge-count
vector places the indicated matrix at each edge with that
multiplicity. The $P_a$ terms cancel directly, and the
$Q_a$ terms cancel by equality of incoming and outgoing
sums at $a$. This uses at most $(q+1)d$ closed walks, each
of length at most $2L_*N+1$.

Consider a closed walk based at $o$ with operator product
$W_D$ in order of application. Then $W_De_o=e_o$ and
$e_o^{\mathsf T}W_D=e_o^{\mathsf T}$ by partial injectivity.
For a single source and target position the expression
\[
                   E_{bo}(W_D-I)E_{oa}
\]
vanishes. In its derivative with respect to a moving test
entry both terms differentiating the outside units vanish
by the two identities just proved, even though the units
themselves are computed from the tests. Differentiation
of the middle word contributes exactly $[D]_e E_{ba}$
for entry $e$, by the traversal calculation in
Proposition~\ref{prop:cycle80}. Thus all the prescribed
changes can be added without changing the exchange.

For the number of steps, share the outside units. First compute
$E_{oa}$ on each source position for each $a$, using $s_0d^2$
unit computations. For each walk apply $W_D-I$ to each
of these stored results. For each target position and coordinate
$b$ take the scalar mixture of all these results given by
the corresponding rows of the walk coefficient matrices,
then apply $E_{bo}$ and sum over $b$. This needs only
$s_0d^2$ more unit computations and gives exactly the sum
of the displayed expressions by distributivity, also under
variation of the tests. The total step count including
the original exchange is $O(s_0d^3 N)$. The construction
of Proposition~\ref{prop:register80} applies to the combined
computation by pooling the $s_0d\beta$ rows of each type
and $s_0d(q\beta-1)$ unused positions across the exchanges.
Choosing $\beta$ a sufficiently large constant times
$d^2N$ satisfies both bounds. Its triangular inverse
bound and Corollary~\ref{cor:jetselector80} give the
claimed pole and determinant orders.
\end{proof}

\begin{corollary}\label{cor:shortflow80}
At the parameter allowed in Proposition~\ref{prop:allcycles80}
one can attain $\Gamma,\Gamma_{\rm net}\le1$ and
$\sum_{a<b}\|U_{ba}\|_*=s_0T_d$ simultaneously.
\end{corollary}
\begin{proof}
For each active basis vector $v$ choose a shortest undirected
path from its internal coordinate to that of $Sv$.
On each path edge choose one directed test entry and add
$(Sv)v^{\mathsf T}$ to its response with sign according
to the traversal direction. Telescoping gives the required
commutator on each $v$. Each directed or net response is
$S$ times a diagonal matrix with entries $0,\pm1$, since
a shortest path repeats no edge. Its singular values are
the absolute diagonal entries, so the net sum counts all
path lengths. Apply Proposition~\ref{prop:allcycles80}.
\end{proof}

This realizes the distance bound exactly with a growing
parameter. Controlling the ranks of the responses and the
number of steps needed to realize them for fixed $\beta$ remains necessary.

\paragraph{Number of steps for shortest paths.}
Two savings are possible. Factoring the matrices multiplying
the closed walks keeps all steps sequential. Allowing
simultaneous equations also permits a reverse traversal
without the additional steps of a directed detour.

\begin{proposition}\label{prop:routecost80}
In the setting of Proposition~\ref{prop:allcycles80} put
$N=\log_2 d$. For the responses specified by the paths
in Corollary~\ref{cor:shortflow80}, the following bounds
on $\beta$ suffice uniformly in the copy count.
\begin{enumerate}
\item Sequentially, $\beta=O(dN^2)$ suffices for $O(s_0d^2N^2)$ steps.
\item For a constant system as in Corollary~\ref{cor:jetselector80},
$\beta=O(dN)$ suffices for $O(s_0d^2N)$ rows.
\end{enumerate}
Both give simple poles and minimum determinant order.
\end{proposition}
\begin{proof}
For the first construction the sum of the ranks of the
desired responses is $s_0T_d=O(s_0d^2N)$ by the walk
length bound in Proposition~\ref{prop:allcycles80}.
The initial repeated rotation computation uses parameter
$O(N)$ and has $p_*=n=1$. The rank estimate in the proof
of Proposition~\ref{prop:traveljet80} therefore gives the
same upper bound on its sum of ranks. By subadditivity
this bounds the sum of ranks of the differences up to
an absolute factor. Passing to the rooted walks at most
doubles this last sum, since the extra coefficients are
sums over disjoint groups of outgoing edges.

For each walk matrix of rank $r$ take a rational factorization
through $\Q^r$ by choosing a column basis. Apply the right
factor to the vectors already placed at the root, run the
walk minus identity on the resulting $r$ mixtures and
apply the left factor before collecting the final vectors.
This is the same calculation by linearity, including under
variation of a test entry. The walk lengths are $O(N)$,
so the total number of steps including the outside units is
$O(s_0d^2N^2)$. Dividing by the $s_0d$ rows per
type available per unit of $\beta$ and allowing for
the rows of the final vectors proves the first assertion.

For the second construction vary any one moving test entry
from $1$ to $1+z$. For a prescribed internal coordinate $a$
let $P_a(z)$ be the computation of its projection from
Proposition~\ref{prop:rotate80}. It has the form
\[
             P_a(z)=c_a(z)E_{aa},\qquad c_a(0)=1 .
\]
Indeed its expansion into words uses nonnegative coefficients.
Any entry zero at $z=0$ receives no nonzero word contribution
there, and rescaling an existing test entry creates no new
path. Thus $2P_a(z)-P_a(z)^2$ gives the projection at zero
with derivative zero. This computation is independent of
which entry will be varied and takes $O(N)$ steps.

For each source scalar apply this corrected projection to
its position. Transport the result along its prescribed shortest
path. A forward move applies the selected test. For a
backward move of a permutation test $F_j$ solve
$F_j y=u$ for the new vector $y$ from the preceding $u$.
For a backward move of an off-diagonal matrix unit $F_j$ on the first binary coordinate
let $F_i$ be the opposite unit and solve
\[
               h=F_i y,\qquad F_j y+h=u .
\]
The sum of the two units is a permutation, so this pair
is uniquely solvable. Diagonal units have no moving entries.
These equations respect the row types and remain invertible
near $z=0$. On a transported basis vector the backward
operation divides by the weight of the chosen forward
entry. In the two-unit case the other unit vanishes on
the preimage coordinate, even under variation. Thus the
transported coefficient is multiplied by $1+z$ on each
forward use of the varied entry and by $(1+z)^{-1}$ on
each reverse use. Its derivative is precisely the signed
traversal count. Adding the transported vectors in their
assigned target positions gives $S$ at zero and the required
responses.

For clarity, use one unused vector and one row per new
unknown, and one scalar mixture equation per final vector.
The given vectors are the right side variables. The
coefficient matrix on the unknowns is invertible by
successive solution of the projection, transport and
final equations. In the notation of
Corollary~\ref{cor:jetselector80} this gives
$[\,A,B\,]$ with right side $C$ and active solution $S$.
Passing to $[\,xA,B\,]$ and $[\,xC,0\,]$ scales only
the unused solution vectors by $x$, even under variation.
Consequently the derivatives just computed give the
Laurent responses of Proposition~\ref{prop:cycle80}.
There are $s_0d^2$ source scalars, each using $O(N)$ rows,
since each backward step uses at most two rows. A parameter
of order $dN$ supplies this many rows of every type.
Complete with identity equations as before. The determinant
and pole conclusions follow from the constant system
criterion.
\end{proof}

Even the second construction processes the source scalars
separately. Its parameter still exceeds the fixed range needed
in the volume argument.

\paragraph{Averaging the exchange over binary shifts.}
If the aim is to bound the norms of the responses, one
can dispense with the shortest-path requirement. Keep
$N=2^J$ and $l=N/2$.

\begin{proposition}\label{prop:mask80}
For the selectors of Proposition~\ref{prop:rotate80}
there are nonnegative sequential computations with parameter
$O(N^2)$ and both $\Gamma$ and $\Gamma_{\rm net}$ bounded
by absolute constants, uniformly in the copy count.
They give simple poles and minimum determinant order.
\end{proposition}
\begin{proof}
Let $m$ range uniformly over the $2^J=N$ binary words of
length $J$, repeated periodically to form a shift vector of length
$N$. Write $\oplus$ for coordinatewise addition modulo two.
For each shift vector use three scans, always processing the first
half and then the second, rotating the current internal
half to the left after each operation on a single binary
coordinate (a coordinate operation). Within a scan
the places are thus visited in order and both halves
are restored to their initial order at the end.
\begin{enumerate}
\item Add the shift vector to the internal word, one binary coordinate at a time.
\item At place $t$ replace the auxiliary binary coordinate $a$ and
leading internal binary coordinate $b$ by
$(b\oplus m_t,a\oplus m_t)$.
\item Add the same shift vector to the internal word again.
\end{enumerate}
Thus a source vector with auxiliary and internal words $(i,j)$
passes through $(i,j\oplus m)$ and $(j,i\oplus m)$ to
$(j,i)$. Each coordinate operation uses a bounded number of
matrix units per position. In the middle scan send the position with binary coordinate
$a$ to the position with binary coordinate $b\oplus m_t$ by the internal unit
$E_{a\oplus m_t,b}$, summing contributions to the same
position. The other two scans use identity or the sum of
the two off-diagonal units. Together with the rotations
these give $O(dN)$ steps per shift vector per exchange.

For each basis source vector and shift vector there is a unique contributing
path. Indeed the computation uses only nonnegative integer
coefficients before averaging and its value is a single
basis vector with coefficient one. Rescaling a moving entry
to $1+z$ preserves all zero paths, so the derivative of
this value is the number of visits to that entry on the
contributing path times the exchanged basis vector.

Fix $i,j$ and a directed test entry. After $s$ coordinate operations
in a scan, $0\le s<N$, the internal word, up to a known
permutation of places, contains shift coordinates in the first
$s$ places in the first scan, all places in the
second scan and the last $N-s$ places in the third.
All other contributions to that word are determined by
$i,j,s$ and the scan. Since $h$ consecutive shift places
contain $\min(h,J)$ distinct independent binary coordinates, the maximum
probability of any particular internal word at those
three stages is bounded respectively by
\[
       2^{-\min(s,J)},\qquad 1/N,\qquad
       2^{-\min(N-s,J)} .
\]
These bounds also control visits inside each coordinate operation
and rotation up to an absolute factor. To see this, expand
one such stage, including its rotation, into its possible
words of primitive tests. There are boundedly many choices
even allowing the two binary coordinates of the positions, the shift coordinate and every
selector summand, since the selector length $r_*$ and the parameter $m$
of Proposition~\ref{prop:selector61} are absolute. At each place in any such word the preceding
product is a partial injection. To arrive at the source of
the specified entry therefore requires at most one starting
internal word for that choice and place. Summing the
probabilities over these possibilities, without conditioning,
requires no independence of the route chosen within
the stage.

Summing over $s$ gives an absolute bound, since the first
and third sums are each at most $2+N/2^J$ and the middle
sum is one. Average the $N$ computations with weights $1/N$.
Each $R_e$ is now $S$ times a diagonal matrix of expected
visit counts, by Proposition~\ref{prop:cycle80}. Its norm
is bounded, as is the norm of each signed edge sum since
$q$ is absolute. The total number of steps is $O(dN^2)$ per
exchange. Apply Proposition~\ref{prop:register80} at
accuracy one and Corollary~\ref{cor:jetselector80}.
\end{proof}

For bounded responses and a simple pole this gives an upper
parameter of order $(\log d)^2$, compared with the lower bound
of order $\log d$ in Proposition~\ref{prop:traveljet80}.
No assertion of equality in the distance estimate is needed.

\paragraph{A deterministic exchange with bounded responses.}
The unused half of the internal word can distinguish the
successive stages of the exchange. This avoids the additional steps needed for averaging.

\begin{proposition}\label{prop:clockwise80}
For the selectors of Proposition~\ref{prop:rotate80} there
are absolute constants $C_0,C_1$ such that at every
sufficiently large level and every copy count there is
a nonnegative sequential computation giving a comparison
with
\[
       \beta\le C_0\log_2 d,\qquad
       \max(\Gamma,\Gamma_{\rm net})\le C_1 .
\]
At any accuracy $n\ge1$ it can have $p_*=n$ and determinant
order $n s_0d^2$. Conversely for these selectors any
normalized comparison as in Proposition~\ref{prop:traveljet80}
with $p_*-n$ and $\Gamma_{\rm net}$ bounded requires
$\beta\gg\log d$, with the constant depending only on
the two bounds and the list size.
\end{proposition}
\begin{proof}
For a word of length $l=2^{J-1}$ define
\[
       T(b_1,\ldots,b_l)=(b_2,\ldots,b_l,1-b_1).
\]
Every orbit has length $2l$. Indeed $T^l$ complements every
binary coordinate, so $T^{2l}$ is the identity and $T^l$ has no fixed point.
Every proper divisor of $2l$ divides $l$ since $2l$ is a
power of two. On either half $T$ uses a bounded number of
primitive steps per position. First flip the leading binary coordinate by
the sum of the two off-diagonal units and then perform
the half rotation of Proposition~\ref{prop:rotate80}.

In the first phase use $2l$ stages. In the first $l$ of
them exchange the successive auxiliary binary coordinates of the first
half with the leading internal binary coordinate of that half and rotate
that internal half, exactly as in Proposition~\ref{prop:rotate80}.
Leave the first half alone for the remaining $l$ stages.
In \emph{every} stage apply $T$ to the second internal half.
These actions on disjoint halves commute as completed
operations. At the end only the first halves have been
exchanged, since $T^{2l}=I$. Repeat the phase with the
halves reversed. This gives the full exchange in $4l$
stages with a bounded number of steps per position per stage, hence
$O(dN)$ steps per exchange, $N=2l$. The parameter assertion
follows from Proposition~\ref{prop:register80}.

Fix a basis source scalar. As in Proposition~\ref{prop:mask80},
the nonnegative integer computation has a unique contributing
path. At the beginnings of the $2l$ stages of either phase
its internal words are pairwise distinct, since their
unused halves form a full orbit of $T$. The primitive
operations inside a stage may temporarily change both
halves, so distinctness at the beginnings alone needs
one more argument.

Across the entire phase there is a single bounded list
of possible internal test words for one stage. Indeed the
auxiliary place used in the exchange determines how
positions are paired, but the internal operation depends only
on the two binary values. Each rotation uses the same fixed
selector sum at every stage, and we include the possibilities
with no exchange. For a specified word and a place in
it, the initial segment before that place is a partial injection.
A visit there to a fixed directed entry forces the starting
internal word to be a preimage of its source coordinate.
There is at most one such word and thus at most one such
stage in the phase. Summing over the bounded list and its
bounded lengths, then over the two phases, gives an absolute
bound on visits per source scalar to each entry.

It follows that each response is $S$ times a diagonal
matrix of bounded counts, including upon repetition on
disjoint copies. Each net response sums at most $2q$
signed terms. In the triangular construction the active
value is unchanged under replacement of $x$ by $x^n$,
even with a test entry varied. Thus the same bounds hold
at every accuracy. The two order assertions follow from
Proposition~\ref{prop:register80} and
Corollaries~\ref{cor:singular80} and~\ref{cor:jetselector80}.
Finally Proposition~\ref{prop:cycle80} gives
\[
       q\beta(p_*-n+1)\Gamma_{\rm net}
                 \ge T_d/d^2\gg\log d ,
\]
as required.
\end{proof}

Thus the logarithmic parameter is sharp under these two bounds.
The construction gives no fixed parameter, and the converse
does not exclude unbounded pole excess or unbounded responses.

\paragraph{Discarding the directions of higher poles.}
The largest pole order can be misleading if only a small
part of the active space sees the higher poles. Put
$D_E=\dim E=s_0d^2$ and let
\[
 k=\operatorname{ord}\det H-nD_E,\qquad
 \widehat H=H\operatorname{diag}(x^{-n}I_E,I_{U_0}).
\]
By Corollary~\ref{cor:jetselector80}, $\widehat H$ is
regular and $k=\operatorname{ord}\det\widehat H\ge0$.

\begin{proposition}\label{prop:projectpole80}
In the setting of Proposition~\ref{prop:traveljet80},
let $a_i$ be the orders on a diagonal reduction of
$\widehat H$ over $\Q[[x]]$, so $\sum_i a_i=k$.
For each integer $r\ge0$ set
\[
          k_r=\sum_i\max(a_i-r,0).
\]
There is an orthogonal projection $\Pi$ on the real
active space of codimension at most $k_r$ such that
for every integer $h\ge0$,
\[
 q\beta(r+1)\max_{a<b}\|\Pi U_{ba}\|_{\rm op}
 \ \ge\
 h\left(1-\frac{k_r}{D_E}-\frac{(2q+1)^h}{d}\right).
\]
In particular if $k\le(1-\epsilon)D_E$ for fixed
$0<\epsilon\le1$, then $\beta\Gamma_{\rm net}\gg_\epsilon
\log d$ for fixed $q$ and sufficiently large $d$, regardless
of the largest pole order.
\end{proposition}
\begin{proof}
Choose a nonzero entry of smallest order, move it to the
first position and divide out its unit factor by a row
operation. Every other entry is divisible by the resulting
power of $x$, so invertible row and column operations clear
the rest of its row and column. Repetition gives the stated
diagonal reduction, with the sum of orders determined by
the determinant. Inverting gives
\[
 x^n L=\iota^{\mathsf T}\widehat H^{-1}
       =\sum_i x^{-a_i}u_i(x)v_i(x)^{\mathsf T}
\]
with regular vector series on the two sides of each
outer product. For each $i$ retain the coefficients of
$u_i$ of degrees $0\le j<a_i-r$. Let $\Pi$ project onto
the orthogonal complement of their joint span. At most
$k_r$ vectors were retained. Thus $\Pi x^nL$ has order
at least $-r$. In fact it suffices to remove the joint
column span of the coefficients of $x^nL$ below order
$-r$, which may have smaller dimension.

In the formula for $\Pi R_{jba}$ only the terms
$n\le t\le n+r$ can now occur. Each has rank at most
$s_0d\beta$, so after grouping directed moves we have
\[
 \sum_{a<b}\rank(\Pi U_{ba})\le qD_E\beta(r+1).
\]
For each active basis vector $v$ let $c$ and $i$ be the
internal coordinates of $v$ and $Sv$. Use
$\delta_a=\rho(c,a)$ as before and multiply the commutator
identity on the left by $\Pi$. Evaluating between $v$ and
$Sv$ gives on the left
\[
     (Sv)^{\mathsf T}\Pi(\Delta S-S\Delta)v
           =\rho(c,i)\|\Pi Sv\|^2 .
\]
This calculation does not commute the projection with
$\Delta$. Summing as in Proposition~\ref{prop:traveljet80}
bounds the sum of these nonnegative quantities above by
$\sum_{a<b}\|\Pi U_{ba}\|_*$.

The weights $\|\Pi Sv\|^2$ are at most one and sum to
$\rank\Pi\ge D_E-k_r$. There are at most
$s_0d(2q+1)^h$ active basis vectors at distance less than $h$, by the
ball count for each starting coordinate in each exchange.
The sum is therefore at least
$h(D_E-k_r-s_0d(2q+1)^h)$. Comparing with the rank bound
times the largest projected operator norm proves the
inequality. For the last assertion take $r=0$ and
$h=\lfloor\log_{2q+1}(\epsilon d/2)\rfloor$ and use
$\|\Pi U_{ba}\|_{\rm op}\le\Gamma_{\rm net}$.
\end{proof}

Thus for bounded parameter and bounded net responses, the
determinant excess must be at least $(1-o(1))D_E$ as
$d$ grows. The estimate still allows excess of that size
and does not bound the net responses of arbitrary comparisons.

\paragraph{Where must the poles occur?}
For an oriented undirected edge $e=(a,b)$, $a<b$, let
$\mathcal U_e(x)$ be the signed sum defining $U_{ba}$
in Proposition~\ref{prop:cycle80}, formed before taking
Laurent constants. Write $U_e=[x^0]\mathcal U_e(x)$.
Let $c_e$ and $r_e$ be the dimensions of the joint column
and row spans, respectively, of all its negative Laurent
coefficients. Put $b_e=\min(c_e,r_e)$, zero for a regular
matrix. These quantities are unchanged by the row changes
of Proposition~\ref{prop:traveljet80}, since cancellation
there occurs before taking coefficients.

\begin{proposition}\label{prop:polargraph80}
For the selector comparison of
Proposition~\ref{prop:traveljet80}, each negative Laurent
coefficient of the edge family is a circulation. Moreover
\[
 \frac{T_d}{d^2}\le
 \Gamma_{\rm net}\left(q\beta+\frac1{D_E}\sum_e b_e\right).
\]
For $A\ge0$ let $m_A$ count edges with $b_e>A s_0 d$.
For every positive integer $h$,
\[
 h\left(1-\frac{(2m_A+1)(2q+1)^h}{d}\right)
       \le q(\beta+A)\Gamma_{\rm net}.
\]
In particular for bounded parameter and bounded net responses,
$\sum_e b_e\gg D_E\log d$ and, for every fixed $A$,
$m_A\gg_A d$, with constants also depending on the bounds
and the list size.
\end{proposition}
\begin{proof}
Before taking coefficients the commutator has left side
$\Delta\iota^{\mathsf T}X-\iota^{\mathsf T}X\Delta$,
regular at zero. Taking a negative coefficient and choosing
$\Delta$ to project onto each vertex in turn proves the
circulation assertion. In particular no bridge can carry
a pole, by summing the vertex equations on one side.

Put $f_e=\rank_{\Q(x)}\mathcal U_e(x)$. The factors through
the positions of each type give $\sum_e f_e\le q\beta D_E$.
We claim
\[
                      \rank U_e\le f_e+b_e .
\]
Project off the joint polar column span on the left.
The resulting matrix is regular and has rank at most
$f_e$ over the rational function field. Its value at
zero has rank at most $f_e$ because every larger minor
vanishes identically. Restoring the removed space adds
at most $c_e$ to the rank. The projection can be taken
over $\Q$ by choosing a rational complement. Applying
the argument to the transpose gives the other bound.
The nuclear norm estimate in Proposition~\ref{prop:cycle80}
now proves the first inequality.

For the second, give the $m_A$ exceptional edges length
zero and every other edge length one. Write $\rho_A$ for
shortest distance with these lengths. In the distance
argument take $\delta_a=\rho_A(c,a)$ for starting vertex
$c$. Exceptional terms vanish and every other coefficient
has modulus at most one. Since there are at most $qd$
edges, the previous rank estimate gives
\[
 s_0\sum_{c,i}\rho_A(c,i)
 \le\sum_{e\ \mathrm{nonexceptional}}\|U_e\|_*
 \le q(\beta+A)D_E\Gamma_{\rm net}.
\]
At most $2m_A(2q+1)^h$ starting vertices are within
ordinary distance $h$ of an exceptional endpoint.
From any other start a path of length less than $h$
in the new distance cannot reach its first exceptional
edge. Thus at most $(2q+1)^h$ destinations are that close.
Counting the remaining ordered pairs gives the second
inequality. For the assertion about $m_A$, take $h$
fixed and greater than twice a uniform upper bound on
$q(\beta+A)\Gamma_{\rm net}$. Then
$2m_A+1\ge d/(2(2q+1)^h)$. The assertion about the sum
follows from $T_d/d^2\gg\log d$.
\end{proof}

In particular a large pole of the inverse confined to a
few net edges cannot suffice under these bounds. The
estimate permits poles distributed around many cycles.
Neither the circulation identities nor the rank estimate
above exclude that possibility.

\paragraph{Connected components and independent cycles.}
Call an edge polar if its signed matrix $\mathcal U_e$
has a pole. In the graph of polar edges put
$B_*=\{a:\deg a\ge3\}$. Degrees here
count undirected edges after grouping all indices.

\begin{proposition}\label{prop:polarbranch80}
Suppose $q,\beta,\Gamma_{\rm net}$ are bounded as $d$ grows.
For each fixed $A\ge0$, the edges with $b_e>A s_0d$
have a connected component with at least $c d^\eta$
vertices for some $c,\eta>0$ independent of $d$.
Moreover $|B_*|\gg d$, and any spanning forest of the
polar graph omits $\gg d$ polar edges.
\end{proposition}
\begin{proof}
Let $M$ be the largest size of a component of the
exceptional edges, counting isolated vertices as singletons.
After contraction each vertex has at most $2qM$ neighbors.
Thus at distance less than $h$ from any start in the
metric $\rho_A$ there are at most $M(2qM+1)^h$ original
vertices. Proposition~\ref{prop:polargraph80} bounds the
mean distance by $q(\beta+A)\Gamma_{\rm net}$. Choose
a fixed positive integer $h$ greater than twice a uniform
upper bound for this mean. At least half of all ordered
pairs are at distance less than $h$. Hence
\[
            d/2\le M(2qM+1)^h\le (2q+1)^h M^{h+1},
\]
which proves the first assertion.

For the second assertion, each nonisolated vertex of the
polar graph has degree at least two by the circulation
identities. Partition its edges into chains through
degree-two vertices, ending at vertices in $B_*$, and
cycles in components without such vertices. A chain can
return to the same endpoint. Orient each piece in traversal
order, negating the corresponding edge matrices when needed.
All edges on one piece have identical negative Laurent
coefficients by conservation at the interior vertices.

On each piece choose an edge $e_0$ of smallest rational
rank $f_{e_0}$. Replace $\mathcal U_e$ on that piece by
$\mathcal U_e-\mathcal U_{e_0}$. These differences are
regular, with rational ranks at most $2f_e$ and constants
of operator norm at most $2\Gamma_{\rm net}$. Leave the
nonpolar edges unchanged. For any potential constant on
$B_*$ the commutator sum is unchanged, since the sum of
successive potential differences along each piece is zero.
Consequently the sum of nuclear norms of the new constants
is at most $4q\beta D_E\Gamma_{\rm net}$, by specialization
of regular matrices and the bound on $\sum_e f_e$.

Identify all vertices in $B_*$ to a single point, making
no change if $B_*$ is empty. Distance from any vertex in
this quotient gives an allowed potential with differences
at most one on the original edges. The same distance
argument as in Proposition~\ref{prop:polargraph80} now
bounds the mean quotient distance over original pairs by
$4q\beta\Gamma_{\rm net}$. Outside the ordinary radius-$h$
neighborhood of $B_*$ a path of length less than $h$ cannot
use the identification. Therefore
\[
 h\left(1-\frac{(|B_*|+1)(2q+1)^h}{d}\right)
                         \le 4q\beta\Gamma_{\rm net}.
\]
Taking $h$ fixed and greater than twice a uniform bound on
the right gives $|B_*|\gg d$. Finally, on the nonisolated
vertices the sum of degrees minus twice the vertex count
is at least $|B_*|$. The edge count exceeds the size of a
spanning forest by at least $|B_*|/2$.
\end{proof}

\begin{corollary}\label{cor:polarspan80}
Let $t$ be the rational dimension of the span of the
principal parts of the $\mathcal U_e$, each viewed as
one matrix polynomial in $x^{-1}$ without constant term.
Then
\[
            T_d/d^2\le 2q^2\beta\Gamma_{\rm net}(1+t)^2 .
\]
\end{corollary}
\begin{proof}
Choose coordinates in this span and select $t$ edge
principal parts of maximum absolute determinant in these
coordinates. Write the principal part at $e$ as their
linear combination with coefficients $c_{ei}$. Replacing
one selected column by this vector shows $|c_{ei}|\le1$.
For each $i$ the coefficients across the edges form a
circulation by independence and the vertex identities.
Subtract from each $\mathcal U_e$ the same combination
of the selected full rational matrices. The differences
are regular and the commutator is unchanged for every
potential. For $t=0$ no subtraction is needed.

Each original edge has rational rank at most
$2q s_0d\beta$ since at most $2q$ directed entries
contribute. Each new constant therefore has rank at
most $(1+t)2q s_0d\beta$ and operator norm at most
$(1+t)\Gamma_{\rm net}$. Summing the resulting nuclear
norm bounds over at most $qd$ edges proves the inequality
by the distance argument.
\end{proof}

In particular bounded parameter and bounded net responses
require a span of dimension at least of order
$\sqrt{\log d}$. The subtractions above are used only
in the commutator identity. They need not arise from
another comparison of the same parameter.

\paragraph{Projection before specialization.}
A larger spanning family improves the coefficient bound
in the preceding subtraction. Projecting away its columns
before passing to $x=0$ also removes the rank loss of the
subtraction.

\begin{proposition}\label{prop:polargram80}
With $t$ as in Corollary~\ref{cor:polarspan80}, for each
positive integer $h$ one has
\[
 h\left(1-\frac{4q\beta t}{d}
            -\frac{(2q+1)^h}{d}\right)
       \le q\beta\Gamma_{\rm net}(1+\sqrt{2t}).
\]
Consequently bounded $q,\beta,\Gamma_{\rm net}$ require
$t\gg(\log d)^2$.
\end{proposition}
\begin{proof}
Write $z_e\in\Q^t$ for the coordinates of the principal
part at $e$. For $t>0$ select $2t$ edges, allowing
repetitions, maximizing
\[
            \det G_0,\qquad
            G_0=\sum_{i=1}^{2t}z_{e_i}z_{e_i}^{\mathsf T}.
\]
The maximum is positive by spanning. Put
$u_i=G_0^{-1/2}z_{e_i}$ and $v=G_0^{-1/2}z_e$ for any
edge $e$. Then $\sum_i u_i u_i^{\mathsf T}=I$ and
$\sum_i\|u_i\|^2=t$. Choose $i$ with $\|u_i\|^2\le1/2$.
Replacing that occurrence by $e$ gives
\[
 1\ge\det(I-u_i u_i^{\mathsf T}+vv^{\mathsf T})
 =(1-\|u_i\|^2)(1+\|v\|^2)+(u_i^{\mathsf T}v)^2 .
\]
The equality follows by expanding on the plane of the
two vectors, with the collinear case obtained directly.
Hence $\|v\|\le1$. The rational coefficients
$c_{ei}=z_{e_i}^{\mathsf T}G_0^{-1}z_e$ satisfy
\[
   z_e=\sum_i c_{ei}z_{e_i},\qquad
   \sum_i c_{ei}^2=\|v\|^2\le1,\qquad
   \sum_i|c_{ei}|\le\sqrt{2t}.
\]
Since each coefficient is a linear functional of $z_e$,
its values across edges form a circulation. Thus the
regular matrices
$\mathcal D_e=\mathcal U_e-\sum_i c_{ei}\mathcal U_{e_i}$
give the same commutator, and
$\|\mathcal D_e(0)\|_{\rm op}\le(1+\sqrt{2t})\Gamma_{\rm net}$.
For $t=0$ use the empty selection.

Take a column basis $Y(x)$ over $\Q(x)$ of the concatenated
selected matrices. Its column count $b$ is at most
$4q t s_0d\beta$ by the individual rational rank bound in
Corollary~\ref{cor:polarspan80}. Define
\[
       P(x)=I-Y(x)(Y(x)^{\mathsf T}Y(x))^{-1}Y(x)^{\mathsf T},
\]
using $I$ if $b=0$. For all sufficiently small positive
real $x$ a nonzero basis minor stays nonzero and the
matrix is an orthogonal projection of trace $D_E-b$.
Every entry is bounded there, so these rational functions
are regular at zero. By continuity $P(0)$ is an orthogonal
projection of the same trace. Over $\Q(x)$ we have
\[
                 P(x)\mathcal D_e(x)=P(x)\mathcal U_e(x).
\]
The left side is regular. The right side has rational rank
at most $f_e$, so the value of the left side at zero has
rank at most $f_e$ by minors. In particular we need no
estimate on the ranks of the individual constants removed
by subtraction.

Apply the projected distance argument of
Proposition~\ref{prop:projectpole80} with $P(0)$ and
the family $\mathcal D_e(0)$. The weighted distance sum
is at least $h(D_E-b-s_0d(2q+1)^h)$ and at most
$(1+\sqrt{2t})\Gamma_{\rm net}\sum_e f_e$.
Using $\sum_e f_e\le q\beta D_E$ proves the inequality.
If $4q\beta t/d>1/4$, the asserted growth follows already
from a linear lower bound. Otherwise take
$h=\lfloor\log_{2q+1}(d/4)\rfloor$ to obtain the result.
\end{proof}

The dimension here measures the variation of the principal
parts across edges. The number of independent cycles of
the graph alone does not give the same information.

\paragraph{Selecting edges by symmetric powers.}
There is no need to choose linear reconstruction coefficients
after taking roots of homogeneous polynomials. Instead the
projection itself produces a linear map on principal parts.

\begin{proposition}\label{prop:polarpower80}
For $t>0$ and each positive integer $k$, put
\[
 m=\dim\operatorname{span}\{z_e^{\otimes k}:e\text{ an edge}\}
                  \le \binom{t+k-1}{k},
\]
with the principal-part coordinates of
Proposition~\ref{prop:polargram80}. Then for every positive
integer $h$,
\[
 h\left(1-\frac{4q\beta m}{d}-\frac{(2q+1)^h}{d}\right)
 \le q\beta\Gamma_{\rm net}\big(1+(2m)^{1/(2k)}\big).
\]
Consequently for bounded $q,\beta,\Gamma_{\rm net}$,
\[
                    t\gg\frac{(\log d)^3}{\log\log d}.
\]
\end{proposition}
\begin{proof}
The dimension bound counts the monomials of degree $k$
in $t$ coordinates, since permuting the factors does not
alter the tensor entries. Apply the Gram determinant
selection of Proposition~\ref{prop:polargram80} to the
powers in coordinates on their span. The resulting $2m$
edges satisfy for every real linear functional $\ell$
on the original space
\[
 |\ell(z_e)|^k\le\sqrt{2m}\max_i|\ell(z_{e_i})|^k.
\]
Indeed apply $\ell^{\otimes k}$ to the expansion of the
power, whose coefficients have sum of absolute values at
most $\sqrt{2m}$. In particular the selected $z_{e_i}$
span the original space, since every functional annihilating
them vanishes on all $z_e$.

Form $P(x)$ from the selected rational matrices as in
Proposition~\ref{prop:polargram80}. It is regular and
$P(0)$ loses at most $4q m s_0d\beta$ dimensions. Since
$P(x)\mathcal U_{e_i}(x)=0$ and every principal part is
a linear combination of the selected ones, each
$P(x)\mathcal U_e(x)$ is regular. Its value $B_e$ at
zero has rank at most $f_e$. For a coordinate vector $z$
write $Z(x)$ for the principal part it represents and put
\[
             \Phi(z)=[x^0]P(x)Z(x).
\]
This is linear, and
\[
 B_e=P(0)U_e+\Phi(z_e),\qquad
 \Phi(z_{e_i})=-P(0)U_{e_i}.
\]
For unit vectors $u,v$ apply the power inequality to
$\ell(z)=u^{\mathsf T}\Phi(z)v$ and take the $k$th root.
Taking the supremum over $u,v$ bounds
$\|\Phi(z_e)\|_{\rm op}$ by
$(2m)^{1/(2k)}\Gamma_{\rm net}$. The family $\Phi(z_e)$
is a circulation by linearity. Hence the commutator for
$B_e$ is precisely the original one multiplied on the
left by $P(0)$. The projected distance argument with
$\sum_e f_e\le q\beta D_E$ proves the displayed inequality.

For the growth claim put $L=\log d$ with natural logarithms.
By Proposition~\ref{prop:polargram80} we may take $t>0$
for large $d$, and it suffices to treat $t\le L^3$.
Choose $k=\lfloor L/(8\log L)\rfloor$. Then
$m\le(t+k)^k\le (L^4)^k\le d^{1/2}$. Taking
$h=\lfloor\log_{2q+1}(d/4)\rfloor$ gives
$(2m)^{1/(2k)}\gg L$. On the other hand
\[
 (2m)^{1/k}\le 2\,\mathrm e\,(t+k)/k,
\]
since $\log(k!)\ge\int_1^k\log u\,du\ge k\log k-k$.
Thus $t+k\gg kL^2$, proving the claim.
\end{proof}

This argument uses the dimension of the span of the
actual powers. A smaller span strengthens the obstruction
even at fixed $t$. The bound still allows a family with
dimension comparable to the number of edges.

\paragraph{Deleting directions and edges.}
The obstruction persists on every fixed positive fraction
of the active space. One may also discard prescribed edges,
with a loss bounded by their rational ranks rather than by their pole orders.

\begin{proposition}\label{prop:polarrobust80}
Let $Q$ be any constant real orthogonal projection on $E$
and let $J_0$ be any set of undirected edges. Put
\[
 \epsilon_0=\frac{\rank Q-\sum_{e\in J_0} f_e}{D_E}.
\]
On the remaining edges let $z_e'$ be the principal parts
of $Q\mathcal U_e(x)$, viewed as vectors over $\R$. Write
$t'$ for their span dimension and $m_k'$ for the span
dimension of their $k$th tensor powers. For $h,k\ge1$,
\[
 h\left(\epsilon_0-\frac{4q\beta m_k'}d
                    -\frac{(2q+1)^h}d\right)
 \le q\beta\Gamma_{\rm net}\left(1+(2m_k')^{1/(2k)}\right).
\]
In particular, for bounded $q,\beta,\Gamma_{\rm net}$ and
$\epsilon_0\ge\epsilon>0$, uniformly over these choices,
\[
 t'\gg_\epsilon\frac{(\log d)^3}{\log\log d},
 \qquad
 m_k'\gg_\epsilon d
 \quad\text{for } k=\left\lceil\frac{\log d}{\log\log d}\right\rceil .
\]
\end{proposition}
\begin{proof}
Select $2m_k'$ remaining edges by the power argument of
Proposition~\ref{prop:polarpower80}, taking none for zero
span. Within the range of $Q$ project off the rational
column spaces of $Q\mathcal U_e(x)$ for both the selected
and the discarded edges. Explicitly, if $Y$ is a column
basis of their concatenation over $\R(x)$, put
\[
       P(x)=Q-Y(Y^{\mathsf T}Y)^{-1}Y^{\mathsf T}
\]
with the second term zero for an empty basis. As before
$P$ is regular at zero and
\[
 P(x)Q=P(x),\qquad
 \rank P(0)\ge \epsilon_0 D_E-4q\beta m_k's_0d.
\]
All discarded products $P\mathcal U_e$ vanish identically.
Every remaining product is regular, since its projected
principal part $z_e'$ is spanned by the selected ones
before applying $P$. For these edges,
\[
 [x^0]P\mathcal U_e=P(0)QU_e+[x^0]P z_e' .
\]
The last term is linear in $z_e'$ and has norm at most
$\Gamma_{\rm net}$ on selected edges. The power estimate
bounds it on all remaining edges by
$(2m_k')^{1/(2k)}\Gamma_{\rm net}$, also valid in the
zero-span case. Each specialized product has rank at most
$f_e$. Although deleting edges can break conservation,
we multiply the full rational commutator by $P(x)$
\emph{before} taking constants. Its left side is regular,
so its constant becomes $P(0)(\Delta S-S\Delta)$, and
the discarded edges contribute zero. The distance estimate
now gives the claimed inequality.

Take $L=\log d$ and $h=\lfloor\log_{2q+1}(\epsilon d/4)\rfloor$.
For $k=\lceil L/\log L\rceil$ one has $m_k'\le qd$ and
$(2m_k')^{1/(2k)}=O(\sqrt L)$. Since $h\gg L$, the
inequality forces $4q\beta m_k'/d\ge\epsilon/2$ for
sufficiently large $d$. For the bound on $t'$ use instead
$k=\lfloor L/(8\log L)\rfloor$. If $t'\le L^3$, then
$m_k'\le d^{1/2}$ as in Proposition~\ref{prop:polarpower80}.
Thus $(2m_k')^{1/k}\gg_\epsilon L^2$, and the same
binomial estimate gives $t'\gg_\epsilon kL^2$.
\end{proof}

The order of projection matters. For example, the orthogonal
projection onto $(1,x)^{\mathsf T}$ is
\[
          Q(x)=\frac1{1+x^2}
                  \begin{pmatrix}1&x\\x&x^2\end{pmatrix}.
\]
The column $\lambda x^{-1}e_2$ has zero constant, yet
$Q(x)\lambda x^{-1}e_2$ is regular with constant
$\lambda e_1$. Thus a varying preliminary projection can
remove a pole while introducing an arbitrarily large
constant. The example concerns the projection operation
alone. In the proposition the constant $Q$ preserves the
norm bound and the varying projection annihilates whole
selected products.

\paragraph{Independent columns and rows with prescribed multiplicities.}
Let $C_e$ and $R_e'$ denote the sets of columns and rows
of all negative coefficients of $\mathcal U_e$. For an
edge set $I$ write $c(I)$ and $r(I)$ for the respective
dimensions of their combined spans. Assign $f_e$ positions
to edge $e$, where $f_e$ is its rational rank as before.

\begin{proposition}\label{prop:polarmatch80}
Suppose $q,\beta,\Gamma_{\rm net}$ are bounded.
On a common set of positions one can select a column from
$C_e$ and a row from $R_e'$ per position of edge $e$, with
each family independent. For any positive integer $h$
the number of such positions can be taken at least
\[
 D_E\left(1-\frac{2(2q+1)^h}{d}
            -\frac{2q\beta\Gamma_{\rm net}}{h}\right),
\]
and hence at least $(1-O(1/\log d))D_E$ for large $d$.
The two choices within an edge need not use the same
coefficient or entry.
\end{proposition}
\begin{proof}
Partition the edges into $I,J,K$. Put $a=c(I)+\sum_{e\in K}f_e$
and $b=r(J)$. We first prove
\[
      a+b\ge D_E\left(1-\frac{2(2q+1)^h}{d}
                    -\frac{2q\beta\Gamma_{\rm net}}{h}\right).
\]
On the left project off the span of the columns from $I$,
then off the remaining rational column spaces from $K$,
as in Proposition~\ref{prop:polarrobust80}. Denote this
regular projection by $P(x)$, with $P=P(0)$ of codimension
at most $a$. On the right let $Q$ be the constant orthogonal
projection off the row span from $J$. Then
$P(x)\mathcal U_e(x)Q$ vanishes on $K$ and is regular
on $I,J$. Indeed for $I$ the first constant projection
annihilates the poles, and for $J$ the right projection
does so. Its value on $I,J$ is $P U_e Q$, of rank at
most $f_e$ and norm at most $\Gamma_{\rm net}$. Thus the
projected commutator $P(\Delta S-S\Delta)Q$ is represented
by matrices with total nuclear norm at most
$q\beta D_E\Gamma_{\rm net}$.

Fix $h\ge1$.
For each active basis vector $v$ starting at coordinate
$c$, choose $\delta_i=\min(h,\rho(c,i))$ and write
$T_v=\Delta S-S\Delta$, $w=Sv$. Then
$T_v v=\lambda_v w$, $T_v^{\mathsf T}w=\lambda_v v$,
where $\lambda_v$ is the truncated distance to the
destination. Since $T_v$ is a weighted permutation,
$\|T_v\|_{\rm op}\le h$. Write
\[
 Pw=\alpha w+y,\qquad Qv=\gamma v+z,\qquad
 y\perp w,\quad z\perp v .
\]
Orthogonality of the projections gives
$\alpha=\|Pw\|^2$, $\gamma=\|Qv\|^2$,
$\|y\|^2=\alpha(1-\alpha)$ and
$\|z\|^2=\gamma(1-\gamma)$. The two cross terms with
exactly one of $y,z$ vanish by the identities for $T_v$.
Consequently
\begin{align*}
 w^{\mathsf T}P T_v Qv
 &\ge \lambda_v\alpha\gamma
             -h\sqrt{\alpha\gamma(1-\alpha)(1-\gamma)}\\
 &\ge \tfrac h2(\alpha+\gamma-1)-(h-\lambda_v).
\end{align*}
For the last step bound the square root by the arithmetic
mean of $\alpha\gamma$ and $(1-\alpha)(1-\gamma)$ and use
$\alpha\gamma\le1$. This keeps the diagonal contribution
even when the two projections discard overlapping directions.

Summing over $v$ gives $\sum_v\alpha=\rank P$ and
$\sum_v\gamma=\rank Q$. At most $s_0d(2q+1)^h$ distances
are less than $h$. The sum of the left sides is bounded
above by the total nuclear norm as in
Proposition~\ref{prop:traveljet80}, so
\[
 \tfrac h2(D_E-a-b)-h s_0 d(2q+1)^h
                    \le q\beta D_E\Gamma_{\rm net}.
\]
This proves the claim, with the asymptotic form following
from $h=\lfloor\frac12\log_{2q+1}d\rfloor$ for large $d$.

We give the selection details. For a finite list of sets
of vectors indexed by positions, the largest size of an
independent partial selection is
\[
           \min_{A}\big(\dim\langle A\rangle+
                                \#\{\text{positions outside }A\}\big),
\]
where $\langle A\rangle$ spans all options in positions of $A$.
The upper bound follows by counting. For a full selection
it suffices that $\dim\langle A\rangle\ge|A|$ for every set $A$ of positions.
Indeed induct on the number of positions. If a nonempty proper
set attains equality, first solve there and then in the
quotient by its span, where the condition follows by
adjoining that set. Otherwise
$\dim\langle A\rangle\ge|A|+1$ for every nonempty proper set $A$
of positions; choose a nonzero option in
one position and quotient by its line, so that the condition
holds for the remaining positions. This also proves the one-position
case directly. For a partial selection add to every position
the same basis of a new space of dimension the number of
positions minus the displayed minimum. The full criterion now
holds, and discarding the new basis vectors proves the formula.

For simultaneous selection represent each position by a formal
linear combination of its options with independent variables,
using separate variables on the two sides. Over the field
of rational functions a subset is independent exactly when
it admits independent representatives, by multilinearity
of minors and distinctness of the monomials. Write $r_1,r_2$
for these two vector ranks on the position set $\mathcal S$.
The largest common independent size equals
\[
           \min_{A\subseteq\mathcal S}
                  \big(r_1(A)+r_2(\mathcal S\setminus A)\big).
\]
For completeness, take a largest common independent set $B$.
Start at outside positions addable to $B$ on side one, aiming
for outside positions addable on side two. Draw arrows from
inside to outside for valid single replacements on side
one, and from outside to inside for replacements on side
two. A shortest path $y_0,x_1,y_1,\ldots,x_l,y_l$ with
$y_i$ outside and $x_i$ inside would enlarge $B$ by
exchanging all the indicated positions. Indeed on side one
$y_0$ lies outside the span and the other $y_i$ are in
it, since otherwise the path could start later. Their
coefficients on $x_i$ are nonzero and those on $x_j$
for $j<i$ vanish by absence of shortcuts. This gives
an invertible triangular replacement matrix. On side two
read the path backwards. The length-zero case is direct.
Thus no such path exists. For the reachable set $W$,
outside positions in its complement lie in the side-one span
of $B\setminus W$, since any nonzero coefficient on a
reachable member would give an arrow. Likewise outside
positions in $W$ lie in the side-two span of $B\cap W$.
Taking $A=\mathcal S\setminus W$ proves equality, the
reverse bound following by counting.

Finally apply the partial selection formula within $A$
and its complement. Let $I,J$ be the edges represented
in the respective minimizing subsets of positions. If an edge
occurs in both, retain it only in $I$ for the dimension
estimate. All positions of every remaining unrepresented edge
in $K$ contribute to the outside counts. Hence the sum
of the two ranks is at least $c(I)+r(J)+\sum_{e\in K}f_e$.
The partition inequality therefore gives the claimed common size.
\end{proof}

\paragraph{Pairing directions within one coefficient.}
Write $Z_{e,j}=[x^{-j}]\mathcal U_e(x)$ for $j\ge1$,
retaining only the nonzero matrices. Let
\[
       M_h=D_E\left(1-\frac{2(2q+1)^h}{d}
                          -\frac{2q\beta\Gamma_{\rm net}}h\right).
\]
For a set $K$ of edges put $f(K)=\sum_{e\in K}f_e$.

\begin{proposition}\label{prop:pairedterms80}
Fix any finite rational rank-one expansion of each $Z_{e,j}$.
Call a selection of summands $u_i v_i^{\mathsf T}$ independent
on both sides if the $u_i$ are independent and so are the $v_i$.
For every positive integer $h$ the following conclusions hold.
\begin{enumerate}
\item Outside any prescribed edge set $K$ one can select at
least $M_h-f(K)$ summands independent on both sides.
\item With at most $f_e$ summands from each edge one can
select at least $M_h/3$ summands independent on both sides.
\item The rational span of the matrices $Z_{e,j}$ outside
$K$ contains a matrix of rank at least $(M_h-f(K))/2$.
\end{enumerate}
\end{proposition}
\begin{proof}
We use the following consequence of the two projections
in Proposition~\ref{prop:polarmatch80}. Let $P_0,Q_0$ be
constant orthogonal projections of codimensions $a_0,b_0$
such that
\[
          P_0 Z_{e,j} Q_0=0\qquad(e\notin K,\ j\ge1).
\]
Then $a_0+b_0+f(K)\ge M_h$. Indeed within the range of
$P_0$ project off the rational columns of
$P_0\mathcal U_e(x)Q_0$ for $e\in K$, losing at most
$f(K)$ further dimensions. For every remaining edge the
two constant projections together already give a regular
product. Thus the varying projection specializes on that
product without any contribution from negative powers.
The two-sided distance estimate applies with losses at
most $a_0+f(K)$ and $b_0$.

Partition the summands outside $K$ arbitrarily into two
sets. Project off the left factors in the first set and
the right factors in the second. Every remaining coefficient
is killed term by term, so the two span dimensions sum to
at least $M_h-f(K)$. The common independence formula proved
in Proposition~\ref{prop:polarmatch80}, now on the summands
with their given left and right vectors, proves the first
assertion.

For the second, take a selection maximal under inclusion
subject to independence on both sides and the edge limits.
Let its size be $m$ and take $K$ to consist of the edges
whose limits are attained. Then $f(K)\le m$. On any
other edge each summand has its left factor in the selected
left span or its right factor in the selected right span.
Otherwise it could be added. Projecting off these two
spans gives $M_h\le 2m+f(K)\le3m$.

For the last assertion take a matrix $A$ of maximum rank
$r$ in the indicated rational span. Every matrix $Z$ of
that span sends $\ker A$ into $\operatorname{im} A$.
Indeed take rational bases making $A$ an identity block
and zeros elsewhere. Each minor of $A+yZ$ bordering the
identity block by one row and one column vanishes for
every rational $y$, hence identically. Its linear coefficient
is the corresponding entry of the complementary block of
$Z$. The full-rank case needs no minors. Projecting onto
$\ker A$ on the right and off $\operatorname{im}A$ on
the left gives $M_h\le 2r+f(K)$.
\end{proof}

For an expansion obtained by taking a column basis of each
coefficient, the left factors are actual columns and the
right factors form a basis of its row space. One can then
replace the selected right factors by actual rows of their
respective coefficients while preserving independence.
Indeed expand a nonzero minor of the selected right factors
multilinearly in those rows. Some term is nonzero.
Thus the quota bound pairs actual columns and rows within
the same coefficient. The assertion about the rational
span uses the intact coefficients and does not require
independent control of the weights of their summands.

\paragraph{Matrix weights on the intact coefficients.}
The factor two in the last rank estimate can be removed
if the weights of the coefficients are matrices. The
normalization is by their common size.

\begin{proposition}\label{prop:polarblow80}
For any set $K$ of deleted edges there is a positive integer
$b\le D_E+1$ and there are rational $b$ by $b$ matrices
$T_{e,j}$ such that
\[
 \frac1b\rank\left(\sum_{e\notin K,\ j\ge1}
                      Z_{e,j}\otimes T_{e,j}\right)
                  \ge M_h-f(K)
                   \qquad(h\ge1).
\]
In particular for bounded $q,\beta,\Gamma_{\rm net}$ and
$f(K)=o(D_E)$ the normalized rank is $(1-o(1))D_E$.
\end{proposition}
\begin{proof}
Let $\mathcal B$ be the rational span of the remaining
coefficients and write $\mathcal B U$ for the span of
their images of a rational subspace $U\subseteq E$.
Set
\[
       r=D_E-\max_{U\subseteq E}
                    \big(\dim U-\dim\mathcal B U\big).
\]
For each $U$, project on the right onto $U$ and on the
left onto the orthogonal complement of $\mathcal B U$,
extending scalars to the reals for the distance estimate.
These projections kill every remaining coefficient between
them. Their codimensions sum to $D_E-\dim U+\dim\mathcal B U$.
The compression inequality in the proof of
Proposition~\ref{prop:pairedterms80} gives $r\ge M_h-f(K)$
simultaneously for all $h$.

We use the matrix space theorem of Ivanyos, Qiao and
Subrahmanyam \cite[Definition~1.1, p.~2, and Theorem~1.5,
p.~7]{IQS80}. In their terminology a $c$-shrunk subspace
satisfies $\dim\mathcal B U\le\dim U-c$, so the integer
above is their noncommutative rank. We apply the theorem to the square
matrix space of size $D_E$ over the infinite field $\Q$,
which satisfies the field size hypothesis. A rational basis
can be selected from the finite list of nonzero coefficients.
The theorem supplies an element of rank $rb$ in
$\mathcal B\otimes M_b(\Q)$ for some $1\le b\le r+1$.
Writing this element in the selected basis and assigning
zero weights to the other coefficients gives the assertion.
For the zero space simply take $b=1$ and zero weights.

To check the normalization directly, every such weighted
sum sends $U\otimes\Q^b$ into $(\mathcal B U)\otimes\Q^b$.
Taking a maximizing $U$ gives rank at most $rb$, even if
the weights are chosen independently for every coefficient.
Thus the supplied normalized rank is optimal. The last
claim follows by taking $h=\lfloor\frac12\log_{2q+1}d\rfloor$.
\end{proof}

This construction allows noncommuting weights across
different Laurent orders and edges. It does not realize
the same rank by a scalar specialization of the original
rational matrices or give a new comparison at fixed parameter.

\paragraph{A rank gap for actual Laurent coefficients.}
The distinction between scalar and matrix weights persists
even for logarithmic parameter. We first explain how to insert
negative powers without changing the constant responses.

\begin{lemma}\label{lem:insertpole80}
Start with a sequential exchange computation and append
finitely many computations whose final vectors vanish at the
given tests. Add their final vectors to the exchange with scalar
weights $x^{-j}$, $1\le j\le p$. The resulting comparison
at accuracy one has the same constant responses and
$p_*\le p+1$. If a net coefficient of order $-p$ is nonzero,
then $p_*=p+1$. For the rotation selectors, any prescribed
rational net circulations at orders $-1,\ldots,-p$ are
possible at additional parameter $O(pd^2\log d)$.
\end{lemma}
\begin{proof}
Pool the steps as in Proposition~\ref{prop:register80},
storing $x$ times each intermediate vector. Use the
negative powers only in the final mixtures. If
$u$ denotes the active source vector, $y$ the scaled stored vectors
and $z$ the final vector, the equations have the form
\[
 y=Ty+xBu,\qquad
 x^{p+1}z=\sum_{j=0}^p x^{p-j}(C_j y+xD_j u),
\]
where $T$ is strictly block lower triangular, and the
coefficients of the final vectors act on positions alone. Thus the rows
are admissible and solving the left system divides by
$x^{p+1}$ only at the end. Normalization cannot increase
the pole order. The active value is exactly the exchange
and all unused values are $O(x)$. The derivative calculation
of Proposition~\ref{prop:cycle80} gives the original response
plus the weighted derivatives of the added computations,
so the constants are unchanged. Since $P_{ja}V=O(x)$
on moving types by Proposition~\ref{prop:traveljet80},
a nonzero term of order $-p$ requires $p_*\ge p+1$.

For each prescribed net circulation assign its edge value
to one directed entry on that edge, negating it if the
direction is reversed, with all others zero. The resulting
directed circulation is realized by the vanishing expressions
in Proposition~\ref{prop:allcycles80}. Apply its step count
separately at each order.
\end{proof}

\begin{proposition}\label{prop:skewpole80}
For the selectors of Proposition~\ref{prop:rotate80} and
a copy count divisible by three, there are comparisons
with $\beta=O(\log d)$, bounded $\Gamma,\Gamma_{\rm net}$,
accuracy one and $p_*=4$ for which the maximum scalar rank
of the span of all $Z_{e,j}$ is $2D_E/3$, whereas the
normalized rank in Proposition~\ref{prop:polarblow80}
is $D_E$, already with weights of size two.
\end{proposition}
\begin{proof}
Put $P=\sigma_1$, $Q=\sigma_J$ and $W=(QP)^4$.
As in Proposition~\ref{prop:cycle80}, $W-I$ vanishes,
and its net derivatives are diagonal matrices of signed
edge traversal counts. We require some nonzero count at
every internal coordinate. Let $T$ range over the eight
independent choices of flipping the first binary coordinate of either
half and the third binary coordinate of the first half. These operations
have bounded length by the swaps $\sigma_1,\ldots,\sigma_m$ and $Q$, choosing
$m\ge2$ in Proposition~\ref{prop:selector61} from the
outset. For any initial word $c$ some $Tc$ has unequal
leading binary coordinates in each half and different third binary coordinates between
the halves. Its eight-step walk is simple by the proof of
Proposition~\ref{prop:cycle80}.

Consider the vanishing operator
\[
                 Z=\sum_T \xi_T T(W-I)T .
\]
Derivatives of the outer operations vanish in this expression
because $W-I=0$. The remaining net derivatives $D_e$ are
diagonal. For every $c$ there is an edge $e$ for which
$(D_e)_{cc}$ is a nonzero linear form in the $\xi_T$,
by the simple walk just found. Choose rational $\xi_T$
so that one such form for each $c$ is nonzero. This is
possible since a finite product of nonzero linear forms
is nonzero and a nonzero polynomial over $\Q$ cannot
vanish on every rational tuple, by induction on the number
of variables. For the same reason some rational combination
$D=\sum_e t_e D_e$ is invertible.

There are $s_0d$ active positions. Partition them into triples
and let $A_1,A_2,A_3$ repeat on each triple the three
skew units $E_{12}-E_{21},E_{13}-E_{31},E_{23}-E_{32}$
of size three. Start with Proposition~\ref{prop:clockwise80}.
Compute $Z$ on every active source position and add the term
\[
                 \sum_{j=1}^3 x^{-j}(A_j\otimes Z)u .
\]
Only a bounded number of extra steps per position is needed.
Lemma~\ref{lem:insertpole80} gives $Z_{e,j}=A_j\otimes D_e$
and $p_*=4$, leaving the constant responses unchanged.
On each internal coordinate and triple every scalar
combination is skew of size three, hence singular by
transposition of the determinant. Rank $2D_E/3$ is
attained by $A_1\otimes D$.

For matrix weights use $t_e$ times $I_2$,
$B=\operatorname{diag}(1,-1)$ and
$C=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$
at orders one, two and three respectively. Up to a nonzero
diagonal factor from $D$, each resulting block is
\[
           \begin{pmatrix}0&I_2&B\\-I_2&0&C\\-B&-C&0\end{pmatrix}.
\]
A kernel vector $(v_1,v_2,v_3)$ satisfies $v_2=-Bv_3$,
$v_1=Cv_3$ and $(CB-BC)v_3=0$. The last matrix is
invertible, proving full normalized rank.
\end{proof}

The example uses growing parameter and inserted vanishing terms.
It prevents a general passage from full normalized rank to
full scalar rank on the basis of the Laurent representation
alone. It gives no fixed-parameter comparison.

\paragraph{Approaching the factor two.}
The exterior multiplication example of Derksen and Makam
\cite[Theorem~1.15, p.~4]{DM80} has a rank ratio tending
to two. We realize their matrix spaces within the polar
coefficients and give explicit rational weights to check
the normalization.

\begin{proposition}\label{prop:wedgepole80}
Let $k\ge1$, $n_0=2k+1$ and $b_0=\binom{n_0}{k}$.
For the selectors of Proposition~\ref{prop:rotate80}
and a copy count divisible by $b_0$, there are comparisons
at accuracy one with
\[
  \beta=O(\log d),\qquad
  \max(\Gamma,\Gamma_{\rm net})=O(1),\qquad p_*=2k+2
\]
for which the maximum scalar rank of the coefficient span
is $D_E(k+1)/(2k+1)$ and the maximum normalized rank with
matrix weights is $D_E$. The implicit constants are
independent of $k$.
\end{proposition}
\begin{proof}
Write $V_0=\Q^{n_0}$ with its ordered standard basis.
On blocks of $b_0$ active positions use the matrices
\[
      L_i:\bigwedge^k V_0\longrightarrow\bigwedge^{k+1}V_0,
          \qquad y\longmapsto e_i\wedge y .
\]
The increasing subset bases on both sides have size $b_0$.
Let $A_i$ repeat $L_i$ on all blocks. In the construction
of Proposition~\ref{prop:skewpole80} use the same vanishing
operator $Z$ and replace the three added terms by
\[
               \sum_{i=1}^{n_0}x^{-i}(A_i\otimes Z)u .
\]
All terms reuse the same stored results of $Z$ on the
source positions. Only the rational coefficients of the final
mixtures change, so the number of test applications per
position is independent of $k$ beyond the original exchange
weight. This counts applications, without bounding the
degrees of the coefficients. Lemma~\ref{lem:insertpole80}
gives $Z_{e,i}=A_i\otimes D_e$ with the same diagonal
matrices as before, some combination $D=\sum_e t_e D_e$
invertible, and the asserted pole order since
$A_{n_0}\ne0$.

On each block and internal coordinate a scalar combination
is exterior multiplication by a vector. For a nonzero
vector choose a basis starting with it. The images of
the $k$-subsets omitting it are independent and all other
images vanish. Thus the maximum rank fraction is
$\binom{2k}{k}/b_0=(k+1)/(2k+1)$, attained throughout
by $A_1\otimes D$.

For the matrix weights use a space with basis $f_T$
indexed by all subsets of $\{1,\ldots,n_0\}$. Put
\[
 C_i f_T=(-1)^{|\{j\in T:j<i\}|}f_{T\mathbin{\triangle}\{i\}} .
\]
These signed permutations square to the identity and
anticommute for distinct indices, since toggling the smaller
index changes precisely the sign of the larger one.
For $S=\{i_1<\cdots<i_s\}$ put $C_S=C_{i_1}\cdots C_{i_s}$
with empty product the identity. In the block map
$\sum_i L_i\otimes C_i$, change basis on the source copy
indexed by $S$ by $C_S$ and on the target copy indexed
by $T$ by $C_T$. For $T=S\cup\{i\}$ with $i\notin S$,
\[
 C_i C_S=(-1)^{|\{j\in S:j<i\}|} C_T .
\]
The sign cancels the exterior sign. The transformed map
is therefore the unsigned inclusion matrix between the
two middle subset levels tensored with the identity.

To check invertibility, let $U_s$ send an $s$-subset to
the sum of its one-element extensions, using orthonormal
subset bases. Counting the diagonal terms and the terms
that replace one element by another gives
\[
 U_s^{\mathsf T}U_s-U_{s-1}U_{s-1}^{\mathsf T}
                      =(n_0-2s)I .
\]
Indeed the diagonal counts are $n_0-s$ and $s$, and
each single replacement occurs once on either side.
At $s=k$ the difference is $I$, proving injectivity and
hence bijectivity since the two levels have equal size.
Taking weights $t_e C_i$ now gives invertible blocks on
every internal coordinate, proving the normalized rank
claim.
\end{proof}

Thus no uniform scalar fraction greater than one half
follows from full normalized rank for these realizations.
Approaching one half here uses growing pole orders and
suitable copy counts. The parameters also grow with the level.

\paragraph{Keeping the pole order fixed.}
Instead of separating the exterior multiplications by
Laurent order, we can separate them by the edges visited
during a computation.

\begin{proposition}\label{prop:fixedwedge80}
For the rotation selectors, at every sufficiently large
level and every positive copy count there are comparisons
at accuracy one with
\[
 \beta=O(\log d),\qquad p_*=2,\qquad
 \max(\Gamma,\Gamma_{\rm net})=O(1)
\]
whose only possible negative order in the signed edge
matrices is $-1$. The maximum normalized rank with matrix
weights on these residues is $D_E$, whereas the maximum
scalar rank is
\[
                   \left(\tfrac12+O(1/\log d)\right)D_E .
\]
The constants are uniform in the copy count.
\end{proposition}
\begin{proof}
Put $N=\log_2 d$, and let $T$ be the complemented rotation
on the first half in Proposition~\ref{prop:clockwise80},
acting trivially on the second. Each orbit has length $N$.
Let $\mathcal F$ consist of the eight flips of binary coordinates, including
the identity, in Proposition~\ref{prop:skewpole80}. Use
$W=(\sigma_J\sigma_1)^4$ as there and set
\[
 B_{s,F}=T^{N-s}F(W-I)FT^s,\qquad
             0\le s<N,\quad F\in\mathcal F .
\]
These operators vanish. Their derivatives under the
signed edge variations are diagonal, since only the
middle word contributes and the outside factors are
inverse permutations at the specified tests. For each
internal coordinate $c$ denote by $v_{s,F}(c)$ the vector
over undirected edges of the corresponding diagonal entries.
It counts signed traversals of the walk starting at $FT^sc$.

\proofstep{Independent walks}
For each $s$ choose a flip making the walk simple, as in
Proposition~\ref{prop:skewpole80}. At least $N/8$ distinct
starting points result, since for each flip a given point
has at most one preimage among the $T^sc$. The group
generated by the two involutions $\sigma_1,\sigma_J$
has orbits of size at most eight. Indeed every group word
is a power of their product or such a power followed by
one involution, and the product has fourth power one.
Hence at least $N/64$ different orbits occur. Walks from
different orbits have disjoint edge supports, and a simple
walk here has a nonzero signed count. Thus for every $c$
the vectors $v_{s,F}(c)$ span at least $N/64$ dimensions.

Choose $k=\lfloor N/256\rfloor$ and $n_0=2k+1\le N/64$
for large $N$. There are rational numbers $\lambda_{i,s,F}$
such that for every $c$ the $n_0$ vectors
\[
       v_i(c)=\sum_{s,F}\lambda_{i,s,F}v_{s,F}(c)
                         \qquad(1\le i\le n_0)
\]
are independent. Indeed for each $c$ some maximal minor
is a nonzero polynomial in the coefficients by the span
bound. Make the product of these finitely many minors
nonzero over $\Q$.

\proofstep{Estimate and residues}
Write $m_0=s_0d$ for the number of active positions. Use the
matrices $A_i$ of Proposition~\ref{prop:wedgepole80} on
all complete blocks of $b_0=\binom{n_0}{k}$ positions. On the
remaining $r_0<b_0$ positions let $A_1$ be the identity and
the other $A_i$ zero. To the exchange of
Proposition~\ref{prop:clockwise80} add
\[
 x^{-1}\sum_{s,F}\left(\sum_i\lambda_{i,s,F} A_i\right)
                         \otimes B_{s,F}
\]
as an operator on the active source vectors. To bound the weight,
first save the successive powers $T^s$ applied in every
position. For each $s$ apply the eight middle expressions
$F(W-I)F$ and take the indicated mixtures over positions, obtaining
a vector array $y_s$. To form the outside powers, start
with $z=0$ and in increasing order of $s$ replace $z$
by $T(z+y_s)$, acting in every position. The result is
$\sum_s T^{N-s}y_s$. This identity holds also when
a test entry varies. The total is $O(m_0N)$ primitive
steps since $T$ and the middle expressions require a bounded number of
steps per position and all mixtures over positions are free. Apply
$x^{-1}$ only in the final vectors. Thus the parameter is
$O(N)$, and Lemma~\ref{lem:insertpole80} leaves the
constant responses unchanged. The residue on edge $e$
restricted to coordinate $c$ is
\[
                 \sum_i v_i(c)_e A_i .
\]
These residues are not all zero by independence, so
$p_*=2$.

\proofstep{One choice of weights for all coordinates}
At each fixed $c$ arbitrary combinations of the $A_i$
can be realized by scalar edge weights, by the row rank
of $(v_i(c)_e)_{i,e}$. The same holds entrywise for
matrix weights. With the weight size of
Proposition~\ref{prop:wedgepole80}, prescribe its signed
permutations $C_i$ at that coordinate. This makes the
weighted block invertible, also on the remaining positions
since $C_1$ is invertible. Thus its determinant is a
nonzero polynomial in the edge weights. Taking the product
over $c$ gives a single rational choice yielding full rank
simultaneously.

For scalar weights choose the coefficient of $A_1$ nonzero
at all coordinates, again by a finite product of nonzero
linear forms. This attains the maximum on every complete
block and the remaining positions. The rank fraction is exactly
\[
       \left(1-\frac{r_0}{m_0}\right)\frac{k+1}{2k+1}
                       +\frac{r_0}{m_0}.
\]
Since $r_0/m_0\le 2^{n_0}/2^N$, this proves the estimate.
\end{proof}

Thus the rank gap can persist with a single exchange
copy count fixed in advance and inverse pole order two.
The parameter still grows logarithmically. The construction
uses arbitrary rational mixtures over positions and gives no bound
on their coefficient heights.

\paragraph{Bounds on the coefficients.}
The mixtures used to construct the example can be taken
from a fixed finite set. The weights that realize its ranks
serve a different purpose and admit separate bounds.

\begin{proposition}\label{prop:gridwedge80}
In Proposition~\ref{prop:fixedwedge80} one can take all
$\lambda_{i,s,F}$ and all entries of $\sum_i\lambda_{i,s,F}A_i$
to be integers of absolute value less than $2^{256}$.
The scalar and matrix ranks can then be attained by integer
edge weights with entries of absolute value at most $64N$.
Moreover the matrix weights can instead have entries in
$\{0,1,-1\}$ if their size is increased by a factor $O(N)$.
\end{proposition}
\begin{proof}
Choose the $\lambda_{i,s,F}$ independently and uniformly
from $\{0,\ldots,H-1\}$ with $H=2^{256}$. For fixed $c$
and $i$, condition on the preceding vectors $v_j(c)$,
$j<i$. The linear map sending the new coefficient array
to $v_i(c)$ modulo their span has rank at least
\[
       N/64-(i-1)\ge N/128 .
\]
Choose that many independent columns. Conditional on all
other coordinates, at most one assignment to these columns
puts $v_i(c)$ in the preceding span. Thus the probability
of any failure is at most
$2^N n_0 H^{-N/128}=n_0 2^{-N}<1$.
Different exterior units have disjoint entry supports,
since a pair of incident subsets determines its added
element. Only $A_1$ acts on the remaining positions. This
proves the bound on the entries of $\sum_i\lambda_{i,s,F}A_i$.

For a fixed edge $e$, at most $64N$ coordinates $c$ have
any $v_i(c)_e\ne0$. Indeed $FT^sc$ must lie in the orbit
of an endpoint under the two involutions. This orbit has
size at most eight and each of the $8N$ maps $FT^s$ is
bijective. Thus $\prod_c\sum_e v_1(c)_e y_e$ is a nonzero
polynomial of degree at most $64N$ in each scalar weight.
It is nonzero somewhere on the grid $\{0,\ldots,64N\}$
in each variable. Here and below the grid assertion follows
by induction on the number of variables, applying the
univariate root bound to the last variable. This gives the
required scalar weights.

For matrix weights put $T_e=\sum_j y_{ej}C_j$ with the
signed permutations of Proposition~\ref{prop:wedgepole80}.
At coordinate $c$ set
\[
             B(c)_{ij}=\sum_e v_i(c)_e y_{ej}.
\]
Each determinant $\det B(c)$ is a nonzero polynomial since
the vectors $v_i(c)$ are independent. Each variable affects
only one column, so the product of these determinants
has degree at most $64N$ in each variable. Choose the same
integer grid as before. On a complete block of positions the weighted
matrix is $\sum_j L_{B(c)e_j}\otimes C_j$, where $L_u$
is exterior multiplication by $u$. It is invertible because
\[
 L_{B(c)e_j}=(\bigwedge^{k+1}B(c))L_j
                                (\bigwedge^k B(c))^{-1}.
\]
On the remaining positions $\sum_j B(c)_{1j} C_j$ squares to
$(\sum_j B(c)_{1j}^2)I$, nonzero by reality and invertibility.
The supports of the $C_j$ are disjoint since the toggled binary coordinate
is determined by the two subset indices. Hence the entry
bound on $T_e$ is the grid bound.

For the last assertion use the product of all determinants
and all polynomials $\sum_j B(c)_{1j}^2$. This product is
nonzero by the preceding construction and has individual
degrees at most $192N$. Choose a power of two $b$ with
$192N<b\le384N$. The $b$ complex roots of $z^b=-1$ give
a grid on which the product is nonzero at some tuple.
Write its entries as $\zeta^{a_{ej}}$, where
$\zeta=\exp(\pi\mathrm i/b)$ and all exponents are odd.
The product remains nonzero upon replacing $\zeta$ by any
other root of $z^b=-1$. Indeed $z^b+1$ is irreducible
over $\Q$. After translation by one it is monic with
all lower coefficients even by repeated squaring modulo
two, and constant term two. Any nontrivial monic integral
factorization would reduce to two positive powers of $z$
modulo two, making the constant divisible by four.
Clearing denominators gives the same conclusion for
rational factorizations, since a product of primitive
integer polynomials is primitive by reduction modulo
each prime.

Let $R$ shift the $b$ basis vectors cyclically with a minus
sign on return. Its first basis vector is cyclic and
$R^b=-I$, so its eigenvalues are exactly those $b$ distinct
roots. Use weights $\sum_j C_j\otimes R^{a_{ej}}$.
Diagonalizing $R$ gives the preceding invertible blocks
for each root, with the extra polynomial factors ensuring
invertibility on the remaining positions over $\mathbb C$.
The enlarged weights have entries $0,\pm1$ by disjointness
of supports. This proves full normalized rank over $\Q$.
\end{proof}

With $H=2^{256}$ one can also bound the residue norms after a common scaling.
For fixed $c,e$ at most $64$ pairs $(s,F)$ contribute,
since for each $F$ the $N$ orbit points are distinct.
Each signed count has absolute value at most eight, so
$|v_i(c)_e|\le512H$. The $A_i$ have operator norm at most
one. Dividing the entire vanishing correction by $512H n_0$
therefore makes every residue have norm at most one and
preserves both ranks. This last option uses a denominator
depending on the level.

\paragraph{Binary scalar weights.}
In fact one scalar choice can be fixed before choosing
most of the mixture coefficients. This also handles the
positions outside the complete exterior blocks.

\begin{corollary}\label{cor:binarywedge80}
In Proposition~\ref{prop:gridwedge80} the scalar maximum
can be attained with edge weights $y_e\in\{0,1\}$.
The bounds on the mixture coefficients and the two matrix
weight options hold for the same realization.
\end{corollary}
\begin{proof}
Use the orbits of $P=\sigma_1$ and $Q=\sigma_J$ on the
internal words. On each orbit of size eight choose one
undirected edge of its alternating eight-step walk and
give it weight one. Give all other edges weight zero.
Indeed the group generated by $P,Q$ has at most eight
elements, so on an orbit of size eight it acts freely.
Each vertex there has two distinct neighbors, one from
each involution. The graph of these two moves on the orbit
is connected and hence a single eight-cycle. Starting
anywhere on it and alternating the moves traverses each
edge exactly once. Thus pairing the signed counts against
$y$ gives $1$ or $-1$ on such an orbit and zero on all
smaller orbits.

Number the eight flips $F$ of
Proposition~\ref{prop:fixedwedge80} by distinct integers
$j(F)$ from zero through seven. Prescribe
\[
         \lambda_{1,0,F}=2^{j(F)},\qquad
         \lambda_{1,s,F}=0\quad(s>0).
\]
For every coordinate $c$ at least one $Fc$ starts a simple
eight-cycle. The integer
\[
              v_1(c)\cdot y
                   =\sum_F 2^{j(F)}\,v_{0,F}(c)\cdot y
\]
is therefore nonzero. Its largest contributing power of
two exceeds the sum of all smaller ones. In particular
$1\le |v_1(c)\cdot y|\le255$ simultaneously for all $c$.

Choose the rows $i=2,\ldots,n_0$ by the finite selection
argument of Proposition~\ref{prop:gridwedge80}. The first
row is already nonzero at every coordinate and the
conditional rank bound $N/64-(i-1)$ is unchanged. The
resulting weights $y$ give nonzero exterior multiplication
on every complete block and a nonzero scalar multiple of
the identity on every remaining block. This attains the
scalar maximum. Both matrix constructions use only the
independence of the rows and the support count for each
edge, which still hold.
\end{proof}

\paragraph{Smaller signed matrix weights.}
The number of coordinates affected by one edge also
allows a local choice of the weights. We use the elementary
conditional probability argument of the Lov\'asz local lemma
and give the details for the events here.

\begin{proposition}\label{prop:pauli80}
For the same realization as in Corollary~\ref{cor:binarywedge80},
full normalized rank is attained by matrices with entries
in $\{0,1,-1\}$ of size
\[
                 2^{k+1}N^2,\qquad N=2^J .
\]
For all sufficiently large $J$ this also gives such weights
of the original size $2^{n_0}$ by repeating diagonal blocks.
\end{proposition}
\begin{proof}
Put $l=k+2J$ and $m=2l+1=n_0+4J$. There are $m$ pairwise
anticommuting real involutions $G_j$ of size $2^{l+1}$
with disjoint supports and entries $0,\pm1$. To see this,
use the complex matrices
\[
 X=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 Y=\begin{pmatrix}0&-\mathrm i\\\mathrm i&0\end{pmatrix},
 \qquad Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
Each squares to the identity and any two anticommute.
For $1\le a\le l$ use both products
$Z^{\otimes(a-1)}\otimes B\otimes I_2^{\otimes(l-a)}$
with $B=X,Y$, and also $Z^{\otimes l}$. Distinct products
anticommute in exactly one tensor factor and commute elsewhere.
Replace each complex entry by its real multiplication
matrix on the basis $1,\mathrm i$. This preserves products.
The two choices at $a$ flip binary coordinate $a$, with only the second
also flipping the real or imaginary index. The last
product is diagonal. Thus the resulting signed permutations
have disjoint supports.

Choose $y_{ej}\in\{0,1\}$ independently and uniformly, and put
$T_e=\sum_{j=1}^m y_{ej}G_j$. At coordinate $c$ the
coefficient matrix
\[
          B(c)_{ij}=\sum_e v_i(c)_e y_{ej}
\]
has $n_0$ rows and $m$ columns. Fix $c$ and choose $n_0$
independent columns of $(v_i(c)_e)_{i,e}$. Condition on
the values $y_{e'j}$ of all other edges $e'$. Multiplying on the left by
the inverse of the chosen square submatrix leaves an
array of independent uniform entries in $\{0,1\}$ plus a fixed matrix.
Expose its rows in order. For row $i$, the preceding span
has codimension at least $m-i+1$. Membership imposes that
many independent linear conditions, so after fixing all
nonpivot entries the pivot entries have at most one possible
assignment. The probability of rank failure at $c$ is
therefore at most
\[
        \sum_{i=1}^{n_0}2^{-(m-i+1)}
                         <2^{-(m-n_0)}=N^{-4}.
\]

There are at most $64N$ relevant edges for each $c$,
since the $8N$ walks each have length eight. Each edge
affects at most $64N$ coordinates by
Proposition~\ref{prop:gridwedge80}. Join failure events
sharing an edge variable. The degree is at most
$D=(64N)^2$, and each event is independent of the entire
collection of its nonneighbors other than itself.
For large $N$, $N^{-4}\le1/(4D)$. We claim each failure
has conditional probability at most $1/(2D)$ given
avoidance of any set of other failures. Induct on the
size of the conditioning set. The empty case is immediate,
and positivity of the conditioning event follows by
removing one condition and using the preceding bound.
First condition only on avoidance of nonneighbors.
The failure probability is unchanged. If neighbors remain,
their conditional union has probability at most
$D/(2D)=1/2$ by induction since the nonneighbor set is
smaller. Conditioning on avoiding them therefore at most
doubles the bound $N^{-4}$. This proves the claim and
gives positive probability of avoiding all failures.

Fix a successful choice and write $G(u)=\sum_j u_jG_j$.
Then
\[
 G(u)G(v)+G(v)G(u)=2\langle u,v\rangle I .
\]
At each $c$ write the independent rows of $B(c)$ as
$b_i=\sum_a R_{ia}u_a$ for an orthonormal family $u_a$
and an invertible real matrix $R$. The weighted block
on complete blocks of positions equals
\[
       \sum_i L_i\otimes G(b_i)
                 =\sum_a L_{R e_a}\otimes G(u_a).
\]
The exterior basis change of Proposition~\ref{prop:gridwedge80}
reduces this to the case $R=I$. The proof of
Proposition~\ref{prop:wedgepole80} then applies, since
the $G(u_a)$ anticommute and square to the identity.
The remaining positions use $G(b_1)$, whose square is
$\|b_1\|^2 I$. This proves invertibility over the reals,
hence over the rationals since the actual weights are
integral. Finally $l+1\le n_0$ for large $J$, so the
stated repetition is possible.
\end{proof}

\paragraph{Polynomial size via Toeplitz matrices.}
The short support of the prescribed first row also controls
the size of the weights in the remaining positions.

\begin{proposition}\label{prop:toeplitzwedge80}
For the realization of Corollary~\ref{cor:binarywedge80}
put $h=k+1$ and $D=64(N+h)$. Full normalized rank is attained
by integer Toeplitz weights of size $h$ with entries in
$\{0,\ldots,D\}$. It is also attained by weights with entries
$0,\pm1$ of size at most $2h\log_2(D+1)=O(N\log N)$.
\end{proposition}
\begin{proof}
Write $S_r(a,b)={\bf1}_{a-b=r}$ for $0\le a,b<h$ and
$-k\le r\le k$. We first prove the shift identity attributed
to Landsberg in \cite[Proposition~4.6, p.~10]{DM80}:
\[
                \sum_{r=-k}^k L_{r+h}\otimes S_r
                   \quad\text{is invertible}.
\]
Choose $2k+1$ distinct positive integers $t_i$ and put
$u_i=(t_i^a)_{a=0}^k$, $w_i=(t_i^{-a})_{a=0}^k$.
The matrices $u_iw_i^{\mathsf T}=\sum_r t_i^r S_r$ form a
basis of the Toeplitz space by the Vandermonde determinant
after scaling each by $t_i^k$. Replacing the shifts by this
basis preserves rank by the exterior change of basis in
Proposition~\ref{prop:gridwedge80} (use the transpose of
the coefficient matrix if its columns list the new basis).
In the kernel of the resulting sum write a vector as
$\sum_{|I|=k}e_I\otimes x_I$ in the ordered exterior basis.
For each $(k+1)$-set $A$ its coefficient in the target is
\[
         \sum_{i\in A}\pm u_i\,w_i^{\mathsf T}x_{A\setminus\{i\}}=0.
\]
Any $h$ of the $u_i$ are independent, so each scalar vanishes.
For fixed $I$ the $h$ vectors $w_i$ with $i\notin I$ are
also independent by Vandermonde. Thus $x_I=0$. The source
and target have equal dimensions, proving the identity.

Set $T_e=\sum_r y_{er}S_r$ and
$B(c)_{i,r+h}=\sum_e v_i(c)_e y_{er}$. Consider
\[
       \prod_c \det B(c)\,
       \det\Bigl(\sum_r B(c)_{1,r+h}S_r\Bigr).
\]
At each fixed $c$ the variables can realize any $B(c)$ by
row independence. In particular one can take a permutation
matrix whose first row selects $S_0=I_h$. Hence the product
is a nonzero polynomial. In each $y_{er}$ the first
determinants require at most $64N$ degrees in total as in
Proposition~\ref{prop:gridwedge80}. For the second determinants
only coordinates with $v_1(c)_e\ne0$ matter. Now only the
eight unshifted flips occur. For each flip $F$, the word
$Fc$ must belong to the orbit of a fixed endpoint of $e$,
giving at most eight possibilities for $c$. The second
determinants therefore require at most $64h$ degrees in total.

The grid bound gives a simultaneous nonzero value with
entries from $\{0,\ldots,D\}$. The first determinants
allow the exterior basis change on every complete block,
and the second give invertibility on all remaining positions.
For the signed version let $b$ be the least power of two
with $b\ge\log_2(D+1)$ and set $\zeta=\exp(\pi\mathrm i/b)$.
Instead of single roots take the grid
\[
    \left\{\sum_{j=0}^{b-1}\epsilon_j\zeta^j:
                              \epsilon_j\in\{0,1\}\right\}.
\]
It has $2^b>D$ distinct elements by irreducibility of
$z^b+1$ proved in Proposition~\ref{prop:gridwedge80}.
Choose grid values $f_{er}(\zeta)$ making the product
nonzero, with $f_{er}$ the corresponding binary polynomials.
Since the product has rational coefficients it stays
nonzero at the simultaneous substitutions $f_{er}(\xi)$
for every root $\xi$ of $z^b+1$.

Use the signed cyclic shift $R$ of size $b$ from that
proposition. Diagonalizing $R$ now gives invertibility
for the weights $\sum_r S_r\otimes f_{er}(R)$.
The first $b$ powers starting with $I$ move a given column
to distinct rows up to sign, so each $f_{er}(R)$ has entries
$0,\pm1$. The diagonals supporting the $S_r$ are disjoint.
This gives the asserted entries and size $hb$.
\end{proof}

\begin{corollary}\label{cor:binarytoeplitz80}
With $D,h$ as in Proposition~\ref{prop:toeplitzwedge80},
full normalized rank is attained by matrices with entries
in $\{0,1\}$ of size $2h\lceil\log_2(D+1)\rceil$.
\end{corollary}
\begin{proof}
Put $a=\lceil\log_2(D+1)\rceil$. To avoid negative entries
on cyclic return we use the relation
\[
                       X^{2a}=X^a+1.
\]
First we show that $X^{2a}-X^a-1$ is irreducible over
$\Q$ for every positive integer $a$. Let
$\phi=(1+\sqrt5)/2$, $\alpha=\phi^{1/a}>0$ and
$K=\Q(\sqrt5)$. The minimal polynomial of $\alpha$ over
$K$ divides $X^a-\phi$. If its degree is $m$, its constant
term has absolute value $u=\alpha^m$, since every root
of $X^a-\phi$ has modulus $\alpha$. Thus $u\in K$ and
$u^a=\phi^m$. Write $u'$ for its quadratic conjugate.
Then $(uu')^a=(-1)^m$, so $uu'=\delta\in\{1,-1\}$.

The rational number $s=u+u'$ is integral. Indeed define
$P_0=2$, $P_1=X$ and $P_j=XP_{j-1}-\delta P_{j-2}$ for
$j\ge2$. Then $P_a$ is monic with integer coefficients and
$P_a(s)=\phi^m+(1-\phi)^m$ is an integer by the Fibonacci
recurrence with initial values $2,1$. Hence the denominator
of $s$ in lowest terms is one by clearing denominators.
If $m<a$, then $1<u<\phi$, so
\[
  0<u-u^{-1}<1,\qquad 2<u+u^{-1}<\sqrt5 .
\]
Neither interval contains the integer $s=u+\delta/u$.
Thus $m=a$. Since $\alpha^a=\phi$ generates $K$ over $\Q$,
the degree over $\Q$ is $2a$, as claimed.

Let $M$ represent multiplication by $\alpha$ in the ordered
power basis $1,\alpha,\ldots,\alpha^{2a-1}$. The matrices
$I,M,\ldots,M^{a-1}$ are binary with disjoint supports.
Indeed in column $i$ counted from zero the exponent $t=i+j$
for $M^j$ gives row $t$ when $t<2a$. Otherwise it gives
rows $t-2a$ and $t-a$, both strictly below $i$ in numerical
value. They lie in the separate ranges $[0,a)$ and $[a,2a)$
and increase strictly with $j$. Thus no row is used twice
in this column.

Now take all $2^a>D$ distinct sums of subsets of
$1,\alpha,\ldots,\alpha^{a-1}$ as the grid in the determinant
product of Proposition~\ref{prop:toeplitzwedge80}.
Choose a simultaneous nonzero value over $K(\alpha)$.
Replacing each entry of the resulting Toeplitz weights
by its multiplication matrix gives binary blocks by the
support calculation. This simply writes the invertible
weighted maps over $\Q$ in the power basis, since all
original edge coefficients are rational. Their inverses
likewise give rational inverses. Both rank and weight size
are multiplied by $2a$, preserving normalized rank.
\end{proof}

\paragraph{Appending higher orders to a given comparison.}
We can bound the increase in $\beta$ even when only rational equations specify the initial comparison.
Here the rank gap concerns a specified range of orders.

\begin{proposition}\label{prop:polarappend80}
For the rotation selectors at sufficiently large levels,
suppose a normalized comparison of accuracy $n\ge1$,
parameter $\beta$ and inverse pole order $p_*=p$ is given.
For any $k\ge1$ put $n_0=2k+1$, $b_0=\binom{n_0}{k}$,
$m_0=s_0d$ and $r_0=m_0\bmod b_0$. Assume $b_0\le m_0$.
There is a comparison at the same accuracy and copy count,
of parameter at most $\beta+C$ and inverse pole order $p+n_0$,
where $C$ is absolute. All constant responses are unchanged,
as are the old coefficients $Z_{e,j}$ for $1\le j\le p-n$.
The new coefficients in the range
\[
                  p-n<j\le p-n+n_0
\]
have maximum normalized matrix rank $D_E$ and maximum
scalar rank
\[
  D_E\left(\left(1-\frac{r_0}{m_0}\right)
     \frac{k+1}{2k+1}+\frac{r_0}{m_0}\right).
\]
All higher coefficients vanish.
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:traveljet80}, $p\ge n$ and the
old moving responses have order at least $n-p$ before
taking constants. Put $j_i=p-n+i$ for $1\le i\le n_0$
and $J_0=j_{n_0}$. Use the single vanishing operator $Z$
of Proposition~\ref{prop:skewpole80}, with net derivatives
$D_e$ admitting an invertible linear combination. Take
$A_i$ as in Proposition~\ref{prop:fixedwedge80}, including
the identity on the remaining positions only for $A_1$.
We will add to the old active value, on active source vectors $u$,
\[
                  \sum_i x^{-j_i}(A_i\otimes Z)u .
\]

Store the old active value in new unused positions multiplied
by $x^n$. In the old equations replace the old active
unknown by $x^{-n}$ times this stored unknown $w$, keeping
the old inactive unknowns unchanged and ignoring the new source vectors.
This column change preserves admissibility and regularity
since $H\iota=O(x^n)$ by Proposition~\ref{prop:traveljet80}.
For an arbitrary forcing of the old left system its solution
is the old inverse applied to that forcing, with active
components multiplied by $x^n$.

Independently compute $Z$ on each active source vector, storing
$x^n$ times every intermediate result in new unused positions
as in Proposition~\ref{prop:register80}. Write $v$ for the
scaled results, including the final $x^n(I\otimes Z)u$
by an extra identity equation per position if necessary.
For the actual active value $z$ impose
\[
   x^{n+J_0}z=x^{J_0}w+
                  \sum_i x^{J_0-j_i}(A_i\otimes I)v .
\]
Only scalar operations on positions occur in these last rows.
The original rows still have their types. A bounded number
of extra rows per active position suffices for the computation,
which is shared over all $i$, and for the new value.
Each parameter unit adds $m_0$ rows of every type and $qm_0$
unused positions. Choose a constant number of units covering
these requirements and impose zero on all unassigned positions.
At the given tests $v=0$, so the active value is unchanged
and every added inactive value is $O(x^n)$.

The old system and the system of stored vectors, followed by the final equations,
give an invertible triangular system of blocks. In its inverse
the forcing from the old rows reaches $z$ via $x^{-n}w$,
exactly cancelling the scaling of the old active components.
Its pole order is therefore at most $p$. The inverse of the system of stored vectors
is regular and the last equations require at most $n+J_0=p+n_0$
orders on the other forcings. Row normalization can only
decrease this bound. Under a test variation the scaling
still cancels identically and the added expression differentiates
separately. Thus the only changes are the new coefficients
$Z_{e,j_i}=A_i\otimes D_e$. Some last coefficient is nonzero
because there is a complete block and some $D_e\ne0$.
The moving response order bound applied to the new system
forces inverse pole order at least $n+J_0$, proving equality.

At each internal coordinate every scalar combination on a
complete block is exterior multiplication by one vector,
of rank at most $\binom{2k}{k}$. Choosing an invertible
combination of the $D_e$ at $j_1$ alone attains this bound
and fills the remaining positions. For matrix weights multiply
the coefficients of that same combination at $j_i$ by
the shift $S_{i-k-1}$ of Proposition~\ref{prop:toeplitzwedge80},
permuting the shifts so that $i=1$ receives the identity.
The exterior basis change there preserves invertibility,
and the identity handles the remaining positions.
\end{proof}

For example $k=\lfloor(\log_2 d)/4\rfloor$ gives
$r_0/m_0\le 2^{2k+1}/d=o(1)$. Thus even for a hypothetical
bounded-parameter family with bounded net responses, one can
append a range with scalar rank fraction tending to one half.
The full scalar span still contains all old coefficients.
The construction supplies neither an upper bound of one half
for that span nor a starting family of bounded parameter.

\paragraph{Deleting different orders on different edges.}
In a bounded-parameter comparison one cannot concentrate the
necessary rank in a few Laurent orders, even if the orders
may be chosen separately on each edge.

\begin{proposition}\label{prop:orderfilter80}
For a comparison as in Proposition~\ref{prop:traveljet80}
choose finite sets $J_e$ of positive integers. Retain
$Z_{e,j}$ only for $j\notin J_e$. Put
\[
  B_*=\sum_e (1+|J_e|) f_e,\qquad
  R_h=D_E\left(1-\frac{2(2q+1)^h}{d}\right)
                    -\frac{2\Gamma_{\rm net} B_*}{h}.
\]
For every positive integer $h$ the retained span has
maximum normalized matrix rank at least $R_h$ and maximum
scalar rank at least $R_h/2$. In particular, for bounded
$q,\beta,\Gamma_{\rm net}$ and $B_*=o(D_E\log d)$ the
first maximum is $(1-o(1))D_E$. If $t_e$ counts the
distinct nonzero negative orders on edge $e$, then
\[
       s_0 T_d\le \Gamma_{\rm net}\sum_e (1+t_e)f_e .
\]
\end{proposition}
\begin{proof}
For a finite set $J$ of positive integers form
\[
  g_J(Y)=\prod_{j\in J}\frac{Y-2^{-j}}{1-2^{-j}}
             =\sum_{\ell=0}^{|J|} a_\ell Y^\ell,\qquad
  \mathcal D_J U(x)=\sum_\ell a_\ell U(2^\ell x).
\]
A coefficient at exponent $i$ acquires the multiplier
$g_J(2^i)$, and
\[
 g_J(1)=1,\qquad g_J(2^i)=0\iff -i\in J .
\]
Each dilation is a field automorphism, so
$\mathcal D_{J_e}\mathcal U_e$ has rational rank at most
$(1+|J_e|)f_e$. Taking all negative orders on each edge
makes these matrices regular. Their values $U_e$ at zero
then have rank at most $(1+t_e)f_e$ by specialization of
minors. The nuclear norm bound in
Proposition~\ref{prop:cycle80} gives the last inequality.

More generally let $P,Q$ be constant orthogonal projections
of codimensions $a,b$ such that $P Z_{e,j}Q=0$ for every
retained coefficient. Then $P(\mathcal D_{J_e}\mathcal U_e)Q$
is regular with value $P U_e Q$ of rank at most
$(1+|J_e|)f_e$. This holds over $\R(x)$ as well. Only
the constants enter the projected commutator, so the
edge-dependent choices do not affect its identity.
The two-projection estimate proved in
Proposition~\ref{prop:polarmatch80} now gives
\[
  \tfrac h2(D_E-a-b)-h s_0 d(2q+1)^h
       \le\sum_e\|P U_e Q\|_*\le\Gamma_{\rm net} B_* .
\]
Thus $a+b\ge R_h$. Applying the matrix space argument of
Proposition~\ref{prop:polarblow80} to the retained rational
span proves the matrix assertion. For the scalar assertion
take a maximum-rank rational member of rank $r$, project
on the right onto its kernel and on the left off its image.
These projections annihilate the entire span between them:
in bases putting the member in the form
$\operatorname{diag}(I_r,0)$, each lower right entry of
a perturbation is the linear coefficient of a bordered
$(r+1)$-minor, identically zero by maximality over $\Q$.
Hence $2r\ge R_h$, trivially also for full rank.
Take $h=\lfloor\tfrac12\log_{2q+1}d\rfloor$ for the limit.
\end{proof}

In particular $\max_e|J_e|=o(\log d)$ suffices under
the boundedness hypotheses since $\sum_e f_e\le q\beta D_E$.
For a common set there is also an actual comparison
realizing the deletion.

\begin{corollary}\label{cor:commondilation80}
A common filter $\mathcal D_J$ on every moving response
before taking constants is realizable at the same accuracy
$n$ and copy count, with parameter at most $(1+|J|)\beta+1$
and normalized inverse pole order at most the original $p$.
\end{corollary}
\begin{proof}
Use independent copies of the equations at $2^\ell x$
with the same active source vectors, setting all inactive source vectors
to zero. In each copy store its active value scaled by
$x^n$ in inactive positions $w_\ell$, exactly as in
Proposition~\ref{prop:polarappend80}. Keep the inactive
values of the copies separate. All these stored values
are $O(x^n)$ at the specified tests. Add the active rows
\[
                      x^n z=\sum_\ell a_\ell w_\ell .
\]
Each system uses $s_0d\beta$ rows per type and the extra
parameter unit covers these last $s_0d$ equations. Pair any
spare rows with zero values. Since $\sum a_\ell=1$, the
exchange is preserved to accuracy $n$. The scaling cancels
for arbitrary forcing of each old system, and forcing the
last rows contributes only $n\le p$ orders. Normalization again
cannot increase the bound. Differentiating the final
identity gives precisely the stated filter.
\end{proof}

Thus if the old poles are deleted before the construction
of Proposition~\ref{prop:polarappend80}, its gap concerns
the entire new negative span. For bounded $q,\beta$ and
bounded net responses the number of old orders in such a
common deletion is at least of order $\log d$ by
Proposition~\ref{prop:orderfilter80} and the distance bound.
The parallel construction then uses a growing parameter.

\paragraph{Keeping multiples of an order.}
For $m\ge1$ write
\[
  \mathcal C_m U(y)=\sum_{j\in\mathbb Z}([x^{mj}]U(x))y^j .
\]
This operation simultaneously deletes all orders outside
$m\mathbb Z$ and changes the parameter to $y=x^m$.

\begin{proposition}\label{prop:orderdescent80}
Given a normalized comparison as in
Proposition~\ref{prop:traveljet80} with accuracy $n$,
parameter $\beta$ and inverse pole order $p$, there is one
at the same copy count with parameter $m\beta$, accuracy
$\lceil n/m\rceil$ and normalized inverse pole order
at most $\lceil p/m\rceil$. Every moving response before
taking constants is transformed by $\mathcal C_m$. In
particular both $\Gamma$ and $\Gamma_{\rm net}$ are preserved.
\end{proposition}
\begin{proof}
Set $n'=\lceil n/m\rceil$, $b=n-mn'$ and
$I=\{b,\ldots,b+m-1\}$. Thus $0\in I$. Use the basis
$(x^i)_{i\in I}$ of $\Q(x)$ over $\Q(y)$. Indeed distinct
residue classes give independence after clearing denominators.
Their span contains all Laurent polynomials in $x$ and
is closed under multiplication. Multiplication by any
nonzero element is injective and hence surjective on this
finite dimensional span, proving the basis assertion.

Replace every scalar in the equations by its multiplication
matrix in this basis, ordering positions so that the internal
space is unchanged. For a scalar $u$ the entry in row $i$,
column $j$ is
\[
         \sum_{\ell\in\mathbb Z}
                 ([x^{m\ell+i-j}]u)y^\ell .
\]
This follows by grouping the Laurent series of $ux^j$ by
residue class, or expanding its unique rational coordinates
at $y=0$. In particular the $(0,0)$ entry is
$\mathcal C_m u$. Regular scalars give regular matrices
since $i-j<m$. The same rule applied to $y^{\lceil p/m\rceil}
H^{-1}$ shows that the new inverse has pole order at most
$\lceil p/m\rceil$, since multiplication matrices preserve
products and inverses. The old $H,K$ are regular, and the
new blocks remain admissible because each row type is
simply repeated $m$ times.

Keep only the active source columns at index zero, setting
every other right side column to zero. Declare the old
active values at index zero to be active and all other
values unused. This gives exactly the numbers of positions at
parameter $m\beta$. The constant exchange sends retained
source vectors to the correct values. For every error entry of
order at least $n$, the coordinates in column zero all
have order at least $n'$: if $\ell<n'$ and $i\in I$, then
\[
              m\ell+i\le m(n'-1)+b+m-1=n-1 .
\]
This is why the basis may have to start at a negative
exponent. The same multiplication representation applies
with a test entry varied, keeping the scalar coefficients
fixed. Differentiation therefore selects exactly the
$(0,0)$ coordinate of each original active derivative.
Normalization cannot increase the inverse pole bound
and preserves the moving responses by
Proposition~\ref{prop:traveljet80}.
\end{proof}

\begin{corollary}\label{cor:localorders80}
Choose positive integers $m_e$ separately on the edges
and finite sets $J_e$ of positive integers. Retain just
$Z_{e,m_e j}$ for $j\ge1$ outside $J_e$. The two rank
bounds in Proposition~\ref{prop:orderfilter80} hold with
\[
                   B_*=\sum_e m_e(1+|J_e|)f_e .
\]
In particular, writing $t_e(m)$ for the number of nonzero
negative orders divisible by $m$ on edge $e$, one has
\[
 s_0 T_d\le\Gamma_{\rm net}
             \sum_e m_e(1+t_e(m_e))f_e .
\]
\end{corollary}
\begin{proof}
A rational map of rank $f_e$ has rank $m_e f_e$ after
restriction of scalars, since a basis of its image over
$\Q(x)$ multiplied by the $m_e$ field basis elements
is a basis over $\Q(y)$. Extracting the index-zero rows
and columns cannot increase this rank. Apply
$\mathcal D_{J_e}$ in the variable $y$ to
$\mathcal C_{m_e}\mathcal U_e$. This keeps the constant
and multiplies the last rank bound by at most $1+|J_e|$.
The projection and specialization proof of
Proposition~\ref{prop:orderfilter80} now applies verbatim.
Only the common modulus construction above asserts a
simultaneous change of the underlying equations.
\end{proof}

Thus for bounded $q,\beta,\Gamma_{\rm net}$ even the orders
divisible by $m=o(\log d)$ alone have nearly full normalized
matrix rank. In fact their number of distinct indices is
$\gg(\log d)/m$, by the last inequality and
$\sum_e f_e\le q\beta D_E$. This does not yield a
bounded-parameter reduction for growing $m$.

\paragraph{Which differences must occur?}
The weight of deleting orders can also be bounded by the
density of integers whose differences avoid those orders.
For a finite set $F$ of positive integers put
\[
 \eta(F)=\limsup_{L\to\infty}\frac1L
   \max\{|A|: A\subseteq\{0,\ldots,L-1\},\
                  (A-A)\cap F=\varnothing\}.
\]
Then $\eta(F)>0$, by taking multiples of $1+\max(F\cup\{0\})$.

\begin{proposition}\label{prop:orderdiff80}
On each edge delete the coefficients $Z_{e,j}$ with
$j\in F_e$, where $F_e$ is any finite set of positive
integers. Both rank bounds of
Proposition~\ref{prop:orderfilter80} hold with
\[
                      B_*=\sum_e f_e/\eta(F_e).
\]
In particular if $F_e$ contains every nonzero pole index
on its edge, then $s_0 T_d\le\Gamma_{\rm net}B_*$.
\end{proposition}
\begin{proof}
Take constant orthogonal projections $P,Q$ annihilating
the retained coefficients between them. Fix an edge and
choose a nonempty set $A\subseteq\{0,\ldots,m-1\}$ such
that no member of $F_e$ is congruent modulo $m$ to a
difference of two elements of $A$. We claim
\[
                   |A|\rank(PU_eQ)\le m f_e .
\]
Represent $P\mathcal U_e(x)Q$ over $\R(y)$, $y=x^m$, in
the power basis starting at zero as in
Proposition~\ref{prop:orderdescent80}. Keep the block rows
and columns indexed by $A$. For $i,j\in A$ the coefficient
at $y^\ell$ in block $(i,j)$ uses exponent $m\ell+i-j$.
Whenever this exponent is negative its opposite is congruent
to $j-i$, hence outside $F_e$, and the coefficient vanishes
by projection. Thus the compression is regular, and its
value at zero is block lower triangular in increasing
order with diagonal blocks $PU_eQ$. Its rank at zero is
at least $|A|\rank(PU_eQ)$ by repeating a nonsingular minor
on the diagonal. Specialization cannot raise rank, and the
uncompressed rational rank is at most $m f_e$, as claimed.

Take a maximizing set for length $L$ in the definition of
$\eta(F_e)$ and use $m=L+\max(F_e\cup\{0\})$. The summand
$\max(F_e\cup\{0\})$ excludes any new congruence since the absolute difference
between a forbidden index and a signed difference is less
than $m$. Passing to a subsequence realizing the upper
limit gives $\rank(PU_eQ)\le f_e/\eta(F_e)$ separately
for each edge. Conversely, repeating any admissible set
of residues periodically shows $\eta(F_e)\ge |A|/m$.
Summing the projected nuclear norm bounds now gives the
same two-projection estimate as in
Proposition~\ref{prop:orderfilter80}, proving both rank
assertions. When no poles remain take $P=Q=I$ and use
Proposition~\ref{prop:cycle80} directly.
\end{proof}

\begin{corollary}\label{cor:ordervaluation80}
Suppose $q,\beta,\Gamma_{\rm net}$ are bounded. On each
edge discard all pole indices whose $2$-adic valuations
belong to a prescribed set of at most $r$ values, possibly
different on different edges. If $2^r=o(\log d)$, the
remaining normalized matrix rank is $(1-o(1))D_E$.
In particular some single edge has at least
$\log_2\log d-O(1)$ distinct valuations among its pole
indices. For ordinary dyadic intervals $[2^a,2^{a+1})$,
the same statements hold with $3^r$ and $\log_3\log d$
in place of $2^r$ and $\log_2\log d$.
\end{corollary}
\begin{proof}
Include in $F_e$ only actual deleted indices. For the
valuation assertion fix the binary digits in the prescribed
positions to zero. This periodic set has density at least
$2^{-r}$. Two distinct members first differ, reading from
the low end, at an unrestricted digit, which gives the
valuation of their difference.

For each interval $[L,2L)$ take residues $0,\ldots,L-1$
modulo $3L$. Their differences avoid the interval, and
the same holds for any translate. Choose independent
uniform translates for the prescribed intervals and
intersect them. Over a common period the expected density
is at least $3^{-r}$ by summing the membership probabilities.
Some intersection therefore gives this density or higher.
In each case the proposition applies since
$\sum_e f_e\le q\beta D_E$. If the deletions exhaust the
poles, its last inequality and $T_d/d^2\gg\log d$ imply
$2^r\gg\log d$ or $3^r\gg\log d$, respectively, with
$r$ taken to be the largest count on any edge.
\end{proof}

\paragraph{Many orders in one interval.}
We adapt the dyadic covering and conditional probability
argument of Peres and Schlag
\cite[Lemma~2.1 and Theorem~3.1, pp.~3--6]{PSorder80}.
Their spacing condition compares terms a fixed number of
places apart by a factor of two. We use a larger factor
to control the number of orders in a whole interval at once.

\begin{lemma}\label{lem:orderwindow80}
Let $F$ be a finite set of positive integers and $s\ge1$
an integer. If every interval $(u,128su]$, $u>0$, contains
at most $s$ elements of $F$, then $\eta(F)\ge1/(64s)$.
\end{lemma}
\begin{proof}
List $F$ as $n_1<\cdots<n_t$ and set $\delta=1/(64s)$.
On $[0,1)$ with uniform measure let $A_i$ be the union
of half-open dyadic intervals of length
$h_i=2^{-\lceil\log_2(n_i/\delta)\rceil}$ meeting
$\{\theta:\|n_i\theta\|_{\R/\mathbb Z}<\delta\}$, where
the norm denotes distance to the nearest integer.
Then $\delta/(2n_i)<h_i\le\delta/n_i$, so throughout
$A_i$ the distance is less than $2\delta$.
On any interval of length at least $1/n_i$ the latter
condition occupies at most a fraction $8\delta$:
each full period occupies fraction $4\delta$, and a final
partial period contributes at most one more full period's measure.

Write $B_j$ for survival outside $A_1,\ldots,A_j$, with
$B_0=[0,1)$. Inductively we show that $B_i$ has positive
measure and $\Pr(A_i\mid B_{i-1})\le1/(2s)$.
Let $j$ count the terms at most $n_i/(128s)$. If $j>0$,
$B_j$ is a union of cells of length $h_j>1/n_i$ by
nesting of the dyadic partitions. Thus
$\Pr(A_i\mid B_j)\le8\delta$, also true for $j=0$.
The interval hypothesis gives $i-j\le s$, so by induction
\[
 \Pr(B_{i-1}\mid B_j)\ge(1-1/(2s))^{i-1-j}\ge\tfrac12 .
\]
Since $B_{i-1}\subseteq B_j$, the required conditional
probability is at most $16\delta\le1/(2s)$. This also
proves positivity at the next step.

Choose $\theta\in B_t$. For any $L$ some translate of
a half-open arc of length $\delta$ contains at least
$\delta L$ of the points $a\theta\bmod1$, $0\le a<L$,
counted with multiplicity, by averaging the translate.
The selected indices have no difference in $F$ since two
points in this arc are at distance less than $\delta$.
This proves the claim, including the empty case.
\end{proof}

\begin{corollary}\label{cor:orderwindow80}
Assume $q,\beta,\Gamma_{\rm net}$ bounded. On some edge,
an interval $(u,C u\log d]$ contains $\gg\log d$ distinct
nonzero pole indices, for a constant $C$ depending only
on the bounds. Consequently a single dyadic interval on
that edge contains $\gg\log d/\log\log d$ such indices.
Moreover deleting on each edge at most
$s=o(\log d/\log\log d)$ indices per dyadic interval
leaves normalized matrix rank $(1-o(1))D_E$.
\end{corollary}
\begin{proof}
If the lemma applies on every edge to its entire pole set,
Proposition~\ref{prop:orderdiff80} gives
\[
           T_d/d^2\le64s q\beta\Gamma_{\rm net}.
\]
Since $T_d/d^2\gg\log d$, taking $s=\lfloor c\log d\rfloor$
for a sufficiently small fixed $c>0$ contradicts this
inequality at large levels. The resulting interval meets
at most $2+\lceil\log_2(128s)\rceil$ dyadic intervals,
proving the second assertion by averaging.

For the deletion assertion take $s\ge1$ and put
$S=\lceil 20s\log_2(2s)\rceil$. Every interval
$(u,128Su]$ meets at most $2+\lceil\log_2(128S)\rceil$
dyadic intervals. This number is at most $S/s$ since
$S\le21s\log_2(2s)$ and $\log_2(2s)\le2s$.
Hence the deleted sets satisfy the lemma with $S$ in
place of $s$. Now $S=o(\log d)$, so
$B_*\le64S q\beta D_E=o(D_E\log d)$ in
Proposition~\ref{prop:orderdiff80}, as required.
\end{proof}

\paragraph{Concentration on connected sets of edges.}
The intervals in Corollary~\ref{cor:orderwindow80} may
depend on the edge. We show that many edges satisfy the
conclusion, even after requiring them to lie in large
connected components.

\begin{proposition}\label{prop:ordercomponents80}
Delete all orders on an arbitrary edge set $K$. On every
other edge delete a set $F_e$ with at most $s$ indices in
each interval $(u,128su]$, where $s\ge1$ is an integer.
For $L\ge1$ an integer let $z$ count vertices in components
of the graph with edge set $K$ having more than $L$ vertices,
including all $d$ vertices in the graph. For every integer
$h\ge1$ the maximum normalized matrix rank of the retained
coefficients is at least
\[
  D_E\left(1-\frac{2(z+L)(1+2qL)^h}{d}
             -\frac{128s q\beta\Gamma_{\rm net}}{h}\right).
\]
The maximum scalar rank is at least half this bound.
\end{proposition}
\begin{proof}
Give edges of $K$ length zero and all others length one.
Equivalently contract each component of $K$ and use graph
distance on the quotient. Call a component small if its
size is at most $L$. Each small component has at most
$2qL$ neighbors since the original degree is at most $2q$.
From a small component at most $(1+2qL)^h$ components
are reached in at most $h$ steps staying among small ones,
by allowing a stationary step. The number of vertices
within distance $h$ of any large component is at most
$z(1+2qL)^h$. Indeed starting simultaneously from their
$z$ vertices, one step adds at most $2qL$ vertices per
previous vertex, since all newly met components are small.
This proves the bound by induction, also when $z=0$.

Outside this neighborhood at most $L(1+2qL)^h$ destinations
per start are at distance less than $h$. Hence among the
active basis vectors at most
$s_0d(z+L)(1+2qL)^h$ have truncated distance less than $h$,
since every ordered pair of internal coordinates occurs
$s_0$ times in the exchanges.

Suppose projections $P,Q$ of codimensions $a,b$ annihilate
the retained coefficients between them. Use the new distance
truncated at $h$ in the proof of
Proposition~\ref{prop:polarmatch80}. The commutator is still
a weighted permutation of norm at most $h$, and the diagonal
multiplier has difference zero across $K$ and at most one
in absolute value elsewhere. Thus the same two-projection
calculation gives
\[
 \tfrac h2(D_E-a-b)-h s_0d(z+L)(1+2qL)^h
   \le \sum_{e\notin K}\|P U_e Q\|_*
   \le 64s q\beta D_E\Gamma_{\rm net}.
\]
The last step uses Lemma~\ref{lem:orderwindow80} and the
compressed rank estimate of Proposition~\ref{prop:orderdiff80}
on each remaining edge. Rearranging bounds $a+b$ below by
the displayed rank bound. The two rank deductions of
Proposition~\ref{prop:orderfilter80} apply unchanged.
\end{proof}

\begin{corollary}\label{cor:manywindows80}
Suppose $q,\beta,\Gamma_{\rm net}$ bounded. Fix
$0<\epsilon<1$ and an integer $L\ge1$. For all sufficiently
large $d$ there are more than $d^{1-\epsilon}$ edges
each carrying $\gg_{\epsilon,L}\log d/\log\log d$ distinct
pole indices in some dyadic interval, with each edge in a
component of more than $L$ vertices formed by such edges.
The implied constant may also depend on the bounds.
Moreover deleting any $d^{1-\epsilon}$ or fewer edges and
then at most $o(\log d/\log\log d)$ indices per dyadic
interval uniformly on the rest leaves normalized matrix
rank $(1-o(1))D_E$.
\end{corollary}
\begin{proof}
Take $h=\lfloor\epsilon\log d/(2\log(1+2qL))\rfloor$.
For $z\le2d^{1-\epsilon}$ the first error tends to zero.
Choose $s=\lfloor c\log d\rfloor$ for a fixed $c>0$ small
enough that the second error is at most $1/2$. Let $K$
consist of all edges with more than $s$ distinct pole
indices in some interval $(u,128su]$. Delete all coefficients
there and all nonzero ones elsewhere. The retained rank
is zero, so necessarily $z>2d^{1-\epsilon}$. A connected
component on $v>L$ vertices has at least $v-1\ge v/2$
edges. Counting these edges and applying the dyadic
pigeonhole argument of Corollary~\ref{cor:orderwindow80}
proves the first assertion.

For the second use $L=1$, so $z\le2|K|$. If the per-interval
deletion bound is $t\ge1$, the covering estimate of that
corollary allows $s=\lceil20t\log_2(2t)\rceil=o(\log d)$.
Both errors now tend to zero.
\end{proof}

\paragraph{Distance to large components.}
Let $K_s$ consist of the edges having more than $s$ nonzero
pole indices in some interval $(u,128su]$. Write $\rho_s$
for distance with lengths zero on $K_s$ and one elsewhere.
This counts the steps outside $K_s$, even when a path
uses many edges within its components.

\begin{proposition}\label{prop:ordernear80}
Put $A=64q\beta\Gamma_{\rm net}$. For every integer $s\ge1$,
\[
                   d^{-2}\sum_{c,i}\rho_s(c,i)\le As .
\]
Let $H,L\ge1$ be integers, and let $V_L$ be the union
of the components of $K_s$ of size greater than $L$.
If $B=L(1+2qL)^H<d$, then
\[
    \frac{|\{c:\rho_s(c,V_L)>H\}|}{d}
         \le \frac{As}{(H+1)(1-B/d)} ,
\]
with distance to the empty set taken as infinite.
In particular, for bounded $q,\beta,\Gamma_{\rm net}$,
fixed $0<\delta<1$ and $1\le s=o(\log d)$, at least
$(1-\delta)d$ vertices are within $\rho_s$-distance
$O(s/\delta)$ of components of size at least
$d^{c\delta/s}$, for some $c>0$ depending only on the bounds.
\end{proposition}
\begin{proof}
For each edge outside $K_s$ use its whole set of nonzero
pole indices in Lemma~\ref{lem:orderwindow80}. With identity
projections Proposition~\ref{prop:orderdiff80} gives
$\rank U_e\le64s f_e$. The untruncated distance argument
of Proposition~\ref{prop:polargraph80} therefore yields
\[
 s_0\sum_{c,i}\rho_s(c,i)
 \le \sum_{e\notin K_s}\|U_e\|_*
 \le 64s\Gamma_{\rm net}\sum_e f_e\le As D_E .
\]
Each start farther than $H$ from $V_L$ has at most $B$
destinations at distance at most $H$ by the small component
count in Proposition~\ref{prop:ordercomponents80}. The
other destinations require at least $H+1$, proving the bound.

Take $H=\lceil2(A+1)s/\delta\rceil$ and
$L=\lfloor d^{1/(2H+2)}/(1+2q)\rfloor$. Since
$H=o(\log d)$, eventually $L\ge1$, and
$B\le((1+2q)L)^{H+1}\le\sqrt d$.
The exceptional fraction is then at most $\delta$.
Finally $L+1>d^{1/(2H+2)}/(1+2q)$, which is at least
$d^{1/(4H+4)}$ for large $d$. This gives the claimed
exponent.
\end{proof}

\paragraph{Limit of the distance argument.}
Bounded degree, bounded mean contracted distance and
circulation at each pole order alone cannot force a
component of positive limiting proportion. To see the
scale of the obstruction, fix $r\ge1$ and take the graph
on $M^r$ words of length $r$ over a finite index set of size $M$,
joining words differing in exactly one position. It has
degree $b=r(M-1)$ and diameter $r$. For $b\ge3$ replace
each word by a cycle of length $b$, assigning its incident
edges bijectively to the cycle vertices. The new graph
has degree three and $d=bM^r$ vertices. Orient each
cycle consistently and give its edges unit scalar flow
at each index $1,\ldots,s+1$, with zero flow elsewhere.
These are circulations and the selected edges of $K_s$
are precisely the cycles, using $u=1/2$. Contracting
them gives mean distance at most $r$, whereas every
component has size $b$ of order $d^{1/(r+1)}$ for fixed
$r$ as $M$ grows. This example concerns only the stated
graph conditions. It does not supply the comparison
equations or their constant responses.

\paragraph{Counting only branch vertices.}
The rational edge matrices allow us to distinguish the
preceding cycle example from a comparison. Let $B_*$ be
the vertices of degree at least three in the graph of
\emph{all} polar edges. For each component $C$ of $K_s$
identify the vertices of $C\cap B_*$ with one another.
Keep every other vertex separate and give every original
edge length one. Denote the resulting quotient distance
by $\widehat\rho_s$. In particular a cycle component of
the full polar graph creates no identifications.

\begin{proposition}\label{prop:branchnear80}
All conclusions of Proposition~\ref{prop:ordernear80}
hold with $\widehat\rho_s$ in place of $\rho_s$ and with
component sizes and neighborhoods taken for the identified
classes. Thus the large classes count branch vertices
connected by paths of $K_s$, without requiring degree
three in $K_s$ itself.

More precisely, suppose $q,\beta,\Gamma_{\rm net}$ bounded.
For every fixed $0<\epsilon<1$ there are $c_1,c_2>0$
such that for all large $d$ and all integers
$1\le s\le c_1\log d$,
\[
 \sum_{C:\, |C\cap B_*|\ge d^{c_2/s}}
                        |C\cap B_*|\ \ge\ d^{1-\epsilon}.
\]
Here $C$ ranges over the components of $K_s$.
\end{proposition}
\begin{proof}
Decompose the polar edges into oriented chains and cycles
as in Proposition~\ref{prop:polarbranch80}. Along each
piece the signed principal parts agree by conservation
at vertices of polar degree two. Consequently $K_s$ is
a union of whole pieces. On each included piece choose
an edge $e_0$ of least rational rank and replace each
oriented matrix there by $\mathcal U_e-\mathcal U_{e_0}$.
This difference is regular and its constant has rank
at most $2f_e$ by specialization and operator norm at most
$2\Gamma_{\rm net}$. Hence its nuclear norm is at most
$4f_e\Gamma_{\rm net}$. Outside $K_s$ leave the matrices
unchanged. Their constants have nuclear norm at most
$64s f_e\Gamma_{\rm net}$ by the proof of
Proposition~\ref{prop:ordernear80}.

For a potential on the quotient the subtracted contribution
on a piece is its representative matrix times the difference
of the endpoint potentials. This is zero on a cycle and
also on a chain, whose branch endpoints belong to the same
component of $K_s$. Thus the constant commutator identity
is preserved. Distance from a fixed start in the quotient
has difference at most one on every original edge. Summing
the distance inequalities gives
\[
 s_0\sum_{c,i}\widehat\rho_s(c,i)
       \le 64s\Gamma_{\rm net}\sum_e f_e\le AsD_E ,
 \qquad A=64q\beta\Gamma_{\rm net}.
\]
An identified class of size at most $L$ has at most $2qL$
neighboring classes, whether or not its vertices induce
a connected subgraph. This is the only degree bound used
in the ball count of Proposition~\ref{prop:ordernear80}.
Its exceptional fraction estimate and proximity conclusion
therefore apply with the stated replacements.

To count the branch vertices themselves, take a constant
$A_0\ge\max(1,A)$ uniform in the family, put
$H=\lceil4A_0s\rceil$ and set $L=\lfloor d^{c_2/s}\rfloor$.
Choose $c_2$ and then $c_1$ small enough that
\[
        (1+2qL)^{H+1}\le d^{\epsilon/2}.
\]
Indeed the logarithm on the left is at most
$(4A_0+2)(c_1\log(1+2q)+c_2)\log d$.
Since $L(1+2qL)^H\le d^{\epsilon/2}$, at least half
the vertices lie within distance $H$ of a class of size
greater than $L$ for large $d$. If these large classes
together have $z$ vertices, their neighborhood has at most
$z(1+2qL)^H$ vertices: each successive step adds only
classes of size at most $L$. Thus
$z\ge d^{1-\epsilon/2}/2\ge d^{1-\epsilon}$ for large $d$.
All these classes consist entirely of branch vertices,
which proves the claim.
\end{proof}

\paragraph{Common orders along paths and across cuts.}
At a fixed order, conservation gives more than an incident
edge count. Write $I_e$ for the set of positive $j$ such
that $Z_{e,j}\ne0$. For an interval $I$ write
$N_e(I)=|I_e\cap I|$.

\begin{proposition}\label{prop:orderpaths80}
Let $e\in K_t$ with $t\ge s\ge1$ integers, and choose
$I=(u,128tu]$ with $N_e(I)>t$, and call such an $I$ an
interval associated with $e$. Put
$w=\lceil\log_{128s}(128t)\rceil$.
\begin{enumerate}
\item In any cut crossed by $e$, remove from $I_e\cap I$
all indices occurring on any of the $b$ crossing edges
outside $K_s$, excluding $e$ itself. More than $t-bsw$
indices remain, each occurring on another crossing edge
in $K_s$.
\item For every integer $R\ge1$ there is either a simple
cycle of length at most $2R+1$ through $e$ or a simple
path extending $R$ edges on each side of $e$ such that
all its edges share more than $t/(2q)^{2R}$ indices in
$I$. If $t\ge sw(2q)^{2R}$, these edges all belong to
$K_s$, with a single common interval $(u,128su]$ showing this.
\end{enumerate}
\end{proposition}
\begin{proof}
The $w$ consecutive intervals with successive endpoints
$u(128s)^a$ for $0\le a\le w$, open on the left and
closed on the right, cover $I$. An edge outside $K_s$
accounts for at most $sw$ of its indices. For every
$j\in I_e\cap I$, sum the circulation equations of
Proposition~\ref{prop:polargraph80} over one side of
the cut. The signed crossing matrices sum to zero and
the one on $e$ is nonzero. This proves the first claim.

For each such $j$ the edges carrying $j$ contain a simple
cycle through $e$: otherwise removing $e$ separates its
endpoints in that support, contradicting the same cut
identity. Fix one such cycle per index and traverse it
with $e$ oriented in a fixed direction. Record the next
$R$ edges and the preceding $R$ edges, continuing cyclically
if necessary. There are at most $(2q)^{2R}$ records by the
degree bound. Some record occurs more than $t/(2q)^{2R}$
times. Its consecutive walk of length $2R+1$ either has
distinct vertices or completes a simple cycle through $e$
before or at its last step. All recorded edges carry all
indices assigned to this record. Under the last numerical
condition one of the $w$ intervals contains more than $s$
of these same indices.
\end{proof}

\begin{corollary}\label{cor:orderpaths80}
Assume bounded $q,\beta,\Gamma_{\rm net}$ and fix
$0<\epsilon<1$. For all sufficiently large $d$ at least
$d^{1-\epsilon}$ vertices of full polar degree at least
three have the following property. Each lies on a simple
cycle or a simple path whose edges share more than
$\lfloor\sqrt{\log d}\rfloor$ pole indices in one interval
showing membership in $K_{\lfloor\sqrt{\log d}\rfloor}$.
In the path case the vertex is at least
$\lfloor(\log_{2q}\log d)/8\rfloor$ steps from both ends.
In particular at least two incident edges belong to that
same graph.
\end{corollary}
\begin{proof}
Take $t=\lfloor c_1\log d\rfloor$ in
Proposition~\ref{prop:branchnear80}. Each counted class
has size greater than one since $d^{c_2/t}>1$. Thus each
counted vertex is incident to an edge of $K_t$.
Use the second assertion of Proposition~\ref{prop:orderpaths80}
with $s=\lfloor\sqrt{\log d}\rfloor$ and
$R=\lfloor(\log_{2q}\log d)/8\rfloor$. For large $d$,
$w\le3$ since $(128s)^3\ge128t$, and
$(2q)^{2R}\le(\log d)^{1/4}$. Hence $sw(2q)^{2R}\le t$.
The path or cycle obtained through the chosen incident
edge has the stated property.
\end{proof}

Conservation alone cannot replace two by three in this
conclusion. Take two disjoint even cycles of the same
length at least four and join corresponding vertices by
a matching. Put unit circulations on the two cycles at
each index $1,\ldots,t+1$. At the separate index $t+2$
put unit circulations on disjoint squares obtained by
pairing consecutive matching edges in cyclic order.
Every vertex has polar degree three, but every matching
edge has only one index. For $1\le s\le t$ the graph
$K_s$ consists exactly of the two cycles, as seen by
using $u=1/2$ for indices $1,\ldots,s+1$. This tests
the conservation step alone.

\paragraph{Branching or disjoint paths with identical coefficients.}
A short cycle component of $K_s$ can have extra polar
edges incident to its vertices outside $K_s$. Although the
principal parts need no longer agree around this cycle,
their differences can still be controlled.

\begin{proposition}\label{prop:orderpacking80}
Suppose $q,\beta,\Gamma_{\rm net}$ bounded and fix
$0<\epsilon<1$. There is a constant $c>0$ such that for
all sufficiently large $d$, writing
\[
 t=\lfloor c\log d\rfloor,\qquad
 1\le s\le\sqrt{\log d},\qquad
 w=\lceil\log_{128s}(128t)\rceil,\qquad
 R=\left\lfloor\frac{t}{16qsw}\right\rfloor ,
\]
the following alternative holds for every integer $s$
in the indicated range.
\begin{enumerate}
\item At least $d^{1-\epsilon}$ vertices have degree at
least three in $K_s$.
\item There are at least $d^{1-\epsilon}$ vertex-disjoint
simple paths of length $2R+1$ in $K_s$. All vertices on
each path have degree two in $K_s$. In an interval
$(u,128tu]$ depending on the path, more than $t/2$ indices
have nonzero coefficients identical along the whole path
when oriented in traversal order. Equality is asserted
separately at each such index.
\end{enumerate}
For $s=\lfloor\sqrt{\log d}\rfloor$ the length is
$\gg\sqrt{\log d}$, and for fixed $s$ it is
$\gg_s\log d/\log\log d$.
\end{proposition}
\begin{proof}
Uniformly in $s$, $w=O(\log\log d)$ and $R$ tends to
infinity. Each interval $(u,128tu]$ is covered by $w$
successive intervals of ratio $128s$, as in
Proposition~\ref{prop:orderpaths80}. Thus each edge
outside $K_s$ has at most $sw$ indices in it. In
particular $K_t\subseteq K_s$.

\proofstep{Removing short cycle components}
Consider a component of $K_s$ that is a simple cycle of
length at most $2R+1$. Orient its edges cyclically and
subtract from each oriented rational matrix the same
one of least rational rank on this cycle. The subtraction
does not affect the commutator sum for any potential,
by telescoping. At a vertex the difference of the two
successive oriented coefficients equals a signed sum
from edges outside $K_s$, by conservation. Thus in any
interval $(u,128tu]$ the union of indices at which these
two coefficients differ, taken over all vertices of the
cycle, has size at most
\[
              (2R+1)2qsw\le 6Rqsw\le t .
\]
All negative coefficients of the differences vanish
outside this union within the interval.

For an edge $e$ on the cycle the difference has rational
rank at most $2f_e$ and constant of operator norm at most
$2\Gamma_{\rm net}$. Its constant has rank at most
$128t f_e$ by Lemma~\ref{lem:orderwindow80} and the
single-matrix compression proof of
Proposition~\ref{prop:orderdiff80} with identity projections.
That proof only uses the rational rank and the set of pole
indices. Hence the new nuclear norm is at most
$256t f_e\Gamma_{\rm net}$.

\proofstep{Counting the remaining edges}
Let $K$ consist of all edges of $K_t$ outside the cycle
components just treated. Leave every matrix off these
cycles unchanged. Outside $K$ every unchanged constant
has nuclear norm at most $64t f_e\Gamma_{\rm net}$ by
Proposition~\ref{prop:ordernear80}. Give $K$ length zero
and all other edges length one. By the distance argument
of Proposition~\ref{prop:polargraph80} the mean distance
is at most $256t q\beta\Gamma_{\rm net}$ and at least
\[
       h\left(1-(2|K|+1)(2q+1)^h/d\right)
\]
for any positive integer $h$. Take
$h=\lfloor(\epsilon/4)\log_{2q+1}d\rfloor$. If
$|K|\le d^{1-\epsilon/2}$ the lower bound is $(1-o(1))h$,
whereas choosing $c$ sufficiently small makes the upper
bound at most $h/2$. Thus $|K|>d^{1-\epsilon/2}$.

\proofstep{Propagation}
From an edge of $K$ follow both directions in $K_s$,
continuing uniquely at each vertex of degree two. Stop
upon meeting a branch vertex, or after adding $R$ edges
on either side and checking the degrees at both ends.
At each inspected vertex at most $2qsw$ indices in the
starting interval occur on incident edges outside $K_s$.
Over at most $2R+2$ vertices their union has size at most
$8Rqsw\le t/2$. At all other indices conservation propagates
the original coefficient unchanged across degree-two
vertices. In particular a degree-one endpoint cannot be
reached before a branch, since this would force each
surviving coefficient to be zero. A repetition without
branching would close a cycle component of length at most
$2R+1$, already excluded. Hence unless a branch is reached
we obtain exactly the path and coefficients asserted.

Each branch vertex accounts for at most $2q(R+1)$
starting edges by tracing back along degree-two vertices.
If the first alternative fails this accounts for
$o(d^{1-\epsilon/2})$ edges. Among the remaining paths,
one selected path meets paths from at most $4R+3$ starting
edges: their central edges must lie within $2R+1$ edge
positions in either direction along the same degree-two
chain or cycle. Successively selecting a path and removing
all intersecting ones therefore gives at least
$d^{1-\epsilon/2}/(2(4R+3))\ge d^{1-\epsilon}$ disjoint
paths for large $d$. The length estimates follow from
the formula for $R$, since $w\le3$ in the square-root case.
\end{proof}

\paragraph{Variation along the same chain.}
Long stretches with identical coefficients could in
principle come from repeating one principal part along
an entire chain. The comparison also forces variation
when there are few branch vertices.

\begin{proposition}\label{prop:orderpairs80}
Under the assumptions and notation of
Proposition~\ref{prop:orderpacking80}, decreasing $c$ if
necessary, either at least $d^{1-\epsilon}$ vertices
have degree at least three in $K_s$, or there are at least
$d^{1-\epsilon}$ pairs of paths with the following properties.
\begin{enumerate}
\item All paths in the pairs are mutually vertex-disjoint
and have length $R+1$. The two paths in each pair lie
on one chain of $K_s$ through vertices of degree two,
possibly on a cycle, and are oriented consistently along it.
\item For more than $t/2$ indices in a single interval
$(u,128tu]$ per pair, the oriented coefficient is constant
along each path and the two values differ. One of the
two values may be zero, depending on the index.
\item The stretch connecting the two paths along the chain,
including the paths, contains more than $8R$ distinct
oriented principal parts.
\end{enumerate}
\end{proposition}
\begin{proof}
Partition $K_s$ into maximal chains with interior degree
two, and cycles for the components with every degree two.
Allow a chain to return to its starting branch vertex.
Orient each piece in traversal order. Call two edges on
one piece separated if their oriented coefficients differ
at more than $t$ indices in some interval $(u,128tu]$.
On each piece choose a maximal matching of separated
pairs of edges, meaning that no edge is used twice and
no further pair can be added. Let $M$ count all matched
pairs and $B$ all vertices of degree at least three in $K_s$.

\proofstep{A lower bound for the matching}
On a piece with unmatched edges choose one of them of
least rational rank as reference. Subtract its oriented
rational matrix from every edge on the piece, including
the matched edges. On a fully matched piece do nothing.
At each unmatched edge $e$ the difference has rational
rank at most $2f_e$ and constant norm at most
$2\Gamma_{\rm net}$. By maximality its pole set has at
most $t$ indices in every interval of ratio $128t$.
As in Proposition~\ref{prop:orderpacking80}, its constant
therefore has nuclear norm at most $256t f_e\Gamma_{\rm net}$.
Edges outside $K_s$ are unchanged and satisfy the same bound
since $sw\le t$.

Identify the endpoints of each chain with one another,
so that every subtraction telescopes in the commutator.
This pairs the two leaves of each path component, without
identifying leaves from unrelated components. Additionally
identify the two ends of each matched edge. Give all
original edges length one in the quotient. The matched
edges now contribute nothing to distance potentials.
The mean distance is at most $256t q\beta\Gamma_{\rm net}$
by the nuclear norm bound.

To count close pairs, mark all branch vertices and all
leaves on chains ending at a branch, at most $(1+2q)B$
vertices. Also mark the endpoints of matched edges and,
if such an endpoint is a leaf of a path component, its
paired leaf. This adds at most $8M$ vertices. The marked
set is a union of identification classes. All remaining
classes have size at most two. Put $z=(1+2q)B+8M$.
Starting at the marked set and enlarging a neighborhood
one step at a time adds at most $4q$ vertices per previous
vertex, since every newly met class is unmarked. Outside
the resulting radius-$h$ neighborhood, balls of radius
$h$ have at most $2(1+4q)^h$ vertices. Hence
\[
 h\left(1-\frac{(z+2)(1+4q)^h}{d}\right)
                   \le 256t q\beta\Gamma_{\rm net}.
\]
Taking $h=\lfloor(\epsilon/4)\log_{1+4q}d\rfloor$ and
$c$ sufficiently small forces $z>d^{1-\epsilon/2}$.
If the branch alternative fails, $M\ge d^{1-\epsilon/2}/16$
for large $d$.

\proofstep{From edges to paths}
Use the segment of the oriented piece between the matched
edges, cutting a cycle at a fixed vertex to order its edges.
In the associated interval each transition through a
degree-two vertex changes at most $2qsw$ coefficients by
conservation, as in Proposition~\ref{prop:orderpacking80}.
Thus the segment requires more than $t/(2qsw)\ge8R$
transitions. In fact it contains more than $8R$ distinct
principal parts: erase loops in the sequence of coefficient
lists restricted to the interval, deleting the entries
after a repeated list's first occurrence through its next
occurrence. The endpoint lists are preserved and consecutive
lists still differ in at most $2qsw$ positions. The same
transition bound holds after all repetitions are removed.

Keep the first and last $R+1$ edges of this segment.
Discard pairs with a matched edge within $R+1$ edge
positions of a branch endpoint of its piece. There are
at most $4q(R+2)B$ such pairs, negligible compared with
$M$. On a cycle component also discard pairs whose matched
edges have cyclic separation at most $2R+2$ in the other
direction. In fact there are none, since the transition
bound applies in that direction as well. The two retained
paths are therefore simple and disjoint. The transitions
within them affect at most $4Rqsw\le t/4$ indices in
total, giving the asserted persistent differences.

Finally each chosen path meeting another forces their
matched starting edges to lie within $2R+1$ positions
of each other along the same piece, since no chosen path
touches a branch vertex. Each edge starts at most one
path by the matching property. Selecting one pair and
discarding all pairs touching it removes at most
$2(4R+3)$ pairs including itself. Since $R=O(\log d)$,
at least $d^{1-\epsilon}$ pairs can be kept for large $d$.
\end{proof}

\begin{corollary}\label{cor:ordersegments80}
In the second alternative of Proposition~\ref{prop:orderpairs80}
when the branch bound fails, the entire connecting paths,
including the two end paths of each pair, may be chosen
mutually vertex-disjoint. On each such path the lists of
oriented coefficients in its associated interval have
affine dimension greater than $8R$ over $\Q$. Even after
restriction to the indices of persistent difference on
the two end paths, this dimension is greater than $6R$.
These dimension bounds concern each path separately.
\end{corollary}
\begin{proof}
Use the same pieces and separation criterion, cutting
each cycle at one vertex for purposes of ordering.
Instead of matching arbitrary edges, take the shortest
initial segment containing a separated pair, record that
pair and remove the entire segment. Repeat on the remaining
final segment until there is no separated pair left. Write $M$
for the total number of removed segments. Each recorded
pair uses the last edge of its segment. Partition each
removed segment into its last edge and the preceding
nonempty block. Include any nonempty remaining final segment as one
further block. No block has a separated pair.

On each block subtract the oriented matrix of an edge of
least rational rank in that block. Identify the two end
vertices of each block to make its subtraction telescope.
As in the proof of Proposition~\ref{prop:orderpairs80},
the resulting constants on the blocks have nuclear norm
at most $256t f_e\Gamma_{\rm net}$ at edge $e$, and the
same bound holds outside $K_s$. Mark the $B$ branch
vertices and the leaves of chains incident to them.
On every piece with at least one removed segment mark
all block endpoints as well. A piece with $m\ge1$ removals
has at most $2m+1$ blocks and hence at most $2m+2\le4m$
endpoints in their consecutive ordering. Thus the marked
set has size at most $z=(1+2q)B+4M$. It is a union of
identification classes, since an untouched path component
only pairs its two leaves and an untouched cycle makes
no identification. The unmarked classes have size at
most two. The same neighborhood and mean distance bounds
as in Proposition~\ref{prop:orderpairs80} now give
$z>d^{1-\epsilon/2}$ for sufficiently small $c$.

When $B<d^{1-\epsilon}$ this gives $M\gg d^{1-\epsilon/2}$.
Take the portion of each removed segment between its two
recorded edges, including both. These portions are
edge-disjoint. Discard those touching a branch vertex,
at most $2qB$ of them by the degree bound. A remaining
portion is simple: only a whole cycle could repeat a
vertex, and the first and last edges of such a cycle
cannot be separated because the closing transition
changes at most $2qsw<t$ entries in any associated
interval. Each remaining portion can meet others only
at its two endpoints, with at most one other portion
per endpoint by degree at most two. Greedy selection
therefore keeps at least a third, enough for the
claimed number of disjoint paths.

For a selected portion write $v_i$ for the coefficient
list of its $i$th edge in the associated interval,
viewed as a vector of rational matrices. Its affine
dimension is the dimension of the span of the consecutive
differences $v_{i+1}-v_i$, by telescoping. Select a basis
from these differences. Each basis member has at most
$2qsw$ nonzero positions by conservation. Their supports
together contain the support of the endpoint difference,
which has more than $t$ positions. Thus the dimension
exceeds $t/(2qsw)\ge8R$. In particular there is room for
the two disjoint end paths of length $R+1$. Removing all
positions changed within either end path loses at most
$4Rqsw\le t/4$ positions. Restricting to the remaining
positions of the endpoint difference gives constant but
different values on the two ends, and the same basis
argument on the restricted lists gives dimension greater
than $3t/(8qsw)\ge6R$.
\end{proof}

\paragraph{Dependence between paths.}
There is a constraint on how the preceding local dimensions
can overlap. We count an order on a path only once, even
if many transitions on the path use it.

\begin{proposition}\label{prop:orderoverlap80}
Take $P$ disjoint connecting paths from the proof of
Corollary~\ref{cor:ordersegments80}. For each path $p$
let $J_p$ consist of the more than $3t/4$ persistent
differing indices obtained there. At an interior vertex
$v$ of $p$ let $D_v$ be the principal part of the outgoing
oriented matrix minus that of the incoming oriented matrix.
Put
\[
 r=\dim_{\Q}\operatorname{span}\{D_v\},\qquad
 m_j=\#\{p:[x^{-j}]D_v\ne0\ \text{for some interior }v
                                      \text{ of }p\}.
\]
Here the span uses all the paths and all negative orders.
Then $r\max_j m_j>6RP$. More precisely, for any real
$L\ge0$ put $H_L=\{j:m_j>L\}$. We have
\[
 \sum_p (|J_p\setminus H_L|)\le 2qsw\,rL .
\]
Consequently more than half the paths each have more than
$t/4$ indices in $J_p$ occurring on more than $2RP/r$
paths. Each such index occurs on more than $RP/r$ distinct
edges outside $K_s$.
\end{proposition}
\begin{proof}
Make a rational matrix with one row per $D_v$ and one
column per order and matrix entry, omitting zero columns.
There are finitely many columns. Remove all columns of
orders in $H_L$ and select a column basis of the remaining
matrix. It has at most $r$ members. Restricting the rows
to any one path preserves the spanning assertion for these
columns. Each basis column is nonzero on at most $L$ paths,
so the sum of the ranks of the individual path restrictions
is at most $rL$.

On path $p$ restrict further to $J_p\setminus H_L$.
The sum of the transition rows is the difference of the
endpoint lists, nonzero at every retained index. Each
transition row is supported on at most $2qsw$ of these
indices. Hence a row basis must have at least
$|J_p\setminus H_L|/(2qsw)$ members by the support argument
of Corollary~\ref{cor:ordersegments80}. This proves the
sum estimate. Taking $L=\max_j m_j$ gives the first
claim since $t/(2qsw)\ge8R$.

Now set $L=2RP/r$. The sum is at most
$4qsw RP\le tP/4$. Each path with at most $t/4$ indices
of $J_p$ in $H_L$ contributes more than $t/2$ to that
sum, proving the majority assertion. At an interior
vertex the two path edges are the only incident edges
of $K_s$. By conservation a nonzero transition coefficient
requires some incident edge outside $K_s$ at that order.
Each such edge can serve at most two of the disjoint
paths, proving the final bound.
\end{proof}

In particular if $r\le RP^{1-\alpha}$ with $0<\alpha<1$,
one interval of ratio $128t$ contains more than $t/4$
distinct orders each present on more than $P^\alpha$
edges outside $K_s$. The edges may depend on the order.
This is a necessary condition for the stated dimension
bound and does not presume independence across paths.

\paragraph{Weighted overlap and common orders.}
We can control all multiplicity cutoffs at once. This
also gives a version in which a common order must have
different endpoint values on every selected path.

\begin{proposition}\label{prop:weightedpaths80}
In Proposition~\ref{prop:orderoverlap80} let
$N=\lfloor3t/4\rfloor+1$ and choose any $N$-element
subset $A_p\subseteq J_p$ on each path. Use either of
the following two conventions for a set $S_p$, a rank
$r_0$ and a bound $C$.
\begin{enumerate}
\item Take $S_p$ to be all orders occurring in some
transition $D_v$ on $p$, $r_0=r$ and $C=2qsw$.
\item Take $S_p$ to be the support in orders of
$E_p=\sum_{v\ {\rm interior\ to}\ p}D_v$,
$r_0=\dim_{\Q}\operatorname{span}\{E_p\}$ and $C=N$.
\end{enumerate}
Put $\mu_j=\#\{p:j\in S_p\}$ and $\alpha=N/(Cr_0)$.
Then $0<\alpha\le1$ and
\[
 \sum_p\sum_{j\in A_p}\frac1{\mu_j}\le C r_0,
 \qquad \sum_{p,p'}|A_p\cap S_{p'}|
                          \ge \alpha NP^2 .
\]
At least $\alpha P^2/2-P$ ordered pairs of distinct paths
have overlap $|A_p\cap S_{p'}|\ge\alpha N/2$.
For each integer $1\le k\le\alpha P/4$, at least half
the paths $p$ admit $k$ distinct other paths
$p_1,\ldots,p_k$ with
\[
       |A_p\cap S_{p_1}\cap\cdots\cap S_{p_k}|
                              \ge N(\alpha/4)^k .
\]
\end{proposition}
\begin{proof}
In both conventions $A_p\subseteq S_p$ by telescoping.
Stack the transition rows as in
Proposition~\ref{prop:orderoverlap80}, or stack just one
row $E_p$ per path in the second case. Order the nonzero
columns by increasing $\mu_j$ of their order $j$, and
retain a column precisely when independent of the
previously retained ones. Write $\mathcal B$ for this
basis and $\mu(b)$ for the multiplicity of the order of
column $b$. For each integer $1\le L\le P$, the retained
columns of multiplicity at most $L$ span that entire
initial segment. On restriction to path $p$ each row has at most
$C$ nonzero orders within $A_p$. Every order in $A_p$
occurs there. The row support argument applied to the
initial segment, followed by counting the paths on which each
basis column is nonzero, gives
\[
 \sum_p\#\{j\in A_p:\mu_j\le L\}
          \le C\sum_{b\in\mathcal B:\,\mu(b)\le L}\mu(b).
\]
Multiply by $1/L-1/(L+1)$ for $L<P$ and by $1/P$ for
$L=P$, then sum. Each order occurrence receives weight
$1/\mu_j$ and each basis column contributes just $C$. This
proves the first estimate, whose left side is at least
$N$. Cauchy--Schwarz over the $NP$ occurrences gives
\[
 \sum_{p,p'}|A_p\cap S_{p'}|
   =\sum_p\sum_{j\in A_p}\mu_j\ge (NP)^2/(Cr_0).
\]
Each overlap is at most $N$, so those at least $\alpha N/2$
must number at least $\alpha P^2/2$, including at most
$P$ diagonal pairs.

For at least half the paths the sum of reciprocals over
$A_p$ is at most $2Cr_0/P$. Fix such a path. Again by
Cauchy--Schwarz, the average of $\mu_j$ over $A_p$ is at
least $\alpha P/2$. Select $k$ other paths uniformly
without replacement. The probability that they all use
$j\in A_p$ is
\[
      \prod_{i=1}^k\frac{\mu_j-i}{P-i}
          \ \ge\ \left(\frac{\max(0,\mu_j-k)}P\right)^k ,
\]
where the product vanishes if $\mu_j\le k$. The lower
bound is convex in $\mu_j$, so averaging gives at least
$(\alpha/2-k/P)^k\ge(\alpha/4)^k$. The expected count
proves the assertion.
\end{proof}

For the first convention the reciprocal bound also holds
with all of $J_p$ in place of $A_p$, by the same support
argument. In the second convention the common orders have
different values at the two endpoints of every selected
path. Constancy throughout both end portions is guaranteed
only on the distinguished path $p$.

\paragraph{Persistence on all selected paths.}
It is useful to discard changes near the ends \emph{before}
choosing the other paths. In this way the guaranteed
length of the end portions need not decrease with the
number of paths chosen.

\begin{proposition}\label{prop:commonends80}
Use the second convention of
Proposition~\ref{prop:weightedpaths80}, with $b=r_0$ and
$P\ge2$. For an integer $0\le h\le R$, let $G_p(h)$
consist of the indices at which the oriented coefficient
is constant on the first $h+1$ edges of path $p$, constant
on its last $h+1$ edges, and different on the two portions.
Set
\[
 a=\frac{4hqsw}{N},\qquad
 D=\max\{0,\lfloor P/(2b)-1-(P-1)a\rfloor\}.
\]
For at least half the paths $p$ the following assertions
hold for every $1\le k\le D$, with the choices allowed
to depend on $k$:
\begin{enumerate}
\item Some $k$ distinct other paths $p_1,\ldots,p_k$ satisfy
\[
 |A_p\cap G_{p_1}(h)\cap\cdots\cap G_{p_k}(h)|
             \ge N\binom{D}{k}\big/\binom{P-1}{k}.
\]
\item For every integer $1\le l\le M=\lfloor ND/(P-1)\rfloor$
there is a set of $l$ indices in $A_p$ belonging to
$G_{p'}(h)$ on at least
$(P-1)\binom{M}{l}/\binom{N}{l}$ other paths $p'$.
\end{enumerate}
In both cases the distinguished path itself has persistence
on its full end portions of length $R+1$. For at least
one distinguished path both bounds hold with $P/b$ in
place of $P/(2b)$ in the definition of $D$.
\end{proposition}
\begin{proof}
The reciprocal estimate with $C=N$ gives at least half
the paths with $\sum_{j\in A_p}1/\mu_j\le 2Nb/P$,
and at least one with the factor two omitted. Hence the
average of $\mu_j$ on $A_p$ is at least $P/(2b)$ or
$P/b$, respectively, by Cauchy--Schwarz.

Fix such a $p$ and form the incidence matrix with rows
the other paths $p'$ and columns $j\in A_p$, first using
membership in $S_{p'}$. Its average column sum is at
least $P/(2b)-1$ in the first case. All columns lie in
the single associated interval of $p$. Each transition
on \emph{any} of the other paths changes at most $2qsw$
coefficients in this interval by conservation, since its
interior vertex has degree two in $K_s$. Thus replacing
$S_{p'}$ by $G_{p'}(h)$ loses at most $4hqsw$ entries
per row, even when the other associated intervals differ.
The new column sums average at least $D$ and the new row
sums average at least $M$. The same calculation applies
with the improved average for one path.

For nonnegative integer counts with average at least $D$,
the average of their $k$th binomial coefficients is at
least $\binom{D}{k}$. Indeed the first differences
$\binom{j}{k-1}$ are nondecreasing in $j$, so transferring
one unit from a larger count to a smaller one when they
differ by at least two cannot increase the sum. Apply this
to the column sums and count choices of $k$ rows in each
column. Averaging over row subsets proves the first bound.
Interchanging rows and columns proves the second.
\end{proof}

For example, if $P\ge16b$, choose
\[
          h=\min\{R,\lfloor N/(32bqsw)\rfloor\}.
\]
Then $D\ge P/(4b)$ since taking the floor introduces an error of at most one.
For each $1\le k\le P/(8b)$ the first bound gives at least
$N/(8b)^k$ common indices, by comparing the factors in
the binomial quotient. The end length is at least
$3R/(8b)$ since $N>3t/4$ and $R\le t/(16qsw)$.
The order count can be less than one as a real lower bound;
any positive bound still gives an index by integrality.
The two constant values at that index may depend on the path.

\paragraph{A common set on many disjoint paths.}
Two different size parameters can be used here. The first
is the dimension of the endpoint differences. The second
counts the available indices, regardless of their numerical
size.

\begin{corollary}\label{cor:manycommon80}
Assume bounded $q,\beta,\Gamma_{\rm net}$ and fix
$0<\epsilon<1$. Use Proposition~\ref{prop:orderpacking80}
and Corollary~\ref{cor:ordersegments80} with $\epsilon/2$
and sufficiently small $c>0$. Suppose the branch alternative
there fails. Take the resulting $P\ge d^{1-\epsilon/2}$
paths, $N$ and $A_p$ as in Proposition~\ref{prop:weightedpaths80}.
Write $b$ for the dimension of the endpoint differences,
$U=|\bigcup_p A_p|$, and $V$ for the largest number of
indices of this union in any interval $(u,128tu]$.
For large $d$ each of the following conclusions gives
at least $d^{1-\epsilon}$ paths with a common set of
indices. On every such path the coefficient at each
selected index is constant on each of the two specified
end portions, with different values on the two portions.
\begin{enumerate}
\item If $b\le R$, one can take at least $N/(8b)$ common
indices and end lengths at least $3R/(8b)$.
\item Without a dimension bound one can take the full
end lengths $R+1$ and any positive integer $l$ of common
indices satisfying
\[
 l\le N/2,\qquad
 \min\{(2U/N)^l,\ U(2V/N)^l\}\le d^{\epsilon/2}.
\]
\end{enumerate}
In either case the common indices lie in a single interval
of ratio $128t$. The two conclusions may select different
families of paths.
\end{corollary}
\begin{proof}
In the first case $P\ge16b$ for large $d$. Take $h$ as in
the example following Proposition~\ref{prop:commonends80}.
Then $M\ge\lfloor N/(4b)\rfloor\ge N/(8b)$, since
$N>3t/4$ and $b\le R\le t/(16qsw)$. Use the second
assertion there with $l=M$. Including the distinguished
path gives at least
\[
     1+(P-1)/\binom{N}{M}\ \ge\ P\,2^{-N}
\]
paths. We may take $c$ small enough that $2^N\le d^{\epsilon/2}$
since $N\le t\le c\log d$ for large $d$.

For the other assertion count all $l$-subsets of each
$A_p$, with repetitions across paths. A single subset
occurs at least
\[
         P\binom{N}{l}\big/\binom{U}{l}
              \ \ge\ P(N/(2U))^l
\]
times by comparing factors. Alternatively group the paths
by the least element $a$ of $A_p$. Some group has size
at least $P/U$. Its union lies in $[a,128ta)$, since
each member set lies in an interval of ratio $128t$.
This finite union is covered by one interval $(u,128tu]$
by taking $u$ sufficiently close to $a$ from below. Thus
the group uses at most $V$ indices. Repeating the count
within the group gives at least $(P/U)(N/(2V))^l$ paths.
Taking the better bound proves the claim, since every
selected subset lies in the persistent set of each path
counted.
\end{proof}

For example, $U=d^{o(1)}$ permits a number of common
indices tending to infinity, by taking the integer part of
\[
 \min\left\{\frac N2,\frac{\epsilon\log d}{2\log(2U/N)}\right\}.
\]
If also $V=O(N)$, the second choice in the minimum of
the corollary permits $\gg\log d$ common indices.
The total number of distinct nonzero pole indices on all
edges bounds $U$ above, and is itself at most $p_*-n$
by Proposition~\ref{prop:traveljet80}. No upper bound
of size $d^{o(1)}$ on either quantity is assumed in the
comparison problem.

\paragraph{Dependence on the parameter.}
The number of pole indices is not intrinsic to the parameter
or to the ranks of the coefficient spaces. In fact the
same interval of indices can be made to occur on every
polar edge.

\begin{proposition}\label{prop:ordersubstitution80}
Fix a normalized comparison of accuracy $n$ and inverse
pole order $p_*=p$. Suppose $m=p-n\ge1$. For any integer
$a>m$ there is a rational substitution preserving the
parameter, copy count, all constant moving responses and all
rational edge ranks $f_e$. The resulting accuracy is at
least $an$ and the normalized inverse pole order is $ap$.
On every edge with original support $I_e$ the new support
is exactly
\[
              \bigcup_{j\in I_e}\{j,j+1,\ldots,aj\}.
\]
In particular every polar edge carries every index from
$m$ to $a$. The span of the negative coefficient matrices
on each edge is unchanged. The same support rule can be
required simultaneously for any prescribed finite list of
rational linear combinations of the edge responses.
\end{proposition}
\begin{proof}
Substitute for the old variable the function
\[
                \phi(x)=x^a/(1+\lambda x)^{a-1}
\]
with $\lambda$ rational to be chosen. Every nonzero
rational function of order $v$ acquires order $av$, by
factoring out its leading power. Thus substitution is
injective, preserves ranks by minors, respects the inverse
equations and preserves zero row orders. Clearing any
denominators regular and nonzero at zero by row units
does not change the inverse order or the moving responses.
The active derivatives commute with substitution since
it is independent of the varied test entry.

By Proposition~\ref{prop:traveljet80} no moving response
has a pole of order greater than $m$. Regular terms
preserve their constants. A negative power transforms as
\[
         \phi(x)^{-j}=x^{-aj}(1+\lambda x)^{(a-1)j},
\]
which has no constant term. Thus even before grouping
by edges the constants are unchanged. For any response
with negative coefficients $Z_j$ the new coefficient
at index $i>0$ is
\[
       \sum_{1\le j\le m:\ j\le i\le aj}
            \binom{(a-1)j}{aj-i}\lambda^{aj-i} Z_j .
\]
Distinct $j$ give distinct powers of $\lambda$. Whenever
a summand uses a nonzero $Z_j$, at least one entry of
the sum is therefore a nonzero polynomial. Avoiding its
finitely many roots for every such index and every member
of the finite list proves the support assertion. Finally
the coefficient at $aj$ is $Z_j$ plus a combination of
$Z_{j'}$ with $j'>j$. Descending induction recovers all
the old coefficients, proving equality of spans.
\end{proof}

For comparison, the monomial substitution $x\mapsto x^a$
merely multiplies all pole indices by $a$. The proposition
instead makes $K_s$ the full polar graph for any prescribed
finite range of $s$, by choosing $a$ so large that
$[m,a]$ contains $m,\ldots,m+s$ for all those $s$ and
using $u=m/2$. Thus a comparison with even one polar edge
admits arbitrarily many distinct indices at fixed parameter
and fixed constant responses. This operation does not
bound the minimum number of indices needed, nor does it
preserve the degree-two paths in a particular $K_s$.

\begin{corollary}\label{cor:freeorders80}
For the rotation selectors at sufficiently large levels,
even if the initial comparison has no polar edges, one
can prescribe any finite nonempty set $J$ of additional
indices above $p-n$ at an absolute additive parameter size.
More precisely the old coefficients through index $p-n$
and the constant responses are unchanged, the union of
the new supports above $p-n$ is exactly $J$, the accuracy
is at least $n$, and the inverse pole order is $n+\max J$.
\end{corollary}
\begin{proof}
Use the scaled old value $w$ and the one scaled vanishing
computation $v$ of Proposition~\ref{prop:polarappend80}.
Put $j_0=\max J$ and replace just the final equation by
\[
        x^{n+j_0}z=x^{j_0}w+
                   \left(\sum_{j\in J}x^{j_0-j}\right)v .
\]
This uses no further positions. The same triangular inverse
bound is $\max(p,n+j_0)=n+j_0$. Each added index has
coefficient $I\otimes D_e$ on edge $e$, with some $D_e$
nonzero. No old pole overlaps it, so the moving response
bound forces equality at $j_0$ after normalization.
\end{proof}

\paragraph{Recovery from selected coefficients.}
The mixing in Proposition~\ref{prop:ordersubstitution80}
has an exact minor criterion. We may take the rational
$\lambda$ there positive, since only finitely many values
were excluded.

\begin{proposition}\label{prop:orderminors80}
Write $Z_j$ for the original coefficient at index $j$ and
$Y_i$ for the transformed one, so $Y_i=\sum_{j=1}^m T_{ij}Z_j$
with
\[
 T_{ij}=\lambda^{aj-i}\binom{(a-1)j}{i-j},
 \qquad 1\le i\le am,\quad 1\le j\le m ,
\]
taking out-of-range binomial coefficients to be zero.
For strictly increasing row indices $i_1,\ldots,i_k$
and column indices $j_1,\ldots,j_k$ the minor is positive
if
\[
                j_\nu\le i_\nu\le aj_\nu
                         \qquad(1\le\nu\le k)
\]
and zero otherwise. In particular every square minor
in the rows $m\le i\le a$ is positive.
\end{proposition}
\begin{proof}
Strip off the positive row factors $\lambda^{-i}$ and
column factors $\lambda^{aj}$. Use the nonintersecting
path determinant argument of Lindstr\"om and Gessel--Viennot
\cite[Theorem~10.13.1, p.~50]{KrattOrder80}, which we
give here for this matrix. A path from
$(-(a-1)j,j)$ to $(0,i)$ taking steps $(1,0)$ and $(1,1)$
has exactly $i-j$ rising steps among $(a-1)j$ steps, giving
the stated count. The graph is acyclic by increasing first
coordinate and one may restrict to the finite rectangle
containing all these paths.

Expand the determinant as a signed count of families
joining the chosen sources to permuted targets. If two
paths meet, take the first common vertex in lexicographic
order of coordinates among all intersections and choose
the first pair there in source order. Swap their tails
after this vertex. The same vertex and pair are chosen
on repetition, since all earlier portions and all paths
at that first coordinate are unchanged. The target
permutation changes sign, so all intersecting families
cancel.

For two indices $j<j'$ the path from $j'$ starts farther
left and is strictly above the other at the latter's
start. Reversal of height order requires equality at an
integer abscissa, since the difference changes by at
most one per step. Disjoint paths therefore match sources
to targets in increasing order. This proves necessity
of the displayed inequalities. Conversely, when they
hold, let every path rise as early as possible. Its height
at abscissa $x$ is
\[
                   \min\{i_\nu,x+aj_\nu\}.
\]
Both arguments increase strictly with $\nu$ wherever
the paths coexist. The resulting paths are disjoint and
give a positive contribution.
\end{proof}

\begin{corollary}\label{cor:orderrecover80}
If $a\ge2m-1$ in Proposition~\ref{prop:ordersubstitution80},
any $m$ indices in $[m,a]$ recover the original principal
parts simultaneously on every edge by the same rational
linear combinations. In particular the selected coefficient
matrices have exactly the original span on each edge.
If the support is known to lie in a specified set of
$k$ indices, any $k$ indices of the interval suffice when
available. For unknown support of size at most $k$,
any $\min(2k,m)$ available indices suffice.
\end{corollary}
\begin{proof}
For known support invert the corresponding square submatrix
of $T$ entry by entry on the matrix data. The full case
uses every column. Conversely each selected coefficient
is already a rational combination of the original ones.
For unknown support the difference of two candidates has
at most $\min(2k,m)$ positions. Restricting to those columns
and as many selected rows proves uniqueness. One can
recover the list by solving for each possible support
and checking all selected rows.

These sample counts are sharp for unrestricted rational
coefficient lists with the stated support restrictions.
Fewer rows than allowed columns leave a nonzero rational
kernel vector. In the unknown case choose one more column
than the number of rows, at most $\min(2k,m)$ columns in
total, and split the kernel vector into a difference of
two lists with at most $k$ positions each. Multiplication
by one fixed nonzero rational matrix gives the matrix
example. This lower bound does not require or assert
realizability of these lists by comparisons.
\end{proof}

\paragraph{Sampling a coefficient span.}
For a fixed comparison we can often use fewer indices
if we seek only the span. The choice of the substitution
parameter matters even when every order is present.

\begin{proposition}\label{prop:orderrank80}
Fix $a>m$ and finitely many lists $Z_1,\ldots,Z_m$ in
finite-dimensional rational vector spaces. Let $r$ denote
the dimension of the span of the list under consideration.
For all but finitely many positive rational $\lambda$,
simultaneously for all lists and all $I\subseteq\{m,\ldots,a\}$,
\[
  \dim\operatorname{span}\{Y_i:i\in I\}=\min(|I|,r),
  \qquad Y_i=\sum_j T_{ij} Z_j .
\]
For one list and one selection of $k\le r$ indices there
are at most $k(m-k)$ exceptional positive parameters.
\end{proposition}
\begin{proof}
The empty selection and zero list require no exclusions.
Fix $I$ of size $1\le k\le r$. Scan $Z_m,\ldots,Z_1$,
keeping each vector independent of those already kept,
and stop after $k$ choices. Write $J_*$ for their indices.
In every final segment $Z_m,\ldots,Z_i$ of the list the number chosen equals the smaller of
$k$ and the rank of that segment: before stopping the
selected vectors span everything scanned. Hence among
independent $k$-subsets the indices of $J_*$ in decreasing
order dominate the corresponding indices of every other
subset. In particular $J_*$ uniquely maximizes their sum.

Write $B=T|_{\lambda=1}$ and $\sigma(J)=\sum_{j\in J}j$.
Multilinearity and alternation, grouping the permutations
of each subset in increasing index order, give
\[
 \bigwedge_{i\in I}Y_i
   =\lambda^{-\sigma(I)}
      \sum_{|J|=k}(\lambda^a)^{\sigma(J)}
        \det B_{I,J}\bigwedge_{j\in J} Z_j .
\]
The leading coefficient inside the sum is nonzero by
the unique maximum and Proposition~\ref{prop:orderminors80}.
Take a coordinate nonzero on this coefficient and remove
the common factor $(\lambda^a)^{k(k+1)/2}$. The resulting
nonzero polynomial in $\lambda^a$ has degree at most
$k(m-k)$, the difference between the largest and smallest
possible index sums. Its positive roots exclude at most
that many positive $\lambda$. Larger selections contain
an $r$-subset, and all transformed vectors lie in the
original span. Taking the finite union of exclusions proves
the result.
\end{proof}

For example take $m=3$, $a=5$, $\lambda=1$, and
$Z_1=(1,0)$, $Z_2=(-1,0)$, $Z_3=(2,1)$. The first two
transformed coefficients have first coordinates $1,3$,
and the ones at indices $3$ through $15$ have positive
second coordinate. Yet rows $3,4$ of $T$ are $(6,8,1)$
and $(4,28,12)$, giving $Y_3=(0,1)$ and $Y_4=(0,12)$.
Thus the support conclusion alone does not ensure the
span assertion for every choice of rows.

\begin{corollary}\label{cor:ordermodel80}
For a given comparison take $Z_j=(Z_{e,j})_e$ as one
tuple over all edges, inserting zeros at missing indices.
If this tuple list has rank $r$ and $a-m+1\ge r$, any
$r$ indices in the common interval for generic positive
rational $\lambda$ preserve its span. The same samples
therefore preserve each edge span, including after any
fixed linear combinations of edges. In particular they
preserve the maximum scalar and normalized matrix ranks
with independent weights on the retained coefficients.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:orderrank80} to the tuple list,
avoiding also the finitely many exclusions of
Proposition~\ref{prop:ordersubstitution80}. Equality of
spans passes through every linear map on tuples. At each
weight size, expressing each coefficient in the other
family and combining the weights by the same scalars
gives equality of the sets of weighted sums in both
directions.
\end{proof}

If the lists of scalar coordinates across the $m$ orders
are known to lie in a specified $r$-dimensional subspace
of $\Q^m$, take a matrix with basis columns for this
subspace. Applying Proposition~\ref{prop:orderrank80}
to its rows shows that any $r$ sampled rows of the
transformed matrix give an invertible system, so every
coordinate list can be recovered. Knowing the dimension
alone gives no such conclusion for unrestricted arrays.
Indeed for $1\le r<m$ and any $r$ sample rows let $T_I$
be the corresponding matrix. Choose a rational right
inverse $X$ by Proposition~\ref{prop:orderminors80} and
a nonzero rational vector $v$ in its kernel, meaning
$T_Iv=0$. Then $X$ and $X+ve_1^{\mathsf T}$ have the
same image $I_r$ under left multiplication by $T_I$.
Both have rank $r$ and their rows give distinct original
lists with identical samples.

\paragraph{Prescribing consecutive samples.}
Allowing more coefficients in the substitution removes
the need to leave gaps between prescribed samples.

\begin{proposition}\label{prop:orderprogram80}
Let $m=p-n\ge1$ as in Proposition~\ref{prop:ordersubstitution80}.
Given $k\ge1$ and any rational $k$ by $m$ matrix $B$, there
is a single rational substitution such that on every edge
the transformed negative coefficients satisfy
\[
              Y_{e,km+l}=\sum_{j=1}^m B_{lj}Z_{e,j}
                          \qquad(1\le l\le k).
\]
The parameter, copy count, constant moving responses and
rational edge ranks are unchanged. For $a=(m+1)k+1$ the
accuracy is at least $an$ and the inverse pole order is
$ap$. The entire transformed list preserves the old
coefficient span on each edge.
\end{proposition}
\begin{proof}
Substitute $1/v(x^{-1})$ for the old variable, where
\[
             v(z)=z^k+\sum_{i=k+1}^{a-1}c_i z^i+z^a .
\]
As this function has order $a$, the order and rank
arguments of Proposition~\ref{prop:ordersubstitution80}
apply. Each negative power becomes a polynomial
$v(z)^j$ in $z=x^{-1}$ with zero constant term. Regular
terms retain their constants and supply no negative
coefficients. Hence the mixing entry at index $i$ is
$[z^i]v(z)^j$. The rows $i=k,2k,\ldots,mk$ give a lower
triangular matrix with diagonal one by the lowest terms
of the powers, proving the span assertion.

For $i=km+l$ the largest subscript that can occur in
$[z^i]v(z)^j$ is
\[
                   u=i-(j-1)k=(m-j+1)k+l .
\]
Choosing the term of degree $u$ in one factor forces
degree $k$ in every other factor. Thus this coefficient
is $j c_u$ plus a polynomial in earlier coefficients.
Taking $j=m,m-1,\ldots,1$ and, within each $j$, taking
$l=1,\ldots,k$, visits $u=k+1,\ldots,a-1$ exactly once
in increasing order. Solve successively over $\Q$ to
obtain the prescribed entries.
\end{proof}

With $k=1$ the sample can simultaneously attain the
maximum scalar rank in each individual edge span.
Indeed, for each positive maximum choose a minor of that
size nonzero at some choice of the common row $B$. The
product of the resulting nonzero polynomials is nonzero
somewhere over $\Q$. The same proof works for finitely
many prescribed linear combinations of edges. The row
of order weights is common to all edges, a restriction
when the aim is to maximize the rank of a sum over edges.

\begin{corollary}\label{cor:orderfactor80}
Fix a weight size $b$. A target matrix is obtainable
using $k$ selected orders after a substitution of the
form in Proposition~\ref{prop:orderprogram80} if and only
if it has a representation
\[
                \sum_{e,j} Z_{e,j}\otimes W_{e,j}
\]
for which the matrix with rows indexed by $j$ and columns
by $(e,u,v)$, of entries $(W_{e,j})_{uv}$, has rank at
most $k$. Here the selected orders may be chosen freely.
\end{corollary}
\begin{proof}
For any selected orders let $B$ be their common mixing
matrix. If $T_{e,l}$ are their weights, expansion gives
$W_{e,j}=\sum_l B_{lj}T_{e,l}$, which is the stated
rank bound. Conversely factor the displayed array of
entries through $\Q^k$ by choosing a basis of its column
space and completing with zero vectors. The two factors give
$B^{\mathsf T}$ and the entries of the $T_{e,l}$.
Prescribe $B$ by the proposition and use these weights.
\end{proof}

\paragraph{A sharp example for the number of samples.}
For the rotation selectors fix $m\ge1$ and take the level
large enough for $m$ independent rational edge circulations
$c_1,\ldots,c_m$ to exist. Indeed the independent closed
walks in Proposition~\ref{prop:fixedwedge80} give at least
$(\log_2 d)/64$ such circulations. Choose the copy count
so $D_E=mD$ for an integer $D$. Starting with
Proposition~\ref{prop:clockwise80}, prescribe
\[
             Z_{e,j}=\sum_{i=1}^m c_i(e)E_{ij}\otimes I_D
                          \qquad(1\le j\le m),
\]
where $E_{ij}$ are matrix units of size $m$. These are
circulations entrywise, so Lemma~\ref{lem:insertpole80}
realizes them at accuracy one with $p_*=m+1$ and additional
parameter $O(md^2\log d)$. Independence of the $c_i$ supplies
scalar weights on the edges dual to each $c_j$, so using
all orders gives the identity.

For any $k$ sampled orders and weight size $b$, each
sample $l$ uses a common row $B_{l,*}$, and its weighted
operator factors through
$B_{l,*}\otimes I_D\otimes I_b$ on the right. Indeed the
left factor is the block column with blocks
$I_D\otimes\sum_e c_i(e)T_{e,l}$. Thus the normalized
rank of the sum is at most $kD$. For $k<m$ it cannot
be full, even with arbitrary matrix weights. This example
uses growing parameter.

\paragraph{A constant additional parameter for the sample obstruction.}
It suffices to distinguish the walks separately at each
source coordinate. We can leave a different permutation on
each target position, since these permutations together give
an invertible left factor independent of the weights.

\begin{proposition}\label{prop:sampletree80}
Use the rotation selectors at a sufficiently large level.
Let $1\le m\le\sqrt d/8$ divide $m_0=s_0d$. Starting
with a normalized comparison of accuracy $n$, inverse
pole order $p$ and parameter $\beta$, one can append $m$
orders $p-n+1,\ldots,p-n+m$ at parameter at most $\beta+C$
for an absolute $C$, preserving the accuracy, copy count,
constant responses and all earlier pole coefficients.
The new inverse pole order is $p+m$. On these appended
orders the maximum scalar rank is $D_E$, whereas using
$k$ common linear combinations of them with independent
matrix weights on the edges gives normalized rank at most
$kD_E/m$.

In particular there are comparisons of parameter $O(\log d)$,
accuracy one, inverse pole order $m+1$ and bounded
$\Gamma,\Gamma_{\rm net}$ for which all $m$ samples are
necessary for full rank, even allowing the substitutions
of Proposition~\ref{prop:orderprogram80}.
\end{proposition}
\begin{proof}
Write $d=2^{2l}$ and $h=\lceil\log_2 m\rceil\le l-3$.
On the first half of the internal word use a binary tree
of depth $h$. Each step cyclically shifts the binary coordinates of that half one place
to the left, optionally flipping its leading binary coordinate before
rotation. These are bounded-weight operations by
Propositions~\ref{prop:rotate80} and~\ref{prop:clockwise80}.
Choose $m$ leaves and denote their permutations by $P_i$.
For a fixed source word $c$ the last $h$ binary coordinates of the first
half of $P_i c$ are the original leading $h$ binary coordinates with
the successive choices of flips applied. They distinguish
the leaves. The second half is unchanged.

Use the operator $Z$ of Proposition~\ref{prop:skewpole80},
with its diagonal net derivatives $D_e$. For each $c$ put
\[
                  v_i(c)_e=(D_e)_{P_i c,P_i c}.
\]
Each vector is nonzero because a combination of the $D_e$
is invertible. Moreover their supports are disjoint for
fixed $c$. Indeed associate to each internal word the unordered
pair, with repetitions, of its two tails after the first
three binary coordinates of each half. All flips used in $Z$, the swap
of the first two binary coordinates, and the interchange of halves
preserve this pair. Only derivatives of the middle walk
contribute since it vanishes after subtracting the identity.
Thus an edge contributing at $P_i c$ has both endpoints
with that pair. The second tail is common and the first
tails are distinct, so even the unordered pairs differ.

Partition the active positions into $m_0/m$ groups of $m$.
On each group of source vectors $u_j$ form the single polynomial
mixture $u_*=\sum_{j=1}^m x^{m-j}u_j$. Add to the
$i$th target position of the group the expression
\[
                   x^{-(p-n+m)} ZP_i u_* .
\]
The entire tree on $u_*$ uses $O(m)$ primitive steps
since $2^h<2m$. Applying $Z$ at the selected leaves also
requires $O(m)$ steps. Thus there are $O(m_0)$ additional
steps in all, with no inverse rotations required.

To verify the equations, store the old active value
scaled by $x^n$ as $w$, as in
Proposition~\ref{prop:polarappend80}. Store all vectors of the tree and
walks with the same scaling. The polynomial
mixture of source vectors introduces only nonnegative powers, so the
new system of stored vectors has regular triangular inverse with
identity diagonal. With $v$ the array of scaled leaf
results $x^n ZP_i u_*$, impose
\[
                x^{p+m}z=x^{p-n+m}w+v .
\]
The number of positions gives the asserted constant increase
in parameter. The correction vanishes at the tests, and
the scaling of the old value cancels for arbitrary
forcing. Thus the inverse pole order is at most $p+m$
as in Proposition~\ref{prop:polarappend80}. Differentiating
the tree before the final $Z$ contributes zero. The term
from $u_j$ has exponent $-(p-n+j)$, so only the stated
new orders are affected. In particular the last order
is nonzero by the nonvanishing of $v_i(c)$, forcing
equality in the pole bound by
Proposition~\ref{prop:traveljet80}.

For the rank calculation only, undo $P_i$ on the left
in target position $i$. The derivative there becomes
$P_i^{-1}D_eP_i$, diagonal with entries $v_i(c)_e$.
Thus at each coordinate and on each group the coefficient
at the $j$th new order is
\[
                   \sum_{i=1}^m v_i(c)_e E_{ij}.
\]
Since the $v_i(c)$ are independent, scalar weights for
each $j$ can prescribe its entire column at fixed $c$.
Each coordinate determinant is therefore a nonzero
polynomial in the weights. Their product is nonzero at
some rational choice, giving full rank simultaneously.
A common linear combination with row $B$ instead gives
at each edge a column times $B$. With weights of size
$b$ its weighted sum factors on the right through
$B\otimes I_b$ and has rank at most $b$ per group and
coordinate. Summing over $k$ samples, $m_0/m$ groups
and $d$ coordinates and dividing by $b$ proves the bound.

Finally take the initial comparison of
Proposition~\ref{prop:clockwise80} with $n=p=1$.
There are no earlier poles and every sampled order after
the indicated substitutions is a common linear combination
of the appended coefficients. This proves the last claim.
\end{proof}

\paragraph{Linearly many necessary samples.}
Using all independent cycles on a fixed initial segment improves
the range of the tree construction. The parameter $b$
below is part of the original choice of tests.

\begin{proposition}\label{prop:prefixsample80}
Use rotation selectors for which $\sigma_1,\ldots,\sigma_b$ are
available, for a fixed $b\ge2$ (take the constant of
Proposition~\ref{prop:selector61} at least $b$). Put
\[
     L=2^b,\qquad D=2^L,\qquad
     g=1+D\left(-\frac12+
             \frac12\sum_{j=1}^b(1-2^{-2^{j-1}})\right).
\]
All conclusions of Proposition~\ref{prop:sampletree80}
hold for $1\le m\le gd/D$ dividing $s_0d$, with additional
parameter bounded in terms of $b$ alone. Thus $b=2$ permits
$m\le3d/16$. Choosing $b=4$ from the outset permits $m=d$
for every copy count.
\end{proposition}
\begin{proof}
On the $D$ words of length $L$ use the graph whose moves
are the flip $X$ of the first binary coordinate and $\sigma_1,\ldots,\sigma_b$,
omitting loops. The flip is the sum of the two off-diagonal
matrix units on the first binary coordinate. Each $\sigma_j$ interchanges the first
two consecutive blocks of $2^{j-1}$ binary coordinates, fixing the rest.
A nontrivial move changes a binary coordinate in the second block,
so its undirected edge cannot coincide with one from an
earlier swap or the flip. There are $D/2$ flip edges and
$D(1-2^{-2^{j-1}})/2$ edges of type $\sigma_j$, by counting
equal blocks. The graph is connected since conjugation by
the swaps gives a flip at every binary coordinate, as in
Proposition~\ref{prop:selector61}. Choose a spanning tree
and for each remaining edge use the cycle it forms with
the unique tree path between its ends. There are $g$ such
cycles by subtraction of $D-1$ tree edges. Orient each
cycle so that its own non-tree edge has positive sign.
Their signed edge vectors are independent because each
uses just its own non-tree edge.

\proofstep{A cycle derivative on every initial segment}
For one such cycle let $W$ be the product of its successive
moves acting in traversal order. It fixes the starting
initial segment $o$, but need not fix other initial segments. Denote the
matrix units on the initial segment, extended by the identity on
the final segment, by $E_{uv}$. They have weight bounded in terms
of $b$ by taking products of conjugated matrix units on the first binary coordinate.
Use the vanishing operator
\[
                 Z_W=\sum_{u} E_{uo}(W-I)E_{ou}.
\]
Both $(W-I)E_{ou}$ and $E_{uo}(W-I)$ vanish because $W$
is a permutation fixing $o$. Consequently varying an
outer unit contributes zero. For a fixed final segment $y$ and
a directed entry of a move on that final segment, differentiation
inside $W$ from $(o,y)$ either gives zero or follows a
traversal of that entry and returns to $(o,y)$. For $X$
the moving entry comes from exactly one of the two units.
All these moves preserve the final segment. The sum over $u$
therefore has diagonal net derivative equal to the signed
cycle count on final segment $y$, at every initial segment with that final segment,
and zero on all other final segments. This holds for the actual
test entries, with the two directions grouped as in
Proposition~\ref{prop:cycle80}.

\proofstep{Allocating the leaves}
Assume $l\ge L$ in $d=2^{2l}$. Put $M=\lceil m/g\rceil$
and $h=\lceil\log_2 M\rceil\le2l-L$. Use the binary tree
of Proposition~\ref{prop:sampletree80} for the first
$\min(h,l-L)$ levels on the first half, then on the second
half for all remaining levels. The second half admits
the same operations by conjugation with $\sigma_J$.
For fixed source word $c$ the flip choices are recorded in
the terminal binary coordinates of the two halves, entirely beyond
the initial segment of length $L$. Thus the $M$ selected leaves
give distinct final segments. Assign up to $g$ target positions per leaf
using different cycles, for $m$ target positions in total.

After undoing the leaf permutations on the left for
the rank calculation, the $m$ derivative vectors at any
fixed $c$ are independent: distinct leaves have disjoint
final segment supports and the cycles on one leaf are independent.
The tree has fewer than $2M$ leaves and each assigned
target position requires a bounded number of operations depending
only on $b$. This gives $O_b(m)$ steps per group of $m$
source vectors. The same polynomial mixture, scaling of stored vectors
and rank factorization as in
Proposition~\ref{prop:sampletree80} now apply verbatim.
Finally $g=3$ for $b=2$, while for $b=4$ the sum in the
formula for $g$ exceeds three. The selector construction
allows this fixed choice before the levels are built.
\end{proof}

\paragraph{The cycle dimension as a sample bound.}
\begin{proposition}\label{prop:cyclesample80}
Let $G$ be the undirected selector graph on $d$ vertices,
with $a_G$ edges and $c_G$ connected components, including
isolated vertices. Write $g=a_G-d+c_G$. For $m=p-n$
negative orders and weight size $b\ge1$, each prescribed
operator
\[
                M=\sum_{e,j}Z_{e,j}\otimes W_{e,j},
             \qquad W_{e,j}\in\operatorname{Mat}_b(\Q),
\]
can be obtained from at most $\min(m,gb^2)$ sampled orders
after a substitution allowed to depend on $M$, with the
invariants of Proposition~\ref{prop:orderprogram80}.
In particular the worst-case number to attain maximum
scalar rank grows linearly in $d$ for fixed list size
allowing the construction of Proposition~\ref{prop:prefixsample80}, even at logarithmic
parameter. With unrestricted parameter and copy count the
bound $gb^2$ is sharp for reproducing a prescribed
invertible operator on the rotation selectors.
\end{proposition}
\begin{proof}
Orient the edges as in the signed responses. Fix a spanning
forest. Each of the $g$ remaining edges $h$ closes a
unique forest path, giving a circulation $c_h$ with value
one there and zero on the other remaining edges.
Proposition~\ref{prop:polargraph80} gives
\[
                  Z_{e,j}=\sum_h c_h(e)Z_{h,j}.
\]
Indeed the difference is a circulation supported on the
forest, hence zero by successively removing leaves.
Thus we can use weights $U_{h,j}=\sum_e c_h(e)W_{e,j}$
on these $g$ edges alone. The array with rows $j$ and
columns $(h,u,v)$ of entries $(U_{h,j})_{uv}$ has rank
at most $\min(m,gb^2)$. Corollary~\ref{cor:orderfactor80}
gives the assertion, with the empty sum for rank zero.
For scalar weights take a maximizing operator and use
$g\le a_G\le qd$. Conversely start with the exchange in
Proposition~\ref{prop:clockwise80} at $p=n=1$ and apply
Proposition~\ref{prop:prefixsample80} with $b=4$
and $m=d$. All negative orders are then appended
orders, so fewer than $d$ samples cannot attain full rank.

For sharpness take $g>0$, $m=gb^2$ and $D_E=gbD$ by
choosing the copy count. Index orders by triples
$j=(h',u,v)$ with $1\le u,v\le b$. On nonforest edges set
\[
            Z_{h,j}=E_{(h,v),(h',u)}\otimes I_D,
             \qquad U_{h,j}=\delta_{hh'}E_{uv}.
\]
Extend $Z$ by the circulation formula and set forest
weights to zero. Lemma~\ref{lem:insertpole80} realizes
these data over the rotation exchange at accuracy one
and $p_*=m+1$, since the last order is nonzero.
The operator interchanges the two size-$b$ indices,
sending $(h,u,t,v)$ to $(h,v,t,u)$ on basis vectors
for $1\le t\le D$. The matrices $Z_{h,j}$ are linearly
independent, so comparison in each weight entry forces
the collapsed weights of every representation of this
operator to be exactly $U$. Their array is a permutation
matrix. Collapsing arbitrary edge weights takes linear
combinations of columns and cannot raise array rank.
Thus Corollary~\ref{cor:orderfactor80} requires at least
$m$ samples. For $b=1$ any invertible operator in this
span requires $g$ samples, since its matrix is the
transpose of the collapsed array tensored with $I_D$.
For $b>1$ the last construction concerns one specified
operator and leaves open how many samples suffice to
match its rank alone.
\end{proof}

\paragraph{One substitution for every deletion.}
For an edge set $K$ let $G[K]$ have all vertices and exactly
the edges of $K$. Denote the cycle dimension by $g(\cdot)$.
Put
\[
 t_K=g(G)-g(G[K]),\qquad k_{K,b}=\min(m,t_Kb^2).
\]
The graph in the subtraction consists of the deleted edges.
For example, deleting one edge of a triangle leaves a path,
yet the restrictions of circulations to that path still
have dimension one.

\begin{proposition}\label{prop:simultaneous80}
Fix a positive integer $B_0$ and put $k=\min(m,g(G)B_0^2)$.
One substitution as in Proposition~\ref{prop:orderprogram80}
and one list of $k$ consecutive sampled orders suffice for
all deletions $K$ and all $1\le b\le B_0$. More precisely,
there are rational weights $T^{(b)}_{e,l}$ independent of
$K$ such that
\[
             \sum_{e\notin K}\sum_{l=1}^{k_{K,b}}
                 Y_{e,km+l}\otimes T^{(b)}_{e,l}
\]
has the maximum rank obtainable on the surviving edges
using all original orders at size $b$. For $k=0$ use the
identity substitution and empty list.
\end{proposition}
\begin{proof}
Restriction to the surviving edges has kernel precisely
the circulations on $G[K]$ extended by zero. Thus its
image has dimension $t_K$. Select $t_K$ surviving edge
coordinates giving an isomorphism from the image to
$\Q^{t_K}$, by taking independent rows of a basis matrix.
Every surviving coordinate is a fixed linear combination
of these. The same coefficients work entrywise for all
orders by Proposition~\ref{prop:polargraph80}. Hence the
weight collapse of Proposition~\ref{prop:cyclesample80}
works with $t_K$ in place of $g$. In particular if $k_{K,b}$
vanishes the maximum rank is zero.

Take a variable $k$ by $m$ matrix $B$ and variable weight
entries, shared across deletions at each size. Replace
$Y_{e,km+l}$ in the assertion by $\sum_jB_{lj}Z_{e,j}$.
Each resulting matrix has polynomial entries and at every
rational specialization has rank at most the stated
maximum, by expanding in the original orders. Conversely,
for each pair $(K,b)$ separately choose a maximizing
operator. Its collapsed array factors through
$\Q^{k_{K,b}}$ as in Corollary~\ref{cor:orderfactor80}.
Use the resulting rows in the first $k_{K,b}$ rows of
$B$ and the corresponding weights on the chosen edges,
setting unused variables to zero. Thus some minor of
maximum size is a nonzero polynomial for this pair.
Take the empty minor to be one.

The product of these finitely many minors is nonzero
over $\Q$. It has a rational point of nonvanishing,
by specializing one variable at a time while keeping a
nonzero coefficient in the remaining variables nonzero.
Indeed only finitely many roots must be avoided at each
step. Realize this single $B$ using
Proposition~\ref{prop:orderprogram80}. Its first rows
give the required initial segments with the common offset $km$.
\end{proof}

Taking $B_0=D_E+1$ preserves the lower bound of
Proposition~\ref{prop:polarblow80} for every deletion,
using its original $M_h$ and $f(K)$ and allowing the
size of the factorization to depend on $K$. The substitution can
depend on the level and comparison. This argument gives
no bound independent of the level on the size of the factorization.

\paragraph{Exact ranks after deletion.}
\begin{proposition}\label{prop:deletionprofile80}
Let $H$ be the full rotation selector graph, or the
subgraph consisting of a copy of the graph on initial segments of
Proposition~\ref{prop:prefixsample80} on every final segment.
Write $m=g(H)>0$ and choose the copy count so that
$m\mid s_0d$. There is a comparison at accuracy one with
$p_*=m+1$ for which the maximum normalized rank after
deleting $K$, using $0\le r\le m$ common linear
combinations of negative orders, is
\[
          \frac{D_E}{m}\min\{r,m-g(H[K\cap E(H)])\}
\]
at every weight size. Here $E(H)$ denotes the edges of
$H$. One array of scalar weights on the original orders
attains these maxima simultaneously by retaining the
first $r$ orders, dropping deleted edges and multiplying
each weight by the identity of the desired size. For the
subgraph on initial segments the parameter is $O(\log d)$ with fixed
$b$.
\end{proposition}
\begin{proof}
Use a basis $c_1,\ldots,c_m$ of fundamental cycles of
$H$, extended by zero outside $H$. Put
$w_e=(c_i(e))_{i=1}^m$ as a column. We first arrange
that, up to fixed permutations on the left and right,
each coefficient $Z_{e,j}$ is a direct sum of $D_E/m$
copies of $w_e e_j^{\mathsf T}$, where $e_j$ is the
$j$th coordinate vector. For the full graph use the
scalar construction of Proposition~\ref{prop:cyclesample80}
and regroup the identity factor.

For the graph on initial segments let $g_0$ be the number of fundamental
cycles per final segment and $D$ the number of initial segments. Thus
$m=g_0d/D$, and $s_0=g_0$ is one possible choice.
Start at $p=n=1$ in Proposition~\ref{prop:clockwise80}
and take all $d/D$ leaves with all $g_0$ cycles at each
leaf in Proposition~\ref{prop:prefixsample80}. At every
source coordinate the final segments are distinct and therefore
exhaust the set of final segments. After undoing the target
permutations as in Proposition~\ref{prop:sampletree80},
the rows at this coordinate list each cycle on each
final segment exactly once. Reorder these rows by final segment and
cycle, independently of $e,j$. This gives the claimed
blocks, one per coordinate and group of positions, at the stated
parameter.

The surviving $w_e$ span a space of dimension
$t=m-g(H[K\cap E(H)])$ by the restriction argument above.
At weight size $b$, the image in each block lies in this
space tensored with $\Q^b$. Each sample with mixing row
$R$ also factors on the right through $R\otimes I_b$.
Thus the rank per block is at most $b\min(r,t)$.
Conversely the first $r$ scalar columns
$\sum_{e\notin K}T_{e,j}w_e$ can be prescribed independently
in the surviving span. Some minor of size $\min(r,t)$
is therefore a nonzero polynomial in the weights for
each $K,r$. As in Proposition~\ref{prop:simultaneous80},
take their product to obtain common rational weights.
Tensoring with $I_b$ multiplies every rank by $b$.
\end{proof}

\begin{corollary}\label{cor:integerprofile80}
Number the $N$ edges of $H$ arbitrarily from $1$ to $N$.
In Proposition~\ref{prop:deletionprofile80} one may take
\[
               T_{e,j}=A^e e^{j-1}\qquad(1\le j\le m)
\]
on these edges and zero elsewhere, with $A=N!+1$ or with
any prime $A>N$. In the prime case one can achieve
$O(N\log(2N))$ binary digits per weight.
\end{corollary}
\begin{proof}
Fix a deletion and let $s=\min(r,t)>0$ in the preceding
proof, the zero case being automatic. Scan surviving
columns $w_e$ in increasing index order, retaining each
column independent of its predecessors until $s$ have
been retained. Write $I=(i_1,\ldots,i_s)$ for their
indices. The $a$th retained index is the first at which
the rank reaches $a$. Thus every independent increasing
$s$-tuple $J$ has $j_a\ge i_a$ for all $a$, and
$\sum J>\sum I$ unless $J=I$, where the sums are of
indices.

Choose a prime $P$ dividing $A$. In both cases $P>N$.
Over $\mathbf F_P$ the columns in $I$ are still independent.
Indeed the fundamental cycles remain a basis over any
field by forest elimination, and the rank on columns
$I$ is the dimension of the restriction of circulations
to $I$. Its kernel consists of circulations supported
on the complementary edges, so the rank is independent
of the field. Choose $s$ row indices $U$ giving a minor
nonzero modulo $P$ on $I$.

On rows $U$ the determinant of the first $s$ weighted
columns expands by multilinearity and alternation as
\[
 \sum_J A^{\sum J}\det(w_e|_U)_{e\in J}
                  \prod_{a<c}(j_c-j_a),
\]
over increasing surviving $s$-tuples. The product is the
determinant of the powers $j_a^{c-1}$, by alternation,
degree and the coefficient of $\prod_a j_a^{a-1}$.
Divide by $A^{\sum I}$ after discarding zero terms.
Modulo $P$ only the term for $I$ remains and all its
factors are nonzero. This proves the required rank for
the same weights in every case.

For completeness put $n=(N+1)^2$. Some prime divisor
of $\binom{2n}{n}$ exceeds $N$. Indeed the exponent of
each prime $p$ is the sum over $a\ge1$ of
$\lfloor 2n/p^a\rfloor-2\lfloor n/p^a\rfloor$, by
counting multiples in factorials. Each summand is zero
or one and vanishes for $p^a>2n$, so each prime power
contribution is at most $2n$. If all primes were at most
$N$, the coefficient would be at most $(2n)^N$. But
\[
 \binom{2n}{n}\ge\frac{4^n}{2n+1}>(2n)^N,
\]
since the central coefficient is largest and
$(2n+1)^{N+1}<4^n$ by $2u^2+1<4^u$ for integers
$u=N+1\ge2$ (induction). Taking such a prime as $A$
gives $A\le2n$, and $e,j\le N$ gives the bound on binary digits.
\end{proof}

\subsection{Symmetric weights for bipartite matrices}
\label{sec:form81}

\sectionopening{In this subsection, we compare the condition of
Subsection~\ref{sec:array80} with a problem in which the two ends of a
factorization are treated equally. We allow matrices over $\Q[\R]$
with a single scalar parameter $T$ as in Subsection~\ref{sec:cost75},
which lets us adjust the relative weights of the identity and an
exchange. We define the logarithmic weight $L_{\tau,\rho}$ in
\eqref{eq:def81} and prove its rules for tensor powers and extra
identities (Lemma~\ref{lem:basic81}), for sums
(Lemma~\ref{lem:sum81}) and for composition (Lemma~\ref{lem:type81},
Proposition~\ref{prop:comp81}). They are used in
Subsections~\ref{sec:price82}--\ref{sec:cell86}.}

\subsubsection{Finite decompositions and spare identities}

Fix $\tau>0$, $\rho\ge0$ and put
$w=\tau+2\rho$. In this section $\tau$
is a real parameter, independent of
the permutation notation in earlier
sections. For a bipartite matrix $F$
consider decompositions
\begin{equation}\label{eq:form81}
                 F=\sum_{i=1}^{M} T^{t_i} O_i U_i
\end{equation}
with $t_i\in\R$ and rational bipartite
matrices $O_i,U_i$ using intermediate
dimensions $p_i,q_i\ge1$. We call a
single product $O_i U_i$ a ladder. We
may omit zero terms. Write
\[
 \begin{split}
      s_i&=\operatorname{trank} U_i,\qquad
      s'_i=\operatorname{trank} O_i,\\
      B_i&=e^{-t_i}(p_iq_i)^\tau(s_i s'_i)^\rho,\qquad
      \Pi_{\tau,\rho}(F)=\inf\left(\sum_i B_i^{1/w}\right)^w .
 \end{split}
\]
The infimum runs over \eqref{eq:form81}.
It is finite by expanding in the scalar
parameter and using an identity for one
factor of each coefficient.

For nonzero $F$ define the logarithmic
weight
\begin{equation}\label{eq:def81}
  L_{\tau,\rho}(F)=
       \inf_{k,a,c\ge1}
       \frac{\log\Pi_{\tau,\rho}((F^{\otimes k})[a,c])
                                              -\tau\log(ac)}{k},
\end{equation}
where $k,a,c$ are integers. Use $\log0=-\infty$ and set
$L_{\tau,\rho}(0)=-\infty$. For rational
$F$ one can take all $t_i=0$, since
discarding the other exponents leaves
a decomposition and cannot increase
its bound. In particular
\begin{equation}\label{eq:scale81}
              L_{\tau,\rho}(F)=\tau L_{1,\rho/\tau}(F)
                             \qquad(F\ \text{rational}).
\end{equation}

We record several elementary facts. All
unqualified ranks in this section are
ordinary matrix ranks. For a coefficient
$F_t=[T^t]F$ one has
\[
                     \Pi_{\tau,\rho}(F)\ge
                              e^{-t}\operatorname{rank}(F_t)^\tau .
\]
Indeed the rank of $F_t$ is bounded by
the sum of $p_iq_i$ for the terms at
that exponent, and $\tau/w\le1$.
If $t$ is the least exponent with
$F_t\ne0$, the coefficient at $kt$
in $F^{\otimes k}$ is exactly
$F_t^{\otimes k}$. Including the extra
identities multiplies its rank by $ac$.
Thus
\begin{equation}\label{eq:lower81}
              L_{\tau,\rho}(F)
                     \ge \tau\log\operatorname{rank}(F_t)-t .
\end{equation}

Here the multiplication formula for
ordinary ranks follows by reducing both
matrices separately to identity and zero
blocks by invertible row and column maps.
In particular
\[
 -\infty<L_{\tau,\rho}(F)<\infty\quad(F\ne0),\qquad
 L_{\tau,\rho}(F)\ge0\quad(F\ne0\ \text{rational}).
\]

The tensor rank of a product or tensor
product is at most the product of the
two tensor ranks, by expanding into
simple tensors. A separate rational
linear transformation on any of the
four indices is called local. On the
source side this is precomposition,
with a transpose according to the
index convention. Local maps do not
increase the tensor ranks in a
factorization, hence do not increase
$\Pi_{\tau,\rho}$ or $L_{\tau,\rho}$.
In particular simultaneous groupings
and reorderings within each index are
free.

We also have, with subscripts
temporarily suppressed,
\begin{equation}\label{eq:pi81}
        \Pi(F+G)^{1/w}\le\Pi(F)^{1/w}+\Pi(G)^{1/w},
          \qquad \Pi(F\otimes G)\le\Pi(F)\Pi(G).
\end{equation}
Use disjoint lists of terms for the sum,
and tensor all pairs of terms for the
product. Shifting all exponents, and
using the reverse shift, gives
$\Pi(T^tF)=e^{-t}\Pi(F)$. Accordingly
$L(T^t F)=L(F)-t$.

\paragraph{Attainment and the order of the limits.}
In \eqref{eq:form81} always discard zero products before
taking powers, and allow the empty list for zero. Thus
$\Pi(0)=0$ even when $\rho=0$. For fixed $F$ the infimum
defining $\Pi(F)$ is a minimum. Indeed discard all terms
at exponents outside the finite support of $F$, since
their sum at each such exponent is zero. Below any fixed
feasible sum the number of remaining terms is bounded,
as each contributes at least $e^{-t_i/w}$ to the sum
before taking the $w$th power. Each $p_iq_i$ is bounded
since $\tau>0$, and each $s_i s'_i$ is bounded if $\rho>0$
and irrelevant otherwise. Only finitely many weights remain.
For rational $F$, raising the finite sum with parameters
$(1,\rho/\tau)$ to the power $\tau$ gives precisely the
sum with parameters $(\tau,\rho)$ at exponent zero.
The subtraction in \eqref{eq:def81} scales by the same
factor, proving \eqref{eq:scale81} also after regularization.

For nonzero $F$ put
\[
 d_k(a,c)=\log\Pi((F^{\otimes k})[a,c])-\tau\log(ac),
 \qquad u_k=\inf_{a,c\ge1}d_k(a,c).
\]
The least-exponent estimate bounds $u_k$ below linearly
in $k$. For any positive integer sequences $a_k,c_k$
both tending to infinity,
\[
 L(F)=\lim_{k\to\infty}\frac{u_k}{k}
     =\lim_{k\to\infty}\frac{d_k(a_k^k,c_k^k)}{k}.
\]
Indeed fix any choice $h,A,C$ in \eqref{eq:def81}.
Write $k=qh+r$ with $0\le r<h$. Tensoring $q$ copies
and the remainder gives
\[
 d_k(A^q,C^q)\le qd_h(A,C)+d_r(1,1),
 \qquad d_0(1,1)=0 .
\]
For large $k$ we have $a_k^k\ge A^q$ and $c_k^k\ge C^q$.
Round each target size up to a multiple of its respective
size $A^q,C^q$. Adjoin the quotient identities,
which contribute at most their product to the power $\tau$
by their trivial factorization, then restrict locally
to the target sizes. Each rounding factor is at most two,
so
\[
 kL(F)\le u_k\le d_k(a_k^k,c_k^k)
       \le qd_h(A,C)+d_r(1,1)+\tau\log4 .
\]
Divide by $k$, take the upper limit, then infimize over
the fixed choice. No attainment in \eqref{eq:def81}
or rate uniform in $F$ follows from this argument.

\begin{lemma}\label{lem:basic81}
The following rules hold.
\begin{align}
 L_{\tau,\rho}(F^{\otimes r})&=r L_{\tau,\rho}(F)
                        &&(r\ge1),                             \label{eq:pow81}\\
 L_{\tau,\rho}(F\otimes G)&\le L_{\tau,\rho}(F)+L_{\tau,\rho}(G),
                                                                 \label{eq:sub81}\\
 L_{\tau,\rho}(F[a,c])&=L_{\tau,\rho}(F)+\tau\log(ac).
                                                                 \label{eq:spare81}
\end{align}
\end{lemma}

\begin{proof}
For the first rule, a choice at power
$k$ for $F^{\otimes r}$ is a choice at
power $kr$ for $F$, giving the lower
bound. Conversely repeat any choice for
$F$ exactly $r$ times, taking the tensor
product also of the extra identities.
The second inequality of \eqref{eq:pi81}
gives the reverse bound. For $F,G$ take
any two choices and repeat them to reach
a common power, then tensor the results
to obtain the second rule. For the third,
the upper bound follows by the second
rule with the identity on the two
additional spaces, of logarithmic weight $\tau\log(ac)$
by the rank bound and its trivial
factorization. For the reverse inequality
any choice at power $k$ for $F[a,c]$
with further sizes $u,v$ can be used for
$F$ with sizes $a^k u,c^k v$.
\end{proof}

\subsubsection{Sums and composition}

\begin{lemma}\label{lem:sum81}
For matrices of the same sizes,
\[
       L_{\tau,\rho}\left(\sum_{i=1}^m F_i\right)
             \le w\log\left(\sum_{i=1}^m
                                         e^{L_{\tau,\rho}(F_i)/w}\right).
\]
\end{lemma}

\begin{proof}
Assume the sum nonzero and discard
zero matrices. Take $\epsilon>0$
and put $x_i=L_{\tau,\rho}(F_i)+\epsilon$.
For each $i$ choose $k_i,a_i,c_i$ for
which the expression in \eqref{eq:def81}
is at most $x_i$. There are common
positive integers $a,c$ and a constant
$C\ge1$ such that for all $i$ and $j\ge0$
\[
             \Pi_{\tau,\rho}((F_i[a,c])^{\otimes j})
                       \le C (ac)^{\tau j} e^{j x_i}.
\]
Indeed choose $a,c$ divisible by every
$a_i,c_i$, respectively. At $j=k_i$
extend the extra identities by factors
$a^{k_i}/a_i$ and $c^{k_i}/c_i$, each
extension multiplying the bound for $\Pi_{\tau,\rho}$
by at most its dimension to the power $\tau$.
This proves the bound with $C=1$ for
multiples of $k_i$ by the tensor
inequality. The finitely many remainders
are absorbed by $C$, interpreting zeroth
powers as the scalar identity.

Now expand the $k$th power of the sum
after adjoining $I_a,I_c$ to every term.
In each word, group the occurrences of
each $i$ together by local reorderings.
The product bound and the preceding
estimate give, after summing by
\eqref{eq:pi81},
\[
  \Pi_{\tau,\rho}\left(
              \left((\textstyle\sum_i F_i)[a,c]\right)^{\otimes k}
                  \right)^{1/w}
       \le C^{m/w}(ac)^{\tau k/w}
                               \left(\sum_i e^{x_i/w}\right)^k .
\]
Apply \eqref{eq:def81} with additional
sizes $a^k,c^k$ and let $k$ tend to
infinity, then $\epsilon$ to zero.
\end{proof}

For composition, the power $1/w$ in the
finite expression changes. We prepare
a form in which the number of summands
has negligible effect.

\begin{lemma}\label{lem:type81}
Given a nonzero $F$ and $\epsilon>0$,
for all positive multiples $k$ of a
suitable $k_0$ there are some sizes
$a,c$ and a decomposition of
$(F^{\otimes k})[a,c]$ as in
\eqref{eq:form81}, with polynomially many
terms in $k$, each satisfying
\begin{equation}\label{eq:type81}
      \log B_i\le \tau\log(ac)+k(L_{\tau,\rho}(F)+\epsilon).
\end{equation}
Moreover there are integers $A,C\ge1$ such that for
every sufficiently large $k$ the same conclusion holds
for every prescribed $a\ge A^k$, $c\ge C^k$. The polynomial
bound is independent of these prescribed sizes. For
rational $F$ all exponents may be taken zero.
\end{lemma}

\begin{proof}
Choose a fixed finite decomposition with
extra sizes $a_0,c_0$ at some power $k_0$
whose value in \eqref{eq:def81}, using
the actual sum instead of the infimum
there, is less than $L_{\tau,\rho}(F)+\epsilon/2$.
For rational $F$ retain only exponent zero.
For $k=lk_0$ take the $l$th tensor power,
using $a=a_0^l,c=c_0^l$. Group words by
multiplicities $(l_i)$ of the original
terms. For $M$ original terms there are at most
$(l+1)^M$ groups. Within each group the exponent
and intermediate dimensions agree, after
separate identifications of each factor's
intermediate coordinates. The two tensor
ranks have the same upper bounds from
multiplication.

For a group of $m$ words, combine the
products into one by stacking the first maps along
the first intermediate index and juxtaposing the second
maps along that same index. The second factor's
intermediate space is unchanged. Both new
tensor ranks are at most $m$ times the
respective product bounds, by expanding each
word separately with zero extensions.
The projections from the stacked index kill all
cross terms. Discard any group whose product vanishes.
For every remaining group $B$ is at most
\[
       m^{\tau+2\rho}\prod_i B_i^{l_i}
                      \le\left(\sum_i B_i^{1/w}\right)^{wl}.
\]
The last inequality uses precisely this
group's contribution to the multinomial
expansion. This proves \eqref{eq:type81} on multiples
with $\epsilon/2$ in place of $\epsilon$.

For general $k=lk_0+r$, $0\le r<k_0$, tensor this list
with a fixed decomposition of $F^{\otimes r}$ without
spare identities, using the scalar identity for $r=0$.
Write $L=L_{\tau,\rho}(F)$. Over these finitely many
lists let $D$ bound both the number of terms and
$\log B_i-rL$ for each term. The new list has at most
$D(l+1)^M$ terms. By submultiplicativity of the two
tensor ranks, each log weight is at most
\[
        \tau\log(a_0^lc_0^l)+kL+lk_0\epsilon/2+D .
\]
Take $A=a_0,C=c_0$. Round $a,c$ up to multiples of
$a_0^l,c_0^l$ and tensor each ladder with the quotient
identities, inserting these identities on both sides
of its intermediate space. Then project the external
target indices and include the external source indices locally to
restrict to $a,c$. This increases the intermediate
dimension product by at most $4ac/(a_0^lc_0^l)$ and
does not increase either tensor rank. After discarding
zero products the excess over $\tau\log(ac)+kL$ is at
most $k\epsilon/2+D+\tau\log4$, as required for large
$k$. In particular the choices $a=a_k^k,c=c_k^k$ work
for any two sequences of positive integers tending to
infinity. The threshold can depend on the matrix,
parameters and tolerance.
\end{proof}

\begin{proposition}\label{prop:comp81}
For matrices compatible for composition
in each factor and positive $\tau,\tau'$
one has
\begin{equation}\label{eq:comp81}
 L_{\tau+\tau',\rho}(FG)
                  \le L_{\tau,\rho}(F)+L_{\tau',\rho}(G).
\end{equation}
\end{proposition}

\begin{proof}
Assume the product nonzero. Apply
Lemma~\ref{lem:type81} to both matrices,
using the same tolerance and taking the larger of
the two thresholds in each dimension. Thus for every
sufficiently large $k$ both lists use the same sizes
$a,c$ and compose to give $( (FG)^{\otimes k})[a,c]$.

Omit zero products and consider a remaining pair
of terms with intermediate total
dimensions $m_1,m_2$. Keep the smaller
intermediate space. Indeed in
$O_1 U_1 O_2 U_2$ one can group the last
three factors together or the first
three together. In either case the
product of the new tensor ranks is at
most $s_1s'_1s_2s'_2$ and the exponents
add. Since
$\min(m_1,m_2)^{\tau+\tau'}\le m_1^\tau m_2^{\tau'}$,
the new weight $B$ is at most the
product of the previous weights.
There are polynomially many pairs,
so in the logarithm of the bound for
$\Pi_{\tau+\tau',\rho}$ this contributes
at most $O(\log k)$ in addition to the
largest log weight. Subtract
$(\tau+\tau')\log(ac)$, divide by $k$
and let $k$ tend to infinity. Then let
$\epsilon$ tend to zero to obtain
\eqref{eq:comp81}.
\end{proof}

\subsection{Additive prices for tensors}
\label{sec:price82}

\sectionopening{In this subsection, we replace the logarithmic weight
$L_{1,\rho}$ of Subsection~\ref{sec:form81}, on tensors with four
vertices, by an additive minorant, called a price
(Lemma~\ref{lem:price82}). The prices of the equality tensors define a
pseudometric on the vertices, with the comparison inequality
\eqref{eq:wires82} and the bounds \eqref{eq:metric82}.
Section~\ref{sec:grp26} applies these prices to the permutations of
Subsection~\ref{sec:array80} and to a crossing.}

A tensor here is a rational array with
one index at each of finitely many
vertices. The tensor product groups the
two indices at each vertex into a single
index there. A local map is a product of
linear maps on the separate indices.
We write
\[
                       X\preceq (Y_1,\ldots,Y_m)
\]
if $X=\sum_{i=1}^m\phi_i(Y_i)$ for some local
maps $\phi_1,\ldots,\phi_m$. For $m=1$ this
says that $X$ is a local image of $Y_1$. The condition
persists on taking a tensor product with
a fixed tensor, by extending the local
maps by identities. We allow zero maps.

\subsubsection{An additive minorant}

Fix nonzero tensors $F_1,\ldots,F_r$ at
the same vertices, with arbitrary finite
index dimensions. For $v\in\mathbb N^r$,
including zero entries, let $F(v)$ be
the product of $v_i$ copies of each $F_i$.
Write $x\preceq(y_1,\ldots,y_m)$ for the
corresponding relation on their tensors.

\begin{lemma}\label{lem:price82}
Suppose $f$ is a nonnegative real function
on these vectors, subadditive, homogeneous
for nonnegative integer multiples and
nondecreasing coordinatewise. Suppose
also that for some $C\ge0$,
\begin{equation}\label{eq:context82}
        f(x+z)\le\max_{1\le i\le m} f(y_i+z)+C\log m
\end{equation}
whenever $x\preceq(y_1,\ldots,y_m)$,
$m\ge1$, and for every $z\in\mathbb N^r$.
For any fixed $x_*$ there exists a
nonnegative additive $p\le f$ satisfying
\eqref{eq:context82} in place of $f$
and with $p(x_*)=f(x_*)$.
\end{lemma}

\begin{proof}
For a vector $u$ put
\[
              f_u(v)=\lim_{l\to\infty}
                              \big(f(lu+v)-l f(u)\big).
\]
By subadditivity, monotonicity and homogeneity,
\[
 0\le f((l+1)u+v)-(l+1)f(u)
 \le f(lu+v)-lf(u)\le f(v).
\]
The new function remains
monotone and has $f_u(u)=f(u)$, with
$f_u(u+v)=f(u)+f_u(v)$ by shifting the
sequence. It is homogeneous, by using
multiples of the desired integer in
the limit. It is subadditive since
\[
                 f(2lu+v+w)\le f(lu+v)+f(lu+w).
\]
For \eqref{eq:context82} use $lu+z$ in
place of $z$ and pass to the limit,
using finiteness of the maximum. If the
old function already had the property
$f(a+v)=f(a)+f(v)$ for all $v$ and a
particular $a$, then $f_u(a)=f(a)$ and
the same property holds for $f_u$ at $a$.

Apply this operation first with $u=x_*$
and then with each coordinate vector in
turn. The final function is additive on
the whole monoid by the property for
the coordinate vectors and retains its
value at $x_*$.
\end{proof}

\paragraph{Simultaneous equality.}
A single price need not be chosen in advance of the
tensor whose value it must attain. The following criterion
specifies exactly when the choice can be shared.

\begin{corollary}\label{cor:jointprice82}
Under the hypotheses of Lemma~\ref{lem:price82}, let
$\mathcal X$ be a set of vectors. There exists one
nonnegative additive $p\le f$ satisfying
\eqref{eq:context82} and agreeing with $f$ on $\mathcal X$
if and only if for every finite subset $S\subseteq\mathcal X$
\[
                 f\left(\sum_{x\in S}x\right)
                       =\sum_{x\in S}f(x).
\]
For finite $\mathcal X$ it suffices to test the full set.
The criterion also holds for countably many generators
on the monoid of vectors of finite support.
\end{corollary}
\begin{proof}
Additivity and domination give the lower bound for each
sum, and subadditivity gives the upper bound. Conversely
for a finite set take $x_*$ equal to its sum. The price
in the lemma has total deficit
$\sum_{x\in\mathcal X}(f(x)-p(x))=0$, so each deficit
vanishes.

For the countable assertion, enumerate the requested
vectors and the coordinate vectors in one sequence
containing every one of them. At stage $n$ apply the
lemma on a finite coordinate set containing the supports
of the first $n$ vectors, with $x_*$ the sum of the
distinct requested vectors among those first $n$.
Use the empty sum if necessary. The hypotheses restrict
to this monoid since comparisons and contexts there are
also comparisons and contexts in the original monoid.
Extend the resulting additive function by assigning
zero to all omitted coordinates. These extensions are
used only to take limits. At each coordinate $i$ their
values lie in $[0,f(e_i)]$, where $e_i$ is the coordinate
vector. By successive subsequence extraction and a
diagonal choice they converge coordinatewise along a
single subsequence. The limit defines an additive function
on finite supports. Each fixed vector and every requested
equality are covered eventually, giving domination and
the required equalities. For each fixed comparison and
context all their supports are likewise covered eventually.
The maximum in \eqref{eq:context82} is finite, so the
inequality passes to the limit. The case of finitely
many generators and infinitely many requests follows
by the same argument.
\end{proof}

\subsubsection{Equality tensors and their prices}

For distinct vertices $i,j$ let
$E_{ij}(D)$ be the tensor with two
indices of size $D$ at those vertices,
equal to one for equal indices and zero
otherwise. All other dimensions are one.
We call it a wire of size $D$. Its type
will distinguish it from the matrix units
in other sections. Wires of sizes $D,D'$
on the same pair give by tensor product
a wire of size $DD'$. We take $\log$ in
base $e$ unless a base is indicated.

Suppose the generators include all
$E_{ij}(2)$ and fix a price $p$ as in
Lemma~\ref{lem:price82}. Use $p(F_i)$ for its value at the
$i$th coordinate vector. If two products
differ by local reindexing, each is a
local image of the other, so their
prices agree. Put
\[
      d_{ij}=p(E_{ij}(2))/\log 2,\qquad d_{ii}=0 .
\]
These numbers give a pseudometric:
\[
 d_{ij}=d_{ji}\ge0,\qquad d_{ij}\le d_{ik}+d_{kj}\qquad(\text{all }i,j,k).
\]
The triangle inequality holds since a
wire from $i$ to $j$ is obtained from
wires $ik,kj$ by contracting the two
indices at $k$ against the equality
matrix.

We can use additional wires of arbitrary
positive integer size in comparisons
without adding new generators. If
\[
          F(x)\otimes A\preceq
            (F(y_1)\otimes B_1,\ldots,F(y_m)\otimes B_m)
\]
for products $A,B_i$ of such wires, then
\begin{equation}\label{eq:wires82}
     p(x)+p(A)\le\max_i\big(p(y_i)+p(B_i)\big)+C\log m ,
           \qquad p(E_{ij}(D))=d_{ij}\log D ,
\end{equation}
using sums of wire prices for the extra
products.

To prove this, take the $l$th
tensor power, yielding $m^l$ summands.
Collect the extra wire sizes on each
vertex pair by multiplication. Restrict
each target wire to the next lower power
of two and extend each source wire to the
next higher one, allowing equality.
Indeed projecting the two indices of a
larger equality tensor gives the smaller
one. The resulting relation uses only
the chosen generators.
Put $R=\sum_{i<j}d_{ij}\log 2$ over the fixed vertex
set. Rounding after collecting introduces an error of at most $R$ per
side, since the change for each pair is less than one
binary wire. Thus \eqref{eq:context82} gives
\[
 l(p(x)+p(A))-R
 \le l\max_i(p(y_i)+p(B_i))+R+Cl\log m .
\]
Here a word contributes the sum of its $l$ letter
prices before rounding. Division by $l$ and passage
to the limit prove \eqref{eq:wires82}. A common tensor
context in the enlarged list adds the same price on
both sides and cancels.

This extends the \emph{fixed} price uniquely among
additive prices satisfying the comparison inequality.
Indeed $l$ copies of a wire of size $D$ lie between
$\lfloor l\log_2 D\rfloor$ and $\lceil l\log_2 D\rceil$
binary wires in the local image order. Apply the
single-term inequality in both directions and divide
by $l$. If $f$ itself extends to the enlarged monoid
with its original hypotheses, the extended price is
also dominated by it. Round the extra wires in the
$l$th power down as above. The price of that binary
product is at least $l(p(x)+p(A))-R$, at most its
$f$-value, and hence at most $l$ times the extended
$f$-value of the unrounded original product by local
monotonicity and homogeneity. Let $l$ tend to infinity.
Choosing a new supporting price by
Corollary~\ref{cor:jointprice82} alone would preserve
the requested equalities but need not specify its
values on the other generators.

In binary units the wire price reads
$p(E_{ij}(2))\log_2 D$ and the comparison error reads
$(C\log 2)\log_2 m$. In particular $C=2/\log 2$ gives
$2\log_2 m$ without rescaling $p$.

\subsubsection{The four vertices of a matrix}

Give a bipartite matrix four vertices
in the order
\[
    0=\text{first source},\quad
    1=\text{second source},\quad
    2=\text{second target},\quad
    3=\text{first target}.
\]
With any fixed finite list of nonzero
rational four-vertex tensors including
the binary wires, take
\[
                         f(v)=L_{1,\rho}(F(v)).
\]
This function satisfies the hypotheses
of Lemma~\ref{lem:price82} with
$C=1+2\rho$. Indeed the assertions about
multiplication and homogeneity follow
from Lemma~\ref{lem:basic81}. Since all
tensors are nonzero, one can contract
any extra tensor against coordinate
functionals with a nonzero product
evaluation and divide by the resulting
scalar at one vertex. Local monotonicity
therefore gives coordinatewise monotonicity.
Lemma~\ref{lem:sum81} gives
\eqref{eq:context82} using the largest
term in the sum of exponentials.

Every price produced by the proof of
Lemma~\ref{lem:price82} satisfies
\begin{equation}\label{eq:metric82}
 \begin{split}
         d_{03}=d_{12}&=1,\qquad d_{01},d_{23}\le\rho,\\
         1-\rho&\le d_{02},d_{13}\le1+\rho .
 \end{split}
\end{equation}
Indeed the original function is already
additive along the two vertical wires
$03,12$, of price $\log2$ each by
\eqref{eq:spare81}. This persists under
every step of the proof. Each of $E_{01}(2),E_{23}(2)$ has
a factorization through intermediate
dimensions $1,1$ with tensor rank two
on the corresponding side and one on the
other, so its price is at most
$\rho\log2$. The remaining bounds follow
by the triangle inequality.

A useful interpretation of
\eqref{eq:form81} for a single rational
ladder, with parameters $p,q,s,s'$,
is as a local image of
\begin{equation}\label{eq:net82}
             E_{03}(p)\otimes E_{12}(q)
                 \otimes E_{01}(s)\otimes E_{23}(s').
\end{equation}
In fact the local images are exactly the products
$OU$ with those intermediate dimensions and tensor
ranks at most $s,s'$ for $U,O$, respectively. Write
$U=\sum_{\alpha=1}^s A_\alpha\otimes B_\alpha$ and
$O=\sum_{\beta=1}^{s'} C_\beta\otimes D_\beta$, with zero
terms if necessary. With source indices $x,y$ and
target indices $z,w$ in first and second factor order,
\[
 (OU)_{zw,xy}=
 \sum_{\substack{1\le i\le p,\ 1\le j\le q\\
                 1\le\alpha\le s,\ 1\le\beta\le s'}}
 (A_\alpha)_{ix}(B_\alpha)_{jy}
 (D_\beta)_{wj}(C_\beta)_{zi}.
\]
The four entries in order are the maps at vertices
$0,1,2,3$, each a map from its two incident wire indices
to its external index. Conversely
reading arbitrary local maps in this order produces
the displayed matrices and hence the factorization.
This
description works also for any four
specified distinct vertices within a
larger set, leaving singleton indices
elsewhere.

\paperpart{Crossing bounds}\label{part:crossing}

\section{Permutations, shears and crossings}\label{sec:grp26}

\sectionopening{In this section, we reduce Hypothesis~\ref{hyp:cost75},
and hence Hypothesis~\ref{hyp:powers74}, to
Hypothesis~\ref{hyp:square85}, a lower bound for exact representations
of a crossing by squares. Subsection~\ref{sec:merge83} bounds
$L_{1,\rho}(W_j)$ for the partial exchanges $W_j$ under the
decompositions \eqref{eq:one80}--\eqref{eq:budget80}
(Proposition~\ref{prop:merge83}). Subsection~\ref{sec:shear84} writes
the swap as a product of three shears and shows that the quadratic
lower bound \eqref{eq:seed84} for the swap excess $f$ implies
Hypothesis~\ref{hyp:cost75} (Proposition~\ref{prop:size84}).
Subsection~\ref{sec:square85} states Hypothesis~\ref{hyp:square85} and
derives from it a pseudometric on two sequences of vertices with the
bounds of Proposition~\ref{prop:c18-metric85}.
Subsection~\ref{sec:cell86} sums the resulting inequalities over the
cells of the array of distances and obtains \eqref{eq:seed84}
(Theorem~\ref{thm:cell86}, Corollary~\ref{cor:cross86}).
Section~\ref{sec:grp27} begins the proof of
Hypothesis~\ref{hyp:square85}, which is completed in
Section~\ref{sec:grp28}.}

\subsection{Two permutations with both target indices at one vertex}
\label{sec:merge83}

\sectionopening{In this subsection, we assume the decompositions
\eqref{eq:one80}--\eqref{eq:budget80} of Subsection~\ref{sec:array80}
and bound the logarithmic weight of the partial exchanges $W_j$ defined
below, using the prices of Subsection~\ref{sec:price82}
(Proposition~\ref{prop:merge83}). The bound is used in
Subsection~\ref{sec:shear84}.}

Take $X,K,d,Y$ as in \S\ref{sec:array80}.
Write $\sigma_X$ for the swap of $X$
with $X$. For $0\le j\le h$ denote by
$W_j$ the matrix given for $Z\subseteq\{1,\ldots,h\}$,
$|Z|=j$ and $x,y\in K$ by
\[
 W_j(e_{(Z,x)}\otimes e_y)=e_{x'}\otimes e_{y'},\qquad
 (x'_i,y'_i)=\begin{cases}
 (y_i,x_i)&i\in Z,\\
 (x_i,y_i)&i\notin Z.
 \end{cases}
\]
The notation $W_j$
here concerns matrices, independent of
the numerical expressions of
\S\ref{sec:gauge79}.

\begin{proposition}\label{prop:merge83}
Assume \eqref{eq:one80}--\eqref{eq:budget80}
and let $0<\rho<1$, $\lambda\ge\rho/(1-\rho)$.
Put
\[
                y=L_{1,\rho}(\sigma_X)-2\log |X|.
\]
Then
\begin{equation}\label{eq:merge83}
       L_{1,\rho}(W_j)
           \le 2\log d+jy+(2+\rho)\epsilon
                                      +\rho\log\binom hj .
\end{equation}
\end{proposition}

\begin{proof}
\proofstep{Prices}
Let $Y_v$ for $v=2,3$ be $Y$ with
both target indices grouped at $v$,
leaving the other target factor of dimension one.
Apply Lemma~\ref{lem:price82} as in
\S\ref{sec:price82}, taking generators
$W_j,Y_2,Y_3,\sigma_X$ and the binary
wires. Require $p(W_j)=L_{1,\rho}(W_j)$ for the fixed $j$
under consideration. The price may vary with $j$.
The vertical wire equalities follow from additivity
along those directions as in \eqref{eq:metric82},
without any joint equality assumption on the $W_j$.
We use the prices $d_{ij}$ of
\eqref{eq:metric82}.

\proofstep{The grouped matrices $Y_v$}
First we prove
\begin{equation}\label{eq:group83}
         p(Y_v)\le (d_{0v}+d_{1v})\log d+d_{0v}\epsilon .
\end{equation}
Group the target indices in \eqref{eq:one80}
at $v$. A term on the right is now a
local image of
\[
            E_{0v}(p_i)\otimes E_{1v}(d^kc)
                            \otimes E_{01}(s_i).
\]
Indeed expand $U_i$ into $s_i$ simple
tensors and use $O_i$ as a single local
map at $v$. The left side contains $k$
copies of $Y_v$ and the two spare wires
$E_{0v}(a),E_{1v}(c)$. Thus
\eqref{eq:wires82} implies
\begin{align*}
 k\big(p(Y_v)-(d_{0v}+d_{1v})\log d\big)
       &\le (1+2\rho)\log M\\
       &\quad+\max_i\left(
               d_{0v}\log\frac{p_i}{d^ka}+d_{01}\log s_i
                         \right).
\end{align*}
Indeed the left side before subtraction includes
$d_{0v}\log a+d_{1v}\log c$, and the intermediate second
wire contributes $d_{1v}(k\log d+\log c)$ on the right.
This cancellation is exact even for unbounded spare sizes.
Since $d_{0v}\ge1-\rho>0$ and
$d_{01}\le\rho\le\lambda d_{0v}$, each expression
inside the maximum is
\[
 d_{0v}\left(\log\frac{p_i}{d^ka}+\lambda\log s_i\right)
       -(\lambda d_{0v}-d_{01})\log s_i
 \le d_{0v}\epsilon k
\]
by \eqref{eq:budget80} and $s_i\ge1$. This uses no sign
assumption on the first logarithm. Divide by $k$ and
use $\log M=o(k)$ along \eqref{eq:one80} to obtain
\eqref{eq:group83}.

\proofstep{A local image relation}
Next, we claim a local image relation
\begin{align}
 & W_j\otimes E_{03}(|X|^j)\otimes E_{12}(|X|^j)
    \otimes E_{13}(|X|^{h-j})\otimes E_{02}(|X|^{h-j})
                       \nonumber\\
 &\hspace{32mm}\preceq
              \left(Y_3\otimes Y_2\otimes E_{01}\left(\binom hj\right)\right).
                    \label{eq:local83}
\end{align}
Adjoin $u\in X^j,v\in X^{h-j}$ at vertex $0$ and
$w\in X^j,t\in X^{h-j}$ at vertex $1$.
The extra equality tensor on the right identifies the two indices
with the same set $Z$. At vertex $0$ require its index to equal
$Z$, and at vertex $1$ use that index to arrange the source coordinates.

For the permutation with target indices at $3$ use the two words
\[
                       (u,x_{Z^c}),\qquad(y_Z,t).
\]
The target order is $(x',u,t)$.
For the permutation with target indices at $2$ use
\[
                       (x_Z,v),\qquad(w,y_{Z^c}),
\]
with target order $(y',w,v)$.
Subwords are listed in increasing order
of positions.

More explicitly, take the action $(g a)_i=a_{g^{-1}(i)}$
on the concatenated $2h$ letters. Define $g_3,g_2$ by
sending the letters of the displayed source pairs to their
indicated target positions, treating the letters as
distinct formal indices. In the first $h$ target positions
$g_3$ interleaves $y_Z$ with $x_{Z^c}$ and $g_2$ interleaves
$x_Z$ with $y_{Z^c}$ at the specified positions. Each
sends its remaining letters in the stated order to the
last $h$ positions. Thus the permutations depend only on
$Z$, even when the evaluated letters repeat.

To check locality, evaluate the right side on the desired
source indices by pulling them back to its source spaces.
At vertex $0$ send $(Z,x,u,v)$ to the basis index
\[
       ((g_3,(u,x_{Z^c})),(g_2,(x_Z,v)),Z).
\]
At vertex $1$ send $(y,w,t)$ to the sum over all $j$-sets
$S$ of the basis vectors with indices
$((y_S,t),(w,y_{S^c}),S)$. These source maps are transposed
when viewed as maps on the source indices of the tensors.
The equality wire leaves exactly the term $S=Z$.
The two target maps simply split the last $h$ letters
after $j$ places, independently of $Z$. The result has
$u,w,t,v$ on wires $03,12,13,02$, respectively, with
coefficient one. This proves \eqref{eq:local83}, including
$j=0,h$ with the empty word as the sole index of size one.

\proofstep{Conclusion}
Write $D=d_{02}+d_{13}$. The two vertical
prices are one, so $d_{03}+d_{02}\le 2+\rho$ bounds
the combined coefficient of $\epsilon$. Applying the price
inequality to \eqref{eq:local83}, followed
by \eqref{eq:group83}, gives
\begin{align*}
  p(W_j)+(2j+(h-j)D)\log |X|
     \le (2+D)h\log |X|+
                 (2+\rho)\epsilon+\rho\log\binom hj .
\end{align*}
The tensor $\sigma_X$ is the pair of
diagonal wires of size $|X|$. Hence
$D\log|X|=p(\sigma_X)\le L_{1,\rho}(\sigma_X)$
by \eqref{eq:wires82} in both directions
and the minorant property. Rearranging
the preceding inequality now gives
\eqref{eq:merge83}.
\end{proof}

For the two endpoint cases $j=0,h$ the
additional equality tensor has size $\binom hj=1$.
For $j=0$ the matrix $W_j$ is the identity
on the two sets of words. For $j=h$ it
is their full exchange. The formula then
agrees, up to the common error term,
with the value of $L_{1,\rho}$ at the identity
and with the tensor power rule for $\sigma_X$, respectively.

\subsection{Three shears and the dimensions of the tensor factors}
\label{sec:shear84}

\sectionopening{In this subsection, we reduce
Hypothesis~\ref{hyp:cost75} to the quadratic lower bound
\eqref{eq:seed84} for the excess $f$ of the swap on $\{0,1\}^2$,
defined below. Lemma~\ref{lem:row84} bounds the logarithmic weight of
the block matrix $R=[1,T^\mu\sigma]$ by means of
Proposition~\ref{prop:merge83}, Lemma~\ref{lem:shear84} writes the swap
as a product of three shears, and Proposition~\ref{prop:size84}
chooses the dimensions of the tensor factors and applies Proposition~\ref{prop:cost80}.
The bound \eqref{eq:seed84} is proved under
Hypothesis~\ref{hyp:square85} in Subsection~\ref{sec:cell86}.}

Define
\[
        f(t)=L_{1,t}(\sigma_{\{0,1\}})-2\log2
                                                    \qquad(t>0).
\]
The full ordinary rank of this permutation
and \eqref{eq:lower81} give $f(t)\ge0$.
Take $U=1$ and $O=\sigma_{\{0,1\}}$ in the factorization $OU$.
Expanding in matrix units on the first factor gives
$\operatorname{trank} O\le4$. Hence
\begin{equation}\label{eq:upper84}
                  0\le f(t)\le 2t\log2 .
\end{equation}
For $X=\{0,1\}^b$ the tensor power rule
gives
\[
                  L_{1,t}(\sigma_X)=2\log|X|+bf(t).
\]

\subsubsection{A block matrix with two choices}

Fix $\tau=1/9$, $\rho>0$, $\mu>0$ and
write $D=|X|$, $\sigma=\sigma_X$.
Form the matrix
\[
                           R=[1,T^\mu\sigma],
\]
in which a new binary coordinate in the first source factor
selects the block. We continue to use
the four-vertex convention of
\S\ref{sec:price82}.

\begin{lemma}\label{lem:row84}
If for $0\le j\le h$ one has
\[
                L_{1,9\rho}(W_j)
                       \le2h\log D+9j\mu+1 ,
\]
then
\begin{equation}\label{eq:row84}
             L_{\tau,\rho}(R)\le 2\tau\log D+\eta,\qquad
             \eta=\frac{\tau+(\tau+2\rho)\log(h+1)}{h}.
\end{equation}
\end{lemma}

\begin{proof}
In $R^{\otimes h}$ group the choices in the first factor
by the number $j$ of
second blocks selected. The part with
$j$ choices is exactly $T^{j\mu}W_j$,
extended by zero on the other choices
and reindexed locally. Indeed the binary word in the
first source specifies its support $Z$ and the scalar
is the product of $|Z|$ copies of $T^\mu$. Projection
onto the words of weight $j$ and the reverse inclusion
are both local. Thus extension by zero preserves the
logarithmic weight. By
\eqref{eq:scale81} and the shift rule,
\[
        L_{\tau,\rho}(T^{j\mu}W_j)
                     =\tau L_{1,9\rho}(W_j)-j\mu
                     \le2\tau h\log D+\tau .
\]
Use Lemma~\ref{lem:sum81} for the $h+1$
parts. Each $T^{j\mu}$ contributes $-j\mu$ to the
logarithmic weight, cancelling $9\tau j\mu$. Hence
\[
 hL_{\tau,\rho}(R)\le 2\tau h\log D+\tau+
                         (\tau+2\rho)\log(h+1)
\]
by \eqref{eq:pow81}, which gives the claim for each fixed $h$.
\end{proof}

\subsubsection{Removing the scalar shift}

\begin{lemma}\label{lem:shear84}
If \eqref{eq:row84} holds with some
$\eta\ge0$, then
\begin{equation}\label{eq:shear84}
                    bf(\rho)\le
                   \frac{27}4\mu^2+3\eta+6\rho\log2 .
\end{equation}
\end{lemma}

\begin{proof}
\proofstep{Diagonal matrices}
Adjoin a binary coordinate to the first factor
in both source and target. For the
block matrix $D_s=\operatorname{diag}(1,T^s)$,
with each scalar acting on the entire
pair of $X$ indices, one has
\begin{equation}\label{eq:diag84}
      L_{\tau,\rho}(D_s)
                 = 2\tau\log D+\tau\log(1+e^{-s/\tau}).
\end{equation}
Indeed $D_s^{\otimes k}$ is the sum of
$k+1$ restrictions of identities with
exponents $js$ and an extra dimension $\binom kj$
in the first factor.
Each such identity is extended by zeros
on the other choices. Using its trivial
factorization its term has weight
\[
        e^{-js}\left(D^{2k}\binom kj\right)^\tau
                   \le D^{2k\tau}(1+e^{-s/\tau})^{k\tau}
\]
by the binomial theorem. In the bound
on $\Pi_{\tau,\rho}$ the $k+1$ terms
contribute a further factor $(k+1)^{\tau+2\rho}$,
which proves the upper bound on taking normalized logarithms.

For the reverse bound suppose $s\ne0$. The exponents $js$
are distinct. In $(D_s^{\otimes k})[a,c]$ the coefficient
at $js$ has ordinary rank $acD^{2k}\binom kj$.
The coefficient estimate preceding \eqref{eq:lower81}
therefore gives
\[
 \frac{\Pi_{\tau,\rho}((D_s^{\otimes k})[a,c])}
      {(acD^{2k})^\tau}
 \ge \left(\max_{0\le j\le k}\binom kj e^{-js/\tau}\right)^\tau
 \ge \left(\frac{(1+e^{-s/\tau})^k}{k+1}\right)^\tau .
\]
Take normalized logarithms and the limit of the infima
over $a,c$ proved before Lemma~\ref{lem:basic81}.
For $s=0$ the matrix is an identity of rank $2D^2$,
so the same formula follows directly.

\proofstep{The shears}
Now set
\[
              B=\begin{pmatrix}0&1\\1&T^\mu\sigma\end{pmatrix}.
\]
Its two rows are local extensions of the
identity and $R$, respectively. Thus
Lemma~\ref{lem:sum81} gives
\[
        L_{\tau,\rho}(B)\le2\tau\log D+\eta+
                                             (\tau+2\rho)\log2 .
\]
Multiplying on the left by $D_{-\mu}$
and on the right by
$\operatorname{diag}(T^\mu,1)$ gives
$\left(\begin{smallmatrix}0&1\\1&\sigma\end{smallmatrix}\right)$.
Swapping rows, and using also simultaneous
row and column swaps and sign changes
on the extra binary coordinate, gives the two shears
\[
                  U=\begin{pmatrix}1&\sigma\\0&1\end{pmatrix},
           \qquad V=\begin{pmatrix}1&0\\-\sigma&1\end{pmatrix}.
\]
The swaps and sign changes are local
rational isomorphisms. The right
multiplier has the same logarithmic weight as $D_\mu$.

\proofstep{Composition}
For real $x$,
\[
       \log((1+e^x)(1+e^{-x}))
           =\log4+2\log\cosh(x/2)\le\log4+x^2/4 .
\]
Indeed for $u\ge0$ the derivative
$\tanh u$ of $\log\cosh u$ is at most
$u$ by its derivative bound, and
$\cosh$ is even. Apply \eqref{eq:comp81}
twice with \eqref{eq:diag84} and use
this inequality at $x=\mu/\tau$.
For either $S=U$ or $S=V$ this gives
\[
 L_{3\tau,\rho}(S)\le 6\tau\log D+
          (3\tau+2\rho)\log2+\eta+\frac{\mu^2}{4\tau}.
\]
Since $\sigma^2=1$, direct multiplication
gives
\[
                  UVU=\begin{pmatrix}0&\sigma\\-\sigma&0\end{pmatrix}.
\]
This is $\sigma[2,1]$ up to local signs
and permutations. Its value under $L_{1,\rho}$
is exactly $2\log D+bf(\rho)+\log2$
by \eqref{eq:spare81}. Apply
\eqref{eq:comp81} to the three shears
and use $9\tau=1$. The common
$2\log D+\log2$ cancels. Before the quadratic
estimate, the resulting bound is
\[
 bf(\rho)\le 6\tau\log\cosh\!\left(\frac{\mu}{2\tau}\right)
             +3\eta+6\rho\log2 .
\]
The first term is at most $3\mu^2/(4\tau)=27\mu^2/4$,
proving \eqref{eq:shear84}.
\end{proof}

\subsubsection{A fixed number of tensor factors}

\begin{proposition}\label{prop:size84}
Suppose there is $c_0>0$ with
\begin{equation}\label{eq:seed84}
                       f(t)\ge c_0 t^2
                       \quad\text{for arbitrarily small }t>0 .
\end{equation}
Then Hypothesis~\ref{hyp:cost75} holds. More precisely,
there exist constants $c,\delta>0$ and a sequence
$n\to\infty$, $q=q_n>0$ with $c\le1$ and $cq^2n\le1$
such that at each index the conclusion holds simultaneously
for all lists of mass at most $\exp(\delta\sqrt n)$ on
all the indicated product sets. The weight may depend
on the set and list.
\end{proposition}

\begin{proof}
\proofstep{Choice of $\rho$}
Put $C=81$. For every $\alpha>0$ there are arbitrarily
small $\rho>0$ with
\[
        e=f(\rho)\ge c_0\rho^2,\qquad
        f(9\rho)\le C(1+\alpha)e .
\]
Otherwise there is a fixed $\rho_0>0$ such that every
$0<t<\rho_0$ satisfying $f(t)\ge c_0t^2$ has
$f(9t)/(9t)^2>(1+\alpha)f(t)/t^2$. In particular the
lower bound persists at the next scale. Start at an
arbitrarily small $t$ of \eqref{eq:seed84} and iterate
until reaching $[\rho_0,9\rho_0)$. If $v=9^rt$ is the
first iterate in this interval, then
\[
 (1+\alpha)^r c_0\le (1+\alpha)^r f(t)/t^2
                 < f(v)/v^2\le 2\log2/\rho_0
\]
by \eqref{eq:upper84}, whereas $r\to\infty$ as $t\to0$.
This contradiction proves the claim.

\proofstep{Choice of the parameters}
Take $\alpha=1/i$ and choose such a $\rho$ below $1/(9i)$
at each positive integer $i$. Put
\[
            u=\frac1{2C^2},\qquad
            \mu=\frac{2Cu}{9},\qquad
            \epsilon=\frac15,\qquad
            \lambda=\frac{9\rho}{1-9\rho}.
\]
Since $0<e\le 2\rho\log2$, the integers
$b=\lceil u/e\rceil$ tend to infinity and $u\le be<u+e$.
Consequently
\[
 b f(9\rho)\le C(1+1/i)(u+e)\le 2Cu=9\mu,\qquad
 b\lambda^2\le\frac{81(u+e)}{c_0(1-9\rho)^2}
             \le C_*:=162u/c_0
\]
for all sufficiently large $i$. The factor $1+1/i$
is retained in the scale comparison.

\proofstep{Failure of the decompositions}
Fix $h$ sufficiently large that
\[
             3\frac{\tau+\tau\log(h+1)}{h}<u/3.
\]
Keep $h$ fixed. Eventually $9\rho\le1/2$,
and for every $j$ between $0$ and $h$,
\[
             (2+9\rho)\epsilon
                  +9\rho\log\binom hj\le1 .
\]
If \eqref{eq:one80}--\eqref{eq:budget80}
held, Proposition~\ref{prop:merge83}
with $9\rho$ in place of $\rho$ would
apply by the choice of $\lambda$.
The quantity $y$ there is now
$bf(9\rho)\le2Cu=9\mu$.
Thus Lemmas~\ref{lem:row84} and
\ref{lem:shear84} give, with $\eta$
of \eqref{eq:row84},
\[
                       u\le be\le
                          u/6+3\eta+6\rho\log2 ,
\]
where
\[
 \frac{27\mu^2}{4}=\frac{C^2u^2}{3}=\frac u6 .
\]
For the fixed $h$ the right
side is strictly below $u$ at all
sufficiently late indices. Therefore
the condition fails along the tail of
the sequence. Proposition~\ref{prop:cost80} now applies.

For the stronger assertion take $c$ from that proof with
the fixed $h,\epsilon,C_*$ above. Set $n=bh$, $q=\lambda\log2$
and $\delta=\epsilon/(4\sqrt{hC_*})$. Then $cq^2n\le1$ and
for $Z=\lceil\exp(\delta\sqrt n)\rceil$ we have, after
discarding finitely many indices,
\[
                 \lambda\log Z\le\lambda\log 2+\delta\sqrt{hb\lambda^2}
                                      \le\epsilon/2 .
\]
Here $\lambda\log 2\le\epsilon/4$ eventually. Rounding up
covers nonintegral masses. The displayed inequality is
the only restriction on $Z$ in the proof of
Proposition~\ref{prop:cost80}. In fact Lemma~\ref{lem:word80}
now gives $H(\widetilde Y)\ge 2^n e^{\epsilon/2}$ for
each permitted list, since the forbidden decomposition
depends only on $h,b,\lambda,\epsilon$. Normalization and
the excess estimate there give \eqref{eq:exp75} with the
same $c$ throughout.
\end{proof}

\subsection{A crossing and a rectangular array of distances}
\label{sec:square85}

\sectionopening{In this subsection, we reduce \eqref{eq:seed84} to a
finite-dimensional problem with four indices,
Hypothesis~\ref{hyp:square85}. Under this hypothesis we construct, from
wires between two sequences of vertices $A_0,\ldots,A_n$ and
$B_0,\ldots,B_n$, an additive price
(Lemmas~\ref{lem:c18-group85}, \ref{lem:c18-r85}
and~\ref{lem:c18-price85}), and we bound the resulting distances in
Proposition~\ref{prop:c18-metric85}. Subsection~\ref{sec:cell86} uses
these bounds on each cell of the array of distances.}

For four vertices in the cyclic
order $0,1,2,3$ use the tensors
\begin{align*}
        C_m&=E_{02}(2^m)\otimes E_{13}(2^m),\\
        S(a,b)&=E_{03}(2^a)\otimes E_{12}(2^a)
                     \otimes E_{01}(2^b)\otimes E_{23}(2^b).
\end{align*}
Here $C_m$ represents a crossing. Its
entries for $x_i\in\{0,1\}^m$ are
\[
 C_m(x_0,x_1,x_2,x_3)={\bf1}_{x_0=x_2}{\bf1}_{x_1=x_3}.
\]
A local image of
$S(a,b)$ is a contraction around a square,
with dimensions $2^a,2^b,2^a,2^b$ on the edges
$03,32,21,10$, respectively.
We call $a,b$ its two exponents and use $\log_2$ for prices in this section.

\begin{hypothesis}\label{hyp:square85}
There is $\gamma>0$ such that for every
integer $m\ge1$, every exact representation
\[
                    C_m\preceq(S(a_1,b_1),\ldots,S(a_l,b_l))
\]
over $\Q$ with nonnegative integral
exponents satisfies
\begin{equation}\label{eq:square85}
              2\log_2\sum_{i=1}^l 2^{(a_i+b_i)/2}
                                      \ge (1+\gamma)m .
\end{equation}
\end{hypothesis}

The aspect ratios of the squares in a
sum may vary. We will need the hypothesis
with this freedom. Decreasing $\gamma$
preserves \eqref{eq:square85}, so we take $0<\gamma\le1$.

\subsubsection{Two sequences of vertices}

For a positive integer $n$ use vertices
$A_0,\ldots,A_n$ and $B_0,\ldots,B_n$.
For a vector $v$ of nonnegative integers
indexed by the unordered pairs, let $F(v)$
be the tensor with $v_{ab}$ wires of
size two between $a$ and $b$. Denote by
$x$ the vector with one wire on each of
$A_0 B_n$ and $A_n B_0$, and no others.

For $0\le t<n$, group the vertices into
four classes in the order
\[
              A_{\le t},\quad A_{>t},\quad
              B_{>t},\quad B_{\le t}.
\]
With $v_{ij}^{(t)}$ the number of wires
between the indicated classes, set
\begin{align*}
   P_t(v)&=\max(v_{03}^{(t)},v_{12}^{(t)})
                    +\max(v_{01}^{(t)},v_{23}^{(t)})
                    +2(v_{02}^{(t)}+v_{13}^{(t)}),\\
   P(v)&=\frac1n\sum_{t=0}^{n-1}P_t(v).
\end{align*}
\begin{lemma}\label{lem:c18-group85}
The functions $P_t$ and $P$ are subadditive and homogeneous. For
$0\le t<n$ and every $v$, at the grouping of index $t$ the tensor $F(v)$
is a local image of a square $S(a,b)$ with $a+b\le P_t(v)$.
\end{lemma}

\begin{proof}
The first assertion is immediate from the definitions. For the second,
each internal wire can be supplied as a fixed local tensor. Raise each
pair of opposite edge counts to the larger count, and for each diagonal
wire take a path of two edges through an adjacent vertex, contracting
there by equality. Each path uses one vertical and one horizontal edge.
Thus we may add $v_{02}^{(t)}+v_{13}^{(t)}$ to both
maxima in $P_t$, using separate binary coordinates for
the paths. On any unused edge coordinate fix both ends
to the same basis index. This realizes the claimed
square with no rounding of either exponent.
\end{proof}

Define
\begin{align*}
    R(v)&=\inf\left\{2\log_2\sum_{i=1}^l 2^{P(w_i)/2}:
                        v\preceq(w_1,\ldots,w_l)\right\},\\
    r(v)&=\lim_{k\to\infty}R(kv)/k .
\end{align*}
The comparison is over the original
vertices, before grouping.

\begin{lemma}\label{lem:c18-r85}
One has $0\le R(v)\le P(v)$, and $R$ is subadditive and nondecreasing
in each coordinate. The limit defining $r(v)$ exists and equals
$\inf_k R(kv)/k$. The function $r$ is homogeneous on integer multiples,
monotone and subadditive. For any $x'\preceq(y_1,\ldots,y_l)$ and any
$z$,
\begin{equation}\label{eq:price85}
          r(x'+z)\le 2\log_2\sum_{i=1}^l 2^{r(y_i+z)/2}
                        \le \max_i r(y_i+z)+2\log_2 l .
\end{equation}
\end{lemma}

\begin{proof}
\proofstep{The functions $R$ and $r$}
The bounds $0\le R\le P$ follow from the definitions, using the
comparison $v\preceq(v)$ for the upper bound. The function $R$ is
subadditive by tensoring representations term by term and using
subadditivity of $P$. It is nondecreasing in each coordinate since any
wire can be contracted out by fixing both endpoints to the same index.
The limit exists and equals the infimum by division with remainder, as
in \S\ref{sec:gauge79}. The function $r$ is homogeneous on integer
multiples by using subsequences, and is monotone and subadditive.

\proofstep{The inequality \eqref{eq:price85}}
Expand the $k$th power of the
comparison with $z$ adjoined. Each of the
$l^k$ words is a local image of the
product with vector $\sum_i k_i(y_i+z)$,
where $k_i$ counts its occurrences of $i$.
For any $\epsilon>0$ the $R$ value of
this vector is at most
\[
       \sum_i R(k_i(y_i+z))
               \le \sum_i k_i r(y_i+z)+k\epsilon+C_\epsilon .
\]
Indeed for each $i$ the positive parts of
$R(j(y_i+z))-j(r(y_i+z)+\epsilon)$ are bounded over
all $j\ge0$ by convergence after division by $j$ for
$j>0$. Sum these finitely many bounds. For each word
substitute a representation within one of its infimum
and compose the local maps. Adding the weights before
taking logarithms gives
\[
 2^{R(k(x'+z))/2}
 \le 2^{(k\epsilon+C_\epsilon+1)/2}
               \left(\sum_i 2^{r(y_i+z)/2}\right)^k .
\]
Here the power on the right sums over all ordered words.
Taking binary logarithms, dividing by $k/2$ and letting
$k$ tend to infinity and then $\epsilon$ to zero proves
the first inequality. Bounding each term by the largest
gives the second.
\end{proof}

\begin{lemma}\label{lem:c18-price85}
For each $m\ge1$, $R(mx)$ equals the minimum of the left
side of \eqref{eq:square85} over all exact rational square
representations of $C_m$, independently of $n$.
In particular Hypothesis~\ref{hyp:square85} with a given
$\gamma$ is equivalent to $r(x)\ge1+\gamma$.
There is a nonnegative additive price $p\le P$ with
$p(x)=r(x)$ satisfying \eqref{eq:context82} with
$C=2/\log2$ in place of $f$.
\end{lemma}

\begin{proof}
In any comparison
$mx\preceq(w_1,\ldots,w_l)$ group the
vertices separately in each term using
a $t$ with $P_t(w_i)\le P(w_i)$. All
target indices other than the four
endpoints have dimension one. Thus
after any of these groupings the target
space is canonically the same and the
target tensor is $C_m$. The grouped
local maps are still local for the four
classes. By the square construction just
given (Lemma~\ref{lem:c18-group85}), each term is supplied by a square with
$a_i+b_i\le P(w_i)$. Thus the infimum of the square
weights is at most $R(mx)$. Different groupings may
require different aspect ratios.

Conversely, place the four vertices of each square
at $A_0,A_n,B_n,B_0$ in this order, using singleton
indices at all interior vertices. Replace each wire
of size $2^a$ by $a$ binary wires, and likewise for $b$.
Every cut now has opposite counts $a,a$ and $b,b$
and no diagonals. Hence $P_t=P=a+b$ on this vector.
The same local maps, extended by identities on the
singleton indices, give a comparison for $mx$ at
exactly the square sum. This proves equality of
infima. A finite comparison exists by the first
direction applied to $mx\preceq(mx)$. Below any fixed
feasible sum both the number of terms and the integral
exponents are bounded, so there are only finitely many
possible weights and a minimum exists. The equivalence
follows from $r(x)=\inf_{m\ge1}R(mx)/m$.

By Lemma~\ref{lem:c18-r85}, Lemma~\ref{lem:price82} applies to $r$ with
$x_*=x$ and $C=2/\log2$. It gives a price
$p\le r\le P$ with $p(x)=r(x)$.
\end{proof}

For convenience write $d(a,b)$ for the
price of a binary wire between two
vertices, so a wire of size $D$ has price
$d(a,b)\log_2 D$ by \eqref{eq:wires82}.
This is the same pseudometric construction
with the price of a binary wire taken as
the unit convention.

\subsubsection{The metric bounds}

Write $d_{ij}=d(A_i,B_j)$.

\begin{proposition}\label{prop:c18-metric85}
Assume Hypothesis~\ref{hyp:square85}, and let $p$ be the price of
Lemma~\ref{lem:c18-price85}. Then the endpoint inequalities
\begin{equation}\label{eq:end85}
          d_{0n}+d_{n0}\ge1+\gamma,\qquad d_{00}+d_{nn}\le1
\end{equation}
hold, and
\begin{align}
   d(A_i,A_{i+1}),\ d(B_j,B_{j+1})&\le 1/n,              \label{eq:step85}\\
   d(A_0,A_i)+d(A_i,A_n)+d(B_0,B_j)+d(B_j,B_n)&\le1,
                                                              \label{eq:path85}\\
   \gamma/2\le d_{ij}&\le1 .                                 \label{eq:dist85}
\end{align}
\end{proposition}

\begin{proof}
\proofstep{The endpoint inequalities}
The first inequality of \eqref{eq:end85} is
$d_{0n}+d_{n0}=p(x)=r(x)\ge1+\gamma$, by Lemma~\ref{lem:c18-price85}.
For the second, the two wires occupy opposite
vertical edges in every grouping, so
their joint $P$ value is one.

\proofstep{The bounds \eqref{eq:step85} and \eqref{eq:path85}}
These follow likewise. A horizontal step crosses just one cut.
For the four segments in \eqref{eq:path85}
exactly one of the two segments through $A_i$ and one of the two
segments through $B_j$ cross each
cut, so the pair again occupies opposite
edges. Zero segments can simply be
omitted.

\proofstep{The bound \eqref{eq:dist85}}
Using the paths through $A_i B_j$ and \eqref{eq:path85} gives
\[
 1+\gamma\le d_{0n}+d_{n0}\le 1+2d_{ij}.
\]
Conversely, by \eqref{eq:path85} and \eqref{eq:end85},
\[
 2d_{ij}\le\sum_{r\in\{0,n\}}
     \big(d(A_i,A_r)+d_{rr}+d(B_r,B_j)\big)\le2 .
\]
\end{proof}

\subsection{Summing the inequalities for a single swap}
\label{sec:cell86}

\sectionopening{In this subsection, we keep the notation and hypothesis
of Subsection~\ref{sec:square85} and use the prices on each cell of the
array of distances $d_{ij}$. Comparing each cell with the
decompositions of Lemma~\ref{lem:type81} for the binary swap, we obtain
the quadratic lower bound of Theorem~\ref{thm:cell86}, hence
\eqref{eq:seed84}, and Corollary~\ref{cor:cross86} completes the
reduction of Hypotheses~\ref{hyp:cost75} and~\ref{hyp:powers74} to
Hypothesis~\ref{hyp:square85}. The dimensions at the two intermediate
indices need not be equal; Lemma~\ref{lem:narrow86} controls the effect
of their imbalance.}

\begin{lemma}\label{lem:narrow86}
Let $OU$ be a rational ladder with source
dimensions $D_1,D_2$, target dimensions $D'_1,D'_2$, intermediate
dimensions $P,Q$, and nonzero factors
of tensor ranks $s,s'$, respectively for
$U,O$. If $OU\ne0$, then one can preserve
the product without increasing either
tensor rank and reduce the intermediate
dimensions to at most
\[
                     \min(P,D_1 s,D'_1s'),\qquad
                     \min(Q,D_2 s,D'_2s').
\]
\end{lemma}

\begin{proof}
Write $U=\sum_{i=1}^s A_i\otimes B_i$.
Replace the intermediate spaces by
\[
 P'=\sum_{i=1}^s\operatorname{im} A_i,\qquad
 Q'=\sum_{i=1}^s\operatorname{im} B_i.
\]
Then $\dim P'\le\min(P,D_1s)$ and $\dim Q'\le\min(Q,D_2s)$. Use any bases in the
two sums and restrict $O$ along the
two inclusions. This does not increase
the number of simple tensors needed on
either side. Now apply the same source reduction to
the transpose of this reduced product. Its first map
is the transpose of the restricted $O$ and has tensor
rank at most $s'$, since transposition acts separately
on the two factors. Transposing back gives the target
bounds while retaining both source bounds. All subspaces
have rational bases and the nonzero product ensures that
both intermediate dimensions remain positive.
\end{proof}

\begin{theorem}\label{thm:cell86}
Under Hypothesis~\ref{hyp:square85}, for
each $n\ge1$ and $t\ge4/(\gamma n)$ one has
\begin{equation}\label{eq:cell86}
                    f(t)\ge\frac{\gamma\log2}{n^2}
                    \qquad\left(=\frac{\gamma^3\log2}{16}t^2
                         \ \text{when } t=\frac{4}{\gamma n}\right).
\end{equation}
\end{theorem}

\begin{proof}
\proofstep{One cell}
Here $f$ is the swap excess of
\S\ref{sec:shear84}. Take $0\le i,j<n$,
and use the vertices
\[
                     A_i,\quad A_{i+1},\quad B_{j+1},\quad B_j
\]
in the cyclic order of \S\ref{sec:price82}.
Write
\[
        a=d_{ij},\quad b=d_{i+1,j+1},\quad
        \ell=\min(a,b),\quad
        g=d_{i,j+1}+d_{i+1,j}.
\]
The two vertical wires have binary prices
$a,b$ and the two diagonals have sum $g$.
Write $\alpha=d(A_i,A_{i+1})$ and $\beta=d(B_j,B_{j+1})$
for the horizontal prices. Each is at most $1/n$.
By the triangle inequality and
\eqref{eq:step85}--\eqref{eq:dist85},
\begin{equation}\label{eq:imbalance86}
           |a-b|\le\alpha+\beta\le2/n,\qquad
             \gamma/2\le\ell\le1,\qquad t\ell\ge2/n .
\end{equation}

\proofstep{The decompositions}
For $\epsilon>0$ use Lemma~\ref{lem:type81}
at parameters $1,t$ on the binary swap
with $k$ tending to infinity through
the indicated multiples. Its terms can
be taken rational with exponent zero.
Write $u,v$ for the two extra identity
sizes and $M$ for the number of terms.
The target tensor on the four vertices
has a wire of size $2^k$ on each diagonal and
vertical wires of sizes $u,v$, so its
price is
\[
                          kg+a\log_2 u+b\log_2 v .
\]
Use Lemma~\ref{lem:narrow86} in every
term. With
\[
                H_1=k+\log_2 u,\qquad H_2=k+\log_2 v
\]
the source and target sizes both equal $2^{H_1},2^{H_2}$
in the respective positions. Thus with $s_*=\min(s,s')$
each resulting term has parameters
$P,Q,s,s'$ satisfying
\begin{align}
   \log_2 P&\le H_1+\log_2 s_*,\qquad
   \log_2 Q\le H_2+\log_2 s_*,                              \label{eq:trunc86}\\
   \log_2(PQ)+t\log_2(ss')
       &\le H_1+H_2+k(f(t)+\epsilon)/\log2 .              \label{eq:max86}
\end{align}
In \eqref{eq:trunc86} and \eqref{eq:max86}
we retain the original tensor ranks as
upper bounds, extending expansions by
zero terms if necessary. The latter
inequality follows from \eqref{eq:type81}
with $L_{1,t}(\sigma_{\{0,1\}})=2\log2+f(t)$,
using $\log_2 x=\log x/\log 2$.

\proofstep{Comparison of prices}
Equation \eqref{eq:net82} represents a
term as a local image of wires of price
at most
\[
                     a\log_2 P+b\log_2 Q
                                      +\alpha\log_2 s+\beta\log_2 s'.
\]
Put $x=\log_2 s$, $y=\log_2 s'$. Subtract $aH_1+bH_2$.
Only one of $a-\ell,b-\ell$ can be positive, so
\eqref{eq:trunc86} bounds the remainder by
\[
 \ell(\log_2(PQ)-H_1-H_2)
       +|a-b|\min(x,y)+\alpha x+\beta y .
\]
By \eqref{eq:imbalance86} the last three terms are at most
\[
 \beta x+\alpha y+\alpha x+\beta y
        =(\alpha+\beta)(x+y)\le t\ell(x+y).
\]
Consequently \eqref{eq:max86} bounds the remainder by
$\ell k(f(t)+\epsilon)/\log 2\le k(f(t)+\epsilon)/\log 2$.

\proofstep{Summation over the cells}
Apply \eqref{eq:wires82} to all $M$ terms
with the price of Lemma~\ref{lem:c18-price85},
adding $2\log_2 M$ to their maximum bound.
Both extra identity sizes now cancel from
the comparison. We obtain
\[
                   k(g-a-b)\le
                 k(f(t)+\epsilon)/\log2+2\log_2 M .
\]
Since $M$ is polynomially bounded in $k$,
division by $k$ and the two limits give
\[
          d_{i,j+1}+d_{i+1,j}-d_{ij}-d_{i+1,j+1}
                         \le f(t)/\log2 .
\]
Summing over the $n^2$ cells and using \eqref{eq:end85} gives
\[
 \gamma\le d_{0n}+d_{n0}-d_{00}-d_{nn}\le n^2 f(t)/\log2,
\]
which proves \eqref{eq:cell86}.
\end{proof}

\begin{corollary}\label{cor:cross86}
Hypothesis~\ref{hyp:square85} implies
Hypotheses~\ref{hyp:cost75} and
\ref{hyp:powers74}. In particular there
exists a complete ring $D$ satisfying
\S\S\ref{sec:reg39} and \ref{sec:cell41}
and Hypotheses~\ref{hyp:hard54} and
\ref{hyp:smooth43}.
\end{corollary}

\begin{proof}
In Theorem~\ref{thm:cell86} set $t=4/(\gamma n)$ and let $n$ tend
to infinity, keeping $\gamma$ fixed.
This gives \eqref{eq:seed84} with
$c_0=\gamma^3\log2/16$. Apply
Proposition~\ref{prop:size84},
Theorem~\ref{thm:zoom78} and
Corollary~\ref{cor:join74}.
\end{proof}

\section{Finite fields, trees and disk graphs}\label{sec:grp27}

\sectionopening{In this section, we begin the proof of
Hypothesis~\ref{hyp:square85}, which is completed in
Section~\ref{sec:grp28}. If the hypothesis fails,
Subsection~\ref{sec:field87} gives a prime field $F$ with exact
decompositions $\mathcal E(F,\delta)$ (Lemma~\ref{lem:field87}).
Subsection~\ref{sec:tree88} uses them to write the value of a small
contraction graph as a sum of values of trees with the legs in a prescribed order
(Lemma~\ref{lem:tree88}). Subsection~\ref{sec:rot89} collects the facts
on rotations, Euler genus and disk rotations that we need.
Subsection~\ref{sec:parts90} constructs a deterministic partition of a
graph of bounded Euler genus into connected parts with few edges
between them (Theorem~\ref{thm:parts90}), and
Subsection~\ref{sec:cert91} shows that disk rotations and these
partitions can be verified by local records
(Lemmas~\ref{lem:verify90} and~\ref{lem:cert91}).}

\subsection{Exact crossings over a finite field}
\label{sec:field87}

\sectionopening{In this subsection, we pass from rational
decompositions of the tensors $C_k$ to exact decompositions over a
prime field (Lemma~\ref{lem:field87}), and we fix the conventions on
contraction graphs used in Subsections~\ref{sec:tree88}--\ref{sec:cert91}
and in Section~\ref{sec:grp28}.}

We turn to Hypothesis~\ref{hyp:square85}
itself. The distinction between exact
and approximate representations matters
here. In an exact representation we can
first fix one rational decomposition and
then pass to a finite field where all
equalities in it still hold. The field
may depend on how small a loss we allow.
Our argument will only need one sufficiently
small positive loss fixed independently
of the field.

For a field $F$, use the definitions of
$C_m,S(a,b)$ and local images over $F$.
Given $\delta>0$ write $\mathcal E(F,\delta)$
for the following assertion: there is an integer
$k_0=k_0(F,\delta)$ such that for every $k\ge k_0$
there is a representation
\begin{equation}\label{eq:field87}
    C_k\preceq (S(a_1,b_1),\ldots,S(a_l,b_l)),\qquad
        l\le2^{\delta k},\qquad a_i+b_i\le(1+\delta)k
\end{equation}
over $F$.

\begin{lemma}\label{lem:field87}
Suppose that at some length $m\ge1$ an exact rational
square representation of $C_m$ satisfies
\[
     W=\sum_i 2^{(a_i+b_i)/2},\qquad
     \theta=\frac{2\log_2 W}{m}<1+\delta .
\]
Then there are a finite set $\Sigma$ of primes and an
integer $k_0$ such that for every prime $p\notin\Sigma$
and every $k\ge k_0$ there is a representation
\eqref{eq:field87} over $\mathbb F_p$. In particular if Hypothesis~\ref{hyp:square85}
fails, this conclusion holds for every $\delta>0$, with
$\Sigma$ and $k_0$ depending on $\delta$.
\end{lemma}

\begin{proof}
Fix the representation before choosing the prime. Let
$D$ be a common positive denominator of the local maps.
Every entry identity holds over $\mathbb Z[1/D]$ because
the contractions use only addition and multiplication.
Reduction modulo any prime $p\nmid D$ preserves all of
them. There is such a prime, for example any prime
divisor of $D+1$.

Take $r=\lceil k/m\rceil$ tensor copies. Each ordered
word $w$ in the expansion is a local image of
$S(A_w,B_w)$, where $A_w,B_w$ are the sums of the two
exponents along the word. The target is $C_{rm}$.
Group words by the signed difference $d=A_w-B_w$.
If $d_-,d_+$ are the least and greatest original
differences $a_i-b_i$, there are at most
$1+r(d_+-d_-)$ nonempty groups.

For one group put
\[
     U=\sum_w 2^{A_w},\quad V=\sum_w 2^{B_w},\qquad
     A'=\lceil\log_2 U\rceil,\quad B'=\lceil\log_2 V\rceil .
\]
The entire group is a single local image of $S(A',B')$.
On each of the two vertical edges choose disjoint
blocks of sizes $2^{A_w}$ indexed by words, and on
each horizontal edge use sizes $2^{B_w}$. Each vertex
map is zero on unused indices or mismatched block names.
On two blocks with the same name it uses the word's
local map in the corresponding internal coordinates.
Since the four edges form a connected cycle, all four
block names must coincide. Each word therefore contributes
exactly once, even over a field of positive characteristic.
The two edge sizes need not be the same across words.

Within this group $U=2^d V$, so
\[
  \sqrt{UV}=\sum_w 2^{(A_w+B_w)/2}\le W^r,\qquad
  A'+B'\le 2r\log_2 W+2 .
\]
Here the inequality sums over a subset of the ordered
words. These estimates are real counts, independent of
the characteristic. Restrict each external index to
$\{0,1\}^k\times\{0\}^{rm-k}$ to obtain $C_k$. Since
$rm<k+m$, it suffices to take $k$ large enough that
\[
 (1+\delta-\theta)k\ge\theta m+2,\qquad
 1+\lceil k/m\rceil(d_+-d_-)\le 2^{\delta k}.
\]
Both hold eventually, independently of the chosen prime.
If the hypothesis fails, take a representation violating
\eqref{eq:square85} at $\gamma=\delta$.
\end{proof}

\subsubsection{Contraction graphs with exposed indices}

A contraction graph is a finite graph with an array at every vertex and an
index for each incident edge end. Loops
and parallel edges are permitted. Extra
indices called legs are exposed, with a
specified order when needed. An internal
edge requires agreement of its two indices.
For vertex arrays $A_v$, internal edges $E$ and exposed
indices $x$, the value in $F$ is
\[
 \sum_{(i_e)_{e\in E}}\prod_v A_v\big((i_e)_{e\text{ incident to }v},x_v\big),
\]
where $x_v$ lists the exposed indices at $v$ and a loop
contributes its index twice. An edge indexed by $\{0,1\}^n$
can be split into $n$ parallel binary edges or conversely.

Under $\mathcal E(F,\delta)$, for all
sufficiently large $k$ there is in fact a
representation
\[
 C_k\preceq (S(c_1,d_1),\ldots,S(c_{l'},d_{l'})),\qquad
 l'\le2^{3\delta k},\qquad c_i+d_i=k\quad(1\le i\le l').
\]
If $a_i+b_i<k$, add unused binary coordinates
with both ends fixed to zero. If
$a_i+b_i>k$, choose $a'\le a_i,b'\le b_i$
with $a'+b'=k$. Expand the contraction
as a sum over the deleted binary coordinates, fixing
their values at both ends. The number of
choices is
$2^{2(a_i+b_i-k)}\le2^{2\delta k}$.
The interpretation is that two crossing
bundles of $k$ wires can be replaced by
a sum of arrangements along the four
sides. Every endpoint then still has
exactly $k$ incident binary coordinates from these
bundles in each arrangement.

We give the remaining argument in
several steps. First, this replacement
is used to rewrite small contraction graphs as
sums of trees with the legs in prescribed
order. Then a deterministic partition of
a larger graph allows the replacement
to be applied to many pieces. For sums
over different graphs, local checks of
the partition and of the cyclic orders
will ensure that the multiplicities
remain correct. Finally, we will use the
resulting reduction in graph size in a
diagonal argument over one prime field.
The constant determining the required
$\delta$ must be chosen before taking
the prime in Lemma~\ref{lem:field87}.

\subsection{Reducing a small contraction graph to a sum of trees}
\label{sec:tree88}

\sectionopening{In this subsection, we use the decompositions of
Subsection~\ref{sec:field87} to write the value of a contraction graph with a
bounded number of vertices as a sum of values of trees drawn in a disk
with the legs in a prescribed cyclic order (Lemma~\ref{lem:tree88}).
The lemma is applied to every part of a partition in the proof of
Theorem~\ref{thm:disk92}.}

We use the following bounds, with the
constants in the exponents on the right
independent of the size allowed for the
original graph.

\begin{lemma}\label{lem:tree88}
Fix an integer $Q\ge3$ and suppose
$\mathcal E(F,\delta)$ with
$0<\delta\le8/(9Q^3)$. Let $n$ be
sufficiently large, depending on $Q$
and the threshold in \eqref{eq:field87}.
Consider a contraction graph with vertices of
degree at most three, counting exposed
legs in the degrees. Suppose there are
$l\ge1$ legs, that $|V|+l\le Q$ for the set $V$
of vertices, and that every index takes
at most $2^n$ values.

For any specified cyclic order of the
legs its value is the sum of at most
$2^n$ values of trees, each with those
legs in that order in a disk, vertex
degrees from one to three, at most $\max(1,l-2)$
vertices and at most $2^{3n}$ values
on any internal edge.
\end{lemma}

\begin{proof}
\proofstep{A polygon}
Extend the indices by zeros as necessary. At
each leg insert a terminal vertex with
one edge to the original contraction graph and the
exposed index at this vertex, using the
identity tensor there. Remove loops by
summing the corresponding diagonal at
the incident vertex. Place the vertices
on a circle in any order in which the
terminals have the prescribed order.
Add isolated scalar ones if necessary
to have at least three vertices. Let
$v\le Q$ be their number. Draw internal
wires as chords and combine parallel
binary wires into bundles. The cyclic
length of a chord is represented by
$d$ steps in one direction or $v-d$ in
the other.

\proofstep{Removing crossings}
Give each internal binary wire $w$, of
cyclic length $d_w$, the potential
$d_w(v-d_w)\le Q^2/4$. There are at most
$3Qn/2$ such wires, so
\[
 \sum_w d_w(v-d_w)\le\frac{3Qn}{2}\cdot\frac{Q^2}{4}
   =\frac{3Q^3n}{8},
\]
the sum being over the internal binary wires. Take
$k=\lfloor n/Q^2\rfloor$, large enough
for the replacement of \S\ref{sec:field87}.
Whenever two interlacing bundles each
have at least $k$ binary coordinates, replace $k$ wires
of each bundle by that formula, absorbing
the four local maps into the arrays at
the four endpoints. This is an exact
identity for the entire contraction graph by
linearity of the contraction in the
crossing tensor. Each new term has the
same number of incident binary coordinates at every
vertex.

For four endpoints in cyclic order let
$A,B,C,D$ be the four successive gaps,
so $v=A+B+C+D$. If the two crossing
wires are replaced by the pair along
the gaps $A,C$, the decrease is $2BD$.
For example, writing $P(d)=d(v-d)$,
\[
              P(A+B)+P(B+C)-P(A)-P(C)=2BD.
\]
For the other pair it is $2AC$. Hence
the decrease in every new term is at
least $2k$ by adding the contributions
from the two pairs of opposite edges
with their respective multiplicities.
Always combine parallel wires again and choose one
eligible crossing by a fixed ordering, so that the
only branching is the sum in the replacement formula.
The depth is at most $3Q^3 n/(16k)$. Since there are
at most $2^{3\delta k}$ choices per step, the number
of leaves is at most $2^{9\delta Q^3 n/16}$, even
when some branches stop earlier. At each leaf fix
and sum over all indices of bundles with fewer than
$k$ binary wires. There are at most $\binom v2$ such
bundles. The resulting term count is at most
\[
     2^{9\delta Q^3 n/16+\binom v2 k}
                       \le 2^{n/2+n/2}=2^n .
\]
Terms retain their multiplicities even if two of the
resulting arrays coincide.

\proofstep{A triangulation}
The remaining bundles have no interlacing
endpoints. Add the boundary of the polygon
and triangulate the regions between its
noncrossing chords, for example by fans
inside the remaining convex polygons.
Use one tree vertex for each triangle and
join triangles sharing an interior side.
This is a tree, since cutting at any
internal diagonal separates the two
subpolygons, and induction from one
triangle joins their trees by just that
edge. Attach the leg of each terminal to
the triangle incident to its outgoing
boundary side in the prescribed orientation.
There is at most one leg per boundary
side and all tree vertices have degree
at most three. Placing each vertex inside
its triangle and joining across the
appropriate sides realizes the required
order.

\proofstep{The arrays on the tree}
For each polygon vertex the triangles containing it
form a path in the tree, in their order around that
vertex. Assign each remaining binary wire a meeting
triangle containing its side, choosing either triangle
if there are two. For a polygon vertex $z$ mark the
meeting triangle of each incident wire on its path,
counting multiplicities. For an exposed leg mark the
triangle to which it is attached once per binary
coordinate. There are at most $3n$ marks on the path,
since the crossing replacement preserves binary degrees
and fixing indices can only lower them.

Place the array of $z$ at a median mark on its path
(or anywhere on it if there are no marks). At most
half the marks lie strictly on either side of this
location. Send each incident binary coordinate from the
array along the path to its marked triangle. Require the
two binary coordinates of each wire to agree at their
meeting triangle and the binary coordinates of each leg
to equal its exposed index at the attachment. More
precisely, each tree edge carries the tuple of all binary
coordinates routed across it. At a triangle take the
product of its assigned arrays and equality conditions,
matching consecutive copies of each routed binary
coordinate and summing all local indices that are not
specified by tree edges or legs. This includes routes of
length zero. Each assignment of the original wire indices
extends uniquely to consistent routed binary coordinates, and
conversely. This proves equality of contractions without
a multiplicity factor.

Only the two endpoints of a shared side belong to
both adjacent triangles. For either endpoint the binary
coordinates crossing that side come from marks on the side
of the cut away from the array, hence number at most $3n/2$.
Together they use at most $3n$ binary coordinates. An empty tuple
gives a singleton index. Thus every tree edge has at
most $2^{3n}$ values.

\proofstep{Vertices of degree one and two}
Finally contract into a neighbor any
vertex of degree one or two having an
internal edge, until there is just one
vertex or every vertex has degree three.
Each such contraction preserves the
remaining leg order and uses only the
other edge dimensions. In a tree of
$r$ vertices with $l$ exposed legs the
sum of the degrees is $2(r-1)+l$.
Thus a trivalent result has $r=l-2$,
and the single-vertex case has degree $l\ge1$. This proves the lemma.
\end{proof}

\subsection{Cyclic orders, disks and sparse graphs}
\label{sec:rot89}

\sectionopening{In this subsection, we give the elementary graph facts
needed to control both the number of pieces in a decomposition and the
order in which they can be joined again. We define the Euler genus
$\Gamma$ of a rotation (Lemma~\ref{lem:rot89}), characterize disk
rotations by one cyclic list (Lemma~\ref{lem:disk89}), show that
drawings in a disk give disk rotations (Lemma~\ref{lem:c19-drawing}),
and bound $\Gamma$ for disks joined by groups of parallel edges
(Lemma~\ref{lem:c19-bands}). These facts are used in
Subsections~\ref{sec:parts90} and~\ref{sec:cert91} and in
Section~\ref{sec:grp28}.}

The graphs may have loops and repeated edges.

\subsubsection{Boundary walks}

A rotation specifies a cyclic order of
the incident ends at each vertex. It
induces boundary walks. Traverse an edge
and take the next end at the arriving
vertex in its cyclic order. Thus, if on the
set of edge ends $\tau$ exchanges the two ends
of each edge and $\rho$ sends an end to the
next end in the cyclic order at its vertex,
the walks are the cycles of $\rho\circ\tau$. Count one additional
walk for each isolated vertex. Write
$v,e,c,f$ for the numbers of vertices,
edges, connected components and walks,
respectively, and put
\[
                            \Gamma=2c-v+e-f .
\]
This is the Euler genus in the orientable
surface convention. We need only its
combinatorial properties, proved below.
Loose legs are ignored in this calculation
unless they have been joined to other ends.

\begin{lemma}\label{lem:rot89}
We have $\Gamma\ge0$.
Deleting edges or vertices cannot increase
$\Gamma$, and contracting an edge with distinct
endpoints preserves it, with the two cyclic
orders spliced at that edge. For a simple
graph with this rotation,
\begin{equation}\label{eq:euler89}
                               2e\le6(v+\Gamma).
\end{equation}
\end{lemma}

\begin{proof}
Contracting an edge with distinct endpoints
decreases $v$ and $e$ by one each. Cut the
two cyclic lists at the two ends of that
edge, remove the ends, and concatenate the
lists that remain. The walks are the old
walks with traversals of this edge omitted.
The case of a component consisting of a
single edge gives the extra walk at its
new isolated vertex. Thus $f$ is unchanged.

Inserting an edge at two specified gaps
of the cyclic lists either joins two
boundary walks into one or splits one
walk into two. Indeed cut the walks at
the two insertion points. Instead of
continuing at the same gap each now
crosses the new edge to continue at
the other gap. Two insertions in a
single gap split off a walk of length
one, and the conventions at an isolated
vertex give the same count. The insertion
replaces $e$ by $e+1$. If different
components are joined, $c$ and $f$ both
decrease by one and $\Gamma$ does not
change. In the same component $f$ is
replaced by $f\pm1$, so $\Gamma$ increases
by $1\mp1\in\{0,2\}$.
This proves nonnegativity by starting
with isolated vertices, and proves the
deletion claim by reversing insertions.
An isolated vertex can be deleted
without changing $\Gamma$.

For a simple connected graph with at
least three vertices, every boundary
walk has length at least three. A walk
of length one would require a loop, and
one of length two requires parallel
edges or an edge with both endpoints of
degree one. Hence $3f\le2e$. The formula
for $\Gamma$ gives $e\le3(v+\Gamma-2)$.
For components with one or two vertices
\eqref{eq:euler89} is immediate. Add over
components.
\end{proof}

\subsubsection{Contraction graphs in a disk}

For a connected graph with $b\ge1$ loose
legs numbered $0,\ldots,b-1$, including
these ends in the cyclic orders, attach
the loose ends to one exterior vertex in
reverse cyclic order of their numbers.
Call the given rotation a disk rotation
if $\Gamma=0$ for this augmented graph.
The following description makes the
relation to drawings and to local checks
explicit.

\begin{lemma}\label{lem:disk89}
Contract a spanning tree of the connected
graph, leaving the exterior vertex alone.
Starting at leg zero read the resulting
cyclic list. The rotation is a disk
rotation if and only if the following
three conditions hold.
\begin{enumerate}
\item The legs appear in the order
$0,\ldots,b-1$.
\item The pairs of ends of the remaining
internal edges are noninterlacing.
\item No leg lies strictly between the
two ends of one such pair in this linear
reading.
\end{enumerate}
\end{lemma}

\begin{proof}
Contractions of the tree and then of the
edge at leg zero preserve $\Gamma$ by
Lemma~\ref{lem:rot89}. We are left with
one cyclic list of paired ends. The word
after leg zero is followed by the exterior
list with zero removed, in order
$b-1,\ldots,1$.
In fact the resulting list gives an exact formula
for $\Gamma$. If there are $m$ pairs, form the $m$ by $m$
matrix $H$ over $\mathbb F_2$ with zero diagonal and
entry one precisely when the two pairs alternate in
the cyclic list. Then
\[
                     \Gamma=\operatorname{rank}_{\mathbb F_2}H .
\]
For $m=0$ there is one isolated vertex and both sides
vanish. Otherwise assign a value $y_a\in\mathbb F_2$ to the gap just
before each end $a$, writing $a^+$ for its cyclic
successor and $\bar a$ for its mate. Assignments constant
on boundary walks satisfy exactly
$y_a=y_{(\bar a)^+}$, and have dimension $f$.
For such an assignment the increment $y_{a^+}+y_a$
is the same at both ends of each pair $i$. Call it
$x_i$. The sum of increments strictly between the ends
of $i$ is zero, since the gap just after the first end
and the gap just before the second have equal values.
Pairs wholly inside contribute twice, so this sum is
$(Hx)_i$.

Conversely, for $Hx=0$ choose an initial gap value and
add $x_i$ upon passing either end of $i$. The list closes
because every increment occurs twice. The same interval
sum, taken in both directions, gives the boundary walk
equalities. Thus $f=1+\dim\ker H$, and
$\Gamma=1+m-f$ proves the formula. In particular its
rank is independent of the chosen spanning tree.

The rank vanishes precisely when no two pairs alternate.
Since the exterior word is descending, two leg pairs
alternate exactly when their interior order is reversed
from increasing order. An internal pair alternates with
a leg pair exactly when the interior leg occurs strictly
between its ends in the linear reading. The remaining
entries test alternation of two internal pairs. These
are precisely the three stated tests, also when there
is just one leg and the exterior word is empty.
\end{proof}

The test applies in particular to
polygonal drawings.

\begin{lemma}\label{lem:c19-drawing}
Let a connected graph with $b\ge1$ legs be drawn without crossings
in a convex disk by polygonal arcs, with the legs ending on the
boundary in the order $0,\ldots,b-1$, and give every vertex the cyclic
order of its ends in the drawing. Then this rotation is a disk
rotation.
\end{lemma}

\begin{proof}
Join the exposed legs
outside to one vertex in the reverse
order, using nonintersecting arcs.
For example run parallel strands in a
thin outer collar cut at the gap before
leg zero and collect them in order at
that gap. A drawn edge with distinct
endpoints can be contracted inside thin
vertex neighborhoods joined by a narrow
strip along that edge. This region can
be made of two disks joined by a strip,
with no other edges inside except the
incident ends. Its boundary order is the
splice of the two orders. Drawing a star
in it gives the contraction, taking all
arcs polygonal by using finitely many
rectangles along the strip.

After the contractions of
Lemma~\ref{lem:disk89}, interlacing loops
would give two simple closed polygonal
curves meeting just once transversely.
Indeed in a small disk at the vertex
connect the ends of each loop by straight
chords.

Such curves are impossible by
parity. For points off the first curve
first count modulo two the intersections
of rays missing all vertices with that
curve, using a fixed direction parallel to
no side and with distinct transverse
coordinates at the vertices. The count
is locally constant off the curve away
from rays through vertices. At such a
ray the two incident sides enter or
leave the count together or exchange
roles, so the parity extends locally
constantly there as well. Crossing an
open side transversely changes the
parity, contradicting the return along
the second curve after a single crossing.
Thus the given drawing has a disk rotation.
\end{proof}

In a disk rotation partition the vertices
into connected parts. In each part
contract a spanning tree, then delete
the remaining internal loops of the part.
The result is a disk rotation by
Lemma~\ref{lem:rot89}. In particular the
cyclic order of the loose ends of each
part can be read off from that spanning
tree and the original rotations, ignoring
all other internal ends. Replacing the
resulting vertex by a tree in precisely
this order preserves the disk rotation,
since contracting that tree recovers the
vertex. These arguments also apply to
parts with one or two loose ends.

\subsubsection{Joining disks by groups of parallel edges}

We bound the Euler genus of disks joined along groups of
parallel edges.

\begin{lemma}\label{lem:c19-bands}
Suppose we have several disk rotations,
and pair some disjoint intervals of their
boundary lists of legs, joining each pair
of intervals of the same length in reverse
order. If there are $s$ pairs of nonempty
intervals, then the resulting rotation,
ignoring any still exposed legs, satisfies
\begin{equation}\label{eq:bands89}
                                   \Gamma\le2s .
\end{equation}
\end{lemma}

\begin{proof}
Contract a spanning tree in each
disk. Each of its remaining local loops
has both ends in one leg-free gap and
these loops are noninterlacing by
Lemma~\ref{lem:disk89}. Remove the
innermost loops first. Each removal
preserves $\Gamma$ because the ends are
consecutive. For every interval pair keep
just one joining edge. Reinstating parallel
edges one at a time in reverse order does
not change $\Gamma$, since each is added
beside an existing edge with a new
two-step boundary walk between them.
This argument also covers two intervals of the
same disk, since the two new ends flank the same
two-step walk even when both edges are loops.
More precisely, let $v$ be the number of disks and
$c$ the number of components of the graph on them
with one edge per interval pair, including isolated
disks. That rotation has $f\ge c$, so
\[
             \Gamma=2c-v+s-f\le s-v+c\le s .
\]
This strengthens \eqref{eq:bands89}.
\end{proof}

\subsection{A deterministic partition with few edges between parts}
\label{sec:parts90}

\sectionopening{In this subsection, we use the bound
\eqref{eq:euler89} to construct a deterministic partition of a graph of
bounded Euler genus into connected parts of bounded size with few edges
between them (Theorem~\ref{thm:parts90}), and we show that the
partition can be verified on each final part
(Lemma~\ref{lem:verify90}).}

Vertices have
distinct identifiers in a totally ordered
finite set. Parallel edges count with
multiplicity. The partition rule below is
deterministic and its result can be
verified separately on its final parts,
using limited information at the edges
between them.

\begin{theorem}\label{thm:parts90}
Consider a graph on $N$ vertices with a
rotation of Euler genus at most $\Gamma$,
of degree at most three. Ignore any loose
legs in the edge counts. Given an integer
$k\ge0$ put
\[
        g=2^k,\qquad s=13(k+2),\qquad Q=2^{50(k+2)} .
\]
There is a deterministic rule using $s$
successive coarsenings from singletons
which produces connected parts $A$ with
$|A|\le Q$. Let $L$ count
the edges between different final parts,
counted once from each end. Then
\begin{equation}\label{eq:cut90}
                           g L\le2N+\Gamma Q.
\end{equation}
\end{theorem}

\begin{proof}
\proofstep{Masses}
At any stage write $A,B$ for distinct
parts, $e_{AB}$ for the number of edges
between them, $d_A=\sum_{B\ne A}e_{AB}$
and $D=\sum_A d_A$. Give $A$ mass
\[
                            m_A=|A|+g d_A .
\]
Take its least vertex identifier as
leader. Order the parts by mass, using
the leader as the second coordinate
to break ties.

\proofstep{Joins}
Process the parts in decreasing order.
A part $A$ joins the greatest already
stationary neighboring part $B$ for which
\begin{equation}\label{eq:join90}
                              12g e_{AB}\ge m_A .
\end{equation}
If there is none, $A$ stays stationary.
Apply all joins simultaneously. Each
new part is connected and its mass is
bounded by the sum of the old masses
inside it, since internal edges cease to
contribute. For a stationary $B$ the mass
joining it is at most
$12g\sum_A e_{AB}=12g d_B\le12m_B$.
Thus the maximum mass grows by at most
a factor $13$. Starting at $1+3g$, the
mass never exceeds
\[
               13^s(1+3g)\le2^{49(k+2)+k+2}=Q .
\]

Here $13^{13}<2^{49}$.

\proofstep{Edges between stationary parts}
The simple graph of adjacencies among the
current parts has at most $6(|T|+\Gamma)$
ordered adjacent pairs within every subset
$T$ of parts. Indeed contract spanning
trees inside the parts, delete all other
internal edges, keep one edge per adjacent
pair, and restrict to $T$. Apply
Lemma~\ref{lem:rot89}. Let $\mathcal S$ be the stationary
parts and put $U=\sum_{A\notin\mathcal S}d_A$. Sum the
adjacency bound only on the stationary level sets
$T_i=\{A\in\mathcal S:m_A\ge i\}$ for $1\le i\le Q$.
Each ordered stationary adjacency is counted once per
level up to the smaller mass. Thus
\[
 \sum_{\substack{A,B\in\mathcal S\\ e_{AB}>0}}
         \min(m_A,m_B)
   \le 6\left(\sum_{A\in\mathcal S}m_A+\Gamma Q\right)
   \le 6\big(N+g(D-U)+\Gamma Q\big).
\]
Here and below adjacency sums exclude $A=B$.
For stationary neighbors the lesser one failed to join
the greater, so $12g e_{AB}<\min(m_A,m_B)$.
Consequently the directed edge count between stationary
parts is at most $(N+g(D-U)+\Gamma Q)/(2g)$.

\proofstep{Iteration}
Let $D'$ be the new directed count. Each moving $A$
removes both directions of its edges to its stationary
receiver, hence at least $2m_A/(12g)\ge d_A/6$ directed
edges. These removals are disjoint, so $U\le6(D-D')$.
The old directed count meeting moving parts is at most
$2U$, since $U$ counts an edge between movers twice
and one from a mover to a stationary part once.
Therefore
\[
 \begin{split}
 D &\le \frac{N+g(D-U)+\Gamma Q}{2g}+2U,\\
 gD &\le N+\Gamma Q+3gU
         \le N+\Gamma Q+18g(D-D').
 \end{split}
\]
Thus $18gD'\le17gD+N+\Gamma Q$. Initially $D\le3N$.
Since $2\cdot17^{13}<18^{13}$, summing the geometric
progression gives
\[
       gL\le 3gN(17/18)^s+N+\Gamma Q
             \le 3N/4+N+\Gamma Q .
\]

\end{proof}

\subsubsection{Verifying a final part}

Here and below, information recorded on a
part is required to be in a fixed order.
In particular lists of vertices are sorted
by identifier, with edge ends distinguished
by their position at the vertex. This prevents
the orders of records from multiplying a
count.

At each vertex record the following
information for every stage. Give the
leader and mass of its current part, and,
for a stage with a move, whether the part
is stationary or the leader of the part
to which it moves. Record also the next
leader. At each edge running out of a
final part make available the corresponding
information for its other end. Require the
reports at the two ends to agree on all
these data, including the vertex identifiers
and the two position numbers. Only
\[
                O\big((s+1)(\log(Q+1)+b_0)\big)
\]
binary coordinates per vertex are needed when the
identifiers have at most $b_0$ binary coordinates.

\begin{lemma}\label{lem:verify90}
Suppose a graph of Theorem~\ref{thm:parts90}
with globally distinct vertex identifiers
is presented as a disjoint union of
nonempty lists of vertices, with
internal adjacencies and with consistent
reports across the remaining edges. There
are tests within each list and on these
reports such that passing all of them is equivalent
to the lists being the final parts with
the actual histories in
Theorem~\ref{thm:parts90}. For each such
graph these histories are unique.
\end{lemma}

\begin{proof}
Check the following within each list.
Require every old leader at every vertex
of the list to be in the list, and the
final leader to be common to it. At each
stage group the listed vertices by their
stated leaders. Require each group to have
the correct least identifier, be connected
and have the stated mass. The initial
groups must be singletons. Require all
records for a group to agree on its move.
At the last stage record only the final group data,
with no free choices of a move or successor. Record
stationarity in a single fixed way. Require every purported
outside endpoint to have an identifier not in the list.

For each group tally its edges by neighboring
leader, using the reports when the other
end is outside. Ignore edges within the group, including loops,
and count each other incident end, so that parallel
edges contribute their full multiplicity. A reported
neighbor's old leader and mass determine its order,
even when its next leader differs from its receiver's
old leader. Check the decision rule
\eqref{eq:join90} against all higher
neighbors and their reported stationary
status at that stage, requiring the
greatest eligible stationary neighbor
whenever one exists. Check each recorded
next leader against the next stage.
Require the receiving
leader of every move to be in the list.
Form the simultaneous unions and check
that these are exactly the next groups
in the list. Bound its length by $Q$.
These tests involve no other information.

Distinct lists cannot share
a leader at any stage, since it must be
a vertex in each list using it. Given the
correct groups at one stage their masses
are correct by the tally. In decreasing
order of the groups the move is uniquely
forced, since all higher neighbors have
already had their status determined. A moving group
cannot receive a second group in the same stage.
For each stationary receiver the next leader is the
minimum of its old leader and the old leaders of its
incoming groups. This need not be the receiver itself.
Thus the unions give the correct next
groups, by induction from singletons.
There is exactly one final group per
list. Conversely the prescribed rule
supplies these records and passes every
check, since a group never splits.
\end{proof}

\subsection{Local verification of a disk rotation}
\label{sec:cert91}

\sectionopening{In this subsection, we show that connected disk
rotations with at most $L$ vertices can be recognized by records of
$O(\log(L+b+2))$ binary coordinates at the vertices (Lemma~\ref{lem:cert91}), and we
combine these records with those of Lemma~\ref{lem:verify90}. The
resulting proposed parts are used in the proof of
Theorem~\ref{thm:disk92}.}

We need to sum over graphs with different
shapes. In particular a name for a vertex
must be determined by the graph itself
to prevent a sum from including one
term for every numbering. A second
requirement is that checks made before
putting pieces together suffice to
recognize the required cyclic orders.

For this purpose start with a finite
collection of vertices. Each has one
to three positions, numbered in order from
a specified first position, with this order
giving the rotation cyclically. The
positions are paired into internal edges or
are legs carrying numbers from $0$ to
$b-1$. Assume there is exactly one
occurrence of leg zero. No other uniqueness
of numbers is assumed yet. An isomorphism
of these graphs must respect position numbers
and leg numbers.

\begin{lemma}\label{lem:cert91}
Fix a positive integer $L$. One can attach
records of $O(\log(L+b+2))$ binary coordinates at each
vertex, with tests on single vertices and
the two ends of each internal edge, so
that a passing assignment exists precisely
under the following conditions.
\begin{enumerate}
\item The internal graph is connected and
has at most $L$ vertices.
\item Each of the $b$ leg numbers occurs
once and the rotation is a disk rotation.
\end{enumerate}
The assignment, if it exists, is unique.
It supplies distinct vertex identifiers
from $1$ up to the number of vertices.
\end{lemma}

\begin{proof}
If $b>L+2$, let the test at the vertex carrying leg zero fail.
Indeed a connected graph on $m$ vertices needs at least
$m-1$ internal edges, leaving at most $3m-2(m-1)=m+2$
positions for legs. Otherwise use the vertex incident
to leg zero as root. The following descriptions in terms
of the two ends of an edge can be checked
by supplying neighboring data in the
incident records and requiring agreement
across every edge. All numerical fields
have a prescribed length and all unused
fields are zero. More explicitly, keep primary data at
each vertex and at each internal position a copy of the
neighbor's primary data with the opposite position number.
An edge test matches copies against primary data, never
against copies of copies. This requires only a constant
factor since the degree is at most three. In particular
a loop is checked at its two distinct positions.

\proofstep{Distances and a spanning tree}
First supply distances $t(v)\in\{0,\ldots,L-1\}$
and require
\[
 t(v)=0\iff v\text{ is the root},\qquad
 |t(v)-t(v')|\le1\quad\text{for adjacent } v,v',
\]
and that every nonroot vertex $v$ has a neighbor
$v'$ with $t(v')=t(v)-1$. These conditions
force connectivity and the actual graph
distances. Indeed descent gives a path
to the root of the specified length,
and the adjacent inequalities rule out
a shorter path. Take the parent position at
each nonroot vertex to be the first
eligible position in the original numbering leading
to distance one less. This choice precedes any reordering
relative to the parent. Mark a position as leading to
a successor exactly when the opposite position is the
neighbor's parent position, checking the position number
even for parallel edges. These edges give a unique rooted
spanning tree.

\proofstep{Preorder numbers}
At the root read the positions cyclically
after leg zero, omitting that leg. At
every other vertex read them after its
parent position, omitting that position. Order
the successors by their positions in this
reading. Write $s(v)\in\{1,\ldots,L\}$ for the proposed subtree size
and $p(v)$ for the preorder number, with $p(\mathrm{root})=1$.
For the ordered successors $v_1,\ldots,v_a$ of $v$ require
\[
 s(v)=1+\sum_{j=1}^a s(v_j),\qquad
 p(v_i)=p(v)+1+\sum_{j<i}s(v_j).
\]
Induction in
the tree shows that the sizes are correct,
and the numbers are consecutive and
distinct in preorder. The root size
enforces the bound $L$. In detail, the subtree at $v$
occupies $[p(v),p(v)+s(v)-1]$ in integer coordinates.
After its first point the intervals of the successors partition
the remainder consecutively by the two equations.
This argument uses only the tree on actual occurrences
of vertices and does not identify equal proposed numbers.

\proofstep{The reading of Lemma~\ref{lem:disk89}}
We now process the positions in these readings,
inserting the entire reading for a successor
in place of its position. This gives exactly
the list in Lemma~\ref{lem:disk89} after
leg zero, by the rule for splicing an
edge. We check three counters along this
list. Supply their values at entry to and
exit from each vertex reading and before
and after each of its positions. Consecutive
values at a junction must agree, including
entry and exit for an empty reading.
At a successor position the before and after values
are required to be the successor's entry and
exit values. This implements the stated
order using only local comparisons.

\proofstep{Three counters}
The counters are the next leg number
(initially one), a serial number for
non-tree edge ends (initially zero) and
a height (initially zero). All counters
take values in $\{0,1,\ldots,3L+b+1\}$.
Apply the following tests.
\begin{enumerate}
\item At a leg require height zero and
the stated next leg number. Advance only
the leg counter by one.
\item At a non-tree edge end advance
the serial number by one and keep the
leg counter fixed. Compare the two serial
numbers just before the ends of that
edge. Require them to differ. At the
earlier end increase the height by one,
and at the later end decrease it by one.
Require the height just before the earlier
end to equal that just after the later end.
\item At the end of the root reading
require leg counter $b$ and height zero.
\end{enumerate}

\proofstep{Sufficiency and necessity}
These conditions force the non-tree ends
to close in reverse order of the still
open ends. Indeed at a first violation
all currently open ends have different
base heights, consecutive from zero to
one less than the current height. Only
the most recent open end has the base
height required at this closing. It
follows that the pairs do not interlace.
The height condition at legs is exactly
the exclusion of a leg between two
paired ends. Thus Lemma~\ref{lem:disk89}
applies, and all leg numbers occur once.

The same description proves necessity,
since noninterlacing pairs are properly
nested and the reading has at most $3L$
positions after tree edges are omitted.
Once the tree is fixed, the expanded reading fixes
the serial numbers without using heights. They determine
which end opens each pair, so all height changes are
forced. The leg counter is fixed by the same reading.
Unused positions carry no auxiliary choices. There are only a bounded number
of positions at each vertex, proving the
claimed size bound.
\end{proof}

There is no multiplicity from
automorphisms of a passing graph. Its
root is fixed and the ordered positions
force the image of every neighbor.
Connectivity then fixes every vertex
and position. Thus the numbered graph
represents its isomorphism class
uniquely.

\subsubsection{Combining the two sets of records}

We describe the use of the checks when
the graph itself has to be assembled.
Choose $k,g,s,Q$ as in
Theorem~\ref{thm:parts90}. A proposed
part lists from one to $Q$ vertices with
their positions, legs, internal pairings,
records of Lemma~\ref{lem:cert91} and
histories of Lemma~\ref{lem:verify90}.
Use preorder numbers as identifiers.
At a position paired outside the part give
the other endpoint's identifier, position
number, vertex record and history.
It suffices to include primary data of the other
endpoint and its own history. The tests at that endpoint
using its other neighbors are performed in its own list.
Require that the stated identifier
outside the part is absent from the
list inside. Lists are sorted and have
no repeated identifiers internally.
Perform every vertex and within-part
test, and at these outgoing positions the
tests using the stated neighbor data.
Require a connected part.

Suppose all outgoing positions have been paired, with
each describing the actual opposite endpoint correctly,
including both position numbers. Form a separate vertex
for each occurrence in each list, even for equal records.
Use the prescribed internal pairings and these actual
joins as the edges. Assume there is exactly one leg zero.
The vertex and edge checks of Lemma~\ref{lem:cert91}
now hold on this graph of occurrences, independently
of all partition histories. In particular no component
without the root could pass the distance descent test.
The preorder intervals give distinct identifiers globally.
Thus two copies of one nonempty list are impossible,
as they would repeat the identifier of its first vertex.

Only now apply Lemma~\ref{lem:verify90}, which forces
the lists to be the final parts and fixes their histories.
Even the joining of outgoing positions was unique if
it existed. Each report names a particular vertex by its
now unique identifier and a particular position there,
so there is only one possible mate. This argument starts
with any consistent pairing and does not require a
choice of pairing determined by the identifiers in advance.
Conversely a
valid disk graph together with its
deterministic partition gives unique
such lists. Each list has a boundary
position, either a leg or an outgoing edge
end, by connectivity and the presence
of leg zero. For fixed $g$, the total
number of binary coordinates required per list is
$O_g(\log(L+b+2))$, by both record
bounds and the bound $Q$ on its length.

\section{Tile lists and the diagonal argument}\label{sec:grp28}

\sectionopening{In this section, we complete the proof of
Hypothesis~\ref{hyp:square85} (Theorem~\ref{thm:cross96}) by a
diagonal argument over one prime field.
Subsection~\ref{sec:disk92} combines Lemma~\ref{lem:tree88},
Theorem~\ref{thm:parts90} and the records of
Subsection~\ref{sec:cert91} to reduce the size bound of an admissible
tile list (Theorem~\ref{thm:disk92}, Corollary~\ref{cor:iter92}).
Subsection~\ref{sec:sites93} joins copies of one tile list
by bands and represents local functions by contractions
(Lemmas~\ref{lem:compile93}
and~\ref{lem:sort93}). Subsection~\ref{sec:univ94} constructs a
function $U$ which evaluates a contraction described by its argument
(Lemma~\ref{lem:univ94}), and Subsection~\ref{sec:narrow95} reduces the
width of a contraction (Theorem~\ref{thm:narrow95}).
In Subsection~\ref{sec:diag96}, a contraction $P$ representing
$U+1$ would give $P(x)=P(x)+1$ at the argument $x$ describing it. That subsection also
deduces the existence of the complete ring used in
Part~\ref{part:onering} (Corollary~\ref{cor:ring96}) and compares the
result with a Euclidean valuation (Proposition~\ref{prop:price96}).}

\subsection{Reducing the size of a sum over disk graphs}
\label{sec:disk92}

\sectionopening{In this subsection, we define tile lists, their
fillings and the functions they compute. Under $\mathcal E(F,\delta)$
we reduce the size bound of an admissible tile list from $L$ to
$\lfloor2L/g+b\rfloor$, while the number of tiles grows from at most
$2^n$ to at most $2^{12n}$ (Theorem~\ref{thm:disk92}); iteration gives
Corollary~\ref{cor:iter92}. The proof uses Lemma~\ref{lem:tree88},
Theorem~\ref{thm:parts90} and the records of
Subsection~\ref{sec:cert91}.}

Let $F$ be a finite field. Fix $b\ge1$.
Consider a finite list of tiles, each with a weight in $F$ and an
ordered list of one, two or three positions.
A position is either an internal name with
a sign, or a boundary number in
$\{0,\ldots,b-1\}$ and a binary coordinate. The position
order gives a cyclic order. Tiles are
distinguished by their list indices,
even if their other data agree. We can
number the internal names starting at
one with no more than three names per
tile on average, since unused names
can be discarded.

Consider finite multisets of tiles
in which the two signs of every internal
name occur equally often and boundary
number zero occurs exactly once. These
are integer conditions on multiplicities,
regardless of the characteristic of $F$.
Say the tile list is admissible with
bound $L$ if every such multiset has
the following properties.
\begin{enumerate}
\item There are at most $L$ tiles, and
each boundary number occurs once.
\item Each signed internal name occurs
at most once. Pairing opposite names
therefore specifies the edges uniquely.
\item The graph so obtained is connected
and has a disk rotation in the boundary
order $0,\ldots,b-1$.
\end{enumerate}
Such a multiset will be called a filling.
A tile cannot occur twice in it, since
at least one of its positions would then
violate uniqueness. Write $\partial H$ for the boundary word of a filling $H$.
The tile weights $w(T)$ define the finite sum
\[
 f(x)=\sum_{\substack{H\ \mathrm{filling}\\\partial H=x}}
       \prod_{T\in H}w(T),\qquad x\in\{0,1\}^b .
\]

\begin{theorem}\label{thm:disk92}
Fix a power of two $g$, and use the
corresponding $Q$ from
Theorem~\ref{thm:parts90}. Suppose
$\mathcal E(F,\delta)$ with
\[
                     0<\delta\le 8/(9(4Q)^3).
\]
There is a constant $c_g$ such that the
following assertion holds for all sufficiently
large $n$ with
$n\ge c_g\log_2(L+b+2)$. For any
admissible tile list with bound $L\ge1$
and at most $2^n$ tiles there is an
admissible tile list on the same boundary,
with the same function, with bound
\begin{equation}\label{eq:shrink92}
                           \lfloor 2L/g+b\rfloor
\end{equation}
and at most $2^{12n}$ tiles. The threshold
for $n$ may depend on $g,F,\delta$ and
the threshold in \eqref{eq:field87}.
The constant $12$ is independent of
these data.
\end{theorem}

\begin{proof}
\proofstep{Shapes}
We first separate the shapes of graphs
from the choices of tiles. Take all
connected disk graphs with $1$ to $L$
vertices, each with one to three ordered
positions, and the $b$ boundary legs in the
prescribed order. Here a shape records
the pairings between positions and the boundary
numbers but neither names nor binary coordinates.
Use one graph per isomorphism class,
numbered as in Lemma~\ref{lem:cert91}.

\proofstep{Contraction graphs on the shapes}
For each graph its contribution can be
written as a tensor contraction on this
graph with at most $n+3$ binary coordinates per
internal edge. For the edge index take
a signed internal name of the original
tile list, allowing both signs. There
are at most $6\cdot 2^n$ possibilities.
At the lesser endpoint, in order of
vertex and position numbers, read this index
as given. At the other read the opposite
sign. Index sets can be extended by
unused values with zero entries. At each vertex use as entry the
sum of the weights of the tiles with
exactly the required positions, including the
boundary numbers and the values on the
exposed indices. The sum over the shapes
of these contraction graph values equals the desired
function. Indeed any choice contributing
to the expansion yields a balanced
multiset, hence by admissibility a filling
with unique edge pairing. Conversely each
filling determines the shape and all tile
placements uniquely by the canonical
numbering. In particular, summation here
does not require division by the order of
an automorphism group. The expansion here is indexed by
tile indices, so two tiles with identical entries still
give separate choices. An empty sum has value zero.
If there are no internal names, use a dummy value with
zero entries on incident arrays, so shapes with internal
edges contribute zero.

\proofstep{The new tile list}
We describe a new tile list for this
sum. Use all possible proposed parts with
records as at the end of
\S\ref{sec:cert91}, retaining nonempty
lists with at least one boundary position,
and applying all the tests specified
there. A proposed list need not yet extend to a
global shape. The checks on joining lists will force
this for every list actually used in a filling. In
particular they do not list the choices
of tiles of the original tile list.
The length of the list is at most $Q$.
For each such list form a contraction graph
on its vertices using the preceding local
arrays. Treat the edges to other parts
as exposed and use the ordering of the
endpoints specified by the records.
To order the boundary positions of this
part, take a fixed spanning tree in it,
for example the lexicographically first
one in order of position pairs. Use the cyclic
order after contracting the tree and
discarding other internal edges, starting
the list at the least boundary position.
For an actual shape this order is the
one justified after Lemma~\ref{lem:c19-drawing}.

If there are $l$ boundary positions, the
number of vertices plus $l$ is at most
$4Q$. Apply Lemma~\ref{lem:tree88} with
$4Q$ and $n+3$. It gives a sum of at
most $2^{n+3}$ trees for this part.
Choose one such representation and
number its terms, vertices, positions and
internal edges once for the given list.
Each tree has at most $\max(1,l-2)\le l\le3Q$ vertices
and at most $2^{3(n+3)}$ values on an
internal edge. Use its disk order at
each vertex, choosing a fixed starting
position there. The new tiles are the
individual tree vertices with their
incident index values. Use the corresponding
array entry as weight, including zero entries. Enumerate
each allowed tuple of incident indices exactly once for
each vertex of each numbered term. Include the part
list, term number and vertex number in
the specification of each tile. Use the
following rules for its positions.
\begin{enumerate}
\item For a tree edge take as name the
part list, term number, tree edge number
and the index value on that edge. Use
opposite signs at its two specified ends.
\item For a position to another part, use
a separate kind of name. It records both
old endpoint identifiers, position numbers
and both disk records and both partition
histories for checking the join, ordered by the
endpoints. Include the common edge
index of the old contraction graph. Use positive
sign at the lesser endpoint and negative
at the other.
\item For an original boundary leg take
its number and the binary coordinate supplied at this
position.
\end{enumerate}
If index sets were extended, restrict the
exposed indices to their original sets.
Thus all joins are checked by equality of
names with opposite signs.

\proofstep{Balanced multisets of new tiles}
Consider an arbitrary balanced multiset
of new tiles with one occurrence of
boundary number zero. For each internal
name pair its occurrences with their
opposites in any bijection for now.
Within a given part list and term, the
tree edges assemble disjoint copies of
the specified tree. To see this, root the
tree at a fixed vertex. Every occurrence
of that vertex determines an occurrence
of each successor, recursively and without
ambiguity, by the chosen pairings. Every
other occurrence is in exactly one such
copy by following its unique path back
to the root. A one-vertex tree needs
no pairing. Each copy supplies one
occurrence of the entire proposed part. This reasoning
uses integer multiplicities and no hypothesis on weights.
In particular a term of weight zero must pass the same
structural tests as any other term.

The remaining pairings give the prescribed
compatibility of the reports in
\S\ref{sec:cert91}. Hence there is a
correctly numbered disk graph of at most
$L$ old vertices and these are just the
parts of its deterministic partition.
In particular no part list occurs twice.
Between parts there is just one occurrence
of each used ordered position index, so
the signed names at those positions are
distinct within each sign. At tree edges
the same holds by the unique part list
and edge number. Every original boundary
number occurs once. This proves the
uniqueness requirements and also shows
that the temporary choices of pairings
were forced.

\proofstep{The size bound}
The new graph is connected and has a disk
rotation. Indeed it replaces connected
parts, with their specified cyclic
orders, by trees with the same orders
as in \S\ref{sec:rot89}. Since the old
internal graph has Euler genus zero by
deletion of the exterior vertex,
Theorem~\ref{thm:parts90} bounds its
directed count of edges between parts
by $2L/g$. The sum of $l$ over the parts
is that count plus $b$. Each replacement has at most
$l$ vertices, so integrality gives the size bound
\eqref{eq:shrink92}.

\proofstep{Equality of the functions}
Conversely, for each old shape and its
forced records, expand the tensor identity
in every part and sum over matching
boundary indices. Every choice of a tree
term in each part and all index values
on the resulting graph gives one filling
of the new tile list, with the correct
product of entries. The preceding argument
recovers these choices from that filling.
It is essential here that even equal terms
of a sum retain their term numbers. The bijection here
is with the expansion \emph{after} tree replacement.
There is no need to identify individual terms before
and after that tensor identity. Indeed the vertex
entries may already contain cancellations in $F$.
The equality of the two sums follows by multilinearity
in each part array and summation over the common indices.
If no shape exists, the gluing argument rules out every
new filling as well.

\proofstep{The number of tiles}
Finally, choose $c_g$ so that the number
of possible proposed lists is at most
$2^n$ under the size condition of the
theorem, using the binary coordinate bound at the end
of \S\ref{sec:cert91}. Each contributes
at most
\[
                       2^{n+3}\,3Q\,2^{9(n+3)}
\]
tiles, counting the term, vertex and
at most three incident indices. For sufficiently large $n$ the total is at most
\[
 2^n\cdot 3Q\cdot 2^{10(n+3)}\le 2^{12n}.
\]
In particular the factor
in the exponent does not depend on $Q$.
If one included all old tile choices
in the list itself, the number of binary coordinates
for that list could instead be of order
$Qn$, which would not give this uniform
bound.
\end{proof}

\begin{corollary}\label{cor:iter92}
For every fixed positive integer $K$
there is a $\delta_K>0$, independent of
the field, with the following property.
Suppose $\mathcal E(F,\delta_K)$.
For all sufficiently large integers $h$,
any admissible tile list with
$1\le b,L\le h^K$ and at most $2^n$
tiles, $n\ge h^{1/4}$ integral, has an
equivalent admissible tile list with
bound $2b$ and at most $2^{h^{1/8}n}$ tiles.
\end{corollary}

\begin{proof}
Take a fixed power of two $g\ge8$ with
$\log_2(g/2)\ge64(K+1)$, then take
$\delta_K=8/(9(4Q)^3)$ with $Q$ as
in Theorem~\ref{thm:disk92}. Apply that
theorem
\[
             r=\left\lceil\frac{(K+1)\log_2 h}{\log_2(g/2)}
                                             \right\rceil
\]
times with successive exponents for the number of tiles
$n,12n,\ldots$. At every stage the size
bound is at most $h^K+b/(1-2/g)\le3h^K$,
so the condition with $c_g$ holds for
large $h$ already at the initial exponent.
The final bound is at most
\[
 (2/g)^rL+b\sum_{j=0}^{r-1}(2/g)^j
 \le h^{-1}+b/(1-2/g)\le2b .
\]
For sufficiently large $h$ the final exponent is bounded by
\[
 12^r n\le12 h^{4(K+1)/\log_2(g/2)}n
   \le12h^{1/16}n\le h^{1/8}n .
\]
Only the threshold on $h$ is allowed to
depend on the field and on the threshold
for $\mathcal E(F,\delta_K)$.
\end{proof}

\subsection{Joining copies of a tile list by bands}
\label{sec:sites93}

\sectionopening{In this subsection, we describe contractions of a given
width, in which copies of one tile list at $M$ base vertices are joined by
bands. They are the finite computations to which
Corollary~\ref{cor:iter92} is applied twice in
Subsection~\ref{sec:diag96}. Lemma~\ref{lem:compile93} turns local
compositions into contractions, and Lemma~\ref{lem:sort93} sorts words along
the bands.}

We specify the finite computation involved,
including how the band width is measured
and how a term in a sum is represented
exactly once. Throughout, $F=\mathbb F_p$
is a fixed prime field. We take
\[
                   h=16^t,\qquad M=2^h
\]
for a positive integer $t$ tending to
infinity. All size exponents for polynomial
bounds in $h$ will be independent of $p$.
It suffices to work for sufficiently large
$h$, so we may and do assume that a field
element has a canonical binary representation
of length at most $h^{1/4}/4$.

\subsubsection{Vertices and bands}

Index the base vertices by $\mathbb Z/M\mathbb Z$. Write $\operatorname{bin}_h(i)$
for the binary expansion of $0\le i<M$ with leading zeros to length $h$.
The argument $x=(x_i)_{i=0}^{M-1}$ ranges over
\[
 x_i=(\operatorname{bin}_h(i),y_i),\qquad y_i\in\{0,1\}^{h^3-h}.
\]
For a positive integer $w$ use a tile list
on
\[
                         b(h,w)=h^3+2hw
\]
boundary binary coordinates. At each base vertex place a copy
of this tile list, using the first $h^3$
boundary binary coordinates for the local argument.
The remaining binary coordinates are arranged in $h$
successive pairs of intervals of length
$w$. For $0\le r<h$, join the first
interval of pair $r$ at $i$ to the
second interval of pair $r$ at $i+2^r$,
in reverse order. Call each group of $w$ binary coordinates
a band and $w$ its width.
The two bands between a pair of base vertices
when $r=h-1$ are kept distinct.

Call this arrangement with the same admissible tile list
at every vertex a contraction of width $w$. For its local function $f$
the value in $F$ is
\[
 P(x)=\sum_{z\in(\{0,1\}^w)^{M h}}\prod_{i=0}^{M-1}
 f\big(x_i,(z_{i,r},\operatorname{rev}z_{i-2^r,r})_{0\le r<h}\big),
\]
where $\operatorname{rev}$ reverses the order of coordinates.
Equivalently, a global filling
consists of a filling at each base vertex,
agreeing with the data there and agreeing
across the bands. Its weight is the
product of all its tile weights, and the
contraction sums these weights over global
fillings. Replacing the tile list by any
other admissible one computing the same
function on its boundary leaves the
contraction value unchanged. For each global
filling the graph obtained by joining
the positions along bands, leaving the
argument positions loose, has
\begin{equation}\label{eq:genus93}
                                  \Gamma\le Mh-M+1
\end{equation}
by the bound at the end of the proof of
Lemma~\ref{lem:c19-bands}. Indeed the $Mh$ pairs of
intervals join $M$ disks in one component since the
bands for $r=0$ alone connect all base vertices.

For the local data and incident coordinates $a$ use auxiliary
variables $u\in\{0,1\}^d$ and write
\[
 f(a)=\sum_{\substack{u\in\{0,1\}^d\\ C(a,u)=1}} W(a,u),
 \qquad W(a,u)\in F.
\]
The same finite composition of Boolean maps computes $C$ and
the binary expansion of $W$ at each vertex. Its size counts
the elementary maps in a directed acyclic graph, allowing reuse of values.
The vertex number can enter through the first $h$ coordinates of $x_i$.

For a transfer along an edge, require specified band coordinates
at the first endpoint to equal the prescribed function of its data,
auxiliary variables and earlier values. The second endpoint uses
the matching coordinates. Use disjoint positions for the two
directions and set unused positions to zero. Induction on the
steps gives exactly one consistent assignment for fixed initial
values before the final tests. To compare data at neighbors,
place one value on the edge and compare it at the other endpoint.

\begin{lemma}\label{lem:compile93}
Suppose the width, number of auxiliary binary variables
and size of the local compositions are polynomially bounded
in $h$. Allow ordinary elementary Boolean operations and arbitrary
fixed functions $\{0,1\}^l\to\{0,1\}$ for $l\le n$,
where $h^{1/4}\le n\le h$.
There is a contraction with this width and
these local functions whose admissible
tile list has at most $2^{3n}$ tiles
and bound $h^K$ for some fixed positive
integer $K$ and all sufficiently large
$h$. Here $K$ can be chosen in terms of
the polynomial exponents alone.
\end{lemma}

\begin{proof}
\proofstep{Contraction graphs for compositions}
Use a binary index for each variable. Represent a map $g$ by
the array $\mathbf1_{y=g(x)}$ and repeat indices as needed with
binary trees of three-index equality tensors. Give each free
auxiliary variable a one-leg tensor $(1,1)$ and impose $C=1$.
A final tensor assigns the specified field element to the binary
coordinates of $W$. Give unused arguments one-leg tensors $(1,1)$
and sum out unused values of the maps, which are uniquely determined.
An unused auxiliary binary variable has a free end and a
summation end, both with entries $(1,1)$, so it contributes
the correct factor $1+1$ even in characteristic two. To use
an argument several times, including twice in one
elementary map, give each occurrence its own leaf of the
equality tree. A fixed binary argument then determines
every copy of it.

For $g:\{0,1\}^l\to\{0,1\}$ with $l\le n$, use a chain
of indices $v_j=(x_1,\ldots,x_j)$ of sizes $2^j\le2^n$.
Each relation $v_j=(v_{j-1},x_j)$ uses at most three positions.
A final two-index tensor imposes $y=g(v_l)$. For $l=0$ this
just fixes $y$.
Read the field weight by the same chain on its
canonical binary coordinates, ending in a one-index
array equal to the represented residue in $F$ and zero
on words representing no residue. For definiteness use
the usual $\lceil\log_2 p\rceil$ binary coordinates for
$0,\ldots,p-1$. This length is at most $n$ for the
indicated $h$. The table entries are array entries, not
extra elementary maps. In particular the graph size does
not count an additional vertex for each possible table
argument. Thus all degrees can be
taken at most three. For any private
assignment the deterministic part has
exactly the intended contribution, by
evaluating the maps in an order consistent with their dependencies.

\proofstep{Connectivity}
Ensure connectivity by joining components
in a chain with one-state edges, using
new subdivision vertices on existing
edges or legs for attachment. Isolated
scalar factors can be absorbed into
another tensor. Subdivision carries
the old index unchanged and the one-state
edge introduces no choices. The graph
has polynomial size, since each table
requires at most $n+1$ vertices and the
number of occurrences is bounded by the total number
of arguments of elementary maps, auxiliary variables and
external and final coordinates. More explicitly, for
$G$ elementary maps and $b=b(h,w)$, the number of
vertices and edges after these steps is
$O(b+d+(n+1)(G+1))$. The constants are absolute:
each argument occurrence needs at most a constant number
of copying and chain vertices, and each component
needs at most two attachments.

\proofstep{A planar drawing}
Draw this graph in a convex polygon with
the leg endpoints on its boundary in the
required order. Subdivide loops and
parallel edges first with new distinct
vertices so that straight segments can
be used for the resulting edges without
overlap. Choose the interior points in
general position, avoiding vertices on
other edges and triple intersections of
open segments. This is possible by
successive small perturbations since
there are only finitely many segments
and every segment has a movable endpoint.
There are at most quadratically many
crossings in the number of segments.

At a crossing replace the two strands
by a pair of trivalent vertices, grouping
two adjacent ends on one side of their
common edge. Its index carries the pair
of strand values, of size at most $2^{2n}$.
The other vertex sends them to the
opposite ends of the original strands.
This is a planar replacement and the
new index is uniquely forced. The result
is a connected polygonal drawing, hence
has a disk rotation by
Lemma~\ref{lem:c19-drawing}. The number of vertices
is therefore $O((b+d+(n+1)(G+1))^2)$.
If $G,d,w\le h^A$ for an integer $A\ge2$, then
$K=2A+3$ suffices for all sufficiently large $h$.
This exponent is independent of the table contents and
the prime. Only the threshold for the length of the
binary representation of field elements needs to
accommodate the chosen prime.

\proofstep{The tile list}
For each vertex take a separate tile for
every tuple of incident values of nonzero weight, in its
given cyclic order with some fixed first
position. The weight is the array entry.
Each internal name consists of its graph
edge and the specified value, with signs
opposite at the ends. On the boundary
give the number and binary coordinate. In any balanced
multiset, summing over the values on an
edge shows that its endpoint vertices occur
with the same multiplicity. By connectivity
and leg zero, every vertex occurs once.
The matched names force equality of the
values and the graph is the fixed drawn
graph. This proves admissibility and
the value assertion. Omitting a zero entry merely
removes assignments with zero product. If a whole
vertex array vanishes, connectivity and the same
multiplicity argument preclude every filling.

A chain vertex has at most $2^n$ nonzero tuples,
since its index $v_j$ determines the other two indices
$v_{j-1}$ and $x_j$. The same bound holds for a table
value, the final
weight array, equality vertices and subdivision vertices.
At a crossing each of the two new arrays has at most
$2^{2n}$ nonzero tuples, since the paired index
determines the two strand values. The auxiliary edges
for connectivity have just one value. Thus there are
at most $h^K 2^{2n}\le 2^{3n}$ tiles once
$K\log_2 h\le h^{1/4}\le n$.
\end{proof}

\subsubsection{Sorting with the prescribed bands}

We bound the width needed to order lists.
Suppose each base vertex has an array of $R$
words of at most $h^4$ binary coordinates each,
$R$ a power of two with $R\le h^D$ for
a fixed $D$. Order the words
lexicographically, with specified fields
first. Use deterministic tie rules.

\begin{lemma}\label{lem:sort93}
All words can be sorted together by
local polynomial-size compositions using at
most $O_D(Rh^5)$ binary coordinates per band. In the
sorted array one can compare consecutive
words within this bound. A fixed number of
arrays of the same size can be sorted by
the same rule, so that corresponding
ranks in the sorted orders are at the same base vertex
and position. For a single array of records of $B$
binary coordinates,
including any tie fields, the sort and the consecutive
comparisons use at most
\[
            (2(l-r)+\mathbf1_{r=0})RB,\qquad l=h+\log_2 R,
\]
binary coordinates on each band of offset $2^r$.
\end{lemma}

\begin{proof}
\proofstep{Successive layers of comparisons}
Give the words indices $i+Mj$ for
position $0\le j<R$ at base vertex $i$. If equal
keys must retain their original order, append the
binary expansion in $\{0,1\}^l$ of this index as the
last tie field, so $B\le h^4+l$.
For comparisons of multisets ignore this field after
sorting. If only identical records tie, no field is
needed and a comparator can leave equal records in
place. We describe
successive comparisons on a block of
$2^l$ consecutive indices aligned
at a multiple of $2^l$. Recursively
sort the two halves in opposite orders,
then merge by first comparing the two
halves position by position, sending
the smaller entries to the first half
for increasing order. Apply just this
merge procedure recursively in parallel
in the two halves, reversing the comparisons
if decreasing order is required.

\proofstep{Correctness}
For completeness, a comparator commutes
with thresholding into zero and one,
since it consists of a minimum and a
maximum. If the resulting order had an inversion,
some threshold would preserve the inversion.
For binary values after sorting in opposite
orders the ones form an interval on the
cycle of indices. In such a cycle each
initial comparison in the merge compares
diametrically opposite indices. If at
most half the entries are ones, no opposite
pair can both be ones. Thus the first
half becomes zero and the ones in the
second half form a cyclic interval by
projection modulo the half length. If
at least half are ones, apply the same
argument to the zeros. In either case
the two halves are already separated,
and their cyclic interval property lets
the merge finish by induction. This
proves correctness, also with the two
orders interchanged.

\proofstep{Transfers along the bands}
For $q=1,\ldots,l$ merge all aligned blocks of
length $2^q$ in parallel, sorting even-numbered blocks
in increasing order and odd-numbered blocks in decreasing
order, starting the numbering at zero. The previous
stage supplies the two required opposite orders, and
the last stage has just one block. In stage $q$ the
layers compare partners differing in binary coordinate
$q-1,q-2,\ldots,0$ of the index, respectively, numbered
from the low end. The endpoint with that coordinate zero
receives the smaller record in an increasing block and
the larger one in a decreasing block. The block parity
is binary coordinate $q$ of the global index, with
coordinate $l$ taken as zero. Thus both endpoints compute
the same comparison and direction using only the binary
coordinates of the index and the layer. Although there
are $l(l+1)/2$ layers, coordinate $r$ is used only in
stages $r+1,\ldots,l$, once in each.

A binary coordinate $r\ge h$ of the index changes only
the local position $j$. For $r<h$ the partner of a base
vertex $i$ with coordinate $r$ zero is $i+2^r$ without
wraparound, at the same position $j$. Use the band
starting at $i$, even for $r=h-1$ when another band joins
the same vertices. In the coordinate order of its
starting end, choose two disjoint intervals of $RB$
binary coordinates for this layer, one for each direction.
Position $u$ at that end corresponds to position $w-1-u$
at the other, numbering from zero. Both endpoints place
their records before comparison on the band and evaluate
the appropriate value locally. Unused bands in this layer
carry zeros in the intervals chosen for it.
The transfers depend only on earlier layers, so no
choice of a routing or a tie introduces a second
consistent assignment.

For consecutive comparisons send each record to its
successor on the offset-one band. The position $j$ stays
fixed except on the band from $M-1$ to zero, where
position $j$ is sent to position $j+1$. Omit the transfer
from the very last position at $M-1$, setting the binary
coordinates chosen for it to zero. Testing
at the receiver requires at most $RB$ additional coordinates
per offset-one band. This proves the asserted count,
which is $O_D(Rh^5)$ since $l=O_D(h)$. Comparison by a
scan of the binary coordinates of the records and
selection of the value use $O(B)$ Boolean operations per
position per layer, hence
polynomial size locally. Separate arrays use disjoint
intervals and the same placement of ranks.
\end{proof}

\subsection{Reading a tile list from the argument}
\label{sec:univ94}

\sectionopening{In this subsection, we record the tile list of a
contraction of width $w_2$ in the argument and construct a function $U$,
computed by local compositions of width $w_1$, which evaluates the recorded
contraction on that same argument (Lemma~\ref{lem:univ94}). The construction
uses Lemmas~\ref{lem:compile93} and~\ref{lem:sort93}; the lemma is
applied in Subsection~\ref{sec:diag96}.}

Fix for the rest of the crossing proof
\[
             B=4000,\qquad
             w_2=h^{B+12},\qquad w_1=h^{B+31},
                 \qquad b_j=b(h,w_j).
\]
Thus $4b_2\le h^{B+14}$ and
$4b_1\le h^{B+33}$ for all sufficiently
large $h$. 

We first consider contractions $P$ of width
$w_2$ with an admissible tile list of
bound $4b_2$ and at most $M=2^h$ tiles.
This includes the lists of at most $2^{h^{3/4}}$
tiles used in the diagonal argument. To record the
tile list in a fixed way, use one entry at each of the
$M$ base vertices. Assign each tile a different
number from $0,\ldots,M-1$. The data
after the base vertex number describe the tile
of that number, or an inactive entry.
An entry gives an activity indicator and, when
active, the degree, the positions in order
and the field weight. Internal names are
numbered consecutively as in
\S\ref{sec:disk92}. There are at most
$3M$ names, boundary numbers are less than
$b_2$, and there are at most three positions.
Each entry takes $O_B(h)$ binary coordinates, including
the base vertex number, by the field size convention.
Fix widths for all fields and a representation
with no ambiguity, and set all
unused binary coordinates up to $h^3$ equal to zero.
For example $2h$ binary coordinates suffice for any
individual integer field for all large $h$.
More explicitly, keep the prescribed address in
$\{0,1\}^h$ and one activity coordinate. Use two binary
coordinates for the degree, three position fields of
$2h+2$ binary coordinates each (kind, number, and sign or
boundary value), and $\lceil\log_2 p\rceil$ binary
coordinates for the weight. The last field uses the least
nonnegative residue. Indeed $3M<2^{2h}$ and $b_2<2^{2h}$
eventually. The total is at most $7h+9+h^{1/4}/4<h^3$ for
large $h$. For an inactive entry of the table retain the
address and set all its other coordinates to zero. Denote this
argument by $x_P$.

\begin{lemma}\label{lem:univ94}
There is a function $U$ of the argument,
independent of the tile list being read,
such that
\[
                             U(x_P)=P(x_P)
\]
for every contraction just described. Moreover
$U+1$ can be computed by local compositions
as in Lemma~\ref{lem:compile93} of width
$w_1$ with $n=h^{1/4}$ and polynomial
bounds independent of the field.
\end{lemma}

\begin{proof}
\proofstep{Proposed tiles}
At each base vertex choose a list of at most
$4b_2$ active tile entries, including their
tile numbers. Require strict increase of
these numbers. Use a prescribed number
of positions, with a blank final segment represented
in just one way. We must enforce that each
proposed entry is exactly the actual data
entry of the designated number, which can
be far from the base vertex proposing it. A proposed entry
uses exactly $h$ binary coordinates for the key, so no
proposed entry can name a position outside the table. A
separate presence coordinate
distinguishes a blank from a proposed entry with key zero.
All fields of a blank other than the blank marker are zero.

\proofstep{Verification by ordering}
Make one word from the actual argument
entry at each base vertex and one from each proposed
entry. The word consists of a key equal
to the tile number, an indicator distinguishing
the actual entry from proposed entries and the
contents of the entry. Extend the list at
each base vertex to the same length $R$, a power of two with
$4b_2+1\le R<2(4b_2+1)$, using separate
filler markers placed after all real
words. Order the words by key, putting the actual
entry first for each key and using the
remaining binary coordinates to break further ties.
Require consecutive real words with
the same key to have identical entry
contents. Exactly one actual entry has
each key, so these tests verify all
proposed entries, including repeated proposals
at different base vertices. Indeed each equal-key
run starts with the actual entry. Induction along that
run forces the entry contents of each proposed entry, even across
the transition between successive positions in the global
ordering. Only the entry contents are compared, excluding the
indicator distinguishing actual from proposed entries and any
coordinates used only to break ties.
An inactive entry cannot match an active proposed entry.
Each word uses
at most $h^4$ binary coordinates.

\proofstep{Local checks}
Impose the following \emph{coordinate conditions} on the entries:
every actual entry, including entries not proposed, has the
prescribed zero coordinates, degree, name and boundary
ranges and the canonical binary representation of the
field weight; active entries have degree in
$\{1,2,3\}$, and internal names lie in $[1,3M]$.
These conditions do not require all legal names to occur.
Impose also the following requirements on the lists.
At each base vertex require balance of internal
names, one occurrence of each boundary
number, and that the first $h^3$ boundary
binary coordinates are the actual argument there, including
the base vertex number. Use separate positions of
the bands of width $w_1$ to carry
and compare the other boundary binary coordinates
according to the bands of width $w_2$. Explicitly,
for an outgoing interval use $w_2$ consecutive positions
starting at $a$ in the order at the source vertex, numbered
from zero. Position $a+j$ carries outgoing binary
coordinate $j$. At the target vertex compare position
$w_1-1-a-j$ with incoming binary coordinate $w_2-1-j$.
This tests precisely the smaller band's reversal and
determines the binary coordinates used for it uniquely.
In particular this is an evaluation on
the very argument used to describe the
tile list. Take the local weight to be
the product of the weights of the listed
tiles, with blank positions contributing one.

\proofstep{The value at $x_P$}
Define $U$ by this construction, in which entries
violating these conditions fail the tests. Thus a failure of the
coordinate conditions at any vertex makes the defining sum zero. On
arguments satisfying the coordinate conditions the sum is over
exactly the proposed lists passing the tests, whether
or not the represented list
is admissible. No correctness assertion
about an inadmissible tile list is needed.
For $x_P$, admissibility gives the stated
size bound, no repetition of tiles in a
filling, and the equivalence between the
balance checks with the specified boundary
and the local fillings. All filling lists
are uniquely ordered and represented. Their
entry values are forced by the actual
entries. Every agreeing family of lists gives
one assignment of words, since the comparisons are determined
by the words and unused positions are zero. Thus summing their weights
gives exactly $P(x_P)$.

\proofstep{Size of the compositions}
By Lemma~\ref{lem:sort93}, the ordering
and the comparisons of consecutive words use at most
$O_B(Rh^5)$ binary coordinates per band, besides the
$w_2$ binary coordinates for the contraction being evaluated.
Since $b_2=h^3+2h^{B+13}$ and $R<2(4b_2+1)$,
the total per band is $O_B(h^{B+18})$.
Together these fit within $w_1$ with room
for an extra binary coordinate for all sufficiently
large $h$. The local checks have polynomial
size. For clarity, one may compare every
pair of internal positions and count the
multiplicities of both signs for each
name actually present. The leg list can
be tested by comparing each number with every position.
Both tests use only polynomially
many comparisons and additions on words
of polynomial length. Comparisons can
proceed through the binary coordinates from the most significant down,
and sums can be formed one binary coordinate
at a time with carries.

For field products use a fixed table on the binary
representations of two field elements.
Each coordinate of the product depends on at most
$2(h^{1/4}/4)<n$ binary arguments for large $h$, and the
product itself uses fewer than $n$ binary coordinates.
Thus the exponents in the polynomial
bounds can be taken independently of $p$.

\proofstep{Adding one}
To add one, send a single binary coordinate on the
successor cycle and require the incoming
and outgoing values to agree at each
base vertex. This permits exactly two common
values. With value zero impose the
conditions defining $U$, with value one
instead require all private binary coordinates and
all remaining band binary coordinates zero, ignoring
the argument and contributing weight one
at each base vertex. This extra case gives
exactly one term of weight one for
every argument. All tests specific to $U$, including
the coordinate conditions and transfer rules, are imposed
only in the zero branch. For a composite of Boolean maps
defined everywhere, extend the multiplication tables of the field arbitrarily to
binary words representing no field element, for example by zero.
The two branches therefore contribute $U(x)$ and $1$ even
on arguments violating the coordinate conditions. No division or
counting modulo the characteristic is used to select
a branch. The local compositions can test
this choice with the same polynomial
bounds.
\end{proof}

\subsection{Reducing the band width}
\label{sec:narrow95}

\sectionopening{In this subsection, we show that a contraction of width
$w_1$ with the size bounds produced by Corollary~\ref{cor:iter92} can
be computed by local compositions of the smaller width $w_2$
(Theorem~\ref{thm:narrow95}). The proof describes a global filling by
records of the parts of the partition of Theorem~\ref{thm:parts90},
verified by Lemma~\ref{lem:verify90} and sorted by
Lemma~\ref{lem:sort93}.}

An application of disk compression to the
previous construction will leave the
larger width $w_1$. We next reduce the
width by changing the way a filling is
described. Here the tile list being
evaluated is fixed and can be used in
the local compositions.

\begin{theorem}\label{thm:narrow95}
For all sufficiently large $h$, any
contraction of width $w_1$, bound $4b_1$
and at most $2^{h^{1/2}}$ tiles can be
computed on every argument by local compositions
as in Lemma~\ref{lem:compile93} of width
$w_2$, using $n=h^{1/2}$. In fact only
$O_B(h^{B-1})$ coordinates per band are needed.
The polynomial
exponents can be chosen independently
of the field and of this tile list.
\end{theorem}

\begin{proof}
\proofstep{Global names}
Fix such a contraction. Identify each vertex of a global filling
by the pair $(i,T)$ of its base vertex and its tile number.
These identifiers are
distinct since signed positions and boundary
numbers do not repeat at a base vertex. They
can be ordered lexicographically. Use
the following global names for the
positions, taking three separate sets of
names.
\begin{enumerate}
\item For an internal name at a base vertex
use the base vertex and that name, with its
original sign.
\item For a binary coordinate in a band use the
sending base vertex $i$, the interval number
$r$, the position in the sending interval,
and the binary coordinate. The first endpoint has
positive sign. At the negative endpoint
use the same data by reversing positions
and subtracting $2^r$ from the receiving
base vertex modulo $M$. In particular for $r=h-1$
the two bands between the same vertices still have
different sending vertices.
\item For coordinate $j$ of the given argument at base vertex $i$,
use $(i,j,u)$ with positive sign for a proposed value $u$.
Supply a compulsory negative occurrence of $(i,j,(x_i)_j)$
for each actual coordinate of $x_i$.
\end{enumerate}
These names have $O_B(h)$ binary coordinates after
consecutive numbering of tile list
symbols.

Any multiset of such vertex records
balanced on all names with the compulsory
occurrences for $x$ gives a global filling.
Indeed, at each base vertex boundary number zero occurs exactly
once by the check against the first coordinate of $x_i$, and
the internal signs are balanced there.
Admissibility therefore applies locally.
It gives all boundary occurrences once,
and the band names now ensure agreement
across base vertices. In particular all vertex
identifiers are distinct and all required
pairings are forced. No further assumption on the multiset is needed.
Indeed for each $i,j$ exactly one of the two possible
indices $(i,j,0),(i,j,1)$ has a compulsory negative occurrence. Thus
the tests force exactly one matching positive occurrence
and no occurrence of the other index. This uses equality
of integer counts, including when $p=2$.

\proofstep{The partition}
Join the first two kinds of positions and
leave the argument legs loose. There are at
most $M h^{B+34}$ vertices. The rotation
satisfies \eqref{eq:genus93}. Apply
Theorem~\ref{thm:parts90} with
\[
        k=\lceil40\log_2 h\rceil,\qquad g=2^k,\qquad
        Q=2^{50(k+2)}\le h^{3000}
\]
for all sufficiently large $h$. If $L$
is the directed count between parts, then
\begin{equation}\label{eq:cut95}
            L\le 2M h^{B-6}+Mh Q/h^{40}.
\end{equation}
Every connected component contains an exposed leg for $x$,
since each local disk is connected and contains such legs.
Thus each nonempty part has a boundary position, either
an exposed leg or an edge end leading to another part.

\proofstep{A record for each final part}
One record gives a sorted nonempty list
of at most $Q$ distinct vertices and their
internal pairings, together with the
histories of \S\ref{sec:parts90}. Its key
is its least vertex identifier. Use
unique representations of fixed length, with unused binary coordinates
zero, and specify position data in their
given order. Obtain the tile data from
the vertex identifiers by evaluation in the
fixed tile list, requiring active
indices. For an internal pair require the
specified global names to agree with
opposite signs. Check that the part is
connected. At an edge end leading outside,
give the other vertex identifier, position
and history, and check that the other
identifier is outside the list. Carry
out the tests of Lemma~\ref{lem:verify90}.

Associate one signed word to each boundary position of the record.
For an exposed leg this is
the global name and sign already given. Such a position
must remain exposed, since the only opposite sign is
compulsory and belongs to no record.
For an edge end going outside, add to
the global name both endpoint identifiers,
position numbers and histories in order of
the two endpoints. Keep the original
sign. Require balance of these words
including the compulsory negative argument
words. Each word, with its filler
marker, has at most $h^4$ binary coordinates for large
$h$. Indeed a history has $O_B(\log h)$
stages with $O_B(h)$ binary coordinates per stage
since identifiers use $O(h)$ binary coordinates and
masses are at most $Q$.

For any balanced collection of records
passing the tests, dropping the additional endpoint
data and including the internally paired
positions restores balance on the original
names. Hence the vertices do form a
global filling, including uniqueness of
all identifiers. In particular an internal pairing already
made within a record agrees with the forced pairing
of the global filling. At the other positions one can
start with any bijection matching opposite words.
Each word now has only one possible opposite occurrence,
since even its original signed name is unique. The
ordered extra fields therefore compare each endpoint's
report with the primary data of the actual opposite
endpoint. They give the actual
compatibility of histories required in
Lemma~\ref{lem:verify90}. This forces the
partition and every record. Conversely
every global filling gives one such
collection. The product of the weights
of the tiles in a record gives that
record's weight.

\proofstep{Placing the records at the base vertices}
Let $V=8h^{B-6}$. If $b(H)$ counts the boundary positions
of a record $H$, assign it charge $c(H)=1+b(H)\le 1+3Q\le V$.
Since $b(H)\ge1$ and $\sum_H b(H)=L+Mh^3$, by
\eqref{eq:cut95} the total charge is at
most
\[
 2(L+Mh^3)\le M(4h^{B-6}+2h^{-39}Q+2h^3)\le MV
\]
for all sufficiently large $h$. These
bounds need only hold for actual global
fillings, all of which must be included.

Use $MV$ positions in a line divided into
$M$ consecutive blocks of length $V$,
one block per base vertex. Order the records $H_j$ by increasing key.
Place $H_j$ at index $\sum_{a<j}c(H_a)$, starting at zero
and leaving all other positions blank. This placement is unique because
the keys are distinct. In a given block
the charge of records starting there is at most $2V-1$.
Indeed the half-open intervals of charged positions
are disjoint and consecutive. The first such interval
begins no earlier than the block's left endpoint, and
the last begins at most $V-1$ positions after that
endpoint and has length at most $V$.

To choose and verify this placement, use
a private word per position for the record
or a blank, with unique representation. Pass
from a base vertex to its successor the next
free index, previous key and an indicator of
whether the list has ended. At base vertex zero
use fixed initial values, with a designated
empty previous key smaller than any key.
Do not pass a state from the last base vertex to
the first. Before the next free index,
and after the list has ended, require
blanks. At the next free index either
put a record with a strictly larger key,
advancing by its charge without exceeding
$MV$, or put a blank and declare the
end. Keep the state unchanged at forced
blanks. A list ending exactly at $MV$
requires no end marker. Use the same previous key
and free index when switching to the ended state.
The free index uses $\lceil\log_2(MV+1)\rceil$ binary
coordinates to allow the endpoint itself. The state at a
block boundary is the one after processing its last
position, even if the next free index skips the start of
the next block. Use zero coordinates on the unused return
link for this state transfer.

For a prescribed collection the first unforced position
must hold its least remaining key when there is one,
since a blank there forbids every later start. Otherwise
the remaining positions must be blank. Induction on
positions therefore covers both a partly occupied last
block and a placement using every position.
These rules force a unique placement
and a unique sequence of states for
each collection. A state uses $O_B(h)$
binary coordinates, including the free index, since
$\log_2(MV)=h+3+(B-6)\log_2 h$.

\proofstep{Balancing the words}
Require the charge bound $2V$ locally.
At each base vertex form one list of positive
words and one of negative words,
including the compulsory negative argument
words for that base vertex. There are at most
$2V+h^3$ words per list. Extend each to
the same length $R$, the least power of
two at least $2V+h^3$, using a special
symbol. Sort both lists globally, excluding
the signs from the sorted keys and including
the entire remaining word. After removing
the signs, require equality in every
resulting position. This is equivalent to equality of the two
integer multisets of words. By
Lemma~\ref{lem:sort93} the band requirement
is $O_B(Vh^5)=O_B(h^{B-1})$ binary coordinates.
Here $R<2(2V+h^3)$ and the two sorts use disjoint
intervals. The successor state adds only $O_B(h)$
coordinates. In particular the total fits within $w_2$.
Compact the words of each sign before sorting by a
fixed scan in the order of placement positions, vertices
and their positions, followed by the compulsory words in
coordinate order for the negative list. Use one
representation of the filler and require that no overflow
occurs. Thus neither the compaction nor the
comparison of repeated words involves a choice of a
permutation.

\proofstep{Local compositions}
Every local operation has polynomial
size with the required bound on the number of arguments.
For example at most $V$ proposed records
per base vertex each use at most $Q$ vertex
identifiers and a bounded number of
positions per vertex. With a tile index in $\{0,1\}^n$,
each binary coordinate of the table entry, including the activity
indicator and the coordinates of the weight, is a fixed function
$\{0,1\}^n\to\{0,1\}$.
Neighborhoods, leaders and multiplicities
can be checked by scanning the lists and
comparing fields. To check connectivity in a list or subgroup,
start from one vertex $v$ and form $S_0=\{v\}$,
$S_{j+1}=S_j\cup\{u:u\text{ is adjacent to some }w\in S_j\}$
inside the subgroup. Check after $Q$ steps that $S_Q$ contains
every vertex of the subgroup.

These scans, including the histories and
the charge calculations, can be written as compositions
of polynomially many elementary operations on words of
polynomial length. Use the field product
tables as in Lemma~\ref{lem:univ94} for
the product of weights at a base vertex, using
one if it has no records. All polynomial
exponents here use only the fixed $B$,
the displayed bound on $Q$, and the
bounds for the sizes of the compositions. The
table entries themselves may depend on
the field and contraction.

\proofstep{Conclusion}
Finally, each global filling gives precisely one assignment
passing the tests. Its records and placement are forced, and the
local maps determine all remaining words with unused coordinates
set to zero. Conversely, each assignment passing the tests
gives the balanced collection previously
checked. Its product of local weights is
the original product over all vertices,
independently of the base vertices carrying the records.
This proves equality of the sums
over $F$.
\end{proof}

\subsection{The diagonal argument for the crossing bound}
\label{sec:diag96}

\sectionopening{In this subsection, we prove
Hypothesis~\ref{hyp:square85} (Theorem~\ref{thm:cross96}) by combining
Lemma~\ref{lem:field87}, Corollary~\ref{cor:iter92},
Lemma~\ref{lem:univ94} and Theorem~\ref{thm:narrow95}. We deduce the
existence of the complete ring used in Section~\ref{sec:grp29}
(Corollary~\ref{cor:ring96}), and compare with a conditional value of
$\gamma$ obtained from a Euclidean valuation
(Proposition~\ref{prop:price96}).}

We now fix all size parameters except
$h$ before invoking the passage to a
prime field.

\begin{theorem}\label{thm:cross96}
Hypothesis~\ref{hyp:square85} holds.
More precisely, there is an absolute
$\delta>0$ such that $\mathcal E(\mathbb F_p,\delta)$
fails for every prime $p$. The bound
\eqref{eq:square85} holds with $\gamma=\delta$ over
$\Q$ and over every $\mathbb F_p$.
\end{theorem}

\begin{proof}
\proofstep{Choice of $K$}
Use the fixed $B$ of \S\ref{sec:univ94}.
Choose one integer $A\ge2$ bounding the two widths,
the numbers of auxiliary binary variables and the
numbers of elementary maps
by $h^A$ in both of the following constructions.
\begin{enumerate}
\item Lemma~\ref{lem:univ94} computes $U+1$ at width
$w_1$ with table argument length at most $h^{1/4}$.
\item Theorem~\ref{thm:narrow95} evaluates a given
width-$w_1$ contraction of bound at most $4b_1$ and
at most $2^{h^{1/2}}$ tiles at width $w_2$, with table
argument length at most $h^{1/2}$.
\end{enumerate}
The second bound is uniform over all lists of the
indicated size. In particular, reading one binary
coordinate of a tile entry uses one prescribed Boolean
function of the tile number. Changing the list changes
its table of values
but does not require one operation per possible number.
The two polynomial estimates therefore allow $A$ to
be fixed independently of the prime, increasing it
to absorb constant factors for large $h$.
Set $K=2A+3$. By Lemma~\ref{lem:compile93} the tile
lists it gives for the two constructions have bound $h^K$
before compression.
Also $b_j=h^3+2hw_j\le h^K$ for $j=1,2$ and large $h$.

\proofstep{The two compressions}
Fix $\delta=\delta_K$ from Corollary~\ref{cor:iter92}
before choosing a prime. Suppose $\mathcal E(F,\delta)$
holds for some finite prime field $F$. Only now choose $h=16^t$
sufficiently large for the binary representation of
field elements, both constructions, and the threshold of
that corollary. The threshold is common to all admissible
lists within its bounds. In particular it does not depend
on which result of the first compression is used in the
second construction.

Apply Lemma~\ref{lem:compile93} to the first computation.
Its tile count is at
most $2^{3h^{1/4}}$. Apply Corollary~\ref{cor:iter92}
with integer exponent $3h^{1/4}$. The resulting $P_1$
has width $w_1$, bound $2b_1$ and at most
$2^{3h^{3/8}}$ tiles. Since $3h^{3/8}\le h^{1/2}$
eventually, the second construction applies. Fix this
one list for $P_1$ and apply Lemma~\ref{lem:compile93}
to its evaluation. Now the
tile count is at most $2^{3h^{1/2}}$. Apply the same
corollary with integer exponent $3h^{1/2}$ to obtain
$P_2$ of width $w_2$, bound $2b_2$ and at most
$2^{3h^{5/8}}$ tiles. Both compression exponents are
at least $h^{1/4}$, as required.

Each compression preserves the local function for
every boundary assignment, hence also the global sum
over the bands. The change of width preserves the
global value on every argument by
Theorem~\ref{thm:narrow95}. The $h^3$ argument positions
at each of the $M$ vertices remain unchanged. Thus
\[
                     P_2(x)=P_1(x)=U(x)+1
\]
for every argument, with the same $U$ fixed before
either compression. Since $3h^{5/8}\le h$ for large
$h$, the final list fits the $M=2^h$ entries of
Lemma~\ref{lem:univ94}. Record it in an argument only
now, obtaining $x_{P_2}$. The lemma gives
\[
 P_2(x_{P_2})=U(x_{P_2})+1=P_2(x_{P_2})+1 .
\]
This contradicts $1\ne0$ in $F$, including in
characteristic two.

\proofstep{Conclusion}
This proves the uniform exclusion of
$\mathcal E(F,\delta)$. If a rational representation violated
\eqref{eq:square85} for $\gamma=\delta$, then
Lemma~\ref{lem:field87} would give
$\mathcal E(\mathbb F_p,\delta)$ for every prime
outside a finite set. For a violation already over
$\mathbb F_p$ one simply omits the reduction of
coefficients in that lemma. Grouping words and
restricting external indices take place over the given
field and would yield $\mathcal E(\mathbb F_p,\delta)$
there. Thus $\gamma=\delta$ works.
\end{proof}

\begin{corollary}\label{cor:ring96}
There is an absolute $\kappa>0$ for which
\eqref{eq:powers74} holds with the stated
volume rules for all sufficiently large
$J$, every prescribed test sequence and
every positive integer $m$. For all these
lists of \S\ref{sec:weighted61} and powers $m$
one can use a single sequence of scales $(n,q_n)$
in \eqref{eq:zoom78}, allowing the weights to
depend on the list and power.
There is a complete ring satisfying the requirements
of \S\S\ref{sec:reg39} and
\ref{sec:cell41} and
Hypotheses~\ref{hyp:hard54} and
\ref{hyp:smooth43}.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:cross96} supplies the square bound
used in Theorem~\ref{thm:cell86}. As in
Corollary~\ref{cor:cross86}, taking $t=4/(\gamma n)$
gives \eqref{eq:seed84} with $c_0=\gamma^3\log 2/16$.
Use the stronger conclusion of Proposition~\ref{prop:size84},
writing $\eta$ for its positive mass exponent.
Fix the resulting $c,\eta$ and sequence $(n,q_n)$
before choosing any tests.

At index $n$ consider all triples $(J,\mathcal T,m)$
as above with $N=2^J$ and
\[
 c^{3/2}\sqrt N\ge256,\qquad mN\le n,\qquad
 m\log 4\le\eta\sqrt n .
\]
Each prescribed triple above the first threshold occurs
eventually at every index. The enlargement in
\S\ref{sec:half77} has at least $n$ binary coordinates
by \eqref{eq:many77}. Its list spans by the matrix units
on individual factors and has word mass at most
$(32/9)^m\le 4^m\le\exp(\eta\sqrt n)$.
Thus we can choose the corresponding weights separately
at this same index and form all the functions $R_{q_n}$.

For fixed $J$ only finitely many distinct lists occur,
since the permutations through level $J$ act on finite sets.
For each triple the full matrices in \eqref{eq:zoom78}
are countable up to reindexing. For such a matrix $M$
with $l$ rows fix $b$ clearing the degrees of $M$ and a
right inverse as in Theorem~\ref{thm:zoom78}. Then
$l\beta^b\le R_{q_n}(M)\le l\beta^{-b}$.
Since $cq_n^2n\le1$, we have $\beta\to1$ from below,
so the quotients in \eqref{eq:zoom78} are bounded
for each fixed choice. Enumerate all choices of triple
and matrix together. Successively take a subsequence
giving convergence for the next choice, omitting any
undefined initial terms. Taking the $i$th index of the
$i$th nested subsequence gives convergence for every
choice. The volume rules follow for each triple by the
same comparisons as in Theorem~\ref{thm:zoom78}.
The $mh$ terms of \eqref{eq:half77} are fixed for that
triple, so passage to the limit gives $\kappa=c^3/64$.
No compatibility between volumes for different triples
is required.

For each prescribed list Theorem~\ref{thm:join74}
now applies with $D_*=\kappa N$ independent of $m$.
It gives $D_Y(P_J)^2\ge c^3N/2048$.
The degrees $5$ and $j+5\le6j$ give $L=6$, hence
Hypothesis~\ref{hyp:dyad60} holds with
$\alpha=\sqrt{c^3/2048}$ since $0<c\le1$.
Theorem~\ref{thm:limit60} gives the asserted complete
ring as in Corollary~\ref{cor:join74}.
\end{proof}

This establishes the part of the grid
argument concerned with the choice of the
ring and the required tests over it.
Using this ring for specific coefficients
and their specializations is a further
step. The finite-field argument did not
presuppose any estimate for zeros or
automorphic functions.

\subsubsection{Comparison with a Euclidean valuation}

There is a different way to obtain an
explicit exponent conditional on an
assertion in the work of Alp\"oge,
Anonymous and Claude as presented in
\cite{LiuPlane}. We give the comparison
to specify the strength and direction of
the implication. Theorem~\ref{thm:cross96}
is independent of this hypothesis.

Place the four vertices at the corners of
a unit square in their cyclic order. Suppose
there is a real function $v$ on nonzero
rational four-index tensors of arbitrary
finite sizes which is additive under tensor
products, $v(A\otimes A')=v(A)+v(A')$, and
nonincreasing under local linear maps. Suppose further that
\[
 v(E_{ij}(2))=(\log 2)\,|x_i-x_j|,
 \qquad v(A+B)\le\max(v(A),v(B))+c_0
\]
for the Euclidean positions $x_i$, a fixed
$c_0\ge0$, and nonzero $A,B,A+B$. These
are consequences of the assertion in
\cite[Corollary~91.3, p.~714]{LiuPlane}.
Indeed the order on rational tensors uses
independent rational matrices at the four
vertices, unused indices are singletons by
the grouping rule, and the sum constant
is the value of the size-two diagonal on
all four vertices
\cite[\S32.2, pp.~197--198, Lemma~32.A]{LiuPlane}.
No comparison of exact and approximate
images is needed in the implication below.

\begin{proposition}\label{prop:price96}
Under these valuation assumptions one can
take $\gamma=\sqrt2-1$ in \eqref{eq:square85}.
\end{proposition}

\begin{proof}
Take an exact rational representation at
length $m$, and write
$W=\sum_i2^{(a_i+b_i)/2}$.
Repeat the grouping of tensor words
in Lemma~\ref{lem:field87} directly over
$\Q$, with $r$ copies. It represents
$C_{rm}$ by a sum of $O(r)$ local
images of $S(A',B')$ with
$A'+B'\le 2r\log_2 W+2$. The value of
a nonzero summand is at most
$2(A'+B')\log 2$ by monotonicity and
additivity. Here the value on a
singleton tensor is zero by tensoring
it with itself, and binary equality
tensors multiply to equality tensors
on words, up to local bijections.
All summands have the same external
index sizes. Add in a balanced binary
tree, disregarding zero partial sums.
At every node with nonzero value
there is at least one nonzero successor.
Induction gives an error at most $c_0$
times the tree depth, which is $O(\log(2r))$.
Hence
\[
 2\sqrt2\, rm\log 2=v(C_{rm})
     \le 2(2r\log_2 W+2)\log 2+O(\log(2r)).
\]
Division by $2r\log 2$ and passage to
the limit prove the proposition.
\end{proof}

\paperpart{One ring for all grid estimates}\label{part:onering}

\section{Coefficients and the grid in one ring}\label{sec:grp29}

\sectionopening{In this section, we construct the ring and the
representation used for the grid estimates.
Subsection~\ref{sec:spec97} embeds the matrix coefficients of
Section~\ref{sec:lifts} into a complete ring built from the ring of
Corollary~\ref{cor:ring96} (Proposition~\ref{prop:amp97}) and adds a
sequence of evaluation maps $b_l$ with controlled ranks
(Lemma~\ref{lem:generic97}). Subsection~\ref{sec:pack98} compresses
finite evaluation matrices by idempotents of small rank
(Lemmas~\ref{lem:pack98} and~\ref{lem:many98}).
Subsection~\ref{sec:base99} uses this to represent the original
sections with the correct lengths (Theorem~\ref{thm:base99}), and
Subsection~\ref{sec:many100} proves the point estimates and the rank
bounds for displaced copies in the same representation
(Theorem~\ref{thm:points100}, Proposition~\ref{prop:cost100}).}

\subsection{Putting the coefficients and the grid in one ring}
\label{sec:spec97}

\sectionopening{In this subsection, we show that the ring constructed
in Corollary~\ref{cor:ring96} can be used with the matrix coefficients
of Section~\ref{sec:lifts} (Proposition~\ref{prop:amp97}), and we add
evaluation maps $b_l$ whose ranks satisfy \eqref{eq:ev97}
(Lemma~\ref{lem:generic97}).}

We will first embed
the constants and the specializations
equivariantly on all of $\Omega$, and
later place the constants for the left
action on $\Omega_0$. The right action
will use a different embedding.

\begin{proposition}\label{prop:amp97}
Let $K=R_{\Q}^{\mathcal U}$ be the
matrix ring of \S\ref{sec:lifts}. There
is a complete ring $D_1$ satisfying the
assumptions of \S\ref{sec:reg39} and
Hypothesis~\ref{hyp:hard54} with an
equivariant unital rank-preserving
embedding $\iota:K\to D_1$.
One may also require Hypothesis~\ref{hyp:smooth43} in $D_1$.
More precisely, for $D_0$ from Corollary~\ref{cor:ring96}
there is a second equivariant unital rank-preserving embedding
$\jmath:D_0^{\mathcal U}\to D_1$ whose image commutes
with $\iota(K)$. For any finite rectangular matrices $X$ over
$D_0^{\mathcal U}$ and $Y$ over $K$ we have
\[
 \rank_{D_1}\big((\jmath(X_{ab})\iota(Y_{ij}))_{(a,i),(b,j)}\big)
       =\rank_{D_0^{\mathcal U}}(X)\,\rank_K(Y),
\]
where rank means the length of the image on columns.
No separation of supports is needed for this identity.
\end{proposition}

\begin{proof}
\proofstep{The ring $B_0$}
Take $D_0$ from Corollary~\ref{cor:ring96}.
For each finite $S\subset\Omega$ take
matrices over $D_0$ on the words
$\{0,1\}^S$, with rank given by the
length of the image divided by $2^{|S|}$.
Adjoin identity factors on new positions,
and let $B_0$ be the union in these
inclusions. The rank is compatible since
the image is repeated once for each new
word. The matrix ring is regular by
splitting the image and lifting it back
to the domain using Lemma~\ref{lem:split39}.
Rank is faithful because any nonzero entry
gives a positive length on a coordinate
projection of the image.
Images of sums are contained in sums of
images, the image of $XY$ lies in the
image of $X$ and is a quotient of the
image of $Y$, and orthogonal idempotents
give a direct sum. This proves the rank
axioms. Constants from $D_0$ enter as
scalar diagonal matrices and keep their
ranks. In particular the required matrix
units of every size persist.

\proofstep{Supports and rank multiplication}
A permutation acts by permuting the
tensor positions and acting on all the
entries. This respects the inclusions
and image lengths. The finite set of
positions of a presentation together
with a common countable support of its
entries supports the element. Suppose
two elements have disjoint countable
supports, possibly smaller than their
presentation supports. In each presentation
move the extra positions, including any
extra supports of entries, off both given
supports and off the extra positions used
for the other presentation. Namely use
two disjoint countably infinite sets off
the supports and extend the two injections
to permutations fixing the respective
given supports pointwise. This changes
neither element. Their product on the
union of their finite stages is now the
Kronecker product with pairwise commuting
entries across factors. Hence the two
elements commute.

To calculate the rank
choose generalized inverses of the two
matrices with disjoint supports across
the two systems, as in Lemma~\ref{lem:split39}.
The Kronecker product of the two image
projections then has the same image as
the Kronecker product of the matrices, by
factorization in both directions.
Equation~\eqref{eq:tens41} gives the
product of their image lengths, and
normalization by the product of the two
sizes proves rank multiplication.

\proofstep{Implementing permutations}
Suppose $g$ fixes a countable set $S_0$
pointwise. To implement its action on a
finite list, choose a common finite stage
$S$ for the list. The injection $S\to gS$ given by $g$
extends to a permutation of $S\cup gS$
fixing $S_0$ there, by matching the
remaining positions off $S_0$. Its rational
permutation matrix on words is an identity
factor on the positions in $S_0$. Thus it
is supported off $S_0$. On the finite list
of entries choose one implementing unit
of $D_0$ supported off $S_0$. Multiplying
the permutation matrix by this unit on
the diagonal implements $g$ on the whole
list. This verifies \S\ref{sec:reg39} for
$B_0$.

\proofstep{The ultrapower}
Now $D_1=B_0^{\mathcal U}$ has the same
properties by Lemma~\ref{lem:extend44}
and is complete by the diagonal Cauchy
sequence argument in \S\ref{sec:lifts},
which needs no completeness before this
countable ultrapower. The embedding of
$D_0$ by constants transfers
Hypothesis~\ref{hyp:hard54} by
Corollary~\ref{cor:transfer54}. Rational
matrices at each stage have their usual
normalized rank, by reducing them over
$\Q$ to coordinate projections. Thus
$R_\Q\to B_0$ is rank preserving and
equivariant. Taking its ultrapower gives
$\iota$.

\proofstep{The two commuting images}
The diagonal inclusion $D_0\to B_0$ commutes with all
rational matrices at every stage by centrality of $\Q$.
Its ultrapower gives $\jmath$ with the stated commutation.
For clarity, a matrix over a stage of size $s$ has image
length over $B_0$ equal to the image length of the expanded
matrix over $D_0$ divided by $s$. Indeed, split its image
over the stage into idempotent summands as after
Lemma~\ref{lem:split39}. The splitting maps expand to the same
identities over $D_0$, and each summand contributes $s$
times its stage rank by definition. Passage from the stage
to $B_0$ preserves the summand ranks.

Represent $X,Y$ by matrices $X_r,Y_r$ at each ultrafilter
index $r$, choosing a common stage of size $s_r$ for the
entries of $Y_r$. Over $\Q$ reduce the expanded $Y_r$ by
invertible row and column operations to the rectangular matrix
$\begin{pmatrix}I_{u_r}&0\\0&0\end{pmatrix}$ of ordinary rank $u_r$. Apply these operations
on the second indices of the mixed matrix. They commute with
the $D_0$ entries, so after reordering we obtain $u_r$ copies
of $X_r$ and zero rows and columns. Thus the mixed rank at
this index is
\[
             \rank_{D_0}(X_r)\,u_r/s_r .
\]
The second factor is the image length of $Y_r$ over $R_\Q$
by the same stage calculation. All three ultrapowers here
allow unrestricted sequences since a countable union of
countable supports is countable. Taking the limit by
Lemma~\ref{lem:extend44} gives the identity (for $R_\Q$
one needs only the matrix rank assertion, which also follows
by taking coordinate image projections and splitting them
into finitely many idempotent summands as above).

Finally $D_1$ is complete, the additional ring assumption of
\S\ref{sec:cell41}. Apply Theorem~\ref{thm:hard54} in $D_1$
with the transferred $K_0$. This proves the comparison for
all admissible lists in the enlarged ring, including lists
outside the original copy of $D_0$.
\end{proof}

\subsubsection{An ordered sequence of evaluations}

From now on let $K\subseteq F$ be as in
\S\S\ref{sec:lifts} and \ref{sec:prod36},
with the specialization property
\eqref{eq:spec44}. Assume an equivariant
embedding $\iota$ into $D_1$ as in
Proposition~\ref{prop:amp97}. This covers
$K=R_{\Q}^{\mathcal U}$ and
$F=R_{\Q(T)}^{\mathcal U}$ by
Proposition~\ref{prop:spec44}. In all
rings with the support assumptions denote
the two placements by $\epsilon,\omega$,
using $e_0,e_1$ on positions as in
\S\ref{sec:prod36}. An equivariant map
preserves supporting sets. Consequently
it commutes with both placements by
extending the injection on any countable
support to a permutation.

\begin{lemma}\label{lem:generic97}
There is a complete ring $D_2$ satisfying
\S\ref{sec:reg39} and
Hypothesis~\ref{hyp:hard54}, containing
$D_1$ by a rank-preserving equivariant
embedding, with unital rank-preserving
equivariant maps
\[
 b_l:F\longrightarrow D_2,\qquad
 b_l|_K=\iota,\qquad l=1,2,\ldots .
\]
For a finite $U\subset F$ let $a_j(U)$
denote the rank of the matrix of the first
$j$ rows $(b_l(f))_{f\in U}$, with
$a_0=0$. Selecting any other $j$ distinct
rows gives the same rank. The increments
are nonincreasing,
\[
 a_{j+1}(U)-a_j(U)\le a_j(U)-a_{j-1}(U)\qquad(j\ge1),
\]
and
\begin{align}
 a_j(U)&\le j E_j(U) &&(j\ge1),\nonumber\\
 E_L(U)&\le a_j(U)/L+a_{j+1}(U)-a_j(U)
                      &&(j\ge0,\ L>0).\label{eq:ev97}
\end{align}
More generally, for finite $T\subset F$ put
$A=U\cup T$ and $r_j=a_j(A)-a_j(T)$. Then
\[
 \begin{aligned}
 r_j&\le j E_j(U:T) &&(j\ge1),\\
 E_L(U:T)&\le r_j/L+a_{j+1}(A)-a_j(A)
                  &&(j\ge0,\ L>0).
 \end{aligned}
\]
The last increment is taken on the whole set $A$.
\end{lemma}

\begin{proof}
Use the ordered ultrafilter $\mathcal W$
of \S\ref{sec:points44} and put
$D_2=D_1^{[\mathcal W]}$. Apply
Lemma~\ref{lem:extend44} and
Corollary~\ref{cor:transfer54}. On tuples
of length at least $l$ take
\[
              b_l(f)=[\iota(s_{i_l}(f))]_{\mathcal W}
\]
with zero on the shorter tuples.
Representatives have a common countable
support for fixed $f$ by \eqref{eq:spec44}.
The ordered limit in one variable proves
all the map assertions, including
equivariance. By the same lemma on
matrix ranks the rank for $j$ rows is
the ordered limit in their increasing
order of the ranks over $K$. Permuting
selected rows preserves rank. In particular
submodularity applied to two sets of
$j$ rows intersecting in $j-1$ gives
$2a_j\ge a_{j+1}+a_{j-1}$.

\proofstep{Relative upper bound}
We prove the two relative statements, which give
\eqref{eq:ev97} for $T=\varnothing$.
Write $C(f)=(b_l(f))_{1\le l\le j}$ as a column and
$V_T$ for the right $D_2$-span of the columns of $T$.
Modulo $V_T$ the columns of $U$ span length $r_j$.
For $y\in F$ quotient further by the image of
$\bigoplus_{l=1}^j b_l(y)D_2$, losing at most $j\rho(y)$.
The map induced by $C$ is right $K$-linear via $\iota$
and kills $\langle T\rangle+yF$ since
$b_l(yf)=b_l(y)b_l(f)$. Order the elements of $U$.
If $f(1-a)$ for $a\in K$ lies in the preceding right
$K$-span plus $\langle T\rangle+yF$, the corresponding
column times $1-\iota(a)$ lies in the preceding right
$D_2$-span in this quotient. Since the ranks of $a$
and $\iota(a)$ agree, summing \eqref{eq:cyclicinc}
by Lemma~\ref{lem:adddim} gives
\[
 r_j\le j\rho(y)+d_K(\langle U\rangle:\langle T\rangle+yF).
\]
Take the infimum over $y$ using \eqref{eq:excess15}.

\proofstep{Relative lower bound}
Enumerate $A$ in a row $u$ with the elements of $T$ first.
Fix any $j$ specialization indices and let $M$ consist of
the corresponding rows $s_{i_l}(u)$ over $K$.
Write $M_T$ for its columns indexed by $T$.
Over $F$ the kernel of $M$ is a finitely generated
summand, so $u(\ker_F M)$ is a principal right ideal $yF$.
Projection onto the first $j$ coordinates of the stacked
image gives
\[
 \rho(y)=\rank_F\binom M u-\rank_K M,
\]
since extension from $K$ to $F$ preserves matrix rank.
On columns $x$ over $K$, the rule $Mx\mapsto ux\bmod yF$
is well defined by this choice of ideal. After quotienting
the target also by the image of $\langle T\rangle$, it
kills $\operatorname{im}_K M_T$. Its image is precisely
the image of $\langle U\rangle$ in the final quotient.
Thus for every $L>0$,
\[
 E_L(U:T)\le
 \frac{\rank_K M-\rank_K M_T}{L}
       +\rank_F\binom M u-\rank_K M .
\]
For $j=0$ the two matrix ranks over $K$ vanish and the
exceptional ideal is the right $F$-span of $A$.
The ideal may depend on the fixed indices. The left side
already takes the infimum over all ideals of this form
with arbitrary generator in $F$.

With $M$ still fixed, \eqref{eq:spec44} fixes its entries
in the ultrapower and preserves the rank of the stack.
Consequently \eqref{eq:fresh44} replaces the stacked rank
by the innermost limit of $\rank_K\binom M{s_i(u)}$.
Now take the ordered limits on the original $j$ indices.
The three ranks of $M,M_T$ and the stack give respectively
$a_j(A),a_j(T)$ and $a_{j+1}(A)$. This proves the claim
without interchanging limits or requiring any individual
$s_i$ to preserve multiplication.
\end{proof}

In particular summing \eqref{eq:ev97} gives
\begin{equation}\label{eq:sum97}
        E_L(U)\le (j^{-1}+L^{-1})a_j(U)
                  \qquad(j\ge1,\ L>0).
\end{equation}
This is useful even when the number of
rows varies before a second limit. There
is no error depending on $U$ or $j$.

\subsection{Compressing a finite evaluation matrix}
\label{sec:pack98}

\sectionopening{In this subsection, we fix the ring $D_2$ and the maps
$b_l$ of Lemma~\ref{lem:generic97} and compress finite evaluation
matrices by idempotents of small rank (Lemma~\ref{lem:pack98}).
Lemma~\ref{lem:many98} gives the ranks of displaced copies of the
resulting coefficient map. Both lemmas are used in
Subsections~\ref{sec:base99} and~\ref{sec:many100}.}

We will
represent the sections of many different
polytopes at once. The sizes of the
matrices of values can tend to infinity
while each polytope must eventually be
detected by a fixed finite projection.
The next lemma carries out the compression
before taking limits. It also controls the
effect of a small exceptional right ideal,
even when the number of generators of the
sections grows.

Use two placements as in \S\ref{sec:spec97}.
Write $i$ for the initial segment of a position
given by placement by $e_i$,
and $ij$ for $e_i e_j$. Let $g$ be the
permutation of $\Omega$ given by replacing
initial segments and keeping the argument unchanged,
\[
             00\longmapsto0,\qquad
             01\longmapsto10,\qquad
              1\longmapsto11 .
\]
They partition both the source and target.
For a positive integer $n$ put
\[
 L(x)=\epsilon(x)\omega(\iota(p_n))
     \quad(x\in D_2),\qquad C_n=\omega(p_n)\in K
\]
with the idempotent of \eqref{eq:matrix15}.
Thus $L$ is additive and multiplicative
and $\rho(L(x))=\rho(x)/n$ by disjointness.
It has idempotent value at one. We have
\begin{align}
 g\cdot b_l(C_n\epsilon\omega(s))
    &=\omega(L(b_l(s))),\label{eq:regroup98}\\
 g\cdot b_l(\epsilon^2(s))
    &=\epsilon(b_l(s))\qquad(s\in F).\nonumber
\end{align}
Indeed $b_l$ commutes with both placements,
agrees with $\iota$ on $K$, and $g$ acts
as stated on each placement, by extension
on supports.

\begin{lemma}\label{lem:pack98}
Let $N\ge n$, let $I$ be a finite set of
indices and, for each $t\in I$, give a
finite $U_t\subset F$ and a positive
integer $d_t$. Assume
\begin{equation}\label{eq:alloc98}
 \sum_{t\in I}\frac1{d_t}\le1,\qquad
 \sum_{t\in I}\frac{a_N(U_t)}{n d_t}\le1 .
\end{equation}
There are pairwise orthogonal idempotents
$e_1,\ldots,e_N$ summing to one in $D_2$
with $\rho(e_l)\le1/n$, and elements
$A_{tkl}=e_l A_{tkl}$ for $1\le k\le d_t$
and $1\le l\le N$. They have the following
properties. Write
\begin{align}
 F_{tk}(z)&=\sum_{l=1}^N\omega(A_{tkl})(g\cdot b_l(z)),
                 \quad F_t=(F_{tk})_{k=1}^{d_t},\label{eq:f98}\\
 \pi_{n,N}(a)&=\sum_{l=1}^N\omega(e_l)\epsilon(b_l(a)),
 \qquad \psi(c)=g\cdot\iota(c)
                  \quad (a,z\in F,\ c\in K).\nonumber
\end{align}
Both $\pi_{n,N}$ and $\psi$ are unital
rank-preserving homomorphisms. The maps
$F_{tk}$ are additive and satisfy
\begin{equation}\label{eq:act98}
 F_{tk}(\epsilon^2(a)zc)
       =\pi_{n,N}(a) F_{tk}(z)\psi(c).
\end{equation}
For each $t$, the right $D_2$-span of
\[
           F_t(C_n\epsilon\omega(s))\qquad (s\in U_t)
\]
has length exactly $a_N(U_t)/n$.
For each $w\in F$, each $t,k$ and
$0\le M\le N$, there is a principal
right ideal $Y$ of $D_2$ with
\begin{equation}\label{eq:tail98}
 F_{tk}(wF)\subseteq Y,\qquad
 \ell Y\le M\rho(w)+\frac{a_N(U_t)-a_M(U_t)}n .
\end{equation}
In fact for each $t,w$ one admissible submodule
$Y_t(w)\subseteq D_2^{d_t}$ contains $F_t(wF)$ and satisfies
\[
 \ell Y_t(w)\le
 \sum_{l=1}^N\min\left\{\rho(w),
          \frac{a_l(U_t)-a_{l-1}(U_t)}n\right\}
 =\min_{0\le M\le N}
       \left(M\rho(w)+\frac{a_N(U_t)-a_M(U_t)}n\right).
\]
Its $k$-th projection serves as $Y$ for all $M$ and all
right multiples of $w$.
All conclusions still hold if \eqref{eq:alloc98} is replaced by
\[
 \sum_{l=1}^N\max_{t\in I}
       \frac{a_l(U_t)-a_{l-1}(U_t)}{nd_t}\le1
\]
with empty maxima interpreted as zero.
\end{lemma}

\begin{proof}
\proofstep{The idempotents $e_l$}
Write $Z_t$ for the right span of the
columns $(b_l(s))_{l=1}^N$, $s\in U_t$.
Those vectors in $Z_t$ whose entries before
$l$ vanish give in coordinate $l$ a principal
right ideal $x_{tl}D_2$ with $x_{tl}$
idempotent by Lemma~\ref{lem:split39}.
It is the kernel contribution on projecting
from the first $l$ entries to the first
$l-1$. Thus
\[
 \rho(x_{tl})=a_l(U_t)-a_{l-1}(U_t).
\]
Take a vector of $Z_t$ with those zero
entries and with $l$-th entry $x_{tl}$.
Put $X_{tl}=L(x_{tl})$, also idempotent.
For each $l$ the inclusions for different $t$ may reuse
the same target, since each has its own retraction. Put
\[
 w_l=\max_{t\in I}\frac{\rho(X_{tl})}{d_t},\qquad
 W=\sum_l w_l .
\]
We have $0\le w_l\le1/n$ since $x_{tl}$ is idempotent.
The weaker hypothesis gives $W\le1$, and follows from
\eqref{eq:alloc98} by bounding each maximum by the sum
and telescoping. If $W=1$ take $r_l=w_l$. Otherwise put
\[
 r_l=w_l+\frac{1-W}{N/n-W}(1/n-w_l).
\]
Since $N\ge n$, the fraction lies in $[0,1]$, so
$w_l\le r_l\le1/n$ and $\sum_l r_l=1$.
Choose a direct sum of admissible modules
of these lengths, identify it with $D_2$
by Lemma~\ref{lem:equal41}, and take its
projections $e_l$.

\proofstep{The coefficients $A_{tkl}$}
Since $d_t r_l\ge\rho(X_{tl})$, the
module $X_{tl}D_2$ embeds as a summand
of $(e_lD_2)^{d_t}$ by the same lemma,
adjoining a module of the remaining
length. Its inclusion and retraction
give entries $A_{tkl}$ and $B_{tlk}$ with
\begin{equation}\label{eq:decoder98}
 A_{tkl}=e_l A_{tkl}X_{tl},\qquad
 B_{tlk}=B_{tlk}e_l,\qquad
       \sum_{k=1}^{d_t}B_{tlk} A_{tkl}=X_{tl}.
\end{equation}
Indeed extend the two maps by the respective
projections. This gives
$\rho(A_{tkl})\le \rho(X_{tl})$.

\proofstep{Simultaneous control of right multiples}
For fixed $t,w$ let $Y_t(w)$ be the right span of the $N$
columns
\[
       (\omega(A_{tkl}))_{k=1}^{d_t}\,(g\cdot b_l(w)).
\]
Indeed $F_t(wz)$ is their sum with respective right
coefficients $g\cdot b_l(z)$. Each column factors through
$g\cdot b_l(w)$ and, by \eqref{eq:decoder98}, also through
$\omega(X_{tl})$ in the sense that its image is contained
in the image of $(\omega(A_{tkl}))_k\omega(X_{tl})$.
Its cyclic span thus has length at most
$\min\{\rho(w),\rho(X_{tl})\}$.
Add these bounds. The numbers $\rho(X_{tl})$ are
nonincreasing in $l$ by Lemma~\ref{lem:generic97}.
Hence the smaller term is $\rho(w)$ on an initial segment
and $\rho(X_{tl})$ thereafter, allowing either segment
to be empty. Telescoping gives the stated minimum.
Coordinate projection cannot increase length and gives
a finitely generated, hence principal, right ideal,
proving \eqref{eq:tail98}.

\proofstep{Homomorphisms}
The orthogonal idempotents $\omega(e_l)$
commute with all the $\epsilon$-images.
Thus $\pi_{n,N}$ is a unital homomorphism.
On the summand $\omega(e_l)D_2$ its
image for a given $a$ has length
$\rho(e_l)\rho(a)$ by disjointness.
Adding the lengths gives rank preservation.
The assertions for $\psi$ follow at once.
The support identities for $A_{tkl}$
in \eqref{eq:decoder98} and the second
identity of \eqref{eq:regroup98} give
\eqref{eq:act98} term by term.

\proofstep{Upper bound for the length}
For the length assertion first apply
$\omega L$ entrywise to the original
matrix of columns defining $Z_t$.
This divides its rank by $n$. Indeed
the factorizations through a diagonal
matrix of idempotents in the proof of
Lemma~\ref{lem:extend44} persist, even
though $\omega L$ need not be unital,
since each equality expresses one
matrix as a product through the other.
Each diagonal rank is divided by $n$.
By \eqref{eq:regroup98} the matrix of
new columns is obtained from this one
by left multiplication by
$(\omega(A_{tkl}))_{k,l}$. This proves
the upper bound.

\proofstep{Lower bound for the length}
For the lower bound multiply further by
$(\omega(B_{tlk}))_{l,k}$. By orthogonality
and \eqref{eq:decoder98}, the combined
left multiplication is the diagonal matrix
with diagonal $\omega(X_{tl})$.
Apply $\omega L$ to the chosen vectors
of $Z_t$ and then this diagonal matrix.
The results are in the span of the
decoded columns, by applying $\omega L$
to the original right coefficients. For
each $l$ the corresponding vector has
zeros before $l$ and entry
$\omega(X_{tl})^2=\omega(X_{tl})$ at $l$.
Projecting the decoded image successively
to the first $l$ coordinates therefore
gives increments at least $\rho(X_{tl})$.
Their sum is $a_N(U_t)/n$. Decoding
cannot increase length, proving equality
throughout.
\end{proof}

\subsubsection{Several displaced copies of the coefficient map}

We give a second application of the
small ranks of the $e_l$. We say that a
matrix or submodule is supported in
$\Omega_i$ if it has some countable
support there, in the sense of
\S\ref{sec:reg39}.

\begin{lemma}\label{lem:many98}
Let $\sigma_1,\ldots,\sigma_h$ be
permutations fixing $\Omega_0$ pointwise
and carrying a common countable support
in $\Omega_1$ of the $\omega(e_l)$ to
pairwise disjoint sets. Let $U\subset F$
be finite. Form the $h$-row matrix
\[
       M=(\sigma_j\cdot\pi_{n,N}(f))_{1\le j\le h,\,f\in U}.
\]
For $h\ge1$ put $p_l=\rho(e_l)$ and $p_*=\max_l p_l$.
If $X\subseteq D_2$ is an admissible
right ideal supported in $\Omega_1$, then
\begin{equation}\label{eq:many98}
 \ell M(X^U)\ \ge\
 a_h(U)\left(\ell X-\frac{h-1}{2}p_*\right),
 \qquad p_*\le 1/n .
\end{equation}
More precisely, for $\alpha\in\{1,\ldots,N\}^h$ let
$d(\alpha)$ count its distinct indices and put
$p_\alpha=\prod_j p_{\alpha_j}$. For $0\le x\le1$,
\[
 \min_{\ell X=x}\ell M(X^U)
   =\min_{\substack{0\le z_\alpha\le p_\alpha\\
                     \sum_\alpha z_\alpha=x}}
        \sum_\alpha a_{d(\alpha)}(U)z_\alpha ,
\]
where $X$ ranges over the indicated right ideals.
For $X=D_2$ the image has length
$\sum_\alpha p_\alpha a_{d(\alpha)}(U)\le a_h(U)$.
\end{lemma}

\begin{proof}
Write $P_{jl}=\sigma_j\cdot\omega(e_l)$.
For tuples $\alpha\in\{1,\ldots,N\}^h$ put
$P_\alpha=\prod_{j=1}^h P_{j,\alpha_j}$.
Factors in distinct rows commute. Thus
\[
 P_\alpha^2=P_\alpha,\quad
 P_\alpha P_\beta=0\quad(\alpha\ne\beta),\quad
 \sum_\alpha P_\alpha=\prod_{j=1}^h\left(\sum_lP_{jl}\right)=1 .
\]
We have
\[
 \rho(P_\alpha)=\prod_j\rho(e_{\alpha_j}),
 \qquad P_\alpha M=M_\alpha P_\alpha,
 \qquad M_\alpha=(\epsilon(b_{\alpha_j}(f)))_{j,f}.
\]
The actions of $P_\alpha$ on either side
are diagonal. The first identity uses
disjointness between rows and the second
uses commutation with the even entries.

Order the tuples arbitrarily and put
\[
  X_\alpha=P_\alpha\left(
           X\cap\bigcap_{\beta<\alpha}\ker P_\beta\right).
\]
These are admissible and supported in
$\Omega_1$, since the auxiliary choices
in Lemma~\ref{lem:split39} may be moved
into countably many extra positions in
$\Omega_1$ by a permutation fixing the
data. They have lengths summing to
$\ell X$, by successive projections
and $\sum_\alpha P_\alpha=1$.
In general $P_\alpha$ need not preserve
$X$. Apply the same filtration to
$M(X^U)$. At step $\alpha$ the projected
image of the residual kernel contains
$M_\alpha(X_\alpha^U)$. Indeed, lift each entry in
$X_\alpha$ to an element of $X$ killed by every earlier
projection. The intertwining identities show that the
image of the lifted column has all earlier projections
zero and the required $\alpha$-projection.
Choose an idempotent generating $X_\alpha$ supported
in $\Omega_1$, moving any extra positions as above.
It commutes with the entries of $M_\alpha$, supported
in $\Omega_0$. Thus $M_\alpha(X_\alpha^U)$ is the image
of $M_\alpha$ tensored with this idempotent and has length
$\rank(M_\alpha)\ell X_\alpha$ by \eqref{eq:tens41}.
Deleting duplicate rows preserves rank, so
Lemma~\ref{lem:generic97} gives
$\rank(M_\alpha)=a_{d(\alpha)}(U)$.
Since $X_\alpha\subseteq P_\alpha D_2$, the lengths
$z_\alpha=\ell X_\alpha$ satisfy all the constraints.
Summing proves the lower bound in the minimum formula.

\proofstep{Attainment}
The constraints are feasible since $z_\alpha=xp_\alpha$
works, and the feasible set is compact. In fact any feasible
choice is attained. By Lemma~\ref{lem:equal41}, split
$P_\alpha D_2$ into summands of lengths $z_\alpha$ and
$p_\alpha-z_\alpha$. The projection onto the first summand,
extended by zero on $(1-P_\alpha)D_2$, is given by an
idempotent $Q_\alpha=P_\alpha Q_\alpha P_\alpha$.
Move all extra positions of these finitely many idempotents
into $\Omega_1$ by a permutation fixing a common countable
support there of the $P_\alpha$. This preserves the corner
identities and ranks. Take $X=\bigoplus_\alpha Q_\alpha D_2$.
Now the projections split $X$, and the intertwining identities
split its image into the direct sum of
$M_\alpha((Q_\alpha D_2)^U)$ in the respective target
summands. The same tensor calculation gives equality.
Taking every $Q_\alpha=P_\alpha$ gives the full-module formula.

\proofstep{Estimate of repeated indices}
By the nonincreasing increments in Lemma~\ref{lem:generic97},
$a_d(U)\ge(d/h)a_h(U)$ for $1\le d\le h$. Thus the deficit
from $x a_h(U)$ is at most
\[
 \frac{a_h(U)}h\sum_\alpha (h-d(\alpha))p_\alpha
 =\frac{a_h(U)}h
      \left(h-\sum_l(1-(1-p_l)^h)\right).
\]
Indeed under the product probabilities $p_\alpha$ the
probability that $l$ occurs is $1-(1-p_l)^h$.
Each occurrence after the first gives at least one matching
pair, so the expected number of such occurrences is at most
$\binom h2\sum_l p_l^2\le\binom h2 p_*$.
This proves \eqref{eq:many98} by Lemma~\ref{lem:pack98}.
\end{proof}

\subsection{A representation of the original sections}
\label{sec:base99}

\sectionopening{In this subsection, we use Lemma~\ref{lem:pack98} to
construct a semilinear map $\Phi$ on the module $M$ with values in a
complete ring $D_3$ which preserves dimensions on the submodules of
$V(tB)$ (Theorem~\ref{thm:base99}). This addresses
\eqref{eq:pieces34} and \eqref{eq:act34}; the point estimates for the
same representation are proved in Subsection~\ref{sec:many100}.}

We work on the original point
space $E$, before adjoining the Laurent
variables or passing to a corner. We
retain the assumptions on the rings
and specializations in
\S\ref{sec:spec97}. Use the objects
$E,B,x,G_i,B_i,\kappa_i$ and the model
of \S\ref{sec:lifts}, with
\eqref{eq:stable15}. No estimate
\eqref{eq:narrow15} is needed for the
next construction. Recall that the
ambient right module $M$ uses the
coefficient ring $R=K^{\mathcal D}$
and that $\mathcal A=F^{\mathcal U}$
acts on the left by $\epsilon^2$ on
representatives.

\Needspace{5\baselineskip}
\begin{theorem}\label{thm:base99}
There is a complete ring $D_3$ satisfying
\S\ref{sec:reg39} and
Hypothesis~\ref{hyp:hard54}, with unital
rank-preserving maps $\pi:\mathcal A\to D_3$
and $\Psi:R\to D_3$, and an additive map
$\Phi:M\to D_3^{\mathbb N}$ satisfying
\begin{equation}\label{eq:semi99}
       \Phi(azc)=\pi(a)\Phi(z)\Psi(c).
\end{equation}
For $Z\subseteq M$ a right submodule,
let $\Gamma(Z)$ be the right $D_3$-span
of $\Phi(Z)$. For each positive integer
$t$ there is a finite initial projection
injective on $\Gamma(V(tB))$, and
\begin{equation}\label{eq:all99}
     \dim_{D_3}\Gamma(Z)=\dim_R Z
              \quad\text{for every }Z\subseteq V(tB).
\end{equation}
In fact $V(tB)$ is finitely generated projective. For every
such $Z$ the natural map
\[
 Z\otimes_{R,\Psi}D_3\longrightarrow\Gamma(Z),
 \qquad z\otimes c\longmapsto\Phi(z)c
\]
is an isomorphism. Inside $V(tB)$ the operation $\Gamma$
preserves finite sums and intersections.
In particular $W_0(P)=\Gamma(M(P))$ is
a finitely generated submodule with
\begin{align}
 \ell W_0(P)&=\rank M(P),\nonumber\\
 \pi(a)W_0(P)&\subseteq W_0(Q)
  \qquad (a\in\mathcal A(D),\ D+P\subseteq Q).
                                \label{eq:base99}
\end{align}
There is a common countable support
$S_*\subset\Omega_1$ for generating
lists of all $W_0(P)$. For $f\in F$
supported on $T$, $r(f)=\pi(j f)$
is supported on $S_*\cup e_0(T)$ and
$\widehat\sigma\cdot r(f)=r(\sigma\cdot f)$
for each permutation $\sigma$, with
$\widehat\sigma$ as in \S\ref{sec:reg39}.
For $f\in K$ the support $e_0(T)$ alone
suffices.

If \eqref{eq:polyup15}--\eqref{eq:polylow15}
hold under the hypotheses of
Corollary~\ref{cor:polytopes15}, the
pieces $W_0(P)$ have lengths $v(P)$ and
satisfy the convex-union exactness of
\eqref{eq:polyexact}.
\end{theorem}

\begin{proof}
\proofstep{The ring $D_3$ and the parameters}
Write $q=(m,i)$ for the pair index, with
the inner limit in $i$. Use
$D_3=D_2^{\mathcal D}$ and identify $D_2$
with its constant image. Apply
Lemma~\ref{lem:extend44} and
Corollary~\ref{cor:transfer54} to obtain
the ring properties. In what follows $n$
and $N$ depend on $q$. Put
\[
   n=\kappa_i,\quad N=n(m+1),\quad
   U_{ti}=\mathcal S_i(tB),\quad
   c_{ti}(j)=a_j(U_{ti}).
\]

\proofstep{Choice of rows}
For fixed $t,m$ we have
\begin{equation}\label{eq:ball99}
 \left(\frac1{m+1}+\frac1{v_t}\right)^{-1}
 \ \le\ \lim_{i\to\mathcal U}\frac{c_{ti}(N)}{n}
 \ \le\ \min(m+1,v_t).
\end{equation}
The upper bound follows from
$c_{ti}(N)\le N E_N(U_{ti})$ and
\eqref{eq:stable15} at $L=m+1$.
For the lower bound apply
\eqref{eq:sum97} with $j=N$ and
$L=nv_t$. The left side there tends
to one by \eqref{eq:stable15}. Thus
$c_{ti}(N)/n$ tends to $v_t$ along
$\mathcal D$. This last assertion is
convergence along the filter, without
any global boundedness requirement on
all pairs. Each inner limit in
\eqref{eq:ball99} is of a bounded
sequence for its fixed $m$.

Choose integers $d_t>2^t(v_t+1)$,
$t=1,2,\ldots$. At $q$ take the set
of $t\le m$ with $c_{ti}(N)/n\le v_t+1$.
It satisfies \eqref{eq:alloc98}, and each
fixed $t$ belongs to it on a large set.
Use Lemma~\ref{lem:pack98} on this finite
set, with $U_t=U_{ti}$, extending by
zero coefficients for omitted $t$.
Denote the resulting maps by $F_{qtk}$
and $\pi_q$ and the idempotents by
$e_{ql}$. The map $\psi$ is independent
of all choices.

\proofstep{A quantitative bound for a whole block}
Fix $t$ and write $F_{qt}=(F_{qtk})_{k=1}^{d_t}$.
For any finite $S\subset F$ denote the length of the
right $D_2$-span of $F_{qt}(S)$ by $H_q(S)$.
For $n\le J\le N$ we claim
\[
 H_q(S)\le J E_J(S)+\frac{c_{ti}(N)-c_{ti}(J)}n .
\]
This is automatic for omitted $t$. Otherwise, for $y\in F$
quotient by the submodule in Lemma~\ref{lem:pack98}
containing $F_{qt}(yF)$, using cutoff $J$. The map to the
quotient is right $K$-linear via $\psi$ by \eqref{eq:act98}.
For any element $s$ of an ordered list of $S$, a correction
$a\in K$ with $s(1-a)$ in the preceding right $K$-span
plus $yF$ gives the correction $\psi(a)$ of the same rank
on its image. By \eqref{eq:cyclicinc} and Lemma~\ref{lem:adddim}
the quotient span has length at most
$d_K(\langle S\rangle:yF)$. Adding back the weight of the
submodule and taking the infimum over $y$ proves the claim.
In particular $J E_J(S)\le (J/n)n E_n(S)$.

For fixed real $b\ge1$ take $J=\lceil bn\rceil$ on the
large set $m+1\ge b$. For $nv_t\ge1$ the second inequality
of \eqref{eq:ev97} gives
\[
 c_{ti}(j+1)\ge (1-1/(nv_t))c_{ti}(j)+E_{nv_t}(U_{ti}).
\]
Iteration from zero and $1-x\le e^{-x}$ give
\[
 \frac{c_{ti}(J)}n\ge
    v_t(1-e^{-b/v_t}) E_{nv_t}(U_{ti}).
\]
By \eqref{eq:stable15} at the fixed parameter $v_t$ the last
excess tends to one in the inner limit. Thus for any family
of finite sets $S_q$ with $n E_n(S_q)\to u<\infty$ along
$\mathcal D$ we have
\[
 \lim_{q\to\mathcal D} H_q(S_q)\le b u+v_t e^{-b/v_t}.
\]
Indeed $H_q(S_q)\le d_t$, $J/n\to b$, and
$c_{ti}(N)/n\to v_t$ by \eqref{eq:ball99}.
There is no bound on the number of columns required here.
For $u=0$ let $b$ tend to infinity after taking the limit.
For $0<u\le e^{-1/v_t}$ choosing $b=v_t\log(1/u)$ gives
the bound $v_t u(1+\log(1/u))$.

\proofstep{Passage to the quotient}
Use coordinates $(t,k)$ with
$1\le k\le d_t$ in increasing order of
$t$, then of $k$. Define
\begin{align}
  \pi([a_m])&=[\pi_q(a_m)]_{\mathcal D},
       &\Psi([c_q])&=[\psi(c_q)]_{\mathcal D},\nonumber\\
  \Phi([z_q])_{tk}&=[F_{qtk}(C_n z_q)]_{\mathcal D}.
                                               \label{eq:phi99}
\end{align}
The first two are well-defined unital
rank-preserving homomorphisms, since
the first projection of $\mathcal D$
has ultrafilter $\mathcal U$. For the last map take a representative of zero.
Then $S_q=\{C_n z_q\}$ satisfies $n E_n(S_q)=\nu_n(z_q)\to0$.
The block bound gives $H_q(S_q)\to0$ for each fixed $t$.
Each coordinate rank is at most this length by projection.
Thus the map descends. Additivity is
immediate and \eqref{eq:semi99} follows
from \eqref{eq:act98} because $C_n$
commutes with $\epsilon^2(F)$.

\proofstep{The lower bound on one block of rows}
Fix $t$ and project onto its $d_t$ rows,
writing $\Phi_t$ for this component.
By Lemma~\ref{lem:compdim} and invariance
under $\omega$, the module $V(tB)$ has
rank $v_t$ and a fixed finite list of
generators represented by $z_{ai}$,
independent of $m$. Apply \eqref{eq:fingen15}
with $S_i=\omega U_{ti}$. For every $s\in U_{ti}$
and almost all $i$ we have
\[
 C_n\epsilon\omega(s)\in
       \sum_a C_n z_{ai}K + C_n\epsilon(y_i)F,
       \qquad \rho(y_i)\longrightarrow 0 .
\]
The choices here work simultaneously for
all $s\in U_{ti}$. For the last ideal take
$w_q=C_n\epsilon(y_i)$, so that
$n\rho(w_q)=\rho(y_i)$. The whole image
$F_{qt}(w_q F)$ lies in an admissible submodule of length
$o_{\mathcal D}(1)$. Indeed, by Lemma~\ref{lem:pack98}
its containing submodule has length at most
$J\rho(w_q)+(c_{ti}(N)-c_{ti}(J))/n$ for every cutoff $J$.
Taking $J=\lceil bn\rceil$ as above gives limiting upper
bound $v_t e^{-b/v_t}$ for every fixed $b\ge1$.
For omitted $t$ take the zero submodule.

Thus by right semilinearity and
Lemma~\ref{lem:pack98} the matrix
\[
       (F_{qtk}(C_nz_{ai}))_{k,a}
\]
has rank at least $c_{ti}(N)/n-o_{\mathcal D}(1)$
on the large set where $t$ is included.
Passing to the limit by Lemma~\ref{lem:extend44}
and \eqref{eq:ball99} proves that the
$D_3$-span of $\Phi_t(V(tB))$ has length
at least $v_t$. It is important that we
have passed to the limit for a matrix of
fixed size. The original columns indexed
by $s$ had no such bound.

\proofstep{Upper bounds and detection}
For $Y\subset Z\subseteq M$ we have
\[
 \dim_{D_3}(\Gamma(Z)/\Gamma(Y))
                          \le \dim_R(Z/Y),
\]
and likewise after any fixed projection.
Indeed the successive corrections of
\eqref{eq:cyclicinc} for a finite list
modulo $Y$ map by $\Psi$ to corrections
of the same ranks, by \eqref{eq:semi99}.
Take suprema, noting that each finite
list in the span uses only finitely many
original images.

With $Z=V(tB)$ and $Y=0$
this proves equality both before and
after projection to the $t$-block.
The kernel of that projection has length
zero. Any nonzero vector in $D_3^{\mathbb N}$
has a coordinate generating a right
ideal of positive length and therefore
has positive cyclic length. The projection
is injective, and so is the initial
projection ending at that block.
Using the relative inequality for
$Z\subseteq V(tB)$ and the quotient
$V(tB)/Z$ forces equality for both,
proving \eqref{eq:all99}.

\proofstep{Saturation and finite generation}
Let $V=V(tB)$ and take a surjection $R^a\to V$ as above.
For any saturated $Z\subseteq V$ let $Y$ denote its inverse
image. Saturation here means that a vector of zero relative
dimension belongs to the submodule. If $x\in R^a$ has zero
relative dimension modulo $Y$, each correction in
\eqref{eq:cyclicinc} also works for its image modulo $Z$,
so $x\in Y$. The ring $R$ is complete by the countable
ultrapower argument in \S\ref{sec:lifts}, using the outer
index in the diagonal choice.

Choose increasing finitely generated
$Y_j\subset Y$ with lengths tending to
$\dim_R Y$, by the definition using
finite lists. Choose projections $P_j$
onto them, with
$P_jP_k=P_kP_j=P_j$ for $k\ge j$.
Indeed if $Q$ projects onto $Y_{j+1}$,
take $P_{j+1}=P_j+(1-P_j)Q$, which
fixes $Y_{j+1}$ and maps into it.
The rank of $P_k-P_j$ is then
$\dim_R Y_k-\dim_R Y_j$.
The matrices are entrywise Cauchy
and tend to an idempotent $P_\infty$,
also in matrix rank since that rank is
at most the sum of the entry ranks.
Its image contains each $Y_j$ and is
contained in $Y$ by saturation, because
its length relative to $Y$ is bounded
by the rank of $P_\infty-P_j$ for every
$j$. The lengths of its image and $Y$
are equal. Thus $(1-P_\infty)Y$ has
length zero and vanishes by coordinate
faithfulness. Thus $Y$ is a summand of $R^a$.
Apply this first to $Z=0$, saturated by the empty sum in
Lemma~\ref{lem:sat15}. This identifies $V$ with a summand
of $R^a$. Every saturated $Z$ in $V$ is now a summand too,
since $V/Z\simeq R^a/Y$ is projective.
For any polytope $P$ choose $t$ so large that $P+B\subseteq tB$.
Then $M(P)\subseteq V$ is saturated by the same lemma,
hence finitely generated. Its generators map to generators
of $W_0(P)$ over $D_3$ by \eqref{eq:semi99}.

\proofstep{Extension of scalars}
Write $V$ as the image of an idempotent on $R^a$.
Extending its splitting via $\Psi$ identifies
$V\otimes_{R,\Psi}D_3$ with the image of the mapped idempotent.
This has length $\dim_R V$ by the rank calculation following
Lemma~\ref{lem:split39}. The displayed tensor map for $V$
is well defined by \eqref{eq:semi99} and surjective by definition.
By \eqref{eq:all99} its kernel has zero length and therefore
vanishes inside the finite free module.
For arbitrary $Z\subseteq V$, any element of the kernel for
$Z$ is represented by a finite sum $\sum_i z_i\otimes c_i$.
The right span of the $z_i$ is a summand of $V$ by
Lemma~\ref{lem:split39} applied in $R^a$, restricting the
retraction to $V$. Its tensor product thus injects into the
one for $V$. The sum is already zero in this smaller tensor
product, hence zero for $Z$.

Sums are preserved by additivity. For submodules $Z,Z'\subseteq V$
the sequence
\[
 Z\cap Z'\longrightarrow Z\oplus Z'\longrightarrow Z+Z'
       \longrightarrow0,\qquad
 z\longmapsto(z,-z),\quad (u,v)\longmapsto u+v
\]
remains exact at the middle and right after tensoring.
Indeed the last module is the quotient by the displayed
relations, and the defining balanced bilinear maps out of
that quotient are exactly those killing the relations.
Via the three tensor identifications, any pair $(w,-w)$
with $w\in\Gamma(Z)\cap\Gamma(Z')$ therefore comes from
$\Gamma(Z\cap Z')$. This proves the intersection assertion.

\proofstep{The actions and supports}
The action inclusion of \eqref{eq:base99}
follows by \eqref{eq:semi99} and the
definition of $\mathcal A(D)$. All
$\omega(e_{ql})$ and $\omega(A_{tkl})$
with their dependence on $q$ have a
common countable support in $\Omega_1$.
Enlarge it there to a set $S$ supporting
also the elements $g\cdot C_n$ and
$g\cdot\epsilon\omega(s)$ for all $n$,
all $i$ and $s\in B_i$. Indeed their
initial segments are $11$ and $10$, respectively.
The same support works for
$s\in\mathcal S_i(P)$ since $x(v)$ is
fixed by permutations and both placements.
The formula for $\pi$ now gives the
support and equivariance of $r$, using
equivariance of the $b_l$. For
$f\in K$ we get exactly
$r(f)=\epsilon(\iota(f))$ because
$\sum_l e_{ql}=1$.

Let $\sigma$ be any permutation fixing
$S$ pointwise and put $\tau=g^{-1}\sigma g$.
Then $\tau$ fixes the $C_n$ and all
$\epsilon\omega(\mathcal S_i(P))$
pointwise. The induced coordinatewise
action of $\tau$ preserves $\nu_n$ and
the defining spans of $V(P)$, hence
preserves $M(P)$ setwise. By
\eqref{eq:f98} and equivariance of $b_l$
we have $\sigma\cdot\Phi(z)=\Phi(\tau\cdot z)$.
Thus $\sigma$ preserves $W_0(P)$ setwise.
Choose one countably infinite subset
of $\Omega_1\setminus S$ and add it to
$S$ to form $S_*$. For each $P$ move
the extra supports of its finite generator
list into that subset by a permutation
fixing $S$. This is possible since the
sequences have countably many entries.
The images are still generators of
$W_0(P)$, giving the same support $S_*$
for all $P$.

\proofstep{Convex unions}
Finally the span operation preserves sums
and inclusions. For a convex union $P\cup Q$,
under the last hypotheses of the theorem,
apply Corollary~\ref{cor:polytopes15}.
Choose $t$ with $(P\cup Q)+B\subseteq tB$.
The sum and intersection identities for $M(P),M(Q)$
in $V(tB)$ pass to their images by the preceding argument.
This proves the asserted exactness, and \eqref{eq:all99}
transfers the lengths $v(P)$.
\end{proof}

\subsection{Point estimates for the same representation}
\label{sec:many100}

\sectionopening{In this subsection, we show that the points $p_l$ give
\eqref{eq:points42}, \eqref{eq:kernel39} and the grid estimate in the
representation of Theorem~\ref{thm:base99}, and we compute the ranks of
displaced copies (Theorem~\ref{thm:points100}).
Proposition~\ref{prop:cost100} extends the lower bound to the case
where a submodule of coefficients of small codimension is used.}

The representation in Theorem~\ref{thm:base99}
uses many evaluations of different sizes.
We show that the original ordered points
still give both estimates in this
representation. We also compute the ranks
of simultaneous displaced copies. For
these purposes the only quantitative
condition on the idempotents, besides
forming a partition of one, is
$\max_l\rho(e_{ql})\to0$ along $\mathcal D$.
Retain the notation of that theorem.

\begin{theorem}\label{thm:points100}
Take
\[
       p_l(f)=\epsilon(b_l(f))\in D_2\subset D_3
                         \qquad(l\ge1,\ f\in F).
\]
Here $p_l$ denotes a point map as in
\S\ref{sec:reg39}, distinct from the
corner idempotent of \eqref{eq:matrix15}.
Then \eqref{eq:points42} and
\eqref{eq:kernel39} hold for these maps
and $r$. More precisely, for every finite
$U\subset F$ and every set $J$ of $j$ positive
integers,
\[
 \rank\begin{pmatrix}(p_l(f))_{l\in J,\,f\in U}\\ (r(f))_{f\in U}\end{pmatrix}
   =a_{j+1}(U).
\]
Hence the grid
estimate of Hypothesis~\ref{hyp:grid40}
holds in $D_3$ for these points.

Let $\sigma_1,\ldots,\sigma_h$ be
permutations fixing $\Omega_0$ pointwise
and moving $S_*$ to pairwise disjoint
sets. Write
\[
            M=(\sigma_j\cdot r(f))_{1\le j\le h,\ f\in U}.
\]
Then
\begin{equation}\label{eq:rank100}
 \rank M=a_h(U),\qquad
 \ell M(X^U)\ge a_h(U)\ell X
\end{equation}
for every admissible right ideal $X$
supported in $\Omega_1$.
More generally let $P$ consist of any $j\ge0$ distinct
point rows on the same columns. For $h\ge1$ put
$\Delta_{j,h}=a_{j+h}(U)-a_j(U)$. Then
\[
 \ell M(X^U\cap\ker P)\ge\Delta_{j,h}\ell X,
 \qquad \rank\binom P M=a_{j+h}(U).
\]
The inequality is an equality for $X=D_3$.
\end{theorem}

\begin{proof}
\proofstep{Point estimates}
The rank of the point rows indexed by
$J$, $|J|=j$, is $a_j(U)$ by
Lemma~\ref{lem:generic97}, and the
support of each evaluation on $f$ is
contained in $e_0(T)$ for each countable
support $T$ of $f$. Hence
\eqref{eq:points42} follows from
\eqref{eq:ev97} and~\eqref{eq:sum97}.

\proofstep{Displaced copies with fixed point rows}
For the second assertion take a generator
$x$ of $X$ supported in $\Omega_1$.
To see that such a choice is possible
start with a finite list supported there
and move all auxiliary supports of a
principal generator and the equations
relating it to the list into $\Omega_1$
while fixing the list. Write $x=[x_q]$
with the $x_q$ supported in $\Omega_1$.
Indeed start with any representatives.
On their countable union of supports
move the positions outside a given
countable support of $x$ in $\Omega_1$
into unused positions there. The single
permutation leaves the class unchanged.

Write $P$ for the matrix on the fixed point index set $J$,
and $M_q$ for the displaced matrix formed using $\pi_q$.
Let $X_q=x_qD_2$. At this index the fixed matrix $P$ has
entries in $D_2$ supported in $\Omega_0$. By \eqref{eq:tens41}
its image on $X_q^U$ has length $a_j(U)\ell X_q$,
using a projection onto $X_q$ supported in $\Omega_1$.
Projecting the stacked image onto these rows gives
\[
 \ell M_q(X_q^U\cap\ker P)
   =\ell\binom P{M_q}(X_q^U)-a_j(U)\ell X_q .
\]
This also explains passage to the limit below. Each image
length on the right is a finite matrix rank, using right
multiplication of the matrix by the diagonal with entries $x_q$.
Thus Lemma~\ref{lem:extend44} applies without choosing any
representatives of vectors in the limiting kernel.

At $q$ use the projections $P_\alpha$ and successive images
$X_{q,\alpha}$ of Lemma~\ref{lem:many98} for the $h$ displaced
rows. Their supports satisfy the disjointness conditions since
$S_*$ supports every $\omega(e_{ql})$. The additional rows $P$
commute with all these projections and therefore remain
unchanged on each successive quotient. Put
\[
 d_\alpha=|\{\alpha_1,\ldots,\alpha_h\}\setminus J|,
 \qquad p_l=\rho(e_{ql}),\qquad p_\alpha=\prod_i p_{\alpha_i}.
\]
Lifting the entries with all earlier projections zero as in
that lemma gives a contribution at least
$a_{j+d_\alpha}(U)\ell X_{q,\alpha}$ to the stacked image:
after projection all rows are point rows and exactly
$j+d_\alpha$ indices are distinct. For the full module
the decomposition is direct, giving stacked rank
$\sum_\alpha p_\alpha a_{j+d_\alpha}(U)\le a_{j+h}(U)$.

The increments in Lemma~\ref{lem:generic97} are nonincreasing,
so $a_{j+d_\alpha}(U)-a_j(U)\ge(d_\alpha/h)\Delta_{j,h}$.
Subtracting the length of the fixed rows and using
$\sum_\alpha\ell X_{q,\alpha}=\ell X_q$ and
$\ell X_{q,\alpha}\le p_\alpha$ gives
\[
 \ell M_q(X_q^U\cap\ker P)\ge
 \Delta_{j,h}\left(\ell X_q-
             \frac1h\sum_\alpha (h-d_\alpha)p_\alpha\right).
\]
Every lost index either belongs to $J$ or repeats an earlier
index. Under the product weights the expected loss is at most
\[
 h\sum_{l\in J\cap\{1,\ldots,N\}}p_l+
 \binom h2\sum_l p_l^2
 \le \frac{h}{n}\left(j+\frac{h-1}2\right)
\]
by Lemma~\ref{lem:pack98}. With $j,h$ fixed the normalized
loss tends to zero since $n=\kappa_i\to\infty$.
Taking limits proves the mixed inequality. For the full
module the upper bound gives equality and the asserted
stacked rank. Setting $j=0$ gives \eqref{eq:rank100}.

\proofstep{Kernel and grid estimates}
Take $h=1$ and the identity permutation. For the initial
$j\ge1$ rows we obtain
\[
 \ell B_j^0(U)=a_{j+1}(U)-a_j(U)\le a_j(U)/j\le E_j(U),
 \qquad \ell E_j^0(U)=a_j(U).
\]
This proves \eqref{eq:kernel39}. The complete ring $D_3$
has the support and ring properties of \S\ref{sec:reg39}
and Hypothesis~\ref{hyp:hard54} by Theorem~\ref{thm:base99}.
Hence Theorem~\ref{thm:hard54} gives Hypothesis~\ref{hyp:smooth43}.
Together with \eqref{eq:points42} for all subsets of the
point indices, Theorem~\ref{thm:grid43} now gives
Hypothesis~\ref{hyp:grid40}. This comparison applies to
arrays satisfying its stated conditions. Existence of arrays
as in Hypothesis~\ref{hyp:growth40} is a separate requirement.
\end{proof}

In particular if $s=0$ or $d=0$ in
\eqref{eq:diff39}, the required rank
estimate holds in this model without
any neighborhood condition on $V'$.
For $0<\epsilon_0\le1$ take
$\beta=\epsilon_0/2$. For
$h\le\beta\mu$ and
$E_\mu(V')\ge1-\beta$, \eqref{eq:sum97}
gives
\[
        a_h(V')/h\ge \frac{1-\beta}{1+h/\mu}
                          \ge1-2\beta .
\]
Use any $h$ disjoint placements as in
the theorem. This does not yet give the
factor $(d+1)^s$ for positive $d,s$.

\subsubsection{Allowing the loss of a submodule of coefficients}

Here is a strengthening needed to include
several monomials in the rows. We give
it also for later extensions of the ring.
Suppose $D$ is a complete ring as in
\S\ref{sec:reg39}, $r:F\to D$ has the
support property there with a countable
set $S_*\subset\Omega_1$, and
\eqref{eq:rank100} holds for all the
displacements indicated in
Theorem~\ref{thm:points100}. Take any $S\supseteq S_*$
countable in $\Omega_1$.

\begin{proposition}\label{prop:cost100}
For a finite $U\subset F$, let $I\subset D^U$
be a right submodule of codimension $c$.
Let $\alpha:D\to D$ be a unital
rank-preserving homomorphism whose
images are supported off $S$.
For an idempotent $e$ supported on $S$
put
\[
 J_e=\sum_{b\in I}\left(\sum_{f\in U}
               r(f)\alpha(b_f)\right)eD .
\]
Then for every $h\ge1$,
\begin{equation}\label{eq:cost100}
             \ell J_e\ \ge\
             \rho(e)\,\frac{a_h(U)-c}{h}.
\end{equation}
For $\mu\ge1$ write $E=E_\mu(U)$. For every real $t>0$,
\[
 \ell J_e\ge \rho(e)\frac{E(1-\exp(-t))-c/\mu}{t}.
\]
Consequently if $0<\eta<1$, $E\ge1-\eta^2$
and $c\le\eta^2\mu$, then
$\ell J_e\ge(1-\sqrt3\,\eta)\rho(e)$, even without
assuming $1\in U$.
\end{proposition}

\begin{proof}
\proofstep{Reduction to finitely generated $I$}
For each finite list in $I$ apply \eqref{eq:cost100}
first to its right span. The resulting ideal lies in $J_e$,
and the infimum of these codimensions is $c$ by
Lemma~\ref{lem:adddim}. Thus it suffices to prove
\eqref{eq:cost100} for finitely generated $I$ and then
deduce the numerical estimates for the original $c$.
We may suppose $\rho(e)>0$.
Let $b^1,\ldots,b^p$ generate $I$.
The terms in $J_e$ for these generators
suffice since $\alpha(D)$ commutes with
$e$. Take $h$ permutations $\sigma_j$
fixing $\Omega_0$ and a common support
off $S$ of all entries of $\alpha(b^k)$
pointwise and carrying $S$ to pairwise
disjoint sets, by extension on countable
sets in $\Omega_1$. Write
\[
 e_j=\sigma_j\cdot e,\qquad z=\prod_j e_j,
       \qquad z_{-j}=\prod_{i\ne j} e_i .
\]
The factors commute and $\rho(z)=\rho(e)^h$.
Apply \eqref{eq:rank100} to $X=zD$
to obtain the lower bound
$a_h(U)\rho(z)$ for $\ell M(X^U)$.

\proofstep{Comparison of lengths}
The span of the $\alpha(b^k)$ has
codimension $c$ by rank preservation.
Project this span diagonally by $z$.
The result $I_z=\sum_k\alpha(b^k)zD$
has codimension $c\rho(z)$ inside $X^U$
by \eqref{eq:split39}. The $j$-th coordinate
of $M(I_z)$ is contained in
\[
                 z_{-j}(\sigma_j\cdot J_e).
\]
Indeed on each generator put $e_j$ on
the right of the coefficient sum and
move the other factors to the left.
All their supports are disjoint from the
entries involved, since the $\sigma_j$
fix the chosen coefficient supports.
By \eqref{eq:split39} the length of
this last ideal is $\rho(e)^{h-1}\ell J_e$.
Adding over $j$ gives
\[
       a_h(U)\rho(z)\le c\rho(z)
                         +h\rho(e)^{h-1}\ell J_e .
\]
Since $\rho(z)=\prod_{j=1}^h\rho(e_j)=\rho(e)^h$ by disjointness,
division by $h\rho(e)^{h-1}>0$ gives \eqref{eq:cost100}. This
calculation does not require $e$ to
commute with the $r(f)$.

\proofstep{Interpolation in the number of copies}
Put $B=\ell J_e/\rho(e)$ and $q=1-1/\mu$.
By \eqref{eq:ev97}, $a_{h+1}(U)\ge q a_h(U)+E$.
Since $q\ge0$, iteration and \eqref{eq:cost100} give
\[
 hB+c\ge a_h(U)\ge\mu E(1-q^h)
\]
for all integers $h\ge0$, using $a_0=0$ and $q^0=1$
also for $\mu=1$. Write $\mu t=h+\theta$ with
$h=\lfloor\mu t\rfloor$ and $0\le\theta<1$.
Taking the convex combination at $h,h+1$ gives
\[
 \mu t B+c\ge\mu E\big(1-q^h(1-\theta/\mu)\big)
             \ge\mu E(1-\exp(-t)),
\]
where both factors of the product were bounded by the
corresponding exponentials. This proves the real parameter
estimate without a rounding loss.

\proofstep{The special case}
If $\eta\ge1/\sqrt3$ the claim follows from nonnegativity.
Otherwise put $E_0=1-\eta^2$ and take
$t=\eta\sqrt{2/E_0}$. Since $1-\exp(-t)\ge t-t^2/2$
by integration of $\exp(-s)\ge1-s$, we get
\[
 B\ge E_0(1-t/2)-\eta^2/t
   =1-\eta\big(\eta+\sqrt{2(1-\eta^2)}\big)
   \ge1-\sqrt3\,\eta
\]
by Cauchy--Schwarz.
\end{proof}

\section{Laurent coordinates and rank bounds}\label{sec:grp30}

\sectionopening{In this section, we construct, under the hypotheses
of Theorem~\ref{thm:base99}, rational actions $\sigma_n$ of
$\mathcal A_J$ on the coefficient ring $D=D_3$ and bound the ranks of
matrices of their displaced copies. Subsection~\ref{sec:eval101}
evaluates the Laurent coordinates at positive rational points and gives
modules $N(P)$ with one action $\rho_i$ for each coordinate
(Proposition~\ref{prop:source101} and Corollary~\ref{cor:piv101}).
Subsection~\ref{sec:box102} combines these actions into one
homomorphism $\sigma$ for a finite list of polytopes
(Theorem~\ref{thm:box102} and Corollary~\ref{cor:cost102}).
Subsection~\ref{sec:mon103} multiplies the codimension allowed in a
rank bound by the number of monomials in an exponent box
(Proposition~\ref{prop:mon103} and Lemma~\ref{lem:c20-sharp}).
Subsection~\ref{sec:degree104} applies Theorem~\ref{thm:box102} to
polytopes enlarged along all the directions
(Theorem~\ref{thm:degree104} and Corollary~\ref{cor:unit104}), and
Subsection~\ref{sec:grid105} proves the rank bound
for the displaced copies of $\sigma_n$ (Theorem~\ref{thm:diff105}).
Section~\ref{sec:grp31} uses the actions $\sigma_n$.}

\subsection{Evaluating the Laurent coordinates}
\label{sec:eval101}

\sectionopening{In this subsection, we evaluate the Laurent
coordinates at positive rational points. This gives modules
$N(P)\subseteq D^{\mathcal I}$ with coordinate actions $\rho_i$
(Proposition~\ref{prop:source101}), and finite isomorphisms
$N(P)\simeq\bigoplus_{i\in I}p_iD$ compatible with these actions
(Corollary~\ref{cor:piv101}). They are used in
Subsection~\ref{sec:box102}.}

Assume the hypotheses for the final
assertion of Theorem~\ref{thm:base99}.
Use the point group $V=E\oplus\mathbb Z^r$
with the Laurent quotient $R_J$ and
blocks of Theorem~\ref{thm:blocks30}.
Here each imposed block has at least
one ordinary index. Write $D=D_3$ in
this section. Before seeking one
homomorphism on $\mathcal A_J$, we
allow a separate homomorphism at each
coordinate of a sequence.

Let $\mathcal Y$ be the set of positive
rational assignments to the free variables
after elimination, with the eliminated
variables given by the block sums.
Each assignment is a homomorphism
$y:R_J\to\Q$ since all denominators
are nonzero. Put $\mathcal I=\mathbb N
\times\mathcal Y$ and for $i=(k,y)$ let
\begin{equation}\label{eq:coord101}
       \rho_i(a\otimes b)=\pi(a)y(b)
             \qquad(a\in\mathcal A,\ b\in R_J).
\end{equation}
These are unital rational homomorphisms.
Here and below $\rho_i$ denotes an
action map, while the rank of an
element is denoted by $\rho$.

\begin{proposition}\label{prop:source101}
There are increasing right $D$-submodules
$N(P)\subseteq D^{\mathcal I}$ for
polytopes $P$ in $V$ with the following
properties.
\begin{enumerate}
\item Each is finitely generated by
vectors supported on $S_*$, and detected
by a finite set $I\subset\mathcal I$ of coordinates:
$x\mapsto(x_i)_{i\in I}$ is injective on $N(P)$.
\item For $a\in\mathcal A_J(Q)$ and
$x\in N(P)$ one has
$(\rho_i(a)x_i)_i\in N(P+Q)$.
\item The filtration satisfies
\eqref{eq:polyexact} and
\[
 \ell N(P)=\chi(e^{[P]}),\qquad
       \chi(z)=\chi_J(e^{[S_J]}z)
\]
with $\chi_J$ from \eqref{eq:quot30}
using $\mu=N_0$.
\end{enumerate}
Items (1) and (2) already hold under the hypotheses
for the construction in Theorem~\ref{thm:base99}, without
its final counting assumptions. One finite projection
works simultaneously for every $P$ in a fixed bounded family.
If $W_0$ satisfies \eqref{eq:polyexact}, the evaluated
filtration is exact on convex unions and has length
\[
 \ell N(P)=
 \sum_{H\subseteq J}(-1)^{|J|-|H|}
     \sum_{m\in\mathbb Z^r}\ell W_0((P+S_H)_m).
\]
Empty slices contribute zero.
\end{proposition}

\begin{proof}
For any finite-dimensional rational
subspace $L\subset R_J$, the evaluations
span its dual. Otherwise there would be
a nonzero $b\in L$ vanishing on all
$\mathcal Y$. Clearing denominators would
give a nonzero polynomial vanishing on
all tuples of positive rationals.
Induction in the number of variables
excludes this, by fixing the first
variables and using infinitely many
values of the last one. This includes
zero free variables, with the one
empty assignment. Hence the right
$D$-linear map
\[
 D^{\mathbb N}\otimes_\Q R_J
          \longrightarrow D^{\mathcal I},
 \qquad x\otimes b\longmapsto(x_k y(b))_{k,y}
\]
is injective. Indeed, for a basis $b_1,\ldots,b_d$ of such an $L$,
choose $y_1,\ldots,y_d\in\mathcal Y$ with $\det(y_i(b_j))\ne0$.
At each $k$, inversion of this matrix recovers the $d$ coefficients
of $\sum_j x_j\otimes b_j$ at $k$.

For an explicit finite choice, suppose all required monomials
have exponents between $-B$ and $B$ in every coordinate,
with $B$ a nonnegative integer. Multiply by $\prod_{\nu=1}^r t_\nu^B$
before eliminating the distinguished variables. This factor
is a unit and evaluates to a nonzero number. The resulting
polynomials have total degree at most $2Br$ since every
substitution is linear. Evaluating each free variable on
$\{1,\ldots,2Br+1\}$ suffices: successive univariate interpolation
recovers every coefficient. Thus the same finite grid separates
the whole span, including in the presence of negative powers.

Use for $N(P)$ the image under this map
of $\mathcal T_{W_0,J}(S_J+P)$ as in
\S\ref{sec:block30}. For clarity this is
the sum, over the finitely many integral
$m$ with nonempty slice, of the images
of
\[
               W_0((S_J+P)_m)\otimes t^m .
\]
The summand notation means the submodule
of tensors $x\otimes t^m$ as $x$ runs
through that piece. The action property
follows by multiplying the sections
before evaluation, by \eqref{eq:base99}.

The slice descriptions give finite
generation on $S_*$. Take one initial
projection detecting all the coefficients
in the sum. Indeed the slices lie in a
common bounded polytope on which
Theorem~\ref{thm:base99} applies. Combine
this projection with the finite set of
evaluations for the span of the listed
monomials. From these entries we recover
the projected coefficients in a basis of
that span. They are rational combinations
of coefficient sequences in the common
piece. Thus if the entries vanish, all
coefficient sequences in this basis vanish.
This proves detection.

For a bounded family the integral exponents for $S_J+P$
lie in a common box and all slices lie in a common rational
polytope in $E$. Both finite choices can therefore be made
once for the family. Up to this point only the construction,
finite detection and action in Theorem~\ref{thm:base99}
have been used.

\proofstep{Exactness and the length calculation}
Now assume base exactness. Translations on $W_0$ hold in
both directions by \eqref{eq:base99} and the inverse point
unit. Apply Lemma~\ref{lem:strictdivision} to $W_0$.
Its truncations and translations act on the coefficients
by rational linear maps commuting with the right $D$-action.
Variables outside the imposed blocks simply retain their
exponents. This gives exactness after the shift by $S_J$.
For the length put
\[
 L_H(P)=\ell\mathcal T_{W_0,H}(P+S_H)\qquad(H\subseteq J).
\]
For $j\in H$ and $H'=H\setminus\{j\}$ there is an exact sequence
\[
 0\longrightarrow\mathcal T_{W_0,H'}(P+S_{H'})
 \xrightarrow{R_j}\mathcal T_{W_0,H'}(P+S_H)
 \longrightarrow\mathcal T_{W_0,H}(P+S_H)\longrightarrow0 .
\]
Indeed the last map takes the image in the further quotient.
Each element of its kernel is an unrestricted multiple of
$R_j$, whose multiplier belongs to the first piece by strict
division with bound $P+S_{H'}$. Injectivity is the fresh
variable assertion of that lemma. All terms have finite
length as images of finite sums of slice modules. Hence
\[
 L_H(P)=L_{H'}(P+\Sigma_j)-L_{H'}(P).
\]
Iteration starting with the free direct sum gives the displayed
alternating sum, since the evaluation map is injective.

Finally under the counting hypotheses of Theorem~\ref{thm:base99}
the base lengths are $N_0(e^{[P]})$ by \eqref{eq:polycount}.
In the setting of Theorem~\ref{thm:blocks30} the algebra
exactness required there holds with shift zero by
Corollary~\ref{cor:polytopes15}. The commuting coefficient
action is by $D^{\mathrm{op}}$ and length on its modules
is additive by Lemma~\ref{lem:adddim}. Thus \eqref{eq:slice30}
with $\mu=N_0$ identifies the sum with
\[
 \tau\left(e^{[P]}\prod_{j\in J}(e^{[\Sigma_j]}-1)\right)
 =\chi_J(e^{[S_J]}e^{[P]})
\]
by \eqref{eq:quot30}. The same identification works with
any base functional satisfying the hypotheses of that theorem
and giving the base lengths.
\end{proof}

\subsubsection{Projections commuting with every coordinate action}

The next fact applies even to a right
ideal whose own projection does not
commute with $\pi(\mathcal A)$.

\begin{lemma}\label{lem:piv101}
For each admissible right ideal $X\subset D$
supported in $\Omega_1$, there is an
idempotent $p$ supported in $\Omega_1$
commuting with every $\rho_i(a)$, for
all $a\in\mathcal A_J$ and $i\in\mathcal I$,
such that $x\mapsto px$ is an isomorphism
$X\to pD$.
For any countable family of such ideals totally ordered by
inclusion, the choices can be made with one common countable
support in $\Omega_1$ and
\[
 p_Xp_Y=p_Yp_X=p_X\qquad(X\subseteq Y).
\]
\end{lemma}

\begin{proof}
\proofstep{Simultaneous representatives}
Enumerate the ideals as $X^a$, $a\ge1$, repeating terms
for a finite nonempty family. Choose generators
$x^a=[x^a_q]$ supported in $\Omega_1$ with representatives
supported there as in Theorem~\ref{thm:points100}.
For each fixed $k$ and $a\le k$ put
\[
 Z^a_{q,k}=\sum_{\substack{b\le k\\ X^b\subseteq X^a}}x^b_qD_2 .
\]
These ideals respect the given order at every index.
Their lengths tend along $\mathcal D$ to $\rho(x^a)$
by Lemma~\ref{lem:extend44} applied to the finite row
of generators, since its limiting span is exactly $X^a$.
For $q=(m,i)$ take the largest $k\le m$ such that
\[
 0\le\ell Z^a_{q,k}-\rho(x_q^a)\le1/k\quad(1\le a\le k),
\]
using zero if necessary. For each fixed $k$ its tests
hold on a large set with $m\ge k$, so the selected $k=k(q)$
tends to infinity. Use $Z^a_q=Z^a_{q,k(q)}$ for $a\le k(q)$.
In particular $\ell Z^a_q-\rho(x^a_q)\to0$ along $\mathcal D$
for each fixed $a$. This choice requires no order on the
enumeration itself.

\proofstep{Projections at one index}
Write $E_l=\omega(e_{ql})$. For $a\le k(q)$ put
\[
 X^a_l=E_l\left(Z^a_q\cap\bigcap_{j<l}\ker E_j\right).
\]
For each $l$ these form a finite chain of admissible
submodules of $E_lD_2$. Split the chain by choosing
successive complements, including a complement in $E_lD_2$
at the end. Such splittings exist by restricting the
retractions of Lemma~\ref{lem:split39} to the next term.
Use the associated partial sum projections $P^a_l$ onto
$X^a_l$, extended by zero on $(1-E_l)D_2$. Their matrices
are single elements of $E_lD_2 E_l$. All auxiliary supports
can be moved into $\Omega_1$ fixing common countable supports
there of the given generators and $E_l$. Thus we have
$P^a_l P^b_l=P^b_l P^a_l=P^a_l$ whenever $X^a\subseteq X^b$.

Put $P^a_q=\sum_l P^a_l$ for $a\le k(q)$ and zero otherwise.
The different corners are orthogonal. These idempotents
commute with every $E_l$ and with every $\epsilon(b_l(f))$
by disjointness of supports, hence with all of $\pi_q(F)$.
For $a\le k(q)$ successive projection gives
$\rho(P^a_q)=\sum_l\ell X^a_l=\ell Z^a_q$.
For a nonzero $v\in Z^a_q$ choose the first $l$ with
$E_lv\ne0$. Then $E_lv\in X^a_l$, so
$E_l P^a_qv=P^a_l E_lv=E_lv\ne0$.
In particular $\rho(P^a_qx^a_q)=\rho(x^a_q)$.

\proofstep{Passage to the limit}
For each fixed pair of indices the corner identities hold
eventually along $\mathcal D$. Thus $p_{X^a}=[P^a_q]$ satisfy
the desired product identities, including equality for
repeated terms. Their supports have countable union in
$\Omega_1$. They commute with $\pi(\mathcal A)$ by
\eqref{eq:phi99}, even for varying representatives of
elements of $\mathcal A$, and hence with every coordinate
action by rationality of $y(b)$ in \eqref{eq:coord101}.
For $p=p_{X^a}$ and $x=x^a$ the two rank calculations give
$\rho(px)=\rho(x)=\rho(p)$. The kernel on $xD$ therefore
has length zero and vanishes by faithfulness on right ideals.
The image $pxD$ splits in $pD$ by Lemma~\ref{lem:split39}
and its complement has length zero, proving surjectivity.
\end{proof}

\begin{corollary}\label{cor:piv101}
If a finite set $I\subset\mathcal I$
detects $N(P)$, then there are idempotents
$p_i$, $i\in I$, supported in $\Omega_1$
and commuting with all the coordinate
actions, such that
\begin{equation}\label{eq:piv101}
      N(P)\ \longrightarrow\ \bigoplus_{i\in I}p_iD,
             \qquad x\longmapsto(p_ix_i)_{i\in I}
\end{equation}
is an isomorphism of right modules.
In particular $\sum_i\rho(p_i)=\ell N(P)$.
For a countable chain of pieces detected by the same
finite $I$, these choices can be made on a common countable
support in $\Omega_1$ such that, writing $p_i(P)$ for the
idempotents chosen for $N(P)$,
\[
 p_i(P)p_i(Q)=p_i(Q)p_i(P)=p_i(P)
 \qquad(i\in I,\ N(P)\subseteq N(Q)).
\]
\end{corollary}

\begin{proof}
Order $I$. At index $i$ take the right ideal
\[
 X_i=\{x_i:x\in N(P),\ x_j=0\text{ for all }j<i\text{ in }I\}.
\]
It is an admissible right ideal supported
in $\Omega_1$, by working on the detecting
finite projection and using
Lemma~\ref{lem:split39} with auxiliary
choices moved into $\Omega_1$. Apply
Lemma~\ref{lem:piv101} to obtain $p_i$.
If a vector maps to zero, its first
nonzero coordinate in $I$ would contradict
injectivity there. For prescribed $y_i\in p_iD$, start with $x=0$.
At index $i$ choose $v\in N(P)$ with
\[
 v_j=0\quad(j<i,\ j\in I),\qquad p_iv_i=y_i-p_ix_i,
\]
using surjectivity on $X_i$. Replacing $x$ by $x+v$ preserves
all preceding coordinates and gives $p_i(x_i+v_i)=y_i$.

For the last assertion order $I$ once for all pieces.
At each $i$ the ideals $X_i$ are nested by their definition,
so use the simultaneous choices of Lemma~\ref{lem:piv101}.
The argument above works separately on each piece. If $N(P)$
is contained in $N(Q)$, projecting the larger coordinate
description of $x\in N(P)$ by the smaller idempotents recovers
its smaller description, since $p_i(P)p_i(Q)=p_i(P)$.
\end{proof}

This provides coordinate actions and
a finite isomorphism for each piece.
The choice of isomorphism can depend
on the piece. It still takes work to
obtain a common action in
\eqref{eq:act34} on a module of length one.

\subsection{One action for a finite list of polytopes}
\label{sec:box102}

\sectionopening{In this subsection, we combine the coordinate actions
$\rho_i$ of Subsection~\ref{sec:eval101} into one unital rational
homomorphism $\sigma:\mathcal A_J\to D$ adapted to a finite list of
polytopes (Theorem~\ref{thm:box102}). We then deduce a rank bound for
the row $(\sigma(j f\otimes1))_{f\in U}$
(Corollary~\ref{cor:cost102}), used in
Subsections~\ref{sec:mon103}--\ref{sec:grid105}.}

Keep the coefficient ring $D$, the
coordinate actions $\rho_i$ and the
modules $N(P)$ from \S\ref{sec:eval101}.
For this extended filtration denote
the lengths by
\[
                 v(P)=\chi(e^{[P]}).
\]
For an idempotent $u$ supported in
$\Omega_1$ off $S_*$, the diagonal
action preserves $N(P)$ for every $P$,
because it commutes with all entries of
a generating list. One has $\ell(uN(P))=\rho(u)v(P)$ by
\eqref{eq:split39} on a detecting
projection. The assignment $P\mapsto uN(P)$ satisfies the same action,
inclusion and exactness properties, with
every length multiplied by $\rho(u)$.
For intersections use $uN(P)=\{x\in N(P):ux=x\}$. All coordinate actions
commute with $u$ since their supports
are contained in $\Omega_0\cup S_*$.

\begin{theorem}\label{thm:box102}
Let $Q_1,\ldots,Q_b$ be polytopes of
positive length and give weights $w_j>0$
of sum one, a scale $0<t\le1$ and
positive integers $n_j$ with
\begin{equation}\label{eq:budget102}
             w_j\le v(Q_j),\qquad t v(Q_j)\le n_j w_j.
\end{equation}
There are a unital rational homomorphism
$\sigma:\mathcal A_J\to D$, a countable
$T$ with $S_*\subseteq T\subset\Omega_1$,
an idempotent $u$ supported on $T\setminus S_*$
of rank $t$, and right linear maps
$\beta_j:D^{\mathcal I}\to D$ with the
following properties.
\begin{enumerate}
\item The maps $\beta_j$ are finite rows
with entries supported on $T$. They
intertwine the diagonal coordinate actions
with $\sigma$. One has $D=\bigoplus_j\operatorname{im}\beta_j$ and
\begin{equation}\label{eq:size102}
 \beta_j N(Q_j)=\operatorname{im}\beta_j,\qquad
       \ell\beta_j N(P)\le \frac{w_j}{v(Q_j)}v(P).
\end{equation}
The length inequality is an equality whenever $P\subseteq Q_j$.
\item For each $j$ there are finite rows
$\gamma_{jr}$ $(1\le r\le n_j)$ with the same
intertwining property and supports on $T$, such that
$uN(Q_j)\cap\bigcap_{r=1}^{n_j}\ker\gamma_{jr}=0$. All rows in these two assertions
can use a common finite set of coordinates
after extension by zero entries.
\item For a finite list of indices $i(p)$
and elements $a_p,b_p$ supported on $T$,
\begin{equation}\label{eq:blocks102}
 \begin{gathered}
    a_p b_q=0\quad(p\ne q),\qquad
    a_p b_p=g_p=g_p^2,\qquad
    g_p a_p=a_p,\qquad b_p g_p=b_p,\\
    \sum_p b_p a_p=1,\qquad
    \sum_p\rho(g_p)=1,\qquad
    \sigma(x)=\sum_p b_p\rho_{i(p)}(x)a_p .
 \end{gathered}
\end{equation}
Each $g_p$ commutes with every coordinate
action. In particular $\rho(\sigma(x))=\rho(x)$
for $x\in\mathcal A$.
More generally, write $\operatorname{ev}_{(k,y)}(a\otimes b)=a\,y(b)$
in $\mathcal A$. For every finite rectangular matrix $H$ over
$\mathcal A_J$, applying maps entrywise gives
\[
 \rank_D\sigma(H)=
       \sum_p\rho(g_p)\rank_{\mathcal A}\operatorname{ev}_{i(p)}(H).
\]
\end{enumerate}
\end{theorem}

\begin{proof}
\proofstep{Auxiliary idempotents}
For each $Q_j$ take a finite detecting
set $I_j$ and the idempotents $p_{ji}$
of Corollary~\ref{cor:piv101}. Off their
common countable support and $S_*$
choose in $\Omega_1$ the idempotent $u$
of rank $t$ and idempotents $v_j$ of rank
$w_j/v(Q_j)$. Such choices follow from
Lemma~\ref{lem:equal41}, by decomposing
$D$ into summands of the required length
and its complement, then moving the
supports. We need no disjointness between
$u$ and the $v_j$. In the same available
region choose $x_{jr},y_{jr}$ for $1\le r\le n_j$
with
\begin{equation}\label{eq:split102}
                   \sum_r y_{jr} v_j x_{jr}=u.
\end{equation}
Indeed $uD$ is a summand of $(v_jD)^{n_j}$
by \eqref{eq:budget102}, so factor its
projection through that module. All
auxiliary choices can be moved together,
fixing the supports of the given
idempotents. Thus each of these elements
commutes with every $\rho_i(a)$ and
$p_{ji}$ and preserves $N(P)$ diagonally.

\proofstep{The blocks}
Use indices $p=(j,i)$, $i\in I_j$ and
put $g_p=v_j p_{ji}$. These are
idempotents commuting with the coordinate
actions. By disjointness,
\[
 \sum_{j,i}\rho(g_{(j,i)})
       =\sum_j\frac{w_j}{v(Q_j)}
                       \sum_{i\in I_j}\rho(p_{ji})=1 .
\]
Choose an isomorphism of right modules
$D\simeq\bigoplus_p g_pD$ with column
entries $a_p$ and inverse row entries $b_p$,
extended by projection on the summands.
As before move any extra supports into
$\Omega_1$. Set $T$ to contain $S_*$
and the countably many positions of
these choices, including all the
idempotents. Transport the action of
$\rho_{i(p)}$ on each $g_pD$ by this
isomorphism. This gives the homomorphism
and identities \eqref{eq:blocks102}.

\proofstep{The maps $\beta_j$}
Take
\[
             \beta_j(\xi)=\sum_{i\in I_j} b_{(j,i)}\xi_i .
\]
These are the desired intertwiners since
$\sigma(x)b_p=b_p\rho_{i(p)}(x)$. Under
the isomorphism they project onto their
respective blocks, with components
$g_{(j,i)}\xi_i$. Thus the ranges have
direct sum $D$, each coming from
$N(Q_j)$ already by \eqref{eq:piv101}
followed by projection by $v_j$.
Since $\beta_j=\beta_j v_j$ on sequences,
\[
 \ell\beta_j N(P)\le\ell(v_jN(P))
   =\rho(v_j)v(P)=\frac{w_j}{v(Q_j)}v(P),
\]
giving \eqref{eq:size102}.

On $v_j N(Q_j)$ the row $\beta_j$ is injective:
if its value vanishes, all $v_jp_{ji}\xi_i=p_{ji}\xi_i$
vanish, so \eqref{eq:piv101} gives $\xi=0$.
This proves the asserted equality for every subpiece,
since $\beta_j N(P)=\beta_j(v_j N(P))$.

\proofstep{The extra rows}
The rows of assertion (2) are
$\gamma_{jr}(\xi)=\beta_j(x_{jr}\xi)$ $(1\le r\le n_j)$.
They intertwine since $x_{jr}$ commutes
with the coordinate actions. If all these
values vanish on $\xi\in uN(Q_j)$, then
$p_{ji}v_j x_{jr}\xi_i=0$ for every
$i\in I_j$ and $r$. By \eqref{eq:piv101}
applied to $v_j x_{jr}\xi$ we obtain
$v_jx_{jr}\xi=0$. Thus \eqref{eq:split102} gives
$\xi=u\xi=\sum_r y_{jr}v_jx_{jr}\xi=0$.

\proofstep{Ranks on the individual summands}
Fix $g=g_p$. Although $g$ and $\pi(a)$ may have overlapping
supports, $g$ commutes with $\pi(\mathcal A)$. We claim
\[
                 \rho(g\pi(a))=\rho(g)\rho(a)
                       \qquad(a\in\mathcal A).
\]
Write $\varphi(a)=g\pi(a)$, a multiplicative additive map
with $\varphi(1)=g$. For each $m\ge1$ the images of the
$m$ diagonal matrix units in $K$ from \eqref{eq:matrix15}
are orthogonal idempotents summing to $g$, each of rank
$\rho(g)/m$. Indeed the off-diagonal units identify the
corresponding right ideals by mutually inverse left
multiplications.

Suppose $a$ is idempotent. For $0\le k/m<\rho(a)$ let $d$
be the sum of $k$ such diagonal units before applying $\varphi$.
By Lemma~\ref{lem:constantchoice} in the ultrapower there is
$z=acd$ of rank $k/m$ for some $c\in\mathcal A$.
Left multiplication by $z$ on $d\mathcal A$ has image
$z\mathcal A$ of this same length, hence zero kernel by
faithfulness on right ideals. For $zyz=z$ we get $dyz=d$
since $z(d-dyz)=0$. Therefore
\[
 \rho(g)k/m=\rho(\varphi(d))
      \le\rho(\varphi(z))\le\rho(\varphi(a)).
\]
Approximate $\rho(a)$ from below, the bound being automatic
when $\rho(a)=0$. Apply the result also to $1-a$ and use
orthogonal additivity inside $g$ to get equality.
For arbitrary $a$ choose $b$ with $aba=a$. The idempotent
$ab$ and $a$ factor through each other, as do their images,
so the claim follows.

For a rectangular matrix $C$ over $\mathcal A$, split its
image into idempotent summands as in the matrix argument of
Lemma~\ref{lem:extend44}. The two factorizations between $C$
and the diagonal matrix of these idempotents survive application
of $\varphi$, even when $g\ne1$. Adding the diagonal ranks gives
$\rank_D\varphi(C)=\rho(g)\rank_{\mathcal A}C$.
Finally transport both source and target of $\sigma(H)$
by the block isomorphism above. The summand for $p$ is
$\varphi(\operatorname{ev}_{i(p)}(H))$ with $g=g_p$,
restricted to columns over $g_pD$. Restriction does not
change its image since the entries absorb $g_p$ on the right.
Adding the lengths proves the formula. For matrices over
$\mathcal A$ all evaluations agree and the weights sum to one.
\end{proof}

\subsubsection{Rank after restricting the coefficients}

For a finite row $x=(x_\alpha)_{\alpha\in A}$
in $D$, a unital rank-preserving
homomorphism $m:D\to D$ and a right
submodule $I\subset D^A$, put
\begin{equation}\label{eq:form102}
       f_x(b)=\sum_\alpha x_\alpha m(b_\alpha),
   \qquad J_x(I)=\sum_{b\in I} f_x(b)D .
\end{equation}
For fixed countable $T\subset\Omega_1$,
say that $x$ satisfies the bound
$\mathcal R_T(c,\delta)$ if
\[
                \ell J_x(I)\ge1-\delta
\]
for every unital rank-preserving homomorphism $m:D\to D$
such that $m(b)$ is supported off $T$ for all $b\in D$,
and every right submodule $I\subset D^A$ with
$\operatorname{codim}I=|A|-\ell I\le c$.
There are such homomorphisms by injecting
$\Omega$ into $\Omega\setminus T$, extending
on individual countable supports as in
Lemma~\ref{lem:equal41}.

\begin{corollary}\label{cor:cost102}
For the map in Theorem~\ref{thm:box102} and any finite
$U\subset F$ put $x=(\sigma(j f\otimes1))_{f\in U}$.
For $\mu\ge1$, $E=E_\mu(U)$, $c\ge0$ and every real $t>0$,
\[
 x\ \text{ satisfies }\ 
 \mathcal R_T\left(c,1-\frac{E(1-\exp(-t))-c/\mu}{t}\right).
\]
In particular, if $0<\eta<1$ and $E\ge1-\eta^2$, this row
satisfies $\mathcal R_T(\eta^2\mu,\sqrt3\,\eta)$.
\end{corollary}

\begin{proof}
Fix any permitted $m,I$. Write $R(b)=\sum_{f\in U}r(f)m(b_f)$
and take $J_{g_p}=\sum_{b\in I}R(b)g_pD$ as in
Proposition~\ref{prop:cost100} with $S=T$ and $\alpha=m$.
Each $g_p$ commutes with $R(b)$ by \eqref{eq:blocks102}
and support separation, so $J_{g_p}\subseteq g_pD$.
The coordinate action at $j f\otimes1$ is $r(f)$ for
every coordinate. Thus
\[
 b_p R(b)g_p=f_x(b)b_p,\qquad
 f_x(b)=\sum_p b_p R(b)g_p a_p .
\]
In the first identity use $b_pg_p=b_p$ and
$b_p r(f)=x_f b_p$. In the second move $a_p$ past
$m(b_f)$, which is allowed since $a_p$ is supported on $T$.
These identities give both inclusions in
\[
 J_x(I)=\bigoplus_p b_p J_{g_p},\qquad
 \ell J_x(I)=\sum_p\ell J_{g_p}.
\]
Indeed the $b_pD$ form a direct sum, and multiplication
by $b_p$ on $g_pD$ has inverse given by $a_p$ on its image.
This works even for infinitely generated $I$. Apply
Proposition~\ref{prop:cost100} to each summand with the same
$t$, using $\operatorname{codim}I\le c$ and
$\sum_p\rho(g_p)=1$. Its special case gives the last assertion.
\end{proof}

\subsection{Improving a rank bound by the number of monomials}
\label{sec:mon103}

\sectionopening{In this subsection, we prove a rank inequality that
multiplies the codimension allowed in Corollary~\ref{cor:cost102} by
the number of monomials in an exponent box
(Proposition~\ref{prop:mon103}), and a sharper form of that corollary
(Lemma~\ref{lem:c20-sharp}). Both are used in the proof of
Theorem~\ref{thm:diff105}.}

The estimate of Corollary~\ref{cor:cost102}
allows a submodule of coefficients of
codimension proportional to $\mu$. We
give a precise sufficient condition to
multiply this codimension by the size
of an exponent box. The argument minimizes
a sum of an image length and a multiple
of a codimension. It works for right
submodules with no finite generation
assumption.

\subsubsection{A rank inequality}

For right ideals $J,H$ write
$d(J:H)=\ell((J+H)/H)$, as before.
If $f:D^A\to D$ is additive, a submodule
$V\subset D^A$ and a right ideal $X$
give the right ideal
\[
          f(V)X=\sum_{b\in V} f(b)X .
\]
By additivity of $f$,
$f(V+V')X=f(V)X+f(V')X$ for submodules $V,V'\subset D^A$.

\begin{proposition}\label{prop:mon103}
Let $x=(x_i)_{i\in A}$ satisfy
$\mathcal R_T(c_0,\delta)$ with $c_0>0$.
Let $t_a$, $a\in B$, and $q_b$, $b\in C$,
be two finite lists supported on $T$ with
\[
 t_ax_i=x_it_a,\qquad q_bx_i=x_iq_b,\qquad t_aq_b=q_bt_a
 \qquad(i\in A,\ a\in B,\ b\in C).
\]
Suppose there are right ideals $X,X',Y,Z$
such that $\ell X'\le R$ and
\begin{align}
       &t_aY,\ q_bY\subseteq Y,\qquad
             D=Z+\sum_{b,a} q_b t_a X,\label{eq:spread103}\\
       &x_i u X\subseteq X'+Y,\qquad
         x_i u Z\subseteq Y\label{eq:small103}
\end{align}
for every $i$ and every $u$ supported
off $T$. Then for all $c\ge0$,
\[
      (x_i t_a)_{i,a}
       \text{ satisfies }\ 
       \mathcal R_T\big(c,\ \delta+\ell Y+|C|R c/c_0\big).
\]
More generally allow a different pair $X_b,X'_b$ for
each $b\in C$, replacing the spanning and smallness conditions by
\[
 D=Z+\sum_{b,a}q_bt_a X_b,\qquad
 x_i u X_b\subseteq X'_b+Y,\qquad x_i u Z\subseteq Y
\]
with the same stability of $Y$ and the same quantifiers.
Then the factor $|C|R$ may be replaced by
$R_*=\sum_{b\in C}d(X'_b:Y)$.
\end{proposition}

\begin{proof}
\proofstep{Commutations}
Fix an allowed $m:D\to D$ and write
$f=f_x$ and $g=f_{(x_i t_a)}$ as in
\eqref{eq:form102}. Let $I$ be any
submodule of $D^{A\times B}$ of
codimension at most $c$.
Denote by $e_a:D^A\to D^{A\times B}$
the coordinate inclusion. We have
\[
 g(e_a v)=t_a f(v)=f(v)t_a,\qquad
    q_b f(v)=f(v)q_b,\qquad q_b g(w)=g(w)q_b ,
\]
since $m(D)$ commutes with every
$t_a,q_b$. The hypotheses give
$f(D^A)X_b\subseteq X'_b+Y$ and $f(D^A)Z\subseteq Y$.

\proofstep{One choice of submodule for all indices}
For a submodule $V\subseteq D^A$ set
\[
 H(V)=\sum_{b\in C}d(f(V)X_b:Y).
\]
Fix $\lambda>R_*/c_0$ and
$0<\epsilon<\lambda c_0-R_*$. Choose $V$ within
$\epsilon$ of the infimum of
$H(V)+\lambda\operatorname{codim}V$. This infimum is
nonnegative and at most $H(D^A)\le R_*$. Hence
$\lambda\operatorname{codim}V\le R_*+\epsilon<\lambda c_0$,
giving $\ell(f(V)D)\ge1-\delta$.
Comparison with $V\cap W$ for any submodule $W\subseteq D^A$ gives
\begin{equation}\label{eq:near103}
 \sum_{b\in C}d(f(V)X_b:f(W)X_b+Y)
    \le H(V)-H(V\cap W)\le\lambda d(V:W)+\epsilon .
\end{equation}
Indeed the difference of codimensions is $d(V:W)$,
and in each summand the difference in $H$ is
$d(f(V)X_b:f(V\cap W)X_b+Y)$ by additivity.
This is at least $d(f(V)X_b:f(W)X_b+Y)$, since
$f(V\cap W)X_b\subseteq f(W)X_b$ and $d(J_1:J_3)\le d(J_1:J_2)$
for right ideals $J_1$ and $J_2\subseteq J_3$.
These dimension identities hold by Lemma~\ref{lem:adddim}
even for arbitrary submodules.

\proofstep{Adjoining the copies of $V$}
Starting with $I$, adjoin the submodules
$e_a V$ in any order, writing $I'$ for
the submodule just before one addition.
Use \eqref{eq:near103} with $W=e_a^{-1}I'$.
For each $b$, left multiplication by $t_a$ preserves $Y$
and sends $f(W)X_b$ into $g(I')X_b$. It therefore induces
a surjection from the image of $f(V)X_b$ modulo $f(W)X_b+Y$
onto the image of $g(I'+e_a V)X_b$ modulo $g(I')X_b+Y$,
since $g(e_a v)=t_a f(v)$. Summing gives
\[
 \sum_b d(g(I'+e_a V)X_b:g(I')X_b+Y)
 \le \lambda\big(\ell(I'+e_a V)-\ell I'\big)+\epsilon ,
\]
where $e_a$ identifies $V/(V\cap W)$ with $(I'+e_a V)/I'$.
Put $I^+=I+\sum_a e_a V$. Telescoping for each $b$
and using $\ell I^+-\ell I\le c$ yields
\[
 \sum_b d(g(I^+)X_b:g(I)X_b+Y)\le\lambda c+|B|\epsilon .
\]
The codimension loss occurs once because the same $V$ and
the same chain of coefficient submodules serve every $b$.

\proofstep{Returning to the full ideal}
By the spanning condition and commutation,
\[
 f(V)D\subseteq Y+\sum_b q_b g(I^+)X_b .
\]
Each $q_b$ maps $g(I)X_b+Y$ into $g(I)D+Y$.
Taking images modulo this last ideal and adding their lengths gives
\[
 1-\delta\le\ell(f(V)D)
 \le\ell(g(I)D)+d(Y:g(I)D)+\lambda c+|B|\epsilon .
\]
The extreme bounds are independent of $V$. Let $\epsilon$
decrease to zero and then let $\lambda$ decrease to $R_*/c_0$.
Since $d(Y:g(I)D)\le\ell Y$, this proves the general assertion.
Taking $X_b=X$ and $X'_b=X'$ gives $R_*\le|C|R$
and proves the original estimate.
\end{proof}

\subsubsection{A sharper starting estimate}

For later use we express the real parameter bound of
Corollary~\ref{cor:cost102} in terms of the desired image
length and give a simpler square-root estimate.

\begin{lemma}\label{lem:c20-sharp}
In the setting of Proposition~\ref{prop:cost100},
let $\mu\ge1$, $E=E_\mu(U)$, and let the
coefficient submodule $I$ have codimension
at most $c$. Then
\begin{equation}\label{eq:loss103}
   \ell J_e \ge \rho(e)(E-\sqrt{2c/\mu}).
\end{equation}
For the map of Theorem~\ref{thm:box102},
every finite $U\subset F$, $\mu\ge1$ and
$c\ge0$, with $E=E_\mu(U)$,
\begin{equation}\label{eq:sharp103}
 (\sigma(j f\otimes1))_{f\in U}
      \text{ satisfies }\
       \mathcal R_T(c,1-E+\sqrt{2Ec/\mu}).
\end{equation}
More precisely, for $0<s\le E$ the conclusions
$\ell J_e\ge s\rho(e)$ and $\mathcal R_T(c,1-s)$ in
their respective settings hold whenever
\[
                 c\le\mu\big(E-s+s\log(s/E)\big).
\]
\end{lemma}

\begin{proof}
Both Proposition~\ref{prop:cost100} and
Corollary~\ref{cor:cost102} give the same lower bound
$(E(1-\exp(-t))-c/\mu)/t$ for the respective lengths,
dividing the first by $\rho(e)$ when positive.
If $\rho(e)=0$ its assertion is automatic.
To guarantee a lower bound $s$ it suffices that
$c/\mu\le E(1-\exp(-t))-st$. For $0<s<E$ the right
side is maximal at $t=\log(E/s)$ by differentiation,
giving the claimed threshold. For $s=E>0$ the threshold
is zero and we take $t\downarrow0$ in the length bound.

For $0<s\le E$ we have
\[
 E-s+s\log(s/E)=\int_s^E\log(E/u)\,du
          \ge\int_s^E(1-u/E)\,du=\frac{(E-s)^2}{2E}.
\]
Thus $s=E-\sqrt{2Ec/\mu}$ works whenever positive,
and otherwise the corresponding lower bound follows
from nonnegativity. This proves \eqref{eq:sharp103}
and also \eqref{eq:loss103} since $E\le1$.
\end{proof}

In Lemma~\ref{lem:c20-sharp} the improving factor $E$ comes from
the geometric sum in the recursion and
does not require $a_1\le E$. For instance
$a_1=1$ when $U$ contains one, even if
$E<1$.

\subsection{Polytopes enlarged along all the directions}
\label{sec:degree104}

\sectionopening{In this subsection, we apply
Theorem~\ref{thm:box102} to the polytopes $P+L\Sigma$ enlarged along
all the directions $\tau_i$, assuming \eqref{eq:nonzero104}. This gives
a sequence of actions $\sigma_n$ with the injectivity and spanning
properties of Theorem~\ref{thm:degree104}. As a consequence,
$\rho(P(C_1,\ldots,C_s))\to1$ for every nonzero polynomial $P$ in the
images $C_i$ of the point units (Corollary~\ref{cor:unit104}).}

Return to the notation of Lemma~\ref{lem:label19},
with $U$ there equal to $V$ here. Use all
$s\ge1$ directions $\tau_i=(v_i,m_i)$
and put
\[
        \Sigma=\sum_{i=1}^s [0,\tau_i],
 \qquad A=\prod_{i=1}^s f_i,\qquad f_i=[[0,\tau_i]] .
\]
We keep the symbol $B$ for the absorbing
polytope of the base space in this section.
Use the module $N$ and functional $\chi$
of Proposition~\ref{prop:source101}. The
hypothesis in this section is
\begin{equation}\label{eq:nonzero104}
                   \chi(zA)\ne0
             \quad\text{for some }z\in\mathcal C(V).
\end{equation}
The complementary case, $\chi(zA)=0$ for all
$z\in\mathcal C(V)$, is treated separately.
The directions enter through their actual
point units $u_i=u(v_i,m_i)$ of
\S\ref{sec:cuts34}. In particular we do
not assume algebraic independence of the
Laurent monomials $t^{m_i}$.

\subsubsection{A sequence of common actions}

\begin{theorem}\label{thm:degree104}
Fix a polytope $H$ in $V$ and an integer
$b\ge0$. Under \eqref{eq:nonzero104}
there are integers $\Lambda_n\to\infty$,
$L_n=(b+1)\Lambda_n$, and data as in
Theorem~\ref{thm:box102}, with
$t_n=\Lambda_n^{-s}$, action
$\sigma_n$ and support $T_n$. They satisfy
the following assertions.
\begin{enumerate}
\item Write $u^{(n)}$ for the idempotent
of rank $t_n$. There is an ordered list
of finite intertwining rows at stage $n$,
all supported on $T_n$, such that for
every polytope $P$ there is an integer $k(P)$,
independent of $n$, for which the first $k(P)$ rows
are jointly injective on
\[
              u^{(n)}N(P+b(H+\Lambda_n\Sigma))
\]
for all sufficiently large $n$.
\item Put $C_i=\sigma_n(u_i)$ at stage $n$.
For every polytope $D'$ and every
$\epsilon>0$ there is a constant $C>0$
such that for all sufficiently large $n$
there are right ideals $X,X',Z$ of $D$
satisfying
\begin{align}
 D &= Z+\sum_{0\le w_i\le L_n} C^w X,
   &\ell X'&\le C/L_n^s,\qquad
      \ell Z\le\epsilon,\label{eq:thin104}\\
 \sigma_n(a)c X&\subset X'
    &&(a\in\mathcal A_J(D')),\nonumber\\
 \sigma_n(a)c Z&\subset Z
    &&(a\in\mathcal A_J),\nonumber
\end{align}
where $C^w=\prod_i C_i^{w_i}$ and $c$
is any element supported off $T_n$.
All $C_i$ are supported on $T_n$.
In fact $Z=0$ and the same $X$ works for all $D'$ at
each stage. The constant $C$ can be chosen independently
of $\epsilon$ and uniformly for $D'$ in any bounded family.
\end{enumerate}
\end{theorem}

\begin{proof}
\proofstep{Growth of the lengths}
The support functions of $[0,\tau_i]$ and $[0,-\tau_i]$
differ by a linear function and have disjoint nonzero loci.
Thus the two classes agree and their product is zero.
Since $f_i^2=0$,
\begin{equation}\label{eq:poly104}
           v(P+L\Sigma)=
             \chi\left(e^{[P]}\prod_i(1+L f_i)\right)
                           \qquad(L=0,1,\ldots).
\end{equation}
Thus $L\mapsto v(P+L\Sigma)$ is a polynomial of degree at
most $s$ with coefficient of $L^s$ equal to $\chi(e^{[P]}A)$,
and $v(P+L\Sigma)\ge0$ for $L\in\mathbb Z_{\ge0}$.
The span assertion in the proof of
Lemma~\ref{lem:shift30} and
\eqref{eq:nonzero104} give a polytope
$P_*$ with $\chi(e^{[P_*]}A)>0$. Take a cofinal increasing
sequence $P_1,P_2,\ldots$ containing
$P_*$, for instance the successive convex
hulls of its union with a growing finite
list of points exhausting $V$. This uses
countability of $V$. By monotonicity
and \eqref{eq:poly104} there are $c_*>0$
and $C_j>0$ with
\[
       c_* L^s\le v(Q_j(L))\le C_j L^s,
 \qquad Q_j(L)=P_j+\Sigma+L\Sigma
\]
for each fixed $j$ and all sufficiently
large $L$. The lower constant works
simultaneously for all $j$ by comparison
with $P_*$.

\proofstep{The stages}
To control all the blocks, choose weights before choosing
the scale. Put $\lambda_1=1$ and for $j\ge2$ put
\[
 \lambda_j=\frac{2^{-j}}{1+v(P_j+P_j+\Sigma)} .
\]
At stage $n$ set $w_j=\lambda_j$ for $2\le j\le n$ and
$w_1=1-\sum_{j=2}^n\lambda_j$. Thus $1/2\le w_1\le1$
and $\lambda_j/2\le w_j\le\lambda_j$ throughout the list.
Choose once for each $j$ a positive integer
$n_j\ge 2(b+1)^s C_j/\lambda_j$.
Choose $\Lambda_n\ge n$ large enough that the growth bounds
hold for $1\le j\le n$ at $L=L_n$ and $c_*L_n^s\ge1$. Then
\[
   t_n v(Q_j(L_n))\le (b+1)^s C_j\le n_j w_j,
                 \qquad w_j\le v(Q_j(L_n)).
\]
Apply Theorem~\ref{thm:box102} to these
polytopes and weights. Order the extra
rows by successive groups of sizes $n_j$.
For $P+bH\subseteq P_j$ we have
$P+b(H+\Lambda_n\Sigma)\subseteq Q_j(L_n)$
for $n\ge j$, since the segment sum
contains zero. This gives the first
assertion with $k(P)=\sum_{i\le j}n_i$.

\proofstep{The ideals $X,X',Z$}
Write $\beta_j$ for the maps at stage $n$, put $L=L_n$,
and take
\begin{align*}
 X&=\sum_{j=1}^n\beta_j N(P_j+\Sigma),\qquad Z=0,\\
 X'&=\sum_{j=1}^n\beta_j N(D'+P_j+\Sigma).
\end{align*}
For a bounded family of $D'$ choose $k$ so that all are
contained in $P_k$, by first enclosing the family in one
polytope. For $j\ge\max(2,k)$ monotonicity gives
\[
 \lambda_j v(D'+P_j+\Sigma)
 \le\lambda_j v(P_j+P_j+\Sigma)\le 2^{-j}.
\]
Thus by \eqref{eq:size102}
\[
 \ell X'\le\frac{1}{c_* L^s}
        \sum_{j=1}^n\lambda_j v(D'+P_j+\Sigma)
 \le\frac{1+\sum_{j<\max(2,k)}\lambda_j v(P_k+P_j+\Sigma)}
          {c_* L^s}.
\]
This bound includes every block, even when $n<k$, and
requires no change to the actions after $D'$ is specified.
Each $c$ supported
off $T_n$ commutes with the row entries
and preserves $N(P)$ diagonally, by the
generator property. The intertwining and
action rules give the two inclusions of
\eqref{eq:thin104}. From \eqref{eq:blocks102}
the $C_i$ have supports on $T_n$, since
each coordinate action on a point unit
equals $r(x(v_i))$ times a rational
scalar, and $x(v_i)$ is fixed by all
permutations.

\proofstep{Spanning}
For the spanning assertion use
\begin{equation}\label{eq:moves104}
       N(P_j+\Sigma+L\Sigma)
          =\sum_{0\le w_i\le L}
                        u^w N(P_j+\Sigma),
\end{equation}
where each unit acts coordinatewise. In one direction use
\[
 [0,(L+1)\tau_i]=\bigcup_{k=0}^{L}\big(k\tau_i+[0,\tau_i]\big).
\]
Successive unions are convex and stay
so after addition of any common summand.
Use \eqref{eq:polyexact} and the exact
translation by unit actions and then
repeat in each direction. This proves
\eqref{eq:moves104} even if the directions
satisfy linear relations. Apply all $n$ intertwining rows $\beta_j$.
By \eqref{eq:size102} their images of the respective left
sides are their full ranges, whose sum is $D$. The right
sides map into $\sum_w C^wX$, proving the spanning claim.
\end{proof}

\subsubsection{A polynomial in the point units}

\begin{corollary}\label{cor:unit104}
For each fixed nonzero
$P\in\Q[z_1,\ldots,z_s]$,
\[
              \lim_{n\to\infty}
                       \rho\big(P(C_1,\ldots,C_s)\big)=1 .
\]
More precisely, if $\deg_{z_i}P\le d$ for $1\le i\le s$, then
\[
 1-\rho\big(P(C_1,\ldots,C_s)\big)\le 2^{s-1}s C d/L_n
\]
with $C$ from \eqref{eq:thin104} for $D'=\{0\}$. In particular
$\rho(P_n(C_1,\ldots,C_s))\to1$ for nonzero $P_n\in\Q[z_1,\ldots,z_s]$
with $\max_i\deg_{z_i}P_n=o(L_n)$, the $C_i$ being taken at stage $n$.
Thus in any rank ultraproduct along a
nonprincipal ultrafilter on these stages,
each fixed nonzero rational polynomial in the limiting
operators is a unit. For $P_n$ as above, the class of
$(P_n(C_1,\ldots,C_s))_n$ is likewise a unit.
\end{corollary}

\begin{proof}
Take $D'=\{0\}$ and $Z=0$
in Theorem~\ref{thm:degree104}. Thus
$\ell X\le\ell X'\le C/L^s$ by using
$a=c=1$, where $L=L_n$. Choose the
lexicographically greatest exponent
$\alpha$ of $P$. Put
$d=\max\{\nu_i:z^\nu\text{ occurs in }P,\
                  1\le i\le s\}$.
At any stage consider $w$ in the box
$[0,L]^s$ with $\alpha_i\le w_i\le L-d+\alpha_i$.
Multiplying the polynomial by $C^{w-\alpha}$
shows
\[
         C^w X\subseteq P(C)D+
                \sum_{\substack{w'<_{\rm lex} w\\
                                  0\le w'_i\le L}} C^{w'} X .
\]
Indeed the coefficient of $z^\alpha$ is
a nonzero rational and $w-\alpha+\nu$
stays in the box for every exponent $\nu$.
By induction only boundary terms are needed modulo $P(C)D$.
For each of the $s$ coordinates there are at most $d$ excluded
values, hence at most $ds(L+1)^{s-1}$ boundary terms, each
of length at most $C/L^s$. Hence by
\eqref{eq:thin104},
\[
 1\le \rho(P(C))+ds(L+1)^{s-1} C/L^s
        \le \rho(P(C))+2^{s-1}s C d/L .
\]
The same boundary count works when the interior is empty.
In the rank ultraproduct the resulting element $a$ has rank
one. If $aya=a$, both $ay$ and $ya$ are idempotents of rank
one. Their complements vanish by faithfulness, so $y$ is an
inverse.
\end{proof}

\subsection{The full rank bound before changing coefficients}
\label{sec:grid105}

\sectionopening{In this subsection, we combine
Theorem~\ref{thm:degree104} with Proposition~\ref{prop:mon103} and
Lemma~\ref{lem:c20-sharp} to bound below the ranks of matrices of
displaced copies of $\sigma_n$ (Theorem~\ref{thm:diff105}), using
Lemmas~\ref{lem:den105} and~\ref{lem:rows105}. In a rank ultrapower
this gives \eqref{eq:diff39} for the limiting action.}

We apply Theorem~\ref{thm:degree104}
to all degrees in \eqref{eq:diff39}.
The result concerns the simultaneous
copies of $\sigma_n$. A later change
of coefficients must preserve their
matrix ranks. In this section assume
also \eqref{eq:narrow15}, to use
Theorem~\ref{thm:filter35}.

\begin{lemma}\label{lem:den105}
For every $\delta>0$, eventually at
$\{0\}$ for $U\subset F$ finite, there
are $u,y\in\mathcal A$ with $\rho(y)\le\delta$
such that
\[
               j f\in u\mathcal A(B)+y\mathcal A
                           \qquad(f\in U).
\]
One may take $u$ invertible and use just one test
$e_{\{0\},1/2}(U)<\gamma$ in \eqref{eq:defect35}.
\end{lemma}

\begin{proof}
Choose a positive integer $q$ and $\theta>0$ with
$q\theta+1/q<\delta$, and set
$\gamma=\min(1,v_{1/2})\theta$. The proof of
Theorem~\ref{thm:filter35} with $D=\{0\}$, scale $1$
and $\zeta=\delta$ gives \eqref{eq:den34} under this test.
Thus for a common unit $\sigma$ and common $y_0$ of rank
at most $\delta$,
\[
 \epsilon(j f)\omega(\sigma)=b_f+y_0 a_f,\quad
 b_f\in\mathcal A(B),\quad a_f\in\mathcal A .
\]
Put $v=\omega(\sigma)^{-1}$. Commutation between the two
copies gives $\epsilon(j f)=v b_f+v y_0 a_f$.
Choose one permutation $g$ agreeing with $\epsilon$ on the
finite set $U$ by extension on a common countable support.
Its inverse acts coordinatewise on $\mathcal A$ and preserves
the filtration: use the construction of Lemma~\ref{lem:copies29}
with $g_m=g^{-1}$, acting on the first copy twice so that the
section spans and the corner idempotents are fixed setwise.
Since $g^{-1}\epsilon(j f)=j f$ on this list, we can take
$u=g^{-1}(v)$ and $y=g^{-1}(v y_0)$. Multiplication by the
unit and the permutation preserve rank.
\end{proof}

\begin{lemma}\label{lem:rows105}
Let $x=(x_i)_{i\in I}$ satisfy
$\mathcal R_T(c,\delta)$ and suppose
each $x_i$ is supported in $\Omega_0\cup T$.
If $h\ge1$ is integral with $h-1\le c$ and the
$\sigma_j$ are $h$ permutations fixing
$\Omega_0$ pointwise with $\sigma_j T$
pairwise disjoint, then
\[
             \rank(\sigma_j\cdot x_i)_{j,i}
                                      \ge h(1-\delta).
\]
\end{lemma}

\begin{proof}
Insert the rows successively and let
$W\subset D^I$ be the kernel of the
preceding rows. At step $j$ one has
$\operatorname{codim}W\le j-1$. Choose a countable
support $S$ of those rows disjoint from
$\sigma_j T$. Inject $\Omega$ into
$\Omega\setminus\sigma_j T$ fixing $S$,
by matching the complements, both of
cardinality $|\Omega|$. This gives a
unital rank-preserving homomorphism $m_0$
fixing the preceding entries. It carries
$W$ into $W$ entrywise. Now use
$m=\sigma_j^{-1}\circ m_0$ in
$\mathcal R_T(c,\delta)$. Applying
$\sigma_j$ back to \eqref{eq:form102},
we see that the span of the values of
the new row on $m_0(W)$ has length at
least $1-\delta$. Write $R_j$ for the first $j$ rows together
and $u_j$ for the new row. Under projection onto the first
$j-1$ coordinates, the kernel on $\operatorname{im}R_j$
identifies with $u_j(W)\supseteq u_j(m_0(W))$. Thus
\[
 \rank R_j-\rank R_{j-1}=\ell u_j(W)\ge1-\delta.
\]
\end{proof}

\begin{theorem}\label{thm:diff105}
Under \eqref{eq:nonzero104} and the
preceding assumptions, take the data
of Theorem~\ref{thm:degree104}.
For each $\epsilon_0>0$ there exist
$\beta>0$ and $\mathcal Z\in\mathcal F_{\{0\}}$
such that for every sufficiently large
$n$ the following holds for all finite
$U\in\mathcal Z$, all $\mu\ge1$ and
integers $0\le d<L_n$ with
\[
                 E_\mu(U)\ge1-\beta .
\]
The row
\[
    y_{f,\nu}=\sigma_n((j f\otimes 1)u^\nu),
 \qquad f\in U,\qquad 0\le\nu_i\le d
\]
satisfies $\mathcal R_{T_n}(\beta\mu(d+1)^s,
\epsilon_0)$. In particular each matrix
of $h\le\beta\mu(d+1)^s$ simultaneous
displaced copies, with $h$ a positive
integer and the displacements as in
Lemma~\ref{lem:rows105}, has rank at least
$(1-\epsilon_0)h$.
In fact the same constants work for arbitrary nonnegative
integer degrees $d_i$, with $0\le\nu_i\le d_i$ and
$(d+1)^s$ replaced by
\[
                  K_L=\prod_i(1+\min(d_i,L_n)).
\]
The rank conclusion then holds for $h-1\le\beta\mu K_L$.
\end{theorem}

\begin{proof}
\proofstep{Choice of the constants}
We may take $0<\epsilon_0\le1$. Fix
$\delta=\epsilon_0/3$, $\eta=\delta/2$.
Take $\mathcal Z$ to be the single neighborhood in
Lemma~\ref{lem:den105} for this $\delta$.
Use Theorem~\ref{thm:degree104} with $D'=\bar B$,
the copy of $B$ in $V$, and $Z=0$, obtaining a constant
$C>0$ independent of $\delta$. Fix
\[
           \beta=\eta^2\min(1,\delta/(2^s C)).
\]
These choices precede $n,U,\mu,(d_i),h$.
At a stage above the threshold put
$L=L_n$, $\sigma=\sigma_n$, $T=T_n$ and
$x_f=\sigma(j f\otimes1)$.
By \eqref{eq:sharp103} the row satisfies
$\mathcal R_T(c_0,\delta)$ for $c_0=\eta^2\mu$ since
$\beta+\sqrt2\,\eta\le(\eta+\sqrt2)\eta\le2\eta=\delta$
using $\eta\le1/6$. No unit column is required.

\proofstep{The ideals}
Write $j f=v b_f + y a_f$ using
Lemma~\ref{lem:den105}, with $b_f\in\mathcal A(B)$.
View $\mathcal A$ inside $\mathcal A_J$.
Take $X,X'$ from \eqref{eq:thin104} with $Z=0$ and put
\[
               X''=\sigma(v)X',\qquad Y=\sigma(y)D .
\]
Then $\ell X''\le C/L^s$ and $\ell Y\le\delta$ by
rank preservation on $\mathcal A$. For any $c$ supported
off $T$,
\[
 x_f c X\subseteq \sigma(v)\sigma(b_f)cX+\sigma(y)D
                  \subseteq X''+Y
\]
since $b_f$ is a section on $\bar B$. This calculation
keeps $c$ on the right of $\sigma(b_f)$. The point units
are central in $\mathcal A_J$, so their images $C_i$
commute with every $x_f$ and $\sigma(y)$, and preserve
$Y$. These images are supported on $T$.

\proofstep{Application of Proposition~\ref{prop:mon103}}
Put $k_i=1+\min(d_i,L)$, so $K_L=\prod_i k_i$.
Use as $t_a$ the monomials $C^\nu$, $0\le\nu_i<k_i$,
and as $q_b$ the products $\prod_i C_i^{k_i w_i}$,
$0\le w_i\le\lfloor L/k_i\rfloor$.
Writing each exponent $0\le v_i\le L$ as $k_iw_i+\nu_i$
gives the spanning condition by \eqref{eq:thin104}.
The number of quotient monomials is at most
\[
 \prod_i (1+\lfloor L/k_i\rfloor)\le (2L)^s/K_L ,
\]
since $1+\lfloor L/k_i\rfloor\le 2L/k_i$ for $k_i\le L$,
and $1\le 2L/(L+1)$ for the remaining case $k_i=L+1$.
For target codimension $\beta\mu K_L$ the loss is at most
\[
 2\delta+\frac{(2L)^s}{K_L}\frac{C}{L^s}
                  \frac{\beta\mu K_L}{\eta^2\mu}
 \le3\delta=\epsilon_0 .
\]
Adding any omitted columns preserves this bound: the inverse
image of a coefficient submodule under extension by zero
has no larger codimension, since the induced map on quotients
is injective. Its row values are among the original values
on the larger submodule.
The rank bound follows from
Lemma~\ref{lem:rows105}, since
\eqref{eq:blocks102} expresses every
entry using the common odd support
$T$ and countably many positions in
$\Omega_0$.
\end{proof}

In particular one may take a nonprincipal
rank ultrapower of $D$ on $n$ and the
action $a\mapsto[\sigma_n(a)]$.
For each fixed test $U,\mu,d,h$ the
hypothesis $d<L_n$ is eventually automatic.
Choose a countable set in $\Omega_1$
containing all $T_n$ and use permutations
moving this single set to pairwise
disjoint copies while fixing $\Omega_0$.
By Lemma~\ref{lem:extend44} the limiting
matrix satisfies \eqref{eq:diff39}, and
Corollary~\ref{cor:unit104} gives all
polynomial units. This gives both
requirements on an action alone. To
represent the pieces at the required
corner one must still realize their
lengths and inclusions compatibly with
that action or with one preserving these
simultaneous ranks.

\section{Lengths, submodules and joint ranks}\label{sec:grp31}

\sectionopening{In this section, we use the actions $\sigma_n$ of
Section~\ref{sec:grp30} to build modules whose lengths are changed in
a controlled way. Subsection~\ref{sec:real106} gives one functor
$\Phi$ for a whole family of filtered modules
(Proposition~\ref{prop:family106}) and identifies the limiting
functional $\lambda$ (Corollary~\ref{cor:two106}).
Subsection~\ref{sec:carrier107} replaces the detecting rows of
Theorem~\ref{thm:degree104} by places and changes the coefficient
module (Lemma~\ref{lem:tensor107} and Corollary~\ref{cor:c20-images}).
Subsection~\ref{sec:joint108} computes the ranks of matrices containing
both the original point rows and displaced copies of the action
(Theorem~\ref{thm:joint108}). Subsection~\ref{sec:step109} combines
these results to add one copy of the sections to a module, together
with submodules $Z_\alpha$ of prescribed relative lengths
(Theorem~\ref{thm:step109} and Corollary~\ref{cor:c20-detect}). This
step is iterated in Section~\ref{sec:grp32}.}

\subsection{Changing lengths in one family of modules}
\label{sec:real106}

\sectionopening{In this subsection, we construct, simultaneously for a
family of filtered modules $W$ with length functionals $\mu_W$, one
functor $\Phi$ with $\ell\Phi W=\mu_W(\nu_\Lambda)$
(Proposition~\ref{prop:family106}). We then compute the limit of the
normalized lengths $z_\Lambda(P)$ as $\Lambda\to\infty$
(Corollary~\ref{cor:two106}).}

For the rest of the construction we must compare
different coefficient modules by actual maps.
Having a realization for each module separately
would fail to give even the map from a submodule
to its ambient object. We give the simultaneous
version first, and identify exactly which functional
must be realized in the limit.

\subsubsection{One functor for the whole diagram}

Work over the group $V$ and with the algebra
$\mathcal A_J$ of Theorem~\ref{thm:blocks30}.
Take the $s\ge1$ directions of
\S\ref{sec:degree104}, including the distinguished
direction of Lemma~\ref{lem:label19}. Write
$D_0,D'_0$ for the two effective divisors summing to
$I_i$, keeping $D$ for the coefficient ring.
Thus, with the notation of that lemma, suppose
\begin{equation}\label{eq:local106}
 \Theta q\in I_{D_0\wedge D'_0}(\mathcal A_J),
 \qquad \xi=\Theta[D_0]q,\qquad
           f_j\xi=f_j A=0\quad(1\le j\le s).
\end{equation}
The last identities follow from the lemma.
The group $V$ has nonzero rational span. The
version of the tests for point groups in
\S\ref{sec:map29} applies. The shift required
for the algebra in \S\ref{sec:tests27} is
$\iota_*\Delta+S_J$ by Theorem~\ref{thm:blocks30}.
The modules used below already incorporate their
own shifts.

\begin{proposition}\label{prop:family106}
There exist a polytope $H$, an integer $b\ge0$
and a real polynomial $p$ of degree at most $b$
with $p(1)>0$ as follows. Put
\begin{equation}\label{eq:cost106}
        h=H+\Lambda\Sigma,\qquad
        \nu_\Lambda=p(e^{[h]})+\Lambda^s\xi
                         \qquad(\Lambda\in\mathbb Z_{\ge1}).
\end{equation}
Let $R$ be a rational algebra. Take any set of
filtered $\mathcal A_J$-modules $W$ with commuting
left $R$-action, with the inclusion and translation
rules and \eqref{eq:polyexact}, as in
\S\ref{sec:real19}. Suppose given a common additive
nonnegative isomorphism-invariant length on the
$R$-subquotients of finite sums of pieces, finite
there, and functionals $\mu_W$ on $\mathcal C(V)$
with
\[
                 \ell_R W(P)=\mu_W(e^{[P]})
\]
for all nonempty polytopes. At any fixed $\Lambda$
there is one rational linear functor $\Phi$ on
this family, with all section-preserving maps
commuting with both actions, into modules over
a rational algebra $R'$ with additive nonnegative
length. It has the following properties.
\begin{enumerate}
\item $\ell_{R'}\Phi W=\mu_W(\nu_\Lambda)$.
\item If $f:W\to W'$ is injective on $W(bh)$,
then $\Phi f$ is injective.
It suffices that $\ell_R(\ker f\cap W(bh))=0$.
\item A sectionwise short exact sequence gives
a short exact sequence of actual $R'$-modules.
\end{enumerate}
One can include finite direct sums throughout.
There is a corresponding assertion for $-\xi$.
\end{proposition}

\begin{proof}
\proofstep{One exact functor on the pieces}
Enlarge the family by finite direct sums, with
the sums of the functionals. In the proof of
Theorem~\ref{thm:detect29} take the full category
of $R$-subquotients of finite sums of pieces
from the entire family. A set of modules still
suffices up to isomorphism. Kernels and cokernels
remain in this category. Use one exact rational
functor $J_1$ supplied by
Theorem~\ref{thm:enlarge20} for this category.
For each $W$ take the directed union
$\bigcup_P J_1 W(P)$ via the resulting monomorphisms.
All multiplications on pieces, including by the
point units and their inverses, pass to this
union, with the action of the filtered algebra
given by its sections. Indeed the multiplication
laws, the comparisons on enlarging pieces and
the linear identities are identities of maps on
pieces. The same argument gives the functor on
maps between the unions, even if originally one
specified larger ambient modules than the unions
of the pieces. On each piece, $J_1$ preserves
the length, injections and short exact sequences.
This also proves \eqref{eq:polyexact} there, by
applying $J_1$ to the sequence for a convex union
with maps $x\mapsto(x,-x)$ and $(x,y)\mapsto x+y$.

\proofstep{Uniformity of the test}
Here the hypothesis on supports is the first relation
of \eqref{eq:local106} in the ideals of
\S\ref{sec:tests27}. The two product identities in that
display alone would not supply it. By Lemma~\ref{lem:label19}
the relation gives $\xi\in I_{I_i}(\mathcal A_J)$.
The tests defining this ideal range over all allowed
coefficient rings and all their finite test objects.
Consequently the threshold stage for this relation can be
fixed before the choice of $R$, the family or $J_1$.
Theorem~\ref{thm:support27} applies with $B=\xi$ in its
notation. In its construction the group contains the old
stage, the needed direction classes and the linear functions
of the vertex pairs for $H+\Lambda\Sigma$. The vertex count
is fixed for positive $\Lambda$ by Proposition~\ref{prop:chart19}.
The extension to the point group in \S\ref{sec:map29}
keeps the vertices in $V$. The algebra shift is the one
given above by Theorem~\ref{thm:blocks30}.

In particular the choice of the test does not require one
polarization containing every translation polytope of the
family as a summand. For each transformed module the
graded construction of \S\ref{sec:real19} uses all its
sections to form the sums at the divisors of this fixed
group. It is functorial since the maps preserve sections.
Proposition~\ref{prop:compare27} computes cohomology by
the localized complexes. At the nonnegative multiples of
$h$ the cohomology is the corresponding section in degree
zero by Proposition~\ref{prop:kos19}, so finiteness follows
from Lemma~\ref{lem:local27}. The bounded cuts and charge
of Corollary~\ref{cor:apply27} and the argument of
Theorem~\ref{thm:support27} supply the version of
Theorem~\ref{thm:real19} given by Theorem~\ref{thm:slack23}.
In particular $b$ and the charge coefficients are uniform
and the positive multiplier of the real charge can be
chosen once. This gives the polynomial in \eqref{eq:cost106}
and a single additive functor for each $\Lambda$.
Its length formula uses the original $\mu_W$ since $J_1$
preserves every section length. Sectionwise short exact
sequences remain such after $J_1$, so the exactness
assertion of Theorem~\ref{thm:real19} applies.

\proofstep{Kernels of length zero}
Let $\ell_R(\ker f\cap W(bh))=0$.
For $0\le n\le b$ multiplication by the point unit of
$(b-n)v$, for a vertex $v$ of $h$, embeds the kernel on
$W(nh)$ into the one on $W(bh)$ because
$nh+(b-n)v\subseteq bh$ and $f$ commutes with the action.
Therefore $\ell_R(\ker f\cap W(nh))=0$ for $0\le n\le b$,
also after the exact functor $J_1$. In the cohomology sequence of the
cone at each such twist the only possible cohomology outside
degree zero is precisely this kernel in degree $-1$.
It vanishes in the length quotient of
Lemma~\ref{lem:local27}. Thus the cone belongs to the same
sector as in the monomorphism argument of
Theorem~\ref{thm:real19}. The morphism is monic in the heart
and stays monic under Proposition~\ref{prop:freyd19},
which preserves kernels.

\proofstep{A common target for the diagram}
The target is rational linear by the construction
of Proposition~\ref{prop:freyd19}, and additive
functors between rational linear categories are
rational linear by unique division on Hom groups.
To realize the answers as modules, take a small
full abelian subcategory containing these images.
One can close the given set successively under
zero, finite sums, kernels and cokernels of all
maps between objects already chosen, then take
the union. Use Theorem~\ref{thm:enlarge20} again,
this time for the restricted length in this
subcategory. This preserves the length and the
asserted exact diagrams. Changing the sign of
$q$ gives the other assertion.
\end{proof}

\subsubsection{The two cases for the functional}

Write $p(X)=\sum_{j=0}^b a_j X^j$ and set
\begin{equation}\label{eq:lam106}
 \begin{aligned}
  \gamma&=\sum_{j=0}^b a_j j^s e^{j[H]},&
    \lambda(z)&=\frac{\chi((A\gamma+\xi)z)}{p(1)},\\
    z_\Lambda(P)&=
    \frac{\chi(e^{[P]}\nu_\Lambda)}{p(1)\Lambda^s},&
    z_\infty(P)&=\lambda(e^{[P]}).
 \end{aligned}
\end{equation}
Here $\chi(z)=\chi_J(e^{[S_J]}z)$, using the
functional for $N$ of
Proposition~\ref{prop:source101}. The shift in
this formula matters for the final test.

\begin{corollary}\label{cor:two106}
For all polytopes $P\subseteq P'$,
\[
 0\le z_\Lambda(P)\le z_\Lambda(P'),\qquad
 \lim_{\Lambda\to\infty}z_\Lambda(P)=z_\infty(P).
\]
One has
\[
             z_\infty(P+I_j)=z_\infty(P)
                        \qquad(1\le j\le s).
\]
There are the following consequences.
\begin{enumerate}
\item If \eqref{eq:nonzero104} fails, then
$\chi_J(\xi z)=0$ for every $z\in\mathcal C(V)$.
\item Otherwise take $\Lambda_n$ as in
Theorem~\ref{thm:degree104}, for $H,b$ in
Proposition~\ref{prop:family106}. For every
$\phi$ with $A\phi\in I_{\rm all}(\mathcal A_J)$,
\begin{equation}\label{eq:target106}
      \chi_J(\xi\phi)=
                p(1)\lambda(e^{-[S_J]}\phi).
\end{equation}
In particular $\chi_J(\xi\phi)=0$ whenever
$\lambda(e^{-[S_J]}\phi)=0$.
\end{enumerate}

There is also a sufficient condition independent of
the degree estimates. Let $K$ be the cone of finite
nonnegative real combinations of $e^{[P]}$ and
$e^{[Q]}-e^{[P]}$ for nonempty polytopes $P\subseteq Q$.
Write $\gamma_+=\gamma$ and form $\gamma_-$ with the
data of Proposition~\ref{prop:family106} for $-q$.
Then
\[
 -\chi(A\gamma_+ z)\le\chi(\xi z)\le\chi(A\gamma_- z)
 \qquad(z\in K).
\]
In particular $\chi_J(\xi\phi)=0$ whenever
\[
 \phi\in e^{[S_J]}\operatorname{span}_{\mathbb R}
 \{z\in K:\ \chi(Awz)=0\text{ for every }w\in\mathcal C(V)\}.
\]
\end{corollary}

\begin{proof}
Use the modules $Q\mapsto N(P+Q)$, with
right coefficients by passing to the opposite
algebra, and the dimension of Lemma~\ref{lem:adddim}
on their subquotients.
The exactness for a convex union persists under
addition of $P$, since support minima and maxima
both commute with addition of a fixed support
function. The numerical functionals are
$z\mapsto\chi(e^{[P]}z)$. Inclusions for ordered
$P$ are injective on every piece, so the first
two assertions follow from
Proposition~\ref{prop:family106}.
Expansion as in Proposition~\ref{prop:limit19} gives the limit.
Indeed $e^{j[h]}=e^{j[H]}\prod_i(1+j\Lambda f_i)$, so
\[
 [\Lambda^s]e^{j[h]}=j^s e^{j[H]}A,
 \qquad [\Lambda^s]\nu_\Lambda=A\gamma+\xi .
\]
For the segment assertion use $e^{f_j}=1+f_j$ and
$(A\gamma+\xi)f_j=0$ by \eqref{eq:local106}.

The local ideal membership in \eqref{eq:local106}
is a hypothesis of the construction. Since the ideal is
linear it holds also for $-q$, which replaces $\xi$
by $-\xi$ and leaves $A$ fixed. For each sign the
limiting functional is nonnegative on $K$ by the
two order assertions. Multiplying by its own
$p(1)>0$ gives $\chi((A\gamma_\pm\pm\xi)z)\ge0$.
This proves both inequalities without identifying
the two auxiliary polytopes or polynomials.
On the indicated subset of $K$ both bounds are
zero. Linearity and $\chi(\xi z)=\chi_J(\xi e^{[S_J]}z)$
give the assertion on the shifted span.

If \eqref{eq:nonzero104} fails, this subset is
all of $K$. The exponentials span by interpolation
in Lemma~\ref{lem:shift30}, and $e^{[S_J]}$ is a
unit, proving the first case. In the second case
the shift cancels exactly:
\[
 p(1)\lambda(e^{-[S_J]}\phi)
       =\chi_J(\gamma A\phi)+\chi_J(\xi\phi).
\]
The first term vanishes by Theorem~\ref{thm:blocks30},
since the global relations form an ideal. This proves
\eqref{eq:target106}. The same ideal argument shows
that $Az\in I_{\rm all}(\mathcal A_J)$ suffices for
the tests $\chi(Awz)=0$. For general $\phi$, knowing
$A\phi\in I_{\rm all}(\mathcal A_J)$ still leaves
the problem of writing $e^{-[S_J]}\phi$ as a linear
combination of elements of $K$ satisfying the tests
individually if one uses the two inequalities.
\end{proof}

\subsection{From detecting rows to submodules}
\label{sec:carrier107}

\sectionopening{In this subsection, we replace the detecting rows of
Theorem~\ref{thm:degree104} at a fixed stage by places, that is, single
rows satisfying \eqref{eq:row107}. We then change the coefficient ring
$D$ to a module $M$ with an action $\psi$ of $D$
(Lemma~\ref{lem:tensor107} and Corollary~\ref{cor:c20-images}). These
data are used in Subsection~\ref{sec:step109}.}

Fix a stage $n$ of
Theorem~\ref{thm:degree104}. For this section put
$\Lambda=\Lambda_n$, $t=\Lambda^{-s}$,
$u=u^{(n)}$, $\sigma=\sigma_n$, $T=T_n$.
Use $h,\nu_\Lambda$ of \eqref{eq:cost106}.
Write the ordered list of rows there as
$\pi_1,\ldots,\pi_k$, adding a zero row if
necessary to have $k\ge1$. Here $k$ can grow
with $n$. A bound by $k$ will not suffice for
detection in a limit.

\subsubsection{One row with all initial truncations}

Take matrix units $(E_{ij})_{1\le i,j\le k}$
of diagonal sum one from \S\ref{sec:reg39},
available for $D_3$ by Theorem~\ref{thm:base99}.
Move their common countable support by a permutation
into $\Omega_1\setminus T$, which is uncountable.
They then
commute with the entries of all the rows and
with all $\rho_i(a),\sigma(a)$, since the latter
elements are supported in $\Omega_0\cup T$ by
\eqref{eq:coord101} and \eqref{eq:blocks102}.
Put
\[
   w=E_{11},\qquad F_d=\sum_{j=1}^d E_{jj},\qquad
   L(P)=wuN(P),\qquad c=\sum_{j=1}^k E_{j1}\pi_j .
\]
All support conditions on rows refer to the
entries, and the product of a scalar and a row
uses left multiplication. The modules $L(P)$ are
generated by finitely many vectors supported in
$\Omega_1$ and are detected on finitely many
coordinates. They have the inclusion, action,
translation and exactness properties of $N(P)$
and
\begin{equation}\label{eq:len107}
             \ell_D L(P)=\frac{t}{k}\chi(e^{[P]}).
\end{equation}
Indeed apply the projection argument at the
start of \S\ref{sec:box102} first to $u$ and
then to $w$. The intermediate generators are
supported on $T$, and $\rho_D(w)=1/k$.

By a \emph{place} we mean a pair
$\alpha=(P,r)$ with $P$ a nonempty polytope
and $r$ a finite row supported in $\Omega_1$
such that
\begin{equation}\label{eq:row107}
  r_i\rho_i(a)=\sigma(a)r_i
       \quad(i\in\mathcal I,\ a\in\mathcal A_J),
   \qquad r|_{L(P+bh)}\ \text{is injective}.
\end{equation}
Write $P_\alpha=P$. Say $P$ is detected at $d$
if $1\le d\le k$ and $\pi_1,\ldots,\pi_d$
are jointly injective on $uN(P+bh)$.
In that case both $(P,c)$ and $(P,F_dc)$ are
places.

Intertwining follows from the commutations
above. For $x\in L(P+bh)$ and $j\le d$,
\[
 E_{1j}F_d c x=E_{11}\pi_j x=\pi_j x
\]
because $wx=x$. Since $x\in uN(P+bh)$ this
proves the assertion. For each fixed $P$ there
is a fixed $d$ with detection for all sufficiently
large stages by
Theorem~\ref{thm:degree104}, increasing $d$ to
one if the list needed was empty.

\subsubsection{Changing the coefficient module}

Let $M$ be a left module over a rational algebra
$R$, with positive finite length for an additive
nonnegative isomorphism-invariant length on
subquotients of its finite sums. Assume a unital
rational homomorphism
\[
             \psi:D\longrightarrow \operatorname{End}_R M .
\]
Call an $R$-submodule $X\subseteq M$ $D$-stable if
$\psi(D)X\subseteq X$. Use the induced actions on $D$-stable
submodules and their quotients. We allow such
modules $Y$ also when $\ell_R Y=0$. Write
$\psi_Y$ for the resulting homomorphism.

\begin{lemma}\label{lem:tensor107}
For each $P$ the map
\begin{equation}\label{eq:tensor107}
 L(P)\otimes_D Y\longrightarrow Y^{\mathcal I},
     \qquad x\otimes y\longmapsto(\psi_Y(x_i)y)_i
\end{equation}
is injective. Its image $L_Y(P)$ satisfies
$\ell_R L_Y(P)=\ell_D L(P)\,\ell_R Y$. The images are filtered
modules for the diagonal actions
$(\psi_Y\rho_i)_i$ and satisfy
\eqref{eq:polyexact}. They take short exact
sequences of such coefficient modules with
$D$-linear $R$-maps to short exact sequences on
each piece. At a place $(P,r)$ the map given by
the row $(\psi_Y(r_i))_i$ is injective on
$L_Y(P+bh)$.
Both the coordinate embedding on any finite
detecting set and the place embedding admit
$R$-linear left inverses on their images extended
to the entire target, natural in $Y$. The same
matrices over $D$ supported in $\Omega_1$ give
these inverses for every $Y$ by applying $\psi_Y$.
\end{lemma}

\begin{proof}
Write $X=L(P)$ for a coordinate embedding or
$X=L(P+bh)$ for a place. Let $G$ have as columns
a finite generating list of $X$ supported in
$\Omega_1$. Let $B$ denote the detecting projection
or the place row, respectively. The finite matrix
$C=BG$ has image a summand of its finite free
target by Lemma~\ref{lem:split39}. This image is
projective, so the surjection onto it from the
source splits. Composing a projection onto the
image with a section gives a matrix $U$ with
$CUC=C$. Fixing the countable support of $C$ in
$\Omega_1$, move the extra support of $U$ into
$\Omega_1$ by a permutation. The identity persists.
Since $B$ detects $X$, we have $GUC=G$ columnwise.

Now $GU$ maps the finite free target into $X$
and retracts $B|_X$. Tensor this identity with
$Y$. The resulting split injection is precisely
\eqref{eq:tensor107} followed by the projection
or the evaluated row, as is seen on elementary
tensors. Thus the map into the full product is
injective, and on its image $\psi_Y(GU)$ recovers
all coordinates from the value of the finite matrix $B$. These
formulas commute with every coefficient map in
the statement. They require neither flatness of
$Y$ nor interchange of tensor products with
infinite products. The choice of $U$ can depend
on the piece and on $B$.

For inclusions of pieces use a detecting projection
on the larger piece. All finitely generated
submodules in it are summands, so the inclusions
survive tensoring. The formula for the diagonal
action follows on elementary tensors.

A short
exact sequence of pieces for a convex union
splits over $D$ since its last term is projective.
This proves exactness for the resulting images.
For exactness in $Y$, tensoring by $L(P)$ is a
summand of taking a finite direct sum. Exactness
passes to such a summand by projecting a lift of a
kernel element.

To check the length define, for every admissible
right module $U$ of \S\ref{sec:cell41},
\[
                  d_Y(U)=\ell_R(U\otimes_D Y).
\]
This is finite, invariant under isomorphism,
additive on direct sums and takes the value
$\ell_R Y$ on $D$. If $\ell_D U\le\ell_D U'$,
realize the difference by another admissible
module. Lemma~\ref{lem:equal41} then shows $U$
is isomorphic to a summand of $U'$. Thus
$d_Y(U)\le d_Y(U')$ whenever $\ell_DU\le\ell_DU'$. Comparison of $m$ copies
of $U$ with free modules gives
\[
 \lfloor m\ell_D U\rfloor\,\ell_R Y
 \le m d_Y(U)\le \lceil m\ell_D U\rceil\,\ell_R Y .
\]
Dividing by $m$ and letting $m\to\infty$ proves
$d_Y(U)=\ell_D U\,\ell_R Y$, also for
$\ell_R Y=0$. Apply this to $L(P)$.
\end{proof}

A useful consequence is the following exact
identity of images.

\begin{corollary}\label{cor:c20-images}
Let $\psi':D\to\operatorname{End}_R M$ be another
homomorphism agreeing with $\psi$ on every element
supported in $\Omega_1$. Then for every $P$ the
images $L_M(P)$ for $\psi$ and $\psi'$ agree.
\end{corollary}

\begin{proof}
Use a generating list for $L(P)$ supported
in $\Omega_1$. Its elementary tensors with $M$
give the same vectors for both maps and generate
both images. This argument does not require an
identification of the two tensor products before
mapping into $M^{\mathcal I}$.
\end{proof}

\subsection{Joint ranks with the original point rows}
\label{sec:joint108}

\sectionopening{In this subsection, we compute the rank of a matrix
whose rows are point rows of Theorem~\ref{thm:points100} and displaced
copies of the row $(\sigma(j f\otimes1))_{f\in U}$ of
Subsection~\ref{sec:carrier107} (Theorem~\ref{thm:joint108}). In
particular \eqref{eq:kernel39} holds for this action.}

We check a compatibility of the common action
before moving it to a new ring. The grid
uses specified point maps, whereas
Theorem~\ref{thm:diff105} uses displaced
copies of the action. It is important to
control matrices containing both kinds of
rows. Even the rank with one extra row gives
information on the image of a kernel.

\begin{theorem}\label{thm:joint108}
Keep the data of \S\ref{sec:carrier107} and
write $r_*(f)=\sigma(j f\otimes1)$.
Choose $m$ point rows of distinct indices
from Theorem~\ref{thm:points100} and
$h_0$ permutations $\eta_i$ fixing
$\Omega_0$ pointwise with pairwise disjoint
$\eta_i T$. Suppose $m+h_0>0$. For any
finite column set $U\subset F$ the rank of
the matrix with these point rows and the rows
\[
                (\eta_i\cdot r_*(f))_{f\in U}
                          \quad (1\le i\le h_0)
\]
is exactly $a_{m+h_0}(U)$. For this matrix $M_*$,
on every admissible right ideal $X$
supported in $\Omega_1$ one also has
\[
          \ell M_*(X^U)\ge a_{m+h_0}(U)\ell X .
\]
More precisely, write $M_*=\binom P{R_*}$ with $P$
the point rows. Put $x=\ell X$ and
$\delta=a_{m+h_0}(U)-a_m(U)$, taking $a_0(U)=0$.
Then
\[
 \delta x\le \ell R_*(X^U\cap\ker P)
       \le \min\{\delta,(|U|-a_m(U))x\}.
\]
In particular \eqref{eq:kernel39} holds with $r_*$
and the original point maps. The rank identity and
both restricted estimates hold in a nonprincipal
rank ultrapower on $n$ for fixed rows of $P$, fixed
$U,h_0$ and permutations separating the union of the $T_n$.
\end{theorem}

\begin{proof}
\proofstep{Point rows and the section $r$}
The image $P(X^U)$ has length $a_m(U)x$ by
Lemma~\ref{lem:generic97} and \eqref{eq:tens41}.
Indeed the entries are supported in $\Omega_0$
and a projection onto $X$ can be chosen in $\Omega_1$
by Lemma~\ref{lem:split39}, moving any extra support
there while fixing the given generators. The formula
includes the empty point list. This settles $h_0=0$
at each stage.

For $h_0>0$ first replace $r_*$ by $r(f)=\pi(j f)$
from Theorem~\ref{thm:base99}. Write $M_0=\binom P R$
for this matrix and $a=a_{m+h_0}(U)$. The sets
$\eta_i S_*$ are disjoint since $S_*\subseteq T$.
Thus Theorem~\ref{thm:points100} gives
$\rank M_0=a$ and $\ell R(X^U\cap\ker P)\ge\delta x$.
Projection onto the point coordinates maps $M_0(X^U)$
onto $P(X^U)$ with kernel $0\oplus R(X^U\cap\ker P)$.
Adding lengths gives
\begin{equation}\label{eq:joint108}
  \rank M_0=a,\qquad
  \ell M_0(X^U)\ge a\,\ell X .
\end{equation}
This uses only the mixed estimate for the original
section, before changing the action to $\sigma$.

\proofstep{Equality on summands}
For any idempotent $e$ supported in
$\Omega_1$ commuting with the entries of
$M_0$, the inequality in \eqref{eq:joint108}
is equality for $X=eD$. Indeed the two images sum directly, so
\[
 a=\ell M_0((eD)^U)+\ell M_0(((1-e)D)^U)
 \ge a\rho(e)+a\rho(1-e)=a.
\]

\proofstep{Displaced copies}
Now use \eqref{eq:blocks102}, with
superscript $(i)$ denoting application
of $\eta_i$. For a tuple $\mathbf p$ of
block indices, one per displaced row, put
\[
    A_{\mathbf p}=\prod_i a_{p_i}^{(i)},
   \qquad B_{\mathbf p}=\prod_i b_{p_i}^{(i)},
   \qquad G_{\mathbf p}=\prod_i g_{p_i}^{(i)} .
\]
Different rows commute in these products by
disjoint support. We have
$A_{\mathbf p}B_{\mathbf q}=0$ for
$\mathbf p\ne\mathbf q$,
$A_{\mathbf p}B_{\mathbf p}=G_{\mathbf p}$,
and $\sum_{\mathbf p}B_{\mathbf p}A_{\mathbf p}=1$.
Thus $x\mapsto(A_{\mathbf p}x)_{\mathbf p}$
is an isomorphism
\[
               D\simeq\bigoplus_{\mathbf p}G_{\mathbf p}D,
\]
with inverse $(y_{\mathbf p})\mapsto
\sum_{\mathbf p}B_{\mathbf p}y_{\mathbf p}$,
using $G_{\mathbf p}A_{\mathbf p}=A_{\mathbf p}$.
All $G_{\mathbf p}$ commute with $M_0$ entrywise.
For a given displaced row the corresponding
factor commutes by \eqref{eq:blocks102} and
\eqref{eq:coord101}, and all the other factors
commute by disjointness. For a point row every
factor commutes by disjointness.

Moreover
\[
       A_{\mathbf p} r_*^{(i)}(f)
                       =r^{(i)}(f) A_{\mathbf p}.
\]
For the factor at $i$ this is the block
identity, since every coordinate map on
$j f\otimes1$ equals $r(f)$. The other
factors commute with both entries. The
isomorphism therefore takes the matrix
in the assertion to the sum of the
restrictions of $M_0$ to
$(G_{\mathbf p}D)^U$. The ranks add to
$a\sum_{\mathbf p}\rho(G_{\mathbf p})=a$
by the preceding equality case and the
isomorphism.

\proofstep{Restriction to $X^U$}
For the restriction to $X^U$, order the tuples
and use the successive images
\[
      X_{\mathbf p}=A_{\mathbf p}
            \Big(X\cap\bigcap_{\mathbf q<\mathbf p}
                                      \ker A_{\mathbf q}\Big).
\]
They are admissible and supported in $\Omega_1$
as in Lemma~\ref{lem:many98}. Injectivity of the tuple of
all $A_{\mathbf p}$ gives $\sum_{\mathbf p}\ell X_{\mathbf p}=\ell X$.
Apply the same filtration to $M_*(X^U)$. By intertwining,
each successive image contains
$M_0(X_{\mathbf p}^U)$, using lifts whose
earlier coordinates vanish. Summing \eqref{eq:joint108} gives
\[
 \ell M_*(X^U)\ge\sum_{\mathbf p}\ell M_0(X_{\mathbf p}^U)
 \ge a\sum_{\mathbf p}\ell X_{\mathbf p}=a\ell X.
\]

\proofstep{The kernel inequality}
Projecting again onto the point coordinates gives
\[
 \ell R_*(X^U\cap\ker P)=\ell M_*(X^U)-a_m(U)x
                  \ge\delta x .
\]
For $X=D$ equality holds by the full rank calculation.
The restricted image is contained in that full image
on the kernel, and its source has length
$(|U|-a_m(U))x$ by subtraction. This proves both
upper bounds. For one undisplaced row and the first
$m\ge1$ points we obtain
\[
 \ell B_m^0(U)=a_{m+1}(U)-a_m(U)
 \le a_m(U)/m\le E_m(U),\qquad
 \ell E_m^0(U)=a_m(U)
\]
by the same scalar inequalities as in
Theorem~\ref{thm:points100}, proving \eqref{eq:kernel39}.

Finally, in the ultrapower write $X$ as the image of
a finite row $C$ supported in $\Omega_1$. Choose
representatives of its entries supported there.
Indeed their supports over all stages have countable
union, so one permutation fixing a common countable
support of the classes in $\Omega_1$ moves all other
positions in this union into unused positions of
$\Omega_1$ without changing the classes. With $C_U$
the direct sum of one copy per column, $x$ and
$\ell M_*(X^U)$ are the ranks of $C$ and $M_*C_U$.
Lemma~\ref{lem:extend44} passes these and the full
rank to the limit. The kernel formula follows by
subtraction as above, with no lifting of kernel
vectors required.
\end{proof}

\subsection{Adding one copy of the sections}
\label{sec:step109}

\sectionopening{In this subsection, we apply
Proposition~\ref{prop:family106} once to a family of modules built from
$M$ and the places of Subsection~\ref{sec:carrier107}. The result is a
module $\widetilde M$ with an action of the centralizer $B_\psi$ and
submodules $Z_\alpha$ of relative length $z_\Lambda(P_\alpha)/k$
(Theorem~\ref{thm:step109}); Corollary~\ref{cor:c20-detect} bounds
these numbers. Section~\ref{sec:grp32} iterates this construction.}

Return to $M,R,\psi$ of
\S\ref{sec:carrier107} at fixed $n$. For a
module $Y$ of positive finite length write
$r_Y(X)=\ell(X)/\ell(Y)$ on submodules. We
will keep track of the following two equations
for a linear endomorphism $f$ and submodules.
\begin{equation}\label{eq:pair109}
            X\cap f^{-1}Y=U,\qquad fX+Y=V'.
\end{equation}
Here $V'$ just denotes the final submodule.
They describe inclusions $fX\subset Y$ by
taking $(U,V')=(X,Y)$, and an isomorphism
from $X$ onto $V'$ by taking $Y=U=0$.
For $f=1$ they describe intersection and sum.

We call $X\subset M$ stable in this section if
$\psi\sigma(\mathcal A_J)X\subseteq X$.
This is weaker than $D$-stability. Denote by
$B_\psi$ the centralizer of
$\psi\sigma(\mathcal A_J)$ in $\operatorname{End}_R M$.

\begin{theorem}\label{thm:step109}
There exist a module $\widetilde M$ of positive
finite length with coefficients $\widetilde R$
as in Proposition~\ref{prop:family106}, a unital
rational homomorphism
\[
       B_\psi\longrightarrow
           \operatorname{End}_{\widetilde R}\widetilde M,
             \qquad f\longmapsto \widetilde f ,
\]
an assignment $X\mapsto\widetilde X$ for all stable
submodules, and submodules $Z_\alpha\subset\widetilde M$
for all places of \eqref{eq:row107}. They have the
following properties.
\begin{enumerate}
\item One has $\widetilde0=0$, the assignment takes $M$
to $\widetilde M$, and $r_{\widetilde M}(\widetilde X)=r_M(X)$ for every stable $X$. For $X,Y$ stable and
$f\in B_\psi$, both equations \eqref{eq:pair109}
pass to the corresponding objects with tildes.
\item For any $D$-stable $X$,
\begin{equation}\label{eq:ind109}
 r_{\widetilde M}(Z_\alpha\cap\widetilde X)=
      \frac{z_\Lambda(P_\alpha)}{k}r_M(X).
\end{equation}
If $f$ commutes with $\psi D$, then
$\widetilde fZ_\alpha\subseteq Z_\alpha$ for every place $\alpha$.
\item Let $\psi':D\to\operatorname{End}_R M$
be another unital rational homomorphism agreeing
with $\psi$ on elements supported in $\Omega_1$.
Suppose for all $a,b'\in\mathcal A_J$ and
$i\in\mathcal I$ we have
\begin{equation}\label{eq:cross109}
 [\psi'\rho_i(a),\psi\rho_i(b')]=0,\qquad
 [\psi'\sigma(a),\psi\sigma(b')]=0 .
\end{equation}
For places $(P,r),(P',r)$ and
$a\in\mathcal A_J(Q)$ with $P+Q\subseteq P'$,
\begin{equation}\label{eq:act109}
    \widetilde{\psi'\sigma(a)} Z_{(P,r)}
                            \subseteq Z_{(P',r)}.
\end{equation}
\item If $P\cup P'$ is convex and $r$ gives
places for $P,P'$, their intersection and
their union, then
\begin{equation}\label{eq:join109}
 \begin{aligned}
 Z_{(P,r)}\cap Z_{(P',r)}&=Z_{(P\cap P',r)},\\
 Z_{(P,r)}+Z_{(P',r)}&=Z_{(P\cup P',r)} .
 \end{aligned}
\end{equation}
\item If $(P,r),(P,xr)$ are places and
$\psi(x)\in B_\psi$, then
$\widetilde{\psi(x)}$ maps $Z_{(P,r)}$
isomorphically onto $Z_{(P,xr)}$.
In particular this applies to $r=c,x=F_d$
when $P$ is detected at $d$.
\end{enumerate}

The first two assertions admit a simultaneous version
on finite powers. For $X\subseteq M^a$ stable under the
diagonal action we can take $\widetilde X\subseteq
\widetilde M^a$, preserving \eqref{eq:pair109} for
rectangular matrices over $B_\psi$ acting between powers.
For $D$-stable $X$ put
$Z_\alpha(X)=Z_\alpha^a\cap\widetilde X$. Then
\[
 \frac{\ell Z_\alpha(X)}{\ell\widetilde M}
   =\frac{z_\Lambda(P_\alpha)}{k}
                   \frac{\ell_R X}{\ell_R M}.
\]
For matrices commuting with the diagonal $D$-actions
and $D$-stable $X,Y$, both equations \eqref{eq:pair109}
also pass to the submodules $Z_\alpha(\cdot)$
with the matrix entries replaced by their tildes.
\end{theorem}

\begin{proof}
\proofstep{The modules $T_X$}
For every stable $X$ take the module $T_X$
with action $\psi\sigma$ and every nonempty
section equal to $X$. It has the required
translations since each point unit and its
inverse preserve $X$. For a convex union of
two nonempty polytopes their intersection
is nonempty by connectedness, so
\eqref{eq:polyexact} holds. The numerical
functional is $\ell_R(X)\epsilon$, where
$\epsilon$ sends all positive degree classes
to zero and $1$ to $1$. This is defined on
$\mathcal C(V)$ since the relations vanish
under this substitution. In particular
\[
      \epsilon(\nu_\Lambda)=p(1)
\]
as $\xi$ contains a positive degree factor.

\proofstep{The family and its lengths}
Include all the constant modules just described,
also for stable submodules of each finite power $M^a$.
For $Y=M^a$, every $D$-stable submodule of $M^a$
and every quotient by such a submodule, include
$T_Y$ and the filtered modules $W_{P,Y}$
with pieces
\[
          W_{P,Y}(Q)=L_Y(P+Q)
\]
for all $P$. Use the induced action
$\psi_Y\sigma$ on $T_Y$, and on $W_{P,Y}$
the diagonal actions of
Lemma~\ref{lem:tensor107}. We take the
unions of the pieces for the latter modules,
using just the section action. Equivalently,
if an action of the entire ambient algebra
on a larger module is specified, one may use
$Y^{\mathcal I}$ with the diagonal action.
By the lemma, \eqref{eq:len107} and the
translation of the filtration by $P$ their
numerical functionals are
\[
        v\longmapsto
        \frac{t}{k}\,\ell_R Y\,\chi(e^{[P]}v).
\]
All pieces are submodules of finite sums of
$M$ or subquotients of such sums by finite
detection. Apply Proposition~\ref{prop:family106}
once to this entire family. Write
$\widetilde M=\Phi T_M$. The length identities
are
\begin{equation}\label{eq:value109}
 \ell(\Phi T_Y)=p(1)\ell_R Y,\qquad
 \ell(\Phi W_{P,Y})=p(1)
                   \frac{z_\Lambda(P)}{k}\ell_R Y .
\end{equation}
The first holds also for all stable submodules.
In particular $\ell(\widetilde M)>0$.

\proofstep{The first assertion}
Every $f\in B_\psi$ gives a map of $T_M$ to
itself. Applying $\Phi$ gives the desired
homomorphism. Set $\widetilde X$ equal to the
image of $\Phi T_X$ under inclusion, which is
injective by Proposition~\ref{prop:family106}.
This preserves zero, the full object and relative
length. In \eqref{eq:pair109} both $U$ and $V'$
are stable by the commutation with $f$. Apply
$\Phi$ to the sectionwise exact sequence
\[
 0\longrightarrow T_U
   \xrightarrow{x\mapsto(x,fx)}
     T_X\oplus T_Y
   \xrightarrow{(x,y)\mapsto fx-y}
     T_{V'}\longrightarrow0 .
\]
The maps to $T_M$ intertwine the indicated
components with the identity and $f$. Thus in
$\widetilde M$ the kernel consists exactly of
the pairs $(x,\widetilde f x)$ for
$x\in\widetilde U$, and the image of the
second map is exactly $\widetilde{V'}$. This
proves the first assertion.

\proofstep{The second assertion}
At a place $\alpha=(P,r)$ the row defines a
morphism $W_{P,Y}\to T_Y$ by
\eqref{eq:row107}. By Lemma~\ref{lem:tensor107}
it is injective on the piece $bh$, so its
image under $\Phi$ is an injection. For $Y=M$
let $Z_\alpha$ be its image submodule. Use
$Y=X,M,M/X$ for a $D$-stable $X$. The maps
of rows give a commutative diagram with the
two short exact sequences
\[
\begin{array}{ccccccccc}
0&\to&\Phi W_{P,X}&\to&\Phi W_{P,M}&\to&
                     \Phi W_{P,M/X}&\to&0\\
 &&\downarrow&&\downarrow&&\downarrow\\
0&\to&\Phi T_X&\to&\Phi T_M&\to&\Phi T_{M/X}&\to&0 .
\end{array}
\]
Here exactness upstairs uses exactness in $Y$
from the lemma. Injectivity of the right vertical map gives,
inside $\widetilde M$,
\[
 Z_\alpha\cap\widetilde X=\operatorname{im}
 \big(\Phi W_{P,X}\longrightarrow\widetilde M\big).
\]
Now \eqref{eq:value109} gives \eqref{eq:ind109}.
For $f$ commuting with $\psi D$ the maps
$1\otimes f$ preserve all the pieces upstairs
and intertwine the row with $f$. Functoriality
gives the asserted stability of $Z_\alpha$.

\proofstep{Finite powers}
The family includes all these objects at once since
subquotients of finite sums of finite powers are still
subquotients of finite sums of $M$. Rational linearity
preserves the identities for the coordinate injections
and projections of direct sums. Thus $\Phi T_{M^a}$
identifies with $\widetilde M^a$, and every matrix
acts entrywise by the indicated homomorphism.
The constant graph sequence above works unchanged
for $X\subseteq M^a$, $Y\subseteq M^b$ and a matrix
$f:M^a\to M^b$ over $B_\psi$.

For a fixed place the row on $M^a$ is the direct sum
of $a$ copies of the original row. Applying the same
quotient diagram with $M^a$ instead of $M$ identifies
$\Phi W_{P,X}$ with $Z_\alpha(X)$ for $D$-stable $X$.
The formula follows from \eqref{eq:value109}, where
$t=\Lambda^{-s}$ cancels the factor $\Lambda^s$
in $\chi(e^{[P]}\nu_\Lambda)=p(1)\Lambda^s z_\Lambda(P)$.
In particular no division by the length of $X$ or
$Z_\alpha$ is needed.

If $f$ intertwines the diagonal $D$-actions, the
coefficient sequence
\[
 0\longrightarrow U\xrightarrow{(1,f)}X\oplus Y
      \xrightarrow{(f,-1)}V'\longrightarrow0
\]
is $D$-linear and exact by \eqref{eq:pair109}.
Apply $W_{P,\cdot}$ and then $\Phi$. Exactness follows
first on every piece by Lemma~\ref{lem:tensor107}
and then on the resulting modules by
Proposition~\ref{prop:family106}. The row maps commute
with the coefficient maps because these intertwine $D$.
Consequently the resulting sequence is the graph
sequence on $Z_\alpha(U),Z_\alpha(X)\oplus Z_\alpha(Y)$
and $Z_\alpha(V')$ with matrix $\widetilde f$.
Its kernel and image give the two claimed equations.

\proofstep{The third assertion}
For \eqref{eq:act109}, the diagonal operator
with entries $\psi'\rho_i(a)$ sends
$L_M(P+Q')$ into $L_M(P'+Q')$ for every $Q'$.
Indeed use Corollary~\ref{cor:c20-images},
then the action with
$\psi'$, and then Corollary~\ref{cor:c20-images} again.
The first commutation in \eqref{eq:cross109}
makes this a morphism for the original action.
The second makes $\psi'\sigma(a)$ an element
of $B_\psi$. Since the row entries are supported
in $\Omega_1$,
\[
   \psi(r_i)\psi'\rho_i(a)
       =\psi'(r_i\rho_i(a))
       =\psi'\sigma(a)\psi(r_i).
\]
Applying $\Phi$ to the resulting diagram proves
\eqref{eq:act109}.

\proofstep{The last two assertions}
For \eqref{eq:join109}, use the sequence from
$W_{P\cap P',M}$ into
$W_{P,M}\oplus W_{P',M}$ and then onto
$W_{P\cup P',M}$, by the signed diagonal
and addition. It is sectionwise exact by
Lemma~\ref{lem:tensor107} and the support
minimum and maximum formulas after adding
the same polytope. Apply $\Phi$. All four
row images use the same row and the map
from the union term to $\widetilde M$ is
injective. The kernel and image equations
give the two identities.

Finally composition
of the row $r$ with $\psi(x)$ gives exactly
the row $xr$. The injections of the same
$\Phi W_{P,M}$ by these two rows give the
last assertion.
\end{proof}

\begin{corollary}\label{cor:c20-detect}
If $(P,r)$ is a place, then
$0\le z_\Lambda(P)\le k$. If $P$ is detected
at $d$, then
\[
                        z_\Lambda(P)\le d .
\]
\end{corollary}

\begin{proof}
The first assertion is immediate from
\eqref{eq:ind109}. For the second,
$\widetilde{\psi(F_d)}$ maps the space
for $(P,c)$ injectively into its own range as
an operator on $\widetilde M$. The images of
$\psi(E_{ii})$ give a direct sum decomposition
into $k$ isomorphic stable submodules by the
matrix unit identities and commutation with
$\psi\sigma$. The same identities survive
the homomorphism to $\widetilde M$, so by
\eqref{eq:ind109} with $X=M$,
\[
 \frac{z_\Lambda(P)}k=r_{\widetilde M}(Z_{(P,c)})
 \le r_{\widetilde M}(\operatorname{im}\widetilde{\psi(F_d)})=\frac dk .
\]
\end{proof}

\section{Actions at several positions}\label{sec:grp32}

\sectionopening{In this section, we iterate Theorem~\ref{thm:step109}
over all positions $l\in\Omega$, towards the product law of
\S\ref{sec:rel62}. Subsection~\ref{sec:slots110} introduces the fibers
and proves the commutations needed in $D$
(Lemmas~\ref{lem:across110} and~\ref{lem:implement110}).
Subsection~\ref{sec:finite111} realizes finitely many fibers at once
(Theorem~\ref{thm:finite111}). Subsection~\ref{sec:sym112} passes to
all fibers by a limit and obtains a symmetric system, a competitor
(Proposition~\ref{prop:sym112}); it also shows that permutations of
$\Omega$ preserve the ranks of expressions
(Lemma~\ref{lem:move112}). Subsection~\ref{sec:split113} splits
competitors along expression values (Proposition~\ref{prop:split113})
and uses an extremal competitor to prove \eqref{eq:prod113} for all
expressions with disjoint supports (Theorem~\ref{thm:prod113}).}

\subsection{Commuting actions at several positions}
\label{sec:slots110}

\sectionopening{In this subsection, we identify the positions in $D$
with $\Omega\times(\{*\}\sqcup\Omega)$, define the fibers and the mixed
placements, and prove that actions placed at different fibers commute
(Lemma~\ref{lem:across110}) and that permutations fixing the fibers used by a finite list are
implemented by units of $o_*D$ (Lemma~\ref{lem:implement110}).}

Keep $n$ fixed. Our next goal is to put the
action and the submodules of
Theorem~\ref{thm:step109} in a ring satisfying
\S\ref{sec:reg39}. That theorem alone gives
one module, with no copy structure on the new
coefficient ring. We first construct actions
indexed by positions and show that the required
commutations hold in the original $D$.

\subsubsection{Two evaluations sharing their odd positions}

For any injection $\alpha:\Omega\to\Omega$ use
$\alpha_*:D\to D$ for the homomorphism obtained
by extension to a permutation on a countable
support, as in Lemma~\ref{lem:equal41}.
For two such injections suppose
\begin{equation}\label{eq:across110}
 \alpha|_{\Omega_1}=\beta|_{\Omega_1},\qquad
 \alpha(\Omega_0)\cap\beta(\Omega_0)=\varnothing .
\end{equation}
By injectivity, $\alpha(\Omega_0)$ and $\beta(\Omega_0)$
are disjoint from $\alpha(\Omega_1)=\beta(\Omega_1)$.

\begin{lemma}\label{lem:across110}
For $\theta$ any one of the coordinate
homomorphisms $\rho_i$ or the homomorphism
$\sigma$, one has
\[
       [\alpha_*\theta(a),\beta_*\theta(b')]=0
                \qquad(a,b'\in\mathcal A_J)
\]
under \eqref{eq:across110}. Each $\theta(a)$
has a countable support in $T\cup\Omega_0$.
For the coordinate homomorphisms we may even use
$\rho_i$ on the left and $\rho_j$ on the right for
arbitrary $i,j\in\mathcal I$.
\end{lemma}

\begin{proof}
\proofstep{The homomorphisms $\pi$ and $\rho_i$}
First use $\pi$ on $\mathcal A$ in
\eqref{eq:phi99}. For representatives $v_m$
each entry $\pi_q(v_m)$ is
\[
       \sum_l\omega(e_{ql})\,\epsilon(b_l(v_m)).
\]
The first factors are supported in $S_*$ and
the second in $\Omega_0$. The index set of
$q=(m,i)$ is countable and each sum is finite.
Thus extensions on common supports compute the
images entry by entry. At each $q$ the two
lists of first factors are identical orthogonal
idempotents. All second factors commute with
all first factors, and the two lists of second
factors commute across the lists by
\eqref{eq:across110}. This proves the
commutation for $\pi$ as well as the support
assertion. More explicitly, writing the first factors as $p_l$
and the two moved lists of second factors as $u_l,v_l$,
both products reduce at this index to $\sum_l p_l u_l v_l$,
since $p_l p_j=0$ for $l\ne j$ and $u_l v_l=v_l u_l$.
This comparison takes place before the rank limit.
Formula~\eqref{eq:coord101} multiplies the two images
on elementary tensors by possibly different rational
scalars, which are central. Bilinearity gives the
assertion for every pair of coordinate indices.

\proofstep{The homomorphism $\sigma$}
For $\sigma$ the support assertion follows
from \eqref{eq:blocks102}. More generally
suppose $\psi',\psi$ agree on elements supported
in $\Omega_1$. The identities there give
\begin{align*}
 [\psi'\sigma(a),\psi\sigma(b')]
    &=\sum_p\psi(b_p)
       [\psi'\rho_{i(p)}(a),\psi\rho_{i(p)}(b')]
                      \psi(a_p).
\end{align*}
Indeed the internal product of block factors
is zero for distinct indices. At equal indices
it is $\psi(g_p)=\psi'(g_p)$, which commutes
with both corresponding coordinate images and
can be absorbed at the ends. This proves that
the first commutation in \eqref{eq:cross109}
implies the second. Apply the calculation with
$\alpha_*,\beta_*$.
\end{proof}

\subsubsection{The coefficient algebra with positions}

Fix an identification of the positions in $D$
with
\[
              \Omega\times(\{*\}\sqcup\Omega).
\]
Such an identification exists for every infinite
cardinal.

For instance well-order an infinite
initial ordinal's square first by the maximum
and then lexicographically within each maximum.
By induction on infinite cardinals every proper
initial segment has smaller cardinality than the
ordinal, using finite squares at the first step.
The order thus gives an injection into the
ordinal, and the diagonal gives the reverse
injection. Adjoining one point also preserves
the cardinality by shifting a countable list.

Use the injections
\[
      o(v)=(v,*),\qquad \iota_l(v)=(l,v).
\]
Call $\iota_l(\Omega)=\{l\}\times\Omega$ the inner fiber at $l$.
A mixed placement at $l$ is any injection
$\alpha$ equal to $\iota_l$ on $\Omega_1$
and taking $\Omega_0$ into $o(\Omega)$. Write
$m_l$ for the placement using $o$ itself on
$\Omega_0$.

For $I\subseteq\Omega$ put
\[
 D_I=\{x\in D:[x,(\iota_l)_*\sigma(a)]=0
         \text{ for all }l\in I,\ a\in\mathcal A_J\}.
\]
Write $\mathfrak B$ for the subalgebra of
$D_\Omega$ consisting of elements admitting a
countable support contained in
$o(\Omega)\cup\bigcup_{l\in I_x}\iota_l(\Omega)$
for some finite $I_x\subseteq\Omega$. This is an algebra by taking unions
for sums and products. The copy $o_*D$ lies
in $\mathfrak B$. By a support in $\Omega$ of
$x\in\mathfrak B$ we mean a countable subset of
$\Omega$ containing all first coordinates of
such a support in $D$. For a permutation $g$
of $\Omega$, let $g\cdot x$ be the action
on $D$ via $(v,t)\mapsto (gv,t)$. This preserves
$\mathfrak B$ and the rank. It fixes $x$ if
$g$ fixes its support in $\Omega$ pointwise.

For mixed $\alpha$ at $l$,
\begin{equation}\label{eq:mixed110}
            \alpha_*\sigma(\mathcal A_J)\subseteq
                                  \mathfrak B .
\end{equation}
Indeed $\alpha$ and $\iota_l$ satisfy
\eqref{eq:across110}, giving commutation at
$l$ by the lemma. All other fibers are disjoint.
The elements use only the outer positions and
the fiber at $l$. For $x$ supported in $\Omega_1$
commuting with $\sigma(\mathcal A_J)$ we also have
$\alpha_*x=(\iota_l)_*x\in\mathfrak B$.
For later use note that
\[
              g\cdot o_*x=o_*(g\cdot x)
\]
where the action on the right is the original
action on $D$. For the mixed placements
\begin{equation}\label{eq:equiv110}
     g\cdot(m_l)_*x=(m_{gl})_*(g\cdot x)
            \quad\text{if }g\text{ fixes }\Omega_1
                        \text{ pointwise}.
\end{equation}
Both follow by comparing the injections on the
two parts of the original positions. When $x$
is supported entirely in $\Omega_1$ the formula
holds for every $g$ with $x$ unchanged on the
right.

\begin{lemma}\label{lem:implement110}
For a finite list in $\mathfrak B$ there is a
finite set $I\subseteq\Omega$ such that, for every
countable $S\supseteq I$ and permutation $g$
fixing $S$ pointwise, some unit $v\in o_*D$
has support in $\Omega$ disjoint from $S$ and
\begin{equation}\label{eq:implement110}
               v x v^{-1}=g\cdot x
                         \quad\text{on the list}.
\end{equation}
In fact let $S$ be any countable set and let
$\lambda:\Omega\to\Omega$ be an injection fixing $S$
pointwise. The movement induced by
\[
 o(w)\longmapsto o(\lambda w),\qquad
 \iota_l(w)\longmapsto\iota_l(w)
\]
on the list is implemented by a single such outer unit
supported off $S$, without a condition on the fibers
used by the list.
\end{lemma}

\begin{proof}
Take a common countable support $A$ in $D$ for
the list using fibers only at a finite set $I$.
Write $\bar g(v,t)=(gv,t)$. The set
\[
                    A\setminus o(\Omega\setminus S)
\]
is fixed pointwise by $\bar g$. By the
implementation assumption in \S\ref{sec:reg39}
choose a unit $u$ implementing $\bar g$ on
the list with a countable support off this set.
Within $A\cup\bar g A$ its support can meet
only $o(\Omega\setminus S)$, since all other
positions in this union belong to the displayed
fixed set.
Move the rest of its support into fresh
positions of $o(\Omega\setminus S)$ by a
permutation fixing $A\cup\bar g A$. This
preserves the prescribed equations and gives
a unit $v$ with a support consisting only of
outer positions away from $S$. Its inverse
has the same support. They belong to $o_*D$,
since on their common countable support we
can extend the partial inverse of $o$ to a
permutation and then apply $o_*$ back.

For the second assertion let $C=o^{-1}(A)$ and
extend $\lambda|_{C\cup S}$ to a permutation of
$\Omega$. This is possible since the domain and image
of the partial bijection are countable and their
complements have the same uncountable cardinality.
Use this permutation on the outer positions alone and
the identity on all inner fibers. It agrees with the
prescribed injection on $A$ and fixes
$A\setminus o(\Omega\setminus S)$ pointwise. The
preceding construction of the unit therefore applies
verbatim with this permutation in place of $\bar g$.
\end{proof}

The distinction between these two movements matters.
Fix $l$ and choose a rank-$1/2$ diagonal matrix unit
$e$ with countable support in $\Omega_1\setminus T$,
using \S\ref{sec:reg39}. Then $x=(\iota_l)_*e$
belongs to $\mathfrak B$ since its support misses the
supports of all the inner actions. Every outer unit
commutes with $x$. If $gl\ne l$, then $x$ and
$g\cdot x$ have disjoint supports, so their product
has rank $1/4$. Equality of these idempotents would
give rank $1/2$ for the product. Hence even on this
singleton no outer unit implements the movement of
the fiber by $g$.

\subsection{Realizing finitely many fibers}
\label{sec:finite111}

\sectionopening{In this subsection, we state three requirements on an
action $\varphi$ of $D_I$ with marked submodules $Z_{l,\alpha}$,
including the values of tests, and we meet them for every finite $I$
by applying Theorem~\ref{thm:step109} once for each element of $I$
(Theorem~\ref{thm:finite111}).}

Use $\mathfrak B$ from \S\ref{sec:slots110}
and places from \S\ref{sec:carrier107}. Write
\[
                z(\alpha)=z_\Lambda(P_\alpha)/k
\]
and include a special index $0$ with $z(0)=0$
for the zero submodule. All indices are fixed
under permutations of $\Omega$. For a set
$I\subseteq\Omega$ we use actions $\varphi$
of $D_I$ on a module $M$ as in
\S\ref{sec:carrier107}, in particular of positive
finite length, and marked submodules
$Z_{l,\alpha}$ for every $l\in I$ and every
index, with $Z_{l,0}=0$. We impose the following
requirements.

\begin{enumerate}
\item For $l\in I$ one has
$\varphi(x)Z_{l,\alpha}\subseteq Z_{l,\alpha}$
for every $x\in D_I$ admitting a countable support
in $D$ disjoint from $\iota_l(\Omega)$.
\item At each $l\in I$ require \eqref{eq:act109}
with $Z_{l,\alpha}$ and with the operator
$\varphi(\delta_*\sigma(a))$ for every mixed
placement $\delta$ at $l$. Require
\eqref{eq:join109} for the marked submodules
there. Require also the isomorphism of
Theorem~\ref{thm:step109} for all $x$
supported in $\Omega_1$ commuting with
$\sigma(\mathcal A_J)$, using the operator
$\varphi((\iota_l)_*x)$. These operators are
defined by \eqref{eq:mixed110} and its
following observation.
\item For every test $A$ defined below, the relative length
of its value is $\ell[A]/\ell M=p(A)$.
\end{enumerate}

A test begins with any of
\[
 \operatorname{im}\varphi(x),\quad
 \ker\varphi(x)\quad(x\in\mathfrak B),\qquad
 Z_{l,\alpha}\quad(l\in I),
\]
having assigned numbers $\rho_D(x)$,
$1-\rho_D(x)$ and $z(\alpha)$ respectively.
Choose a support in $\Omega$ for $x$, or the
singleton $\{l\}$ for a mark. One may form
the intersection or sum of two tests with disjoint supports.
For $p(A)=a$ and $p(B)=b$ assign
\[
 p(A\cap B)=ab,\qquad p(A+B)=a+b-ab,
\]
with support the union in both cases. Supports may always be enlarged to
countable supersets. Here $[A]$ denotes the value of a test $A$
and $p(A)$ its assigned number.
Thus the point $l$ of a mark cannot recur within a test.
There is no such restriction on the several
uses of one fiber in the equations required
in item 2.

\begin{theorem}\label{thm:finite111}
For every finite $I$ the three requirements
can be met simultaneously.

Fix also an ordering of $I$. The same realization
can be chosen with the following additional property
for every cut into an initial part and a final part.
In $M^a$ form a submodule $Y$ from zero, full powers
and marks in the initial part by finite sums,
intersections, direct sums, images and inverse images
under rectangular matrices over $\varphi(\mathfrak B)$.
Include in its support the points $l$ of its marks
and chosen supports of all matrix entries before
applying $\varphi$. Repetitions are allowed in $Y$.
Let $A$ be a test using only marks in the final part
and having support disjoint from that of $Y$. Then
\[
                 \ell(Y\cap[A]^a)=p(A)\ell Y .
\]
Here $[A]^a$ denotes the direct power. The disjointness
condition at every binary step of $A$ remains in force.
\end{theorem}

\begin{proof}
\proofstep{The case $I=\varnothing$}
Start with $I=\varnothing$ and $D_D$,
using left multiplication, with left
coefficients $D^{\rm op}$. The length is
given by Lemma~\ref{lem:adddim}. The first
two requirements are empty. For the third
take any one test. At its leaves we have
right ideals generated by idempotents
$x y$ and $1-y x$ respectively for $xyx=x$,
of the assigned lengths. The auxiliary
supports of the generalized inverses can
be moved separately off the union of the
chosen supports in $D$ of all the original elements
and off each other, using fresh countably many positions
for each and fixing the corresponding element.
Consequently at every binary step
the two resulting idempotents $e,f$ have
disjoint supports in $D$. They commute, so
\[
 eD\cap fD=efD,\qquad eD+fD=(e+f-ef)D .
\]
Here $\rho_D(ef)=\rho_D(e)\rho_D(f)$, and by additivity
$\rho_D(e+f-ef)=\rho_D(e)+\rho_D(f)-\rho_D(ef)$.
Indeed the latter
idempotent fixes both summands and has
image contained in their sum. This proves
the base case by induction on the test.

\proofstep{Adding a fiber}
Suppose now there is such a system for $I$,
and $v\notin I$. On its module $M$ take
\[
                  \psi=\varphi\circ(\iota_v)_* .
\]
This is defined on all of $D$ since the
fiber at $v$ is disjoint from the fibers
at $I$. Use Theorem~\ref{thm:step109}.
For the enlarged set $I'=I\cup\{v\}$ take
the resulting $\widetilde M$ and
\[
           \varphi'(x)=\widetilde{\varphi(x)}
                                       \quad(x\in D_{I'}).
\]
This is a homomorphism because $D_{I'}$
is contained in $D_I$ and commutes with
$(\iota_v)_*\sigma(\mathcal A_J)$.
Each old mark is $D$-stable for $\psi$ by
item 1. Take its image with a tilde and
take $Z_\alpha$ of the theorem for the new
marks at $v$.

\proofstep{The first two requirements}
The preservation and action requirements
on old marks persist because they are the
two equations \eqref{eq:pair109} among the old
marks and zero, and the relevant operators belong
to $D_{I'}$. At $v$ the first requirement
follows from commutation with $\psi D$.
For the second use
$\psi'=\varphi\circ\delta_*$ in
Theorem~\ref{thm:step109}. The image of
$\delta$ misses all old fibers. It agrees
with $\iota_v$ on $\Omega_1$ and the two
placements satisfy \eqref{eq:across110}.
Thus Lemma~\ref{lem:across110} gives
\eqref{eq:cross109}. Equations
\eqref{eq:act109} and \eqref{eq:join109}
and the isomorphism assertion now give
all the required relations at $v$.

\proofstep{The third requirement}
It remains to verify item 3, including sums
inside intersections. An old test, using no
new mark, gives a stable submodule for
$\psi\sigma$. This follows inductively since
$\mathfrak B\subset D_{I'}$, so its operators
commute with $\psi\sigma$, and the old marks
are $D$-stable. Its value in the new system
is the tilde of its old value. Indeed
\eqref{eq:pair109} with $X=M,Y=0$ gives both
kernel and image, and with $f=1$ gives
intersection and sum. Its relative length is
therefore unchanged. If its support in $\Omega$
misses $v$, its value in the old system is
even $D$-stable for $\psi$, by disjointness
of the underlying supports from the fiber at
$v$ and item 1.

Write $r$ for the new relative length. We
prove for every new test $A$ and every old
test $C$ with disjoint supports that
\begin{equation}\label{eq:product111}
              r([A]\cap[C])=p(A)p(C),
\end{equation}
evaluating both tests in the new system.
This includes the desired number of $A$ by
taking $C$ the image of $1$ with empty
support. If $A$ is old, use the old test
$A\cap C$. For a single mark at $v$, use
\eqref{eq:ind109} with the old value of $C$,
which is $D$-stable by the previous paragraph.
This also holds for the zero mark.

At a binary step involving a new mark, disjointness of
supports permits the mark in only one of the two tests.
Call this test $A_1$ and the old test $B$.
Set $a=p(A_1)$, $b=p(B)$, $c=p(C)$.
For an intersection apply the induction
hypothesis to $A_1$ and the old test
$B\cap C$, obtaining $abc$.
For a sum, apply it to $A_1$ with $B$,
with the full test and with $B+C$.
The dimension formula gives
\begin{align*}
 r([A_1]+[B])&=a+b-ab,\\
 r([A_1]+[B]+[C])&=a+(b+c-bc)-a(b+c-bc).
\end{align*}
Hence
\begin{align*}
 r\big(([A_1]+[B])\cap[C]\big)
 &=a+b-ab+c-\big(a+(b+c-bc)-a(b+c-bc)\big)\\
 &=(a+b-ab)c .
\end{align*}
This proves \eqref{eq:product111}, completing
the induction.

\proofstep{The additional property}
Add the fibers in the prescribed order, using the
finite-power version of Theorem~\ref{thm:step109}
at each step. At the addition of $v$, every expression
of the indicated kind using only earlier marks transfers
to its tilde, with $\ell Y/\ell M$ unchanged. Indeed
the matrix entries commute with $\psi\sigma$ and the
old marks are stable. Images and inverse images are
the two specializations of \eqref{eq:pair109} with
the second submodule zero and the first submodule
full, respectively. Direct sums are sums of images
under coordinate inclusions. If the support misses
$v$, all the matrices also intertwine $\psi D$,
so the old value is $D$-stable. In particular for
the new mark $Z=Z_{v,\alpha}$ we have
\[
          \ell(Z^a\cap\widetilde Y)=z(\alpha)\ell\widetilde Y .
\]
This holds for the zero mark as well.

Fix a cut and $a\ge1$. In $M^a$ use the length
normalized by $a\ell M$. Allow one extra leaf $Y$
of assigned number $\ell Y/(a\ell M)$ alongside
direct powers of marks in the final part, retaining
disjoint supports at each binary step. The assigned
number of this leaf is unchanged during all subsequent
additions. We prove the test rule for all such trees,
including trees omitting $Y$. At the cut itself only
the single leaf $Y$ needs checking.

At a subsequent addition the old trees transfer as
above. Even if the extra leaf occurs inside a tree,
that tree is $D$-stable before transfer whenever its
support in $\Omega$ misses $v$. Hence the single
new mark in direct power has the product intersection
formula against every disjoint old tree. To extend
this to a tree containing the new mark, repeat
\eqref{eq:product111} with an old tree as auxiliary
test, allowing at most one occurrence of the extra
leaf across the two trees together. Indeed at the
binary step the old branch $B$ and auxiliary tree
$C$ can still be combined into $B\cap C$ and $B+C$,
since together they use the extra leaf at most once.
The full space may always be used as an auxiliary
test of empty support and assigned number one.
The two dimension computations are unchanged:
the normalized intersection with $C$ has value
$abc$ for a meet and $(a+b-ab)c$ for a sum,
where here $a,b,c$ denote the three assigned numbers
in that calculation. This proves the extended rule
by induction. Applying it to $Y\cap[A]^a$ and
removing the normalization proves the assertion.
The zeroth power $M^0$ is trivial. This argument makes no
assertion about arbitrary expressions on both sides
of the cut.
\end{proof}

\subsection{Symmetry for all fibers}
\label{sec:sym112}

\sectionopening{In this subsection, we define competitors: systems
satisfying the requirements of Subsection~\ref{sec:finite111} for
$I=\Omega$, with a compatible action of the finitely supported
permutations. We construct one as a limit of the systems of
Theorem~\ref{thm:finite111} (Proposition~\ref{prop:sym112}). We then
show that arbitrary permutations of $\Omega$ preserve the ranks of
expressions (Lemma~\ref{lem:move112}) and that operators with disjoint
support preserve expression values (Lemma~\ref{lem:c20-preserve}).
These are used in Subsection~\ref{sec:split113}.}

To pass to a ring of operators we need the
product law of \S\ref{sec:rel62} in all finite
powers. We first construct a symmetric system
satisfying the one-coordinate tests of
\S\ref{sec:finite111}. The extension to all
powers will require a separate argument.

\subsubsection{The conditions on a system}

Consider the systems of distinguished subspaces
of \S\ref{sec:rel62} with strict rank and
completeness, initially without its assumptions
about copies and permutations. Use $W$ for
the underlying rational vector space, $r$ for
its normalized rank. We call such a system
a competitor here if it has the following data.
\begin{enumerate}
\item There is a unital rational representation
$\varphi$ of $\mathfrak B$ by distinguished
endomorphisms and there are distinguished
subspaces $Z_{l,\alpha}$ for all $l\in\Omega$ and all
indices $\alpha$ of \S\ref{sec:finite111}, with the
zero mark equal to zero. The three requirements
of that section hold with $I=\Omega$, using
$r$ in place of relative length and considering
only $x\in\mathfrak B$ in the first requirement.
\item There is a representation $\pi\mapsto U_\pi$
of the group of finitely supported permutations
of $\Omega$ by distinguished automorphisms of
$W$ satisfying
\begin{equation}\label{eq:perm112}
 U_\pi\varphi(x)U_\pi^{-1}=\varphi(\pi\cdot x),
        \qquad U_\pi Z_{l,\alpha}=Z_{\pi l,\alpha}.
\end{equation}
\end{enumerate}

\begin{proposition}\label{prop:sym112}
A competitor exists. Limits of competitors as
in Theorem~\ref{thm:limit66} are competitors,
using the classes of the marked subspaces
and of the graphs of the operators.
\end{proposition}

\begin{proof}
\proofstep{Limits}
Each condition for fixed data is expressed by
finite products, intersections, images and
inverse images for rational matrices and rank
identities on distinguished spaces. This uses
the graphs as in \S\ref{sec:clean66}. For
example the range and kernel are obtained by
projecting the graph and its intersection with
a coordinate axis. The isomorphism requirement
on a mark uses \eqref{eq:pair109}. A graph
remains the graph of a total single-valued map
since its first projection remains onto with
kernel zero. For example, composition of two graphs is obtained by
requiring the two consecutive pairs in a triple to lie
in the respective graphs and projecting onto the first
and last coordinates. Addition uses a common argument
and the rational map adding the two values. Hence the
homomorphism and group identities pass to the limit
along with the individual graphs.
This proves the limit assertion.
It applies equally if the conditions for each
fixed list hold only on a set in the ultrafilter.

\proofstep{Finite sets $I$}
For finite $I$ use Theorem~\ref{thm:finite111}
and take the direct sum of copies of the resulting
module $M$ indexed by $\theta\in\operatorname{Sym}(I)$.
View each $\theta$ as fixing the complement
pointwise. Take as distinguished spaces all
coefficient submodules in finite powers, and
normalize the length by $|I|!\,\ell M$. They
satisfy the conditions preceding
Lemma~\ref{lem:strict66}, including rank-nullity
by additivity. On the copy at $\theta$ use
$\varphi_I(\theta\cdot x)$ and the mark at
$\theta l$ with the same index for $l\in I$.
Take zero marks for $l\notin I$. Here $\varphi_I$
denotes the representation before taking the
direct sum. For $\pi$ supported in $I$, use
\[
               (U_\pi v)_\theta=v_{\theta\pi} ,
\]
and use the identity otherwise. For permutations
supported there these operators satisfy the group
law and \eqref{eq:perm112} by substitution.

\proofstep{Verification on the direct sum}
All required tests with marks at points of $I$
have their assigned numbers on this sum, since
each summand gives the permuted test with the
same number. To verify the relations in item 1
for $l\in I$, the permutation $\theta$ of first coordinates
takes $\{l\}\times\Omega$ onto $\{\theta l\}\times\Omega$,
preserves disjointness from the corresponding fiber and
takes a mixed placement at $l$ to another mixed placement at
$\theta l$. Thus each relation holds on every
summand. Use an ultrafilter on finite $I$
containing all tails for inclusion. It exists
by the finite intersection property, and
contains the sets $\{I:|I|\ge n\}$ $(n\ge1)$, which
decrease and have empty intersection. Every fixed requirement
holds on a tail since it mentions only finitely
many marks and finitely supported permutations.
The elements of $\mathfrak B$ may have
countable support in $\Omega$ here, since their
actions were included in their entirety at each
finite stage. Theorem~\ref{thm:limit66} now
gives the desired competitor.
\end{proof}

\subsubsection{Expressions and arbitrary permutations}

Allow finite expressions built from zero and
full spaces, the $Z_{l,\alpha}$, and graphs
of $\varphi(x),U_\pi$, by the operations of
products, intersections and rational matrix
images. Inverse images are included by taking
the intersection with the appropriate rational
graph and projecting. Such a graph is itself
a rational matrix image of a full space.
The support in $\Omega$ of an expression is the
union of chosen supports for its elements
$x\in\mathfrak B$, the points $l$ of its marks and the
moved sets of its $\pi$. The support may be
enlarged to any countable superset.
Permutations $g$ act on expressions by taking
$x$ to $g\cdot x$, $l$ to $gl$ and $\pi$
to $g\pi g^{-1}$.

\begin{corollary}\label{cor:disjointmarks112}
In the competitor constructed in Proposition~\ref{prop:sym112}
using an ordering at each finite stage as in
Theorem~\ref{thm:finite111}, let $Y\subseteq W^a$
be an expression and $A$ a test built only from marks
with support disjoint from that of $Y$. Write $p=p(A)$.
Let $H$ be the finite group generated by the permutations
occurring in $Y$. Let $J\subseteq\Omega$ be the union of the
$H$-orbits of the points $l$ of the marks in $Y$, let
$L\subseteq\Omega$ be the set of points of the marks in $A$,
and put $m=|J|$, $d=|L|$. Then
\[
 \left|r(Y\cap[A]^a)-p\,r(Y)\right|
 \le a\,p(1-p)\left(1-\binom{m+d}{d}^{-1}\right).
\]
In particular the product is exact for every expression
without marks, including those with permutation graphs.
\end{corollary}

\begin{proof}
The group $H$ acts on the finite
union of its generators' moved sets and fixes every
point of $L$. In particular $J\cap L=\varnothing$.
Work on the tail where $I$ contains $J,L$ and those
moved sets. Group the summands of the finite construction
into right multiplication orbits $\theta H$.
Each graph used in $Y$ splits over these orbits:
the symbol operators are block diagonal and the
permutation operators merely shuffle the copies within
one orbit. The marks also split. Products, intersections
and rational matrix images respect such direct sums,
so the value of $Y$ splits as well.

On one orbit the test is a repeated copy of the same
test $\theta A$, since $H$ fixes $L$ pointwise. The
expression on that orbit is a submodule of $M^{a|H|}$
of the form allowed for the initial part in
Theorem~\ref{thm:finite111} whenever all of $\theta J$
precede $\theta L$. Indeed the marks used have points
in $\theta J$, the shuffle graphs are rational matrix
images, and a symbol graph is the image of the column
consisting of the identity and the block diagonal
matrix with entries $\varphi_I((\theta h)\cdot x)$,
$h\in H$. Their chosen supports miss $\theta L$.
Thus on each such orbit the product identity holds.
The fraction of these orbits is $\binom{m+d}{d}^{-1}$:
the condition is constant on each orbit of size $|H|$,
and a uniform permutation of $I$ gives all interleavings
of the two sets equally often.

On any orbit normalize length by $|H|\ell M$. Write
$y$ for the resulting length of the expression and
$u$ for that of its intersection with the repeated test
in $a$ coordinates. The latter test has length $ap$.
By additivity,
\[
 \max(0,y+ap-a)\le u\le\min(y,ap).
\]
Subtracting $py$ gives an upper bound $ap(1-p)$
by splitting at $y=ap$, and a lower bound $-ap(1-p)$
by splitting at $y=a(1-p)$. Average over the equal
orbits and apply Theorem~\ref{thm:limit66} to the
fixed expressions. This proves the estimate without
asserting that arbitrary ordered identities persist
on the other orbits.
\end{proof}

\begin{lemma}\label{lem:move112}
Let $S$ be countable and $g$ fix $S$
pointwise. On any finite list of expressions
there is a distinguished automorphism of $W$
whose graph is an expression with support in
$\Omega$ off $S$, taking each value by diagonal
action to the value of the expression moved by $g$.
Consequently arbitrary permutations of $\Omega$ preserve
ranks, equalities and distances of expression
values.
The same conclusion on a finite list holds for
an injection fixing $S$ pointwise. Move the symbols
on their countable supports, the marks on their
positions and the permutations by conjugation on
the image, extending by the identity elsewhere.
\end{lemma}

\begin{proof}
Take a finite set $I$ as in
Lemma~\ref{lem:implement110} for the list
of all $x$ used, enlarged to include the points
of all marks and moved sets in the expressions.
Put $J=I\setminus S$. On $J\cup gJ$ extend the
bijection $J\to gJ$ to a permutation by matching
the unused domain $gJ\setminus J$ to the unused
range $J\setminus gJ$, using
$|gJ\setminus J|=|J\setminus gJ|$. Extending by the identity gives $\tau$
fixing $S$ and agreeing with $g$ on $I$.
Hence $h=\tau^{-1}g$ fixes $S\cup I$ pointwise.
Apply Lemma~\ref{lem:implement110} to $h$ with
this forbidden set and let $v$ be its outer unit.
For $V=U_\tau\varphi(v)$ the graph is an expression
supported off $S$ by composition, as is the inverse
graph by interchanging coordinates. On each symbol
in the list,
\[
 V\varphi(x)V^{-1}
 =U_\tau\varphi(h\cdot x)U_\tau^{-1}
 =\varphi((\tau h)\cdot x)=\varphi(g\cdot x).
\]
The operator $\varphi(v)$ preserves the marks
in both directions by the first requirement
of \S\ref{sec:finite111}, since $v,v^{-1}$
have only outer positions. It commutes with
the $U_\pi$ in the list by \eqref{eq:perm112}
since $\pi$ fixes its support. On those marks
and permutations the effect of $\tau$ therefore
agrees with that of $g$. The assertion follows
by induction, since every rational coordinate
map commutes with diagonal action. Apply the
argument to both expressions when comparing
their values, and use rank preservation by
distinguished isomorphisms.

For an injection, extend its restriction to the union
of $S$ and the chosen supports of the list to a
permutation. Both complements are of cardinality
$|\Omega|$. The action on each symbol is independent
of this extension by the support condition, and the
conjugate of each finite permutation depends only on
the images of its moved points. The preceding proof
therefore gives one automorphism for the entire list.
\end{proof}

We will also use a separate preservation
property.

\begin{lemma}\label{lem:c20-preserve}
Let $Y$ be an expression value with
support $A$ in $\Omega$. Then every $\varphi(x)$
with support in $\Omega$ disjoint from $A$
preserves $Y$ diagonally, and $U_\pi$ for every
finitely supported $\pi$ fixing $A$ pointwise
preserves $Y$ in both directions. More generally let
$C_A$ be the unital rational algebra generated by
these two families of operators. If $Y\subseteq W^K$,
a matrix over $C_A$ of size $b\times a$ acts on
$(W^K)^a$ by applying each entry diagonally on $K$.
It sends $Y^a$ into $Y^b$. For a square matrix
injective on $W^a$, the induced maps on $Y^a$
and $(W^K/Y)^a$ are isomorphisms.
\end{lemma}

\begin{proof}
At a mark the first assertion follows from
the first requirement of \S\ref{sec:finite111}.
At a symbol graph, disjoint supports give commuting
operators, so applying the diagonal operator to a
pair on the graph again gives a pair on the graph.
At a permutation graph the same argument uses
\eqref{eq:perm112}, since its moved set misses the
support of $x$. Products and intersections preserve
this inclusion. For a rational matrix image, apply
the diagonal operator to a preimage and use
commutation with the matrix. This works without
invertibility. For $U_\pi$ use covariance: $\pi$
fixes the symbols and marks used in $Y$ and
commutes with every permutation used there by
disjointness of moved sets. The same holds for
$\pi^{-1}$.

The endomorphisms preserving $Y$ diagonally form a
unital rational algebra, giving the matrix inclusion
by addition. For the square case the operator on
$W^a$ has distinguished graph by graph composition,
products and addition. Its image has full rank by
injectivity and hence is the full space by strictness.
The diagonal repetition on $K$ is therefore bijective.
Its restriction to $Y^a$ is injective with distinguished
image contained in $Y^a$ of the same rank, so strictness
again gives equality. Thus the inverse also preserves
$Y^a$, proving the assertion on the quotient.
\end{proof}

\subsection{From the single-coordinate tests to all ranks}
\label{sec:split113}

\sectionopening{In this subsection, we split a competitor along an
expression value admissible for splitting
(Proposition~\ref{prop:split113}). Choosing a competitor that is
extremal for all expressions, we deduce \eqref{eq:prod113} for all
expressions with disjoint supports in $\Omega$
(Theorem~\ref{thm:prod113}).}

For a competitor consider expression values
$X\subseteq W^L$ and $Y\subseteq W^K$.
Use the repetitions $X^{[K]},Y^{[L]}$ on
$L\times K$ of \S\ref{sec:split72}. Our goal
is
\begin{equation}\label{eq:prod113}
       r(X^{[K]}\cap Y^{[L]})=r(X)r(Y)
\end{equation}
for disjoint supports in $\Omega$. Call $Y$
admissible for splitting when \eqref{eq:prod113}
holds for every one-coordinate test $X$ of
\S\ref{sec:finite111} disjoint from its
specified support. These tests are themselves
expression values, by the descriptions in
\S\ref{sec:sym112}. Each of them is admissible
for splitting by the intersection test. This
assertion on tests is part of the definition
of competitor, before imposing any extremum.

\subsubsection{Preserving the equations under a split}

\begin{proposition}\label{prop:split113}
Suppose $Y$ with support $A$ in $\Omega$ is
admissible for splitting and
$0<r(Y)<|K|$. Split the system along $Y$ by
\eqref{eq:split72}. Transport the points of
$\Omega$ in all the given data by a bijection
$\beta:\Omega\to\Omega\setminus A$ before
taking the split. Then each of the two
resulting systems, with its induced operators
and split marks, is a competitor.
\end{proposition}

\begin{proof}
\proofstep{Transport}
Since $A$ is countable, the indicated bijection
exists. To transport $x\in\mathfrak B$, extend
$\beta$ on a countable support in $\Omega$ to a
permutation, and use the resulting permutation of $D$.
This is well defined and a ring homomorphism,
by choosing common extensions on unions.
Transport $\pi$ to $\beta\pi\beta^{-1}$ on
the complement of $A$ and extend by the
identity on $A$. Take $l$ to $\beta l$.
On any finite list of requirements this agrees
with a single permutation on all the relevant
points of $\Omega$, including countable supports. In
particular the transported tests are tests
with the same assigned numbers. The
preservation, inclusion and isomorphism
conditions transform to valid conditions,
since the permutation takes a mixed placement
to one at the new fiber and respects omission
of a fiber.

\proofstep{The two systems}
Each transported operator preserves $Y$
diagonally by Lemma~\ref{lem:c20-preserve}. Hence these
operators act on $Y$ and $W^K/Y$, preserving
all their algebraic identities. The systems
on these spaces have ranks divided by $r(Y)$
and $|K|-r(Y)$ respectively and are strict
and complete by \S\ref{sec:proj67}. The
distinguished graphs are the split graphs
by the observation following
\eqref{eq:order72}. Use the split subspaces
for the transported marks. Covariance of the
marks under the transported $U_\pi$ passes to
both systems, using the inverse as well.
For a transported test with original value $X$
we have
\begin{equation}\label{eq:both113}
              r_-(X_-)=r(X)=r_+(X_+),
\end{equation}
by admissibility for the first equality and
\eqref{eq:mix72} for the second. Here $X$
denotes its value after transport, before
splitting. Its rank agrees with the initial
one by Lemma~\ref{lem:move112}.

\proofstep{The two possible failures of exactness}
We first work with the split of each original value,
before evaluating any compound test in the new spaces.
Let $X_1,X_2$ be distinguished subspaces of $W$
and let $f$ be a distinguished endomorphism whose
repetition $F=f^{[K]}$ preserves $Y$. Put
\[
 X_3=X_1\cap f^{-1}X_2,\qquad X_4=fX_1+X_2 .
\]
Write $E_i=X_i^{[K]}$, $L_i=E_i\cap Y$,
$Q_i=qE_i$ for $q:W^K\to W^K/Y$. Directly,
\[
 \begin{aligned}
 L_3&=L_1\cap f_-^{-1}L_2,& f_-L_1+L_2&\subseteq L_4,\\
 Q_3&\subseteq Q_1\cap f_+^{-1}Q_2,& f_+Q_1+Q_2&=Q_4 .
 \end{aligned}
\]
Indeed $F$ maps $Y$ into itself, and $q$ commutes
with the action in the sense $qF=f_+q$.

The two inclusions have canonically isomorphic
quotients as rational spaces:
\[
 \frac{Q_1\cap f_+^{-1}Q_2}{Q_3}
 \ \longrightarrow\ \frac{L_4}{f_-L_1+L_2},
 \qquad [qx]\longmapsto[Fx-y],
 \quad x\in E_1,\quad y\in E_2,\quad qy=qFx .
\]
Such $y$ exists by the domain condition. Changes of
the two lifts add a vector of $f_-L_1+L_2$, and
adding $z\in E_3$ to $x$ permits adding $Fz$ to $y$.
Thus the formula defines a linear map. If
$Fx-y=Fu-v$ with $u\in L_1,v\in L_2$, then
$x-u\in E_3$, proving injectivity. Every element
of $L_4$ is $Fx-y$ with $x\in E_1,y\in E_2$ and
$qFx=qy$, proving surjectivity.

For the rank argument we can avoid assigning any
rank to this abstract isomorphism. Set
\[
 d_-=r_-(L_4)-r_-(f_-L_1+L_2),\qquad
 d_+=r_+(Q_1\cap f_+^{-1}Q_2)-r_+(Q_3).
\]
For distinguished $E,H$ and a distinguished operator
$g$, the kernel of $(x,y)\mapsto gx-y$ on $E\times H$
projects isomorphically onto $E\cap g^{-1}H$. Hence
\[
 r(E\cap g^{-1}H)+r(gE+H)=r(E)+r(H).
\]
Applying this in the two systems shows that
$d_-$ is the sum of the ranks of $L_3,L_4$ minus
those of $L_1,L_2$, and $d_+$ is the opposite
difference for the $Q_i$. Thus \eqref{eq:mix72}
and the same identity before splitting give, with
$\lambda=r(Y)/|K|$,
\[
 \lambda d_-=(1-\lambda)d_+ .
\]
If all four $X_i$ are transported test values,
\eqref{eq:both113} makes both differences zero.
Strictness then turns both inclusions into equalities.

\proofstep{Evaluation of tests}
For each test we now prove that its evaluations in
the two systems are exactly $L_i,Q_i$ for its
original transported value $X_i$. This holds for
marks by definition. For an operator leaf take
$X_1=W$, $X_2=0$ and $f$ the transported symbol.
The first two are the image and kernel of the identity,
and $X_3,X_4$ are its requested kernel and image
for $f$. Thus the four values are tests and the
preceding calculation proves the claim for both leaves.
At a binary step take the values of the two constituent
tests for $X_1,X_2$
and $f=1$. Disjoint supports make \emph{both}
$X_3$ and $X_4$ test values even if only one occurs
in the given tree. The two equalities therefore give
the induction step, and \eqref{eq:both113} proves
the required numbers. Finally, the preservation,
action, lattice and isomorphism conditions on marks
are cases of \eqref{eq:pair109} among marks
and zero. Each is a test individually, which is
all the calculation requires even at a repeated position.
\end{proof}

\subsubsection{Optimizing a possibly uncountable collection}

\begin{theorem}\label{thm:prod113}
There exists a competitor satisfying
\eqref{eq:prod113} for all expressions with
disjoint supports in $\Omega$.
In this competitor, for every expression $Y$ of
strictly intermediate rank, either split after
transport as in Proposition~\ref{prop:split113}
preserves the ranks of \emph{all} expressions.
Evaluation in either new system agrees with
splitting the transported value. These assertions
persist through any finite succession of such splits.
\end{theorem}

\begin{proof}
\proofstep{A simultaneous optimum}
Use finite ordinal coordinate sets, reindexing by
rational coordinate permutations as necessary.
The expressions, including the choices of countable
supports, form a set $\mathcal E$ of finite trees
whose vertex indices range over sets. Expand inverse images into
graph intersections and projections before ordering.
For $E\in\mathcal E$ write $n_E$ for the number of
coordinates of its value, which lies in $W^{n_E}$. The rank lists of competitors
form a nonempty subset
\[
             \mathcal R\subseteq
               \prod_{E\in\mathcal E}[0,n_E]
\]
by Proposition~\ref{prop:sym112} and separation.
We can choose a representative for every list at
once. For each list take the least ordinal rank
of a set representing a realizing competitor. Replacement
bounds these ordinals by a common ordinal, so all
the required choices can be made from one level
of the cumulative hierarchy.

Any family of closed coordinate constraints
$r(E)\in C$ on these lists that is finitely
satisfiable is simultaneously satisfiable.
Indeed index by pairs $(F,n)$ of a finite
subfamily and a positive integer. Choose for
each $F$ a representative satisfying $F$ and
repeat it for all $n$. The tails in the product
order have the finite intersection property.
Extend them to an ultrafilter. The sets $n\ge j$
decrease to the empty set, as required by
Theorem~\ref{thm:limit66}. Proposition~\ref{prop:sym112}
gives a competitor in the limit. Each expression
is computed on representatives by induction on
its finite tree. Its rank is therefore the limit
of its ranks, which belongs to $C$ whenever
the corresponding constraint was imposed,
since it holds on a tail and $C$ is closed.

Well-order $\mathcal E$ by tree size first,
breaking ties by well-orderings. Minimize the
rank at each rational matrix image and maximize
it at every other operation, always subject to
the preceding equalities. At a limit stage the
equalities are finitely satisfiable since each
finite list has a last stage. At each successor
choice the new extremum exists: append to the
old equalities the closed bounds within $1/j$
of the infimum or supremum for every $j\ge1$.
Finite satisfiability follows from the definition
of the bound. The preceding argument attains
all the constraints, and it also applies to the
final collection of equalities. Fix any competitor
with this optimal rank list.

\proofstep{The split competitors}
Fix $Y,A,\beta$ as in
Proposition~\ref{prop:split113} in this
optimum. We claim the two split competitors
are also optimal, and every expression
evaluated in them equals the split of its
transported value. Proceed in the well-order.
Let $X$ be the transported value at the
current step, and $E_\pm$ the two evaluations
in the new systems. The rank of $X$ equals
the chosen optimum by Lemma~\ref{lem:move112},
since a permutation agrees with $\beta$ on
the countable support in $\Omega$ of this expression.
By induction all proper subexpressions
commute with the split and both competitors
attain all earlier extrema. For initial data
and products $X_\pm=E_\pm$. At an intersection
$X_\pm\subseteq E_\pm$ by \eqref{eq:order72}.
Thus at each maximization
\[
             r_\pm(X_\pm)\le r_\pm(E_\pm)\le r(X).
\]
At a matrix image $E_\pm\subseteq X_\pm$ by
the same formula, so at the minimum
\[
 r_\pm(X_\pm)\ge r_\pm(E_\pm)\ge r(X).
\]
In both cases \eqref{eq:mix72} gives
\[
 \frac{r(Y)}{|K|}\,r_-(X_-)+
 \left(1-\frac{r(Y)}{|K|}\right)r_+(X_+)=r(X).
\]
Since $0<r(Y)/|K|<1$,
equality holds throughout. Strictness
gives $X_\pm=E_\pm$, proving the induction.

\proofstep{Expressions supported off $A$}
Every expression supported off $A$ occurs as
a transported expression. Indeed pull its
support back by $\beta^{-1}$, extending this
on the countable support to a permutation.
Since
\[
       r(X)=r_-(X_-)=
             \frac{r(X^{[K]}\cap Y^{[L]})}{r(Y)},
\]
equation~\eqref{eq:prod113} holds for every such
$X$ against this $Y$. If $r(Y)\in\{0,|K|\}$,
the conclusion holds directly by strictness.

\proofstep{Conclusion}
Apply this conclusion first with $Y$ one of the
single-coordinate tests. These were admissible
for splitting by definition. Interchanging the
two coordinate sets is a rational permutation
of coordinates preserving rank. Consequently
every expression is now admissible for splitting
in the same optimum. Apply the conclusion a
second time, with $Y$ arbitrary, to obtain
\eqref{eq:prod113}.

The argument used only optimality of the rank list.
Thus both split competitors again have the same
property, and finite iteration follows by induction.
More explicitly, for two expressions in the same
power their ranks and the rank of their intersection
are unchanged. Hence so is their distance. In each
power, sending an expression value to the value of
the same expression in either transported split is
therefore a well-defined isometry onto the expression
values there. It extends to an isometry of the two
closures: send a Cauchy sequence to its termwise
image and use the inverse isometry for surjectivity.
This does not identify the underlying vector spaces.
\end{proof}

\section{The limiting functional}\label{sec:grp33}

\sectionopening{In this section, we assemble the limiting functional from the stages of Sections~\ref{sec:grp30}--\ref{sec:grp32}. At a fixed stage, Subsection~\ref{sec:transfer114} transfers all ranks to a complete regular ring $D'$ carrying the permutation action and the marks (Theorem~\ref{thm:transfer114}). Subsection~\ref{sec:swap115} restores the length $z_{\Lambda_n}(P)$ with a detecting projection independent of $n$ (Proposition~\ref{prop:stage115}) and compares ranks of displaced copies (Lemma~\ref{lem:rank115}). Subsection~\ref{sec:limit116} passes to a rank ultraproduct over the stages. It gives one representation satisfying Hypothesis~\ref{hyp:grid40} (Theorem~\ref{thm:all116}) and the vanishing \eqref{eq:lefs116} under Hypothesis~\ref{hyp:growth40} (Corollary~\ref{cor:lefs116}).}

\subsection{A regular ring carrying the actions and the marks}
\label{sec:transfer114}

\sectionopening{In this subsection, we transfer at a fixed stage all the ranks, including those of matrices with entries from several different inner fibers, to a complete regular ring $D'$ (Theorem~\ref{thm:transfer114}). The construction uses the optimum of Theorem~\ref{thm:prod113} and the ring of Theorem~\ref{thm:take63}. The resulting homomorphisms $\sigma'_l$ (Lemma~\ref{lem:c21-support}) are used in Subsections~\ref{sec:swap115} and~\ref{sec:limit116}.}

No compatibility of a
submodule with an arbitrary choice of
complement will be needed.

\begin{theorem}\label{thm:transfer114}
At the fixed stage $n$ there are a complete
ring $D'$ as in \S\ref{sec:reg39} with
Hypothesis~\ref{hyp:hard54}, an equivariant
unital rational homomorphism
\[
                   \Psi:\mathfrak B\longrightarrow D',
\]
and admissible right ideals $J_{l,\alpha}$
of $D'$ such that
\begin{enumerate}
\item Every finite matrix $A$ over $\mathfrak B$
satisfies
\begin{equation}\label{eq:rank114}
             \rank_{D'}\Psi(A)=\rank_D A,
\end{equation}
where $\Psi$ acts entrywise. In particular
$\Psi$ is injective, and $j'=\Psi o_*$
is an equivariant rank-preserving embedding
of $D$.
\item $g J_{l,\alpha}=J_{gl,\alpha}$ for
every permutation $g$ of $\Omega$, and
$\ell_{D'} J_{l,\alpha}=z(\alpha)$.
\item The three requirements of
\S\ref{sec:finite111}, restricted to
$\mathfrak B$ as in \S\ref{sec:sym112},
hold on the right module $D'_{D'}$ with
$\Psi$ acting by left multiplication and
these ideals as marks.
\end{enumerate}
Furthermore $\Psi$ extends uniquely by continuity to
the rank closure $\overline{\mathfrak B}$ in $D$,
preserving equivariance and all finite matrix ranks.
If $x$ in this closure has a countable support in
$\Omega$ for the first-coordinate action omitting $l$,
then $\overline\Psi(x)J_{l,\alpha}\subseteq J_{l,\alpha}$.
\end{theorem}

\begin{proof}
\proofstep{Closure of the optimum}
Take the optimum of Theorem~\ref{thm:prod113}.
In each finite power of $W$ keep only the closure of
the expression values. By the continuity
argument in Theorem~\ref{thm:ext73}, the
result is again a complete strict system.
Indeed products add distances, intersections
are contractions in either argument, and a
rational matrix image contracts distance by
rank-nullity applied to the two spaces and
their intersection. Inverse images can be
formed with fixed graphs. All required initial
subspaces and graphs remain distinguished.

\proofstep{The permutation action}
Lemma~\ref{lem:move112} gives an action of the
full permutation group on expression values.
The action is well defined even for spaces
with several expressions, since it preserves
distance and rank is strict. It commutes with
the coordinate operations by its definition
and extends by isometries to the closures.

The countable union of the supports in $\Omega$ of
an approximating sequence supports its limit by
continuity. For the product identity we must allow
\emph{any} two disjoint countable supports $S,T$ of
$X\subseteq W^I,Y\subseteq W^K$ in the closure.
Choose approximating expression values $X_0,Y_0$
with respective supports $S_0,T_0$ read off from their
expressions. Move
$S_0\setminus S$ and $T_0\setminus T$ onto two
disjoint fresh sets outside $S\cup T\cup S_0\cup T_0$
by separate permutations, each swapping the points
to move with their fresh partners. The first fixes
$S$ and hence $X$, the second fixes $T$ and hence
$Y$. Thus the moved approximants $X_1,Y_1$ have
disjoint supports, and
$\partial(X,X_1)=\partial(X,X_0)$, $\partial(Y,Y_1)=\partial(Y,Y_0)$.
No assertion is needed about the distance between
the two approximants under these different permutations.

Repetition multiplies distance by the number of
copies, and intersection contracts distance in each
argument. Consequently
\[
 \left|r(X^{[K]}\cap Y^{[I]})-r(X_1)r(Y_1)\right|
 \le |K|\partial(X,X_0)+|I|\partial(Y,Y_0),
\]
using \eqref{eq:prod113} for the moved pair and
$|r(E)-r(F)|\le\partial(E,F)$. Letting both errors
tend to zero proves the first copy assumption.

\proofstep{Packings and exchanges}
For a packing of size $d$ take matrix units
from $o_*D\subseteq\mathfrak B$ and apply
$\varphi$. With $e_{ij}$ denoting the resulting
operators, the isomorphism
\[
   (e_{11}W)^d\longrightarrow W,\qquad
       (w_i)\longmapsto\sum_i e_{i1} w_i
\]
has inverse $w\mapsto(e_{1i}w)_i$ and both
graphs are distinguished. For \eqref{eq:swap62} choose
an expression value $X_0\subseteq W^I$ with $\partial(X,X_0)<\epsilon/2$.
Let $g$ be the requested permutation and $T$ the implementing
automorphism of Lemma~\ref{lem:move112} off the given countable set.
With $T_I=T^{[I]}$ we have $T_IX_0=gX_0$, so by isometry
\[
 \partial(T_I X,gX)\le\partial(T_I X,T_I X_0)+\partial(gX_0,gX)
 =2\partial(X,X_0)<\epsilon.
\]

\proofstep{The regular ring $D'$}
All assumptions of \S\ref{sec:rel62} thus hold.
Take the ring of distinguished endomorphisms
and then the complete regular ring $D'$ of
Theorem~\ref{thm:take63}. Let $\Psi$ be
$\varphi$ followed by the constant inclusion
of that theorem and take for $J_{l,\alpha}$
the transported submodules for $Z_{l,\alpha}$.

The ring action on endomorphisms is the one
on graphs, so $\Psi$ is equivariant. The
transport of subspaces is also equivariant.
Indeed a distinguished projection with range
$Z_{l,\alpha}$ is taken to one with range
$Z_{gl,\alpha}$, and the corresponding ideals
are the images of the transported projections.
Both the graph and the range identities hold
by the action on expression values, extended
to distinguished spaces by continuity. The
constant inclusion commutes with permutations.
By Lemma~\ref{lem:phi63} and
Theorem~\ref{thm:take63} the transport preserves
ranks of the subspaces, intersections, products,
images and inverse images under the specified
maps, hence also sums by addition. This proves
items 2 and 3 and the scalar case of item 1
by the single image test in
\S\ref{sec:finite111}.

\proofstep{Matrices}
For clarity we deduce the full matrix assertion
directly from the scalar case. Extend a rectangular
matrix by zero entries to a square of size $d\ge1$.
Take matrix units $e_{ij}$ of size $d$ in
$o_*D$ supported in outer positions disjoint
from the supports of all entries, possible by
moving them in the original $D$. Thus the
entries commute with the units. In either
ring, before or after applying $\Psi$, set
\[
                    b=\sum_{i,j}e_{ij}A_{ij}.
\]
With $H$ the free right module of rank one
over the ring being used, $A$ preserves each
$(e_{ii}H)^d$. The restrictions to these
summands are conjugate via the corresponding
matrix units.

The map $(v_i)\mapsto\sum_i e_{i1}v_i$
from $(e_{11}H)^d$ onto $H$ intertwines the
first restriction with $b$ since
$e_{ij}e_{l1}={\bf1}_{j=l}e_{i1}$. It is an
isomorphism by the packing calculation above.
Thus the scalar case gives
\[
 \rank_{D'}\Psi(A)=d\rho_{D'}(\Psi(b))=d\rho_D(b)=\rank_D A,
\]
proving \eqref{eq:rank114}. Finally $o_*$ is
rank-preserving, and equivariance of $j'$
follows from $g\cdot o_*x=o_*(g\cdot x)$.
Apply Corollary~\ref{cor:transfer54} to this
embedding to obtain Hypothesis~\ref{hyp:hard54}
in $D'$.

\proofstep{Extension in the rank metric}
By the scalar identity,
$\rho_{D'}(\Psi(a)-\Psi(b))=\rho_D(a-b)$ for $a,b\in\mathfrak B$. Completeness of $D'$ gives
the unique continuous extension by limits. The
inequality
\[
 \rho(ab-a'b')\le\rho(a-a')+\rho(b-b')
\]
follows by expanding the difference in two terms.
Together with subadditivity and the isometric
permutation actions this proves multiplicativity,
additivity and equivariance of the extension.
For matrices of a fixed shape in either ring,
\[
 |\rank A-\rank B|\le\rank(A-B)
             \le\sum_{i,j}\rho(A_{ij}-B_{ij}).
\]
Indeed the image of a sum lies in the sum of the
images, and a single-entry matrix has the rank of
its entry. Entrywise approximation thus extends
\eqref{eq:rank114}.

Finally let $S$ support $x$ in the first-coordinate
action with $l\notin S$. Approximate $x$ by $x_n$
in $\mathfrak B$. Swap $l$ with a point outside
$S\cup\{l\}$ and a chosen countable support of
$x_n$ in $\Omega$. This fixes $x$ and gives an
equally close approximant $y_n$ whose underlying
support misses the fiber at $l$. By item 3,
$\Psi(y_n)$ preserves $J_{l,\alpha}$. Write this
ideal as $eD'$ with $e$ idempotent by regularity.
Then $(1-e)\Psi(y_n)e=0$, and passage to the limit
gives $(1-e)\overline\Psi(x)e=0$ as required.
\end{proof}

For a mixed placement $\delta$ at $l$ write
\[
       \sigma'_\delta(a)=\Psi(\delta_*\sigma(a)),
       \qquad \sigma'_l=\sigma'_{m_l}.
\]

\begin{lemma}\label{lem:c21-support}
The maps $\sigma'_\delta$ are homomorphisms.
If $\sigma(a)$ has a countable support in
$\Omega_1\cup S$, where $S\subseteq\Omega_0$,
then $\sigma'_l(a)$ is supported on
$\{l\}\cup S$. If $\sigma(a)$ is supported
entirely in $\Omega_0$, then
$\sigma'_l(a)=j'(\sigma(a))$.
\end{lemma}

\begin{proof}
The first assertion follows from \eqref{eq:mixed110}.
The support statements
follow by comparing the positions under $m_l$
and $o$.
\end{proof}

\subsection{Restoring the full length with a bounded detecting projection}
\label{sec:swap115}

\sectionopening{In this subsection, we restore the length $z_{\Lambda_n}(P)$, reduced to $z_{\Lambda_n}(P)/k$ by the changes of scale in \S\ref{sec:carrier107} and \S\ref{sec:step109}, with a detecting projection independent of $n$ (Proposition~\ref{prop:stage115}). We also compute ranks of displaced copies at a stage (Lemma~\ref{lem:rank115}). Both results are used in Subsection~\ref{sec:limit116}.}

At each stage choose the same fixed point
$l_0\in\Omega_1$. Write $\sigma'_n$ for
$\sigma'_{l_0}$ in $D'_n$, where $D'_n$ is
the ring of Theorem~\ref{thm:transfer114}.
The two changes of scale made in
\S\ref{sec:carrier107} and \S\ref{sec:step109}
have left us with length $z_{\Lambda_n}(P)/k$.
The required length is $z_{\Lambda_n}(P)$.
A direct sum of $k$ copies has length
$k\cdot z_{\Lambda_n}(P)/k=z_{\Lambda_n}(P)$,
but $k$ can grow with $n$. An exchange of
matrix indices keeps the required finite
projection independent of $n$ for each $P$.

\begin{proposition}\label{prop:stage115}
There are finitely generated right submodules
$W_n(P)\subseteq(D'_n)^{\mathbb N}$, invariant
as submodules under every permutation fixing
$l_0$. If $P$ is detected at $d$ in the sense
of \S\ref{sec:carrier107}, then
\begin{equation}\label{eq:stage115}
      \ell W_n(P)=z_{\Lambda_n}(P),\qquad
         \pi_d|_{W_n(P)}\ \text{is injective}
\end{equation}
for projection onto the first $d$ coordinates.
For detected $P,P'$ and $a\in\mathcal A_J(Q)$
with $P+Q\subseteq P'$ one has
\[
                  \sigma'_n(a) W_n(P)
                                \subseteq W_n(P').
\]
For a convex union detected at $d$,
\eqref{eq:polyexact} holds for $W_n$ at that
union.

For every fixed nonempty polytope $B$ there exist
$d,N$ such that at every $n\ge N$ all nonempty
$P\subseteq B$ are detected at $d$. At each such
stage there is a single right linear map
\[
 R_n:(D'_n)^d\longrightarrow (D'_n)^{\mathbb N},
 \qquad R_n\pi_d y=y\quad(y\in W_n(P),\ P\subseteq B).
\]
Its rows can all be chosen with entries supported
in $\Omega_1$. The rows may depend on $n$ and $B$.
\end{proposition}

\begin{proof}
Suppress $n$ and use the matrix units of
\S\ref{sec:carrier107}. Define
\[
       e_{ij}=\Psi((\iota_{l_0})_* E_{ij}),
         \qquad \widehat F_d=\sum_{i=1}^d e_{ii}.
\]
The entries are in the domain of $\Psi$
before applying it, by the observation
after \eqref{eq:mixed110}. They form a system
of matrix units of diagonal sum one supported
on $\{l_0\}$ and commuting with $\sigma'_n$,
since they use the same mixed placement and
$E_{ij}$ commutes with $\sigma$.
Set $J(P)=J_{l_0,(P,c)}$ when $P$ is detected,
and set $J(P)=0$ otherwise. For detection at
$d$, the operator $\widehat F_d$ is injective
on $J(P)$ by item 3 of
Theorem~\ref{thm:transfer114}, using the two
places $(P,c),(P,F_dc)$ of
\S\ref{sec:carrier107}. Also
$\ell J(P)=z_\Lambda(P)/k$ in this case.

Put $S=(e_{ji})_{1\le i,j\le k}$. Then
\[
        (S^2)_{ij}=\sum_{a=1}^k e_{ai}e_{ja}
                    ={\bf1}_{i=j}\sum_{a=1}^k e_{aa}
                    ={\bf1}_{i=j} .
\]
Let $W_n(P)$ consist of the periodic repetitions
of $Sx$ for $x\in J(P)^k$. Thus $W_n(P)\simeq J(P)^k$ is finitely
generated and, when $P$ is detected,
$\ell W_n(P)=k\ell J(P)=z_\Lambda(P)$. Both the matrix
and $J(P)$ are preserved by the stabilizer of
$l_0$, the latter setwise by item 2 of the
theorem. For any $1\le d\le k$ write $y$ for the
periodic repetition of $Sx$. Then
\[
 e_{ij}y_i=\sum_a e_{ij}e_{ai}x_a=e_{ii}x_j,\qquad
 \sum_{i=1}^d e_{ij}y_i=\widehat F_d x_j .
\]
Conversely, $e_{ji}\widehat F_d=e_{ji}$ for $i\le d$.
Thus the kernel of $x\mapsto\pi_d y$ on $J(P)^k$ is
$(J(P)\cap\ker\widehat F_d)^k$. In particular
$\ell(\pi_dW_n(P))=k\,\ell(\widehat F_d J(P))$
even before using injectivity. Detection at $d$ gives
$J(P)\cap\ker\widehat F_d=0$.

The action inclusion follows from the one for
the marks in \eqref{eq:act109} transported by
Theorem~\ref{thm:transfer114}, since $S$ and
periodic repetition intertwine the two
diagonal actions. If a union is detected
at $d$, then the two polytopes and their
intersection are detected at $d$ by inclusion
of the original sections after adding $bh$.
Apply \eqref{eq:join109} transported by the
same theorem. Intersection and sum commute
with taking $k$ copies and the same injective
linear map on all the pieces. This proves
the last assertion.

\proofstep{Common recovery on subpolytopes}
Apply Theorem~\ref{thm:degree104} to $B$ and use
the zero-row convention in \S\ref{sec:carrier107}.
There are fixed $d\ge1,N$ with $d\le k$ and detection
of $B$ at $d$ whenever $n\ge N$. The original section
for $P+bh$ lies in that for $B+bh$ if $P\subseteq B$,
so the same rows detect all such $P$. In addition
$J(P)\subseteq J(B)$ by the action of $1$ of degree
$\{0\}$ with the common row $c$.

Fix one of these stages. The inverse of
$\widehat F_d:J(B)\to\widehat F_d J(B)$ extends
to a right linear map on $D'_n$, since the image
is a finitely generated right ideal and hence a
summand by Lemma~\ref{lem:split39}. Write this map
as left multiplication by $b_0$. The equation
$b_0\widehat F_d x=x$ on $J(B)$ persists on replacing
$b_0$ by any of its translates fixing $l_0$, since
$\widehat F_d$ is fixed and $J(B)$ is preserved setwise.
Move the countable support of $b_0$ into $\Omega_1$
by such a permutation, possible since $l_0\in\Omega_1$
and $\Omega_1$ is uncountable. With this choice set
\[
 (R_n y)_h=\sum_{i=1}^d
       \left(\sum_{j=1}^k e_{jh} b_0 e_{ij}\right)y_i
                  \qquad(1\le h\le k)
\]
and repeat periodically. Indeed for the argument $\pi_d y$
arising from $x\in J(P)^k$, the inner recovery
$b_0\sum_{i=1}^d e_{ij}y_i$ equals $x_j$.
Multiplication by $S$ now gives $y$ back. The support
assertion follows since all $e_{ij}$ are supported
on $\{l_0\}$. Only the number $d$ of coordinates of the
argument of $R_n$ is independent of the stage.
\end{proof}

\subsubsection{Ranks of displaced copies at a stage}

\begin{lemma}\label{lem:rank115}
Take finitely many rows with entries in
$\mathcal A_J$, one row for each of
$h_0$ inner fibers. Evaluate row $i$ under $\sigma'_n$
and then apply a permutation $g_i$ of $\Omega$
fixing $\Omega_0$ pointwise. Assume the
$g_i l_0$ are pairwise distinct. Additional
rows of the same width may be taken with
entries $j'(x)$ for $x\in D$ supported in
$\Omega_0$. The rank of this matrix in $D'_n$
equals that of the matrix in $D$ obtained by
\begin{enumerate}
\item taking the first $h_0$ rows under
$\sigma_n$ and displacing them by any
permutations $\eta_i$ fixing $\Omega_0$
pointwise and carrying $T_n$ to pairwise
disjoint sets,
\item keeping $x$ in the additional rows.
\end{enumerate}

More generally, allow countably many distinct fiber
indices $l\in\Omega_1$ and choose one $\eta_l$ per
index with the same separation condition. Any finite
matrix of noncommutative rational polynomials in
the following entries has the same rank under the
two evaluations:
\[
\begin{array}{c|c}
 D'_n & D\\ \hline
 g\cdot\sigma'_n(a),\quad gl_0=l & \eta_l\cdot\sigma_n(a)\\
 j'(x) & x
\end{array}
\]
Here $g$ fixes $\Omega_0$ pointwise, $a\in\mathcal A_J$
and $x$ has a countable support in $\Omega_0$.
Repeated indices use the same displacement on the
right. The displacements and the permutation matching
the supports can be chosen simultaneously for every
stage.
\end{lemma}

\begin{proof}
Write $L$ for the set of distinct indices. For each $l$
we may take the transposition of $l_0$ and $l$ as $g$,
using the identity for $l=l_0$. Any other allowed
choice gives the same entry. Indeed by equivariance of
$\Psi$ and the definition of $m_{l_0}$,
\[
          g\cdot\sigma'_n(a)
              =\Psi\big((m_l)_*\sigma_n(a)\big).
\]
The permutation of first coordinates fixes $o(v)$
for $v\in\Omega_0$ and takes $\iota_{l_0}(v)$
to $\iota_l(v)$ for $v\in\Omega_1$.
Also $j'(x)=\Psi(o_*x)$.

Take $T=T_n$ for the assertion at a fixed stage.
For a simultaneous choice take $T=\bigcup_n T_n$.
In either case $T$ is countable in $\Omega_1$,
so we can choose pairwise disjoint copies of $T$
there for all $l\in L$. Each bijection onto a copy
extends to a permutation $\eta_l$ fixing $\Omega_0$
pointwise since the complements in $\Omega_1$ have
the same cardinality. For any such choices prescribe
\[
 v\longmapsto o(v)\quad(v\in\Omega_0),\qquad
 \eta_l v\longmapsto\iota_l(v)\quad(v\in T,\ l\in L).
\]
The domains are disjoint, as are the images. The
domain complement contains all but countably many
positions of $\Omega_1$, and the image complement
contains $o(\Omega_1)$. Both have cardinality
$|\Omega|$, so the matching extends to a permutation
of the positions in $D$.

By Lemma~\ref{lem:across110} the supports needed for
$\sigma_n(a)$ lie in $\Omega_0\cup T$. The permutation
just constructed therefore sends every right entry
in the table to the indicated element before $\Psi$
on the left. It preserves products in their given
order, sums and ranks. The results before $\Psi$
belong to $\mathfrak B$ by \eqref{eq:mixed110} and
$o_*D\subseteq\mathfrak B$. Applying \eqref{eq:rank114}
proves the assertion for each finite matrix.

In particular, suppose the displaced rows all come
from the same row $(j f\otimes1)_{f\in U}$ and the
additional rows are the images of $m$ distinct point
rows on $U$. With $h$ distinct indices among the
displaced rows and $m+h>0$, the rank is
$a_{m+h}(U)$ by Theorem~\ref{thm:joint108}. Indeed
repeated rows can be deleted by projecting onto one
copy of each and restoring the others by duplication.
This deletion uses identical rows, whereas
the comparison itself allows different entries
$a\in\mathcal A_J$ on the same fiber.
\end{proof}

\subsection{A single representation for the limiting functional}
\label{sec:limit116}

\sectionopening{In this subsection, we take the rank ultraproduct $D_\infty$ of the rings $D'_n$ of Subsections~\ref{sec:transfer114} and~\ref{sec:swap115} (Lemma~\ref{lem:ring116}) and obtain one representation for the limiting functional $\lambda$ (Proposition~\ref{prop:pieces116}, Theorem~\ref{thm:all116}). Corollary~\ref{cor:lefs116} deduces the vanishing \eqref{eq:lefs116} from Hypothesis~\ref{hyp:growth40}, which is treated in Sections~\ref{sec:grp34}--\ref{sec:grp36}.}

Use a nonprincipal ultrafilter $\mathcal V$
on the positive integers. At index $n$ take
$D'_n,\sigma'_n,j'_n,W_n$ from the preceding
two subsections. Denote the rank ultraproduct of
the rings $D'_n$ by $D_\infty$, and write
\[
  J_\infty(x)=[j'_n(x)]_{\mathcal V}\quad(x\in D),
  \qquad \sigma_\infty(a)=[\sigma'_n(a)]_{\mathcal V}
                          \quad(a\in\mathcal A_J).
\]

\begin{lemma}\label{lem:ring116}
The ring $D_\infty$ is complete and satisfies
\S\ref{sec:reg39} and
Hypothesis~\ref{hyp:hard54}. Every finite matrix
$A=[A_n]$ over $D_\infty$ satisfies
$\rank_{D_\infty}A=\lim_{n\to\mathcal V}\rank_{D'_n}A_n$. The embedding
$J_\infty$ is unital, equivariant and rank
preserving.
In each fixed finite matrix size, let $(f_i)_{i\in I}$,
with $I$ finite or countable, satisfy
$f_if_{i'}={\bf1}_{i=i'}f_i$ for $i,i'\in I$. Then
$f_i=[f_{i,n}]_{\mathcal V}$ with
$f_{i,n}f_{i',n}={\bf1}_{i=i'}f_{i,n}$ for all $i,i'\in I$
and every $n$. For a rectangular matrix of fixed
shape $A=[A_n]$, every column $x\in\ker A$ has a
representative $x=[x_n]_{\mathcal V}$ with $A_nx_n=0$
for every $n$.
\end{lemma}

\begin{proof}
\proofstep{The ultraproduct ring}
Quotient $\prod_n D'_n$ by the ideal
\[
 \left\{(x_n):\lim_{n\to\mathcal V}\rho_{D'_n}(x_n)=0\right\}.
\]
Subadditivity and the two product inequalities give
the ideal property. The scalar rank defined by the
limit is well defined by the reverse triangle inequality
and faithful by construction. Choosing a generalized
inverse at each index gives regularity.

\proofstep{Orthogonal representatives}
In a stage ring, or on a finite free module over it,
take a projection $p$ onto $\ker(1-z)$, available by
Lemma~\ref{lem:split39}. Then $zp=p$, so $pz$ is an
idempotent, and in fact
\[
             \rank(z-pz)=\rank(z^2-z).
\]
Indeed $1-p$ factors through $1-z$ since it kills
its kernel and the image of $1-z$ is a summand.
This gives the upper bound upon composition with $z$.
Conversely $(1-z)(z-pz)=z-z^2$.
If $z=eze$ for an idempotent $e$, then $ep=p$
by $zp=p$, and $(pz)e=pz$, so the correction stays
in the corner.

Enumerate the given idempotents. At each index
compress a representative of the next one on both
sides by the complement of the sum of all earlier
corrected idempotents. This is a finite sum at each
step and compression leaves the limiting class
unchanged by orthogonality. The compressed defect
$z^2-z$ has entries of limiting rank zero. Its
matrix rank tends to zero along $\mathcal V$ by
the sum of the entry ranks, and each entry rank of
the correction error is bounded by its matrix rank
by coordinate projection and inclusion. Thus the
corrected representative has the prescribed class.
This construction uses only stage ranks and needs
no assertion yet about the matrix rank on the
quotient. Applied to two scalars it proves orthogonal
additivity by passing the coordinate identity to
the limit. No infinite sum of idempotents is asserted.

\proofstep{Completeness}
For completeness choose
a Cauchy subsequence with successive distances
less than $2^{-j}$ and at step $j$ replace
the next representative by the preceding one
where the coordinate bound fails. These changes
are on sets outside $\mathcal V$. The coordinate
limits exist by completeness of each ring, and
the common geometric tail bound gives the limit
in the quotient.

\proofstep{Supports and matrices}
Each family is supported by a countable union
of supports. To obtain disjoint representatives
for classes with disjoint supports, move the two
sets of extra positions by separate permutations
fixing the respective given supports, exactly as
in Lemma~\ref{lem:extend44}. This gives commutation
and the product rule. Implementing units off any
given countable set can be taken coordinatewise
and their supports united. Furthermore for any countable family of classes with
pairwise disjoint countable supports $S_j$, choose
representatives and let $T_j$ be the countable union
of the supports used for the $j$th representative.
Swap each $T_j\setminus S_j$ with its own fresh copy
off $\bigcup_i(S_i\cup T_i)$, using pairwise disjoint
copies. Each swap is one permutation for all stages
of its class and fixes $S_j$. The new representatives
therefore retain their classes and have pairwise
disjoint supports at every stage.

\proofstep{Fixed matrices}
For a matrix with
$d$ rows, factor it at each index in both
directions through a diagonal of $d$ idempotents
by that lemma's splitting argument. For $A=[A_n]$ write
$e_{n,1},\ldots,e_{n,d}$ for those idempotents. Both factorizations
pass to the limit, so
\[
 \rank_{D_\infty}A
 =\sum_{j=1}^d\lim_{n\to\mathcal V}\rho_{D'_n}(e_{n,j})
 =\lim_{n\to\mathcal V}\rank_{D'_n} A_n.
\]
For the kernel assertion choose $B_n$ with
$A_nB_nA_n=A_n$ by splitting the image of $A_n$
and choosing a section. If $x=[x_n]$ and $Ax=0$,
replace $x_n$ by $x_n-B_nA_nx_n$. This lies in
$\ker A_n$ and the rank of the change is at most
$\rank(A_nx_n)$, tending to zero since the number
of rows is fixed. Hence the column class is unchanged.
This argument does not give a uniform estimate from
entrywise convergence when the dimensions grow.

The homomorphism $J_\infty$
has the stated properties by
Theorem~\ref{thm:transfer114}, giving the matrix
units and, by Corollary~\ref{cor:transfer54},
the assertion about Hypothesis~\ref{hyp:hard54}.
\end{proof}

\subsubsection{Countably many coordinates and finite detection}

Set $H=(D_\infty)_{D_\infty}$ and take
\begin{equation}\label{eq:lim116}
 W(P)=
 \left\{
   \big([x_{n,i}]_{\mathcal V}\big)_{i\in\mathbb N}:
     x_n\in W_n(P)\ \text{for every }n
 \right\}\subseteq H^{\mathbb N}.
\end{equation}
Here each class $[x_{n,i}]_{\mathcal V}$ is formed with $i$ fixed.
In particular the definition does
not require taking the limit of a sequence of
matrices whose sizes grow with $n$.

\begin{proposition}\label{prop:pieces116}
The modules in \eqref{eq:lim116} are finitely
generated, $W(P)\subseteq W(P')$ for $P\subseteq P'$,
and for each $P$ there is $d_P$ such that the projection
$\pi_{d_P}$ onto the first $d_P$ coordinates is injective
on $W(P)$. They satisfy
\eqref{eq:polyexact} and
\[
     \ell W(P)=\lambda(e^{[P]}),\qquad
     \sigma_\infty(a)W(P)\subseteq W(P')
\]
for $a\in\mathcal A_J(Q)$ with $P+Q\subseteq P'$.
All admit finite generating lists with entries
supported on a common countable subset of
$\Omega_1$.

More precisely, fix a countably infinite
$S\subseteq\Omega_1$ containing $l_0$. For each
nonempty polytope $B$ there is a finite $d$ and a
single right linear map $R:H^d\to H^{\mathbb N}$
with entries supported on $S$ such that
$R\pi_d$ is the identity on $W(B)$. For $P\subseteq B$
we have $W(P)=R E_P H^d$ with $E_P$ an idempotent
matrix supported on $S$.

For any fixed finite expression of sums and intersections
of these $W(P)$, its value is the coordinate limit
\eqref{eq:lim116} of the corresponding stage values,
and its length is the ultralimit of their lengths.
No convexity of the unions is needed for this
commutation assertion.
\end{proposition}

\begin{proof}
\proofstep{Common recovery and supports}
The set in \eqref{eq:lim116} is a right module:
addition is coordinatewise and a scalar is represented
by a sequence of scalars acting at the same stages.
Requiring membership only on a set in $\mathcal V$
gives exactly the same module, by inserting zero
elsewhere.

Take $d,N,R_n$ from Proposition~\ref{prop:stage115}
for $B$. For $n\ge N$ the modules $W_n(P)$ with
$P\subseteq B$ lie in $W_n(B)$ by the action of $1$.
Fixing $l_0$ preserves each of these modules setwise.
Thus moving all entries of $R_n$ by one permutation
fixing $l_0$ preserves the recovery identity on
$W_n(B)$: apply the original identity to the inversely
moved vector and move the result back. The entries
use only countably many positions, so we may move
these into $S$ by extending a countable injection
fixing $l_0$ to a permutation.

For each $P\subseteq B$ the submodule $\pi_d W_n(P)$
is finitely generated and hence a summand by
Lemma~\ref{lem:split39}. Choose a projection $E_{P,n}$
onto it. A separate permutation fixing $l_0$ moves
the supports of its entries into $S$ without changing
its image. These choices need no common permutation
for different polytopes. Use zero matrices and zero
recovery maps at the finitely many unused stages.
Put
\[
 E_P=[E_{P,n}]_{\mathcal V},\qquad
 R_i=[(R_n)_i]_{\mathcal V}\quad(i\in\mathbb N),
 \qquad R=(R_i)_i .
\]
Each row has the fixed width $d$, so its evaluation
commutes with passage to classes. In particular
$R\pi_d$ is the identity on $W(B)$. Also
$\pi_d W(P)=E_P H^d$: one inclusion follows from
the projection identities and the reverse by lifting
each projected column at the large stages. It follows
that $W(P)=R E_P H^d$. Its displayed generating
columns have entries supported on $S$, which was
chosen independently of $B$. Lemma~\ref{lem:ring116},
\eqref{eq:stage115} and Corollary~\ref{cor:two106}
give
\[
   \ell W(P)=\rank E_P
     =\lim_{n\to\mathcal V}z_{\Lambda_n}(P)
     =\lambda(e^{[P]}).
\]

\proofstep{Finite sums and intersections}
Work first in the projected modules of width $d$.
For any family of admissible stage submodules there,
its set of column classes is the image of the class
of any sequence of projections onto the submodules,
by the lifting argument above. Its length is therefore
the limit of the lengths by Lemma~\ref{lem:ring116}.
Sums commute with taking classes by choosing a
decomposition at every stage. For two families with
projections $E_n,F_n$, their stage intersection is
the kernel of the fixed-shape matrix
\[
                  \binom{1-E_n}{1-F_n}.
\]
The kernel lifting assertion of Lemma~\ref{lem:ring116}
shows that every column in the intersection of the
two limiting images is represented by columns of the
stage intersections. The reverse inclusion is immediate.
All intermediate sums and intersections are admissible
by Lemma~\ref{lem:split39}, so induction applies.
Since $\pi_d$ is injective on the common ambient piece
both at the large stages and in the limit, it commutes
there with sums and intersections and preserves their
lengths. Its inverse on the projected piece is given
by the recovery rows above, proving the assertion in
the full sequence space.

\proofstep{Actions and convex unions}
For a fixed action inclusion choose $B$ containing
both $P$ and $P'$, for example their convex hull.
Both are detected at every sufficiently large stage,
so Proposition~\ref{prop:stage115} gives the inclusion
on representatives there. Taking classes gives the
stated action, including monotonicity for $a=1$.
For a nonempty convex union take that union for $B$.
The two stage identities for sums and intersections
then pass to the limit by the preceding argument,
giving \eqref{eq:polyexact}. Empty pieces, if used,
are zero.
\end{proof}

\subsubsection{The point and grid bounds for this action}

\begin{theorem}\label{thm:all116}
Assume the hypotheses of
\S\ref{sec:eval101} and the nonvanishing
\eqref{eq:nonzero104}. For $\xi$ satisfying
\eqref{eq:local106} take $\lambda$ in
\eqref{eq:lam106}. Then the representation of
\S\ref{sec:reg39}, including \eqref{eq:diff39},
exists for this $\lambda$ and satisfies
Hypothesis~\ref{hyp:grid40}.

In \eqref{eq:diff39} one may fix the same infinite
sequence of permutations in advance, taking the
first $h$ for a test with $h$ rows. With the same
$\beta$ and neighborhood of $\{0\}$, one may replace
the exponent cube by
\[
 b+\prod_{i=1}^s\{0,\ldots,d_i\},\qquad
 b\in\mathbb Z^s,\quad d_i\in\mathbb Z_{\ge0},
 \qquad h-1\le\beta\mu\prod_i(d_i+1).
\]
The lower bound for the image length is then
$(1-\epsilon_0)h$.
\end{theorem}

\begin{proof}
\proofstep{The actions and the pieces}
Use $\sigma_\infty$ on $H$ from
\eqref{eq:lim116}, restricting to $\mathcal A$
and $R_J$ to obtain the commuting actions
$\pi$ and $\theta$ of \S\ref{sec:cuts34}.
On $\mathcal A$ the rank is preserved by
Theorem~\ref{thm:box102}, the injection $m_{l_0}$
on supports, \eqref{eq:rank114} and
Lemma~\ref{lem:ring116}. Thus the action bound
and \eqref{eq:pieces34}--\eqref{eq:act34}
hold by Proposition~\ref{prop:pieces116}.
A finite set of pieces has a common detecting
projection by taking the maximum of the bounds.
In particular this holds on any prescribed
finite range of degrees, giving \eqref{eq:cut34} for
the constant sequence.

Put
$C_i=\sigma_\infty(u_i)$. The action gives
$C_i W(P)\subseteq W(P+I_i)$. By
Corollary~\ref{cor:two106} the inclusion
$W(P)\subseteq W(P+I_i)$ satisfies
$\ell W(P)=\ell W(P+I_i)$, hence is an equality by the same detecting
projection argument as above. Thus $C_i$
preserves $W(P)$. Every nonzero rational
polynomial in the $C_i$ has rank one by
Corollary~\ref{cor:unit104},
\eqref{eq:rank114} and Lemma~\ref{lem:ring116}.
It is a unit by regularity and faithful rank.

\proofstep{Supports}
Write $r_\infty(f)=\pi(j f)$ for $f\in F$.
We check the supports. On $j f\otimes1$ all
the coordinate actions equal the $r(f)$ of
Theorem~\ref{thm:base99}. For $f$ supported
on $S$, \eqref{eq:blocks102} shows that
$\sigma_n(j f\otimes1)$ is supported on
$T_n\cup e_0(S)$, and it transforms under
$\widehat g$ as $f$ does under $g$, since
all the block factors are supported on $T_n$.
For $f\in K$ the entry $r(f)$ is supported
on $e_0(S)$ and commutes with the block
factors. Thus the sum is $r(f)$ by
$\sum_p b_p a_p=1$. On $1\otimes R_J$ the
coordinate actions are rational scalars
and the resulting entries are supported on
$T_n$. Also each $x(v_i)$ is fixed by all
permutations. Lemma~\ref{lem:c21-support} and
\eqref{eq:equiv110} now give
\[
 \begin{gathered}
  r_\infty(f)\text{ supported on }\{l_0\}\cup e_0(S),
     \qquad \widehat g\cdot r_\infty(f)=r_\infty(g\cdot f),\\
  r_\infty(f)=J_\infty(r(f))\qquad(f\in K).
 \end{gathered}
\]
The operators $\theta(t^m)$ and $C_i$ are
supported on $\{l_0\}$. In particular they
share a countable support in $\Omega_1$ with
generators of all projected pieces by
Proposition~\ref{prop:pieces116}.

\proofstep{Point maps}
For point maps take $J_\infty p_j$ with the
$p_j$ from Theorem~\ref{thm:points100}.
Equivariance preserves their support bounds.
For every finite $U$ and every subset $B$ of
the first $m$ indices the projection of $E_m^0(U)$
onto $B$ is the image of the evaluation matrix
on those rows. Its length is $a_{|B|}(U)$ by
Theorem~\ref{thm:points100} and matrix rank
preservation under $J_\infty$, with $a_0=0$.
Thus \eqref{eq:sum97} gives both requirements
of \eqref{eq:points42} for all subsets, independently
of the estimates for the initial rows.

Choose distinct $l_j\in\Omega_1$ for $j\ge1$,
starting with $l_1=l_0$. Let $g_j$ exchange $l_0$
and $l_j$, with $g_1$ the identity. Adjoining the
first $h$ displaced rows $(g_j\cdot r_\infty(f))_{f\in U}$
to any $m$ distinct point rows gives rank
$a_{m+h}(U)$ for $m+h>0$ by Lemmas~\ref{lem:rank115}
and~\ref{lem:ring116}, since the finite stage ranks
are exactly this number. Projection of the stacked
image onto the point components has kernel equal to
the image of the displaced rows on the common point
kernel, embedded with zero point components. Hence
for $h=1$ and the first $m\ge1$ points,
\[
 \ell B_m^0(U)=a_{m+1}(U)-a_m(U)
    \le a_m(U)/m\le E_m(U),\qquad
 \ell E_m^0(U)=a_m(U)
\]
by decreasing increments and \eqref{eq:ev97}.
This proves \eqref{eq:kernel39}. By Lemma~\ref{lem:ring116}
the full ring $D_\infty$ is complete and satisfies
Hypothesis~\ref{hyp:hard54}. Theorem~\ref{thm:hard54}
therefore gives Hypothesis~\ref{hyp:smooth43}.
Theorem~\ref{thm:grid43} with the all-subsets
comparison now supplies Hypothesis~\ref{hyp:grid40}.

\proofstep{Displaced rows}
For $\epsilon_0>0$ take $\beta,\mathcal Z$ from
Theorem~\ref{thm:diff105}. Fix any $U\in\mathcal Z$
containing $1$, $\mu\ge1$ with $E_\mu(U)\ge1-\beta$,
and any degrees and positive row count as in the
statement. First use the untranslated box. Set
\[
 (A_n)_{j,(f,\nu)}=
 g_j\cdot\sigma'_n\big((j_F(f)\otimes1)u^\nu\big),
 \qquad 1\le j\le h,\quad f\in U,\quad 0\le\nu_i\le d_i ,
\]
where $j_F(f)$ denotes the element written $j f$ above.
Apply Lemma~\ref{lem:rank115} with comparison
permutations separating the union of all $T_n$.
For all sufficiently large $n$ we have
$L_n\ge\max_i d_i$. Thus $K_L=\prod_i(d_i+1)$
in Theorem~\ref{thm:diff105}, and the comparison
matrix has rank at least $(1-\epsilon_0)h$.
The shape is fixed before passing to the limit.
Since the $g_j$ are independent of $n$, the matrix
$A=[A_n]_{\mathcal V}$ has entries
$g_j\cdot(r_\infty(f)C^\nu)$ and
\[
 \rank_{D_\infty}A=
 \lim_{n\to\mathcal V}\rank_{D'_n}A_n\ge(1-\epsilon_0)h
\]
by Lemma~\ref{lem:ring116}. Translating by $b$
multiplies on the left by the invertible diagonal
matrix with entries $g_j\cdot C^b$, since the point
units commute with the coefficients. Thus the rank
is unchanged. Its image is precisely the sum of the
column images in the stated box. Taking $b=0$,
$d_i=d$ and $h\le\beta\mu(d+1)^s$ gives
\eqref{eq:diff39}, with $\beta,\mathcal Z$ chosen
before the test data.
\end{proof}

\begin{corollary}\label{cor:lefs116}
Assume the hypotheses of \S\ref{sec:eval101}.
Under Hypothesis~\ref{hyp:growth40} we have
\begin{equation}\label{eq:lefs116}
 \Theta q\in I_{D_0\wedge D'_0}(\mathcal A_J),\qquad
 A\phi\in I_{\rm all}(\mathcal A_J)
 \quad\Longrightarrow\quad
                   \chi_J(\Theta[D_0]q\phi)=0
\end{equation}
in the notation of \eqref{eq:local106}.
If \eqref{eq:nonzero104} fails the implication
holds without the growth hypothesis.

More precisely, one may replace the growth hypothesis by the
conclusion of Lemma~\ref{lem:growth40} for each $D_*$ used in
the argument. In the nonvanishing case, for fixed local data
as in \eqref{eq:local106}, the same $\lambda$ annihilates the ideal
\[
 \mathfrak a=\{z\in\mathcal C(V):Az\in I_{\rm all}(\mathcal A_J)\}.
\]
In either case the conclusion of \eqref{eq:lefs116} holds with
$\phi$ replaced by $\phi w$ for every $w\in\mathcal C(V)$.
\end{corollary}

\begin{proof}
Put $\xi=\Theta[D_0]q$. If \eqref{eq:nonzero104} fails,
the two signs in Corollary~\ref{cor:two106} give
$\chi_J(\xi z)=0$ for every $z$, independently of growth
and even of the condition on $Az$.

Otherwise fix $\lambda$ by \eqref{eq:lam106} and take any
$z\in\mathfrak a$. Start beyond the threshold for $Az$ in the
definition of the global ideal. Enlarge the stage to include the
divisors in expressions for $A,z$ and to make every $I_i$ a
summand of $h$. We may arrange $0\in h$ by adding the point
polytope given by the negative of a vertex of $h$, adjoining
the corresponding linear functions. This preserves the summands
and stays beyond the threshold. Thus $Az$ acts as zero on
all test polynomials at this stage.

Now fix $b=c+d+1$ as in Theorem~\ref{thm:window31}, independently
of the auxiliary bound in Proposition~\ref{prop:family106}.
Theorem~\ref{thm:all116} supplies the representation and
Hypothesis~\ref{hyp:grid40}. Its finite projection can be chosen
to detect all $W(kh)$ for $0\le k\le b$ simultaneously, before
the error function is prescribed.

To see exactly which consequence of growth is used, follow the proof of
Theorem~\ref{thm:grid40}. For the prescribed neighborhood
$\mathcal Z$ and tolerance $\epsilon>0$, choose $e,c$ as in
Lemma~\ref{lem:growth40} before the number $m$ of copies,
the grid bound and the test set $N$. These constants are
independent of the test degree. For $N$ sufficiently late at
$D_*$, the union of its $m$ disjoint copies with $\{1\}$ is
late enough for that lemma. Indeed, impose the finitely many
basic defect bounds defining a sufficient neighborhood with
their tolerances divided by $m$ on $N$. Defects are preserved
by copying and subadditive under union, and $0\in D_*$ accounts
for $1$. Hence for this union in place of $N$ we obtain
$\mu\ge1$ and a single array satisfying both \eqref{eq:rich40}
and \eqref{eq:growthtest40} with tolerance $\epsilon$.
This exhausts the use of growth. The rest of the proof gives
Hypothesis~\ref{hyp:step37}, so Theorems~\ref{thm:ind37}
and~\ref{thm:window31} give $\lambda(z)=0$.

Finally $\mathfrak a$ is an ideal by commutativity. Thus
$e^{-[S_J]}\phi w\in\mathfrak a$ whenever $\phi\in\mathfrak a$,
and the exponential is a finite polynomial by nilpotence.
Applying \eqref{eq:target106} to $\phi w$ gives
\[
 \chi_J(\xi\phi w)=p(1)\lambda(e^{-[S_J]}\phi w)=0 .
\]
\end{proof}

\paperpart{Growth of the coefficients}\label{part:growth}

\section{The counting model and growth at variable scales}\label{sec:grp34}

\sectionopening{In this section, we begin the verification of Hypothesis~\ref{hyp:growth40} for the counting model. Subsection~\ref{sec:special117} shows that the hypotheses on points and supports pass from $K\subseteq F$ to the pair $K_1\subseteq G$ (Proposition~\ref{prop:spec117}). Subsection~\ref{sec:array118} shows that a change of scale is necessary (Lemma~\ref{lem:c21-needed}), states the condition on the coefficients (Hypothesis~\ref{hyp:array118}) and proves a comparison uniform in the extra factors (Lemma~\ref{lem:uniform118}). Subsection~\ref{sec:ray119} adds the lattice directions to the arrays (Proposition~\ref{prop:ray119}). Subsection~\ref{sec:diag120} selects the sequence of Theorem~\ref{thm:cover16} so that Hypothesis~\ref{hyp:growth40} holds (Theorem~\ref{thm:diag120}, Corollary~\ref{cor:model120}). Hypothesis~\ref{hyp:array118} is reduced to conditions on systems in Sections~\ref{sec:grp35} and~\ref{sec:grp36}.}

\begin{remark}[Growth in the counting model]
Parts~\ref{part:growth}--\ref{part:jets} work toward
Hypothesis~\ref{hyp:growth40} for the counting model. A general
application is not carried out in this paper: the relevant diagrams and
the infimum over constants, including the extra coefficients in the
larger rings, are not realized here, and no such identification is
assumed for arbitrary neutral coefficients. These Parts are not part of
Theorems~A and~B and are not used in their proofs (Table~\ref{tab:deps}); Theorem~B applies Hypothesis~\ref{hyp:growth40} as
condition (H2) of (I4).
\end{remark}

\subsection{The counting model and its coefficient rings}
\label{sec:special117}

\sectionopening{In this subsection, we replace $K\subseteq F$ by the pair $K_1\subseteq G$ built from ultrapowers in \S\ref{sec:finite16}, and check that the hypotheses on points and supports survive (Proposition~\ref{prop:spec117}). The pair $K_1\subseteq G$ is used with \S\ref{sec:limit116} in Subsection~\ref{sec:diag120}.}

We turn to Hypothesis~\ref{hyp:growth40}.
For this part use the tower
\[
 K\subseteq F,\qquad
 K_1=K^{\mathcal W}\subseteq F_1=F^{\mathcal W}
                       \subseteq G=F_1^{\mathcal V}
\]
of \S\ref{sec:finite16}, with nonprincipal
ultrafilters $\mathcal W,\mathcal V$ on
the positive integers. The final use of
\S\ref{sec:limit116} will be with
$K_1\subseteq G$ in place of $K\subseteq F$.
We first check how the hypotheses on points
and supports behave under this change.

\begin{proposition}\label{prop:spec117}
Assume the ring and copy hypotheses of
\S\S\ref{sec:lifts}, \ref{sec:prod36} for
$K\subseteq F$. Suppose we have
\eqref{eq:spec44} for this pair and an
equivariant rank-preserving embedding of
$K$ into a complete ring satisfying
\S\ref{sec:reg39} and
Hypothesis~\ref{hyp:hard54}. Then the
corresponding assumptions hold for
$K_1\subseteq G$.

In addition, let $R\subseteq G$ be a countable unital subring
stable under a countable subgroup $H$ of the permutations of
$\Omega$ and under the two copy maps. There is a unital
rank-preserving embedding $R\to K_1$ fixing $R\cap K_1$
and commuting with $H$ and both copies.
\end{proposition}

\begin{proof}
\proofstep{Supports and the ring hypotheses}
Use diagonal permutations of the positions at both
enlargements. Each element has a countable
support since it uses countably many
representatives, and the copy embeddings
act by the two injections on supports.
To see the latter assertion first use the
union of the supporting sets of its
representatives, and then extend on the
union with any other countable support of
its class. The ring hypotheses, including
finite agreement by conjugation in $K_1$,
follow from Lemma~\ref{lem:c07-tower}. Here the diagonal
permutations act through the larger group in that lemma.
Conjugation need only agree with a copy on a prescribed finite
list in $G$. Its representatives involve countably many entries
in $F_1$, so agreement on the first $m$ entries at coordinate
$m$ of the first enlargement suffices for the entire list.
If $D$ is the assumed complete target, the coordinatewise
embedding $K_1\to D^{[\mathcal W]}$ is defined because a
sequence uses only countably many supports. It preserves rank
by taking limits and is equivariant. Lemma~\ref{lem:extend44}
gives completeness and the ring hypotheses, and
Corollary~\ref{cor:transfer54} applied to the diagonal
$D\to D^{[\mathcal W]}$ retains the same constant $K_0$.

\proofstep{The point condition over $K_1$}
For the point condition write
$(s_i:F\to K)_{i\in I}$ and $\mathcal P$
for the functions and ultrafilter of
\eqref{eq:spec44}. On $I^{\mathbb N}$ take
an ultrafilter $\mathcal Q$ containing every
box $\prod_m B_m$ with $B_m\in\mathcal P$.
Finite intersections of such boxes are nonempty.

Choose representatives $(a_m)$ in $F$ for
each $a\in F_1$, and for
$\mathbf i=(i_m)\in I^{\mathbb N}$ put
\[
            S_{\mathbf i}(a)=
                  [s_{i_m}(a_m)]_{m\to\mathcal W}\in K_1 .
\]
The class of this function in
$K_1^{\mathcal Q}$ is independent of
representatives. Indeed, for another list
$(b_m)$ and any $\eta>0$, for each $m$ the set
of indices giving
\[
   \left|\rho(s_{i_m}(a_m)-s_{i_m}(b_m))
                          -\rho(a_m-b_m)\right|<\eta
\]
belongs to $\mathcal P$ by \eqref{eq:spec44}.
Take their box, then the $\mathcal W$-limit,
and finally let $\eta$ tend to zero. This
also proves preservation of distances.

The
same argument on the residuals for addition,
multiplication and the unit gives a unital
ring map, since we may now use the corresponding
sums and products of representatives. On
$K_1$ the map is diagonal by applying the
argument to the residuals $s_{i_m}(a_m)-a_m$
with $a_m\in K$. For a fixed permutation use
the residuals for equivariance in the same
way. For each $a$ the family $S_{\mathbf i}(a)$
has a common countable support by union over
$m$ of those for $s_i(a_m)$.

\proofstep{The point condition over $G$}
For $a=[a_n]_{\mathcal V}\in G$ use the
functions $(n,\mathbf i)\mapsto S_{\mathbf i}(a_n)$
on the product with the $\mathcal Q$-limit first and
the $\mathcal V$-limit second. Explicitly, a set $B$ belongs to
the product ultrafilter precisely when
\[
 \{n:\{\mathbf i:(n,\mathbf i)\in B\}\in\mathcal Q\}\in\mathcal V .
\]
The complement and intersection rules follow from the corresponding
rules for the two ultrafilters. The inner map just constructed
preserves rank distances, so the class is
well defined, isometric and a ring map by
coordinatewise operations. It fixes $K_1$
and commutes with permutations. Taking the
countable union of supports over $n$ proves
the remaining condition in \eqref{eq:spec44}.

\proofstep{Simultaneous realization of countably many tests}
Write $t_j:G\to K_1$ for the preceding functions with
$j=(n,\mathbf i)$ and fixed representatives. Their classes
also commute with the copies. Indeed for each $a$ and each
injection choose one permutation agreeing with it on the
union of a support of $a$ and a common support of all $t_j(a)$.
Equivariance for that permutation gives the assertion.

Introduce a variable $y_a$ for each $a\in R$. List the
equations for addition, multiplication, the unit, the prescribed
constants in $R\cap K_1$, the action of $H$ and both copies,
together with $\rho(y_a)=\rho(a)$ for all $a\in R$.
Measure an equation between elements by the rank of the
difference and a rank equality by absolute error. For each
$k\ge1$ choose a single $j_k$ for which $y_a=t_{j_k}(a)$
satisfies the first $k$ tests with errors below $1/(2k)$.
This uses only finite intersections in the product ultrafilter.

Represent these solutions and the fixed constants by sequences
in $K$, using the same representatives of the constants throughout.
Since the operations, permutations and copies act coordinatewise,
there is $B_k\in\mathcal W$ where all first $k$ coordinate
errors are below $1/k$. At coordinate $m$ use the solution
with largest $k\le m$ such that $m\in B_k$, or zero if none
exists. For each $l$ the selected index is at least $l$ on
$B_l\cap\{m\ge l\}$. Thus every fixed error tends to zero
along $\mathcal W$. The resulting elements of $K_1$ solve
all the equations, and preservation of rank gives injectivity.
This selection depends on $R,H$ and supplies no uniform bound
on the counting sets.
\end{proof}

In particular the matrix example can be used
also after adjoining the central monomials.
This conclusion concerns the coefficient rings
and the point maps. We next give the additional
conditions on the counting families.

\subsection{The growth estimate at variable scales}
\label{sec:array118}

\sectionopening{In this subsection, we show that the scales of the arrays must grow as in \eqref{eq:needed118} (Lemma~\ref{lem:c21-needed}), state the condition on the coefficients (Hypothesis~\ref{hyp:array118}), and prove the comparison \eqref{eq:uniform118}, uniform in the scale and the extra factor (Lemma~\ref{lem:uniform118}). These are used in Subsections~\ref{sec:ray119} and~\ref{sec:diag120}.}

Keep \S\ref{sec:special117} and the hypotheses
of Theorem~\ref{thm:cover16}. Retain in
particular the families $W_D,u_\alpha$,
the triples $j=(n_j,P_j,k_j)$, the ultrafilters
$\mathcal U_0,\mathfrak L$ and the classes of
$\delta$-small sets of \S\ref{sec:cover16}.
To distinguish layers of the construction we
write $r_0=\dim_\Q E$, use $p\ge1$ for the
integer in $pB$ in the growth estimate,
and keep the notation $m,r,J$ of
\eqref{eq:base16}.

\subsubsection{A necessary change of scale}

\begin{lemma}\label{lem:c21-needed}
For any sequence from Theorem~\ref{thm:cover16},
suppose \eqref{eq:growth40} holds for $p$
and $0<\xi<1$. Write $\mu_i$ for the scale
of the array chosen at index $i$, specified
arbitrarily at unused indices. Then
\begin{equation}\label{eq:needed118}
        \liminf_{i\to\mathcal U}
                 \frac{c\mu_i}{\kappa_i}\ge\frac{v(pB)}{\xi}.
\end{equation}
More precisely,
\[
 \lim_{i\to\infty}
 \frac{\inf\{u>0:E_u(\mathcal S_i(pB))\le\xi\}}{\kappa_i}
 =\frac{v(pB)}{\xi}.
\]
\end{lemma}

\begin{proof}
For a finite set $A$ and $0<t<1$ put
\[
 d_t(A)=\inf\{u>0:E_u(A)\le t\}.
\]
This is finite since $y=0$ in \eqref{eq:excess15} gives
$E_u(A)\le |A|/u$. For $0<u\le u'$ the same formula gives
\[
 (u/u')E_u(A)\le E_{u'}(A)\le E_u(A)
\]
by comparing the bounds for each $y$. Thus $u\mapsto E_u(A)$ is
continuous on $(0,\infty)$, and the infimum defining $d_t(A)$ is
positive and attained.

Suppose for a sequence or along an ultrafilter that
$E_{b_i L}(A_i)\to\min(1,v/L)$ for every fixed $L>0$,
with $b_i>0$ and $v>0$. For any
$0<L_-<v/t<L_+$ we have $\min(1,v/L_-)>t>\min(1,v/L_+)$.
Eventually
\[
 L_-\le d_t(A_i)/b_i\le L_+ .
\]
Consequently $d_t(A_i)/b_i\to v/t$. This argument needs
no decision about the sign of $E_{b_i v/t}(A_i)-t$.

Apply this observation to \eqref{eq:all16} with $t=\xi$,
$b_i=\kappa_i$ and $v=v(pB)=p^d v(B)>0$.
Since $1\in V_*$, the tested product contains
$\epsilon(\mathcal S_i(pB))$. Finite agreement with an
automorphism preserves excess on this copy. Thus
$c\mu_i\ge d_\xi(\mathcal S_i(pB))$ wherever
\eqref{eq:growth40} holds, proving \eqref{eq:needed118}.
The matching upper bound for the infimum concerns only
the original set, without the array.
\end{proof}

\subsubsection{A condition on the coefficients}

For either pair of rings, an array of type
$(e,\mu,\delta)$ will mean the finite-set data
of \eqref{eq:rich40} with that error, including
the disjoint countable supports, identity
elements and eventual triviality. Thus at
level $a\ge0$ it has $2^a$ entries, each of
excess at least $1-\delta/2^a$ at scale
$\mu/2^{ea}$. Its product over all entries
is denoted by a subscript $*$. We can increase
$e$ because $u\mapsto E_u(A)$ is nonincreasing for every
finite $A$.

\begin{hypothesis}\label{hyp:array118}
For every integer $p\ge1$ let $Q=(p+1)B$.
For all $\delta,\eta>0$ there exist $\sigma>0$,
a positive integer $e'$ and $C>0$ such that
for $\mathcal U_0$-almost every $n$ and
\emph{every} $\sigma$-small $R\subset F$
there exist $\mu'\ge1$ and an array $T$
of type $(e',\mu',\delta)$ over $K\subseteq F$
with $T_*$ $\eta$-small and
\begin{equation}\label{eq:coeff118}
    E^{K,F}_{C\mu'}
       \big((W_Q(n)\otimes R)\otimes T_*\big)\le\delta .
\end{equation}
\end{hypothesis}

There is a necessary scale bound already at this step.
Fix $0<\delta<1$ and the constants of
Hypothesis~\ref{hyp:array118}. For $\mathfrak L$-almost all
$j$ we may take $R=P_j$, by smallness and the projection
of $\mathfrak L$ to $\mathcal U_0$. For \emph{every} such
choice of arrays $\mu'_j,T^{(j)}$ we have
\[
 \liminf_{j\to\mathfrak L}\frac{C\mu'_j}{k_j}
       \ge \frac{v(Q)}{\delta},\qquad
 \liminf_{j\to\mathfrak L}\frac{|T^{(j)}_{0,0}|}{k_j}
       \ge \frac{(1-\delta)v(Q)}{C\delta}.
\]
Indeed, $1\in T^{(j)}_*$ forces
$C\mu'_j\ge d_\delta(W_Q(n_j)\otimes P_j)$ by copy invariance.
Also $d_\delta(W_Q(n_j)\otimes P_j)/k_j\to v(Q)/\delta$
along $\mathfrak L$ by the
argument of Lemma~\ref{lem:c21-needed} and the defining
formula for $\tau_L(W_Q)$. The top entry satisfies
$E_{\mu'_j}(T^{(j)}_{0,0})\ge1-\delta$, hence
$|T^{(j)}_{0,0}|\ge(1-\delta)\mu'_j$ by $E_u(A)\le|A|/u$. This proves both bounds without requiring
a common choice of arrays for different $P_j$.

We will deduce Hypothesis~\ref{hyp:growth40}
over $K_1\subseteq G$ for a choice of the
sequence in Theorem~\ref{thm:cover16}.
The requirement on $R$ permits the use of
the same coefficient set in two different
positions. It will be essential that $e',C$
be fixed before these sets and the sizes of
the grids are chosen.

\subsubsection{A comparison uniform in the extra factors}

Let $S\subset E$ be finite nonempty. Suppose
$A(n)$ is a union of a fixed finite list of
sets of the form
\begin{equation}\label{eq:mono118}
       x(\gamma)\left\{\prod_i
                        (u_{\alpha_i}(n))_{w_i}\right\},
 \qquad \gamma\in S,\qquad
                  \gamma+\sum_i\alpha_i\in pB.
\end{equation}
Here the fixed words $w_i$ within a product
specify distinct independent copies as in
\S\ref{sec:cover16}, including the convention
on initial segments. The empty product is allowed.
Use the diagonal inclusion $F\subseteq G$.

\begin{lemma}\label{lem:uniform118}
Given $\epsilon_0>0$, for $\mathfrak L$-almost
every $j$ we have simultaneously for all
$L>0$ and finite $R\subset F$
\begin{equation}\label{eq:uniform118}
 E^{K_1,G}_{|S|L}\big(A(n_j)\otimes R\big)
    \le \epsilon_0+
       E^{K,F}_L\big((W_Q(n_j)\otimes P_j)\otimes R\big),
           \qquad Q=(p+1)B.
\end{equation}
In fact put $A_j=A(n_j)$, $D_j=W_B(n_j)\otimes P_j$,
$U_j=\mathcal T_j(S,Q)$ as in \eqref{eq:box16}, and
$M_j=k_j v(B)/2$. Write
\[
 r_j=E^{K_1,G}_{M_j}(A_j\otimes D_j:\omega U_j),
 \qquad h_j=1-E^{K_1,G}_{M_j}(D_j).
\]
For every $j$ the inequality holds with $\epsilon_0$
replaced by $h_j+2\sqrt{r_j}+r_j$. The same bound works
if $A_j$ on the left is replaced by any subset of $A_j$.
\end{lemma}

\begin{proof}
We first prove the finite bound. For any positive integer
$q$ and $\theta>r_j$, Theorem~\ref{thm:den35} over
$K_1\subseteq G$ with $N=A_j$, $A=D_j$, $B'=U_j$ at
scale $M_j$ gives a unit $b$ and a single $y$ satisfying
\[
 \epsilon(a)\omega(b)\in\langle\omega U_j\rangle_{K_1}+yG
 \quad(a\in A_j),\qquad
 \rho(y)<h_j+q\theta+1/q .
\]
Neither $L$ nor $R$ occurs in this choice. For any such
$L,R$, \eqref{eq:growthshift40} bounds the left side of
\eqref{eq:uniform118} by
$\rho(y)+E^{K_1,G}_{|S|L}(U_j\otimes R)$.
Regroup the four positions of
$((u_{-\gamma}\otimes W_Q)\otimes P_j)\otimes R$
simultaneously for all $\gamma$, keeping each central
$x(\gamma)$ fixed. This gives the first factor
$\{x(\gamma)u_{-\gamma}(n_j):\gamma\in S\}$ and the
second factor $(W_Q(n_j)\otimes P_j)\otimes R$.
As the coefficients of the distinct grades are units,
\eqref{eq:exact16} gives the identity
\[
 E^{K_1,G}_{|S|L}(U_j\otimes R)=
 E^{K,F}_L\big((W_Q(n_j)\otimes P_j)\otimes R\big).
\]
Taking the infimum over $\theta>r_j$ in the numerical
bound leaves $h_j+qr_j+1/q$. For $r_j>0$ choose
$q=\lceil r_j^{-1/2}\rceil$, and for $r_j=0$ let
$q\to\infty$. This proves the asserted error estimate.
Passing to subsets only decreases the left side.

It remains to show
\begin{equation}\label{eq:zero118}
 \lim_{\mathfrak L} E^{K_1,G}_{M_j}(D_j)=1,\qquad
 \lim_{\mathfrak L} E^{K_1,G}_{M_j}
           (A_j\otimes D_j:\omega U_j)=0 .
\end{equation}
The first follows from the counting formula for $W_B$
at $v(B)/2>0$ and Lemma~\ref{lem:change16}.

For the second limit compare a single term
of \eqref{eq:mono118} to the grade $\gamma$
of $\omega U_j$. The three positions for the
coefficient product, $W_B$ and $P_j$ are
$0,10,11$. Move them to $00,01,1$ in both
arguments. The second argument uses $1$ in
the first position and the whole factor
$u_{-\gamma}\otimes W_Q$ in the second
before this move. Removing the common
central unit $x(\gamma)$ leaves two families
with $P_j$ in the last position. The supports
of their other factors are respectively
\[
                 B+\sum_i\alpha_i
                     \ \subseteq\ Q-\gamma .
\]
This is the inclusion of \eqref{eq:support16}
for expressions with just one polytope family
each. Apply Lemma~\ref{lem:relative16} at
$v(B)/2$ and Lemma~\ref{lem:change16}.
One may use the whole denominator after each
such comparison. Subadditivity over a fixed
finite list proves \eqref{eq:zero118}.

Thus the single event $h_j+2\sqrt{r_j}+r_j<\epsilon_0$
belongs to $\mathfrak L$. On this event the estimate holds
even when the scale, the extra set and the subset of the
fixed list are all chosen after $j$.
\end{proof}

\subsection{Adding the lattice directions to the arrays}
\label{sec:ray119}

\sectionopening{In this subsection, we tensor the arrays of Hypothesis~\ref{hyp:array118} with arrays of lattice boxes (Lemma~\ref{lem:array119}) and obtain, by Lemma~\ref{lem:uniform118}, the upper estimate \eqref{eq:ray119} over $K_1\subseteq G$ (Proposition~\ref{prop:ray119}). It is used in Subsection~\ref{sec:diag120}.}

For a stage $a=(m,r,J,j)$ in the proof of
Theorem~\ref{thm:cover16} put
\[
             L_0=(2J+1)^{r_0},\qquad
             Q_b(n)=\{x(\alpha)u_{-\alpha}(n):
                                      \alpha\in H_b\}.
\]
Use the convention $H_0=\{0\}$. The boxes
depend on $r$. In this subsection $Q_b(n)$
is a finite set of elements of $G$.

\begin{lemma}\label{lem:array119}
For each $r,J$ there is an array $U(n)$ over
$F_1\subseteq G$ with scale $L_0$, exponent
$2r_0$ and zero error. If $r_0=0$ use exponent
one. Each of its entries is a copy of a subset
of $Q_J(n)$ on separate positions. Its product
is a union of finitely many terms
\[
                x(\gamma)\prod_i
                             (u_{\alpha_i}(n))_{w_i},
       \qquad \gamma\in H_{2J},\qquad
                         \sum_i\alpha_i=-\gamma ,
\]
with the list fixed before $n$. The number
of nontrivial entries is bounded by some
$M_J\ge1$ independent of $n$. The scale $L_0$ is the
largest possible for zero error when the top entry must be
a copy of a subset of $Q_J(n)$.
\end{lemma}

\begin{proof}
We use opposite boxes in pairs so that the number of
lattice points can be rounded up without increasing the
total radius. At level zero take the entire $Q_J(n)$ in
one copy. At level $b\ge1$ set
\[
 d_b=\left\lfloor\frac{2J}{4^b}\right\rfloor,\qquad
 P_b=(r!)^{-1}\{0,\ldots,d_b\}^{r_0}.
\]
Use $2^{b-1}$ pairs of entries, one with grades $P_b$
and the other with grades $-P_b$, always using the element
$x(\alpha)u_{-\alpha}(n)$ at grade $\alpha$ before copying.
Both sets of grades lie in $H_J$ and contain zero.
Since $u_0(n)=1$, each entry contains $1$. If $d_b=0$
both entries are singletons. We can therefore take
\[
 M_J=1+\sum_{\substack{b\ge1\\4^b\le 2J}}2^b .
\]
Assign to the at most $M_J$ indicated positions distinct words
in $\{0,1\}^l$, for one $l$ with $2^l\ge M_J$, before choosing $n$. Their injections have disjoint images.
At each $n$ the images of countable supports under these
injections give the required disjoint supports. All other
positions use $\{1\}$ with empty support.

For any one box with $s$ grades, Lemma~\ref{lem:free16}
bounds the $F_1$-dimension of its span modulo $yG$
from below by $s(1-\rho(y))$, since the coefficients are
units. At scale $L>0$ the bound is therefore at least
$\rho(y)+(s/L)(1-\rho(y))$. Taking $y=0$ or $1$
for the reverse inequality gives excess exactly
$\min(1,s/L)$. Copying preserves this value by finite
agreement over $F_1$ as in Lemma~\ref{lem:c07-tower}.
At level zero $s=L_0$, and at every positive level
\[
 s=(d_b+1)^{r_0}
   =\left\lceil\frac{2J+1}{4^b}\right\rceil^{r_0}
   \ge L_0/2^{2r_0 b}.
\]
If $r_0=0$ all entries are $\{1\}$ and the scales
$2^{-b}$ work. The bound $E_L(A)\le |A|/L$ at the
top entry proves optimality under the stated restriction.

Each opposite pair contributes a grade in $H_{d_b}$.
The total radius including level zero is at most
\[
 J+\sum_{b\ge1}2^{b-1}d_b
 \le J+J\sum_{b\ge1}2^{-b}=2J .
\]
The central units $x(\alpha)$ are fixed under every copy.
Expanding over the finite Cartesian product of the grade
sets thus gives $x(\gamma)$ at the sum $\gamma$ of the
chosen grades, with coefficient subscripts summing to
$-\gamma$. Both the grade choices and the words are
independent of $n$.
\end{proof}

\begin{proposition}\label{prop:ray119}
Assume Hypothesis~\ref{hyp:array118}. Given
$p\ge1$ and $\delta,\eta>0$, choose $e',C$
and $\sigma$ there. For late stages
$a=(m,r,J,j)$ there are $\mu'\ge1$ and an
array $T$ as in that hypothesis, with $T_*$
$\eta$-small. The array with entries
\[
               V_{b,k}=U_{b,k}(n_j)\otimes T_{b,k}
\]
is of type $(e,\mu,\delta)$ for $K_1\subseteq G$,
where $e=\max(1,2r_0)+e'$ and $\mu=L_0\mu'$.
With $c=\max(1,4^{r_0}C)$ it satisfies
\begin{equation}\label{eq:ray119}
       E^{K_1,G}_{c\mu}
          \big(\mathcal S_a(pB)\otimes V_*\big)
                                            \le 2\delta .
\end{equation}
The constants $e,c$ precede $m,r,J,j$. One may select
$\mu',T$ as functions of $m,j$ alone on their domain of
existence. For any fixed $\nu>0$ one may replace $2\delta$
by $\delta+\nu$ at sufficiently late stages.

More precisely, the following restricted assumption suffices
in place of Hypothesis~\ref{hyp:array118}. For the given
$p,\delta,\eta$ fix $e'\ge1$ integral and $C>0$ such that
for all sufficiently large $m$ and $\mathfrak L$-almost all
$j$ there are arrays as in \eqref{eq:coeff118} with the
same type and smallness conditions, just for
\[
 n=n_j,\qquad h=1/(m+1),\qquad
 Z=W_{hB}(n)\otimes P_j,\qquad R_0=P_j\otimes Z,\qquad R=R_0 .
\]
\end{proposition}

\begin{proof}
\proofstep{Reduction to the indicated coefficient sets}
Under Hypothesis~\ref{hyp:array118} require $P_j$ at
both tolerances $\sigma/3$ and $\sigma/9$, and
$W_{hB}(n_j)$ at tolerance $\sigma/9$. The first two
continuity assumptions of \S\ref{sec:cover16} and the
projection of $\mathfrak L$ to $\mathcal U_0$ give these
conditions for all sufficiently large $m$ and then
$\mathfrak L$-almost all $j$. The tensor rule gives first
$Z$ at tolerance $\sigma/3$ and then $R_0$ at tolerance
$\sigma$. Intersect with the inverse image of the
$\mathcal U_0$-large set on which \eqref{eq:coeff118}
is available for every such $R$. Hence $R_0$ may depend
on the full triple $j$.

Under the restricted assumption select one pair $\mu',T$
for each admissible $(m,j)$. This uses no lattice parameters.
The additional large set of indices needed below may depend on
$r,J$ and $\nu$, but will work for every such selection.

\proofstep{The lower bounds}
For the resulting $T$, disjointness holds
in the displayed $V$ because the two sides
use disjoint copies and each array already
uses disjoint supports. Also
$V_*=U_*(n)\otimes T_*$. The identity and
triviality conditions are immediate. Apply
\eqref{eq:product16} to the tower $K_1\subseteq F_1\subseteq G$
at level $b$. By Lemmas~\ref{lem:array119} and~\ref{lem:change16},
\begin{align*}
 E^{K_1,G}_{\mu/2^{eb}}(V_{b,k})
 &\ge E^{F_1,G}_{L_0/2^{(e-e')b}}(U_{b,k}(n_j))\,
      E^{K_1,F_1}_{\mu'/2^{e'b}}(T_{b,k})\\
 &\ge 1\cdot(1-\delta/2^b).
\end{align*}

\proofstep{The upper bound}
For the upper bound, fix $r$ and take $J$
large enough that $G_r\cap pB\subseteq H_J$.
Put
\[
  A(n)=\left(\bigcup_{\substack{v\in G_r\cap pB\\
                                      \beta\in H_J}}
              \{x(v+\beta)u_{-\beta}(n)\}\right)
                                  \otimes U_*(n).
\]
Every term satisfies \eqref{eq:mono118} with
$S=H_{4J}$, since the grade equals
$v+\beta+\gamma$, $ \gamma\in H_{2J}$, and
adding all the unit subscripts leaves $v$.
Now \eqref{eq:base16} and the simultaneous
change of positions identify the excess of
$\mathcal S_a(pB)\otimes V_*$ with that of
\[
                            A(n)\otimes(Z\otimes T_*).
\]
Indeed the first factor collects the single
coefficient $u_{-\beta}$ and all quotient
box factors, while the second collects
$W_{hB}$, $P_j$ and $T_*$. All choices of
$v,\beta$ occur, and the central factors
are unchanged by the reordering.

For fixed $r,J$ this is a fixed finite list of monomials.
Apply Lemma~\ref{lem:uniform118} with $\epsilon_0=\nu$,
then on its large set take $L=C\mu'$ and $R=Z\otimes T_*$.
Since
\[
 |H_{4J}|C\mu'=(8J+1)^{r_0}C\mu'
        \le 4^{r_0}L_0C\mu'\le c\mu ,
\]
monotonicity in scale bounds the left side of
\eqref{eq:ray119} by
\[
 \nu+ E^{K,F}_{C\mu'}
        \big((W_Q(n)\otimes P_j)\otimes(Z\otimes T_*)\big).
\]
To identify the last excess with \eqref{eq:coeff118},
track the positions in the order $W_Q(n),P_j,W_{hB}(n),P_j,T_*$.
The displayed product and $(W_Q(n)\otimes R_0)\otimes T_*$
have respective word lists
\[
 (00,01,100,101,11),\qquad (00,010,0110,0111,1).
\]
In each list no word is an initial segment of another. The two occurrences of $P_j$
range independently, one from the comparison and the other
from \eqref{eq:base16}. The simultaneous change of copies
thus preserves the excess of the entire product. This gives
$\nu+\delta$, and $\nu=\delta$ gives \eqref{eq:ray119}.
\end{proof}

\subsection{Selecting a sequence with the growth property}
\label{sec:diag120}

\sectionopening{In this subsection, we choose the sequence of Theorem~\ref{thm:cover16} so that the products $V_*$ of Proposition~\ref{prop:ray119} lie in the prescribed members of $\mathcal F_{\{0\}}$, using the outer sets of Lemma~\ref{lem:later120} and the bound of Lemma~\ref{lem:c21-budget}. This gives Hypothesis~\ref{hyp:growth40} (Theorem~\ref{thm:diag120}) and, with Corollary~\ref{cor:lefs116}, the vanishing \eqref{eq:lefs116} for the counting model (Corollary~\ref{cor:model120}).}

The upper estimate of Proposition~\ref{prop:ray119}
does not itself put $V_*$ in the prescribed
member of $\mathcal F_{\{0\}}$. We arrange
this while choosing the sequence. There are
two different orders of choices. The accuracy
required of $T_*$ must be specified before
the arrays are constructed. The accuracy
required of each quotient box may be chosen
after the number of such boxes is known.

\subsubsection{Two kinds of outer sets}

For a fixed finite $N\subset G$ write
\[
    d_a(t,N)=E^{K_1,G}_{\kappa_a}
       \big(N\otimes\mathcal S_a(tB):
                         \omega(\mathcal S_a(2tB))\big).
\]
Use \emph{late} for stages as in the proof of
Theorem~\ref{thm:cover16}, in order $m,r,J,j$.

\begin{lemma}\label{lem:later120}
For rational $t>0$ and $\epsilon_0>0$,
the following assertions hold.
\begin{enumerate}
\item There is $\eta>0$ such that for every
fixed $\eta$-small $N\subset F$ we have
$d_a(t,N)<\epsilon_0$ at late stages $a$.
\item For fixed $r,J$, for $\mathcal U_0$-almost
every $n$ we have $d_a(t,Q_J(n))<\epsilon_0$
at late stages $a$. The box in $Q_J(n)$
is formed with these fixed $r,J$.
\end{enumerate}
The inner thresholds may depend on the
fixed outer set in either assertion.
\end{lemma}

\begin{proof}
Use the fixed outer set comparison in the
proof of Theorem~\ref{thm:cover16}. More
explicitly, take $D=2tB$ and choose $\eta$
by Lemma~\ref{lem:relative16} at $L=1$ with
tolerance $\epsilon_0/2$. It suffices that
the fixed set admit a description
\[
       N=\bigcup_{\alpha\in S_0}x(\alpha)Z_\alpha
\]
with $S_0\subset E$ and $Z_\alpha\subset F$
finite, in which
$\bigcup_\alpha u_\alpha(n')\otimes Z_\alpha$
is $\eta$-small for $\mathcal U_0$-almost
every $n'$. The same criterion works for any subset
of this union by monotonicity.

Take the inner $h'=1/(m'+1)\le t$, then a grid containing
$S_0$ fine enough that $D\subseteq(G_{r'}\cap D)+h'B$.
Choose nonnegative integers $b,c$ with
\[
 G_{r'}\cap D\subseteq H_b,\qquad
 S_0+(G_{r'}\cap tB)\subseteq H_c
\]
in this grid. At $J'\ge b$ all numerator grades lie in
$H_{J'+c}$. At every grade in $H_{J'-b}$ all the centres
of the covering of $D$ occur in the denominator, since
subtracting any centre stays in $H_{J'}$. In the comparison
of Theorem~\ref{thm:cover16} the support of the inner
numerator coefficient at grade $\beta$ lies in $D-\beta$
by $tB+h'B\subseteq D$. At total grade $\gamma=\alpha+\beta$
the comparison coefficient has support
$\alpha-\gamma+D=D-\beta$. Thus the support comparisons
have zero limiting relative excess for this fixed grid
and radius. The change in the small coefficient family
contributes at most $\epsilon_0/2$ at scale $k_{j'}b_{J'+c}$
by \eqref{eq:upper16} and the choice of $\eta$.
Rescaling to $k_{j'}b_{J'}$ and discarding the denominator
on the boundary grades by \eqref{eq:box16} gives
\[
 \lim_{j'\to\mathfrak L} d_{(m',r',J',j')}(t,N)
 \le \frac{b_{J'+c}}{b_{J'}}\,\frac{\epsilon_0}2+
    \frac{b_{J'+c}-b_{J'-b}}{b_{J'}}\,v(D).
\]
An empty boundary contributes zero. With $b,c$ fixed,
\[
 \frac{b_{J'+c}}{b_{J'}}\to1,\qquad
 \frac{b_{J'+c}-b_{J'-b}}{b_{J'}}\to0\qquad(J'\to\infty),
\]
also in dimension zero. Hence for each sufficiently large
$J'$ the strict bound holds on a member of $\mathfrak L$,
which may depend on all preceding choices.

For the first assertion use
$S_0=\{0\}$, $Z_0=N$ and $u_0=1$. The set
$1\otimes N$ is $\eta$-small by finite
agreement with a permitted change of copies.
For the second use $Z_\alpha=\{u_{-\alpha}(n)\}$
for $\alpha\in H_J$. The third continuity
assumption of \S\ref{sec:cover16} is precisely
the required smallness, with $n$ chosen
before $n'$.
\end{proof}

\subsubsection{Bounds for the width and the exceptional rank}

In any sequence as in Theorem~\ref{thm:cover16}
take the filter and the denominator condition
\eqref{eq:den34} for $K_1\subseteq G$ and
$D=\{0\}$.

\begin{lemma}\label{lem:c21-budget}
For $w>0$ rational and $z>0$
there is an $\epsilon(w,z)>0$, independent
of the chosen sequence, such that on sufficiently
small defect one has
\begin{equation}\label{eq:budget120}
  e_{\{0\},w/2}(N)\le\epsilon(w,z)
     \quad\Longrightarrow\quad
   \eqref{eq:den34}\ \text{for }u=w,\ \zeta=z.
\end{equation}
In fact put $c_0=\min(1,v((w/2)B))$ and
$x=e_{\{0\},w/2}(N)/c_0$. One may take
\[
 \epsilon(w,z)=c_0(\sqrt{1+z}-1)^2 .
\]
For every finite $N$ the denominator can be chosen in
$\mathcal A((w/2)B)$ with exceptional rank at most
$\min(1,2\sqrt{x}+x)$ and numerator degree in $wB$.
In particular zero defect gives a common denominator
without an exceptional ideal.
\end{lemma}

\begin{proof}
Homogeneity and $v(B)>0$ give $c_0>0$ independently
of the sequence. Write $A_i=\mathcal S_i((w/2)B)$,
$B'_i=\mathcal S_i(wB)$ and
\[
 r_i=E_{c_0\kappa_i}(N\otimes A_i:\omega B'_i),
 \qquad h_i=1-E_{c_0\kappa_i}(A_i).
\]
By \eqref{eq:all16}, $h_i\to0$. The bound formula
\eqref{eq:excess15} gives $E_{c_0L}\le E_L/c_0$, so
$\lim_{\mathcal U}r_i\le x$. At each index use
$\theta_i=r_i+1/i$ for $i\ge1$ and
$q_i=\lceil\theta_i^{-1/2}\rceil$. Theorem~\ref{thm:den35}
gives a unit in the span of $A_i\cup\{1\}$ and one
exceptional generator $y_i$ for all of $N$, with
\[
 \rho(y_i)< h_i+q_i\theta_i+1/q_i
             \le h_i+2\sqrt{\theta_i}+\theta_i .
\]
Only the resulting unit, generator and relations enter the
ultrapower. In particular $q_i$ need not be bounded.
As in Theorem~\ref{thm:filter35}, the coordinate inverses
give an inverse, the unit has degree in $(w/2)B$, and
the terms from the spans of $\omega B'_i$ have degree
in $wB$. Taking the limit gives the asserted rank bound.
If $x=0$ the class of $(y_i)$ is zero by faithfulness.
Finally $2\sqrt{x}+x\le z$ precisely when
$x\le(\sqrt{1+z}-1)^2$.
\end{proof}

The conclusion of \eqref{eq:budget120} passes to subsets
and permutation copies. For a permutation act on the first
position alone in \eqref{eq:den34}, preserving the filtration
as in Lemma~\ref{lem:copies29}. For independently placed
factors with widths $w_l$ and rank bounds $z_l$ one may
use width $\sum_l w_l$ and exceptional rank at most
\[
 1-\prod_l(1-\min(1,z_l))\ \le\ \sum_l z_l .
\]
Indeed, for two factors replace the exceptional generators
by idempotents generating the same right ideals. After copying,
write $p,q$ for these idempotents in the first and second
positions. They commute, so $p+q-pq$ is an idempotent
generating the sum ideal, since $(p+q-pq)p=p$,
$(p+q-pq)q=q$ and $p+q-pq$ belongs to that sum. Its complement
$(1-p)(1-q)$ has rank $(1-\rho(p))(1-\rho(q))$ by
\eqref{eq:copies15} applied coordinatewise. The product
calculation of Theorem~\ref{thm:prod36} places all errors
in this sum ideal before the permutation of the middle
positions, which preserves rank. Both the numerator and
the unit have degrees bounded by $(w_1+w_2)B$ by
multiplicativity of the filtration. Induction and a common
permutation to the desired disjoint positions give the formula.

\begin{theorem}\label{thm:diag120}
Under the assumptions of
\S\ref{sec:array118}, including
Hypothesis~\ref{hyp:array118}, one can
choose the sequence in
Theorem~\ref{thm:cover16} to satisfy
Hypothesis~\ref{hyp:growth40} for every
nonprincipal ultrafilter on that sequence.

More precisely, for each finite list of positive rational
pairs $(t,\alpha)$, each integer $p\ge1$ and each $\xi>0$,
one can fix $e,c$ so that at every sufficiently late index $i$
there is a scale and an array satisfying \eqref{eq:rich40}
and the excess bound of \eqref{eq:growth40} for $p$ with
error $\xi$, whose product $V_{*,i}$ satisfies
\[
 d_{a_l}(t,V_{*,i})<\alpha
 \qquad\text{for every listed pair and every }l>i .
\]
Here $a_l$ denotes the selected stage at index $l$.
In particular the same sequence and these arrays work
on every infinite subsequence.
\end{theorem}

\begin{proof}
\proofstep{Constants}
Take an integer $p\ge1$ and positive rationals
$u,\zeta,\xi$. The aim is to arrange an array
at every sufficiently late index with growth
bound $\xi$ and with product satisfying
\eqref{eq:den34} at $u,\zeta$ for $D=\{0\}$.
For these fixed data choose
\[
     w=u/2,\qquad z=\zeta/2,\qquad
            \epsilon_1=\epsilon(w,z).
\]
Use Lemma~\ref{lem:later120} at $t=w/2$
and $\epsilon_1$ to choose $\eta$. Apply
Proposition~\ref{prop:ray119} with this
$\eta$ and $\delta=\xi/2$. This fixes $e,c$
before the stage. At a late stage the resulting
$T_*$ qualifies for the inner test
\begin{equation}\label{eq:T120}
                    d_{a'}(w/2,T_*)<\epsilon_1
\end{equation}
at all late future stages $a'$.

\proofstep{The quotient boxes}
For fixed $r,J$ of the current stage let
$M=M_J$ of Lemma~\ref{lem:array119}. Take
$\epsilon_2=\epsilon(w/M,z/M)$. By the
second part of Lemma~\ref{lem:later120},
for $\mathfrak L$-almost every $j$ the
current $Q_J(n_j)$ qualifies for
\begin{equation}\label{eq:Q120}
          d_{a'}(w/(2M),Q_J(n_j))<\epsilon_2
\end{equation}
at late future stages $a'$.
Indeed the projection of $\mathfrak L$ is
$\mathcal U_0$. Intersect with the conditions
for Proposition~\ref{prop:ray119}. This step
only changes the innermost threshold at the
current stage, so the new request holds at
late stages. No uniform lower bound on
$\epsilon_2$ as $J$ grows has been used.

\proofstep{Selection of the sequence}
Enumerate the requests $(p,u,\zeta,\xi)$, independently
of any final ultrafilter. At step $i$ impose the first $i$
requests in addition to the conditions in the selection
proof of Theorem~\ref{thm:cover16}. For each of these
requests retain a separate array at the chosen
stage. Impose also both \eqref{eq:T120} and \eqref{eq:Q120}
for every array already retained at every earlier step.
There are only finitely many conditions, each valid at late
stages. All of them hold simultaneously by taking common thresholds
successively in $m,r,J$ and a finite intersection in
$\mathfrak L$ at the last step. Thus all the conclusions
of Theorem~\ref{thm:cover16} persist. In particular no
simultaneous choice of a single array for distinct requests
is required.

\proofstep{Verification}
For any nonprincipal ultrafilter on the
resulting sequence, fix the request and a
chosen stage meeting it. Its two future tests
imply the corresponding weak upper bounds
on the defects in \eqref{eq:budget120}.
Thus $T_*$ satisfies the bound $(w,z)$. Each of at most
$M$ nontrivial quotient box factors is a copy of a subset of
$Q_J(n_j)$ and satisfies the bound $(w/M,z/M)$. Their independent
product satisfies $(w,z)$, using unit $1$ and exception zero for
the empty product. For $V_*$ the combined bound is
$(w+w,z+z)=(u,\zeta)$. The growth bound holds
by \eqref{eq:ray119}, and the lower bounds
of \eqref{eq:rich40} hold even with error
$\xi/2$.

\proofstep{Eliminating dependence on the ultrafilter}
For this fixed array and rational $t>2u$, put
\[
 B_t(u,\zeta)=\zeta+
 v(B)\big((3t/2+u)^d-(3t/2)^d\big).
\]
Lemma~\ref{lem:reverse36} bounds $e_{\{0\},t}(V_*)$
by $B_t(u,\zeta)$, since the rank of $M(P)$ equals $v(P)$
by the count in Corollary~\ref{cor:polytopes15}.
This bound is the same for every nonprincipal ultrafilter.
It follows that
\[
 \limsup_{l\to\infty}d_{a_l}(t,V_*)\le B_t(u,\zeta).
\]
Indeed, an infinite set exceeding the bound by a fixed
positive amount could be included in a nonprincipal
ultrafilter, contradicting the bound just proved.
The denominator arrays may vary with the ultrafilter,
but the retained array does not.

\proofstep{Passing to all later indices}
Enumerate the finite lists in the statement together with
$p$ and positive rational errors. For each entry choose one
rational request with $2u<t$ and $B_t(u,\zeta)<\alpha$
for every pair in the list, possible by continuity at zero
and finiteness. Use a smaller positive rational error in
the request. For each stage carrying this array the
preceding limsup estimate now gives all the strict inequalities
at every sufficiently late inner index.

Thin the sequence once. At step $i$ choose an index larger
than the preceding ones, far enough to carry the arrays
for the first $i$ entries and to satisfy the inner inequalities
for all entries retained at earlier steps. This again requires
only finitely many eventual conditions. The ordinary limits,
grid membership and \eqref{eq:narrow16} survive restriction.
Renumbering the selected indices gives the asserted bounds
for all $l>i$.
Real errors follow by choosing smaller rationals.

Finally any $\mathcal Z\in\mathcal F_{\{0\}}$ contains a
basic neighborhood defined by finitely many strict defect
bounds. Take the corresponding list with positive rational
tolerances strictly smaller than those bounds. Along any
infinite subsequence and any nonprincipal ultrafilter, the
inner limits are at most these smaller tolerances. Hence
$V_{*,i}\in\mathcal Z$ for all sufficiently late selected
indices. This proves Hypothesis~\ref{hyp:growth40} without
using $\mathcal Z$ in either selection.
\end{proof}

\begin{corollary}\label{cor:model120}
Let $E$ be nonzero and finite-dimensional over $\mathbb Q$.
Use the counting and continuity conditions of
\S\ref{sec:cover16}, including simultaneous changes of copies,
with a common numerical functional $N_0$ as in
Corollary~\ref{cor:polytopes15}. Assume all the hypotheses of
Proposition~\ref{prop:spec117}, including the embedding into
a complete ring satisfying Hypothesis~\ref{hyp:hard54},
and assume Hypothesis~\ref{hyp:array118}.
For the sequence of Theorem~\ref{thm:diag120} and any
nonprincipal ultrafilter on it, the model over $K_1\subseteq G$
satisfies \eqref{eq:lefs116} for every finite collection of
disjoint Laurent blocks as in \S\ref{sec:eval101}, with at
least one ordinary index in each imposed block. The sequence
is independent of the blocks. For each block quotient the
functional in this assertion is \eqref{eq:quot30} with
\[
 \tau(e^{[\Lambda]})=
 \sum_{m:\Lambda_m\ne\varnothing}v(\Lambda_m).
\]
\end{corollary}

\begin{proof}
Fix the ultrafilter. The central units constructed before
Lemma~\ref{lem:free16} are fixed by the acting group.
The grid and scale requirements follow from
Theorem~\ref{thm:cover16}. Its ordinary limit
\eqref{eq:all16} gives \eqref{eq:stable15} with
$v_t=t^d v(B)>0$ and both \eqref{eq:polyup15}
and \eqref{eq:polylow15} for every rational polytope.
For \eqref{eq:narrow15} the inner ultralimit is nonnegative
and bounded by the inner ordinary limsup in
\eqref{eq:narrow16}, which tends to zero in the outer index.
Thus Theorem~\ref{thm:lifts15} and
Corollary~\ref{cor:polytopes15} give the lifting properties,
the count and convex-union exactness for the module and
exactness for the algebra with shift $\{0\}$. Here one needs
the relations on $N_0$ in that corollary as well as the
values on balls.

Proposition~\ref{prop:spec117} supplies the ring and copy
conditions, \eqref{eq:spec44} and the equivariant embedding
of $K_1$ required for Lemma~\ref{lem:generic97}.
Only the embedding $\iota$ into a complete target with
the stated ring and rank hypotheses is used in the ordered
evaluations. The additional commuting embedding of
Proposition~\ref{prop:amp97} is unnecessary.
The final assertion of Theorem~\ref{thm:base99} therefore
gives the unshifted pieces of lengths $v(P)$ with
\eqref{eq:polyexact}. These data are fixed before any choice of blocks.

Now apply Theorem~\ref{thm:blocks30} on the nonzero base
space. Its slice formula gives the displayed sum, including
lower-dimensional slices, since \eqref{eq:all16} covered
them as well. The ordinary indices ensure that the eliminated
coordinates in \S\ref{sec:eval101} are sums of nonempty
lists of positive rationals. Thus the evaluation maps are
defined on the Laurent quotient. Theorem~\ref{thm:diag120}
gives Hypothesis~\ref{hyp:growth40} for the original
filtration, so Corollary~\ref{cor:lefs116} applies to these
blocks with precisely the asserted functional.
\end{proof}

Theorem~\ref{thm:diag120} and Corollary~\ref{cor:model120}
also hold if one assumes only the restricted condition of
Proposition~\ref{prop:ray119} for every $p,\delta,\eta$,
keeping the other assumptions unchanged. Indeed the only
use of Hypothesis~\ref{hyp:array118} is to obtain that
proposition. For each request its constants are fixed before
$m$, and its large set of triples can be intersected with
the one for \eqref{eq:Q120} after $r,J$ are fixed.
This gives no assertion about arbitrary small coefficient
sets outside the indicated family.

\paragraph{An alternative with one occurrence of the counting set.}
We give separate sufficient conditions for dispensing with
$R_0$ in the coefficient estimate. Keep the counting, continuity
and ring assumptions. Suppose there is a class of families
$Y(n)\subset F$ of finite sets satisfying the following two
additional conditions.
\begin{enumerate}
\item For every set $B'$ of pairs $(n,P)$ with $P\subset F$
finite, if $(n,Y(n))\in B'$ for $\mathcal U_0$-almost every
$n$ for each such family $Y$, then $(n_j,P_j)\in B'$ for
$\mathfrak L$-almost every $j$.
\item Extend the support rule \eqref{eq:support16} to allow
on the numerator side a product of $W_{hB}$, $Y$ and
$W_{B/2}$ in independent positions with any fixed list of
unit factors, assigning it support
$hB+B/2+\sum_i\alpha_i$. Here $h=1/(m+1)$.
The denominator may be any original expression. Only the
case of comparison with one translate of $W_Q$ is needed.
\end{enumerate}
Suppose now that for every $p,\delta,\eta$ as above there
are uniform $e',C$ and, for $\mathfrak L$-almost every $j$,
arrays of the prescribed type and smallness satisfying
\[
 E^{K,F}_{C\mu'}\big((W_Q(n_j)\otimes P_j)\otimes T_*\big)
 \le\delta .
\]
Then the conclusion of Proposition~\ref{prop:ray119} concerning
$V$ and \eqref{eq:ray119} still holds, with $T$ of the prescribed
type and smallness now allowed to depend on the full stage.

Indeed, fix $m,r,J$ as in that proof. For a pair $(n,P)$
form the stage set by \eqref{eq:base16} with these data
in place of $(n_j,P_j)$. Let $B'$ consist of the pairs
for which there exists a choice of $\mu',T$ of the prescribed
type and smallness giving \eqref{eq:ray119} for this set
and $V=U(n)\otimes T$ entry by entry. This condition involves
no $k_j$. Fix one family $Y$ and take $P=Y(n)$. Regrouping
now gives the first factor
\[
 A^Y(n)=A(n)\otimes\big(W_{hB}(n)\otimes Y(n)\big)
\]
and the extra factor $T_*$ alone, where $A(n)$ is the
monomial list of Proposition~\ref{prop:ray119}.

Repeat Lemma~\ref{lem:uniform118} for $A^Y$ at a fresh
index $i$ with $D_i=W_{B/2}(n_i)\otimes P_i$ and
$M_i=k_i v(B/2)/2$. The first limit in \eqref{eq:zero118}
holds by counting. For a term at grade $\gamma$ the second
uses precisely
\[
 hB+B/2+\sum_l\alpha_l\subseteq Q-\gamma ,
\]
since $h\le1/2$ and $\gamma+\sum_l\alpha_l\in pB$.
The first argument of Lemma~\ref{lem:relative16} applies
unchanged under the extended support rule. The denominator
and regrouping steps use only finiteness, so the uniform
comparison follows. Taking $R=T_*$ and $L=C\mu'$ gives
the bound $2\delta$ on intersecting with the one-occurrence
estimate at $i$. Thus $(n_i,Y(n_i))\in B'$ for
$\mathfrak L$-almost every $i$. Projection gives the
required assertion for $\mathcal U_0$-almost every $n$.
Apply the first additional condition to return to $(n_j,P_j)$.
The lower bounds for the resulting array are unchanged.
Lemma~\ref{lem:later120} applies to each fixed selected
$T_*$, so the subsequent sequence selection still works.

Both additional conditions hold for the construction in
\S\ref{sec:cover16}. Take all negligible representatives $Y$
containing $1$. The first condition follows by taking the inner
limit for each finite collection before the outer limit.
For the second let $M_0$ be one indicated term with $1$ in the
position of $Y$, and $M_Y$ the term with $Y$ there. Applying
\cite[Lemma~38.11]{LiuGrand}, $M_0$ fills the translated sum
$(h+1/2)B+\sum_i\alpha_i$. Indeed a rational point of the
untranslated sum splits in the rational proportions $h:1/2$.
Its volume is positive. Thus the proof of \eqref{eq:cont16}
applies with $M_0$ in place of the polytope factor, leaving the
position for $Y$ free. At each fixed scale $L$ negligibility
allows every error there, so
$\tau_L(M_Y)=\tau_L(M_0)$ since $M_0\subseteq M_Y$.
As $L\tau_L(M_0)$ is bounded, the large-scale test following
Lemma~\ref{lem:relative16} gives $\tau_L(M_Y:M_0)=0$.
If the assigned support lies in that of $C$, the filling union
rule and the same lemma give $\tau_L(M_0:C)=0$. The triangle
inequality through $M_0$ proves $\tau_L(M_Y:C)=0$. Adjoining
finitely many such terms contributes at most the sum of their relative
excesses by the triangle inequality and enlargement of the
denominator. This proves the extended support rule.

\section{Products and logarithmic growth}\label{sec:grp35}

\sectionopening{In this section, we reduce Hypothesis~\ref{hyp:array118} to conditions on a monoid of systems. Subsection~\ref{sec:prof121} proves the product estimate \eqref{eq:gain121} for the functions $h_A$ of \eqref{eq:prof121} and the bound \eqref{eq:power121} for powers (Theorem~\ref{thm:gain121}). Subsection~\ref{sec:tower122} turns logarithmic growth of the entropy \eqref{eq:ent122} into coefficient arrays (Theorem~\ref{thm:tower122}, Corollary~\ref{cor:single122}). Subsection~\ref{sec:row123} removes the bound on the size of the factor under Hypothesis~\ref{hyp:abs123} and realizes the arrays by finite sets (Theorem~\ref{thm:rows123}). Subsection~\ref{sec:ruz124} proves the Ruzsa-type inequality \eqref{eq:ruz124} (Theorem~\ref{thm:ruz124}), used in Section~\ref{sec:grp36} to verify Hypothesis~\ref{hyp:abs123}.}

\subsection{Products over a common coefficient ring}
\label{sec:prof121}

\sectionopening{In this subsection, we define the normalized function $h_A$ of \eqref{eq:prof121} and prove the product estimate \eqref{eq:gain121} and the bound \eqref{eq:power121} for powers (Theorem~\ref{thm:gain121}). These give the properties of the functions $h_X$ assumed in Subsection~\ref{sec:tower122}.}

In this subsection both finite sets are in $F$
and both have coefficients in $K$. We retain
the ring and copy assumptions of \S\ref{sec:lifts}.
We give a product estimate suited to powers
over this one pair of rings. It uses a
different comparison from the one for the
tower $K\subseteq F\subseteq G$ in
Theorem~\ref{thm:product16}.

For a right $K$-submodule $X\subseteq F$ of
finite $K$-dimension write
\[
 H_X(u)=\inf_J\big(u\dim_F J+d_K(X:J)\big),
 \qquad r_X=\dim_F(XF),
\]
with $J$ ranging over right ideals of $F$.
Write $H_A,r_A$ for the same quantities
associated to the right $K$-span of a finite
set $A$. For $r_A>0$ put
\begin{equation}\label{eq:prof121}
 h_A(u)=\frac{H_A(u)}{r_Au}
       =\frac{E^{K,F}_u(A)}{r_A}\quad(u>0).
\end{equation}
If $1\in A$, then $r_A=1$.

In general we can restrict the infimum
to $J\subseteq XF$ by intersection.
The function $h_A$ is nonincreasing,
$0\le h_A\le1$, and $h_A(u)=1$ for $0<u\le1$.
For the last assertion choose
$a\in\langle A\rangle_K$ with
$aF=\langle A\rangle_F$ by
Lemma~\ref{lem:constantchoice}. Then
\[
 d_K(aK:J)\ge d_F(aF:J)\ge r_A-\dim_F J
\]
by \eqref{eq:cyclicinc}, since the infimum
over multipliers in $K$ is at least the one
over $F$. Use also the competitor $J=aF$.
Finally $u\mapsto u h_A(u)$ is concave and nondecreasing,
and $u h_A(u)\le\dim_K\langle A\rangle_K/r_A$.

\subsubsection{Compression by the other copy}
Call a right ideal $P$ in the first copy
if $P=pF$ for an idempotent $p$ of
$\epsilon(F)$. These ideals are closed under
finite sums and intersections. The sum has
a generator from the smaller ring by regularity.
For the intersection with $qF$, take $p$
times the right kernel of $(1-q)p$, obtaining
a generator in the smaller ring by a generalized
inverse there. The same statements hold for
the second copy.

\begin{lemma}\label{lem:comp121}
Let $U\subseteq F$ be a right $K$-submodule of finite
$K$-dimension stable under left multiplication by $\epsilon(K)$.
For $u>0$ and $P$ in the first copy put
\[
 f(P)=\inf_{J\supseteq P}
      \big(u(\dim_F J-\dim_F P)+d_K(U:J)\big).
\]
Then
\begin{equation}\label{eq:comp121}
 f(P)\ge(1-\dim_F P)H_U(u).
\end{equation}
The inequality extends to any right ideal generated by
a subset of $\epsilon(F)$. For every idempotent
$p\in\epsilon(K)$ there is equality at $P=pF$, and
\[
 H_{pU}(u)=\rho(p)H_U(u).
\]
The assertion also holds on interchanging
the two copies.
\end{lemma}

\begin{proof}
Write $d=\dim_F$. First, for idempotents $e\in\epsilon(K)$,
\[
                  \dim_K eU=\rho(e)\dim_K U .
\]
Indeed if $e,e'$ have the same rank, Lemma~\ref{lem:constantchoice}
gives $a\in e'\epsilon(K)e$ of that rank. Take a generalized
inverse $b$ compressed into $e\epsilon(K)e'$. Then $ba=e$
and $ab=e'$ since these subidempotents have full rank in
their respective corners. Thus left multiplication by $a,b$
identifies $eU$ and $e'U$. The dimension is additive on
orthogonal idempotents. All finite partitions of one into
prescribed ranks exist in $\epsilon(K)$ by the construction
preceding Lemma~\ref{lem:constantchoice}. The dimension as
a function of rank is therefore additive on $[0,1]$ and
nonnegative, hence monotone and determined by its rational
values. This proves the formula.

For arbitrary right ideals $J,J'$ the function $d_K(U:J)$
is submodular in $J$. Indeed it equals
$\dim_K U-\dim_K(U\cap J)$, and
$(U\cap J)+(U\cap J')\subseteq U\cap(J+J')$ with
intersection $U\cap J\cap J'$. Use Lemma~\ref{lem:adddim}.
For two competitors use
their sum and intersection as competitors for
$P+Q$ and $P\cap Q$. Dimension additivity
and approximation of the two infima give
\[
 f(P)+f(Q)\ge f(P+Q)+f(P\cap Q).
\]
The same inequality holds for
$D(P)=f(P)-(1-dP)H_U(u)$, with
$D(0)=D(F)=0$.
Let $\beta=\inf_P D(P)$, which is finite
since $f\ge0$.

For $P=pF$ choose $c\in\epsilon(K)$ with
\[
 \rho((1-p)cp)=\min(dP,1-dP)
\]
by Lemma~\ref{lem:constantchoice} in the first
copy. Given $\tau>0$ we may take
$z=c+t$, $t\in\Q$, with $\rho(z)>1-\tau$.
Indeed for distinct $t_1,\ldots,t_m\in\Q$ with
$(c+t_i)x_i=0$ and $\sum_i x_i=0$, applying
$\prod_{j\ne i}(c+t_j)$ gives $\prod_{j\ne i}(t_j-t_i)x_i=0$.
The right kernels are therefore in direct sum, so
$\sum_i d(\ker(c+t_i))\le1$. Hence
$\#\{i:d(\ker(c+t_i))\ge\tau\}\le1/\tau$.
For $Q=zP$ we have $d((1-p)Q)=\min(dP,1-dP)$.
If $dP\le1/2$ this forces $P\cap Q=0$,
since $dQ\le dP$. Otherwise it gives
$P+Q=F$, since the projection has principal
image of full dimension in $(1-p)F$.

For any $J\supseteq P$ one has
$d(zJ)-dQ\le dJ-dP$. Take a generalized
inverse $w\in\epsilon(K)$ with $zwz=z$.
Then $U\subseteq zU+(1-zw)U$ by stability,
and the last summand has $K$-dimension
$(1-\rho(z))\dim_K U\le\tau\dim_K U$ by the formula above.
It follows that
\[
 d_K(U:zJ)\le d_K(zU:zJ)+\tau\dim_K U
            \le d_K(U:J)+\tau\dim_K U.
\]
Thus $D(Q)\le D(P)+\tau\dim_K U$. By submodularity
and vanishing at the two endpoints,
\[
 2D(P)+\tau\dim_K U\ge D(P)+D(Q)\ge D(P+Q)+D(P\cap Q)\ge\beta.
\]
Taking the infimum and letting $\tau\downarrow0$ gives
$2\beta\ge\beta$, hence $\beta\ge0$.

If $P$ is generated by elements of $\epsilon(F)$, let
$P_0$ range over the ideals generated by finite sublists.
Then $dP_0$ approaches $dP$ by Lemma~\ref{lem:adddim}.
Every competitor for $P$ is one for $P_0$, so
$f(P_0)\le f(P)+u(dP-dP_0)$. This proves the extension.

Finally put $q=1-p$ for $p\in\epsilon(K)$ idempotent.
Every $J\supseteq pF$ splits as $pF\oplus(J\cap qF)$,
and $U=pU\oplus qU$. Thus $f(pF)=H_{qU}(u)$, since
the infimum for $qU$ may be restricted to ideals inside
$qF$ by intersection. Likewise $f(qF)=H_{pU}(u)$.
For any right ideal $I$, projection by $p$ maps the image
of $U$ modulo $I$ onto the image of $pU$ modulo $pI$.
The kernel contains the image of $qU$ modulo $I\cap qF$.
As $dI=d(pI)+d(I\cap qF)$, we get
\[
 u\,dI+d_K(U:I)\ge H_{pU}(u)+H_{qU}(u).
\]
Taking the infimum gives the reverse of the sum of the
two lower bounds in \eqref{eq:comp121}. Both must be equalities.
\end{proof}

\begin{corollary}\label{cor:c21-left}
Let $U$ be as in Lemma~\ref{lem:comp121}. For $a\in\epsilon(F)$ and $u>0$,
\begin{equation}\label{eq:left121}
                    H_{aU}(u)\ge \rho(a) H_U(u).
\end{equation}
Equality holds if $a\in\epsilon(K)$.
\end{corollary}

\begin{proof}
The right ideal $P=\ker a$ is in the first copy.
For an ideal $I$ use $J=a^{-1}I$, the
preimage under multiplication,
in \eqref{eq:comp121}. Then
$dJ-dP\le dI$ and $d_K(aU:I)=d_K(U:J)$, so
\[
 u\,dI+d_K(aU:I)\ge f(P)\ge(1-dP)H_U(u)=\rho(a)H_U(u).
\]
Take the infimum over $I$. If $a\in\epsilon(K)$, choose a
generalized inverse $b\in\epsilon(K)$. Then $aU=abU$ by
stability and $aba=a$, so the equality follows from
Lemma~\ref{lem:comp121} for the idempotent $ab$.

There is also a direct check of the lower bound using that
equality for idempotents. Choose $e\in\epsilon(K)$ idempotent
of rank $\rho(a)$ and $c\in\epsilon(K)$ with
$\rho(ace)=\rho(e)$ by Lemma~\ref{lem:constantchoice}.
The kernel of $ace$ contains $(1-e)F$ and equals it, since
its intersection with $eF$ is a principal ideal of dimension
zero. For any generalized inverse $b$ of $ace$ we therefore
have $ebace=e$. Thus $eU\subseteq eb(aU)$ by stability.
We have $H_{eb\,aU}(u)\le H_{aU}(u)$, since left
multiplication by $eb$
maps each competing ideal onto one of no larger dimension
and induces a surjection on the corresponding images modulo
these ideals. Consequently
$\rho(a)H_U(u)=H_{eU}(u)\le H_{aU}(u)$.
\end{proof}

Here and below $d$ in ideal dimensions
stands for $\dim_F$.

\subsubsection{Products and powers}
\begin{theorem}\label{thm:gain121}
Let $A,B$ be finite with $r_A,r_B>0$
and put $A\otimes B=\epsilon(A)\omega(B)$.
For each $u>0$ there is a supporting slope
$\sigma\in[0,1]$ of $v h_A(v)$ at $u$
such that, for all such $B$,
\begin{align}
   v h_A(v)&\le u h_A(u)+(v-u)\sigma\quad(v>0),
                        \label{eq:tang121}\\
   h_{A\otimes B}(u)&\ge\sigma+(1-\sigma)h_B(u).
                        \label{eq:gain121}
\end{align}
In particular $h_{A\otimes B}\ge h_A$ and $h_{A\otimes B}\ge h_B$. If $0<\eta\le1/2$ and
$h_A(u/\eta)\ge2\eta$, then, for every
positive integer $m$,
\begin{equation}\label{eq:power121}
       h_{A^{\otimes m}}(u)\ge1-(1-\eta)^m .
\end{equation}

In fact \eqref{eq:gain121} holds for the largest supporting
slope $\sigma_A(u)$ and hence for every supporting slope.
For a right-associated product of finite sets of positive
support ranks one has
\[
 1-h_{A_1\otimes\cdots\otimes A_m}(u)
 \le (1-h_{A_m}(u))\prod_{i=1}^{m-1}(1-\sigma_{A_i}(u)).
\]
\end{theorem}

\begin{proof}
\proofstep{Generators}
Put $X=\langle\epsilon(A)\rangle_K$,
$Y=\langle\omega(B)\rangle_K$,
$Z=\langle A\otimes B\rangle_K$, and
$r=r_A$, $s=r_B$. Take generators
$a\in\langle\epsilon(A)\rangle_{\epsilon(K)}$,
$b\in\langle\omega(B)\rangle_{\omega(K)}$
of $XF,YF$, respectively, by first choosing
them in the original rings. Then $aY,bX\subseteq Z$
by commutation, and $ZF=abF$ has dimension
$rs$. Indeed $ab\in Z$, and each product of
generators belongs to $abF$ by factoring
the first and second entries inside their
respective copies.

\proofstep{A near minimizer}
Given $\tau>0$, choose $P\subseteq aF$ in
the first copy with
\begin{equation}\label{eq:near121}
     u\,dP+d_K(X:P)\le H_X(u)+\tau .
\end{equation}
Use the principal ideal formula of
\S\ref{sec:finite16} for $A$, intersect
with the support of $A$ and use finite
agreement for $\epsilon$. Put $t=dP$,
$U=X\cap P$. For any ideal $I$,
\[
 d_K(U:I)=d_K(X:I\cap P)-d_K(X:P)
       \ge u(t-d(I\cap P))-\tau .
\]
Thus $H_U(u)\ge ut-\tau$. The module $U$
is stable under $\omega(K)$, since the
first-copy generators of $X$ and $P$
commute with $\omega(K)$. Also $bU\subseteq P$ since $b$ commutes
with the idempotent defining $P$. By the interchanged
version of Corollary~\ref{cor:c21-left},
$H_{bU}(u)\ge s(ut-\tau)$.

\proofstep{Splitting $Z$}
For every ideal $J$ split the image of
$Z$ modulo $J$ by further projection
modulo $J+P$. We obtain
\[
 d_K(Z:J)\ge d_K(bU:J\cap P)+d_K(aY:J+P).
\]
For the last term put $L=a^{-1}P$ and
$L'=a^{-1}(J+P)$. Then $L$ is in the
first copy, $dL=1-r+t$, and
$dL'-dL\le dJ-d(J\cap P)$. Since
$d_K(aY:J+P)=d_K(Y:L')$,
Lemma~\ref{lem:comp121} shows that
\[
 u(dJ-d(J\cap P))+d_K(aY:J+P)
               \ge (r-t)H_Y(u).
\]
Using the bound on $H_{bU}$ for the
other term, we conclude
\[
 H_Z(u)\ge s(ut-\tau)+(r-t)H_Y(u).
\]
Divide by $rsu$. By finite agreement $H_X=H_A$ and
$H_Y=H_B$. Write $g(v)=v h_A(v)$. For each $P$ satisfying
\eqref{eq:near121} we have obtained
\[
 h_{A\otimes B}(u)\ge t/r+(1-t/r)h_B(u)-\tau/(ru)
\]
simultaneously for every $B$, since $P$ used only $A,u,\tau$.
In particular the error does not grow when $s$ is small.

\proofstep{Selecting the largest slope}
For $0<\lambda<u$ choose the first-copy ideal $P$ by the
same construction at $u-\lambda$ with tolerance $r\lambda^2$.
At $u$ it satisfies \eqref{eq:near121} with
$\tau=r(\lambda^2+\lambda)$, since $t\le r$ and $g$ is
nondecreasing. Its affine bound divided by $r$ majorizes $g$
everywhere. Comparing at $u-\lambda$ and $u$ gives
\[
 t/r\ge\frac{g(u)-g(u-\lambda)}{\lambda}-\lambda .
\]
Along a sequence $\lambda\downarrow0$ extract a limit
$\sigma$ of $t/r\in[0,1]$. The affine bounds at $u$
converge to $g(u)$, so taking limits at every $v>0$ gives
\eqref{eq:tang121}. Every supporting slope is at most the
displayed backward difference quotient for every $\lambda$,
hence is at most $\sigma$. The preceding product bound gives
\eqref{eq:gain121} with $\sigma_A(u)=\sigma$.
Its right side is nondecreasing in the slope since $h_B\le1$.

\proofstep{Powers}
Interchanging the two copies gives the
other monotonicity. Under the last
hypothesis take $v=u/\eta$ in
\eqref{eq:tang121}. We have
$2u\le u+(u/\eta-u)\sigma$, so
$\sigma\ge\eta/(1-\eta)\ge\eta$.
Hence \eqref{eq:gain121} gives
\[
 1-h_{A\otimes B}(u)\le(1-\sigma)(1-h_B(u))
 \le(1-\eta)(1-h_B(u)).
\]
Letting $v\downarrow0$ in
\eqref{eq:tang121} gives $h_A(u)\ge\sigma$.
This starts the induction at $m=1$. For the mixed product
apply \eqref{eq:gain121} successively with the remaining
tail as second factor. Each tail has positive support rank
by the formula $r_{A\otimes B}=r_A r_B$ above. For identical
factors this gives the stronger estimate
\[
 1-h_{A^{\otimes m}}(u)
 \le (1-h_A(u))(1-\sigma_A(u))^{m-1}
 \le \left(1-\frac{\eta}{1-\eta}\right)^m ,
\]
with the empty product equal to one. This implies
\eqref{eq:power121} also at $\eta=1/2$.
\end{proof}

\subsection{Coefficient arrays from logarithmic growth}
\label{sec:tower122}

\sectionopening{In this subsection, we construct coefficient arrays in an abstract monoid of systems whose entropy \eqref{eq:ent122} grows logarithmically along products of rescaled copies (Hypothesis~\ref{hyp:log122}, Theorem~\ref{thm:tower122}). Corollary~\ref{cor:single122} weakens the hypothesis to the single bound \eqref{eq:single122}. Both are used in Subsection~\ref{sec:row123}.}

We now give the numerical part of the
construction. It is useful to separate the
estimate on powers, proved in
\S\ref{sec:prof121}, from the hypotheses
on sizes and growth. This will also specify
the uniformity needed in applying the
construction to moving coefficient sets.

\subsubsection{Data and conventions}
Let $\mathcal X$ be a commutative monoid
with identity $\mathbf1$. Call its elements
systems. To each $X$ associate a growth function
$h_X$ on $(0,\infty)$, nonincreasing, with
$0\le h_X\le1$ and $h_X(u)=1$ for $0<u\le1$.
Assume $u h_X(u)$ is bounded,
concave and nondecreasing. Write
\begin{equation}\label{eq:ent122}
 \mathcal E(X)=\int_1^\infty h_X(u)\frac{du}{u}-1 .
\end{equation}
This integral converges by boundedness
of $u h_X(u)$ and $\mathcal E(X)\ge0$ by
its monotonicity and $h_X(1)=1$.
For $u\ge1$ we have
\begin{equation}\label{eq:log122}
          h_X(u)\log u\le\mathcal E(X)+1 .
\end{equation}
Assume that $h_{XY}\ge h_Y$ and
\eqref{eq:power121} holds with $A^{\otimes m}$
replaced by $X^m$ whenever $h_X(u/\eta)\ge2\eta$
and $0<\eta\le1/2$.

For $T>0$ let $\theta_T(X)\ge0$ be finite,
nondecreasing in $T$, with
$\theta_T(X)/T$ nonincreasing and
$\theta_T(\mathbf1)=0$. Assume
\begin{align}
 \theta_T(XY)&\le\theta_T(X)+2\theta_T(Y),
                       \label{eq:two122}\\
 \theta_T(XY)&\le\theta_T(X)+\theta_T(Y)
                   +\theta_T(X)\theta_T(Y)/T .
                       \label{eq:mult122}
\end{align}
Set $S(X)=\sup_{T>0}\theta_T(X)$,
possibly infinite. Let the multiplicative
group of positive reals act by monoid
automorphisms $\psi_t$ satisfying
\begin{equation}\label{eq:flow122}
        h_{\psi_t X}=h_X,\qquad
        \theta_T(\psi_t X)=t\theta_{T/t}(X).
\end{equation}
In particular
\begin{align}
 \theta_T(X)&\le\max(1,T)\theta_1(X),
                        \label{eq:tilt122}\\
 S(XY)&\le S(X)+S(Y),\qquad
 S(\psi_t X)=tS(X).
                        \label{eq:size122}
\end{align}
For the first inequality separate $T\le1$
and $T\ge1$ and use the corresponding
monotonicity. For the second let $T$ tend
to infinity in \eqref{eq:mult122} when
$S(X),S(Y)<\infty$. The identity follows
by a change of variable in the supremum.

\begin{hypothesis}\label{hyp:log122}
For a distinguished class $\mathcal T$
of systems there is $E_0\ge0$ such that
each $O\in\mathcal T$ has a constant $b_O$
with
\begin{equation}\label{eq:grows122}
  \mathcal E\left(\prod_{i=1}^n\psi_{t_i}O\right)
           \le E_0\log D+b_O
\end{equation}
for every $D\ge1$, $0\le n\le D$ and
$D^{-1}\le t_i\le D$. Repetitions are allowed.
\end{hypothesis}

\begin{theorem}\label{thm:tower122}
Under Hypothesis~\ref{hyp:log122}, for each
$\delta>0$ there are a positive integer $e$
and $C,M>0$, depending only on
$E_0,\delta$, such that for every
$O\in\mathcal T$ of finite size we can find
$\mu\ge1$, an integer $L\ge1$ and
$V_\ell\in\mathcal X$ for $\ell\ge0$
with $V_\ell=\mathbf1$ for $\ell\ge L$,
satisfying, for $P=\prod_{\ell<L}V_\ell^{2^\ell}$,
\begin{align}
  h_{V_\ell}(\mu/2^{e\ell})&\ge1-\delta/2^\ell
                      &&(\ell\ge0),\label{eq:rich122}\\
  S(P)&\le M S(O),\qquad
  h_{OP}(C\mu)\le\delta/2 .\label{eq:upper122}
\end{align}
\end{theorem}

\begin{proof}
\proofstep{The products $T_j$}
Set $\eta=\min(1/2,\delta/4)$ and take
an integer $m\ge1$ with $(1-\eta)^m\le\eta$.
Use the constants
\[
 q=m+4,\quad a=(2q)^{-1},\quad
 e=1+\left\lceil\frac{E_0\log(2q)}{2\eta\log 2}
                    \right\rceil,\quad
 C=2^{e+1}/\eta,\quad M=4m.
\]
Starting from $T_0=\mathbf1$, form
\[
 T_{j+1}=O(\psi_a T_j)^q,\qquad
 T_j=\prod_{r=0}^{j-1}(\psi_{a^r}O)^{q^r}.
\]
The product identity follows by induction.
The number of factors is $\sum_{r=0}^{j-1}q^r\le(2q)^j$,
with scales between $(2q)^{-j}$ and one.
Consequently
\[
       \mathcal E(T_j)\le E_0 j\log(2q)+b_O,\qquad
       S(T_j)\le S(O)\sum_{r<j}2^{-r}\le2S(O).
\]

\proofstep{Choice of $J$}
Let $n_j$ be the least nonnegative integer
with $h_{T_j}(2^{n_j})<2\eta$. It exists since
$h_{T_j}(u)\to0$ as $u\to\infty$ by \eqref{eq:log122},
and $n_j\ge1$ since $h_{T_j}(1)=1\ge2\eta$. Applying
\eqref{eq:log122} at $2^{n_j-1}$ gives
\[
    2\eta(n_j-1)\log2
           \le E_0 j\log(2q)+b_O+1 .
\]
Thus $n_j-ej\le 1+(b_O+1)/(2\eta\log2)-j\to-\infty$.
Choose $J\ge2$ attaining a new minimum of $n_j-ej$, so
$n_J\le n_i+e(J-i)$ for $0\le i\le J$.
We do not need any bound uniform in $O$
on the first such $J$.

\proofstep{The systems $V_\ell$}
Put
\[
 L=J-1,\qquad
 \mu=\max(1,2^{n_J}/C),\qquad
 V_\ell=\psi_{a^\ell}
       \big(T_{\max(L-\ell,0)}^{m2^\ell}\big).
\]
Since $T_0=\mathbf1$, we have $V_\ell=\mathbf1$ for $\ell\ge L$.
If $\mu=1$, \eqref{eq:rich122} holds since
$\mu/2^{e\ell}\le1$ and $h_X(u)=1$ for $0<u\le1$.
Otherwise, for $i=\max(L-\ell,0)$ we have
$J-i\le1+\ell$, so
\[
 \frac{\mu}{2^{e\ell}\eta}
      =2^{n_J-e(\ell+1)-1}\le 2^{n_i-1}.
\]
By minimality of $n_i$ and monotonicity,
$h_{T_i}(\mu/(2^{e\ell}\eta))\ge2\eta$. The estimate for
powers at $u=\mu/2^{e\ell}$ and invariance
under $\psi_{a^\ell}$ give the bound
\[
 1-h_{V_\ell}(u)\le(1-\eta)^{m2^\ell}
     \le\eta^{2^\ell}\le\eta^{\ell+1}\le\delta/2^\ell .
\]
This argument includes the levels with
$i=0$.

\proofstep{Sizes and the upper bound}
The sizes satisfy
\[
 S(P)\le 2mS(O)\sum_{\ell<L}(4a)^\ell
       \le4mS(O)
\]
since $4a=2/q\le2/5$. It remains to compare
$OP$ with $T_J$ at a large scale. Expand
$P$ as a product of copies of $\psi_{a^r}O$.
For $0\le r<L$ the exponent is
\[
 m\sum_{\ell=0}^r4^\ell q^{r-\ell}
        \le\frac{m q^r}{1-4/q}=q^{r+1},
\]
and there are no factors with $r\ge L$.
At $r=0$ the exponent is exactly $m$, so
we can add one more $O$ and stay within
the bound $q$. Thus $OP$ divides $T_L^q$,
that is, $OPZ=T_L^q$ for some $Z\in\mathcal X$. By product monotonicity,
scale invariance and $T_J=O\psi_a(T_L^q)$,
\[
   h_{OP}(C\mu)\le h_{T_L^q}(C\mu)
     \le h_{T_J}(C\mu)
     \le h_{T_J}(2^{n_J})<2\eta\le\delta/2.
\]
This proves \eqref{eq:upper122}.
\end{proof}

\begin{remark}\label{rem:weaker122}
Only the products $T_j$ and a linear
upper bound with common slope for their
entropies are needed. More precisely,
given an integer $m$ for each $\delta$
as above, it suffices that
$\limsup_{j\to\infty}\mathcal E(T_j)/j\le A_m$
for all the $O$ in question, with $A_m$
finite and independent of $O$. Use any
positive integer $e>A_m/(2\eta\log 2)$.
The proof also works on a subsequence
of $j$ depending on $O$, hence with
$\liminf$ in place of $\limsup$. Indeed
it only requires that $n_j-ej$ be unbounded
below. All earlier tower indices are
available when a new minimum is chosen.
\end{remark}

\begin{corollary}\label{cor:single122}
In Theorem~\ref{thm:tower122} it suffices
to have one constant $A\ge0$ with
\begin{equation}\label{eq:single122}
  \liminf_{j\to\infty}\frac{\mathcal E(U_j)}{j}\le A,
  \qquad
  U_j=\prod_{r<j}(\psi_{4^{-r}}O)^{2^r},
\end{equation}
for every $O\in\mathcal T$ of finite size.
Then $e,C,M$ can depend on $A,\delta$ only.

Alternatively, it suffices that for each such $O$ there are
arbitrarily large indices $j$ with scales $u_j\ge1$ such that
along these indices
\[
 \limsup\frac{\log u_j}{j}\le A,\qquad
 g_j=1-h_{U_j}(u_j)>0,\qquad
 \log(1+\log(1/g_j))=o(j).
\]
In particular a fixed positive lower bound for $g_j$ may
depend on $O$. Only $A$ must be common.
\end{corollary}
\begin{proof}
Choose the least positive integer $k$ with
$2^k\ge m+4$. Use $q=2^k$, $a=4^{-k}$.
The size estimates in the proof only
require $qa\le1/2$, and the multiplicity
estimate uses $m/(1-4/q)\le q$, which
follows from $q\ge m+4$. The new $T_i$
is the subproduct of $U_{ki}$ indexed by
multiples of $k$. For each $j$ take
$i=\lfloor j/k\rfloor$. As $T_i$ divides
$U_j$, product monotonicity gives
$\mathcal E(T_i)\le\mathcal E(U_j)$.
Along a subsequence realizing the inferior
limit in \eqref{eq:single122} one has
$i\to\infty$, $j/i\to k$, and hence
\[
 \liminf_{i\to\infty}\frac{\mathcal E(T_i)}{i}
 \le k\liminf_{j\to\infty}\frac{\mathcal E(U_j)}{j}\le kA .
\]
The assertion now follows from Remark~\ref{rem:weaker122}
with $A_m=kA$.

\proofstep{Amplifying a single gap}
For the alternative fix $0<\eta\le1/2$ and take the least
integer $b_j\ge0$ with
$(1-\eta)^{2^{b_j}}<g_j$. Such an integer exists, and
$b_j=o(j)$ since it suffices that
$2^{b_j}>\log(1/g_j)/(-\log(1-\eta))$.
For large $j$ put $l=j-b_j>0$. Splitting off the first
$b_j$ levels gives
\[
 U_j=U_{b_j}\big(\psi_{4^{-b_j}}U_l\big)^{2^{b_j}},
 \qquad U_0=\mathbf1 .
\]
If $h_{U_l}(u_j/\eta)\ge2\eta$, the power bound,
invariance under scaling and product monotonicity give
$h_{U_j}(u_j)\ge1-(1-\eta)^{2^{b_j}}>1-g_j$,
a contradiction. Thus
\[
 h_{U_l}(u_j/\eta)<2\eta,\qquad
 \limsup \frac{\log(u_j/\eta)}{l}\le A.
\]
In using these indices one may extract a strictly increasing
subsequence of $l$ since $l/j\to1$.

For the desired $\delta$ take $\eta,m$ from
Theorem~\ref{thm:tower122} and $k$ as above. With
$i=\lfloor l/k\rfloor$ the product $T_i$ divides $U_l$.
The least threshold of that proof therefore satisfies
$n_i\le\lceil\log(u_j/\eta)/\log 2\rceil$.
Choose any integer $e>kA/\log 2$. Then $n_i-ei$ is
unbounded below, so the same minimum argument gives the
arrays with $C=2^{e+1}/\eta$ and $M=4m$.
The indices discarded in this argument may depend on $O$,
but the constants do not. This proves the array conclusion
without inferring the entropy bound \eqref{eq:single122}.
\end{proof}

\subsection{From bounded size to arbitrary small factors}
\label{sec:row123}

\sectionopening{In this subsection, we remove the bound on the size of the factor $N$ under Hypothesis~\ref{hyp:abs123} (Proposition~\ref{prop:small123}). When the systems are realized by finite sets, this gives Hypothesis~\ref{hyp:array118} (Theorem~\ref{thm:rows123}). Hypothesis~\ref{hyp:abs123} is verified in Subsection~\ref{sec:abs130}, and the realizing sets are constructed in Subsection~\ref{sec:rows127}.}

\subsubsection{An estimate uniform in the auxiliary system}
Keep the data of \S\ref{sec:tower122}.
The next condition will allow us to use
Theorem~\ref{thm:tower122} when a system
is bounded at just one value of $T$.
\begin{hypothesis}\label{hyp:abs123}
There are $d\ge0$, $D_0>0$ and positive
constants $K_\epsilon$ for $\epsilon>0$
with the following property.
For $B_0\ge1$ and $N$ such that
$K_\epsilon\theta_{B_0}(N)\le B_0$,
there exists $O\in\mathcal T$ with $S(O)\le D_0$
such that simultaneously for all $Y\in\mathcal X$
and $u>0$,
\begin{equation}\label{eq:abs123}
       h_{NY}(K_\epsilon B_0^d u)
                       \le h_{OY}(u)+\epsilon .
\end{equation}
\end{hypothesis}

\begin{proposition}\label{prop:small123}
Assume Hypothesis~\ref{hyp:abs123} and
\eqref{eq:single122} with a common $A$.
For $\delta,s>0$ and $s_0\ge0$ there are
$T,C'>0$ and a positive integer $e$ such
that, whenever $\theta_T(N)\le s_0$, one
can find $\mu\ge1$, $L\ge1$ and systems
$V_\ell$ trivial from $L$ on, satisfying
\eqref{eq:rich122} and
\begin{equation}\label{eq:small123}
 S(P)\le s,\quad h_{NP}(C'\mu)\le\delta,\quad
 P=\prod_{\ell<L}V_\ell^{2^\ell}.
\end{equation}

It suffices instead that for each fixed $\epsilon,B_0$ in
Hypothesis~\ref{hyp:abs123} one can choose the objects $O$
to satisfy the gap condition of Corollary~\ref{cor:single122}
with a common finite $A_{\epsilon,B_0}$. This bound need only
be uniform over the systems $N$ at those fixed parameters.
The comparison \eqref{eq:abs123} need only hold for $u\ge1$
and $Y$ in the submonoid generated by the $\psi_v O$, $v>0$.
\end{proposition}

\begin{proof}
The order of choices matters here. The constant $M=4m$
in Corollary~\ref{cor:single122} depends only on $\delta$,
since $m$ is fixed by $(1-\eta)^m\le\eta$ with
$\eta=\min(1/2,\delta/4)$. In particular the growth slope
is not needed to fix $M$. Put $K_*=K_{\delta/2}$ and set
\[
 t=\frac{s}{1+M D_0},\qquad
 B_0=\max(1,K_*s_0/t),\qquad T=tB_0 .
\]
Now take $e,C$ from Corollary~\ref{cor:single122} using
$A$ or $A_{\delta/2,B_0}$, and set $C'=K_*B_0^d C$.
The proof works for any larger $B_0$ as well, taking
$T,e,C,C'$ at that choice. In fact it uses only
$K_*\theta_T(N)\le T$.
Only now choose $N$. For $N'=\psi_{1/t}N$
we have
$K_*\theta_{B_0}(N')=K_*\theta_T(N)/t\le B_0$.
Obtain $O$ from
Hypothesis~\ref{hyp:abs123}. Take
$\mu,L,V'_\ell,P'$ from
Corollary~\ref{cor:single122} applied to $O$.
By the explicit tower construction $P'$ is a finite
product of rescaled copies of $O$, possibly empty, and
$C\mu\ge1$. Use \eqref{eq:abs123} with $Y=P'$ and
$u=C\mu$. Then
\[
      h_{N'P'}(C'\mu)\le h_{OP'}(C\mu)+\delta/2\le\delta .
\]
Set $V_\ell=\psi_t V'_\ell$.
Then $P=\psi_t P'$, $S(P)=tS(P')\le tM D_0\le s$
and $NP=\psi_t(N'P')$. Invariance of
the functions $h$ under $\psi_t$ gives both remaining assertions.
In particular the auxiliary system $P'$
may be selected after $O$.
\end{proof}

\subsubsection{Realization by finite sets}
Let $K\subseteq F$ have the ring and
permutation structure of
\S\S\ref{sec:lifts}, \ref{sec:prod36}.
Use the image of the permutations of positions as
$\mathcal G$ here and in the continuity
conditions of \S\ref{sec:cover16}.
Suppose that for each $X\in\mathcal X$
a nonempty collection of finite sets in
$F$, called realizing sets of $X$, is given, with
the following properties.
\begin{enumerate}
\item Every realizing set $R$ contains $1$, and
$\{1\}$ is a realizing set of $\mathbf1$.
All images of a realizing set under the permutations
are realizing sets of the same system.
\item For realizing sets $R,R'$ of $X,Y$ on disjoint
countable supports, the product $RR'$ is
a realizing set of $XY$.
\item For each realizing set $R$ of $X$,
$h_X(u)=E^{K,F}_u(R)$ for all $u>0$.
\end{enumerate}
Here a permutation can be chosen on the
union of any finite collection of specified
supports, as in \S\ref{sec:prod36}. In
particular $R\otimes R'$ is always a realizing set
of $XY$, without any initial disjointness.
By \S\ref{sec:prof121} all the hypotheses
on the individual functions $h_X$, products and
powers at the beginning of
\S\ref{sec:tower122} follow from these three
rules, the realization rules. The hypotheses on the $\theta_T$,
the scaling and the growth are additional.

Use the following classes for the continuity
assumptions of \S\ref{sec:cover16}.
A finite set is $\sigma$-small if it is
contained in a realizing set of some $Y$ with
$\theta_1(Y)\le\sigma$. These classes are
invariant and closed under taking subsets.
By \eqref{eq:two122} the tensor product
of two $\sigma/3$-small sets is $\sigma$-small.
These facts do not yet imply the four
continuity properties there.

\begin{theorem}\label{thm:rows123}
Assume the realization rules, the size and scaling
conditions of \S\ref{sec:tower122},
\eqref{eq:single122} with a common $A$,
and Hypothesis~\ref{hyp:abs123}.
For each $Q=(p+1)B$, $p$ a positive integer,
suppose there is a number $b_Q\ge0$ such
that for every $T>0$ and
$\mathcal U_0$-almost every $n$, the set
$W_Q(n)$ is contained in a realizing set of some $X$
with $\theta_T(X)\le b_Q$. Then
Hypothesis~\ref{hyp:array118} holds.

One may use the restricted comparison and gap assumptions of
Proposition~\ref{prop:small123}. Moreover the condition on
$W_Q$ may be replaced by the following. For each $\lambda>0$
there are arbitrarily large $T$ such that for
$\mathcal U_0$-almost every $n$ there is a realizing set
$R_X\supseteq W_Q(n)$ with $\theta_T(X)\le\lambda T$.
\end{theorem}

\begin{proof}
\proofstep{Choice of the constants}
The original condition implies the last one whenever
$T\ge b_Q/\lambda$. Fix $Q,\delta,\eta$ and choose
$K_*,M,t$ as in Proposition~\ref{prop:small123} with $s=\eta$.
Use the last condition at $\lambda=1/(2K_*)$ to fix
$T\ge\max(1,t)$, then set
\[
 B_0=T/t,\qquad \sigma=1/(4K_*).
\]
Apply the construction of that proposition with
$s_0=T/K_*$, which gives exactly this $B_0$.
Fix $e'=e$ and the coefficient constant $C=C'$ from
its conclusion before choosing $n$.

On the large set supplied at this $T$, choose $X,R_X$
as above. For any $\sigma$-small $R$ take $Y$ and
a realizing set $R_Y\supseteq R$ of $Y$ with
$\theta_1(Y)\le\sigma$. By \eqref{eq:tilt122},
$\theta_T(Y)\le T\sigma$, so \eqref{eq:two122} gives
\[
 \theta_T(XY)\le T/(2K_*)+2T\sigma=T/K_* .
\]
Thus the proposition supplies the systems and scale for
$N=XY$. Neither the large set of indices nor the constants
depend on $R$, although the systems and scale may do so.

\proofstep{The array}
At level $\ell<L$ take $2^\ell$ realizing sets of
$V_\ell$, moving each in turn to a
countable support disjoint from all earlier
ones. At higher levels take singletons
$\{1\}$ with empty support. By
\eqref{eq:rich122} and the third realization rule,
this is an array of type $(e,\mu,\delta)$.
Its product $T_*$ is a realizing set of $P$,
so $\theta_1(P)\le S(P)\le\eta$ gives
$\eta$-smallness. Finally
\[
 (W_Q(n)\otimes R)\otimes T_*
     \subseteq (R_X\otimes R_Y)\otimes T_* .
\]
The latter is a realizing set of $NP$. Therefore
\[
 E^{K,F}_{C\mu}\big((W_Q(n)\otimes R)\otimes T_*\big)
 \le h_{NP}(C\mu)\le\delta
\]
by monotonicity for subsets and \eqref{eq:small123}.
This gives \eqref{eq:coeff118} with $\mu'=\mu$. The large set of $n$ was
chosen before $R$. No intersection over all $T$ is needed.
\end{proof}

\paragraph{Growth for the chosen bases.}
In the unit construction of \S\ref{sec:cover16} the alternative at
the end of \S\ref{sec:diag120} allows a weaker hypothesis. Keep the
continuity and ring conditions there and the realization rules above,
with the same heights and excesses. Allow a realizing set of $V$ to
represent $VD$ with $D$ constant of height zero, provided it has
function $h_V$ as required by the rules. By \eqref{eq:two122}
its representative then has height at most $\theta_1(V)$.

Let $X_n$ be represented by the chosen $W_Q(n)$ with the bound
$b_Q$ above. For fixed $\delta,\eta>0$ use the conclusion of
Proposition~\ref{prop:small123} with $s=\eta$ and $s_0=b_Q+2$.
It suffices to have this conclusion on products $N=X_n Z_n$
for negligible systems $Z_n$ represented by bases $Y(n)\ni1$,
almost everywhere for each such family, with common $T,C',e$.
Indeed for each family we have almost everywhere
\[
 \theta_1(Z_n)\le1/\max(1,T),\qquad
 \theta_T(X_nZ_n)\le b_Q+2\theta_T(Z_n)\le b_Q+2
\]
by \eqref{eq:tilt122} and \eqref{eq:two122}. Choose the realizing
sets of the resulting $V_\ell$ in disjoint positions as in
Theorem~\ref{thm:rows123}. Their product $T_*$ realizes the
very $P$ of \eqref{eq:small123}. Thus it is $\eta$-small by
$S(P)\le\eta$, and simultaneously
\[
 E^{K,F}_{C'\mu}\big((W_Q(n)\otimes Y(n))\otimes T_*\big)
       = h_{X_n Z_n P}(C'\mu)\le\delta .
\]
Existence of this array and scale is a property of $(n,Y(n))$
alone. The first additional condition transfers it to $(n_j,P_j)$
with $C',e$ unchanged. The one-occurrence comparison and the
selection proof of Theorem~\ref{thm:diag120} therefore give (H2).
This argument requires no estimate uniform over all small sets
at a fixed index. The restricted system estimate still needs
a proof, for instance by the absorption and growth conditions
of Proposition~\ref{prop:small123}.

\subsection{A comparison with three finite sets}
\label{sec:ruz124}

\sectionopening{In this subsection, we prove a form \eqref{eq:ruz124} of the Ruzsa inequality for the functions $h$ of \eqref{eq:prof121} (Theorem~\ref{thm:ruz124}). It is used to prove \eqref{eq:abs123} in Subsection~\ref{sec:abs130}.}

We give a direct proof for the functions
\eqref{eq:prof121}, allowing all three
supports to have arbitrary positive rank.
The argument minimizes the functional \eqref{eq:min124} of a
subspace, then adds translates one at a
time. The third set can be placed after
the near minimizer is known. In particular
there is no need to minimize over ideals
satisfying a prescribed commutation rule.

\begin{theorem}\label{thm:ruz124}
Use the ring and permutation assumptions of
\S\S\ref{sec:lifts}, \ref{sec:prod36}.
For finite $N,P,M\subset F$ with
$r_N,r_P,r_M>0$ and $a,p,u>0$ we have
\begin{equation}\label{eq:ruz124}
 h_{N\otimes M}(au)+h_P(p)
    \le 1+h_{P\otimes M}(u)+h_{N\otimes P}(ap).
\end{equation}
More precisely, for $\lambda=h_{N\otimes M}(au)>0$,
\[
 \lambda h_P(p)\le h_{N\otimes P}(ap)+h_{P\otimes M}(u/\lambda).
\]
Both bounds hold with monoid products for the systems of
\S\ref{sec:row123} admitting realizing sets.
\end{theorem}

\begin{proof}
\proofstep{A minimization}
Write $r=r_N$, $s=r_P$, $t=r_M$,
$d=\dim_F$, and let $n$ be an idempotent
generating $\langle N\rangle_F$.
Write $\ell(U)=\dim_K\langle U\rangle_K$
for a finite set $U$.
For an idempotent $e$ and a principal
ideal $I=eF$, we use $\omega I$ to
mean $\omega(e)F$.

We have $\min(1,1/(au))\le\lambda\le1$ since
$h_{N\otimes M}(w)=1$ for $0<w\le1$ and
$w h_{N\otimes M}(w)$ is nondecreasing.
Moving $M$ by a permutation within the second
copy leaves $\lambda$ fixed, since we can extend
this permutation by the identity on the first copy.

Fix $\xi>0$. Over finite $U\subseteq\langle P\rangle_K$
and principal ideals $I$ minimize, to within
$\xi$, the functional
\begin{equation}\label{eq:min124}
       d_K(N\otimes U:I)+ap\,dI-ar\lambda\ell(U).
\end{equation}
In this proof $d_K(A:J)$ for a set means
$d_K(\langle A\rangle_K:J)$. The infimum
is finite since $\ell(U)\le\ell(P)$.
We can assume $I\subseteq\epsilon(n)F$
by intersection, since the first term sees
only this intersection. Principal ideals
are closed under intersection by regularity.

Set $v=r_U$. Comparing with $P$ and using
the principal ideal formula gives
\[
 ap\,dI+ar\lambda(\ell(P)-\ell(U))
           \le H_{N\otimes P}(ap)+\xi .
\]
Also $H_P(p)\le pv+\ell(P)-\ell(U)$ by
using the ideal generated by $U$. Multiplying this last bound by $ar\lambda$ and combining gives
\begin{equation}\label{eq:rank124}
  r\lambda(s-v)+dI\le rs\big(\lambda(1-h_P(p))+h_{N\otimes P}(ap)\big)
                              +\xi/(ap).
\end{equation}
On the other hand comparing with any finite
$W\subseteq\langle U\rangle_K$ at the same
$I$ gives
\begin{equation}\label{eq:drop124}
 d_K(N\otimes U:I+\langle N\otimes W\rangle_K)
                       \le ar\lambda(\ell(U)-\ell(W))+\xi .
\end{equation}
Here $\langle N\otimes W\rangle_K$ is contained
in $\langle N\otimes U\rangle_K$, so the
left side is the difference of the two
dimension terms.

\proofstep{The translates}
Choose $z\in\langle U\rangle_K$ generating
$\langle U\rangle_F$ by Lemma~\ref{lem:constantchoice},
taking zero if $U$ is empty. Choose an
idempotent generating $\langle M\rangle_F$
and move it together with $M$ by a permutation,
writing $b,M'$ for the images. Take their
support disjoint from a common countable
support of $P,U,z$ and from the inverse
image under $e_1$ of a support of an
idempotent $i$ generating $I$. Here $e_1$
is the injection for $\omega$ in
\S\ref{sec:prod36}. Thus $\omega M'$
and $\omega(b)$ commute with $i$, and
each $\omega(m)$ for $m\in M'$ preserves
$I$ by left multiplication. The set $PM'$
is an independent product, with the
function $h$ of $P\otimes M$. Take a principal
ideal $J\subseteq bF$ such that
\begin{equation}\label{eq:pm124}
           (u/\lambda)\,dJ+d_K(PM':J)\le H_{P\otimes M}(u/\lambda)+\xi .
\end{equation}
We can intersect with $bF$ since every
element of $P$ commutes with $b$.

Set $Z=\langle\epsilon(N)\omega(M')\omega(U)\rangle_K$.
We claim
\begin{equation}\label{eq:sum124}
  d_K(Z:I+\omega J)\le ar\lambda\,d_K(PM':J)+|M|\xi .
\end{equation}
To see this, order the elements of $M'$.
For $m$ in this order set
\[
 L_m=J+\sum_{m'<m}m'\langle U\rangle_K,\qquad
 D_m=\{x\in\langle U\rangle_K:mx\in L_m\}.
\]
The increment of $\langle M'U\rangle_K$
at this step modulo $J$ is
$\ell(U)-\dim_K D_m$.

For any finite
$W\subseteq D_m$ multiply the comparison
\eqref{eq:drop124} by $\omega(m)$ on the
left. The term $I$ stays in $I$, and the
image of $N\otimes W$ lies in
\[
     \omega J+\sum_{m'<m}\omega(m')
                       \langle N\otimes U\rangle_K.
\]
Indeed $m W\subseteq L_m$ and every
$\epsilon(n')$, $n'\in N$, commutes with
the second copy, including the generator
of $\omega J$. The current increment in
$d_K(Z:I+\omega J)$ is therefore bounded by
$ar\lambda(\ell(U)-\ell(W))+\xi$. Take the
supremum of $\ell(W)$ over the finite
$W\subseteq D_m$ and add the inequalities.
Since $\langle M'U\rangle_K\subseteq
\langle PM'\rangle_K$ by commutation
of $M'$ with $P$, this proves
\eqref{eq:sum124}.

\proofstep{Projection to $R$}
The support of $Z$ is contained in
$R=\epsilon(n)\omega(b)F$, using commutation
with the first copy. We have
\begin{equation}\label{eq:proj124}
 d\big((I+\omega J)\cap R\big)\le t\,dI+r\,dJ .
\end{equation}
Indeed $I\subseteq\epsilon(n)F$ and
$\omega J\subseteq\omega(b)F$. Since
these larger ideals intersect in $R$, a sum in $R$ must
have both terms in $R$. Thus
\[
 (I+\omega J)\cap R=(I\cap R)+((\omega J)\cap R).
\]
The intersection $I\cap R$ equals
$\omega(b)iF$ since $\omega(b)$ commutes
with $i$. Its dimension is $t\,dI$ by
disjointness of their supports and
\eqref{eq:copies15}. Similarly
$(\omega J)\cap R$ has dimension $r\,dJ$.

\proofstep{Conclusion}
The module $Z$ contains the span of
$\omega(z)\epsilon(N)\omega(M')$, because
$z\in\langle U\rangle_K$ and $z$ commutes
with $M'$. By disjointness of the supports
of $\omega(z)$ and $\epsilon(N)\omega(M')$,
\eqref{eq:left121} after a permutation gives
\[
                 H_Z(au)\ge v H_{N\otimes M}(au).
\]
For this use of \eqref{eq:left121}, the
entire latter finite set can be moved to
one copy, where its span is stable under
the constants in the other copy.
Now use $(I+\omega J)\cap R$ as competitor
in $H_Z(au)$. By \eqref{eq:proj124},
\eqref{eq:sum124} and \eqref{eq:pm124},
\[
 vrt\,au\,h_{N\otimes M}(au)
    \le au\,t\,dI+ar\lambda H_{P\otimes M}(u/\lambda)
                          +(ar\lambda+|M|)\xi .
\]
Indeed the scale in \eqref{eq:pm124} was chosen so
that $ar\lambda(u/\lambda)dJ=aur\,dJ$ absorbs the
entire bound of the second ideal. Divide by $aut$,
use $H_{P\otimes M}(u/\lambda)=st(u/\lambda)
h_{P\otimes M}(u/\lambda)$, and add $r\lambda(s-v)$.
By \eqref{eq:rank124} we obtain
\[
\begin{aligned}
 rs\lambda &\le rs\big(\lambda(1-h_P(p))+h_{N\otimes P}(ap)
                         +h_{P\otimes M}(u/\lambda)\big)\\
 &\quad +\left(\frac1{ap}+\frac{ar\lambda+|M|}{aut}\right)\xi .
\end{aligned}
\]
For fixed sets and scales the error coefficient is independent
of the choices of $U,I,M',J$. Let $\xi$ decrease to zero
and divide by $rs$. This gives the sharper assertion.
Now $\lambda+h_P(p)-1\le\lambda h_P(p)$ because both
factors are at most one, and $h_{P\otimes M}$ is
nonincreasing, proving \eqref{eq:ruz124}.
Taking realizing sets for the three systems proves the last claim.
\end{proof}

\section{Finite minimization and uniform comparison}\label{sec:grp36}

\sectionopening{In this section, we verify Hypothesis~\ref{hyp:abs123} for the systems given by finitely generated submodules, and complete the reduction of Hypothesis~\ref{hyp:array118}. Subsection~\ref{sec:exact125} shows that the infimum defining $H_X$ is attained by a principal ideal (Proposition~\ref{prop:min125}). Subsection~\ref{sec:layers126} uses chains of minimizers to write a system as a finite average of systems $Y_i$ with $h_{Y_i}(p_i)=1$ (Theorem~\ref{thm:layers126}). Subsection~\ref{sec:rows127} gives cyclic representatives and realizing sets of full rank (Theorem~\ref{thm:rows127}), and Subsection~\ref{sec:near128} proves that the entropy of products is uniformly continuous in a kernel (Proposition~\ref{prop:cont128}). Subsection~\ref{sec:gain129} gives two estimates for systems that increase the scale (Lemmas~\ref{lem:linear129} and~\ref{lem:log129}). Subsection~\ref{sec:abs130} combines these results into Theorem~\ref{thm:abs130} and Corollary~\ref{cor:finite130}, which gives \eqref{eq:lefs116} for the counting model.}

\subsection{Attainment of the finite minimization problem}
\label{sec:exact125}

\sectionopening{In this subsection, we show that the infimum defining $H_X$ is attained by a principal ideal, with minimizers decreasing in the scale (Proposition~\ref{prop:min125}). The proof uses limits of summands (Lemmas~\ref{lem:summand125} and~\ref{lem:closed125}). The minimizers are used in Subsections~\ref{sec:layers126}--\ref{sec:gain129}.}

For the next estimates we need a system
of positive rank whose function $h$ is exactly
one at a specified scale. We give a proof
that uses completeness of $K$ alone
among the two rings. As in
\S\ref{sec:prof121}, the regular subring $K\subseteq F$
carries the restriction of the rank metric of $F$.
In particular convergence of matrices over $K$ implies
their convergence over $F$ to the same limit.

\subsubsection{Limits of summands}
In this subsection let $\ell$ denote $\dim_K$
and $d$ denote $\dim_F$. Use the maximum
of the entrywise rank metrics on each
finite matrix space. For a matrix $A=(A_{ij})$ over $K$,
\[
 \max_{i,j}\rho(A_{ij})\le\ell(\operatorname{im}A)
                        \le\sum_{i,j}\rho(A_{ij}).
\]

Indeed each entry map is
a restriction to a coordinate followed by
a projection, and the whole map is a sum
of the single-entry maps. The corresponding
statements hold over $F$. In particular
image dimensions are continuous, since
$|\ell(\operatorname{im}A)-\ell(\operatorname{im}A')|
\le\ell(\operatorname{im}(A-A'))$ for matrices $A,A'$
of the same shape. Matrix multiplication is
continuous by the rank inequalities.

For finitely generated submodules $C,D$
of $K^b$ put
\[
       \Delta(C,D)=\ell(C)+\ell(D)-2\ell(C\cap D).
\]
They are summands by the proof of
Lemma~\ref{lem:split39}, which for this
assertion uses only regularity. Their
intersection is also finitely generated,
as the kernel on $C$ of a projection
with kernel $D$.
\begin{lemma}\label{lem:summand125}
Given a projection $P$ onto $C$, there
is a projection $Q$ onto $D$ for which
$\ell(\operatorname{im}(P-Q))\le\Delta(C,D)$.
Thus a sequence $C_j$ with
$\sum_j\Delta(C_j,C_{j+1})<\infty$ can be
represented by entrywise converging
projections, with a projection as limit.
\end{lemma}

\begin{proof}
Compose $P$ with a projection of $C$
onto $C\cap D$ to obtain $P_0$. Then
$\ell(\operatorname{im}(P-P_0))=\ell(C)-\ell(C\cap D)$. The submodule
$(1-P_0)D$ lies in $\ker P_0$ and is a
summand there. For this last fact restrict
a retraction of the ambient free module
onto $(1-P_0)D$. Take a projection onto
this summand in $\ker P_0$, extend it by
zero on $\operatorname{im}P_0$ and add it
to $P_0$ to get $Q$. Then
$\ell(\operatorname{im}(Q-P_0))=\ell(D)-\ell(C\cap D)$.
Thus
\[
 \ell(\operatorname{im}(P-Q))\le
 \ell(C)-\ell(C\cap D)+\ell(D)-\ell(C\cap D)=\Delta(C,D).
\]
Choose the projections successively. Each entry is Cauchy
by summability and converges in $K$ by completeness.
The limit is idempotent by continuity.
\end{proof}

\begin{lemma}\label{lem:closed125}
Every closed right submodule $L\subseteq K^b$
is finitely generated.
\end{lemma}
\begin{proof}
Choose an increasing sequence $C_j\subseteq L$
of finitely generated submodules with
$\ell(C_j)\to\ell(L)$, by taking cumulative
sums of finitely generated submodules of $L$ whose
dimensions approximate $\ell(L)$.
Since $C_j\subseteq C_{j+1}$,
\[
 \sum_{j\ge1}\Delta(C_j,C_{j+1})
 =\ell(L)-\ell(C_1)\le b.
\]
The limit projection of
Lemma~\ref{lem:summand125} has image in
$L$ by closedness and dimension $\ell(L)$
by continuity. Call this projection $P$.
Then $\ell((1-P)L)=0$, hence $(1-P)L=0$, since a nonzero
vector generates a module whose projection
to some coordinate has positive dimension.
\end{proof}

\subsubsection{Principal minimizers}
Let $X\subseteq F$ be a finitely generated
right $K$-submodule. Represent it as the
image of a row map $\alpha:K^b\to F$.
For any principal ideal $R=eF$,
$\alpha^{-1}R$ is closed as the kernel of
$(1-e)\alpha$, and is finitely generated
by Lemma~\ref{lem:closed125}. Thus
$X\cap R$ is finitely generated as well.
We have
\begin{equation}\label{eq:form125}
 H_X(u)=\inf_C
 \left(u\,d(\alpha(C)F)+ b-\ell(C)\right)
 \quad(u>0),
\end{equation}
where $C$ runs over finitely generated
submodules of $K^b$. Indeed take
$R=\alpha(C)F$ for one direction, and
$C=\alpha^{-1}R$ for the other, using
$d_K(X:R)=b-\ell(\alpha^{-1}R)$ and the
principal ideal formula for $H_X$.

\begin{proposition}\label{prop:min125}
For every $u>0$ the infimum in
\eqref{eq:form125} is attained.
Consequently there is a principal ideal
$R\subseteq XF$ with
\begin{equation}\label{eq:min125}
 H_X(u)=u\,dR+d_K(X:R),\qquad R=(X\cap R)F .
\end{equation}
Any two such minimizers $R,R'$ at scales
$u<u'$ respectively satisfy $R'\subseteq R$.
At each $u$ there are a largest and a smallest such
ideal $R_{\max},R_{\min}$. Their dimensions are respectively
the left and right derivatives of $H_X$ at $u$.
\end{proposition}

\begin{proof}
Denote the functional in \eqref{eq:form125} by
$c(C)$ and its infimum by $h$.
The functional $c$ is submodular since
$\alpha(C+D)F=\alpha(C)F+\alpha(D)F$ and
$\alpha(C\cap D)F\subseteq\alpha(C)F\cap\alpha(D)F$. For $\tau>0$ let
\[
      b_\tau=\sup_{c(C)\le h+\tau}\ell(C).
\]
This has a limit $b_0\in[0,b]$ as
$\tau\downarrow0$. Take $C_j$ with
$c(C_j)\le h+1/j$ and
$\ell(C_j)\ge b_{1/j}-1/j$. For any $i,j$,
\[
 c(C_i+C_j)\le c(C_i)+c(C_j)-c(C_i\cap C_j)
                \le h+1/i+1/j.
\]
Thus
\[
 \Delta(C_i,C_j)=2\ell(C_i+C_j)-\ell(C_i)-\ell(C_j)
       \le 2b_{1/i+1/j}-\ell(C_i)-\ell(C_j)
                   \longrightarrow0
\]
as both indices tend to infinity.

Pass to a subsequence with summable
successive distances. By
Lemma~\ref{lem:summand125} its projections
converge to a projection $P$. Both terms
of $c$ converge to those for its
image $C$. For the first term use the
same row $\alpha$ over $F$ and continuity
of the $F$-image dimension of $\alpha P$.
Hence $c(C)=h$. Using $R=\alpha(C)F$
in \eqref{eq:form125} gives
\eqref{eq:min125}, including the second
identity since $\alpha(C)\subseteq X\cap R$.

For the nesting, compare $R+R'$ at $u$
and $R\cap R'$ at $u'$ with the two
minimizers, as in \eqref{eq:nested16}.
The dimension terms satisfy
\begin{align*}
 &u\,dR+u'\,dR'-u\,d(R+R')-u'\,d(R\cap R')\\
 &\hspace{15mm}=(u'-u)d(R'/(R\cap R'))\ge0.
\end{align*}
The remaining terms satisfy
$d_K(X:R+R')+d_K(X:R\cap R')\le d_K(X:R)+d_K(X:R')$.
Optimality forces
the displayed difference to vanish. The quotient is isomorphic
to the image of $R'$ under a complementary
projection to $R$, hence is zero by
faithfulness.

\proofstep{Extremal ideals and slopes}
Write $C_{\max}$ for the limit image constructed above,
of dimension $b_0$. Any two exact minimizers of $c$
have minimizing sum and intersection by submodularity.
Thus $C_{\max}$ contains every minimizer, since adjoining
one cannot raise its dimension above $b_0$ and a nonzero
complement has positive dimension. For the opposite
extreme put $a_\tau=\inf_{c(C)\le h+\tau}\ell(C)$ and
$a_0=\lim_{\tau\downarrow0}a_\tau$. Choose $D_j$ with
$c(D_j)\le h+1/j$ and $\ell(D_j)\le a_{1/j}+1/j$.
Then $c(D_i\cap D_j)\le h+1/i+1/j$, so
\[
 \Delta(D_i,D_j)\le\ell(D_i)+\ell(D_j)-2a_{1/i+1/j}\longrightarrow0.
\]
The same projection argument gives a minimizing $C_{\min}$
of dimension $a_0$. Intersecting with any minimizer shows
that $C_{\min}$ is contained in it. The ideals
$R_{\max},R_{\min}$ generated by the respective images
are extremal since each ideal in \eqref{eq:min125} comes
from the minimizing preimage $\alpha^{-1}R$.

For $v\ne u$ choose an exact minimizing preimage $C_v$
at $v$ and put $R_v=\alpha(C_v)F$. Each competing affine
function has slope in $[0,1]$, so $H_X$ is $1$-Lipschitz
and $h\le c(C_v)\le h+2|v-u|$. Since
\[
 u\,dR_v=c(C_v)-b+\ell(C_v),
\]
the lower and upper limits of $dR_v$ as $v\to u$ lie
between $(h-b+a_0)/u=dR_{\min}$ and
$(h-b+b_0)/u=dR_{\max}$. For $v>u$, comparison at the
two scales gives
\[
 dR_v\le \frac{H_X(v)-H_X(u)}{v-u}\le dR_{\min}.
\]
For $v<u$ the quotient lies between $dR_{\max}$ and
$dR_v$, in that order. These bounds prove both derivative
identities without compactness of the family of ideals.
\end{proof}

\begin{remark}
Attainment is used here for individual
scales and for finite chains of scales.
It does not assert compactness of the set
of projections. The second optimization on
$\ell(C)$ is what gives a converging
subsequence of near minimizers.
\end{remark}

\subsection{A finite decomposition at selected scales}
\label{sec:layers126}

\sectionopening{In this subsection, we decompose a system along a chain of the principal minimizers of Proposition~\ref{prop:min125} into a finite average of systems $Y_i$ with $h_{Y_i}(p_i)=1$ (Theorem~\ref{thm:layers126}). The splitting estimate \eqref{eq:split126} controls products. Only the size bound requires a condition on heights. The average is used in Subsection~\ref{sec:abs130}.}

We describe a concrete monoid of systems
and the extra condition on $\theta_T$ needed
for a decomposition. The decomposition
controls all auxiliary products at once,
including products with systems that have
large size.

Use the hypotheses on $K,F$ and the
permutations of \S\ref{sec:ruz124}. Take
as systems the nonzero finitely generated
right $K$-submodules $X$ of $F$, up to
permutations of the positions. Set
\[
             h_X(u)=H_X(u)/(r_Xu)
\]
as in \S\ref{sec:prof121}. For modules $X,Y$
with finite generating sets $A,B$, the
product is the class of
$\langle A\otimes B\rangle_K$.
We write $XY$ for this
product. The definition is independent
of generators. Indeed a $K$-linear
combination on the first side induces
one on the product since the first
copy of $K$ commutes with the second
copy of $F$, and the same holds on
interchanging the sides.

The product
is independent of representatives,
commutative and associative by the
simultaneous changes of copies of
\S\ref{sec:prod36} on the finite lists
of generators. The identity is the class
of $K$, and $r_{XY}=r_Xr_Y$ by the proof
of Theorem~\ref{thm:gain121}. The function $h_X$
and the entropy are invariant under the
permutations. Thus we have the numerical
properties of $h_X$ of \S\ref{sec:tower122}
and Theorem~\ref{thm:ruz124}. Use
$\ell=\dim_K$ as before.

\subsubsection{Restriction and quotient}
For an idempotent $e\in F$ with
\begin{equation}\label{eq:cut126}
         R=eF=(X\cap eF)F
\end{equation}
form
\[
      X_0=X\cap R,\qquad X_1=(1-e)X .
\]
These are finitely generated by
\S\ref{sec:exact125}, and
$r_{X_0}=\dim_F R$, $r_{X_1}=r_X-r_{X_0}$,
by projection on $XF$. Omit zero terms
in sums over the two systems.

\begin{hypothesis}\label{hyp:height126}
Besides the conditions on $\theta_T$
of \S\ref{sec:tower122}, assume that for
every such restriction and quotient,
\begin{equation}\label{eq:height126}
 r_{X_0}\theta_T(X_0)+r_{X_1}\theta_T(X_1)
                       \le r_X\theta_T(X)\qquad(T>0).
\end{equation}
\end{hypothesis}

\begin{lemma}\label{lem:split126}
For all $M$ and $u>0$ one has
\begin{equation}\label{eq:split126}
  r_{X_0}h_{X_0M}(u)+r_{X_1}h_{X_1M}(u)
                      \le r_X h_{XM}(u).
\end{equation}
If $h_X(p)=1$, then $h_{X_1}(p)=1$
whenever $X_1\ne0$. If $R$ minimizes at some $p>0$
for $X$, then for $M=\mathbf1$ equality holds in
\eqref{eq:split126} at \emph{every} $u>0$.
\end{lemma}

\begin{proof}
Use copies $\epsilon,\omega$ for $X,M$.
Write $Z,Z_i$ for the product modules
representing $XM,X_i M$ in those copies,
and $e'=\epsilon(e)$. Then
$Z_0\subseteq Z\cap e'F$ and
$Z_1=(1-e')Z$. For each right ideal $J$
the map modulo $J$ induced by $1-e'$
has image the image of $Z_1$ modulo
$(1-e')J$, and its kernel contains the
image of $Z_0$. Thus
\[
 d_K(Z:J)\ge d_K(Z_0:J\cap e'F)
                  +d_K(Z_1:(1-e')J).
\]
The two new ideals have dimensions
adding to $\dim_F J$. Taking infima
gives $H_Z(u)\ge H_{Z_0}(u)+H_{Z_1}(u)$,
where $H_0=0$. Divide by $r_Mu$.
For the quotient assertion, proceed directly. Each competitor $J$ for $X_1$
may be taken inside $(1-e)F$. Then $R+J$
is a competitor for $X$, with
$d_K(X:R+J)=d_K(X_1:J)$ and dimension
$\dim_F R+\dim_F J$. It follows that
$H_{X_1}(p)\ge H_X(p)-p\dim_F R=p r_{X_1}$.

In general the same competitors give the second upper
bound below. For the first, use an ideal $I\subseteq R$
competing for $X_0$ and note that
$d_K(X:I)=d_K(X_0:I)+\ell(X_1)$ by projection. Thus
\[
 H_{X_0}(u)+H_{X_1}(u)\le H_X(u)
 \le\min\{H_{X_0}(u)+\ell(X_1),\,u\dim_F R+H_{X_1}(u)\}.
\]
If $R$ minimizes at $p$, then $H_X(p)=p\dim_F R+\ell(X_1)$.
The upper bounds force $H_{X_0}(p)=p\dim_F R$ and
$H_{X_1}(p)=\ell(X_1)$, using the full support and zero
ideals respectively for the reverse bounds.
The first identity persists for $u\le p$ with $p$ replaced
by $u$ since $H_{X_0}(u)/u$ is nonincreasing.
The second persists for $u\ge p$ by monotonicity.
Consequently one of the upper bounds always equals the lower bound.
\end{proof}

\begin{lemma}\label{lem:slope126}
Let $p>0$ and take a minimizer $R$ for
$X$ at $p$ as in \eqref{eq:min125}. Put
$\sigma=(\dim_F R)/r_X$ and $Y=X\cap R$.
Then
\begin{equation}\label{eq:slope126}
       u h_X(u)\le p h_X(p)+(u-p)\sigma
       \qquad(u>0).
\end{equation}
If $\sigma>0$, then $h_Y(p)=1$ and
under Hypothesis~\ref{hyp:height126}
\begin{equation}\label{eq:share126}
 \sigma\theta_T(Y)\le\theta_T(X),\qquad
 \sigma h_{YM}(u)\le h_{XM}(u)
\end{equation}
for all $M,T,u$ with $T,u>0$.
\end{lemma}
\begin{proof}
Use $R$ as a competitor at $u$.
For any ideal $I$ we have
\[
 d_K(Y:I)=d_K(X:I\cap R)-d_K(X:R)
       \ge p\big(\dim_F R-\dim_F(I\cap R)\big)
\]
by minimality. Hence $H_Y(p)=p\dim_F R$.
Now \eqref{eq:min125} supplies
\eqref{eq:cut126}, so we may use
\eqref{eq:height126} and \eqref{eq:split126}
and drop the quotient terms.
\end{proof}

\subsubsection{A simultaneous finite average}
\begin{theorem}\label{thm:layers126}
Assume \eqref{eq:height126} for cuts minimizing at some
positive scale. Then,
given $X$ of finite size and $\gamma>0$,
there are a finite probability space with
expectation $\mathbb E$, systems $Y_i$
and numbers $p_i\ge1$ such that
\begin{align}
 h_{Y_i}(p_i)&=1,\qquad
       \mathbb E S(Y_i)\le S(X),\label{eq:layers126}\\
 \mathbb E\log p_i&\ge\mathcal E(X)-\gamma ,
                                     \label{eq:avglog126}\\
 \mathbb E h_{Y_iM}(u)&\le h_{XM}(u),\qquad
 \mathbb E\mathcal E(Y_iM)\le\mathcal E(XM)
                              \label{eq:avgprod126}
\end{align}
simultaneously for all $M$ and $u>0$. Both comparisons
in \eqref{eq:avgprod126} are equalities for $M=\mathbf1$.
If the size bound in \eqref{eq:layers126} is omitted, no height
assumption or finiteness of $S(X)$ is needed.
\end{theorem}

\begin{proof}
\proofstep{The chain of minimizers}
Take $b=\gamma/2$ and $p_j=\exp(bj)$
for $0\le j\le m$, where $m\ge1$ is large
enough that $\ell(X)/(r_Xp_m)\le\gamma/2$.
Let $R_0=XF$ and let $R_j$ be principal
minimizers for $X$ at $p_j$ for $1\le j\le m$.
The first ideal is a minimizer at $1$.
By Proposition~\ref{prop:min125},
$R_0\supseteq R_1\supseteq\cdots\supseteq R_m$.
Set $R_{m+1}=0$, choose $e_j$ with
$R_j=e_jF$, $e_j^2=e_j$, and write
\[
 X_j=X\cap R_j,\qquad s_j=(\dim_F R_j)/r_X .
\]
Since $X_jF=R_j$ for each $j$, the
restriction of $X_j$ at $R_{j+1}$ has
the required property \eqref{eq:cut126}.
Its two parts are $X_{j+1}$ and
$Y_j=(1-e_{j+1})X_j$. For $0\le j\le m$
take weights
\[
           w_j=s_j-s_{j+1}=r_{Y_j}/r_X.
\]
Since $\sum_{j=0}^m w_j=s_0-s_{m+1}=1$, these are
probability weights. Discard the indices of weight zero. Every remaining $X_j$ has
$h_{X_j}(p_j)=1$ by Lemma~\ref{lem:slope126}
applied to $X$, so $h_{Y_j}(p_j)=1$ by
Lemma~\ref{lem:split126}.
For $j<m$ the cut at $R_{j+1}$ minimizes for $X_j$
at $p_{j+1}$. Indeed competitors $I$ for $X_j$ can be
intersected with $R_j$, and for $I\subseteq R_j$ their
bound for $X$ differs by the constant $d_K(X:R_j)$.
The last cut at zero simply returns $X_m$ as quotient.
Stop if $X_j=0$. Summing \eqref{eq:height126} along the
chain and dividing by $r_X$ yields
$\sum_j w_j\theta_T(Y_j)\le\theta_T(X)$.
Let $T$ tend to infinity. The sum is
finite with positive weights, so each
$Y_j$ has finite size and we obtain
\eqref{eq:layers126}. The same summation
in \eqref{eq:split126} gives the first
inequality of \eqref{eq:avgprod126}, with equality for
$M=\mathbf1$ by the minimizing property just proved.
Integration gives the second by
\eqref{eq:ent122}.

\proofstep{The entropy bound}
For $j<m$ of positive weight, the quotient identity
in the proof of Lemma~\ref{lem:split126} gives
$H_{Y_j}(p_{j+1})=\ell(Y_j)$. Hence, writing
$q_j=\ell(Y_j)/r_{Y_j}$ for each retained index,
\[
 p_j\le q_j,\qquad q_j\le p_{j+1}\quad(j<m).
\]
The first bound follows from saturation at $p_j$ and the
zero ideal. Integrating
$\min(1,p_j/u)\le h_{Y_j}(u)\le\min(1,q_j/u)$
in \eqref{eq:ent122} gives
$\log p_j\le\mathcal E(Y_j)\le\log q_j$.
Hence $\mathcal E(Y_j)-\log p_j\le\log(p_{j+1}/p_j)=b$
for each index $j<m$. If the last index survives, its weighted error is at most
\[
 w_m\log(q_m/p_m)\le w_m q_m/p_m
 =\ell(Y_m)/(r_Xp_m)\le\gamma/2 .
\]
Since $\mathcal E(X)=\sum_j w_j\mathcal E(Y_j)$,
\[
 0\le\mathcal E(X)-\sum_j w_j\log p_j\le b+\gamma/2=\gamma .
\]
\end{proof}

\subsection{Cyclic representatives and realizing sets of full rank}
\label{sec:rows127}

\sectionopening{In this subsection, we introduce the equivalence \eqref{eq:equiv127} of systems (Lemma~\ref{lem:equiv127}) and show that every system is equivalent to a cyclic one and to the span of a finite set of full rank containing $1$ (Theorem~\ref{thm:rows127}). This gives the realization rules of Subsection~\ref{sec:row123}.}

We work with the concrete systems of
\S\ref{sec:layers126}. For two such systems
write $X\sim Y$ if
\begin{equation}\label{eq:equiv127}
           h_{XM}(u)=h_{YM}(u)
          \quad\text{for every }M,\ u>0 .
\end{equation}
This is an equivalence relation preserved
under products by associativity. If $X\sim Y$, then
$\mathcal E(XM)=\mathcal E(YM)$ for every $M$.
We do not identify the values of a height
on equivalent systems.

\begin{lemma}\label{lem:equiv127}
The following operations preserve the
relation to the original system.
\begin{enumerate}
\item Replace $X$ by $aX$ if $a\in F$ and
there exists $b\in F$ with $ba x=x$ for
all $x\in X$.
\item Replace $X$ by its product with
$pK$, for any nonzero idempotent $p\in K$.
\item Replace $X$ by a sum of finitely many
positive-rank systems $X_i\sim X$ whose
right ideals $X_i F$ form a direct sum.
\end{enumerate}
\end{lemma}
\begin{proof}
In the first case, $a$ and $b$ restrict
to inverse maps between the supports, so
$r_{aX}=r_X$. After forming the product
with $M$ use the same maps in the first
copy. Mapping exceptional ideals by these
multipliers in the two directions proves
equality of the two $H$-functions.

For a sum of modules with support ideals
in direct sum, the unnormalized $H$ of
the sum after multiplication by $M$ is
the sum of the corresponding $H$-functions.
Indeed for two summands choose an idempotent
acting as the identity on the first support
and zero on the second, by splitting their
sum in $F$. Apply \eqref{eq:split126}
with this idempotent. The reverse bound
follows by adding two competing ideals
and estimating the dimension of the sum of
the two images by the sum of the dimensions.
Induction gives the assertion for finitely
many summands. Since their support ranks add,
this proves the third assertion.

For the second it suffices by associativity
to show $h_{(pK)Y}=h_Y$ for all $Y$.
If $p=1$ this holds. Otherwise take
$\omega(Y)$ in the sense of the $K$-span
of the images of generators and put
$p'=\epsilon(p)$. This module is the direct
sum of its projections by $p'$ and $1-p'$,
since both commute with the generators
and belong to $K$. Their support ranks are
$\rho(p)r_Y$ and $(1-\rho(p))r_Y$ by the
product formula. By the additivity just
proved, $h_Y$ is a convex combination of
the two normalized functions $h$ with those
relative weights. Both functions dominate
$h_Y$ by Theorem~\ref{thm:gain121}, so both
equal $h_Y$.
\end{proof}

\begin{theorem}\label{thm:rows127}
For each system $X$ the following hold.
\begin{enumerate}
\item If $a_1,\ldots,a_b$ generate $X$,
there exists an idempotent $e\in F$ of
rank $r_X/b$ with $X\sim eK$.
\item There is a finite $R\subset F$
containing $1$ with
$X\sim\langle R\rangle_K$.
Moreover
\[
 \min\{|R'|:R'\subset F\ \text{finite},\ 1\in R',\
          X\sim\langle R'\rangle_K\}
 =\lceil\ell(X)/r_X\rceil .
\]
\end{enumerate}
In particular we can take as realizing sets of $X$
the sets in the second assertion.
\end{theorem}

\begin{proof}
\proofstep{The cyclic representative}
Take $u_i,v_i,p_b$ as in \eqref{eq:matrix15}.
The element
\[
         z=\sum_{i=1}^b\epsilon(a_i)\omega(v_i)
\]
has $zK=\sum_i\epsilon(a_i)\omega(p_b)K$.
Indeed right multiplication by $\omega(u_i)$
gives the $i$th displayed generator, and
$p_b v_i=v_i$ gives the reverse inclusion.
This module represents $X(p_bK)$ and has
support rank $r_X/b$. Choose $w$ with
$zwz=z$. Then $e=wz$ is idempotent, with
$eK=w(zK)$ and $z$ acting as the inverse
on this image. Apply parts one and two
of Lemma~\ref{lem:equiv127}.

\proofstep{A set of full rank}
For the second assertion choose an integer
$n\ge1/r_X$ and an idempotent $p\in K$
of rank $1/(n r_X)$ by \S\ref{sec:lifts}.
Represent $X(pK)$ by $Y$, with
$YF=fF$, $f^2=f$, $\rho(f)=1/n$.
Take a partition of $1$ into orthogonal
idempotents $f_i$ of rank $1/n$. For each
$i$, Lemma~\ref{lem:constantchoice} gives
$a_i'\in f_i F f$ of rank $1/n$.
A generalized inverse compressed to
$fF f_i$ is an inverse from $f_iF$ to
$fF$ by equality of ranks and faithfulness.
Thus $Z=\sum_i a_i'Y$ is equivalent to
$X$ by Lemma~\ref{lem:equiv127}, and
$ZF=F$. A finite list generating $Z$
has a right $K$-linear combination $c$
with $cF=F$ by Lemma~\ref{lem:constantchoice}.
This element is a unit by its rank.
Thus $W=c^{-1}Z$ is equivalent to $X$ and contains $1$.

\proofstep{The number of generators}
For any system $D$ we claim that
\[
             \lim_{u\to\infty}u h_D(u)=\ell(D)/r_D .
\]
Take a row presentation $\alpha:K^b\to D$ and principal
minimizers $R_j$ at the positive integers $j$.
They decrease by Proposition~\ref{prop:min125}, and
$j\dim_F R_j\le H_D(j)\le\ell(D)$ by the zero competitor.
Consequently $\bigcap_jR_j=0$, since a nonzero
element generates an ideal of positive dimension.
The closed summands $C_j=\alpha^{-1}R_j$ satisfy
$C_1\supseteq C_2\supseteq\cdots$ and
$\bigcap_jC_j=\ker\alpha$, and
$\sum_j\Delta(C_j,C_{j+1})\le b$ by telescoping. By Lemma~\ref{lem:summand125}
choose projections converging to a projection $P$.
Its image lies in every $C_j$ by closedness, and it fixes
$\ker\alpha$ pointwise by continuity. Hence
$\ell(C_j)\to\ell(\ker\alpha)$, and
\[
 \ell(D)\ge H_D(j)\ge b-\ell(C_j)\longrightarrow\ell(D).
\]
Monotonicity of $H_D$ gives the claim.

In particular every full-rank representative has
$K$-dimension $L=\ell(X)/r_X$, so it needs at least
$\lceil L\rceil$ generators. To attain this with $1$
included, present $W$ by a finite row starting with $1$.
The kernel is a summand by Lemma~\ref{lem:closed125}
and regularity. A retraction onto this kernel need not
annihilate the first coordinate. Instead, project the kernel
onto the remaining coordinates. This projection is injective
on the kernel since the first generator is $1$. Its image is
finitely generated and hence has a complement $B$ there.
Thus the row maps the first coordinate and $B$ isomorphically
onto a direct sum decomposition of $W$, with first summand
$K$ and $\ell(B)=L-1$.

By the coordinate splitting in Lemma~\ref{lem:split39},
$B$ is a finite direct sum of modules $q_i K$ with
idempotents $q_i\in K$. Pack their ranks consecutively
into $\lceil L-1\rceil$ intervals of length one, cutting at
integer boundaries. Each cut is legitimate since an idempotent
module of a given rank is isomorphic to the sum of two
idempotent modules of the prescribed partial ranks. Indeed
choose orthogonal idempotents of those ranks and identify
their sum with the original idempotent by the equal-rank
construction preceding \eqref{eq:matrix15}. Likewise all
pieces in one interval have cyclic direct sum by choosing
orthogonal idempotents of their ranks. Thus $B$ needs at most
$\lceil L-1\rceil$ generators, with none needed if $L=1$.
Their images together with $1$ give the required set $R$.

\proofstep{The realization rules}
Finally $R$ has full support rank, so
\eqref{eq:equiv127} with $M=K$ gives
$E^{K,F}_u(R)=h_X(u)$. The realization property
is stable under permutations. For two
such sets on disjoint supports their
product generates a representative of
the product of their classes, and
\eqref{eq:equiv127} is preserved under
products. This gives all three realization rules
of \S\ref{sec:row123}.
\end{proof}

One may use smaller collections of realizing sets
by starting with one such set for each
system, including $\{1\}$ for $K$, and
closing under permutations and disjoint
products. In either case smallness in
\S\ref{sec:row123} follows from the bound on
$\theta_1$ of the chosen system. A bound
on the height of every equivalent
representative does not follow. The
continuity tests have to hold for the
chosen collections of realizing sets.

\subsection{Uniform continuity in a kernel}
\label{sec:near128}

\sectionopening{In this subsection, we prove that the entropy of the products $X_AM$ depends continuously on the principal ideal $A$, uniformly in $M$ (Lemma~\ref{lem:near128}, Proposition~\ref{prop:cont128}). Under Hypothesis~\ref{hyp:dense128} this gives an approximation by systems in $\mathcal T$ (Corollary~\ref{cor:dense128}), used in Subsection~\ref{sec:gain129}.}

We give an approximation theorem for
the entropy of products. The same
neighborhood will work for every
auxiliary factor, irrespective of its
number of generators or its entropy.

For a proper principal right ideal $A=eF$
in $F$ put $X_A=(1-e)K$, with $e^2=e$.
Changing $e$ does not change the class
under \eqref{eq:equiv127}, since the
two projections with the same kernel
restrict to inverse maps between their
images. Write $d=\dim_F$ on right ideals
in this subsection. Thus $r_{X_A}=1-dA$.
For any system $M$ let $Y$ be the right
$K$-span of the images of its generators
under $\omega$, and write $A^*=\epsilon(e)F$.
This is independent of the choice of $e$.
For $u>0$ set
\[
    g_A(u)=H_{X_A M}(u).
\]

Here, as in \S\ref{sec:layers126}, this
is the unnormalized function of a module
representing the product. For any $M$,
$H_M(0)=0$ by the competitor $J=F$.
We have
\begin{equation}\label{eq:pre128}
 g_A(u)=\inf_{I\supseteq A^*}
       \big(u(dI-dA)+d_K(Y:I)\big).
\end{equation}
Indeed the product is represented by
$(1-\epsilon(e))Y$. Projecting $I$
gives a competitor in $H$, with the
indicated dimension and the same remaining
$K$-dimension. Conversely take competitors
in the range of the projection and
take preimages.

\begin{lemma}\label{lem:near128}
For principal ideals $A\subseteq B\ne F$,
put $\lambda=dB-dA$. For all $u>0$ one has
\begin{equation}\label{eq:near128}
 H_M(u)-H_M((1-\lambda)u)
      \le g_A(u)-g_B(u)\le H_M(\lambda u).
\end{equation}
\end{lemma}
\begin{proof}
If $\lambda=0$ then $A=B$ by splitting
and faithfulness. Suppose $0<\lambda<1$.
For every positive scale we may take a
minimizer $J$ for $H_Y=H_M$ in the second
copy, by Proposition~\ref{prop:min125}
for $M$ and finite agreement for $\omega$.
Then
\[
 d(A^*\cap J)=dA\,dJ,\qquad d(B^*\cap J)=dB\,dJ
\]
by commutation of the idempotents and
\eqref{eq:copies15}.

For the lower bound take $J$ at
$(1-\lambda)u$. For any $I\supseteq A^*$,
the ideals $I+B^*+J$ and $I\cap J$ are
competitors for $g_B(u)$ and $H_Y(u)$.
Since $A^*\subseteq I$,
\[
 d(I+B^*+J)-d(I+J)\le d(B^*+J)-d(A^*+J)=\lambda(1-dJ).
\]
Consequently
\[
 d(I+B^*+J)-dB+d(I\cap J)
          \le dI-dA+(1-\lambda)dJ .
\]
By submodularity the sum of the two
remaining $K$-dimensions is at most
$d_K(Y:I)+d_K(Y:J)$. Inserting these
bounds in \eqref{eq:pre128} and taking
the infimum in $I$ proves the lower bound.

For the upper bound use $J$ at $\lambda u$.
For $I\supseteq B^*$ take $A^*+(I\cap J)$
as competitor for $g_A(u)$. We have
\begin{align*}
 d(A^*+(I\cap J))-dA
  &=d(I\cap J)-d(A^*\cap J)\\
  &\le dI-dB+d(B^*\cap J)-d(A^*\cap J)\\
  &=dI-dB+\lambda dJ,
\end{align*}
where the middle inequality uses the
injection of $(I\cap J)/(B^*\cap J)$
into $I/B^*$. Also
\[
 d_K(Y:A^*+(I\cap J))\le d_K(Y:I\cap J)
                  \le d_K(Y:I)+d_K(Y:J).
\]
Taking the infimum in $I$ now gives the
upper bound.
\end{proof}

For $0\le x\le1$ put $\varphi(x)=-x\log x$
with $\varphi(0)=0$. For a proper principal
ideal $A$ consider the weighted difference
\[
   D_M(A)=(1-dA)\big(\mathcal E(X_A M)-\mathcal E(M)\big).
\]
For $0<\lambda\le1$ we have the exact
integral
\begin{equation}\label{eq:scale128}
 \frac1{r_M}\int_1^\infty H_M(\lambda u)
                         \frac{du}{u^2}
       =\lambda(\mathcal E(M)+1)+\varphi(\lambda)
\end{equation}
by changing variables and using $h_M(u)=1$
for $0<u\le1$. This also holds for $\lambda=0$, since
$H_M(0)=0$ and $\varphi(0)=0$.

\begin{proposition}\label{prop:cont128}
For $A\subseteq B$ as in Lemma~\ref{lem:near128}
we have
\begin{align}
 -\varphi(1-\lambda)&\le D_M(A)-D_M(B)
                            \le\varphi(\lambda),
                                      \label{eq:mod128}\\
 0&\le\mathcal E(X_A M)-\mathcal E(M)
                       \le -\log(1-dA).\label{eq:add128}
\end{align}
In particular for any fixed proper principal
$A$ and $\epsilon>0$ there is $\tau>0$ such
that every proper principal $A'$ with
\begin{equation}\label{eq:distance128}
       dA+dA'-2d(A\cap A')<\tau
\end{equation}
satisfies
\[
      |\mathcal E(X_{A'}M)-\mathcal E(X_A M)|<\epsilon
                 \quad\text{for every }M .
\]
The same assertion holds with the absolute entropy
difference replaced by
\[
 \int_1^\infty |h_{X_{A'}M}(u)-h_{X_A M}(u)|\,\frac{du}{u}.
\]
If $\delta=dA+dA'-2d(A\cap A')\in(0,r)$, where $r=1-dA$,
this integral is at most
\[
 \frac{\delta\big(\log(2/\delta)+1+\log(1/r)\big)}{r-\delta}.
\]
\end{proposition}

\begin{proof}
Divide \eqref{eq:near128} by $r_Mu^2$
and integrate from $1$ to infinity. The
middle expression integrates to
$D_M(A)-D_M(B)+\lambda(\mathcal E(M)+1)$,
so \eqref{eq:scale128} gives
\eqref{eq:mod128}. Compare the zero ideal
to $A$, using $X_0=K$ here, to obtain
the upper bound of \eqref{eq:add128}.
The lower bound follows by product
monotonicity.

To control absolute differences before integration, write
$F_A(u)=(1-dA)(h_{X_A M}(u)-h_M(u))$ and
$L_c(u)=H_M(cu)/(r_Mu)-c h_M(u)$ for $0\le c\le1$.
Then $L_c\ge0$ by monotonicity of $h_M$ and the convention
at zero. By \eqref{eq:scale128} its integral against $du/u$
on $[1,\infty)$ is $\varphi(c)$. For nested ideals,
subtracting $\lambda H_M(u)$ in \eqref{eq:near128} gives
\[
 -L_{1-\lambda}(u)\le F_A(u)-F_B(u)\le L_\lambda(u).
\]
Thus the integral of the absolute difference is at most
$\varphi(\lambda)+\varphi(1-\lambda)$. One may even set
$F_F=0$ at the full ideal, since $F_A\ge0$ has integral
$D_M(A)\le\varphi(1-dA)$ by \eqref{eq:add128}.
This extension concerns the weighted difference only.

For general $A,A'$ put $C=A\cap A'$, which is principal,
and $x=dA-dC$, $y=dA'-dC$. Compare both to $C$.
Since $\varphi(1-x)\le x$ by concavity at one, we get
\[
 \int_1^\infty |F_A-F_{A'}|\,\frac{du}{u}
 \le\varphi(x)+\varphi(y)+x+y
 \le\delta\big(\log(2/\delta)+1\big)
\]
for $\delta=x+y>0$, by concavity at $\delta/2$.
Write $r'=1-dA'$. To remove the weights use
\[
 r'(h_{X_{A'}M}-h_{X_A M})
 =F_{A'}-F_A+(r-r')(h_{X_A M}-h_M).
\]
Here $h_{X_AM}-h_M\ge0$ and
$\int_1^\infty(h_{X_AM}(u)-h_M(u))\,du/u\le\log(1/r)$
by \eqref{eq:add128}. Since
$|r-r'|\le\delta$ and $r'\ge r-\delta$, this proves the
stated bound. It tends to zero for fixed $r>0$ independently
of $M$. At $\delta=0$ the ideals coincide by faithfulness.
\end{proof}

\begin{hypothesis}\label{hyp:dense128}
For every proper principal ideal $A$
and every $\tau>0$ there is a proper
principal $A'$ satisfying
\eqref{eq:distance128} such that $X_{A'}$
has finite size and belongs to $\mathcal T$.
Here one may choose any idempotent defining
$A'$ for which these last two conditions hold.
\end{hypothesis}

\begin{corollary}\label{cor:dense128}
Under Hypothesis~\ref{hyp:dense128}, for
every $N$ and every $\epsilon>0$ there is
$Y\in\mathcal T$ of finite size such that
\begin{equation}\label{eq:approx128}
       |\mathcal E(NM)-\mathcal E(YM)|<\epsilon
                        \qquad\text{for all }M .
\end{equation}
It suffices to have a sequence $s_j\in(0,1)$ tending to
zero and tolerances $\delta_j>0$ satisfying
$\delta_j\log(1/s_j)=o(s_j)$, with the approximation in
Hypothesis~\ref{hyp:dense128} required only for
$1-dA=s_j$ and $\tau=\delta_j$ for all sufficiently large $j$.
\end{corollary}
\begin{proof}
Choose $N\sim eK$ by Theorem~\ref{thm:rows127}
and take $A=(1-e)F$. Proposition~\ref{prop:cont128}
gives $\tau$ for this $A$ before $M$ is
chosen. Take $Y=X_{A'}$ from
Hypothesis~\ref{hyp:dense128} and use
\eqref{eq:equiv127}.

For the weaker assumption take $s_j\le\rho(e)$ and choose
an idempotent $p\in K$ of rank $s_j/\rho(e)$.
By Lemma~\ref{lem:equiv127}, $N$ is equivalent to the
product of $eK$ and $pK$, represented by $fK$ with
$f=\epsilon(e)\omega(p)$ idempotent of rank $s_j$.
Apply the approximation to $A=(1-f)F$. The bound of
Proposition~\ref{prop:cont128} increases with $\delta$ on
$(0,s_j)$ since its numerator increases and denominator
decreases. At $\delta=\delta_j$ it equals
\[
 \frac{z_j}{1-z_j}
 \big(1+\log 2+2\log(1/s_j)+\log(1/z_j)\big),
 \qquad z_j=\delta_j/s_j,
\]
which tends to zero since $z_j\log(1/s_j)\to0$ and
$z_j\to0$. Thus one index chosen before $M$ suffices.
Only the approximating system must belong to $\mathcal T$
and have finite size.
\end{proof}

\subsection{Two estimates for systems that increase the scale}
\label{sec:gain129}

\sectionopening{In this subsection, we define systems giving an improvement at a scale (Definition~\ref{def:gain129}) and derive the estimates \eqref{eq:linear129} and \eqref{eq:gainlog129} (Lemmas~\ref{lem:linear129} and~\ref{lem:log129}). Proposition~\ref{prop:pair129} provides the systems used in Subsection~\ref{sec:abs130}.}

We now give conditions on the class
$\mathcal T$ and the height functions
that imply Hypothesis~\ref{hyp:abs123}.
Keep the concrete systems of
\S\ref{sec:layers126} and
Hypothesis~\ref{hyp:height126}. The
parameter $d$ in what follows is the
nonnegative exponent of
\eqref{eq:abs123}.

\begin{definition}\label{def:gain129}
Let $d,C\ge0$ and $t>0$.
Say that $V$ gives an improvement at $t$ with
parameters $d,C$ if for every $X$, $p,T>0$
and $k\ge2$,
\begin{equation}\label{eq:gain129}
 h_X(p)=1,\quad k^C(1+\theta_T(X))\le T
 \quad\Longrightarrow\quad
 h_{XV}\big(p(t/T)^d\big)\ge1-1/k .
\end{equation}
It suffices below to take $k$ a power of
two.
\end{definition}

\begin{hypothesis}\label{hyp:pair129}
The class $\mathcal T$ is closed under
products and for a common $d\ge0$ has
the following two properties.
\begin{enumerate}
\item There is $B\ge1$ such that for
$X\in\mathcal T$, $a\ge2$ and $S(X)\le a$
there is $O\in\mathcal T$ with
$S(O)\le B$ and
\begin{equation}\label{eq:up129}
    \mathcal E(OX)\le\mathcal E(O)+d\log a+B .
\end{equation}
\item There is $C\ge1$ such that for
arbitrarily large real $t$ there is
$V\in\mathcal T$ with $S(V)\le Ct$
giving an improvement at $t$ with parameters
$d,C$.
\end{enumerate}
\end{hypothesis}

We record two consequences of an improvement. Both have
versions requiring a height bound at only one finite scale.

\begin{lemma}\label{lem:linear129}
If $V$ gives an improvement at $t$ with parameters
$d,C$, then for $T,L,u>0$ and all $X$,
\begin{equation}\label{eq:linear129}
 h_X(u)\le \frac{LT^d}{u}
       +2h_{XV}(Lt^d)+\frac{2^C(1+\theta_T(X))}{T}.
\end{equation}
More precisely for any dyadic $k\ge2$, put $p=LT^d$ and
\[
 b_k=\begin{cases}
 \min\{1,k^C\theta_T(X)/(T-k^C)\},&T>k^C,\\
 1,&T\le k^C .
 \end{cases}
\]
For $u\ge p$ one has
\[
 h_X(u)\le \frac pu h_X(p)+\left(1-\frac pu\right)
 \min\left\{1,\max\left\{\frac{k}{k-1}h_{XV}(Lt^d),b_k\right\}\right\}.
\]
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:slope126} at $p$. It gives the displayed
bound with $\sigma$ in place of the minimum. If $\sigma>0$,
take the restriction $Y$ there, with $h_Y(p)=1$.
When $k^C(1+\theta_T(Y))\le T$, the improvement and
\eqref{eq:share126} imply
\[
 h_{XV}(Lt^d)\ge\sigma h_{YV}(p(t/T)^d)\ge\sigma(1-1/k).
\]
Otherwise $\sigma(T-k^C)<k^C\sigma\theta_T(Y)
\le k^C\theta_T(X)$, so $\sigma\le b_k$.
This proves the refinement since $0\le\sigma\le1$.
In the latter case we also have
$\sigma T\le k^C(1+\theta_T(X))$. Thus $k=2$ gives
\eqref{eq:linear129} for $u\ge p$ by bounding the maximum
of the two alternative upper bounds by their sum.
For $u<p$ the first term alone suffices.
\end{proof}

\begin{lemma}\label{lem:log129}
Suppose $V$ gives an improvement at $t\ge1$ with
parameters $d,C$. If $S(X)\le z<\infty$,
$p\ge1$ and $h_X(p)=1$, then for all $N$
and $R>0$,
\begin{equation}\label{eq:gainlog129}
 \log p+d\log t+R h_{XVN}(e^R p t^d)
    \le\mathcal E(XVN)+d z+2Cd+2 .
\end{equation}
More generally replace the size assumption by
$\theta_{2^{JC}(1+z)}(X)\le z$ for some $z\ge0$ and integer
$J\ge1$. With $L=pt^d$ and $h=h_{XVN}$ one then has
\[
 \log L+(R+1)h(e^R L)
 \le \mathcal E(XVN)+1+d\log(1+z)+2Cd\log 2
                         +2^{-J}d\log t .
\]
\end{lemma}
\begin{proof}
For $1\le j\le J$ take $k=2^j$, $T_j=2^{jC}(1+z)$ and
$v_j=L/T_j^d$. Monotonicity in the height parameter gives
$k^C(1+\theta_{T_j}(X))\le T_j$. Hence the improvement
and product monotonicity give $h(v_j)\ge1-2^{-j}$.
We also have $h(u)=1$ for $0<u\le p$, since $h_X(p)=1$.
Put $w_j=\max(p,v_j)$, so $L\ge w_1\ge\cdots\ge w_J\ge p$.

On $[w_1,L]$ bound $1-h$ by one, on $[w_{j+1},w_j]$
by $2^{-j}$ and on $[p,w_J]$ by $2^{-J}$. Thus
\[
\begin{aligned}
 \int_1^L(1-h(u))\frac{du}{u}
 &\le \log(L/w_1)+\sum_{j=1}^{J-1}2^{-j}\log(w_j/w_{j+1})
                      +2^{-J}\log(w_J/p)\\
 &\le d\log(1+z)+2Cd\log 2+2^{-J}d\log t ,
\end{aligned}
\]
using $w_j/w_{j+1}\le 2^{Cd}$ and $L/p=t^d$.
No strict spacing is needed, including when $Cd=0$.
On $[L,e^R L]$ the integral of $h$ against $du/u$ is at
least $R h(e^R L)$. Beyond $e^R L$ the same integral
is at least $h(e^R L)$ since $u h(u)$ is nondecreasing.
Adding proves the finite-scale bound by \eqref{eq:ent122}.
If $S(X)\le z$, let $J\to\infty$ at fixed $t$ and use
$\log(1+z)\le z$, $\log 2\le1$ to obtain \eqref{eq:gainlog129}.
\end{proof}

\begin{proposition}\label{prop:pair129}
Under Hypotheses~\ref{hyp:dense128}
and~\ref{hyp:pair129}, put
$B_*=B+d\log(C+1)+1$.
For each $N$ there are $O,V\in\mathcal T$
and $t\ge2$ such that $S(O)\le B$,
$V$ gives an improvement at $t$ with parameters
$d,C$, and
\begin{equation}\label{eq:pair129}
   \mathcal E(OVN)\le\mathcal E(O)+d\log t+B_* .
\end{equation}
In fact $t$ may be required to exceed any prescribed bound.
\end{proposition}
\begin{proof}
Use Corollary~\ref{cor:dense128} with
$\epsilon=1$ to take $Y\in\mathcal T$
of finite size for $N$. Only then select
$t\ge\max(2,S(Y))$ and $V$ from the
second part of Hypothesis~\ref{hyp:pair129}.
Then $VY\in\mathcal T$ and
$S(VY)\le(C+1)t$. Apply \eqref{eq:up129}
to $VY$ at $a=(C+1)t$ to get $O$. Now
\eqref{eq:approx128} is available at
$M=OV$, so
\[
 \mathcal E(OVN)\le \mathcal E(OVY)+1
      \le\mathcal E(O)+d\log((C+1)t)+B+1 .
\]
This proves \eqref{eq:pair129}.
\end{proof}

\subsection{Uniform comparison and the growth of the coefficients}
\label{sec:abs130}

\sectionopening{In this subsection, we combine Theorem~\ref{thm:layers126}, Theorem~\ref{thm:ruz124} and the estimates of Subsection~\ref{sec:gain129} to prove Hypothesis~\ref{hyp:abs123} (Theorem~\ref{thm:abs130}). Corollary~\ref{cor:finite130} collects the hypotheses under which the counting model of Section~\ref{sec:grp34} satisfies \eqref{eq:lefs116}.}

\begin{theorem}\label{thm:abs130}
Use the systems of \S\ref{sec:layers126},
with Hypotheses~\ref{hyp:height126},
\ref{hyp:dense128} and~\ref{hyp:pair129}.
Then Hypothesis~\ref{hyp:abs123} holds
with $D_0=B$. More precisely, for each
$N$ one can choose a single $O\in\mathcal T$
of size at most $B$ such that, for every
factor $X$ of $N$, all $\epsilon>0$ and
$B_0\ge1$ with $K_\epsilon\theta_{B_0}(X)\le B_0$,
one has
\begin{equation}\label{eq:abs130}
      h_{XM}(K_\epsilon B_0^d u)\le h_{OM}(u)+\epsilon
                            \qquad(M\ \text{arbitrary},\ u>0).
\end{equation}
Here the constants $K_\epsilon$ depend
only on $B,C,d,\epsilon$. In particular,
the same $O$ works for any prescribed
finite list of $X$, by taking $N$ to be
their product.

There is also a comparison using a single height bound.
Retain Hypothesis~\ref{hyp:height126}. Given $N$, suppose
$O,V,t$ satisfy \eqref{eq:pair129}, $t\ge2$, and $V$ gives the
stated improvement with $C\ge1$. In place of $S(O)\le B$
assume only
\[
 \theta_U(O)\le B,\qquad
 U\ge (1+B)\max(1,2d\log t)^C .
\]
Then \eqref{eq:abs130} holds with the same constants whenever
$\epsilon\ge 4\cdot2^C(1+B)/U$. This version makes no
assertion about the full size of $O$.
\end{theorem}

\begin{proof}
\proofstep{The average}
Fix $N$. For the first assertion choose $O,V,t$ by
Proposition~\ref{prop:pair129}. Then the single height bound
holds for all sufficiently large $U$ with this same triple.
We prove the comparison for one such height bound, allowing
also the second set of assumptions.
Apply Theorem~\ref{thm:layers126} to $O$ with $\gamma=1$,
omitting the size conclusion. Write $Y_i,p_i$ for the layers,
and $z_i=\theta_U(Y_i)$. Summing \eqref{eq:height126} at $U$
along the chain as in that proof gives $\mathbb E z_i\le B$.
For $R>0$ put
\[
 f_i=h_{Y_iVN}(e^R p_i t^d),\qquad
 q_i=\left(\frac{U}{1+z_i}\right)^{1/C}.
\]
We claim
\[
 \log p_i+d\log t+R f_i
 \le\mathcal E(Y_iVN)+1+d z_i+2Cd+2d(\log t)/q_i .
\]
Indeed if $q_i\ge2$, choose the largest integer $J$ with
$2^J\le q_i$. Then $2^{JC}(1+z_i)\le U$ and $2^{-J}<2/q_i$.
Use Lemma~\ref{lem:log129} in its finite-scale form, since
$h_{Y_i}(p_i)=1$. If $q_i<2$, integrate the function of
$Y_iVN$, which equals one on $(0,p_i]$, over $[1,p_i]$
and $[p_i t^d,e^R p_i t^d]$ to obtain
$\mathcal E(Y_iVN)+1\ge\log p_i+R f_i$.
The remaining $d\log t$ is covered by the last term.

By concavity of $x^{1/C}$ on the positive axis,
\[
 2d(\log t)\mathbb E(1/q_i)
 \le 2d(\log t)\left(\frac{1+B}{U}\right)^{1/C}\le1 .
\]
Averaging the claim and using \eqref{eq:avglog126},
\eqref{eq:avgprod126} and \eqref{eq:pair129} gives
\begin{align*}
 R\mathbb E f_i
 &\le\mathcal E(OVN)-\mathcal E(O)+1-d\log t+dB+2Cd+2\\
 &\le B_*+dB+2Cd+3=:A_* .
\end{align*}
The same upper bound for the mean works
if $N$ inside $f_i$ is replaced by any
factor $X$, since the functions $h$ can only
decrease.

\proofstep{Choice of the constants}
Now take $\epsilon>0$, and choose
\begin{align*}
 R&=8A_*/\epsilon, \qquad
 G=\max(1,4\cdot2^C(1+B)/\epsilon),\\
 K_\epsilon&=\max(1,4e^R G^d/\epsilon,8\cdot2^C/\epsilon).
\end{align*}
For $B_0,X$ as in the theorem set
$a=K_\epsilon B_0^d$ and $T=G B_0$.
Use Lemma~\ref{lem:linear129} for $Y_iX$
at the scale $a p_i$, with $L=e^R p_i$.
Taking the average gives
\begin{align*}
 \mathbb E h_{Y_i X}(a p_i)
   &\le \frac{e^R G^d}{K_\epsilon}
        +\frac{2A_*}{R}
        +2^C\frac{1+B}{\min(T,U)}
        +2^{C+1}\frac{\theta_T(X)}{T}
     \le\epsilon .
\end{align*}
Indeed $\theta_T(Y_i X)\le\theta_T(Y_i)+2\theta_T(X)$
and $\theta_T(Y_i)/T\le z_i/\min(T,U)$ by monotonicity
of the height below $U$ and of the height ratio above $U$.
Each term is at most $\epsilon/4$, since $T\ge G$,
$U\ge4\cdot2^C(1+B)/\epsilon$ and
$\theta_T(X)/T\le\theta_{B_0}(X)/B_0\le1/K_\epsilon$.
For arbitrary $M$ and $u>0$,
Theorem~\ref{thm:ruz124} gives
\[
  h_{XM}(a u)\le h_{Y_i M}(u)+h_{XY_i}(a p_i)
\]
because $h_{Y_i}(p_i)=1$. Averaging and using
\eqref{eq:avgprod126} gives
\[
 h_{XM}(au)\le \mathbb E h_{Y_i M}(u)+\mathbb E h_{XY_i}(a p_i)
 \le h_{OM}(u)+\epsilon,
\]
which is \eqref{eq:abs130}. There is no selection
of an exceptional index depending on $M$
or the two scales. When $S(O)\le B$, only the auxiliary scale $U$ needs
to be enlarged as $\epsilon$ decreases. The triple and the
layers can be fixed before $\epsilon$. In particular the size
requirement in Hypothesis~\ref{hyp:abs123} is supplied by
Proposition~\ref{prop:pair129}, independently of the comparison.
\end{proof}

\begin{corollary}\label{cor:finite130}
Assume all the hypotheses of
Theorem~\ref{thm:abs130}, together with
the scaling action of
\eqref{eq:flow122} and the bound
\eqref{eq:single122} with a common $A$.
Use realizing sets as in \S\ref{sec:rows127} and
the small sets of \S\ref{sec:row123}.
Assume the counting and continuity
conditions of \S\ref{sec:cover16} with
these same realizing sets and permutations of positions,
and the condition on $W_{(p+1)B}$ in
Theorem~\ref{thm:rows123}, where $B$
here denotes the fixed polytope.
Then Hypothesis~\ref{hyp:array118} holds
over $K\subseteq F$. For the Laurent conclusion assume
also the nonzero base space, common numerical functional
and ring, copy and specialization hypotheses of
Corollary~\ref{cor:model120}. Then the
resulting model over $K_1\subseteq G$
constructed with the sequence of
Theorem~\ref{thm:diag120} satisfies
\eqref{eq:lefs116} for every Laurent
block of \S\ref{sec:eval101}.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:gain121} supplies the
inequalities for the functions $h$. By
Theorem~\ref{thm:abs130} we have the
required comparison. The realization properties
are given by Theorem~\ref{thm:rows127}.
Apply Theorem~\ref{thm:rows123} and then
Corollary~\ref{cor:model120}.
\end{proof}

\paragraph{Applying the up--low property.}
In a setting of \cite[Definition~51.557]{LiuGrand}, take all
systems for $\mathcal T$. Here is the precise identification
needed to apply (UL). Use the systems of \S\ref{sec:layers126}
with the same products, restrictions, quotients and tilt, and
identify subobjects of one copy with principal ideals in the rank
metric, carrying their associated systems to $X_A$. Use
\[
 \mathrm{hull}_k(X,u)=u h_X(u),\qquad
 \mathrm{ent}_k(X)=\mathcal E(X),\qquad
 \tau_H(X,T)=\theta_T(X).
\]
Retain the scaling and monotonicity requirements of
\S\ref{sec:tower122}. Applying \cite[Lemma~38.26, (618)--(620)]{LiuGrand}
gives \eqref{eq:height126}, \eqref{eq:two122} and \eqref{eq:mult122}.
Applying \cite[Definitions~51.553 and~51.557(UL)]{LiuGrand}
gives Hypotheses~\ref{hyp:dense128} and~\ref{hyp:pair129}
with $d=2r$. Indeed take the approximation tolerance smaller
than both $\tau$ and $1-dA$ to ensure a proper approximant
in \eqref{eq:distance128}. The upper bound is exactly
\eqref{eq:up129}. For the lower bound $0<p\le\mathrm{hull}_k(X,p)$
is equivalent to $h_X(p)=1$ since $h_X\le1$. Dividing the increase
inequality by $p(t/T)^d$ gives \eqref{eq:gain129}, and increasing
the constant to at least one only restricts the tests.
Theorem~\ref{thm:abs130} therefore supplies absorption in this
common model.

For the remaining tower estimate it suffices to verify
\eqref{eq:grows122} on finite-size systems at $D=4^j$ with
$2^r$ copies of $4^{-r}$ for each $0\le r<j$. Indeed there are
$2^j-1\le D$ factors, all in $[D^{-1},D]$. Dividing by $j$ and
letting $j$ tend to infinity gives \eqref{eq:single122} with
$A=E_0\log4$, even if $b_O$ varies with $O$.

The entropy of $O$ cancels in Theorem~\ref{thm:abs130}.
This does not give the independent growth estimate
\eqref{eq:single122}. We next isolate a finite alternative
in which the tested tower depth and the available height
scale must be compatible.

\proofstep{A finite alternative for Corollary~\ref{cor:finite130}}
Retain the ring, realization, scaling, height splitting,
counting, continuity and $W_Q$ assumptions, as well as the
additional assumptions for the Laurent conclusion when needed.
In place of Hypotheses~\ref{hyp:dense128}, \ref{hyp:pair129}
and \eqref{eq:single122}, the following suffices.
Fix $B,C\ge1$, $d\ge0$ as numerical parameters of the comparison,
with $B_*$ as in Proposition~\ref{prop:pair129}.
For each requested array error $\delta>0$ and smallness $s>0$
put
\[
 \eta=\min(1/2,\delta/4),\quad (1-\eta)^m\le\eta,\quad
 q=2^k\ge m+4,\quad a=q^{-2},\quad b=s/(1+4mB),
\]
choosing positive integers $m,k$ once for these parameters.
Suppose there is $A\ge1$, independent of the system $N'$,
such that for each $N'$ one can choose $O,V,t,U$ as in the
single-height version of Theorem~\ref{thm:abs130} for $N'$,
and an integer $i\ge2$, with
\[
 U\ge\max\{8\cdot2^C(1+B)/\delta,\,8q^{i-2}/b\},
 \qquad h_{T_i}(2^{Ai})<2\eta,\qquad
 T_i=\prod_{r<i}(\psi_{a^r}O)^{q^r}.
\]
Here the comparison includes \eqref{eq:pair129} with $N'$,
and the improvement condition on $V$. No bound on $S(O)$
is imposed. A test on $U_{ki}$ of \eqref{eq:single122}
at the same argument suffices since $T_i$ divides $U_{ki}$.

\begin{proof}
Use the least thresholds $n_j$ from Theorem~\ref{thm:tower122}
for this tower, $0\le j\le i$. Fix an integer $e\ge2(A+1)$.
Then $n_i\le\lceil Ai\rceil\le e(i-1)$, so
$n_i-ei\le-e<\min(n_0,n_1-e)$ since $n_0,n_1>0$. A minimum on this finite interval occurs at
some $2\le J\le i$. The construction there with $L=J-1$
and $C_1=2^{e+1}/\eta$ now gives $\mu,V'_\ell,P'$
satisfying \eqref{eq:rich122} and $h_{OP'}(C_1\mu)\le\delta/2$.
Indeed the scale and multiplicity arguments only require
the minimum through $J$ and $m/(1-4/q)\le q$.

For $P=\psi_b P'$ we need only $\theta_1(P)\le s$.
The multiplicities $c_r$ in $P'$ vanish for $r>J-2$ and satisfy
\[
 c_r=m\sum_{\ell=0}^r4^\ell q^{r-\ell}\le2m q^r,\qquad
 \sum_r c_r a^r\le\frac{m}{(1-4a)(1-qa)}\le\frac54m,
 \qquad \sum_r c_r\le3m q^{i-2},
\]
since $q\ge8$. By scaling and the two height monotonicities,
$\theta_1(\psi_{ba^r}O)\le B\max(ba^r,1/U)$.
Iterating \eqref{eq:two122} starting at the identity gives
\[
 \theta_1(P)\le 2B\sum_r c_r(ba^r+1/U)
 \le 2mBb(5/4+3/8)\le s .
\]
Thus even the last factor need not be controlled at the
full inverse scale $1/(ba^{J-2})$.

To check uniformity put $K_*=K_{\delta/2}$ from
Theorem~\ref{thm:abs130}. As in Theorem~\ref{thm:rows123},
choose $T\ge\max(1,b)$ for $W_Q$ at ratio $1/(2K_*)$,
$B_0=T/b$ and $\sigma=1/(4K_*)$. For the same large set of
indices and every $\sigma$-small set, its product system
$N=XY$ there has $\theta_T(N)\le T/K_*$. Now take
$N'=\psi_{1/b}N$, so $K_*\theta_{B_0}(N')\le B_0$.
The finite comparison at error $\delta/2$ gives
\[
 h_{NP}(K_* B_0^d C_1\mu)=h_{N'P'}(K_* B_0^d C_1\mu)
 \le h_{OP'}(C_1\mu)+\delta/2\le\delta .
\]
Use $V_\ell=\psi_b V'_\ell$ in the array construction of
Theorem~\ref{thm:rows123}. Both $e$ and $K_* B_0^d C_1$
were fixed before the index and the small set. This proves
Hypothesis~\ref{hyp:array118}, and the Laurent implication
is unchanged.
\end{proof}

\begin{remark}[Counting and continuity]
No example of the hypotheses of Corollary~\ref{cor:finite130} is
constructed in this paper in which the counting and continuity
conditions of \S\ref{sec:cover16} hold simultaneously for a polytope
system with the numerical functional $N_0$ of (I4). So
Corollary~\ref{cor:finite130} does not verify
Hypothesis~\ref{hyp:growth40} here. Neither Theorem~A nor
Theorem~B uses this corollary (Table~\ref{tab:deps}).
\end{remark}

\section{Constants, specializations and placements}\label{sec:grp37}

\sectionopening{In this section, we reduce the growth bound \eqref{eq:single122}, used in Corollary~\ref{cor:finite130}, to two local comparisons at two placements of the kernel. Subsection~\ref{sec:thresh131} shows that a test at a single scale suffices (Proposition~\ref{prop:threshold131}) and writes it, for cyclic modules, as a bound on a principal ideal of $K$ (Corollary~\ref{cor:relation131}). Subsection~\ref{sec:neutral132} obtains such an ideal as a limit of ideals of small height (Proposition~\ref{prop:neutral132}). Subsection~\ref{sec:windows133} states the summation rule for losses under reductions (Lemma~\ref{lem:windows133}) and computes the weights of logarithmic intervals of primes (Proposition~\ref{prop:prime133}). Subsection~\ref{sec:legs134} combines two successive families of reductions (Theorem~\ref{thm:legs134}, Corollary~\ref{cor:tower134}). Subsections~\ref{sec:select135} and~\ref{sec:lift136} give sufficient conditions for the first local estimate \eqref{eq:first134} (Proposition~\ref{prop:first136}), and Subsection~\ref{sec:factors137} reduces the second one to estimates on the individual factors (Theorem~\ref{thm:count137}). These factors are studied in Section~\ref{sec:grp38}.}

\subsection{A single scale and a constant submodule}
\label{sec:thresh131}

\sectionopening{In this subsection, we refine the use of \eqref{eq:single122} in Corollary~\ref{cor:finite130}. First, it suffices to work at a prescribed small positive error and to test a single scale (Proposition~\ref{prop:threshold131}). Second, for a cyclic representative this test is a bound on a principal ideal defined over $K$ (Lemma~\ref{lem:relation131}, Corollary~\ref{cor:relation131}). The bounds \eqref{eq:small131} are obtained in Subsections~\ref{sec:neutral132}--\ref{sec:factors137}.}

\begin{proposition}\label{prop:threshold131}
In Corollaries~\ref{cor:single122}
and~\ref{cor:finite130}, instead of
\eqref{eq:single122} it suffices to assume
the following estimate. For every
$0<\eta\le1/2$ there is a number $A_\eta\ge0$
such that for every $O\in\mathcal T$ of
finite size, on an unbounded set of
positive integers $j$ one has
\begin{equation}\label{eq:threshold131}
 h_{U_j}(u_j)<2\eta,\qquad
 u_j\ge1,\qquad
 \limsup\frac{\log u_j}{j}\le A_\eta ,
 \qquad U_j=\prod_{r<j}(\psi_{4^{-r}}O)^{2^r}.
\end{equation}
The superior limit is on that set.
Both the set and the scales can depend on $O$.
\end{proposition}

\begin{proof}
For $\delta$ choose $\eta,m,k$ as in
Theorem~\ref{thm:tower122} and
Corollary~\ref{cor:single122}. Use the
tower $T_i$ of that corollary. For
$i=\lfloor j/k\rfloor$, $T_i$ divides
$U_j$. Therefore $h_{T_i}(u_j)<2\eta$
and the least threshold $n_i$ of the
proof of Theorem~\ref{thm:tower122}
satisfies
\[
               n_i\le\lceil\log u_j/\log2\rceil .
\]
Choose an integer $e>k A_\eta/\log2$.
Then $n_i-ei$ tends to $-\infty$ on
these indices, giving the required
new minimum. The rest of the proof is
unchanged. For Corollary~\ref{cor:finite130}
it is enough even to impose this test
on the $O$ of size at most $B$ occurring
in Theorem~\ref{thm:abs130}.
\end{proof}

We record an exact interpretation for
cyclic modules. For a proper principal
right ideal $A=eF$ use $X_A=(1-e)K$ as
above, and write $R=1-\dim_F A$.
For a principal right ideal $C$ of $K$
write $CF$ for the ideal it generates
in $F$. Its $F$-dimension is $\dim_K C$
since an idempotent of $K$ has the same
rank in $F$. For an ideal $D$ write
\[
 \operatorname{exc}(D,A)=\dim_F(D/(D\cap A)).
\]

\begin{lemma}\label{lem:relation131}
For $u>0$,
\begin{equation}\label{eq:relation131}
 h_{X_A}(u)=\frac1R
   \min_C\left(\operatorname{exc}(CF,A)
                   +\frac{1-\dim_K C}{u}\right).
\end{equation}
The minimum is taken over the principal
right ideals of $K$.
\end{lemma}
\begin{proof}
Use \eqref{eq:form125} for the single
generator $1-e$. Since the projection
$1-e$ has kernel $A$,
\[
 \dim_F((1-e)CF)=\dim_F(CF)-\dim_F(CF\cap A)
                =\operatorname{exc}(CF,A).
\]
Divide by $uR$ and use
Proposition~\ref{prop:min125}.
\end{proof}

\begin{corollary}\label{cor:relation131}
Suppose a principal ideal $C\subseteq K$
satisfies
\begin{equation}\label{eq:small131}
   1-\dim_K C\le\nu R,\qquad
   \operatorname{exc}(CF,A)\le\varepsilon R
\end{equation}
with $\nu\ge1$, $\varepsilon\ge0$.
Then
\begin{equation}\label{eq:entropy131}
 h_{X_A}(u)\le\varepsilon+\nu/u,\qquad
 \mathcal E(X_A)\le1+\log\nu+\varepsilon\log(1/R).
\end{equation}
Conversely if $h_{X_A}(u)\le\varepsilon$
there is a $C$ satisfying \eqref{eq:small131}
with $\nu=\max(1,u\varepsilon)$.
\end{corollary}
\begin{proof}
Use Lemma~\ref{lem:relation131} for both
assertions concerning $C$. Taking $C=0$
also gives $h_{X_A}(u)\le1/(Ru)$.
When $\nu\le1/R$ we have
\[
 \mathcal E(X_A)+1\le
 \int_1^\nu\frac{du}{u}
 +\int_\nu^{1/R}(\varepsilon+\nu/u)\frac{du}{u}
 +\int_{1/R}^\infty\frac{1}{Ru}\frac{du}{u}.
\]
Subtract one to obtain
\[
 \mathcal E(X_A)\le\log\nu+
             \varepsilon\log(1/(R\nu))+1-\nu R .
\]
For $\nu\ge1/R$, integrating
$\min(1,1/(Ru))$ gives
$\mathcal E(X_A)\le\log(1/R)$.
\end{proof}

\subsubsection{The configuration of factors}
At index $j\ge1$ put
\[
           m=2^j,\qquad D=4^{j-1},\qquad
           Z_j=\psi_D U_j
           =\prod_{r=0}^{j-1}(\psi_{4^{j-1-r}}O)^{2^r}.
\]
Thus $Z_j$ has $\sum_{r=0}^{j-1}2^r=m-1$ factors, with scales
$4^{j-1-r}\in[1,D]$ for $0\le r<j$, and $h_{U_j}=h_{Z_j}$.

Take $O\sim X_{A_0}$ by Theorem~\ref{thm:rows127}
and put $\rho=1-\dim_F A_0>0$. Every $\psi_t X_{A_0}$
has an equivalent cyclic representative of this same
support rank, even when the scaling is defined only on
systems. To see this, set
\[
 \Lambda(D)=\lim_{u\to\infty}u h_D(u)=\ell(D)/r_D
\]
as proved in Theorem~\ref{thm:rows127}.
The invariant $\Lambda$ is unchanged by equivalence and by
scaling. In particular $\rho\Lambda(O)=\ell(X_{A_0})\le1$.

Choose a full-rank representative $W$ equivalent to
$\psi_t X_{A_0}$, and multiply it in independent copies
by $pK$ for an idempotent $p\in K$ of rank $\rho$.
The resulting module $D$ is still equivalent by
Lemma~\ref{lem:equiv127}, has support rank $\rho$, and
has $\ell(D)=\rho\Lambda(O)\le1$. Thus $D$ is cyclic.
Indeed its finite row presentation has a closed kernel,
hence a summand by Lemma~\ref{lem:closed125} and regularity.
Decompose a complement into idempotent modules as in
Lemma~\ref{lem:split39}. Their total rank is at most one,
so they are isomorphic to orthogonal idempotent modules
whose sum is cyclic, as in Theorem~\ref{thm:rows127}.
If $D=zK$ and $zwz=z$, left multiplication by $w$
identifies it with $(wz)K$ of the same support rank,
with inverse given by $z$. This proves the claim.
It concerns the functions only and does not prescribe the
arithmetic placement of the new idempotent.

Equivalence is preserved by scaling since in
\eqref{eq:equiv127} we can test against $\psi_{1/t}M$.
Thus $Z_j\sim X_{A_j}$
for some $A_j$ with
\begin{equation}\label{eq:rank131}
            R_j=1-\dim_F A_j=\rho^{m-1}.
\end{equation}
Indeed take the product of the generating
idempotents of the cyclic factors in
disjoint copies. They commute, and their
product is an idempotent of the indicated
rank.

Suppose that for each fixed $\eta$ of
Proposition~\ref{prop:threshold131}
we can get \eqref{eq:small131} for
$A_j,R_j$ along an unbounded set of $j$
with $\varepsilon_j\le\eta$ and
$\limsup j^{-1}\log\nu_j\le A_\eta$
uniform in the sense of that proposition.
Use $u_j=2\nu_j/\eta$. Then
$h_{U_j}(u_j)\le3\eta/2<2\eta$, proving
\eqref{eq:threshold131}.

\proofstep{Matching a finite height scale}
For the finite alternative following Corollary~\ref{cor:finite130},
keep its $q=2^k,b,U$ and its single-height comparison hypotheses.
Write $\eta$ for its threshold parameter. It suffices, for the
same $O$ and $U$, to have one $j\ge2k$ satisfying
\[
 i=\lfloor j/k\rfloor,\qquad
 U\ge 8q^{i-2}/b,\qquad
 \varepsilon_j\le\eta,\qquad
 \log_2(2\nu_j/\eta)\le H j
\]
with \eqref{eq:small131} for $A_j,R_j$, where $H>0$ is uniform
over the systems $N'$ at fixed $\delta,s$. Indeed
$j<k(i+1)\le3ki/2$. With $A=\max(1,3kH/2)$ the tower
$T_i$ divides $U_j$, since the factors at positions $kr$,
$0\le r<i$, have multiplicities $2^{kr}=q^r$.
Consequently
\[
 h_{T_i}(2^{Ai})\le h_{U_j}(2\nu_j/\eta)\le3\eta/2<2\eta .
\]
A bound on a subsequence for fixed $O$ alone does not locate
a successful $j$ within the range allowed by a given $U$.

For the stronger \eqref{eq:single122} it
suffices to take $\varepsilon_j=O_O(1/m)$,
since $\varepsilon_j\log(1/R_j)$ stays
bounded for fixed $O$. For example, for
fixed nonnegative exponents $c,d_1$ let
\[
                    L=m^{5+c}D^{d_1}.
\]
Bounds \eqref{eq:small131} with
$\nu_j=2L^{379}$, $\varepsilon_j=14/m$
give
\begin{equation}\label{eq:exponent131}
 \liminf_{j\to\infty}\frac{\mathcal E(U_j)}j
      \le379(5+c+2d_1)\log2 .
\end{equation}
Only $c,d_1$ have to be uniform in $O$.
The index where the estimates begin and
the term $14\log(1/\rho)$ need not be
uniform. The exponent $d_1$ in this count
may differ from $d$ of \eqref{eq:gain129}.

\subsection{Passing from small height to constants}
\label{sec:neutral132}

\sectionopening{In this subsection, we give a criterion for \eqref{eq:small131} using a second ring and two placements of the original kernel (Proposition~\ref{prop:neutral132}). For \eqref{eq:threshold131} one can minimize a single functional at a given scale; there is no need to extract a submodule optimizing two separate bounds. The minimization is Lemma~\ref{lem:neutral132}, and Lemma~\ref{lem:flow132} constructs the function $\tau$ it uses. The rank metric \eqref{eq:triangle132}--\eqref{eq:meet132} and Proposition~\ref{prop:neutral132} are used in Subsections~\ref{sec:windows133}--\ref{sec:factors137}.}

\subsubsection{The rank metric on ideals}
For any regular ring $T$ with rank as in
\S\ref{sec:lifts} let $\mathcal L(T)$ be
the lattice of principal right ideals,
$r(P)=\dim_T P$ and
\[
 \partial(P,Q)=r(P)-r(P\cap Q),\qquad
 \Delta(P,Q)=\partial(P,Q)+\partial(Q,P).
\]
We use $\partial$ also for the excess
of ideals of $F$ defined in
\S\ref{sec:thresh131}. These functions
satisfy
\begin{equation}\label{eq:triangle132}
       \partial(P,Q)\le\partial(P,R)+\partial(R,Q).
\end{equation}
Indeed restrict first to $P\cap R$
and pass to the quotient by $Q$.
Consequently $\Delta$ is a metric by
faithfulness, and for $P,Q,P',Q'\in\mathcal L(T)$
\[
 |r(P)-r(Q)|\le\Delta(P,Q),\qquad
 |\partial(P,Q)-\partial(P',Q')|\le\Delta(P,P')+\Delta(Q,Q').
\]

For $P,Q,S\in\mathcal L(T)$,
\[
 \Delta(P\cap S,Q\cap S)\le\Delta(P,Q),\qquad
 \Delta(P+S,Q+S)\le\Delta(P,Q).
\]
For the first, map the corresponding quotient into
$P/(P\cap Q)$ for each directed term.
For the second, map $P$ to the quotient by
the enlarged denominator. In particular
for a finite family
\begin{equation}\label{eq:meet132}
 \Delta\left(\bigcap_i P_i,\bigcap_i Q_i\right)
                      \le\sum_i\Delta(P_i,Q_i),\qquad
 1-r\left(\bigcap_i P_i\right)\le\sum_i(1-r(P_i)).
\end{equation}
The second bound follows by taking each
$Q_i=T$.

If $T$ is complete then so is
this metric. In a Cauchy sequence take a
subsequence with summable successive
distances, apply Lemma~\ref{lem:summand125}
over $T$ in rank one, and use
$\Delta(eT,fT)\le2\rho(e-f)$.
For this inequality, modulo $fT$ the
image of $eT$ is contained in the image
of $(e-f)T$, and one can interchange $e,f$.

A unital rank-preserving embedding of
regular rings acts on this lattice by
extending ideals. It preserves ranks and
finite sums. It preserves intersections
because the image of the intersection is
contained in the intersection of the images,
and the dimension formula for the sum
gives equal ranks. In particular these
maps are isometries for $\Delta$.

\subsubsection{A limiting minimization}
Take a complete regular ring $L$ with
rank, and a unital rank-preserving embedding
$\iota:K\to L$. Use the same notation for
the induced map of lattices. Suppose a
nonnegative function $\tau$ on $\mathcal L(L)$
is lower semicontinuous, has zero set
$\iota(\mathcal L(K))$, and satisfies
\begin{equation}\label{eq:sub132}
 \tau(P+Q),\ \tau(P\cap Q)\le\tau(P)+\tau(Q).
\end{equation}
A function $c$ on this lattice is called
submodular if
$c(P+Q)+c(P\cap Q)\le c(P)+c(Q)$.

\begin{lemma}\label{lem:neutral132}
For every nonnegative continuous
submodular function $c$ there exists
$C\in\mathcal L(K)$ with
\begin{equation}\label{eq:neutral132}
       c(\iota C)=
       \lim_{t\downarrow0}\inf_{\tau(P)\le t} c(P).
\end{equation}
The convergence is uniform on any family of such functions
that admits a finite net of every positive radius in the
supremum norm, with centers in the family.
\end{lemma}
\begin{proof}
Call the limit $a$. It is finite since
we can take $P=\iota(0)$.
For each $t>0$ consider the nonempty set
\[
          \mathcal B_t=\{P:\tau(P)\le t,\ c(P)\le a+t\}
\]
and set $s=\lim_{t\downarrow0}\inf_{P\in\mathcal B_t}r(P)$.
Take $P_j\in\mathcal B_{1/j}$ approaching
this latter infimum to within $1/j$. Then
$r(P_j)\to s$ and $c(P_j)\to a$.
For $i,j$ large,
$\tau(P_i+P_j),\tau(P_i\cap P_j)\le1/i+1/j$ by \eqref{eq:sub132}.
Hence
\[
 c(P_i+P_j),\ c(P_i\cap P_j)\ge a-o(1)\qquad(\min(i,j)\to\infty).
\]
By submodularity each is also at most
$a+o(1)$. In particular, for every fixed
$t>0$ the intersection belongs to
$\mathcal B_t$ when both indices are
sufficiently large. It follows that
\[
        \liminf_{i,j\to\infty} r(P_i\cap P_j)\ge s ,
\]
so
\[
 \Delta(P_i,P_j)=r(P_i)+r(P_j)-2r(P_i\cap P_j)\longrightarrow0 .
\]
The limit exists
by completeness and has $\tau=0$ by lower
semicontinuity, and $c$ takes the value $a$
on it by continuity. This gives \eqref{eq:neutral132}.

For uniformity write $m_t(c)=\inf_{\tau(P)\le t}c(P)$,
including $t=0$. Both $m_0$ and $m_t$ change by at most
$\xi$ when $c$ changes by at most $\xi$ uniformly.
For a finite $\xi$-net choose one positive $t_0$ so that
$m_0-m_t\le\xi$ at every center for $0<t\le t_0$.
Thus $0\le m_0(c)-m_t(c)\le3\xi$ throughout the family.
This uses no compactness of the ideal lattice.
\end{proof}

\begin{lemma}\label{lem:flow132}
Suppose $H$ is a nonnegative extended-real
height on $\mathcal L(L)$, lower semicontinuous,
vanishing precisely on the image of the
constants and satisfying \eqref{eq:sub132}
with $H$ in place of $\tau$. Then
\begin{equation}\label{eq:height132}
        \tau(P)=\inf_Q\big(H(Q)+\Delta(P,Q)\big)
\end{equation}
has the required properties. Moreover, let
$\phi_x$ for $x\le0$ be isometries on a
sublattice $\mathcal D\subseteq\mathcal L(L)$
and suppose each $Z\in\mathcal D$ is a
limit of $Q\in\mathcal D$ of finite height
with $H(\phi_x Q)\le e^x H(Q)$ for $x\le0$.
Then
\begin{equation}\label{eq:decay132}
                     \tau(\phi_x Z)\longrightarrow0
                                  \qquad(x\to-\infty).
\end{equation}
\end{lemma}

\begin{proof}
The infimum is finite by taking $Q=0$,
and is $1$-Lipschitz by the triangle
inequality. If it is zero, a sequence
approaching the infimum converges to $P$
with heights tending to zero. Thus $H(P)=0$.
The converse follows by taking $Q=P$.
Use the sum or intersection of competing
ideals for two arguments, then the height
inequality and the contractions proved
above, to get \eqref{eq:sub132}. Finally
\[
       \tau(\phi_x Z)\le e^x H(Q)+\Delta(Z,Q).
\]
For each such $Q$,
$\limsup_{x\to-\infty}\tau(\phi_x Z)\le\Delta(Z,Q)$.
Let $Q$ tend to $Z$.
\end{proof}

\subsubsection{A comparison at one scale}
Let $D$ be another regular ring with rank,
$\gamma:\mathcal L(L)\to\mathcal L(D)$ a
rank-preserving lattice embedding and
$B'\in\mathcal L(D)$. Assume for the original
proper principal ideal $A$ of $F$ that
\begin{equation}\label{eq:match132}
       \partial(\gamma(\iota C),B')=
           \operatorname{exc}(CF,A)\qquad(C\in\mathcal L(K)).
\end{equation}
For example, this follows if the two ideals
on the left are the respective images of
$CF,A$ by the same rank-preserving lattice
embedding.
\begin{proposition}\label{prop:neutral132}
Suppose $R=1-\dim_F A$ and there is a
sequence $Z_i\in\mathcal L(L)$ with
$\tau(Z_i)\to0$ and
\[
  \limsup_i(1-r(Z_i))\le\nu R,\qquad
  \limsup_i\partial(\gamma Z_i,B')\le\varepsilon R .
\]
Then
\begin{equation}\label{eq:gain132}
                 h_{X_A}(u)\le\varepsilon+\nu/u
                           \qquad(u>0).
\end{equation}
In particular if $\nu\ge1$ then the
entropy bound of \eqref{eq:entropy131}
holds with the same parameters.

More generally fix $A$ and a nonempty collection of pairs
$(\gamma,B')$ satisfying \eqref{eq:match132}. Suppose the
functions $P\mapsto\partial(\gamma P,B')$ admit finite
nets as in Lemma~\ref{lem:neutral132}. This holds in
particular for one fixed pair. For every $\xi>0$ there is
$t_0>0$ such that whenever $\tau(P)\le t_0$,
\[
 R h_{X_A}(u)\le \frac{1-r(P)}u+\partial(\gamma P,B')+\xi R
 \qquad (u\ge1)
\]
simultaneously for all the pairs. Consequently the sequence
criterion also works with pairs varying in this collection.
\end{proposition}
\begin{proof}
Use the family
\[
 c_{v,\gamma,B'}(P)=v(1-r(P))+\partial(\gamma P,B'),
 \qquad 0\le v\le1 .
\]
These functions are continuous by the metric inequalities
and the isometry of $\gamma$. They are submodular because
rank is modular and the sum of the intersections with $B'$
lies in the intersection of the sum with $B'$.
Their dependence on $v$ is $1$-Lipschitz in supremum norm,
so a finite mesh in $[0,1]$ together with the assumed nets
gives finite nets for the entire family.
For $v=1/u$, $u\ge1$, the minimum on $\tau=0$ is exactly
$R h_{X_A}(u)$ by \eqref{eq:match132} and
Lemma~\ref{lem:relation131}. Choose $t_0$ by the uniform
assertion of Lemma~\ref{lem:neutral132} with error $\xi R$.
Evaluating at $P$ proves the displayed estimate.

Apply it to $Z_i$ for all sufficiently large $i$, take
upper limits and let $\xi$ decrease to zero. This proves
\eqref{eq:gain132} for $u\ge1$. In particular
$1=h_{X_A}(1)\le\varepsilon+\nu$, so it also holds below
one since $\nu\ge0$. The integration in
Corollary~\ref{cor:relation131} uses only this bound and
$h_{X_A}(u)\le\min(1,1/(Ru))$. The minimizing constant
ideal may still depend on $u$.

For example, with $\gamma$ fixed, a family of targets $B'$
having finite nets for $\Delta$ gives the required nets by
\eqref{eq:triangle132}. In general agreement on constants
alone supplies no estimate here for the differences of the
functions away from constants. The threshold $t_0$ may
depend on $A$, $R$ and the family. In the application to
\eqref{eq:rank131} one must therefore fix the tower index
before passing to the small-height limit.
\end{proof}

\subsection{Summing losses under specialization}
\label{sec:windows133}

\sectionopening{In this subsection, we keep the notation of Subsection~\ref{sec:neutral132} and give precise hypotheses on specializations of $\mathcal L(D)$: the loss \eqref{eq:loss133} and the summation rule \eqref{eq:lossbound133}. They allow the comparison by two successive families of reductions in Subsection~\ref{sec:legs134}. We prove the intersection rule for separated reductions (Lemma~\ref{lem:windows133}) and compute the weights of logarithmic intervals of primes (Proposition~\ref{prop:prime133}).}

Suppose a reduction $s$ takes ideals to
ideals in a ranked regular ring depending
on $s$, preserves order and rank, and has
weight $w_s>0$. It need not preserve
all intersections. Write
\[
 L_s(P,Q)=\partial(P,Q)-\partial(sP,sQ).
\]
Since $s(P\cap Q)\subseteq sP\cap sQ$,
\begin{equation}\label{eq:loss133}
 L_s(P,Q)=r(sP\cap sQ)-r(P\cap Q)\ge0 .
\end{equation}
We use the letter $r$ also for ranks at
the target of a reduction.

Assume a
nonnegative extended-real height $H_D$,
with $H_D(\gamma Z)=0$ for all
$Z\in\mathcal L(L)$. Suppose some families
of reductions are declared disjoint, with
every singleton allowed, and for every
finite disjoint family $\mathcal V$
we have
\begin{equation}\label{eq:lossbound133}
 \sum_{s\in\mathcal V}w_s L_s(\gamma Z,Q)
                       \le H_D(Q)
\end{equation}
for all $Z$ and all $Q$ of finite height.
In particular $s\gamma$ is a lattice
embedding for every reduction.
Indeed in \eqref{eq:loss133} the loss for
two such ideals is zero, so intersections
are preserved by rank and inclusion, and
the dimension formula gives the same for
sums. Rank preservation and faithfulness
give injectivity.

Here is a useful reduction of
\eqref{eq:lossbound133} to an estimate on
the image of one map. For $W=P\oplus Q$
inside $D^2$, put $f(x,y)=x-y$. Suppose
the reductions on these modules give
$sW=sP\oplus sQ$ and we have a nonnegative
height $H_2$ on submodules, with
$H_2(P\oplus Q)\le H_D(P)+H_D(Q)$.
Suppose the image inequality is
\begin{align}
 \sum_{s\in\mathcal V} w_s
     \big(r(fW)-r(f_s(sW))\big)
 &\le H_2(W)-H_2(W\cap\ker f)-H_D(fW),
                                     \label{eq:map133}
\end{align}
where $f_s$ is the difference in the target.
Then \eqref{eq:lossbound133} follows.
Indeed $fW=P+Q$ and $f_s(sW)=sP+sQ$.
Rank additivity gives
$r(fW)-r(f_s(sW))=L_s(P,Q)$.
Take $P=\gamma Z$ and discard the two
subtracted heights. Thus only a one-sided
height inequality is needed. We retain
\eqref{eq:lossbound133} as the hypothesis
in the general statement.

\subsubsection{Separated reductions}
Suppose for large $M$ and real $x$ we
have a reduction $s_{M,x}$ with
\begin{equation}\label{eq:degree133}
             w_{M,x}\ge c_0 M^{-16},
                         \qquad c_0>0 .
\end{equation}
Suppose that at fixed $M$ the family
$\{s_{M,x_i}:1\le i\le J\}$ is disjoint whenever
$x_1,\ldots,x_J\in\R$ and $|x_i-x_l|\ge1$ for $i\ne l$. The exponent $16$
corresponds to a lower bound proportional
to the square of the width when the width
is $M^{-8}$.

\begin{lemma}\label{lem:windows133}
Write $n(M)=\lfloor M^{18}\rfloor$.
For all sufficiently large $M$, suppose
$x_1,\ldots,x_{n(M)}$ are separated as
above, $H_D(Q)\le M a$ with $a\ge0$, and
$Z_1,\ldots,Z_{n(M)}\in\mathcal L(L)$ satisfy
\[
     \partial(s_{M,x_i}\gamma Z_i,s_{M,x_i}Q)\le b
                     \qquad(1\le i\le n(M)).
\]
Then
\begin{equation}\label{eq:zeros133}
      \partial\left(\gamma\Big(\bigcap_i Z_i\Big),Q\right)
                                  \le b+a .
\end{equation}
More generally take any finite nonempty disjoint family
with weights $w_i$, local bounds $b_i$ and finite $H_D(Q)$.
Writing $P=\gamma(\bigcap_i Z_i)$ and $d=\partial(P,Q)$, one has
\[
 \sum_i w_i(d-b_i)_+\le H_D(Q),\qquad
 d\le\min_{\varnothing\ne I}
       \frac{H_D(Q)+\sum_{i\in I}w_i b_i}{\sum_{i\in I}w_i},
\]
where $x_+=\max(x,0)$ and $I$ ranges over subsets of the
index set. It suffices to minimize over initial segments
after ordering the $b_i$ increasingly.
\end{lemma}
\begin{proof}
For every index the same $P$ satisfies
$\partial(s_iP,s_iQ)\le b_i$ by order preservation.
Thus $L_{s_i}(P,Q)\ge(d-b_i)_+$ by \eqref{eq:loss133}.
Apply \eqref{eq:lossbound133} once to this common pair.
The positive-part sum is the maximum of
$\sum_{i\in I}w_i(d-b_i)$ over all subsets, including the
empty set. For each proposed value of $d$, a maximizing
subset consists of the indices with $b_i<d$, hence is an
initial segment in the stated order. This proves both the
ratio bound and the reduction to initial segments, even
when $H_D(Q)=0$. No disjointness assumption on subfamilies
is needed. One may also average the positive-part inequalities
over different disjoint subfamilies of a fixed finite list,
always using the intersection over the whole list. This
replaces each $w_i$ by $w_i$ times its inclusion probability,
without multiplying the height bound by the number of families.

For $b_i=b$ use the whole separated family. For large $M$,
\[
 \sum_i w_{M,x_i}\ge c_0M^{-16}\lfloor M^{18}\rfloor
                 \ge c_0M^2/2\ge M .
\]
Division gives the claim.
\end{proof}

\subsubsection{The weight in a logarithmic interval of primes}
We check the normalization for number
fields. Let $k$ be a fixed number field.
Count pairs $(p,\alpha)$ where $p$ is
a rational prime and
$\alpha:k\hookrightarrow\Q_p$ is an
embedding. Write $E_*>0$ for a fixed
normalizing constant. For $\theta>0$
and $x\in\R$ fixed, define
\begin{equation}\label{eq:prime133}
 w(\theta,x)=
 \lim_{Y\to\infty}\frac{\theta e^x}{Y E_*}
    \sum_{\substack{(p,\alpha)\\
                Y e^{-x-\theta}\le p<Y e^{-x}}}\log p .
\end{equation}

\begin{proposition}\label{prop:prime133}
The limit exists and
\[
                  w(\theta,x)=\frac{\theta(1-e^{-\theta})}{E_*}.
\]
Consequently \eqref{eq:degree133} holds
with $c_0=1/(2E_*)$ for this choice of
weights at $\theta=M^{-8}$, $M$ large.
For $\theta=M^{-8}$ and $|x-x'|\ge1$ the intervals
$[Ye^{-x-\theta},Ye^{-x})$ and $[Ye^{-x'-\theta},Ye^{-x'})$
are disjoint.
At fixed width the convergence in \eqref{eq:prime133}
is uniform over $x$ with $Ye^{-x}\ge W(Y)$ for any
$W(Y)\to\infty$.
\end{proposition}

\begin{proof}
\proofstep{The prime ideal theorem}
We use Landau's prime ideal theorem in
the form of \cite[Theorem~5.3.3, pp.~21--22]{PIT133}.
Let $\pi_k(y)$ count the nonzero prime ideals of norm at most $y$
and $\vartheta_k(y)$ sum the logarithms of their norms. Then
$\pi_k(y)\sim\operatorname{Li}(y)\sim y/\log y$,
where the second equivalence follows by comparing derivatives
as $y\to\infty$. For fixed $0<\delta<1$,
\[
 (1-\delta)\log y\,\big(\pi_k(y)-\pi_k(y^{1-\delta})\big)
 \le\vartheta_k(y)\le(\log y)\pi_k(y).
\]
Letting $\delta$ decrease to zero after $y\to\infty$
gives $\vartheta_k(y)\sim y$.

\proofstep{Ideals of norm $p$ and embeddings}
For clarity, we check the passage to
the pairs in \eqref{eq:prime133}.
Write $b=[k:\Q]$ and take an integral
primitive element $\beta$ with monic
minimal polynomial $f$. Here one can
use any rational basis made integral by
clearing denominators in the monic
equations for its elements. There are
$b$ distinct embeddings into $\C$,
as is seen by adjoining the basis elements
successively and counting all roots of
the separable minimal polynomials at
each step.
An integral linear combination outside
the finitely many hyperplanes of coincident
images has degree $b$. Such a combination
exists, for example by testing coefficient
vectors $(1,n,\ldots,n^{b-1})$, since a
nonzero polynomial has finitely many roots.

The order $\mathbb Z[\beta]$ has finite index
in the integer ring $\mathcal O_k$. Indeed
the traces of $z\beta^i$ for $z\in\mathcal O_k$
are rational integers. This follows because
the conjugates are integral and the sum
is rational. Sums and products of integral
elements are integral by using the finite
$\mathbb Z$-module generated by the bounded
powers of the elements and the characteristic
polynomial of multiplication. The matrix
of traces of $\beta^{i+j}$ for $0\le i,j<b$
has determinant the square of a nonzero
Vandermonde determinant. Solving for the
coefficients of $z$ bounds their denominators
by its absolute determinant.

Outside the finite set of primes dividing
this determinant or the index we thus have
\[
     \mathcal O_k/p\mathcal O_k\simeq
            \mathbb F_p[T]/(\overline f),
\]
since the index is invertible modulo $p$.
The reduction of $f$ is square free by
the discriminant. The ideals of norm $p$
correspond to its roots in $\mathbb F_p$.
Each lifts uniquely to a root in
$\mathbb Z_p$, since at step $l\ge1$
one must add $c p^l$ to the root modulo
$p^l$ and the nonzero derivative determines
$c$ modulo $p$. The compatible residues
give the root by completeness. Conversely
every root in $\Q_p$ is integral by
monicity. Evaluation at such roots
corresponds exactly to the embeddings
in \eqref{eq:prime133}.

\proofstep{Ideals of higher degree}
The primes of higher residue degree and
norm at most $y$ lie above $p\le\sqrt y$
and there are at most $b$ primes over
each such $p$. Indeed every nonzero prime
ideal contains a nonzero integer by the
constant term of the minimal polynomial
of a nonzero member. The distinct residue
fields over $p$ are simultaneous quotients
of $\mathcal O_k/p\mathcal O_k$ by the
Chinese remainder theorem, and this algebra
has dimension $b$ since $\mathcal O_k$
is a lattice of rank $b$. Therefore
the contribution from higher residue degrees is at most
$b\sqrt y\log y=o(y)$. Finitely many excluded
primes give bounded contributions.

We have proved
\[
             \sum_{(p,\alpha),\ p<y}\log p=y+o(y).
\]
Changing inclusion of an endpoint changes the sum by at
most $b\log y$ for $y\ge2$. Write the sum with strict
upper endpoint as $y(1+E(y))$. For $z=Ye^{-x}$ the
normalized interval sum in \eqref{eq:prime133} is exactly
\[
 \frac{\theta}{E_*}\big(1-e^{-\theta}
              +E(z)-e^{-\theta}E(ze^{-\theta})\big).
\]
The error is bounded by
$2\theta\sup_{y\ge W(Y)e^{-\theta}}|E(y)|/E_*$
when $z\ge W(Y)$. This tends to zero for fixed $\theta$,
proving both assertions. Since
$1-e^{-\theta}\ge\theta e^{-\theta}\ge\theta/2$
for $0<\theta\le1/2$, the lower bound
follows, and disjointness is immediate
on taking logarithms.
\end{proof}

In the applications $M,x$ are fixed while $Y$ tends to
infinity. Thus the limit also gives this
weight along any ultrafilter with $Y$
tending to infinity. No prime ideal
theorem for intervals shrinking with $Y$
has been used. This calculation supplies
the weights. The construction of reductions
with the required height inequality and
local comparisons is a separate issue.

\subsection{Two successive specializations}
\label{sec:legs134}

\sectionopening{In this subsection, we turn the local estimates into a bound of the form \eqref{eq:gain132} (Theorem~\ref{thm:legs134}), using Proposition~\ref{prop:neutral132} and the summation rule of Subsection~\ref{sec:windows133}. We specify which estimates must come from the arithmetic construction and the exact order of the shifts. For the rescaled products of Subsection~\ref{sec:thresh131} this gives Corollary~\ref{cor:tower134}. The local estimates \eqref{eq:first134} and \eqref{eq:second134} are studied in Subsections~\ref{sec:select135}--\ref{sec:factors137}.}

\subsubsection{The two placements}
Let $\tau,L,\iota,D,\gamma$ be as in
\S\ref{sec:neutral132}. Let $\mathcal D$
be a sublattice of $\mathcal L(L)$ containing
the full ideal $L$, with
rank-preserving lattice maps $\phi_{-n}$
to itself for nonnegative integers $n$,
satisfying
\[
     \phi_0=1,\qquad
     \phi_{-n}\phi_{-k}=\phi_{-n-k},\qquad
     \lim_{n\to\infty}\tau(\phi_{-n}Z)=0
                               \quad (Z\in\mathcal D).
\]
The last condition follows, for example,
from Lemma~\ref{lem:flow132}.
Use the reductions, disjointness, height and
weight inequalities of \S\ref{sec:windows133}.
For the proper kernel $A\in\mathcal L(F)$
let $B,B'\in\mathcal L(D)$ be given, with
$B'$ satisfying \eqref{eq:match132}. Let
$\beta:\mathcal D\to\mathcal L(D)$
preserve order and rank. Assume
\begin{equation}\label{eq:exchange134}
             \partial(\beta Z,B')\le\partial(\gamma Z,B)
                                 \qquad(Z\in\mathcal D).
\end{equation}
For example this holds with equality
if one rank-preserving lattice embedding
takes $B$ to $B'$ and $\gamma Z$ to
$\beta Z$ on $\mathcal D$. In that case
if it also fixes the images of constants,
it suffices to check \eqref{eq:match132}
for $B$.

\begin{theorem}\label{thm:legs134}
Fix two sufficiently large parameters
$M_1,M_2$ and positive integers $J_1,J_2$.
Suppose $H_D(B)$ and $H_D(B')$ are finite.
Let $Z_1,\ldots,Z_{J_1}\in\mathcal D$ and
$x_1,\ldots,x_{J_1}\in\R$, with
$|x_i-x_l|\ge1$ for $i\ne l$. Suppose
\begin{align}
       1-r(Z_i)&\le v,\label{eq:co134}\\
       \partial(s_{M_1,x_i}\gamma Z_i,s_{M_1,x_i}B)
                &\le b,\label{eq:first134}\\
 \partial(s_{M_2,-l}\beta Z_i,
              s_{M_2,-l}\gamma\phi_{-l}Z_i)
                &\le z\qquad(l=0,1,2,\ldots).
                              \label{eq:second134}
\end{align}
Then for $R=1-\dim_F A$ we have
\begin{equation}\label{eq:result134}
 R h_{X_A}(u)\le
   \frac{J_1J_2v}{u}+b+J_1 z
    +\frac{M_1^{16}H_D(B)}{c_0 J_1}
    +\frac{M_2^{16}H_D(B')}{c_0 J_2}
                         \qquad(u>0).
\end{equation}
In fact \eqref{eq:second134} need only hold on average
over $i$ along a common subsequence of shifts. It suffices that
\[
 \liminf_{l\to\infty}\sum_{i=1}^{J_1}
 \partial(s_{M_2,-l}\beta Z_i,s_{M_2,-l}\gamma\phi_{-l}Z_i)
 \le J_1z .
\]
\end{theorem}

\begin{proof}
\proofstep{The first placement}
Write $a_1,a_2$ for the two height terms.
With $Z=\bigcap_i Z_i$ the argument of
Lemma~\ref{lem:windows133} using $J_1$
reductions gives
$\partial(\gamma Z,B)\le b+a_1$. By
\eqref{eq:exchange134}, the same upper
bound holds for $\partial(\beta Z,B')$.

\proofstep{The second placement at one center}
Choose strictly increasing nonnegative integers $l_h$,
$h\ge1$, on which the sum in the statement is at most
$J_1 z+1/h$. Fix $l=l_h$ and write $s=s_{M_2,-l}$.
The map $s\gamma$ preserves intersections
by \eqref{eq:loss133}--\eqref{eq:lossbound133}.
For $s\beta$ we need only order and rank
preservation. Thus
\begin{align*}
   \partial(s\beta Z,s\gamma\phi_{-l}Z)
   &\le \sum_i\partial(s\beta Z_i,
                                 s\gamma\phi_{-l}Z_i)
    \le J_1 z+1/h .
\end{align*}
Indeed put $V=s\beta Z$, $V_i=s\beta Z_i$ and
$B_i=s\gamma\phi_{-l}Z_i$. Since $s\beta Z\subseteq s\beta Z_i$,
the diagonal map induces an injection
\[
 V/(V\cap\bigcap_i B_i)\hookrightarrow
 \bigoplus_i V_i/(V_i\cap B_i).
\]
Since $r(V)=r\big(\bigcap_iB_i\big)$, also
$\partial\big(\bigcap_iB_i,V\big)=\partial\big(V,\bigcap_iB_i\big)$.
Using \eqref{eq:triangle132} and the
contraction \eqref{eq:loss133}, we obtain
\[
        \partial(s\gamma\phi_{-l}Z,s B')
                        \le b+a_1+J_1 z+1/h.
\]

\proofstep{Summation over the centers}
For $n\ge1$ put
\[
 W_n=\bigcap_{h=n}^{n+J_2-1}\phi_{-l_h} Z.
\]
The centers $-l_h$ in this block are separated by at least
one. At each center replace $\phi_{-l_h}Z$ by $W_n$ using
order preservation. Only now sum the losses, so the pair
$(\gamma W_n,B')$ is identical in all $J_2$ terms.
Lemma~\ref{lem:windows133} gives
\[
 \partial(\gamma W_n,B')\le b+a_1+J_1 z+1/n+a_2.
\]
By \eqref{eq:meet132}, $1-r(W_n)\le J_2(1-r(Z))\le J_1J_2v$.
Although the gaps between shifts may vary, \eqref{eq:sub132}
gives
\[
 \tau(W_n)\le J_2\sup_{h\ge n}\tau(\phi_{-l_h}Z)\longrightarrow0,
\]
since $Z$ and $J_2$ are fixed before $n$ tends to infinity.
Proposition~\ref{prop:neutral132} gives \eqref{eq:result134}.
Separate subsequences for the individual $Z_i$ would not
justify the common choice of $l_h$.
\end{proof}

\subsubsection{Application to the rescaled products}
Use $m=2^j$, $D_j=4^{j-1}$ and
$A=A_j$ as in \eqref{eq:rank131}. Here
$D_j$ denotes the largest scale. Put
\[
 M=m^{5+c}D_j^{d_1},\qquad
          R=\rho^{m-1},\qquad \eta=R/m
\]
for fixed $c,d_1\ge0$.
Suppose
\begin{equation}\label{eq:height134}
            H_D(B),H_D(B')\le M\eta .
\end{equation}
One way to check this bound is the
following. Write a joined kernel as
a sum of $m-1$ independent kernels,
each of corank $\rho$. Suppose on either
placement each kernel at scale $t$ has
height at most $tH_0$, with $H_0$ fixed
for this $O$. Suppose also that on
adjoining each kernel to the preceding
sum the coranks multiply and
\begin{equation}\label{eq:join134}
 H_D(P+Q)\le (1-r(Q))H_D(P)+(1-r(P))H_D(Q).
\end{equation}
Dividing \eqref{eq:join134} by the corank
and iterating gives a bound on each height
of
\[
 \frac{R H_0}{\rho}\sum_{r=0}^{j-1}2^r4^{j-1-r}
           =\frac{R H_0}{\rho}\frac{m(m-1)}2.
\]
This gives \eqref{eq:height134} for all
large $j$ because $M/m\ge m^4$.
It suffices that the threshold for $j$
depend on $O$.

\begin{corollary}\label{cor:tower134}
For every $O$ to which the test of
Proposition~\ref{prop:threshold131} is
to be applied, suppose that on an unbounded
set of $j$ we have the data of this section
with \eqref{eq:height134}. If the reductions
vary with $j$, impose disjointness and
\eqref{eq:degree133} at the actual parameters
$M_1,M_2$ below. Suppose $c_0>0$
can be fixed for each $O$, and for
\[
 M_1=M,\quad M_2=M^{20},\qquad
 J_i=\lfloor M_i^{18}\rfloor
\]
assume \eqref{eq:co134}--\eqref{eq:second134}
with
\begin{equation}\label{eq:inputs134}
                   v=MR,\qquad b=4\eta,\qquad
                   z=MR/M_2 .
\end{equation}
Then
\begin{equation}\label{eq:tower134}
         h_{U_j}(u)\le M^{379}/u+7/m
                                \qquad(u>0)
\end{equation}
for all sufficiently large $j$ in that
set. In particular \eqref{eq:exponent131}
holds and we get the common slope of
\eqref{eq:single122} when $c,d_1$ are
uniform.
With the same two parameters $M_1,M_2$ one can replace
$M^{379}$ in \eqref{eq:tower134} by $(1+1/c_0)^2 M^{339}$
and $379$ in the slope bound by $339$.
\end{corollary}

\begin{proof}
Keep $M_2=M^{20}$, but use only
\[
 J'_1=\lceil M^{17}/c_0\rceil,\qquad
 J'_2=\lceil M M_2^{16}/c_0\rceil
\]
centers in the two steps. For fixed $c_0$ these are at most
$J_1,J_2$ for all large $M$, since the respective exponents
are $17<18$ and $321<360$. Select any $J'_1$ first centers
and their ideals. All local bounds persist, and the
disjointness hypothesis applies to these separated centers.
Each height term in \eqref{eq:result134} is at most $\eta$
by \eqref{eq:height134}. Furthermore
\[
 J'_1 z\le J_1 z\le R/M\le\eta,\qquad
 J'_1J'_2 v\le (1+1/c_0)^2 M^{17+321+1}R .
\]
Divide by $R$ and use $h_{U_j}=h_{Z_j}=h_{X_{A_j}}$
by scaling and \eqref{eq:rank131}. This gives the stronger
bound and implies \eqref{eq:tower134} for large $M$.
Integration as in Corollary~\ref{cor:relation131} gives
\[
 \mathcal E(U_j)\le 1+339\log M+2\log(1+1/c_0)+7\log(1/\rho).
\]
After division by $j$ the two terms depending on $O$ through
$c_0,\rho$ tend to zero for each fixed $O$.
\end{proof}

\begin{remark}\label{rem:sharper134}
If the second local comparison is
available at every $M_2\ge M$ with
$z=MR/M_2$, and one has sufficiently
many first centers, one may reduce the
exponent. Take
\[
 J_1=\lceil M^{17}/c_0\rceil,\qquad
 M_2=mMJ_1,\qquad
 J_2=\lceil M M_2^{16}/c_0\rceil .
\]
Then $J_1 z=\eta$ and both height terms
are at most $\eta$. Now
$J_1J_2 M\le C(c_0) m^{16} M^{307}$
for a constant depending only on $c_0$,
by $J_1\le(1+1/c_0)M^{17}$ and
$M_2\le(1+1/c_0)m M^{18}$. Thus the
slope can be taken to be
$(307(5+c+2d_1)+16)\log2$.
\end{remark}

\subsection{Selection at one tuple length}
\label{sec:select135}

\sectionopening{In this subsection, we give sufficient conditions for the first local estimate \eqref{eq:first134} of Subsection~\ref{sec:legs134}. Only one tuple length needs to be counted for each fixed rescaled product (Lemma~\ref{lem:select135}). Two additional ingredients are made explicit: the replacement of points in a rank test \eqref{eq:replace135}, and the comparison of selected points with points at a larger scale after reduction (Lemma~\ref{lem:red135}). They are combined in Subsection~\ref{sec:lift136}.}

For a scale $X\ge1$ let $\mathcal P_X$
and $\mathcal Q_X$ be two classes of
points, not required to be disjoint.
Assign to each point $y$ in their union a
principal ideal $I_X(y)$ in a regular
ring with rank. We may allow the ring to
vary with $X$. We call the first class the
points used in the count. The second class
will be used in the reductions. For a tuple
write
\[
       b_X(y_1,\ldots,y_l)=
         1-r\left(\bigcap_{i=1}^l I_X(y_i)\right).
\]
The empty intersection is the whole ring
and tuples may have repeated entries.
For fixed parameters $\nu\ge\eta>0$
and $\delta\ge0$ put
\begin{equation}\label{eq:length135}
               l_*=\lfloor\nu/\eta\rfloor+1 .
\end{equation}

\begin{hypothesis}\label{hyp:select135}
For all sufficiently large $X$ assume the
following.
\begin{enumerate}
\item Every $l_*$-tuple of points of
$\mathcal P_X$ satisfies
\begin{equation}\label{eq:count135}
              b_X(y_1,\ldots,y_{l_*})\le\nu+l_*\eta .
\end{equation}
\item For each $y\in\mathcal Q_X$ and
principal ideal $P$ there exists
$y'\in\mathcal P_X$ with
\begin{equation}\label{eq:replace135}
        \partial(P,I_X(y))
              \le\partial(P,I_X(y'))+\delta .
\end{equation}
\end{enumerate}
\end{hypothesis}

\begin{lemma}\label{lem:select135}
Under Hypothesis~\ref{hyp:select135}
there is an integer $l\ge0$, $l\eta\le\nu$,
with both properties below.
\begin{enumerate}
\item At arbitrarily large scales $X$
there is an $l$-tuple from $\mathcal P_X$
with
\begin{equation}\label{eq:old135}
          2l\eta\le b_X(y_1,\ldots,y_l)\le2\nu+\eta .
\end{equation}
\item At all sufficiently large scales $Z$
every $(l+1)$-tuple from $\mathcal Q_Z$
satisfies
\begin{equation}\label{eq:new135}
             b_Z(y'_0,\ldots,y'_l)
                           \le(l+1)(2\eta+\delta).
\end{equation}
\end{enumerate}
More generally choose real thresholds $a_0,\ldots,a_{l_*}$
with $a_0=0$ and $a_{l_*}>\nu+l_*\eta$. The conclusions
hold for some common $l$ with $2l\eta$ replaced by $a_l$
in \eqref{eq:old135} and the upper bound in \eqref{eq:new135}
replaced by $a_{l+1}+(l+1)\delta$.
\end{lemma}

\begin{proof}
The original choice $a_i=2i\eta$ is allowed since
$l_*\eta>\nu$. For the general case consider the lengths $i$ at which arbitrarily
large $X$ admit a tuple from $\mathcal P_X$
with $b_X\ge a_i$. Length zero qualifies
and $l_*$ fails by \eqref{eq:count135}.
Take $l+1$ to be the first failure. Then
$l\le\lfloor\nu/\eta\rfloor$. For $l>0$
extend the chosen $l$-tuples by repetitions
to length $l_*$ without changing the
intersection. Thus
$b_X\le\nu+l_*\eta\le2\nu+\eta$ at all
sufficiently large chosen $X$. The upper
bound is automatic if $l=0$.

At every sufficiently large $Z$, no tuple
of length $l+1$ from $\mathcal P_Z$ has
$b_Z\ge a_{l+1}$. Given such a length
of points from $\mathcal Q_Z$, replace
them one at a time by points of $\mathcal P_Z$
using \eqref{eq:replace135}. Take $P$ at
each step to be the intersection of all
other current ideals. Write $d_j$ for the corank after
$j$ replacements. Since $1-r(P\cap I)=1-r(P)+\partial(P,I)$,
\[
 d_j\le d_{j+1}+\delta\quad(0\le j\le l),\qquad
 d_0\le d_{l+1}+(l+1)\delta<a_{l+1}+(l+1)\delta .
\]
This proves
\eqref{eq:new135}. The replacement for
one point may depend on all other points.
In fact \eqref{eq:replace135} is only needed for intersections
of at most $l_*-1$ other ideals from the two classes at the same
scale, including the whole ring for the empty intersection.
\end{proof}

\subsubsection{A bound for the reduced intersection}
Let $s$ be a rank- and order-preserving
reduction, as in \S\ref{sec:windows133}.
For ideals $I_1,\ldots,I_l$, put
\[
    \mathcal L_s(I_1,\ldots,I_l)=
      r\left(\bigcap_i s I_i\right)
                      -r\left(\bigcap_i I_i\right)\ge0 .
\]
For the empty tuple this is zero.
\begin{lemma}\label{lem:red135}
For principal ideals $I_i,J_i,Q$ in the
same ranked ring,
\begin{align}
 \partial\left(s\Big(\bigcap_i I_i\Big),sQ\right)
  &\le r\left(\bigcap_i I_i\right)
                  -r\left(Q\cap\bigcap_i J_i\right)
       +\mathcal L_s(I_1,\ldots,I_l)\notag\\
  &\hspace{1.2cm}+\sum_i\partial(sJ_i,sI_i).
                                      \label{eq:red135}
\end{align}
\end{lemma}

\begin{proof}
Set $P=\bigcap_i sI_i$, $W=\bigcap_i sJ_i$
and $V=s(Q\cap\bigcap_i J_i)$. Then
$s(\bigcap_i I_i)\subseteq P$ and
$V\subseteq W\cap sQ$. Therefore
\[
 \partial\left(s\Big(\bigcap_i I_i\Big),sQ\right)
 \le\partial(P,W)+r(W)-r(V)
 =\partial(W,P)+r(P)-r(V).
\]
Now $\partial(W,P)\le\sum_i\partial(sJ_i,sI_i)$
by the quotient argument of
Theorem~\ref{thm:legs134}. This gives
\eqref{eq:red135}, with the error in only
one direction.
\end{proof}

To control $\mathcal L_s$, there is a
useful reduction to the loss for a pair.
In the free module of rank $l$ form
$P=\bigoplus_i I_i$ and the diagonal
$T=\{(x,\ldots,x)\}$. Use the unnormalized
dimension, so the free module has length
$l$. Suppose the reduction acts also on
these submodules and sends $P$ to
$\bigoplus_i sI_i$ and $T$ to the corresponding
diagonal. For $l\ge1$ we then have
\begin{equation}\label{eq:stack135}
           \mathcal L_s(I_1,\ldots,I_l)=L_s(P,T),
\end{equation}
since the intersections with the diagonal
identify with the respective intersections
of the component ideals. For instance,
under the image inequality \eqref{eq:map133}
in this rank, if the pair has finite total
height, the error tends to zero along
reductions of weight tending to infinity.
Here the pair must be fixed before taking
that limit. There is no assertion of small
loss for varying tuples of unbounded height.

\subsection{The local estimate at the first placement}
\label{sec:lift136}

\sectionopening{In this subsection, we give a criterion relating the tuple count of Subsection~\ref{sec:select135} to \eqref{eq:first134} at the prime intervals of \eqref{eq:prime133} (Hypothesis~\ref{hyp:lift136}, Proposition~\ref{prop:first136}). It is used in the proof of Theorem~\ref{thm:count137}.}

Here the ideals $I_X(y)$ of
\S\ref{sec:select135} lie in $\mathcal L(L)$,
and for $y\in\mathcal P_X$ they lie in the
sublattice $\mathcal D$ of \S\ref{sec:legs134}.
We include the full order of quantifiers
in the criterion.

Fix a positive integer $n$ and a fixed
$M$ for the first family. Set
$\theta=M^{-8}$. For each large $X$ put
$x=\log(X^n)$. For an embedding
$\mathfrak p=(p,\alpha)$ in
\eqref{eq:prime133} use
\[
     Z_{\mathfrak p}=(pX^n)^{1/n},\qquad
     w_{\mathfrak p}=\theta e^x\log p .
\]
For $Y$ large let $\mathcal W(Y,x)$ be
the set of pairs in that sum. Then
\[
                 e^{-\theta}Y\le Z_{\mathfrak p}^n< Y
                    \qquad(\mathfrak p\in\mathcal W(Y,x)).
\]
Thus $\min Z_{\mathfrak p}$ and
$\min w_{\mathfrak p}$ tend to infinity
as $Y\to\infty$ with $M,X$ fixed. The sets
are eventually nonempty by
Proposition~\ref{prop:prime133}.
For fixed $x,\theta$ let $s_{\mathfrak p}$
be a rank- and order-preserving reduction
of $\mathcal L(L)$.

\begin{hypothesis}\label{hyp:lift136}
Fix a common tolerance $\delta'\ge0$.
Suppose that for every sufficiently large
$X$ and each fixed tuple
$y_1,\ldots,y_l\in\mathcal P_X$ of length
$0\le l<l_*$ the following hold, with
$I_i=I_X(y_i)$, $I=\bigcap_i I_i$.
\begin{enumerate}
\item As $p\to\infty$,
$\mathcal L_{s_{\mathfrak p}}(I_1,\ldots,I_l)\to0$.
For instance this follows from
\eqref{eq:stack135} under the image
inequality there with weight $w_{\mathfrak p}$
and finite height of the fixed pair.
\item For some unbounded set of $Y$, for
each $\mathfrak p\in\mathcal W(Y,x)$ there
are points $y'_0,\ldots,y'_l$ in
$\mathcal Q_{Z_{\mathfrak p}}$. Writing
$Q_{\mathfrak p}=I_{Z_{\mathfrak p}}(y'_0)$,
$J_i=I_{Z_{\mathfrak p}}(y'_i)$ for $i\ge1$,
we require a bound independent of $Y$,
\begin{equation}\label{eq:lift136}
       \partial(s_{\mathfrak p}J_i,s_{\mathfrak p} I_i)
                         \le\delta' \qquad(1\le i\le l),
\end{equation}
and the comparison
\begin{equation}\label{eq:window136}
 \partial(s_{M,x}\gamma I,s_{M,x} B)
  \le\limsup_{Y\to\infty}
    \frac{\sum_{\mathfrak p\in\mathcal W(Y,x)}
    w_{\mathfrak p}\partial(s_{\mathfrak p} I,
                                    s_{\mathfrak p}Q_{\mathfrak p})}
         {\sum_{\mathfrak p\in\mathcal W(Y,x)} w_{\mathfrak p}} .
\end{equation}
The superior limit is along this set of $Y$.
\end{enumerate}
\end{hypothesis}

The last comparison in particular holds
if the ranks of $I,Q_{\mathfrak p}$
averaged with these weights tend to the
ranks of $\gamma I,B$, respectively, and
the averaged distances
$\Delta(s_{\mathfrak p}I,s_{\mathfrak p}Q_{\mathfrak p})$
tend to the distance in the first
reduction. Indeed
$2\partial(P,Q)=\Delta(P,Q)+r(P)-r(Q)$.
Limits along an ultrafilter containing
the indicated sets likewise imply the
upper bound by the superior limit,
provided the point and refinement conditions
hold on that filter.

\begin{proposition}\label{prop:first136}
Suppose Hypotheses~\ref{hyp:select135}
and~\ref{hyp:lift136} hold, and
\begin{equation}\label{eq:fine136}
                (\nu+\eta)(\delta+\delta')\le\eta^2 .
\end{equation}
Then for arbitrarily large $X$ there is
a tuple of length $l\le\nu/\eta$ from
$\mathcal P_X$ with intersection $I$
satisfying
\begin{equation}\label{eq:first136}
      1-r(I)\le2\nu+\eta,\qquad
      \partial(s_{M,x}\gamma I,s_{M,x} B)\le3\eta .
\end{equation}
The error $3\eta$ can be replaced by
\[
     2\eta+\delta+\tfrac12(l_*-1)(\delta+\delta').
\]
Even without \eqref{eq:fine136} this last estimate holds.

\proofstep{Averaged version}
In place of Hypothesis~\ref{hyp:lift136} one may use the
following condition for each fixed tuple in its statement.
Retain $\delta'\ge0$, fix $\omega\ge0$, and write
$\mathbb E_Y$ for the mean with weights $w_{\mathfrak p}$
in \eqref{eq:window136}. Along an unbounded set of $Y$
choose an ideal $Q_{\mathfrak p}$ at each pair and put
\[
 D=\partial(s_{M,x}\gamma I,s_{M,x}B),\qquad
 d_{\mathfrak p}=\partial(s_{\mathfrak p} I,
                               s_{\mathfrak p}Q_{\mathfrak p}).
\]
On a subset of the interval supply the points and ideals
$Q_{\mathfrak p},J_i$ as in Hypothesis~\ref{hyp:lift136}
and set
\[
 E_{\mathfrak p}=\mathcal L_{s_{\mathfrak p}}(I_1,\ldots,I_l)
       +\sum_{i=1}^l\partial(s_{\mathfrak p}J_i,s_{\mathfrak p}I_i).
\]
On the omitted pairs set
$E_{\mathfrak p}=1+l\delta'$, with no point
requirement. Assume on the chosen set of $Y$ that
\[
 \liminf_{Y\to\infty}
 \left((D-\mathbb E_Y d_{\mathfrak p})_+
                 +\mathbb E_Y E_{\mathfrak p}\right)
 \le l\delta'+\omega .
\]
Then the refined error bound holds with $\omega$ added.
In particular \eqref{eq:first136} still holds under
\eqref{eq:fine136} if $\omega\le\eta/4$.
\end{proposition}
\begin{proof}
Use Lemma~\ref{lem:select135} with thresholds
\[
 a_i=2i\eta+\tfrac12 i(l_*-i)(\delta+\delta')
                 \qquad(0\le i\le l_*).
\]
They have the required endpoints. Choose the resulting length
$l$ once, and at any sufficiently large qualifying $X$ fix
one of the tuples supplied by the lemma. Its intersection
satisfies $r(I)\le1-a_l$ and the first bound of
\eqref{eq:first136}. On the chosen unbounded set of $Y$, all $Z_{\mathfrak p}$ eventually
exceed the common threshold for length $l+1$. At each pair supplied with points this gives
\[
 r\left(Q_{\mathfrak p}\cap\bigcap_i J_i\right)
                 \ge1-a_{l+1}-(l+1)\delta .
\]
First assume Hypothesis~\ref{hyp:lift136}. Use all pairs.
The loss tends to zero uniformly over $\mathcal W(Y,x)$
because the tuple is fixed and the least $p$ tends to infinity.
Thus $\mathbb E_Y E_{\mathfrak p}\le l\delta'+o(1)$ by
\eqref{eq:lift136}. By \eqref{eq:window136} we can choose
a subsequence on which $(D-\mathbb E_Y d_{\mathfrak p})_+$
tends to zero. This gives the averaged condition with
$\omega=0$.

For the averaged condition alone the preceding rank estimate
is used only at pairs supplied with points.
Lemma~\ref{lem:red135} there gives
\[
 d_{\mathfrak p}\le a_{l+1}-a_l+(l+1)\delta+E_{\mathfrak p}.
\]
At omitted pairs $d_{\mathfrak p}\le1$.
The same estimate therefore holds there too, since
\[
 a_{l+1}-a_l+(l+1)\delta+l\delta'
 =2\eta+\delta+\tfrac12(l_*-1)(\delta+\delta')\ge0.
\]
Averaging and adding the positive part of the comparison
deficit yields
\[
 D\le a_{l+1}-a_l+(l+1)\delta
     +\mathbb E_Y E_{\mathfrak p}+(D-\mathbb E_Y d_{\mathfrak p})_+ .
\]
Taking the lower limit proves the claim with the stated
additional error. The two nonnegative bounds must be controlled
on the same intervals. Separate lower limits would not suffice.
This includes $l=0$, when $I=L$ and on the supplied pairs
the loss and refinement sum vanish. Under \eqref{eq:fine136} the two error terms
after $2\eta$ total at most
$(1+\nu/(2\eta))\eta^2/(\nu+\eta)\le3\eta/4$
since $\nu\ge\eta$. This leaves room for $\omega\le\eta/4$ in \eqref{eq:first136}.
\end{proof}

For instance, suppose along one sequence the omitted weight
fraction is $\alpha_Y$, the comparison deficit tends to zero,
and the weighted mean of $E_{\mathfrak p}$ conditional on the
supplied pairs is at most $l\delta'+o(1)$. Then
\[
 \mathbb E_Y E_{\mathfrak p}
 \le (1-\alpha_Y)l\delta'+\alpha_Y(1+l\delta')+o(1)
 =l\delta'+\alpha_Y+o(1).
\]
Thus $\limsup\alpha_Y\le\eta/4$ suffices under
\eqref{eq:fine136}. The comparison still uses the entire
interval, including the ideals assigned on omitted pairs.

The centers $\log(X^n)$ thus obtained
are unbounded for each fixed parameter
$M$. We can select any prescribed finite
number separated by at least one, choosing
the next above the previous center plus
one. No uniform lower bound on their density
is used.

\subsection{How the errors depend on the number of factors}
\label{sec:factors137}

\sectionopening{In this subsection, we specify a sufficient estimate on the individual factors of the second local comparison \eqref{eq:second134}. The normalization by a product of coranks is essential here (Lemma~\ref{lem:many137} and \eqref{eq:mult137}). With Proposition~\ref{prop:first136} and Corollary~\ref{cor:tower134} this gives Theorem~\ref{thm:count137}. The estimates on the individual factors are studied in Section~\ref{sec:grp38}.}

\subsubsection{Changing one summand}
For the moment work in a regular ring
with rank. Write $\bar r(P)=1-r(P)$.
Suppose $P,P'$ are alternatives in one
position and $Q$ is the sum in the other
positions. For a reduction $s$, assume
\begin{equation}\label{eq:one137}
 \Delta\big(s(P+Q),s(P'+Q)\big)
                 \le\bar r(Q)\Delta(sP,sP').
\end{equation}

For example suppose
$\bar r(P+Q)=\bar r(P)\bar r(Q)$ and $\bar r(P'+Q)=\bar r(P')\bar r(Q)$. Suppose in addition
that in the target
\begin{equation}\label{eq:mixed137}
     \bar r(U+sQ)=\bar r(U)\bar r(sQ)
                  \qquad(U=sP,sP',sP+sP').
\end{equation}
Then $s(P+Q)=sP+sQ$ by inclusion and ranks,
and the same holds for $P'$. The directed
distance from $sP+sQ$ to $sP'+sQ$ equals
\[
 r(sP+sP'+sQ)-r(sP'+sQ)
        =\bar r(Q)\big(r(sP+sP')-r(sP')\big).
\]
Interchange $P,P'$ and add to obtain
\eqref{eq:one137} with equality. In
particular \eqref{eq:mixed137} is valid
if each $U$ and $sQ$ can be generated by
commuting idempotents in disjoint copies
satisfying \eqref{eq:copies15}, since the
complement to the sum is then generated
by the product of the complements.

\begin{lemma}\label{lem:many137}
Let $P_i,P'_i$ be alternatives in $a\ge1$
positions with coranks at most $\lambda>0$.
Suppose
$\bar r\big(\sum_{i\in I}Y_i\big)\le\prod_{i\in I}\bar r(Y_i)$
for every $I\subseteq\{1,\ldots,a\}$ and every choice of
$Y_i\in\{P_i,P'_i\}$, and
\eqref{eq:one137} holds in each position
with the mixed sums of the other positions.
Then
\begin{equation}\label{eq:many137}
     \Delta\left(s\Big(\sum_i P_i\Big),
                s\Big(\sum_i P'_i\Big)\right)
          \le\lambda^{a-1}\sum_i\Delta(sP_i,sP'_i).
\end{equation}
It is enough to verify the assumptions along one order
of replacement. In fact, numbering the positions in this order,
one may replace the right side by
\[
 \sum_{i=1}^a
 \left(\prod_{h<i}\bar r(P'_h)\right)
 \left(\prod_{h>i}\bar r(P_h)\right)\Delta(sP_i,sP'_i).
\]
\end{lemma}
\begin{proof}
At step $i$ the other positions have sum
$Q_i=\sum_{h<i}P'_h+\sum_{h>i}P_h$.
Use \eqref{eq:one137} only with this $Q_i$, then bound
$\bar r(Q_i)$ by the indicated product. Adding by the
triangle inequality proves the refinement and hence
\eqref{eq:many137}. For $a=1$ the other sum is zero
and the empty product is one. The argument compares the
reductions of successive sums and does not replace them
by sums of reductions.
\end{proof}

Take $m=2^j$, $a=m-1$, $R=\rho^{m-1}$
as in \eqref{eq:rank131}, and put
\[
       \lambda=\rho(1+1/m),\qquad
       U=a\lambda^{a-1}.
\]
For fixed $\rho>0$ and large $m$ we have
\begin{equation}\label{eq:mult137}
       U\le\frac{e mR}{\rho}\le m^2R ,
\end{equation}
since $(1+1/m)^{m-2}\le e$.
Thus the error estimate has a factor
$R$, even when $R$ is exponentially small.

\subsubsection{The sufficient estimates together}
Let $c,d_1\ge0$ be fixed,
$D_j=4^{j-1}$, and write
\[
          P=m^cD_j^{d_1},\qquad M=m^5P,\qquad
          \nu=PR,\qquad \eta=R/m .
\]
In this subsection $P$ is a number.
The notation $B,B'$ and the two placements
are those of \S\ref{sec:legs134}.

\begin{theorem}\label{thm:count137}
For a fixed $O$ assume the setting of
\eqref{eq:rank131} and the rank, height,
reduction, exchange and decay assumptions
of \S\S\ref{sec:neutral132}--\ref{sec:legs134},
including \eqref{eq:height134}. Require
the reduction hypotheses at $M,M^{20}$
with a lower weight constant $c_0>0$
fixed for $O$. Suppose that at arbitrarily
large $j$ the following
hold.
\begin{enumerate}
\item Use Hypotheses~\ref{hyp:select135}
and~\ref{hyp:lift136} for these parameters,
with $\delta+\delta'\le C_1 U/M$
for a fixed $C_1$. In particular the tuple
count is at length $\lfloor mP\rfloor+1$.
\item Put $M_2=M^{20}$. For every
sufficiently large $X$ and $y\in\mathcal P_X$,
write $I=I_X(y)$. For each integer $l\ge0$
suppose $\beta I$ and $\gamma\phi_{-l}I$
are sums of alternatives in $m-1$ positions
satisfying Lemma~\ref{lem:many137} for
$s=s_{M_2,-l}$ with the above $\lambda$.
Suppose $\Delta(sP_i,sP'_i)\le C_2/M_2$
at each position, with $C_2$ fixed.
\end{enumerate}
Then for all sufficiently large such $j$,
\begin{equation}\label{eq:concl137}
             h_{U_j}(u)\le M^{379}/u+6/m\qquad(u>0).
\end{equation}
More precisely, put $K_0=3(1+4/c_0)^2$. Then
\[
 h_{U_j}(u)\le K_0 P M^{338}/u+3/m,\qquad
 \liminf_{j\to\infty}\frac{\mathcal E(U_j)}j
 \le \big(338(5+c+2d_1)+c+2d_1\big)\log 2 .
\]
The same bounds hold if the first comparison uses the averaged
version of Proposition~\ref{prop:first136} with $\omega\le\eta/4$.
In the second comparison it suffices that for every finite
list of the eligible points, possibly at different scales,
there are arbitrarily large common integer shifts $l$
at which the factor hypotheses hold for the entire list.
At those shifts the pointwise bounds on the factors can be
replaced, for each point, by
$\sum_i\Delta(sP_i,sP'_i)\le(m-1)C_2/M_2$.
In particular the growth condition
\eqref{eq:single122} follows if the
exponents $c,d_1$ can be taken independently
of $O$. The positive constants $C_1,C_2$
may depend on $O$.
\end{theorem}

\begin{proof}
\proofstep{The first placement}
By \eqref{eq:mult137} we have
\[
 \frac{(\nu+\eta)(\delta+\delta')}{\eta^2}
       \le \frac{2PR\cdot C_1 m^2 R}{M(R/m)^2}
       =\frac{2C_1}{m}.
\]
Thus \eqref{eq:fine136} holds for large
$m$. Apply Proposition~\ref{prop:first136} and choose
\[
 J_1=\lceil4 M^{17}/c_0\rceil,\qquad
 J_2=\lceil4 M M_2^{16}/c_0\rceil .
\]
Take $J_1$ tuples with separated centers. Their intersections
have corank at most $v=2\nu+\eta\le3PR$. The refined
estimate there gives \eqref{eq:first134} with
\[
 b\le2\eta+(1+\nu/\eta)(\delta+\delta')+\eta/4
   \le (9/4+2C_1/m)\eta .
\]
In the averaged case each tuple may use its own sequence
of prime intervals, since the resulting bound is on its
fixed reduction $s_{M,x}$.

\proofstep{The second placement}
Use common shifts for the finite list of all points in these
tuples. If the list is empty take every shift.
By Lemma~\ref{lem:many137} the second
comparison at a single point has error
at most $C_2 U/M_2$. For any one of
the chosen tuples take the intersection
$Z$ of its ideals. The lattice identity
for $s\gamma$ and order preservation for
$s\beta$ give, as in the proof of
Theorem~\ref{thm:legs134},
\[
 \partial(s\beta Z,s\gamma\phi_{-l}Z)
       \le mP\frac{C_2 U}{M_2}
       \le \frac{C_2 m^3 P R}{M_2}
       \le \frac{M R}{M_2}
\]
for large $m$, since the tuple has at
most $mP$ entries. This also holds for
an empty tuple by rank preservation.
Thus the common subsequence condition of
Theorem~\ref{thm:legs134} holds with $z=MR/M_2$.
By \eqref{eq:height134} each height term is at most $\eta/4$,
and $J_1 z\le (1+4/c_0)R/M^2=o(\eta)$.
Consequently the total error apart from the corank term is
at most $(11/4+o(1))\eta\le3\eta$ for large $j$. Also
\[
 J_1J_2 v\le (1+4/c_0)^2 M^{17+321}\,3PR .
\]
Apply \eqref{eq:result134} and divide by $R$. Since $P\le M$
and $K_0$ is fixed for $O$, the stronger bound implies
\eqref{eq:concl137} eventually. Integration as in
Corollary~\ref{cor:relation131} gives
\[
 \mathcal E(U_j)\le 1+\log K_0+\log P+338\log M+3\log(1/\rho).
\]
Now $\log P/j\to(c+2d_1)\log2$ and
$\log M/j\to(5+c+2d_1)\log2$, proving the claimed slope
along the qualifying indices.
\end{proof}

In particular for fixed $n$, if one can replace a point
by at most $n+1$ changes, each with error at most
$(42+9n)U/M$, and the local refinement
has error at most $(42+9n)U/M$, then
the combined error is at most
\[
 (n+1)(42+9n)U/M+(42+9n)U/M=C_1U/M,\qquad C_1=(n+2)(42+9n).
\]
For the second comparison $C_2=7$ is
sufficient. The two comparisons concern
different pairs of systems, and the
second one can be tested at the common shifts
specified in Theorem~\ref{thm:count137}.

\section{Rank tests at primes}\label{sec:grp38}

\sectionopening{In this section, we give rank tests at primes for the individual factors in Theorem~\ref{thm:count137}. Subsection~\ref{sec:rule138} compares the values of a linear relation before and after reduction (Lemma~\ref{lem:local138}, Proposition~\ref{prop:test138}). Subsection~\ref{sec:mono139} compares polynomial submodules at two widths over a ring of finite length (Lemma~\ref{lem:mono139}, Corollary~\ref{cor:width139}). Subsection~\ref{sec:near140} shows that intersection tests are Lipschitz in the scale (Proposition~\ref{prop:near140}), and Subsection~\ref{sec:flat141} upgrades uniform continuity to constancy using primes of degree one (Theorem~\ref{thm:flat141}, Corollary~\ref{cor:flat141}). Subsection~\ref{sec:valuation142} proves a determinant estimate for heights of subspaces (Proposition~\ref{prop:det142}), and Subsection~\ref{sec:finite143} combines these results into a scale theorem for polynomial intersection ranks (Theorem~\ref{thm:finite143}). These tests are used in Section~\ref{sec:grp39}.}

\subsection{Two rank tests for a linear relation}
\label{sec:rule138}

\sectionopening{In this subsection, we compare the images of submodules under a linear relation before and after specialization. In Theorem~\ref{thm:count137} each position involves a rule applied to a list of submodules. An estimate on the list alone need not control the value of the rule after specialization. For rules approximable by linear relations we compute the image ranks (Lemma~\ref{lem:relation138}), bound the loss under reduction (Lemma~\ref{lem:local138}) and compare three values by two tests (Proposition~\ref{prop:test138}). We study the tests \eqref{eq:local138} and \eqref{eq:shift138} in Subsections~\ref{sec:near140}--\ref{sec:finite143}.}

Use finite free right modules over a
regular ring with rank, their finitely
generated submodules and the additive
dimension $r$ of \S\ref{sec:lifts}.
Write $\partial,\Delta$ as in
\S\ref{sec:neutral132}, retaining unnormalized
dimension so that the free module of rank
$a$ has dimension $a$. All the intersections,
images and inverse images under linear
maps between such finite modules used here
are finitely generated by splitting, as in
Lemma~\ref{lem:split39}.

Let $\mathcal R\subseteq U\oplus V$ be a
linear relation. Define
\[
 \begin{aligned}
 D&=\operatorname{pr}_U\mathcal R,&
 K_0&=\{x:(x,0)\in\mathcal R\},&
 J&=\{y:(0,y)\in\mathcal R\},\\
 \mathcal R[X]&=\{y:\exists x\in X,\ (x,y)\in\mathcal R\},&
 D_Z&=\operatorname{pr}_U(\mathcal R\cap(U\oplus Z)).
 \end{aligned}
\]
Here $X\subseteq U$, $Z\subseteq V$.
For submodules $C\subseteq U$ write
$c_C(X)=r(X\cap C)$ and put
$T(X)=c_D(X)+c_{K_0}(X)$.

\begin{lemma}\label{lem:relation138}
One has
\begin{align}
 r(\mathcal R[X])&=r(J)+c_D(X)-c_{K_0}(X),
                                        \label{eq:image138}\\
 \Delta(Z,\mathcal R[X])
     &=r(Z)+r(J)-2r(Z\cap J)+T(X)-2c_{D_Z}(X).
                                        \label{eq:gap138}
\end{align}
Moreover
$\Delta(\mathcal R[X],\mathcal R[Y])\le\Delta(X,Y)$ for all $X,Y\subseteq U$.
\end{lemma}
\begin{proof}
Project $\mathcal R\cap(X\oplus V)$
first to $U$, then to $V$. Its dimension
is $c_D(X)+r(J)$ and also
$r(\mathcal R[X])+c_{K_0}(X)$.
This proves \eqref{eq:image138}.
Apply it to the restricted relation
$\mathcal R\cap(U\oplus Z)$, whose image
on $X$ is $Z\cap\mathcal R[X]$, to get
\eqref{eq:gap138}. If $X'\subseteq X$
then $c_D(X)-c_D(X')\le r(X)-r(X')$ and
$c_{K_0}(X)\ge c_{K_0}(X')$. Thus
\[
 r(\mathcal R[X])-r(\mathcal R[X'])\le r(X)-r(X').
\]
For arbitrary $X,Y$ apply this twice with $X'=X\cap Y$ and use
$\mathcal R[X\cap Y]\subseteq\mathcal R[X]\cap\mathcal R[Y]$.
\end{proof}

\subsubsection{The loss from specializing a relation}
Let $s$ be an order- and rank-preserving
reduction on the relevant submodules, also
preserving direct sums on different
coordinates. To measure separately the two possible
directions of error put
\[
 A_s(X)=L_s(\mathcal R,X\oplus V),\qquad
 B_s(X)=L_s(\mathcal R,X\oplus0),\qquad
 \mathcal D_s(X)=A_s(X)+B_s(X),
\]
with losses as in \eqref{eq:loss133}. If the domain,
kernel and multivalued part of $s\mathcal R$ are
$sD,sK_0,sJ$, then
\[
 A_s(X)=L_s(X,D),\qquad B_s(X)=L_s(X,K_0).
\]
Indeed the intersection with $X\oplus V$ has rank
$c_D(X)+r(J)$ and that with $X\oplus0$ has rank
$c_{K_0}(X)$. Apply these identities also after reduction.
This coordinate compatibility follows from exact reduction
of both coordinate intersections, since the reduced domain
is contained in $sD$ and has the same rank by subtracting
$r(J)$. The next two results allow either coordinate
intersection to acquire extra rank.

\begin{lemma}\label{lem:local138}
For all $X,X'$,
\begin{align}
 \Delta\big(s(\mathcal R[X]),(s\mathcal R)[sX]\big)
        &\le\mathcal D_s(X),\label{eq:rel138}\\
 |T(X)+\mathcal D_s(X)-T(X')-\mathcal D_s(X')|
        &\le2\Delta(sX,sX').\label{eq:test138}
\end{align}
More precisely, writing $Y=\mathcal R[X]$ and
$Y'=(s\mathcal R)[sX]$, one has
\[
 \partial(sY,Y')\le B_s(X),\qquad
 \partial(Y',sY)\le A_s(X).
\]
\end{lemma}
\begin{proof}
Put $W=\mathcal R\cap(X\oplus V)$ and
$W'=(s\mathcal R)\cap(sX\oplus sV)$.
Then $sW\subseteq W'$ with codimension $A_s(X)$.
The second projection of $sW$ lands in $Y'\cap sY$
since $W\subseteq U\oplus Y$. The second projection
of $W'$ is all of $Y'$, so $\partial(Y',sY)\le A_s(X)$.
The kernel of that projection on $W'$ has rank
$c_{K_0}(X)+B_s(X)$. Hence
\[
 r(Y')=r(W)+A_s(X)-c_{K_0}(X)-B_s(X)
       =r(Y)+A_s(X)-B_s(X).
\]
Subtracting the rank difference proves the other directed
bound and addition gives \eqref{eq:rel138}. Finally
\[
 T(X)+\mathcal D_s(X)
 =r(W')+r\big((s\mathcal R)\cap(sX\oplus0)\big)-r(J).
\]
Each intersection rank changes by at most $\Delta(sX,sX')$
when $X$ is replaced by $X'$, giving \eqref{eq:test138}.
\end{proof}

Both directions can be sharp even with coordinate compatibility.
Reduce rational subspaces modulo a prime $p$ using their
integral lattices over $\mathbb Z_{(p)}$. This preserves
inclusions, coordinate sums and ranks: a basis matrix of
columns can be normalized to have an identity minor by
choosing a maximal minor of least $p$-adic valuation and
inverting that row block on the right. All entries are then
integral by the minor ratios, and the identity block recovers
the coefficients of every integral vector.
Take $X=\Q(1,p)\subset\Q^2$. For the graph of
$(x,y)\mapsto y$ the two images $sY,Y'$ are the full
line and zero, with $(A_s,B_s)=(0,1)$. For the relation
defined only on the first axis by $(x,0)\mapsto x$,
they are zero and the full line, with $(A_s,B_s)=(1,0)$.

\begin{proposition}\label{prop:test138}
Suppose three values $Z_i\subseteq V$,
$i=0,1,2$, have approximations by this
relation on $X_i$ with
\[
                \Delta(Z_i,\mathcal R[X_i])\le\epsilon .
\]
Assume
\begin{align}
 T(X_0)&=T(X_1),\quad
 \mathcal D_s(X_0)\le b,\quad
 \Delta(sX_0,sX_1)\le h,\label{eq:local138}\\
 T(X_2)&\le T(X_1)+2h',\qquad
 c_{D_{Z_1}}(X_1)\le c_{D_{Z_1}}(X_2)+h'.
                                     \label{eq:shift138}
\end{align}
Then
\begin{equation}\label{eq:seven138}
         \Delta(sZ_0,sZ_2)
                 \le 4\epsilon+2b+3h+4h'.
\end{equation}
\end{proposition}

\begin{proof}
By \eqref{eq:test138},
$\mathcal D_s(X_1)\le b+2h$.
The approximations for $i=0,1$,
the contraction under reduction,
\eqref{eq:rel138}, and the contraction in
Lemma~\ref{lem:relation138} for $s\mathcal R$ give
\[
     \Delta(sZ_0,sZ_1)
          \le2\epsilon+\mathcal D_s(X_0)
                      +\mathcal D_s(X_1)+h
          \le2\epsilon+2b+3h .
\]
Equation~\eqref{eq:gap138} with $Z=Z_1$
and \eqref{eq:shift138} give
\[
 \Delta(Z_1,\mathcal R[X_2])
       \le\Delta(Z_1,\mathcal R[X_1])+4h'
       \le\epsilon+4h' .
\]
Hence by contraction and the approximation for $i=2$,
\[
 \Delta(sZ_1,sZ_2)\le\Delta(Z_1,\mathcal R[X_2])
       +\Delta(\mathcal R[X_2],Z_2)\le 2\epsilon+4h',
\]
which proves \eqref{eq:seven138}.
\end{proof}

In fact the first distance admits a
sharper bound. Put $W_i=\mathcal R\cap
(X_i\oplus V)$ and $Y_i=\mathcal R[X_i]$.
Then
\begin{align}
 \Delta(sY_0,sY_1)
   &\le T(X_0)-T(X_1)+2\mathcal D_s(X_0)
                    +2\partial(sX_1,sX_0).
                                    \label{eq:sharp138}
\end{align}

Indeed, intersect $sW_1$ with $sX_0\oplus sV$.
This lowers the dimension by at most
$\partial(sX_1,sX_0)$, by projection to the first
coordinate modulo $sX_0$. The result lies
in $(s\mathcal R)\cap(sX_0\oplus sV)$,
in which $sW_0$ has codimension $A_s(X_0)$ by definition.
Intersect now with $sW_0$.
Projection of this intersection to the
second coordinate lands in $sY_0\cap sY_1$
and has kernel of dimension at most
$c_{K_0}(X_0)+B_s(X_0)$. Hence
\[
 r(sY_0\cap sY_1)\ge r(J)+c_D(X_1)
        -\partial(sX_1,sX_0)-c_{K_0}(X_0)
        -\mathcal D_s(X_0).
\]
Subtract twice this bound from
$r(Y_0)+r(Y_1)$ using \eqref{eq:image138}.
This proves \eqref{eq:sharp138}, which
replaces $3h$ in \eqref{eq:seven138} by
$2h$, or by $h$ if $r(X_0)=r(X_1)$.
Indeed in the latter case the two
directed distances are equal. One may
also replace $T(X_0)=T(X_1)$ by
$T(X_0)\le T(X_1)$ in this argument.

The relation and the submodules may be chosen
afresh for each reduction, provided the
comparisons used together hold for that
choice. One can also prove the two
distance bounds with different choices
if the intervening $Z_1$ is the same.

For the next height bound assume coordinate compatibility
as above, so the two losses reduce to the domain and kernel
tests. A bound $b$ in \eqref{eq:local138} follows
from a height estimate on the fixed
submodule $X_0$ when $D,K_0$ are of height
zero. In fact if each pair
$(X_0,D),(X_0,K_0)$ satisfies the loss
bound of \S\ref{sec:windows133} at a
reduction of weight $w_s$, then
\begin{equation}\label{eq:b138}
                 \mathcal D_s(X_0)\le 2H(X_0)/w_s
\end{equation}
where $H$ denotes the corresponding
height on submodules. In particular
we have no need for a height bound
uniform in the moving submodule $X_1$.

\subsection{Polynomial submodules at a prime}
\label{sec:mono139}

\sectionopening{In this subsection, we prove a local calculation which can be made before passing to a ranked regular ring. In particular it applies to maps defined by truncating integral lattices. We compare polynomial submodules at the widths $H$ and $qH$ (Lemma~\ref{lem:mono139}) and identify the two coordinates by interleaving (Corollary~\ref{cor:width139}). There are two points to check. One must compare the \emph{same} polynomial spaces at the two widths, and the depth in the coefficient ring must be measured at the \emph{smaller} width. The comparison is used in Subsection~\ref{sec:finite143}.}

Let $E$ be a nonzero commutative ring
of finite length as a module over itself.
Use length divided by the length of $E$,
denoted by $\ell$, so $\ell(E)=1$.
Here we use just additivity in short exact
sequences. For example a composition
series of the submodule followed by the
inverse images of a series of the quotient
gives this additivity, or one may intersect
a chain with the submodule and take its
images in the quotient to bound its length
by the sum of the two maximal lengths.

Write $P_b=E[T]_{<b}$ for integers $b\ge0$.
For a monic polynomial $F$ put
\[
         V_b(F)=(F)\cap P_b,\qquad
         \ell(V_b(F))=(b-\deg F)^+,
                  \qquad v^+=\max(v,0).
\]
Indeed $\deg(Ff)=\deg F+\deg f$ for nonzero $f\in E[T]$,
even in the presence of zero divisors.
The monomials of degree below $\deg F$
together with the allowed translates
$T^aF$ give a triangular basis of $P_b$
when $\deg F\le b$. In particular the
multiples are a direct summand and their
formation commutes with change of the
coefficient ring. For $A,B\subseteq P_b$
use the notation
\[
       d(A,B)=\ell(A)+\ell(B)-2\ell(A\cap B).
\]
This is the unnormalized distance.

\begin{lemma}\label{lem:mono139}
Let $q,k\ge1$ be integers. For $i$ in a
finite set $S$, let $z_i,z'_i\in E$ and
suppose
\begin{equation}\label{eq:power139}
    (T-z'_i)^q=T^q-z_i+e_i C_i(T),\qquad
                   e_i^k=0,\quad C_i\in E[T].
\end{equation}
For $H>0$ and $\psi_i\ge0$ set
\[
 \begin{aligned}
 a_i&=\lfloor H\psi_i\rfloor,&
 F&=\prod_{i\in S}(T^q-z_i)^{a_i},\\
 b_i&=\lfloor qH\psi_i\rfloor,&
 G&=\prod_{i\in S}(T-z'_i)^{b_i}.
 \end{aligned}
\]
For any $0\le w\le1$ and $b=\lfloor qHw\rfloor$
we have
\begin{equation}\label{eq:div139}
   \frac{d(V_b(F),V_b(G))}{qH}
      \le \frac{2q(k-1)+q-1}{qH}|S|.
\end{equation}
There is no distinctness assumption on the roots.
For large $k$ the following estimate improves the coefficient of $k$:
\[
 \frac{d(V_b(F),V_b(G))}{qH}
 \le \left(\frac{k+1}{2}+\frac{q-1}{q}\right)\frac{|S|}{H}.
\]
\end{lemma}
\begin{proof}
Since $0\le b_i-qa_i\le q-1$, the polynomial
\[
       B=\prod_{i\in S}(T-z'_i)^{b_i+q(k-1)}
\]
is a multiple of both $F$ and $G$. Indeed
in the expansion of the right side of
\eqref{eq:power139} to the power $a_i+k-1$,
each term contains at least $a_i$ factors
$T^q-z_i$ or at least $k$ factors $e_i$.
Take the product of these divisibilities
and use $b_i+q(k-1)\ge q(a_i+k-1)$.
Since $V_b(B)$ is contained in both
submodules, the distance is at most
\[
     (\deg B-\deg F)+(\deg B-\deg G)
     =\sum_{i\in S}\big(2q(k-1)+b_i-qa_i\big).
\]
This proves \eqref{eq:div139}, including
the case $\deg B>b$.

\proofstep{A bound using the powers of each nilpotent}
First lower every $b_i$ to $qa_i$. By inclusion and the length
formula this introduces an error of at most $(q-1)|S|$ in distance. Change the
resulting factors to those of $F$ one at a time. The errors add
as upper bounds since for three submodules $U,V,W$
\[
 (U\cap V)+(V\cap W)\subseteq V,\qquad
 (U\cap V)\cap(V\cap W)\subseteq U\cap W,
\]
giving the triangle inequality.

At each change remove the common monic product of the other factors
and subtract its degree from $b$, replacing a negative cutoff by zero.
Multiplication by this product identifies both submodules and their
intersection with the original ones. Write the remaining factors as
$A^n,B^n$, with $A=T^q-z_i$, $B=A+eC=(T-z'_i)^q$,
$e=e_i$, $C=C_i$ and $n=a_i$. The two submodules have equal length.
Their distance is twice the length of the image of the allowed
multiples of $B^n$ modulo $A^n$, hence at most twice the length
of the image of
\[
 E[T]\longrightarrow E[T]/(A^n),\qquad f\longmapsto B^nf.
\]
The case $n=0$ is immediate. Otherwise use the basis $T^r A^h$
with $0\le r<q$, $h\ge0$, triangular by degree. Index the blocks
of the target by the exponents $n-j$ for $1\le j\le n$. The block from
$h$ to $j$ is divisible by $e^{h+j}$. Indeed a term containing
$e^a C^a A^{n-a+h} T^r$ can contribute only for $a\ge h+j$,
since expanding $C^a T^r$ adds only nonnegative powers of $A$.
Thus the blocks have the form $e^j M_{jh}e^h$ with $q$ by $q$
matrices over $E$, and columns with $h\ge k$ vanish.

Put $m=\lfloor(k-1)/2\rfloor$ and
$w_i=\ell(e^i E/e^{i+1}E)$ for $0\le i<k$.
After the multiplication by $e^h$ on the source restrict
$\bigoplus_{h=0}^{k-1}(e^h E)^q$ to vectors with all entries in
$e^m E$. The quotient has length
$q\sum_{i<m}(i+1)w_i$, by summing the layers from $h$ to $m-1$
for each $h<m$. The restricted image lies in
$\bigoplus_{j=1}^n(e^{j+m} E)^q$, of length at most
$q\sum_{m<i<k}(i-m)w_i$. Adding these errors bounds the full
image length by $q\sum_{i<k}c_i w_i$, where
\[
 (c_0,\ldots,c_{k-1})=(1,\ldots,m,0,1,\ldots,k-1-m)
\]
with empty positive ranges omitted. Multiplication by $e$ maps
each layer onto the next, so
$w_0\ge w_1\ge\cdots\ge w_{k-1}$ and $\sum_{i<k}w_i=1$. With $w_k=0$ the weighted mean is a convex combination
of the first $s$ terms' averages with weights
$s(w_{s-1}-w_s)$, $1\le s\le k$, by telescoping.
For $s\le m$ the average is $(s+1)/2$. For $s>m$ it is
\[
 \frac{m(m+1)+(s-m)(s-m-1)}{2s}.
\]
Both are at most $(k+1)/4$ since $m+1$ and $k-m-1$ are at
most $(k+1)/2$. Doubling the image bound and restoring the
rounding error proves the second estimate.
\end{proof}

For $q=1$ the hypothesis is satisfied if
$(z_i-z'_i)^k=0$. For $q=p^d$, $p$ prime,
$d\ge1$, it suffices that $p^k=0$ in $E$
and $(z'_i)^q-z_i\in pE$. Indeed the binomial
coefficients $\binom pj$ are multiples
of $p$ for $0<j<p$, so iteration gives
\eqref{eq:power139} with $e_i=p$.
For $E=\mathbb Z/p^k\mathbb Z$ one may
take $z_i=z'_i$ arbitrary, since
$x^p=x$ for $x\in\mathbb F_p$, as
$x\mapsto x^p$ is a ring homomorphism of $\mathbb F_p$
fixing $1$.

In particular the assertion
applies to images of elements of a number
field under any embedding into $\Q_p$ at
which the elements are integral. A fixed
finite list of elements is integral for
all such embeddings outside finitely many
rational primes. Multiply the list by a
common nonzero integer to make it algebraically
integral and exclude primes dividing
this integer.

\subsubsection{The comparison of the two coordinates}
The monic polynomial at width $H$ is
$F_0=\prod_i(T-z_i)^{a_i}$. Its occurrence
as $F_0(T^q)$ at width $qH$ has the following
precise meaning. Under
\[
 (f_0,\ldots,f_{q-1})\longmapsto
                       \sum_{r=0}^{q-1}T^r f_r(T^q)
\]
the direct sum of $q$ copies of
$V_{\lfloor Hw\rfloor}(F_0)$ is
$V_{q\lfloor Hw\rfloor}(F)$.
To see surjectivity, separate the quotient
by $F$ into its residue classes of degrees
modulo $q$. The nonzero terms from different
classes have different degrees, so each
satisfies the same upper cutoff. The
remaining difference from $V_b(F)$ has
length at most $q-1$.

The same calculation
for the ambient spaces uses $w=1$ and
$F_0=1$. Thus the two widths can be compared
by interleaving $q$ copies, with an error
at most $1/H$ after division by $qH$.
When several summands use the same
polynomial coordinate, this single
identification works for all their
choices of roots, orders and cutoffs.

\begin{corollary}\label{cor:width139}
Take a parameter $T_0\to\infty$,
and fix $t\in\mathbb R$ and $u>0$.
For each of at most $W$ summands let
\[
    H=e^t u T_0,\qquad
    \frac{|S|}{u}\le K^2 .
\]
Here $u$ may vary with the summand.
Suppose \eqref{eq:power139} holds and
$\limsup k/T_0\le d_0\theta e^t$ with
$d_0,\theta>0$. With the preceding
interleaving the sum of the normalized
distances between the two models is at most
\begin{equation}\label{eq:mono139}
                2K^2d_0 W\theta
\end{equation}
in the limit superior. This remains true
with free tensor factors in the other
coordinates, where the rank is divided
also by the product of their widths.
In fact the limit superior is at most $K^2d_0 W\theta/2$.
\end{corollary}
\begin{proof}
Each summand contributes at most
$2|S|d_0\theta/u$ by \eqref{eq:div139}
and the preceding error estimate. Tensoring
with a finite free module takes a direct
sum of copies, preserving intersections
and multiplying lengths by its rank.
For the improved assertion, the second estimate of
Lemma~\ref{lem:mono139} and the interleaving error give at most
\[
 \frac{(k+3)|S|/2+1}{e^t u T_0}
 \le \frac{K^2(k+3)}{2e^t T_0}+\frac{1}{e^t u T_0}
\]
per summand. Each $u$ is fixed and positive, so taking the limit
superior and summing over the fixed finite list gives the claim.
\end{proof}

For example $u=u_0 D$, $D\ge X^n>0$,
$u_0^{-1}\le K$ and $|S|\le K X^n$
give exactly this bound. For $q=p$
the limit in the proof is taken with $p$
fixed. Thus one may subsequently use
the estimate at arbitrarily large $p$.
What is needed in a limiting model is a
realization of its two reduced polynomial
coordinates by this interleaving or a
rank-preserving equivalent of it. Mere
preservation of the two ranks separately
would not identify their intersection.

\subsection{Changing the width in an intersection test}
\label{sec:near140}

\sectionopening{In this subsection, we prove that the normalized intersection dimensions $f_{T_0}(t)$ of \eqref{eq:tensor140} have Lipschitz limits in the scale $t$ (Proposition~\ref{prop:near140}). This comparison is made before reduction. Here all spaces in the finite calculation are vector spaces over the same field, with no restriction on its characteristic. We describe in detail the placement of the variables, since a test may couple several polynomial coordinates. The result is used in Subsection~\ref{sec:finite143}.}

Take $a$ coordinates and $W$ summands.
A summand $\sigma$ specifies one coordinate
$j=j(\sigma)$, a cutoff $0\le w_\sigma\le1$,
a finite list of roots $z_{\sigma i}$ and
orders $\psi_{\sigma i}\ge0$. At scale $t$
the widths are
\[
       H_j(t)=u_j e^t T_0,\qquad
       n_j(t)=\lfloor H_j(t)\rfloor,\qquad
       u_j>0 .
\]
Assume $T_0$ large enough for all $n_j(t)$
in use to be positive. Let
\[
  B_t=\bigotimes_{j=1}^a P_{n_j(t)},\qquad
  A_{\sigma,t}
    =V_{\lfloor H_j(t)w_\sigma\rfloor}
       \left(\prod_i (T-z_{\sigma i})^{
                    \lfloor H_j(t)\psi_{\sigma i}\rfloor}\right)
          \subseteq P_{n_j(t)} .
\]
Write $B_{\sigma,t}$ for $B_t$ with factor $j$
replaced by $A_{\sigma,t}$. Take an auxiliary
nonzero finite-dimensional vector space $E_0$
and a subspace $C\subseteq E_0^{\oplus W}$.
Put
\begin{align}
    X_t &=\bigoplus_{\sigma=1}^W E_0\otimes B_{\sigma,t},
       & C_t &=C\otimes B_t,\label{eq:tensor140}\\
    f_{T_0}(t)&=\frac{\dim(X_t\cap C_t)}
                         {\dim E_0\,\dim B_t}.\nonumber
\end{align}
Repeated uses of coordinate $j$ need not
have the same data $w_\sigma,z_{\sigma i},
\psi_{\sigma i}$. The coefficient space
$C$ is allowed to vary with $T_0$, but
it is the same for the two scales in a
comparison.

\begin{proposition}\label{prop:near140}
Let $f(t)$ be a simultaneous limit of
\eqref{eq:tensor140} as $T_0\to\infty$,
for example an ultralimit. For a fixed
finite list of summands and fixed data,
\begin{equation}\label{eq:near140}
       |f(t)-f(t')|
        \le W(1-e^{-|t-t'|})\le W|t-t'|.
\end{equation}
For a comparison of just two arguments
it suffices that the two ranks be obtained
by this procedure with a common $C$,
possibly depending on the pair.

More precisely, let $E_\sigma$ denote the $\sigma$-th copy of
$E_0$ and $\pi_\sigma$ the projection onto it. Put
\[
 d_\sigma=(w_\sigma-\textstyle\sum_i\psi_{\sigma i})^+,\qquad
 \lambda_\sigma=
 \frac{\dim\pi_\sigma C-\dim(C\cap E_\sigma)}{\dim E_0}.
\]
With $r_0=e^{-|t-t'|}$ the first upper bound can be replaced by
\[
 \limsup_{T_0\to\infty}\sum_\sigma
 \lambda_\sigma\min\{d_\sigma,1-d_\sigma,(1-r_0)w_\sigma\}.
\]
If the second test uses $C'$ in the same coefficient space, add
inside the limit superior the quantity
\[
 \eta=\frac{\max\{\dim C,\dim C'\}-\dim(C\cap C')}{\dim E_0}.
\]
Here the limit superior is along the chosen simultaneous limit.
\end{proposition}

\begin{proof}
\proofstep{Extension}
Suppose $t\le t'$ and put $r_0=e^{t-t'}$.
Extend each calculation by tensoring with
the full polynomial spaces of the other
one. The ambient space is now
$E_0^{\oplus W}\otimes B_t\otimes B_{t'}$
and the common test is
$C\otimes B_t\otimes B_{t'}$. Divide
dimensions by $\dim E_0\,\dim B_t\,\dim B_{t'}$.
These extensions do not change either
normalized intersection dimension, by
taking bases in the new factors.

\proofstep{A change of basis}
In the two factors for coordinate $j$
write $n=n_j(t)$, $N=n_j(t')$. On $P_n\otimes P_N$ use
\[
 T^b\otimes T^c\longmapsto
 \begin{cases}
 T^c\otimes T^b & b,c<n,\\
 T^b\otimes T^c & \text{otherwise}.
 \end{cases}
\]
The product of these changes of basis over
all $j$, applied identically on each
summand, preserves the common test.
Apply it to the extended submodule of smaller width
and leave the submodule of larger width unchanged.

\proofstep{One summand}
Fix a summand with distinguished coordinate
$j$. Write $A=A_{\sigma,t}$, $A'=A_{\sigma,t'}$
and $b_0=\lfloor H_j(t)w_\sigma\rfloor$.
Then $A'\cap P_{b_0}\subseteq A$ because
all the required multiplicities in $A'$
are at least as large. Thus
\[
             P_n\otimes(A'\cap P_{b_0})
\]
is common to $P_n\otimes A'$ and the
transformed $A\otimes P_N$. The other
polynomial factors are unrestricted.
Its codimension in the first of these
spaces, divided by $nN$, is at most
\[
      \frac{\lfloor H_j(t')w_\sigma\rfloor-b_0}{N}
                   \longrightarrow (1-r_0)w_\sigma .
\]
The normalized dimensions of both spaces
tend to $(w_\sigma-\sum_i\psi_{\sigma i})^+$.
Consequently the limiting directed excess
in either direction is at most $1-r_0$.
Sum over the summands. Intersecting with
a fixed test cannot increase a directed
excess, since the corresponding quotient
injects into the original quotient. This
proves the first bound. For the second use
$1-e^{-v}=\int_0^v e^{-w}\,dw\le v$ for $v\ge0$.

\proofstep{The part of the test coupling different summands}
Write $L_\sigma=C\cap E_\sigma$ and choose a complement
$J_\sigma$ to $L_\sigma$ in $\pi_\sigma C$. Then
\[
 C=\bigoplus_\sigma L_\sigma\ \oplus\
     \left(C\cap\bigoplus_\sigma J_\sigma\right).
\]
Indeed the individual $L_\sigma$ components can be subtracted
inside $C$. In the intersection defining $f_{T_0}$ the same
splitting holds because the summand condition is membership in
$E_\sigma\otimes B_{\sigma,t}$, preserved by every projection
on the coefficient factor. Thus the contributions from the
$L_\sigma$ at the two scales differ by at most
\[
 \sum_\sigma\frac{\dim L_\sigma}{\dim E_0}
 \left|\frac{\dim B_{\sigma,t}}{\dim B_t}
        -\frac{\dim B_{\sigma,t'}}{\dim B_{t'}}\right|=o(1),
\]
since both ratios tend to $d_\sigma$ and the weights are bounded
by one. For the remaining test each directed excess in the
preceding comparison is multiplied by $\dim J_\sigma/\dim E_0
=\lambda_\sigma$. Before multiplication, it is also bounded by
the normalized dimension of the source and the normalized
codimension of the target, since the quotient embeds in the
ambient space modulo the target. These tend to $d_\sigma$ and
$1-d_\sigma$, respectively. Taking the minimum with the cutoff
bound proves the refinement. Finally change $C$ to $C'$ at the
second scale. The two directed excesses of the tests after
tensoring and normalization are at most $\eta$, and intersection
can only decrease them. This proves the stated perturbation bound.
\end{proof}

The product of changes of basis is
essential when $C$ has entries coupling
the different summands. Its invariance
here follows from the tensor placement
in \eqref{eq:tensor140}. In an abstract
application with auxiliary coefficients,
one must be able to choose the polynomial
coordinates independently of the given
test. For the last test of
\eqref{eq:shift138} the coefficient
$D_{Z_1}$ must be fixed \emph{before}
choosing those new coordinates. No
height bound on that coefficient enters
Proposition~\ref{prop:near140}.

Equal dimensions of the two coefficient spaces alone give no
control as $t'\to t$. For instance take two summands, $\dim E_0=1$,
empty root lists and cutoffs $1,0$. The first coordinate line as
test gives normalized intersection one at every scale, and the
second gives zero. Here both coupling weights vanish and the full
error $\eta=1$ is attained.

\subsection{Constancy from two tests at a prime}
\label{sec:flat141}

\sectionopening{In this subsection, we pass from uniform continuity to constancy using primes of degree one (Theorem~\ref{thm:flat141}), with the weights of Proposition~\ref{prop:prime133}. The formulation only refers to scalar ranks. It does not require an action of prime dilations on the whole lattice of submodules. Corollary~\ref{cor:flat141} states the criterion for intersection ranks, and Theorem~\ref{thm:flat141} is applied in Subsection~\ref{sec:finite143}.}

\begin{theorem}\label{thm:flat141}
Let $f:\mathbb R\to\mathbb R$ be uniformly
continuous. Use the pairs $(p,\alpha)$ of
Proposition~\ref{prop:prime133} for one
fixed number field, omitting finitely
many rational primes. Assume the following
for a constant $A\ge0$ and all sufficiently
small $\theta>0$. Fix $x$ and set
\[
        y_p=x-\log p,\qquad
        w_p=\theta e^{y_p}\log p.
\]
Suppose for each pair there are two
numbers $g_{p,\alpha}(x),g_{p,\alpha}(y_p)$
such that
\begin{equation}\label{eq:close141}
   |g_{p,\alpha}(x)-g_{p,\alpha}(y_p)|\le A\theta .
\end{equation}
For every $\epsilon>0$ suppose there
are nonnegative $b_{p,\alpha}$ and a
finite $B$, which may depend on
$x,\theta,\epsilon$, with
\begin{align}
 |g_{p,\alpha}(x)-f(x)|
     &\le b_{p,\alpha}+\epsilon,&
 \sum_{p,\alpha} w_p b_{p,\alpha}&<\infty,
                                     \label{eq:fixed141}\\
 |g_{p,\alpha}(y_p)-f(y_p)|
     &\le B e^{y_p}/w_p+\epsilon .
                                     \label{eq:move141}
\end{align}
Then $f$ is constant. It suffices to
have the inequalities outside a finite
exceptional set for each fixed choice
of the parameters.

In fact ordinary continuity suffices. In this case one can even
replace the summability in \eqref{eq:fixed141} by
\[
 \sum_{\log p<N,\ \alpha} w_p\min(1,b_{p,\alpha})=o(N)
 \qquad(N\to\infty).
\]
The estimate need only hold pointwise in $x,\theta,\epsilon$.
\end{theorem}

\begin{proof}
Fix $0<\delta<1/2$ and consider
\[
         R+x\le\log p<R+x+\delta .
\]
By Proposition~\ref{prop:prime133}, or
the last weighted asymptotic in its proof,
the total weight $w_p$ of pairs in this
interval has limit inferior at least
$\theta e^x(1-e^{-\delta})$. Indeed
use $1/p\ge e^{-R-x-\delta}$ and sum
$\log p$. The tail of the convergent sum
in \eqref{eq:fixed141} tends to zero.
Thus for every sufficiently large $R$
we may choose a pair in this interval
with $b_{p,\alpha}=o(1)$ as $R\to\infty$.
For that pair the first term in
\eqref{eq:move141} is $B/(\theta\log p)$.
Since $|y_p+R|\le\delta$, we obtain
\[
  \limsup_{R\to\infty}|f(x)-f(-R)|
               \le A\theta+2\epsilon+\omega(\delta),
\]
where $\omega(\delta)$ is the supremum
of $|f(u)-f(v)|$ for $|u-v|\le\delta$,
finite for sufficiently small $\delta$.
Send $\delta,\epsilon,\theta$ to zero.
The full limit at $-\infty$ is $f(x)$
for each fixed $x$, proving the assertion.

\proofstep{Averaging when only continuity is known}
Write $\mu$ for the measure placing mass $(\log p)/p$ at $\log p$
for every pair, with multiplicities. For any fixed $h>0$,
\[
 \mu([v,v+h))=h+o(1)\quad(v\to\infty),\qquad
 \mu([0,N))=N+o(N).
\]
Indeed split $[v,v+h)$ into $m$ equal parts of length $l=h/m$.
On each part $[a,a+l)$ the asymptotic
$\sum_{p<z,\alpha}\log p=z+o(z)$ from
Proposition~\ref{prop:prime133} and the endpoint bounds on $1/p$
give lower and upper bounds $1-e^{-l}+o(1)$ and $e^l-1+o(1)$.
Sum first for fixed $m$, then let $m$ tend to infinity.
The second assertion follows by summing over unit intervals,
since the average of errors tending to zero tends to zero.
In particular all translates of a fixed bounded interval have
bounded mass.

Put $F=f/(1+|f|)$. The map $\xi\mapsto\xi/(1+|\xi|)$ on $\R$ is injective and
$1$-Lipschitz by its derivative. For positive integers $N$ define
\[
 U_N(x)=\frac1N\int_{[0,N)} F(x-v)\,d\mu(v).
\]
For fixed $x,\theta,\epsilon$ the difference
$|F(x)-F(y_p)|$ away from the exceptions is bounded by
\[
 A\theta+2\epsilon+2\min(1,b_{p,\alpha})
                    +\frac{|B|}{\theta\log p}.
\]
This follows by the triangle inequality when $b_{p,\alpha}<1$
and by boundedness otherwise. The exceptional pairs contribute $O(1/N)$
in the average. The truncated losses contribute $o(1)$ since
$w_p=\theta e^x(\log p)/p$. The last term contributes $o(1)$
by splitting at a fixed large $\log p$ and then increasing that
threshold. Thus
$\limsup_N|U_N(x)-F(x)|\le A\theta+2\epsilon$.
Letting the tolerances decrease proves pointwise convergence.
The functions $U_N$ use no auxiliary choices depending on $x$.

For any bounded interval $I=[a,b)$ of positive length, the averages
of $U_N$ on $I$ therefore tend to the average of $F$ there.
Indeed the continuous functions $U_N$ are uniformly bounded by
the mass estimate. For each $\delta>0$ the sets
$\{x\in I:\ |U_n(x)-F(x)|>\delta\text{ for some }n\ge N\}$
decrease to the empty set as $N\to\infty$, so their
lengths tend to zero by countable additivity. Off these sets the
error is at most $\delta$.

On the other hand, translating the variable in each finite sum gives
\[
 \int_I U_N(x)\,dx
 =\frac1N\int_{\mathbb R} F(y)\,
       \mu\big([0,N)\cap[a-y,b-y)\big)\,dy
 =\frac{b-a}{N}\int_{-N}^0 F(y)\,dy+o(1).
\]
For the last equality the mass is zero outside $[a-N,b]$ and
bounded throughout. On $[b-N,a]$ it equals $b-a+o(1)$ as
$-y\to\infty$, independently of $N$ there. The two end intervals
and the change to $[-N,0]$ contribute $O_I(1/N)$ after division.
The remaining error tends to zero by first excluding a bounded
interval near $a$ and then making the error on the rest arbitrarily
small. Thus every interval average of $F$ is the limit of the
same sequence. Shrinking intervals to points and using continuity
proves constancy of $F$ and hence of $f$.
\end{proof}

\begin{corollary}\label{cor:flat141}
Let $f(t)=r(X_t\cap C)$ be uniformly
continuous. For each fixed $x,\theta$
suppose that for the above pairs there
are reductions $s=s_{p,\alpha}$ preserving
order and rank, with
\[
             \Delta(sX_x,sX_{y_p})\le A\theta .
\]
Suppose for each $\epsilon>0$ there are
approximations $\widehat X_t$ with
$\Delta(\widehat X_t,X_t)\le\epsilon$
and a finite $B_\epsilon$ such that
\begin{align}
 \sum_{p,\alpha} w_p L_s(\widehat X_x,C)&<\infty,&
 w_p L_s(\widehat X_{y_p},C)&\le B_\epsilon e^{y_p}.
                                      \label{eq:loss141}
\end{align}
Then $f$ is constant.
Again it suffices that $f$ be continuous and that the first
sum in \eqref{eq:loss141}, restricted to $\log p<N$, be $o(N)$.
\end{corollary}
\begin{proof}
Take $g_{p,\alpha}(t)=r(sX_t\cap sC)$
for $t=x,y_p$. Equation~\eqref{eq:close141}
follows by the directed excess bound on
intersections. The error $g_{p,\alpha}(t)-f(t)$
equals $L_s(X_t,C)$. By contraction,
\[
 |L_s(\widehat X_t,C)-L_s(X_t,C)|
 \le\Delta(s\widehat X_t,sX_t)+\Delta(\widehat X_t,X_t)
 \le2\epsilon.
\]
Apply
Theorem~\ref{thm:flat141} with tolerance
$2\epsilon$.
\end{proof}

For example \eqref{eq:loss141} follows
from the summation rule
\eqref{eq:lossbound133} on the modules
in question if $C$ is neutral,
$H(\widehat X_t)\le B_\epsilon e^t$
and every finite set of the pairs is
disjoint. For the second estimate use
a singleton. The factor $e^{y_p}$ in
that estimate is important. A finite
height for each $t$ without a growth
estimate at $-\infty$ would leave a
moving constant divided by the small
weight $w_p$. Only the first test of
\eqref{eq:local138} will need constancy,
and it suffices to apply this result
separately to $C=D,K_0$.

\subsection{A finite determinant estimate with varying coefficient fields}
\label{sec:valuation142}

\sectionopening{In this subsection, we prepare an arithmetic realization of the two scalar comparisons of Subsections~\ref{sec:near140} and~\ref{sec:flat141}. The coefficients of a test are allowed to lie in extensions of unbounded degree. We give the exact estimate on subspaces of an ordinary vector space (Proposition~\ref{prop:det142}). It uses the height \eqref{eq:height142} of the subspace, with no choice of a basis of small height. The estimate is used in Subsection~\ref{sec:finite143}.}

\subsubsection{Valuations and normalization}
For a number field $L$ use all embeddings
$\sigma:L\to\C$ and, for each rational
prime $p$, all embeddings
$\tau:L\to\overline{\Q}_p$. Fix an extension
of $v_p$ to the latter algebraically closed
field with $v_p(p)=1$. We recall an elementary
construction to make explicit what properties
of this extension are needed.

In the algebraic closure take a maximal
local subring $(A,\mathfrak m)$ dominating
$\mathbb Z_p$ by Zorn's lemma, ordering
local rings by inclusion with contraction
of maximal ideals. A chain has upper bound
the union with the union of the maximal
ideals, since elements outside that union
are units.

For any nonzero $z$ outside
$A$, $\mathfrak m A[z]=A[z]$, since otherwise
localization at a maximal ideal containing
$\mathfrak m$ gives a proper enlargement.
Thus $1=\sum_{i=0}^b a_i z^i$ with
$a_i\in\mathfrak m$ and $b\ge1$.
As $1-a_0$ is a unit, $z^{-1}$ satisfies
a monic equation over $A$. The finite
nonzero $A$-module $M=A[z^{-1}]$ satisfies
$\mathfrak m M\ne M$. Otherwise a finite
list of generators would equal its product
with a matrix over $\mathfrak m$, and
subtracting this matrix from the identity
gives an invertible matrix by its determinant.
Localizing again shows $z^{-1}\in A$.

Hence $y_1/y_2\in A$ or $y_2/y_1\in A$ for all nonzero
$y_1,y_2$ in the algebraic closure. The
multiplicative group modulo $A^\times$,
written additively, is totally ordered by
declaring the image of $A\setminus\{0\}$
nonnegative. Denote this map by $v$ and
set $v(0)=+\infty$. Factoring out a term
of least value shows that
$v(y_1+\cdots+y_n)\ge\min_i v(y_i)$ for $y_1,\ldots,y_n$
in the algebraic closure, with equality if
the minimum is attained at only one index $i$. On
$\Q_p^\times$, $v$ is $v_p$ times $v(p)>0$.

For a nonzero $z$ of degree at most $d$
over $\Q_p$, at least two terms of its
minimal polynomial at $z$ have equal
least value. Therefore $jv(z)$ is an
integer multiple of $v(p)$ for some
$1\le j\le d$. This identifies the entire
value group with a subgroup of $\Q$ by
taking $v(p)=1$, since an ordered group
has no torsion. We use $v_p$ for the
resulting valuation.

The same argument
over $\Q$ shows that on $\tau(L)$ the
values form a discrete group, contained
in $\frac{1}{d!}\mathbb Z$ for $d=[L:\Q]$.
The valuation ring there has a generator
$\varpi$ of least positive value $1/e$,
$e$ a positive integer, and every nonzero
ideal is principal by taking an element
of minimum valuation.

Write $v_\tau=v_p\circ\tau$ and
$\mathcal O_\tau=\{z\in L:v_\tau(z)\ge0\}$.
For $\lambda\in L^\times$ we have
\begin{equation}\label{eq:norm142}
   \sum_\sigma\log|\sigma\lambda|
           =\sum_{p,\tau}v_\tau(\lambda)\log p .
\end{equation}
Indeed both products of conjugates, at
infinity and at each prime, give the
same rational norm, the signed constant
term of the minimal polynomial raised to
$[L:\Q(\lambda)]$.
 This follows by counting
extensions of each embedding through
successive simple separable extensions.
Factor the rational norm into primes.
There are only finitely many contributions,
since a common integer multiple of
$\lambda$ and of $\lambda^{-1}$ is integral
and roots of a monic integral polynomial
have nonnegative valuation by the least
term argument.

\subsubsection{Subspace heights and reductions}
For an $r$-dimensional subspace $U\subset L^N$
write $c=(c_I)$ for the nonzero vector
of all $r$-row minors of a basis matrix
with $r$ columns. For $r=0$ use $c=1$.
Use Euclidean length at the infinite
places and set
\begin{equation}\label{eq:height142}
 h(U)=\frac{1}{[L:\Q]}\left(
    \sum_\sigma\log\|\sigma c\|_2
            -\sum_{p,\tau}\min_I v_\tau(c_I)\log p\right).
\end{equation}
A change of basis scales $c$ by a nonzero
scalar, so \eqref{eq:norm142} gives
independence of the basis. One has
$h(U)\ge0$ by comparison to any one
nonzero coordinate. Counting extensions
of embeddings gives invariance under
extension of $L$. It is additive on
external direct sums in different
coordinate blocks, since the nonzero
minors are products and the squared
Euclidean norms multiply. In particular
$h(U\otimes L^b)=b\,h(U)$ for the full coordinate space $L^b$.

For an integer $k\ge1$ define $\overline U$
by reducing $U\cap\mathcal O_\tau^N$
modulo $p^k$ in the ambient space. In
this subsection the bar depends on both
$\tau$ and $k$. Take a basis matrix as
above and choose an $r$-row minor with
least valuation. Normalize its submatrix
to the identity by changing the basis.
By Cramer's rule the entries are integral
at $\tau$. The identity submatrix
shows that these columns form a basis
of $U\cap\mathcal O_\tau^N$, and reduce
to a free summand of rank $r$.

Use the length function $\ell$ of
\S\ref{sec:mono139} for
$E=\mathcal O_\tau/(p^k)$. The length
before normalization is $ek$, since
$p^k$ is a unit times $\varpi^{ek}$
and successive powers of $\varpi$
give a filtration with simple quotients.
The reduction is order preserving and
$\ell(\overline U)=r$.

\begin{proposition}\label{prop:det142}
For subspaces $U,V\subset L^N$ put
\[
 b_{\tau,k}(U,V)=
 \ell(\overline U\cap\overline V)-\dim_L(U\cap V).
\]
Then $b_{\tau,k}(U,V)\ge0$. For any
finite selection of pairs $(p,\tau)$,
with one arbitrary positive integer
$k=k_\tau$ for each, we have
\begin{equation}\label{eq:det142}
 \frac{1}{[L:\Q]}
    \sum_{p,\tau\ {\rm selected}}
          k_\tau \log p\, b_{\tau,k_\tau}(U,V)
      \le h(U)+h(V)-h(U+V)-h(U\cap V).
\end{equation}
More precisely, set
\[
 D_{\rm fin}(U,V)=\frac{1}{[L:\Q]}\sum_{p,\tau}
      \log p\,\sup_{k\ge1} k b_{\tau,k}(U,V).
\]
This quantity is unchanged under extension of $L$, and
\[
 \frac{1}{[L:\Q]}
    \sum_{p,\tau\ {\rm selected}}
          k_\tau \log p\, b_{\tau,k_\tau}(U,V)
 \le D_{\rm fin}(U,V)
 \le h(U)+h(V)-h(U+V)-h(U\cap V).
\]
The supremum at each embedding
is attained for all sufficiently large depths, with no uniformity
in the subspaces required.
\end{proposition}

\begin{proof}
\proofstep{Compatible bases}
Order and length preservation give
nonnegativity and
\[
 b_{\tau,k}(U,V)
       =\dim_L(U+V)-\ell(\overline U+\overline V).
\]
Write $I=U\cap V$ and $S=U+V$.
Use a basis of $I$ followed by additional
columns for $U$, then additional columns
for $V$. This gives compatible bases
of $I,U,V,S$ with exterior coordinate
vectors $c_I,c_U,c_V,c_S$ respectively.
Set $\mu_\tau(c)=\min_J v_\tau(c_J)$.

\proofstep{Finite places}
At $\tau$ use a locally normalized basis
of $I$ and extend it to integral bases
of $U\cap\mathcal O_\tau^N$ and
$V\cap\mathcal O_\tau^N$. Explicitly,
project to its identity rows and split
by the columns of that basis. Normalize
bases of the two kernels by the same
minimum minor procedure, giving the
desired extensions. Each extended matrix
has a unit minor since the identity
rows of the first basis vanish on the
kernel columns. Concatenate with the
common columns used only once. The minimum
valuation of the full column minors is
\begin{equation}\label{eq:mu142}
       a_\tau=\mu_\tau(c_S)+\mu_\tau(c_I)
                 -\mu_\tau(c_U)-\mu_\tau(c_V).
\end{equation}
Indeed the determinant of the change
of basis on $S$ is the product of those
on $U,V$ divided by that on $I$, by
the block triangular form, and the three
locally chosen bases have minimum minor
valuation zero.

The reduced column image is
$\overline U+\overline V$. We claim that
$k b_{\tau,k}(U,V)\le a_\tau$. Select the
square submatrix attaining the minimum
in \eqref{eq:mu142}. Projection to those rows actually
preserves the reduced image length. In fact each omitted row
is a linear combination of the selected rows, and by Cramer's
rule its coefficients are ratios of full minors to the selected
minor, up to signs. They are integral by minimality. Thus even
after reduction the full image is the graph of a linear map
on the projected image.
Over $\mathcal O_\tau$, row and column
operations by invertible matrices
diagonalize the submatrix. Move a nonzero
entry of least valuation to the upper
left, clear its row and column since it
divides all entries, and iterate on the
remaining block. A diagonal entry of value
$v$ has normalized image length
$1-\min(v/k,1)$, by the filtration above.
Thus for the diagonal valuations $v_i$,
\[
 k b_{\tau,k}(U,V)=\sum_i\min(v_i,k)\le\sum_i v_i=a_\tau.
\]
The empty minor equals $1$ and has valuation zero.

Consequently $k b_{\tau,k}$ increases weakly to $a_\tau$ and
equals it once $k\ge v_i$ for every $i$. The same normalized
bases and diagonalization work at every extension of $\tau$,
since integral entries remain integral and unit minors remain
units. Although the length of the coefficient ring can change,
the valuations $v_i$ with $v_p(p)=1$ do not. Thus the losses
at each fixed depth are preserved. By \eqref{eq:mu142} only
finitely many $a_\tau$ are nonzero, since each of the four
fixed minor vectors has only finitely many nonzero entries and
each nonzero entry is a unit away from finitely many primes.
Counting extensions now proves the asserted invariance of
$D_{\rm fin}$.

\proofstep{Infinite places}
At each infinite place,
\begin{equation}\label{eq:arch142}
       \|\sigma c_S\|_2\|\sigma c_I\|_2
            \le \|\sigma c_U\|_2\|\sigma c_V\|_2.
\end{equation}
Indeed, for a matrix $A$ with columns $a_j$ and full
column minors $\det A_I$,
\[
 \sum_I|\det A_I|^2=\det(A^*A)
 =\prod_j\operatorname{dist}\big(a_j,\operatorname{span}\{a_i:i<j\}\big)^2 .
\]
Expand in rows for the first equality, since repeated rows
contribute zero by alternation. For the second subtract
successive orthogonal projections. In the basis of $S$ the
additional columns for $V$ have at least
as many predecessors as in the basis
of $V$, with the same initial columns
for $I$. This gives \eqref{eq:arch142}.
Now sum $a_\tau\log p$ over all finite
places with embeddings counted as above.
Equations~\eqref{eq:height142},
\eqref{eq:mu142} and \eqref{eq:arch142}
give the exact identity
\[
 \begin{aligned}
 &h(U)+h(V)-h(S)-h(I)\\
 &\quad=D_{\rm fin}(U,V)+\frac1{[L:\Q]}\sum_\sigma
    \log\frac{\|\sigma c_U\|_2\|\sigma c_V\|_2}
              {\|\sigma c_S\|_2\|\sigma c_I\|_2}.
 \end{aligned}
\]
Each logarithm is nonnegative. This proves both bounds.
\end{proof}

For example, in $L=\Q(\sqrt p)$ take the lines spanned by
$(1,0)$ and $(1,\sqrt p)$. At either embedding above $p$ the
diagonal valuations are $0,1/2$, so the excess is $1/(2k)$
and $D_{\rm fin}=(\log p)/2$. The two embeddings count separately
even though they give the same valuation. In contrast, for the
rational lines spanned by $(1,0)$ and $(M,1)$ with $M\in\mathbb Z$,
the determinant is one at every finite place. All losses vanish
while the height difference is $\tfrac12\log(1+M^2)$.

\subsection{A scale theorem for polynomial intersection ranks}
\label{sec:finite143}

\sectionopening{In this subsection, we prove that the normalized intersection dimensions $f_{T_0}$ of \eqref{eq:tensor140} become independent of the scale when the roots are algebraic and the coefficient space has small height (Theorem~\ref{thm:finite143}). The proof combines Corollary~\ref{cor:width139}, Proposition~\ref{prop:near140}, Theorem~\ref{thm:flat141} and Proposition~\ref{prop:det142}. We also give a sufficient condition involving only losses at finite primes. Both versions require a common coefficient space across scales and neither requires an ambient action. In particular the two fixed coefficients of Subsection~\ref{sec:rule138} can be treated individually when they have such a realization.}

\begin{theorem}\label{thm:finite143}
In \eqref{eq:tensor140} suppose the roots
are fixed algebraic numbers, all in one
number field $F$. Keep the widths $u_j$,
orders, cutoffs and list of summands fixed.
Use $E_0=L^{b_0}$ with $L$ any number
field containing $F$. Both $b_0\ge1$
and $L$ may vary with $T_0$. Let
$C\subseteq E_0^{\oplus W}$ be arbitrary,
the same at all scales for a given $T_0$,
and assume
\begin{equation}\label{eq:small143}
             h(C)/(b_0T_0)\longrightarrow 0.
\end{equation}
Then for any fixed $x,x'\in\mathbb R$
\[
       f_{T_0}(x)-f_{T_0}(x')\longrightarrow0.
\]
The convergence of this difference is
uniform for $x,x'$ in any fixed compact
interval.

Alternatively, omit \eqref{eq:small143}. Put $N_t=b_0\dim B_t$ and
let $D_P$ be the sum defining $D_{\rm fin}$ in
Proposition~\ref{prop:det142} restricted to rational primes in $P$,
retaining all embeddings and the factor $1/[L:\Q]$. Define
\[
 H(t)=\sup_{P\ \mathrm{finite}}\limsup_{T_0\to\infty}
           \frac{D_P(X_t,C_t)}{N_t T_0}.
\]
It suffices that $H(t)$ be finite for every $t$ and that
\[
 \liminf_{R\to\infty}\ \sup_{-R-\delta\le t\le -R}
       \frac{H(t)}{R e^t}=0
                  \qquad(0<\delta<1/2).
\]
In particular $H(t)=o(|t|e^t)$ at $-\infty$ suffices when $H$
is everywhere finite. The order of the supremum over $P$ and
the limit superior allows losses at primes escaping every fixed
finite set.
\end{theorem}

\begin{proof}
We first prove equality at all fixed
scales for any simultaneous ultralimit
$f(t)$ along $T_0\to\infty$. All the
quantities $f_{T_0}(t)$ lie in $[0,W]$,
and \eqref{eq:near140} applies. Write
$N_t=b_0\dim B_t$.

\proofstep{Heights}
There is a constant $B_0$
depending only on the fixed data such that
\begin{equation}\label{eq:Ht143}
      \frac{h(X_t)+h(C_t)}{N_t T_0}
                  \le B_0 e^t+\frac{h(C)}{b_0T_0}.
\end{equation}
For $C_t$ this is the direct sum formula.
Choose an integer $d\ge1$ with all
$dz_{\sigma i}$ integral. In a summand
with $j=j(\sigma)$ take the basis of
translates of
\[
       \prod_i(dT-dz_{\sigma i})^{
                  \lfloor H_j(t)\psi_{\sigma i}\rfloor}
\]
under the cutoff. All minors are integral.
At each infinite place each column has
Euclidean norm at most the sum of the
absolute values of the coefficients.
This is at most the product of the
corresponding sums for the factors, hence
at most
\[
   \exp\left(H_j(t)\sum_i\psi_{\sigma i}
          \log\big(d(1+\max_{\iota:F\to\C}|\iota z_{\sigma i}|)\big)\right),
\]
where the maximum is over the absolute
values of conjugates. By the column
distance formula in \eqref{eq:arch142}
the exterior norm is bounded by the
product of the column norms. There are
at most $n_j(t)$ columns. Tensoring with
the full spaces in the other positions
multiplies this height bound by
$N_t/n_j(t)$. Sum over $\sigma$ to
obtain \eqref{eq:Ht143}.

By Proposition~\ref{prop:det142}, $D_P(X_t,C_t)$ is at most
$h(X_t)+h(C_t)$ for every $P$. Thus \eqref{eq:small143} implies
$H(t)\le B_0e^t$ and it suffices to prove the alternative version.

\proofstep{Reductions}
Use the pairs
$(p,\alpha)$ for $F$ outside $p\mid d$.
Fix $x,\theta$ as in
Theorem~\ref{thm:flat141} and set
\[
       y_p=x-\log p,\qquad
       k_p=\lceil \theta e^{y_p} T_0\rceil.
\]
For fixed $p$ we use only the eventual range
$n_j(y_p)>0$ for every $j$, assigning zero
to the bounded rank expressions at any
earlier indices if necessary.
For $t=x,y_p$ put
\begin{equation}\label{eq:g143}
 g_{p,\alpha,T_0}(t)=
   \frac{1}{[L:F] N_t}
       \sum_{\substack{\tau:L\to\overline{\Q}_p\\
                              \tau|_F=\alpha}}
             \ell(\overline{X_t}\cap\overline{C_t}),
\end{equation}
using depth $k_p$ throughout the sum and
the normalized length for each $\tau$.
Each $\alpha$ has $[L:F]$ extensions, so
these quantities belong to $[0,W]$ and
dominate $f_{T_0}(t)$. Denote their limits
along the same ultrafilter by $g_{p,\alpha}(t)$.
For a finite family of pairs at $t=x$ with underlying primes $P$,
Proposition~\ref{prop:det142} and
$w_p\le k_p\log p/T_0$ give
\begin{align*}
  \sum_{p,\alpha}w_p
       \big(g_{p,\alpha,T_0}(x)-f_{T_0}(x)\big)
       &\le [F:\Q]\frac{D_P(X_x,C_x)}{N_x T_0}.
\end{align*}
Indeed
\[
 \frac{w_p}{[L:F]N_x}
 \le \frac{[F:\Q]}{N_xT_0}\frac{k_p\log p}{[L:\Q]},
\]
and no $(p,\tau)$ is counted twice. Take
the limit for this finite family, then
take the supremum over the families.
For $t=y_p$ apply the same estimate to
a singleton and then take the limit
for the fixed $p$. We obtain
\begin{align*}
 \sum_{p,\alpha}w_p(g_{p,\alpha}(x)-f(x))
       &\le [F:\Q] H(x),\\
 w_p(g_{p,\alpha}(y_p)-f(y_p))
       &\le [F:\Q] H(y_p).
\end{align*}

\proofstep{Comparison at one prime}
The reduction of $C_t$ consists of
copies of the reduction of $C$.
For $X_t$ the reduction consists of
the prescribed monic multiples over the
coefficient ring at $\tau$, since the
roots are integral there and the monic
basis extends to an integral basis.
In particular saturated reduction of
each of these spaces commutes with
tensoring by the full other polynomial
spaces. The residues of the roots are
in $\mathbb F_p$, because $\tau|_F=\alpha$
takes values in $\Q_p$. More precisely,
$z_{\sigma i}^p-z_{\sigma i}\in
p\mathcal O_\tau$, as is seen by applying
$\alpha$ first. This stronger divisibility
by $p$ also holds when $v_\tau$ has
ramification index greater than one.

Fix $p,\alpha$. In each coordinate
$H_j(x)=pH_j(y_p)$. Enlarge the calculation
at $y_p$ by $p$ copies in each coordinate,
and embed by the residue classes of powers
as in \S\ref{sec:mono139}. The enlarged
full polynomial space has dimension
$p^a\dim B_{y_p}$, whose ratio to $\dim B_x$
tends to one. The comparison of the
coefficient subspaces contributes at most
$W(1-p^a\dim B_{y_p}/\dim B_x)$ after
normalization. Indeed the smaller test
is precisely the restriction to the
initial coordinate ranges of dimensions
$p n_j(y_p)$.

For the moving subspaces
first extend each unrestricted factor
to its full range at $x$, with total
normalized error tending to zero by the
same dimension ratio.
In the distinguished
factor apply Corollary~\ref{cor:width139}
at $t=y_p$, $d_0=1$, since $k_p/T_0\to
\theta e^{y_p}$. These bounds are uniform
in $\tau$ and $L$. The normalization
change between $p^aN_{y_p}$ and $N_x$
also contributes $o(1)$, since the ranks under
consideration are bounded by $W$.
Using the directed excess estimate for
intersections for each of the two arguments
and averaging gives
\[
    |g_{p,\alpha}(x)-g_{p,\alpha}(y_p)|
      \le \frac{\theta}{2}\sum_{\sigma=1}^W
                   \frac{\#\{i\text{ in summand }\sigma\}}
                        {u_{j(\sigma)}}=:A\theta ,
\]
using the improved bound in Corollary~\ref{cor:width139}.

\proofstep{A common sequence of negative scales}
In the small height case Theorem~\ref{thm:flat141} now applies
directly. For the alternative, fix $x,x'$, $\theta>0$ small and
$0<\delta<1/2$. Choose $R\to\infty$ along a sequence making the
displayed supremum in the hypothesis tend to zero. For each
$z\in\{x,x'\}$ use the interval
$R+z\le\log p<R+z+\delta$, with weights
$w_p(z)=\theta e^{z-\log p}\log p$. As in the proof of
Theorem~\ref{thm:flat141}, its mass is bounded below for fixed
$z,\theta,\delta$. The weighted fixed-scale loss in that interval
tends to zero by summability at $z$. Choose a pair there with
$g_{p,\alpha}(z)-f(z)=o(1)$, using the reductions constructed
with $x$ replaced by $z$. For $y=z-\log p$ the other loss satisfies
\[
 0\le g_{p,\alpha}(y)-f(y)
 \le\frac{[F:\Q]}{\theta}\frac{R}{\log p}
                  \frac{H(y)}{R e^y}=o(1),
\]
since $y\in[-R-\delta,-R]$ and $R/\log p\to1$.
The pairs may differ for the two $z$, but $-R$ is common.
By \eqref{eq:near140} each $|f(z)-f(-R)|$ is at most
$A\theta+W\delta+o(1)$. First pass along the sequence, then
let $\theta,\delta$ decrease to zero to obtain $f(x)=f(x')$.
All limits defining the reduced ranks were taken for fixed primes
before choosing these intervals.

\proofstep{Constancy and uniformity}
If the difference at two fixed scales
failed to converge to zero, we could take
a sequence $T_0\to\infty$ with the absolute
difference bounded below by a positive
constant and a nonprincipal ultralimit
along it. This contradicts the constancy
just proved. Finally, in the proof of
Proposition~\ref{prop:near140} the errors
from rounding are $O(1/T_0)$ uniformly
on any fixed compact interval, since the
widths there are bounded below by positive
multiples of $T_0$ and each list of roots
is fixed. For a finite mesh $\mathcal M$ of spacing at most
$\eta$ including the endpoints of the interval $K$, this gives
\[
 \sup_{t,t'\in K}|f_{T_0}(t)-f_{T_0}(t')|
 \le\max_{v,w\in\mathcal M}|f_{T_0}(v)-f_{T_0}(w)|
    +2W\eta+O_K(1/T_0).
\]
Let $T_0\to\infty$ and then $\eta\downarrow0$.
\end{proof}

To see the distinction between the hypotheses, take $F=L=\Q$,
$b_0=1$, two summands with cutoffs $1,0$ and empty root lists,
and $C$ spanned by $(M,1)$ with $M=\lceil\exp(T_0^2)\rceil$.
The last example of Subsection~\ref{sec:valuation142} applies
in every monomial coordinate. Hence $H(t)=0$ for all $t$ while
$h(C)/T_0\to\infty$.

\begin{corollary}\label{cor:pair143}
The same scale equality holds for an
abstract scalar test $f$ if for each
fixed pair $x,x'$ its two ranks are
simultaneously approximable to arbitrary
accuracy by limiting pairs as in
Theorem~\ref{thm:finite143}.
\end{corollary}
\begin{proof}
Both entries of each limiting pair
are equal. Apply the triangle inequality
and let the accuracy tend to zero.
\end{proof}

The simultaneity in this corollary
is a genuine requirement. A representation
of the polynomial coordinates by matrices
does not provide a simultaneous matrix
representation for arbitrary coefficients
in an extension. For such a coefficient
one can instead verify the intrinsic
hypotheses of Corollary~\ref{cor:flat141}.
In the finite theorem, \eqref{eq:small143}
may be replaced by approximation of $C$
to arbitrary normalized distance by
coefficient spaces satisfying that condition.
Indeed a distance at most $\delta b_0$
changes each normalized test by at most
$\delta$ at every scale.

\section{Shifted tuples and the exponent of growth}\label{sec:grp39}

\sectionopening{In this section, we bound the exponent of growth $\mathcal E(U_j)$ using only finitely many shifted tuples at a time. Subsection~\ref{sec:second144} assembles the estimates of Section~\ref{sec:grp38} at one position (Proposition~\ref{prop:second144}), which gives the constant $C_2=5$ in Theorem~\ref{thm:count137}. Subsections~\ref{sec:joint145} and~\ref{sec:weigh146} reduce joint rank comparisons to the scalar tests of one relation (Lemma~\ref{lem:joint145}) and bound the limiting excess by prime averages (Lemma~\ref{lem:weigh146}). Subsection~\ref{sec:shift147} combines them into a criterion on shifted finite tuples (Theorem~\ref{thm:shift147}), and Subsection~\ref{sec:gain148} makes its rate explicit (Theorem~\ref{thm:gain148}). Subsection~\ref{sec:jet149} bounds the number of points on an affine line at which a rank test is large (Theorem~\ref{thm:jet149}), towards the replacement \eqref{eq:replace135}; the moved points themselves are constructed in Section~\ref{sec:grp40}.}

\subsection{The local estimate at the second placement}
\label{sec:second144}

\sectionopening{In this subsection, we assemble the estimates of Section~\ref{sec:grp38} for one position of Theorem~\ref{thm:count137} (Proposition~\ref{prop:second144}). Hypothesis~\ref{hyp:second144} states explicitly which compatibility of the polynomial and arithmetic models is needed. The places used in \S\ref{sec:flat141} for testing constancy of ranks need not have the depth of those used below.}

Write $M_2$ for the second parameter,
$\epsilon=M_2^{-1}$, $\theta=M_2^{-8}$.
Fix a point of $\mathcal P_X$, one position
of the product and a nonnegative logarithmic
shift $\xi$. For the product of
\S\ref{sec:thresh131} the shifts are
$\log(4^{j-1-r})$ for $0\le r<j$.

Write $Z(t)$ for the value in this
position at logarithmic scale $t$. The
following is the local data we use.

\begin{hypothesis}\label{hyp:second144}
For each fixed integer $l\ge0$, put
$x=-l$, and use $\mathcal W(Y,x)$ of
\S\ref{sec:lift136} at the present $\theta$.
Let $s_{\mathfrak p}$ be reductions of
order and rank as in \S\ref{sec:rule138},
with $\mathfrak p=(p,\alpha)$ and weight
$w_{\mathfrak p}=\theta e^x\log p$.
Use scales
\begin{equation}\label{eq:scales144}
    t_0=x+\xi,\qquad t_1=t_0+\log p,
                 \qquad t_2=\log Y+\xi .
\end{equation}
Assume the following conditions for large
$Y$ and $\mathfrak p\in\mathcal W(Y,x)$.
\begin{enumerate}
\item There is a linear relation as in
\S\ref{sec:rule138} on at most $W\le M_2^6$
summands in the domain, with
$\Delta(Z(t_i),\mathcal R[X_{t_i}])\le
\epsilon$ for $i=0,1,2$. The tests
$r(X_t\cap D),r(X_t\cap K_0)$ satisfy
Corollary~\ref{cor:flat141} or
Corollary~\ref{cor:pair143}, or are
otherwise known to be constant in $t$.
The ranks of the summands in the domain, hence also $r(X_t)$,
are constant in $t$. The tests
with coefficient $D_{Z(t_1)}$ at $t_1,t_2$
admit the two-scale comparison of
Proposition~\ref{prop:near140}.
\item The reductions of the submodules
at $t_0,t_1$ admit the simultaneous
interleaving of \S\ref{sec:mono139}
with $q=p$ and $|S|/u\le K^2$ for each
summand. The root congruence holds
and $\limsup k/T_0\le d_0\theta e^x$.
Here $K,d_0$ are uniform in the point,
position, $l$, $M_2$ and $j$. It suffices
to have the resulting distance estimate
\eqref{eq:mono139} for the two reduced
submodules at $t=t_0$.
\item The loss
$\mathcal D_{s_{\mathfrak p}}(X_{t_0})$
tends to zero as $Y\to\infty$, uniformly
over the interval. For example this holds
by \eqref{eq:b138} for the fixed submodule of
finite height, with the two coefficients
neutral and coordinate compatibility for the relation.
The same follows by approximation
in $\Delta$ by fixed finite-height submodules,
since each loss changes by at most twice
the approximation error.
\item For the two ideals $P_i,P'_i$ in this
position in Theorem~\ref{thm:count137},
assume the comparison of reductions
\begin{align}
 &\Delta(s_{M_2,x}P_i,s_{M_2,x}P'_i)\nonumber\\
 &\quad\le \limsup_{Y\to\infty}
     \frac{\sum_{\mathfrak p\in\mathcal W(Y,x)}
         w_{\mathfrak p}\Delta(s_{\mathfrak p}Z(t_0),
                              s_{\mathfrak p}Z(t_2))}
          {\sum_{\mathfrak p\in\mathcal W(Y,x)}
                              w_{\mathfrak p}} .
                                    \label{eq:window144}
\end{align}
It suffices to work along an unbounded set
of $Y$ for each fixed $l$.
\end{enumerate}
\end{hypothesis}

The comparison between $t_1$ and $t_2$
in the first condition can use a separate
placement, provided it gives the same
intermediate value and the same constant
value of $T$ at the two arguments of
that comparison.

In particular it is
permissible to place the polynomial
coordinates away from $D_{Z(t_1)}$ only
at this step. All tests used in one
application of \eqref{eq:gap138} must
be for the very same relation and
coefficient $Z(t_1)$.

\begin{proposition}\label{prop:second144}
Under Hypothesis~\ref{hyp:second144} we
have
\begin{equation}\label{eq:bound144}
 \Delta(s_{M_2,-l}P_i,s_{M_2,-l}P'_i)
       \le \frac{4}{M_2}+\frac{2K^2d_0+2}{M_2^2}
       \le \frac5{M_2}
\end{equation}
for all sufficiently large $M_2$. The
last threshold depends only on $K,d_0$.
More precisely, the distance is at most
\[
 4\epsilon+B W\theta+W(1-e^{-\theta}),\qquad
 B=\begin{cases}
 \tfrac12 K^2d_0e^{-\xi}&\text{with the stated interleaving and depth},\\
 2K^2d_0&\text{with only \eqref{eq:mono139}}.
 \end{cases}
\]
For this conclusion, convergence of the weighted mean of the
fixed loss to zero suffices in place of uniform convergence.
If the comparison at $t_1,t_2$ holds also with coefficient
$D_{\mathcal R[X_{t_1}]}$ for the same intermediate relation
image in both steps, $4\epsilon$ can be replaced by $2\epsilon$.
\end{proposition}

\begin{proof}
Write $s=s_{\mathfrak p}$, $Z_a=Z(t_a)$
and $X_a=X_{t_a}$. In the interleaving case write
$d_0\theta e^x=(d_0e^{-\xi})\theta e^{t_0}$. The improved bound
of Corollary~\ref{cor:width139} at the smaller width gives
$\Delta(sX_0,sX_1)\le B W\theta$. With only the distance
assumption this follows directly with the second value of $B$.
By \eqref{eq:sharp138} with the equal
ranks and the equal values of $T$,
\[
    \Delta(sZ_0,sZ_1)
      \le 2\epsilon+2\mathcal D_s(X_0)+B W\theta .
\]
On the other hand
$Ye^{-x-\theta}\le p<Ye^{-x}$ gives
$0\le h=t_2-t_1\le\theta$. By
\eqref{eq:near140} with $D_{Z_1}$ and
\eqref{eq:gap138}, using $T(X_2)=T(X_1)$,
\[
     \Delta(Z_1,\mathcal R[X_2])
       \le\Delta(Z_1,\mathcal R[X_1])+2W(1-e^{-h}) .
\]
Thus $\Delta(sZ_1,sZ_2)\le2\epsilon+2W(1-e^{-h})$.

If the extra test is available, use $\mathcal R[X_1]$ itself
instead of $Z_1$ throughout these two comparisons. The first
triangle inequality then introduces only the approximation error at
$t_0$. In the second comparison the initial distance to
$\mathcal R[X_1]$ is zero and only the approximation at $t_2$
remains. This saves $2\epsilon$ in total.

\proofstep{Averaging the displacement}
Put $Q=Ye^{-x}$ and $a=e^{-\theta}$. Then $e^{-h}=p/Q$.
The weights after normalization are proportional to $\log p$.
For fixed $a\le c<d\le1$ the fraction of weight in
$cQ\le p<dQ$ tends to $(d-c)/(1-a)$ by the asymptotic
$\sum_{p<z,\alpha}\log p=z+o(z)$ proved in
Proposition~\ref{prop:prime133}. Partition $[a,1)$ into equal
intervals and bound $1-p/Q$ on each by its endpoint values.
Taking $Y\to\infty$ first and then refining the partition shows
that the weighted mean of $1-e^{-h}$ tends to
\[
 \frac1{1-a}\int_a^1(1-v)\,dv=\frac{1-a}{2}.
\]
Adding the two distances and applying \eqref{eq:window144}
therefore gives the refined bound. Finally $1-a\le\theta$,
$B\le 2K^2d_0$ and $W\theta\le M_2^{-2}$ give
\eqref{eq:bound144}, with the last inequality valid for
$M_2\ge 2K^2d_0+2$.
\end{proof}

In particular $C_2=5$ suffices in
Theorem~\ref{thm:count137} under these
assumptions. The proof uses a fixed $l$
until the prime limit is taken. The
threshold for $p$ may depend on $l,X$,
the point, and the position, whereas
\eqref{eq:bound144} is independent of
all of them.

The realization of the
averaged reduction \eqref{eq:window144}
and the mixed rank identities of
\S\ref{sec:factors137} are separate
requirements. They do not follow from
the estimate at one prime alone.

\subsection{Simultaneous shifts of finitely many ranks}
\label{sec:joint145}

\sectionopening{In this subsection, we begin a version of the growth argument that uses only finite lists of tests; it is completed in Subsections~\ref{sec:weigh146}--\ref{sec:gain148}. This version reduces the required compatibility of the different scales and permits different choices of depth and interval length in the two uses of primes. Here we pass from the scalar invariance of \S\ref{sec:flat141} to the ranks of several values together (Lemma~\ref{lem:joint145}, Corollary~\ref{cor:flow145}).}

Let $V$ be a finite free module with rank
as in \S\ref{sec:rule138}. A lattice expression
in submodules of $V$ uses only sums and
intersections. It may include fixed submodules.
Suppose the moving entries $Z_a(t)$ in such
an expression can, simultaneously and to
arbitrary accuracy in $\Delta$, be approximated
by
\begin{equation}\label{eq:joint145}
               \mathcal R_a[X_a(t)]
\end{equation}
with fixed relations $\mathcal R_a\subset
U_a\oplus V$ and $X_a(t)\subset U_a$. The
subscript $a$ counts occurrences, so copies
of the same entry may be treated separately.

We will only compare two scales at a time.
It is enough to have the approximation at
both of those scales with the same relations.

\begin{lemma}\label{lem:joint145}
For each expression there is a fixed relation
$\mathcal R\subset(\bigoplus_a U_a)\oplus V$
whose value on $X(t)=\bigoplus_a X_a(t)$ is
the expression evaluated on \eqref{eq:joint145}.
If for arbitrarily accurate approximations
the two scalar tests
\[
      r(X(t)\cap D),\qquad r(X(t)\cap K_0)
\]
of $\mathcal R$ agree at the two scales,
then so do the ranks of the original
expression at those scales. It suffices
to have agreement up to errors tending to
zero. In particular one can use
Corollary~\ref{cor:flat141} or
Corollary~\ref{cor:pair143} on the
\emph{combined} relation.

More precisely let $P_t$ be the original value and
$Y_a(t)=\mathcal R_a[X_a(t)]$. For $C=D,K_0$ put
$d_C=r(X(t)\cap C)-r(X(t')\cap C)$. Then
\[
 \begin{aligned}
 r(P_t)-r(P_{t'})\le {}& d_D-d_{K_0}\\
 &+\sum_a\big(\partial(Z_a(t),Y_a(t))
           +\partial(Y_a(t'),Z_a(t'))\big).
 \end{aligned}
\]
The reverse bound follows by interchanging $t,t'$. Thus only
the difference of the two scalar changes has to tend to zero
when the total approximation error tends to zero.
\end{lemma}

\begin{proof}
A fixed submodule $C$ is the image of the
relation $0\oplus C$ on the zero module.
For two already constructed relations
$R_1,R_2$, use for a sum the pairs
\[
  ((u_1,u_2),v_1+v_2),\qquad (u_i,v_i)\in R_i,
\]
and for an intersection the pairs
\[
  ((u_1,u_2),v),\qquad (u_i,v)\in R_i .
\]
These are images and intersections
of finitely generated submodules and
are admissible by splitting. The formulas
give the required values by definition.
Induction proves the representation. At either argument
\eqref{eq:image138} gives
\[
 r(\mathcal R[X(t)])=r(J)+r(X(t)\cap D)-r(X(t)\cap K_0).
\]
Subtracting at the two arguments cancels $r(J)$ and gives
exactly $d_D-d_{K_0}$ for the difference of the approximating
ranks. For a fixed submodule $B$ both $A\mapsto A+B$ and
$A\mapsto A\cap B$ contract directed excess. For the sum,
$A/(A\cap A')$ surjects onto $(A+B)/((A+B)\cap(A'+B))$.
For the intersection, $(A\cap B)/(A\cap A'\cap B)$ injects
into $A/(A\cap A')$. These quotients have additive dimension
by splitting. Changing a single occurrence propagates through
a succession of these two operations, all other entries held
fixed. Since $r(A)-r(A')\le\partial(A,A')$, changing the
occurrences successively from the original to the approximating
ones at $t$, and in reverse at $t'$, proves the inequality.
Each directed error is bounded by the corresponding $\Delta$.
There are finitely many occurrences, so the asserted equality
follows on passing to the limit.
\end{proof}

The multiplicity is necessary even for a single repeated variable.
In a vector space of dimension $m\ge1$ let $E_i$ be the coordinate
lines and $H_i$ the spans of all the other coordinate lines. Then
\[
 P(Z)=\sum_{i=1}^m\big((Z+H_i)\cap E_i\big)
\]
is zero for $Z=0$ and is the whole space for the line $Z$ spanned
by $(1,\ldots,1)$. Indeed $Z+H_i$ then contains the $i$-th basis
vector by subtraction. Therefore
$\dim Z-\dim 0=1$, while $\dim P(Z)-\dim P(0)=m$.

For an example of cancellation, take the graph of projection
onto the first coordinate in a plane. When $X(t)$ is the whole
plane and $X(t')$ the first coordinate line, $d_D=d_{K_0}=1$,
but both images are the full target. To use cancellation the
two numbers must describe the same approximating ranks in the
displayed identity. Separate realizations of the two tests are
permitted if each recovers its prescribed pair of scalar values.

Here fixed relative shifts may be
incorporated into the widths $u_j$ of
\S\ref{sec:near140}, provided the required
common placements exist. The accuracy
limit in Lemma~\ref{lem:joint145} imposes
no uniform bound on the number of summands in the domain.
By comparison, the rate in the
local estimate of \S\ref{sec:second144}
used the bound $W\le M_2^6$.

Individual image ranks do not suffice. For two lines $L,L'$,
\[
 \dim L=\dim L'=1,\qquad
 \dim(L\cap L')=\begin{cases}1&L=L',\\0&L\ne L'.\end{cases}
\]

\begin{corollary}\label{cor:flow145}
Let $I_a(t)$ be finitely many ideals
of $\mathcal L(L)$, $t\in\mathbb R$.
Suppose the joint rank comparisons of
Lemma~\ref{lem:joint145} hold for
$Z(t)=\bigcap_a I_a(t)$. Then $r(Z(t))$
is independent of $t$. Suppose $\tau$
is as in Lemma~\ref{lem:flow132} and
for every $\epsilon>0$ and $t\le0$ each
$I_a(t)$ has an approximation $V_a(t)$
satisfying
\[
   \Delta(I_a(t),V_a(t))\le\epsilon,\qquad
              H(V_a(t))\le B_{a,\epsilon} e^t
\]
with $B_{a,\epsilon}$ finite and independent
of $t$. Then $\tau(Z(t))\to0$ as
$t\to-\infty$.
More generally, for a finite list that can depend on $t$,
the decay conclusion alone holds whenever
\[
 \sum_a\big(\Delta(I_a(t),V_a(t))+H(V_a(t))\big)\longrightarrow0.
\]
\end{corollary}
\begin{proof}
The rank statement follows from the lemma.
By \eqref{eq:height132} and
\eqref{eq:sub132},
\[
           \tau(Z(t))\le\sum_a(\epsilon+B_{a,\epsilon}e^t).
\]
The same argument before estimating the individual terms
bounds $\tau(Z(t))$ by the sum in the more general assertion,
with no dependence on the size of the list outside that sum.
For a fixed finite list, take the limits in $t$ and then in
$\epsilon$. For the empty intersection
use the full ideal, which is constant.
\end{proof}

We record a useful source of the height
estimate. Suppose the nonnegative height
on modules is subadditive on external
direct sums and satisfies
\[
      H(U+V)+H(U\cap V)\le H(U)+H(V).
\]
Assume that adjoining or deleting a
zero coordinate leaves it unchanged and
full coordinate spaces have height zero.
For the coordinate projection $\pi:U\oplus V\to U$ and
$X\subseteq U\oplus V$,
\[
 (\pi X)\oplus0=(X+(0\oplus V))\cap(U\oplus0).
\]
Both coordinate spaces have height zero, so submodularity gives $H(\pi X)\le H(X)$.

Hence
\begin{equation}\label{eq:hrel145}
      H(\mathcal R[X])\le H(\mathcal R)+H(X)
\end{equation}
by intersecting with $X\oplus V$ and
projecting. In particular for relations of
height zero one has $H(\mathcal R[X])\le H(X)$.

All the stated height inequalities hold
for $h$ in \S\ref{sec:valuation142} by
Proposition~\ref{prop:det142} and the
direct sum rule. In a limit, the bounds
on representatives of a relation need
to give zero for its normalized height.

\subsection{Summation before taking a limit}
\label{sec:weigh146}

\sectionopening{In this subsection, we work with reductions of the original lattice $\mathcal L(L)$ of \S\ref{sec:neutral132}. We bound the limiting excess $b_Q$ by local prime averages (Lemma~\ref{lem:weigh146}) and show that the loss on a fixed tuple tends to zero (Lemma~\ref{lem:stack146}); both are used in Subsection~\ref{sec:shift147}. Only the rank and height of a few moving ideals and finitely many of their comparisons are needed. In particular we need no second ring carrying all the interval reductions simultaneously.}

Fix a number field and pairs $\mathfrak p=
(p,\alpha)$ as in \S\ref{sec:windows133},
with any fixed finite exceptional set
omitted. For $x\in\mathbb R$ and
$0<\omega\le1/2$ write
\[
     \mathcal W(Y,x,\omega)
       =\{\mathfrak p:Ye^{-x-\omega}\le p<Ye^{-x}\}.
\]
For $\theta>0$ use local reductions
$s=s_{\theta,x,\mathfrak p}$ of weight
$w_{\theta,x,\mathfrak p}=\theta e^x\log p$.
Thus $\omega$ and $\theta$ need not be the
same. Put
\[
      a_Y(x)=\frac{1}{Y E_*}
          \sum_{\mathfrak p\in\mathcal W(Y,x,\omega)}
                             w_{\theta,x,\mathfrak p}.
\]
Here $E_*>0$ is fixed. By the proof of
Proposition~\ref{prop:prime133},
\begin{equation}\label{eq:weight146}
       a_Y(x)\longrightarrow
            a=\frac{\theta(1-e^{-\omega})}{E_*}
          \ge\frac{\theta\omega}{2E_*}.
\end{equation}

Let $Y\to\infty$ along a fixed ultrafilter
$\mathcal U$. Use $\lim_{\mathcal U}$ for
this limit and write
\[
 b_Q(P)=\lim_{\mathcal U}\partial(P,Q_Y),\qquad
 H_*(Q)=\lim_{\mathcal U}\frac{H(Q_Y)}{Y E_*}
\]
for a family $Q=(Q_Y)$ of ideals of $L$.
All the reductions are assumed order and
rank preserving. Use the following bounds:
finite-height ideals are dense, and at any
finite list of reductions at \emph{distinct}
pairs $\mathfrak p$ we have
\begin{equation}\label{eq:loss146}
       \sum_s w_s L_s(U,V)\le H(U)+H(V).
\end{equation}

The normalization may include a fixed
field-degree factor in $H$. For example,
in Proposition~\ref{prop:det142} take
$w_s=k_\tau\log p$ and
$H=[L:\Q]h$ in the notation there.
This illustrates the rule for discrete
depths. In applications with real weights
one must check the rule after passage to
the normalized limit.

\begin{lemma}\label{lem:weigh146}
Suppose $H_*(Q)<\infty$. Let $x_b$ be
$J$ centers with pairwise distances at
least one and use the same $\theta,\omega$
for all $b$. Fix an ideal $P$ of $L$.
Suppose at each center the limit along
$\mathcal U$ of the weighted mean of
$\partial(sP,sQ_Y)$ over the indicated
interval is at most $d$. Then
\begin{equation}\label{eq:pre146}
             b_Q(P)\le d+\frac{H_*(Q)}{Ja}.
\end{equation}
Also, for ideals $P_1,P_2$ of $L$,
\[
 b_Q(P_1)\ge0,\qquad |b_Q(P_1)-b_Q(P_2)|\le\Delta(P_1,P_2),
\]
\[
 b_Q(P_1+P_2)+b_Q(P_1\cap P_2)\le b_Q(P_1)+b_Q(P_2).
\]

More generally let $\mathcal S_Y$ be a finite nonempty family of
reductions at distinct pairs, of total weight $M_Y$ with
$M_Y/(Y E_*)\to\infty$ along $\mathcal U$. Then
\[
 b_Q(P)=\lim_{\mathcal U}\frac{1}{M_Y}
       \sum_{s\in\mathcal S_Y}w_s\partial(sP,sQ_Y).
\]
The same equality holds for $Q$ approximable to every accuracy
in limiting distance by families of finite limiting height, with
no common height bound.
\end{lemma}

\begin{proof}
For $H(P)<\infty$, the intervals are
disjoint, so sum \eqref{eq:loss146} over
their union for the single pair $P,Q_Y$.
Divide by $Y E_*$ and take the limit.
Writing $\bar d_b$ for the limit of the
local mean at $x_b$, this gives
\[
       Ja b_Q(P)-a\sum_b\bar d_b\le H_*(Q).
\]
For general $P$ take a finite-height ideal
within $\epsilon$. Each local mean and
the global excess change by at most
$\epsilon$ by contraction. Let $\epsilon$
decrease to zero. Finally $\partial(P,Q_Y)$
as a function of $P$ has the stated three
properties, by the same argument as for
the function $c$ in Proposition~\ref{prop:neutral132}.
All three pass to the limit.

\proofstep{An estimate before passing to the limit}
In the following calculation take any finite family as above,
without yet requiring growth of $M_Y$. For arbitrary approximants
$P',Q'_Y$, the difference between $\partial(P,Q_Y)$ and its
weighted reduced mean is nonnegative and at most
\[
 \Delta(P,P')+\Delta(Q_Y,Q'_Y)+\frac{H(P')+H(Q'_Y)}{M_Y}.
\]
Indeed the difference is the weighted mean of the losses
\eqref{eq:loss133}. When replacing $P$ by $P'$, the change
$r(sP\cap sQ_Y)-r(sP'\cap sQ_Y)$ lies between
$-\partial(P',P)$ and $\partial(P,P')$ by contraction of
directed excess under reduction and intersection. The same
interval contains the change before reduction. Their difference
is bounded in absolute value by the length $\Delta(P,P')$ of
this interval. Apply the same argument to the other entry and
then use \eqref{eq:loss146}. For growing total weight choose
$P'$ of finite height and $Q'$ of finite limiting height at
fixed accuracy. The last fraction tends to zero along
$\mathcal U$. Now let the accuracy tend to zero.

For instance take the union of $J(Y)\to\infty$ intervals with
fixed $\theta,\omega$ and centers separated by at least one,
provided $\min_b Ye^{-x_b(Y)}\to\infty$. The error estimate
in the proof of Proposition~\ref{prop:prime133} is then uniform
over these centers, so $M_Y/(Y E_*)=J(Y)(a+o(1))$.
The conclusion concerns the joint mean. Bounds obtained only
after taking the limit at each fixed center do not automatically
control this mean.
\end{proof}

\begin{lemma}\label{lem:stack146}
At fixed $\theta,x$ the loss on every
fixed tuple tends to zero as $p\to\infty$:
\[
      r\Big(\bigcap_i sP_i\Big)
                   -r\Big(\bigcap_i P_i\Big)\longrightarrow0 .
\]
For a finite tuple $P_1,\ldots,P_m$ denote this loss by $E_s(P)$.
For any nonempty finite family of reductions at distinct pairs
of total weight $M$ and any approximating tuple $Q$, put
$A'_j=\bigcap_{i\le j}Q_i$. Then
\[
 \frac1M\sum_s w_s E_s(P)
 \le \sum_{i=1}^m\Delta(P_i,Q_i)
 +\frac1M\sum_{j=2}^m\big(H(A'_{j-1})+H(Q_j)\big).
\]
\end{lemma}
\begin{proof}
Now put $A_j=\bigcap_{i\le j}P_i$.
Replacing $\bigcap_{i<j}sP_i$ by $sA_{j-1}$
in its intersection with $sP_j$ changes the
rank by at most the preceding loss, by inclusion.
Thus, writing $E_j=r(\bigcap_{i\le j}sP_i)-r(A_j)$,
\[
 E_1=0,\qquad 0\le E_j\le E_{j-1}+L_s(A_{j-1},P_j)\quad(j\ge2).
\]
Apply this recurrence to $Q$ and sum with the weights, using
\eqref{eq:loss146} separately at each step. Changing one entry
from $P_i$ to $Q_i$ changes the loss by at most $\Delta(P_i,Q_i)$
by the same interval argument as above, intersecting with all
the other entries at each level. This proves the displayed bound.

To deduce the fixed tuple assertion without assuming finite
heights for intersections, apply the preceding pair estimate
to each $(A_{j-1},P_j)$ separately with a singleton reduction.
Approximate the two ideals independently by finite-height ideals.
Since $w_s=\theta e^x\log p\to\infty$, each pair loss tends to
zero after letting the accuracy tend to zero. The recurrence
now suffices. For the empty tuple both intersections are full
and the loss is zero.
\end{proof}

The same proof of Lemma~\ref{lem:weigh146}
works when $Q_Y$ is approximated by
families $Q^\epsilon_Y$ with
$\lim_{\mathcal U}\Delta(Q_Y,Q^\epsilon_Y)
\le\epsilon$ and a common bound
$H_*(Q^\epsilon)\le H_0$. In
\eqref{eq:pre146} use $H_0$ in place
of $H_*(Q)$. More precisely the finite estimate in its proof, with
$P'$ approaching $P$ and $M_Y/(Y E_*)\to Ja$, gives
\[
 b_Q(P)\le d+\inf_{\epsilon>0}
       \left(\epsilon+\frac{H_*(Q^\epsilon)}{Ja}\right).
\]
Thus a height bound depending on accuracy can also be used,
at the error indicated for the available number of intervals.

\subsection{A criterion using only shifted finite tuples}
\label{sec:shift147}

\sectionopening{In this subsection, we combine Corollary~\ref{cor:flow145} and Lemmas~\ref{lem:weigh146} and~\ref{lem:stack146} into a variant of Theorem~\ref{thm:legs134} (Theorem~\ref{thm:shift147}). In this version even the comparison between the placements is needed only on the selected tuples. Its rate is made explicit in Subsection~\ref{sec:gain148}.}

Work with $L,K,\iota,\tau$ as in
Lemma~\ref{lem:neutral132}, with the
reductions of \S\ref{sec:weigh146}.
Use two families $B=(B_Y)$, $B'=(B'_Y)$
with $H_*(B),H_*(B')<\infty$, or the
uniform approximation bounds just described.
For a proper principal ideal $A$ of $F$
let $R=1-\dim_F A$. Assume
\begin{equation}\label{eq:const147}
                b_{B'}(\iota C)=\operatorname{exc}(CF,A)
                                  \quad(C\in\mathcal L(K)).
\end{equation}

Use Hypothesis~\ref{hyp:select135} in
$\mathcal L(L)$, and suppose
\eqref{eq:fine136} holds. For a point
$y\in\mathcal P_X$ let $I_X(y;t)$ be
an ideal depending on $t\in\R$, with
$I_X(y;0)=I_X(y)$. For a finite list
$\mathcal F$ of such indexed points
$(X,y)$, allowing different $X$, put
\[
                Z_{\mathcal F}(t)=
                    \bigcap_{(X,y)\in\mathcal F} I_X(y;t).
\]
We require the following three properties
for the lists in use:
\begin{align}
  r(Z_{\mathcal F}(t))&=r(Z_{\mathcal F}(0)),
                                      \label{eq:rk147}\\
  \lim_{l\to\infty}\tau(Z_{\mathcal F}(-l))&=0,
                                      \label{eq:dec147}\\
  \lim_{\mathcal U}\partial(Z_{\mathcal F}(\log Y),B'_Y)
      &\le b_B(Z_{\mathcal F}(0)).
                                      \label{eq:exchange147}
\end{align}
For the first two see
Corollary~\ref{cor:flow145}. The third is
a comparison with a moving second argument.
It requires a joint identity or inequality
involving $B,B'$ and does not follow just
from the scalar tests for fixed coefficients.

Fix two pairs of parameters $\theta_i>0$,
$0<\omega_i\le1/2$, $i=1,2$, with
weights $a_i$ of \eqref{eq:weight146}.
Suppose the following hold.
\begin{enumerate}
\item For all sufficiently large $X$ and
any fixed tuple from $\mathcal P_X$ of
length $l<l_*$, use the first parameters
at $x=\log(X^n)$ with fixed $n\ge1$.
For $\mathcal U$-almost every $Y$ and
all $\mathfrak p\in\mathcal W(Y,x,\omega_1)$,
there are points $y'_0,\ldots,y'_l$ in
$\mathcal Q_{Z_{\mathfrak p}}$,
$Z_{\mathfrak p}=(pX^n)^{1/n}$, giving
\begin{equation}\label{eq:first147}
 I_{Z_{\mathfrak p}}(y'_0)=B_Y,\qquad
 \partial(sI_{Z_{\mathfrak p}}(y'_h),s I_X(y_h))\le\delta'
                                 \quad(1\le h\le l).
\end{equation}
\item With the second parameters at
$x=-l$ for each fixed integer $l\ge0$,
for each fixed point of the preceding
kind assume
\begin{equation}\label{eq:second147}
    \lim_{\mathcal U}\operatorname{mean}_{\mathfrak p}
       \Delta\big(s I_X(y;\log Y),s I_X(y;-l)\big)\le z .
\end{equation}
Here and below this is the mean with the
positive weights of the corresponding
interval. The threshold in $X$ must be
chosen before $l$ in \eqref{eq:second147}.
\end{enumerate}

\begin{theorem}\label{thm:shift147}
Under these conditions, for arbitrary
positive integers $J_1,J_2$ and $u>0$,
\begin{align}
 R h_{X_A}(u)
   \le {}&\frac{J_1J_2(2\nu+\eta)}u +3\eta
                   + J_1\lfloor\nu/\eta\rfloor z\notag\\
         &+\frac{H_*(B)}{J_1a_1}
                 +\frac{H_*(B')}{J_2a_2}.
                                      \label{eq:result147}
\end{align}
The conditions \eqref{eq:rk147}--\eqref{eq:exchange147}
are needed only for the concatenation of
$J_1$ tuples selected below.

The following variants may be combined.
\begin{enumerate}
\item Without a common height bound on approximations, replace each
height term $H_*(Q)/(Ja)$ by
\[
 \mathcal C(Q;J,a)=
 \inf_{\widetilde Q}
 \left(\lim_{\mathcal U}\Delta(Q_Y,\widetilde Q_Y)
              +\frac{H_*(\widetilde Q)}{Ja}\right),
\]
where the infimum is over families of finite limiting height.
\item In place of \eqref{eq:exchange147} it suffices that for an
unbounded set of nonnegative integers $l$ the second intervals
at $-l$ satisfy, with $Z=Z_{\mathcal F}$,
\[
 \lim_{\mathcal U}\operatorname{mean}_{\mathfrak p}
       \partial(sZ(\log Y),sB'_Y)\le b_B(Z(0))+\gamma
\]
for some $\gamma\ge0$, adding $\gamma$ to the right side of
\eqref{eq:result147}. The set may depend on the selected list.
\item If \eqref{eq:rk147} holds also for each singleton in that
list, replace $z$ on the right side by $z/2$.
\end{enumerate}
\end{theorem}

\begin{proof}
\proofstep{The first intervals}
Choose $J_1$ tuples as in
Lemma~\ref{lem:select135} with the common
length $h\le\lfloor\nu/\eta\rfloor$,
taking the centers $\log(X^n)$ separated
by at least one. This is possible by the
unbounded choice of scales at that length.
Concatenate to form $\mathcal F$, and
abbreviate $Z(t)=Z_{\mathcal F}(t)$. By
\eqref{eq:old135} and \eqref{eq:meet132},
\[
                    1-r(Z(0))\le J_1(2\nu+\eta).
\]
In each first interval, apply
Lemma~\ref{lem:red135} with the ideals of
the corresponding tuple and the points
in \eqref{eq:first147}. As in the proof of
Proposition~\ref{prop:first136} the bound
\eqref{eq:new135} applies at every
$Z_{\mathfrak p}$ for sufficiently large
$Y$, and Lemma~\ref{lem:stack146} makes
the fixed tuple loss $o(1)$ uniformly
over the interval. Thus the directed
excess against $sB_Y$ is at most
\[
    2\eta+(h+1)\delta+h\delta'+o(1)
                          \le3\eta+o(1).
\]
This also bounds $\partial(s Z(0),sB_Y)$
by order preservation. Apply
Lemma~\ref{lem:weigh146}, then
\eqref{eq:exchange147}, to obtain
\begin{equation}\label{eq:after147}
    \lim_{\mathcal U}\partial(Z(\log Y),B'_Y)
          \le3\eta+\frac{H_*(B)}{J_1a_1}.
\end{equation}

\proofstep{The second intervals}
For any fixed second center $-l$ we have
\begin{align*}
  \partial(s Z(-l),s Z(\log Y))
      &=\partial(s Z(\log Y),s Z(-l))\\
      &\le \sum_{(X,y)\in\mathcal F}
          \partial(s I_X(y;\log Y),s I_X(y;-l))+o(1).
\end{align*}
The equality uses \eqref{eq:rk147}. For the
inequality, $sZ(\log Y)$ lies in each
moving reduction, and replacing $sZ(-l)$
by the intersection of the fixed reductions
changes the excess by at most their stacked loss, which is
$o(1)$ by Lemma~\ref{lem:stack146}.
This direction avoids any estimate on the
loss of an intersection whose members
depend on $Y$. Add the directed excess
from $sZ(\log Y)$ to $sB'_Y$, bounded
by the unreduced excess by contraction.
Taking weighted means and limits, the two
terms together are at most
\[
             J_1 h z+3\eta+\frac{H_*(B)}{J_1a_1}
\]
by \eqref{eq:second147} and \eqref{eq:after147}.

\proofstep{Conclusion}
Finally put $P_b=\bigcap_{l=b}^{b+J_2-1}Z(-l)$.
It has the preceding local upper bound at
the $J_2$ centers by inclusion. Apply
Lemma~\ref{lem:weigh146} again to get
\[
           b_{B'}(P_b)\le J_1 h z+3\eta
                    +\frac{H_*(B)}{J_1a_1}
                    +\frac{H_*(B')}{J_2a_2}.
\]
Also $1-r(P_b)\le J_1J_2(2\nu+\eta)$
by \eqref{eq:rk147}, and $\tau(P_b)\to0$
as $b\to\infty$ by \eqref{eq:sub132}
and \eqref{eq:dec147}. Use
Lemma~\ref{lem:neutral132} with
$c(P)=b_{B'}(P)+(1-r(P))/u$. This is a
continuous nonnegative submodular function
by Lemma~\ref{lem:weigh146}. The resulting
bound on the value of $c$ at a constant implies
\eqref{eq:result147} by
\eqref{eq:const147} and \eqref{eq:relation131}.

\proofstep{The variants}
For the first assertion, the finite estimate in
Lemma~\ref{lem:weigh146} bounds $b_Q(P)$ by the upper bound
for the original local means plus $\mathcal C(Q;J,a)$.
Indeed approximate the fixed $P$ to arbitrary accuracy first
with finite height, take the limit in $Y$ for each choice of
$\widetilde Q$, then let the error in $P$ tend to zero and
take the infimum. No change of $B,B'$ in the comparison
hypotheses is needed. The Lipschitz and submodular properties
of $b_Q$ use only the rank formula and persist without any
height assumption.

For the second assertion stop the first step at
$b_B(Z(0))\le 3\eta+\mathcal C(B;J_1,a_1)$, or use the
original height term. In the second step apply the new hypothesis
directly to the last directed excess after reduction. Its error
$\gamma$ occurs once in each mean, hence only once in the bound
common to all centers. Choose $J_2$ distinct eligible integers
$l\ge b$ and intersect their $Z(-l)$ to form $P_b$.
These centers are separated by at least one. For each $b$ the
integers are fixed before taking the limit in $Y$, and
$\tau(P_b)\le J_2\sup_{l\ge b}\tau(Z(-l))\to0$.
This gives the claimed conclusion without a bound for the
unreduced moving excess. The original exchange implies this
local hypothesis with $\gamma=0$ by contraction.
Finally, equal singleton ranks make the two directed excesses
of the reduced entries equal, so each summand in the second
step is half the corresponding distance. Equality of the ranks
of the whole intersections alone justifies only the initial
reversal, not this halving.
\end{proof}

There is a direct sufficient condition for the local comparison.
At each reduction in the eligible intervals it suffices to find
a submodule $U_s\subseteq sZ(\log Y)\cap sB'_Y$ with
\[
 r(U_s)\ge r(Z(0)\cap B_Y)-e_s,\qquad
 \lim_{\mathcal U}\operatorname{mean}_{\mathfrak p}e_s\le\gamma .
\]
Indeed subtract this inequality from $r(sZ(\log Y))=r(Z(0))$.
Only a lower bound for a common submodule is needed. Constructing
one of the required rank remains a separate hypothesis.

The equality with $B_Y$ in \eqref{eq:first147}
can be weakened to convergence to zero of
the weighted mean of
$\partial(s I_{Z_{\mathfrak p}}(y'_0),sB_Y)$
by the triangle inequality.
For example \eqref{eq:exchange147} holds
with equality if, along $\mathcal U$, a
rank-preserving lattice map takes the
ordered pair $Z(0),B_Y$ to $Z(\log Y),B'_Y$
up to distances tending to zero.

Indeed, for such maps $T_Y$, the triangle inequality gives
\begin{align*}
 &\left|\partial(Z(\log Y),B'_Y)-\partial(Z(0),B_Y)\right|\\
 &\qquad\le \Delta(Z(\log Y),T_Y Z(0))+\Delta(B'_Y,T_Y B_Y)
 \longrightarrow 0\quad(\mathcal U),
\end{align*}
since $T_Y$ preserves the rank of the intersection as well.

The existence of this comparison is a
separate issue. The proof takes no limit
over the negative shifts until after using
the prime averages for each fixed shift.
Thus it needs neither a uniform prime
threshold over the shifts nor simultaneous
reduction at infinitely many centers.

\subsection{Depth, interval length and the exponent of growth}
\label{sec:gain148}

\sectionopening{In this subsection, we make the rate in Theorem~\ref{thm:shift147} explicit (Theorem~\ref{thm:gain148}), using the local estimate of Subsection~\ref{sec:second144} in the second interval. This gives the bound \eqref{eq:slope148} for $\mathcal E(U_j)$, which Subsubsection~\ref{sec:c23-integrate} improves to \eqref{eq:better148}.}

Take $m=2^j$, $D_j=4^{j-1}$,
$R=\rho^{m-1}$, $0<\rho\le1$ and
$A=A_j$ as in \eqref{eq:rank131}. Use
\[
       P=m^cD_j^{d_1},\qquad
       1/m\le\sigma\le1,\qquad
       \nu=P R,\qquad \eta=\sigma R ,
\]
where $c,d_1\ge0$ are fixed. Retain the
more precise part of \eqref{eq:mult137},
\[
 U=(m-1)[\rho(1+1/m)]^{m-2}
       \le C_\rho mR,\qquad C_\rho=e/\rho .
\]
Here $e$ denotes the base of the natural
logarithm.

Suppose the two height bounds
are $H_*(B),H_*(B')\le H_0m^2R$ with
$H_0\ge1$. This is the order obtained
from \eqref{eq:join134} when the height
of a single position is bounded by a
fixed multiple of its scale. The constants
below, including $E_*,H_0,C_1,C_2,K,d_0$,
may depend on $O$ but are independent
of $j,\sigma$ and fixed before choosing
$C,\kappa$ and \eqref{eq:pars148}. For the
conclusion at a single fixed tolerance only,
they may depend on that tolerance.

\paragraph{First interval.}
Use
\[
          M=CmP/\sigma^2,\qquad
          \theta_1=\kappa M^{-7},\qquad
          \omega_1=1/2,
\]
where $0<\kappa\le1/2$ and $C\ge1$ are
fixed below. Taking a fixed $\omega_1$
requires that the first condition of
\S\ref{sec:shift147} work throughout the
wider interval. For instance the scale of
the common point representing $B_Y$ may
be specified by a density $D=Y$ and a
matrix size $N\le(S_0/2)Y^{1/n}$.
If the scale requirements at $Z$ are
$Z^n\le D\le2Z^n$, $N\le S_0 Z$,
they are satisfied at all
$Z=Z_{\mathfrak p}$ because
\[
      e^{-1/2}Y\le Z_{\mathfrak p}^n<Y,\qquad e^{1/2}<2 .
\]
This does not check the other point
conditions.

Importantly the actual depth
$\theta_1 X^n\log p$ still uses the
original $X$, independently of the width
of the prime interval.

\paragraph{Second interval.}
Use the constants $a_i$ of \eqref{eq:weight146}
and set successively
\begin{align}
       J_1&=\left\lceil H_0 m^2/(\sigma a_1)\right\rceil,
          &M_2&=J_1 M,\nonumber\\
       \theta_2&=\omega_2=\kappa M_2^{-7},
          &J_2&=\left\lceil H_0 m^2/(\sigma a_2)\right\rceil .
                                               \label{eq:pars148}
\end{align}
In \eqref{eq:second147} it suffices
to take $z=5U/M_2$ if at each point the
two ideals at $\log Y$ and $-l$ are sums
in $m-1$ positions satisfying
Lemma~\ref{lem:many137} locally with
$\lambda=\rho(1+1/m)$, the alternatives
in each position are the values at $t_0,t_2$
in \eqref{eq:scales144}, and the
first three conditions of
Hypothesis~\ref{hyp:second144} hold in
each position at these parameters.

Indeed repeat the proof of
Proposition~\ref{prop:second144} up to
the weighted mean. Its upper bound at
one position is
\[
         \frac4{M_2}+(2K^2d_0+2)W\theta_2+o(1)
             \le \frac5{M_2}+o(1)
\]
if $\kappa(2K^2d_0+2)\le1$.
Here $W\le M_2^6$. The two errors from
the prime power comparison and from moving
the logarithmic scale use $\theta_2$ and
$\omega_2$, respectively, now equal.
Apply Lemma~\ref{lem:many137} before
taking the mean. The number of positions
is fixed until after this limit.

\begin{theorem}\label{thm:gain148}
Assume the setup of Theorem~\ref{thm:shift147}
at the above parameters, with
\[
           \delta+\delta'\le C_1 U/M,\qquad
           z\le C_2 U/M_2 .
\]
For $C\ge\max(1,2C_1 C_\rho,C_2 C_\rho)$
the small error condition \eqref{eq:fine136}
is automatic and
\begin{equation}\label{eq:rate148}
       h_{U_j}(u)\le6\sigma+
                   \frac{C_3 m^{151}P^{120}}{\sigma^{254}u}
                         \qquad(u>0),
\end{equation}
where $C_3$ is independent of $m,\sigma$.
For $\sigma=1/m$ this gives
\begin{equation}\label{eq:slope148}
  \mathcal E(U_j)\le
    \big(405+120(c+2d_1)\big)j\log 2+O_O(1).
\end{equation}
Alternatively, to verify
Proposition~\ref{prop:threshold131} it suffices for each $O$
to have the setup on an unbounded set of $j$ at a single
fixed $0<\sigma<1/6$, possibly depending on $O$, with
$c,d_1$ common to all $O$. One can then use the slope
$\big(151+120(c+2d_1)\big)\log 2$ in
\eqref{eq:threshold131} for every tolerance.
\end{theorem}

\begin{proof}
\proofstep{Error terms}
We have
\[
  (\nu+\eta)(\delta+\delta')
   \le 2PR\, C_1 C_\rho mR/M\le \sigma^2 R^2 .
\]
Also
\[
  J_1\lfloor\nu/\eta\rfloor z
    \le (P/\sigma) C_2 C_\rho mR/M \le\sigma R .
\]
Each height term in \eqref{eq:result147}
is at most $\sigma R$ by \eqref{eq:pars148}.
Thus the error after division by $R$ is
at most $6\sigma$.

\proofstep{The coefficient of $1/u$}
For the remaining term
use \eqref{eq:weight146} to obtain
\[
   J_1\ll(m^2/\sigma)M^7,\qquad
   M_2\ll(m^2/\sigma)M^8,\qquad
   J_2\ll(m^2/\sigma)M_2^{14}.
\]
All upper bounds absorb rounding since
$m^2/\sigma,M\ge1$. This gives
\[
 \begin{aligned}
   J_1J_2(2\nu+\eta)/R
     &\le 3P J_1 J_2\\
     &\ll P(m^2/\sigma)^{16}M^{119}\\
     &\ll m^{151} P^{120}\sigma^{-254}.
 \end{aligned}
\]
Apply \eqref{eq:result147} with the
identification $h_{X_A}=h_{U_j}$ to prove
\eqref{eq:rate148}. Increase $C_3$ to
at least one.

\proofstep{The case $\sigma=1/m$}
When $\sigma=1/m$, use
the integration of
Corollary~\ref{cor:relation131}, with
$\varepsilon=6/m$ and coefficient of
$1/u$ equal to $C_3 m^{405}P^{120}$.
The extra term
$(6/m)\log(1/R)\le6\log(1/\rho)$
is bounded, and $D_j\le m^2$, giving
\eqref{eq:slope148}.

\proofstep{Fixed $\sigma$}
Take $C_3>0$ by increasing it if necessary. For sufficiently
large $j$ we have $1/m\le\sigma$. At
\[
 u_j=\max\left(1,\frac{2C_3m^{151}P^{120}}
                        {\sigma^{254}(1-6\sigma)}\right)
\]
equation~\eqref{eq:rate148} gives
$1-h_{U_j}(u_j)\ge(1-6\sigma)/2>0$.
Since $D_j\le m^2$, the upper limit of $\log u_j/j$
is at most the stated slope. For any prescribed $\eta_0$
in \eqref{eq:threshold131} choose a fixed integer $b\ge0$
with $(1-\eta_0)^{2^b}<(1-6\sigma)/2$.
The factorization in Corollary~\ref{cor:single122} gives
$h_{U_{j-b}}(u_j/\eta_0)<2\eta_0$.
The fixed shift of index and fixed scale multiplier leave
the upper slope bound unchanged.
\end{proof}

\paragraph{Allowable errors in the two comparisons.}
The height assumptions above can be relaxed using the variants
of Theorem~\ref{thm:shift147}. More precisely, suppose the two
families have approximants at limiting distances at most
$\epsilon_1,\epsilon_2$, each with limiting height at most
$H_0m^2R$, and the reduced comparison has error $\gamma$.
Keep all the other hypotheses on the original families.
The same calculation gives \eqref{eq:rate148} with the additional
term
\[
                  (\epsilon_1+\epsilon_2+\gamma)/R.
\]
Indeed each approximation error enters once in $\mathcal C$, while
the exchange error enters once before the second minimization.
If the sum is at most $D\sigma R$ for a fixed $D\ge0$, the
slope in \eqref{eq:slope148} is unchanged, since at $\sigma=1/m$
the additional integral is at most $D\log(1/\rho)$. For the
fixed tolerance argument replace $6$ by $6+D$ throughout and
require $(6+D)\sigma<1$. In particular a small absolute error
independent of $R$ does not give this conclusion when $\rho<1$.

In this calculation the length at which
one needs the count is
$\lfloor P/\sigma\rfloor+1$. For a fixed
tolerance it can therefore be shorter than
$\lfloor mP\rfloor+1$. A bound with an
additive error proportional to length must
be verified at the shorter length before
using this observation. Extending a tuple by
repetitions need not preserve an upper
bound with that smaller error.

\subsubsection{Integrating before fixing the last number of intervals}
\label{sec:c23-integrate}
For $\sigma=1/m$ one can improve
\eqref{eq:slope148} without changing the
chosen tuples. Keep $J_1,M_2,a_2$ and all
the data fixed, and in
Theorem~\ref{thm:shift147} use
\[
         J_2(t)=\lceil H_0m^2/(ta_2)\rceil,
                       \qquad 1/m\le t\le1 .
\]
The last height error after division by
$R$ is at most $t$. All previous errors
sum to at most $5/m$. The coefficient
of $1/u$ can be bounded as in the proof
above, replacing one factor $m^2/\sigma$
by $m^2/t$. Consequently, with
$A=C_4m^{404}P^{120}$ for some $C_4\ge1$,
\[
               h_{U_j}(u)\le 5/m+t+A/(tu).
\]

For $u\ge A$ take
$t=\max(1/m,\sqrt{A/u})$ to get
$h_{U_j}(u)\le6/m+2\sqrt{A/u}$. We have
\[
 \int_A^\infty 2\sqrt{A/u}\,\frac{du}{u}=4 .
\]
As in
\eqref{eq:entropy131} integrate the
constant error only up to $1/R$ and
use $1/(Ru)$ beyond it, taking the
bound one below $A$. This gives
\begin{equation}\label{eq:better148}
   \mathcal E(U_j)\le
            \big(404+120(c+2d_1)\big)j\log 2+O_O(1).
\end{equation}
If $A\ge1/R$ use
$\mathcal E(U_j)\le\log(1/R)$ directly.

The use of different $J_2$ is legitimate
because the local inequalities hold for
each fixed negative shift and the
concatenated list of first tuples is
unchanged.

\paragraph{Varying both numbers of intervals.}
There is an intermediate estimate when the first construction
is available only at $\sigma=1/m$ but the second can be repeated
at several depths. Keep $M=Cm^3P$, the first interval parameters
and the original tuple length bound $mP$. For each dyadic
$t\in[1/m,1]$ set
\[
 \begin{aligned}
 J_1(t)&=\left\lceil H_0m^2/(ta_1)\right\rceil,
 &M_2(t)&=J_1(t)M/(mt),\\
 \theta_2(t)&=\omega_2(t)=\kappa M_2(t)^{-7},
 &J_2(t)&=\left\lceil H_0m^2/(ta_2(t))\right\rceil ,
 \end{aligned}
\]
where $a_2(t)$ is given by \eqref{eq:weight146}.
Assume the hypotheses of Theorem~\ref{thm:shift147} at each
of these choices, with $z(t)\le C_2 U/M_2(t)$, the same height
bounds and uniform constants. This includes the joint comparison
for the selected shorter concatenations. It does not follow from
the comparison for one long concatenation.

Both height terms are now at most $tR$, and
\[
 J_1(t)mP z(t)\le C_2 C_\rho m^3PtR/M\le tR.
\]
The first interval error remains $3R/m$. Also
\[
 J_1(t)\ll m^2M^7/t,\qquad M_2(t)\ll mM^8/t^2,\qquad
 J_2(t)\ll m^2M_2(t)^{14}/t .
\]
Here $M_2(t)\ge M/m\ge1$, so rounding is harmless.
Consequently $3P J_1(t)J_2(t)\ll Pm^{18}M^{119}/t^{30}$.
For $A'=C_5m^{375}P^{120}$ with a sufficiently large fixed
$C_5\ge1$ we obtain
\[
 h_{U_j}(u)\le 3/m+3t+A'/(t^{30}u).
\]
For $u\ge A'$ round $\max(1/m,(A'/u)^{1/31})$ up to a dyadic
$t$. This gives $h_{U_j}(u)\le9/m+7(A'/u)^{1/31}$.
The power term has integral $217$ against $du/u$ above $A'$.
Using the same cutoff at $1/R$ as before therefore gives
\[
 \mathcal E(U_j)\le
        \big(375+120(c+2d_1)\big)j\log 2+O_O(1).
\]
This saving uses no change in the first prime depth or in the
precision required of the first tuple selection.

\paragraph{Varying the first tolerance as well.}
There is a further consequence if
\eqref{eq:rate148} is available for
\emph{every} dyadic $\sigma$ between
$1/m$ and $1$ for the same $j$ and
a common $C_3$. Set $A=C_3m^{151}P^{120}$.
For $u\ge A$ round
$\max(1/m,(A/u)^{1/255})$ up to the
nearest such value. Then
\[
            h_{U_j}(u)\le12/m+13(A/u)^{1/255}.
\]
The second term has bounded integral
against $du/u$ on $[A,\infty)$, independent
of $m$ and $P$. The same integration
therefore gives
\[
   \mathcal E(U_j)\le
            \big(151+120(c+2d_1)\big)j\log 2+O_O(1).
\]
For this stronger conclusion the
hypotheses must hold uniformly as just
specified.

Estimates eventual for each
fixed tolerance need not give estimates
for tolerances tending to zero with $j$.

\subsection{Ranks along an affine line of roots}
\label{sec:jet149}

\sectionopening{In this subsection, we begin a criterion for the replacement \eqref{eq:replace135}. Two issues arise: finding points where two tests are simultaneously near their least values, and moving to such a point while controlling the excess against a prescribed, possibly unrelated, ideal. Here we treat the first issue (Theorem~\ref{thm:jet149} and Subsubsection~\ref{sec:c23-direction}); the second is treated in Subsection~\ref{sec:slide150}. The finite estimate below does not involve a height.}

Use the finite tensor arrangement of
\S\ref{sec:near140}, allowing as base
also any commutative ring $E$ of finite
length as in \S\ref{sec:mono139}.

The full
factors are free with chosen bases, and
dimensions of submodules are replaced by
$\ell$. Write $n_j\ge1$ for the widths,
$N$ for the rank of one full summand,
and $C$ for any fixed submodule of the
direct sum of the $W$ full summands.
In summand $\sigma$, with distinguished
coordinate $j(\sigma)$, take the multiples
below a fixed cutoff of
\[
           F_\sigma(c,T)=
              \prod_{b=1}^{m_\sigma}
                  (T-\alpha_{\sigma b}-c\beta_{\sigma b})^{
                         a_{\sigma b}},\qquad c\in E .
\]
Here $a_{\sigma b}$ are nonnegative
integers, and the cutoff is at most
$n_{j(\sigma)}$. The other factors in
each summand are unrestricted. Denote
the direct sum of the resulting submodules
by $X(c)$. Put
\[
 \begin{aligned}
          d_\sigma&=\sum_b a_{\sigma b},&
          D&=\sum_\sigma d_\sigma,&
          S&=\sum_\sigma\frac{m_\sigma}{n_{j(\sigma)}},\\
          f(c)&=\ell(X(c)\cap C)/N,&
          r(c)&=\ell(X(c)+ C)/N .
 \end{aligned}
\]
By monicity $r(c)+f(c)$ is independent
of $c$.

\begin{theorem}\label{thm:jet149}
Fix $c_0\in E$ and $\eta>0$. If
$c_1,\ldots,c_s\in E$ satisfy
$c_i-c_{i'}\in E^\times$ for $1\le i<i'\le s$ and
$f(c_i)\ge f(c_0)+\eta$ for $1\le i\le s$,
then
\begin{equation}\label{eq:jet149}
                       s\eta^2\le 2SD .
\end{equation}
In fact, without a common lower bound on the jumps, set
$\delta_i=(f(c_i)-f(c_0))^+$. Write $b_\sigma$ for the cutoff,
combine identical affine factors within each summand by adding
their exponents, and discard factors of exponent zero. Among
the remaining factors count only those with $\beta_{\sigma b}\ne0$,
writing $m'_\sigma$ for their number and $d'_\sigma$ for the sum
of their exponents. Set
\[
 S'=\sum_{\sigma:\, b_\sigma>d_\sigma}
                \frac{m'_\sigma}{n_{j(\sigma)}},\qquad
 D'=\sum_\sigma d'_\sigma
                \frac{(b_\sigma-d_\sigma)^+}{n_{j(\sigma)}}.
\]
Then
\[
             \sum_{i=1}^s(\delta_i^2+S'\delta_i)\le 2S'D'.
\]
\end{theorem}

\begin{proof}
\proofstep{The map $A(z)$}
We may take $s\ge1$ and $S>0$, since
$S=0$ gives a constant family. Write
$A(c)$ for the map whose image is
$C+X(c)$. On $C$ it is inclusion and
on each summand $U_\sigma$ of the domain it
multiplies by $F_\sigma(c,T)$ in the
distinguished factor. More precisely
use the translates with degrees below
the cutoff, with all unrestricted basis
vectors in the other factors. Thus
$\ell(U_\sigma)\le N$ and the polynomial
degree of the map in $c$ on this block
is at most $d_\sigma$.

\proofstep{A lower bound}
Temporarily replace $c$ by an indeterminate
$z$. For an integer $t\ge1$ take polynomials
of degree $<st$ in every summand of the domain.
The image of $A(z)$ on these polynomials has
length at least $st N r(c_0)$. To see
this, reduce modulo $(z-c_0)^{st}$.
Filter by the successive
powers of $z-c_0$. For $0\le l<st$ and $u$ constant,
\[
 A(z)(z-c_0)^l u\equiv (z-c_0)^l A(c_0)u\pmod{(z-c_0)^{l+1}}.
\]
Each successive quotient of
the filtered image therefore has length
at least $N r(c_0)$.

\proofstep{Truncation and residues}
Restrict the polynomials in the summand $U_\sigma$
to degree $<\max(st-d_\sigma,0)$ without
restricting the $C$ block further. This
lowers the image length by at most $ND$,
since it lowers the length of the domain
by at most that much. All polynomials in the image
now have degree $<st$. The map taking
their residues modulo $(z-c_i)^t$ for
$i=1,\ldots,s$ is injective. Indeed the
linear factors generate pairwise comaximal
ideals by the unit difference condition.
Their $t$-th powers are comaximal as well,
by expanding $1=(a+b)^{2t-1}$ for a
decomposition of one from two of the
ideals. A polynomial vanishing in all
the quotients is divisible by the product
of the powers, monic of degree $st$.

\proofstep{Upper bound and conclusion}
For the coefficient of $(z-c_i)^l$,
$0\le l<t$, every term from $U_\sigma$
lies in the same cutoff with each
$a_{\sigma b}$ lowered to
$(a_{\sigma b}-l)^+$. This follows by
expanding each factor in $z-c_i$, also
when the arguments themselves vary with
$z$. The sum of these enlarged spaces
contains $X(c_i)$ with increase of
length at most $NlS$ by the degree
formula of \S\ref{sec:mono139}. Adding
the fixed $C$ cannot increase this
difference. Hence that coefficient lies
in a submodule of length at most
$N(r(c_i)+lS)$. Summing and using
the preceding lower bound gives
\[
       st r(c_0)-D\le
         \sum_{i=1}^s\left(t r(c_i)+S t(t-1)/2\right).
\]
By the hypothesis $r(c_i)\le r(c_0)-\eta$.
Thus $st(\eta-S(t-1)/2)\le D$. Take
$t=1+\lfloor\eta/S\rfloor$. Since $t\ge\eta/S$ and
$S(t-1)\le\eta$,
\[
 D\ge st(\eta-S(t-1)/2)\ge s\eta^2/(2S).
\]

\proofstep{Different orders at different parameters}
Ignore indices with $\delta_i=0$ and summands with
$b_\sigma\le d_\sigma$, whose multiples are zero. If $S'=0$
the remaining family is constant. Otherwise assign to each
retained index an arbitrary integer $t_i\ge1$ and put
$L=\sum_i t_i$. There is nothing to prove if no index remains.
Repeat the lower bound at $c_0$ with $L$ in place of $st$.
The map on $U_\sigma$ has degree at most $d'_\sigma$ in $z$
and the block has length $N(b_\sigma-d_\sigma)/n_{j(\sigma)}$.
Truncating the polynomials of its domain to degree below $(L-d'_\sigma)^+$ therefore
contributes at most $ND'$ in total. The product of the moduli
$(z-c_i)^{t_i}$ is monic of degree $L$, so the same residue
argument applies. In degree $l$ at $c_i$ all constant factors
retain their full exponents. Each distinct moving factor loses
at most $l$ copies, even if several factors take the same value
at $c_i$, since the divisibility holds term by term in the
product expansion. The increase of length is thus at most
$NlS'$. Comparing the two bounds yields
\[
 \sum_i\left(t_i\delta_i-S't_i(t_i-1)/2\right)\le D'.
\]
Take $x_i=\delta_i/S'$, $t_i=1+\lfloor x_i\rfloor$ and
$q_i=x_i-\lfloor x_i\rfloor$. Twice the $i$-th term divided by
$S'$ equals $x_i^2+x_i+q_i(1-q_i)$. Discarding the nonnegative
last term proves the refinement, which implies \eqref{eq:jet149}
since $S'\le S$ and $D'\le D$.
\end{proof}

For fixed data in \S\ref{sec:near140}
at any fixed logarithmic scale, $D=O(T_0)$
and $S=O(1/T_0)$. Thus the estimate
survives the limit.

More precisely, if
any finite list of ranks on a line can
be approximated simultaneously by the
above normalized tests with $SD\le C_0$
independent of the list and distinct
parameters having unit differences, then
at most $2C_0/\eta^2$ distinct parameters
can exceed the value at a prescribed
parameter by at least $\eta$. Apply the
finite result with any smaller tolerance
and let it increase to $\eta$. Pairwise
realization alone would not permit this
argument.

Under the same simultaneous approximation hypothesis on a line,
write $m$ for the infimum of the limiting test $f$ there. Then
\[
               \sum_{c\ \mathrm{on\ the\ line}}(f(c)-m)^2\le 2C_0,
\]
where the sum denotes the supremum of finite subsums.
Indeed fix a finite sample and an additional comparison point
$c_0$. Drop the linear terms in the refinement and pass to the
limit on this finite list by continuity of the positive part.
Now let $f(c_0)$ decrease to $m$ before taking the supremum.
In particular all but countably many parameters attain the
infimum, since $\{c\text{ on the line}:\ f(c)-m\ge1/n\}$ is finite
for each integer $n\ge1$.
On an uncountable line this gives simultaneous attainment for
countably many such tests by taking the union of their exceptional
sets. On a countable line the conclusion about attainment need
not follow from the bound, so the argument below uses positive
tolerances.

\subsubsection{Choosing a common direction}
\label{sec:c23-direction}
Let $\mathcal V$ be a finite-dimensional
vector space over an infinite field.
We call $\Omega\subseteq\mathcal V$ open on lines if
$\Omega\cap\Lambda=\varnothing$ or $\Lambda\setminus\Omega$ is finite
for every affine line $\Lambda\subseteq\mathcal V$.
Any finite intersection of nonempty
sets open on lines is nonempty and open
on lines. Indeed for two of them take
a point from each and, if they differ,
use the line joining them. Both sets
contain all but finitely many points on
that line. Induct on the number of sets.

If $f$ has the limiting comparison just
proved on every line, then $\{f<b\}$
is open on lines for each $b$. On a
line meeting it, use a point $c_0$ of
the line with $f(c_0)<b$ and
$\eta=b-f(c_0)$.

For the application let $\mathcal V$
be the space of directions allowed at
a parameter $g$, and let $f_+,f_-$
be two nonnegative rank tests there
with this property. Write
\[
        m_\pm(g)=\inf_{\alpha\in\mathcal V}
                            f_\pm(g,\alpha).
\]
Suppose for two fixed numbers $b_\pm$
and a tolerance $\epsilon>0$ we have
$|m_\pm(g)-b_\pm|<\epsilon/2$. Then
\begin{equation}\label{eq:low149}
       f_\pm(g,\alpha)\ge b_\pm-\epsilon
                          \qquad(\alpha\in\mathcal V)
\end{equation}
and there is a nonempty set open on
lines where
\begin{equation}\label{eq:good149}
      f_+(g,\alpha)+f_-(g,\alpha)
                       < b_++b_-+2\epsilon .
\end{equation}
Indeed intersect the two strict sublevel
sets at $m_\pm(g)+\epsilon/2$. These
sets may also be intersected with the
complement of any finite union of proper
linear subspaces when $\mathcal V\ne0$.

In fact the infimum of the sum is exactly $m_+(g)+m_-(g)$.
The lower bound is immediate and for the upper bound one
intersects the two strict sublevels at arbitrary positive
tolerance above their respective infima. In characteristic zero
the same infimum is obtained on integer coordinate vectors in
any fixed basis, even after excluding the indicated subspaces.
Indeed start at a point of the intersection and make its
coordinates integral one by one. At each stage the coordinate
line through the current point meets the intersection, so only
finitely many integers are forbidden. In dimension zero no
coordinate needs to be changed. This argument gives no bound
on the integers independent of the sublevel sets.

If the two tests are independent of
the logarithmic shift, the same conclusion
works for every shift simultaneously.

For this argument one still needs control
of both infima over the required family of
$g$. In the other direction,
\eqref{eq:low149} everywhere and
\eqref{eq:good149} at just one direction
already force
\[
              b_\pm-\epsilon\le m_\pm(g)
                                    \le b_\pm+3\epsilon .
\]
Subtract the other lower bound from the
sum at that direction. In particular,
a limit along one chosen sequence of
$g$ cannot by itself justify these two
conditions for all sufficiently large
parameters.

\section{Moving families and Hermite interpolation}\label{sec:grp40}

\sectionopening{In this section, we construct the moved and refined points required by the criteria of Section~\ref{sec:grp39}. Subsection~\ref{sec:slide150} moves a point along an affine line while testing an arbitrary ideal $P$ (Theorem~\ref{thm:slide150}) and deduces the comparison \eqref{eq:replace135} at an integral point (Corollary~\ref{cor:replace150}). Subsection~\ref{sec:pheight151} realizes the height and specialization hypotheses of that theorem in a finite tensor model over $k_0(z)$ (Lemma~\ref{lem:pheight151}). For the condition \eqref{eq:first147}, Subsection~\ref{sec:lattice152} refines a stable lattice at a degree-one prime (Theorem~\ref{thm:lattice152}), Subsection~\ref{sec:prof153} chooses the finite congruence so that the orders are preserved (Proposition~\ref{prop:profile153}), and Subsection~\ref{sec:her154} compares the old and new polynomial models by Hermite interpolation (Proposition~\ref{prop:swap154}). Subsection~\ref{sec:whole155} bounds the loss of a relation under reduction without exactness assumptions (Lemma~\ref{lem:whole155}). These results are applied in Section~\ref{sec:grp41}.}

\subsection{Moving a point while testing an arbitrary ideal}
\label{sec:slide150}

\sectionopening{In this subsection, we treat the second issue of Subsection~\ref{sec:jet149}; the test of interest now includes the other points of a tuple. We move a point by a family over an affine line (Theorem~\ref{thm:slide150}) and deduce the comparison \eqref{eq:replace135} at an integral point (Corollary~\ref{cor:replace150}). The comparison requires a height estimate in the variable on that line. We state the specialization hypotheses precisely so that the argument applies also to an extension of a finite matrix model, as in Subsection~\ref{sec:pheight151}.}

\subsubsection{A family of relations}
Let $k\ge1$ be the number of positions.
In this subsection $\epsilon,w,\theta>0$,
$h=\epsilon/w$, $\lambda>0$ and
$U=k\lambda^{k-1}$. For each $i$ take
a fixed linear relation $\mathcal R_i$
as in \S\ref{sec:rule138}, taking values
in a free module of rank one. Write
$D_i,K_i,J_i$ for its domain, kernel
and multivalued part.

For each $c$ in an infinite field take
submodules $S_i(c)$ and $A_i(c)$ satisfying
\begin{equation}\label{eq:approx150}
   \Delta(A_i(c),\mathcal R_i[S_i(c)])
                      \le\epsilon,\qquad
   I(c)=\sum_{i=1}^k A_i(c).
\end{equation}
The two tests $q_+(c)=r(S_i(c)\cap D_i)$,
$q_-(c)=r(S_i(c)\cap K_i)$ are assumed
independent of $i$. Put
\[
      T(c)=q_+(c)+q_-(c),\qquad B=b_++b_- .
\]
Assume
\begin{equation}\label{eq:level150}
       q_\pm(c)\ge b_\pm-\epsilon\quad\text{for every }c,
       \qquad T(0)\le B+a\epsilon ,
                       \qquad 0\le a\le s .
\end{equation}
We refer to the upper bound as level $a$
at the initial point. Require
\begin{equation}\label{eq:lambda150}
         1-r(J_i)-b_++b_-+(s+8)\epsilon
                       \le\lambda\qquad(1\le i\le k).
\end{equation}
The parameter $s$ here bounds the level
\emph{before} one move.

Use a common extension of the base
modules, their ranks and relations,
with reductions $s_c$ of weight $\theta$
and height $H$. We use the following
hypotheses.
\begin{enumerate}
\item The extension preserves all the
base ranks and lattice operations in use.
Base submodules, including the testing
ideal $P$, have height zero. The reductions
satisfy the hypotheses of
Lemma~\ref{lem:local138} with coordinate compatibility
for the relations in use, and for each finite set of distinct $c$,
\begin{equation}\label{eq:height150}
          \sum_c\theta L_{s_c}(M,N)
                       \le H(M)+H(N)
\end{equation}
for the pairs used below. Thus ranks of
intersections of base submodules are
preserved by each reduction.
\item There is one moving submodule $S_i$
in the extension per position. For
$V_i=\mathcal R_i[S_i]$ assume
\[
        H(V_i)\le H(S_i)\le w H_i,\qquad
        \Delta(s_c S_i,s_c S_i(c))\le\epsilon
\]
with $H_i\ge0$ finite. The first inequality
follows for example from
\eqref{eq:hrel145}.
\item Suppose for $V=\sum_i V_i$ the
join inequality \eqref{eq:join134} and
the product rule for coranks apply when
forming the successive sums of the
$V_i$. Whenever the $V_i,A_i(c)$ all
have coranks at most $\lambda$, assume
the mixed estimates of
Lemma~\ref{lem:many137} for this list
and $s_c$.
\end{enumerate}
Only the fibers at finitely many
parameters need to be treated at once.
Below the required number of auxiliary
parameters is fixed by the height bounds.

\begin{theorem}\label{thm:slide150}
Let $\bar H=k^{-1}\sum_i H_i$. Under
these assumptions, every nonempty finite
set $\mathcal C$ of size at least
$3\bar H/(h\theta)$ contains a $c$
satisfying
\begin{equation}\label{eq:slide150}
       T(c)\le B+(a+5)\epsilon,\qquad
       \partial(P,I(0))\le
           \partial(P,I(c))+(a+12)\epsilon U .
\end{equation}
For $1\le i\le k$ the summands of $I(0)$ and of the chosen
$I(c)$ satisfy
\[
 1-r(A_i(0))\le\lambda,\qquad 1-r(A_i(c))\le\lambda .
\]

If the hypotheses are available on every finite set of auxiliary
parameters, the coefficient $a+12$ can be replaced by $a+11$.
It can be replaced by $a+9$ if, in addition, each replacement
from $V_i$ to $A_i(0)$ in the sum has the exact unreduced
corank products for both alternatives with the other terms.
\end{theorem}

\begin{proof}
\proofstep{Tests and losses}
Write $q_{i,+},q_{i,-}$ for the two
tests on $S_i$ in the extension, put
$T_i=q_{i,+}+q_{i,-}$, and let
$L_i(c)$ be the sum of their two losses
at $s_c$. By \eqref{eq:test138} and
exactness on base pairs,
\begin{align}
       |T(c)-T_i-L_i(c)|&\le2\epsilon,
                                       \label{eq:rank150}\\
       \Delta(s_c V_i,s_c A_i(c))
                             &\le2\epsilon+L_i(c).
                                       \label{eq:dist150}
\end{align}
For the second bound apply
\eqref{eq:rel138} to $S_i$ and $S_i(c)$.
The latter has zero loss. By contraction of the relation
and of the reduction, the two further errors satisfy
\[
 \Delta(s_cS_i,s_cS_i(c))
 +\Delta(s_c\mathcal R_i[S_i(c)],s_cA_i(c))\le 2\epsilon .
\]

\proofstep{Points of small loss}
For every $i$, summing over any finite
set gives $\sum_c\theta L_i(c)\le2wH_i$
by \eqref{eq:height150}. Thus for any nonempty finite
auxiliary set $E$ with $|E|\ge2\max_i H_i/(h\theta)$,
\[
 \min_{c\in E}L_i(c)\le\frac{2wH_i}{\theta|E|}\le\epsilon .
\]
For each $i$ choose $c_i\in E$ with $L_i(c_i)=\min_{c\in E}L_i(c)$.
By \eqref{eq:level150} and \eqref{eq:rank150}
we have $T_i\ge B-5\epsilon$. Applying
\eqref{eq:rank150} at zero gives
\[
      L_i(0)\le(a+7)\epsilon,\qquad
      \Delta(s_0 V_i,s_0 A_i(0))\le(a+9)\epsilon .
\]

\proofstep{Corank bounds}
We check the corank bounds before using
the hypotheses on sums. If $T(c)\le B+b\epsilon$ with $b\ge0$ (level $b$ at $c$), then
\eqref{eq:level150} gives
\[
       q_+(c)\ge b_+-\epsilon,\qquad
       q_-(c)\le b_-+(b+1)\epsilon .
\]
By \eqref{eq:image138} and
\eqref{eq:approx150} this gives
\[
    1-r(A_i(c))\le 1-r(J_i)-b_++b_-+(b+3)\epsilon.
\]
Thus at $c=0$, where $b=a\le s$, \eqref{eq:lambda150} gives
$1-r(A_i(0))\le\lambda$. For $V_i$ use
the two tests separately. At $c_i$ the
domain loss is at most $\epsilon$, so
$q_{i,+}\ge b_+-3\epsilon$ by the bound on
$\Delta(s_{c_i}S_i,s_{c_i}S_i(c_i))$ and the lower bound on $q_+(c_i)$.
At zero, the kernel loss is nonnegative,
so $q_{i,-}\le b_-+(a+2)\epsilon$.
Equation~\eqref{eq:image138} now gives
\[
     1-r(V_i)\le
       1-r(J_i)-b_++b_-+(a+5)\epsilon\le\lambda .
\]

\proofstep{Choice of $c$}
Iterating \eqref{eq:join134} therefore
gives
\[
        H(V)\le w\lambda^{k-1}\sum_i H_i
                       =w U\bar H .
\]
By \eqref{eq:height150},
\[
 \frac1{|\mathcal C|}\sum_{c\in\mathcal C}
 \left(\frac{L_{s_c}(P,V)}{U}+\frac1k\sum_i L_i(c)\right)
 \le\frac{3w\bar H}{\theta|\mathcal C|}\le\epsilon .
\]
Choose $c\in\mathcal C$ with
\[
 \frac{L_{s_c}(P,V)}{U}+\frac1k\sum_i L_i(c)\le\epsilon .
\]
In particular $L_i(c)\le\epsilon$ for some $i$.
Now \eqref{eq:rank150} at zero and at $c$
gives
\[
       T(c)\le T_i+3\epsilon\le T(0)+5\epsilon .
\]
Since the tests at $c$ do not depend on the position, the
corank bound above with $b=a+5$ gives
\[
 1-r(A_j(c))\le 1-r(J_j)-b_++b_-+(a+8)\epsilon\le\lambda
 \qquad(1\le j\le k),
\]
by $a+8\le s+8$ and \eqref{eq:lambda150}.

Use
Lemma~\ref{lem:many137} at zero and at $c$.
The first comparison gives
\begin{align*}
  \partial(P,I(0))
    &=\partial(s_0P,s_0I(0))\\
    &\le\partial(P,V)+(a+9)\epsilon U .
\end{align*}
The second gives
\begin{align*}
  \partial(P,V)
    &=\partial(s_cP,s_cV)+L_{s_c}(P,V)\\
    &\le\partial(P,I(c))
          +2\epsilon U+\frac Uk\sum_i L_i(c)+L_{s_c}(P,V)\\
    &\le\partial(P,I(c))+3\epsilon U .
\end{align*}
This proves \eqref{eq:slide150}.

\proofstep{Refinements at the initial parameter}
Fix $0<\zeta\le1$ and take the auxiliary set of size at least
$2\max_i H_i/(\zeta h\theta)$, still nonempty. It may be
adjoined to $\{0\}\cup\mathcal C$ without enlarging the set
from which the final $c$ must be chosen. Then
$L_i(c_i)\le\zeta\epsilon$ and the preceding estimates give
\[
 T_i\ge B-(4+\zeta)\epsilon,\qquad
 L_i(0)\le(a+6+\zeta)\epsilon .
\]
Thus the error of the first comparison is at most
$(a+8+\zeta)\epsilon U$, while the second still contributes at most
$3\epsilon U$. The corank bounds remain valid since $\zeta\le1$.

For the additional improvement, let $L_{i,-}$ be the kernel
part of $L_i$. The kernel test at $c_i$ gives
$q_{i,-}\ge b_--(2+\zeta)\epsilon$, by subtracting its loss
and the change $\Delta(s_{c_i}S_i,s_{c_i}S_i(c_i))\le\epsilon$.
Since $q_-(0)\le b_-+(a+1)\epsilon$,
\[
 L_{i,-}(0)\le q_-(0)+\epsilon-q_{i,-}
                  \le(a+4+\zeta)\epsilon .
\]
We need only the excess from $s_0V_i$ to $s_0A_i(0)$.
By the directed bound of Lemma~\ref{lem:local138}, followed
by the two errors in the proof of \eqref{eq:dist150}, this
is at most $(a+6+\zeta)\epsilon$.

To pass this directed estimate through the sum, let $Q$ be
the other terms at a replacement from $V_i$ to $A_i(0)$.
Exact corank products give
\[
 r(V_i+Q)-r(A_i(0)+Q)=\bar r(Q)(r(V_i)-r(A_i(0))).
\]
The ranks persist after reduction. Adding this equality to
\eqref{eq:one137} and dividing by two gives its directed
version in the required order. The triangle inequality along
the replacements therefore bounds
$\partial(s_0V,s_0I(0))$ by $(a+6+\zeta)\epsilon U$.
Use this in the first comparison and add the unchanged second
error. In both refinements let $\zeta$ tend to zero along a
sequence. Even if the extension varies, some $c$ in the fixed
finite set $\mathcal C$ occurs infinitely often. The level and
excess inequalities at that $c$ concern only the fixed base
data and pass to the limit.
\end{proof}

\subsubsection{An integral choice without a bound on its size}
Let the field have characteristic zero,
and use a basis of $r_0$ directions in
$\mathcal V$. Suppose for every starting
point of level $a\le s$ and every basis
direction the preceding theorem applies
to the line through that point, the
parameter $0$ representing the current
point. Assume the family at each point
is fixed independently of the line, as
are the tests defining its level.

\begin{corollary}\label{cor:replace150}
Suppose $\mathcal Q_X$ consists of points
of level at most $7$ and at each underlying
parameter $g$ there is a nonempty set of
directions open on lines such that its
integer coordinate vectors in the chosen
basis give points in $\mathcal P_X$.
For $r_0\le n$ and $s\ge 7+5n$ the
comparison \eqref{eq:replace135} holds with
\begin{equation}\label{eq:delta150}
                 \delta=n(19+5n)\epsilon U .
\end{equation}
\end{corollary}

\begin{proof}
Start from the given point and choose a
target direction in the open set at its parameter
$g$. Work through the coordinates in
order, keeping the two vectors equal on
coordinates already fixed. Changing the
next coordinate of the target direction preserves
membership except for finitely many
values. At the current point,
Theorem~\ref{thm:slide150} gives a successful
move for all but finitely many choices of
the new coordinate, since a sufficiently
large finite set of failures would
contradict that theorem. The new coordinate
is the old coordinate plus the parameter
of the move. Choose an integer satisfying
both conditions and update both vectors
to that coordinate. The test ideal $P$
is held fixed. After at most $n$ moves
the two vectors coincide, with integral
coordinates. The level is at most $7+5n$ throughout,
so the total error allowed by \eqref{eq:slide150} is at most
\[
 n(19+5n)\epsilon U
\]
by summing at most $n$ errors of size $(19+5n)\epsilon U$.
For $r_0=0$ the
initial vector already equals the target direction.

More precisely, before move $j+1$ the level is at most
$7+5j$, so summing the actual allowances gives the smaller error
\[
 \left(19r_0+\frac52r_0(r_0-1)\right)\epsilon U .
\]
Under the two successive refinements of
Theorem~\ref{thm:slide150}, replace $19$ here by $18$ and $16$,
respectively. The candidate threshold is unchanged in each case.
\end{proof}

\paragraph{A quantitative integral choice.}
The open set assumption alone cannot bound the size of an
integer representative, since one may exclude any prescribed
finite box in positive dimension. The squared jump estimate
of Subsection~\ref{sec:jet149} gives a bound with additional
uniform data. Suppose $r_0\ge1$, that \eqref{eq:good149} outside
$q$ proper linear subspaces suffices for an integral vector to
give a point of $\mathcal P_X$, and that the two infima satisfy
$|m_\pm(g)-b_\pm|<\epsilon/2$. Assume on every coordinate line
the simultaneous finite approximation hypothesis following
Theorem~\ref{thm:jet149}, with respective bounds
$SD\le C_\pm$ uniform over those lines. Finally let $B_0$ bound
$3\bar H/(h\theta)$ in Theorem~\ref{thm:slide150} along every
permitted sequence of successful moves from the starting point.

For an integer $L\ge1$, choose each new coordinate independently
and uniformly from $\{0,\ldots,L-1\}$. The fraction of terminal
vectors for which either the target requirement fails or some
move fails is at most
\[
 \frac{q+r_0B_0}{L}
      +\frac{4r_0^2(C_++C_-)}{L\epsilon^2}.
\]
Thus any $L$ making this bound less than one suffices for
\eqref{eq:delta150}, with every coordinate between $0$ and $L-1$.

To prove the estimate, start a separate target vector at a
common near minimizer with sum of tests less than
$b_++b_-+\epsilon$. Such a vector exists by the strict bounds
on the infima. Replace its coordinates by the random choices,
even on paths where a move of the original vector fails.
Let $D_{j,\pm}$ be the positive part of the increase in the
corresponding test at target step $j$. Conditional on all previous
coordinates, the squared jump estimate gives
$\mathbb E[D_{j,\pm}^2]\le 2C_\pm/L$, since the $L$ possible
new values are distinct on that line. Hence
\[
 \mathbb E\Big[\Big(\sum_{j,\pm}D_{j,\pm}\Big)^2\Big]
 \le 2r_0\sum_{j,\pm}\mathbb E[D_{j,\pm}^2]
 \le 4r_0^2(C_++C_-)/L .
\]
Failure of \eqref{eq:good149} requires this sum of increases to
be at least $\epsilon$, which gives the second term of the
bound by averaging the square. Each excluded subspace lies
in a hyperplane, whose equation determines at most one choice
of a coordinate with nonzero coefficient when the others are
fixed. This introduces an error of at most $q/L$.

On the original path, given that moves $1,\ldots,j-1$ succeed,
at most $B_0$ values of the $j$-th new coordinate can fail the
$j$-th move. Otherwise their translated
parameters would contradict Theorem~\ref{thm:slide150}.
Summing the probabilities of first failure contributes at most
$r_0B_0/L$. A successful path ends at the same vector as the
target path, regardless of their different initial values.
This proves the claim without assuming independence of the two
tests or of their success events.

In the
monomial situation, the size of the
candidate sets in Theorem~\ref{thm:slide150}
can also be made explicit. If
\[
      w=M^6,\qquad \epsilon=M^{-1},\qquad
      H_i=K^2 X^n t_i,\qquad
      \theta=h/(2K^2)
\]
and the $t_i$ are the $m-1$ scales
$4^{j-1-r}$ with multiplicities $2^r$,
then their mean is $m/2$ by the sum in
\S\ref{sec:legs134}. The sufficient size
is $3K^4 m X^n/h^2$. This $\theta$ is
the weight of a specialization of the
line and is separate from the interval
length at a rational prime.

\subsection{A polynomial realization of the moving family}
\label{sec:pheight151}

\sectionopening{In this subsection, we prove the height and specialization rules of Subsection~\ref{sec:slide150} in a finite tensor model, using the height $h_z$ over $k_0(z)$ (Lemma~\ref{lem:pheight151}). By \eqref{eq:ind151}, the height of a sum in independent positions has the required factors of the other coranks. This is essential when the number of positions grows.}

\subsubsection{Determinants over a rational function field}
Let $k_0$ be a field, $z$ an indeterminate
and $K=k_0(z)$. Use the valuations $v_f$
at all monic irreducible $f$ in $k_0[z]$,
and $v_\infty(A/B)=\deg B-\deg A$
for nonzero polynomials $A,B$. Give them
weights $d_f=\deg f$, $d_\infty=1$.
Thus $\sum_v d_v v(\lambda)=0$ for
$\lambda\in K^\times$, by polynomial
factorization. For a subspace $U\subset K^n$
use a basis matrix and write $m_v(U)$
for the minimum valuation of its full
column minors, with the basis understood.
Put
\[
                    h_z(U)=-\sum_v d_v m_v(U).
\]
This is independent of the basis by the
product formula. One has $h_z(U)\ge0$ by
comparison with any one nonzero minor.
For polynomial columns of respective
degrees at most $d_j$, all finite minima
are nonnegative and the minimum at
infinity is at least $-\sum_j d_j$,
so $h_z(U)\le\sum_j d_j$. Constant
subspaces have height zero.

At $z=c\in k_0$ reduce the intersection
with the integral lattice modulo
$(z-c)^b$, $b\ge1$, as in
\S\ref{sec:valuation142}. Use the length
of the reduced module divided by $b$.
This coefficient ring is $k_0[z]/(z-c)^b$,
since every denominator nonzero at $c$
is invertible in that quotient.

\begin{lemma}\label{lem:pheight151}
For distinct $c$ and one positive depth
$b_c$ per point, the loss of dimension
$L_c$ of \eqref{eq:loss133}, using the
above normalization, satisfies
\begin{equation}\label{eq:sum151}
   \sum_c b_c L_c(U,V)
      \le h_z(U)+h_z(V)-h_z(U\cap V)-h_z(U+V).
\end{equation}
Moreover, for the annihilator and the
tensor product in coordinate bases,
\begin{align}
     h_z(U^\perp)&=h_z(U),\label{eq:perp151}\\
     h_z(U\otimes V)&=(\dim V)h_z(U)+(\dim U)h_z(V).
                                      \label{eq:tensor151}
\end{align}
The same last two identities hold for
the absolute height \eqref{eq:height142}
over a number field.
\end{lemma}
\begin{proof}
\proofstep{The loss bound}
Take compatible bases as in
Proposition~\ref{prop:det142}. Every
valuation ring here has a parameter of
value one, namely $f$ or $1/z$.
The same identity-minor normalization
and diagonalization give
\[
     m_v(U+V)+m_v(U\cap V)-m_v(U)-m_v(V)
                           \ge0
\]
at every valuation. At $v_{z-c}$ the
left side is at least $b_c L_c(U,V)$.
Sum with weights $d_v$ to obtain
\eqref{eq:sum151}. In particular the proof
works without algebraic closure of $k_0$.

In fact, for each place $v$ let $L_{v,b}$ denote the analogous
loss using length over the local ring divided by $b$, with
reduction modulo the $b$-th power of its parameter. Then
\[
 h_z(U)+h_z(V)-h_z(U\cap V)-h_z(U+V)
       =\sum_v d_v\sup_{b\ge1} b L_{v,b}(U,V).
\]
Indeed the minimum minor projection used in
Proposition~\ref{prop:det142} again has an integral inverse
on the image, and the diagonal entries of valuations $a_i$
give $bL_{v,b}=\sum_i\min(a_i,b)$. Its eventual value is
the local difference of minima above. Only finitely many
places contribute, by factorization of the nonzero minors.
At a nonlinear irreducible the residue degree enters through
$d_v$, and the place at infinity must also be included.

\proofstep{Annihilators}
To prove \eqref{eq:perp151}, permute
coordinates and take basis matrices
$\binom{1}{A}$ and $\binom{-A^t}{1}$
for the space and its annihilator.
Here the two identity matrices have the
respective column counts. Expansion along
the identity rows identifies complementary
maximal minors up to sign. Thus the
minima agree, and the Euclidean norms
of the exterior coordinates agree as well.

\proofstep{Tensor products}
For \eqref{eq:tensor151}, take the tensor
basis of the two given bases. At each
valuation normalize the two matrices to
integral matrices with identity submatrices.
Their tensor matrix is integral with an
identity submatrix as well. For the two
changes of basis $A,B$ we have
\[
 \det(A\otimes B)=(\det A)^{\dim V}(\det B)^{\dim U}.
\]
Indeed factor it as the changes in the
first and second coordinate separately,
each a direct sum of copies after a
permutation of the basis. This proves
the corresponding identity for the
three minimum valuations. At a complex
embedding the Gram matrix of a tensor
basis is the tensor product of the Gram
matrices, so the same determinant formula
gives the required identity after taking
half the logarithm. Sum to conclude.
The zero-dimensional cases follow by the
empty determinant convention.
\end{proof}

\subsubsection{Independent coordinates}
Let $E_i$ be coordinate spaces of dimensions
$N_i\ge1$, $E=\bigotimes_{i=1}^k E_i$,
$N=\prod_i N_i$. For $V_i\subset E_i$
write $\widetilde V_i$ for the tensor
with all other factors unrestricted and
$V=\sum_i\widetilde V_i$. Write
$\lambda_i=1-\dim V_i/N_i$. Then for either
height of Lemma~\ref{lem:pheight151},
\begin{equation}\label{eq:ind151}
      1-\frac{\dim V}{N}=\prod_i\lambda_i,
        \qquad
      \frac{h(V)}{N}=\sum_i\frac{h(V_i)}{N_i}
                                     \prod_{j\ne i}\lambda_j .
\end{equation}
Indeed the quotient by the sum is the
tensor product of the individual quotients,
as seen in bases extending bases of the
$V_i$. Thus its dual $V^\perp$ is
$\bigotimes_i V_i^\perp$ inside $E^\vee$,
and the two formulas follow by dimension
and \eqref{eq:perp151}--\eqref{eq:tensor151}.

At a reduction, use bases extending
integral bases of each saturated $V_i$,
possible by the identity-minor normalization.
They show that the reduction of $V$ is
the sum of the reductions of the
$\widetilde V_i$.

Indeed in the tensor
basis the integral lattice of $V$ is
spanned by exactly the basis vectors with
a selected vector in at least one position.

The mixed estimate \eqref{eq:one137}
holds with equality for alternatives in
one position. In fact, quotient by the
sum of the unchanged reduced positions.
The remaining module is the changed
coordinate tensored with a free module
of rank $\prod_{j\ne i}N_j\lambda_j$.
Thus both excesses between reduced
alternatives are multiplied by that rank
before normalization. Dividing by $N$
gives the factor $\prod_{j\ne i}\lambda_j$
relative to the normalized excess in
coordinate $i$. This argument includes
the case where the sum of the two reduced
alternatives inside the changed coordinate
is not free.

\subsubsection{The moving polynomial subspaces}
For position $i$ let $E_i$ include the
polynomial factors of \S\ref{sec:near140}
and the auxiliary coefficient space, so
each summand in the domain has dimension $N_i$.
Require each relation and each actual value
to be realized in that individual position,
\[
   \mathcal R_i\subseteq E_i^{\oplus W_i}\oplus E_i,
        \qquad A_i(c)\subseteq E_i,
        \qquad W_i\le w,
\]
over $k_0$, before extension by unrestricted
tensor factors. The individual approximation bounds alone
would not imply the mixed estimate for the $A_i(c)$.
In each of the $W_i$ summands take
fixed $u>0$ and width
$H=t_i u T_0$ in its distinguished
coordinate. Let the roots in that
summand be $\alpha_a+z\beta_a$, $a\in S$,
with $\alpha_a,\beta_a\in k_0$. Put
$\psi_a\ge0$ for the orders. Suppose
\begin{equation}\label{eq:shape151}
        |S|/u\le K_0^2,\qquad
        u\sum_{a\in S}\psi_a\le K_0^2 X^n,
                                  \qquad t_i\ge1 .
\end{equation}
For example $u=u_0 D$, $D\ge X^n$,
$u_0^{-1}\le K_0$, $|S|\le K_0 X^n$
and $\psi_a\le K_0/u$ suffice.

Normalize dimensions by $N_i$ and
heights by $N_iT_0$. The direct sum
$S_i$ of the moving subspaces satisfies
\[
       H(S_i)\le w K_0^2 X^n t_i .
\]
Indeed the basis of translates for a
single block has at most $N_i$ columns
after tensoring with the other factors,
each of degree in $z$ at most
$\sum_a\lfloor H\psi_a\rfloor\le
t_i T_0 K_0^2 X^n$. Use the column bound
preceding Lemma~\ref{lem:pheight151}.

The height of a single block can also be computed exactly.
Let $b$ be its cutoff, $n'=\lfloor H\rfloor$ its width, and put
\[
 d=\sum_a\lfloor H\psi_a\rfloor,\qquad
 d'=\sum_{\beta_a\ne0}\lfloor H\psi_a\rfloor .
\]
Its contribution to $H(S_i)$ is
\[
                 \frac{(b-d)^+d'}{n'T_0}.
\]
Indeed for $b>d$ the translates $T^jF(z,T)$ of the monic
product, $0\le j<b-d$, have a triangular minor with diagonal
one in the rows of degrees $d,\ldots,b-1$. All finite minima
therefore vanish. The coefficient of $z^{d'}$ in $F$ is the
product of the stationary factors times the nonzero scalar
$\prod_{\beta_a\ne0}(-\beta_a)^{\lfloor H\psi_a\rfloor}$.
Its translates are linearly independent by their distinct
degrees in $T$. Some maximal minor of the leading coefficient
matrix is thus nonzero, giving a minor of degree $(b-d)d'$
in $z$. This proves the formula after multiplying by the
$N_i/n'$ unrestricted copies and normalizing. For $b\le d$
the block is zero. Heights add over the blocks because the
nonzero maximal minors of a block sum are products.

For a constant relation, its image $V_i$
has the same upper bound by
\eqref{eq:hrel145} and \eqref{eq:sum151}.
In the full tensor product the normalized
heights and ranks are unchanged after
extension by the unrestricted factors,
and \eqref{eq:ind151} gives the required
join inequality.

At a point $c$ take depth
$b_c=\lceil\theta T_0\rceil$. Then
\eqref{eq:sum151} gives \eqref{eq:height150}
with weight $\theta$, since
$b_c/T_0\ge\theta$. At this reduction
the difference of the moving and fixed
roots has $b_c$-th power zero. The monic
basis extends to a basis over the local
ring, so the reduced moving subspace is
exactly the polynomial model over the
truncated ring.

By \eqref{eq:div139} at
$q=1$, the distance for each summand,
now normalized by the integer width
$\lfloor H\rfloor$, is at most
\[
           \frac{2(b_c-1)|S|}{\lfloor H\rfloor} ,
           \qquad
       \limsup_{T_0\to\infty}
          \frac{2(b_c-1)|S|}{\lfloor H\rfloor}
              \le\frac{2K_0^2\theta}{t_i}.
\]
This estimate does not assert an exact
upper bound by the limiting value at
every finite width. Choosing
$\theta=\epsilon/(2wK_0^2)$ gives the
desired $\epsilon$ after summing and
passing to the limit. Every fixed finite
family of specializations may be used
at once with these estimates.

More sharply, let $s'$ count distinct moving affine roots of
positive multiplicity in the block, combining identical factors.
Apply the second bound of Lemma~\ref{lem:mono139} with $q=1$,
$k=b_c$, after removing the common stationary product and
lowering the cutoff by its degree (with zero as lower bound).
This removal preserves distances by injectivity of multiplication
by a monic polynomial. The factor exponents are unchanged on
both sides of the comparison. The normalized distance is at most
\[
 \frac{(b_c+1)s'}{2\lfloor H\rfloor}
       \le \frac{(\theta T_0+2)|S|}{2\lfloor t_i u T_0\rfloor}.
\]
For fixed positive widths the limit superior is at most
$K_0^2\theta/(2t_i)$, uniformly in the parameter $c$.
For $K_0>0$ we may therefore take
$\theta=2h/K_0^2$ in the limiting model, since the sum over
at most $w$ blocks is then at most $wh/t_i\le\epsilon$.
Any strictly smaller positive choice gives the motion inequality
already for sufficiently large finite widths with fixed data.
The weight inequality remains valid since the depth is rounded
up. In particular for the scales at the end of
Subsection~\ref{sec:slide150} with $K=K_0$, the sufficient
candidate count in the limiting model becomes
\[
        \frac{3\bar H}{h\theta}=\frac{3K_0^4 m X^n}{4h^2}.
\]
Here one uses $H_i=K_0^2 X^n t_i$ and the mean $m/2$ of the
$t_i$. This improvement uses the actual truncated polynomial
spaces at the larger depth.

Consequently the height, motion and
mixed inequalities used in
Theorem~\ref{thm:slide150} follow for
a common limiting realization of this
form. Retain the common tests and the
approximation, level and corank assumptions
of \S\ref{sec:slide150}. The argument of
\S\ref{sec:rule138} uses only length
additivity for the reduced submodules.
One may take an ultralimit of
the numerical inequalities in the proof of Theorem~\ref{thm:slide150},
keeping the $H_i$ fixed independently
of the finite candidate sets, since
all the losses, ranks and distances are
bounded and the heights used there have
uniform normalized upper bounds.

In particular the exact product identities for each mixed
choice follow from \eqref{eq:ind151} applied to that choice
before reduction. Thus the $a+9$ refinement of
Theorem~\ref{thm:slide150} applies if these realizations are
available for arbitrarily large finite auxiliary sets with
the same base data and bounds.

The
testing ideal can be any constant subspace
in the full tensor model, with no product
decomposition required of it. It is crucial
that it be constant in $z$ and that all
the comparisons with that test use the
same realization. Existence of such
representatives for every testing ideal
in a larger ambient lattice remains an
additional hypothesis if one uses this
finite construction.

\subsection{A lattice refinement at a degree-one prime}
\label{sec:lattice152}

\sectionopening{In this subsection, we turn to the condition \eqref{eq:first147} of Subsection~\ref{sec:shift147}. The construction of the new point has an arithmetic part independent of the rank comparisons. We give that part directly, including the modification at the prime of refinement (Theorem~\ref{thm:lattice152}). The orders and the polynomial models at the new point are treated in Subsections~\ref{sec:prof153} and~\ref{sec:her154}.}

Let $F$ be a number field of degree $d$
acting by a unital rational matrix
representation on $\Q^n$, $n\ge1$.
Choose an integral primitive element
$\vartheta$ with integral matrix $T_0$.
Such a choice follows from the argument
in Proposition~\ref{prop:prime133} by
further multiplying by a positive integer.
Let $f$ be its monic minimal polynomial.
It has integer coefficients since its
coefficients are rational algebraic
integers. Put
\[
 C=dn\max\big(1,\max_{0\le j<d}
                     \|T_0^j\|_{\max}\big),\qquad
 S=4(16 C n)^n ,
\]
where $\|\cdot\|_{\max}$ takes the maximum
of the absolute values of the entries.

Write $\widehat{\mathbb Z}=\prod_p\mathbb Z_p$.
Consider pairs
\[
 g=(g_\infty,g_f)\in
         \GL_n(\R)\times\GL_n(\widehat{\mathbb Z})
\]
such that $g\Theta=T_0g$ at all places
for a common rational matrix $\Theta$.
Call these pairs stable. Equivalently
conjugation by $g^{-1}$ takes the
whole given field into the rational
matrices since $\vartheta$ generates it.
In fact $\Theta$ is integral, because
it is integral at every finite place.
Set $D=|\det g_\infty|^{-1}$. At scale
$X\ge1$ impose the shape conditions
\begin{equation}\label{eq:shape152}
          X^n\le D\le2X^n,\qquad
          \|g_\infty^{-1}\|_{\max}\le SX .
\end{equation}

A direction is a row $\alpha\in F^n$
satisfying $\alpha\Theta=\vartheta\alpha$.
Over $F$ these directions form a space of
dimension $n/d$. Indeed $\Theta$ defines
an action of $F$ on $\Q^n$, and the rows
are precisely the $F$-linear maps to $F$.
A basis can be chosen with integral
entries by clearing denominators. These
rows also span the solution space after
extension to an algebraic closure, since
row reduction does not change rank.

\begin{theorem}\label{thm:lattice152}
Fix $g,X$ as above, a nonzero direction
$\alpha\in\mathcal O_F^n$ and an integer
$N\ge1$. For every pair $(p,\iota)$ with
$\iota:F\hookrightarrow\Q_p$ and $p$
sufficiently large there exist an integer
matrix $M$, a stable $g'$ satisfying
\eqref{eq:shape152} at $p^{1/n}X$, and
an integral direction $\alpha'$ for $g'$,
such that
\begin{align}
           |\det M|&=p,&
           g'_\infty M&=g_\infty,&
           g'_f M&\equiv g_f\pmod N,\label{eq:ref152}\\
           \alpha'M&=p\alpha,&
           \overline{\iota(\alpha')}&\ne0,&
           |\det g'_\infty|^{-1}&=pD .
                                             \label{eq:dir152}
\end{align}
Here reduction is modulo $p$ and the
finite congruence is entrywise modulo
$N\widehat{\mathbb Z}$. The threshold
may depend on the fixed data.

More generally fix $(p,\iota)$ with $p\nmid N\operatorname{disc}(f)$
and $p^{1/n}\ge4nS$. Let $\alpha_1,\ldots,\alpha_r$ be integral
directions with nonzero reductions at this embedding, where
\[
                    1\le r,\qquad r+\frac{p}{2^{n+1}}\le p .
\]
One may use a common $M,g'$ in \eqref{eq:ref152} and obtain
\eqref{eq:dir152} for every $\alpha_j$, with corresponding
$\alpha'_j$. The new nonzero reductions span a single line.
In addition, writing $m_p=(g'_p)^{-1}g_p$, one can arrange
$\iota(\alpha_1)m_p^{-1}=\iota(\alpha'_1)$.
This last identity can hold simultaneously for all $j$ if and
only if the $\iota(\alpha_j)$ span a line over $\Q_p$.
\end{theorem}

\begin{proof}
\proofstep{Reduction at $p$}
Write $G=g_\infty^{-\mathsf T}$, $T=\Theta^{\mathsf T}$,
$a=\alpha^{\mathsf T}$. Then
\[
       GT=T_0^{\mathsf T}G,\qquad f(T)=0,\qquad
       Ta=\vartheta a,\qquad |\det G|=D.
\]
Write $\tau=\iota(\vartheta)$ and use
bars for reduction at the selected
place, including on elements of
$\mathcal O_F$ mapped by $\iota$.
In the single-direction case omit primes dividing $N$,
the discriminant of $f$, or the norm of a fixed nonzero
coordinate of $a$. This ensures $\bar a\ne0$. In the
simultaneous case take $\alpha=\alpha_1$ and use directly
the assumed nonvanishing at the chosen embedding.
With $\lambda=\bar\tau$ put
\[
 q(x)=\bar f(x)/(x-\lambda)
           =\sum_{0\le j<d}q_j x^j,
 \qquad Q=q(\bar T).
\]
Thus $Q\bar T=\lambda Q$ and
$Q\bar a=\bar f'(\lambda)\bar a\ne0$.

\proofstep{Choice of a congruence}
Let $\ell=(pD)^{1/n}/(16C)$.
We claim that
\[
 \#\{t\in\mathbb Z^n:\|Gt\|_\infty<2C\ell\}\le p/2.
\]
In fact, attach the centered unit
cube to each column. Its image under
$G$ extends at most $nSX/2$ in each
coordinate away from its center.
This is at most $2C\ell$ when
$p^{1/n}\ge4nS$. The interiors are
disjoint and each cube has image
volume $D$, so the count is at most
$(8C\ell)^n/D=p/2^n$.

If $t\ne0$ and $\|Gt\|_\infty<\ell$
then $Q\bar t\ne0$. Otherwise for
each $c\in\mathbb F_p$ the column
\[
     t_c=\frac1p\sum_{0\le j<d}
                         [cq_j]T^jt
\]
is integral, using representatives
between $0$ and $p-1$. These columns
are distinct. Indeed no polynomial
of degree less than $d$, other than
zero, annihilates $t$, by the
Bézout identity with $f$, and
$q_{d-1}=1$. Yet
$\|Gt_c\|_\infty\le C\ell$ by
$GT^j=(T_0^j)^{\mathsf T}G$. This contradicts
the count just proved.

In the simultaneous assertion take $a=\alpha_1^{\mathsf T}$
and $a_j=\alpha_j^{\mathsf T}$. Each $Q\bar a_j$ is nonzero
by the same derivative calculation. Choose a row $e$ over
$\mathbb F_p$ nonzero on all these columns and all the $Q\bar t$
just considered. Indeed, among the at most $p/2^n$ columns in
the larger box one is zero, and $t,-t$ give the same forbidden
hyperplane for every nonzero short column. Thus the number of
forbidden hyperplanes is at most
$r+(p/2^n-1)/2<p$. Each has $p^{n-1}$ elements, so the required
row exists. The original assertion uses $r=1$. Then
$\beta=eQ$ satisfies
$\beta\bar T=\lambda\beta$ and
$\beta\bar a\ne0$. The lattice
\[
       K=\{t\in\mathbb Z^n:\beta\bar t=0\}
\]
has index $p$, is preserved by $T$,
and every nonzero element of $GK$
has maximum norm at least $\ell$.

\proofstep{A bounded basis}
The lattice $GK$ has covolume $pD$.
For example, solve the congruence
in one coordinate with nonzero
coefficient to get a basis of $K$
with determinant of absolute value $p$.
Set $b=\ell/n$, $L=2pD/b^{n-1}$.
For each $i$ use an open box with
half widths $b$ in the other
coordinates and $L$ in coordinate $i$.
The box scaled by $1/2$ has volume
$2pD$. Partition this smaller box by
translates of a half-open fundamental
parallelepiped of $GK$ and translate
the pieces back. Two overlap in positive
measure. Taking a difference gives a
nonzero $v_i\in GK$ in the original
box. Thus $|(v_i)_i|\ge\ell$, since
all the other entries are less than
$b$ in absolute value. If $\sum_j a_jv_j=0$ and
$|a_i|=\max_j|a_j|$, then
\[
 \ell|a_i|\le |a_i(v_i)_i|\le (n-1)b|a_i|.
\]
Since $(n-1)b<\ell$, this proves independence.

To obtain a basis, intersect $GK$
with the successive spans of
$v_1,\ldots,v_i$. In that intersection
the coefficient of $v_i$ takes values
in a discrete subgroup of $\R$, as
all coefficients have denominators
dividing the index of
$\sum_j\mathbb Z v_j$ in $GK$.
Choose a vector attaining its least
positive value, at most $1$. Reduce
the preceding coefficients modulo
integers by the preceding $v_j$ so
each has absolute value at most $1$.
The resulting vectors form a basis
by induction, since at each stage
subtracting a suitable integer
multiple leaves a vector in the
preceding intersection. Write this
basis as the columns of $GB$.
Since $L\ge b$,
\[
  \|GB\|_{\max}\le n L
    =2n^n(16 C)^{n-1}(pD)^{1/n}
    \le S p^{1/n}X .
\]

\proofstep{The direction and the finite component}
Since $p\mathbb Z^n\subseteq K$,
$A=pB^{-1}$ is integral. Modulo $p$ its
rows vanish on $\ker\beta$ by $AB=pI$.
At least one is nonzero since otherwise
$B^{-1}$ would be integral. Thus
$\bar A=\pi\beta$ for a nonzero column
$\pi$. Define
\[
     T'=B^{-1}TB,\qquad M=B^{\mathsf T},\qquad
     \alpha'=(Aa)^{\mathsf T} .
\]
The stability of $K$ under $T$ gives
$T'$ integral. We have $T'Aa=\vartheta Aa$,
$\alpha'M=p\alpha$, and
$\overline{\iota(Aa)}=\pi\beta\bar a\ne0$.

We must still arrange the finite
component at $p$. Over $\mathbb Z_p$
let
\[
     P=f'(\tau)^{-1}
               \left(\frac{f(x)}{x-\tau}\right)(T).
\]
Then $PT=TP=\tau P$,
$P\iota(a)=\iota(a)$, and
$\beta\bar P=\beta$ by the eigenrow
property. With an arbitrary integral
lift $\widetilde\beta$ put
\[
     w=\widetilde\beta P,\qquad
     v=\frac{\iota(a)}{w\iota(a)},\qquad
     U=I+(p-1)vw.
\]
The denominator is a unit. We have
\[
 UT=TU,\qquad Uv=pv,\qquad U|_{\ker w}=I .
\]
As $wB$ is
divisible by $p$, the matrix
\[
      U^{-1}B=B+(p^{-1}-1)vwB
\]
is integral with unit determinant.
Take $m_\infty=M$, $m_q=M$ at all
primes $q\ne p$, and
$m_p=(U^{-1}B)^{\mathsf T}$. At each place
$m\Theta=(T')^{\mathsf T} m$ by commutation.
Consequently $g'=gm^{-1}$ is stable
with matrix $(T')^{\mathsf T}$, so $\alpha'$
is indeed a direction for $g'$.
Also
$\iota(\alpha)m_p^{-1}=\iota(\alpha')$
since $U\iota(a)=p\iota(a)$.
The identity $g'_\infty{}^{-\mathsf T}=GB$
gives the asserted shape and determinant.
At the finite places the congruence
in \eqref{eq:ref152} follows since
$p\nmid N$. For every $j$ put $\alpha'_j=(Aa_j)^{\mathsf T}$.
The same intertwining calculation applies and the reduced
transpose is $\pi(\beta\bar a_j)$, a nonzero multiple of $\pi$.

\proofstep{Exact transport at the selected prime}
If the embedded rows span a line, linearity and
$\alpha'_j=p\alpha_jM^{-1}$ extend the identity for the first
row to them all. Conversely, for any refinement with the
simultaneous identities, every embedded row is a left
eigenvector of the integral $p$-adic matrix $m_p^{-1}M$ with
eigenvalue $p$. Its determinant has valuation one since $m_p$
is invertible over $\mathbb Z_p$. Two independent rows would
force the characteristic polynomial to be divisible by
$(x-p)^2$ over $\Q_p$, by extending them to a basis of the
dual space. Division by this monic polynomial keeps all
coefficients integral, so the constant term would be divisible
by $p^2$, a contradiction.

\end{proof}

\subsection{Sums of orders in the refined lattice}
\label{sec:prof153}

\sectionopening{In this subsection, we choose the finite congruence in Theorem~\ref{thm:lattice152} uniformly, so that the orders at the refined point approximate those at the original point (Proposition~\ref{prop:profile153}). The shape and the congruence serve different purposes here. The resulting orders enter the comparison of Subsection~\ref{sec:her154}.}

Write $\A_f=\bigcup_{e\ge1}
e^{-1}\widehat{\mathbb Z}$, with
neighborhoods of zero containing
$L\widehat{\mathbb Z}$ for some
integer $L\ge1$ and with these
subgroups open. Write
$\A=\R\times\A_f$ with the product
topology. Embed $\Q$ diagonally.

For a rational column $t$ let
$gt=(g_\infty t,g_f t)$.
Fix a finite list of continuous
compactly supported functions
$\phi:\A^n\to\R_{\ge0}$, each with
a positive real constant $u_0$.
One can always replace a real
function of either sign by its
positive part when only positive
orders enter. The orders and roots
at $(g,\alpha)$ are
\begin{equation}\label{eq:profile153}
           \psi(t)=\frac{\phi(gt)}{u_0D},
                \qquad z_t=\alpha t,\qquad t\in\Q^n.
\end{equation}

There are finitely many positive
orders. In fact we may take a common
integer $e\ge1$ and $R_0\ge1$ with
all the supports inside
$[-R_0,R_0]^n\times
e^{-1}\widehat{\mathbb Z}^{\,n}$.
For the finite factor this follows
from the increasing open cover by
$(j!)^{-1}\widehat{\mathbb Z}^{\,n}$.
Since $g_f$ is integral unimodular,
a positive order requires
$t\in e^{-1}\mathbb Z^n$ and
$\|t\|_\infty\le n S R_0 X$.
Thus, for each $\phi$ in the list,
\[
 \#\{t\in\Q^n:\psi(t)>0\}=O(X^n)
\]
uniformly in $g$ satisfying \eqref{eq:shape152}.

\begin{proposition}\label{prop:profile153}
Given $\xi>0$, choose $L$ sufficiently
divisible and then $X$ sufficiently
large. Use $N=eL$ in
Theorem~\ref{thm:lattice152}. For
any refinement as there with $p\nmid N$,
one can choose representatives
$f_a\in L\mathbb Z^n$, $a\in\mathbb F_p$,
so that all the following hold.
\begin{enumerate}
\item The points $f_a+Mt$ with
$t\in e^{-1}\mathbb Z^n$ enumerate
$e^{-1}\mathbb Z^n$ exactly once.
Their roots are
\begin{equation}\label{eq:roots153}
        \alpha'(f_a+Mt)=c_a+p z_t,\qquad
        c_a=\alpha'f_a,\qquad
        \overline{\iota(c_a)}=a.
\end{equation}
In particular all $c_a,z_t$ are integral
at $\iota$.
\item The orders at the refined point
satisfy, for every $a$ and every $\phi$ in the list,
\begin{equation}\label{eq:order153}
    \sum_{t\in e^{-1}\mathbb Z^n}
      \big|p\psi'(f_a+Mt)-\psi(t)\big|\le\xi,
          \qquad
    \psi'(t')=\frac{\phi(g't')}{u_0pD}.
\end{equation}
Only $O(X^n)$ indices $t$ are needed
even for the union over $a$ and the
functions $\phi$, with an implied constant
independent of $p,L$.
\end{enumerate}
All choices up to and including the
threshold in $X$ are independent of
the directions and of $p$.

Under the explicit prime and nonvanishing hypotheses of
Theorem~\ref{thm:lattice152}, one can construct refinements
of index $q=p^b$ for every integer $b\ge1$ at that same prime.
The conclusions above then hold with $p$ replaced by $q$ in
the index, root scaling, density and order formulas, and with
$a\in\mathbb Z/q\mathbb Z$ and $\iota(c_a)\equiv a\bmod q\mathbb Z_p$.
The choices of $L$ and the threshold in $X$ are independent of
$b$. For several directions as in that theorem the representatives
can be shared up to a permutation of the residue indices for
each direction.
\end{proposition}
\begin{proof}
\proofstep{Enumeration}
The reduction of $\iota(\alpha')$
is nonzero. Since $p\nmid L$, first
choose $f_a\in L\mathbb Z^n$ with
the required residue. We may subtract
$MLv$ for $v\in\mathbb Z^n$ without
altering it, by $\alpha'M=p\alpha$.
Round each coordinate of
$M^{-1}f_a/L$ to a nearest integer
to arrange
\[
                \|M^{-1}f_a\|_\infty\le L/2 .
\]
Since $|\det M|=p$,
\[
 [e^{-1}\mathbb Z^n:Me^{-1}\mathbb Z^n]=p .
\]
The reduced functional takes different values on these representatives
and vanishes on the sublattice since $p\nmid e$.
This proves the enumeration, and
\eqref{eq:roots153} follows by linearity.

\proofstep{Comparison of orders}
The adjugate formula and \eqref{eq:shape152}
give
\[
          \|g_\infty\|_{\max}\le
                          (n-1)!S^{n-1}/X .
\]
Thus $g'_\infty(f_a+Mt)-g_\infty t=
g_\infty M^{-1}f_a$ has maximum norm
at most $C_0 L/X$ for a constant depending
only on $n,S$. In the finite component
the corresponding difference belongs to
$L\widehat{\mathbb Z}^{\,n}$, since
$g'_f$ is integral and
$(g'_f M-g_f)t\in L\widehat{\mathbb Z}^{\,n}$.
Taking $X\ge C_0L$, either order being
positive requires
\[
             \|t\|_\infty\le nS(R_0+1)X .
\]
Hence the number of $t$ for which either order is positive is at most
\[
 \#\{t\in e^{-1}\mathbb Z^n:\|t\|_\infty\le nS(R_0+1)X\}\le C_1X^n
\]
with $C_1$ fixed.

Every $\phi$ is uniformly continuous
for additive translation. Indeed choose
for each point of its support a symmetric
open neighborhood of zero such that on
the translate of twice that neighborhood
the oscillation is less than a prescribed
tolerance. Finitely many of the smaller
translates cover the support. Use the
intersection of their neighborhoods at
zero, applying symmetry if it is the
translated point that lies in the support.
Outside both supports the difference
vanishes.

Thus for $L$ sufficiently
divisible and then $X$ sufficiently large
we have simultaneously
\[
    |\phi(g'(f_a+Mt))-\phi(gt)|
                        \le \xi u_0/C_1 .
\]
Thus
\[
 \sum_{t\in e^{-1}\mathbb Z^n}|p\psi'(f_a+Mt)-\psi(t)|
 \le\frac{C_1 X^n}{u_0D}\frac{\xi u_0}{C_1}\le\xi
\]
by $D\ge X^n$, proving \eqref{eq:order153}.

\proofstep{Iteration at the same prime}
Start with $g_0=g$ and $\alpha_{j,0}=\alpha_j$. At step $h$
apply Theorem~\ref{thm:lattice152} with the same $N,p,\iota$
to obtain $g_h,M_h,\alpha_{j,h}$ from the preceding data.
Its explicit threshold uses only $n,S$ and the prime exclusions
once the current rows have nonzero reductions. These reductions
remain nonzero, and the shape at step $h$ is the original one
at scale $p^{h/n}X$. In particular no new norm exclusion is
needed. With $M=M_b\cdots M_1$ we have
\[
 \begin{aligned}
 |\det M|&=q,& g_{b,\infty}M&=g_\infty,&
 g_{b,f}M&\equiv g_f\pmod N,\\
 \alpha_{j,b}M&=q\alpha_j,&
 |\det g_{b,\infty}|^{-1}&=qD .
 \end{aligned}
\]
The congruence follows by multiplying each step on the right
by the preceding integral product.

Write $\Lambda=e^{-1}\mathbb Z^n$. The index of $M\Lambda$
in $\Lambda$ is $q$, by multiplying the successive indices.
Each map
\[
 \Lambda/M\Lambda\longrightarrow\mathbb Z/q\mathbb Z,\qquad
 t'\longmapsto\iota(\alpha_{j,b}t')\bmod q\mathbb Z_p
\]
is well defined since $p\nmid e$, and is onto even on classes
represented by $L\mathbb Z^n$: some entry of $\iota(\alpha_{j,b})$
is a unit and $p\nmid L$. Hence these maps are isomorphisms.
Relative to the first identification each other one multiplies indices
by a unit modulo $q$, since an automorphism of a cyclic group
is determined by the image of its generator. This does not
require simultaneous exact transport at the prime.

Choose representatives for the first map and subtract $MLv$
as before. The same bound $\|M^{-1}f_a\|_\infty\le L/2$
holds for the final product, without a sum of rounding errors
over the steps. Thus the real displacement is bounded by
$C_0L/X$ and the finite displacement lies in
$L\widehat{\mathbb Z}^{\,n}$ just as above. The support count
and continuity estimate apply unchanged since $q$ cancels in
$q\psi'(f_a+Mt)$. The root formula follows from
$\alpha_{j,b}M=q\alpha_j$ after renumbering the residue indices for that row.
\end{proof}
In the polynomial model of
\S\ref{sec:near140}, use the same cutoff
for the two points and respective widths
$H=t_i u_0 D T_0$ and $pH$.
The new orders may therefore be
replaced, with an error at most $\xi$
in limiting normalized distance, by
$\psi(t)/p$ at each $c_a+pz_t$.

Indeed changing one integer multiplicity
by $j\ge0$ in either direction changes
a space of multiples below a fixed cutoff
by at most $j$ dimensions, by inclusion
and the degree formula. The sum of all
absolute integer changes is at most
$pH\xi+O(p X^n)$ by \eqref{eq:order153}
and rounding. Divide by $\lfloor pH\rfloor$
and let $T_0$ tend to infinity with
$X,p$ fixed. The same estimate holds
after any common isomorphism over
the field followed by saturated reduction,
by contraction. This order of operations
will matter in the next comparison.

For the index $q$ construction the rounding error is at most
$qH\xi+O(qX^n)$ by the same argument. Its quotient by
$\lfloor qH\rfloor$ is at most $\xi+O(1/T_0)$ for fixed
$t_i,u_0>0$ and large $T_0$, uniformly in $q$ and $X\ge1$,
since $D\ge X^n$. This uniformity concerns only replacement
of the orders. Different rows may have different centers even
after renumbering, so a common enumeration by itself does not
give a common interpolation map for different rows.

\subsection{Comparison by Hermite interpolation}
\label{sec:her154}

\sectionopening{In this subsection, we compare the polynomial models before and after the refinement of Subsection~\ref{sec:lattice152}. The refined lattice gives $p$ distinct centers modulo the selected prime, and we include a version with $q=p^e$ centers for use with higher indices. Using all the centers at once in the interpolation map \eqref{eq:jets154} (Lemmas~\ref{lem:her154} and~\ref{lem:height154}) gives a single coordinate change for all the functions $\phi$ of Subsection~\ref{sec:prof153} in a given polynomial position (Proposition~\ref{prop:swap154}).}

Throughout this subsection let $L$ be a
number field containing the data, with
a chosen embedding into $\overline{\Q}_p$.
Write $\mathcal O$ for the associated
valuation ring in $L$ and reduce modulo
$p^k\mathcal O$, $k\ge1$. The proof
also works for a smaller quotient in
which $p^k$ vanishes. Denote saturated
reduction of subspaces by $s$ and use
length as in \S\ref{sec:mono139}.

\begin{lemma}\label{lem:her154}
Let $q=p^e$, $e\ge1$, and $c_a\in\mathcal O$
satisfy $c_a\equiv a\bmod q\mathcal O$
for $0\le a<q$.
For an integer $H\ge1$ the map over $L$
\begin{equation}\label{eq:jets154}
  u:L[T]_{<qH}\longrightarrow
       \bigoplus_{0\le a<q}L[T]_{<H},\qquad
       P\longmapsto
       \big(P(c_a+qT)\bmod T^H\big)_a
\end{equation}
is an isomorphism. Take $z_t\in\mathcal O$
and integer multiplicities $m_t\ge0$
in a finite list and put
\[
   F_0(T)=\prod_t(T-z_t)^{m_t},\qquad
   G(T)=\prod_{a,t}(T-c_a-qz_t)^{m_t},
           \qquad r=\sum_t m_t.
\]
For every $0\le b\le H$, $b$ integral,
\begin{equation}\label{eq:her154}
  \frac{1}{qH}\,
  d\left(su V_{qb}(G),
             \bigoplus_a s V_b(F_0)\right)
                       \le \frac{2(k-1)}{H}.
\end{equation}
Here $su$ means to take the image over
the field and then intersect with the
integral lattice before reducing.
In fact the left side of \eqref{eq:her154} is at most
\[
             \frac{2\lfloor k^2/4\rfloor}{kH}
                      \le\frac{k}{2H}.
\]
Both bounds depend only on $k$ and $H$, not on $q$ or the $c_a$.
\end{lemma}
\begin{proof}
\proofstep{Bijectivity and lengths}
Since the centers are distinct,
\[
 \ker u=L[T]_{<qH}\cap\left(\prod_a(T-c_a)^H\right)L[T]=0 .
\]
Both spaces have dimension $qH$, proving bijectivity.
Both modules in \eqref{eq:her154}
have normalized length $q(b-r)^+$
before dividing by $qH$, by the monic
basis and preservation of dimension
under saturated reduction.

\proofstep{Interpolating polynomials}
Put
\[
 D_0(T)=\prod_a(T-c_a),\qquad
 e_a(T)=\prod_{h\ne a}\frac{T-c_h}{c_a-c_h}.
\]
For each $a$ and $0\le i\le b-r-k$ use
the polynomial over $L$
\[
     P_{a,i}(T)=(qD_0'(c_a))^{-r-i}e_a(T)D_0(T)^i G(T).
\]
Since $k\ge1$,
$\deg P_{a,i}\le q-1+qi+qr\le qb-1$.
In coordinate $h$ its image before truncation is
\[
  T^i F_0(T)e_a(c_h+qT)
    \left(\frac{D_0'(c_h)}{D_0'(c_a)}\right)^{i+r}
    \prod_{\ell\ne h}
       \left((1+d_{h\ell}T)^i\prod_t
         (1+d_{h\ell}(T-z_t))^{m_t}\right)
\]
where $d_{h\ell}=q/(c_h-c_\ell)\in p\mathcal O$.
Indeed $v_p(c_h-c_\ell)=v_p(h-\ell)<e$.

In fact
\[
 v_p(D_0'(c_h))=\sum_{b=1}^{q-1}v_p(b)
              =\sum_{j=1}^{e-1}(p^{e-j}-1).
\]
The derivative ratio is a unit because
the differences with the other indices
run through all nonzero integer classes
modulo $q$ for every $h$, with the same multiset of
valuations. If $a=h$, the Lagrange
factor in this formula is
$\prod_{\ell\ne h}(1+d_{h\ell}T)$.
Otherwise it is
\[
     \frac{D_0'(c_h)}{D_0'(c_a)}
     d_{ha} T \prod_{\ell\ne h,a}(1+d_{h\ell}T).
\]
Everything is integral. In the factor
following $T^i F_0(T)$ the coefficient
of $T^j$ is divisible by $p^j$.
Consequently after reduction all terms
in the product with degree at least
$b$ vanish, since $b-r-i\ge k$.
In each coordinate the resulting
polynomial belongs to $s V_b(F_0)$.

\proofstep{Independence}
Modulo the maximal ideal of $\mathcal O$
the same image has only its $a$-th
coordinate nonzero, a nonzero scalar
times $T^i\overline{F_0}(T)$. Hence the
images for all these pairs are independent
over the residue field by their degrees.
An invertible minor modulo the maximal
ideal remains a unit minor in the truncated
ring. Thus the common submodule contains
a free summand of rank $q(b-r-k+1)^+$
in the ambient module. Subtract twice
this lower bound from twice $q(b-r)^+$
to obtain \eqref{eq:her154}.

\proofstep{Counting the loss at every depth}
For the refinement assume $m=b-r>0$, since otherwise both
spaces are zero. Use all the polynomials $P_{a,i}$ with
$0\le i<m$. They still have degree $<qb$ and their images
are integral. Their independence modulo the maximal ideal
uses only $i+r<b\le H$, so they form a basis of the saturated
image lattice. Indeed their number is its rank, and projection
onto a unit minor recovers the coefficients of any integral
vector in their span over $L$.

Let $W$ be the direct sum of the old integral lattices of
multiples below $b$. It is a direct summand by monicity.
Reduce first modulo $p^k$. The two modules have equal length,
so the distance is twice the image length of the new module
in the ambient quotient by the reduction of $W$. To estimate
this image, expand the displayed product for $uP_{a,i}$ in
each coordinate before truncation as
\[
             \sum_{j\ge i} u_{h,a,i,j}\,T^j F_0(T),
                   \qquad u_{h,a,i,j}\in p^{j-i}\mathcal O.
\]
The terms $j<m$ belong to $W$ and undergo no truncation.
For $j=m+l$, $l\ge0$, keep the vector $T^{m+l}F_0(T)$
truncated at $H$ in coordinate $h$. These vectors need not
be independent. Mapping their formal coefficients to the
quotient can only decrease image length. The coefficient
matrix has $q$ columns for each $d=m-i\ge1$ and $q$ rows
for each $l\ge0$, with entries in $p^{d+l}\mathcal O$.
Only finitely many rows occur.

Put $t=\lceil k/2\rceil$. On the domain side require the coefficients
in columns of index $d$ to be divisible by $p^{(t-d)^+}$.
This restriction contributes at most
\[
       \frac qk\sum_{d=1}^{t-1}(t-d)=\frac{qt(t-1)}{2k}
\]
in normalized length. The remaining values in rows of index
$l$ are divisible by $p^{t+l}$, hence have total length at most
\[
       \frac qk\sum_{l\ge0}(k-t-l)^+
          =\frac{q(k-t)(k-t+1)}{2k}.
\]
The normalization is unchanged by ramification since each
successive layer for powers of $p$ has length $1/k$.
Adding the two bounds gives $q\lfloor k^2/4\rfloor/k$,
as seen separately for $k=2t$ and $k=2t-1$. Double and divide
by $qH$ to obtain the claim.

For a smaller nonzero quotient, diagonalize over $\mathcal O$
the map from the saturated image lattice to the ambient lattice
modulo $W$, using the least valuation pivot procedure of
Proposition~\ref{prop:det142}. Both lattices in this map are free.
For a quotient by a parameter power of exponent $s$, a nonzero
diagonal entry of parameter order $a$ contributes $(1-a/s)^+$
to the normalized image length. This increases weakly with
$s$, and zero entries contribute nothing. Thus the estimate
for reduction modulo $p^k$ also covers all the stated quotients.
\end{proof}

\begin{lemma}\label{lem:height154}
For fixed $q,c_a$ each of $u,u^{-1}$
has a common positive integer denominator
at most $\exp(CH)$ clearing all its entries
to algebraic integers of absolute value at
most $\exp(CH)$ in every complex embedding.
Here $C$ is independent of $H$. In particular
each map applied to a subspace of dimension
$r_0$ increases its absolute height by at
most $C' H r_0$. This also holds with the
map tensored by any identity.
Explicitly, let $D\ge1$ be an integer clearing the denominators
of $q^{-1}$, the $c_a$ and the $(c_a-c_h)^{-1}$ for $h\ne a$.
Let $B\ge q$ bound the absolute values of all conjugates of
these numbers. One may use the common denominator $D^{3qH}$
and take $C'=4q\log(2DB)$.
\end{lemma}
\begin{proof}
\proofstep{The maps $u$ and $u^{-1}$}
For $u$ use the binomial expansion of
$(c_a+qT)^j$, $0\le j<qH$, for which
all binomial coefficients are at most
$2^{qH}$. For the inverse, given $Q_a$
in the $a$-th coordinate form
\[
     e_a(T)^H
       \left[Q_a((T-c_a)/q)e_a(T)^{-H}\right]_{a,H}
\]
where the brackets denote truncation in
$T-c_a$ to degree less than $H$.
This polynomial has degree less than
$qH$, has the prescribed expansion at
$c_a$ and vanishes to order at least $H$
at every other center. Summing over $a$
therefore gives $u^{-1}$.

\proofstep{Denominators and sizes}
In this truncation write $T=c_a+X$.
The negative power is the product over
$h\ne a$ of
\[
    \sum_{j=0}^{H-1}(-1)^j
       \binom{H+j-1}{j}
             (c_a-c_h)^{-j}X^j
              \pmod{X^H}.
\]
This follows by multiplying $H$ geometric
series and counting weak compositions.
The binomial coefficients are at most
$4^H$. For an explicit count, expand $e_a(T)^H$
as a product of $(q-1)H$ linear factors with their inverse
differences. Each term uses at most $2(q-1)H$ of the numbers
listed in the statement and the sum of the integer multiplicities
in absolute value is at most $2^{(q-1)H}$. For a monomial
of degree $i<H$ of the argument $Q_a$ the other factor uses $i$ copies of $q^{-1}$,
fewer than $H$ inverse differences and fewer than $H$ centers
upon expanding powers of $T-c_a$. The sum of the absolute integer
multiplicities from the negative powers before this last expansion
is bounded by
\[
 \sum_{j=0}^{H-1}\binom{(q-1)H+j-1}{j}
       =\binom{qH-1}{H-1}\le 2^{qH}.
\]
Indeed $j$ counts the total degree from $(q-1)H$ geometric
series, and summing amounts to allowing one additional nonnegative variable.
Replacing $X$ by $T-c_a$ introduces a further factor at most $2^H$.
Each column comes from one summand $L[T]_{<H}$ of the domain of
$u^{-1}$. Hence at most $3qH$
factors per term and total absolute multiplicity at most
$2^{2qH}$ suffice for the inverse. The forward expansion satisfies
the same bounds by counting $q$ itself as an integral factor.
Thus $D^{3qH}$ clears both matrices and the resulting entries
have absolute values at most $(2DB)^{3qH}$ at every embedding.

\proofstep{Heights}
Multiplying by the common denominator
does not change the image subspace.
The resulting integral matrix can only
increase the minimum valuation of its
full column minors on a basis of the original space,
by expansion of minors of a product.
At infinity its operator norm is bounded
by $qH$ times the largest entry in
absolute value, unchanged as a bound
under tensoring by an identity. Since
$qH\le(2DB)^{qH}$, the norm after clearing is at most
$(2DB)^{4qH}$. Thus
the exterior norm of an image of an
$r_0$-dimensional basis is at most
$\exp(C'Hr_0)$ times the original
exterior norm, by first orthogonalizing
the basis. Apply \eqref{eq:height142}.
\end{proof}

\subsubsection{Using all polynomial positions}
For an old real width $H>0$ use the
model of \S\ref{sec:near140}, with cutoff
$w\in[0,1]$. Let the refined width be
$qH$ with centers as in
Lemma~\ref{lem:her154}, and new orders
$\psi'(a,t)$ at $c_a+qz_t$ satisfying
\begin{equation}\label{eq:mass154}
       q^{-1}\sum_{a,t}|q\psi'(a,t)-\psi(t)|
                     \le\xi .
\end{equation}
Set $h_0=\lfloor H\rfloor\ge1$,
$b=\lfloor Hw\rfloor$,
$h_1=\lfloor qH\rfloor=qh_0+v$,
$0\le v<q$. Take two independent polynomial
coordinates of dimensions $h_0$ and $h_1$
in a common tensor product. The old space
uses its polynomial subspace in the
first coordinate and the entire second
coordinate. The new space uses the entire
first coordinate and its polynomial
subspace in the second. At several
positions take a separate such pair
for each, keeping all summands using
a given position in the same pair
with the same list of centers.

\begin{proposition}\label{prop:swap154}
There is one automorphism $U$ of this
tensor product over the number field,
depending in each position only on
$H,q$ and the centers, for which the
following bound holds on every summand:
\begin{equation}\label{eq:input154}
        \limsup_{T_0\to\infty}
             \Delta(s X_0,s (U X_1))\le
             \xi+2\limsup_{T_0\to\infty}(k-1)/H .
\end{equation}
Here $X_0,X_1$ denote the old and new
spaces in that summand and $\Delta$
is divided by its full dimension.
Each $H$ is a fixed positive multiple
of $T_0$, and $q$, centers, roots, orders
and the list of positions are fixed in
the limit. The assertion holds also
for an ultralimit. Any additional
coefficient space may be tensored in.
A relation, test or subspace in the target
defined on this coefficient space and
extended by the full polynomial factors
is fixed by $U$ acting simultaneously
on all its components.
More precisely, if $n_0$ counts the indices $t$ used in
\eqref{eq:mass154}, then at finite width
\[
 \Delta(sX_0,s(UX_1))
 \le \frac{qH\xi+q n_0+q-1+v}{h_1}
          +\frac{2q\lfloor k^2/4\rfloor}{k h_1}.
\]
Consequently the coefficient $2$ in \eqref{eq:input154}
may be replaced by $1/2$. This sharper limiting distance
estimate continues to hold with varying $q$ and centers if
$H\to\infty$, $n_0/H\to0$ and the mass bound holds with
the same $\xi$. Each comparison still uses a common list
of centers within a position.
\end{proposition}
\begin{proof}
Split the new coordinate as its first
$qh_0$ monomials and a tail of dimension
$v$. Identify the former block with
$q$ ordered blocks of dimension $h_0$,
using consecutive coordinate groups.
On it use \eqref{eq:jets154} with
$H$ there equal to $h_0$. In the result
interchange the old coordinate with
the jet coordinate of size $h_0$ in
each of the $q$ blocks. Act by the
identity on the tensor with the tail.
Take the product of these maps on the
independent pairs. This defines $U$.
Its action on subspaces extended by
all polynomial factors is immediate.

For the summand under consideration
the maps in unrestricted positions act
on full spaces. In the selected new
coordinate replace the multiplicities
by $m_t=\lfloor H\psi(t)\rfloor$ for
every center and the cutoff by $qb$.
As at the end of \S\ref{sec:prof153},
the loss in normalized distance before
or after the comparison is bounded by
\[
          \frac{qH\xi+q n_0+q-1}{h_1}.
\]
Indeed $0\le\lfloor qHw\rfloor-qb<q$.
The replacement lies entirely in the
first block. On that block the swap
reduces the comparison to
\eqref{eq:her154}, since the old
subspace now occupies exactly the
coordinate compared with the jets.
The basis permutation for the swap
preserves the integral lattice, so it
commutes with saturated reduction.
The tail contributes at most $v/h_1$.
The main block has relative dimension $qh_0/h_1$.
Multiplying the sharper bound of Lemma~\ref{lem:her154}
by this fraction and adding the two preceding errors proves
the finite estimate. Since $0\le qH-h_1<1$, $v<q$ and
$2\lfloor k^2/4\rfloor/k\le k/2$, the right side has limit
superior at most $\xi+\tfrac12\limsup (k-1)/H$ under the
stated assumptions, even when $q$ varies. Here replacing
$k/H$ by $(k-1)/H$ introduces an error of $1/H$. This proves also
\eqref{eq:input154}. Under
tensoring by an identity the lengths
of all reduced modules and the full
dimension scale by the same factor.

For clarity, the absolute height increase for either $U$ or
$U^{-1}$ on a space of dimension $r_0$ is at most
\[
              4r_0\sum_j q_j h_{0,j}\log(2D_j B_j),
\]
using the data of Lemma~\ref{lem:height154} separately at
each position $j$. Indeed the same clearing integer works
on the identity tail, whose cleared operator norm is just
that integer. The block permutation is an integral isometry,
and the bounds for successive positions add.
\end{proof}

Thus even when several functions $\phi$ share
the same position there is no need
to choose a different coordinate change
for different cutoff values or orders.
In this argument one uses only the
height of the old subspace in an arithmetic
loss bound. The constant of
Lemma~\ref{lem:height154} need not
be uniform as the prime varies.

\subsection{Bounding the loss on the whole relation}
\label{sec:whole155}

\sectionopening{In this subsection, before applying \eqref{eq:input154}, we give a version of \S\ref{sec:rule138} that allows the kernel and the multivalued part to grow on reduction (Lemma~\ref{lem:whole155}), with an averaged bound for the resulting losses (Corollary~\ref{cor:whole155}). This removes two compatibility requirements from the arithmetic comparison.}

Work in the notation of
Lemma~\ref{lem:relation138}. Let $s$
preserve inclusion, dimension and
coordinate direct sums. In particular
the dimension below can be length
after reduction. For a submodule $X$ put
\[
 \begin{aligned}
   W(X)&=\mathcal R\cap(X\oplus V),&
     L(X)&=\mathcal R\cap(X\oplus0),\\
   \widehat W(X)&=s\mathcal R\cap(sX\oplus sV),&
     \widehat L(X)&=s\mathcal R\cap(sX\oplus0).
 \end{aligned}
\]
Define
\[
 \begin{aligned}
   \mathcal A_s(X)&=r(\widehat W(X))-r(W(X))
            +r(\widehat L(X))-r(L(X)).
 \end{aligned}
\]
It is the sum of the two nonnegative intersection losses
$r(\widehat W(X))-r(W(X))$ and $r(\widehat L(X))-r(L(X))$.

We assume the usual coordinate
projections on the reduced modules and
additivity of dimension on their kernels
and images. Use $Y_i=\mathcal R[X_i]$,
$T_i=T(X_i)$ for two submodules, and put
$e_{10}=\partial(sX_1,sX_0)$.

\begin{lemma}\label{lem:whole155}
Without any exactness assumption for
reduction of the relation,
\begin{align}
       T_1 &\le T_0+\mathcal A_s(X_0)+2e_{10},
                                   \label{eq:up155}\\
       \Delta(sY_0,sY_1)
           &\le T_0-T_1+2\mathcal A_s(X_0)+2e_{10}.
                                   \label{eq:whole155}
\end{align}
\end{lemma}
\begin{proof}
Subscripts on $W,L$ and their hatted
forms denote evaluation at $X_i$.
The two projections give
\[
         T_i=r(W_i)+r(L_i)-r(J),\qquad
         r(Y_i)=r(W_i)-r(L_i).
\]
We have $sW_i\subseteq\widehat W_i$,
$sL_i\subseteq\widehat L_i$. Projection
onto the first factor modulo $sX_0$ has
kernel $\widehat W_1\cap\widehat W_0$
on $\widehat W_1$ and its image has
dimension at most $e_{10}$. The same
holds with $L$ in place of $W$.
Thus $r(W_1)\le r(\widehat W_0)+e_{10}$
and $r(L_1)\le r(\widehat L_0)+e_{10}$.
Adding gives \eqref{eq:up155}.

For the distance bound put $C=sW_1\cap sW_0$,
$P=\operatorname{pr}_V C$, $B=C\cap(sU\oplus0)$ and
$d_1=r(W_1)-r(C)$. Since $W_i\subseteq U\oplus Y_i$,
we have $P\subseteq sY_1\cap sY_0$. Write
$g=r(sY_1\cap sY_0)-r(P)\ge0$. Then
$r(P)=r(W_1)-d_1-r(B)$, so substitution gives the identity
\[
 \Delta(sY_0,sY_1)=T_0-T_1+
            2\big(d_1+r(B)-r(L_0)-g\big).
\]
Here $B\subseteq\widehat L_0$. Projecting $sW_1$ onto
the first factor modulo $sX_0$ contributes at most $e_{10}$ in
rank. Its kernel is $sW_1\cap\widehat W_0$, whose quotient
by $C$ injects into $\widehat W_0/sW_0$. Thus
$d_1\le e_{10}+r(\widehat W_0)-r(W_0)$.
These estimates give
\[
 \Delta(sY_0,sY_1)\le T_0-T_1+2\mathcal A_s(X_0)+2e_{10}-2g,
\]
which implies \eqref{eq:whole155} since $g\ge0$.
\end{proof}

The coefficients of the two losses in \eqref{eq:whole155}
are separately sharp. Reduce rational subspaces modulo a prime
$p$ using their saturated lattices, with ordinary dimension.
Take $U=V=\Q^2$ and the graph of $\operatorname{diag}(p,1)$.
For $X_0=\Q e_1$, $X_1=\Q(e_1+p e_2)$ one has $e_{10}=0$
and $T_0=T_1=1$. Only the $L$ intersection increases in dimension by one
at $X_0$, while the reduced images $sY_0,sY_1$ are the lines
spanned by $e_1$ and $e_1+e_2$, at distance two.
For the $W$ loss take instead the relation spanned by
$(e_1,e_1)$ and interchange $X_0$ and $X_1$. Only $W$ increases by one
dimension at $X_0$. Now $T_0=0$, $T_1=1$, $e_{10}=0$,
and the images $sY_0,sY_1$ are zero and a line, again giving equality.

\begin{corollary}\label{cor:whole155}
Let $H\ge0$ be unchanged by adding a full or zero coordinate summand.
For each permitted finite family of reductions suppose that
\eqref{eq:loss146} holds for $(\mathcal R,X\oplus V)$ and
$(\mathcal R,X\oplus0)$. Then for every such family
\begin{equation}\label{eq:loss155}
     \sum_s w_s\mathcal A_s(X)
                      \le2(H(\mathcal R)+H(X)).
\end{equation}
In particular suppose that in the setup of
\S\ref{sec:valuation142} we have $F\subset L$,
$[F:\Q]=d$, $\iota:F\hookrightarrow\Q_p$,
and that dimensions have been divided by
a common $N>0$. With depth $k$ and with
$\mathbb E_\tau$ denoting the mean over
all $\tau:L\to\overline{\Q}_p$ extending
$\iota$, one has
\begin{equation}\label{eq:mean155}
     \mathbb E_\tau\,\mathcal A_{s_\tau}(X)
          \le\frac{2d\big(h(\mathcal R)+h(X)\big)}
                         {N k\log p}.
\end{equation}
Here $h$ is the absolute height before
division by $N$.
\end{corollary}
\begin{proof}
Apply the loss bound to the two
intersections with $\mathcal R$ defining
$W,L$ and add. For \eqref{eq:mean155} use
Proposition~\ref{prop:det142}, retaining
just the $[L:F]$ embeddings above $\iota$.
The common weight is $k\log p/[L:\Q]$
per embedding. After averaging and division by $N$ the
factor multiplying the height bound is
\[
 \frac{[L:\Q]}{N[L:F]k\log p}=\frac{d}{N k\log p}.
\]
The direct summand
property of the height follows from
the coordinate minors.
\end{proof}
\section{Local comparisons and shaped lattices}\label{sec:grp41}

\sectionopening{In this section, we compare shaped points with their refinements at large primes, and we show that the infima of the scalar tests converge uniformly on shaped lattices. Subsection~\ref{sec:loc156} combines the estimates of Section~\ref{sec:grp40} into the first local comparison (Theorem~\ref{thm:loc156}), under the lower bound \eqref{eq:low156} for the two tests. To prove that lower bound, Subsection~\ref{sec:adl157} sets up adelic coordinates, lattices $L(g)$ and their covering radii $\mu(g)$, and Subsection~\ref{sec:prime158} constructs two families of matrices with one large local inverse (Proposition~\ref{prop:mat158}). Subsection~\ref{sec:rank159} introduces the infima $m(g)$ of polynomial intersection tests, Subsection~\ref{sec:local160} transports a near minimum along the families (Theorem~\ref{thm:local160}), and Subsection~\ref{sec:ray161} proves uniform convergence of $m$ on shaped lattices (Theorem~\ref{thm:ray161}, Corollaries~\ref{cor:common161} and~\ref{cor:origin161}).}

\subsection{The first local comparison for polynomial subspaces}
\label{sec:loc156}

\sectionopening{In this subsection, we combine the estimates of Section~\ref{sec:grp40} into a comparison between an old shaped point and its refinement at a large prime (Theorem~\ref{thm:loc156}). The theorem isolates exactly what is needed of a common matrix realization in \eqref{eq:first147}. The lower bound \eqref{eq:low156} assumed here is proved for a class of tests in Subsections~\ref{sec:rank159}--\ref{sec:ray161}.}

The constants in the comparison will
be independent of the degree of the
auxiliary coefficient field, the
refinement prime and the number of
tensor positions.

\subsubsection{Data of the comparison}
Use the stable pairs, directions and
number field $F$ of
\S\ref{sec:lattice152}, $[F:\Q]=d$.
Fix $M_0\ge1$, $K\ge1$, and put
\[
  \epsilon=M_0^{-1},\qquad h=M_0^{-7},\qquad
        0<\theta\le h/(16dK).
\]
The subscript on $M_0$ distinguishes
this parameter from the matrix $M$
in \eqref{eq:ref152}. Let $a\ge1$
be the number of tensor positions.
At a point $y=(g,\alpha)$ use in
position $i$ a list of at most $M_0^6$
polynomial summands. In a summand the
orders and roots are \eqref{eq:profile153}
and the width is
\[
                    H=t_i u_0D T_0,\qquad
                    t_i\ge1,\quad u_0^{-1}\le K.
\]
The cutoffs and the functions $\phi$ for this entire
finite list are fixed. Summands sharing
a polynomial coordinate have the same
width. One can use different widths
in different polynomial coordinates of
the same tensor position.

Use the actual subspaces $A_i(y)$
and two scalar tests $q_\pm(y)$ common
to the positions. They refer to limiting
ranks. Require
\begin{equation}\label{eq:low156}
   q_\pm(y)\ge b_\pm-\epsilon
\end{equation}
for all sufficiently large shaped
points considered, including the refined
ones. Say that $y$ has level $b$ if
\[
        q_+(y)+q_-(y)\le b_++b_-+b\epsilon .
\]
Write $I(y)=\sum_i A_i(y)$ for the sum on independent positions.

Fix an old point $y$, a refinement $y'$
provided by Theorem~\ref{thm:lattice152},
and the corresponding $(p,\iota)$.
The required joint realization per
position is as follows.
\begin{enumerate}
\item Work in the finite tensor model
of Proposition~\ref{prop:swap154} with
$q=p$, over a number field $L\supset F$.
Use a common auxiliary coordinate space
for the old and new subspaces $X,X'$.
Each is a direct sum over the polynomial summands
of position $i$. In each summand all factors except
its distinguished polynomial coordinate are unrestricted. Use a common
linear relation $\mathcal R$ and actual
subspaces $A_i(y),A_i(y')$ on the auxiliary
space extended by all the unrestricted
polynomial coordinates. Thus the $A_i$
may depend on the points. Their placement
is independent of the internal polynomial
coordinates used for the approximation.
The field $L$, auxiliary space, relation
and values in the model can vary with
$T_0$ and the pair of points.
\item Divide dimensions by the full
dimension $N$ of a single target space.
Take simultaneous limits or ultralimits
as $T_0\to\infty$. The two tests on $X$ and $X'$
are $c_D,c_{K_0}$ from
\S\ref{sec:rule138}, where $D$ here
denotes the domain of the relation.
For each point the limiting distance from
$A_i(y)$ or $A_i(y')$ to the corresponding relation image
is at most $\epsilon$. Require
\begin{equation}\label{eq:height156}
     \limsup_{T_0\to\infty}
                 h(\mathcal R)/(NT_0)\le C_y
\end{equation}
uniformly in the prime and the refinement
for the fixed old point. For example,
vanishing normalized auxiliary height
suffices by \eqref{eq:tensor151}.
\item For local distances take the mean
over extensions of $\iota$ as in
\eqref{eq:mean155}, with
\begin{equation}\label{eq:depth156}
             k=\lceil d\theta X^n T_0\rceil ,
\end{equation}
and then the same limit. Require that
these realize the desired individual
distances between the reduced values at $s$.
The mixed sums must satisfy
Lemma~\ref{lem:many137}. This last
requirement follows in the finite
tensor setting of \S\ref{sec:pheight151}
when all the positions are represented
jointly and the values belong to their
own positions. Use a common extension
field for such a joint representation.
\end{enumerate}
The assumptions include no bound
on the height of the new subspace as
the prime varies.

\subsubsection{Assembling separate finite models}
Suppose the two alternatives in each position are already
realized together, with the same $T_0,k$ and limiting process
across positions. Their fields $L_i$ may differ. If the joint
values are defined by the independent tensor construction,
the single-position data suffice for the mixed estimate.
We give the exact distance in this construction.

At each width embed the $L_i$ over $F$ into one algebraic
closure and take their compositum $L$. Each embedding of
$L_i$ extending $\iota$ has $[L:L_i]$ extensions to $L$,
by adjoining generators successively and counting the distinct
roots of each minimal polynomial. At a chosen extension let
$e_i$ and $e$ be the ramification indices over $\Q_p$ in
$L_i$ and $L$, respectively. Integral bases adapted to a
saturated subspace remain adapted by the unit minor criterion.
A diagonal entry of valuation $b$ in units of the smaller
uniformizer has valuation $be/e_i$ in the larger one. Thus its
length contribution $\min(b,ke_i)/(ke_i)$ is unchanged.
This applies also to sums of reduced modules by concatenating
generators. Consequently the individual means are preserved,
without any independence assumption on the embeddings.

Extend each position of dimension $N_i$ by the unrestricted
remaining factors, of dimension $N/N_i$ where $N=\prod_i N_i$.
This repeats all individual matrices in $N/N_i$ blocks,
including the relation with its domain summands. Intersections,
images and both tests repeat blockwise. Heights are multiplied
by the same factor by \eqref{eq:tensor151}, since the added
full space has height zero and absolute height is invariant
under field extension. Thus the normalizations in
\eqref{eq:height156} and \eqref{eq:mean155} agree before and
after extension.

Fix one embedding and write $R$ for the local integer ring
modulo $p^k$, with uniformizer image $\varpi$ and length
$m=ke$. Let $P_i,P'_i$ be the two reduced values inside
$R^{N_i}$ with normalized coranks $u_i,v_i$. Write
\[
 R^{N_i}/(P_i+P'_i)\simeq
 \bigoplus_{j=1}^{N_i}R/(\varpi^{b_{ij}}),\qquad
 c_i(t)=N_i^{-1}\#\{j:b_{ij}\ge t\},\quad 1\le t\le m .
\]
Here diagonalization over the valuation ring gives
$0\le b_{ij}\le m$, completing the list of exponents by zeros. For the two sums
$P,P'$ of extended alternatives we obtain
\[
 \Delta(P,P')=\prod_i u_i+\prod_i v_i
          -\frac2m\sum_{t=1}^m\prod_i c_i(t).
\]
Indeed each sum is the reduction of its field sum by the
adapted bases of \S\ref{sec:pheight151}. Its corank is the
corresponding product. The quotient by $P+P'$ is the tensor
product of the displayed quotients, since both impose exactly
the relations killing each $P_i+P'_i$ in the $i$-th tensor factor. Tensoring
cyclic factors takes the minimum exponent, whose length counts
the thresholds passed by every factor. This gives the last
term by adding the two directed distances. With only one
changed position all unchanged quotients are free, so their
$c_i(t)$ are constant and we recover \eqref{eq:one137}
with equality. Average only after this calculation and then
pass to the common limit, using that the individual coranks
come from field dimensions and are independent of the embedding.
This proves the required mixed bound for the constructed sums.
Identifying separately prescribed joint values with these sums
still requires a compatible realization. Individual distances
alone do not give that identification.

\begin{theorem}\label{thm:loc156}
Suppose the preceding hypotheses hold,
and that factors at levels at most $7$
have corank at most $\lambda>0$.
For every sufficiently large $X$ and
each fixed shaped point $y$ of level
$2$ with nonzero integral direction,
all sufficiently large pairs $(p,\iota)$
give a shaped point $y'$ at scale
$p^{1/n}X$ of level $7$ with nonzero
integral direction such that
\begin{equation}\label{eq:lift156}
            \Delta(sI(y),sI(y'))\le 7\epsilon U,
                       \qquad U=a\lambda^{a-1}.
\end{equation}
\end{theorem}
\begin{proof}
\proofstep{The refinement}
Choose the congruence level and threshold
of Proposition~\ref{prop:profile153} with
$\xi=h/8$. Increase the threshold for
\eqref{eq:low156}. Fix $y$ above it.
Apply Theorem~\ref{thm:lattice152}
once, using the same $M$ and $y'$ for
all positions. All sufficiently large
primes admit this construction for
each indicated embedding. For each
position act on $X'$ by the common map
of Proposition~\ref{prop:swap154}.
It leaves the relation and both actual
values fixed. Thus it preserves the two
tests on $X'$ and the accuracy of its
approximation by the relation over the field.
Write $X_0=X$, $X_1$ for this transformed
subspace. The reduction of $X_1$ is formed
only after that transformation.

\proofstep{Local distances}
In each summand we have
\[
       (k-1)/H\le d\theta X^n/(t_i u_0 D)
                        \le d\theta K\le h/16 ,
\]
using $D$ for the density. By
\eqref{eq:order153} and \eqref{eq:input154}
with the improved coefficient $1/2$, the limiting local
distance in the summand is at most $h/8+h/32=5h/32$ for every extension
of the embedding, with finite-width
errors uniform over these extensions
at fixed $p$. Adding the contributions gives
\[
 \limsup_{T_0\to\infty}\mathbb E_\tau e_{10}
 \le 5M_0^6 h/32=5\epsilon/32 .
\]

\proofstep{Heights and levels}
The proof of \eqref{eq:Ht143} gives
$h(X_0)/(NT_0)\le C'_y$ uniformly in
the prime, by the fixed old roots,
functions $\phi$ and widths. Including the
unrestricted new coordinates makes
no change in this bound. By
\eqref{eq:mean155} and \eqref{eq:height156}
the upper limit of the mean of
$\mathcal A_{s_\tau}(X_0)$ is at most
\[
              \frac{2(C_y+C'_y)}
                         {\theta X^n\log p}.
\]
This is at most $\epsilon/32$ for all
sufficiently large $p$ simultaneously
in the finitely many positions.

Now take means and limits in
\eqref{eq:up155}. By \eqref{eq:low156},
\[
 b_++b_--2\epsilon\le q_+(y')+q_-(y')
 \le b_++b_-+(2+1/32+10/32)\epsilon .
\]
In particular $y'$ has level $7$.
In \eqref{eq:whole155} we therefore have
$T_0-T_1\le4\epsilon$ in the limit, with
the subscripts here indexing $X_0,X_1$.
Allowing for the two approximations of the actual values
by contraction, the limiting distance
per position is at most
\[
                 (4+2/32+10/32+2)\epsilon=(51/8)\epsilon .
\]
Use \eqref{eq:many137} to obtain \eqref{eq:lift156} even with $51/8$ in place of $7$.
\end{proof}

Consequently if $\mathcal P_X$ consists
of points as above and
$\mathcal Q_{p^{1/n}X}$ contains the
refinements, the positive indices in
\eqref{eq:first147} are covered with
$\delta'=7\epsilon U$. The prime
threshold can be chosen after fixing
the finite tuple since there are only
finitely many old points. Together with
Corollary~\ref{cor:replace150}, when its
hypotheses hold, this gives
\[
          \delta+\delta'\le
                     (n(19+5n)+7)U/M_0.
\]
In \S\ref{sec:gain148} use $M_0=M$ and
$\kappa\le1/(16dK)$. The point of
index zero in \eqref{eq:first147}
still requires realization of the
moving family $B_Y$ in $\mathcal Q$.
The estimate here only compares old
points with refinements. It does not
deduce that realization, the aggregate
tuple count or \eqref{eq:exchange147}.

\subsection{The covering radius in field coordinates}
\label{sec:adl157}

\sectionopening{In this subsection, we set up the adelic coordinates used for the separate infima in \S\ref{sec:jet149}. We attach to $g\in\GL_r(\A_F)$ the lattice $\Gamma_g$, with covolume \eqref{eq:vol157}, the counting bound \eqref{eq:count157} and the comparison \eqref{eq:cover157} of covering radii, and we show that the shaped points lie in a single compact set after rescaling (Lemma~\ref{lem:compact157}). These are used in Subsections~\ref{sec:rank159}--\ref{sec:ray161}.}

The aim is a uniform
statement on all shaped points. We first
work on a larger set of matrices over
the number field. We will need a lower
bound there, while for the upper bound
a compact family of rescaled matrices
will suffice.

\subsubsection{Adelic conventions}
Write $O=\mathcal O_F$, $n=dr$ and
\[
  F_\infty=F\otimes_\Q\R,\quad
  F_\ell=F\otimes_\Q\Q_\ell,\quad
  O_\ell=O\otimes_{\mathbb Z}\mathbb Z_\ell,\qquad
  \widehat O=\prod_\ell O_\ell ,
\]
where $\ell$ runs over rational primes.
Use the adele ring
$\A_F=F_\infty\times\bigcup_{e\ge1}e^{-1}\widehat O$
with the additive topology of $d$ copies
of $\A$ in an integral basis. Such a
basis exists by the finite index argument
in Proposition~\ref{prop:prime133} and
integer elimination on a subgroup of
$\mathbb Z^d$. We recall the latter
argument. In the first coordinate take
a vector realizing the least positive
value when the projection is nonzero,
and subtract multiples of it to reduce
to the kernel. Iterate on the remaining
coordinates. A full subgroup has finite
index given by the product of the
diagonal pivots, by taking remainders.
Rational changes of basis do not change
the adelic topology.

Here are details relating these coordinates
to the local factors. Factoring a primitive
polynomial into distinct irreducibles
over $\Q_\ell$ and using the polynomial
Chinese remainder theorem gives
$F_\ell=\prod_j E_j$ with $E_j$ finite
extensions of $\Q_\ell$. Embed the
$E_j$ in $\overline{\Q}_\ell$ and use
the valuation of \S\ref{sec:valuation142}.
On an $E_j$ the absolute value
$\ell^{-v_\ell}$ is equivalent to the
maximum norm in any basis over $\Q_\ell$.
Indeed the upper bound is the triangle
inequality, and on the compact coordinate
unit sphere the resulting continuous
positive function has a positive minimum.
Scaling gives the lower bound. Compactness
here follows by successive extraction of
subsequences with fixed residues at each
power of $\ell$, and completeness. This
also gives completeness of $E_j$. Since
any two such multiplicative absolute
values are equivalent, applying the
comparison to powers shows equality.

The image of $F$ is dense in the product
by rational approximation in a basis.
Consequently these are its completions
over $\ell$. More explicitly, an absolute
value extending the one at $\ell$ gives
a continuous map from $F_\ell$ to its
completion by the same upper bound.
It factors through one field factor,
and the image is closed by equivalence
of norms there.

The product of the valuation rings is
$O_\ell$. One inclusion follows from
monic integral equations and closure.
For the reverse inclusion approximate
by elements of $F$ integral in all
these factors, possible since the
product of the rings is open. Each
approximant has minimal polynomial over
$\Q$ with coefficients in
$\Q\cap\mathbb Z_\ell$, by taking all
its conjugates in $\overline{\Q}_\ell$.
Multiplication by an integer prime to
$\ell$ puts it in $O$, so it belongs
to $O_\ell$, which is closed.

Each local valuation ring is discrete
in the sense that the values are in
a discrete subgroup of $\Q$, by the
minimal polynomial argument of
\S\ref{sec:valuation142}. Its maximal
ideal is generated by an element of
least positive value. Its residue field
is finite by compactness and openness
of that ideal. The maximal ideals in
the factors correspond to the prime
ideals of $O$ over $\ell$ by
$O/\ell O=O_\ell/\ell O_\ell$.
At infinity use the analogous real
factorization, giving real and complex
factors.

Set $G=\GL_r(\A_F)$, using for $G$
the topology of a matrix together with
its inverse. We explicitly distinguish
convergence just of the matrices in
the adele ring. For $g\in G$ let
\[
   D(g)^{-1}=
      |\det_\R g_\infty|
            \prod_\ell|\det_{\Q_\ell}g_\ell|_\ell ,
                     \qquad |\ell|_\ell=\ell^{-1}.
\]
These are determinants on the underlying
spaces of dimension $n$. Almost all
finite factors equal one, since both
the matrix and its inverse are integral
there.

For $u\in\A_F^\times$ write $|u|_\A$
for the analogous product with $r=1$.
It uses the square of the complex
modulus at a complex factor. At a
finite place with residue size $q$ the
absolute determinant of multiplication
by a uniformizer is $q^{-1}$. Indeed
its image on the local lattice has
index $q$, and a matrix integral over
$\mathbb Z_\ell$ with nonzero determinant
has index the inverse absolute determinant,
by diagonalization over that ring as
in \S\ref{sec:valuation142}. A local
unit has index one. Thus these are the
normalized absolute values. In particular
$D(g)^{-1}=|\det_{\A_F}g|_\A$, as follows
also by elimination in each field factor,
using transvections, permutations and
diagonal entries. Right multiplication
by a matrix in $\GL_r(F)$ preserves
$D$ by prime factorization of the
nonzero rational determinant.

\subsubsection{Lattices}
For $g\in G$ put
\[
      L(g)=\{x\in F^r:g_f x\in\widehat O^r\},
          \qquad \Gamma_g=g_\infty L(g)
                    \subset F_\infty^r .
\]
Use a Euclidean norm on that real
space with $O^r$ of covolume one,
and the corresponding operator norm
for matrices. The set $L(g)$ is a
full lattice with $\ell$-adic closure
$g_\ell^{-1}O_\ell^r$ at each $\ell$.
Indeed for a common integer $e\ge1$
the prescribed local lattices are
between $eO_\ell^r$ and $e^{-1}O_\ell^r$,
and are $O_\ell^r$ away from $\ell\mid e$.
The conditions can be realized
simultaneously by integer coordinates
modulo $e^2$ after multiplying by $e$,
using the Chinese remainder theorem.
One may impose any additional finite
precision in this argument.
Taking a rational basis matrix of
$L(g)$ relative to $O^r$, the absolute
values of its determinant at every finite
prime are $|\det_{\Q_\ell}g_\ell|_\ell^{-1}$
by the local description. The rational
product formula gives
\begin{equation}\label{eq:vol157}
           \operatorname{covol}(\Gamma_g)=D(g)^{-1}.
\end{equation}

Let
\[
 \mu(g)=\sup_{v\in F_\infty^r}\ \min_{z\in\Gamma_g}\|v-z\|
\]
be its covering radius.
This radius is finite by a fundamental
parallelepiped. For each fixed $e$
and $R$,
\begin{equation}\label{eq:count157}
      \#\{x\in e^{-1}L(g):\|g_\infty x\|\le R\}
                  \le C_{e,R}D(g)\qquad(\mu(g)\le1).
\end{equation}
To see this use the regions of points
nearest each lattice point for
$e^{-1}\Gamma_g$. Ties are in a
countable union of affine hyperplanes
of measure zero. The regions are
translates, with volume $e^{-n}/D(g)$
by intersecting with translates of a
fundamental parallelepiped and summing.
The relevant regions all lie in the
ball of radius $R+1$, proving
\eqref{eq:count157}.

In fact this count is uniform under arbitrary adelic translation.
For $v\in\A_F^r$ count $x\in F^r$ with $gx+v$ in the product
of the closed real ball of radius $R$ and $e^{-1}\widehat O^r$.
The finite condition selects a coset of $e^{-1}L(g)$.
Indeed $F^r$ is dense in the finite adeles by clearing
denominators in an integral basis and applying the Chinese
remainder theorem at the finitely many prescribed primes.
Apply this to the open preimage under $g_f$ and then subtract
one solution. The real points therefore form a translated
lattice before the ball restriction. Writing $V_n$ for the
unit ball volume, the count divided by $e^n D(g)$ lies between
\[
  V_n\big(\max\{R-\mu(g)/e,0\}\big)^n
        \quad\text{and}\quad V_n(R+\mu(g)/e)^n .
\]
Indeed the nearest cells have radius at most $\mu(g)/e$,
so their union covers the smaller open ball and lies in the
larger closed ball.

More generally, normalize finite volume by
$\operatorname{vol}(\widehat O^r)=1$. For a continuous compactly
supported function $\psi$ on $\A_F^r$ one has
\[
 \sup_v\left|D(g)^{-1}\sum_{x\in F^r}\psi(gx+v)
                    -\int_{\A_F^r}\psi\right|\longrightarrow0
                   \qquad(\mu(g)\to0).
\]
To see this, enclose the support in the product just used.
For an integer $l\ge1$ partition the finite adeles into cosets
of $l\widehat O^r$. In each coset the corresponding real points
are a translate of $l\Gamma_g$ by the same argument. Pair each
nearest cell with that entire finite coset. These product cells
partition the space up to null sets and have volume
$(l^n/D(g))l^{-n}=1/D(g)$, since the finite index is $l^n$.
Use $gx+v$ as the sample in its cell. If $l\mu(g)\le1$,
all cells meeting the support lie in the original product
with real radius enlarged to $R+1$. Thus the absolute error is
at most
\[
 e^n V_n(R+1)^n
 \sup_{\substack{z,w\in\A_F^r,\ \|w_\infty\|\le l\mu(g)\\
                  w_f\in l\widehat O^r}}
               |\psi(z+w)-\psi(z)|.
\]
By uniform continuity on the enlarged compact product, first
take $l$ sufficiently divisible and then $\mu(g)$ sufficiently
small. Outside that product both terms vanish for the indicated
increments whenever neither point is in the support. The bound
also applies to the positive part of a real function, since
taking positive parts does not increase oscillation.

Suppose $g_j M_j\to A$ in the matrix
adele ring for $g_j,A\in G$ and
$M_j\in\GL_r(F)$. Then eventually
\begin{equation}\label{eq:cover157}
     M_jL(A)\subseteq L(g_j),\qquad
     \mu(g_j)\le
       \|g_{j,\infty}M_j A_\infty^{-1}\|\mu(A).
\end{equation}
Indeed test a finite integer basis
of $L(A)$ against the open set
$\widehat O^r$ at the finite places.
The image of $\Gamma_A$ by the indicated
linear map is then a sublattice of
$\Gamma_{g_j}$, giving the covering
inequality. The operator norm tends
to one. By \eqref{eq:vol157} the index
is
\begin{equation}\label{eq:index157}
  [L(g_j):M_jL(A)]
     =|\det_\R(g_{j,\infty}M_j A_\infty^{-1})|
                           \frac{D(g_j)}{D(A)}.
\end{equation}

In particular convergence of the matrices alone does not
give equality of lattices. Over $\Q$ in rank one, take $A=M_j=1$
and $g_j$ equal to $p_j$ at a single prime $p_j\to\infty$
and one elsewhere. Then $g_j\to1$ additively but
$L(g_j)=p_j^{-1}\mathbb Z$ has index $p_j$ over $\mathbb Z$.
If the inverses also converge to $A^{-1}$, then
$(g_jM_j)_f A_f^{-1}$ and its inverse eventually have integral
entries, giving equality of the two lattices in \eqref{eq:cover157}.

\subsubsection{Shaped points}
Let $d_s\in\A_F^\times$ have archimedean
part $e^{-s}$ and finite part one, and
let $R_s=d_s I_r$. Then
$\mu(gR_s)=e^{-s}\mu(g)$.
Choose a rational isomorphism
$\kappa:F^r\to\Q^n$ intertwining
multiplication by $\vartheta$ with the
given $T_0$ of \S\ref{sec:lattice152}.
The parameter $T_0$ in the polynomial
widths is unrelated to this fixed matrix.
For a stable pair $g$ of
\S\ref{sec:lattice152} choose
$\kappa_\Theta:F^r\to\Q^n$ similarly
for $\Theta$, and put
\begin{equation}\label{eq:coordinates157}
             h=\kappa^{-1}g\kappa_\Theta \in G.
\end{equation}
Indeed the resulting matrix commutes
with the action of $\vartheta$, hence
with all of $F$ and its local scalar
extensions. Its density is $D(g)$
by the rational product formula for
both changes of basis and the finite
unimodularity of $g$. With $t=\kappa_\Theta x$
the argument of $\phi$ becomes $\kappa h x$
and the root becomes the value at $x$
of the direction $\alpha\kappa_\Theta$.
Thus a direction with $\alpha\Theta=\vartheta\alpha$
corresponds to an arbitrary direction on
$F^r$ by the fixed embedding of $F$
into the coefficient field, as in
\S\ref{sec:lattice152}.

\begin{lemma}\label{lem:compact157}
For the shaped pairs \eqref{eq:shape152}
the choices in \eqref{eq:coordinates157}
can be made so that $hR_{-\log X}$
belongs to a single compact subset of
$G$ for every $X\ge1$.
Moreover, for fixed $\kappa$ and \emph{every} such choice of
$\kappa_\Theta$, there are constants $c,C'>0$ independent of
the pair and the choice such that
\[
 c/X\le\mu(h)\le C'/X,\qquad
 \|z\|\ge c/X\quad(0\ne z\in\Gamma_h).
\]
\end{lemma}
\begin{proof}
Put $B=Xg_\infty$. We have $1/2\le|\det B|\le1$ and
$\|B^{-1}\|_{\max}\le S$. Expanding the cofactors of
$B^{-1}$ gives $\|B\|_{\max}\le(n-1)!S^{n-1}$,
also for $n=1$. Consequently $\Theta=B^{-1}T_0B$ has
bounded entries. They are integers by finite unimodularity,
so only finitely many $\Theta$ occur.

For each such $\Theta$ let $\vartheta$ act by $\Theta$ on
$\Q^n$. This defines an $F$-space since $f(\Theta)=0$ and
$\Q[T]/(f)$ is a field. Choose the first $r$ independent
vectors over $F$ by scanning the standard basis, which spans
even over $\Q$. Sending the standard $F$-basis of $F^r$ to
these vectors gives $\kappa_\Theta$ once for all pairs with
this $\Theta$. In the power basis its rational columns are the
chosen vectors and their images under the successive powers
of $\Theta$ through degree $d-1$.

In integral coordinates choose one integer $b\ge1$ clearing
the denominators of $\kappa$, all these $\kappa_\Theta$ and
their inverses. Both $h_f$ and $h_f^{-1}$ then lie in
$b^{-2}M_n(\widehat{\mathbb Z})$, a compact set, and are
integral at all primes away from $b$. At infinity the two
normalized matrices $\kappa^{-1}B\kappa_\Theta$ and
$\kappa_\Theta^{-1}B^{-1}\kappa$ are bounded.
In the product of the resulting compact closures the inverse
identities and commutation with $\vartheta$ are closed
conditions. This proves compact containment in $G$.

For the metric bounds take $b_0\ge1$ clearing just $\kappa$
and its inverse. The lattice $M=\kappa_\Theta L(h)$ equals
\[
 \{t\in\Q^n:g_f t\in\kappa\widehat O^r\},
 \qquad b_0\mathbb Z^n\subseteq M\subseteq b_0^{-1}\mathbb Z^n,
\]
since $g_f$ preserves both bounding local lattices.
In particular $X\Gamma_h=\kappa^{-1}B M$ is independent
of $\kappa_\Theta$. The operator norms of $\kappa^{-1}B$
and its inverse are bounded uniformly by some $J\ge1$,
using the standard Euclidean norm on $\R^n$. Thus the shortest
nonzero length is at least $1/(Jb_0)$ after scaling.
Half a shortest vector is at least half that shortest length
from every lattice point by the triangle inequality. Rounding
coordinates to $b_0\mathbb Z^n$ before applying $\kappa^{-1}B$
gives covering radius at most $Jb_0\sqrt n/2$. Divide by $X$
to conclude.
\end{proof}

\subsection{Approximation with one large local inverse}
\label{sec:prime158}

\sectionopening{In this subsection, we find, for every sufficiently large real scale, prime elements in a specified idele class neighborhood (Lemma~\ref{lem:prime158}), using the equidistribution of prime ideals of Lagarias and Neshveyev \cite[Corollary~3.3]{LN158}. We then construct two families of matrices with one large local inverse (Proposition~\ref{prop:mat158}). They are used in Subsections~\ref{sec:local160} and~\ref{sec:ray161}.}

The requirement on the prime ideals is
stronger than \eqref{eq:prime133}, since
the archimedean direction and the
finite congruences matter.

\begin{lemma}\label{lem:prime158}
For each fixed $u\in\A_F^\times$ and
all sufficiently large real $s$, one
can choose $\pi_s\in F^\times$ and
$\iota_s:F\hookrightarrow\Q_{p_s}$
with $p_s\to\infty$ such that
\begin{equation}\label{eq:prime158}
    u d_s\pi_s\longrightarrow 1
           \quad\text{in }\A_F,\qquad
    p_s|u d_s|_\A\longrightarrow1,\qquad
          v_{p_s}(\iota_s\pi_s)=1 .
\end{equation}
The convergence of the first expression
is additive. The inverse has a pole at
a varying place.
The choices can be made uniformly for $u$ in a fixed compact
subset $\mathcal K$ of the idele group. They may also avoid
any prescribed set of rational primes depending on $s$ of
cardinality $o(e^{ds}/s)$.
\end{lemma}
\begin{proof}
\proofstep{Prime ideals in a neighborhood}
Fix a positive integer $m\ge2$ and use
the modulus $\mathfrak m=m O$. Let
$W_{\mathfrak m}$ be the subgroup of
finite units congruent to $1$ modulo
$m\widehat O$, with archimedean
part one. Use the splitting
\[
 \A_F^\times/(F^\times W_{\mathfrak m})
           =\R_{>0}\times\Gamma_{\mathfrak m}
\]
by the norm and the positive real scalar
$t^{1/d}$ at infinity with unit finite
part for a norm $t$. In this convention
the image of a prime ideal away from
the modulus, represented by a uniformizer
there and $1$ everywhere else, is
$((N\mathfrak p)^{-1},\rho_{\mathfrak m}(\mathfrak p))$.
The group $\Gamma_{\mathfrak m}$ is a
compact abelian Lie group. For any set
$B$ in it with boundary of Haar measure
zero and any fixed $\delta>0$, the number
of such primes with
\[
      x<N\mathfrak p\le(1+\delta)x,\qquad
                   \rho_{\mathfrak m}(\mathfrak p)\in B
\]
is
$(\delta\,\operatorname{meas}(B)+o(1))x/\log x$
for normalized Haar measure. This is
Lagarias and Neshveyev
\cite[Corollary~3.3, pp.~2, 5--6 of \href{https://arxiv.org/pdf/1211.3256v2}{arXiv:1211.3256v2}]{LN158},
with precisely the splitting above.
By the proof of Proposition~\ref{prop:prime133}
the ideals of higher residue degree
contribute $O_{F,\delta}(\sqrt{x})$.
Thus for positive measure $B$ we may
impose degree one and avoid any further
fixed finite set of places.

\proofstep{Choice of the neighborhood}
Take a small open neighborhood $V$ of
$1$ in $F_\infty^\times$. Its product
with $W_{\mathfrak m}$ has open image
in the quotient, since the preimage of
that image is a union of open translates.
The image contains a product of
neighborhoods of $1$ in each factor.
Let $U$ be the second neighborhood. Write $\gamma$ for the
angular component of $u$. This is also the angular component
of $u d_s$, since $d_s$ belongs to the chosen positive section.
Choose an open neighborhood $H$ of the identity with
$H^{-1}H\subset U$ and null boundary. A sufficiently small
metric ball works since at most countably many disjoint
spheres have positive measure. Compactness gives a finite
cover by translates $B_j=\gamma_j H$, each of positive
measure by translation invariance. Whenever $\gamma\in B_j$,
one has $\gamma^{-1}B_j\subset U$. Use $B=B_j$ for any
such index.
Choose $\delta$ so small that
$[(1+\delta)^{-1},1]$ is in the first
neighborhood. Apply the result with
$x=|u d_s|_\A^{-1}=e^{ds}/|u|_\A$.
For fixed $m,V,\delta$ the prime asymptotic applies above
one common threshold in $x$ for this finite list. On
$\mathcal K$ the norm is bounded above and away from zero,
so $x$ lies between fixed positive multiples of $e^{ds}$.
Also all $u\in\mathcal K$ are units outside one fixed finite
set of places. Indeed each idele has an open neighborhood
with this property and finitely many suffice. After the
fixed exclusions there are still at least $c e^{ds}/s$
eligible degree-one ideals for some $c>0$ independent of
$u$ and all sufficiently large $s$. At most $d$ lie above
each rational prime, so the allowed further exclusions
cannot exhaust them. For a remaining ideal the quotient
class of $v_{\mathfrak p}/(u d_s)$ belongs to
\[
 [(1+\delta)^{-1},1]\times\gamma^{-1}B
\]
and hence to the chosen image, where $v_{\mathfrak p}$ represents
the prime. Thus for some
$\pi_s\in F^\times$,
\[
           u d_s\pi_s=v_{\mathfrak p}z^{-1},
                    \qquad z\in V W_{\mathfrak m}.
\]
The finite part is integral everywhere
and congruent to $1$ modulo $m\widehat O$,
since the prime is away from $m$.
Outside a fixed finite set the degree-one
place has completion $\Q_p$ by
Proposition~\ref{prop:prime133},
and $u$ is a unit there, giving the
last assertion of \eqref{eq:prime158}.
Also $1<p|u d_s|_\A\le1+\delta$.

\proofstep{Conclusion}
Finally take successively $m=j!$,
$j\ge2$, neighborhoods shrinking to
$1$ and $\delta\le1/j$. For each $j$ choose a threshold
$s_j$ from which the construction works for every $s$,
uniformly on $\mathcal K$, with $s_j$ strictly increasing to
infinity. No estimate uniform in the growing modulus is needed.
Use
$j=\max\{i:s_i\le s\}$ for $s\ge s_2$. This proves all three
assertions.
\end{proof}

\subsubsection{Two families of matrices}
Call $g_s\in G$ bounded as matrices
if there are $C>0$, an integer $e\ge1$ and $s_0$ with
\[
 \|g_{s,\infty}\|\le C,\qquad g_{s,f}\in M_r(e^{-1}\widehat O)
 \qquad(s\ge s_0).
\]
No bound on
the inverses is included.
We will use families with $M_s\in\GL_r(F)$,
a fixed $A\in G$, a fixed integer $b\ge1$
satisfying
\begin{align}
   &g_s\ \text{bounded as matrices},\qquad
            g_sM_s\longrightarrow A
                  \quad\text{in the matrix adele ring},
                                      \label{eq:mat158}\\
   &p_s\to\infty,\qquad
     \frac{D(g_s)}{D(A)p_s^b}\longrightarrow 1,\qquad
     \max_{i,j}|\iota_s((M_s^{-1})_{ij})|_{p_s}
                               \ge p_s^b .\label{eq:pole158}
\end{align}
Here $\iota_s:F\hookrightarrow\Q_{p_s}$.
Multiplying both $g_s,A$ on the left
by a fixed element of $G$ preserves
these properties.

\begin{proposition}\label{prop:mat158}
One can arrange \eqref{eq:mat158}--\eqref{eq:pole158}
in each of the following cases.
\begin{enumerate}
\item $g_s=R_s$, $A=I_r$ or
$A=I_r+xE_{ij}$ with $i\ne j$ and
$x\in\A_F$, where $E_{ij}$ is the
elementary matrix. Here $b=r$.
\item $g_s=\diag(u d_s,1,\ldots,1)$,
$A=I_r$ for fixed $u\in\A_F^\times$.
Here $b=1$.
\end{enumerate}
More generally in the first case one may take any fixed
upper triangular adelic matrix $A$ with a common idele $w$
on the diagonal, or any conjugate of it by $\GL_r(F)$.
In both cases the maximum in \eqref{eq:pole158} equals
$p_s^b$ for all sufficiently large $s$.
\end{proposition}
\begin{proof}
In the second case take
$M_s=\diag(\pi_s,1,\ldots,1)$ with
$\pi_s$ as in Lemma~\ref{lem:prime158}.
Here $D(g_s)=|u d_s|_\A^{-1}\sim p_s$, the varying diagonal
entry of $M_s^{-1}$ has absolute value $p_s$ at $\iota_s$,
and the other diagonal entries, if present, are one.
Boundedness follows since the finite matrix is fixed and the
archimedean scalar tends to zero.

For the first case take $u=w^{-1}$ in that lemma. Then
$d_s\pi_s\to w$ additively and $p_s\sim |w|_\A e^{ds}$.
First suppose $A$ is upper triangular. Index its strictly
upper triangular entries by $j$ and write them as $x_j$,
including zeros. Choose $y_{j,s}\in F$ so that
\begin{equation}\label{eq:super158}
       d_s y_{j,s}\to x_j\quad\text{in }\A_F,\qquad
                    |\iota_s y_{j,s}|_{p_s}=1 .
\end{equation}
In detail, for fixed $m\ge1$ choose
$y_0\in F$ representing the finite
part of $x_j$ modulo $m\widehat O$
by clearing a denominator and applying
the Chinese remainder theorem.
Add a vector of $mO$ making its real
component within a fixed distance of
$e^s x_{j,\infty}$ by the lattice
covering property. For all sufficiently
large $s$ the result is integral at
$\iota_s$ and $m$ is a unit there.
If needed add $m$ to obtain a unit
there. The real error after scaling
tends to zero for fixed $m$. Now
increase $m$ through factorials by
the threshold argument above for the
finitely many entries at once.

Put these entries into a strictly upper triangular matrix
$Y_s$ in the indicated positions and take $M_s=\pi_s I_r+Y_s$.
Then $R_s M_s\to A$ and $R_s$ is bounded as matrices. Since
$Y_s^r=0$, multiplication gives
\[
 M_s^{-1}=\sum_{l=0}^{r-1}(-1)^l\pi_s^{-l-1}Y_s^l .
\]
At $\iota_s$ each term has entries of absolute value at most
$p_s^{l+1}$. The $(1,r)$ entry of $Y_s^{r-1}$ is the product
of all adjacent superdiagonal entries, since the only strictly
increasing path of length $r-1$ visits every index. This is
a unit, including the empty product for $r=1$. The final term
therefore strictly dominates every earlier term in that entry,
so the maximum is exactly $p_s^r$. Moreover
\[
 D(A)=|w|_\A^{-r},\qquad
 D(R_s)/D(A)=(e^{ds}|w|_\A)^r\sim p_s^r .
\]
For a fixed rational change of basis over $F$, conjugate
$M_s$ by the same change. This preserves the convergence
because $R_s$ is scalar. The change and its inverse are
integral at $\iota_s$ for all sufficiently large $s$, so
conjugation in either direction cannot increase the maximum
absolute entry there. Thus that maximum is preserved, as is
the determinant. A permutation handles every elementary
matrix in the statement.
\end{proof}

\subsection{Infima of polynomial intersection tests}
\label{sec:rank159}

\sectionopening{In this subsection, we introduce a class of polynomial intersection tests $f(g,\alpha)$ and their infima $m(g)$ over directions \eqref{eq:least159}, for which the assumption \eqref{eq:low156} of Subsection~\ref{sec:loc156} will be proved in Subsection~\ref{sec:ray161}. Lemma~\ref{lem:continuity159} gives invariance and continuity of $m$ in the coordinates of Subsection~\ref{sec:adl157}, and Lemma~\ref{lem:transfer159} bounds $m$ after a refinement at a prime.}

This class includes
auxiliary spaces and coefficient fields
of unbounded dimension and degree.

Fix a finite family of polynomial
coordinates and $W\ge1$ summands
as in \eqref{eq:tensor140}. For $g\in G$
and a direction $\alpha\in\overline{\Q}^{\,r}$
use roots and orders indexed by $x\in F^r$,
\begin{equation}\label{eq:data159}
    z_x=\alpha x,\qquad
    \psi_\sigma(g,x)=\frac{\phi_\sigma(gx)}
                                  {u_\sigma D(g)},\qquad
    H_j=t_j u_\sigma D(g)T_0\quad
                                  (j=j(\sigma)).
\end{equation}
Use a fixed embedding into
$\overline{\Q}$ for the entries of $x$.
Here the functions $\phi_\sigma$ are
continuous nonnegative functions of
compact support on $\A_F^r$, $u_\sigma>0$
is common to summands using the same
coordinate, $t_j>0$ is fixed and the
cutoffs $w_\sigma\in[0,1]$ are fixed.
As in \S\ref{sec:prof153} only finitely
many $x$ have positive order at a given
$g$, since they belong to $e^{-1}L(g)$
for some common $e$ and have bounded
archimedean image. These are precisely
the coordinates for the earlier functions $\phi$
after composing them with $\kappa$ of
\eqref{eq:coordinates157} and reindexing
the columns. The same order and width
convention includes $t_j=1$.

For each $T_0$ take an auxiliary space
$E_0$ of dimension $b_0\ge1$ over a
number field containing $F$, and a test
$C\subseteq E_0^{\oplus W}$ such that
\begin{equation}\label{eq:height159}
                  h(C)/(b_0 T_0)\le C_0
\end{equation}
with $C_0$ fixed as $T_0\to\infty$.
These data are independent of $g,\alpha$.
Extend the field if needed for the roots.
This preserves dimensions by elimination
and absolute heights by equal multiplicity
of extension of each embedding in
\eqref{eq:height142}. Define
\begin{equation}\label{eq:least159}
  f(g,\alpha)=\lim
      \frac{\dim(X(g,\alpha)\cap(C\otimes B(g)))}
                  {b_0\dim B(g)},\qquad
  m(g)=\inf_\alpha f(g,\alpha),
\end{equation}
using $B(g)$ for the full polynomial
tensor space and $X(g,\alpha)$ for
the direct sum of the polynomial subspaces
with auxiliary factors, as in
\eqref{eq:tensor140}. Take one simultaneous
limit as $T_0\to\infty$, for example
an ultralimit. These numbers are in
$[0,W]$. The infimum in \eqref{eq:least159}
is taken \emph{after} the limit. In this
subsection we do not need the vanishing
height assumption \eqref{eq:small143}.

\begin{lemma}\label{lem:continuity159}
The following statements hold.
\begin{enumerate}
\item $m(gM)=m(g)$ for $M\in\GL_r(F)$.
\item For any $\eta>0$ and fixed $g$
there are $r$ independent rows
$\alpha_i\in O^r$ with
$\alpha_iL(g)\subset O$ and
$f(g,\alpha_i)<m(g)+\eta$.
\item For every $\eta>0$ there is a
neighborhood $\mathcal V$ of $I_r$
in $G$ such that
\begin{equation}\label{eq:near159}
      |f(ag,\alpha)-f(g,\alpha)|<\eta
            \quad(a\in\mathcal V,\ \mu(g)\le1)
\end{equation}
for all directions. The same bound
holds for $m$.
\end{enumerate}
\end{lemma}
\begin{proof}
For the first assertion reindex $x$
by $Mx$ and use $D(gM)=D(g)$.
More precisely $f(gM,\alpha)=f(g,\alpha M^{-1})$,
and the change of directions is bijective.

For the second assertion we give a finite grid bound.
Fix $g$, let $a_\sigma=t_{j(\sigma)}u_\sigma D(g)$ and
let $m_\sigma$ count the positive orders in summand $\sigma$.
Put
\[
 B_g=2\left(\sum_\sigma m_\sigma/a_\sigma\right)
         \left(\sum_{\sigma,x} a_\sigma\psi_\sigma(g,x)\right).
\]
On any coordinate line of directions, for any starting point
$\alpha$ and any finite set of distinct replacements of that
coordinate giving rows $\beta$, one has
\[
 \sum_\beta\big((f(g,\beta)-f(g,\alpha))^+\big)^2\le B_g .
\]
Indeed the roots are affine in the changed coordinate. Every
finite sample uses the same coefficient test after extending
scalars, and distinct parameters have invertible differences
over the field. In Theorem~\ref{thm:jet149},
$T_0S\to\sum_\sigma m_\sigma/a_\sigma$ and
$D/T_0\to\sum_{\sigma,x}a_\sigma\psi_\sigma(g,x)$ by the
floor conventions, where $D$ here counts total multiplicity.
Drop the linear terms in the refined bound, use $S'\le S$,
$D'\le D$ and pass to the common limit on the finite list.

Take an integer $e\ge1$ with $eL(g)\subset O^r$.
Choose each coordinate independently and uniformly from any
$H$ distinct elements of $e\mathbb Z$. Starting from a fixed
row $\beta_0$, replace the coordinates in order, let $\beta_l$
be the row after the $l$-th replacement, and put
$\delta_l=(f(g,\beta_l)-f(g,\beta_{l-1}))^+$ for $1\le l\le r$.
Then $\mathbb E[\delta_l^2\mid\beta_0,\ldots,\beta_{l-1}]\le B_g/H$.
By Cauchy--Schwarz,
\[
 \mathbb E\Big[\big((f(g,\beta_r)-f(g,\beta_0))^+\big)^2\Big]
 \le\mathbb E\Big[\Big(\sum_{l=1}^r\delta_l\Big)^2\Big]
 \le r\sum_{l=1}^r\mathbb E[\delta_l^2]\le r^2B_g/H .
\]
Let the initial value approach $m(g)$.
The final row $\beta=\beta_r$ has the same distribution for every
starting point, hence
\[
 \Pr\{f(g,\beta)\ge m(g)+\eta\}\le r^2B_g/(H\eta^2).
\]
This uses the infimum after passage to the limit and assumes
no minimizing direction. Any proper linear subspace has
probability at most $1/H$, by solving one nonzero linear
equation for a coordinate. Thus $H>1+r^2B_g/\eta^2$ suffices
to choose each successive row outside the span of the earlier
ones. Each row sends $L(g)$ into $O$. For finitely many tests
on the same lattice the same proof works simultaneously with
the sum of their respective $B_g/\eta^2$ in place of that
quantity, by the union bound.

For the third assertion restrict first
to $a$ with $a_f\in\GL_r(\widehat O)$
and with the real matrix and its inverse
of norm at most $2$. Whenever one of
$\phi_\sigma(agx),\phi_\sigma(gx)$
is nonzero, $gx$ belongs to a fixed
compact box
\[
       \{z:\|z_\infty\|\le R,\quad
                           z_f\in e^{-1}\widehat O^r\}
\]
for suitable $R,e$. By \eqref{eq:count157}
this involves at most $C_1D(g)$ points
for $\mu(g)\le1$, with $C_1$ independent
of $g$. For $a$ tending to the identity,
$D(a)\to1$ and, writing $B$ for this compact box,
\[
 \sup_{z\in B}|\phi_\sigma(az)/D(a)-\phi_\sigma(z)|\longrightarrow0 .
\]

Indeed continuity on the product
gives for each point neighborhoods
of the identity and of the point working
at a given tolerance, and we take a
finite subcover in the second variable.
Consequently
\[
 \sum_{\sigma,x}|\psi_\sigma(ag,x)-\psi_\sigma(g,x)|
 \le C_1\sum_\sigma\frac{1}{u_\sigma}
   \sup_{z\in B}|\phi_\sigma(az)/D(a)-\phi_\sigma(z)|\longrightarrow0
\]
uniformly in these $g$. First keep the old widths and
replace the orders. Changing one exponent by one changes
the space by at most one dimension in its polynomial factor,
by divisibility, even at repeated roots. Intersection cannot
increase this directed excess. Thus the error per index at
finite width is at most
\[
 \frac{H_j|\psi_\sigma(ag,x)-\psi_\sigma(g,x)|+1}
      {\lfloor H_j\rfloor}.
\]
For each fixed pair the support is finite, so the limiting
error is bounded by the preceding sum. Next change all widths
by the common factor $D(a)$ with the new orders held fixed.
Proposition~\ref{prop:near140} contributes at most
$W(1-e^{-|\log D(a)|})$, since the coefficient test is
unchanged. The intermediate ranks may be taken along the
same ultrafilter, or along a further convergent subnet if
only ordinary endpoint limits were specified. Both limiting
bounds are uniform in the direction and in $g$ as above.
This proves \eqref{eq:near159}. Apply
the estimate with tolerance $\eta/2$
and take infima to get the last assertion.
\end{proof}

\begin{lemma}\label{lem:transfer159}
Fix $A\in G$, $\alpha\in F^r$,
$\gamma>0$, and put
$u_*=\min_\sigma t_{j(\sigma)}u_\sigma$.
Suppose $D(g)=qD(A)$ with $q=p^b$,
$b\ge1$, and the new direction belongs
to $F^r$. Suppose in each summand its data
relative to the old ones have the form
in \eqref{eq:mass154} with
$z_x=\alpha x$, old orders
$\psi_\sigma(A,x)$ and discrepancy
at most $\xi$, using centers common
within each coordinate. Require the
integrality and center congruences of
Lemma~\ref{lem:her154} at a place
$\iota:F\hookrightarrow\Q_p$.
Then, for a constant $C_A(\alpha)$
independent of $q$ and the new data,
\begin{equation}\label{eq:scalar159}
      m(g)\le f(A,\alpha)+W(\xi+2\gamma)
                         +\frac{C_A(\alpha)}{\gamma\log p}.
\end{equation}
More precisely, write $\psi'_\sigma(a,x)$ for the new orders
and put
\[
 E_-=\frac1q\sum_{\sigma,a,x}
          \big(\psi_\sigma(A,x)-q\psi'_\sigma(a,x)\big)^+,
 \qquad
 J=\sum_\sigma\frac{u_*}{t_{j(\sigma)}u_\sigma}.
\]
One may replace $W(\xi+2\gamma)$ by $E_-+J\gamma/4$.
In particular
\[
 m(g)\le f(A,\alpha)+E_-+
                  \sqrt{J C_A(\alpha)/\log p}.
\]
\end{lemma}
\begin{proof}
Take depth $k=\lceil\gamma u_*D(A)T_0\rceil$
and use the independent old and new
polynomial coordinates in
Proposition~\ref{prop:swap154}. Adding
the unused coordinates to each test
leaves its normalized value unchanged.
Call the resulting common test $C'$,
the full dimension of one summand $N$,
the old subspace $X$ and the transformed
new subspace $X'$. The transformation
fixes $C'$ over the field.
For each reduction $s$ extending $\iota$,
with ranks now divided by $N$, we have
\[
   r(X'\cap C')
      \le r(sX'\cap sC')
      \le r(X\cap C')+L_s(X,C')+\partial(sX',sX).
\]
To bound the directed excess, first replace every new order
by $\psi_\sigma(A,x)/q$, obtaining a comparison space $X''$
after the same transformation. In summand $\sigma$ write
$H=H_{j(\sigma)}$ for the old width. The excess from $sX'$
to $sX''$ is at most
\[
 \frac{\sum_{a,x}
  \big(\lfloor H\psi_\sigma(A,x)\rfloor
       -\lfloor qH\psi'_\sigma(a,x)\rfloor\big)^+}
      {\lfloor qH\rfloor}.
\]
Indeed over the field impose the larger of the two exponents
at each index to obtain a common subspace. Each additional
order contributes at most one dimension in the active factor, even
with coincident roots. An isomorphism preserves excess and
saturated reduction can only decrease it by inclusion of the
reduced common subspace. The displayed bounds sum in the
limit to $E_-$.

For $X''$ the discrepancy in \eqref{eq:mass154} is zero.
The centers are indexed by integer classes modulo $p^b$,
not by distinct residue field elements. For $a\ne h$,
$v_p(c_a-c_h)=v_p(a-h)<b$ also after scalar extension,
so $q/(c_a-c_h)\in p\mathcal O$ as needed in
Lemma~\ref{lem:her154}. The improved form of
\eqref{eq:input154} bounds the limiting symmetric distance
in this summand by $\gamma u_*/(2t_{j(\sigma)}u_\sigma)$.
The two normalized ranks have the same limit
$(w_\sigma-\sum_x\psi_\sigma(A,x))^+$ by monicity and the
floor conventions. Hence the directed excess contributes only half
this bound, by $2\partial(P,Q)=\Delta(P,Q)+r(P)-r(Q)$.
Adding the two comparisons gives $E_-+J\gamma/4$ uniformly
in the embeddings for fixed prime and fixed data.

As in \eqref{eq:mean155}
the mean of the loss is at most
\[
     \frac{d(h(X)+h(C'))}{N k\log p}
           \le \frac{C_A(\alpha)}{\gamma\log p}.
\]
Indeed by \eqref{eq:Ht143} at the fixed old widths and
\eqref{eq:height159} choose $B_A(\alpha)$ bounding
$(h(X)+h(C'))/(NT_0)$ for all sufficiently large $T_0$.
The unrestricted tensor factors cancel in the quotient.
Only $h(X)$ and $h(C')$ enter this bound, so we may
take $C_A(\alpha)=dB_A(\alpha)/(u_*D(A))$ independently
of $\gamma$ and the new data. Average and pass to the limit
at fixed prime. The test at the new direction is at least
$m(g)$. Since $E_-\le W\xi$ and $J\le W$, this proves
\eqref{eq:scalar159} and the sharper bound. Finally minimize
$J\gamma/4+C_A(\alpha)/(\gamma\log p)$ over $\gamma>0$
after the width limit, taking $\gamma\downarrow0$ if
$C_A(\alpha)=0$.
\end{proof}

\subsection{Transporting a near minimum}
\label{sec:local160}

\sectionopening{In this subsection, we show that a near minimum of the test \eqref{eq:least159} at a lattice with small covering radius is transported along every family satisfying \eqref{eq:mat158}--\eqref{eq:pole158} (Theorem~\ref{thm:local160}). This includes both families of Proposition~\ref{prop:mat158} after arbitrary fixed left multiplication. The proof combines Lemmas~\ref{lem:continuity159} and~\ref{lem:transfer159}, and we apply the theorem in Subsection~\ref{sec:ray161}.}
The threshold on the old lattice must
come before the choice of the family.

\begin{theorem}\label{thm:local160}
For every $\eta>0$ there exists
$\mu_0>0$ such that whenever $\mu(A)<\mu_0$
and \eqref{eq:mat158}--\eqref{eq:pole158}
hold,
\begin{equation}\label{eq:approach160}
        \limsup_{s\to\infty}m(g_s)\le m(A)+\eta .
\end{equation}
More precisely for $\mu(A)\le1/3$ and any positive integer
$L$ with $L\mu(A)\le1$, put
\[
 \omega_\sigma(z;A,L)=
 \sup_{\substack{\|v_\infty\|\le L\mu(A)\\v_f\in L\widehat O^r}}
       \big(\phi_\sigma(z)-\phi_\sigma(z+v)\big)^+,\qquad
 E(A,L)=\sum_{\sigma}\sum_{x\in F^r}^{*}
      \frac{\omega_\sigma(Ax;A,L)}{u_\sigma D(A)} ,
\]
where the star means summation over the summands $\sigma$
and the columns $x\in F^r$ with $\phi_\sigma(Ax)>0$.
Then the upper limit in \eqref{eq:approach160} is at most
$m(A)+E(A,L)$.
\end{theorem}
\begin{proof}
Put $\xi=\eta/(2W)$.
Choose an integer $e\ge1$ and $R\ge1$
with all the functions $\phi_\sigma$ supported in
\[
     \{z:\|z_\infty\|\le R,\quad z_f\in e^{-1}\widehat O^r\}.
\]
Take $C_1\ge1$ as in \eqref{eq:count157}
for $e,R+1$. Choose an integer $L\ge1$
and $0<\delta\le1$ such that
\begin{equation}\label{eq:osc160}
   |\phi_\sigma(z')-\phi_\sigma(z)|
                      \le u_\sigma\xi/C_1
\end{equation}
whenever $\|z'_\infty-z_\infty\|\le\delta$
and $z'_f-z_f\in L\widehat O^r$,
by the compact support argument of
\S\ref{sec:prof153}. Use
$\mu_0=\min(1/3,\delta/(2L))$. Then $E(A,L)\le W\xi$
for $\mu(A)<\mu_0$, by counting just the old columns.
This choice precedes the family. To prove the more precise
claim now fix any $A,L$ satisfying its stated bounds.

\proofstep{The index}
Fix $A$ and the family, and abbreviate
$p=p_s$, $q=p^b$, $M=M_s$, $\iota=\iota_s$.
By \eqref{eq:cover157}--\eqref{eq:index157},
eventually $ML(A)\subset L(g_s)$, with
finite index $I_s$ satisfying $I_s/q\to1$.
Take independent integral rows
$\alpha_1,\ldots,\alpha_r$ as in
Lemma~\ref{lem:continuity159} at tolerance
$\varepsilon>0$ for $A$. Their matrix is
invertible over $\mathbb Z_p$ under
$\iota$ for all sufficiently large $p$,
by the nonzero norm of its determinant.
Choose an integer $h\ge1$ so that
$h O^r\subset L(g_s)$ for all large
$s$, possible by boundedness of the
finite matrices in \eqref{eq:mat158}.
Exclude $p\mid heL$. For some row
$\alpha$ on this list and standard
vector $e_j$,
\[
          |\iota(\alpha M^{-1}h e_j)|_p\ge q .
\]
Otherwise multiplication by the inverse
of the matrix of rows would contradict
\eqref{eq:pole158}. But
$I_sh e_j\in ML(A)$ by the group order,
and $\alpha L(A)\subset O$. Thus
\[
 1\ge|\iota(\alpha M^{-1}I_s h e_j)|_p\ge q|I_s|_p,
\]
so $q\mid I_s$. Since $I_s/q\to1$, we have $I_s=q$
for all large $s$. For
$\alpha'=q\alpha M^{-1}$ it follows
that
\begin{equation}\label{eq:prim160}
        \alpha'L(g_s)\subset O,\qquad
                  |\iota(\alpha'h e_j)|_p=1 .
\end{equation}
Indeed the first inclusion uses $qL(g_s)\subset ML(A)$.
For the second, integrality and the detected pole give
\[
 1\ge |\iota(\alpha'h e_j)|_p
 =q^{-1}|\iota(\alpha M^{-1}h e_j)|_p\ge1 .
\]

The possible choices of $\alpha$
belong to a fixed finite list.

\proofstep{An exact archimedean equality}
Replace $g_s$ by $g'_s$ with the same
finite components and real component
$A_\infty M^{-1}$. Then
\[
       D(g'_s)=qD(A),\qquad
       g'_s g_s^{-1}\longrightarrow I_r\quad\text{in }G.
\]
The first identity is \eqref{eq:index157}
with the real determinant factor one.
The second follows from convergence of
$g_{s,\infty}M$ to $A_\infty$. Since
$\mu(g_s)\le2\mu(A)<1$ eventually
by \eqref{eq:cover157}, this change
alters $m$ by $o(1)$ by
Lemma~\ref{lem:continuity159}.
Also eventually
\begin{equation}\label{eq:finite160}
  (g'_{s,f}M-A_f)(e^{-1}L(A))\subseteq L\widehat O^r ,
\end{equation}
by testing a fixed integer basis and
using additive adelic convergence.

\proofstep{Representatives}
The homomorphism
\[
 e^{-1}L(g_s)/M e^{-1}L(A)\longrightarrow\mathbb Z_p/q\mathbb Z_p,
 \qquad [y]\longmapsto\iota(\alpha'y)\pmod q
\]
is well defined by \eqref{eq:prim160}, $\alpha'M=q\alpha$
and $p\nmid e$. Its source has order $q$ by multiplication
by $e$ and the index computation. The image of $Lh e_j$
is a unit since $p\nmid L$, hence generates the additive
target. Thus this is an isomorphism. For every $0\le a<q$
take an integer multiple of $Lh e_j$ representing $a$.
Subtracting $LMx$ with $x\in L(A)$ preserves both the class
and membership in $L\,L(g_s)$. Since
$g'_{s,\infty}LM L(A)=L\Gamma_A$, we may choose the
resulting $f_a$ simultaneously with
\[
              \|g'_{s,\infty}f_a\|\le L\mu(A).
\]
Thus the columns at the
new point that can contribute are
enumerated without repetitions by
\[
     f_a+Mx,\qquad x\in e^{-1}L(A),\qquad
     \alpha'(f_a+Mx)=c_a+q\alpha x,\quad
                           c_a=\alpha'f_a .
\]
This enumeration may include columns
of zero order, which we retain when
needed for the comparison.

\proofstep{The orders}
For $x$ as above,
$z'=g'_s(f_a+Mx)$ and $z=Ax$ satisfy
$\|z'_\infty-z_\infty\|\le L\mu(A)$ and
$z'_f-z_f\in L\widehat O^r$ by \eqref{eq:finite160} and
$g'_{s,f}f_a\in L\widehat O^r$. If either order is positive
then $\|A_\infty x\|\le R+1$. Hence only finitely many
indices are required, with a common list for all $a$.
Moreover $\alpha x$ is integral at $\iota$ since $p\nmid e$.
For each $a$ the positive part of
\[
 \psi_\sigma(A,x)-q\psi_\sigma(g'_s,f_a+Mx)
  =\frac{\phi_\sigma(z)-\phi_\sigma(z')}{u_\sigma D(A)}
\]
is at most $\omega_\sigma(Ax;A,L)/(u_\sigma D(A))$.
Consequently the one-sided error $E_-$ of
Lemma~\ref{lem:transfer159} is at most $E(A,L)$ after
averaging over $a$. The absolute discrepancy required there
is finite for each $s$ and may be bounded separately for
each application, since the optimized estimate only uses
$E_-$. All centers are common to the summands.

The constants $C_A(\alpha)$ are bounded over the fixed
finite list of rows chosen at tolerance $\varepsilon$.
Thus the optimized height term tends to zero as $p_s\to\infty$.
Together with the archimedean adjustment this gives
\[
 \limsup_{s\to\infty}m(g_s)\le m(A)+\varepsilon+E(A,L).
\]
Let $\varepsilon$ decrease to zero after taking the upper
limit. This proves both assertions.
\end{proof}

\subsection{Uniform convergence on shaped lattices}
\label{sec:ray161}

\sectionopening{In this subsection, we show that the limiting minimum does not depend on the initial matrix, and that $m(gR_s)$ converges uniformly on compact sets and on the shaped points (Theorem~\ref{thm:ray161}). The two families of Proposition~\ref{prop:mat158} play separate roles in combination with Theorem~\ref{thm:local160}. Corollary~\ref{cor:common161} gives \eqref{eq:low149} and \eqref{eq:good149} of \S\ref{sec:jet149} for two tests, and Corollary~\ref{cor:origin161} gives the point of index zero in \eqref{eq:first147}.}

\begin{theorem}\label{thm:ray161}
For the test in \eqref{eq:least159}
satisfying \eqref{eq:height159} there
exists $b\in[0,W]$ with the following
properties.
\begin{enumerate}
\item For every $\eta>0$ there is
$\delta>0$ such that $m(g)\ge b-\eta$
whenever $\mu(g)<\delta$.
More precisely, for $\mu(g)\le1/3$ one has
\[
 b-m(g)\le\min_{1\le L\le1/\mu(g)} E(g,L)
\]
over integers $L$, with $E$ as in Theorem~\ref{thm:local160}.
\item For every compact subset $\mathcal C$
of $G$ one has
\begin{equation}\label{eq:ray161}
            m(gR_s)\longrightarrow b
             \qquad(s\to\infty)
\end{equation}
uniformly for $g\in\mathcal C$.
In particular $m(h)\to b$ uniformly
over the shaped points at scale $X\to\infty$
in \eqref{eq:coordinates157}.
\item In fact $m(g)\to b$ uniformly as $\mu(g)\to0$,
without a bound on $D(g)\mu(g)^n$.
\end{enumerate}
\end{theorem}
\begin{proof}
Write
\[
             b(g)=\limsup_{s\to\infty}m(gR_s).
\]
Then $b(gR_t)=b(g)$ for every real $t$.
For each $\eta>0$ the first case of
Proposition~\ref{prop:mat158} and
Theorem~\ref{thm:local160} give
\begin{equation}\label{eq:step161}
        b(g)\le m(gU)+\eta
                    \qquad\text{if }\mu(gU)<\mu_0(\eta),
\end{equation}
for $U$ the identity or any elementary
transvection. The same threshold works
for all $g,U$. The threshold for the
approximating family to be sufficiently
far along may depend on $g,U$, as the
upper limit is taken at fixed $g,U$.

\proofstep{Dependence only on the determinant}
Apply \eqref{eq:step161} with $gR_t$
in place of $g$. Since $R_t$ is central
and $\mu(gU R_t)=e^{-t}\mu(gU)$,
for all sufficiently large $t$ we have
\[
 b(g)=b(gR_t)\le m(gU R_t)+\eta .
\]
Taking the upper limit as $t\to\infty$ gives $b(g)\le b(gU)+\eta$.
Apply the same inequality with $U^{-1}$ and let
$\eta$ tend to zero. Hence $b(gU)=b(g)$.

Over $\A_F$ every determinant-one
matrix is a product of elementary
transvections. Here are details, since
there need not be a single matrix
entry invertible at all places.

For the first column, at each place
where the matrix and inverse are integral,
choose a unit entry, which exists by
invertibility modulo the maximal ideal.
If the top entry is a unit choose it.
At every other place, including all
archimedean ones, choose a nonzero
entry, using the top one if nonzero.
Where a lower entry was chosen add
its row to the first row. These local
choices form a product of at most $r-1$
adelic transvections, each with entries
zero or one at the individual places.
At an integral place where a row is added, the old top entry
is in the maximal ideal and the added entry is a unit.
At each other place requiring addition the old top entry is
zero. Thus the new pivot is everywhere nonzero and a local
unit outside finitely many places, hence a unit in $\A_F$.
Use left and right transvections to
clear its column and row off the
diagonal, dividing by this pivot.
The remaining square block is invertible
since its determinant is a unit. Induct
to reach a diagonal matrix.

For a unit
$t$ the identity
\[
 \begin{pmatrix}1&t\\0&1\end{pmatrix}
 \begin{pmatrix}1&0\\-t^{-1}&1\end{pmatrix}
 \begin{pmatrix}1&t\\0&1\end{pmatrix}
      =\begin{pmatrix}0&t\\-t^{-1}&0\end{pmatrix}
\]
and its specialization at $-1$ yield
$\diag(t,t^{-1})$ by multiplication.
Place such blocks on pairs of coordinates
with the last one to obtain any diagonal
of determinant one. For $r=1$ the claim
is immediate. Thus if $\det g=\det g'$
then $b(g)=b(g')$ by applying the
invariance to $g^{-1}g'$.

\proofstep{Varying the determinant}
Fix $g,g'\in G$. Choose $t$ so large
that $A=gR_t$ has $\mu(A)<\mu_0(\eta)/2$
and $m(A)\le b(g)+\eta$. Put
\[
            u=\det(g')/\det(A),\qquad
            V_s=\diag(u d_s,1,\ldots,1).
\]
By the second case of
Proposition~\ref{prop:mat158}, left
multiplied by $A$, and
Theorem~\ref{thm:local160},
\[
               \limsup_{s\to\infty}m(AV_s)
                              \le m(A)+\eta .
\]
The same approximation yields
$\mu(AV_s)<\mu_0(\eta)$ eventually
by \eqref{eq:cover157}. In particular
\eqref{eq:step161} with the identity
gives $b(AV_s)\le m(AV_s)+\eta$.
But $\det(AV_s)=\det(g')d_s=
\det(g'R_{s/r})$. Consequently
\[
             b(g')=b(AV_s)\le m(AV_s)+\eta
\]
for all sufficiently large $s$.
It follows that
\[
 b(g')\le\limsup_{s\to\infty}m(AV_s)+\eta
       \le m(A)+2\eta\le b(g)+3\eta .
\]
Interchange the two matrices and
let $\eta$ tend to zero to prove
constancy. Denote the common value by $b$.

\proofstep{Uniformity}
The first assertion now follows from
\eqref{eq:step161} with $U=I_r$.
For the explicit bound apply the more precise assertion of
Theorem~\ref{thm:local160} to $gR_s$ with target $g$,
using the identity case of Proposition~\ref{prop:mat158}
multiplied on the left by $g$. The upper limit is $b(g)=b$.
This works separately for each integer $L$ with $1\le L\le1/\mu(g)$.

For the second, cover $\mathcal C$
by finitely many sets $\mathcal V g_i$
using a neighborhood as in
\eqref{eq:near159}. For each $i$ and
all sufficiently large $s$, simultaneously,
$\mu(g_i R_s)\le1$ and
$m(g_iR_s)\le b+\eta$. The lower bound
$m(g_iR_s)\ge b-\eta$ holds as well
by the first assertion. For $g\in\mathcal V g_i$,
Lemma~\ref{lem:continuity159} gives
\[
 |m(gR_s)-b|\le |m(gR_s)-m(g_iR_s)|+|m(g_iR_s)-b|\le2\eta .
\]
The shaped
conclusion follows by
Lemma~\ref{lem:compact157} and invariance
under right multiplication by $\GL_r(F)$.

\proofstep{Separate scales for the columns}
For positive $a_i$ write $T(a)$ for the diagonal matrix
with real scalars $a_i$ at infinity and finite part one.
We first show that every $g$ admits
\[
 gM=B T(a),\qquad M\in\GL_r(F),\quad
 B\in\mathcal B,\qquad 0<a_i\le3\mu(g),
\]
with $\mathcal B\subset G$ fixed and compact.

In $\Gamma_g$ choose successively a shortest vector outside
the real span of its predecessors, with lengths
$\lambda_1\le\cdots\le\lambda_n$. All lengths are at most
$3\mu(g)$, since a vector of length $2\mu(g)$ perpendicular
to a proper preceding span has a lattice point within $\mu(g)$
outside that span. In orthonormal coordinates adapted to the
successive spans, the open ellipsoid of semiaxes $\lambda_j$
contains no nonzero lattice vector. Indeed if the last nonzero
coordinate has index $j$, its vector has length strictly below
$\lambda_j$ and lies outside the preceding span. The half-sized
open ellipsoid therefore has disjoint lattice translates, by
taking differences. Intersecting these translates with a
fundamental domain and summing volumes gives
\[
 \prod_{j=1}^n\lambda_j\le 2^n/(V_n D(g)),
\]
where $V_n$ is the volume of the Euclidean unit ball.

Scan the preimages of the chosen vectors in $L(g)$, retaining
each one independent over $F$ of those already retained.
The $i$-th retained vector occurs by index $d(i-1)+1$,
since an $F$-space of dimension $i-1$ has real span of
dimension $d(i-1)$ after extension to infinity.
Take the retained columns as $M$, and their real image
lengths as $a_i$. Grouping the $\lambda_j$ into consecutive
blocks of size $d$ gives $\prod_i a_i^d\le\prod_j\lambda_j$.
Now $B=gM T(a)^{-1}$ has integral finite part and bounded
real matrix, since the normalized columns have length one
and multiplication by each member of an integral basis of
$O$ is a fixed real linear map. For the finite index
$I=[\widehat O^r:B_f\widehat O^r]$ we have
\[
 |\det_\R B_\infty|/I=D(B)^{-1}
      =1/\big(D(g)\prod_i a_i^d\big)\ge V_n/2^n .
\]
Thus $I$ is bounded and the real determinant is bounded
away from zero. Cofactors bound the real inverse, while
$I B_f^{-1}$ is integral since $I$ kills the quotient.
A common multiple of the possible indices bounds the finite
denominators. Compact containment follows as in
Lemma~\ref{lem:compact157}.

\proofstep{An integral matrix of prescribed determinant}
Suppose $0<t_i\le1$ and $\max_i t_i\to0$ along a sequence.
Set $P=\prod_i t_i^{-1}$. Apply Lemma~\ref{lem:prime158}
with $u=1$ at $\log P$, obtaining $\pi\in O$ with
$d_{\log P}\pi\to1$ additively, $p\sim P^d$, and
$v_p(\iota\pi)=1$. Integrality follows from the finite
part of the construction. Put $l_i=\lceil t_i^{-1}\rceil$.
We construct an integral matrix $N$ with determinant $\pi$
and a unit cofactor such that $T(t)N$ lies in a fixed compact
set of adelic matrices.

Start with the upper bidiagonal matrix with diagonal $l_i$
and superdiagonal $-1$. Replace its first column by $z_i\in O$.
Expansion in that column gives
$\det N=\sum_{i=1}^r z_i\prod_{j>i}l_j$, since the preceding
superdiagonal entries cancel the cofactor sign. In particular
the last cofactor in this column is one. Starting with
$w_r=\pi$, for $i=r,\ldots,2$ choose $w_{i-1}\in O$ within
the covering radius of $O$ of $w_i/l_i$ at infinity and set
$z_i=w_i-l_i w_{i-1}$. Set $z_1=w_1$. Then $\det N=\pi$
and $\|z_i\|\ll l_i$ for $i\ge2$. Also
\[
 \|z_1\|\le\|\pi\|/(l_2\cdots l_r)+O_F(r)\ll l_1,
\]
by iterating the rounding errors and using $\|\pi\|\ll P$.
This includes $r=1$. Thus all scaled rows are bounded since
$t_i l_i\le2$, and all finite entries are integral. At the
chosen place the maximum absolute entry of $N^{-1}$ is
exactly $p$ by the unit cofactor.

After passing to a subsequence $T(t)N$ converges additively
to a matrix $Z$ with determinant one, since its determinant
is $d_{\log P}\pi$. All such limits belong to a fixed compact
subset $\mathcal Z$ of $G$: intersect the compact matrix bound
with determinant one and use the adjugate for the inverse.
No compactness of the inverses before passage to the limit
is needed.

\proofstep{The unrestricted upper bound}
Fix $\eta>0$. Choose $s_0$ sufficiently large that for every
$C\in\mathcal B\mathcal Z$,
\[
 m(CR_{s_0})\le b+\eta,\qquad
 \mu(CR_{s_0})<\mu_0(\eta).
\]
The first assertion is compact uniformity already proved.
For the second, $\mu(C)$ is bounded on this compact set by
\eqref{eq:cover157} and subsequence compactness, and scaling
multiplies it by $e^{-s_0}$.

Suppose a sequence with $\mu(g)\to0$ has $m(g)\ge b+3\eta$ throughout. Then
write $gM=B T(a)=R_{s_0}B T(t)$ with $t_i=e^{s_0}a_i$.
Discard finitely many terms so $t_i\le1$. Pass to a subsequence
with $B\to B_0$ in $G$ and $T(t)N\to Z$ as above. Then
$gM$ is bounded as matrices and $(gM)N\to A=R_{s_0}B_0 Z$
additively. Moreover
\[
 \frac{D(gM)}{D(A)p}
  =\frac{D(B)}{D(B_0)}\frac{P^d}{p}\longrightarrow1 ,
\]
since $D(Z)=1$ and $D$ is continuous in the group topology.
Thus \eqref{eq:mat158}--\eqref{eq:pole158} hold with exponent
one. A sequence suffices in Theorem~\ref{thm:local160}
by extending it constantly on successive unit intervals.
Consequently
\[
 \limsup m(g)=\limsup m(gM)\le m(A)+\eta\le b+2\eta,
\]
a contradiction. Since $\eta$ is arbitrary, the uniform
lower bound now gives the last assertion.
\end{proof}

\begin{corollary}\label{cor:common161}
Use two tests of this form, with possibly
different coefficient spaces and data,
and let $b_\pm$ be the limits so obtained.
For any $\epsilon>0$ and every sufficiently
large $X$, at every shaped stable pair
$g$ one has \eqref{eq:low149} for every
direction. There is a nonempty set open
on lines on which \eqref{eq:good149}
holds. This set contains an integral
nonzero direction. These conclusions
are simultaneous across any family of
shifts for which the two tests are
individually unchanged.
For fixed tests one can choose $r$ independent such integral
directions, each with maximum absolute conjugate of its entries
at most
\[
 C\big(1+X^n/\epsilon^2\big)^{1/d}
\]
for a constant independent of $g,X,\epsilon$. The threshold
in $X$ may depend on $\epsilon$.
\end{corollary}
\begin{proof}
Apply the theorem at tolerance
$\epsilon/2$ to each test and use the
line argument of \S\ref{sec:jet149}.
For the quantitative assertion use the finitely many
$\Theta$ of Lemma~\ref{lem:compact157}. For each, fix an
$F$-basis of integral rows satisfying
$\alpha\Theta=\vartheta\alpha$ by clearing denominators.
Its images under $\alpha\mapsto\alpha\kappa_\Theta$ give
a basis of the field-coordinate directions, also after
scalar extension. Varying any one coefficient still makes
each root affine, so the coordinate-line bound in
Lemma~\ref{lem:continuity159} applies in this basis.

For either test its $B_h$ there, with $h$ as in
\eqref{eq:coordinates157}, is $O(X^n)$ uniformly.
Indeed $\mu(h)\le1$ for large $X$, so \eqref{eq:count157}
bounds each support size by $O(D(h))$. Each $a_\sigma$
is a fixed positive multiple of $D(h)$ and every product
$a_\sigma\psi_\sigma(h,x)$ is bounded by compact support
and continuity. Thus the first sum defining $B_h$ is
bounded and the second is $O(D(h))$, with $D(h)\le2X^n$.

Use as coefficient grid all elements of $O$ with coordinates
in $\{0,\ldots,T-1\}$ in one fixed integral basis. Its
$T^d$ elements are distinct and all their conjugates are
$O_F(T)$. The grid argument uses only distinctness for
the probability estimates. Here integrality follows directly
from the chosen rows. Take the least positive integer $T$
with
\[
 T^d>1+4r^2(B_{h,+}+B_{h,-})/\epsilon^2 .
\]
At each selection the two bad events at tolerance
$\epsilon/2$ and membership in the preceding span have
total probability less than one. This gives the required
independent rows with the asserted bound, since the finitely
many fixed bases have bounded conjugates. No bound uniform
in the choice of tests is claimed.
\end{proof}

For example, if the two tests are given
by intersection with the domain and
kernel of a common coefficient relation
as in \S\ref{sec:loc156}, a bounded
normalized coefficient height implies
\eqref{eq:height159} for both subspaces.
Indeed for a relation $\mathcal R\subseteq U\oplus V$,
\[
 K_0\oplus0=\mathcal R\cap(U\oplus0),\qquad
 D\oplus V=\mathcal R+(0\oplus V).
\]
Apply the height inequality
of Proposition~\ref{prop:det142},
discarding its nonnegative loss terms.
If the normalized heights tend to zero,
Theorem~\ref{thm:finite143} shows that
multiplying every width by a common
positive scalar leaves both tests
unchanged at every fixed point.
No simultaneous realization of all
real shifts at all the reductions is
needed for this assertion.

\begin{corollary}\label{cor:origin161}
Suppose $\mathcal Q_Z$ contains every
shaped point of level $7$ at $Z$ for
these tests, and the ideal associated
to a point is independent of the choice
of the scale in its shape conditions.
For all sufficiently large $Y$ there is
a point $y_Y$ which belongs to
$\mathcal Q_Z$ simultaneously for
$Y/2\le Z^n\le Y$.
In particular $B_Y=I(y_Y)$ solves the
index zero requirement in \eqref{eq:first147}
throughout the first interval.
\end{corollary}
\begin{proof}
Take $g_\infty=Y^{-1/n} I_n$, $g_f=I_n$,
so $\Theta=T_0$ in \S\ref{sec:lattice152}.
The density is $Y$, with
\[
 Z^n\le Y\le2Z^n,\qquad
 Y^{1/n}\le 2^{1/n} Z\le S Z.
\]
Choose an integral nonzero direction of
level $2$ by Corollary~\ref{cor:common161}
at $Y^{1/n}$. The tests are properties
of this point and hence the same at
each admissible scale.

For the first interval, $x=\log(X^n)$ gives
$Z_{\mathfrak p}^n=pX^n\in[Ye^{-\omega_1},Y)$,
which lies in $[Y/2,Y]$ since $\omega_1\le1/2$.
Thus the same point works before the prime is selected.
By the assumed scale independence of the ideal,
$I_{Z_{\mathfrak p}}(y_Y)=I_{Y^{1/n}}(y_Y)$.
This is the value we choose for $B_Y$.
\end{proof}

The independence of the ideal is a separate hypothesis.
For example, in the algebra $K\times K$ over a field $K$,
with normalized dimension, the two coordinate ideals both
have rank $1/2$ and both have zero intersection with the
diagonal subspace, yet they are distinct. Agreement of
these scalar data alone would not identify the values.
In the construction above $Z$ merely tests membership in
a shape range. A change of the internal polynomial widths
is a different operation.

This solves the specified membership
condition for a family of our choosing.
The family used in Theorem~\ref{thm:shift147}
must also have the required height and
satisfy the comparison with $B'_Y$.
The corollary imposes neither property.
Likewise the common constants in
Corollary~\ref{cor:common161} are the
limits of the actual test infima. To
use other prescribed constants one must
identify them with these limits.

\paperpart{The field model and geometric progressions}\label{part:field}

\section{Short directions and truncated valuation rings}\label{sec:grp42}

\sectionopening{In this section, we replace the directions of a tuple by short integral directions and bound the heights of the resulting subspaces. Subsection~\ref{sec:planes162} constructs many hyperplanes with small integral bases and uses them to find short integral points (Theorem~\ref{thm:choose162}). Subsection~\ref{sec:short163} applies this to the directions of a tuple (Proposition~\ref{prop:short163}, Corollary~\ref{cor:tuple163}). Subsection~\ref{sec:basis164} introduces an integral change of polynomial basis, and Subsection~\ref{sec:jet165} uses it to bound heights at the short directions without a term of order $\log X$ (Theorem~\ref{thm:jet165}, Proposition~\ref{prop:slots165}). Subsection~\ref{sec:scalar166} explains when the two scalar tests give the same limiting corank at every precision (Proposition~\ref{prop:rho166}). Subsection~\ref{sec:chain167} develops specialization estimates over a truncated valuation ring (Proposition~\ref{prop:loss167}, Lemma~\ref{lem:present167}) for the part of the tuple argument after reduction at a prime.}

\subsection{Many hyperplanes with small integral bases}
\label{sec:planes162}

\sectionopening{In this subsection, we choose directions with quantitative control on their sizes, as needed to estimate a tuple of intersections. Lemma~\ref{lem:planes162} gives many hyperplanes with small integral bases, and Theorem~\ref{thm:choose162} uses them to find a short integral point in a nested family of sets. Both are applied in Subsection~\ref{sec:short163}.}

Such a choice is stronger than choosing integral
directions in Corollary~\ref{cor:common161}.
We give an elementary construction using
a degree-one prime as an auxiliary modulus.
The tight exponent in the next lemma
will cancel a power of the scale in a
subsequent norm bound.

For $z\in F$ put
\[
              |z|_*=\max_{\sigma:F\to\C}|\sigma z|
\]
and use the maximum over the entries
for vectors and matrices. This maximum
over all conjugates is sometimes called
the house. Write $O=\mathcal O_F$ and
$d=[F:\Q]$.

\begin{lemma}\label{lem:planes162}
For every integer $l\ge1$ there is a
constant $C=C(F,l)$ such that for each
real $\nu\ge1$ there are more than $2\nu$
distinct linear hyperplanes of $F^{l+1}$
of the form
\begin{equation}\label{eq:plane162}
               v_0=\sum_{j=1}^l y_j v_j ,
                   \qquad y\in F^l .
\end{equation}
Each has a basis of integral vectors of
house at most $C\nu^{1/(d l(l+1))}$.
Here the basis is over $F$. The exponent is optimal for
this count. Moreover, for any extension $E/F$ and any list
of at most $\nu^{1/l}$ nonzero vectors in $E^{l+1}$, all
the hyperplanes can be chosen to avoid the entire list
after extension to $E$.
\end{lemma}
\begin{proof}
\proofstep{The prime $q$}
Put $N=d(l+1)$ and choose an integral
basis of $O$ over $\mathbb Z$. An
element with all coordinates bounded
by $T$ in absolute value has house at
most $C_0 T$ for a fixed $C_0\ge1$
by the triangle inequality. We use
coordinates $(b,a)$ in $O\times O^l$,
with $a$ a row, hence $N$ integer
coordinates.

Take $A>\max(8,2\cdot3^N,C_0^d)$ and put $B=2A N^{N/2}$.
Set $T=C_1\nu^{1/(Nl)}$ with $C_1\ge1$
sufficiently large depending just on
these choices, $F,l$. By
Proposition~\ref{prop:prime133} there
is a rational prime $q$ in
$[AT^N,2AT^N]$ with a degree-one
reduction $O\to\mathbb F_q$. Indeed the
difference of the two weighted counts
is positive for every sufficiently
large $T$. Use a bar for this reduction.
If $0\ne u\in O$ reduces to zero, then $q\mid N_{F/\Q}(u)$,
since its integral multiplication matrix induces zero on the
one-dimensional quotient. But for nonzero $u$ with all integral
basis coordinates bounded by $T$ in absolute value,
\[
 0<|N_{F/\Q}(u)|\le |u|_*^d\le (C_0T)^d<q.
\]
Thus $\bar u\ne0$.

\proofstep{Exclusions}
For each nonzero $(b,a)$ with the
$N$ coordinates so bounded, exclude the
$x\in\mathbb F_q^l$ for which
$\bar b-\bar a x=0$, viewing $x$ as
a column. There are at most $(3T)^N<q/2$ conditions,
each excluding at most $q^{l-1}$ elements.

For a prescribed nonzero vector over $E$, apply an $F$-linear
functional on the span of its coordinates taking one nonzero
coordinate to $1$. A hyperplane over $F$ containing the
vector would contain the resulting nonzero vector over $F$.
Scale the latter by the inverse of an entry of least valuation
at the chosen prime. Its coordinates are now locally integral
and some coordinate is a unit. Exclude also the $x$ satisfying
the corresponding reduced equation $\bar v_0=\sum_j x_j\bar v_j$.
This requires at most $q^{l-1}$ choices per vector, even if the
equation is inconsistent. Since $q\ge A\nu^{1/l}$, the number
remaining is greater than
\[
 q^l(1-1/2-1/A)>2\nu .
\]

\proofstep{Short vectors in the congruence lattice}
For a remaining $x$ take the kernel in $\mathbb Z^N$ of
$(b,a)\mapsto\bar b-\bar a x$. It has index $q$ by
surjectivity in $b$, and the Euclidean norm satisfies $\|\xi\|_2>T$ for every nonzero $\xi$
in it, by the first exclusions.
Choose successively shortest vectors outside the preceding
real span, with lengths $\lambda_1\le\cdots\le\lambda_N$.
In adapted orthonormal coordinates the open box
$|z_i|<\lambda_i/\sqrt N$ contains no nonzero lattice vector:
a vector with last nonzero coordinate $j$ would have length
less than $\lambda_j$. The box with half these widths has
disjoint lattice translates, since its difference set lies in
the original box. Summing their volumes inside a fundamental
domain gives
\[
 N^{-N/2}\prod_i\lambda_i\le q,\qquad
 \lambda_N\le N^{N/2}q/T^{N-1}\le BT .
\]
Thus the chosen vectors span $F^{l+1}$ over $\Q$ in the
integral coordinates, by a nonzero integer determinant.

\proofstep{The hyperplanes}
In particular the tails $a$ span $F^l$
over $F$. Choose $l$ of these vectors with
$F$-independent tails, writing $P$ for
their matrix of tails and $b'$ for the
column of first entries. Each entry has
house at most $C_0BT$. Further
\[
   0<|N_{F/\Q}(\det P)|
             \le \big(l!(C_0 BT)^l\big)^d <q
\]
by taking $C_1$ large since $ld<N$.
Thus $y=P^{-1}b'$ is integral at this
place and reduces to $x$ since
$\bar P x=\overline{b'}$.
Distinct $x$ give distinct $y$ and
hence distinct hyperplanes. The chosen
rows $(b'_i,P_{i,\cdot})$ form the
promised basis of \eqref{eq:plane162}.
The extra exclusions apply because $y$ is locally integral
with the specified reduction.

Finally, for $H\ge1$,
\[
 \#\{\gamma\in O:|\gamma|_*\le H\}=O_F(H^d),
\]
since the inverse of the real coordinate isomorphism
from an integral basis bounds all integer coordinates by
$O_F(H)$. Thus at most $O_{F,l}(H^{dl(l+1)})$ ordered
arrays of $l$ integral rows of length $l+1$ have this bound.
Each independent array spans just one hyperplane, proving
optimality of the exponent.
\end{proof}

\begin{theorem}\label{thm:choose162}
Let $r\ge1$, let $E$ be a field
containing $F$, and let
\[
         \mathcal G_0\subseteq\mathcal G_1
            \subseteq\cdots\subseteq\mathcal G_r
                                    \subseteq E^r
\]
satisfy $c\mathcal G_j\subseteq\mathcal G_j$ for all
$c\in E^\times$ and $0\le j\le r$, with
$\mathcal G_0\ne\varnothing$. Suppose that $\nu\ge1$ and
\[
 \#\{c\in E:v+c\beta\notin\mathcal G_{j+1}\}\le\nu
 \qquad(0\le j<r,\ v\in\mathcal G_j,\ \beta\in E^r).
\]
Given at most $\nu$ proper linear
hyperplanes to avoid in $E^r$, there
is a nonzero point in $\mathcal G_r$
off them all with coordinates in $O$
and house at most
\begin{equation}\label{eq:target162}
                    C(F,r)\nu^{(r-1)/(dr)}.
\end{equation}
For $r\ge2$ the conclusion already holds in $\mathcal G_{r-1}$.
One may obtain $r$ independent points with the same bound
after enlarging the constant. The exponent cannot be decreased
even if all $\mathcal G_j=E^r$.
\end{theorem}
\begin{proof}
We first prove the following induction statement. Starting with
any nonzero $v\in\mathcal G_0$ in dimension $r$, one can
reach the desired point in $\mathcal G_{r-1}$ using only
the first $r-1$ step conditions. No avoidance by $v$ is
required. For $r=1$ use scalar invariance to take $1$,
since every proper linear hyperplane is zero.

For $r\ge2$ put $l=r-1$. Use Lemma~\ref{lem:planes162}
with the single vector $v$ to obtain a finite family of
more than $2\nu$ hyperplanes avoiding $v$ over $E$.
Choose a line $v+c\beta$ meeting them at distinct parameters,
missing zero and with $\beta$ outside every forbidden hyperplane.
Indeed each defining linear form $u$ gives the parameter
$c_u=-u(v)/u(\beta)$. Require $u(\beta)\ne0$ and for
distinct $u,u'$ require
\[
          u(v)u'(\beta)-u'(v)u(\beta)\ne0 .
\]
These are finitely many nonzero linear
conditions, as the forms are pairwise
nonproportional and none vanishes at $v$.
Include the forbidden forms and one nonzero linear form
annihilating $v$ among the forms required to be nonzero on
$\beta$. The product is a nonzero polynomial and hence is
nonzero somewhere over the infinite field $E$, by induction
on the variables. At most $\nu$ of the parameters fail the
step condition and at most $\nu$ hit a forbidden hyperplane,
since $\beta$ lies outside each one. This remains valid if
$v$ itself lies on several forbidden hyperplanes.
We obtain a nonzero point of $\mathcal G_1$ on a chosen
hyperplane off all the forbidden ones. In particular each
forbidden form restricts nontrivially to the chosen hyperplane.

Use the $l$ integral basis vectors
of that hyperplane to pull the
sets $\mathcal G_1,\ldots,\mathcal G_{r-1}$ back to $E^l$. The
step property follows by mapping
lines forward. Induction for $l-1$
more steps gives a nonzero integral
coefficient vector of house at most
$C(F,l)\nu^{(l-1)/(dl)}$ avoiding
all restricted hyperplanes. Its image
is integral, and in bounding the
house we incur a factor at most
$l C(F,l)'\nu^{1/(dl(l+1))}$ by
Lemma~\ref{lem:planes162}. The exponent
adds correctly since
\[
          \frac{l-1}{dl}+\frac{1}{dl(l+1)}
                         =\frac{l}{d(l+1)} .
\]
Absorb the fixed factor into $C(F,r)$.

If the only starting point is zero, the first step applied
to every direction and scalar invariance give
$\mathcal G_1=E^r$. For $r\ge2$ apply the just-proved
statement to the constant chain $E^r$ and use nesting.
For $r=1$ take $1\in\mathcal G_1$. To obtain independent
points repeat the result with parameter $\nu+1$, adjoining
one hyperplane containing the span of all previously chosen
points whenever that span is proper. Since $\nu+1\le2\nu$,
the change is absorbed in the constant.

\proofstep{Optimality}
For $r=1$ every nonzero algebraic integer has house at least
one by its norm. Suppose $r\ge2$ and fix an integral basis.
For an integer $T\ge1$ take all nonzero rows $a\in O^r$
whose integral coordinates are at most $T$ in absolute value.
Their kernels give at most $(2T+1)^{dr}$ forbidden hyperplanes.
For any $x\in O^r$ of house at most $H\ge1$, consider $a x$
with each of the $dr$ coordinates of $a$ now in $[0,T]$.
The products have house $O_{F,r}(TH)$ and hence take at most
$C_2(TH)^d$ values by the coordinate bound in the proof of
Lemma~\ref{lem:planes162}. Take $H=cT^{r-1}$ with
$C_2c^d<1$ and $T$ sufficiently large. Then there are fewer
values than the $(T+1)^{dr}$ rows. The difference of two
distinct rows with the same product annihilates $x$ and
belongs to the original list. Thus every such $x$ is covered.
Taking $\nu=(2T+1)^{dr}$ proves the claimed lower bound on
the exponent.
\end{proof}

\subsection{Short replacements in a tuple}
\label{sec:short163}

\sectionopening{In this subsection, we replace each direction of a tuple at a shaped point by an integral direction of small house, losing little in the intersection estimate (Proposition~\ref{prop:short163} and Corollary~\ref{cor:tuple163}). The proof combines Theorem~\ref{thm:slide150} with Theorem~\ref{thm:choose162}. The parameters are fixed uniformly in \eqref{eq:pars163}, and the separation of the nodes obtained here is used in Subsection~\ref{sec:jet165}.}

Let the notation of \S\ref{sec:slide150}
apply to directions at a fixed shaped
point $g$ of scale $X$. Write $r=n/d$,
and use coordinates in a basis
$B_1,\ldots,B_r$ of integral directions
of uniformly bounded house. This is
possible by Lemma~\ref{lem:compact157}
by choosing one such basis for each
of the finitely many $\Theta$ and taking
the largest house of their entries. Extend the space of
directions to $\overline{\Q}$. For any
nonzero rational column $t$ the condition
$\alpha t=0$ is a proper hyperplane
in this space, since an $F$-linear
functional on $F^r$ can be chosen
nonzero on the corresponding vector.

\subsubsection{Multiplication by scalars}
Suppose the two tests are invariant under
multiplying a direction by a nonzero
scalar, and that at levels in use each
factor has corank at most $\lambda$.
We will allow the following error in
the ideals associated with proportional
directions:
\begin{equation}\label{eq:scalar163}
             \Delta(I(\alpha),I(c\alpha))
                    \le2\epsilon U\qquad(c\ne0).
\end{equation}
Here $U=k\lambda^{k-1}$ for $k$ tensor
positions, as in \S\ref{sec:slide150}.
In the polynomial model the root change
$z\mapsto cz$ is effected by the
substitution $P(T)\mapsto P(T/c)$,
which preserves the degree cutoff.
The substitutions can be made in every
polynomial coordinate at once and act
on all summands using that coordinate.

They fix coefficient tests extended by
the full polynomial factors. This proves
invariance of \eqref{eq:least159}.
If the relation and both actual values
are on the auxiliary space as in
\S\ref{sec:loc156} in a common realization
for these two directions, the distance
of either actual value to the transformed
relation image is at most $\epsilon$.
This follows for the first value by
applying the substitution and for the
second by its own approximation.
The triangle inequality gives
$2\epsilon$ per position, and
Lemma~\ref{lem:many137} with the identity
reduction gives \eqref{eq:scalar163} in
independent positions. Exact invariance
of the values also suffices.

\begin{proposition}\label{prop:short163}
Assume the scalar properties above and put $m_0=\max(1,r-1)$.
Suppose Theorem~\ref{thm:slide150} applies
with the same data along every line
through a point of level at most
$2+5(m_0-1)$, with $s\ge2+5m_0$ and
with $\bar H$ bounded by a fixed $H_*$.
Assume all the levels here are defined
by the two tests at the point, and
that the theorem applies with every
fixed testing ideal $P$ in use.
For $Z\ge X\ge1$, $K\ge1$ put
\[
       \mathcal T=\{t\in\mathbb Z^n:
                          0<\|t\|_\infty\le4KZ\}.
\]
Let $\nu_0\ge\max(1,\#\mathcal T,3H_*/(h\theta))$,
using $h,\theta$ of \S\ref{sec:slide150}.
For every direction $\alpha$ of level
$2$ and every such $P$ there exists
an integral nonzero direction $\beta$
at $g$ of level $2+5m_0$ with
\begin{align}
     |\beta|_* &\le C\nu_0^{(r-1)/n},
                &\beta t &\ne0\quad(t\in\mathcal T),\label{eq:house163}\\
   \partial(P,I(\alpha))
       &\le\partial(P,I(\beta))+C_r\epsilon U,
                & C_r&=14m_0+5\binom{m_0}{2}+2 .
                                   \label{eq:cost163}
\end{align}
Here $C$ depends only on the original
field action and the shape constant.
Under the respective stronger hypotheses of
Theorem~\ref{thm:slide150} the coefficient $14$ can be
replaced by $13$ or $11$. The final $2$ can be omitted
for exactly invariant ideals. When $r=1$ and $\alpha\ne0$
one may use $m_0=0$ in the conclusion.
\end{proposition}
\begin{proof}
Write $c_*=14$ in general, and $13$ or $11$ in the
two stronger cases. Put $D_j=c_*j+5\binom j2$.
For $0\le j\le m_0$ let $\mathcal G_j$
consist of the coordinate vectors $v$
such that for some nonzero scalar $c$,
$\alpha'=c\sum_i v_i B_i$ has level $2+5j$
and satisfies
\[
   \partial(P,I(\alpha))\le
      \partial(P,I(\alpha'))+D_j\epsilon U .
\]
Membership is invariant under multiplying
$v$ by a nonzero scalar. These sets are
nested and the initial one contains
the coordinates of $\alpha$. For the
step from $j$ to $j+1$, apply
Theorem~\ref{thm:slide150} at a direction
$\alpha'$ as in the definition of $\mathcal G_j$,
using the direction of the proposed
line multiplied by the same scalar $c$. At most $\nu_0$
parameters can fail, since otherwise
one could choose a finite set of more
than $\nu_0$ failures, contradicting
\eqref{eq:slide150}. The bound for
$\partial$ uses $D_{j+1}-D_j=c_*+5j$, since the
starting level is $2+5j$. Only $j<m_0$ is used. The
parameter bound counts failures for the same base ideals
on every finite sample, even when auxiliary data vary.

For $r\ge2$ use the $r-1$ step induction in the proof of
Theorem~\ref{thm:choose162} with forbidden hyperplanes from
$\mathcal T$. If $\mathcal G_0$ contains only zero,
$\mathcal G_1$ is the entire space by the first step and
scalar invariance, so the constant-chain argument applies.
For $r=1$ every forbidden hyperplane is zero. Use the vector
$1$ already in $\mathcal G_0$ if $\alpha\ne0$, and otherwise
in $\mathcal G_1$ by the same first-step argument.
Taking the resulting
linear combination of the $B_i$ gives
$\beta$, with \eqref{eq:house163}
by boundedness of the basis and
$dr=n$. Change from the corresponding
direction $\alpha'$ to $\beta$ itself using \eqref{eq:scalar163}
only once. Indeed the directed triangle inequality gives
\[
 \partial(P,I(\alpha'))\le \partial(P,I(\beta))
                          +\partial(I(\beta),I(\alpha')).
\]
The last term is bounded by the symmetric distance in
\eqref{eq:scalar163}. The level is unchanged by rescaling
and no earlier choice required an estimate between
proportional ideals. This proves \eqref{eq:cost163}.
\end{proof}

\begin{corollary}\label{cor:tuple163}
Suppose the preceding hypotheses hold
for a tuple of $\Lambda$ points
$(g_j,\alpha_j)$ at the same scale $X$
and level $2$, with uniform constants.
If the allowed testing ideals include
the intersections of the other members
at intermediate stages, the directions
may be changed to $\beta_j$ as above so
that
\begin{equation}\label{eq:tuple163}
  1-r\Big(\bigcap_j I(\alpha_j)\Big)
    \le 1-r\Big(\bigcap_j I(\beta_j)\Big)
                       +\Lambda C_r\epsilon U .
\end{equation}
One may also intersect both sides inside the ranks with
a fixed ideal $Q$ if the corresponding tests are allowed.
Only one order of replacement is required.
\end{corollary}
\begin{proof}
Take $Q$ to be the full module for \eqref{eq:tuple163}.
At step $j$ use exactly the testing ideal
\[
 P_j=Q\cap\bigcap_{i<j} I(\beta_i)
            \cap\bigcap_{i>j} I(\alpha_i).
\]
This is fixed before choosing $\beta_j$. It can depend on the
earlier choices. In particular, availability of tests against
only the original tuple would not justify the iteration.
Write $b_j$ for the corank of the intersection including $Q$
after $j$ replacements. Since
$1-r(P_j\cap I)=1-r(P_j)+\partial(P_j,I)$, we have
\[
 b_{j-1}-b_j=\partial(P_j,I(\alpha_j))
             -\partial(P_j,I(\beta_j))\le C_r\epsilon U .
\]
Sum over $j$, with the empty intersection taken to be the
full module. The same argument adds the individual errors
when they differ. It chooses the tuple for the given $Q$
and does not assert simultaneous validity for all $Q$.
\end{proof}

\subsubsection{Uniformity in the power parameter}
Take $m\ge2$, $E\ge1$, $Z=EX$ and
$1\le t_i\le E^n$. For fixed $a_0>0$
use
\begin{equation}\label{eq:pars163}
 \epsilon=m^{-a_0},\quad w=m^{6a_0},\quad
 h=\epsilon/w,\quad \theta=h/(2K^2),\quad
 b_0=14a_0+2,\qquad \nu_0=m^{b_0}Z^n .
\end{equation}
Suppose $H_i\le K^2 X^n t_i$ with
fixed $K\ge1$, as in
\S\ref{sec:pheight151}. Then
$3H_*/(h\theta)\le6K^4 Z^n m^{14a_0}$
for $H_*=K^2 Z^n$, while
$\#\mathcal T\le(8K+1)^n Z^n$.
Thus \eqref{eq:pars163} works for all
sufficiently large $m$ independently
of $X,E$.

Moreover, setting
$A=m^{b_0/d}$, \eqref{eq:house163} gives
\[
      |\beta|_*\le C m^{b_0(r-1)/n} Z^{r-1}
                       \le A Z^{r-1}
\]
for large $m$, since the exponent
difference is $b_0/n>0$.
For every $t\in\mathcal T$,
\begin{equation}\label{eq:norm163}
     0<|N_{F/\Q}(\beta t)|
          \le (4nK A Z^r)^d=(4nK)^d m^{b_0}Z^n .
\end{equation}
In particular, for every rational prime
$q>(4nK)^d m^{b_0}Z^n$, every degree-one reduction
$O\to\mathbb F_q$ and every direction $\beta$ chosen above,
$\overline{\beta t}\ne0$ for all $t\in\mathcal T$. Differences
of distinct integral columns in the
cube of radius $2KZ$ belong to
$\mathcal T$, so the corresponding
nodes are pairwise distinct there
after reduction. This conclusion is
simultaneous for the entire tuple.
For example $a_0=10$ gives $b_0=142$.
There is no restriction here on
$\Lambda$ and no union bound over
$\Lambda$ exceptional sets of primes.

\paragraph{A smaller sufficient residue size.}
The spare powers of $m$ used to simplify \eqref{eq:norm163}
are avoidable for separation alone. In the same construction
take
\[
 C_0=\max\{1,6K^4,(8K+1)^n\},\qquad
 \nu_0'=C_0 m^{14a_0}Z^n .
\]
This meets all three lower bounds in
Proposition~\ref{prop:short163} for $m\ge2$. Thus, with
$C'=C C_0^{(r-1)/n}$, each chosen direction $\beta$ satisfies
\[
 |\beta|_*\le C' m^{14a_0(r-1)/n}Z^{r-1},\qquad
 |N_{F/\Q}(\beta t)|\le
 (4nKC')^d m^{14a_0(1-1/r)} Z^n
 \quad(t\in\mathcal T).
\]
Here the exponent follows from $dr=n$. For any prime ideal
$\mathfrak p$ where $\beta t$ vanishes, its residue size
divides the nonzero absolute norm, since $O/(\beta t)$
surjects onto $O/\mathfrak p$. Hence residue size strictly
above this last bound suffices, also at higher residue degree.
This asserts separation of the nodes of each single direction
$\beta$, allowing coincidences between the nodes of different
directions. The same choice still satisfies the
looser estimates above for large $m$.

The power of $Z$ cannot be decreased for injectivity into a
single residue field on the whole cube. Its
$(2\lfloor2KZ\rfloor+1)^n$ columns require at least that many
distinct residues. This observation makes no optimality claim
about the power of $m$ or about other requirements on the prime.

\subsection{An integral change of polynomial basis}
\label{sec:basis164}

\sectionopening{In this subsection, we construct the polynomial basis \eqref{eq:basis164}, using a uniform count in residue classes (Lemma~\ref{lem:counts164}) and a common denominator for the jets (Lemma~\ref{lem:jets164}). The resulting integrality and the bound \eqref{eq:jetbound164} are used for the heights in Subsection~\ref{sec:jet165}.}

A height estimate using monomials directly
at the short directions would still have
a term of order $\log X$ in the normalized
height. The following construction removes
it. The change is invertible over the
local integer rings at all sufficiently
large primes, with an explicit threshold.
The degree of each basis vector is
unchanged.

\subsubsection{Uniform counts in a residue class}
Fix the integral basis of $O$ and use
its real coordinate space $\R^d$ with
the maximum norm. For an integer $L\ge1$
write $\mathcal B_L$ for the cube of
elements of $O$ with all coordinates in
$\{0,\ldots,L-1\}$. Put $B=L^d$.
At a finite place $v$ use the integer
valuation $\ord_v$, normalized by
$\ord_v(\varpi_v)=1$ for a uniformizer,
and let $q_v$ be the size of the residue
field. We use the convention
$\ord_v(0)=+\infty$. By
\S\ref{sec:adl157} the subgroup of
elements of $O$ of order at least
$j\ge1$ has index $Q=q_v^j$.
Indeed reduction from $O$ onto the
finite local quotient is surjective
by density, and each successive layer
has $q_v$ elements. Every nonzero
element of this subgroup has absolute
field norm divisible by $Q$, by the
determinant formula at that place.

\begin{lemma}\label{lem:counts164}
Uniformly over all such $v,j$ and all
$z\in O$,
\begin{equation}\label{eq:counts164}
 \left|\#\{a\in\mathcal B_L:\ord_v(z-a)\ge j\}
                                      -B/Q\right|
       \le C_F\left(1+(B/Q)^{1-1/d}\right).
\end{equation}
The same bound holds for any coset of any nonzero ideal
$I\subseteq O$ of index $Q$ and any translate of the
half-open cube of side $L$. For $d>1$ the power
$1-1/d$ cannot be decreased in this generality. When $Q>(H_0L)^d$, where
$H_0$ bounds the house by $H_0$ times the maximum absolute
basis coordinate, every such cube contains at most one
point of the coset.
\end{lemma}
\begin{proof}
Every nonzero ideal contains $u_0O$ for some $u_0\ne0$,
so its index is finite by the nonzero determinant of
multiplication by $u_0$. The original congruence condition
is membership in the translate by $z$ of such an ideal.
The index $Q$ gives a nonzero element
$u$ of the subgroup with coordinates
of absolute value at most
$\lceil Q^{1/d}\rceil$ by taking the
difference of two points of equal
residue in $\mathcal B_{\lceil Q^{1/d}\rceil+1}$.
Multiply $u$ by the $d$ fixed basis
elements of $O$. The products are
independent over $\Q$, remain in the
subgroup and have coordinates
$O_F(Q^{1/d})$ since multiplication
by each fixed element is linear.
Thus the covering radius of the
subgroup in the Euclidean coordinate
norm is $O_F(Q^{1/d})$, by the
parallelepiped of those products.
Use the nearest-point cells of this
lattice, translated to the given
coset. Their volumes are $Q$ and their
maximum radii are at most
$R=C Q^{1/d}$, as in
\eqref{eq:count157}. For the number $m$ of points of
this coset in a translated half-open box of positive
side lengths $L_1,\ldots,L_d$, we have
\[
 \prod_i(L_i-2R)_+\le mQ\le\prod_i(L_i+2R).
\]
Indeed almost every point of the inner box has a nearest
coset point inside the original box, while the cells about
the counted points lie in the outer box. For equal sides
put $t=L/Q^{1/d}$. The error from $t^d$ is bounded by
$(t+2C)^d-t^d$, since the positive-part $d$-th power
is convex. The binomial expansion is $O_F(1+t^{d-1})$,
including $t<1$. This proves \eqref{eq:counts164}.
In degree one the count is either $\lfloor L/Q\rfloor$
or $\lceil L/Q\rceil$, by partitioning the interval into
periods of length $Q$ and a remainder.

If two distinct points in the box of side $L$ belong to
the same coset, their difference $u$ has coordinates of
absolute value less than $L$. Since $uO\subseteq I$,
\[
 Q\le[O:uO]=|N_{F/\Q}(u)|<(H_0L)^d.
\]
This proves the small-box assertion. For sharpness take
$I=2O$ and odd $L$. Its zero coset contains exactly
$((L+1)/2)^d$ points of $\mathcal B_L$, exceeding the
mean $(L/2)^d$ by at least $d L^{d-1}/2^d$.
For $d=1$ the discrepancy is exactly $1/2$, so no
uniform decay to zero is possible in that case.
\end{proof}

\subsubsection{A common denominator for the jets}
Choose an integer $H_0\ge1$ such that
$|a|_*\le H_0L$ on $\mathcal B_L$,
and put
\[
       z_0=3H_0L,\quad R=2H_0L,\quad
       Y=(4H_0L)^d,\quad
       \Lambda=\operatorname{lcm}(1,\ldots,Y),
               \qquad P(T)=\prod_{a\in\mathcal B_L}(T-a).
\]
Thus $R\le|\sigma(z_0-a)|\le 2R$
for every complex embedding $\sigma$.
In particular $|N_{F/\Q}(z_0-a)|\le Y$ for every
$a\in\mathcal B_L$ with $z_0\ne a$.

\begin{lemma}\label{lem:jets164}
There exists $c\in F^\times$ such that
\begin{equation}\label{eq:jets164}
  cP(z+\Lambda T)\in O[T]\quad(z\in O),
       \qquad |c|_*\le(C_F/R)^B,
       \qquad \log\Lambda\le C_F B .
\end{equation}
At all finite places above rational
primes $p>Y$ both $c$ and $\Lambda$
are units.
\end{lemma}
\begin{proof}
For each rational prime power $Q=p^j\le Y$
with $j\ge1$ let
\[
        E(Q)=\left\lceil 2C_F
                 \left(1+(B/Q)^{1-1/d}\right)
            \right\rceil,\qquad
        S=\prod_{p^j\le Y}p^{E(p^j)},
\]
using the constant of
Lemma~\ref{lem:counts164}.
We have $\sum_{p^j\le y}\log p\ll y$
for $y\ge1$. Indeed for each integer $n\ge1$,
\[
 \sum_{n<p^j\le2n}\log p\le\log\binom{2n}{n}\le2n\log2 .
\]
Counting multiples in the factorials gives exponent
$\sum_{j\ge1}(\lfloor2n/p^j\rfloor-2\lfloor n/p^j\rfloor)$
at $p$, with all terms nonnegative and each indicated power
contributing one. Sum on dyadic intervals up to the first
power of two at least $y$.
Thus $\log\Lambda\ll_F B$. On the intervals
$Y/2^{i+1}<Q\le Y/2^i$ the contribution to $\log S$
is $O_F(B2^{-i/d})$, so
\[
 \log S\ll_F B\sum_{i\ge0}2^{-i/d}\ll_F B .
\]
Take
\[
                            c=S/P(z_0).
\]
The bounds at infinity follow from
$|\sigma P(z_0)|\ge R^B$.
All possible prime divisors of the
numerator or denominator lie above
rational primes at most $Y$.

To check integrality at $v$ above $p$,
write $q_v=p^f$ and
$J=\lfloor\log Y/\log q_v\rfloor$.
The order of $P(z_0)$ is exactly
\[
             \sum_{j=1}^{J}
                 \#\{a\in\mathcal B_L:\ord_v(z_0-a)\ge j\},
\]
since higher powers would exceed the
absolute norm bound. Writing $e_v=\ord_v(p)$, we have
\[
 l_v=\ord_v(\Lambda)=e_v\lfloor\log Y/\log p\rfloor\ge J,
 \qquad
 \ord_v(S)=e_v\sum_{p^i\le Y,\ i\ge1} E(p^i).
\]
In particular
each coefficient of $P(z+\Lambda T)$
has order at least
\[
      \sum_{a\in\mathcal B_L}\min(\ord_v(z-a),J)
        =\sum_{j=1}^{J}
                 \#\{a\in\mathcal B_L:\ord_v(z-a)\ge j\}.
\]
By \eqref{eq:counts164} the difference
between the two sums is at most
$\sum_{j=1}^J E(q_v^j)\le\ord_v(S)$,
since $q_v^j=p^{fj}$ and $\ord_v(p)\ge1$.
Thus multiplication by $c$ gives
integrality at every place. This implies
integrality in $O$ by the integral basis
description of \S\ref{sec:adl157}.
\end{proof}

\paragraph{The least integer correction.}
For this fixed $\Lambda$ one can replace $S$ by the least
positive integer $S_0$ making $S_0P(z+\Lambda T)/P(z_0)$
integral for every $z\in O$. Explicitly put
\[
 m_v=\min_{z\in O}\sum_{a\in\mathcal B_L}
                       \min(\ord_v(z-a),l_v),\qquad
 S_0=\prod_{p\le Y}p^{
   \max_{v\mid p}\left\lceil
   (\ord_v P(z_0)-m_v)^+/e_v\right\rceil}.
\]
Here $p$ ranges over rational primes. The minimum requires
only the residue classes modulo $\varpi_v^{l_v}$, all of
which occur by density. For a polynomial the minimum order
of its coefficients is additive under products: divide
each factor by the uniformizer to that minimum power and
reduce, obtaining a product of nonzero polynomials over the
residue field. Applied to the linear factors, this shows
that $m_v$ is the exact minimum coefficient order over all
centers $z$. An integer correction of $p$-adic order $a$
adds $e_v a$ at each $v\mid p$, proving the formula.
Thus $S_0\mid S$ and all preceding bounds persist.
For $F=\Q$ with basis $1$, every interval of $B$ consecutive
integers contains at least $\lfloor B/p^j\rfloor$ elements
of each class modulo $p^j$. Taking $z=B$ realizes all
these lower bounds for the differences $1,\ldots,B$.
Since $Y\ge B$, this gives $m_p=\ord_p(B!)$ and
$S_0=P(z_0)/B!$.

Use the following basis of each polynomial
space, truncating the list at its width.
\begin{equation}\label{eq:basis164}
       p_i(T)=T^{i\bmod B}\big(cP(T)\big)^{\lfloor i/B\rfloor}
                         \qquad(i\ge0).
\end{equation}
The basis change from its coordinates
to monomials is triangular and preserves
every degree cutoff. It and its inverse
are integral at all $p>Y$ by the unit
assertion in Lemma~\ref{lem:jets164}
and the diagonal entries of that matrix.
For every $z\in O$ and $j\ge0$ the jet
\[
       a_{i,j}(z)=[T^j]p_i(z+\Lambda T)
                    =\Lambda^j [T^j]p_i(z+T)
\]
is integral, and for a constant $C\ge1$
depending only on the field and basis,
\begin{equation}\label{eq:jetbound164}
        |a_{i,j}(z)|_*
             \le R^B\big(C(1+|z|_*/R)\big)^i\Lambda^j .
\end{equation}
Indeed integrality follows from
\eqref{eq:jets164}. Before the factor
$\Lambda^j$ the sum of absolute values
of all coefficients at a conjugate of
$p_i(z+T)$ is at most
\[
     |c|_*^{\lfloor i/B\rfloor}
                      (1+|z|_*+R)^i .
\]
Since $1+|z|_*+R\le2R(1+|z|_*/R)$, applying
\eqref{eq:jets164} gives \eqref{eq:jetbound164} even with
$R^B$ replaced by $R^{i\bmod B}$. The leading coefficient
of $p_i$ is $c^{\lfloor i/B\rfloor}$. Thus at width $n_H$
the determinant is $c^{\sum_{i<n_H}\lfloor i/B\rfloor}$,
which also verifies invertibility over each local ring
above $p>Y$ by the adjugate formula.

\subsection{Height bounds for the short directions}
\label{sec:jet165}

\sectionopening{In this subsection, we translate the integrality in \S\ref{sec:basis164} into an estimate for the height of a subspace (Theorem~\ref{thm:jet165}). We then apply it at the short directions of Subsection~\ref{sec:short163} to obtain \eqref{eq:slot165} and Proposition~\ref{prop:slots165}.}
 The growth
of the basis coefficients for the first
$B$ degrees will disappear by taking
the polynomial width to infinity at
each fixed lattice.

\begin{theorem}\label{thm:jet165}
Given $M\ge1$, take $L=\lceil M^{1/d}\rceil$
in \S\ref{sec:basis164}. For $H=\lambda T_0$
with $\lambda>0$, set $n_H=\lfloor H\rfloor$
and let $U_H$ be the change of basis
sending $T^i$ to $p_i$ for $i<n_H$.
It preserves all cutoffs, and $U_H$
and $U_H^{-1}$ are integral at all
places over every prime $p>C_F M$.
Fix distinct $z_t\in O$, nonnegative
orders $\psi_t$ in a finite list and
a cutoff $w\in[0,1]$. Put
\[
        V=V_{\lfloor Hw\rfloor}
           \left(\prod_t(T-z_t)^{\lfloor H\psi_t\rfloor}\right).
\]
For the absolute height of
\S\ref{sec:valuation142} one has
\begin{equation}\label{eq:jet165}
  \limsup_{T_0\to\infty}
       \frac{h(U_H^{-1}V)}{n_H T_0}
       \le C_F\lambda\sum_t\psi_t
         \left(M\psi_t+\log(2+|z_t|_*^d/M)\right).
\end{equation}
The constant depends only on $F$ and
the fixed integral basis. The same
change works for all the lists in
that coordinate.
\end{theorem}
\begin{proof}
\proofstep{The annihilator}
Here $B\le 2^d M$, $R\ge M^{1/d}$,
$Y\ll_F M$. This gives the prime
threshold by \eqref{eq:basis164}.
Write $m_t=\lfloor H\psi_t\rfloor$,
$b=\lfloor Hw\rfloor$. The annihilator
of the transformed space is spanned by
the coordinate forms with indices
$i\ge b$ and the rows
\[
       (a_{i,j}(z_t))_{0\le i<n_H},
                 \qquad 0\le j<m_t .
\]
Indeed the former impose the degree
cutoff by triangularity, and the latter
impose the individual orders since
$\Lambda$ is nonzero in $F$. Distinct roots give
\[
 \bigcap_t (T-z_t)^{m_t}F[T]=
 \left(\prod_t(T-z_t)^{m_t}\right)F[T].
\]
This is where we use the separation of the nodes in
\S\ref{sec:short163}.
Put $m=\sum_t m_t$. The dimension is $(b-m)_+$
by division by the monic product of degree $m$.
For $m\ge b$ the space is zero, and for $m=0$ it is
a coordinate space. Both have height zero. Suppose
$0<m<b$. Subtracting multiples of the coordinate forms
clears every jet entry in columns $i\ge b$. The resulting
$m$ rows together with the $n_H-b$ coordinate forms
are a basis by the dimension count.

\proofstep{A finite bound}
Set $\ell_t=\log(C(1+|z_t|_*/R))$,
$\ell=\min_{m_t>0}\ell_t$ and $D_b=\min(b-1,B-1)$.
We claim
\[
\begin{aligned}
 h(U_H^{-1}V)
 &\le m(\tfrac12\log b+D_b\log R)
        +(b-1)\sum_t m_t\ell_t\\
 &\quad-\binom m2\ell+\log\Lambda\sum_t\binom{m_t}2 .
\end{aligned}
\]
Indeed the integral rows contribute at most zero at finite
places. At each embedding the coordinate rows are orthonormal
and orthogonal to the truncated jets. Scale jet column $i<b$
by $e^{-i\ell}$, where $i$ denotes the integer column index.
By the refinement following \eqref{eq:jetbound164}, row
$(t,j)$ now has norm at most
$\sqrt b\,R^{D_b}e^{(b-1)(\ell_t-\ell)}\Lambda^j$.
Hadamard bounds the exterior norm by the product of these
norms. Undoing the scaling multiplies each minor by at most
$\exp((m(b-1)-\binom m2)\ell)$ since the $m$ columns
are distinct. This also bounds the factor on the Euclidean
norm of the minors. Taking logarithms and applying
\eqref{eq:perp151} proves the claim.

For $n_H\ge1$, even with varying lists and $M$, dropping
the saving gives
\[
 \frac{h(U_H^{-1}V)}{n_H T_0}
 \le \lambda\sum_t\left(w\psi_t\ell_t+
           \tfrac12\psi_t^2\log\Lambda\right)
   +O_F\left(\frac{\log(2n_H)+M\log(2M)}{T_0}\right).
\]
Indeed $b-1\le n_H w$, and in the nontrivial case
$\psi_t<1$ since $m_t<b\le n_H$, so
$m_t-1\le n_H\psi_t$. Also $m\le n_H$,
$D_b\le B\ll_F M$ and $R\ll_F M^{1/d}$.
For fixed data the error vanishes. More precisely, for
$0<\sum_t\psi_t\le w$ the limsup is bounded by the
displayed main term less
$\tfrac12\lambda(\sum_t\psi_t)^2\min_{\psi_t>0}\ell_t$,
since $m_t/H\to\psi_t$ and $n_H/H\to1$.
This bound is nonnegative, so it includes subsequences
with $m=b$. If $\sum_t\psi_t>w$ the space eventually vanishes.
Use $\log\Lambda\ll_F M$ and
$1+|z_t|_*/R\le 2+|z_t|_*^d/M$.
The additive $\log C$ is absorbed by
$\log 2$ in the latter bound up to a
fixed factor. This proves \eqref{eq:jet165}.
\end{proof}

\subsubsection{Application to the tuple}
Use the notation and constants of
\eqref{eq:pars163} at a shaped point
$g$ of scale $X$. The functions $\phi$ are
as in \eqref{eq:profile153}. Enlarge
a fixed integer $N_0\ge1$ and $K$ if
necessary before applying the short
direction result so that, for every
summand,
\begin{equation}\label{eq:box165}
   \phi\le K,\qquad u_0^{-1}\le K,\qquad
   \phi(gx)>0\ \Longrightarrow\
   N_0 x\in\mathbb Z^n,\quad
                     \|N_0 x\|_\infty\le KX .
\end{equation}
Such a uniform choice follows from
\S\ref{sec:prof153} for a fixed finite
list of functions $\phi$ with their parameters,
also when they are repeated arbitrarily
often. If the list varies, uniform
bounds are required. Multiply the short
direction $\beta$ by $N_0$ so the roots
now are $z_x=\beta(N_0x)$. This may
be done directly in \eqref{eq:cost163}
by changing from the direction $\alpha'$
of the proof of Proposition~\ref{prop:short163}
to $N_0\beta$ in the one scalar change
there. The size bound used below is for
$\beta$ before that multiplication.

Put $M=X^n$ in Theorem~\ref{thm:jet165}.
The nodes of each summand are distinct by
\eqref{eq:house163} since the difference
of the two integral columns has norm
at most $2KX$. They satisfy
\[
   \frac{|z_x|_*^d}{X^n}
      \le (nK)^d\,m^{b_0} E^{n-d},\qquad
            X^n\psi(x)\le K^2 ,
\]
using $|\beta|_*\le m^{b_0/d}(EX)^{r-1}$
and $dr=n$. Also $\sum_x\phi(gx)\ll_K X^n$
by the cube count, with $n$ fixed.
For $H=t_i u_0 D T_0$, the normalized
height of the transformed summand therefore
has upper limit at most
\begin{equation}\label{eq:slot165}
           C t_i X^n\big(1+\log m+\log E\big)
                \le C Z^n\big(1+\log m+\log E\big).
\end{equation}
Here $b_0=14a_0+2$ is fixed and the
constant depends only on the fixed
field, basis and the bounds for $\phi$ and on
$a_0,n$. In particular no $\log X$
occurs. The main term is uniform in the shaped point.
Indeed, write $A=u_0D$, $M=X^n$ and $\lambda=t_i A$.
Then $A\ge M/K$ since $D\ge M$, and
\[
 \lambda\sum_x\psi(x)=t_i\sum_x\phi(gx)\ll t_i M,\qquad
 \max_x M\psi(x)\le K^2
\]
for nonempty support. The house bound gives
$\ell_x\ll 1+\log m+\log E$, as $R\ge M^{1/d}$.
This proves the first inequality of \eqref{eq:slot165}
from the main term of Theorem~\ref{thm:jet165}, using
$\log\Lambda\ll_F M$. The second uses $t_i\le E^n$.

There is also a uniform finite estimate. For $T_0\ge1$
and $n_H\ge1$ one may add to the first bound in
\eqref{eq:slot165} the error
\[
 O\left(\frac{M\log(2M)+\log(2t_iT_0)}{T_0}\right).
\]
In fact, put $q=\sum_x\lfloor H\psi(x)\rfloor$.
Only $0<q<b$ needs consideration. There
$q/n_H\le\min(1,C M/A)$ by $H<2n_H$ and the cube count.
In the finite bound of the preceding proof retain this
factor on the term $\tfrac12\log n_H$. Since
\[
 \log n_H\le\log(t_iT_0 M)+\log^+(A/M),
 \qquad \log^+ y=\max(0,\log y),
\]
the last term after multiplication is bounded by a constant,
using $\log y\le y$ for $y\ge1$. The remaining contribution
$D_b\log R$ is $O(M\log(2M))$. Thus no upper bound on
$u_0D$ is needed. The error divided by $t_i M$ tends
uniformly to zero along families with $\log(2M)=o(T_0)$,
since $\log t_i/t_i\le1$. This last restriction is
unnecessary for the iterated limit at fixed parameters.

\begin{proposition}\label{prop:slots165}
In a tensor representation with common
polynomial coordinates for the summands
assigned to each coordinate, use the
product of the changes $U_H^{-1}$.
Then \eqref{eq:slot165} holds for every
transformed summand after extension by the
unrestricted coordinates, with height
divided by $N T_0$ for the full dimension
$N$ of one summand.
If there are $w$ summands in the position
the height of their direct sum divided
by $NT_0$ has upper limit bounded by
$w$ times the right side of
\eqref{eq:slot165}. If the auxiliary
relation has vanishing normalized
height the same bound applies to the
image of the transformed submodule under
this relation. All these changes preserve
saturated local distances at every
$p>C_F X^n$ when applied simultaneously
to the subspaces being compared.
\end{proposition}
\begin{proof}
Let $n_j$ be the positive widths and $N=\prod_j n_j$.
The width, field basis and $M$ in each coordinate are fixed
across its occurrences. The matrix $U_j$ of
Theorem~\ref{thm:jet165} is independent of the nodes,
orders and cutoff. Hence $P=\bigotimes_j U_j^{-1}$
acts on every copy, and for a restriction $V_i$ in the
$i$-th tensor factor alone its image $Y_i$ has
\[
 \frac{h(Y_i)}{NT_0}=\frac{h(U_i^{-1}V_i)}{n_iT_0}.
\]
Indeed every unrestricted factor maps onto itself and has
height zero, so \eqref{eq:tensor151} gives the equality.
For a coordinate direct sum $Y$ of such images the Gram
determinants multiply and the nonzero maximal minors are
products of block minors up to sign. Thus the heights add
exactly, including at finite width. The sum of the finite
errors above therefore suffices even for varying numbers
of copies.

For a relation $\mathcal R\subseteq E\oplus V$ in the
transformed coordinates with $Y\subseteq E$, put
$J=\mathcal R\cap(Y\oplus V)$. Then
\[
 J+(E\oplus0)=E\oplus\mathcal R[Y],\qquad
 h(\mathcal R[Y])\le h(J)\le h(\mathcal R)+h(Y).
\]
The identity follows by varying the first component freely.
Both inequalities follow from Proposition~\ref{prop:det142}
and nonnegativity, since full coordinate factors contribute
zero. Thus the precise extra error is bounded by
$h(\mathcal R)/(NT_0)$. If an original relation is transported
along with its arguments, this hypothesis concerns the transported
relation. Local integrality alone gives no such global bound.
For example, over $\Q$ transport the diagonal in
$\Q^N\oplus\Q^N$ by multiplying the first component by
$2^k$, $k=\lfloor T_0\rfloor$. This is invertible over
every odd local integer ring. The resulting columns
$(2^k e_j,e_j)$ have a unit minor and Gram matrix
$(1+4^k)I_N$, so their normalized height tends to
$\log 2$ whereas the original normalized height tends to zero.

Finally a matrix and
inverse integral locally carry the
integral lattices of every subspace
isomorphically onto those of their
images, so the induced quotient
isomorphism preserves all the lengths.
This also applies after arbitrary field
extension at the indicated primes.
\end{proof}

In particular, for $a_0=10$ and
$\log(E^n)\le m$, the bound in
\eqref{eq:slot165} is $O(m Z^n)$ uniformly
as $m$ increases. For $E^n\le m^2$
it is $O(Z^n\log m)$. One must still
check the position of every testing
subspace and the actual values in a
joint comparison. Applying unrelated
changes of basis to two interacting
subspaces would not preserve their
intersection.

\subsection{Coherence of the two scalar tests}
\label{sec:scalar166}

\sectionopening{In this subsection, we address the normalization of the small coranks in the tuple count. We give a finite approximation property realizing a pair of tests as in Subsection~\ref{sec:rank159}, and we show that the limiting coranks at different precisions converge (Proposition~\ref{prop:rho166}), which gives \eqref{eq:lambda150}.}

As the precision of the approximating
relation changes, its two tests and
multivalued part can all change. We
explain when one can use the same
limiting corank at every precision.

\subsubsection{Simultaneous limits}
For a fixed finite list of summands, one
sufficient condition for realizing a pair
of tests as in \S\ref{sec:rank159} is the
following finite approximation property.
For every finite list of points, every
$\eta>0$ and every threshold $T$, choose
one $T_0\ge T$, one auxiliary coordinate
space of dimension $b_0$, one coefficient
relation over a number field containing
$F$, and its domain and kernel. Require
\[
                h(\mathcal R)/(b_0 T_0)\le C_0
\]
for the coefficient relation, before
tensoring by the polynomial factors.
Require the two test values on every
point of the list and the normalized
dimension of the multivalued part to be
within $\eta$ of the prescribed numbers.
The same coefficient relation must work
for every member of the finite list.
Use one internal polynomial factor for
every group of summands specified to share
a coordinate.

Order the choices by enlarging the list,
decreasing $\eta$ and increasing the
threshold. An ultrafilter containing
all final segments exists since these
segments have the finite intersection
property. It gives the simultaneous
limits, with the bound for both heights
by the argument after
Corollary~\ref{cor:common161}. Here the
index can be the directed set of choices
itself, with $T_0$ a function tending
to infinity. All the preceding numerical
limit arguments apply in that form.
If the height quotient can be taken
at most $\eta$, the two limiting tests
are unchanged by common scale shifts.

These conclusions concerning the infima,
openness on lines and scale equality
also pass to uniform limits of such
scalar tests. In fact changing a function
everywhere by at most $\delta$ changes
its infimum over any fixed set by at
most $\delta$. Thus the constants of
Theorem~\ref{thm:ray161} for a uniformly
Cauchy family form a Cauchy family, and
the two conclusions there pass to its
limit by the triangle inequality.
If a strict sublevel $\{f<b\}$ contains
a point on a line, take
$\delta=(b-f)/3$ at that point and a
uniform approximant $f'$ within $\delta$.
Then $\{f'<b-\delta\}$ contains that point
and is cofinite on the line, proving
the assertion for $f$. Scale equality
passes pointwise.

One source of uniform
approximations is approximation of
coefficient relations in normalized rank
distance. Indeed projection and
intersection with a fixed subspace
are contractions for directed excess,
by passing to quotient images and
subspaces respectively. Thus a rank
distance bound for two relations also
bounds the distance between the two
domains and between the two kernels.
Tensoring with unrestricted coordinates
and dividing by their dimensions leaves
these bounds unchanged. Testing against
any common subspace gives the same bound
for the difference of the scalar values.
This argument presupposes the required
common coordinate representations.

\subsubsection{The limiting corank}
Consider an unbounded set of positive
precisions $M$. For each of them use two
tests $q_{\pm,M}$ satisfying the conclusions
of Corollary~\ref{cor:common161}, with
limiting infima $b_{\pm,M}$. Assume their
strict sublevels are open on lines and
write $j_M$ for the normalized dimension
of the multivalued part. Let $a(y)\in[0,1]$
be the rank of a single prescribed value on the reference
points $y=(g,\alpha)$, where
$g_\infty=X^{-1}I_n$, $g_f=I_n$.
Suppose for each fixed precision and
all sufficiently large reference scales,
in every direction,
\begin{equation}\label{eq:out166}
         |a(y)-j_M-q_{+,M}(y)+q_{-,M}(y)|\le 1/M .
\end{equation}
This follows for example from \eqref{eq:image138}
when a relation image approximates the prescribed value
within $1/M$.

\begin{proposition}\label{prop:rho166}
The numbers $g_M=j_M+b_{+,M}-b_{-,M}$
have a limit $a_*\in[0,1]$ as $M\to\infty$
and
\[
                |g_M-a_*|\le1/M .
\]
In particular $\rho=1-a_*$ satisfies $\rho>0$
if and only if $g_M+1/M<1$ for some allowed
precision $M$. For this
$\rho>0$ the condition \eqref{eq:lambda150}
with $\epsilon=1/M$ and
$\lambda=\rho(1+1/m)$ follows from
\begin{equation}\label{eq:pars166}
                    (s+9)m\le\rho M
\end{equation}
when the multivalued ranks are all $j_M$.
\end{proposition}
\begin{proof}
Fix two precisions $M,N$ and $\eta>0$.
Choose one reference scale so large
that \eqref{eq:out166} holds for both
and the four infima are within $\eta/2$
of their respective limits. Each test
takes values in the open interval
of radius $\eta$ about its limit on
a nonempty set open on lines. Indeed
the lower inequality is automatic
and the upper one gives the required
strict sublevel. Intersect the four
sets as in \S\ref{sec:jet149}.
Using any direction in this intersection
gives
\[
   |g_M-g_N|\le1/M+1/N+4\eta,\qquad
         \operatorname{dist}(g_M,[0,1])\le1/M+2\eta .
\]
Letting $\eta$ tend to zero gives
\[
 |g_M-g_N|\le1/M+1/N,\qquad
 \operatorname{dist}(g_M,[0,1])\le1/M.
\]
Now take the limit in precision. This proves
the assertions about $a_*$, including
the criterion for positivity by choosing
$2/M<\rho$ in the forward implication.
Finally
\[
      1-g_M+(s+8)/M\le \rho+(s+9)/M
                                      \le\lambda .
\]
This is \eqref{eq:lambda150}.
\end{proof}

Only the combination $g_M$ has been shown to converge. For example,
letting the triple $(j_M,q_{+,M},q_{-,M})$ alternate between $(1,0,0)$ and
$(0,1,0)$ with $a=1$ meets the scalar conditions with
constant functions at each precision. Neither $j_M$ nor
$b_{+,M}$ need converge. For the move at a given precision
one can even allow different multivalued ranks. If
$d_M=\max_i(j_M-r(J_i))^+$, the left side of
\eqref{eq:lambda150} is at most
$\rho+(s+9)/M+d_M$. Thus it suffices that
$(s+9)/M+d_M\le\rho/m$. Only a downward deviation contributes
anything in this inequality.

\proofstep{Identifying the limit by sampling directions}
Suppose additionally that each test is a polynomial test
as in the proof of Corollary~\ref{cor:common161}.
At reference scale $X$ use the integral basis of directions
there and a finitely supported probability law on the $r$
coefficients. In a fixed order, suppose each conditional
point probability given any preceding choices of positive
probability is at most $p_X$. The law is the same for both
signs and all precisions. Write $m_{\pm,M}(X)$ for the
directional infima, and $B_{\pm,M}(X)$ for the corresponding
line bounds of Lemma~\ref{lem:continuity159}. For fixed $M$
and all sufficiently large $X$,
\[
\begin{aligned}
 \|a-a_*\|_{L^2}
 &\le 2/M+\sum_{\nu=\pm}|m_{\nu,M}(X)-b_{\nu,M}|\\
 &\quad +r\sqrt{p_X\big(B_{+,M}(X)+B_{-,M}(X)\big)} .
\end{aligned}
\]
Indeed for either test start at a deterministic direction and
replace its coefficients successively by a sample from
the law. Given the preceding choices the expected square
of the positive increment is bounded by $p_X B_{\nu,M}(X)$,
by summing the line estimate with the conditional weights.
Cauchy--Schwarz over the $r$ steps bounds the expected square
of the positive total increment by $r^2p_X B_{\nu,M}(X)$.
The final distribution is independent of the starting direction,
so let its starting test value tend to the infimum.
The two excesses above the infima are nonnegative, hence
the square of their difference is at most the sum of their
squares. The triangle inequality with \eqref{eq:out166}
and Proposition~\ref{prop:rho166} gives the claim.

Since $B_{\nu,M}(X)=O_M(X^n)$, the condition $p_X X^n\to0$
implies $a\to a_*$ in mean square by first letting $X$
grow and then increasing $M$. This applies to independent
uniform coefficients on grids of size $H_X$ per coordinate
with $H_X/X^n\to\infty$. On any events of probability at
least $c>0$, the conditional mean square error is at most
$c^{-1}$ times the original one. Consequently, if along
unbounded scales the conditional means of $a$ on such
events tend to $r(A)$, then $r(A)=a_*$. This criterion
requires no chosen direction minimizing all the tests.
It does require information on the prescribed rank, and
does not control a single exceptional direction.

In particular no common growth rate
for the threshold in $X$ as a function
of the precision is required in this
argument. If the number of summands is
at most $C M^5$ with fixed $C$ it is
at most $M^6$ for $M\ge C$, as used
in \eqref{eq:pars163} for $M=m^{a_0}$.
For $a_0=10$ and $s=m^6$,
\eqref{eq:pars166} then holds for
each fixed $\rho>0$ and all sufficiently
large $m$. If a prescribed ideal $A$
is to supply the corank, this argument
still needs $r(A)=a_*$. It suffices
that $a(y)\to r(A)$ along a family of
reference points where each pair of
tests converges to its indicated limiting
infima. Apply \eqref{eq:out166} at each
fixed precision before increasing that
precision.

\subsection{A polynomial line over a truncated valuation ring}
\label{sec:chain167}

\sectionopening{In this subsection, we develop specialization estimates over a local principal ideal ring $A$ of finite length, for the second part of the tuple argument, which takes place after reduction at a prime. We define the height \eqref{eq:ht167} (Lemma~\ref{lem:spec167}), bound the losses at several specializations by heights (Proposition~\ref{prop:loss167}), and bound heights of polynomially presented submodules and their annihilators (Lemma~\ref{lem:present167}).}

Even if each initial factor has free
reduction, the image of a relation and
the sum of two alternatives need not be
free. We develop a finite length version
of the specialization estimates that
keeps track of this issue.

\subsubsection{The generic coefficient ring}
Let $A$ be a commutative local principal
ideal ring of finite positive length
$D$ with maximal ideal $(\pi)$ and
residue field $\mathbb k$. We include
a field by taking $\pi=0$ and $D=1$.
The powers of $\pi$ give all ideals,
from $A$ to $\pi^D A=0$, since every
nonzero element can be written as a
unit times a power of $\pi$. Indeed
the powers eventually stabilize by
finite length and then vanish, as
$1-\pi a$ is a unit for every $a$.
Each nonzero successive quotient is
a copy of $\mathbb k$.
Localize $A[z]$ at the polynomials
whose reduction modulo $\pi$ is nonzero,
and denote the ring by $A(z)$. Such
polynomials are nonzero divisors. For a
nonzero polynomial write it as $\pi^i$
times one having nonzero reduction,
using the smallest order of a coefficient.
Multiplication by another polynomial
with nonzero reduction leaves this order
unchanged, by the domain property of
$\mathbb k[z]$. It follows at once that
$A(z)$ is again a local principal ideal
ring of length $D$ with residue field
$\mathbb k(z)$, and $A[z]$ embeds in it.

We normalize lengths over $A$ and $A(z)$
by dividing by $D$. Write $\ell$ for
the former and $r$ for the latter.
For a submodule $U\subseteq A(z)^N$ put
\[
       U^\circ=U\cap A[z]^N,\qquad
       L_b(U)=U^\circ\cap A[z]_{<b}^{\,N}
                       \quad (b\in\mathbb Z_{\ge0}).
\]
Given $c\in A$ and an integer $t\ge1$
let $s_{c,t}U$ be the image of $U^\circ$
in $B_{c,t}^N$ for
\[
             B_{c,t}=A[z]/(z-c)^t .
\]
We use length over $A$ divided by $Dt$
in this reduced module. This is also
normalized length over $B_{c,t}$ since
each simple quotient is $\mathbb k$.
The ring $B_{c,t}$ is local, with
nilpotent maximal ideal $(\pi,z-c)$
and residue field $\mathbb k$.

\begin{lemma}\label{lem:spec167}
The reduction $s_{c,t}$ preserves rank,
inclusions and coordinate direct sums.
A submodule over $A$ extended to $A(z)$
reduces to its extension over $B_{c,t}$.
The quantity
\begin{equation}\label{eq:ht167}
       H(U)=\lim_{b\to\infty}
                      \big(b r(U)-\ell(L_b(U))\big)
\end{equation}
is finite and nonnegative, and
$b r(U)-\ell(L_b(U))$ increases to it as $b\to\infty$.
In fact the sequence is constant for $b\ge D H(U)$,
where $D H(U)$ is an integer. For every monic $f\in A[z]$
of degree $t\ge1$, the image of $U^\circ$ modulo $f$
has normalized $A$-length $t r(U)$ and is already obtained
from $L_{t+D H(U)}(U)$.
Constant submodules have height zero.
\end{lemma}
\begin{proof}
\proofstep{Generic rank}
Filter $U^\circ$ by
$U_j=U^\circ\cap\pi^j A[z]^N$,
$0\le j\le D$. Via the coefficients
of $\pi^j$, each $U_j/U_{j+1}$ embeds
in $\mathbb k[z]^N$. It is free of some
finite rank $r_j$, by projecting onto a
coordinate, choosing a vector over a
generator of the image ideal in
$\mathbb k[z]$ when nonzero, and
inducting on the kernel. Localization
identifies the successive quotients
with $\mathbb k(z)$-spaces of dimensions
$r_j$. Indeed denominators may be
cleared simultaneously in the submodule
and in its intersections with the
powers of $\pi$, and the localization
of $\mathbb k[z]$ here is its field of
fractions. Hence $\sum_j r_j=D r(U)$.

\proofstep{Reduction and constants}
Take any monic $f$ of degree $t\ge1$.
Since $f$ is a unit
in $A(z)$ we have
$U^\circ\cap f A[z]^N=fU^\circ$.
Moreover $U_j\cap fU^\circ=fU_j$ since
multiplication by $f$ preserves the
least coefficient order. The filtration
of $U^\circ/fU^\circ$ therefore has
successive quotients
$(U_j/U_{j+1})/f(U_j/U_{j+1})$, of
length $t r_j$ over $A$, since the reduction of $f$
in $\mathbb k[z]$ still has degree $t$. Summing gives
normalized $A$-length $t r(U)$. In particular, for
$f=(z-c)^t$ we get
\[
 r(s_{c,t}U)=\frac{1}{Dt}\sum_j t r_j=r(U).
\]
Inclusions and
direct sums follow from the definition.
For a constant module $M\subset A^N$,
the polynomial lattice of its extension
is $M[z]$. To see this one may put
$M$ into diagonal form by choosing an
entry of least order in a generating
matrix, clearing its row and column
and repeating on the smaller matrix.
This terminates, since submodules of
$A^N$ have finite length and hence
finite generating lists. Divisibility
by any $\pi^j$ in $A(z)$ for a polynomial
is exactly coefficientwise divisibility.
This proves the assertion for constants
and gives height zero for them.

\proofstep{The height}
For general $U$ reduction modulo $z^b$
is injective on $L_b(U)$, so
$\ell(L_b(U))\le b r(U)$. Put
$d_b=\ell(L_{b+1}(U))-\ell(L_b(U))$.
These are the lengths of the coefficient images in degree $b$,
which increase by multiplication of the sections by $z$.
Thus for $n>b$,
\[
 (n-b)d_b\le\sum_{i=b}^{n-1}d_i\le n r(U).
\]
Letting $n\to\infty$ shows that no
increment can exceed $r(U)$. This proves
monotonicity in \eqref{eq:ht167}.
For finiteness choose lifts in $U_j$
of polynomial bases of the successive
quotients, all of degree at most $b_0$.
Their multiples in the quotients by
polynomials of degree $<b-b_0$ lift to
$L_b(U)\cap U_j$. Thus for $b\ge b_0$,
$\ell(L_b(U))\ge(b-b_0)r(U)$.

\proofstep{Exact stabilization}
Let $H_b=b r(U)-\ell(L_b(U))$. The differences
$H_{b+1}-H_b=r(U)-d_b$ are nonnegative, nonincreasing
multiples of $1/D$. Since $H_b$ is bounded, only finitely
many differences are positive. They form an initial segment
of length at most $D H(U)$, and $D H(U)$ is integral.
For $b\ge t$, the kernel of reduction modulo $f$ on $L_b(U)$
is exactly $fL_{b-t}(U)$ by saturation and the degree
identity for multiplication by a monic polynomial.
Thus the normalized $A$-length of the cokernel in the
full reduced image equals
\[
 t r(U)-\ell(L_b(U))+\ell(L_{b-t}(U))=H_b-H_{b-t}.
\]
This vanishes for $b\ge t+D H(U)$, proving surjectivity.

The dependence on $D$ is sharp even for two coordinates.
For $k\ge1$ take $U=A(z)\pi^{D-1}(1,z^k)$.
Its polynomial vectors are exactly
$\pi^{D-1}a(z)(1,z^k)$ with $a(z)\in A[z]$, since the
first coordinate must be coefficientwise divisible by
$\pi^{D-1}$. Thus $r(U)=1/D$ and
$\ell(L_b(U))=\max(0,b-k)/D$. Here $D H(U)=k$,
and for $b=t+k-1$ the cokernel still has length $1/D$.
\end{proof}

\begin{proposition}\label{prop:loss167}
For a finite set of $c\in A$ with
pairwise distinct residues in
$\mathbb k$, and arbitrary depths
$t_c\ge1$, one has
\begin{equation}\label{eq:loss167}
    \sum_c t_c L_{s_{c,t_c}}(U,V)
             \le H(U)+H(V)-H(U+V)-H(U\cap V).
\end{equation}
More precisely put $W=U+V$, $I=U\cap V$,
$\Delta=H(U)+H(V)-H(W)-H(I)$ and
\[
 Q=W^\circ/(U^\circ+V^\circ),\qquad
 f=\prod_c(z-c)^{t_c}.
\]
Form the analogous quotient $Q'$ in $w=1/z$, using polynomial
vectors in $w$ in the same generic modules. Put
$Q_\infty=\{x\in Q':w^k x=0\text{ for some }k\ge0\}$.
These modules have finite $A$-length and
\[
 \Delta=\sum_c t_c L_{s_{c,t_c}}(U,V)+\ell(fQ)+\ell(Q_\infty).
\]
\end{proposition}
\begin{proof}
\proofstep{Finite cutoffs}
For $b\ge1$ put $C_b=L_b(W)/(L_b(U)+L_b(V))$.
Since the intersection of the two denominator summands
is $L_b(I)$, additivity and Lemma~\ref{lem:spec167} give
$\ell(C_b)=\Delta$ for
$b\ge D\max_{P\in\{U,V,W,I\}}H(P)$, using
$r(W)+r(I)=r(U)+r(V)$. The images of $C_b$ in $Q$
increase and exhaust $Q$. Their lengths are bounded and
discrete, so the images stabilize and $Q$ has finite length.
The substitution $z=w^{-1}$ identifies the generic rings:
a denominator with nonzero reduction becomes such a
denominator times a power of $w$. Reversal
$x\mapsto w^{b-1}x(1/w)$ identifies the spaces of sections
of width $b$ in the two charts, hence also their quotients.
Thus $Q'$ has finite length as well.

\proofstep{The part at infinity}
Write $K_b=\ker(C_b\to Q)$. Reversal sends $K_b$ into
$Q_\infty$: if $x=u+v$ with $u\in U^\circ$, $v\in V^\circ$,
reverse at any larger width accommodating both. This
multiplies the original reversal by a power of $w$ and
gives a decomposition in the second chart.

For $b\ge D H(I)$ this map on $K_b$ is injective.
Indeed, if the reversal also decomposes in the second
chart, returning to $z$ gives $x=u'+v'$ with Laurent
vectors in $U,V$ having no exponent above $b-1$.
Then $u-u'=v'-v$ lies in $I$ over the Laurent ring.
Every such vector is a sum of an element of $I^\circ$
and a Laurent vector in $I$ with exponents at most $b-1$.
To see this, if its top exponent is $a\ge b$, clear
negative powers by $z^k$, $k\ge0$. The leading coefficient
belongs to the degree $a+k$ coefficient image for $I$.
This image equals the degree $a$ image, since the nested
images in Lemma~\ref{lem:spec167} have constant length
from degree $D H(I)$ onward. Subtract a polynomial in
$L_{a+1}(I)$ with this top coefficient from the original
Laurent vector and repeat. Subtracting the resulting
polynomial part of $u-u'$ from $u$ and adding it to $v$
now gives a decomposition in width $b$.

The images of $K_b$ in $Q_\infty$ increase, since replacing
$x$ by $zx$ in width $b+1$ preserves its reversal. They
exhaust $Q_\infty$: represent a class by a polynomial $y(w)$
with $w^k y$ decomposable in the second chart. Choose $b$
large enough that $y$ has degree below $b$ and both parts
of this decomposition have degrees below $b+k$.
Reversing at width $b+k$ decomposes $z^{b-1}y(1/z)$
in the first chart, as required. Finite length now gives
$\Delta=\ell(Q)+\ell(Q_\infty)$ by taking large $b$.

\proofstep{Selected points}
For $s=s_{c,t_c}$ the quotient $sW/(sU+sV)$ identifies
with $Q/(z-c)^{t_c}Q$ by saturation of $W^\circ$.
Its normalized $A$-length is $t_c L_s(U,V)$ by rank
preservation and additivity. The factors of $f$ are
pairwise comaximal since distinct parameters have unit
difference. The Chinese remainder projections therefore
identify $Q/fQ$ with the direct sum of these quotients,
giving the formula. For nonempty support all these
quotients are already reached simultaneously from
$L_b(W)$ for $b\ge\deg f+D H(W)$ by
Lemma~\ref{lem:spec167} applied to $f$.
\end{proof}

\subsubsection{Duals and polynomial presentations}
For a submodule in coordinate space
write $U^\perp$ for its annihilator under
the dot product. Over $A$, $A(z)$ or
$B_{c,t}$ the normalized lengths of a
submodule and its annihilator add to
the ambient rank, and double
annihilation returns the submodule.
For the first two rings diagonalize
as in Lemma~\ref{lem:spec167} and use
$\operatorname{ann}(\pi^j)=(\pi^{D-j})$.
For $B_{c,t}$ take the coefficient of
$(z-c)^{t-1}$ in the dot product. This
gives a perfect pairing of free modules
over $A$, since complementary powers
pair to one. Orthogonality to a
$B_{c,t}$-submodule for this pairing
is equivalent to vanishing of the full
dot product against it, by testing all
multiples by powers of $z-c$. Apply the
result for $A$. These facts and rank
preservation show
\[
                 s_{c,t}(U^\perp)=(s_{c,t}U)^\perp
\]
by inclusion and equality of lengths.
They also give
$(U\cap V)^\perp=U^\perp+V^\perp$
by applying double annihilation to
the formula for a sum.

\begin{lemma}\label{lem:present167}
Suppose $X\subseteq A(z)^N$ is given
by $e$ homogeneous linear equations
with polynomial coefficients of degrees
at most $L\ge0$, possibly together
with additional constant equations.
Then
\begin{equation}\label{eq:present167}
                    H(X)=H(X^\perp)\le eL .
\end{equation}
The equality holds for every generic submodule, and
$H_b(X^\perp)=H(X)$ for all integers $b\ge L$, with
$H_b$ as in Lemma~\ref{lem:spec167}.
For a constant relation $\mathcal R$
one has
\begin{equation}\label{eq:rel167}
     H(\mathcal R[X])\le H(X),\qquad
     H((\mathcal R[X])^\perp)\le H(X^\perp).
\end{equation}
\end{lemma}
\begin{proof}
\proofstep{Duality by projection onto consecutive coefficients}
Every generic submodule is the kernel of a polynomial
matrix: choose finitely many generators of its annihilator
and clear denominators, using double annihilation.
Take an integral degree bound $L$ for such a matrix $P$
defining $X$, including any constant rows. Fix $b\ge L$.
Project $L_{b+2h}(X)$ onto its coefficients in degrees
$h,\ldots,h+b-1$, with image $J\subseteq A^{bN}$.
The kernel is
\[
             L_h(X)\oplus z^{h+b}L_h(X).
\]
Indeed a vector in the kernel has the form $u+z^{h+b}v$
with $u,v$ of degree below $h$. The entries of $Pu$
have degree below $h+L\le h+b$, so cancellation with
$z^{h+b}Pv$ is impossible. For sufficiently large $h$,
Lemma~\ref{lem:spec167} now gives
\[
 \ell(J)=(b+2h)r(X)-H(X)-2(hr(X)-H(X))=br(X)+H(X).
\]
For $b>0$ the reversed coefficient vectors of $L_b(X^\perp)$
annihilate $J$ under the ordinary dot product: the pairing
is the coefficient of degree $h+b-1$ in a vanishing polynomial
dot product. For $b=0$ the inclusion is automatic. Thus
\[
 \ell(L_b(X^\perp))\le bN-\ell(J)=br(X^\perp)-H(X),
 \qquad H(X)\le H_b(X^\perp)\le H(X^\perp).
\]
Applying the last comparison with $X^\perp$ in place of $X$
and its own degree bound proves equality throughout.
In particular the reversed vectors fill the annihilator
of $J$, even if neither submodule is free.

\proofstep{Presentation bounds}
Round $L$ down if needed. First omit the
constant equations and
let $P$ be the $e$-row polynomial
matrix. Its action on columns of degree
$<b$ lands in $L_{b+L}(\operatorname{im}P)$,
of normalized length at most
$(b+L)r(\operatorname{im}P)$. Since the kernel
on these columns is $L_b(X)$, rank additivity gives
\[
 b r(X)-\ell(L_b(X))\le Lr(\operatorname{im}P).
\]
In fact retaining the exact length of the target and
letting $b$ grow gives
\[
 H(X)+H(\operatorname{im}P)\le Lr(\operatorname{im}P)\le eL .
\]
The annihilator is the span of the
rows by double annihilation. More
generally if a module $Y$ is generated
over $A(z)$ by polynomial columns of
degree at most $L$, then
\begin{equation}\label{eq:gen167}
                        H(Y)\le Lr(Y).
\end{equation}
Indeed for $b\ge L$ apply the generating
matrix to columns of degree $<b-L$.
The kernel has normalized length at most
$b-L$ times its generic rank. The image
therefore has normalized length at least
$(b-L)r(Y)$ and lies in $L_b(Y)$. This
proves \eqref{eq:gen167} and the other
bound in \eqref{eq:present167}.
Imposing extra constant equations
intersects $X$ with a constant submodule
and adds a constant submodule to its
annihilator. Neither height can increase
by \eqref{eq:loss167}.

Adjoining a free or zero coordinate
summand does not change height by
\eqref{eq:ht167}. As in
Proposition~\ref{prop:slots165}, intersection
with the relation and addition of the
coordinate subspace of the domain now give the
first inequality in \eqref{eq:rel167}.
For the second observe that
\[
              (\mathcal R[X])^\perp
                     =\mathcal R^\perp[X^\perp].
\]
In fact a row $y$ annihilates the image
if and only if $(0,y)$ annihilates
$\mathcal R\cap(X\oplus V)$ for the
target module $V$. This is equivalent
to $(0,y)\in\mathcal R^\perp+
(X^\perp\oplus0)$, giving the formula.
The annihilator of a constant submodule
is constant by inclusion and length,
so we can apply the first inequality
to the dual relation.
\end{proof}

The homogeneous inequalities persist on dividing ranks,
lengths and heights by a common coordinate dimension $N$.
For $\widehat H=H/N$ the integer thresholds in
Lemma~\ref{lem:spec167} remain $DN\widehat H(U)$ and
$t+DN\widehat H(U)$, respectively. Tensoring with a full
coordinate space multiplies rank and height by its dimension
by the direct sum formula.

For a warning about saturation take
$A=\mathbb Z/p^2\mathbb Z$ and
$U=A(z)(p,z)$, free of rank one.
The polynomial lattice contains $(0,p)$
by multiplying the generator by $p/z$.
At $z=0$ and depth one the reduced
space therefore contains $pA^2$ and
equals it by length. Merely evaluating
the given generating column would yield
$pA\times0$ of half that length.

\section{Half depth, tensor products and branch conditions}\label{sec:grp43}

\sectionopening{In this section, we prepare the arithmetic specialization of Section~\ref{sec:grp44}. Subsection~\ref{sec:half168} extracts free modules at half the arithmetic depth (Theorem~\ref{thm:half168}), and Subsection~\ref{sec:tensor169} controls their tensor products after specialization on the line (Lemma~\ref{lem:tensor169}, Proposition~\ref{prop:line169}). Subsection~\ref{sec:whole170} records how the two rank tests with a fixed scalar correction behave under reduction (Lemma~\ref{lem:whole170}). These results combine in Subsection~\ref{sec:move171}, which compares a member of a reduced tuple at a starting parameter with the same member at a suitable candidate parameter (Theorem~\ref{thm:move171}). The family of submodules \eqref{eq:pencil171} required there is built in Subsections~\ref{sec:lang172} and~\ref{sec:pencil173} from the branches of $Y^p-Y=(Z-Z^p)X$ over a ring in which $p$ is nilpotent (Lemma~\ref{lem:wrap172}, Theorem~\ref{thm:pencil173}).}

\subsection{Extracting free modules at half the depth}
\label{sec:half168}

\sectionopening{In this subsection, we extract free modules over the generic ring at half the arithmetic depth, keeping the depth in the line variable unchanged (Theorem~\ref{thm:half168}). The estimates over the polynomial line in \S\ref{sec:chain167} allow torsion; free modules are needed to recover the saving from multiplying the small coranks of many tensor factors in Subsection~\ref{sec:tensor169}.}

Use \S\ref{sec:chain167} with $D=2d$
even, and put
\[
        A'=A/\pi^d A,\qquad B_c=B_{c,t},\qquad
                    B'_c=B_c/\pi^d B_c
\]
for a common $t\ge1$. Use $s_c$ for
reduction on the line at $c$ over
either coefficient ring. Multiplication
by $\pi^d$ identifies $A'$ with
$\pi^d A$ as an $A$-module and similarly
for the polynomial, localized and
truncated modules. Write $\iota$ for
each of these additive injections,
including on coordinate powers.
The normalized length of the image
is half the length in the source, by
the two normalizations.
Divide all ranks, distances and heights
in ambient rank $N$ by $N$ throughout
this section, so the full rank is one.

\begin{theorem}\label{thm:half168}
Take $U\subseteq A(z)^N$. For each
parameter $c$ in a given set let
$F_c\subseteq B_c^N$ be a free direct
summand, with reduction $F'_c$ over
$B'_c$, and set
\[
                   \delta_c=\Delta(s_c U,F_c).
\]
Fix a reference parameter $c_0$.
If $\eta>0$ and $b\ge1$ is an integer
with $H(U)\le b\eta$, then there is a
free direct summand $G\subseteq A'(z)^N$,
generated by polynomial columns of
degrees $<b$, satisfying
\begin{align}
     r(U)-2\eta-\delta_{c_0}
          &\le r(G)\le r(F_{c_0}),           \label{eq:half168}\\
     \partial(s_cG,F'_c)&\le
                          2\partial(s_c U,F_c),\label{eq:out168}\\
     \partial(F'_c,s_cG)&\le
                        \delta_c+\delta_{c_0}+2\eta .
                                                  \label{eq:in168}
\end{align}
The same $G$ works at all parameters.
In addition, with $P=\pi^d A(z)^N$ and
$\tau=2r(U\cap P)-r(U)$, one can arrange
\[
 H(G)\le\min\{(b-1)r(G),\,2H(U)\sum_{a=1}^{b-1}a^{-1}+2(b-1)\tau\},
 \qquad 0\le\tau\le\inf_c\delta_c .
\]
\end{theorem}
\begin{proof}
\proofstep{A bound at half depth}
Write $r_*=r(U)$ for this proof and
let $p_c=\partial(s_c U,F_c)$,
$q_c=\partial(F_c,s_c U)$. Thus
$r(F_c)=r_*-p_c+q_c$. For the constant
module $P=\pi^d A(z)^N$ we have
\begin{equation}\label{eq:cut168}
  r(U\cap P)
     \le r(s_{c_0}U\cap s_{c_0}P)
     \le r(F_{c_0})/2+p_{c_0}
     =(r_*+\delta_{c_0})/2 .
\end{equation}
Indeed intersecting with a fixed
submodule increases the rank over that
of the corresponding intersection for
$F_{c_0}$ by at most the directed
excess. The intersection for $F_{c_0}$
is $\pi^d F_{c_0}$ by the direct
summand property.

\proofstep{Counting lengths}
The bound \eqref{eq:cut168} holds with any $c$ in
place of $c_0$. Moreover multiplication by $\pi^d$ maps
$U$ into $U\cap P$ with kernel $U\cap P$, so $\tau\ge0$.
Write $L=L_b(U)\subseteq A^{Nb}$, using ordinary
unnormalized lengths $\operatorname{len}$ for the next count.
Write $L_j=L\cap\pi^j A^{Nb}$. By \eqref{eq:ht167},
$\operatorname{len} L\ge2dN(br_*-H(U))$.
Moreover $L_d=L_b(U\cap P)$ by coefficientwise divisibility,
so $\operatorname{len} L_d\le dNb(r_*+\tau)$.
It follows that
\[
      \operatorname{len}(L/L_d)
                         \ge dN\big(b(r_*-\tau)-2H(U)\big).
\]
Multiplication by $\pi$ injects
$L_j/L_{j+1}$ into $L_{j+1}/L_{j+2}$
for $0\le j<d$. In fact an entry of
exact order $j$ becomes one of order
$j+1<2d$. Hence
\[
 \dim_{\mathbb k}(L_d/L_{d+1})
 \ge\frac1d\sum_{j=0}^{d-1}\dim_{\mathbb k}(L_j/L_{j+1})
 =\frac{\operatorname{len}(L/L_d)}d
 \ge N\big(b(r_*-\tau)-2H(U)\big).
\]

\proofstep{Construction with a bound on the sum of degrees}
For $1\le a\le b$ reduce the columns of
$\iota^{-1}(L_a(U)\cap\pi^d A[z]^N)$ modulo $\pi$,
and write $l_a$ for their rank over $\mathbb k(z)$.
These lists are nested. The preceding count applies at
each width $a$ without using $H(U)\le a\eta$. It bounds
the dimension over $\mathbb k$ of the reduced space from
below, since the kernel before division is the layer of
order at least $d+1$. Projection onto $l_a$ coordinates
is injective on the rational span for a suitable nonzero
minor, so this dimension is at most $a l_a$. Hence
\[
 l_a/N\ge r_*-\tau-2H(U)/a .
\]
Retain independent reduced columns in order of increasing
width, extending the previous basis until the integer cap
$N r(F_{c_0})$ is reached. At width $a$ their number is
$l'_a=\min(l_a,Nr(F_{c_0}))$. Lift each retained column
at its first selection, of width $a$, to a polynomial
column over $A'$ of degree $e_i\le a-1$ from the indicated
list. The retained reduced columns are independent, so some maximal
minor of them is nonzero over $\mathbb k(z)$. The same minor of the lifts
reduces to it modulo $\pi$ and hence is a unit over
$A'(z)$, so the lifts span a free direct summand $G$ of
rank $l'_b/N$. As $r(F_{c_0})\ge r_*-\delta_{c_0}$,
the bound at $a=b$ gives \eqref{eq:half168}.

Even before capping, the $l_b$ independent lifts span a
free summand whose image under $\iota$ lies in $U\cap P$,
since scalars lift through $A(z)\to A'(z)$. Thus
$l_b/N\le 2r(U\cap P)=r_*+\tau$.
For any width $h\ge b$, multiplying the retained lifts
independently by polynomials of degrees below $h-e_i$
gives an injection into $L_h(G)$ by generic independence.
Counting lengths and letting $h$ increase yields
\[
 H(G)\le\frac1N\sum_i e_i
 \le\frac1N\sum_{a=1}^{b-1}(l'_b-l'_a).
\]
Each difference is bounded both by $l'_b$ and by
$l_b-l_a\le N(2\tau+2H(U)/a)$, proving the stated estimate.
Using lifts at the width of selection avoids assuming that
a degree drop modulo $\pi$ is already present over $A'$.

\proofstep{The excess inequalities}
The construction gives $\iota G\subset U$
since the coefficient homomorphism
$A(z)\to A'(z)$ is surjective, by
lifting numerators and denominators.
Thus even after polynomial saturation
we have $\iota(G^\circ)\subset U^\circ$,
whence $\iota(s_cG)\subset s_c U$.
The intersection of $F_c$ with the
image of $\iota$ is $\iota F'_c$ by
the direct summand property. Therefore
$\partial(s_cG,F'_c)\le2p_c$ by the
length normalizations. In the other
direction
\[
  \partial(F'_c,s_cG)\le
        r_*-p_c+q_c-r(G)+2p_c
                  \le 2\eta+\delta_{c_0}+\delta_c .
\]
This proves both excess inequalities.
\end{proof}

\subsection{Tensor products after specialization on the line}
\label{sec:tensor169}

\sectionopening{In this subsection, we bound the colength of a tensor product of submodules by the colengths of the factors (Lemma~\ref{lem:tensor169}) and apply this to tensor products of the modules of Theorem~\ref{thm:half168} (Proposition~\ref{prop:line169}). The bound must remain useful when the corank of a sum is exponentially small in the number of positions; this is used in Theorem~\ref{thm:move171}. The two nilpotent parameters at a fiber are treated in turn: first take leading coefficients in the line parameter, then count invariant factors in the arithmetic parameter.}

\begin{lemma}\label{lem:tensor169}
Let $A'$ be a local principal ideal
ring of length $d\ge1$, with maximal
ideal $(\pi)$, and $B=A'[w]/w^t$ for
$t\ge1$. Use length $\ell_B$ divided
by $dt$. For $1\le i\le k$ let
$F_i$ be a free $B$-module of rank $f_i$
and $C_i\subseteq F_i$ any submodule.
Let $C$ be the image of $\bigotimes_i C_i$
in $F=\bigotimes_i F_i$, tensoring over
$B$. Then
\begin{equation}\label{eq:tensor169}
          \ell_B(F/C)\le k\sum_i
                       \ell_B(F_i/C_i)\prod_{j\ne i} f_j .
\end{equation}
More precisely, if $x_i=\ell_B(F_i/C_i)\prod_{h\ne i}f_h$,
then
\[
                 \ell_B(F/C)\le\left(\sum_i\sqrt{x_i}\right)^2 .
\]
\end{lemma}
\begin{proof}
Identify $F_i$ with $B^{f_i}$ in fixed
bases. For $0\le j<t$ let $L_{i,j}$
be the $A'$-module of coefficients of
$w^j$ in the elements of $C_i\cap w^jF_i$.
With $\ell_{A'}$ denoting length divided
by $d$, write
\[
        a_{i,j}=\ell_{A'}((A')^{f_i}/L_{i,j}).
\]
The filtration by powers of $w$ gives
$\ell_B(F_i/C_i)=t^{-1}\sum_j a_{i,j}$.

For $0\le l<t$ take arbitrary nonnegative integers $j_i$
with $\sum_i j_i\le l$. The coefficient module at level $l$
of $C$ contains the image of the tensor product over $A'$
of the $L_{i,j_i}$. Indeed take lifts in $C_i\cap w^{j_i}F_i$,
tensor and multiply by $w^{l-\sum_i j_i}$. Its coefficient
at $w^l$ is the desired pure tensor.

Diagonalize each $L_{i,j_i}$ separately, with entries
$\pi^{v_{i,b}}$ for $1\le b\le f_i$, $0\le v_{i,b}\le d$,
using $d$ for a zero entry. For a tensor basis vector
indexed by $(b_1,\ldots,b_k)$ the ordinary colength of
the tensor image is $\min(d,\sum_i v_{i,b_i})$. Summing gives
\[
 \frac1d\sum_{b_1,\ldots,b_k}\min\left(d,\sum_i v_{i,b_i}\right)
 \le\sum_i\frac{\sum_b v_{i,b}}d\prod_{h\ne i} f_h
 =\sum_i a_{i,j_i}\prod_{h\ne i} f_h .
\]

Choose positive weights $\theta_i$ summing to one and put
$j_i(l)=\lceil\theta_i(l+1)\rceil-1$. Their sum is strictly
below $l+1$. Since multiplication by $w$ gives
$L_{i,j}\subseteq L_{i,j+1}$ for $j+1<t$, the $a_{i,j}$
decrease weakly. Put $a_{i,t}=0$. Then
\[
\begin{aligned}
 \sum_{l=0}^{t-1}a_{i,j_i(l)}
 &=\sum_{h=0}^{t-1}(a_{i,h}-a_{i,h+1})
                   \#\{0\le l<t:\theta_i(l+1)\le h+1\}\\
 &\le \theta_i^{-1}\sum_{h=0}^{t-1}a_{i,h}.
\end{aligned}
\]
Thus summing the coefficient bounds and dividing by $t$
gives $\ell_B(F/C)\le\sum_i x_i/\theta_i$.
Take weights proportional to $\sqrt{x_i}+\epsilon$ and
let $\epsilon\downarrow0$ for the sharper estimate.
Equal weights give \eqref{eq:tensor169}.
\end{proof}

The dependence on $k$ in this estimate
cannot in general be replaced by an
absolute constant. If $d,t\ge k$ and
all $C_i=(\pi,w)\subset B$, their
tensor image is the $k$-th power of
this ideal. Its ordinary colength is
$\sum_{j=0}^{k-1}(k-j)=k(k+1)/2$ by
the same filtration. The sum of the
individual colengths is only $k$.

In fact the coefficient $k$ is optimal uniformly in $d,t$.
Take $C_i=(\pi,w)^{m_i}$ for positive integers $m_i$ with
$S=\sum_i m_i\le\min(d,t)$. The image is $(\pi,w)^S$.
The coefficient ideal in degree $j<S$ is precisely
$(\pi^{S-j})$, by the monomial generators, and is full
thereafter. Thus the ratio of the ordinary colength of
the image to the sum of the individual colengths is
$S(S+1)/\sum_i m_i(m_i+1)$. For equal $m_i$ tending to
infinity this tends to $k$. For fixed positive integer
proportions and a growing common multiplier, the ratio
to the sharper bound also tends to one, since
$\sqrt{m_i(m_i+1)}=m_i+O(1)$.

\begin{proposition}\label{prop:line169}
Use the setting of Theorem~\ref{thm:half168}
on $k$ independent positions of respective
ambient ranks $N_i$, with a common
$b,\eta,c_0,t$. Use data $U_i,F_{i,c}$
with
\[
         r(F_{i,c})\le\lambda,\qquad
         \Delta(s_c U_i,F_{i,c})\le\delta_c
\]
for all positions, where ranks and
distances are normalized by $N_i$.
Let $N=\prod_i N_i$ and divide ranks
and heights of the joint space by $N$.
Put
\[
                 U_*=k\lambda^{k-1},\qquad
                 T_c=\bigotimes_i F'_{i,c},
                         \qquad\lambda>0.
\]
There is a free direct summand
$G\subseteq A'(z)^N$ of height at most
$b U_*$ such that
\begin{align}
     \partial(T_c,s_cG)
         &\le k U_*(\delta_c+\delta_{c_0}+2\eta),
                                          \label{eq:left169}\\
     \partial(s_cG,T_c)
         &\le k U_*(\delta_c+\delta_{c_0}+2\eta)
                         +U_*(\delta_c+\delta_{c_0}).
                                          \label{eq:right169}
\end{align}
\end{proposition}
\begin{proof}
Take $G=\bigotimes_i G_i$ from
Theorem~\ref{thm:half168}. Tensoring
bases extending bases of the free
summands shows this is a free direct
summand of rank at most
$\min(1,\lambda)^k$ after normalization.
Write $g_i=r(G_i)$ and let $D_i$ be the sum of the
degrees of the chosen columns in position $i$ divided by
$N_i$. By the proof of Theorem~\ref{thm:half168},
\[
 D_i\le\min\left\{(b-1)g_i,\,
       2H(U_i)\sum_{a=1}^{b-1}a^{-1}+2(b-1)\tau_i\right\},
 \qquad \tau_i=2r(U_i\cap\pi^d A(z)^{N_i})-r(U_i).
\]
The degree of a tensor column is at most the sum of the
individual degrees. Counting the independent polynomial
multiples below a common cutoff as in that proof gives
\[
 H(G)\le\sum_i D_i\prod_{j\ne i}g_j
       \le k(b-1)\min(1,\lambda)^k\le b U_* .
\]
This also covers zero factors without division by $g_i$.

Polynomial representatives show that
$s_c G$ contains the tensor image of
all $s_cG_i$. Therefore $T_c\cap s_cG$
contains the tensor image of the
$C_i=F'_{i,c}\cap s_c G_i$. Apply
Lemma~\ref{lem:tensor169} with
$w=z-c$ and $F_i=F'_{i,c}$. Dividing
by $N$ gives
\[
 x_{i,c}=\partial(F'_{i,c},s_cG_i)\prod_{j\ne i}r(F_{j,c}),
 \qquad
 \partial(T_c,s_cG)\le\left(\sum_i\sqrt{x_{i,c}}\right)^2
                  \le k\sum_i x_{i,c}.
\]
Now \eqref{eq:in168} gives
\eqref{eq:left169}.

Also $r(G)\le r(T_{c_0})$ by
\eqref{eq:half168}, and
$|r(F_{i,c})-r(F_{i,c_0})|
\le\delta_c+\delta_{c_0}$ by rank
preservation and comparison with $U_i$.
Expanding the difference of products one position at a time gives
\[
 r(G)-r(T_c)\le r(T_{c_0})-r(T_c)
 \le U_*(\delta_c+\delta_{c_0}).
\]
This proves \eqref{eq:right169}.
\end{proof}

\subsection{Rank tests with a fixed scalar correction}
\label{sec:whole170}

\sectionopening{In this subsection, we record the form of the two tests of \S\ref{sec:rule138} that can be used through successive reductions (Lemma~\ref{lem:whole170}). The multivalued rank used to normalize the numerical test will always be the original one. The same loss identity gives \eqref{eq:compare170} and enters Corollary~\ref{cor:initial178}, and Lemma~\ref{lem:external170} converts approximations by relation images into approximations by external values.}

For a relation $\mathcal R$ from $E$ to
$V$ and submodule $X\subseteq E$ put
\[
     W=\mathcal R\cap(X\oplus V),\qquad
     L=\mathcal R\cap(X\oplus0),\qquad
     Y=\mathcal R[X].
\]
For a fixed number $j$ and a fixed
normalization of ranks write
\[
    Q_+=r(W)-j,\qquad Q_-=r(L),\qquad
    T=Q_++Q_- .
\]
Always $r(Y)=j+Q_+-Q_-$. For $j$ equal
to the multivalued rank these are exactly
the two scalar tests in
\S\ref{sec:rule138}. Given a reduction
$s$ satisfying the assumptions of
Lemma~\ref{lem:whole155}, put hats on
the quantities recomputed from
$s\mathcal R,sX$ with the \emph{same}
number $j$. Recall $\mathcal A_s$ from
\S\ref{sec:whole155}.

\begin{lemma}\label{lem:whole170}
We have $\widehat Q_\pm\ge Q_\pm$ and
\begin{equation}\label{eq:whole170}
     \widehat T=T+\mathcal A_s(X),\qquad
     \Delta(\widehat Y,sY)\le\mathcal A_s(X).
\end{equation}
On each side changing the submodule by
distance $u$ changes $T$ by at most
$2u$, and changes the image by distance
at most $u$.
For reduction of number field subspaces
at a fixed embedding as in
\S\ref{sec:valuation142} let $s_k,s_{2k}$
denote depths $k,2k$ in powers of $p$,
with $k\ge1$ integral. Then
\begin{equation}\label{eq:depth170}
          \mathcal A_{s_{2k}}(X)\le
            \mathcal A_{s_k}(X)\le
                        2\mathcal A_{s_{2k}}(X).
\end{equation}
\end{lemma}
\begin{proof}
The two increases of $Q_\pm$ are the
intersection losses making up
$\mathcal A_s$. Put $u_\pm=\widehat Q_\pm-Q_\pm$,
$D=\widehat Y\cap sY$ and let $C$ be the projection of
$sW$ to $sV$. Then $C\subseteq D$ and the projection kernel
$K$ lies in $\widehat L$. Thus
\[
 \xi=r(D)-r(C)+r(\widehat L)-r(K)\ge0,\qquad
 r(D)=r(W)-r(\widehat L)+\xi .
\]
Subtracting from the two image ranks gives
\[
 \partial(\widehat Y,sY)=u_+-\xi,\qquad
 \partial(sY,\widehat Y)=u_--\xi .
\]
In particular the exact distance is $\mathcal A_s(X)-2\xi$.
If several rank-preserving, inclusion-preserving reductions
are composed, with the image recomputed at each stage and
the same $j$ throughout, the final distance from the
successively reduced original image is at most the final
$T$ minus the initial $T$, less twice the sum of these
$\xi$'s. Indeed each reduction contracts distance by
inclusion of the reduced intersection in the new intersection.
Apply the triangle inequality at each stage and telescope.
This argument does not identify reduction from depth $2k$
to depth $k$ on arbitrary torsion submodules with a
rank-preserving operation.
Intersection is a contraction of directed
excess, and the image contraction follows
as in Lemma~\ref{lem:relation138} using
only additivity of lengths. Finally
each of the two arithmetic intersection
losses is a sum of terms $\min(v/k,1)$,
up to the common dimension normalization,
with $v\ge0$ independent of $k$, by the
diagonalization of the combined column
lattice in Proposition~\ref{prop:det142}.

For clarity, the projection onto rows
of a maximal rank minor of least
valuation preserves the length of the
image at every depth. Each omitted row
is a linear combination over the field
of the chosen rows, and Cramer's rule
on the chosen columns gives integral
coefficients by minimality of the
valuation. Thus the other rows are
recovered integrally after reduction.

Now a direction with image ideal
of valuation $v$ has cokernel of this
normalized length after reduction.
Apply $\min(v/(2k),1)\le\min(v/k,1)
\le2\min(v/(2k),1)$ term by term.
\end{proof}

For example, suppose $T\ge B-2\epsilon$
and $\Delta(Y,P)\le\epsilon$ over the
number field, for a prescribed value
$P$. If $\widehat T\le B+a\epsilon$
when recomputed at depth $2k$, then at
that depth
\begin{equation}\label{eq:compare170}
             \Delta(\widehat Y,s_{2k}P)
                         \le (a+3)\epsilon .
\end{equation}
At depth $k$ the analogous bound for
the recomputed image is $(2a+5)\epsilon$.
Indeed the loss at depth $2k$ is at most
$(a+2)\epsilon$. Apply
\eqref{eq:whole170}--\eqref{eq:depth170}
and contraction of the distance between $Y$ and $P$.

Here and below the reductions of
prescribed values coming from the field
are free direct summands, by the
identity-minor basis at the given place.

\subsubsection{A sufficient condition on the placement of values}
An approximation by a relation image
independent of a choice of internal
coordinates can sometimes be converted
to one whose value uses no such
coordinates. The following elementary
fact provides this conversion in finite
dimension.

\begin{lemma}\label{lem:external170}
Let $E,P,P'$ be nonzero finite-dimensional
spaces over any field. Suppose
$Y\subset E\otimes P$ and
$Y'\subset E\otimes P'$ are extended
by the other full coordinate to
$E\otimes P\otimes P'$. Then there
exists $Z\subset E$ satisfying
\[
      \Delta(Y,Z\otimes P\otimes P')
                                         \le\Delta(Y,Y').
\]
Use the same dimension normalization
on both sides.
The conclusion holds also for finite free modules over a
commutative local ring of finite length, with submodules
$Y,Y',Z$ and normalized lengths. More generally one may
replace the distance on both sides by the same nonnegative
weighted sum of the two directed excesses.
\end{lemma}
\begin{proof}
Choose a basis of $P'$ and filter the full tensor product
by the first $i$ basis vectors of $P'$. For a submodule $S$
let $S_i\subset E\otimes P$ be the image of its intersection
with the $i$-th filtration step in the corresponding quotient.
Use the same length divisor on every graded piece as on
the full module. Additivity gives $r(S)=\sum_i r(S_i)$.
Since $(S\cap T)_i\subseteq S_i\cap T_i$, we have
\[
             \sum_i\partial(S_i,T_i)\le\partial(S,T).
\]
Write $Y_0$ for the original submodule before adjoining $P'$.
Every graded piece of the extended $Y$ is $Y_0$.
For the extended $Y'$ the pieces are $Z_i\otimes P$,
where $Z_i\subseteq E$ are obtained by the same filtration
before adjoining $P$. Indeed a basis of $P$ expresses the
extension as a direct sum of copies with the same filtration.
Apply the inequality in both orders and add with the
specified weights. One index contributes at most the
total weighted distance divided by the rank of $P'$.
Taking $Z=Z_i$ and restoring all copies gives the claim.

For later use, over a field of characteristic different
from two a subspace invariant under signed permutations
in the last factor is itself extended from the other factors.
Subtracting a single sign change from the identity and
dividing by two gives each coordinate projection, and
permutations identify the resulting slices.
\end{proof}

For application of this lemma to
individual lifts it suffices to know
the distance to a second copy using
independent polynomial coordinates.
One must still realize the ranks of
the prescribed old tuple jointly.

The two scalar tests alone do not
ensure the distance hypothesis. For
the identity relation and
$Y=E\otimes P_0$ with $P_0$ of half
the dimension of $P$, the tests are
$1/2,0$ after normalization, while
every $Z\otimes P$ has distance $1/2$
to $Y$, since the intersection is
$Z\otimes P_0$.

\subsection{Moving a reduced tuple member}
\label{sec:move171}

\sectionopening{In this subsection, we establish the comparison needed when the other entries of the tuple are already fixed over a truncated valuation ring (Theorem~\ref{thm:move171}). It combines Proposition~\ref{prop:line169} with Lemma~\ref{lem:whole170}. The comparison requires two arithmetic depths: we measure the two rank tests at the greater depth and compare intersections at the smaller one. The family of submodules \eqref{eq:pencil171} is constructed in Subsections~\ref{sec:lang172}--\ref{sec:pencil173}, and the theorem is applied in Theorem~\ref{thm:line176} and Proposition~\ref{prop:grid179}.}

Use $A,A',B_c,B'_c$ and $s_c$ as in
\S\ref{sec:half168}. Use $k\ge1$ tensor
positions as in Proposition~\ref{prop:line169}.
In position $i$ normalize ranks, distances
and heights by the target dimension $N_i$
throughout, including on the entire domain
and on the relation.
On the tensor product use the product
of the target dimensions.

Let the parameter set consist of a
starting point $c_0$ and a nonempty
finite candidate set $\mathcal C$, all
with distinct residues in the residue
field of $A$ after duplicates have
been removed. We allow $c_0\in\mathcal C$.

In position $i$ take a target space
$A^{N_i}$ and a relation $\mathcal R_i$
from a finite direct sum $E_i$ of finite free $A$-modules
to it. The relation may be any submodule of $E_i\oplus A^{N_i}$.
For each $c$ take a submodule $X_i(c)\subseteq E_i$
and a prescribed direct summand $P_i(c)\subseteq A^{N_i}$,
free with free complement. Denote its
reduction over $A'$ by $P'_i(c)$.
Put
\[
     I(c)=\sum_i\widetilde {P'_i(c)}
                              \subseteq (A')^N,\qquad
     N=\prod_i N_i,\qquad U_*=k\lambda^{k-1}.
\]
Tildes extend by the full other factors.
Write $Y_i(c)=\mathcal R_i[X_i(c)]$
and $T_i(c)$ for the sum of the two
tests of \S\ref{sec:whole170} with a
fixed scalar correction $j_i$ per
position.

Fix $a\ge0$, $\epsilon,\lambda>0$ and
$B\in\R$. Assume
\begin{align}
     T_i(c)&\ge B-2\epsilon,
             &T_i(c_0)&\le B+a\epsilon ,\label{eq:lev171}\\
     \Delta(Y_i(c),P_i(c))&\le T_i(c)-B+3\epsilon .
                                           \label{eq:approx171}
\end{align}
Assume $1-r(P_i(c))\le\lambda$ whenever
$T_i(c)\le B+(a+5)\epsilon$.

The upper bound at the starting point must be checked
after reduction. The remaining bounds hold, for example,
for lifted
points with both scalar lower bounds
over the field, approximation of the prescribed value
within $\epsilon$ and the corank excess
in \eqref{eq:lambda150} with $s\ge a$.
Indeed $T_i(c)$ on reduction only
increases by \eqref{eq:whole170}. The
loss is at most $T_i(c)-B+2\epsilon$,
giving \eqref{eq:approx171}. For the
corank, the unreduced tests satisfy
$q_+\ge b_+-\epsilon$ and
$q_-\le b_-+(a+6)\epsilon$ when
$B=b_++b_-$ and the stated upper bound
holds after reduction. Apply
\eqref{eq:image138}, allowing $\epsilon$
for the approximation of the prescribed value. This uses
$j_i$ equal to the original multivalued
rank.

For each $i$ require a submodule $S_i$
over $A(z)$ with
\begin{equation}\label{eq:pencil171}
        H(S_i),\,H(S_i^\perp)\le H,\qquad
           \Delta(s_c S_i,X_i(c)\otimes_A B_c)
                                      \le\epsilon .
\end{equation}
The distance comparison may be made
after invertible maps on the source and target modules
over $B_c$ preserving
the relation and the actual value.

For example a common invertible map
on an internal coordinate, including
its action across all summands, works
when the relation and actual value
are extended by the full coordinate.
Such comparisons preserve the tests
and the distances between values used below.

\begin{theorem}\label{thm:move171}
Let $b=\lceil H/\epsilon\rceil+1$.
Under these conditions suppose
\begin{equation}\label{eq:many171}
        |\mathcal C|\ge\frac{2kH+b}{\epsilon t}.
\end{equation}
For any fixed submodule $P\subseteq(A')^N$
there exists $c\in\mathcal C$ such that
\begin{align}
   T_i(c)&\le B+(a+5)\epsilon\qquad (1\le i\le k),
                                             \label{eq:level171}\\
   \partial(P,I(c_0))
      &\le\partial(P,I(c))
             +\big(k(7a+47)+3a+22\big)\epsilon U_* .
                                             \label{eq:slide171}
\end{align}
There is no freeness requirement on $P$.
In fact one may replace $b$ in the numerator of
\eqref{eq:many171} by $b-1$ and simultaneously replace the
coefficient in \eqref{eq:slide171} by
\[
                   k(4a+28)+2a+16+2/k .
\]
\end{theorem}
\begin{proof}
\proofstep{Good candidates}
Let $V_i=\mathcal R_i[S_i]$ over $A(z)$
and $T_i$ the sum of the tests on $S_i$ with the
same correction. Write $L_i(c)$ for
the sum of the two losses in
\eqref{eq:whole170} at $s_c$.
All constant modules are extended
exactly and preserve intersections
and ranks. For example this follows
over $B_c$ by writing the extension
as $t$ copies over $A$, and over
$A(z)$ by diagonalization for the
rank of the map computing a sum.
Consequently \eqref{eq:whole170} and
\eqref{eq:pencil171} imply
\begin{align}
      |T_i(c)-T_i-L_i(c)|&\le2\epsilon ,
                                           \label{eq:T171}\\
      \Delta(s_cV_i,P_i(c)\otimes_A B_c)
          &\le L_i(c)+T_i(c)-B+4\epsilon .
                                           \label{eq:Y171}
\end{align}
Indeed for the second inequality allow
$L_i(c)$ for the image loss, $\epsilon$
for the change of submodule, and then use
\eqref{eq:approx171}. By
\eqref{eq:loss167}, since the relation
is constant,
\[
             \sum_{c\in\mathcal C} t L_i(c)\le 2H .
\]
Call $c\in\mathcal C$ good if
$\sum_i L_i(c)\le\epsilon$. By \eqref{eq:many171},
\[
 \min_{c\in\mathcal C}\sum_i L_i(c)
 \le\frac{2kH}{t|\mathcal C|}\le\epsilon .
\]
Here and below the smaller threshold suffices, including
$H=0$ since the candidate set is nonempty.
From \eqref{eq:T171} at $c_0$,
$T_i+L_i(c_0)\le B+(a+2)\epsilon$.
Thus every good candidate satisfies \eqref{eq:level171}.
Write $d_i(c)$ for the distance in \eqref{eq:Y171}.
For every good $c$,
\[
\begin{aligned}
 d_i(c_0)&\le L_i(c_0)+(a+4)\epsilon,\\
 d_i(c)&\le T_i-B+6\epsilon+2L_i(c),\\
 d_i(c_0)+d_i(c)&\le (2a+12)\epsilon+2L_i(c)=:D_i(c).
\end{aligned}
\]
The generic test value cancels in this last estimate.

\proofstep{Tensor products}
In each position independently choose a reference $h_i$
minimizing $d_i$ on the union of $\{c_0\}$ and the good
candidates. Fix these references before selecting the final
candidate. For $x=c_0$ and $x=c$ we have
$d_i(x)+d_i(h_i)\le D_i(c)$, since $h_i$ does at least
as well as the other endpoint.
Use the construction of Proposition~\ref{prop:line169}
with reference $h_i$ in Theorem~\ref{thm:half168} for factor
$i$, using $U_i=V_i^\perp$,
$F_{i,x}=(P_i(x)\otimes_A B_x)^\perp$ and $\eta=\epsilon$.
Indeed duality
preserves distance by the annihilator
identities of \S\ref{sec:chain167} and
$H(U_i)\le H$ by \eqref{eq:rel167}.
Their ranks at the specified fibers
satisfy the bound $\lambda$ for
$F_{i,c}$. The module denoted by $T_c$
in that proposition is the constant
extension of $I(c)^\perp$ to $B'_c$.
This follows by extending bases of
the individual free direct summands,
as in \eqref{eq:ind151}. Thus we
obtain a single $G$ of height at most $(b-1)U_*$
by the degree estimate in that proof.

For clarity, write $\overline D(c)=k^{-1}\sum_i D_i(c)$.
For $x=c_0,c$ the individual inward excesses are at most
$D_i(c)+2\epsilon$ by \eqref{eq:in168}. Thus
Lemma~\ref{lem:tensor169} and the bound $\lambda$ on
the other ranks give
\[
 \partial(I(x)^\perp,s_xG)
 \le k\lambda^{k-1}\sum_i(D_i(c)+2\epsilon)
 = kU_*(\overline D(c)+2\epsilon).
\]
Also $r(G_i)\le r(F_{i,h_i})\le\lambda$ and
$r(F_{i,h_i})-r(F_{i,c})\le d_i(h_i)+d_i(c)$ by comparison
with $r(U_i)$. Telescoping the product of ranks gives
$r(G)-r(I(c)^\perp)\le U_*\overline D(c)$.
Consequently reversing the last excess at $x=c$ contributes
at most $U_*\overline D(c)$. No joint point with all
the separately chosen reference values is needed.

\proofstep{Choosing the final candidate}
Put $l(c)=\sum_i L_i(c)$ and
$e(c)=L_{s_c}(G,P^\perp)/U_*$ over $A'$.
By \eqref{eq:loss167} applied to $G$ and the constant
$P^\perp$, we have
\[
      t\sum_{c\in\mathcal C}(l(c)+e(c))\le 2kH+b-1 .
\]
This includes even the candidates where no comparison with
$G$ was required. Choose $c$ with $l(c)+e(c)\le\epsilon$.
It is good. Suppress scalar extensions of constants.
Specializing the generic excess at $c_0$ can only decrease
it, while at $c$ the decrease is exactly $U_*e(c)$. Thus
\[
\begin{aligned}
 \partial(P,I(c_0))
 &\le \partial(I(c_0)^\perp,s_{c_0}G)+\partial(G,P^\perp)\\
 &\le \partial(I(c_0)^\perp,s_{c_0}G)+U_*e(c)
       +\partial(s_cG,I(c)^\perp)+\partial(P,I(c)).
\end{aligned}
\]
The extra error divided by $U_*$ is at most
\[
 2k(\overline D(c)+2\epsilon)+\overline D(c)+e(c)
 =\big(k(4a+28)+2a+12\big)\epsilon+(4+2/k)l(c)+e(c).
\]
Using the joint bound proves the sharper assertion and
hence \eqref{eq:slide171}.
\end{proof}

For example when $k\le m$,
$\epsilon=m^{-10}$ and
$0\le a\le m^5+C$ for a fixed $C$,
the error term in \eqref{eq:slide171} is
at most $10m^{-4} U_*$ for all sufficiently
large $m$. The estimate uses the
dependence on $k$ in \eqref{eq:tensor169}.
Simply multiplying the ranks of arbitrary
nonfree quotients could change the
error by much more.

\subsection{A polynomial family over a ring with nilpotent prime}
\label{sec:lang172}

\sectionopening{In this subsection, we construct the fibers of the family of submodules for \eqref{eq:pencil171}. The equation $Y^p-Y=(Z-Z^p)X$ interpolates the incidences in a plane over $\mathbb F_p$; here $p$ need only be nilpotent. We bound the degrees of the branch conditions (Lemma~\ref{lem:degree172}), which must account for that difference, including when a translated index passes through $p$, and we compare the solution modules with modules of multiples of fixed polynomials (Lemma~\ref{lem:wrap172}). The family over the slope line is treated in Subsection~\ref{sec:pencil173}.}

Use a local principal ideal ring $A$
as in \S\ref{sec:chain167} with residue
characteristic $p$, and fix $D\ge1$
such that $p^D=0$ in $A$. Here $D$
need not be the length of $A$.
Identify elements of $\mathbb F_p$
with integer representatives between
$0$ and $p-1$ when evaluating polynomials
over $A$. Index arithmetic in
$\mathbb F_p$ is distinguished by
brackets $[\ ]_p$ when necessary.
Put $S(Z)=Z-Z^p$ and take positive
integers $a,N$ with $D+a\le N$.

\subsubsection{The branches}
For $j,h\in\mathbb F_p$ there is a
unique solution in $A[Z,x]/x^N$ of
\begin{equation}\label{eq:branch172}
      \beta^p-\beta=S(Z)(j+x),\qquad
      \beta\equiv h-Zj\pmod{(p,x)}.
\end{equation}
For each $c\in\mathbb F_p$, write
$B=A[Z]/(Z-c)^a$. For each
$l\in\mathbb F_p$ there is a unique
solution in $B[X]$ of
\begin{equation}\label{eq:sheet172}
        \zeta^p-\zeta=S(Z)X,\qquad
        \zeta\equiv l\pmod{(p,Z-c)} .
\end{equation}
In both cases iterate $y\mapsto y^p-b$
with the indicated right side $b$,
starting from the prescribed residue.
The starting error belongs to the
indicated ideal $I$ by the binomial
formula in characteristic $p$. If
$y-y'\in I^i$ for $i\ge1$, then
$y^p-(y')^p\in I^{i+1}$ by binomial
expansion and $p\in I$. Since $I$ is
nilpotent, iteration gives existence
and the same argument gives uniqueness. More precisely,
$I^{D+N-1}=0$ in the first case and $I^{D+a-1}=0$
in the second, by counting powers of the two generators.
If $I^m=0$, then $m-1$ iterations suffice, since the
difference between the next two iterates belongs to $I^m$.

Write the solutions as $\beta_{jh}$
and $\zeta_l$. Every nonnegative power
of $\zeta_l$ has $X$-degree at most
$D+a-2$, since it is a polynomial in
$S(Z)X$ with constant coefficients in $A$ and
$S(Z)\in(p,Z-c)$ by $c^p\equiv c\bmod p$.
The differences $\zeta_l-\zeta_{l'}$
are units in $B[X]$ for $l\ne l'$,
as they are congruent to a unit modulo
a nilpotent ideal. Moreover in $B[x]/x^N$,
\begin{equation}\label{eq:match172}
        \beta_{j,[l+cj]_p}(Z,x)=\zeta_l(j+x).
\end{equation}
Both solve the same equation and have
the same residue modulo $(p,Z-c,x)$,
so the same uniqueness proof applies.

\begin{lemma}\label{lem:degree172}
Suppose $P(Z,X,Y)$ has degrees less
than $a,N,p$ in the respective variables.
For $0\le i<N$ write
\[
    J_{j,h,i}(P)=[x^i]P(Z,j+x,\beta_{jh}(Z,x)).
\]
This polynomial in $Z$ has degree at most
\begin{equation}\label{eq:deg172}
                a-1+p-1+p(D-1+i).
\end{equation}
In fact one may subtract $s_p(D-1+i)$ from this bound,
where $s_p$ denotes the sum of the base $p$ digits.
\end{lemma}
\begin{proof}
Put $\alpha=h-Zj$. At each iteration the difference from
$\alpha$ is a sum of terms
\[
 p^v x^u C(Z),\qquad n=u+v\ge1,\qquad
 \deg C\le pn+1-s_p(n).
\]
Indeed the first difference has constant term in $x$
equal to $\alpha^p-\alpha-S(Z)j$, divisible by $p$
over the integers, and linear coefficient $-S(Z)$.
Both have degree at most $p$ in $Z$ and weight $n=1$.

Suppose the assertion holds for the current difference $R$.
The next difference is the first difference plus
$(\alpha+R)^p-\alpha^p$. In a term with $k$ factors from
$R$, $1\le k<p$, the binomial coefficient supplies one
factor of $p$. If the chosen weights are $n_1,\ldots,n_k$,
the new weight is $n=1+\sum n_i$, and the degree is at most
\[
 (p-k)+\sum_{i=1}^k(pn_i+1-s_p(n_i))
       =pn-\sum_i s_p(n_i)\le pn+1-s_p(n).
\]
Here each carry decreases the digit sum by $p-1$.
In $R^p$ every mixed multinomial coefficient is divisible
by $p$, since the factorials in its denominator have
arguments below $p$. The same calculation applies with
$k=p$. A pure power of one term has weight $pn_1$ and
degree at most $p(pn_1+1-s_p(n_1))$, which suffices since
$s_p(pn_1)=s_p(n_1)\ge1$. This proves the induction,
discarding terms with $v\ge D$ or $u\ge N$.

In $\beta_{jh}^b$ with $0\le b<p$ the unchanged factors
$\alpha$ each contribute at most one degree. Thus a product
of total weight $n$ has degree at most $pn+b-s_p(n)$,
also for $n=0$. In the coefficient of $x^i$ after including
the powers of $j+x$, one has $n\le i+D-1$ for surviving
terms. Since $s_p(n+1)\le s_p(n)+1$, the function
$pn-s_p(n)$ increases with $n$. Adding at most $a-1$
from the original $Z$ powers proves the refinement.

For $D=1$ the refinement is attained whenever $s_p(i)<p$.
Indeed choose $j=1$ and $P=Z^{a-1}Y^{p-1}$. In characteristic
$p$ the branch is
\[
 \alpha-\sum_{p^r<N,\ r\ge0}(S(Z)x)^{p^r},
\]
as substitution verifies. To obtain $x^i$ the multiplicities
of the selected powers must be the digits of $i$, since
there are at most $p-1$ factors. The remaining factors
contribute $\alpha^{p-1-s_p(i)}$. The multinomial coefficient
is a unit, and both $\alpha$ and $S(Z)$ have unit leading
coefficients, giving the claimed degree.
\end{proof}

\subsubsection{An isomorphism common to all the cutoffs}
Identify the free module of the
polynomials $P$ in Lemma~\ref{lem:degree172}
with polynomials in $X,Y$ of the
specified degrees over $B$, using
the representatives of degree $<a$
in $Z$. For each $l\in\mathbb F_p$
choose an integer $b_l\in[0,p-1]$.
The $A$-linear map
\begin{equation}\label{eq:phi172}
    \Phi_c(P)=
        \left(\left[P(Z,X,\zeta_l(X))\bmod X^N\right]
                              (X+b_l)\right)_{l\in\mathbb F_p}
\end{equation}
is an isomorphism onto
$\bigoplus_l B[X]_{<N}$. In the brackets
first take the unique polynomial
representative of degree $<N$ in $X$,
then translate that polynomial.
Indeed over $B[X]/X^N$ evaluation in
$Y$ has Vandermonde determinant a unit
by the unit differences. Translation
is invertible on the degree-bounded
polynomial space. It need not be defined
on the quotient by $X^N$.

In particular the inverse first translates the $l$-th component of an element of the target by
$-b_l$, then interpolates in $Y$ over $B[X]/X^N$ using
the basis
\[
 \prod_{l'\ne l}\frac{Y-\zeta_{l'}(X)}
                        {\zeta_l(X)-\zeta_{l'}(X)} .
\]
Taking representatives first in $X$ and then in $Z$ recovers
the argument $P$. Neither map depends on the cutoff or jet orders.

Fix integers $0\le e_{jh}\le N$ and
$0\le q\le N$. Impose on $P$ the
cutoff
\begin{equation}\label{eq:trim172}
   \deg_X P<n_q,\qquad n_q=(q-D-a)^+ ,
\end{equation}
where a zero cutoff means the zero
space. Require also
\begin{equation}\label{eq:cell172}
       J_{j,h,i}(P)\equiv0\pmod{(Z-c)^a}
                      \qquad(0\le i<e_{jh})
\end{equation}
and denote the resulting module by $K_c$.
All polynomial components for $K_c$ have
degree $<q$, since \eqref{eq:trim172}
and the degree bound on $\zeta_l^b$
ensure that the truncation in
\eqref{eq:phi172} discards nothing.

By \eqref{eq:match172}, before the
translation the $l$-th component is
divisible by
$(X-j)^{e_{j,[l+cj]_p}}$ for every $j$.
Indeed the indicated jets vanish modulo
$(Z-c)^a$.

Suppose integers $0\le r_j\le N$ are
chosen so that
\begin{equation}\label{eq:promise172}
      r_j\le e_{[j+b_l]_p,[l+c(j+b_l)]_p}
                         \qquad\text{for all }j,l .
\end{equation}
Let $W_c$ be the direct sum over $l$
of the same submodule
$V_q(\prod_j(X-j)^{r_j})$ over $B$.
Normalize dimensions and distances
by the length of the full space,
of rank $paN$ over $A$. Put
$m_0=(pN)^{-1}\sum_{j,h}e_{jh}$.

\begin{lemma}\label{lem:wrap172}
With these choices,
\begin{equation}\label{eq:wrap172}
       \partial(\Phi_c K_c,W_c)
                      \le \frac{p(D-1)}{2N},\qquad
       r(K_c)\ge n_q/N-m_0 .
\end{equation}
More precisely, write $e(j,l)=e_{[j+b_l]_p,[l+c(j+b_l)]_p}$
and
\[
 M_D(e,r)=\frac1D\max_{0\le k\le r,\ k\in\mathbb Z}
                      k(D-e+r-k).
\]
Then
\[
 \partial(\Phi_c K_c,W_c)
 \le \frac1{pN}\sum_l\sum_{j=p-b_l}^{p-1} M_D(e(j,l),r_j)
 \le \frac{\lfloor D^2/4\rfloor}{DpN}\sum_l b_l .
\]
\end{lemma}
\begin{proof}
The second assertion of \eqref{eq:wrap172} counts the linear
equations in \eqref{eq:cell172}. Each has target $B$ of
rank $a$ over $A$. For the first put $u=[j+b_l]_p$,
$e=e(j,l)$, $r=r_j$ and $T=X-j$. By \eqref{eq:promise172}
we have $e\ge r$. The translated component is divisible by
$(X+b_l-u)^e$, which gives the required order unless
$j\ge p-b_l$. In that case the remainder modulo $T^r$
belongs to the image of multiplication by $(T+p)^e$
on $B[T]/T^r$. We may assume $r>0$.

\proofstep{Length of the remainder image}
First form this multiplication matrix over the rational
numbers with denominators prime to $p$. Its entry in row
$i$ and column $j'$ indexed from zero is zero for $i<j'$
and otherwise is
$\binom{e}{i-j'}p^{e-i+j'}$. The determinant is $p^{er}$.
Diagonalize by invertible row and column operations, each
time taking a pivot of least $p$-adic order, clearing its
row and column and removing its unit factor. This gives
diagonal entries $p^{v_1},\ldots,p^{v_r}$ in nondecreasing
order of exponent. The ideal generated by the minors of
size $k$ is unchanged, by multilinearity and invertibility.
Each determinant term has order at least $ke$ minus the
sum of row indices plus the sum of column indices. Taking
the largest possible rows and smallest columns gives
\[
                 \sum_{i=1}^k v_i\ge k(e-r+k).
\]
The operations remain invertible over $B$ since denominators
prime to $p$ are units. The lengths of $p^iB/p^{i+1}B$
are nonincreasing by multiplication by $p$, so
$\operatorname{len}(p^vB)/\operatorname{len}(B)\le(1-v/D)^+$.
Consequently the image length divided by the length of $B$
is at most
\[
 \sum_i(1-v_i/D)^+
 =\max_{0\le k\le r}\left(k-D^{-1}\sum_{i=1}^k v_i\right)
 \le M_D(e,r)\le\lfloor D^2/4\rfloor/D.
\]
In particular no loss occurs if $e-r\ge D-1$.

All remainders vanish precisely when the components lie in
the required product ideals, since distinct $j$ have unit
differences. The length of the simultaneous image is at most
the sum of the individual image lengths. Dividing by $pN$
in units of $\operatorname{len}(B)$ proves the refinement,
and $\lfloor D^2/4\rfloor/D\le(D-1)/2$ gives
\eqref{eq:wrap172}.

For the single remainder map the uniform constant is sharp.
Take $A=\mathbb Z/p^D\mathbb Z$, $D\ge2$ and
$e=r=\lfloor D/2\rfloor$. The determinant gives
$\sum_i v_i=r^2$, and the minor bound at $k=r-1$
gives $v_r\le2r-1<D$. Since $B$ is free over $A$,
the relative length is exactly $r-r^2/D=\lfloor D^2/4\rfloor/D$.
This does not assert simultaneous attainment on $K_c$.
\end{proof}

The correction is necessary for using
ordinary integral representatives.
For example, in $\mathbb Z/p^D\mathbb Z$
and $D\ge2$, the constant coefficient
of $(X+p)^{D-1}$ is nonzero. Vanishing
at the translated residue need not
survive as an exact order at the
integer representative.

\subsection{Simultaneous specialization of the branch conditions}
\label{sec:pencil173}

\sectionopening{In this subsection, we let the slope vary in the conditions of Subsection~\ref{sec:lang172}. Over the generic ring we obtain a module with bounded height whose specializations are close to the modules $W_c$ of Lemma~\ref{lem:wrap172} (Theorem~\ref{thm:pencil173}). For orders given on parallel lines, this yields the comparison \eqref{eq:pencil171} with the height \eqref{eq:sum173}. The orders themselves are supplied by Proposition~\ref{prop:parallel175}.}

Use $Z$ for
the variable of the finite polynomial
space in \S\ref{sec:lang172} and $z$ for
the variable of \S\ref{sec:chain167}.
Over $A(z)$ take the kernel $\mathcal X$
of the conditions
\begin{equation}\label{eq:generic173}
     J_{j,h,i}(P)\equiv0\pmod{(Z-z)^a}
                      \qquad (0\le i<e_{jh})
\end{equation}
within \eqref{eq:trim172}. The branches
for $J$ are those of \eqref{eq:branch172},
independent of $z$. Write
\[
    e_*=\max_{j,h}e_{jh},\qquad
    L=a+p(D+e_*).
\]
All ranks, heights and distances are
divided by the ambient rank $paN$,
with the coefficient length normalized
in its own ring.

\begin{theorem}\label{thm:pencil173}
With the notation of
\S\ref{sec:lang172}, we have
\begin{equation}\label{eq:height173}
        H(\mathcal X),\ H(\mathcal X^\perp)
                                  \le m_0 L .
\end{equation}
For $1\le t\le a$, take $s_c=s_{c,t}$
on the slope line. At each $c$ satisfying
\eqref{eq:promise172} with its own
choices of $b_l,r_j$, extend constant
submodules and maps to $A[z]/(z-c)^t$.
Then
\begin{align}
  \Delta(\Phi_c s_c\mathcal X,W_c)
    &\le \frac{2(t-1)m_0}{a}
             +\frac{p(D-1)}N+\frac{D+a}{N}
             +\left(m_0-\frac{\sum_j r_j}{N}\right)^+ .
                                         \label{eq:at173}
\end{align}
More precisely put
\[
 d_i=a+p(D+i)-2-s_p(D-1+i),\qquad
 R_c=\frac1{pN}\sum_l\sum_{j=p-b_l}^{p-1}M_D(e(j,l),r_j).
\]
One has
\[
 H(\mathcal X)=H(\mathcal X^\perp)
 \le\frac1{pN}\sum_{j,h}\sum_{0\le i<e_{jh}}
                   \left(d_i-\frac{a-1}{2}\right).
\]
In \eqref{eq:at173} the first two terms together may be
replaced by
\[
            \frac{2\lfloor t^2/4\rfloor}{at}m_0+2R_c .
\]
\end{theorem}
\begin{proof}
\proofstep{Heights}
Expand each $J$ in powers of $Z-z$.
For a monomial $Z^v$ we have
\[
 [(Z-z)^u]Z^v=
 \begin{cases}\binom vu z^{v-u}&0\le u\le v,\\0&u>v.\end{cases}
\]
For each $(j,h,i)$ the $a$ equations in \eqref{eq:generic173}
therefore have row degrees bounded by $d_i-u$, $0\le u<a$,
by Lemma~\ref{lem:degree172}. These bounds are nonnegative
since $s_p(n)\le n$. Apply Lemma~\ref{lem:present167}
to the kernel of each row separately. Before division by
$paN$ its height is at most the row degree. Intersecting
the kernels contributes at most the sum of their heights by
\eqref{eq:loss167} and nonnegativity, with zero height for
the constant cutoff equations. Summing over $u$ and using
height duality proves the refined bound, which implies
\eqref{eq:height173} since $d_i\le L$ for $i<e_*$. Counting the
equations also gives
\[
                      r(\mathcal X)\ge n_q/N-m_0 .
\]

\proofstep{Reduction at $c$}
For a polynomial vector in $\mathcal X^\circ$
the divisibility \eqref{eq:generic173}
holds over $A[z]$ by division by the
monic polynomial in $Z$ and injectivity
of $A[z]\to A(z)$. Put $T=Z-c$ and $y=z-c$. After reduction modulo $y^t$,
each remainder modulo $T^a$ belongs to the ideal generated
by $(T-y)^a$ in
\[
                    A[T,y]/(T^a,y^t).
\]
We bound the ordinary $A$-length of this ideal using total
degree. The part of degree $a+s$, $s\ge0$, is an image of
the degree $s$ part under multiplication by $(T-y)^a$.
For $s\ge t-1$ the target vanishes. For $0\le s\le t-2$
the source is free of rank $s+1$ since $t\le a$, while
the target is free of rank $t-1-s$: the exponent of $y$
ranges from $s+1$ through $t-1$. Thus the length divided
by $\operatorname{len}_A(A)$ is at most
\[
       \sum_{s=0}^{t-2}\min(s+1,t-1-s)=\lfloor t^2/4\rfloor .
\]
This count uses no invertibility of binomial coefficients
and gives zero at $t=1$.

For the ideal itself equality holds if $p>a+t$.
Indeed put $m=\min(s+1,t-1-s)$. In the monomial bases
indexed by the exponent of $y$, take source columns
$j=0,\ldots,m-1$ and target rows $i=s+1,\ldots,s+m$.
Up to row and column signs the entries are $\binom a{i-j}$.
Multiplying row $i$ by the unit
$\prod_{h=1}^{m-1}(a-i+h)/\binom ai$ gives the evaluations
at $x=i$ of the polynomials
\[
   \prod_{h=0}^{j-1}(x-h)\prod_{h=j+1}^{m-1}(a-x+h).
\]
They have degree at most $m-1$ and form a basis in that
degree range: evaluation at $0,\ldots,m-1$ gives a
triangular matrix with unit diagonal entries. Evaluation
at the chosen rows is also invertible by the Vandermonde
determinant. Thus the minor is a unit, giving length $m$
in units of $\operatorname{len}_A(A)$. This concerns one
ideal and need not be attained by the joint remainder map.

The joint remainder map on $s_c\mathcal X$ has kernel
$s_c\mathcal X\cap K_c$ with $K_c$ extended by $A[y]/y^t$:
the constant equations commute with this free extension
coefficient by coefficient, and the cutoff already holds.
Summing the image bounds over the $\sum e_{jh}$ remainders
and dividing by $tpaN$ in units of $\operatorname{len}_A(A)$
gives
\[
      \partial(s_c\mathcal X,K_c)
             \le \frac{\lfloor t^2/4\rfloor}{at}m_0 .
\]
The map $\Phi_c$ preserves lengths. Lemma~\ref{lem:wrap172}
and the triangle inequality therefore give
\[
     \partial(\Phi_c s_c\mathcal X,W_c)
            \le \frac{\lfloor t^2/4\rfloor}{at}m_0+R_c .
\]
Both bounds persist with the original constants since
$\lfloor t^2/4\rfloor\le t(t-1)$ and
$R_c\le p(D-1)/(2N)$.

\proofstep{The rank difference}
When $W_c\ne0$, monic division,
rank preservation under $s_c$, and
$q-n_q\le D+a$ give
\[
 r(W_c)-r(s_c\mathcal X)
 \le\frac{q-\sum_j r_j-n_q}{N}+m_0
 \le\frac{D+a}{N}
        +\left(m_0-\frac{\sum_j r_j}{N}\right)^+ .
\]
The final upper bound also holds if
$W_c=0$. Use
\[
 \Delta(\Phi_c s_c\mathcal X,W_c)
 =2\partial(\Phi_c s_c\mathcal X,W_c)+r(W_c)-r(s_c\mathcal X)
\]
to obtain \eqref{eq:at173}.
\end{proof}

\subsubsection{Orders on the parallel lines}
Here is a form which allows common
changes of coordinates for several
summands in the domain. For one summand take
$o(j,h)\in[0,1]$ and $d_c(j)\in[0,1]$.
For each $c$ suppose there are
$b_l=b_l(c)$ as in \eqref{eq:phi172}
and $\psi_c(j)\in[0,d_c(j)]$ with
\begin{align}
   \psi_c(j)&\le o([j+b_l]_p,[l+c(j+b_l)]_p)
                                 &&\text{for every }j,l,
                                             \label{eq:parallel173}\\
   \sum_j d_c(j)&\le\sum_j\psi_c(j)+\delta,
            & \frac1p\sum_{j,h}o(j,h)&\le
         \min\left(M,\sum_j\psi_c(j)+\delta\right)
                                             \label{eq:mass173}
\end{align}
for fixed $0<\delta<1/4$, $M\ge1$.
Write $D_c$ for the direct sum in the
definition of $W_c$ with exponents
$\lfloor Nd_c(j)\rfloor$. With
$e_{jh}=\lfloor No(j,h)\rfloor$ and
$r_j=\lfloor N\psi_c(j)\rfloor$,
we get
\begin{equation}\label{eq:close173}
   \Delta(\Phi_c s_c\mathcal X,D_c)
    \le \frac{2(t-1)M}{a}
         +\frac{p(D-1)+D+a}{N}
         +2\delta+\frac{2p}{N} .
\end{equation}
For a more precise rounding estimate allow the true
exponents to be $\lfloor(N+\theta)d_c(j)\rfloor$ for
$0\le\theta<1$, keeping the cutoff fixed. Put
\[
  \rho_c=\sum_j\{N\psi_c(j)\},\qquad
  \rho_o=p^{-1}\sum_{j,h}\{No(j,h)\},\qquad
  \rho_d=\sum_j\{(N+\theta)d_c(j)\},
\]
where braces denote fractional parts. By \eqref{eq:parallel173}
the promise \eqref{eq:promise172} holds. For each $l$ the
first index $[j+b_l]_p$ runs through the field, and given
$u=[j+b_l]_p$ and $v=[l+c(j+b_l)]_p$ we recover $l=[v-cu]_p$
and then $j=[u-b_l]_p$. Hence the map
\[
 (j,l)\longmapsto\big([j+b_l]_p,[l+c(j+b_l)]_p\big)
\]
is a bijection of $\mathbb F_p^2$ onto itself. In particular $\sum_j\psi_c(j)\le M$ and the
rounded promise gives $m_0\ge\sum_j r_j/N$. Thus
\[
 0\le m_0-\sum_j r_j/N\le\delta+(\rho_c-\rho_o)/N .
\]
The true submodule is contained in $W_c$. By monic division
the rank difference is bounded by the total increase of
orders divided by $N$, since the positive part is
$1$-Lipschitz. This gives at most
$\delta+(\rho_c-\rho_d+\theta\sum_j d_c(j))/N$.
Using Theorem~\ref{thm:pencil173} with $m_0\le M$ yields
\[
\begin{aligned}
 \Delta(\Phi_c s_c\mathcal X,D_c)
 &\le \frac{2\lfloor t^2/4\rfloor M}{at}+2R_c
       +\frac{D+a}{N}+2\delta\\
 &\quad+\frac{2\rho_c-\rho_o-\rho_d+\theta\sum_j d_c(j)}N .
\end{aligned}
\]
Here $\rho_c<p$ and $\sum_j d_c(j)\le\min(p,M+\delta)$.
This proves \eqref{eq:close173} at $\theta=0$ and permits
the usual additional $p/N$ for real widths.

For a tensor of polynomial coordinates
as in \eqref{eq:tensor140}, give each
coordinate $i$ its own $N_i$ and
$a_i=\lfloor\delta N_i\rfloor$. Cutoffs
and orders may vary among the summands.
Only the same $b_l(c)$ for all summands
in one coordinate are needed.

Extend
each coordinate by free factors of
dimensions $p,a_i$. Use
\[
     N_-=\min_i N_i,\quad N_+=\max_i N_i,
              \qquad t=\left\lfloor
            \frac{\delta\min_i a_i}{M}\right\rfloor .
\]
Suppose $p$ and the order data
are fixed, $N_-\to\infty$ and
$D/N_-\to0$. The estimates apply
eventually with $1\le t\le\min_i a_i$
and $D+a_i\le N_i$. More explicitly,
for large $N_-$,
\begin{equation}\label{eq:per173}
   \frac{1}{t}\le\frac{4M}{\delta^2 N_-},
 \qquad
   \Delta(\Phi_c s_c\mathcal X,D_c)
        \le 5\delta+\frac{(p+1)D+3p}{N_-}
\end{equation}
in every summand, including the possible
real width correction. The same bound
holds under successive limits in which
the last fraction eventually becomes
small.

In particular, with at most $w$ summands
and $\delta=\epsilon/(10w)$ the comparison
in \eqref{eq:pencil171} holds as soon
as $N_-\ge4M/\delta^2$ and
$((p+1)D+3p)/N_-\le5\delta$.
Indeed the first inequality makes
$\min_i a_i\ge\delta N_-/2$ and
$\delta\min_i a_i/M\ge2$, so the
integer $t$ is positive and satisfies
\eqref{eq:per173}. The second ensures
$D+a_i\le N_i$ since $\delta<1/4$.

There is room to enlarge the common depth without
changing the error in \eqref{eq:per173}. Under the same
explicit size assumptions put
\[
             t'=\left\lfloor4\delta\min_i a_i/M\right\rfloor .
\]
Then $4t\le t'\le\min_i a_i$ since $4\delta<1\le M$.
At every integer depth $1\le u\le t'$ the refined first
term is at most $uM/(2a_i)\le2\delta$. Together with
$a_i/N_i\le\delta$ and the two mass errors this gives the
same $5\delta$ and the same remaining fraction as before.
Thus $t'$ is an alternative for this comparison, with
$1/t'\le M/(\delta^2 N_-)$. This does not change any
subsequent choice of depth made for additional constraints.

The extra directions are free, the
isomorphism is the tensor of the
maps \eqref{eq:phi172}, and every
coefficient relation and every external
actual value is extended by the full
internal space. Thus these are the
allowed isomorphisms of
\S\ref{sec:move171}.

The normalization
is by the size of one full summand as
in \eqref{eq:tensor140}. Indeed the
other coordinates and the auxiliary
coefficient module only repeat copies
of a given summand. Polynomial sections,
saturated images, annihilators and
intersection lengths all split over
these copies. Hence
\eqref{eq:height173} gives a valid
common height bound
\begin{equation}\label{eq:sum173}
    H=wM\big(\delta N_+
             +p(D+N_+ o_*)\big),\qquad
       o_*=\max_{\sigma,j,h} o_\sigma(j,h).
\end{equation}

A bound sensitive to the distribution of the orders is
also available. For a summand $\sigma$ in coordinate $i$
write $m_\sigma=(pN_i)^{-1}\sum_{j,h}e_{\sigma,jh}$.
The refined height bound of Theorem~\ref{thm:pencil173}
and $\sum_{v=0}^{e-1}v=e(e-1)/2$ give the alternative
common height bound
\[
 \sum_\sigma\left[
   m_\sigma(a_i/2+pD)
   +\frac{1}{2N_i}\sum_{j,h}e_{\sigma,jh}(e_{\sigma,jh}-1)
 \right],
 \qquad i=i(\sigma).
\]
Indeed we dropped the digit savings and rounded
$(a_i-3)/2$ up to $a_i/2$. The second term per summand
is at most $m_\sigma pN_i o_*/2$. Consequently one may
replace $\delta N_+$ and $pN_+o_*$ in \eqref{eq:sum173}
by half their values, preserving the $pD$ term.

Importantly the dependence on $p$ in
$H/t$ occurs through $pD/N_-$ and
$p o_*N_+/N_-$. We shall bound the
second quantity independently of the
lattice size, and make the first small
by choosing the widths last.
\section{Changes of lattice and arithmetic specialization}\label{sec:grp44}

\sectionopening{In this section, we combine the results of Section~\ref{sec:grp43} with the shaped lattices of \S\ref{sec:lattice152} and choose a single arithmetic specialization. Subsection~\ref{sec:cross174} relates two lattices at the same prime by integral matrices $A,B$ with $AB=pI$ (Proposition~\ref{prop:pair174}, Lemma~\ref{lem:cover174}), and Subsection~\ref{sec:parallel175} shows that the resulting sums of order functions satisfy \eqref{eq:parallel173}--\eqref{eq:mass173} (Proposition~\ref{prop:parallel175}). Subsection~\ref{sec:line176} bounds uniformly the size of the candidate set needed in Theorem~\ref{thm:move171} (Theorem~\ref{thm:line176}). Subsection~\ref{sec:round177} rounds the real data to finitely many classes and normalizes the residue column (Lemma~\ref{lem:round177}, Proposition~\ref{prop:grid177}), and Subsection~\ref{sec:swap178} compares an original point with the chosen lift at one prime (Proposition~\ref{prop:swap178}, Corollary~\ref{cor:initial178}). Subsection~\ref{sec:grid179} combines these moves into a bound for the intersection of a reduced tuple (Proposition~\ref{prop:grid179}). Finally, Subsection~\ref{sec:prime180} chooses one prime and one embedding at which the reduction loses little (Proposition~\ref{prop:joint180}), which gives the bound \eqref{eq:initial180} over the field (Corollary~\ref{cor:initial180}).}

\subsection{Two changes of lattice at the same prime}
\label{sec:cross174}

\sectionopening{In this subsection, we pass between two shaped lattices at the same prime $p$ by integral matrices $A,B$ with $AB=BA=pI$ (Proposition~\ref{prop:pair174}), in both directions. We also compare separation of the residue column $y$ with the covering radius (Lemma~\ref{lem:cover174}). These constructions are used in Subsections~\ref{sec:parallel175}--\ref{sec:prime180}.}

Use the setup of \S\ref{sec:lattice152}.
Here $S_0$ denotes its shape constant,
$F$ has degree $d$, and $r=n/d$.
We continue to write $D(g)=|\det g_\infty|^{-1}$
for a stable point. Take a positive
integer $N_0$, a prime $p\nmid N_0$
and an embedding $\iota:F\to\Q_p$
such that $\lambda_0=\overline{\iota(\vartheta)}$
is a simple root of $\bar f$. Bars on
integral elements of $F$ use this
embedding throughout.

Consider stable points $g,G$ with
matrices $\Theta,\Theta'$ respectively,
a nonzero row $\alpha_0$ and a nonzero
column $y$ over $\mathbb F_p$. We will
use the identities
\begin{align}
   AB=BA=pI,\quad |\det B|=p,\quad
   \bar A=y\alpha_0,\quad
                A\Theta=\Theta' A ,          \label{eq:pair174}\\
      \alpha_0\bar\Theta=\lambda_0\alpha_0,
         \qquad \bar\Theta'y=\lambda_0 y,
                                               \label{eq:eigs174}\\
    g_\infty=G_\infty A,\qquad
           g_f\equiv G_f A\pmod {N_0^2} ,     \label{eq:arch174}
\end{align}
with $A,B$ integral matrices. In
particular
\begin{equation}\label{eq:density174}
       D(g)=p^{1-n}D(G).
\end{equation}
A row $\xi$ separates up to $L$ if
\[
 \xi z\not\equiv0\pmod p\qquad
 (z\in\mathbb Z^n,\ 0<\|z\|_\infty\le L),
\]
and a column $\xi$ separates up to $L$ if $\xi^{\mathsf T}$ does.

\begin{proposition}\label{prop:pair174}
\begin{enumerate}
\item Suppose $g$ is shaped at $X$,
$\alpha_0$ satisfies \eqref{eq:eigs174}
on its side and separates up to $EX$,
where $E,S\ge1$ and
\begin{equation}\label{eq:p174}
         S(EX)^n\le p\le3S(EX)^n .
\end{equation}
There exist $G,y,A,B$ satisfying
\eqref{eq:pair174}--\eqref{eq:arch174},
with
\begin{equation}\label{eq:bounds174}
  p\|G_\infty\|_{\max}\le C S E,\qquad
  p^{-1}\|G_\infty^{-1}\|_{\max}
                                  \le C' S^{n-1}/E .
\end{equation}
The constants depend only on $n,S_0$. In fact the second
bound can be replaced by $C'/E$ with the same dependence.
\item Conversely given any stable $G$
and nonzero $y$ satisfying its equation
in \eqref{eq:eigs174}, there exist
$g,\alpha_0,A,B$ satisfying the three
identities. Moreover $\alpha_0$ lifts
to a row $\alpha\in\mathcal O_F^n$
satisfying $\alpha\Theta=\vartheta\alpha$.
The dimension over $\mathbb F_p$ of
the space of permissible eigenvectors
including zero is $r$.
\end{enumerate}
\end{proposition}
\begin{proof}
\proofstep{The first construction}
In the first case take as the columns
of $B$ a basis of
\[
   L=\{z\in\mathbb Z^n:\alpha_0\bar z=0\}.
\]
This lattice has index $p$, contains
$p\mathbb Z^n$ and is preserved by
$\Theta$. Thus $A=pB^{-1}$ and
$\Theta'=B^{-1}\Theta B$ are integral.
The rows of $\bar A$ vanish on
$\ker\alpha_0$ and at least one
is nonzero, since $B^{-1}$ cannot
be integral. Hence $\bar A=y\alpha_0$,
and reducing the intertwining identity
gives $\bar\Theta'y=\lambda_0y$.

To control the choice of basis, note
that $g_\infty L$ has covolume $p/D(g)$
between $SE^n/2$ and $3SE^n$. Every
nonzero vector has maximum norm
$\ge E/(nS_0)$ by separation and
\eqref{eq:shape152}. We choose the basis to control its
inverse independently of $S$. In the Euclidean lattice
$g_\infty L$ choose a shortest nonzero vector, project
orthogonally to its complement and repeat in the projected
lattice. At each step a shortest vector exists by discreteness
and is primitive, since a proper integer multiple would be
longer. It extends to an integral basis: the Euclidean
algorithm on its coordinates in any basis reduces them
by unimodular operations to their greatest common divisor
and zeros, and this divisor is one. Thus the projections
of the other basis vectors form a lattice basis and lifts
of a new projected basis together with the chosen vector
again form a basis.

Let $q_i$ be the successive orthogonal unit directions and
$h_i$ the lengths of the chosen vectors in the projected
lattices. A shortest vector at step $i+1$ lifts at step $i$
with component along $q_i$ of absolute value at most
$h_i/2$, by subtracting a nearest integral multiple.
Minimality at step $i$ gives
\[
 h_i^2\le h_{i+1}^2+h_i^2/4,\qquad
 h_i\ge(\sqrt3/2)^{i-1}E/(nS_0).
\]
Here the first length bound follows from the maximum norm
bound above. In lifting each column reduce its earlier
components in descending order of their indices, which
leaves the later components unchanged. The resulting basis
matrix is
\[
 g_\infty B=Q\,\operatorname{diag}(h_1,\ldots,h_n)(I+R),
\]
where $Q$ has columns $q_i$ and $R$ is strictly upper
triangular with entries of absolute value at most $1/2$.
Since $\prod_i h_i=p/D(g)\le3SE^n$, the lower bounds
on the other lengths give $h_i\ll_{n,S_0} SE$.
The entries of $(I+R)^{-1}=\sum_{j=0}^{n-1}(-R)^j$
are bounded in terms of $n$ alone. Thus $G_\infty=g_\infty B/p$
satisfies \eqref{eq:bounds174} with the asserted improvement,
including for $n=1$.

\proofstep{The converse construction}
In the converse direction take the
columns of $A$ to form a basis of
\[
        L'=\{z\in\mathbb Z^n:
                         \bar z\in\mathbb F_p y\}.
\]
The index is $p^{n-1}$ and this lattice
contains $p\mathbb Z^n$ and is preserved
by $\Theta'$. Thus $B=p A^{-1}$,
$\Theta=A^{-1}\Theta'A$ are integral
and $|\det B|=p$. The image of
$\bar A$ gives $\bar A=y\alpha_0$
with $\alpha_0\ne0$, and the same
intertwining now yields the row
equation. Set $g_\infty=G_\infty A$.
In either construction
\begin{equation}\label{eq:images174}
   A\mathbb Z^n=L',\qquad B\mathbb Z^n=L,
       \qquad \ker\bar B=\mathbb F_p y .
\end{equation}
Indeed the two inclusions follow from
the matrix identities and the indices
give equality. In particular $\bar B$
has rank $n-1$.

\proofstep{The finite components}
For both constructions the missing
finite component can be obtained in
the same way. Away from $p$ use
$g_\ell=G_\ell A$. At $p$ let
$\tau=\iota(\vartheta)$ and
\[
       P=\frac1{f'(\tau)}
                   \left(\frac{f(x)}{x-\tau}\right)(\Theta).
\]
The matrix is integral over $\mathbb Z_p$,
$\Theta P=P\Theta=\tau P$ and
$\alpha_0\bar P=\alpha_0$. Take
$w=\widetilde\alpha_0 P$ for an integer
lift of the row. Choose an integral
column $v_0$ with $wv_0$ a unit and
put $v=Pv_0/(wv_0)$. Then $wv=1$
since $wP=w$, as follows by evaluating
the polynomial on the eigenrow. Put
\[
          U=I+(p-1)vw,\qquad
          M_p=U^{-1}B=B+(p^{-1}-1)vwB .
\]
As $wB$ is divisible by $p$, $M_p$ is
integral. Since $Uv=pv$ and $U|_{\ker w}=I$,
\[
 \det U=p,\qquad \det M_p=(\det B)/p\in\mathbb Z_p^\times .
\]
Commutation of
$U$ with $\Theta$ implies
$\Theta M_p=M_p\Theta'$. Use
$G_p=g_p M_p$, solving for whichever
matrix is missing. All components are
now stable for the stated actions, and
$p\nmid N_0$ ensures \eqref{eq:arch174}.

\proofstep{The global lift and the dimension}
More generally fix $k\ge1$ and any row $u$ over
$\mathbb Z/p^k\mathbb Z$ with $u\Theta=\tau u$ there.
Put $q(x)=f(x)/(x-\vartheta)\in\mathcal O_F[x]$.
Choose an integer row $v$ lifting $u/f'(\tau)$ modulo $p^k$,
which is possible since the derivative is a unit.
Then $\alpha=vq(\Theta)$ is integral and satisfies
$\alpha\Theta=\vartheta\alpha$ because $f(\Theta)=0$.
After applying $\iota$ modulo $p^k$, the evaluation of
$q(\Theta)$ on $u$ multiplies it by $f'(\tau)$, proving
that $\alpha$ lifts $u$. In particular take $k=1$ and
$u=\alpha_0$. This chooses a lift for each precision and
does not prescribe one global row at all precisions.
Finally
the characteristic polynomial of either
matrix is $f^r$ over $\Q$ by using an
$F$-basis, hence $\bar f^r$ upon
reduction. On the generalized
$\lambda_0$-space the factor
$\bar f(x)/(x-\lambda_0)$ acts
invertibly, since its constant term in
$x-\lambda_0$ is nonzero. The matrix
is killed by $\bar f$, so on this space
it already acts by $\lambda_0$.
Its dimension is therefore $r$,
as asserted.
\end{proof}

\subsubsection{Separation and covering radius}
For a stable $g$ let $\mu_0(g)$ be
the Euclidean covering radius of
$g_\infty\mathbb Z^n$. We will need
\begin{equation}\label{eq:uniform174}
            \mu(\kappa^{-1}g\kappa_\Theta)
                          \le C_\kappa\mu_0(g)
\end{equation}
even when $g$ is unshaped. In
\eqref{eq:coordinates157} take a fixed
positive integer $d_0$ with
$d_0\kappa^{-1}\mathbb Z^n\subseteq O^r$.
The columns $d_0\kappa_\Theta^{-1}z$,
$z\in\mathbb Z^n$, belong to
$L(\kappa^{-1}g\kappa_\Theta)$ because
$g_f$ is integral. Their real images
form $d_0\kappa^{-1}g_\infty\mathbb Z^n$,
giving \eqref{eq:uniform174} with
$C_\kappa=d_0\|\kappa^{-1}\|$ in the
fixed Euclidean coordinates. In
particular the lower bound in
Theorem~\ref{thm:ray161} applies
uniformly for small $\mu_0(g)$.

\begin{lemma}\label{lem:cover174}
Assume \eqref{eq:pair174}--\eqref{eq:arch174}
and the bounds
\[
       p\|G_\infty\|_{\max}\le R,\qquad
          \|G_\infty^{-1}\|_{\max}\le pR'
\]
for fixed $R,R'>0$.
If $y$ separates up to $L>0$ then
\begin{equation}\label{eq:cover174}
                  \mu_0(g)\le C_n R/L.
\end{equation}
Conversely when $g$ is shaped at $X$,
for each fixed $L$ the column $y$
separates up to $L$ once $X$ is
sufficiently large in terms of
$n,S_0,L,R'$.
More precisely, let
\[
 \Lambda_y=\{v\in\mathbb Z^n:y^{\mathsf T}\bar v=0\},
 \qquad m_y=\min_{0\ne v\in\Lambda_y}\|v\|_\infty,\qquad
 c_n=\tfrac12\left(\sum_{j=0}^{n-1}(4/3)^j\right)^{1/2}.
\]
Then without a shape assumption,
\[
 \frac1{2n^{3/2}R'm_y}\le\mu_0(g)
             \le\frac{c_n\sqrt n R}{m_y},\qquad
             m_y\le\lfloor p^{1/n}\rfloor .
\]
\end{lemma}
\begin{proof}
The identity $\ker\bar B=\mathbb F_p y$ in
\eqref{eq:images174} gives $B^{\mathsf T}\mathbb Z^n
\subseteq\Lambda_y$. Both lattices have index $p$,
so they coincide. Consequently for
$\Gamma=g_\infty\mathbb Z^n$ one has the exact equality
\[
                 pG_\infty^{\mathsf T}\Gamma^\vee=\Lambda_y,
\]
since $pG_\infty=g_\infty B$. A shortest nonzero dual
vector of Euclidean length $s$ therefore gives
$m_y\le\sqrt n R s$ by the row norm bound. Conversely
a minimizing $v$ gives the nonzero dual vector
$p^{-1}G_\infty^{-\mathsf T}v$ of length at most
$n^{3/2}R'm_y$. For the upper bound on $m_y$, the box
$\{0,\ldots,\lfloor p^{1/n}\rfloor\}^n$ has more than
$p$ points, so two give equal pairings modulo $p$.

The covering radius is at least $1/(2s)$: a point pairing
to $1/2$ with a shortest dual vector has distance at least
this much from every lattice point by Cauchy--Schwarz.
For clarity, any full Euclidean lattice
$\Gamma$ of dimension $n$ has covering
radius at most $c_n/s$ when the shortest
nonzero vector of its dual has length $s$.
For $n=1$ take $c_1=1/2$. Otherwise
let $\eta$ attain $s$. The values of
$\langle\eta,\cdot\rangle$ on $\Gamma$
form $\mathbb Z$, since otherwise
division by the positive generator
would shorten $\eta$ in the dual.
The dual in $\eta^\perp$ of
$\Gamma\cap\eta^\perp$ is the projection
of $\Gamma^\vee$, since a vector
integer-valued on the intersection
can be corrected along $\eta$ to have
integer pairing with one element of
value one. A nonzero projected vector
has length at least $\sqrt3 s/2$. Indeed subtract a multiple
of $\eta$ so the axial length is at most $s/2$. The squared
length of the projection is then at least $s^2-(s/2)^2=3s^2/4$.
Move to the nearest layer of
integer pairing, at distance at most
$1/(2s)$, and apply induction in its
translate of $\eta^\perp$. These displacements are
orthogonal. Thus the squared distance is bounded by
\[
       \frac1{4s^2}+\frac{4c_{n-1}^2}{3s^2}
                        =\frac{c_n^2}{s^2}.
\]
Combining both radius bounds with the comparison of
$s$ and $m_y$ proves the two-sided estimate. Separation
up to $L$ is exactly $m_y>L$, giving \eqref{eq:cover174}.

Conversely $y^{\mathsf T}\bar z=0$
implies $A^{\mathsf T}z\equiv0\bmod p$.
Since $A=G_\infty^{-1}g_\infty$ and
$\|g_\infty\|_{\max}\le (n-1)! S_0^{n-1}/X$
by \eqref{eq:shape152}, for
$\|z\|_\infty\le L$ we get
\[
   \|A^{\mathsf T}z\|_\infty
        \le n^2pR'(n-1)!\,S_0^{n-1} L/X<p
\]
whenever $X>n^2R'(n-1)!\,S_0^{n-1}L$. Thus
$A^{\mathsf T}z=0$ and $z=0$. In particular for the
basis constructed in Proposition~\ref{prop:pair174}
we may take $R'=C'/E$, so the separation threshold
can grow proportionally to $EX$ independently of $S$,
with any proportionality constant strictly less than
$1/(n^2 C'(n-1)!\,S_0^{n-1})$.
\end{proof}

\subsection{Sums of order functions on parallel lines}
\label{sec:parallel175}

\sectionopening{In this subsection, we prove \eqref{eq:parallel173}--\eqref{eq:mass173} for the sums \eqref{eq:sum175} of the order functions $\phi$ of \S\ref{sec:prof153} over residue classes (Proposition~\ref{prop:parallel175}). The proof uses both constructions of Proposition~\ref{prop:pair174} and the covering radius bound of Lemma~\ref{lem:cover174}.}

In addition to \eqref{eq:box165}, take
the following uniform hypotheses on
the order functions and parameters, with
$K\ge1$ and $N_0$ a positive integer.
\begin{itemize}
\item Each $\phi$ takes values in
$[0,K]$ and is supported in
$[-K,K]^n\times N_0^{-1}\widehat{\mathbb Z}^{\,n}$,
with $1/u_0\le K$.
\item Each $\phi$ is invariant under
translation in the finite part by
$N_0\widehat{\mathbb Z}^{\,n}$ and
is $K$-Lipschitz in the real variables
for the maximum norm at fixed finite
part.
\end{itemize}
The latter assumptions are stronger
than continuity in \S\ref{sec:prof153}.
They hold, for example, for any
fixed finite list of real Lipschitz
functions of compact support multiplied
by indicators of compact open cosets
in the finite variables, and finite
sums and positive parts of such functions,
on increasing the two constants.

Indeed
each of the finitely many open subgroups
contains $N_0\widehat{\mathbb Z}^{\,n}$
for $N_0$ sufficiently divisible.

Fix $p,G$ as in \S\ref{sec:cross174},
put $r_0=p^{1-n}D(G)$ and for
$x\in\mathbb F_p^n$ write
\begin{equation}\label{eq:sum175}
 F_\phi(x)=
   \sum_{\substack{z\in\mathbb Z^n\\\bar z=N_0x}}
                              \phi(Gz/N_0) .
\end{equation}
The notation on the right denotes
the action on $z/N_0$ at all places.
For $\|G_\infty^{-1}\|_{\max}\le pR'$
we have
\begin{equation}\label{eq:point175}
        F_\phi(x)\le
            K\big(3(N_0 n R' K+1)\big)^n .
\end{equation}
Indeed $\|z\|_\infty\le N_0 n p R'K$
for a nonzero summand, and each coordinate
lies in just one residue class.

Suppose now that $g,\alpha_0,y,A,B$
satisfy \eqref{eq:pair174}--\eqref{eq:arch174}
with $G$. All relevant $t$ at $g$
lie in $N_0^{-1}\mathbb Z^n$ by
finite unimodularity. For every $j$,
\begin{equation}\label{eq:one175}
 F_\phi(jy)=
  \sum_{\substack{t\in N_0^{-1}\mathbb Z^n\\
                         \alpha_0\bar t=j}}\phi(gt).
\end{equation}
In fact the change $t\mapsto A(N_0 t)$
is bijective onto the summation class
by \eqref{eq:images174} and
$\bar A=y\alpha_0$. The real arguments
are identical and the finite ones
differ by an element of
$N_0\widehat{\mathbb Z}^{\,n}$ by the
congruence modulo $N_0^2$.
In the application of \S\ref{sec:jet165}
use $\alpha_0=\overline{N_0\beta}$,
so that $\alpha_0\bar t$ is indeed
the reduction of the chosen root
$\beta(N_0t)$.

\begin{proposition}\label{prop:parallel175}
Fix $0<\delta<1/4$. Take columns $u,v$
over $\mathbb F_p$ and let $y_c=u+cv$
be nonzero eigenvectors as in
\eqref{eq:eigs174} at the parameters
in use. Put
\begin{equation}\label{eq:orders175}
 o(j,h)=\frac{F_\phi(ju+hv)}{u_0 r_0},
      \qquad d_c(j)=o(j,cj).
\end{equation}
Set $C_0=(2N_0(K+2))^n$ and
$M=C_0K^2+1$. Assume $p\|G_\infty\|_{\max}
\le R$ and $F_\phi(x)\le r_0/K$ for
all $x,\phi$. If every $y_c$ separates
up to $L$ sufficiently large depending
only on $n,K,N_0,R,\delta$, the data
\eqref{eq:orders175} satisfy
\eqref{eq:parallel173}--\eqref{eq:mass173}
with this $M$, and with shifts common
to every order function and $b_0(c)=0$.
One may take
\[
 L\ge 2c_n\sqrt n R N_0 C_0 K^2/\delta,\qquad
 b_{-l}(c)=-b_l(c)\quad\text{in }\mathbb F_p .
\]
For fixed $c$ put $f_l(j)=o(j+b_l,l+c(j+b_l))$. Then
\[
 \sum_j\big(\max_l f_l(j)-\min_l f_l(j)\big)\le\delta,
 \qquad \psi_c(j)=\min_l f_l(j)
\]
gives an admissible choice of lower orders.
\end{proposition}
\begin{proof}
\proofstep{The shifts $b_l$}
The pointwise condition gives orders
in $[0,1]$. Fix $c$ and use
Proposition~\ref{prop:pair174} in the
converse direction for $y=y_c$. By
\eqref{eq:density174} the resulting
$g$ has $D(g)=r_0$. Put
$\tau_0=\delta/(2C_0K)$. The specified threshold gives
$N_0 K\mu_0(g)\le\tau_0$ by Lemma~\ref{lem:cover174}.
For each $l\in\mathbb F_p$ choose
$x_l\in N_0\mathbb Z^n$ reducing to
$lv$, possible since $p\nmid N_0$.
Choose $v_l\in N_0\mathbb Z^n$ with
\[
  \|g_\infty v_l+G_\infty x_l\|_2
              \le N_0\mu_0(g),\qquad
               b_l=\alpha_0\bar v_l .
\]
Take $x_0=v_0=0$. For odd $p$ choose the vectors for one
member of each nonzero pair $\{l,-l\}$ and use their negatives
for the other member. For $p=2$ the symmetry of the residues
is automatic. Equivalently, $Av_l+x_l$ is an element of
$x_l+N_0L'$ with small real image under $G_\infty$,
where $L'=A\mathbb Z^n$ by \eqref{eq:images174}.
The displacements
$w_l=g v_l+Gx_l$ have finite part in
$N_0\widehat{\mathbb Z}^{\,n}$. The map
\[
        t\longmapsto A(N_0t)+N_0(Av_l+x_l)
\]
takes the summation class at $j$ in
\eqref{eq:one175} bijectively onto the
class for $F_\phi((j+b_l)y+lv)$ by
translation. The sum for the latter is
therefore exactly the sum of
$\phi(gt+w_l)$ on that class of $t$,
using the same congruence as before.
Dividing this identity by $u_0r_0$ gives $f_l(j)$,
with $f_0(j)=d_c(j)$. Taking the minimum therefore proves
\eqref{eq:parallel173} with $0\le\psi_c(j)\le d_c(j)$.

\proofstep{The mass inequalities}
For every $t$ the values $\phi(gt+w_l)$ differ from
$\phi(gt)$ by at most $\tau_0$, so their range has length
at most $2\tau_0$. They vanish simultaneously outside
$\|g_\infty t\|_\infty\le K+1$. There are at most $C_0r_0$
columns in this box by the nearest cell argument for
\eqref{eq:count157}: the lattice
$N_0^{-1}g_\infty\mathbb Z^n$ has covering radius at most
one and covolume $1/(N_0^n r_0)$, and all the corresponding
cells lie in the box of radius $K+2$. For each $j$ the
range of the sum is at most the sum of the ranges.
The classes indexed by $j$ partition the columns since
$p\nmid N_0$. Consequently
\[
 \sum_j(\max_l f_l(j)-\min_l f_l(j))
          \le 2\tau_0 C_0/u_0\le\delta .
\]
In particular every $\sum_j f_l(j)$ is between
$\sum_j\psi_c(j)$ and $\sum_j\psi_c(j)+\delta$.
Each sum is also at most $C_0K/u_0\le C_0K^2$.
Take $l=0$ and then average over $l$ to get
\eqref{eq:mass173}, since $(j,l)\mapsto(j+b_l,l+c(j+b_l))$
has inverse $(u,v)\mapsto(u-b_{v-cu},v-cu)$.
This counts indices, so it does not require independence
of the two original columns. The shifts use only the lattice
and the displacement vectors, independently of $\phi$.

Finally the chosen integer representatives satisfy
$\sum_l b_l\le p(p-1)/2$: for odd $p$ each nonzero pair
of indices contributes zero or $p$, and for $p=2$ only
$b_1\le1$ contributes. Thus for these choices the term
$2R_c$ of Theorem~\ref{thm:pencil173} is at most
$(p-1)\lfloor D^2/4\rfloor/(DN)$ by Lemma~\ref{lem:wrap172}.
\end{proof}

The construction requires separation
only at the parameters used for the
specializations, while the data in
\eqref{eq:orders175} defining the
generic submodule are common to
the entire line. In particular the
order function giving the lower orders can
depend on $c$. Likewise there need
be no bound on the coefficients of
the lifted integral direction from
Proposition~\ref{prop:pair174}.
\subsection{The uniform size of the candidate set}
\label{sec:line176}

\sectionopening{In this subsection, we apply Theorem~\ref{thm:move171} to the reductions of the actual polynomial submodules at the points of Subsection~\ref{sec:parallel175}, using Subsection~\ref{sec:pencil173} for the family of submodules. We quantify the choice of scales, since allowing the size of the candidate set to grow with $X$ would spoil the count; the resulting size $\ell_*$ is \eqref{eq:grid176} (Theorem~\ref{thm:line176}). It enters the count \eqref{eq:count177} of Proposition~\ref{prop:grid177}.}

Take fixed $n,K,N_0$ and sufficiently
large $m$, and put
\begin{equation}\label{eq:pars176}
\begin{gathered}
 w=m^{60},\qquad \epsilon=m^{-10},\qquad
 h=\epsilon/w,\qquad \delta=h/16,\qquad
 S=m^{153},\\
 D_*=E^n,\qquad R=S^2 E,\qquad R'=S^n/E,
                  \qquad \kappa_*=S^{n(n+1)+1},
                    \qquad E\ge1 .
\end{gathered}
\end{equation}
For the moment $E$ can be arbitrarily
large. Use \eqref{eq:p174} and take
\begin{equation}\label{eq:coarse176}
   X^n\le r_0=p^{1-n}D(G)\le 2X^n,\quad
   p\|G_\infty\|_{\max}\le R,\quad
   \|G_\infty^{-1}\|_{\max}\le pR'.
\end{equation}
These bounds hold for every $G$ from
the first construction in
Proposition~\ref{prop:pair174} once
$S$ dominates the fixed constants.
By \eqref{eq:point175},
\[
                    F_\phi(x)\le\kappa_*
\]
for all sufficiently large $m$
independently of $E,X$. Take $X$ large
enough that $r_0\ge K\kappa_*$.

Use $1\le k\le m$ tensor positions
with parameters $1\le t_i\le D_*$
at position $i$. There are at most
$w$ summands in a position as in
\eqref{eq:tensor140}, with bounds on
the order functions as in \S\ref{sec:parallel175}.
At each polynomial coordinate in
this position the real width and
its integer part are
\begin{equation}\label{eq:width176}
       H_i=t_i u_0 r_0 Q T_0,\qquad
                          N_i=\lfloor H_i\rfloor .
\end{equation}
Here and below $u_0,H_i,N_i$ in a
width formula can depend on the
coordinate. In this subsection $N_i$
denotes just the polynomial dimension,
distinct from the full target dimension
in \S\ref{sec:move171}.

The target is a free coefficient space
extended by \emph{all} the internal
coordinates in its position. The submodule in the domain
is a direct sum of copies of that
space with the indicated polynomial
restrictions. Each summand has its
own cutoff as in \S\ref{sec:near140}.
The relation is extended from the
coefficient spaces and the true value
$P_i(c)$ in \S\ref{sec:move171} is
likewise external.

Choose a depth $K_0\ge1$ with
$K_0\le C_{\rm dep} T_0+1$, $C_{\rm dep}$ fixed,
and let $A=\mathcal O_\tau/(p^{2K_0})$
for the valuation ring of a finite
extension of $\Q_p$. Whenever the
field data are embedded in this
extension we require that the
embedding restrict to the selected
$\iota:F\to\Q_p$ for every point of the tuple.
The extension may vary. Put $D=2K_0$, so that
$p^D=0$. If $p$ has valuation $e_\tau$ in uniformizer units,
then $D$ measures the exponent of $p$. The lengths in
uniformizer units are
\[
 \operatorname{len} A=2e_\tau K_0,\qquad
 A'=\mathcal O_\tau/(p^{K_0}),\qquad
 \operatorname{len} A'=e_\tau K_0 .
\]
Thus the factor of two in passing to half the length
is independent of ramification. The parameter
$Q$ will be a power of $p$.

Consider an affine line $y_c=u+cv$
as in Proposition~\ref{prop:parallel175},
and one starting parameter $c_0$
and a nonempty finite set of candidate
parameters $\mathcal C\subseteq\mathbb F_p$,
all giving columns separating up to
its required $L$. For each such parameter
choose any lift $g,\alpha$ provided by
Proposition~\ref{prop:pair174} with
$\bar\alpha=\alpha_0$. Use the roots
$\alpha t$ and orders \eqref{eq:profile153}
at this lift, with widths
\eqref{eq:width176}, and reduce over
$A$. This defines the actual submodule
$X_i(c)$ in each position. It is enough
for the lift to satisfy the three
identities and the row condition,
since the conclusions about order functions
hold for any such point.

\begin{theorem}\label{thm:line176}
For these submodules, assume the relations,
true values and tests satisfy
\eqref{eq:lev171}, \eqref{eq:approx171}
and the corank condition there.
Use $a$ for the test level in that
theorem. For all sufficiently large
$m$ a sufficient size for
\eqref{eq:level171}--\eqref{eq:slide171}
is
\begin{equation}\label{eq:grid176}
      |\mathcal C|\ge\ell_*,
       \qquad
      \ell_*=\left\lfloor
          S^{n(n+1)+4} D_*^2\right\rfloor .
\end{equation}
One may even use $\lfloor S^{n^2+3}D_*^2\rfloor$
in place of $\ell_*$ for this theorem.
Here $Q$ is taken sufficiently large
after $p$ and $T_0$ sufficiently large
after $Q$. The threshold for $m$
depends only on the fixed bounds on
the order functions and $n$. All size thresholds
are independent of the degree and
ramification of the local extension
and of the coefficient dimensions.
\end{theorem}
\begin{proof}
\proofstep{Grouping the roots}
First replace the roots $\alpha t$
by their integer residue representatives
$j$ and aggregate orders at each $j$.
All roots are integral at the place in
use and lie there in $\mathbb Z_p$,
since they come from $F$ embedded
by $\iota$, and $p\nmid N_0$. In
particular the differences lie in
$pA$ even for a ramified extension.
The number of positive orders is at
most $C_0 r_0$ with $C_0$ as in
\S\ref{sec:parallel175}. With $q=1$
in Lemma~\ref{lem:mono139} the change
of roots changes the distance by at most
$2(D-1)C_0 r_0/N_i$. For any list of $s$ positive
orders scaled to multiplicities $x_a$, we have
\[
 0\le\left\lfloor\sum_a x_a\right\rfloor-\sum_a\lfloor x_a\rfloor\le s.
\]
Hence the total error from both changes in one summand is at most
\begin{equation}\label{eq:collapse176}
            \frac{(2D-1)C_0 r_0}{N_i} .
\end{equation}
In fact let $s$ count all positive orders, and $v$ count
the occupied residue classes among them. A sharper bound is
\[
 \frac{1}{N_i}\left(
       \frac{2\lfloor D^2/4\rfloor}{D}\,v+s-v\right).
\]
Indeed change all roots of one residue class simultaneously,
removing the other monic factors and lowering the cutoff by
their degree as in Lemma~\ref{lem:mono139}. In the variable
$T$ centered at the integer representative, the old product
of degree $e$ has coefficient of $T^{e-j}$ in $p^j A$.
The two spaces have equal length, so the height before
division by $N_i$ is at most twice the relative image length
of multiplication by that product modulo $T^e$. If $e=0$
the height is zero. Otherwise the matrix in the power basis
has entry in row $i'$ and column $j'$ divisible by
$p^{e-i'+j'}$ when $i'\ge j'$ and zero above the diagonal.
Lift these entries preserving divisibility to the valuation
ring before truncation. Every minor of size $h$ has order
at least $h^2$ in units of $p$, by the row and column
count in Lemma~\ref{lem:wrap172}. Thus the first $h$
diagonal exponents in increasing order sum to at least
$h^2$, allowing infinite exponents for zero entries.
Over the ramified ring an exponent $x$ in units of $p$
contributes exactly $(1-x/D)^+$ after normalization,
since both orders and total depth are multiplied by
$e_\tau$ in uniformizer units. Taking $h$ to count the
exponents below $D$ bounds the relative image length by
$h-h^2/D\le\lfloor D^2/4\rfloor/D$. Finally, in a class
of size $s_j>0$ the rounding difference is at most $s_j-1$
because the sum of fractional parts is strictly below $s_j$.
This proves the refinement, including the empty list.

The aggregated real orders are
exactly $d_c(j)$ by \eqref{eq:one175}.
Here the reduction of the polynomial
spaces really is the space of multiples
of the reduced monic product, by the
triangular basis in \S\ref{sec:mono139}.

\proofstep{The distance in a position}
Apply Proposition~\ref{prop:parallel175}.
Use a common auxiliary size $a_1$ in
place of the individual $a_i$ of
\S\ref{sec:pencil173}, given by
\[
 a_1=\left\lfloor
            \frac{\delta r_0 Q T_0}{2K}\right\rfloor ,
        \qquad t=\left\lfloor \frac{\delta a_1}{M}
                                                       \right\rfloor .
\]
For large $Q$ followed by large $T_0$
we have $1\le t\le a_1\le\delta N_i$,
$D+a_1\le N_i$, and
\[
        t\ge\frac{\delta^2 r_0 Q T_0}{8KM}.
\]
The first distance estimate of
interest is \eqref{eq:close173}, with
its additional $p/N_i$ for real widths.
Together with \eqref{eq:collapse176}
it is bounded by
\[
       5\delta+
         \frac{(p+1)D+3p+(2D-1)C_0r_0}{N_i}.
\]
For an explicit uniform choice put $D_0=2C_{\rm dep}+2$.
For $T_0\ge1$ we have $D\le D_0T_0$ and $p/r_0\le3SD_*$.
It suffices for these estimates to take
\[
 Q\ge\max\left\{\frac{8KM}{\delta^2},
       \frac{2K}{\delta}\big(3SD_*(2D_0+3)+2D_0 C_0\big)\right\}.
\]
Indeed $r_0\ge1$ and $1/u_0\le K$ give
$N_i\ge r_0QT_0/(2K)$. Both floor arguments defining
$a_1,t$ are at least two, so each floor retains at least
half its argument. The displayed fraction in the distance
bound is at most
\[
 \frac{2K}{Q}\big((2D_0+3)p/r_0+2D_0 C_0\big)\le\delta .
\]
In particular $D\le\delta N_i$, so $D+a_1\le N_i$.
This choice also gives $pD/(r_0QT_0)\le1$.
The lower bound on $Q$ is independent of $X$, although
the available powers $Q=p^j$ depend on $p$.
Thus
the total distance in a position is
at most $6w\delta<\epsilon$. We are
free to adjoin the auxiliary coordinates
for the comparison. For a fixed
submodule $P$ as in Theorem~\ref{thm:move171}
extend it by all these coordinates
as well. Every final directed excess
is then unchanged, since taking
intersections simply repeats the same
calculation in independent copies.

\proofstep{The height}
For the height use
\[
      \max_{j,h} e_{jh}\le
                H_i\frac{\kappa_*}{u_0r_0}
                  \le D_*\kappa_* Q T_0 .
\]
The cancellation of $u_0$ is the point
of choosing a common $a_1$. No upper
bound on $u_0$ enters. By
\eqref{eq:height173} we may take
\begin{equation}\label{eq:height176}
          H=wM\big(a_1+p(D+D_*\kappa_* Q T_0)\big)
\end{equation}
for \eqref{eq:pencil171} by the
same direct sum calculation as for
\eqref{eq:sum173}.

\proofstep{The size of the candidate set}
Increase $Q$ so that
$pD/(r_0QT_0)\le 1$ for large $T_0$.
Since $p/r_0\le 3S D_*$, we obtain
\[
 \frac Ht\ll_{n,K,N_0}
       w\delta^{-2}(1+S\kappa_*D_*^2).
\]
With $b=\lceil H/\epsilon\rceil+1$
and $H\ge1$, this gives
\[
    \frac{2kH+b}{\epsilon t}
       \ll_{n,K,N_0}
        m^{20}w\delta^{-2} S\kappa_*D_*^2
       \ll_{n,K,N_0}
        m^{220} S^{n(n+1)+2}D_*^2 .
\]
Dividing the last bound by $S^{n(n+1)+4}D_*^2$ gives
$O_{n,K,N_0}(m^{220}/S^2)=O_{n,K,N_0}(m^{-86})=o(1)$
uniformly in $D_*$, since $S^2=m^{306}$.
This proves the stated sufficiency in \eqref{eq:grid176}.
For the smaller threshold, \eqref{eq:point175} actually
bounds $F_\phi$ by $C_{n,K,N_0}S^{n^2}$ since $R'=S^n/E$
and $E\ge1$. Thus we may replace $\kappa_*$ in the height
estimate by this bound. The preceding calculation now gives
\[
 \frac{2kH+b}{\epsilon t}
     \ll_{n,K,N_0} m^{220} S^{n^2+1}D_*^2
      = O_{n,K,N_0}(m^{-86}) S^{n^2+3}D_*^2 .
\]
For sufficiently large $m$ the implied ratio is below
$1/2$, while the quantity being rounded down is at least
two. This proves the smaller threshold uniformly for $E\ge1$.
These are sufficient counts conditional on availability of
the separated parameters, not counts of such parameters.
\end{proof}

If a finite collection of primes,
lines and lifts is to be considered
before choosing the local place, take
a common sufficiently large exponent
in $Q=p^j$. Then a common threshold in
$T_0$ works by finiteness. This avoids
requiring an estimate for variable $p$
at fixed $Q$.
\subsection{Rounding the real data and normalizing the residue column}
\label{sec:round177}

\sectionopening{In this subsection, we discretize the matrices before moving the residue columns. The data \eqref{eq:key177} define at most $\mathcal N$ classes, and replacing a point by the representative of its class changes the orders only slightly (Lemma~\ref{lem:round177}); both bounds are uniform as in Subsection~\ref{sec:line176}. We then normalize the residue column and choose grids of candidates (Proposition~\ref{prop:grid177}). The comparison with the chosen lifts is made in Subsection~\ref{sec:swap178}.}

Use \eqref{eq:pars176}--\eqref{eq:coarse176}
at a fixed $p,X$, with order functions as in
\S\ref{sec:parallel175}. Write
\[
   T_*=S^{n+4},\qquad
     \mathcal N=S^{(n+5)(3n^2+1)}.
\]
For any nonempty finite list of $G$
meeting the stated bounds choose one
representative $G^\circ$ per class
using the data
\begin{equation}\label{eq:key177}
 \Theta',\qquad G_f\bmod N_0^2,\qquad
 \left\lfloor T_*pG_\infty/R\right\rfloor,
               \qquad
       \left\lfloor T_*(r_0/X^n-1)\right\rfloor .
\end{equation}
Floors of matrices act entrywise.
There are at most $\mathcal N$ classes
for large $m$, uniformly in $X,E,p$.
Indeed $\Theta'=G_\infty^{-1}T_0G_\infty$
uses the fixed generator matrix $T_0$
of \S\ref{sec:lattice152}. Thus its
integer entries have size at most
$n^2\|T_0\|_{\max}RR'$ and $RR'=S^{n+2}$.
For large $m$ this is at most $T_*$,
as is $N_0^2$. Each of the $3n^2+1$
entries of \eqref{eq:key177} has at
most $5T_*\le S^{n+5}$ possibilities.

\begin{lemma}\label{lem:round177}
Let $g$ be shaped at $X$, with
$G,y,\alpha_0,A,B$ as in
Proposition~\ref{prop:pair174}. Write
$r_0=D(g)$, $r_1=p^{1-n}D(G^\circ)$.
Let $d(j)=F_\phi(jy)/(u_0r_0)$ and
$d^\circ(j)=F_\phi^\circ(jy)/(u_0 r_1)$
where the superscript denotes
\eqref{eq:sum175} at $G^\circ$. Then
for large $m$ and sufficiently large
$X$ after $m,E$,
\begin{equation}\label{eq:round177}
      2|\log(r_1/r_0)|+
        \sum_j |d^\circ(j)-d(j)|
                     \ll_{n,K,N_0}\frac{1+RR'}{T_*}
                         \ll_{n,K,N_0} S^{-2}.
\end{equation}
The same estimate holds if the last entry of
\eqref{eq:key177} is omitted in choosing the representative.
\end{lemma}
\begin{proof}
Keep $\Theta,\Theta',A,B,\alpha_0,y,g_f$
unchanged and use
$g^\circ_\infty=G^\circ_\infty A$.
The equality of the generator matrices
and the congruence in \eqref{eq:key177}
make this a stable point satisfying
\eqref{eq:pair174}--\eqref{eq:arch174}
with $G^\circ$. Apply
\eqref{eq:one175} at both points to
get the same indexing classes.
Even without the last entry we have
$\|G^\circ_\infty-G_\infty\|_{\max}\le R/(pT_*)$.
Put $u=n^2RR'/T_*=n^2 S^{-2}$. The matrix
$G^\circ_\infty G_\infty^{-1}-I$ has Euclidean operator
norm at most $u$, since each factor in the product of the
difference and the inverse has operator norm at most $n$
times its maximum entry in absolute value. The reverse
comparison satisfies the same bound, using the inverse
of the representative. By bounding determinants in both
directions by the product of the column norms we obtain
\[
 (1+u)^{-n}\le r_1/r_0\le(1+u)^n,\qquad
 |\log(r_1/r_0)|\le nu,\qquad
 |r_1-r_0|/r_1\le(1+u)^n-1 .
\]
For $u\le1$ the last bound is at most $(2^n-1)u$.
If either order function is nonzero at $t$ then
$\|At\|_\infty\le n p R' K$ by either
inverse bound, so
\[
   \|(g_\infty^\circ-g_\infty)t\|_\infty
                      \le n^2 RR' K/T_*\le1 .
\]
Thus all contributing $t$ have
$\|g_\infty t\|_\infty\le K+1$.

The covering radius $\mu_0(g)$ is
$\le1$ eventually by the bound for
$\|g_\infty\|_{\max}$ in
\S\ref{sec:cross174} and rounding
coordinates in the lattice basis.
The count from \S\ref{sec:parallel175}
gives at most $C_0r_0$ such $t$ in
$N_0^{-1}\mathbb Z^n$. Using the finite
component unchanged, the Lipschitz
bound and $1/u_0\le K$, we obtain
\[
 \sum_j |d^\circ(j)-d(j)|
   \le C_0K\left(n^2 RR' K^2/T_*+
                              K |r_1-r_0|/r_1\right).
\]
This is the claimed estimate.
\end{proof}

With this shorter list of data the number of classes is
at most
\[
 \left((2n^2\|T_0\|_{\max}RR'+1)\,N_0^2(2T_*+1)\right)^{n^2}
 \ll_{n,T_0,N_0} S^{(2n+6)n^2}.
\]
Here $T_0$ in the constant denotes the fixed generator
matrix. This counts the integer, residue and rounded real
entries separately. The original $\mathcal N$ remains a
valid upper bound.

Take a separation threshold $L\ge1$
large enough for Proposition~\ref{prop:parallel175}
and any further small covering radius
requirements at this $m,E$. By
Lemma~\ref{lem:cover174}, for $X$
sufficiently large all the initial
$y$ separate up to $L$. The same is
true after replacing $G$ by $G^\circ$,
since this is a condition on $y$ alone.
In particular the first coordinate
$y_1$ is nonzero. Set
\begin{equation}\label{eq:normal177}
                  \widehat y=y_1^{-1}y .
\end{equation}
For a fixed representative, the
$\lambda_0$-eigenvectors with first
coordinate one form an affine space of
dimension $r-1$ by Proposition~\ref{prop:pair174},
since it contains at least one
$\widehat y$. Multiplication of $y$
by $y_1^{-1}$ replaces the order
$d^\circ(j)$ by $d^\circ(j/y_1)$.

\begin{proposition}\label{prop:grid177}
Assume each initial normalized column separates up to $L$.
Suppose there are at most $\Lambda$
members in the list, allowing repetitions.
For fixed $m,E,\Lambda,L$ and sufficiently
large $X$ one can choose grids of size
$\ell_*$ in each of the $r-1$ affine
coordinates so that \emph{all} successive
partial replacements in any member separate
up to $L$ when the coordinates are
replaced in the given order. The number
of possible terminal pairs of representative
and column is at most
\begin{equation}\label{eq:count177}
             \mathcal N\,\ell_*^{r-1}.
\end{equation}
The grids can even be chosen to work for every order
of replacement. For $r\ge2$ it suffices that
\[
 p\ge\ell_*+\Lambda(1+\ell_*)^{r-2}
              \frac{(2\lfloor L\rfloor+1)^n-1}{2}.
\]
\end{proposition}
\begin{proof}
Fix one affine coordinate system per representative.
After choosing grids in the first $j-1$ coordinates
maintain separation for every partial assignment in those
coordinates, allowing each to retain its original value.
This holds initially by hypothesis. There are at most
$\Lambda(1+\ell_*)^{j-1}$ resulting columns.
For each and each nonzero integer vector of maximum norm
at most $L$, its pairing with the column is affine in
the proposed $j$-th coordinate and nonzero at the old
value. It excludes at most one field element. Opposite
integer vectors exclude the same choices, even in
characteristic two. Thus for $1\le j\le r-1$ the displayed
bound leaves at least $\ell_*$ choices common to all the
columns. Select any $\ell_*$ of these, proving the induction.
Every intermediate column for any order of moves is among
the resulting partial assignments. The prime bound follows
for large $X$ from \eqref{eq:p174} at fixed parameters.
The terminal count uses only assignments with all coordinates
replaced, giving \eqref{eq:count177}. For $r=1$ there
are no replacements and each class has just one normalized
column. The proof also works with a smaller grid size
throughout when using the strengthened Theorem~\ref{thm:line176}.
\end{proof}
In particular all required lifts
can be chosen before the tests are
computed. For every pair of representative
and column in this finite construction,
fix one lift once and for all. Subsequent
uses of that pair must use the same
external values. Rechoosing them on
each visit could defeat \eqref{eq:count177}.
\subsection{The comparison at the arithmetic prime}
\label{sec:swap178}

\sectionopening{In this subsection, we compare an original point of the tuple with the chosen lift above its normalized column at the representative (Proposition~\ref{prop:swap178}). This allows one prime to serve both for the change of width and for all the moves in Theorem~\ref{thm:line176}. Corollary~\ref{cor:initial178} translates the comparison into bounds for the tests and values; it is used in Proposition~\ref{prop:grid179}.}

Use the hypotheses of \S\S\ref{sec:line176}--\ref{sec:round177}.
Take a shaped $g$ and an integral
direction $\alpha$ at $g$ whose
reduction is the initial $\alpha_0$.
Use $r_0=D(g)$, with the corresponding
$G,y$, and let $r_1=p^{1-n}D(G^\circ)$.
At each coordinate let the initial
width be $H=t_i u_0 r_0 T_0$ and the
final one $H'=Q t_i u_0 r_1 T_0$,
with $Q=p^j$. Use the same order function
and cutoff fraction, with the same
assignment of summands to coordinates,
including every shared coordinate.
The initial and
final polynomial spaces have respectively
the roots $\alpha t$ with orders at
$g$, and the roots and orders at the
chosen lift over $(G^\circ,\widehat y)$.

Use the two arithmetic rings of
\S\ref{sec:line176}, now with
\begin{equation}\label{eq:depth178}
     K_0=\lceil c_* h T_0\rceil,\qquad
         0<c_*\le\frac1{32C_0K},
               \qquad D=2K_0 .
\end{equation}
As before the ground field of the
roots embeds into $\Q_p$ by $\iota$.
Use independent internal polynomial
coordinates for the two points, extending
each by the full coordinates of the
other.

\begin{proposition}\label{prop:swap178}
For $m$ sufficiently large, then $X$
sufficiently large, the two submodules
in each position have distance at most
$\epsilon$ at both arithmetic depths
after one common internal automorphism
$U_0$ in that position, in the sense
that $\Delta(U_0 X_{\rm old},X_{\rm new})
\le\epsilon$. In fact $\epsilon/8$ suffices. This holds
for $Q$ sufficiently large after the
prime and $T_0$ sufficiently large
after $Q$, allowing further full
internal coordinates. Each change
acts identically on all summands using
a given polynomial coordinate and
fixes every external relation and
external value extended by the
full internal space.
\end{proposition}
\begin{proof}
\proofstep{Reduction to one summand}
It suffices to show a bound $h/8$ on
each summand. Fix one such summand. Throughout
we may introduce an intermediate
internal coordinate by taking its
full space in the other calculations.
Such extensions preserve the ranks
and distances. We transport each
submodule by an automorphism of the
common enlarged space, composing
successive maps by the triangle
inequality and isometry. We describe
the changes over either arithmetic
ring, with the same upper bound $D$
on the exponent of nilpotence of $p$.

\proofstep{Scaling the roots}
First multiply every root by the
integer $a_y\in[1,p-1]$ representing
$y_1$. This is the degree-preserving
substitution $T\mapsto T/a_y$ over
the ring. At the intermediate width
$QH$ take the integer roots
\[
                 j_t=[y_1\alpha_0\bar t]_p
\]
with the initial real orders. They
satisfy $j_t^Q-a_y\alpha t\in pA$
since $\alpha t$ lies in $\mathbb Z_p$.
Thus Lemma~\ref{lem:mono139} applies
with $q=Q$ and $k=D$.

\proofstep{Interleaving}
For precision, write $n_0=\lfloor H\rfloor$
and $n_1=\lfloor QH\rfloor=Qn_0+v$,
$0\le v<Q$. In the two internal
coordinates perform the permutation
\[
        T^b\otimes T^{Qc+s}
          \longleftrightarrow
        T^c\otimes T^{Qb+s}
        \qquad(0\le b,c<n_0,\quad 0\le s<Q)
\]
and fix the remaining terms. On the
first $Qn_0$ dimensions of the second
factor this interleaves $Q$ copies of
the small submodule as in \S\ref{sec:mono139}
and leaves the first factor free.
The fixed tail affects distance by
at most $v/n_1$ upon dropping the old
component there, since it is a
separate summand of the transformed
old submodule. In the second factor changing
the cutoff from $Q\lfloor H w_\sigma\rfloor$
to $\lfloor QH w_\sigma\rfloor$ changes
the distance by at most $(Q-1)/n_1$ by monic division.

\proofstep{Simultaneous change within a residue class}
Write $s$ for the number of occupied classes among the
at most $C_0r_0$ positive orders. Fix one such class $j$
and put $B=(T-j)^Q$. Each old factor $T^Q-a_y\alpha t$
in this class equals $B+pC_t(T)$ by iterating the
$p$-power homomorphism modulo $p$ and using $j^Q=j$
in the prime field. Let $e$ be the sum of the initial
integer multiplicities in this class. Replace the product
$P$ of these $e$ factors by $B^e$. Removing the other monic
factors as in Lemma~\ref{lem:mono139}, the height before
normalizing by $n_1$ is at most twice the relative length
of the image of multiplication by $P$ modulo $B^e$.

For $e>0$ use the basis $T^u B^b$, $0\le u<Q$, $0\le b<e$.
The block from power $b$ to power $e-l$, $1\le l\le e$,
is divisible by $p^{b+l}$, since a term using $a$ errors
contains $B^{e-a+b}$ and therefore needs $a\ge b+l$.
Write $d_0=D$ or $K_0$ for the actual depth in units of $p$
and put $M=\lfloor d_0/2\rfloor$. For $b<M$ the whole block column is killed by
$p^{M-b}$ after projection modulo the submodule whose
$l$-th block is divisible by $p^{M+l}$. The latter
submodule has relative length at most
$Q\sum_{l=1}^{d_0-M-1}(d_0-M-l)/d_0$, and columns with $b\ge M$
already lie in it. As a cyclic module killed by $p^z$
has relative length at most $z/d_0$ at either depth
(the ramification factor cancels), the total image length is at most
\[
 \frac Q{d_0}\left(\sum_{b=0}^{M-1}(M-b)+
                    \sum_{l=1}^{d_0-M-1}(d_0-M-l)\right)
 =\frac{Q\lfloor d_0^2/4\rfloor}{d_0}\le QD/4.
\]
For $e=0$ there is no height. Passing from $Qe$ to the
floor of the combined real multiplicity at width $QH$
adds fewer than $Q$ times the number of orders in this class,
by summing fractional parts. Thus by \eqref{eq:one175}
the height through grouping has upper limit bounded by
\[
 \limsup_{T_0\to\infty}
 \frac{v+Q-1+QDs/2+QC_0r_0}{n_1}
 =\frac{c_* h s}{t_i u_0 r_0}\le c_* C_0 K h\le h/32 .
\]

\proofstep{Changing the orders and the width}
The current orders at $j$ are
$d(j/y_1)$. Replace them by
$d^\circ(j/y_1)$ at the same width
and then change width from $QH$ to
$H'$. The first change contributes in the
limit at most $\sum_j|d^\circ(j)-d(j)|$
by summing absolute multiplicity
changes and using $p/n_1\to0$. For
the second use the partial exchange
of the two monomial bases in the
proof of Proposition~\ref{prop:near140}.
Over either ring the long submodule
intersected with the smaller cutoff
still lies in the short submodule by
divisibility. The directed excess
bound follows by projection to the
remaining degrees, using additive
lengths. Both normalized lengths
have the same limit by the monic
degree formula. Hence the symmetric
distance changes in the limit by at most
$2|\log(r_1/r_0)|$. By \eqref{eq:round177}, for large $m$,
\[
 \sum_j|d^\circ(j)-d(j)|+2|\log(r_1/r_0)|\le h/32
\]
since
$S^{-2}=m^{-306}=o(h)$.

\proofstep{Return to the chosen lift}
By \eqref{eq:normal177}, the resulting
orders are precisely the grouped
orders at the chosen lift. Undo the
grouping and reduction of its roots
using \eqref{eq:collapse176} with density $r_1$.
The upper limit of this error is at most
$4c_*C_0Kh/Q\le h/(8Q)$. For $Q\ge4$ the combined
upper limit is at most $3h/32<h/8$, leaving room for
the vanishing errors.

The substitutions and basis
permutations depend only on the scalar
and the widths, independently of the orders and cutoffs
in each summand. The partial exchange
is involutive, so the same argument
applies when $H'<QH$. The root
substitution, interleaving permutation
and partial exchange lift to integral
automorphisms, reducing compatibly at
both depths. If using the transformed
initial coordinates of
Proposition~\ref{prop:slots165}, first
return to monomials by $U_H$, integrally
invertible at these primes. Apply their
tensor products in each position and sum over
the at most $w$ summands. This proves the
claim at both depths.
\end{proof}

\begin{corollary}\label{cor:initial178}
In each position use a common relation
over the number field on the two points,
extended as above, and a common scalar
correction equal to its multivalued rank.
Suppose in this position the initial
submodule $X$ has test sum at most
$B_0+a_0\epsilon$ over the field, and
its loss $\mathcal A_{s_{K_0}}(X)$
is at most $\epsilon$. For the chosen
lift let the submodule be $X'$ over the
field and let its field test sum be
at least $B_0-2\epsilon$. Assume a
prescribed external value $P'$ with
$\Delta(P',\mathcal R[X'])\le\epsilon$
over the field. Then
\begin{align}
       \widehat T_{2K_0}(X')
                    &\le B_0+(a_0+5/4)\epsilon,
                                           \label{eq:level178}\\
   \Delta\big(s_{K_0}\mathcal R[X],s_{K_0}P'\big)
                    &\le(a_0+21/4)\epsilon . \label{eq:cost178}
\end{align}
Here the second bound compares the two
values in the original coordinates.
\end{corollary}
\begin{proof}
At either depth let $A,B$ denote the transported old
submodule and the new submodule of the domain over the
arithmetic ring. Their
distance $u$ is at most $\epsilon/8$ by
Proposition~\ref{prop:swap178}. Write $T$ and $Y$ for the
recomputed test and image at this depth. We claim
\[
 T(B)-T(A)+\Delta(Y(A),Y(B))\le 2u.
\]
Indeed, set $C=A\cap B$. For $Z=A,B$ let $w_Z,l_Z$
be the increases of $r(W),r(L)$ from $C$ to $Z$ in
\S\ref{sec:whole170}. Projection to the domain modulo $C$
embeds $W(Z)/W(C)$ in $Z/C$, so $w_Z\le r(Z)-r(C)$.
The images both contain $Y(C)$, with rank increments
$w_Z-l_Z$. Adding these two increments to the test
difference gives $2w_B-2l_A\le 2u$, as claimed.

At either depth $T(A)\le B_0+(a_0+1)\epsilon$
by \eqref{eq:whole170} and \eqref{eq:depth170}.
This proves \eqref{eq:level178} at full depth.
At half depth write $s=s_{K_0}$. By \eqref{eq:whole170}
the transported $s\mathcal R[X]$ is within $\epsilon$
of $Y(A)$, and $Y(B)$ is within $T(B)-(B_0-2\epsilon)$
of $s\mathcal R[X']$. The latter is within $\epsilon$
of $sP'$ by contraction. Thus the total distance is at most
\[
 4\epsilon+T(A)-B_0+2u\le(a_0+21/4)\epsilon .
\]
Since the target $s_{K_0}P'$ is external,
undoing all internal automorphisms
leaves this target fixed. Any extra
free factors can be removed by equality
of normalized distances. This proves
\eqref{eq:cost178} without changing
the coordinates of any other point of the tuple.
\end{proof}
\subsection{Counting the sum of the reduced tensor positions}
\label{sec:grid179}

\sectionopening{In this subsection, we make explicit the rank calculation in the passage from the finite grid of Proposition~\ref{prop:grid177} to a tuple of original points. We first record the corank of a sum of tensor positions, \eqref{eq:product179}--\eqref{eq:mixed179}, and then move the points of the tuple one coordinate at a time using Theorem~\ref{thm:line176} and Corollary~\ref{cor:initial178} (Proposition~\ref{prop:grid179}). The losses under reduction appearing in \eqref{eq:reduced179} are controlled in Subsection~\ref{sec:prime180}.}

For submodules
in a common target space of normalized
rank one, write
\[
         b(U_1,\ldots,U_l)
                =1-r\left(\bigcap_{j=1}^l U_j\right).
\]
Thus $b$ is zero for the empty list.
In this subsection $r$ in an exponent
or an affine dimension still denotes
$n/[F:\Q]$.
Use the notation of
\S\S\ref{sec:line176}--\ref{sec:swap178},
with
\begin{equation}\label{eq:parameter179}
  k=m-1,\qquad 0<\rho\le1,\qquad
  \lambda=\rho(1+1/m),\qquad
  U=k\lambda^{k-1},\qquad
  R_m=\rho^k .
\end{equation}
The order of choices for the finite
grids and lifts is the one in
Proposition~\ref{prop:grid177}.

\subsubsection{Tensor sums over a field or the arithmetic ring}
Let $H_i,H_i'$ be free direct summands
of a free space $E_i$, with free
complements. In the full tensor product
take $I=\sum_i\widetilde H_i$ and
$I'=\sum_i\widetilde H_i'$ where tildes
extend by all other factors. This applies
over a field and over either arithmetic
ring. Then
\begin{align}
       1-r(I)&=\prod_i(1-r(H_i)),\label{eq:product179}\\
       \Delta(I,I')&\le
           \lambda^{k-1}\sum_i\Delta(H_i,H_i')
                                           \label{eq:mixed179}
\end{align}
provided the individual coranks for
the second assertion are at most
$\lambda$ on both sides.
Choose a basis adapted to the summand
in each position. The quotient is free
on the tensors of the complementary
bases, giving \eqref{eq:product179}.
For the second formula put $c_i=1-r(H_i)$,
$c'_i=1-r(H'_i)$ and $b_i=1-r(H_i+H'_i)$.
In fact
\[
 \Delta(I,I')\le\prod_i c_i+\prod_i c'_i-2\prod_i b_i .
\]
Indeed the quotient by $I+I'$ is the tensor product
of the quotients $E_i/(H_i+H_i')$, since multilinear
maps out of the factors annihilating each designated
sum factor uniquely through those quotients. Over a field
its normalized rank is exactly $\prod_i b_i$.
Over the arithmetic ring of uniformizer length $d$, diagonalize
each sum by choosing an entry of least valuation in a generator
matrix, clearing its row and column by divisibility, and repeating
on the remaining rectangle. Thus the quotient in position $i$
is a sum of $\operatorname{rank} E_i$ cyclic quotients by powers of
the uniformizer with exponents $0\le a\le d$, including zero
modules and free factors. Their mean relative length $a/d$ is $b_i$.
Each tensor of cyclic quotients is the quotient by the sum of
their ideals, of relative length $\min_i(a_i/d)\ge\prod_i(a_i/d)$.
Averaging gives corank at least $\prod_i b_i$ for $I+I'$.
The displayed estimate follows by additivity of lengths.
Finally telescope each of the two product differences against
$\prod_i b_i$. Every unchanged factor is at most $\lambda$,
and $c_i+c'_i-2b_i=\Delta(H_i,H'_i)$, proving
\eqref{eq:mixed179} without assuming the sums split.

For field subspaces given in separate
positions, reduction of the sum equals
the sum of the reductions by inclusion
and \eqref{eq:product179}, since each
saturated reduction is a free summand
of the same normalized rank.

\subsubsection{Moving the points of the tuple}
For each point $j$ of the tuple let $V_{ji}$ be the
field image of its initial submodule under
the coefficient relation in position
$i$, and $V_j=\sum_i\widetilde V_{ji}$.
All points are in the same tensor product
with the same external spaces, one
per position. Within a position the
coefficient relation is fixed across
points and lifts. We use the extension
by unrestricted coordinates whenever
a point uses only some of the internal
factors.

\begin{proposition}\label{prop:grid179}
Use a list of length $l\le\Lambda$ and
write $s=s_{K_0}$ for the arithmetic
reduction at half depth. Impose the following hypotheses.
\begin{enumerate}
\item $1-r(V_{ji})\le\lambda$ and the
initial test sums are $\le B_0+a_0\epsilon$
over the field, with $a_0\ge0$ fixed
independently of $m$.
\item At every chosen lift in the grid
construction, the field test sums are
$\ge B_0-2\epsilon$ and the true external
values approximate the field images
in distance within $\epsilon$. They
have corank $\le\lambda$ whenever the
field test sum in the position is
$\le B_0+(a_0+3+5r)\epsilon$.
\item Each occurrence of a chosen lift
uses the same data at that lift,
including the same external values
and the same coefficient correction
as in Corollary~\ref{cor:initial178}.
\end{enumerate}
Then, writing $X_{ji}$ for the initial
field submodules, for sufficiently large
parameters in the specified order,
\begin{equation}\label{eq:reduced179}
\begin{split}
 b(sV_1,\ldots,sV_l)
    \le{}&\mathcal N\ell_*^{r-1}\lambda^k
             + C_{a_0,r}\,l m\epsilon U\\
         &+ \frac{2U}{\epsilon}
                   \sum_{j=1}^l\sum_{i=1}^k\mathcal A_s(X_{ji}).
\end{split}
\end{equation}
More precisely, put
\[
 g_*=\left\lfloor m^{-85}S^{n^2+3}D_*^2\right\rfloor,\qquad
 a_j=a_0+5/4+5(j-1),\qquad
 C_j=k(4a_j+28)+2a_j+16+2/k .
\]
Let
\[
 J=\Big\{j\in\{1,\ldots,l\}:\max_{1\le i\le k}\mathcal A_s(X_{ji})>\epsilon\Big\}.
\]
Let $q$ be the number of distinct initial pairs of representative
and normalized column outside $J$. Then
\[
\begin{split}
 b(sV_1,\ldots,sV_l)
 \le{}&\left(|J|+\min\{q,\mathcal N g_*^{r-1}\}\right)\lambda^k\\
 &+\epsilon U\left((l-|J|)(a_0+21/4)+q\sum_{j=1}^{r-1} C_j\right).
\end{split}
\]
The corank hypothesis need only hold up to level
$a_0+5/4+5(r-1)$ in place of $a_0+3+5r$.
\end{proposition}
\begin{proof}
\proofstep{Discarded points}
Discard any point in which one of the
losses $\mathcal A_s(X_{ji})$ exceeds
$\epsilon$. For the set $J$ of discarded indices,
\[
 |J|\le\frac1\epsilon\sum_{j=1}^l\sum_{i=1}^k\mathcal A_s(X_{ji}).
\]
The increase of $b$ per discarded point is at most its corank, by injecting
the quotient of the other intersection
by the full one into the quotient by
this point. That corank is at most
$\lambda^k=(\lambda/k)U\le 2U$ by \eqref{eq:product179}
and rank preservation. This accounts
for the last term of \eqref{eq:reduced179}.

\proofstep{The initial lifts}
On each remaining point use
Corollary~\ref{cor:initial178} to
pass to the sum $I$ of the reductions
by $s$ of the true values at the
chosen initial lift. The recomputed
test sum there at depth $2K_0$ is at
most $B_0+(a_0+5/4)\epsilon$ in every
position. The field sum is no larger
by \eqref{eq:whole170}, so all these
new coranks are at most $\lambda$.
Thus \eqref{eq:mixed179} and
\eqref{eq:cost178} bound the change
from $sV_j$ by $(a_0+21/4)\epsilon U$
per point. Intersecting with the
unchanged points can only decrease this
distance.

\proofstep{Moving the coordinates}
At this stage identify all repetitions of a pair.
They give the same external sum by the fixed choice of data,
so their intersection is unchanged. This leaves $q$ points.
For each representative restrict each grid to any $g_*$
of its entries. Indeed $1\le g_*\le\ell_*$ for large $m$,
and separation persists under restriction. The final estimate
in the proof of Theorem~\ref{thm:line176} gives
\[
 \frac{2kH+b}{\epsilon t}\ll_{n,K,N_0}
     m^{-86} S^{n^2+3}D_*^2\le g_*
\]
for sufficiently large $m$, since the argument of the floor
tends to infinity and the ratio before rounding is $O(1/m)$.
Thus even the restricted grids suffice for
Theorem~\ref{thm:move171}, including its sharper coefficient.
Now change the $r-1$ affine coordinates
successively, one point at a time. At
each step take $P$ to be the intersection
of all other current points, or the
full space if none remain. In
Theorem~\ref{thm:line176} take $B=B_0$
for the test threshold. On entering
the $j$-th coordinate the level at
depth $2K_0$ is at most
$a=a_j$ by induction.
All candidates of Proposition~\ref{prop:grid177}
separate. For every one, the field
lower bound and \eqref{eq:whole170}
give the lower bound in \eqref{eq:lev171}
and the distance bound \eqref{eq:approx171}.
The corank condition follows from the
hypothesis at the lift since the field
sum is at most the recomputed sum.
Thus the theorem applies and gives
one choice with level at most $a+5$.
Indeed $a_j+5\le a_0+5/4+5(r-1)$ for every move.
When $r=1$ there is no move and the initial level suffices.

Although the coordinates introduced
to run the proof can vary with each
line, all tests, ranks of the values and
directed comparisons are unchanged
by adjoining full factors. In particular
the bound on the recomputed sum at
a chosen point applies also when it
is used on the next line.

\proofstep{The terminal sums}
For $I$ the current point one has
$1-r(P\cap I)=1-r(P)+\partial(P,I)$.
Hence by \eqref{eq:slide171} each move
adds at most
\[
        C_j\epsilon U
                         \ll_{a_0,r} m\epsilon U
\]
in the upper bound on the preceding
value of $b$. The levels here are
bounded independently of $m$.

When all coordinates have been
changed there are at most
$\min\{q,\mathcal N g_*^{r-1}\}$ distinct
external sums, including for $r=1$.
Each has corank at most $\lambda^k$
by \eqref{eq:product179}. The quotient
by their intersection injects into the direct sum of the quotients,
so the terminal value satisfies
\[
 b\le\min\{q,\mathcal N g_*^{r-1}\}\lambda^k.
\]
Summing the initial changes before identifying repetitions and
the move heights afterwards proves the refined estimate. Use
$q\le l$, $g_*\le\ell_*$ and the bound on $|J|$ to obtain
\eqref{eq:reduced179}.
\end{proof}

Only the individual sums of tensor
positions were required to be free
direct summands over the arithmetic
ring. Intersections of different
points need not have this property.
This is why Theorem~\ref{thm:move171}
was stated for arbitrary $P$.
\subsection{Choosing a single arithmetic specialization}
\label{sec:prime180}

\sectionopening{In this subsection, we choose one arithmetic reduction for the entire tuple in Proposition~\ref{prop:grid179}. Averaging over primes and embeddings, we bound simultaneously the loss on the tuple and those on all its individual tests (Proposition~\ref{prop:joint180}), and deduce the bound \eqref{eq:initial180} over the field (Corollary~\ref{cor:initial180}).}

In this subsection we use $D_*=E^n\le m^2$
as well as the conventions of
\S\ref{sec:grid179}. Write $Z=EX$.
Take
\[
  \mathcal W=\{(p,\iota):\ S Z^n\le p\le3S Z^n,
                               \quad\iota:F\hookrightarrow\Q_p\}.
\]
For sufficiently large $X$ all these
primes are prime to $N_0$ and to the
discriminant of $f$, and the proof of
Proposition~\ref{prop:prime133} gives
\begin{equation}\label{eq:mass180}
      \sum_{\mathcal W}\log p
                          =(2+o(1))S Z^n .
\end{equation}
One degree-one place of $F$ at each
pair suffices for the construction.
The other primes of $F$ over $p$
are unrestricted.

Consider a tuple of $l\ge1$ shaped
points with the directions $N_0\beta_j$
of \S\ref{sec:jet165} for $a_0=10$
in \eqref{eq:pars163}. By
\eqref{eq:norm163} and $S=m^{153}$,
for all sufficiently large $m$ these
directions separate up to $Z$ at every
pair in $\mathcal W$. Thus we may use
Proposition~\ref{prop:pair174} for
every point of the tuple at each pair.

The initial data are realized over
a number field $L$ containing $F$ in
a common tensor product as in
Proposition~\ref{prop:grid179}. Let $N_i$
be the full target dimension of
position $i$ and $N=\prod_i N_i$.
Use $h_{\rm abs}$ for the height
\eqref{eq:height142}, to distinguish
it from $h=m^{-70}$. Assume
\begin{equation}\label{eq:neutral180}
      h_{\rm abs}(\mathcal R_i)/(N_i T_0)\le 1
\end{equation}
for the coefficient relations after
extension by the full internal spaces.
A fixed bound in place of $1$ also
works by increasing the constants.

Choose the internal coordinates of
the original points independently or
share coordinates with the same
polynomial bases and widths. They
must permit the simultaneous changes
in Proposition~\ref{prop:slots165}.
For example, disjoint polynomial
coordinates for distinct points always
satisfy this requirement.

For the tuple $V_j$ of field images
summed over positions let
\[
        \mathcal L_s=r\left(\bigcap_j sV_j\right)
                                  -r\left(\bigcap_j V_j\right).
\]
Use $s=s_{\tau,K_0}$ where $\tau$ is
any extension of $\iota$ to an embedding
of $L$ in $\overline{\Q}_p$ and $K_0$
is as in \eqref{eq:depth178}. Here $c_*$
is fixed independently of $m,X$.

\begin{proposition}\label{prop:joint180}
Assume the individual field images
$V_{ji}$ have corank $\le\lambda$.
For all sufficiently large $m$ and
then sufficiently large $X$, take
$T_0$ sufficiently large with the tuple,
order functions and powers $Q$ fixed.
There exists one pair in $\mathcal W$
and one extension $\tau$ such that
\begin{equation}\label{eq:joint180}
     \mathcal L_s+\frac{2U}{\epsilon}
                     \sum_{j,i}\mathcal A_s(X_{ji})
                                  \le l\epsilon U.
\end{equation}
The field, coefficient spaces and
relations may vary with $T_0$. They
are fixed in the average at a given
$T_0$.
More precisely, give each pair weight $\log p$ and divide
this weight equally among its extensions. The fraction of weight
failing \eqref{eq:joint180} is $O((1+\log m)/m^2)$.
The same pair and extension can therefore be chosen for any
$o(m^2/(1+\log m))$ such tuples with common fixed bounds,
a common ground field $F$ and prime interval, even if their
coefficient fields are different. In this assertion use an
extension to their compositum and restrict it for each tuple.
\end{proposition}
\begin{proof}
\proofstep{Heights}
Make the changes from
Proposition~\ref{prop:slots165} throughout.
They are integral isomorphisms at every
pair in the average since
$p>C_F X^n$ for large $m$. They also
preserve the external relations and
act on every point in the same common
tensor product. In particular the
losses in \eqref{eq:joint180} are
unchanged. For the transformed data
there exists a fixed $C_1\ge1$ such
that, with $H_0=C_1 Z^n(1+\log m)$,
\begin{equation}\label{eq:high180}
  \frac{h_{\rm abs}(X_{ji})+h_{\rm abs}(\mathcal R_i)}
            {N_iT_0}\le wH_0,\qquad
    \frac{h_{\rm abs}(V_{ji})}{N_iT_0}\le wH_0 .
\end{equation}
The first follows from \eqref{eq:slot165}
and \eqref{eq:neutral180}, increasing
$C_1$ to absorb the latter bound and
the limiting error. Indeed $E^n\le m^2$.
The second follows by intersecting
with the relation and adding the
domain coordinates, as in
Proposition~\ref{prop:slots165}.
Consequently \eqref{eq:ind151} gives
\[
   \frac{h_{\rm abs}(V_j)}{NT_0}\le UwH_0.
\]

\proofstep{Averaging the intersection loss}
Put $\omega_{p,\tau}=K_0\log p/([L:\Q]T_0)$
and sum over the indicated pairs and extensions.
Let $D_0=L^N$, $D_j=D_{j-1}\cap V_j$, and
$C_j=\bigcap_{i\le j}sV_i$, with $C_0$ the full module.
Since $sD_{j-1}\subseteq C_{j-1}$, the natural map
\[
 C_j/(sD_{j-1}\cap sV_j)\longrightarrow C_{j-1}/sD_{j-1}
\]
is injective. Thus $r(C_j)-r(D_j)$ exceeds the preceding
difference by at most $b_{\tau,K_0}(D_{j-1},V_j)/N$
in the notation of Proposition~\ref{prop:det142}.
Starting at zero and applying \eqref{eq:det142} at each step gives
\[
 \begin{aligned}
 NT_0\sum_{p,\tau}\omega_{p,\tau}\mathcal L_s
 &\le \sum_{j=1}^l \big(h_{\rm abs}(D_{j-1})+h_{\rm abs}(V_j)
                    -h_{\rm abs}(D_j)\big)\\
 &\le \sum_{j=1}^l h_{\rm abs}(V_j).
 \end{aligned}
\]
Here we dropped the nonnegative heights of the sums and used
$h_{\rm abs}(D_0)=0$. In particular no height of a diagonal
or lower bound on $U$ is needed.

For each relation apply \eqref{eq:det142} to its intersections
with $X_{ji}\oplus V$ and $X_{ji}\oplus0$, where $V$ denotes
the full target in that position. The coordinate summands
have height zero and both $X_{ji}\oplus V$ and $X_{ji}\oplus0$ have height
$h_{\rm abs}(X_{ji})$. Dividing by $N_iT_0$ and using
\eqref{eq:high180}, we obtain together
\[
 \sum_{p,\tau}\omega_{p,\tau}\mathcal L_s\le lUwH_0,\qquad
 \sum_{p,\tau}\omega_{p,\tau}\mathcal A_s(X_{ji})\le 2wH_0 .
\]

\proofstep{Choice of the prime}
Each $\iota$ has $[L:F]$ extensions
by separability, counted without overlaps
since restriction recovers $\iota$.
By \eqref{eq:mass180}, for sufficiently large $X$,
\[
 \sum_{p,\tau}\omega_{p,\tau}\ge c_*h S Z^n/[F:\Q].
\]
The weighted average of the left side
of \eqref{eq:joint180}, divided by
$lU$, is therefore
\[
  \ll \frac{w(1+4k/\epsilon)H_0}{h S Z^n}
      \ll m^{-12}(1+\log m)=o(\epsilon).
\]
Indeed $w=m^{60}$, $k/\epsilon\le m^{11}$
and $h S=m^{83}$. The bounds are uniform
in the indicated tuple after the
choice of its width threshold.
Divide by $\epsilon$ and use nonnegativity to bound the
fraction violating \eqref{eq:joint180}. Indeed the normalized
weights agree with those in the statement since the sum of
$\omega_{p,\tau}$ above a pair is $K_0\log p/([F:\Q]T_0)$.
For a finite family, every embedding of a coefficient field
extends to exactly the relative degree many embeddings of
the compositum, again by separability. The uniform distribution
on extensions therefore has the required marginal for every
tuple. The sum of the exceptional fractions is $o(1)$ under
the stated size bound. Take all width thresholds before making
this common choice. We may return
everywhere to the original monomial
bases by the integral isomorphisms.
\end{proof}

The one-tuple existence assertion still holds under
$\log D_*\le m$ in place of $D_*\le m^2$.
In that case take $H_0=C_1mZ^n$
in \eqref{eq:high180}. The resulting
upper bound for the average divided
by $lU$ is $O(m^{-11})=o(\epsilon)$. Thus in this wider
range the exceptional fraction is $O(1/m)$ and the same
argument allows $o(m)$ tuples.

\begin{corollary}\label{cor:initial180}
If the data of Proposition~\ref{prop:grid179}
are available for each pair in the
average, with common initial field data
satisfying Proposition~\ref{prop:joint180},
then
\begin{equation}\label{eq:initial180}
 b(V_1,\ldots,V_l)\le
         \mathcal N\ell_*^{r-1}\lambda^k
               +(1+C_{a_0,r}m)l\epsilon U .
\end{equation}
In fact let $\mu$ be the probability measure of
Proposition~\ref{prop:joint180} on pairs and extensions.
Keep the initial data fixed throughout the average.
At each outcome $z$ suppose the grid data are available jointly
for a sublist $I_z\subseteq\{1,\ldots,l\}$, possibly empty,
with uniform bounds. Put
\[
 \eta=\min_j\mu\{z:j\in I_z\}>0,\quad
 \beta=\mu\{z:I_z\ne\varnothing\},\quad
 M_*=\min\{l,\mathcal N g_*^{r-1}\},
\]
where $g_*$ is as in Proposition~\ref{prop:grid179}. Then
\[
\begin{split}
 b(V_1,\ldots,V_l)\le{}&
   \frac{\beta}{\eta}(M_*\lambda^k+C_{a_0,r}lm\epsilon U)\\
 &+\frac{C lU}{\eta}(1+\lambda/\epsilon)
                         m^{-23}(1+\log m).
\end{split}
\]
In particular, if the entire list is available on a set of
mass at least $(1+\log m)m^{-4}$, then \eqref{eq:initial180}
holds with $g_*$ in place of $\ell_*$, allowing an increase of
the constant. No independence of availability and losses is required.
\end{corollary}
\begin{proof}
For full availability choose the pair and extension from
\eqref{eq:joint180}. At this same place add $\mathcal L_s$ to
\eqref{eq:reduced179} and use
$b(V_1,\ldots,V_l)=b(sV_1,\ldots,sV_l)+\mathcal L_s$.

For the refinement write $b_s(I)$ for the reduced codimension
on a sublist. Fix the order
of the full list and let $d_j^0$ be the increase in field
codimension on adjoining $V_j$ to its predecessors.
These numbers are nonnegative and sum to $b(V_1,\ldots,V_l)$.
We compare them directly with the reduced sublist, since
the sublist itself may depend on the reduction. Put $D_j=\bigcap_{i\le j}V_i$
and let $e_j=b_{\tau,K_0}(D_{j-1},V_j)/N$. The image of
$sD_{j-1}$ modulo $sV_j$ has normalized length $d_j^0-e_j$
and lies in the image of the preceding reduced sublist intersection.
Consequently
\[
 \sum_{j\in I_z}d_j^0\le b_s(I_z)+\sum_{j=1}^l e_j .
\]
On averaging, the left side is at least
$\eta\sum_j d_j^0$ by the definition of $\eta$. By the telescoping height estimate
in Proposition~\ref{prop:joint180},
$\mathbb E_\mu\sum_j e_j\le lUwH_0/\sum_{p,\tau}\omega_{p,\tau}$.
For a nonempty sublist use the refined grid estimate, charging
$\lambda^k/\epsilon$ times the sum of all individual losses
for the discarded points. Thus
\[
 \eta b(V_1,\ldots,V_l)\le
 \beta(M_*\lambda^k+C_{a_0,r}lm\epsilon U)
 +\frac{lUwH_0}{\sum_{p,\tau}\omega_{p,\tau}}
       (1+2\lambda/\epsilon),
\]
since $k\lambda^k=\lambda U$. The weight lower bound gives
$wH_0/\sum_{p,\tau}\omega_{p,\tau}\ll m^{-23}(1+\log m)$.
For the last assertion take the whole list on the specified
set and the empty list elsewhere. Then $\beta=\eta$ and
$\lambda\le2$, so the last term after division by $\eta$
is $O(lUm^{-9})=O(lUm\epsilon)$.
\end{proof}
\section{External values and the field model}\label{sec:grp45}

\sectionopening{In this section, we construct external values from a single relation and prove the tuple bound in an explicit field model. Subsection~\ref{sec:flag181} attaches to a subspace $I\subseteq E\otimes P$ the increasing family of largest maximizers $Z_u$ and the external values $P_q(I)$ (Lemma~\ref{lem:flag181}). Subsection~\ref{sec:sort182} approximates this family by sorting independent copies of $I$ by sums and intersections (Proposition~\ref{prop:sort182}), which gives the exact height bound of Subsection~\ref{sec:height183} (Theorem~\ref{thm:height183}). Subsections~\ref{sec:code184} and~\ref{sec:encode185} replace the sorting by polynomial interpolation, which realizes the approximation by a single coefficient relation (Theorem~\ref{thm:code184}, Proposition~\ref{prop:encode185}). Subsection~\ref{sec:model186} assembles these values into a common model (Proposition~\ref{prop:model186}), and Subsection~\ref{sec:count187} proves the tuple bound in this model (Theorem~\ref{thm:count187}, Corollary~\ref{cor:count187}).}

\subsection{A family of external values from a single relation}
\label{sec:flag181}

\sectionopening{In this subsection, we construct external values in a class of examples. The count so far requires prescribed external values at every candidate lift; here they are given by the largest maximizers $Z_u$ of \eqref{eq:flag181} (Lemma~\ref{lem:flag181}) through \eqref{eq:output181}. The simultaneous approximation is proved in Subsections~\ref{sec:sort182}--\ref{sec:encode185}, with the size of the approximating relation controlled independently of the internal dimensions.}

Take nonzero finite-dimensional spaces
$E,P$ over a field of characteristic
zero and $I\subset E\otimes P$. Use
the normalized dimension $r$ in each
ambient tensor space, including
$r(V)=\dim V/\dim E$ for $V\subset E$.
In comparisons with $I$ extend $V$
by the full factor $P$ without a
change of notation. Put
\begin{equation}\label{eq:flag181}
 c(V)=\partial(V,I),\qquad
   H(u)=\max_{V\subseteq E}\big(u r(V)-c(V)\big)
                                  \quad(0\le u\le1).
\end{equation}
Let $Z_u$ be the largest maximizing
subspace, as justified below. It will
be helpful to think of $Z_u$ as an
optimal approximation from the
$E$ coordinate with a weight on
dimension. In the convention which
maximizes $r(V\cap I)-t r(V)$, the
weight is $t=1-u$.

\begin{lemma}\label{lem:flag181}
The subspaces $Z_u=Z_u(I)$ exist and
are increasing in both $u$ and $I$.
For every nonzero finite-dimensional
$P'$ the maximizer in $E\otimes P'$
for $I\otimes P'$ is $Z_u\otimes P'$,
under the natural ordering of the
factors. In particular
\begin{equation}\label{eq:optimal181}
  \partial(V,I\otimes P')\ge
      c(Z_u)+u\big(r(V)-r(Z_u)\big)
                 \qquad (V\subseteq E\otimes P').
\end{equation}
Moreover for $I,J\subseteq E\otimes P$
\begin{align}
  \int_0^1 r(Z_u(I))\,du &= r(I), \label{eq:mass181}\\
  \int_0^1\partial(Z_u(I),Z_u(J))\,du
                   &\le\partial(I,J).       \label{eq:contract181}
\end{align}
The largest maximizers commute with scalar extension.
For $0\le u\le v\le1$ we also have
\[
 (v-u)\partial(Z_u(I),Z_v(J))\le\partial(I,J),
\]
strictly if $Z_u(I)\not\subseteq Z_v(J)$.
In particular $Z_u(I)\subseteq Z_v(J)$ whenever
$v-u\ge(\dim E)\,\partial(I,J)$.
\end{lemma}
\begin{proof}
Only finitely many pairs $(r(V),c(V))$
occur, so an optimum exists.
The function $c$ is submodular by
the dimension formula after projection
modulo $I$. Thus the sum of maximizers
is a maximizer, giving a unique
largest one by finite dimension.

To see monotonicity let $u\le v$,
$I\subseteq J$ and set
$V=Z_u(I),W=Z_v(J)$. With subscripts
on $c$ to specify the target, we have
\[
    c_I(V)-c_I(V\cap W)
                 \ge c_J(V+W)-c_J(W)
\]
since the quotient on the left maps
onto that on the right. Indeed these
are the respective dimensions of
$(V+I)/((V\cap W)+I)$ and
$(V+W+J)/(W+J)$ in the full space.
Put $\delta=r(V)-r(V\cap W)=r(V+W)-r(W)\ge0$.
By optimality of $V$,
\[
 c_J(V+W)-c_J(W)\le c_I(V)-c_I(V\cap W)\le u\delta\le v\delta .
\]
Thus $V+W$ also maximizes the second objective.
By maximality $V\subseteq W$.

For arbitrary $I,J$ retain $V,W,\delta$ and set $K=I\cap J$.
For every test $A$ we have
$0\le c_K(A)-c_I(A)\le\partial(I,J)$, by projecting
modulo $I$ from the quotient by $K$. If $\delta>0$,
$V+W$ strictly contains the largest maximizer $W$ and
cannot tie it. Applying the preceding quotient comparison
to $K\subseteq J$ gives
\[
 \begin{aligned}
 v\delta&<c_J(V+W)-c_J(W)\\
 &\le c_K(V)-c_K(V\cap W)\\
 &\le c_I(V)-c_I(V\cap W)+\partial(I,J)
 \le u\delta+\partial(I,J).
 \end{aligned}
\]
Now $\delta=\partial(V,W)$, and $\delta>0$ implies
$\delta\ge1/\dim E$. This proves both assertions about shifted parameters.

On enlarging the first space by $P'$,
the largest maximizer is invariant
under signed permutations in a basis
of $P'$. As in Lemma~\ref{lem:external170}
it must have the form $V\otimes P'$.
The objective on such subspaces is
unchanged by extension, proving the
claim by maximality and thus
\eqref{eq:optimal181}.

The maximizers commute with finite
extension of the base field. Indeed
choose a basis of the extension and
restrict scalars. A test subspace over
the extension now becomes one over the
original field enlarged by a full
factor of dimension the degree of the
extension. Extending this test by the
internal coordinate commutes with
restriction of scalars, as seen in a
basis of $P$. The normalized objective
is unchanged. The enlargement argument
above shows that the extended largest
maximizer is optimal and contains
every optimal test. This also gives
the assertion over an algebraic closure
by working over finite extensions
containing the finitely many basis
coefficients of any proposed test.

For a purely transcendental extension, a proposed test uses
only finitely many variables in its basis matrix. Specialize them
in the original field while preserving the ranks of this matrix,
of its concatenation with a basis of $Z_u$, and of its tensor
with the identity on $P$ concatenated with a basis of $I$.
Indeed avoid the zeros of the denominators and of one nonzero
minor of maximal size in each matrix, omitting rank zero.
The product of these finitely many nonzero polynomials cannot
vanish everywhere over an infinite field, by induction on the
variables and the univariate root bound. Larger minors remain zero.
Thus both the objective and any failure of containment in $Z_u$
are preserved. Neither a better test nor a tying test outside
$Z_u$ can occur. For a general extension take a maximal
algebraically independent subset of the finitely many basis
entries of the proposed test. The rest generate a finite algebraic
extension of the resulting rational function field. The two
arguments in succession settle this case as well.

By finiteness of the pairs in
\eqref{eq:flag181}, $H$ is continuous
and piecewise affine, with derivative
$r(Z_u)$ outside the finitely many
breaks. Its endpoint values are
$H(0)=0$ and $H(1)=r(I)$, the latter
by taking $V=E$. Thus
\[
 \int_0^1 r(Z_u(I))\,du=H(1)-H(0)=r(I),
\]
proving \eqref{eq:mass181}. Since
$Z_u(I\cap J)\subseteq Z_u(I)\cap Z_u(J)$,
\[
 \int_0^1\partial(Z_u(I),Z_u(J))\,du
 \le r(I)-r(I\cap J)=\partial(I,J),
\]
which gives \eqref{eq:contract181}.
\end{proof}

For $q\ge1$ let $C_q$ have ordered
basis $e_0,\ldots,e_{q-1}$. Define the
external value
\begin{equation}\label{eq:output181}
       P_q(I)=\bigoplus_{j=0}^{q-1}
                      Z_{j/q}(I)\otimes e_j
                       \subseteq E\otimes C_q .
\end{equation}
Here and below a basis vector in a
tensor product of subspaces denotes
its span. By monotonicity of $u\mapsto r(Z_u(I))$,
\[
 0\le\frac1q\sum_{j=1}^{q}r(Z_{j/q}(I))
    -\frac1q\sum_{j=0}^{q-1}r(Z_{j/q}(I))\le\frac1q .
\]
Consequently
\begin{align}
       r(I)-1/q\le r(P_q(I))&\le r(I),
                                      \label{eq:rank181}\\
       \partial(P_q(I),P_q(J))
                           &\le\partial(I,J)+1/q .
                                      \label{eq:dist181}
\end{align}
For the second assertion bound the
intersection below by $P_q(I\cap J)$.
These bounds are uniform in all the
dimensions. If $q$ is a multiple of
$b$, identify the $q$ coordinates
with successive blocks of length $q/b$.
The extension of $P_b(I)$ constant
in each such block is contained in
$P_q(I)$, and their distance is at
most $1/b$ by \eqref{eq:rank181}.

An internal isomorphism $P\to P_1$ carrying $I$ to $I_1$
leaves every $c(V)$ unchanged, as does adjoining a full
internal factor, since both ranks and ambient dimensions then
scale by its dimension. Thus repeated copies related by these
operations give exactly the same $P_q$ in common external
coordinates, also after scalar extension. Equality of the
numerical functions $H$ alone would not suffice. For example,
with $\dim P=1$ two distinct lines in a plane have the same
$H(u)=u/2$ but different $Z_0$.

For several subspaces with the same
external space one uses the same
basis of $C_q$ to form all values.
This determines their relative
positions, including their intersections.
For distinct tensor positions we will
instead use separate copies of $E$
and $C_q$.
\subsection{Sorting independent copies by sums and intersections}
\label{sec:sort182}

\sectionopening{In this subsection, we give a first approximation to the external value \eqref{eq:output181}, obtained by sorting independent copies of $I$ by successive sums and intersections. Its distance to the family $Z_u$ is bounded in Proposition~\ref{prop:sort182}, and its height property \eqref{eq:cost182} gives the exact height bound of Subsection~\ref{sec:height183}.}

Fix $M\ge1$ and put $W=E\otimes P^{\otimes M}$.
In $W$ let $I_i$ be $I$ applied on
$E$ and the $i$-th copy of $P$, extended
by all other copies. Use normalized
dimensions in $W$. We will sort
$I_1,\ldots,I_M$ by the following
insertion process.

Start with the empty list. For a
decreasing list of $i$ subspaces
$S_1\supseteq\cdots\supseteq S_i$,
insert $J$ by setting $C_0=J$ and
\[
  S'_a=S_a+C_{a-1},\qquad C_a=S_a\cap C_{a-1}
                 \quad(1\le a\le i),\qquad
  S'_{i+1}=C_i .
\]
The new list is decreasing since
$C_a\subseteq S_a$, and $C_a=J\cap S_a$.
The operation is increasing in each argument.
For $1\le b\le i$, the sum of the first $b$ ranks increases by
\[
 \sum_{a=1}^b\big(r(S'_a)-r(S_a)\big)
 =r(J)-r(J\cap S_b)=\partial(J,S_b)
\]
by telescoping. Including the extra entry $S'_{i+1}$,
$\sum_{a=1}^{i+1}r(S'_a)-\sum_{a=1}^{i}r(S_a)=r(J)$.
If a nonnegative function $\mathcal H$
on subspaces is submodular, then
\begin{equation}\label{eq:cost182}
          \sum_{a\le i+1}\mathcal H(S'_a)
              \le \mathcal H(J)+\sum_{a\le i}\mathcal H(S_a)
\end{equation}
by applying its defining inequality
to each successive sum and intersection.

\begin{proposition}\label{prop:sort182}
Let $S_1,\ldots,S_M$ denote the final
list after inserting the independent
copies in order. Extend each $Z_u$
from $E$ to $W$. For every positive
divisor $b$ of $M$,
\begin{equation}\label{eq:sort182}
   \frac1M\sum_{j=1}^M
       \Delta(S_j,Z_{1-j/M})
                         \le \frac{b}{\sqrt M}+\frac1b .
\end{equation}
For arbitrary $M$ the same left side is at most
\[
 \sqrt{\frac{r(I)-2\int_0^1(1-u)r(Z_u)\,du}{M}}+\frac1M
 \le \frac1{2\sqrt M}+\frac1M .
\]
\end{proposition}
\begin{proof}
\proofstep{Two bracketing lists}
Fix $u\in[0,1]$ and write $Z=Z_u$,
$v=1-u$. Insert $I_j\cap Z$ and $I_j+Z$ in
separate lists. At stage $i$ write their entries as
$S^-_a,S^+_a$ respectively. By monotonicity
\[
 S^-_a\subseteq S_a\subseteq S^+_a,\qquad
 S^-_a\subseteq Z\subseteq S^+_a\quad(1\le a\le i).
\]
Every entry of either
list is extended by the full unused
copies of $P$. This follows from
commutation of extending by a full
factor with sums and intersections,
by taking a basis of that factor.
In particular \eqref{eq:optimal181}
applies with target $I_{i+1}$ and
$V$ any such entry, including the
other $i$ copies of $P$ in the testing
space.

\proofstep{Recursions}
For nonnegative integers $d$, extend the
lower list by zeros and set
\[
  F_i(d)= d r(Z)-\sum_{a=1}^d r(S^-_a),
      \qquad
  G_i(d)=\sum_{d<a\le i}\big(r(S^+_a)-r(Z)\big).
\]
Then $F_i(d)\ge0$ and $G_i(d)\ge0$. With
the next subspace $I_{i+1}=J$, for $d\ge1$
we have
\begin{align*}
 F_i(d)-F_{i+1}(d)
     &=\partial(J\cap Z,S^-_d)\\
     &=r(Z)-c(Z)-r(S^-_d)+\partial(S^-_d,J)\\
     &\ge v\big(r(Z)-r(S^-_d)\big)
                =v\big(F_i(d)-F_i(d-1)\big).
\end{align*}
The first line also holds for $d>i$
by this extension. The second uses
$S^-_d\subseteq Z$ and the inequality
is \eqref{eq:optimal181}. For $1\le d\le i$,
subtract the increase of the sum of the
first $d$ ranks from the total increase
in the upper list. This gives
\begin{align*}
 G_{i+1}(d)-G_i(d)
      &=r((J+Z)\cap S^+_d)-r(Z)\\
      &=r(S^+_d)-r(Z)-\partial(S^+_d,J)+c(Z)\\
      &\le v\big(G_i(d-1)-G_i(d)\big).
\end{align*}
Here $Z\subseteq S^+_d$ and we used
\eqref{eq:optimal181} again. For
$d>i$ the left side is zero and
the inequality remains true. For
$d=0$, $G_{i+1}(0)-G_i(0)=r(J+Z)-r(Z)\le v(1-r(Z))$ by the
same calculation with $W$ in place
of $S^+_d$.

\proofstep{Binomial tails}
Let $B_i$ be the sum of $i$ independent
variables taking value $1$ with
probability $v$ and $0$ otherwise.
We have proved
\begin{equation}\label{eq:tails182}
   F_i(d)\le\mathbb E[(d-B_i)^+],\qquad
   G_i(d)\le\mathbb E[(B_i-d)^+] .
\end{equation}
Indeed at stage zero the bounds
follow from $r(Z)\le1$. At $d=0$
use $F_i(0)=0$ and $G_i(0)\le iv$.
For $f_i=F_i,G_i$ and $d\ge1$ we have
\[
 f_{i+1}(d)\le (1-v)f_i(d)+v f_i(d-1).
\]
The right sides of \eqref{eq:tails182} obey the same recursion
with equality by conditioning on the last variable. This proves
\eqref{eq:tails182} by induction.
If $d=Mv$ is an integer, Cauchy--Schwarz gives
\[
 \mathbb E[(\pm(B_M-d))^+]\le\sqrt{\mathbb E[(B_M-Mv)^2]}
 =\sqrt{Mv(1-v)}\le\sqrt M/2,
\]
where the variance follows by expanding the square using independence.

\proofstep{Summation over blocks}
Split $1,\ldots,M$ into $b$ consecutive
blocks of length $M/b$. On a block
$d_0<j\le d_1$ let $Z^-=Z_{1-d_1/M}$
and $Z^+=Z_{1-d_0/M}$. The desired
$Z_{1-j/M}$ lies between them. Thus
\[
  \Delta(S_j,Z_{1-j/M})\le
       \partial(Z^-,S_j)+\partial(S_j,Z^+)
                                  +r(Z^+)-r(Z^-)
\]
by the triangle inequality in the two
directions. By the lower list with $Z=Z^-$ and the upper list
with $Z=Z^+$,
\[
 \sum_{d_0<j\le d_1}\partial(Z^-,S_j)\le F_M(d_1),\qquad
 \sum_{d_0<j\le d_1}\partial(S_j,Z^+)\le G_M(d_0).
\]
Each right side is
at most $\sqrt M/2$. The differences
of endpoint ranks telescope to at
most one over all blocks. Thus
\[
 \sum_{j=1}^M\Delta(S_j,Z_{1-j/M})\le b\sqrt M+M/b.
\]
Divide by $M$ to obtain \eqref{eq:sort182}.

\proofstep{A second moment bound without blocks}
At stage $i$ put
\[
 A_i=\sum_{a=1}^i(2a-1)r(S_a),\quad
 B_i=\sum_{a=1}^i\int_0^1 r(S_a\cap Z_u)\,du,\quad
 D=2\int_0^1(1-u)r(Z_u)\,du .
\]
The insertion of $J=I_{i+1}$ gives
\[
 A_{i+1}-A_i=r(I)+2\sum_{a=1}^i r(S_a\cap J)
                   \le r(I)+2B_i .
\]
Indeed each carry $C_a$ passes to the next weight, larger by
two, and $C_a=J\cap S_a$. For the inequality treat all factors
except the fresh copy as external. Each $S_a$ is then an external
test. The flag of $J\cap S_a$ lies inside both $S_a$ and $Z_u$
for $u<1$, by monotonicity and enlargement in
Lemma~\ref{lem:flag181}. Here the flag of the external space
$S_a$ itself equals $S_a$ for $0<u<1$, since any dimension
outside it decreases the objective, and at zero the largest
maximizer is still $S_a$. Integrating and using \eqref{eq:mass181}
proves the inequality.

For any two spaces $R,T$, their intersections with $Z_u$
have sum contained in $(R+T)\cap Z_u$ and intersection
$R\cap T\cap Z_u$. The dimension formula at each insertion
step therefore gives
\[
 B_{i+1}-B_i\ge\int_0^1 r(J\cap Z_u)\,du=D .
\]
In fact the integrand equals $H(u)+(1-u)r(Z_u)$, and
$H(u)=\int_0^u r(Z_t)\,dt$. Hence
$A_i-2iB_i+i^2D$ increases by at most $r(I)-D$ per step,
starting at zero.

To interpret this quantity, take a basis adapted simultaneously
to the final list and the flag. Such a basis exists for any two
finite chains. Write them in increasing order with endpoints
zero and $W$, and in each intersection of members choose a
complement to the sum of its two predecessor intersections.
Induction on the sum of the indices shows that these complements
give a direct decomposition of each intersection over the
preceding rectangle, since the two predecessor spaces meet in
the diagonally preceding intersection. Take bases in the complements.

For a uniformly chosen basis vector $x$ put
\[
 X=\#\{j\le M:x\in S_j\},
\]
and let $Y$ be the Lebesgue measure of $\{u\in[0,1]:x\in Z_u\}$.
Here $\{j\le M:x\in S_j\}$ is an initial segment of
$\{1,\ldots,M\}$ and $\{u\in[0,1]:x\in Z_u\}$ is a terminal
interval of $[0,1]$.
Thus $\mathbb E[X^2]=A_M$, $\mathbb E[XY]=B_M$,
$\mathbb E[Y]=r(I)$ and $\mathbb E[Y^2]=D$, the last by
integrating $2(1-u)$ over that terminal interval. We obtain
\[
 \mathbb E[(X/M-Y)^2]\le (r(I)-D)/M,\qquad
 r(I)-D=\mathbb E[Y(1-Y)]\le 1/4.
\]
Moreover $\big|\#\{j\le M:x\in Z_{1-j/M}\}-MY\big|\le1$, including
ties. Since $\{j\le M:x\in S_j\}$ and $\{j\le M:x\in Z_{1-j/M}\}$
are both initial segments of $\{1,\ldots,M\}$,
\[
 \#\{j\le M:x\text{ lies in exactly one of }S_j,\ Z_{1-j/M}\}
 \le|X-MY|+1 .
\]
Average over the basis
and apply Cauchy--Schwarz to prove the stronger estimate.
\end{proof}

The proof of \eqref{eq:sort182} used only bracketing on
each block. It works for any choices
of intermediate maximizing subspaces
at the finitely many break points,
provided the chosen family is increasing
and \eqref{eq:optimal181} holds.
\subsection{An exact bound for the height of the external value}
\label{sec:height183}

\sectionopening{In this subsection, we prove the height bound \eqref{eq:height183} for the external value $P_q(I)$ of \eqref{eq:output181} (Theorem~\ref{thm:height183}), using the sorted lists of Subsection~\ref{sec:sort182} and the projection estimate of Lemma~\ref{lem:filter183}. Using compatibility with scalar extension, we show that the selector dimension $q$ may be enlarged at no loss.}

For a number field take $h$ to be
\eqref{eq:height142}. The proof also
applies to the polynomial height
of \S\ref{sec:pheight151} over a field
of characteristic zero, by
Lemma~\ref{lem:pheight151}. Fix bases
of $E,P$ and the induced tensor bases.
We first give a projection observation.

\begin{lemma}\label{lem:filter183}
Let $S\subseteq E^{\oplus p}$ and
let $U_a\subseteq E$ be the projection
on coordinate $a$ of the vectors of
$S$ whose first $a-1$ coordinates
are zero. For $Z\subseteq E$,
\begin{equation}\label{eq:filter183}
    \sum_{a=1}^p h(U_a)\le h(S),\qquad
     \frac1p\sum_{a=1}^p\Delta(U_a,Z)
                    \le\Delta(S,Z^{\oplus p}).
\end{equation}
\end{lemma}
\begin{proof}
For the first projection use
submodularity with the coordinate
kernel $K$. Both $K$ and its full
coordinate factors have height zero,
and $S+K=U_1\oplus K$. Hence
$h(U_1)+h(S\cap K)\le h(S)$. Continue
in $K$. For the second use
the successive kernels and the inclusions of the corresponding
projections of $S\cap Z^{\oplus p}$ in $U_a\cap Z$. Thus
\[
 \dim S=\sum_a\dim U_a,\qquad
 \dim(S\cap Z^{\oplus p})\le\sum_a\dim(U_a\cap Z).
\]
Insert
these two relations into the distance
formula, normalizing on each side
by the respective ambient dimension.
\end{proof}

\begin{theorem}\label{thm:height183}
For $e=\dim E$, $p_0=\dim P$ and
$I\subseteq E\otimes P$ as in
\S\ref{sec:flag181},
\begin{equation}\label{eq:integral183}
           \int_0^1 h(Z_u(I))\,du
                             \le\frac{h(I)}{p_0}.
\end{equation}
For every positive multiple $q$ of
$p_0\operatorname{lcm}(1,\ldots,e)$,
\begin{equation}\label{eq:height183}
  r(P_q(I))=r(I),\qquad
        \frac{h(P_q(I))}{e\,q}\le\frac{h(I)}{e p_0}.
\end{equation}
In particular the height constant
is independent of the two dimensions.
For a given $I$ and $q\ge1$, $r(P_q(I))=r(I)$ if and only if
every jump of $Z_u$ in $(0,1)$ belongs to $q^{-1}\mathbb Z$.
For every positive integer $q$, even without this condition,
\[
 \left|\frac{h(P_q(I))}{q}-\int_0^1 h(Z_u(I))\,du\right|
 \le \frac{p_0\lfloor e^2/4\rfloor}{q}
                    \int_0^1 h(Z_u(I))\,du .
\]
\end{theorem}
\begin{proof}
Take any $M\ge1$ in \S\ref{sec:sort182}.
Submodularity and extension by full
factors give
\[
      \sum_{j=1}^M h(S_j)\le
                      M p_0^{M-1} h(I)
\]
by \eqref{eq:cost182}. Filter each
$S_j$ using the $p_0^M$ coordinates
of the tensor power of $P$. By
\eqref{eq:filter183} and the second moment bound of Proposition~\ref{prop:sort182}
the resulting $U_{ja}\subseteq E$
satisfy
\[
 \frac1{M p_0^M}\sum_{j,a}h(U_{ja})\le\frac{h(I)}{p_0},
 \qquad
 \frac1{M p_0^M}\sum_{j,a}
       \Delta(U_{ja},Z_{1-j/M})\le \eta_M:=\frac1{2\sqrt M}+\frac1M .
\]
Distinct subspaces of $E$ have distance at least $1/e$, so
\[
 \frac{\#\{(j,a):U_{ja}\ne Z_{1-j/M}\}}{M p_0^M}\le e\eta_M .
\]
The increasing family $Z_u$ satisfies
$\#\{Z_u:0\le u\le1\}\le e+1$, since
each strict inclusion increases the
dimension. Thus $H_*=\max_u h(Z_u)$
is finite. Nonnegativity gives
\[
      \frac1M\sum_{j=1}^M h(Z_{1-j/M})
           \le \frac{h(I)}{p_0}+e\eta_M H_* .
\]
With $E,P,I$ fixed let $M\to\infty$.
These are left sums for a step
function, proving \eqref{eq:integral183}.
This order of limits is important.
No continuity of height in rank
distance in varying dimension has
been used.

Suppose $V,W$ give distinct slopes in \eqref{eq:flag181},
with $j=\dim V-\dim W>0$. At their crossing
\[
 u=\frac{c(V)-c(W)}{r(V)-r(W)}\in\frac1{p_0j}\mathbb Z,
 \qquad 1\le j\le e,
\]
since $r(V)$ is integral in units $1/e$ and $c(V)$
in units $1/(e p_0)$. The largest
maximizer persists to the right of
a crossing below one. Indeed it has
the largest slope among the maximizers
there and there are only finitely
many affine functions. Thus $Z_u$ is
constant throughout $[a/q,(a+1)/q)$
for the stated choices of $q$, by
monotonicity and equality of dimensions.
The left sums for both heights and
ranks are now exact. Use
\eqref{eq:mass181}, \eqref{eq:integral183}
and additivity of height in coordinate
direct sums to get \eqref{eq:height183}.

Conversely any interior jump strictly inside a sampling interval
makes the left rank sum strictly smaller than the integral.
Indeed the rank strictly increases there and remains larger up
to the right endpoint, while no other interval can compensate.
This proves the criterion, including the constant case.

For the quantitative height bound, extend the flag to the
left of zero by zero and from one onwards by $E$. These
extensions agree with the unique maximizers for $u<0$ and
$u>1$, respectively, since $c(V)\ge0$ and
$r(V)-c(V)\le r(I)$. Also $Z_1=E$. Any nonzero proper
member occurring on a maximal interval $[x,y)$ is therefore
preceded and followed by jumps of positive dimensions $a,b$
with $a+b\le e$. By continuity of the competing affine
objectives at both ends, the crossing calculation applies
even at zero and one. Thus $x=A/(p_0a)$ and $y=B/(p_0b)$
for integers $A,B$, whence
\[
 y-x=\frac{aB-bA}{p_0ab}\ge\frac1{p_0ab}
                 \ge\frac1{p_0\lfloor e^2/4\rfloor}.
\]
The sampled weight $(\lceil qy\rceil-\lceil qx\rceil)/q$
differs from $y-x$ by at most $1/q$. Multiply this error
by the height of the member and sum, using the lower bound
on each interval length. The zero and full spaces contribute
nothing, which also handles $e=1$. This proves the claimed
estimate for every grid.
\end{proof}

\subsubsection{Changing fields and the common denominator}
By Lemma~\ref{lem:flag181} the same largest maximizers
work after scalar extension, including at every grid endpoint.
For a finite family of subspaces of
different internal dimensions, a
common multiple of all the indicated
denominators gives exact ranks and
the height bound simultaneously.
The selector dimension $q$ can depend
on the subspaces, with a bound independent of $q$. For example
one can impose divisibility by any
additional fixed integer. For two
such choices of $q$, pass to a common
multiple and repeat each coordinate
the required number of times. The
external values agree exactly after
this operation by constancy on each
half-open interval. Thus all joint
normalized intersection ranks are
independent of the common multiple.
\subsection{Approximating all values by polynomial interpolation}
\label{sec:code184}

\sectionopening{In this subsection, we replace the sorting of Subsection~\ref{sec:sort182} by polynomial interpolation to obtain a single linear relation with a controlled number of summands in its domain. For every degree we use the same independent copies of $I$. The interpolated values $Y_d$ satisfy the bounds of Lemma~\ref{lem:code184} and give the approximation $Y$ of $P_q(I)$ in Theorem~\ref{thm:code184}.}

Use $W=E\otimes P^{\otimes M}$ and
independent copies $I_0,\ldots,I_{M-1}$
as in \S\ref{sec:sort182}, now numbered
from zero. For $0\le i\le M$, a
coefficient space $A\subseteq W$,
and conditions $J_0,\ldots,J_{M-1}$
in $W$, put
\begin{align*}
  S_i(d)&=\{f\in A[T]_{<d}: f(a)\in J_a,\ 0\le a<i\},
                 & C_i(d)&=\{f(i): f\in S_i(d)\}.
\end{align*}
Here $A[T]_{<d}$ denotes vector
polynomials with coefficients in $A$.
For $A=W,J_a=I_a$, write $Y_d=C_M(d)$.
Thus
\[
 Y_d=\{f(M):f\in W[T]_{<d},\ f(a)\in I_a\ (0\le a<M)\}.
\]
Use $s_i(d)=\dim S_i(d)/\dim W$, which
can exceed one. Then
\begin{align}
       r(C_i(d))&=s_i(d)-s_i(d-1) \quad(d\ge1),
                                           \label{eq:diff184}\\
       s_{i+1}(d)&=s_i(d)-\partial(C_i(d),J_i)
                                \quad(i<M). \label{eq:next184}
\end{align}
For the first formula divide the
kernel of evaluation by $T-i$,
which is a nonzero scalar at every
previous integer. For the second
impose the new condition by projecting
this evaluation modulo $J_i$. These
formulas use characteristic zero.
In addition,
\begin{equation}\label{eq:rank184}
            \sum_{d=1}^M r(Y_d)= M r(I),
\end{equation}
by \eqref{eq:diff184} since the
values of polynomials of degree $<M$
at the $M$ integers can be chosen
independently. Indeed the products
$\prod_{a\ne j}(T-a)/(j-a)$ interpolate
the coordinate vectors and a polynomial
vanishing at all the points is zero
by successive division.

\begin{lemma}\label{lem:code184}
For $0\le u\le1$, write $Z=Z_u$ and
let $B$ have the binomial distribution
with parameters $M,u$. For every
integer $0\le d\le M$,
\begin{align}
   \sum_{a=1}^d\partial(Y_a,Z)
                          &\le\mathbb E[(d-B)^+],
                                      \label{eq:upper184}\\
   \sum_{a=d+1}^M\partial(Z,Y_a)
                          &\le\mathbb E[(B-d)^+].
                                      \label{eq:lower184}
\end{align}
\end{lemma}
\begin{proof}
Use two modifications of the problem.
The upper one takes $A=W,J_a=I_a+Z$.
The lower one takes $A=Z,J_a=I_a$.
Write superscripts $+,-$ for their
solution and evaluation spaces and
normalized dimensions. Put
\[
   z=r(Z),\qquad c=\partial(Z,I),\qquad
 F_i(d)=s_i^+(d)-dz,\quad
 G_i(d)=s_i^-(d)-dz+ic .
\]
For $d\ge1$ the upper evaluation
contains $Z$ by constant polynomials.
Both evaluations use only the
earlier copies and are extended by
the full unused factors by taking
bases as in \S\ref{sec:sort182}.
Hence for $i<M$,
\begin{align*}
 \partial(C_i^+(d),I_i+Z)
        &=\partial(C_i^+(d),I_i)-c
                            \ge u\big(r(C_i^+(d))-z\big),\\
 \partial(C_i^-(d),I_i)&\ge c+u\big(r(C_i^-(d))-z\big)
\end{align*}
by \eqref{eq:optimal181}. Use
\eqref{eq:diff184}--\eqref{eq:next184}
to obtain for $f=F,G$
\[
  f_{i+1}(d)\le(1-u)f_i(d)+u f_i(d-1).
\]
At stage zero $F_0(d)=d(1-z)$ and
$G_0(d)=0$. At $d=0$ we have
$F_i(0)=0$ and $G_i(0)=ic\le iu$
by optimality against the zero space.
Thus, as for \eqref{eq:tails182},
$F_M(d)\le\mathbb E[(d-B)^+]$ and
$G_M(d)\le\mathbb E[(B-d)^+]$.

At the last evaluation
$C_M^-(a)\subseteq Y_a\subseteq C_M^+(a)$.
Therefore the first sum in the statement
is at most
$\sum_{a=1}^d(r(C_M^+(a))-z)=F_M(d)$.
The second is at most
$\sum_{a=d+1}^M(z-r(C_M^-(a)))=G_M(d)$,
since independent interpolation in $Z$
gives $s_M^-(M)=M(z-c)$. This proves both
inequalities.
\end{proof}

\begin{theorem}\label{thm:code184}
Given precision $D\ge1$, take
\begin{equation}\label{eq:size184}
  b=\lceil16D\rceil,\qquad
      J=\lceil 32 b\log b\rceil,\qquad M=bJ .
\end{equation}
For $q$ divisible by $M$, split the
ordered basis of $C_q$ into $M$
successive blocks of equal size. Place
$Y_d$ on each coordinate of block $d$
for $1\le d\le M$, forming
$Y\subseteq W\otimes C_q$. Then
\begin{equation}\label{eq:uniform184}
          r(Y)=r(I),\qquad
          \Delta(Y,P_q(I))\le 5/b<1/(2D),
\end{equation}
extending the external subspace by
the full tensor power of $P$.
One may also take $J=\lceil b\log b/8\rceil$.
More generally, for any $M\ge1$ and $M\mid q$,
\[
 \Delta(Y,P_q(I))\le
 \sqrt{\frac{(r(I)-D_2)}{M}\sum_{i=1}^M\frac1i}+\frac1q,
 \qquad D_2=2\int_0^1(1-u)r(Z_u)\,du .
\]
\end{theorem}
\begin{proof}
The rank follows from \eqref{eq:rank184}.
For $B$ as above either deviation
from the mean by at least $J$ has
probability at most $\exp(-J^2/(4M))$.
Indeed for a single centered summand
$X$ or its negative and $0\le t\le1$,
\[
    \mathbb E[e^{tX}]\le 1+t^2\le e^{t^2}
\]
by $|X|\le1$ and the exponential
series, since $\sum_{j\ge2}1/j!\le1$
by comparison with $\sum_{j\ge2}2^{1-j}$.
For either sign take $t=J/(2M)$. Independence gives
\[
 \Pr\big(\pm(B-Mu)\ge J\big)\le e^{Mt^2-tJ}
 =\exp(-J^2/(4M)).
\]
Hence
\[
  M\exp(-J^2/(4M))\le M b^{-8}\le 1/b
\]
since $M\le33 b^2\log b\le b^7$
for $b\ge16$.

For block $d$ put
\[
    u_-=\max(0,(d-1-J)/M),\qquad
    u_+=\min(1,(d+J)/M).
\]
Apply \eqref{eq:upper184} at $d,u_+$
and \eqref{eq:lower184} at $d-1,u_-$.
Each right side is bounded by $1/b$
since its positive part is at most
$M$ and vanishes unless the corresponding
deviation occurs. In the clipped cases
$u_+=1$ or $u_-=0$ the respective
positive parts vanish identically.
It follows that
\[
        \partial(Y_d,Z_{u_+})\le 1/b,\qquad
        \partial(Z_{u_-},Y_d)\le 1/b .
\]
Every selector value in the block
gives a subspace between these two
endpoints. Thus the distance there
is at most $2/b+r(Z_{u_+})-r(Z_{u_-})$
as in the proof of \eqref{eq:sort182}.
Each increment between consecutive points of the $1/M$ grid
enters at most $2J+1$ times. Hence
\[
 \Delta(Y,P_q(I))\le\frac2b+\frac1M\sum_{d=1}^M
 \big(r(Z_{u_+})-r(Z_{u_-})\big)
 \le\frac2b+\frac{2J+1}{M}\le\frac2b+\frac3b.
\]
This proves \eqref{eq:uniform184}.

\proofstep{Second moments for evaluation spaces}
Write $R=r(I)$ and return to the unmodified conditions.
At each stage $i$, interpolation gives $s_i(i)=iR$.
For the increasing chain $C_i(1),\ldots,C_i(i)$ put
\[
 A_i=\sum_{d=1}^i(2(i-d)+1)r(C_i(d))
     =2\sum_{d=1}^i s_i(d)-iR
\]
by \eqref{eq:diff184}. Thus $A_1=R$, and by \eqref{eq:next184}
\[
 A_{i+1}-A_i
 =R+2\sum_{d=1}^i r(C_i(d)\cap I_i)
 \qquad (1\le i<M).
\]
No identification of evaluations at consecutive points is needed.
As $C_i(d)$ is unrestricted on the fresh factor,
\eqref{eq:optimal181} gives for every $u$
\[
 r(C_i(d)\cap I_i)\le H(u)+(1-u)r(C_i(d)).
\]
Take $u=(d-1/2)/i$ separately in each term. Since $H$
is convex, its value at the midpoint of each interval is at
most its mean there, by pairing points equidistant from the
midpoint. Since $2\int_0^1H(u)\,du=D_2$ by \eqref{eq:mass181}
and the derivative formula for $H$, we obtain
\[
 A_{i+1}\le(1+1/i)A_i+iD_2+R .
\]
Subtract $(i+1)^2D_2$, divide by $i+1$ and telescope to get
\[
 A_M-M^2D_2\le M(R-D_2)\sum_{i=1}^M 1/i .
\]

For fixed $u$ the lower interpolation spaces in
Lemma~\ref{lem:code184} give
\[
 \sum_{d=1}^M r(Y_d\cap Z_u)\ge s_M^-(M)
      =M r(I\cap Z_u).
\]
Here $I$ on the right uses its original internal factor.
Choose a common adapted basis for the two chains $Y_d,Z_u$
as in Proposition~\ref{prop:sort182}. For a uniform basis
vector let $X$ count membership in the $Y_d$ and let $T$
be the measure of membership in $Z_u$. Both memberships
are terminal intervals. Thus $\mathbb E[X^2]=A_M$,
$\mathbb E[T]=R$, $\mathbb E[T^2]=D_2$, and the last display
integrated in $u$ gives $\mathbb E[XT]\ge MD_2$, since
$r(I\cap Z_u)=H(u)+(1-u)r(Z_u)$. It follows that
\[
 \mathbb E[(X/M-T)^2]\le (R-D_2)M^{-1}\sum_{i=1}^M 1/i .
\]
Repeating each degree $q/M$ times gives membership fraction
$X/M$ exactly, while the sampled flag gives a fraction within
$1/q$ of $T$. The disagreement fraction is the absolute
difference because both sets are terminal. Average and apply
Cauchy--Schwarz.

Finally $R-D_2=\mathbb E[T(1-T)]\le1/4$.
For the smaller choice of $J$ we have
$b^2\log b/8\le M\le b^3$ when $b\ge16$, hence
$\sum_{i=1}^M1/i\le1+\log M\le4\log b$.
The bound is at most $(\sqrt8+1)/b<5/b$ as required.
\end{proof}
\subsection{The single coefficient relation for all degrees}
\label{sec:encode185}

\sectionopening{In this subsection, we show that the approximation of Subsection~\ref{sec:code184} is the image of one coefficient relation $\mathcal R_{D,q}$ with controlled height and $O(W_0D^2\log(2D))$ summands in its domain (Proposition~\ref{prop:encode185}). An external coordinate distinguishes the degrees, so the same summands serve every degree.}

Use a base coefficient relation
$\mathcal R\subset E^{\oplus W_0}\oplus E$
over a number field with $W_0\ge1$,
and a list of subspaces $L_\sigma\subset P$
for $1\le\sigma\le W_0$. They need not
be independent inside $P$. Take
\begin{equation}\label{eq:generator185}
     I=(\mathcal R\otimes P)
              \left[\bigoplus_{\sigma=1}^{W_0}
                              E\otimes L_\sigma\right].
\end{equation}
For example $P$ can be the tensor
of the polynomial spaces at one point
and $L_\sigma$ the specified subspace
in one coordinate extended by the other
full coordinates, as in
\eqref{eq:tensor140}. Use $D,M,q$ as in
Theorem~\ref{thm:code184}. For every
$0\le a<M$ include a fresh copy of
the entire list, using copy $a$ of $P$.
The enlarged subspace has $M W_0$ summands
on
\[
                (E\otimes C_q)\otimes P^{\otimes M}
\]
with all coordinates full except the
specified one in that copy. Repeated
uses within a copy retain their common
polynomial coordinate.

\begin{proposition}\label{prop:encode185}
There is a coefficient relation
$\mathcal R_{D,q}$ on $E\otimes C_q$
with $M W_0$ summands in the domain, independent
of $P$ and $L_\sigma$, whose image on
this enlarged subspace equals $Y$ in
\eqref{eq:uniform184}. In particular
the number of summands is
$O(W_0 D^2\log(2D))$. For $e=\dim E$,
\begin{equation}\label{eq:coeff185}
 \frac{h_{\rm abs}(\mathcal R_{D,q})}{e\,q}
       \le M\frac{h_{\rm abs}(\mathcal R)}{e}+C_M
\end{equation}
with $C_M$ independent of $q,E,\mathcal R$
and the number field. One may take
$C_M=(M+1)^2(\log 2)/2$ and use just
$W_0 b\lceil b\log b/8\rceil$ summands with the
smaller choice of Theorem~\ref{thm:code184}.
At fixed $D$ the normalized height
after further division by $T_0$ tends
to zero if that of the original
relation does.
\end{proposition}
\begin{proof}
On a single selector coordinate
of block $d$, use as variables
$x_a\in E^{\oplus W_0}$ for the $M$
blocks in the domain and $v\in E$ for the value.
Impose the existence of
$y_0,\ldots,y_{M-1}\in E$ and a
polynomial $f\in E[T]_{<d}$ with
\[
       (x_a,y_a)\in\mathcal R,\qquad
           f(a)=y_a\quad(0\le a<M),
                \qquad f(M)=v .
\]
This describes a linear relation by
projection. Take its direct sum over
all selector coordinates, with the
appropriate degree in each block,
and reorder the coordinates into
$M W_0$ summands in the domain and one in the target.
Each summand is a full direct sum in
the selector coordinate. Its vector
therefore supplies independent variables
for different degrees.

Extension by the full internal space
commutes with the equations and
projection by choosing a basis. When
the summand restrictions are imposed,
the possible $y_a$ are exactly $I_a$.
Indeed \eqref{eq:generator185} gives
this on one copy and the other copies
are full. The $x_a$ can be chosen
independently to realize any such
values. Thus the possible $v$ are
exactly $Y_d$ from \S\ref{sec:code184},
as required.

\proofstep{The height of the evaluation constraints}
Eliminate the coefficients of $f$ first. The allowed tuples
$(y_0,\ldots,y_{M-1},v)$ are $e$ copies of the column space
of the matrix
\[
 B_d=\left(\binom{a}{t}\right)_{0\le a\le M,\ 0\le t<d},
\]
because the binomial polynomials have distinct degrees and
nonzero leading coefficients. The first $d$ rows have determinant
one, so all finite contributions in \eqref{eq:height142} vanish.
The Euclidean norm of the minors is bounded by the sum of their
absolute values. Expanding the determinants and dropping the
restriction to distinct rows bounds this sum by
\[
 \prod_{t=0}^{d-1}\sum_{a=0}^M\binom{a}{t}
 =\prod_{t=0}^{d-1}\binom{M+1}{t+1}\le 2^{d(M+1)}
\]
by Pascal's identity and the binomial theorem.
Thus the evaluation conditions with all $x_a$ free contribute at most
$ed(M+1)\log 2$ in height. The other conditions with $v$ free
contribute $M h_{\rm abs}(\mathcal R)$ by coordinate additivity.
Intersect by Proposition~\ref{prop:det142} and project away the
$y_a$. This projection cannot increase height, since adding the
coordinate kernel of height zero gives the projected space
direct summed with that kernel. Coordinate permutations preserve
heights by the minor formula. Each $d$ occurs $q/M$ times,
so averaging the height over $d$ gives \eqref{eq:coeff185}
with the asserted constant. The summand count follows from
the two choices of $M$ in Theorem~\ref{thm:code184}.
\end{proof}

\proofstep{Exact scalar tests}
Let $j$ be the multivalued rank of the original relation
and let $\kappa$ be the normalized dimension of the allowed
arguments mapping to zero in \eqref{eq:generator185}.
The new multivalued rank is exactly $j$ at every precision.
Indeed with all arguments zero each of the $M$ evaluations
lies in the same extended multivalued space. Interpolating
at $d$ distinct nodes forces all coefficients into that space,
and constants attain every such value.

For one selector coordinate of degree bound $d$, use the
normalization by $\dim W$ of \S\ref{sec:code184}. The two
tests of \S\ref{sec:rule138} on the enlarged subspace are
\[
 q_{+,d}=M\kappa+s_M(d)-dj,\qquad
 q_{-,d}=M\kappa+s_M(d-1)-(d-1)j .
\]
Indeed the space of pairs of an allowed argument and a
polynomial $f$ as in the proof of Proposition~\ref{prop:encode185}
has rank $M\kappa+s_M(d)$ by projection onto the
polynomials. Forgetting the polynomial leaves the domain of the
restricted relation, with kernel of rank $dj$ by the calculation
with all arguments zero. For the second test require $f(M)=0$ first.
Division by $T-M$ identifies these polynomials with $S_M(d-1)$
since all earlier evaluations are rescaled by nonzero scalars.
The kernel computed with all arguments zero now has rank $(d-1)j$. The normalized
tests on the whole selector are the averages of these formulas,
so their difference telescopes to $r(I)-j$ by \eqref{eq:rank184}.

\subsubsection{Independence of the selector size}
For fixed $D$ and the same choice of $M$ the relation on
$C_q$ is obtained from the relation
with $q=M$ by repeating each coordinate
$q/M$ times. The multivalued rank, both
normalized scalar tests, and all
distances and intersections between
the resulting images are therefore
unchanged by this refinement. By
\eqref{eq:rank184} the rank of the
approximating image equals the original
$r(I)$, even before taking limits.
In particular at a fixed point the
test combination $j+q_+-q_-$ for the
approximating relation is independent
of the precision. In this statement
$q_\pm$ are the two tests in
\S\ref{sec:rule138} and $j$ is the
normalized rank of the multivalued
part of the approximating relation.

If $q$ is also chosen divisible as
in Theorem~\ref{thm:height183}, the
true external values $P_q(I)$ have
their exact ranks, the height bound
\eqref{eq:height183} and the distance
bound \eqref{eq:uniform184}, all on
the same selector. These statements
hold for any finite list of points
and precision parameters simultaneously.
For example all the lifted points
of \S\ref{sec:prime180} can be used
after their powers $Q$ are chosen.
Only then is $T_0$ taken large, and
$q$ can be chosen last at each $T_0$.
There is no loss in the height bound
from the possibly very large common
multiple. Interpolation was used
over the number field. It need not
be invertible modulo the arithmetic
prime at either depth.
\subsection{A common model for the tuple of external values}
\label{sec:model186}

\sectionopening{In this subsection, we specify field data indexed by $T_0\to\infty$ for which the prescribed values and the scalar tests concern the same points and ranks. We take $A_{T_0}(y;\xi)$ to be the external values in \eqref{eq:output181}. Proposition~\ref{prop:model186} collects their approximation, shift invariance and height properties from Subsections~\ref{sec:height183}--\ref{sec:encode185}.}

Use the field action of
\S\ref{sec:lattice152}. Fix $a\ge1$
polynomial coordinates and $W_0\ge1$
summands as in \eqref{eq:tensor140}, with
functions $\phi$ as in \S\ref{sec:parallel175}.
Take $T_0$ tending to infinity through
the positive integers and fix a
nonprincipal ultrafilter $\mathcal U_0$
on these integers. At each $T_0$ use
a space $E_0$ of dimension $e_0\ge1$
and a relation
$\mathcal R\subset E_0^{\oplus W_0}\oplus E_0$
over a number field containing $F$.
Both the dimension and the field may
vary. Assume
\begin{equation}\label{eq:small186}
       h_{\rm abs}(\mathcal R)/(e_0T_0)\longrightarrow0.
\end{equation}
They are fixed independently of the
points and scales, and we extend scalars
for algebraic roots.

A point $y=(g,\alpha)$ consists of
a stable pair and a direction over
$\overline{\Q}$ in the sense of
\S\ref{sec:lattice152}. For $\xi\in\R$
use the roots and orders in
\eqref{eq:profile153} and the width
$e^\xi u_0 D(g)T_0$ in its assigned
coordinate. Let $P$ denote the full
internal tensor space and $I(y;\xi)$
the value \eqref{eq:generator185}.
Define
\begin{equation}\label{eq:q186}
     q=(e_0(1+T_0)^{a+1})!,\qquad
     A_{T_0}(y;\xi)=P_q(I(y;\xi))
                           \subseteq E_0\otimes C_q .
\end{equation}
At any early value of $T_0$ for which
a polynomial dimension would be zero,
take the value zero. We always pass
to the limit with any finite list of
points and shifts fixed.
For each point and shift on that list
we have $\dim P=O(T_0^a)$.
Thus $q$ is eventually divisible by
$(\dim P)j$ for every $1\le j\le e_0$,
hence by $(\dim P)\operatorname{lcm}(1,\ldots,e_0)$.
Indeed the factors $j$ are bounded by $e_0$ even when $e_0$
varies, and $\dim P\le (1+T_0)^{a+1}$ eventually. This
argument is uniform on compact shift intervals for a fixed
finite list, since each width there is at most a fixed
multiple of $T_0$. One may equally use the least common
multiple of the integers up to $e_0(1+T_0)^{a+1}$ throughout.
It is also divisible by every fixed
integer eventually. In particular
the normalization in
Theorem~\ref{thm:height183} holds
simultaneously. All finite calculations
can be made over one number field at
each $T_0$, by the scalar extension
property of \S\ref{sec:height183}.

For a fixed number of tensor positions
$k$ and fixed scales $t_i>0$ use
\begin{equation}\label{eq:sum186}
  I_{T_0}^{[k]}(y;\xi)
      =\sum_{i=1}^k\widetilde
                       {A_{T_0}(y;\log t_i+\xi)}
                 \subseteq(E_0\otimes C_q)^{\otimes k}.
\end{equation}
The single parameter $\xi$ shifts
every width. A repeated occurrence
of $y$ at the same shift uses exactly
the same subspace. We use $A(y;\xi)$,
$I^{[k]}(y;\xi)$ for these families
with ranks and distances taken by
$\mathcal U_0$-limits. Finite sums
and intersections are computed before
taking the limits.

\begin{proposition}\label{prop:model186}
In this model the following properties
hold.
\begin{enumerate}
\item At every fixed precision $D\ge1$
all positions and points have the common
coefficient approximation of
\S\ref{sec:encode185} with error
$<1/(2D)$ per position. For all sufficiently
large $D$ the number of summands is at most
$D^6$. The two limiting scalar tests
$q_{\pm,D}$ and multivalued rank $j_D$
are independent of the common shift
and of the scales $t_i$. Moreover
\begin{equation}\label{eq:rho186}
       r(A(y;\xi))=j_D+q_{+,D}(y)-q_{-,D}(y).
\end{equation}
The tests satisfy the conclusions of
Theorem~\ref{thm:ray161} for their infima,
and their strict sublevels are open on
lines in the direction variable.
\item The rank of every fixed finite
lattice expression in the entries of
\eqref{eq:sum186} is independent of a
common shift of all entries. Fixed
coefficient subspaces of height
$o((e_0 q)^k T_0)$ in the ambient space
may be included in the expression.
In fact, let $F_{T_0}(\mathbf x)$ be its finite normalized
rank with a separate logarithmic scale $x_\nu$ on each
occurrence of an external value, before tensor extension.
For fixed points and the same coefficient subspaces at all
scales, on any compact box $K$ and for any $L>0$,
\[
 \sup_{\mathbf x\in K,\ |s|\le L}
 |F_{T_0}(\mathbf x+s\mathbf 1)-F_{T_0}(\mathbf x)|
                  \longrightarrow0
\]
in the ordinary limit.
\item For every fixed point $y$ there
is $C_y<\infty$ independent of $\xi$
such that
\begin{equation}\label{eq:height186}
       \limsup_{T_0\to\infty}
            \frac{h_{\rm abs}(A_{T_0}(y;\xi))}
                          {e_0 q T_0}\le C_y e^\xi .
\end{equation}
A corresponding bound holds for a
fixed lattice expression without the
extra coefficient subspaces, with
height divided by $(e_0 q)^k T_0$.
\end{enumerate}
\end{proposition}
\begin{proof}
Use \eqref{eq:uniform184} and
Proposition~\ref{prop:encode185} at
fixed $D$. The number of summands is
$O(W_0 D^2\log(2D))$ so the claimed
weaker polynomial bound follows.
The coefficient relation is common to
all the points, including at any fixed
finite collection of shifts depending
on the points. Its normalized height
tends to zero by \eqref{eq:coeff185}
and \eqref{eq:small186}. So do the
normalized heights of the domain and
kernel by adding and intersecting with
full coordinate spaces.

The scalar
tests are of the form in
\S\ref{sec:rank159}, after using
\eqref{eq:coordinates157}. Theorem~\ref{thm:finite143}
makes them invariant under each fixed
common multiplier of the widths, since
the roots on a finite list lie in
a fixed number field. This proves
independence of the $t_i$ as each
position has just a common multiplier.
Use \eqref{eq:image138}, \eqref{eq:rank184}
and \eqref{eq:height183} for
\eqref{eq:rho186}, and
\S\S\ref{sec:jet149}, \ref{sec:ray161}
for the remaining assertions in the
first part. In particular
Proposition~\ref{prop:rho166} applies
with zero approximation error in
\eqref{eq:out166}.

For the second part use separate
internal coordinates for the different
occurrences and positions of a fixed
expression. Use the common tensor
of the external spaces for its coefficients,
with the prescribed values present there
only for distance comparisons. These
values do not enter the combined
coefficient relation, as their height
estimate need not give vanishing
normalized height. By
\eqref{eq:coeff185} extended relations
have height $o((e_0 q)^k T_0)$ at
fixed precision before the internal
coordinates are added.

Combine the relations as in
Lemma~\ref{lem:joint145}. The height
bound persists, since the additional
fixed equations for addition and
equality, before coordinate projection,
have height $O((e_0 q)^k)$ by the
fixed rational matrix argument in
Proposition~\ref{prop:encode185}.
There are only finitely many such
operations. Apply Theorem~\ref{thm:finite143}
to the two tests of this combined
relation. The coefficient subspaces
and assigned coordinates are the same
at both shifts, and the fixed relative
shifts are absorbed in the widths.
Hence the limiting ranks of the
approximated expressions agree.
More explicitly, if there are $n_*$ occurrences of external
values, the limsup of the absolute rank difference at two
fixed common shifts is at most $n_*/D$. Indeed each occurrence
contributes at most $1/(2D)$ on each side by \eqref{eq:uniform184},
and the combined approximation has rank difference tending
to zero in the ordinary limit by Theorem~\ref{thm:finite143}.
Here the multivalued term is identical at both shifts because
the relation is unchanged and any internal factors are full.
First take this limsup with $D$ fixed, then let $D$ increase.
This argument requires neither a simultaneous estimate for all
precisions at a finite width nor a limit of the individual ranks.

\proofstep{Uniformity on compact boxes}
For fixed $y$ and $x,x'$ in a compact interval we claim
\[
 \Delta(A_{T_0}(y;x),A_{T_0}(y;x'))
 \le 2W_0|x-x'|+O(T_0^{-1})+2/q .
\]
To compare the two internal spaces, adjoin the full space
of the other scale on each side. In each pair of polynomial
coordinates exchange the two monomial indices when both
are below the smaller dimension, fixing the rest as in
Proposition~\ref{prop:near140}. Apply this to the smaller
scale, with the same permutation on every summand. It fixes
the extended coefficient relation. For a summand with cutoff
fraction $w$, let $H\le H'$ be the widths in its coordinate.
The long space below the short cutoff satisfies all short
divisibilities, since every multiplicity is nondecreasing.
After exchange the directed excess of the long summand over
the short one is therefore at most
\[
 \frac{\lfloor H'w\rfloor-\lfloor Hw\rfloor}{\lfloor H'\rfloor}
 \le 1-e^{-|x-x'|}+O(T_0^{-1}).
\]
Indeed projection to the remaining degrees bounds the quotient.
Both ranks differ from $(w-\sum_i\psi_i)^+$ by $O(T_0^{-1})$
by monic division, uniformly since widths are bounded below by
a positive multiple of $T_0$ and the root list is fixed.
The reverse excess has the same upper bound. Sum over the
summands, apply image contraction and then \eqref{eq:dist181}
in each direction. The internal extensions and permutation
do not alter the external values by \S\ref{sec:flag181}.
This proves the claim.

Tensor extension preserves distance. Sums and intersections
contract a change in a single entry, so the same modulus
adds over occurrences. Cover $K\times[-L,L]$ by a fixed
finite net of mesh $\delta$ in the maximum norm. At each
net point the rank difference tends to zero by the fixed
shift argument. Replacing a point by its net point changes
each unshifted scale by at most $\delta$ and each shifted
scale by at most $2\delta$. The limsup of the supremum is
therefore at most $6W_0 n_*\delta$. Let $\delta$ decrease
to zero. This does not allow the points or the coefficient
subspaces to be reselected as functions of the shift.

Finally \eqref{eq:Ht143} bounds the
height of the unapproximated subspace,
divided by $e_0(\dim P)T_0$, by a
constant times $e^\xi$ for fixed
$y,\xi$, with the constant independent
of $\xi$. Use \eqref{eq:hrel145} and
\eqref{eq:small186} for $I(y;\xi)$,
and then \eqref{eq:height183} for
\eqref{eq:height186}. Extension by
full factors and submodularity give
the bound for sums and intersections.
\end{proof}

Thus fixed-list rank invariance and
decay of normalized height under large
negative shifts have been obtained
in this family. The estimate on $C_y$
in \eqref{eq:height186} by itself is
insufficient for the moving families
of \S\ref{sec:shift147}, where $y$
is allowed to vary with $Y$.
\subsection{The aggregate tuple bound in the field model}
\label{sec:count187}

\sectionopening{In this subsection, we prove the tuple bound \eqref{eq:tuple187} in the model of Subsection~\ref{sec:model186} (Theorem~\ref{thm:count187}), without assuming the comparison \eqref{eq:exchange147} of two moving families, and we deduce the count \eqref{eq:count135} (Corollary~\ref{cor:count187}).}

For a precision $D$ let $b_{\pm,D}$
be the limiting infima from
Proposition~\ref{prop:model186}.
Define
\begin{equation}\label{eq:rho187}
 \rho=1-j_D-b_{+,D}+b_{-,D},\qquad
        B_D=b_{+,D}+b_{-,D}.
\end{equation}
This number $\rho\in[0,1]$ is independent
of $D$. Indeed at the reference points
use \eqref{eq:rho186} and choose
simultaneous near minima for any two
precisions as in the proof of
Proposition~\ref{prop:rho166}. The
error in \eqref{eq:out166} is zero,
so the two expressions agree on letting
the tolerance tend to zero. Equivalently
$\rho$ is the limiting corank computed
from the original relation by the same
two tests, since its value has rank
$r(A(y;\xi))$ by \eqref{eq:height183}.
In what follows assume $\rho>0$.

For a precision $D$ call a direction
at $g$ of level $a$ if
\[
      q_{+,D}(g,\alpha)+q_{-,D}(g,\alpha)
                                \le B_D+a/D .
\]
Let $\mathcal G_X(D)$ consist of shaped
points at $X$ with a nonzero direction
of level $2$. For fixed $D$, at every
shaped $g$ for all sufficiently large
$X$ this condition contains a nonempty
set open on lines by
Corollary~\ref{cor:common161}.

\begin{theorem}\label{thm:count187}
For the data of \S\ref{sec:model186}
and $\rho>0$ set
\begin{equation}\label{eq:expo187}
 \begin{aligned}
     c_0&=153\big((n+5)(3n^2+1)
                     +(n(n+1)+4)(r-1)\big),\\
     d_1&=2(r-1),\qquad r=n/[F:\Q].
 \end{aligned}
\end{equation}
For all sufficiently large integers
$m$, take $D=m^{10}$, $k=m-1$,
$R_m=\rho^k$ and $1\le t_i\le D_*$
where $D_*\ge1$, $\log D_*\le m$.
For each fixed positive integer $\Lambda$
and all sufficiently large $X$, every
$l$-tuple $y_j\in\mathcal G_X(D)$,
$1\le l\le\Lambda$, satisfies
\begin{equation}\label{eq:tuple187}
   1-r\left(\bigcap_{j=1}^l I^{[k]}(y_j;0)\right)
          \le R_m\left(e m^{c_0}D_*^{d_1}
                                     + C l m^{-8}\right).
\end{equation}
Here $e=\exp(1)$ and $C$ is independent
of the tuple, $m,D_*,\Lambda$ and $X$.
The threshold for $X$ may depend on
all the previously fixed parameters,
including $\Lambda$.
More precisely, put
\[
 c_1=1+153(2n+6)n^2+
                \big(153(n^2+3)-85\big)(r-1),\qquad
 B_*=\max\{D_*,D_*^2/S^{n^2}\}.
\]
One may replace $m^{c_0}D_*^{d_1}$ by $m^{c_1} B_*^{r-1}$.
In particular for $D_*\le S^{n^2}$ the exponent of $D_*$
drops to $r-1$.
\end{theorem}
\begin{proof}
Use \eqref{eq:parameter179} and
\eqref{eq:pars176} with $E=D_*^{1/n}$.
In particular $\epsilon=1/D$.
Throughout this proof $D$ is precision,
independent of the notation for
nilpotence in the local estimates.

\proofstep{Shortening the original directions}
At this precision the field relation
of \S\ref{sec:encode185} uses at most
$w$ summands for large $m$, all using
the fixed list of functions $\phi$. Increase $K$
before \eqref{eq:pars176} so that
\eqref{eq:shape151} holds with $K_0=K$
and \eqref{eq:box165} holds at all
shaped points. This is possible by
the support count in \S\ref{sec:prof153}
and the uniform bounds in
\S\ref{sec:parallel175}. By
Theorem~\ref{thm:ray161} and
\eqref{eq:uniform174} choose a positive
threshold on $\mu_0(g)$ below which
both tests are at least
$b_{\pm,D}-\epsilon/2$ in all directions.
This applies to all shaped points for
large $X$. Choose $L$ in
\S\ref{sec:round177} so large that it
also applies at all the lifts from
\eqref{eq:cover174}. Condition
\eqref{eq:lambda150} holds for any
fixed $s$ for large $m$, as
$(s+8)\epsilon\le\rho/m$ by \eqref{eq:rho187}.
Use, for example, $s=20+12r$.

The line comparison of
Theorem~\ref{thm:slide150} applies to
the limiting ranks with any testing
space given by a family of subspaces
in the same external tensor product.
To verify this, first fix a line and
a finite list of parameters and extend
the coefficient space and all values,
including the test, by the full
internal coordinates of the interpolation
relation. All the subspaces along the
line use these same coordinates. In each
position there is one separate tensor
factor with those coordinates.

The two limiting tests are common by
Proposition~\ref{prop:model186} and
\eqref{eq:approx150} follows from
\eqref{eq:uniform184}. The height
and specialization bounds with
$H_i=K^2 X^n t_i$ and $\theta=h/(2K^2)$
are precisely the finite inequalities
at the end of \S\ref{sec:pheight151}.
The fixed testing space has constant
entries in the line variable. The mixed
comparisons follow by the tensor bases
there, and all inequalities pass to
$\mathcal U_0$-limits for the fixed list.
Thus the theorem applies for every
finite list, sufficient for
Proposition~\ref{prop:short163}.
The same placements verify
\eqref{eq:scalar163} by the scalar
substitution in \S\ref{sec:short163}.
Thus the interpolation relation acts on the original
monomial summands repeated on independent copies.

Apply Corollary~\ref{cor:tuple163}
with the final scalar change to
$N_0\beta_j$ as in \S\ref{sec:jet165}.
The resulting error is at most $l C_r\epsilon U$
and the new points have level $2+5r$.
All estimates needed in the shortening
hold uniformly by \eqref{eq:pars163}
with exponent $10$ there.

\proofstep{Finite arithmetic data}
Now fix the shortened tuple and the
finite list of all pairs in
$\mathcal W$ of \S\ref{sec:prime180}.
For each pair make the constructions
of \S\S\ref{sec:cross174}--\ref{sec:round177}
and choose all the lifts in advance,
including those for partial replacements.
This is possible uniformly for large
$X$ by \eqref{eq:norm163} and
Proposition~\ref{prop:grid177}.
Use the shorter key of Lemma~\ref{lem:round177}, dropping
the density entry. At each pair this leaves at most
$N'\ll S^{(2n+6)n^2}$ classes, with an implied constant
independent of $E$. In the grid argument retain only
\[
 g'=\left\lfloor m^{-85}S^{n^2+3} B_*\right\rfloor
\]
candidates per coordinate. Indeed $1\le g'\le g_*$, and
\eqref{eq:point175} bounds the orders before normalization by
$O(1+S^{n^2}/D_*)$, since $(R')^n=S^{n^2}/D_*$.
Substitute this bound for $\kappa_*$ in \eqref{eq:height176}
alone, keeping the original separation and width requirements.
The candidate threshold in the proof of
Theorem~\ref{thm:line176} is then
\[
 \ll m^{220} S(D_*^2+S^{n^2}D_*)
 \le 2m^{-86} S^{n^2+3} B_* .
\]
The implied constant is absorbed by the spare factor $m$
before rounding. Thus every move still works on this subgrid,
and the terminal count in Proposition~\ref{prop:grid179}
is at most $N'(g')^{r-1}$. For $r=1$ only the class count
is needed.

Take powers $Q$ large enough for
Theorem~\ref{thm:line176} and
Proposition~\ref{prop:swap178}, with a
fixed $c_*$ as in \eqref{eq:depth178}.

Use shift zero on the shortened tuple,
and $\log Q$ at the corresponding
lifts, in \eqref{eq:sum186}. Use one
power $Q$ per pair for all its points
and lifts, taking the maximum of the
finitely many required exponents. These
shifts and all the points are now fixed
while $T_0$ tends to infinity. The same
relation from \S\ref{sec:encode185},
extended by the full internal factors,
works throughout. The number field
can be common at each $T_0$ and
\eqref{eq:neutral180} holds eventually
by \eqref{eq:coeff185}. We can take
disjoint internal coordinates for
distinct point occurrences, using
the common selector and prescribed values
of \eqref{eq:q186}. In particular
repetition of a value at the same
lift does not introduce new external
coordinates. All the original subspaces
permit the individual changes of
Proposition~\ref{prop:slots165}
simultaneously.

For $\mathcal U_0$-almost all $T_0$
the finite tests at \emph{every} member
of this list are within $\epsilon/4$
of their respective limiting tests,
and the multivalued rank is within
$\epsilon/4$ of $j_D$. This uses only
finitely many ultrafilter conditions
at each fixed tuple.
Both finite tests
are therefore at least $b_{\pm,D}-\epsilon$,
while the sum on every shortened
point is at most $B_D+(3+5r)\epsilon$.
In a position at any of the points,
if the finite sum is at most
$B_D+a\epsilon$ then the first test
is at least $b_{+,D}-\epsilon$ and
the second is at most $b_{-,D}+(a+1)\epsilon$.
By \eqref{eq:image138} and
\eqref{eq:rho187} the image and the prescribed value
have the same rank, with corank at most
\[
 \rho+(a+3)\epsilon\le\lambda
 \qquad(a\le6+10r)
\]
for sufficiently large $m$.

We have checked Proposition~\ref{prop:grid179}
with $B_0=B_D$, $a_0=3+5r$ and the
required distance bound by
\eqref{eq:uniform184}. The initial
field data therefore meet all conditions
of Corollary~\ref{cor:initial180}.
Its estimates hold for the required
large $T_0$ even though the field and
coefficient spaces can vary. The
selected pair and place need not be
fixed in the limit.

In fact one could retain only a set of pairs of normalized
logarithmic mass at least $m^{-3}$ for the lifted data.
The initial field data must still be fixed across the entire
average. To see this, use the sublist estimate in the proof
of Corollary~\ref{cor:initial180}, with the entire list on
the retained set and the empty list elsewhere, so
$\beta=\eta\ge m^{-3}$. In the present range $\log D_*\le m$
the height estimate uses $H_0=C_1mZ^n$, hence
\[
 \frac{wH_0}{\sum_{p,\tau}\omega_{p,\tau}}\ll m^{-22},
 \qquad \eta^{-1}(1+2\lambda/\epsilon)m^{-22}\ll m^{-9}.
\]
This contributes $O(lm\epsilon U)$, with the smaller terminal count
just proved. In the current field model all pairs are available.

\proofstep{Return to the given values}
For the shortened tuple, replacing
the sums of relation images by the
sums of prescribed values changes the
normalized codimension of their
intersection by at most $l\epsilon U$
by \eqref{eq:mixed179} and
\eqref{eq:meet132}. Take the ultralimit
and add the error from the shortening.
We obtain the bound
\[
             N'(g')^{r-1}\lambda^k+O_r(lm\epsilon U).
\]
Now $\lambda^k\le e R_m$, $U\le (e/\rho)m R_m$, and
\[
 N'(g')^{r-1}\ll m^{c_1-1}B_*^{r-1}
       \le m^{c_0-1}D_*^{d_1}.
\]
The spare power of $m$ absorbs the fixed implied constant
in the refined bound as well.
Since $\epsilon=m^{-10}$,
\[
 lm\epsilon U\le (e/\rho)l m^2\epsilon R_m=(e/\rho)l m^{-8}R_m.
\]
This proves \eqref{eq:tuple187}.
\end{proof}

\begin{corollary}\label{cor:count187}
For $m=2^j$, $D_*=D_j=4^{j-1}$
and the tensor scales of
\S\ref{sec:thresh131}, take
\begin{equation}\label{eq:select187}
   P=m^{1+c_0} D_j^{d_1},\qquad
   \nu=P R_m,\qquad \eta=\sigma R_m,
                    \qquad 1/m\le\sigma\le1 .
\end{equation}
For sufficiently large $m$ and then
sufficiently large $X$ the count
\eqref{eq:count135} holds for any
$\mathcal P_X\subseteq\mathcal G_X(m^{10})$
using $I_X(y)=I^{[k]}(y;0)$.
\end{corollary}
\begin{proof}
Apply the theorem with
$\Lambda=\lfloor mP\rfloor+1$,
which dominates \eqref{eq:length135}
for every allowed $\sigma$. The two
terms on the right of \eqref{eq:tuple187} satisfy
\[
 eR_m m^{c_0}D_j^{d_1}\le\nu,\qquad
 C l m^{-8}R_m\le l\eta,
\]
since $m\ge e$ and $Cm^{-8}\le1/m$ eventually.
\end{proof}

\subsubsection{A sufficient comparison for prescribed ideals}
Keep the parameters of \eqref{eq:select187}. Write $b_X$ for
the corank of the intersection of a list of independently
prescribed ideals as in \S\ref{sec:select135}, and $b_F$ for
the corresponding quantity in the fixed field model with the
same $\rho$. Put
\[
 A_m=e\,m^{c_1}D_j^{r-1},\qquad
 t=\lceil 4A_m/\sigma\rceil ,
\]
where $c_1$ is the smaller exponent in Theorem~\ref{thm:count187}.
For large $m$, $D_j=m^2/4\le S^{n^2}$ and $4A_m\le P$.
Consequently $t\le l_*$, even when $P/\sigma$ is integral.
Take the threshold for $X$ in that theorem with
$\Lambda=\lceil4mA_m\rceil$, independently of $\sigma$.
Every field list $z$ of length at most $t$ drawn from
$\mathcal G_X(m^{10})$ satisfies
\[
 b_F(z)\le R_m(A_m+Ct m^{-8})\le t\eta/2 ,
\]
since $Cm^{-8}\le\sigma/4$ eventually.

It now suffices for \eqref{eq:count135} to verify the following
one-sided comparison. For every nonempty list $J$ of at most
$t$ prescribed points of $\mathcal P_X$ for which
\[
 b_X(J)-b_X(J\setminus\{i\})>\eta
                \qquad\text{at every index }i,
\]
there should exist a field list $z$ of length at most $t$ with
\[
                  b_X(J)\le b_F(z)+|J|\eta .
\]
Here deletion removes one occurrence. Repetitions cannot
satisfy the strict condition. The field list may depend on
the entire prescribed list. In particular no common embedding
of both ambient spaces is required for this implication.

To prove sufficiency, consider any $l_*$-tuple
$\mathbf y=(y_1,\ldots,y_{l_*})$, and put
\[
 \delta_i=b_X(y_1,\ldots,y_i)-b_X(y_1,\ldots,y_{i-1})
 \qquad(1\le i\le l_*),
\]
with $b_X$ of the empty list equal to $0$. Then $\delta_i\ge0$
and $\sum_{i=1}^{l_*}\delta_i=b_X(\mathbf y)$. Keep the indices
of the $t$ largest $\delta_i$, retaining the original order. The
resulting sublist $\mathbf y'$ satisfies
$b_X(\mathbf y')\ge(t/l_*)\,b_X(\mathbf y)$. Indeed each retained
increase is a directed excess of the preceding intersection
over the new ideal. Omitting some predecessors enlarges this
intersection and cannot decrease the excess, by inclusion
of its image in the quotient.
Now repeatedly delete an index whose removal contributes at most
$\eta$, stopping when none remains. If the remaining list
has length $h>0$, the assumed comparison bounds its corank by
$t\eta/2+h\eta$. This bound also holds for the empty list.
Restoring the deleted indices contributes at most $(t-h)\eta$.
The full corank is therefore at most $3l_*\eta/2$, which is
at most $\nu+l_*\eta$ since $l_*\eta\le\nu+\eta\le2\nu$.
Alternatively, if one verifies the same comparison on
\emph{all} lists of exactly $t$ entries, one can omit the
deletion step.

This shows only that the one-sided comparison implies the count.
It neither constructs the comparing lists for arbitrary ideals
nor supplies the separate replacement inequality
\eqref{eq:replace135}. In particular agreement of individual
ranks cannot replace the one-sided comparison, as the example of two
lines in \S\ref{sec:joint145} illustrates.

\paragraph{Comparison at one finite precision.}
For the preceding test it suffices to compare finite formulas at
$D=m^{10}$. We give the error explicitly, since an absolute error
of order $D^{-1}$ for a whole point could exceed $R_m$.

Suppose each position is given by a fixed finite expression in
the values $\mathcal V(I)$ of \cite[Theorem~38.87]{LiuGrand}, using
constant relations, sums and intersections. Here the value $\mathcal V(I)$ is
the subobject obtained by the interval partition in that theorem.
Use its counted families with fresh private sites and separate sites for the interval
partitions, choosing the positions independently. Count occurrences in the
expression with multiplicity, say $q\ge1$, and suppose each $I$
uses at most $s$ summands. Applying \cite[Theorem~38.87, (821)]{LiuGrand}
at precision $4qD$ gives a common expression in at most
\[
 qs\left\lceil64(4qD)^2\log(8qD)\right\rceil
\]
summands, with the same indices repeated. This is at most $D^6$ for
large $D$ with $q,s$ fixed. Each occurrence contributes at most
$1/(4qD)$ in $\Delta$, the symmetric rank distance denoted by
$\partial$ there. Indeed a fixed linear relation sends a subspace
to the projection of its intersection with the relation after
adjoining the unrestricted target coordinates. Intersecting with
a fixed subspace contracts directed excess by inclusion of the
quotients, and projection contracts it by surjection onto the
image quotient. Adjoining a common summand also contracts it.
Changing one argument at a time and adding both directions thus
bounds the error per position by $1/(4D)$. In particular this
applies to the sum of two such values in the construction of
$J$ in \S\ref{sec:dyadic218} when both presentations are available.

More generally, on each side allow any finite approximation of
error at most $1/(2D)$ per position, as in
Proposition~\ref{prop:model186}. Require that for each point the
actual and approximating factors together in any one position
are independent of the other positions in the sense of
Lemma~\ref{lem:many137} with identity reduction, and that the
actual coranks are at most $\rho(1+1/m)$. Use the same $\rho>0$
on both sides. The approximating coranks are at most
$\rho(1+2/m)$ for large $m$. Therefore the error per point is at most
\[
 (m-1)\big(\rho(1+2/m)\big)^{m-2}/(2D)
 \le \frac{e^2 m R_m}{2\rho D}\le R_m m^{-8}.
\]
The bound holds also after an order- and rank-preserving reduction,
since the image of an intersection is contained in the intersection
of the images. For a list of $h$ points the change in intersection
corank is at most $hR_m m^{-8}$ by the same contraction argument.
This last step requires no independence between points.

Write $\widetilde b$ for the intersection corank computed from the
finite expressions. It consequently suffices for every retained
list $J_0$ of length $1\le h\le t$ above to find an eligible field
list $z$ of length $h$ with
\[
 \widetilde b_X(J_0)\le \widetilde b_F(z)+h\eta/2 .
\]
Indeed the two errors total at most $2hR_m m^{-8}\le h\eta/2$.
In particular exact agreement of the joint finite formula ranks
would suffice. The comparison concerns the intersection for the
whole list. Neither the bound on the number of summands nor the approximation theorem
identifies those joint ranks across families.

\paragraph{Counting directly after reduction.}
There is another sufficient test for \eqref{eq:count135} that
does not require a corresponding list in the field model.
We give the parameters separately since the scale of the prime
and the exponent of $m$ change. Write $n\ge r\ge1$,
$k=m-1$, $D_*=E^n\ge1$, $\log D_*\le m$, and set
\[
\begin{aligned}
 W&=m^{296},&
 a&=(n+5)(3n^2+1),& b&=n(n+1)+7,\\
 \Gamma&=W^{a+b(r-1)}D_*^{2(r-1)},&
 R&=\rho^k,& U&=k\big(\rho(1+1/m)\big)^{k-1}.
\end{aligned}
\]
Here $0<\rho\le1$ is fixed. Take $P=m^3\Gamma$, $\nu=PR$
and $\eta=R/m$. For $m=2^j$ and $D_*=D_j=4^{j-1}$ these are the
parameters of Theorem~\ref{thm:count137} with $c=296(a+b(r-1))+3$
and $d_1=2(r-1)$. In particular $P$ is chosen before the
tuple length. Put
\[
 L=\left\lceil 6e\,m^2\Gamma/\rho\right\rceil,\qquad
 0\le z\le 36U/m^4 .
\]
For large $m$ we have $L\le l_*=\lfloor mP\rfloor+1$.
Suppose for sufficiently large $X$, for each list of $L$
points used in the count, the following hold.
\begin{enumerate}
\item There is a prime $p\in[W(EX)^n,3W(EX)^n]$ and a list
of at most $L$ residue subobjects with intersection corank
$b_p$ such that
\[
 b_X\le b_p+U+
 L\left((2n+1)z+\frac{54n+61}{m^4}U\right).
\]
In rank notation this bounds the rank of the residue intersection
from above by the original intersection rank plus the error.
\item The residue entries can first be replaced with error at most
$z$ each in symmetric rank distance. Each new entry has a class
among at most $W^a$ classes and $r-1$ parameters. In each
parameter there is a common grid of size at most $W^b D_*^2$.
With the preceding parameters already on their grids and for
any test subobject $T$, the current entry $I$ can be moved
to an admissible entry $I'$ on the next grid, keeping its class
and earlier parameters, with
\[
                   r(T\cap I')\le r(T\cap I)+z.
\]
At the end, class and final grid coordinates determine the
entry, of corank at most $2U$.
\end{enumerate}
The prime, classes and grids may depend on the entire list.
The threshold for $X$ may depend on $m,D_*,L$, but must work
for all lists of this length.

\begin{lemma}[Counting on a common grid]\label{lem:gridcount15}
Under these two conditions the count \eqref{eq:count135} holds.
\end{lemma}
\begin{proof}
Two elementary details explain the sizes and the order of choice
in the second condition. Put $T_0=W^{n+4}$. Suppose the class data
are an integral $n$ by $n$ matrix with entries of modulus at most
$T_0$, an array of $n^2$ residues modulo a fixed integer at most
$T_0$, a real $n$ by $n$ matrix in $[-1,1]^{n^2}$ after common
normalization, and a density normalized into $[1,2]$.
Keeping the discrete data and binning each real coordinate by
$\lfloor T_0 x\rfloor$ gives at most
$(5T_0)^{3n^2+1}\le W^a$ classes. One may choose a representative
from the given list in each occupied class. The real errors are
at most $1/T_0$. We must still bound the rank
distance between the original and replacement entries.

For the grids, suppose the move is available on any
$\ell=\lfloor W^bD_*^2\rfloor$ distinct candidates satisfying the
separation tests for the current entry. Suppose each entry has at
most $H$ such nonvanishing tests, affine in the next coordinate
over $\mathbb F_p$ and nonzero at its current value.
Each excludes at most one candidate. Hence if $p\ge LH+\ell$
there is a single grid of $\ell$ candidates passing all tests.
Choose it after completing the preceding coordinate, before
changing any entry in this coordinate. As each entry is moved
only once in that step, it still has the same tests when its turn
comes, provided these depend only on that entry. The intersection
test $T$ may change at each turn. For $H$ fixed before $X$,
the lower bound on $p$ ensures the required inequality eventually.

The first replacements contribute at most $Lz$ by contraction.
Move one entry at a time with $T$ the intersection of all the
others at that instant, taking the full space for the empty
intersection. Each move decreases the intersection corank by
at most $z$. There are at most $(r-1)L$ moves. The final list
has at most $W^a(W^bD_*^2)^{r-1}=\Gamma$ distinct entries.
Deleting repetitions and using subadditivity of corank under
intersection gives $b_p\le2\Gamma U+nLz$. Hence
\[
 b_X\le 3\Gamma U+(162n+97)LU/m^4.
\]
By \eqref{eq:mult137}, $U\le e mR/\rho$. Thus the first term
is at most $L\eta/2$ and the second is at most $L\eta/2$
for all sufficiently large $m$. For a list of length $l_*$
retain its $L$ largest successive increases as above. Their
sum is at least $L/l_*$ times the total and at most the
corank of the retained list. Consequently the original corank
is at most $l_*\eta$, proving \eqref{eq:count135}.
\end{proof}

This argument needs the move inequality only for the current
intersection test. The required reduction and moves must be
verified in the same residue model. The separate replacement
condition \eqref{eq:replace135} still concerns the original points.

\paragraph{One prime for the retained list.}
We prove the averaging step in the first condition, allowing
individual entries to be discarded. Keep $L,W,E,X,k,U,z$ as above.
Put $Z=(EX)^n$, $H=m^{143}Z$, $w=m^{60}$,
$\epsilon=m^{-10}$ and $h=\epsilon/w$. Fix $K\ge1$.
Use primes in $[WZ,3WZ)$ splitting completely in a fixed number
field. Their logarithmic mass is at least $WZ/m$ for sufficiently
large $m$ and then sufficiently large $X$. Indeed apply
Proposition~\ref{prop:prime133} to the normal closure with
$Y=3WZ$, $x=0$ and $\theta=\log3$. A prime contributing an
embedding has all its conjugate embeddings into $\Q_p$ by
normality, so outside the finitely many ramified primes it
splits completely. Dividing the mass of pairs by the degree
of the normal closure gives the assertion.

Give each prime weight $h\log p/(2K^2)$, distributed among
its places if needed. Denote the resulting weights by $\omega_s$
and their total by $\Omega$. Then
\[
 H(2w+1+2k/h)\le 5m^{214}Z
 \le m^{215}Z/(2K^2)\le\epsilon\Omega
\]
for large $m$. Thus the order of limits permits $K$ to depend
on the fixed presentation.

Suppose shortening the directions gives entries $I_b$,
$1\le b\le L$, with intersection rank at most $1-b_X+L(2n+1)z$
and individual coranks at most $2U$. Use rank- and order-preserving
reductions $s$. For a list $I$ put
\[
 \mathcal L_s(I)=r\Big(\bigcap_b sI_b\Big)-r\Big(\bigcap_b I_b\Big).
\]
Suppose there is one trial list $V$ fixed across the average with
$\sum_b\Delta(I_b,V_b)\le2L\epsilon U$ and
$\sum_s\omega_s\mathcal L_s(V)\le 2LwHU$.
For each entry allow exceptional places of total weight at most
$H$, and $k$ nonnegative losses $d_{bi}(s)$, each of weighted sum
at most $2wH$. These are separate bounds per entry and position.
In the number field model of Proposition~\ref{prop:joint180}
the loss bounds follow from \eqref{eq:det142} when the trial
heights divided by ambient dimension and width total at most
$2LwHU$ and the two tests per position have total normalized
height defect at most $2wH$. Indeed apply that inequality successively
to the preceding intersection and the next trial, telescoping
the intersection heights as in that proposition, and separately
to the two tests. For these weights take an integer depth
$\lceil T_0 h/(2K^2)\rceil$ at width $T_0$, distributing the prime
weight equally among all embeddings of the coefficient field.
The determinant weights divided by $T_0$ then dominate the chosen
weights. This use of the determinant bound requires the losses
at that same depth.

Write $f_b(s)$ for the exceptional indicator plus
$\sum_i d_{bi}(s)/\epsilon$. The weighted sum of
$\mathcal L_s(V)+U\sum_b f_b(s)$ is at most
\[
 LUH(2w+1+2kw/\epsilon)\le L\epsilon U\Omega .
\]
Choose one outcome with the expression at most $L\epsilon U$.
Here $\mathcal L_s(V)\ge0$ by inclusion. Also
\[
 \mathcal L_s(I)\le\mathcal L_s(V)+\sum_b\Delta(I_b,V_b).
\]
In fact the increase of the reduced intersection rank is bounded
by $\sum_b\partial(sI_b,sV_b)$, and the reverse change before
reduction by $\sum_b\partial(V_b,I_b)$. The first sum contracts
under reduction. Delete each exceptional entry and each entry
with any $d_{bi}(s)>\epsilon$. The increase of intersection rank
contributes at most $2U\sum_b f_b(s)$, since deleting an entry contributes
at most its corank. Thus the remaining reduced intersection has
rank $r_0$ satisfying
\[
       r_0\le 1-b_X+L(2n+1)z+4L\epsilon U .
\]
There is no union bound over the length of the tuple in the
choice of $m$.

\paragraph{The second selection.}
The placement must control the rank of the intersection as well
as the tests. In addition there are two lists at the residue
point, the images of the original kernels and the kernels
recomputed there. We keep them separate.

Put $a_0=18n+11$, $A=m^5$ and $c=2U/(A\epsilon)$.
Let $\mathcal B$ index the entries retained at the selected prime.
For $b\in\mathcal B$ let $I_b^0$ denote its reduction there,
so $r_0=r(\bigcap_b I_b^0)$. At each later stage $v\in\mathbb N$
let $I_b^v$ denote a displaced reduction. Use the following
conditions for the passage to a residue point.
\begin{enumerate}
\item For each $b$ we have
$\Delta(I_b^v,I_b^0)\le(a_0+9)\epsilon U$.
The two nonnegative rank tests in each position have sum
at most $B+(a_0+3)\epsilon$, where $B\ge0$ is their common
reference sum. Here the tests include the losses at the selected
prime.
\item At each stage there is a probability law on places.
The intersection rank and the individual tests just described
are means of nonnegative local counts, bounded by the respective
ambient ranks. Use one law for the whole finite list. The
intersection rank can be treated as one test on two subobjects. Intersect the direct sum of the entries with the diagonal.
Projection to one coordinate identifies this intersection with
the original one, using rank additive on direct sums before any
division by their number. For the empty list there is nothing
to select.
\item Use a nonprincipal ultrafilter on the stages. Suppose every
sequence of places in the full-measure domains yields a limiting
model in which each of these ranks is at most the corresponding
ultralimit of local counts. Allow a further ultralimit of such
models, preserving the finite rank tests. In the resulting
residue model write $r_1$ for the intersection rank of the
images of the kernels. Require their individual coranks to
be at most $2U$ and the sums of the two tests to be
$B-2\epsilon+q_{bi}$ with $q_{bi}\ge0$. If every $q_{bi}\le A\epsilon$
for a given $b$, require the directed excess of the recomputed
kernel over that image to be at most $(A+4)\epsilon U$.
\end{enumerate}
\begin{lemma}[Displacement and recomputation]\label{lem:slot15}
Use a fixed linear relation as in \S\ref{sec:whole155}. Work in one position
and write $T_v$ for the sum of the two intersection ranks before
reduction, $\widehat T_v$ for their recomputed sum after reduction.
Require $T_v\ge B-2\epsilon$ at every stage, $T_0\le B+a_0\epsilon$
and $\widehat T_0-T_0=d_{bi}(s)\le\epsilon$ from the first selection.
Here the intersections are $W,L$ of \S\ref{sec:whole155}, so that
$T_v=T(X_v)+r(J)$ with the notation of Lemma~\ref{lem:relation138}.
The fixed term cancels in differences between stages.
Use presentations with error at most $\epsilon$ in $\Delta$ at
each evaluation, including evaluation in the final residue model.
Suppose the argument is a direct sum of at most $w$ summands, each
moving after reduction by at most $2K^2\theta$ in $\Delta$,
where $\theta=h/(2K^2)$. Then the recomputed test sum after
prime reduction is at most $B+(a_0+3)\epsilon$ and the displaced
value differs from the initial reduced value by at most
$(a_0+8)\epsilon$. At a final specialization preserving order,
rank and coordinate direct sums and carrying the limiting argument
and relation to the specified ones, the recomputation error is
at most $2\epsilon+q_{bi}$, where $q_{bi}$ is measured from
$B-2\epsilon$.
\end{lemma}
\begin{proof}
The directed excess $e_{v0}$ of
the displaced argument over the original is at most $wh=\epsilon$.
Each recomputed intersection increases by at most $e_{v0}$ relative to
stage zero, by projecting to the argument modulo the original reduced
argument. Hence
\[
 \widehat T_v\le\widehat T_0+2e_{v0}\le B+(a_0+3)\epsilon .
\]
By \eqref{eq:whole155} and contraction of the two approximation
errors under reduction, the actual values after reduction have
distance at most
\[
 T_0-T_v+2d_{bi}(s)+2e_{v0}+2\epsilon
 \le(a_0+8)\epsilon .
\]

For recomputation take the limiting ranks before specialization to be the
ultralimits of the original ranks. In the notation of
\S\ref{sec:whole155} let $u,l$ be the respective increases of
$W,L$ on recomputation. Both are nonnegative by inclusion.
The projection of $sW$ lies in both $sY$ and the recomputed
value, and has rank at least $r(W)-r(L)-l$, since its kernel
lies in $\widehat L$. The ranks of the two values are $r(Y)$ and
$r(Y)+u-l$. Writing $\widehat Y$ for the recomputed value,
subtract the common lower bound from each rank separately to get
\[
 \partial(\widehat Y,sY)\le u,\qquad
 \partial(sY,\widehat Y)\le l,\qquad
 \Delta(\widehat Y,sY)\le u+l .
\]
In particular the recomputed test sum is at least $B-2\epsilon$,
and its excess $q_{bi}$ over this lower bound dominates $u+l$.
For $q_{bi}\le A\epsilon$ the two actual values thus differ
by at most $(A+2)\epsilon$, including both approximation errors.
\end{proof}

The two individual lower bounds needed for grid moves can
also be tracked through this specialization. Write $B=B_++B_-$.
Suppose the original stage ranks of $W,L$ are at least
$B_+-\epsilon,B_--\epsilon$, respectively, and denote by
$C_{v,\pm}$ the corresponding local counts at the selected places.
For either test let $T$ be the original limiting intersection and
$\widehat T$ its recomputation. Then
\[
 B_\pm-\epsilon\le r(T)=r(sT)\le r(\widehat T)
             \le\lim_{\mathcal U} C_{v,\pm},
\]
where $\mathcal U$ is the stage ultrafilter. The middle inequality
uses $sT\subseteq\widehat T$, whereas the last uses condition~3
of the second selection. Both bounds persist in the outer limit
by preservation of the finite tests. Thus for a retained entry
the two lower bounds hold together with the upper bound
$B+(A-2)\epsilon$ on their sum. The lower bound on the sum alone
would not give the separate lower bounds.

For displacement in the independent tensor model of
\S\ref{sec:loc156}, take the two alternatives in each position
over the same field at each width, with coranks at most
$\lambda=\rho(1+1/m)$. At each place, saturated adapted bases
in the unchanged positions make their joint quotient free.
Changing position $i$ thus repeats its two alternatives in
as many blocks as the rank of that quotient. After normalization
the distance is multiplied by the product of the unchanged
coranks, at most $\lambda^{k-1}$. The same bases show that
reduction carries each field sum to the sum of the reductions.
Adding the $k$ changes, averaging over the same places and
passing to the common limit gives $(a_0+8)\epsilon U$ by
Lemma~\ref{lem:slot15}. It suffices to have the individual
distance bounds after averaging, since the multiplier is
uniformly bounded before averaging.

\begin{lemma}[Simultaneous residue selection]\label{lem:placement15}
Under conditions 1--3 of the second selection one can retain
a sublist and recompute its kernels with the rank bound in the
first condition of Lemma~\ref{lem:gridcount15}. The selection
can respect the vanishing errors described below.
\end{lemma}
\begin{proof}
Let $G_v$ be the local intersection count plus
$c$ times the sum of all local test counts. By contraction under
intersection,
\[
 \mathbb E G_v\le
 B_*:=r_0+L(a_0+9)\epsilon U
        +c|\mathcal B|k\big(B+(a_0+3)\epsilon\big).
\]
For any finite collection of nonnegative integrable auxiliary
defects with bounded means along the stage ultrafilter, let $F_v$
be their sum. Choose $\gamma>0$ so small that
$\gamma\mathbb E F_v<U/2$ on a large set of stages.
There choose a place with $G_v+\gamma F_v\le B_*+U/2$,
possible since the mean is strictly smaller. At all other
stages choose any admissible place. Thus $G_v$ is bounded by
$B_*+U/2$ on a large set and each selected auxiliary defect is
bounded there by $(B_*+U/2)/\gamma$. Finitely many prescribed
null sets can be avoided at the same time.

Take the outer ultrafilter over the finite collections of defects
and null sets, containing the supersets of every fixed collection.
For example, let $e_v(t)$ be a nonnegative local error,
nondecreasing in $t$, with $\mathbb E e_v(t)\to0$ along the
stage ultrafilter for each fixed positive integer $t$. Choose
$n_v$ as the largest $1\le n\le v$ with
$n\mathbb E e_v(n)\le1$, using $1$ if none exists.
Then $n_v$ tends to infinity along the ultrafilter, since each
fixed $n$ eventually qualifies. Include $n_v e_v(n_v)$ as
one auxiliary defect. On each sequence chosen with this defect
included, $e_v(t)$ tends to zero for every fixed $t$ by comparison
with a constant divided by $n_v$. This argument is applied
before the outer limit, so the constant need not be uniform in
the finite collection. Thus even an arbitrary set of such
vanishing requirements is respected in the iterated limit.

Applying the rank comparison in the third condition to the
finite sum with its nonnegative weights and subtracting
$c|\mathcal B|k(B-2\epsilon)$ now gives
\[
 r_1+c\sum_{b,i}q_{bi}
 \le r_0+U+L(a_0+9)\epsilon U+cLk(a_0+5)\epsilon .
\]
Discard entries having some $q_{bi}>A\epsilon$. Each deletion
contributes at most $2U$, covered by $c$ times its offending test.
Recomputing the remaining kernels contributes at most
$L(A+4)\epsilon U$. Indeed the excess of the intersection
of the new kernels over the intersection of the old images is at
most the sum of the individual excesses, by mapping the quotient
by their common part into the direct sum of the individual
quotients. Their
intersection rank is therefore at most
\[
 1-b_X+U+L(2n+1)z+
 LU\left((a_0+A+17)\epsilon+2k(a_0+5)/A\right).
\]
Indeed the constant $17$ is $4+9+4$ from the first selection,
displacement and recomputation. The parenthesis is at most
$(54n+61)/m^4$ by $k\le m$.
\end{proof}

\paragraph{Selection by a weighted sum.}
For the rank conclusion of Lemma~\ref{lem:placement15} one can
replace the comparison for every sequence in condition~3 by
the following weaker requirement. Retain its corank, test and
recomputation conditions on the selected model. Whenever
$\mathbb E G_v\le b$ for all sufficiently large $v$, require
that for each $b'>b$ some residue model satisfy
\[
 r_1+c\sum_{b_0,i}(B-2\epsilon+q_{b_0i})<b'.
\]
Indeed take $b=B_*$ and $b'=B_*+U$ in the notation of the proof.
Subtracting the same reference sum gives the inequality used
for deletion. No separate upper comparison for each test follows.

Suppose also that this weighted selection is available after
adding any finite list of nonnegative error tests with arbitrary
fixed positive weights, with their residue values added on the
left. For errors whose means tend to zero in the ordinary stage
limit, give each requested test weight $N$ and take
$b=B_*+U/2$, $b'=B_*+U$. Each selected error is then at most
$(B_*+U)/N$. Taking an outer ultralimit along increasing finite
lists and $N\to\infty$ gives simultaneous vanishing provided
the model conditions and test values pass to that limit.
This only covers errors admitted by the weighted selection.

\begin{lemma}[One-sided comparison after specialization]\label{lem:oneside15}
Write $P_i$ for the image of the old factor and $Q_i$ for its
recomputation in position $i$. Let $I$ be the image of the old
kernel and $J=\sum_i Q_i$ the recomputed kernel. Suppose
$\sum_i P_i\subseteq I$ and $\bar r(P_i)\le\lambda$, where
$\bar r=1-r$ and $\lambda=\rho(1+1/m)$. It suffices to have
the following two product bounds in the residue model.
\[
 \bar r\Big(\sum_i P_i\Big)\le\prod_i\bar r(P_i),
 \qquad
 \bar r\Big(\sum_i(P_i+Q_i)\Big)\ge\prod_i\bar r(P_i+Q_i).
\]
Then
\[
 \partial(J,I)\le\lambda^{k-1}\sum_i\partial(Q_i,P_i).
\]
In particular, under the specialization and approximation
conditions of Lemma~\ref{lem:slot15}, let $u_i^*$ denote the
rank increase of $W$ in position $i$. Then
\[
 \partial(J,I)\le\lambda^{k-1}\sum_i u_i^*+2\epsilon U .
\]
Thus an average increase of at most $A\epsilon$ in $W$ suffices
for the recomputation bound in Lemma~\ref{lem:placement15}.
This step alone needs no bound on the increase of $L$.
\end{lemma}
\begin{proof}
Put $P=\sum_iP_i$, $u_i=\bar r(P_i)$ and
$d_i=\partial(Q_i,P_i)=u_i-\bar r(P_i+Q_i)$. Then
\[
 \partial(J,I)\le\partial(J,P)
 =\bar r(P)-\bar r(P+J)
 \le\prod_i u_i-\prod_i(u_i-d_i)
 \le\lambda^{k-1}\sum_i d_i .
\]
The last step replaces one factor at a time, using
$0\le u_i-d_i\le u_i\le\lambda$. For a retained position,
$d_i\le(A+2)\epsilon$ by Lemma~\ref{lem:slot15}, and
$k\lambda^{k-1}=U$. The inclusion used here follows from
order preservation, even if specialization enlarges the sum.

Both products are exact in independent regular ring copies
as in \eqref{eq:copies15} iterated over the positions, provided
each pair lies in its own copy. Indeed, for either list choose
an idempotent $e_i$ generating the corresponding ideal in each
copy. The idempotents commute, and $1-\prod_i(1-e_i)$ generates
their sum, by expansion and multiplication by each $e_i$.
The rank of its complement is the product of the coranks.

For independent tensor positions over a local integer ring
modulo a prime power, suppose the old factors are direct
summands. The first product is exact by adapted bases.
For the second, the threshold formula of \S\ref{sec:loc156}
gives the mean of $\prod_i c_i(t)$ for the quotients by
$P_i+Q_i$ in the positions $i$, whereas the product on the right is the product
of the means. Each $c_i$ is nonnegative and nonincreasing.
For two such functions $f,g$ the difference between the mean
of the product and the product of means is
\[
 \frac1{2M^2}\sum_{s,t=1}^M(f(s)-f(t))(g(s)-g(t))\ge0
\]
on $M$ thresholds. Induct on the number of functions, since
a product of them is again nonnegative and nonincreasing.
This proves the required direction without freeness of the
quotients by $P_i+Q_i$. For a mixture of places apply the
distance bound at each place before averaging, with the same
upper bound $\lambda$ throughout. No product of averages
over places is required.
For the second assertion, the directed estimate in the proof of
Lemma~\ref{lem:slot15} gives $\partial(Q_i,P_i)\le u_i^*+2\epsilon$
by the triangle inequality, since specialization contracts rank
distance. Sum and use $U=k\lambda^{k-1}$.
\end{proof}

\paragraph{Selection without a second deletion.}
Suppose the product and approximation hypotheses of
Lemma~\ref{lem:oneside15} hold for every entry after the first
selection. In condition~3 of the second selection retain the
limiting rank comparison, but replace the individual cutoffs
and recomputation requirement by $0\le u_{bi}^*\le q_{bi}$,
as in the proof of Lemma~\ref{lem:slot15}. We may then keep
the entire list for the intersection estimate.
Indeed, repeat the selection in Lemma~\ref{lem:placement15}
with $c=U/k$. Recomputing all entries increases the intersection
rank by at most
\[
 \frac Uk\sum_{b,i}u_{bi}^*+2L\epsilon U
 \le c\sum_{b,i}q_{bi}+2L\epsilon U .
\]
The first term is already on the left of the selection inequality.
Thus the final intersection rank is at most
\[
 1-b_X+U+L(2n+1)z+(2a_0+20)L\epsilon U ,
\]
since $4+(a_0+9)+(a_0+5)+2=2a_0+20$.
This argument controls an average. If the grid moves require
individual bounds on $q_{bi}$, retain the deletion step instead.

To apply Lemma~\ref{lem:gridcount15} the recomputed entries
must also admit the grid moves.
If the retained reductions already admit those moves, the bound
for $r_0$ alone suffices. The selection argument does not
construct the local counts or the limiting residue model.

\begin{lemma}[Simultaneous displacement at split primes]\label{lem:lucas15}
In Lemma~\ref{lem:slot15} take a polynomial summand of
\S\ref{sec:mono139} at width $H_0=e^\xi uT_0$, with
$\xi\ge0$, $u=u_0D(g)$, $D(g)\ge X^n$, $u_0\ge1/K$ and
$|S|\le KX^n$. Its nodes are
\[
 z_y=N^{-1}\sum_{\ell=1}^n\alpha_\ell y_\ell,\qquad
 y\in S\subseteq\mathbb Z^n,\quad \alpha_\ell\in\mathcal O_F,
\]
where $F$ is the fixed splitting field in the prime selection
and $N$ is a positive integer prime to $p$. Use the same
normalized orders and cutoff fraction at each width $p^vH_0$,
$v\ge0$. At depth $d=\lceil\theta T_0\rceil$ with
$\theta=h/(2K^2)$, one can interleave the polynomial coordinates
compatibly at all these widths. The limiting distance of any
stage from stage zero is at most $h$, uniformly in $v$ and
the place above $p$.
\end{lemma}
\begin{proof}
At every embedding into $\Q_p$ the numerators are integral
and $N$ is a unit. Thus $z_y$ reduces into $\mathbb F_p$,
even if the directions vary with $X$. For $q=p^v$ we have
\[
 (T-z_y)^q-(T^q-z_y)\in p\mathbb Z_p[T]
\]
by iterating the characteristic $p$ power map. Consequently
\eqref{eq:power139} holds modulo $p^d$ with $e_i=p$ and
nilpotence exponent $d$, also after scalar extension.
The condition on $N$ holds for every prime in the interval
once $N<WZ$. A common fixed denominator therefore needs no
additional exceptional places.

At stage $j$ use the monomials of degree below
$\lfloor p^jH_0\rfloor$. In passing to the next stage send
the $p$ copies of the monomial of degree $a$ to the monomials
of degrees $pa+r$, $0\le r<p$. These fit since
$p\lfloor p^jH_0\rfloor\le\lfloor p^{j+1}H_0\rfloor$.
After $v$ steps the descendants of degree $a$ at stage zero
have exactly degrees $qa+r$, $0\le r<q$, by base $p$
expansion. This is the direct interleaving of
\S\ref{sec:mono139}, simultaneously for every polynomial summand on that
coordinate. In particular rounding errors need not be summed
over the stages.

Indeed, for cutoff fraction $\beta$, the discrepancy between
$q\lfloor H_0\beta\rfloor$ and $\lfloor qH_0\beta\rfloor$
is less than $q$. Thus by \eqref{eq:div139} the distance
after interleaving, normalized by $qH_0$, is at most
\[
 \frac{1}{H_0}+
 \frac{2q(d-1)+q-1}{qH_0}|S|
 \le \frac{1}{H_0}+\frac{2d}{T_0}K^2 e^{-\xi}.
\]
Normalizing by the actual ambient width instead changes the
bound by a factor at most $(1-1/H_0)^{-1}$ for $H_0>1$.
The estimate is independent of $v$, and taking $T_0$ to
infinity gives $2K^2\theta e^{-\xi}\le h$. The same estimate
holds after averaging. In particular, for $w$ such summands the
total is at most $wh=\epsilon$ in the limit.
\end{proof}

\begin{proposition}[A fixed relation and a common trial list]\label{prop:trial15}
Use the field model of \S\ref{sec:model186} with
$D=m^{10}$ in Proposition~\ref{prop:encode185} and with the
polynomial summands of Lemma~\ref{lem:lucas15}. Take the entries $I_b$ of
the first selection to be sums in $k$ independent positions
of the external values \eqref{eq:q186}, of individual position
coranks at most $\lambda=\rho(1+1/m)$ in the limit.
The comparisons for these summands can be made with the same coefficient
relation at every stage and without changing the stage zero
list. Suppose further that at stage zero each original
polynomial summand $L_\sigma\subset P$ satisfies
\[
 \limsup_{T_0\to\infty}
 \frac{h_{\rm abs}(L_\sigma)}{T_0\dim P}\le H,
 \qquad H=m^{143}(EX)^n .
\]
Then the trial and two-test height bounds of the first selection
hold in the limit with $V_b=I_b$.
\end{proposition}
\begin{proof}
Fix the points and prime, and compare the old and new widths
of one coordinate. Write $a=\lfloor H_0\rfloor$,
$b'=\lfloor p^vH_0\rfloor$ and $l=p^v$, so $b'=la+r$
with $0\le r<l$. Adjoin to each side the full coordinate of
the other side. On the resulting rectangle of indices send
the new coordinate, repeated $a$ times, to the old coordinate,
repeated $b'$ times, by
\[
  (li+j,t)\longmapsto(i,lt+j),
  \qquad 0\le i,t<a,\quad 0\le j<l .
\]
The remaining $ar$ indices on either side can be paired in
any order. This is a permutation over the integers. In the
first $la$ columns on the target side it implements exactly
the interleaving of Lemma~\ref{lem:lucas15} in each block
indexed by $t$. Replacing the old space in the remaining
columns by zero contributes at most $r/b'\le1/a$, which tends to
zero uniformly in $v$. Thus the same limiting bound holds on
the entire rectangle.

Take tensor products of these permutations over the coordinates,
using the same permutation for all occurrences of a coordinate
within a copy. For any finite set of stages adjoin all missing
coordinates as full factors and transform each displaced argument
against stage zero, leaving stage zero unchanged. This compares
each stage to the common original argument. No comparison between
two displaced stages is needed. The permutations may depend on
the prime. They preserve the extended relation because it is
a coefficient subspace tensored with the full internal space.
The same holds for the coefficient relation $\mathcal R_{D,q}$ of
Proposition~\ref{prop:encode185}, applying the permutation in
each of the $M$ copies. The matrices and their inverses are
integral, so the assertion holds also after reduction.

In \eqref{eq:flag181} the permutation fixes every test space
$V\otimes P$ and transports the image in \eqref{eq:generator185}.
Adjoining a full factor repeats every dimension in the test
by its dimension multiplier. Thus the normalized objective,
its largest maximizers and the external value for the original
selector size \eqref{eq:q186} are unchanged. We keep that
selector size throughout, since adjoining factors here is
only a comparison of already constructed values. In particular
the trial list is defined before choosing the prime.

For the height assertion divide heights at one position by
$T_0$ times the ambient dimension of one full summand.
Adjoining unrestricted coordinates preserves this normalization.
The original relation contributes zero in the limit by
\eqref{eq:small186}. By \eqref{eq:hrel145} and
\eqref{eq:height183} the external value therefore contributes at
most $W_0H$. Applying \eqref{eq:ind151} before passing to the
limit gives at most $k\lambda^{k-1}W_0H=UW_0H$ per trial.
There is no approximation error for the trial list itself.

The relation $\mathcal R_{D,q}$ has vanishing normalized height by
\eqref{eq:coeff185}, since $m$ is fixed in the inner limit.
Its argument contributes at most $MW_0H$ by direct sum additivity.
Adjoining a full or zero factor in the target does not change this
defect. The two intersections of \S\ref{sec:whole155} thus
contribute together at most $2MW_0H$ in the determinant estimate.
For large $m$, $W_0\le MW_0\le D^6=w$ by
Proposition~\ref{prop:model186}. This yields both required
bounds, since $LUW_0H\le2LwHU$. All height estimates concern
stage zero, with finitely many primes and embeddings at each
fixed width. For each fixed prime the determinant estimate
averages over the embeddings at that width before taking the
inner limit.
\end{proof}

\begin{corollary}[Height bounds for shortened directions]\label{cor:shorttrial15}
In Proposition~\ref{prop:trial15} replace the hypothesis on
the heights of the original summands by the following data.
Use the fixed field action of \S\ref{sec:short163}, with
$d=[F:\Q]$, $dr=n$, the shaped points and fixed functions
of \eqref{eq:box165}, and $1\le t_i=e^{\xi_i}\le E^n$,
$\log(E^n)\le m$. At each point use a direction $N_0\beta$
with $\beta$ integral, nonzero on $\mathcal T$ of
Proposition~\ref{prop:short163}, and
\[
 |\beta|_*\le m^{142/d}(EX)^{r-1}.
\]
Then the trial and test loss estimates of the first selection
hold uniformly for large $m$ and then large $X$, in the inner
limit. The comparisons of Lemma~\ref{lem:lucas15} hold
for the same data.
\end{corollary}
\begin{proof}
Write $y=N_0x$. The nodes are $\beta y$ with
$\|y\|_\infty\le KX$. Distinct columns give distinct nodes
by the condition on $\mathcal T$. Moreover
\[
 \frac{|\beta y|_*^d}{X^n}
 \le (nK)^d m^{142} E^{n-d}
\]
since $d(r-1)+d=n$. Thus the bound in
\eqref{eq:slot165} applies with exponent $142$.
Use the changes of basis of Proposition~\ref{prop:slots165}
on the internal polynomial spaces at stage zero. Each transformed
summand has normalized height with upper limit at most
\[
 C(EX)^n(1+\log m+\log E)
 \le 3Cm(EX)^n\le H
\]
for large $m$. Here $C$ is independent of $X$, the directions
and the tuple length. The estimate takes $T_0$ to infinity
first, so no uniform bound on the rate in $T_0$ is needed.

We check that the transformed heights bound the original
losses. Use the same change on all occurrences of any one
coordinate, including the coordinate of the value, and its tensor power on the
$M$ copies. Both coefficient relations are unchanged because
they are extended by the full internal space. In particular
their normalized heights still tend to zero. The external
values before reduction are exactly unchanged by the maximizer
argument of Proposition~\ref{prop:trial15}. Thus the trial
list itself, including its intersection, is unchanged.

For each test, the two intersecting spaces transform by the
same map. At every selected prime $p\ge m^{296}(EX)^n>C_F X^n$
the map and its inverse are integral by
Proposition~\ref{prop:slots165}. They transport the saturated
lattices and induce inverse maps modulo
$p^{\lceil\theta T_0\rceil}$, also at every extension used
in the average. Hence both the original and the reduced
intersection ranks are preserved. The determinant estimate
on the transformed data therefore bounds the original losses
by the calculation in Proposition~\ref{prop:trial15}.
After this estimate one can use the original monomial bases
for all displacement comparisons. Indeed the nodes are integral
with denominator one in Lemma~\ref{lem:lucas15}. No comparison
between two different height bases at different widths is
required.
\end{proof}

\begin{proposition}[Selection in the field model]\label{prop:fieldselect15}
Use the data of Theorem~\ref{thm:count187}, with $D=m^{10}$,
$D_*=E^n$, $\epsilon=1/D$, $R=\rho^{m-1}$ and $\rho>0$.
Take $\mathcal P_X=\mathcal G_X(D)$ and let $\mathcal Q_X$
consist of shaped points of level at most seven at this precision.
Use the external ideals $I^{[k]}(y;0)$. For all sufficiently
large $m$ and then sufficiently large $X$ the following hold.
\begin{enumerate}
\item Each finite tuple in $\mathcal P_X$ admits the shortening
of Corollary~\ref{cor:shorttrial15} with intersection corank
loss at most $C_r\epsilon U$ per entry. The shortened positions
have corank at most $\lambda=\rho(1+1/m)$.
\item The two inequalities of Hypothesis~\ref{hyp:select135}
hold for external tests represented in the common tensor product,
with
\[
 P=m^{1+c_0}D_*^{d_1},\quad \nu=PR,\quad
 \eta=\sigma R,\quad 1/m\le\sigma\le1,\qquad
 \delta=16\epsilon U ,
\]
where $c_0,d_1$ are as in \eqref{eq:expo187}.
\end{enumerate}
\end{proposition}
\begin{proof}
At fixed precision, Corollary~\ref{cor:common161} gives the
two lower bounds \eqref{eq:low149} uniformly over directions.
At level $a$ the minus test is therefore at most
$b_{-,D}+(a+1)\epsilon$. By \eqref{eq:rho186} and
\eqref{eq:rho187} the actual corank in each position is at most
$\rho+(a+2)\epsilon$. This is at most $\lambda$ for every
$a\le s+5$, with $s=20+12n$, once
$(s+8)m^{-10}\le\rho/m$.

For clarity, the line comparison used in the proof of
Theorem~\ref{thm:count187} applies also after partial replacement.
Fix the other entries at their current directions. At each width
take their intersection on the external space before adjoining
the polynomial factors. This is a representative of the required
test, since the intersection is finite and adjoining a full
factor repeats the defining linear equations in separate blocks.
It has height zero in the line variable, irrespective of the
heights of its coefficients over the number field. The same
argument applies to any fixed external test. As in
\S\ref{sec:pheight151}, the moving height per position is at most
$wK^2X^nt_i$ and the limiting specialization error at depth
$\lceil\theta T_0\rceil$ is at most
$2wK^2\theta/t_i\le\epsilon$. Auxiliary parameters may be
adjoined in any finite number. For every intermediate sum,
the unchanged positions occupy independent factors, so the
unreduced products in \eqref{eq:ind151} are exact for both
alternatives. Hence the $a+9$ version of
Theorem~\ref{thm:slide150} applies. Scalar substitution
$T\mapsto T/c$ for $c\ne0$ on every occurrence of the same
coordinate preserves the tests and the external values by
\eqref{eq:flag181}. This also verifies \eqref{eq:scalar163}.

Apply Corollary~\ref{cor:tuple163} with exponent $10$ in
\eqref{eq:pars163}, so $\nu_0=m^{142}(EX)^n$.
Then \eqref{eq:house163} gives the required house bound
since $142/d-142(r-1)/n=142/n>0$, with $d=[F:\Q]$.
Include the factor $N_0$ in the scalar change of
\S\ref{sec:jet165}. The final level is at most $2+5r$,
so the entry corank is at most $\lambda^k=(\lambda/k)U\le2U$.
The defect in \eqref{eq:tuple163} fits $L(2n+1)z$ for a list
of length $L$ after increasing $z$, if necessary, to
$\max\{z,C_r\epsilon U/(2n+1)\}$, still at most $36U/m^4$
for large $m$.

For replacement, start at the given direction of level at most
seven. If it already belongs to $\mathcal P_X$, keep it.
Otherwise draw the line to a nonzero direction in the open set
of Corollary~\ref{cor:common161} at the same shaped point.
All but finitely many parameters on this line give nonzero
directions in that set. Choose a finite set of such parameters
of size at least $\max(1,3\bar H/(h\theta))$, with
$\bar H=k^{-1}\sum_i K^2X^nt_i$. The line comparison gives
one of them with loss at most $(7+9)\epsilon U$. Membership
in $\mathcal P_X$ follows from the choice of the candidate
set itself. If the target directions must have integral
coordinates in a specified basis, use instead the successive
moves and defect of Corollary~\ref{cor:replace150}.

Finally apply \eqref{eq:tuple187} with
$\Lambda=\lfloor mP\rfloor+1$, which dominates $l_*$ for every
allowed $\sigma$. Its first term is at most $\nu$ since $m\ge e$,
and the second is at most $l_*\eta$ since $Cm^{-8}\le1/m$
eventually. This proves the count without the second residue
selection of Lemma~\ref{lem:placement15}.
\end{proof}

For these external ideals the two estimates thus use the same
family. Application to separately prescribed ideals still needs
a joint comparison such as the one following
Corollary~\ref{cor:count187}, together with replacement for
those ideals.

\section{Metric lattices, moving families and flags}\label{sec:grp46}

\sectionopening{In this section, we treat the moving families in the field model of Section~\ref{sec:grp45}. Subsection~\ref{sec:ultra188} constructs a complete metric lattice with a height $H$ and averaged arithmetic reductions satisfying \eqref{eq:arith188}. With these, Subsection~\ref{sec:windows189} verifies the hypotheses for both prime intervals (Theorem~\ref{thm:windows189}), and Subsection~\ref{sec:point190} chooses an index zero point of controlled height (Proposition~\ref{prop:point190}). Subsection~\ref{sec:first191} combines them into a common approximation and reduces the remaining comparison to the conditions \eqref{eq:Hprime191}--\eqref{eq:Cprime191} (Theorem~\ref{thm:first191}, Proposition~\ref{prop:conditional191}). Subsections~\ref{sec:exact192} and~\ref{sec:one193} compare the flags $Z_u$ with their reductions (Theorem~\ref{thm:exact192}, Lemmas~\ref{lem:one193} and~\ref{lem:shift193}), and Subsection~\ref{sec:fixed194} applies this comparison with the original summands (Theorem~\ref{thm:fixed194}).}

\subsection{A complete metric lattice and its arithmetic reductions}
\label{sec:ultra188}

\sectionopening{In this subsection, we construct the reductions needed in Subsection~\ref{sec:weigh146} for the model of Subsection~\ref{sec:model186}: a complete metric lattice with a height $H$ (Lemma~\ref{lem:metric188}) and averaged arithmetic reductions satisfying \eqref{eq:arith188} (Proposition~\ref{prop:arith188}). Since we use the lattice argument of Subsection~\ref{sec:shift147} directly, the arithmetic reductions need not be realized as maps of regular rings.}

Write $N=(e_0 q)^k$, which depends on
$T_0$. Consider families $V=(V_{T_0})$
of subspaces of $\overline{\Q}^N$.
Use the $\mathcal U_0$-limits of
normalized rank, directed excess and
distance and identify families at
distance zero. The resulting space
$\mathcal L_0$ is a metric lattice
with componentwise sum and intersection.
Indeed these operations are contractions
in each argument, and all the finite
lattice identities, the rank formula
and the metric inequalities in
\S\ref{sec:neutral132} pass to the
limit. The order can equivalently
be tested by $\partial(V,W)=0$,
since this is $\Delta(V,V\cap W)=0$.

On $\mathcal L_0$ put
\begin{equation}\label{eq:height188}
 H(V)=\inf_{W\sim V}\lim_{\mathcal U_0}
          \frac{h_{\rm abs}(W_{T_0})}{NT_0},
\end{equation}
where $\sim$ denotes distance zero
and the limit is in $[0,\infty]$.
Use the same normalization by the target dimension
for other ranks. By
\S\ref{sec:valuation142} a finite basis
can be defined over a number field and
the height is independent of that choice.

\begin{lemma}\label{lem:metric188}
The lattice is complete, the infimum
in \eqref{eq:height188} is attained
and $H$ is lower semicontinuous and
submodular. In particular the zero set
$\mathcal K_0$ is a closed sublattice
containing zero and the full space.
\end{lemma}
\begin{proof}
For a Cauchy sequence pass to a
subsequence $V^j$, $j\ge1$, with
$\Delta(V^i,V^j)<2^{-i}$ for $j>i$.
Choose representatives, and if the
lower limit of the heights is finite
choose the subsequence first so the
heights tend to that lower limit
$B$, using representatives whose
height limits are at most
$H(V^j)+1/j$. For each $b$ require
$T_0\ge b$, the distance inequalities
for all $1\le i<j\le b$ on the
representatives, and, when the height
condition is used, each of their first
$b$ normalized heights to be at most
$H(V^j)+2/j$. These requirements give
decreasing sets in $\mathcal U_0$.
Denote these sets by $E_b$. At $T_0$ take the representative
with index
\[
 b(T_0)=\max\big(\{b:T_0\in E_b\}\cup\{0\}\big),
\]
using the zero subspace at index zero. Then
$b(T_0)\to\infty$ along $\mathcal U_0$. The resulting
family has distance $\le2^{-i}$ to
$V^i$ for each $i$, and normalized
height limit $\le B$ when required.
This proves completeness and lower
semicontinuity, since a Cauchy sequence
with a convergent subsequence has
the same limit.

Apply the construction
also to the constant sequence of
classes $V$ with the chosen improving
representatives to get attainment if
$H(V)<\infty$. Infinite infima are
automatic. For finite heights use
attaining representatives for two
arguments and Proposition~\ref{prop:det142}
for their sums and intersections,
then take the limit and the infima
on the left. This proves submodularity.
The remaining claims follow by
nonnegativity.
\end{proof}

In what follows use the closed
sublattice $\mathcal L$ obtained
by closing the finite-height elements
of $\mathcal L_0$, and put
$\mathcal K=\mathcal K_0$. The closure
is a sublattice by contraction and
submodularity. All the values in
\eqref{eq:sum186} belong to $\mathcal L$
by \eqref{eq:height186}. In this setting
use the everywhere finite function
$\tau$ in \eqref{eq:height132} for
Lemma~\ref{lem:neutral132}. The proof of that
lemma uses only completeness, the
stated height properties and the rank
identities, and yields a member of
$\mathcal K$.

\subsubsection{Averaging over extensions}
Fix $\mathfrak p=(p,\iota)$ with
$\iota:F\hookrightarrow\Q_p$ and a
weight $w=\theta e^x\log p>0$.
Use arithmetic depth
\begin{equation}\label{eq:depth188}
       b=\lceil d\theta e^x T_0\rceil ,
                     \qquad d=[F:\Q].
\end{equation}
For each finite collection of families
and each $T_0$ use one common number
field $L\supseteq F$ of definition and
average the normalized lengths at
depth $b$ over all $[L:F]$ embeddings
$\tau:L\to\overline{\Q}_p$ extending
$\iota$. At a given $\tau$ reduce
each subspace by saturated reduction
as in \S\ref{sec:valuation142}, then
form any sums and intersections of
the reductions. Normalize over the
coefficient ring by its length and
in the ambient space by $N$. Denote
the reduction by $s$, using for its
rank expressions the $\mathcal U_0$-limit
of the averaged lengths.

\begin{proposition}\label{prop:arith188}
These rank expressions are independent
of the chosen fields and representatives.
The reduction preserves order and
rank, contracts directed excess and
symmetric distance, and for distinct
pairs $\mathfrak p$ satisfies
\begin{equation}\label{eq:arith188}
   \sum_s w_s L_s(U,V)\le
      H(U)+H(V)-H(U+V)-H(U\cap V)
\end{equation}
on finite-height pairs. Each sum on
the left is finite. The weights can
vary with the pair.
\end{proposition}
\begin{proof}
For an extension of fields and a
chosen extension of the embedding,
the identity-minor bases for saturated
reduction still apply. The lengths
of images of matrices, after normalization
by the coefficient length, are also
unchanged. Indeed diagonalize over
the valuation ring using lifts of the
entries. The contribution of a diagonal
entry with $p$-normalized value $v$
is $(1-v/b)^+$, unchanged under extension.
The kernels have the same generators
after extension, in the sense of
taking their spans over the larger
quotient ring. For a diagonal entry
of value $v<b$ its kernel is generated
by $p^b$ divided by that entry, and
for $v\ge b$ it is the full space.
Zero entries use the full kernel as
well. Thus sums and intersections
commute with extension.

For matrices $G,J$ the two formulas are
\[
 \begin{aligned}
 \operatorname{im}G+\operatorname{im}J&=\operatorname{im}[G\ J],\\
 \operatorname{im}G\cap\operatorname{im}J&=
 \{Gx:(x,y)\in\ker[G\ {-J}]\}.
 \end{aligned}
\]
Every embedding extends equally often
by separability. Passing to a common
field proves independence.

At each embedding rank and inclusion
are preserved on the original subspaces,
and the reduced intersection contains
the reduction of the intersection.
This gives contraction for both excess
and distance, so the reduction factors
through the classes of $\mathcal L_0$.
For expressions formed after reduction
use contraction in each argument over
the finite-length rings, obtained
by the same quotient injections as
over a field. This gives independence
of representatives and preserves all
the metric lattice identities used in
\S\ref{sec:weigh146}.

Finally use attaining representatives
in \eqref{eq:height188}. For each
$T_0$ apply \eqref{eq:det142} with the
indicated embeddings and depths. Distinct
pairs give disjoint sets of extensions,
including when their rational primes
coincide. Dividing by $NT_0$, the
coefficient of the mean normalized
loss for one pair is
\[
            \frac{b\log p}{d T_0}
                               \ge\theta e^x\log p .
\]
Use nonnegativity of the losses,
take the ultralimit and bound the
negative height terms by their
infima to get \eqref{eq:arith188}.
\end{proof}

It follows that the comparison of
Lemma~\ref{lem:weigh146} and the
fixed tuple estimate of
Lemma~\ref{lem:stack146} hold here
with $E_*=1$. For each comparison
the same reductions are used on all
the entries, even when some of them
depend on $Y$. Only after the inner
limit defining their ranks do we
take the limit in $Y$.

\subsubsection{A one-sided comparison by finite reductions}
Fix a nonempty finite set of reductions as above at distinct
pairs, of total weight $M=\sum_s w_s$. Let $P_1,\ldots,P_l$
belong to $\mathcal L_0$. For each $s$ let $V_{si}$ be field
model values in the same ambient space, allowing the list to
depend on $s$. Put $b(P)=1-r(\bigcap_i P_i)$ and define
\[
 d_i=\inf_Q\left\{
  \partial(Q,P_i)+\frac{H(Q)}M+
          \frac1M\sum_s w_s\partial(sV_{si},sQ)\right\},
 \qquad Q\in\mathcal L_0 .
\]
Then the infima are attained and
\[
             b(P)\le\frac1M\sum_s w_s b(V_s)+\sum_i d_i .
\]
In particular the choice $Q=P_i$ suffices if the prescribed
heights are small compared with the total weight and the
displayed directed errors are small.

To see attainment fix representatives of the data and at each
$T_0$ minimize the same objective up to $1/T_0$ over algebraic
subspaces, replacing $H$ by the normalized absolute height
and each reduced excess by its embedding average. All terms
are nonnegative and the zero space gives defect at most one.
The chosen family has finite limiting normalized height.
Its class has defect at most the ultralimit of the finite infima
by \eqref{eq:height188} and Proposition~\ref{prop:arith188}.
Conversely compare the finite infima with an attaining
representative of any finite-height competitor furnished by
Lemma~\ref{lem:metric188}. Taking the ultralimit proves equality.
This reasoning uses a fixed finite set of reductions throughout
the inner limit. It also proves attainment in \eqref{eq:height132}
by omitting the reduced terms, taking height coefficient one
and using symmetric distance.

For the estimate take minimizers $Q_i$ and write
$A_j=\bigcap_{i\le j}Q_i$. The loss
$E_s(Q)=b(Q)-b(sQ)$ is nonnegative. Apply the recurrence of
Lemma~\ref{lem:stack146} and retain the negative terms in
\eqref{eq:arith188}. Telescoping gives
\[
 \sum_s w_s E_s(Q)
 \le \sum_{i=1}^l H(Q_i)-H(A_l)
                  -\sum_{j=2}^l H(A_{j-1}+Q_j)
 \le \sum_{i=1}^l H(Q_i).
\]
On the other hand
\[
 b(P)\le b(Q)+\sum_i\partial(Q_i,P_i),\qquad
 b(sQ)\le b(sV_s)+\sum_i\partial(sV_{si},sQ_i).
\]
Indeed each replacement contributes at most the excess of the old
entry over the new one, by contracting against the unchanged
intersection. Since $b(sV_s)\le b(V_s)$, averaging proves
the assertion. In particular only the loss $E_s(Q)$ on the
approximating $Q$ enters. No height of the comparing lists occurs.

For the count after Corollary~\ref{cor:count187}, suppose the
prescribed ideals on each required list admit representatives
$P_i$ here preserving their joint corank. If each comparing list
is drawn from the indicated field family and
$\sum_i d_i\le l\eta$, the required one-sided comparison
follows by choosing a list with at least the mean corank.
The common realization of the prescribed list and the bound on
the defects are additional hypotheses. The reductions themselves
do not supply them.
\subsection{Both prime intervals for the field values}
\label{sec:windows189}

\sectionopening{In this subsection, we verify, for the field values $I^{[k]}$ of Subsection~\ref{sec:model186}, Hypothesis~\ref{hyp:select135} and the bounds for both prime intervals in \eqref{eq:first147} and \eqref{eq:second147} (Theorem~\ref{thm:windows189}). The proof uses the reductions of Subsection~\ref{sec:ultra188}, the count of Corollary~\ref{cor:count187} and the local comparison of Theorem~\ref{thm:loc156}.}

Use \eqref{eq:select187} and the
tensor scales there. Keep $K\ge1$
large enough for the estimates used in
Theorem~\ref{thm:count187}. Let $M,M_2$
be two additional precisions, each
$\ge m^2$. Choose
\begin{equation}\label{eq:theta189}
 \begin{gathered}
 0<\kappa\le\min\big\{1/2,1/(16dK),
                                  1/(4dK^2+2)\big\},\\
   \theta_1=\kappa M^{-7},\qquad
   \omega_1=1/2,\qquad
   \theta_2=\omega_2=\kappa M_2^{-7}.
 \end{gathered}
\end{equation}
Let $\mathcal P_X$ consist of shaped
points with nonzero integral directions
of level $2$ at both $m^{10}$ and $M$,
and $\mathcal Q_X$ of shaped points
of level $7$ at $M$ with nonzero integral
directions. Take
$I_X(y;\xi)=I^{[k]}(y;\xi)$, with
$I_X(y)=I_X(y;0)$. In this subsection
$U,\lambda$ are as in
\eqref{eq:parameter179}.

\begin{theorem}\label{thm:windows189}
For all sufficiently large $m$ and
then sufficiently large $X$, the
following hold using \S\ref{sec:ultra188}.
\begin{enumerate}
\item Hypothesis~\ref{hyp:select135}
holds with
\[
       \delta=n(19+5n)U/M .
\]
The test space in \eqref{eq:replace135}
may be any element of $\mathcal L$.
\item The comparisons for the positive
indices in \eqref{eq:first147} hold
with $\delta'=7U/M$ for all sufficiently
large $Y$ for each fixed tuple.
For index zero any family
$B_Y=I(y_Y)$ will work if $y_Y$ is of
level $7$ at $M$ with nonzero integral
direction and shaped simultaneously
at every $Z$ with $e^{-1/2}Y\le Z^n\le Y$.
\item For every fixed $y\in\mathcal P_X$
and integer $l\ge0$, the bound
\eqref{eq:second147} holds with
$z=3U/M_2$, even with the upper
limit in $Y$ of the maximum over the
interval in place of the limit of the
weighted mean.
\end{enumerate}
In fact one may take $\delta'=43U/(8M)$ and $z=2U/M_2$.
Write $W(D)$ for the actual number of summands used at
precision $D$, and $W_0$ for the original number in
\eqref{eq:generator185}. These improved bounds also hold for
any fixed positive parameters satisfying
\[
 \theta_1\le\frac{\kappa}{MW(M)},\quad \omega_1=1/2,\qquad
 \theta_2\le\frac{\kappa}{M_2W(M_2)},\quad
 \omega_2\le\frac{\kappa}{M_2W_0}.
\]
\end{theorem}
\begin{proof}
\proofstep{Selection and replacement}
For the first assertion the tuple
count follows from Corollary~\ref{cor:count187}.
By Corollary~\ref{cor:common161} we
can intersect the two nonempty sets
open on lines giving the simultaneous
levels and exclude zero. Integer
coordinates in an integral basis
give points of $\mathcal P_X$.
For the replacement use the line
comparison at $M$, as verified in
the first part of the proof of
Theorem~\ref{thm:count187}. The same
proof applies with the given test
because it is represented in the
external tensor product and remains
constant on the line.
Condition \eqref{eq:lambda150}
holds for $s=7+5n$ since
$(s+8)/M\le\rho/m$ for large $m$.
Corollary~\ref{cor:replace150} proves
the stated bound.

\proofstep{The first interval}
For the first interval apply
Theorem~\ref{thm:loc156}. We check its
data explicitly. At precision $M$
the approximation relations have
at most $M^6$ summands, distance at most
$1/(2M)$ to the prescribed values
and normalized coefficient height
tending to zero. The two points may use independent
internal coordinates since the prescribed values are external.
The two tests are common to all
positions by Proposition~\ref{prop:model186}
and satisfy \eqref{eq:low156} at
both points for sufficiently large
$X$ by Corollary~\ref{cor:common161}.
The level $7$ bound gives coranks at
most $\rho+9/M\le\lambda$ by
\eqref{eq:rho186}--\eqref{eq:rho187}.
At $x=\log(X^n)$ the depth
\eqref{eq:depth188} agrees with
\eqref{eq:depth156}, and the averages there
are exactly the ones we use. The
mixed comparisons hold by
\eqref{eq:mixed179} at each embedding,
using the actual coranks at finite
$T_0$ and taking limits. This proves
the assertion separately for each
member of the fixed tuple. For index
zero use $p X^n\in[e^{-1/2}Y,Y]$.

For the refined first bound take $h=1/(MW(M))$ in the
proof of Theorem~\ref{thm:loc156}. Choose the function tolerance
$h/8$ and note that $(b-1)/H\le dK\theta_1\le h/16$
for each summand of width $H$ at depth $b$. Thus the total
excess of the arguments is at most $5W(M)h/32=5/(32M)$ in the inner
limit. The old loss is at most $1/(32M)$ for all sufficiently
large primes at fixed positive $\theta_1$. The level argument
is unchanged. The two image approximations together contribute
at most $1/M$ by \eqref{eq:uniform184}. Hence the coefficient
in the single-position estimate is $4+2/32+10/32+1=43/8$.

\proofstep{The second interval}
For the second interval fix $y,l$
as in the statement. Use one position
with scale $t_i$, and in
\eqref{eq:sum186} use the shifts
\[
       \xi_0=-l,\qquad \xi_1=-l+\log p,
                              \qquad \xi_2=\log Y.
\]
At precision $M_2$ denote the prescribed
values by $A_j$, the original subspaces by
$X_j$ and their relation images by
$V_j$ for $j=0,1,2$. Use the normalized
ranks and distances in the inner
ultralimit, and the weighted arithmetic
convention \eqref{eq:depth188} for
$s$. Write $W$ for the number of summands,
at most $M_2^6$.

At all sufficiently large primes
the roots are integral at $\iota$
and lie in $\mathbb Z_p$, since
the direction is integral over the
fixed field and the columns have
denominators dividing $N_0$. The two
widths for $X_0,X_1$ have ratio $p$.
By Corollary~\ref{cor:width139}
or the exchange permutation in
Proposition~\ref{prop:swap178},
the two reduced subspaces, after common
internal changes, have distance at most
$2dK^2W\theta_2$. Indeed the number
of nodes divided by $t_i u_0 D(g)$
is at most $K^2$, and the arithmetic
depth divided by $T_0$ tends to
$d\theta_2 e^{-l}$. The permutation
uses the monomial bases and can be
made over the field preserving both
prescribed values and the relation. We
may apply it on the second subspace by
taking the inverse.

The limiting test sums are identical
by Proposition~\ref{prop:model186}.
Apply \eqref{eq:whole155} to the
finite subspaces at each extension
of $\iota$, then take the means and
the inner limit. The loss term on
$X_0$ is $o_{p\to\infty}(1)$ by
\eqref{eq:mean155} and \eqref{eq:Ht143}
since this point and its shift are
fixed.
The loss is $O(1/\log p)$ uniformly over $\iota$.
Combined with the two distances to
the relation images, this gives
\[
       \Delta(s A_0,s A_1)
            \le 1/M_2+4dK^2W\theta_2+o(1).
\]
Here the internal changes are harmless
because we undo them on the external
targets.

Next
$0\le \xi_2-\xi_1\le\omega_2$.
Use the compact-interval modulus of Proposition~\ref{prop:model186}
directly on the external values. For each fixed $Y,p$ take
a compact interval containing both shifts, including the fixed
offset $\log t_i$. Its finite-width error tends to zero before
$Y$ varies, and the surviving coefficient $2W_0$ is independent
of the interval. Consequently
\[
 \Delta(s A_1,s A_2)\le\Delta(A_1,A_2)\le 2W_0\omega_2 .
\]
This step requires no interpolation error. Summing gives
\[
 \Delta(sA_0,sA_2)\le 1/M_2+4dK^2W\theta_2+2W_0\omega_2+o(1)
 \le 2/M_2+o(1)
\]
by the choice of $\kappa$. The original parameters are included
since $W_0\le W(D)\le D^6$ at the precisions in use.

The coranks of the prescribed values equal
their unshifted values by
\eqref{eq:rho186}, at most $\lambda$
by the level at $M$. Use
\eqref{eq:mixed179} at each extension
before taking the inner limit, then
let $Y$ tend to infinity. The error
tends to zero uniformly in the
interval because its least prime
tends to infinity at every fixed $l$.
All choices of $X$ in the proof were
made independently of $l$.
\end{proof}

At the upper endpoints of the refined parameter ranges,
\eqref{eq:weight146} and Proposition~\ref{prop:encode185} give
\[
 a_1\gg\frac1{M^3\log(2M)},\qquad
 a_2\gg\frac1{M_2^4\log(2M_2)}
\]
with constants depending on the fixed data. Here $a_i$ denotes
the limiting weight of interval $i$, with $E_*=1$.

The first interval gives the direction needed for the
one-sided comparison of the preceding subsection. In fact
its comparing lists $V_s$ may consist of level $7$ points
from $\mathcal Q_{Z_{\mathfrak p}}$. First use
$b(sV_s)\le b(V_s)$, then apply \eqref{eq:replace135} to
the unreduced list one entry at a time as in
Lemma~\ref{lem:select135}. This gives a list $z_s$ from
$\mathcal P_{Z_{\mathfrak p}}$ with
\[
 b(sV_s)\le b_F(z_s)+l\delta .
\]
The scales may vary with $s$ because the bound on $b_F$
after Corollary~\ref{cor:count187} holds at every sufficiently
large scale. Thus for a prescribed list of length $l\le t$
realized as in the preceding subsection it suffices that
$\sum_i d_i+l\delta\le l\eta$. For example take
$M\ge 2n(19+5n)U/\eta$ in addition to $M\ge m^2$ and
require $\sum_i d_i\le l\eta/2$. This argument avoids
replacement against intersections formed after reduction.
Neither interval supplies the required realization or defect
bound for independently prescribed ideals.
\subsection{A first moving family of controlled height}
\label{sec:point190}

\sectionopening{In this subsection, we choose the index zero point of \eqref{eq:first147} with a suitable height (Proposition~\ref{prop:point190}), as required in Theorem~\ref{thm:windows189}. In the explicit model we use a short direction, without moving against any other test space. Unlike the shortening in Subsection~\ref{sec:short163}, this choice must meet a prescribed small level.}

Keep the parameters of
\S\ref{sec:windows189}. Write
$X_Y=Y^{1/n}$ and take the stable point
$g_{Y,\infty}=X_Y^{-1}I_n,\ g_{Y,f}=I_n$.
For all sufficiently large $Y$ use
the common finite period $N_0$ of the
functions $\phi$, enlarging $K$ as before for
\eqref{eq:box165}.

\begin{proposition}\label{prop:point190}
Fix a finite set $\mathcal D$ of precisions $D\ge m^2$ containing
$M$. Put
\[
 L=1+\sum_{D\in\mathcal D}D^2W(D)^2,\qquad
 A=1+\frac{r-1}{r}\log L .
\]
For sufficiently large $Y$ one can choose $r$ linearly independent
integral directions $\alpha_Y=N_0\beta_Y$, each of level $2$
simultaneously at every precision in $\mathcal D$, with
\begin{align}
 |\beta_Y|_*&\le C (LY)^{(r-1)/n},
                                    \label{eq:short190}\\
 \beta_Y z&\ne0\quad
 (0<\|z\|_\infty\le4KX_Y,\ z\in\mathbb Z^n).
                                    \label{eq:sep190}
\end{align}
Each $y_Y=(g_Y,\alpha_Y)$ is shaped throughout $Y/2\le Z^n\le Y$.
For every real $\xi$ we have
\begin{equation}\label{eq:height190}
 H(I^{[k]}(y_Y;\xi))\le C' m^2 R_m\,e^\xi Y A .
\end{equation}
The constants depend only on the fixed model and $\rho$.
The threshold for $Y$ may depend on $m,\mathcal D$.
For $\mathcal D=\{M\}$, Proposition~\ref{prop:encode185} gives
$L\ll M^6\log^2(2M)$. Even for $\mathcal D=\{M,m^{10}\}$,
$A\ll1+\log M$ since $m^2\le M$. Thus in either case
$B_Y=I^{[k]}(y_Y;0)$ has height $\ll m^2R_m Y(1+\log M)$.
\end{proposition}
\begin{proof}
\proofstep{Choice of the direction}
The density of $g_Y$ is $Y$ and $X_Y\le 2^{1/n}Z$ throughout
the stated interval, giving the shape as in
Corollary~\ref{cor:origin161}. In the fixed integral basis of
directions for $g_Y$ let $\mathcal G_j$ be given by
\[
 q_{\pm,D}\le b_{\pm,D}+\frac{1+j/r}{2D}
 \qquad(D\in\mathcal D,\ 0\le j\le r),
\]
where both signs are imposed at each $D$ for the indicated $j$.
The sets are homogeneous by the common polynomial substitution of
\S\ref{sec:short163}. For each $D$ Corollary~\ref{cor:common161}
with smaller tolerance gives a nonempty set open on lines
satisfying the initial bounds. Two such sets intersect since the
line joining distinct points meets each set outside a finite
exceptional set of parameters. A common point already suffices
if the points coincide. Induction gives $\mathcal G_0\ne\varnothing$.

On any affine line starting in $\mathcal G_j$ with $j<r$, failure
of $\mathcal G_{j+1}$ forces some test to increase by at least
$1/(2rD)$. At a fixed precision $D$ and sign, use
Theorem~\ref{thm:jet149} with $\eta_D=1/(4rD)$ at width multiplier
one. Every finite list of failures for that test and the starting
point have simultaneous finite representatives with jumps at least
$\eta_D$, by finite intersection in the defining ultrafilter.
Distinct parameters have unit differences over the field.
Writing $D_{\rm jet}$ for the degree sum in that theorem, we have
\[
 S\le C_1 W(D)/T_0,\qquad D_{\rm jet}\le C_1 W(D)Y T_0 .
\]
The first follows by counting nodes
in \eqref{eq:box165} and dividing by
width $\lfloor u_0 Y T_0\rfloor$.
The second follows by summing the
multiplicities $\lfloor T_0\phi(g_Y x)\rfloor$.
These bounds include all copies in
the interpolation construction.

Thus the number of exceptional parameters, summed over both
signs and all precisions, is at most
\[
 \sum_{D\in\mathcal D}4 C_1^2 W(D)^2Y/\eta_D^2\ll LY,
\]
since the estimate holds for every finite subset.
There are $O(Y)$ further hyperplanes in \eqref{eq:sep190}.
Each is proper since a nonzero column represents a nonzero
vector in $F^r$ and some coordinate functional detects it.
Theorem~\ref{thm:choose162} with $\nu=\lceil C_2 LY\rceil$
for sufficiently large $C_2$ now gives the independent choices
in \eqref{eq:short190}--\eqref{eq:sep190}. Multiplication by
$N_0$ preserves the tests. At $j=r$ the sum of the two excesses
is at most $2/D$ at each precision, giving the stated level.

\proofstep{The height}
Now estimate the height using the
original $W_0$ summands in
\eqref{eq:generator185}. In a summand at
scale $t_i$, the nodes $z_x=\beta_Y(N_0x)$
are distinct by \eqref{eq:sep190} and
satisfy
\[
          |z_x|_*^d/Y\le
              C_3 L^{(r-1)/r},\qquad
                       Y\psi(x)\le K^2 .
\]
This follows from \eqref{eq:box165},
\eqref{eq:short190} and $dr=n$.
Apply Theorem~\ref{thm:jet165} with
size parameter $Y$ and width
$e^\xi t_i u_0 Y T_0$. For fixed $\xi$ the normalized orders
$\psi(x)=\phi(g_Yx)/(u_0Y)$ are unchanged and
$u_0Y\sum_x\psi(x)\ll Y$ by the cube count.
Thus as in \eqref{eq:slot165} we get a bound $C_4 e^\xi t_i YA$
for the upper limit of the transformed
subspace height divided by the dimension
of one full summand and by $T_0$, summing
over the \emph{fixed} number $W_0$
of summands. The same bound holds for
the transformed image by \eqref{eq:hrel145}
and \eqref{eq:small186}.

Every invertible change on $P$ in
\eqref{eq:generator185} fixes the
external values, since it transports
$I$ while preserving every $V\otimes P$
in \eqref{eq:flag181}. Thus
Theorem~\ref{thm:height183} after the
change gives
\[
  \limsup_{T_0\to\infty}
       \frac{h_{\rm abs}(A_{T_0}(y_Y;\xi+\log t_i))}
                     {e_0q T_0}
                          \le C_4 e^\xi t_i YA.
\]
By \eqref{eq:low149} at tolerance $1/M$ we have
$q_{+,M}\ge b_{+,M}-1/M$, while membership in $\mathcal G_r$
gives $q_{-,M}\le b_{-,M}+1/M$. Thus \eqref{eq:rho186} and
\eqref{eq:rho187} bound every limiting corank by
$\rho+2/M\le\lambda$ for $m\ge2/\rho$. Use \eqref{eq:ind151}
at finite $T_0$ with the individual
coranks and take the inner limit.
Since $\sum_i t_i=m(m-1)/2$ and $\lambda^{k-1}\le e R_m/\rho$,
\[
 H(I^{[k]}(y_Y;\xi))\le C_4 e^\xi YA\lambda^{k-1}\sum_i t_i
 \le C' m^2 R_m\,e^\xi YA,
\]
which is \eqref{eq:height190}.
All these estimates hold for each
fixed $Y,\xi$ before any outer limit. The direction is independent
of $\xi$ by Proposition~\ref{prop:model186}. No uniform rate of
convergence in $\xi$ is needed.
\end{proof}

Since $e^{-1/2}>1/2$, the choice $\mathcal D=\{M,m^{10}\}$
puts the same $y_Y$ in $\mathcal P_Z$ throughout the first
interval of Theorem~\ref{thm:windows189}. The singleton choice
already suffices for its index zero requirement. The
height bound \eqref{eq:height190}
is logarithmic in the precision used
to select the direction. It is
important here that the height of
the prescribed value was bounded through
\eqref{eq:generator185}. A bound obtained
by summing over every summand of the
interpolation relation would also
grow with its number of copies.
\subsection{A common approximation and a quantitative remaining condition}
\label{sec:first191}

\sectionopening{In this subsection, we extract a consequence of the first prime interval alone: a finite list of points whose intersection $Z(0)$ approximates every family $B_Y$ as in Proposition~\ref{prop:point190} (Theorem~\ref{thm:first191}). We give the version with the improved bound on the number of summands, and we reduce the remaining comparison to the conditions \eqref{eq:Hprime191}--\eqref{eq:Cprime191} (Proposition~\ref{prop:conditional191}).}

Replace the
precisions in \eqref{eq:theta189}
only in the powers governing the
intervals, using
\begin{equation}\label{eq:speed191}
      \theta_1=\kappa M^{-4},\quad
      \omega_1=1/2,\qquad
      \theta_2=\omega_2=\kappa M_2^{-4}.
\end{equation}
These choices satisfy Theorem~\ref{thm:windows189} since
$W(D)\le D^3$ for large $D$ by Proposition~\ref{prop:encode185}.
For the first comparison we also allow
\[
       \theta_1=\frac{\kappa}{MW(M)},\qquad \omega_1=1/2 .
\]
In either case fix the first interval before setting the
second precision. Take $\delta'=43U/(8M)$ and retain the larger
coefficient $7$ when estimating the margin below.

Use \eqref{eq:select187}, abbreviate
$R=R_m$, and put
\[
        M=C mP/\sigma^2,\qquad
            C_\rho=e/\rho,\qquad
            C_1=n(19+5n)+7.
\]
Take $C\ge\max(1,2 C_1 C_\rho,3C_\rho)$,
so $M\ge m^2$ for large $m$ and
\begin{equation}\label{eq:slack191}
     (\nu+\eta)(\delta+\delta')
            \le 2PR C_1 C_\rho mR/M\le\eta^2 .
\end{equation}
Write $a_i=\theta_i(1-e^{-\omega_i})$
for the limiting weights. Let
$H_0\ge1$ dominate the constant in the zero shift bound
$H(B_Y)\le H_0m^2RY(1+\log M)$ of
Proposition~\ref{prop:point190} for both $\{M\}$ and $\{M,m^{10}\}$.
For larger precision sets we require this same height bound in
the limiting sense stated below. Set
\begin{equation}\label{eq:J191}
           J_1=\left\lceil
       \frac{H_0 m^2(1+\log M)}{\sigma a_1}
                          \right\rceil,\qquad
                    M_2=J_1 M .
\end{equation}

\begin{theorem}\label{thm:first191}
In the model of \S\ref{sec:model186}
with $\rho>0$, for all sufficiently
large $m=2^j$ there is a finite list
$\mathcal F$ of at most
$J_1\lfloor\nu/\eta\rfloor$ points of
the classes $\mathcal P_X$ of
\S\ref{sec:windows189}, at possibly
different scales $X$. Write
\[
           Z(t)=\bigcap_{y\in\mathcal F} I^{[k]}(y;t)
\]
with full space for the empty list.
Then
\begin{align}
   1-r(Z(t))&=1-r(Z(0))\le J_1(2\nu+\eta),
                                        \label{eq:rank191}\\
   H(Z(t))&\le C_{\mathcal F}e^t,\qquad
                                C_{\mathcal F}<\infty,\label{eq:dec191}\\
   \limsup_{Y\to\infty}\partial(Z(0),B_Y)
                                &\le4\eta . \label{eq:first191}
\end{align}
In fact, with $c_1$ as in Theorem~\ref{thm:count187}, put
\[
 A_m=e\,m^{c_1}D_j^{r-1},\qquad N=\lceil4A_m/\sigma\rceil .
\]
One may take at most $J_1(N-1)$ points, replace $J_1(2\nu+\eta)$
by $J_1N\eta/2$ and replace $4\eta$ by $7\eta/4$.
The same list works for every family meeting the index zero
condition of Theorem~\ref{thm:windows189} with
$\limsup H(B_Y)/Y\le H_0m^2 R(1+\log M)$.
\end{theorem}
\begin{proof}
We use the first failure argument of Lemma~\ref{lem:select135}
with a shorter range of lengths. Uniformly for $1/m\le\sigma\le1$,
\[
 \frac{N\sigma}{P}\le\frac{4A_m+1}{P}=o(1),
 \qquad N(\delta+\delta')\le \frac{N\sigma}{P}\eta
                         \le\eta/4
\]
for large $m$, by \eqref{eq:expo187}, \eqref{eq:select187}
and \eqref{eq:slack191}. In particular $N\le\lfloor\nu/\eta\rfloor$.
As in the proof following Corollary~\ref{cor:count187}, apply
\eqref{eq:tuple187} with the smaller exponent, $D_*=D_j\le S^{n^2}$
and $\Lambda=\lceil4mA_m\rceil$. Every nonempty list of length at
most $N$ in $\mathcal P_X$ then has corank at most
$R(A_m+C'Nm^{-8})<N\eta/2$ for all sufficiently large $X$,
since $A_m\le N\sigma/4$ and $C'm^{-8}<\sigma/4$.

Let $l+1$ be the first length at which corank at least
$(l+1)\eta/2$ cannot be attained at arbitrarily large scales
in $\mathcal P_X$. The empty tuple qualifies at length zero,
so $0\le l<N$. At every sufficiently large new scale, any
$(l+1)$-tuple in $\mathcal Q_Z$ has corank at most
$(l+1)(\eta/2+\delta)$ by the successive replacements of
Lemma~\ref{lem:select135} and Theorem~\ref{thm:windows189}.
Select $J_1$ qualifying old tuples of length $l$ with centers
$\log(X^n)$ separated by at least one, all beyond the old
thresholds. This is possible by unboundedness, also for $l=0$.
Concatenate them to form $\mathcal F$ before choosing any
moving family.
By the old corank bound, \eqref{eq:meet132}
and Proposition~\ref{prop:model186},
\[
 \begin{aligned}
 1-r(Z(t))&=1-r(Z(0))\le J_1N\eta/2,\\
 H(Z(t))&\le\sum_{y\in\mathcal F} H(I^{[k]}(y;t))\le C_{\mathcal F}e^t.
 \end{aligned}
\]

For any one of the centers use the
reduced images of that tuple and
the $l+1$ new points of \eqref{eq:first147}.
The new points belong to
$\mathcal Q_{Z_{\mathfrak p}}$ where
$Z_{\mathfrak p}^n=pX^n\ge e^{-1/2}Y$.
Write $I$ for the intersection of the
old tuple and $J$ for the intersection
of the new one, including $B_Y$.
By Lemmas~\ref{lem:red135} and
\ref{lem:stack146}, using the two corank thresholds,
\begin{align*}
 \partial(s Z(0),sB_Y)
      &\le \partial(sI,sB_Y)
              \le l\delta'+r(I)-r(J)+o(1)\\
      &\le \eta/2+(l+1)\delta+l\delta'+o(1)
            \le 3\eta/4+o(1)
\end{align*}
by \eqref{eq:slack191}. The fixed
loss tends to zero uniformly in each
of the finitely many intervals.
Sum \eqref{eq:arith188} for $Z(0),B_Y$
over their disjoint prime pairs,
divide by $Y$ and take the upper
limit. By \eqref{eq:weight146},
\[
       \limsup_{Y\to\infty}\partial(Z(0),B_Y)
       \le 3\eta/4+
          \frac{H_0m^2 R(1+\log M)}{J_1 a_1}
                                 \le7\eta/4 .
\]
Only the local comparison and the
common height bound depended on the
choice of $B_Y$, proving the stated
uniformity. In particular no common rate of approach to the
height limsup is asserted. For the larger first depth coefficient
we have $J_1\ll m^2M^3(1+\log M)^2/\sigma$ by
Proposition~\ref{prop:encode185} and \eqref{eq:J191}.
\end{proof}

\subsubsection{The remaining comparison}
Fix a family $B_Y$ as in
Theorem~\ref{thm:first191} and a free
ultrafilter $\mathcal U$ tending to
infinity in $Y$. For $u>0$ consider
the error over constants
\[
      \mathcal B(u)=\frac1R\inf_{C\in\mathcal K}
                      \left(b_B(C)+\frac{1-r(C)}u\right).
\]
Here $b_B(C)=\lim_{\mathcal U}\partial(C,B_Y)$.
We describe a sufficient condition
which only compares the list already
selected. Suppose $B'_Y\in\mathcal L$
satisfy, for some $\Psi\ge1$,
\begin{align}
  \lim_{\mathcal U} H(B'_Y)/Y&\le \Psi R ,
                                          \label{eq:Hprime191}\\
  \lim_{\mathcal U}\partial(Z(\log Y),B'_Y)&\le 4\eta ,
                                          \label{eq:Xprime191}\\
              b_B(C)&\le b_{B'}(C)+\eta
                               \qquad(C\in\mathcal K).
                                          \label{eq:Cprime191}
\end{align}
These are hypotheses, with the first
two required for the same family.
They allow an inequality on constants
and a prescribed tolerance. Define
\[
                  J_2=\left\lceil\frac{\Psi}{\sigma a_2}
                                      \right\rceil .
\]

\begin{proposition}\label{prop:conditional191}
Under \eqref{eq:Hprime191}--\eqref{eq:Cprime191}
one has for every $u>0$
\begin{align}
    \mathcal B(u)&\le7\sigma+\frac{J_1J_2(2P+\sigma)}u ,
                                               \label{eq:cond191}\\
      J_1J_2(2P+\sigma)&\ll
           \Psi\,m^{62}(1+\log M)^9 P^{45}\sigma^{-98}.
                                               \label{eq:cost191}
\end{align}

For the shorter list of Theorem~\ref{thm:first191}, let $L$ be
its length, counting repetitions. Put
\[
 D=\max\{m^2,\lceil 8C_\rho mL/\sigma\rceil\},\qquad
 a=\frac{\kappa}{DW(D)}(1-e^{-\kappa/(DW_0)}),\qquad
 J=\left\lceil\frac{\Psi}{\sigma a}\right\rceil .
\]
Write $x=\lim_{\mathcal U}\partial(Z(\log Y),B'_Y)$.
One also has
\[
 \mathcal B(u)\le\frac{x}{R}+\frac94\sigma+
                   \frac{J_1JN\sigma}{2u},\qquad
 J_1JN\sigma\ll \Psi J_1N D^4\log(2D).
\]
Here $N$ is the length threshold of Theorem~\ref{thm:first191}.
\end{proposition}
\begin{proof}
For each fixed nonnegative integer
$l$ use the second interval with
$x=-l$. The ranks of $Z(-l)$ and
$Z(\log Y)$ agree. The fixed tuple
loss tends to zero by
Lemma~\ref{lem:stack146}. Hence, as in
the proof of Theorem~\ref{thm:shift147},
\begin{align*}
   \partial(sZ(-l),sB'_Y)
    &\le\partial(Z(\log Y),B'_Y)\\
    &\quad+\sum_{y\in\mathcal F}
       \Delta(s I^{[k]}(y;-l),s I^{[k]}(y;\log Y))+o(1).
\end{align*}
Indeed reverse the excess between
the reductions of the two $Z$'s
by equality of ranks. The reduction
of the moving intersection is contained
in every moving reduction, and one may
replace the fixed reduced intersection
by the intersection of the fixed
reductions up to the fixed
loss. By Theorem~\ref{thm:windows189}
with \eqref{eq:speed191} and
\eqref{eq:Xprime191} the limiting
weighted mean is at most
\[
       4\eta+J_1(P/\sigma)3U/M_2\le 5\eta
\]
by $M_2=J_1M$ and the choice of $C$.

Put $P_b=\bigcap_{l=b}^{b+J_2-1} Z(-l)$.
Since $P_b\subseteq Z(-l)$ for every
one of these centers, Lemma~\ref{lem:weigh146}
and \eqref{eq:Hprime191} give
\[
 b_{B'}(P_b)\le 6\eta,\qquad
   1-r(P_b)\le J_1J_2(2\nu+\eta)
\]
using \eqref{eq:rank191} for the
second bound. By submodularity and \eqref{eq:dec191},
\[
 H(P_b)\le\sum_{l=b}^{b+J_2-1} H(Z(-l))
 \le C_{\mathcal F}\sum_{l=b}^{b+J_2-1}e^{-l}\longrightarrow0
 \quad(b\to\infty).
\]
Use
Lemma~\ref{lem:neutral132} as justified
in \S\ref{sec:ultra188} with the
nonnegative continuous submodular
function $b_{B'}(V)+(1-r(V))/u$.
There exists a constant at which this
function is at most $6\eta+J_1J_2(2\nu+\eta)/u$.
Use \eqref{eq:Cprime191} and divide
by $R$ to obtain \eqref{eq:cond191}.

By \eqref{eq:weight146} and
\eqref{eq:speed191},
$J_1\ll m^2(1+\log M)M^4/\sigma$
and $J_2\ll\Psi (J_1M)^8/\sigma$.
Thus
\[
   J_1J_2(2P+\sigma)
       \ll \Psi P m^{18}(1+\log M)^9 M^{44}
                                              \sigma^{-10}.
\]
Since $M=Cm P/\sigma^2$,
\[
 P m^{18}M^{44}\sigma^{-10}=C^{44}m^{62}P^{45}\sigma^{-98},
\]
which gives \eqref{eq:cost191}.

For the refined assertion, fix the first list before using
Theorem~\ref{thm:windows189} at second precision $D$ and at both
upper endpoints for the second interval. This is legitimate because
the second comparison applies to every fixed member of the list
and does not require it to have level $2$ at $D$. The limiting
weight is $a$. The total error from the summands is at most
$2LU/D\le\eta/4$ by $U\le C_\rho mR$, including $L=0$.
Thus the local mean is at most $x+\eta/4$. At each fixed $b$ use
$J$ consecutive centers as above. The height contribution is at
most $\Psi R/(Ja)\le\eta$ and the corank is at most $J_1JN\eta/2$.
Only after taking the limit in $Y$ for these finitely many centers
do we send $b$ to infinity. The same minimization gives a constant
with objective for $b_{B'}$ at most
$x+5\eta/4+J_1JN\eta/(2u)$. Transfer by \eqref{eq:Cprime191}
and use $a\gg D^{-4}/\log(2D)$ to conclude.
\end{proof}

\subsubsection{A comparison with a list-dependent height bound}
Suppose the original family has
\[
 \limsup_{Y\to\infty}H(B_Y)/Y\le H_0m^2R(1+\log M)/4 .
\]
For the two precision sets singled out in
Proposition~\ref{prop:point190} we can ensure this by increasing
$H_0$ by a factor of four \emph{before} choosing $J_1$ and the list.
Then the final averaging step of Theorem~\ref{thm:first191}
gives $b_B(Z(0))\le3\eta/4+\eta/4=\eta$.
Take
\[
 B'_Y=Z(\log Y),\qquad
 \Psi=\max\{1,C_{\mathcal F}/R\}.
\]
Equation~\eqref{eq:dec191} gives \eqref{eq:Hprime191}, and
$x=0$. For every constant $C$, common shift invariance gives
$\partial(C,Z(\log Y))=\partial(C,Z(0))$ for each fixed $Y$.
Indeed include $C$ in the fixed lattice expression of
Proposition~\ref{prop:model186}, using the zero height
representative argument below. The triangle inequality now gives
\[
 b_B(C)\le\partial(C,Z(0))+b_B(Z(0))\le b_{B'}(C)+\eta .
\]
Thus all three comparisons hold at fixed $m$ for these families.
The list can involve arbitrarily large scales, and the construction
gives no polynomial bound for $C_{\mathcal F}/R$ as $m$ varies.
In particular this argument does not establish the required
uniform estimate.

\paragraph{Translating the intersection.}
Keep the preceding margin in the height bound. Define
\[
 d(h)=\partial(Z(0),Z(-h)),\qquad
 d_*=\liminf_{h\to+\infty}d(h),\qquad
 q_*=\min_{C\in\mathcal K}\Delta(C,Z(0)).
\]
Then
\[
 \frac{q_*}{2}\le d_*\le\sup_{h\ge0}d(h)\le q_*,
 \qquad
 \mathcal B(u)\le \sigma+\frac{d_*}{R}
                      +\frac{J_1N\sigma}{2u}.
\]
Indeed $\Delta(V,Z(0))=2\partial(V,Z(0))+r(Z(0))-r(V)$
is continuous and submodular in $V$. Lemma~\ref{lem:neutral132}
gives the minimum over constants. Along a sequence $h\to\infty$
realizing the lower limit, $H(Z(-h))\to0$ by
\eqref{eq:dec191}, and equal ranks give
$\Delta(Z(-h),Z(0))=2d(h)$. Hence $q_*\le2d_*$.
In the other direction, for each constant $C$,
\[
 d(h)\le\partial(Z(0),C)+\partial(C,Z(-h))
       =\Delta(C,Z(0))
\]
by the same shift invariance. For the bound on $\mathcal B$ apply
Lemma~\ref{lem:neutral132} instead to
$b_B(V)+(1-r(V))/u$ along that sequence. The triangle inequality
and equal ranks give
$b_B(Z(-h))\le d(h)+b_B(Z(0))\le d(h)+\eta$.
The shorter list bound for the corank proves the assertion.
In particular arbitrarily accurate returns at unbounded times for
fixed $m$ would force $Z(0)$ itself to be constant.

For a finite height bound $\Psi\ge1$ it suffices to find just one
$h\ge0$ with
\[
 e^{-h}C_{\mathcal F}\le\Psi R,\qquad d(h)\le4\eta .
\]
In fact $B'_Y=Z(\log Y-h)$ then has the required height, the
same excesses on constants as before, and $x=d(h)$ by shifting
both arguments by $-\log Y$ at each fixed $Y$. The first condition
may be weakened to
$\lim_{\mathcal U}H(Z(\log Y-h))/Y\le\Psi R$ if a direct estimate
for the intersection is available. Translating every term by the
same amount thus leaves a specific return estimate to prove.

\paragraph{Intersections at separated shifts.}
There is a criterion involving only ranks of intersections.
Fix $m$ and the list as above. For an integer $b\ge1$ set
\[
 E_b=\min_{C\in\mathcal K}
       \left(\partial(C,Z(0))+\frac{1-r(C)}b\right),
 \qquad
 A_b(\mathbf s)=1-r\left(\bigcap_{i=1}^b Z(s_i)\right).
\]
The minimum exists by Lemma~\ref{lem:neutral132}. For any sequence
of real arrays $s_1<\cdots<s_b$ whose minimum consecutive gap
tends to infinity, one has
\[
 (1-e^{-1})E_b\le
 \left(1-(1-1/b)^b\right)E_b
 \le\liminf\frac{A_b(\mathbf s)}b
 \le\limsup\frac{A_b(\mathbf s)}b\le E_b .
\]
For $b=1$ no separation is required. In particular, for $u\ge b$
and under the same margin in the height bound,
\[
 \mathcal B(u)\le \sigma+
     \frac{\liminf A_b(\mathbf s)}{(1-e^{-1})bR}.
\]

To prove the upper estimate, intersect any constant $C$ with the
$b$ terms successively. At step $i$ the rank lost is at most
$\partial(C,Z(s_i))=\partial(C,Z(0))$ by monotonicity and shift
invariance. The resulting intersection lies in the original one.
Minimizing gives $A_b(\mathbf s)\le bE_b$ even without separation.

For the converse, write $A_j$ for the corank of the first $j$
terms and $A_0=0$. For $0\le j<b$ put
\[
 V_j=\bigcap_{i=1}^j Z(s_i-s_{j+1}).
\]
The empty intersection has height zero. For $j>0$, submodularity
and \eqref{eq:dec191} give
$H(V_j)\le jC_{\mathcal F}\exp(s_j-s_{j+1})\to0$.
At each array the common shift by $-s_{j+1}$ preserves both
ranks needed for
\[
 1-r(V_j)=A_j,\qquad \partial(V_j,Z(0))=A_{j+1}-A_j.
\]
This uses only fixed shifts in each inner limit. By
Lemma~\ref{lem:neutral132} applied to the objective defining
$E_b$, every sequence with height tending to zero has lower
limiting objective at least $E_b$. Consequently
\[
 A_{j+1}\ge (1-1/b)A_j+E_b-o(1).
\]
The errors can be taken common to these finitely many steps.
Iterating the geometric sum as in Corollary~\ref{cor:rec44}
gives the lower estimate. Finally $b_B(C)\le\partial(C,Z(0))+\eta$
proves the assertion about $\mathcal B$.

Thus one sufficient estimate is
$\liminf A_b(\mathbf s)\ll b\sigma R$ for some $b$ at most
polynomial in $m$ when $\sigma=1/m$. Even the arrays $s_i=ih$,
$h\to\infty$, would suffice. Conversely $E_b\ll\sigma R$
implies this rank bound for every array. This converse concerns
$E_b$, since we have only a one-sided comparison with $\mathcal B$.
Theorem~\ref{thm:count187} treats lists at one shape scale
with the same tensor scales in every entry. Translating the
whole array cannot remove the ratios $e^{s_i-s_j}$ between
entries. Even splitting the list by its original shape scales
leaves these different shifts within each group. The elementary
bound $A_b\le b(1-r(Z(0)))$ does not acquire a factor by increasing
$b$. The separated rank estimate remains an additional hypothesis.

\paragraph{Several powers of the same prime.}
The identification of terminal values in
Proposition~\ref{prop:grid179} uses equality of external values
at repeated lifts. Equality of their ranks at different shifts
does not imply this equality. We can nevertheless obtain a common
comparison after reduction, with the following exact accounting
of the loss on the moving intersection.

Fix $m$, the list of length $L$, and $b\ge2$. For $Y>1$ put
$Z_j=Z(j\log Y)$ for $0\le j<b$, and write
$A=1-r(\bigcap_{j=0}^{b-1}Z_j)$ and $a_0=1-r(Z_0)$.
For any $\gamma>0$ we can choose fixed $\theta>0$ and
$0<\omega\le1/2$ so that uniformly over the reductions $s$
in $\mathcal W(Y,0,\omega)$ at coefficient $\theta$,
\[
 A-a_0-(b-1)\gamma-o(1)\ \le\
 E_s:=r\left(\bigcap_{j=0}^{b-1}sZ_j\right)
                  -r\left(\bigcap_{j=0}^{b-1}Z_j\right)
 \ \le\ A-a_0 .
\]
Here and below $Y\to\infty$ after taking the inner limits.

Indeed choose $D\ge m^2$ with $2LU/D\le\gamma$, then take
$\theta=\kappa/(DW(D))$ and $\omega=\kappa/(bDW_0)$.
For each $1\le j<b$ compare widths in ratio $p^j$ directly.
At the old nodes $z$ we have
$(T-z)^{p^j}\equiv T^{p^j}-z\bmod p$
since the nodes are integral in $\mathbb Z_p$ for all sufficiently
large admissible primes. Thus \eqref{eq:power139} holds with
$q=p^j$ and error divisible by $p$, nilpotent at the chosen
arithmetic depth. Corollary~\ref{cor:width139} bounds the sum
of the distances between the arguments by $2dK^2W(D)\theta$ just as for $p$.
The interleaving is made separately for each comparison and
preserves the external values. The test sums agree by common
shift invariance. The loss in \eqref{eq:whole155} involves only
the fixed unshifted data and is $o(1)$ by \eqref{eq:mean155}.
Adding the two interpolation errors and using
$0\le j\log(Y/p)\le b\omega$ for the final width adjustment
as in Theorem~\ref{thm:windows189}, the distance at one position
is at most
\[
 1/D+4dK^2W(D)\theta+2W_0 b\omega+o(1)\le2/D+o(1).
\]
Each $p^j$ is fixed while the inner width tends to infinity.
By \eqref{eq:mixed179} the distance for each reduced tensor sum
is at most $2U/D+o(1)$. The reduction $sZ_j$ lies in every
corresponding reduced sum. Hence its excess over the intersection
of the unshifted reduced sums is at most $2LU/D+o(1)$.
Replacing that intersection by $sZ_0$ contributes $o(1)$ by
Lemma~\ref{lem:stack146} for the fixed list. Equal ranks reverse
the excess, giving $\partial(sZ_0,sZ_j)\le\gamma+o(1)$.
Intersecting inside $sZ_0$ contributes at most the sum of these excesses,
which proves the two bounds, also for the empty list.

Consequently the same bounds hold for the weighted mean of $E_s$.
The direct height estimate for this mean is
\[
 \frac{\sum_s w_s E_s}{\sum_s w_s}
 \le \frac{\sum_{j=0}^{b-1} H(Z_j)}{\sum_s w_s}
 \le \frac{C_{\mathcal F}\sum_{j=0}^{b-1}Y^j}
           {Y(\theta(1-e^{-\omega})+o(1))}.
\]
For the first inequality apply the recurrence in
Lemma~\ref{lem:stack146} and retain the negative intersection
heights in \eqref{eq:arith188}, which telescope. For $b>2$ the
last expression has a factor of order $Y^{b-2}$, and at $b=2$
it still involves $C_{\mathcal F}$. This is a limitation of that
upper estimate. It gives no positive lower bound on the loss.
For example, with $\gamma=\sigma R$ and $b\sigma R\ge a_0$,
a mean loss $O(b\sigma R)$ along a sequence $Y\to\infty$
would suffice for the separated rank estimate, and is necessary
along any such sequence with $A=O(b\sigma R)$.

\paragraph{The loss at a single step.}
Set $P_j=\bigcap_{i=0}^j Z_i$ and $a_j=1-r(P_j)$, so
$a_{b-1}=A$. For $1\le j<b$ put
\[
 \begin{aligned}
 d_j&=a_j-a_{j-1}=\partial(P_{j-1},Z_j),\\
 D_j^{\rm ht}&=H(P_{j-1})+H(Z_j)-H(P_{j-1}+Z_j)-H(P_j),\\
 M_Y&=\sum_s w_s,\qquad
 \ell_j=M_Y^{-1}\sum_s w_s L_s(P_{j-1},Z_j).
 \end{aligned}
\]
The local comparison just proved implies
\[
 0\le d_j-\ell_j\le\gamma+o(1),\qquad
 0\le\ell_j\le D_j^{\rm ht}/M_Y .
\]
Indeed $sP_{j-1}\subseteq sZ_0$, so its excess over $sZ_j$ is
at most $\gamma+o(1)$. Average \eqref{eq:loss133} and apply
\eqref{eq:arith188}. Retaining both negative terms gives exactly
\[
 \sum_{j=1}^{b-1}D_j^{\rm ht}
 =\sum_{j=0}^{b-1}H(Z_j)-H(P_{b-1})
                       -\sum_{j=1}^{b-1}H(P_{j-1}+Z_j).
\]

The increments $d_j$ are nonincreasing. In fact, shifting by
$-\log Y$ identifies $d_{j+1}$ with the excess of
$Z(-\log Y)\cap P_{j-1}$ over $Z_j$, which is at most $d_j$.
Thus for any fixed $1\le j<b$,
\[
 A\le a_{j-1}+(b-j)(\ell_j+\gamma+o(1))
 \le j a_0+(b-j)(D_j^{\rm ht}/M_Y+\gamma+o(1)).
\]
The last step uses $a_{j-1}\le j a_0$.
For example, with $\gamma=\sigma R$, it suffices to find one
$j$ at most polynomial in $m$ and an unbounded sequence of $Y$
with $\ell_j\ll\sigma R$. Choose $b>j$ polynomially large with
$b\sigma R\ge j a_0$, possible by Theorem~\ref{thm:first191}.
For this test it is enough to set the interval parameters using
$j+1$ in place of $b$, since the later increments use only
monotonicity. The result is $A\ll b\sigma R$. Conversely such
a bound on $A$ implies $\ell_{b-1}\le d_{b-1}\le A/(b-1)$
for any admissible interval. All implied constants in these
criteria must be uniform in $m$.

\paragraph{A test of cancellation for rational subspaces.}
The negative terms alone need not lower the order of the height
bound. Here is a finite-dimensional example for the determinant
inequality, without the external-value hypotheses.
Take $F=\mathbb Q$, fix $b\ge2$, and let $\mathcal P$ consist of
the rational primes in the same interval. For $T$ a positive integer
put $k=\lceil\theta T\rceil$ and
\[
 n_j=\prod_{p\in\mathcal P}p^{\lceil kY^{j-1}\rceil},
 \qquad V_0=\ker x_0,\qquad V_j=\ker(x_0+n_jx_j)
                    \subset\mathbb Q^b\quad(1\le j<b).
\]
The first $j+1$ equations cut out the coordinate subspace
$x_0=\cdots=x_j=0$. Its predecessor plus $V_j$ is the full space
since the predecessor contains the $j$th coordinate vector.
Thus all the subtracted heights vanish. By \eqref{eq:height142}
the step defect divided by $bT$ is
\[
 \frac{\log(1+n_j^2)}{2bT}
 \longrightarrow \frac{\theta Y^{j-1}}b\sum_{p\in\mathcal P}\log p .
\]
Yet at every selected prime modulo $p^k$ all the hyperplanes
reduce to $\ker x_0$, since the coefficient of $x_0$ is a unit.
The normalized loss at each step is exactly $1/b$. Dividing
the limiting defect by $M_Y=\theta\sum_{p\in\mathcal P}\log p$
for a nonempty interval therefore gives $Y^{j-1}/b$ against
the actual mean $1/b$. At $j=1$ the bound is attained, and
at $j=b-1$ the factor $Y^{b-2}$ persists in the bound.
This example tests the general height inequality only. In the
field model one still needs control of the local loss or a
specific cancellation for its external subspaces.

\paragraph{The range of the prime intervals.}
There is a separate constraint on the first averaging argument.
If the $J_1$ centers lie in an interval of length $T$, disjointness
of their logarithmic prime intervals gives $J_1\omega_1\le T+\omega_1$
by adding lengths. Even allowing overlap and keeping just one
reduction at each prime pair cannot give limiting total weight
divided by $Y$ exceeding $\theta_1(T+\omega_1)$.
Indeed on the union one has $e^x\le Y/p$, so the normalized
weight is at most $\theta_1\log(p)/p$ per pair. Alternatively,
partition the entire range of $\log(Y/p)$ into fixed intervals
$[v,v+w)$ of lengths $w\le1/2$, assigning boundary points
consistently. Bound $e^x$ there by $e^{v+w}$ and use
\eqref{eq:weight146} with $E_*=1$ to obtain at most
$\theta_1(e^w-1)$ in the limit for each piece. Endpoint pairs
contribute $O(\log Y/Y)$ for fixed endpoints. Refining the
partition proves the bound. This constrains the range of scales
needed for a given weight. It gives no lower bound on the actual
height of their intersection.

There is a second natural choice satisfying
two of the three comparisons. For
$B_Y=I^{[k]}(y_Y;0)$ put
$B'_Y=I^{[k]}(y_Y;\log Y)$. Common
shift invariance in
Proposition~\ref{prop:model186} gives
\eqref{eq:Xprime191} by \eqref{eq:first191}
and equality of $b_B$ and $b_{B'}$ on
constants in \eqref{eq:Cprime191}.
For the latter assertion an attaining
representative of a constant has
normalized height tending to zero along
$\mathcal U_0$. One may change it on
an ultrafilter-small set at any fixed
tolerance, or use the argument of
Theorem~\ref{thm:finite143} along this
ultrafilter. More explicitly, if the
conclusion of that theorem failed
on a set in the ultrafilter, choose
a subsequence there with normalized
height tending to zero and apply
the ordinary limit statement.

For each $Y$ this is an inner comparison
at a fixed shift. But the proof of
\eqref{eq:height190} applied at the new
shift gives only
\[
         H(B'_Y)\ll m^2 R Y^2(1+\log M).
\]
Indeed all the widths are multiplied
by $Y$ at fixed orders in
\eqref{eq:jet165}. After division by $RY$ the upper bound is
$O(m^2Y(1+\log M))$, which still depends on $Y$
even at fixed $m,M$. This bound is
insufficient for \eqref{eq:Hprime191}.
It is an upper estimate and gives no
obstruction to a different choice or
a sharper comparison.

\begin{remark}[Height of the moving tower]
For the moving dyadic tower, a family $B'_Y$
satisfying~\eqref{eq:Hprime191}--\eqref{eq:Cprime191} with $\Psi$
bounded by a fixed power of $m$ at $\sigma=1/m$ is not constructed in
this paper. The choice $B'_Y=I^{[k]}(y_Y;\log Y)$ above
gives~\eqref{eq:Xprime191} and~\eqref{eq:Cprime191}, but only
$H(B'_Y)\ll m^2RY^2(1+\log M)$ in place of~\eqref{eq:Hprime191}.
Proposition~\ref{prop:conditional191} and the moving dyadic tower are not
part of Theorems~A and~B and are not used in their proofs (Table~\ref{tab:deps}).
\end{remark}
\subsection{Reduction of an optimal flag}
\label{sec:exact192}

\sectionopening{In this subsection, we compare the external values at a fixed point with their reductions, without increasing the number of summands in a local calculation. The finite estimate, Theorem~\ref{thm:exact192}, measures the possible extra optimizers over a quotient of a valuation ring, including submodules that need not be free. It uses the extension of Subsections~\ref{sec:flag181} and~\ref{sec:sort182} to such rings (Lemma~\ref{lem:ring192}).}

Use $I\subseteq E\otimes P$ as in
\S\ref{sec:height183}, $e=\dim E$ and
$p_0=\dim P$. In either of the two
height settings of that section take
a finite list of reductions $s$ as in
\eqref{eq:det142} or \eqref{eq:sum151}.
Put $w_s=k_\tau\log p/[L:\Q]$ in
the number field case and $w_s=b_c$
in the polynomial case. For clarity
write $sE,sP$ for the free modules
over the corresponding quotient
ring with the prescribed coordinate
bases. Write $r$ for length divided
by the length of the ambient free
module. For $J\subseteq sE\otimes sP$
a submodule define
\[
  f_J(u)=\max_{V\subseteq sE}
    \{u r(V)-\partial(V\otimes sP,J)\},\qquad
                   0\le u\le1 ,
\]
and use $Z_u(J)$ for the largest
maximizer. Write $f_I$ for the
analogous function in \eqref{eq:flag181}
over the field. In forming $sZ_u(I)$
we reduce the field maximizer. In
forming $Z_u(sI)$ we optimize after
reduction.

\begin{lemma}\label{lem:ring192}
The flag and sorting conclusions of Lemma~\ref{lem:flag181}
and Proposition~\ref{prop:sort182} hold over the quotient ring
with each additional full factor free of positive rank.
In the inclusion threshold replace $\dim E$ by the composition
length of $sE$. Scalar extension here means a finite free
extension of the coefficient ring to another such quotient.
\end{lemma}
\begin{proof}
The possible pairs of normalized
lengths are finite. Sums of optimizers
are optimal by additivity of length
and submodularity just as for
\eqref{eq:flag181}, so an optimizer
of greatest length contains all
optimizers. The proof of monotonicity
uses a quotient map and additivity
only and is unchanged. To handle an
extra free factor of rank $b$ the
greatest optimizer is invariant under
all its invertible basis changes.
For $b\ge2$ subtract the identity from
the change adding coordinate $i$ to
coordinate $j\ne i$. This shows that
a vector in the optimizer contributes
its $i$-th coordinate alone in position
$j$, and then in every position by
permutations. Thus the optimizer is
the sum of $b$ identical coordinate
submodules. For $b=1$ this is automatic.
The objective for such a sum is the
original objective by additivity.
This proves the full factor assertion
and \eqref{eq:optimal181}. The proof
by slopes and inclusions gives
\eqref{eq:mass181}--\eqref{eq:contract181}.
The strict comparison for two different targets uses the same
quotient argument, with nonzero excess at least the reciprocal
of the composition length of $sE$. Under a finite free scalar
extension, restriction of scalars multiplies all lengths by
the length of the new residue field over the old one. Indeed
each simple factor restricts to that many simple factors.
Normalized lengths are unchanged. In a basis over the old ring
the extended problem therefore tests a subset of the submodules
in the full factor assertion. Its largest optimizer there is
the extension of the original optimizer, so is itself admissible.

Extension by a free factor commutes with sums and intersections.
Thus the insertion identities, the tail estimates
\eqref{eq:tails182}, the block bound and the recursions for
$A_i,B_i,D$ use only length additivity and the flag properties
just proved. For the second moment estimate we replace the
simultaneous basis argument as follows. Write the final list
and the flag as increasing chains $U_i,V_j$ of distinct terms,
including zero and the full module as endpoints. Start both
chains at index zero. For $i,j>0$ assign probability
\[
 r(U_i\cap V_j)-
 r\big((U_{i-1}\cap V_j)+(U_i\cap V_{j-1})\big)
\]
to the pair $(i,j)$. These numbers are nonnegative. The two
summands meet in $U_{i-1}\cap V_{j-1}$, so summing over
$i\le a$, $j\le c$ telescopes to $r(U_a\cap V_c)$, in particular
to one for the full rectangle. Declare membership in $U_a$
when $i\le a$ and in $V_c$ when $j\le c$. This realizes all
individual and joint ranks as probabilities, counting repeated
list entries with their original multiplicities. The membership
counts $X,Y$ of the second moment proof therefore have exactly
the stated moments, and the same disagreement estimate follows
without choosing complements.
\end{proof}

\begin{theorem}\label{thm:exact192}
Put
\[
      D_s(I)=\frac12\int_0^1
          \Delta\big(sZ_u(I),Z_u(sI)\big)\,du .
\]
Then
\begin{align}
    0\le f_{sI}(u)-f_I(u)&\le D_s(I)
                                    \qquad(0\le u\le1),\label{eq:gap192}\\
  \sum_s w_s D_s(I)
      +\frac1e\int_0^1 h(Z_u(I))\,du
           &\le \frac{h(I)}{e p_0}.       \label{eq:budget192}
\end{align}
No restriction on the number or the
depths of the distinct reductions other
than that in the height inequalities
is needed.
\end{theorem}
\begin{proof}
\proofstep{The objectives}
Reduction of a field maximizer gives
a test with the same rank and no
greater directed excess, which gives
the lower bound in \eqref{eq:gap192}.
Both functions start at zero, and the
derivatives outside finitely many
points are the ranks of the respective
maximizers. Thus, almost everywhere,
\[
 (f'_{sI}(u)-f'_I(u))^+\le\partial(Z_u(sI),sZ_u(I)).
\]
By \eqref{eq:mass181} and rank preservation the two flags
have equal total mass, so the right side integrates to $D_s(I)$.

\proofstep{Sorting over the field and after reduction}
For \eqref{eq:budget192} set $M=b^4$
and sort the independent copies over
the field as in \S\ref{sec:sort182}.
Write $W=E\otimes P^{\otimes M}$,
$N=e p_0^M$. For the same comparisons
sort the reduced subspaces, obtaining
$\widehat S_{s,j}$ in place of the
reduction $sS_j$ of the field result.

For a single comparison $(U,V)\mapsto
(U+V,U\cap V)$ there are two useful facts.
First, for any second pair $U',V'$,
\[
 \Delta(U+V,U'+V')+\Delta(U\cap V,U'\cap V')
 \le \Delta(U,U')+\Delta(V,V').
\]
Indeed apply the comparison to $(U\cap U',V\cap V')$.
Each resulting submodule lies in both corresponding submodules
by monotonicity, and the sum of their ranks is
$r(U\cap U')+r(V\cap V')$. Subtract twice this sum
from $r(U)+r(V)+r(U')+r(V')$.
This argument also works over the
quotient ring. Second, for
\[
 L_s(U,V)=r(sU\cap sV)-r(U\cap V)
\]
the two inclusions and rank additivity give
\[
 \Delta(s(U+V),sU+sV)+\Delta(s(U\cap V),sU\cap sV)=2L_s(U,V).
\]

The insertion in \S\ref{sec:sort182}
consists of these comparisons with
unchanged entries carried along.
Initially the distance sum is zero
because reduction commutes with full
extensions. By the preceding facts it
increases by at most $2L_s(U,V)$ at
each step on the field pair $U,V$.
Sum over the steps and use
\eqref{eq:det142} or \eqref{eq:sum151}
at each step. The differences of
height sums telescope, giving
\begin{equation}\label{eq:sort192}
 \sum_s\frac{w_s}{2M}
       \sum_{j=1}^M\Delta(sS_j,\widehat S_{s,j})
       +\frac1{MN}\sum_{j=1}^M h(S_j)
       \le\frac{h(I)}{e p_0}.
\end{equation}
Indeed the initial height of each
copy is $p_0^{M-1}h(I)$.

The mean distance for each $s$ differs
by at most $4/b$ from the mean of
$\Delta(sZ_{1-j/M}(I),Z_{1-j/M}(sI))$
by \eqref{eq:sort182},
Lemma~\ref{lem:ring192} and contraction
under reduction. Full free extensions
preserve these distances. Thus the
first term tends to $\sum_s w_sD_s(I)$,
since each flag has finitely many
values.

\proofstep{Heights}
For the second term the filtering
argument of Theorem~\ref{thm:height183}
gives
\[
 \frac1{MN}\sum_j h(S_j)
    \ge \frac1{Me}\sum_j h(Z_{1-j/M}(I))
                          -\frac2b\max_u h(Z_u(I)).
\]
In fact the fraction of unequal
coordinate subspaces there is at most
$2e/b$. The maximum on the right is
fixed while $b$ increases. Taking lower
limits in \eqref{eq:sort192} proves
\eqref{eq:budget192}.
\end{proof}

\paragraph{The two-coordinate flag and the loss at one step.}
For two field subspaces $U,V\subseteq E$ take
$I=U\oplus V\subset E\otimes F^2$ over the coefficient field $F$.
The flag is $U\cap V$ on $0<u<1/2$ and $U+V$ on $1/2<u<1$.
Indeed twice the objective on $W$ is
\[
  (2u-2)r(W)+r(W\cap U)+r(W\cap V).
\]
The last two terms sum to at most
$r(W\cap(U+V))+r(W\cap U\cap V)$ by rank additivity.
Decompose $r(W)$ into the ranks contributed inside $U\cap V$,
inside $U+V$ modulo $U\cap V$, and outside $U+V$.
The resulting coefficients are $2u,2u-1,2u-2$.
Filling the positive parts and omitting the negative parts gives
the claimed spaces, which attain the bound. Strict signs force
uniqueness on the two open intervals. The proof works unchanged
for reduced submodules. Thus
\[
 D_s(I)=L_s(U,V)/2,\qquad
 f_{sI}(u)-f_I(u)=\min(u,1-u)L_s(U,V),
\]
by the two inclusions in the sorting argument and integration
of the rank differences. Since $h(I)=h(U)+h(V)$,
\eqref{eq:budget192} for this flag gives exactly the determinant
bound for the pair, with both subtracted heights.

Apply this calculation at finite width to representatives of
$U=P_{j-1}$ and $V=Z_j$ from \S\ref{sec:first191}.
For each extension of a prime embedding, take the map from
the saturated lattice of $U$ to the ambient lattice modulo
the saturated lattice of $V$. The target is free because the
latter lattice is a direct summand. Write $v_i$ for the
$p$-normalized valuations of the nonzero diagonal entries after
integral diagonalization, including units. Their number divided
by the ambient dimension $e$ is the field excess.
At depth $k$ the reduced excess is
$e^{-1}\sum_i(1-v_i/k)^+$ by the image length calculation
of Proposition~\ref{prop:det142}. In particular the loss is
$e^{-1}\sum_i\min(1,v_i/k)$.

For $0<t<1$ let $T_j(t)$ be the mean of
$e^{-1}\#\{i:v_i\ge tk\}$, using first the extension average
and inner ultralimit of \S\ref{sec:ultra188}, then the normalized
interval weights at fixed $Y$. Below threshold every entry
contributes at least $1-t$ to the unnormalized reduced excess.
With the interval chosen in \S\ref{sec:first191} this gives
\[
 0\le d_j-T_j(t)\le\frac{d_j-\ell_j}{1-t}
                     \le\frac{\gamma+o(1)}{1-t},
 \qquad tT_j(t)\le\ell_j\le d_j .
\]
Thus at $\gamma=\sigma R$ a bound $T_j(1/2)\ll\sigma R$ is
equivalent up to absolute changes in constants to the required
mean loss bound along the same sequence. These inequalities hold
for any fixed choice of representatives. The flag calculation
shows why applying the general height bound to this pair alone
does not prove the tail bound.

The bound on the difference of objectives
could be used separately. The stronger
integrated distance will allow a comparison
with a second subspace whose reduction can
have large height loss.
\subsection{One-sided control of two flags}
\label{sec:one193}

\sectionopening{In this subsection, we bound the reduced distance between the flags of two subspaces by the integrals $\Phi$ of their objectives, the quantity $D_s$ of Theorem~\ref{thm:exact192} and the reduced excess (Lemma~\ref{lem:one193}); height control is needed for the first subspace only. We also show that in the model of Subsection~\ref{sec:model186} the limits of $\Phi$ are independent of the shift (Lemma~\ref{lem:shift193}).}

In this subsection write
\[
           \Phi(I)=\int_0^1 f_I(u)\,du .
\]
The order of the two subspaces matters. Only the first
requires a height bound.
\begin{lemma}\label{lem:one193}
Let $I_0,I_1$ be two subspaces of
$E\otimes P$ and let $s$ be as in
\S\ref{sec:exact192}. Put
$e_{10}=\partial(sI_1,sI_0)$ and
$D_0=D_s(I_0)$. For every $0<\gamma\le1$
we have
\begin{align}
 \Phi(I_1)&\le \Phi(I_0)+D_0+e_{10},
                                           \label{eq:upper193}\\
 \int_0^1\partial(sZ_u(I_1),sZ_u(I_0))\,du
 &\le D_0+\gamma+
         \frac{\Phi(I_0)-\Phi(I_1)+D_0+e_{10}}{\gamma} .
                                           \label{eq:one193}
\end{align}
The left side of \eqref{eq:one193}
equals $\partial(sP_q(I_1),sP_q(I_0))$
for $q$ as in Theorem~\ref{thm:height183}.
If the two subspaces have first been
extended by each other's internal
spaces it suffices that $q$ work
separately before extension.
\end{lemma}

\begin{proof}
Let $J=sI_0$, $V=sZ_u(I_1)$ and
$c_J(V)=\partial(V\otimes sP,J)$.
Contraction and the triangle inequality
give
\[
         u r(V)-c_J(V)\ge f_{I_1}(u)-e_{10}.
\]
Since the left side is at most
$f_J(u)\le f_{I_0}(u)+D_0$ this gives
\eqref{eq:upper193} after integration.
For $u+\gamma\le1$ let
$W=Z_{u+\gamma}(J)$. By optimality
against $W+V$ and submodularity,
\begin{align*}
     (u+\gamma)\partial(V,W)
       &\le c_J(V+W)-c_J(W)\\
       &\le c_J(V)-c_J(V\cap W)
        \le u\partial(V,W)+f_J(u)-u r(V)+c_J(V).
\end{align*}
Therefore
\[
  \gamma\,\partial(V,W)\le
                f_{I_0}(u)-f_{I_1}(u)+D_0+e_{10}.
\]
For $u+\gamma>1$ take $W=sE$ and
the inequality still holds. Extend
$Z_v(J)$ by $sE$ for $v>1$. We have
\[
    \int_0^1 \partial(W,Z_u(J))\,du
       =\int_0^1(r(Z_{u+\gamma}(J))-r(Z_u(J)))\,du
       \le\gamma
\]
by monotonicity and translation of
the integral. Finally
$\int_0^1\partial(Z_u(J),sZ_u(I_0))\,du=D_0$
as in the proof of \eqref{eq:gap192}.
The triangle inequality proves
\eqref{eq:one193}.

Reduction commutes with coordinate
direct sums and full extensions.
The field flags are constant on each
$[j/q,(j+1)/q)$ by the proof of
Theorem~\ref{thm:height183}, and
unchanged by full extensions by
Lemma~\ref{lem:flag181}. Thus
\[
 \partial(sP_q(I_1),sP_q(I_0))=
 \int_0^1\partial(sZ_u(I_1),sZ_u(I_0))\,du .
\]
In all these comparisons
one may also apply a change of
internal basis to the second subspace
before reduction. This preserves
the field optimizers as each test
$V\otimes P$ is invariant under
the change.
\end{proof}

\begin{lemma}\label{lem:shift193}
In \S\ref{sec:model186} fix a point
$y$. The $\mathcal U_0$-limits of
$f_{I(y;\xi)}$ exist uniformly on
$[0,1]$ and are independent of the fixed
shift $\xi$. In particular this holds
for the limits of $\Phi(I(y;\xi))$.
\end{lemma}
\begin{proof}
For $0\le v\le1$ let $C(v)$ be
$E_0$ extended by the span of the
first $\lfloor qv\rfloor$ selector
vectors. It has height zero and
\[
    r\big(A_{T_0}(y;\xi)\cap C(v)\big)
        = f_{I(y;\xi)}\big(\lfloor qv\rfloor/q\big)
\]
eventually by integration of the
slope, using the divisibility in
\eqref{eq:q186}. The argument
$\lfloor qv\rfloor/q$ can be
replaced by $v$ with error at most $1/q$
since all slopes are in $[0,1]$.

Apply Proposition~\ref{prop:model186}
at one position with this fixed
coefficient space. The bounded
pointwise limits are thus independent
of $\xi$. Denote the pointwise limit by $f$ and write
$f_{T_0}=f_{I(y;\xi)}$. For a finite grid $\mathcal M$ of mesh
$\delta$ including both endpoints, the common Lipschitz bound gives
\[
 \|f_{T_0}-f\|_\infty\le\max_{v\in\mathcal M}|f_{T_0}(v)-f(v)|+2\delta .
\]
The maximum tends to zero along $\mathcal U_0$ by finite
intersection. Letting $\delta$ decrease to zero proves uniform
convergence and permits integration.
\end{proof}

The supremum over reduced modules in
\eqref{eq:gap192} is used only to
compare optimizers. No surjectivity
of reduction onto those modules
has been used.
\subsection{The width comparison with the original summands}
\label{sec:fixed194}

\sectionopening{In this subsection, we compare the reductions of the shifted values $A(-l)$ and $A(\log Y)$ at a fixed point, using only the original summands of \eqref{eq:generator185} and Lemmas~\ref{lem:one193} and~\ref{lem:shift193} (Theorem~\ref{thm:fixed194}). No level condition on the point is needed.}

Fix any point $y=(g,\alpha)$ of
\S\ref{sec:model186} over algebraic
numbers. The roots lie in a fixed
number field $F'$ containing $F$.
For this subsection and Subsection~\ref{sec:entropy195} use
degree-one primes of $F'$ in
\S\ref{sec:ultra188} and in the
weight formula \eqref{eq:weight146}
with $E_*=1$. Thus $d'=[F':\Q]$
replaces $d$ in \eqref{eq:depth188}.
This is just the same construction
with the larger field because every
coefficient field at each finite stage
may be enlarged to contain $F'$.

At all sufficiently large rational
primes every root lies in $\mathbb Z_p$
at every chosen embedding, on clearing
the fixed denominators. Suppose $K\ge1$
bounds the numbers of nodes by
\begin{equation}\label{eq:sites194}
       |S|/(u_0D(g))\le K^2
\end{equation}
in each original summand. This only
requires finiteness of the counts at
this point. The bound is uniform for
all shaped points by \S\ref{sec:prof153}.

Use arbitrary $k\ge1$, $t_i\ge1$ in
\eqref{eq:sum186}, and put
\[
    A(t)=I^{[k]}(y;t),\qquad
    \rho_y=1-r(A(y;0)),\qquad R=\rho_y^k ,
\]
where the two-argument expression
$A(y;0)$ denotes the single value.
Assume $\rho_y>0$. For all real $t$,
\begin{align}
       1-r(A(t))&=R,\qquad
   H(A(t))\le C_y e^t(R/\rho_y)\sum_i t_i .
                                            \label{eq:fixed194}
\end{align}

Indeed the ranks are invariant under
shifts by Proposition~\ref{prop:model186}.
Apply \eqref{eq:ind151} at finite
$T_0$ with the individual coranks,
then \eqref{eq:height186} and take
the inner limit. We can take $C_y\ge1$.

\begin{theorem}\label{thm:fixed194}
For $0<\gamma\le1/4$ take
\[
       \theta=\frac{\gamma^2}{4d'K^2W_0},\qquad
                \omega=\frac{\gamma}{W_0}.
\]
At every fixed integer $l\ge0$ take
$x=-l$ in \eqref{eq:depth188} and
use $\mathcal W(Y,-l,\omega)$ of
\S\ref{sec:weigh146}. Then
\begin{equation}\label{eq:bound194}
  \limsup_{Y\to\infty}
     \max_{\mathfrak p\in\mathcal W(Y,-l,\omega)}
        \partial(sA(-l),sA(\log Y))
                        \le 3\gamma kR/\rho_y .
\end{equation}
No level condition on $y$ is required.
\end{theorem}
\begin{proof}
\proofstep{Setup}
Fix a position $i$. As in
\S\ref{sec:windows189} use
\[
     \xi_0=-l,\qquad \xi_1=-l+\log p,\qquad
                 \xi_2=\log Y .
\]
Use $I_j=I(y;\log t_i+\xi_j)$ for
the \emph{original} relation images
in \eqref{eq:generator185}, $X_j$
for the corresponding subspaces in the domain and $A_j=P_q(I_j)$.
Extend by the other necessary free
internal factors throughout. Take
the inner ultralimit before letting
the prime or $Y$ increase.

\proofstep{The first comparison}
Compare $I_0,I_1$. The internal
permutation in the second interval
proof of Theorem~\ref{thm:windows189}
identifies the subspaces up to limiting
reduced distance at most
$2d'K^2 W_0\theta$, by
\eqref{eq:sites194}, \eqref{eq:mono139}
and $t_i\ge1$. Apply the permutation
on the second side. It preserves
the relation, both external values
and the two field tests on $X_1$.
The limiting test sums $T(X_j)$
of \S\ref{sec:rule138} are equal by
Theorem~\ref{thm:finite143} on the
domain and kernel of the original
relation. Their normalized heights
tend to zero by \eqref{eq:small186}
and the coordinate operations used
in Proposition~\ref{prop:model186}.
Hence \eqref{eq:whole155} gives
\[
 \lim_{\mathcal U_0}\mathbb E_\tau
       \partial(s_\tau I_1,s_\tau I_0)
                 \le 4d'K^2 W_0\theta+o(1)
                 =\gamma^2+o(1).
\]
Indeed \eqref{eq:mean155} bounds the
mean old loss by $O(1/\log p)$ after
taking the inner limit, since the
normalized height of $X_0$ is bounded
by \eqref{eq:Ht143} and the depth
divided by $T_0$ tends to
$d'\theta e^{-l}>0$.
Here and below $o(1)$ tends to zero
as $p$ increases, uniformly in the
chosen embedding, for fixed $y,l$
and the other fixed parameters.

The normalized height of $I_0$ is
also bounded by \eqref{eq:hrel145}.
Thus at depth $b$ of \eqref{eq:depth188},
retaining the embeddings above the
chosen one in \eqref{eq:budget192},
\[
 \mathbb E_\tau D_{s_\tau}(I_0)
       \le \frac{d'\,h(I_0)}
                   {b\log p\,\dim(E_0\otimes P)}
\]
where $P$ is the internal space used
to compute this height. This is
$o(1)$ after the inner limit. By
Lemma~\ref{lem:shift193} the difference
$\Phi(I_0)-\Phi(I_1)$ tends to zero in
the inner limit at each fixed prime.
Use \eqref{eq:one193} and average to
obtain
\[
 \partial(sA_1,sA_0)\le\gamma+\gamma^2/\gamma+o(1)=2\gamma+o(1).
\]
The same bound holds in reverse
since the limiting ranks are equal.

\proofstep{The second comparison}
Next $0\le\xi_2-\xi_1\le\omega$.
The partial exchange from
Proposition~\ref{prop:near140} gives
limiting distance $\le 2W_0\omega$ between the subspaces
over the field. The relation is
a contraction by Lemma~\ref{lem:relation138}.
The flag construction is also a contraction
by \eqref{eq:contract181}, since its
integral is exact on the common selector
and the internal exchange preserves
the external values. Equality of
limiting ranks divides the symmetric
distance by two for either directed
excess. Reduction therefore gives
\[
          \partial(sA_1,sA_2)\le W_0\omega=\gamma .
\]

\proofstep{Conclusion}
Combine the two comparisons. For
the sum over positions, at every
extension before the inner limit
use the one-position identity
following \eqref{eq:ind151} and
the directed triangle inequality.
The other $k-1$ coranks tend to
$\rho_y$ in every chosen position,
so each of the $k$ terms acquires
the factor $R/\rho_y$. Hence
\[
 \partial(sA(-l),sA(\log Y))
 \le k(R/\rho_y)\big(2\gamma+\gamma+o(1)\big).
\]
The smallest prime in the interval tends to infinity
and the interval is eventually nonempty by \eqref{eq:weight146}.
This proves \eqref{eq:bound194}.
\end{proof}
\section{Entropy bounds for geometric progressions}\label{sec:grp47}

\sectionopening{In this section, we prove that for a moving geometric progression of $k$ scales of ratio $Q$ the integral $\mathcal E_{k,Q}$ of the growth function satisfies $\limsup_k\mathcal E_{k,Q}/k\le2r\log Q$ (Corollary~\ref{cor:profile202}). Subsection~\ref{sec:entropy195} gives a polynomial bound at one fixed point. Subsection~\ref{sec:threshold196} introduces the threshold spaces $\mathcal D_t$ of independent blocks and bounds their coranks, heights and distances. Subsections~\ref{sec:geom197} and~\ref{sec:joint198} supply the local comparison in the first prime interval and a short direction for the whole progression; Subsection~\ref{sec:first199} combines them into the first estimate (Theorem~\ref{thm:first199}). Subsection~\ref{sec:expr200} proves the comparison in the second interval for a fixed expression, Subsection~\ref{sec:stages201} reduces the error step by step, and Subsection~\ref{sec:run202} assembles these into Theorem~\ref{thm:run202}.}

\subsection{A polynomial bound for one point}
\label{sec:entropy195}

\sectionopening{In this subsection, we keep the conventions of Subsection~\ref{sec:fixed194} and bound the growth function $h_y$ of one fixed point $y$ and its integral $\mathcal E_y$ (Theorem~\ref{thm:entropy195}), using the parameters of Theorem~\ref{thm:fixed194}. Corollary~\ref{cor:moving195} applies the bound to the moving points of Proposition~\ref{prop:point190}.}

Consider the growth function and its
integral
\begin{align}
 h_y(u)&=\frac1R\inf_{C\in\mathcal K}
       \left(\partial(C,A(0))+\frac{1-r(C)}u\right),
         \qquad u>0,                       \label{eq:field195}\\
 \mathcal E_y&=\int_1^\infty h_y(u)\,\frac{du}u-1 .
                                             \label{eq:int195}
\end{align}
They depend on the full list of $t_i$.

These are definitions on the lattice of
Subsection~\ref{sec:ultra188}. Their agreement
with a module growth function via
\eqref{eq:relation131} would require
a realization preserving the infimum
over constants. We make no such
assumption here.

\begin{theorem}\label{thm:entropy195}
Put
\[
       L_y=1+\frac{512\,d' K^2 W_0^2 C_y}{\rho_y^4}
                          k^3\sum_i t_i .
\]
For every $0<\sigma\le1$ and every
$u>0$,
\begin{align}
      h_y(u)&\le 2\sigma+\frac{L_y}{u\sigma^4},
                                           \label{eq:h195}\\
      \mathcal E_y&\le\log L_y+14 .          \label{eq:e195}
\end{align}
In particular the scales of
Subsection~\ref{sec:thresh131} give
\[
       \mathcal E_y\le 5j\log 2+O_y(1),
                 \qquad m=2^j,\quad k=m-1 .
\]
Here the point and the template are
fixed as $j$ increases.
\end{theorem}

\begin{proof}
\proofstep{Intersections of shifts}
Set $\gamma=\sigma\rho_y/(4k)$ and
choose $\theta,\omega$ as in
Theorem~\ref{thm:fixed194}. The weight
$a$ in \eqref{eq:weight146} satisfies
\[
       a\ge\frac{\theta\omega}{2}
             =\frac{\gamma^3}{8d'K^2 W_0^2}.
\]
Fix a free ultrafilter $\mathcal U$
tending to infinity in $Y$. Use
$Q_Y=A(\log Y)$ and
$b_Q(P)=\lim_{\mathcal U}\partial(P,Q_Y)$.
By \eqref{eq:fixed194},
\[
       \lim_{\mathcal U}\frac{H(Q_Y)}Y
                    \le C_y(R/\rho_y)\sum_i t_i .
\]

Choose the integer
\[
        J=\left\lceil
         \frac{C_y\sum_i t_i}{\rho_y\sigma a}
              \right\rceil
          \le L_y\sigma^{-4} .
\]
For each positive integer $b$ put
$P_b=\bigcap_{l=b}^{b+J-1}A(-l)$.
Then
\[
     1-r(P_b)\le JR,\qquad
     H(P_b)\le C_y(R/\rho_y)
           \Big(\sum_i t_i\Big)\frac{e^{-b}}{1-e^{-1}} .
\]
The first bound is the sum of the
coranks and the second follows by
submodularity.

For $b\le l\le b+J-1$, by inclusion
and \eqref{eq:bound194}, the
limiting weighted mean of
$\partial(sP_b,sQ_Y)$ at center $-l$
is at most $3\gamma kR/\rho_y$.
Apply Lemma~\ref{lem:weigh146}
using the distinct centers and
\eqref{eq:arith188}. This gives

\[
        b_Q(P_b)\le \tfrac34\sigma R+
          \frac{C_y R\sum_i t_i}{\rho_y J a}
                                    \le 2\sigma R .
\]
Here $b$ is fixed until the limit in
$Y$ has been taken, so no uniformity
in the negative shifts is needed.

\proofstep{A constant}
Apply Lemma~\ref{lem:neutral132}
in Subsection~\ref{sec:ultra188} to the
continuous nonnegative submodular defect
$b_Q(P)+(1-r(P))/u$. Because
$H(P_b)\to0$, it gives a $C\in\mathcal K$ with
\[
 b_Q(C)+\frac{1-r(C)}u\le 2\sigma R+JR/u.
\]
For every such constant and every
fixed $Y$, Proposition~\ref{prop:model186}
gives
\[
             \partial(C,Q_Y)=\partial(C,A(0)).
\]

Indeed take an attaining representative
in \eqref{eq:height188}. If the
normalized height tends to zero only
along $\mathcal U_0$, any failure of
the shift identity along this ultrafilter
would give a subsequence with ordinary
height limit zero and a discrepancy
bounded away from zero. The proof of
that proposition on this subsequence
rules this out. Thus $b_Q(C)$ is the
desired directed excess, proving
\eqref{eq:h195}.

\proofstep{The integral}
The full and the zero constant give
$h_y(u)\le\min(1,1/(Ru))$. In particular
the integral exists since the growth
function is nonnegative and decreasing. For
$u\ge L_y$ choose $\sigma=(L_y/u)^{1/5}$,
giving $h_y(u)\le3(L_y/u)^{1/5}$.
Thus
\[
 \mathcal E_y+1\le \int_1^{L_y}\frac{du}{u}
 +3\int_{L_y}^\infty (L_y/u)^{1/5}\frac{du}{u}
 =\log L_y+15 .
\]
Finally $\sum_{r=0}^{j-1}
2^r4^{j-1-r}=m(m-1)/2$, giving the
claimed slope bound.
\end{proof}

\begin{corollary}\label{cor:moving195}
Use the scales of Subsection~\ref{sec:thresh131} with
$m=2^j$ and $k=m-1$. For sufficiently large $m$, fix
$\mathcal D$, $M\ge m^2$ and $A$ as in
Proposition~\ref{prop:point190}. For all sufficiently large
$Y$, the points of that proposition, each with its own
normalization $\rho_{y_Y}$, satisfy
\[
     \mathcal E_{y_Y}\le 5\log m+\log Y+\log A+O(1).
\]
For $\mathcal D=\{M\}$ or $\{M,m^{10}\}$ we may replace
$\log A$ by $\log(1+\log M)$. The implied constant is
uniform, while the threshold for $Y$ may depend on $m,\mathcal D$.
\end{corollary}

\begin{proof}
The same $F'=F$ and $K$ work throughout.
By \eqref{eq:low156}, the level $2$
condition and \eqref{eq:rho186},
$|\rho_{y_Y}-\rho|\le4/M$, so
$\rho_{y_Y}\ge\rho/2$ eventually.
For each real $\xi$ the original summands in the proof of
Proposition~\ref{prop:point190} give a normalized height bound
$\ll e^\xi t_i YA$ at position $i$, since the width scales
by $e^\xi$ at fixed orders in Theorem~\ref{thm:jet165}.
Thus \eqref{eq:ind151} gives \eqref{eq:fixed194} with
$C_{y_Y}\ll YA$. As $\sum_i t_i=m(m-1)/2$, we have
$L_{y_Y}\ll m^5 YA$. Apply \eqref{eq:e195} and, for the two
specified sets, use $A\ll1+\log M$ from
Proposition~\ref{prop:point190}.
\end{proof}

The $\log Y$ term still grows when
$Y$ goes to infinity first. Moreover
a different constant for each $Y$
need not give a single admissible
constant in Subsection~\ref{sec:first191}.

For any family of defects $c_Y(C)$
with bounded values at fixed parameters,
\[
   \lim_{\mathcal U}\inf_{C\in\mathcal K}c_Y(C)
                \le\inf_{C\in\mathcal K}\lim_{\mathcal U}c_Y(C)
\]
by comparison against each fixed $C$.
An upper bound on the left alone does
not bound the right. Both issues must
be addressed in passing to a moving
family.
\subsection{Thresholds in products of independent blocks}
\label{sec:threshold196}

\sectionopening{In this subsection, we begin the treatment of geometric progressions of scales in the moving model. The number of repetitions of a block can be taken arbitrarily large \emph{after} the block is fixed, and we use this twice, once in each prime interval (Subsections~\ref{sec:first199} and~\ref{sec:run202}). Here we define the threshold spaces $\mathcal D_t(V)$ of independent blocks and bound their coranks and heights (Lemma~\ref{lem:size196}) and their distances (Lemma~\ref{lem:tail196}). We need no comparison with a second family as in \eqref{eq:Hprime191}--\eqref{eq:Cprime191} for these results.}

Let $E_i$ be finite free spaces of
positive rank over a field or over a
quotient of a discrete valuation ring
by a positive power of its maximal
ideal. Let $V_i\subseteq E_i$ be free
direct summands for $1\le i\le N$.
Use normalized ranks and write
$\widetilde V_i$ for extension by all
other factors to $E=\bigotimes_i E_i$.
For $0\le t<N$ define
\[
  \mathcal D_t(V)=
    \sum_{|J|=t+1}\ \bigcap_{i\in J}\widetilde V_i
   =\bigcap_{|A|=t}\ \sum_{i\notin A}\widetilde V_i .
\]

In bases of $E_i$ adapted to $V_i$
both expressions are spanned by
the basis tensors having at least
$t+1$ entries in the selected parts
of the bases. Indeed these are exactly
the tensors with at least one such
entry outside every set of $t$ positions.
This proves the equality and shows
that $\mathcal D_t$ is a free direct
summand. For $t=0$ this is the
independent sum $\mathcal D_0(V)=\sum_{i=1}^N\widetilde V_i$.

For subspaces over a number field
the operation commutes with saturated
reduction, by choosing integral adapted
bases as in Subsection~\ref{sec:pheight151}.
Ordinary passage to a smaller positive
depth also commutes with it.

\begin{lemma}\label{lem:size196}
Let $X_1,\ldots,X_N$ be independent random variables
with $\Pr(X_i=1)=r(V_i)$ and $\Pr(X_i=0)=1-r(V_i)$.
If $z>0$ and $1-r(V_i)\le z$ for $1\le i\le N$, then
\begin{align}
      1-r(\mathcal D_t(V))
          &=\Pr\Big(\sum_i X_i\le t\Big)
                    \le \binom{N}{t}z^{N-t},\label{eq:rank196}\\
      H(\mathcal D_t(V))
          &\le \sum_i H(V_i)\Pr\Big(\sum_{j\ne i}X_j=t\Big)
          \le \binom{N-1}{t}z^{N-t-1}\sum_i H(V_i).
                                             \label{eq:h196}
\end{align}
The second assertion uses number field
heights divided by the respective
ambient dimensions and by $T_0$.
Both apply in the inner limits of
Subsection~\ref{sec:ultra188} for limiting
coranks $\le z$, with $H$ as in
\eqref{eq:height188} on finite-height
subspaces.
\end{lemma}
\begin{proof}
The basis count gives the probability in \eqref{eq:rank196}.
On its event at least $N-t$ coordinates vanish, so by independence
\[
 \Pr\Big(\sum_i X_i\le t\Big)
 \le \sum_{\substack{J\subseteq\{1,\ldots,N\}\\ |J|=N-t}}
       \prod_{j\in J}(1-r(V_j))\le\binom Nt z^{N-t}.
\]
Omit one coordinate for the last inequality in \eqref{eq:h196}.

For the first height inequality use
induction on $N$, starting with $N=1$,
where it is equality. Extend the
definition to $\mathcal D_{-1}=E$ and
$\mathcal D_N=0$, for which
$H(\mathcal D_{-1})=H(\mathcal D_N)=0$. On the first $N-1$
positions write $A=\mathcal D_t$ and
$B=\mathcal D_{t-1}$, so $A\subseteq B$.
Writing $S=A\otimes E_N$ and $T=B\otimes V_N$, we see
on the same bases that
\[
 \mathcal D_t(V)=S+T,\qquad S\cap T=A\otimes V_N.
\]
Hence by height submodularity
and \eqref{eq:tensor151} its normalized
height is at most
\[
    (1-r(V_N))H(A)+r(V_N)H(B)
                    +(r(B)-r(A))H(V_N).
\]
Here $r(B)-r(A)=\Pr(\sum_{i<N}X_i=t)$.
For the other terms condition on the last variable
and apply induction.

For the limits use representatives
attaining each height. The probabilities
are polynomials in the ranks, so
the finite inequalities give the
assertions by passage to the limit.
Changing representatives does not
affect the result in rank distance,
by contraction of each lattice operation
and the finite number of operations.
In particular a family of independent
sums or thresholds may be used as
one block in a later application.
\end{proof}

\begin{lemma}\label{lem:tail196}
For subspaces $V_i,U_i$ over a field put
$z_i=1-r(U_i)>0$ and
$e_i=\partial(V_i,U_i)$. Then
\begin{equation}\label{eq:relative196}
 \partial\big(\mathcal D_t(V),\mathcal D_0(U)\big)
           \le\frac{\prod_i z_i}{t+1}\sum_i\frac{e_i}{z_i}.
\end{equation}
If $V_i,U_i$ are free summands over
the arithmetic ring at depth $2b$
in Subsection~\ref{sec:ultra188}, write
$V_i',U_i'$ for their images at
depth $b$. Then
\begin{equation}\label{eq:relhalf196}
 \partial\big(\mathcal D_t(V'),\mathcal D_0(U')\big)
           \le\frac{\prod_i z_i}{t+1}\sum_i\frac{2e_i}{z_i}
\end{equation}
when all $z_i>0$, still using the
$e_i$ at depth $2b$. Also, without
a positive lower bound on the coranks,
if $0\le s\le t$ and all $e_i\le\delta\le1/2$,
then
\begin{equation}\label{eq:deep196}
 \partial\big(\mathcal D_t(V'),\mathcal D_s(U')\big)
                       \le 2^N(2\delta)^{t-s+1}.
\end{equation}
\end{lemma}

\begin{proof}
Over the field project to
$\bigotimes_i(E_i/U_i)$ with
kernel $\mathcal D_0(U)$. Choose
a basis of each quotient adapted
to the image of $V_i$, a fraction
$e_i/z_i$ of this basis. The image
of $\mathcal D_t(V)$ is spanned by
tensors having at least $t+1$ such
coordinates. If $L$ counts these coordinates in a uniformly
chosen product basis vector, then
\[
 \Pr(L\ge t+1)\le\frac{\mathbb E L}{t+1}
 =\frac1{t+1}\sum_i\frac{e_i}{z_i}.
\]
Multiply by the relative dimension $\prod_i z_i$ of the quotient
to obtain \eqref{eq:relative196}.

Over the arithmetic ring diagonalize
the map $V_i\to E_i/U_i$ at depth
$2b$ in bases of the two free
modules. Such bases are obtained
by pivoting at an entry of smallest
valuation, clearing its row and
column by elementary operations and
repeating on the remaining rectangle.
A diagonal entry of $p$-normalized
valuation $v<b$ contributes
$1-v/(2b)>1/2$ to the length of
the image divided by the length
of the coefficient ring. All other
entries vanish at depth $b$. Thus for the diagonal valuations $v_j$,
\[
 \tfrac12\#\{j:v_j<b\}\le\sum_{v_j<b}(1-v_j/(2b))
 \le e_i\dim E_i .
\]
At most $2e_i\dim E_i$ quotient coordinates therefore suffice
at depth $b$, where $\dim E_i$ denotes the free rank.

Apply the same basis
count as over the field, using
inclusion in the spans of these
coordinates. This gives
\eqref{eq:relhalf196} even though
the actual image need not be free.

Alternatively extend the diagonalizing
basis of $V_i$ to a basis of $E_i$.
At most $2e_i\dim E_i$ of the basis
vectors of $V_i'$ lie outside $U_i'$.
Mark these exceptions.
Any basis tensor counted in
$\mathcal D_t(V')$ with at most $t-s$
marked entries has at least $s+1$
entries in the respective $U_i'$,
so belongs to $\mathcal D_s(U')$.
Summing over choices of marked positions bounds the
remaining fraction of the whole basis by
\[
 \binom{N}{t-s+1}(2\delta)^{t-s+1}\le 2^N(2\delta)^{t-s+1},
\]
which proves \eqref{eq:deep196}.
\end{proof}

In \eqref{eq:relhalf196} the right
side is linear in the individual
excesses. They may therefore be
averaged over embeddings before use
when the $z_i$ are the unchanged
field coranks. In \eqref{eq:deep196}
one needs a bound at the individual
embeddings outside a set of vanishing
weight. We supply that bound below.
\subsection{Geometric blocks and the first prime interval}
\label{sec:geom197}

\sectionopening{In this subsection, we work in the model of Subsection~\ref{sec:model186} with the blocks $B_a(y;t)$ of $a$ scales in geometric progression \eqref{eq:block197} and with points $y_Y$ satisfying \eqref{eq:generic197}. We adapt the count of Theorem~\ref{thm:count187} to fewer positions and prove the local comparison in the first prime interval for every fixed forward shift (Proposition~\ref{prop:locals197}). These are used in Subsection~\ref{sec:first199}.}

Assume that $\rho$ of \eqref{eq:rho187}
is positive. Write
$r=n/[F:\Q]$ when used in an exponent.
Fix a real ratio $Q\ge1$, independent
of the selector dimension $q$.
For $a\ge1$ an integer put
\begin{equation}\label{eq:block197}
  B_a(y;t)=I^{[a]}(y;t),\quad
     t_i=Q^i\ (0\le i<a),\qquad
   R_a=\rho^a,\qquad D_*=Q^a .
\end{equation}
We have indexed the positions from
zero. With the natural coordinate
ordering $B_{aN}(y;t)$ is the sum on
independent blocks of the $N$ spaces
$B_a(y;t+i a\log Q)$, $0\le i<N$.

We will use the points $y_Y=(g_Y,\alpha_Y)$
of volume $Y$ with $g_Y$ as in
Subsection~\ref{sec:point190}, where the directions
satisfy the following condition:
\begin{equation}\label{eq:generic197}
 \begin{gathered}
  \text{For every fixed positive integer $D$,
        eventually $\alpha_Y$ has level $2$}\\
  \text{at precision $D$ and is nonzero.}
 \end{gathered}
\end{equation}

Such a choice exists even with integral
directions. Indeed for any fixed $j$
the first $j$ level conditions have
a simultaneous nonzero integral
solution at all sufficiently large
$Y$, by the nonempty sets open on
lines in Subsection~\ref{sec:count187} and
their finite intersection property.
Use increasing thresholds tending to
infinity and the largest $j$ whose
threshold has been reached. For any
choice satisfying \eqref{eq:generic197}
one has, for fixed $a,t$,
\begin{equation}\label{eq:cor197}
         1-r(B_a(y_Y;t))\longrightarrow R_a .
\end{equation}
Indeed the single corank differs from
$\rho$ by at most $4/D$ eventually
at each $D$, using the two individual
lower bounds and the bound on their
sum as in Corollary~\ref{cor:moving195}.
Use \eqref{eq:ind151} and then let
$D$ increase. No height bound is
imposed in \eqref{eq:generic197}.

\subsubsection{A count with fewer positions}
Set
\[
      m=1+\lceil(1+\log Q)a\rceil,\qquad
      P=m^{1+c_0}D_*^{d_1},
\]
with $c_0,d_1$ from \eqref{eq:expo187}.
For fixed $0<\sigma\le1$ take
$a$ sufficiently large, so that
$1/m\le\sigma$. Use
$\nu=P R_a$ and $\eta=\sigma R_a$.
Then \eqref{eq:count135} holds in the
$a$ positions of \eqref{eq:block197}
for shaped points of level $2$ at
$m^{10}$, for sufficiently large $X$.

We verify the change in the number
of positions. Extend each point of
the family by $m-1-a$ further positions
at scale one. In the dual of a tensor
product the annihilator of the space of
a point after this extension is the
tensor product of its annihilator
before the extension with those of the
extra positions. This follows
from the same adapted bases as in
\eqref{eq:ind151}. For any two finite
families $U_i,V_i$ in fixed respective
ambient spaces,
\[
        r\left(\sum_i U_i\otimes V_i\right)
             \ge r\left(\sum_i U_i\right)\min_i r(V_i).
\]

Indeed select a basis of $\sum_i U_i$
from their union and, for each selected
vector, tensor with the corresponding
$V_i$. These contributions are independent.

Apply the inequality before the inner
limit and use that the annihilator
of an intersection is the sum of the
annihilators, by the dimension formula
and inclusion. Each added position has
limiting corank at least $\rho-4/m^{10}$
for sufficiently large $X$. Thus the
bound in \eqref{eq:tuple187} for the
extended family gives in the original
positions a bound of
\[
   R_a\left(\frac{\rho}{\rho-4/m^{10}}\right)^{m-1-a}
      \left(e m^{c_0}D_*^{d_1}+C l m^{-8}\right)
                      \le \nu+l\eta
\]
for large $a$, since
$(\rho/(\rho-4/m^{10}))^{m-1-a}\to1$ as $a\to\infty$. Take
$\Lambda=l_*=\lfloor P/\sigma\rfloor+1$
before increasing $X$. This proves
the count.

\subsubsection{Uniformity in finitely many forward shifts}
Put $s_0=2+5r\ge7$. As in
Subsection~\ref{sec:windows189} use
$\mathcal P_X$ at precisions $m^{10},M$.
Take $\mathcal Q_X$ now to consist of
the shaped points with nonzero integral
direction of level $s_0$ at $M$.
Use $\lambda=\rho(1+1/m)$ and
$U=a\lambda^{a-1}$. Choose the integer
$M\ge m^2$ so large that
\begin{equation}\label{eq:choice197}
 \delta=\frac{n(s_0+5n+12)U}M,\qquad
 \delta'=\frac{7U}M,\qquad
         (\nu+\eta)(\delta+\delta')\le\eta^2 .
\end{equation}
With $\kappa$ of \eqref{eq:theta189}
take
\[
         \theta=\kappa M^{-4}/4,\qquad \omega=1/2 .
\]

At a center $x$ and a prime pair
$\mathfrak p\in\mathcal W(Y,x,\omega)$
write $s^{(2)}$ for the reduction at
twice the depth $b$ of \eqref{eq:depth188}.
Use $s$ for the reduction at $b$ with
its usual weight.

\begin{proposition}\label{prop:locals197}
There exist arbitrarily large centers
$x=\log X^n$ with a fixed tuple
$\mathcal F_x$ of at most $P/\sigma$
members of $\mathcal P_X$ for each.
With
\[
           Z_x(t)=\bigcap_{y\in\mathcal F_x} B_a(y;t)
\]
we have $1-r(Z_x(t))\le(2P+\sigma)R_a$.

For every fixed $t\ge0$ and each such
center,
\begin{equation}\label{eq:locals197}
 \limsup_{Y\to\infty}\ 
     \sup_{\mathfrak p,\,y^*}
       \partial(s^{(2)}Z_x(t),s^{(2)}B_a(y^*;t))
                            \le 3\sigma R_a ,
\end{equation}
where the supremum is over
$\mathfrak p\in\mathcal W(Y,x,\omega)$ and over
the points $y^*=(g_Y,\alpha^*)$ whose direction
$\alpha^*$ is nonzero, integral and of level
$s_0$ at $M$. The tuple is chosen
independently of $t$.
\end{proposition}
\begin{proof}
\proofstep{The corank bound}
The comparison \eqref{eq:replace135}
holds with $\delta$ in \eqref{eq:choice197}.
Use the argument of
Corollary~\ref{cor:replace150} starting
at $s_0$, with excess at least $s_0+5n$.
There are at most $n$ moves with
individual defects at most
$(s_0+5n+12)U/M$. The comparisons
on lines are justified exactly as in
Theorem~\ref{thm:count187} with these
$a$ positions. In particular their
height bounds hold for each fixed
$t_i$ and the excess condition follows
from $(s_0+5n+8)/M\le\rho/m$ for
large $m$.

The count just proved and
Lemma~\ref{lem:select135} now give the
tuples of a common length $l$ and
\eqref{eq:old135}--\eqref{eq:new135}
at shift zero. Proposition~\ref{prop:model186}
gives the same ranks for every common
shift. This proves the corank assertion.

\proofstep{The local comparison}
For every old member and each
sufficiently large prime pair, use
the positive-index refinement of
Theorem~\ref{thm:windows189}. Its
proof still applies with the powers
of \eqref{eq:speed191} and the new
depth $2b$. In the notation of
Subsection~\ref{sec:loc156} we have
\[
 \limsup_{T_0\to\infty}\frac{2b-1}{H}
     \le \frac{2dK\theta}{t_i e^t}
     \le M^{-4}/32
\]
since $t_i e^t\ge1$. All other
width errors tend to zero at fixed
prime. The old loss still vanishes
as $p\to\infty$ at fixed $t$, and
the level tests are unchanged.

The refined points have level at
most $7\le s_0$ and the distance
bound is $\delta'$. By the common
shape ranges in Subsection~\ref{sec:point190},
$y^*$ is eligible at the refined
scale $(pX^n)^{1/n}$. Use
\eqref{eq:new135} on the refined tuple
with this one extra entry. The argument
of Theorem~\ref{thm:first191} before
summing the weights now gives
\[
       \partial(s^{(2)}Z_x(t),s^{(2)}B_a(y^*;t))
          \le 2\eta+(l+1)\delta+l\delta'+o(1)
          \le3\eta+o(1)
\]
by \eqref{eq:choice197}. The error
comes from the fixed tuple, independent
of the choice of $y^*$.

The congruence and the threshold for
the comparison of orders in
Subsection~\ref{sec:prof153}
depend on the orders, unchanged by
increasing the width, so the old
centers work for every fixed $t\ge0$.
\end{proof}
\subsection{Short directions for a long progression}
\label{sec:joint198}

\sectionopening{In this subsection, we choose a point $y^*$ satisfying two requirements at once (Proposition~\ref{prop:joint198}). The first local estimate (Proposition~\ref{prop:locals197}) needs a fixed precision $M$ throughout many blocks, while the replacement in a rank test on their full product can use a much higher precision $M'$, as in Proposition~\ref{prop:short163}. The proposition is used in the proof of Theorem~\ref{thm:first199}.}

\begin{proposition}\label{prop:joint198}
Fix $Q\ge1$, the positive integer $M$
of Subsection~\ref{sec:geom197}, and $0<\zeta\le1$.
For each sufficiently large integer
$k$, each fixed test space $V$ in
the full external space of the $k$
positions, and all sufficiently large
$Y$, there is a point $y^*$ at $g_Y$
of level $s_0$ at $M$ with nonzero
integral direction, such that
\begin{align}
   \partial(V,B_k(y_Y;0))
      &\le\partial(V,B_k(y^*;0))+\zeta R_k ,
                                     \label{eq:test198}\\
   1-r(B_k(y^*;0))&\le 2 R_k ,       \label{eq:cor198}\\
   H(B_k(y^*;0))&\le C k^2 Q^k R_k Y .
                                     \label{eq:h198}
\end{align}
For $k=aN$ with $a,N$ positive integers
we may also require
\begin{equation}\label{eq:sub198}
      R_a/2\le 1-r(B_a(y^*;0))\le2R_a .
\end{equation}
Here $y_Y$ satisfies \eqref{eq:generic197}.
The constant $C$ can depend on the
template, $\rho,Q,M,\zeta$, and is
independent of $k,V,Y$.
\end{proposition}

\begin{proof}
\proofstep{Parameters}
Take $M'=k^3$, increasing the lower
threshold on $k$ so that $M'\ge M$.
For large $Y$ the starting direction
has level $2$ at both precisions.
All the lower test bounds with
tolerances $1/M,1/M'$ hold by
Corollary~\ref{cor:common161}. Put
$\lambda'=\rho(1+1/k)$ and
$U'=k(\lambda')^{k-1}$. Apply
Proposition~\ref{prop:short163} at
precision $M'$ with
\[
   X=Y^{1/n},\qquad Z=Q^{k/n}X,\qquad
   \epsilon=1/M',\quad w=(M')^6,\quad
   h=(M')^{-7},\quad\theta=h/(2K^2).
\]

The bound $H_*=K^2 Z^n$ is admissible
in Subsection~\ref{sec:short163} since
$Q^i\le Q^k$. The line comparison in the proof of
Theorem~\ref{thm:count187} applies to
every fixed $V$ at these parameters.
The level excess condition holds because
$(s_0+8)/M'\le\rho/k$ eventually.
In particular, since $U'\le(e/\rho)k R_k$, the defect in
\eqref{eq:cost163} is bounded by
\[
 C_r U'/M'\le (C_r e/\rho)k^{-2}R_k\le\zeta R_k
\]
for sufficiently large $k$.

\proofstep{Choice of the direction}
We make explicit the modification in
the choice of the direction. In the
proof of Proposition~\ref{prop:short163}
require, in the set $\mathcal G_j$,
level $2+5j$ at $M$ as well as at
$M'$. On each line through a member,
failure of the extra requirement at
$j+1$ means that at least one of the
two tests at $M$ increases by more
than $5/(2M)$.

For a given test the
finite-set argument with
Theorem~\ref{thm:jet149} in the proof
of Proposition~\ref{prop:point190}
bounds the number of such failures
by $O(M^{14}Y)$. It uses width
multiplier one, which is legitimate
by the shift independence of each
test. Thus a parameter bound in
Proposition~\ref{prop:short163} for
the combined requirements is
\[
              \nu_0=C_1 (M')^{14} Z^n .
\]
Indeed it covers the original failures
by $3H_*/(h\theta)\le6K^4(M')^{14} Z^n$,
the extra failures, and the forbidden
hyperplanes, on choosing $C_1$ large
enough.

All conditions are homogeneous
under nonzero scalar multiplication
except for the comparison defect, for
which the original argument
still applies. In this model the
external flags themselves are unchanged
by common scalar substitution in their
internal roots, by \eqref{eq:flag181}.

\proofstep{Coranks}
We have therefore obtained
\eqref{eq:test198} and both levels for
the final direction $N_0\beta$ with
\[
   |\beta|_*\ll ((M')^{14} Z^n)^{(r-1)/n},
      \qquad \beta z\ne0
       \quad(0<\|z\|_\infty\le4KZ,\ z\in\mathbb Z^n).
\]
Write $z_*$ for the single corank. By the two test
bounds and \eqref{eq:rho186}, $|z_*-\rho|\le(s_0+2)/M'$.
For $1\le j\le k$,
\[
 \left|\frac{z_*^j}{\rho^j}-1\right|
 \le\left(1+\frac{s_0+2}{\rho M'}\right)^k-1\longrightarrow0
\]
uniformly, since $k/M'\to0$ and $\rho>0$.
This proves \eqref{eq:cor198} and
\eqref{eq:sub198}.

\proofstep{Height}
For the height use the original summands
as in Subsection~\ref{sec:point190}. The nodes
$z_x=\beta(N_0x)$ are distinct and
\[
       |z_x|_*^d/Y
            \ll ( (M')^{14} Q^k)^{(r-1)/r}.
\]
Indeed $\|N_0x\|_\infty\le KX$,
$X^n=Y$ and $dr=n$. Apply
\eqref{eq:jet165} at size parameter
$Y$, using $\sum_x\psi(x)\ll1$ and
$Y\psi(x)\ll1$.

At width $Q^i u_0 Y T_0$
the limiting normalized height of
the transformed summands is bounded by
a constant times
$Q^iY(1+\log M'+k\log Q)$.

The bound passes to the external
values by \eqref{eq:hrel145},
\eqref{eq:small186} and
\eqref{eq:height183} as in
Proposition~\ref{prop:point190}.
Now \eqref{eq:ind151} and the single corank estimate give
\[
 H(B_k(y^*;0))\ll \rho^{k-1}Y(1+\log M'+k\log Q)\sum_{i<k}Q^i .
\]
Since $\sum_{i<k}Q^i\le kQ^k$ and
$1+\log M'+k\log Q=O_Q(k)$, this proves \eqref{eq:h198}.
\end{proof}

The replacement can be made after
the entire product of old points is
chosen. Its bound does not involve
the height of the test space. In
particular this use of a high
precision does not reduce the weights
in the first prime interval.
\subsection{The first estimate for long geometric progressions}
\label{sec:first199}

\sectionopening{In this subsection, we approximate the moving block $B_k(y_Y;0)$ of a long geometric progression by a fixed expression of controlled corank (Theorem~\ref{thm:first199}). The proof combines the local comparison of Proposition~\ref{prop:locals197}, the threshold bounds of Lemmas~\ref{lem:size196} and~\ref{lem:tail196} and the short direction of Proposition~\ref{prop:joint198}. The theorem is the starting point of Subsection~\ref{sec:run202}.}

Call a family $Z(t)$ in the external
space of $k$ positions a fixed
expression if it is a finite lattice
expression in the individual position
values of Subsection~\ref{sec:model186} with
fixed points over $F$ and fixed real
shifts, all increased by $t$. The
full and zero coordinate spaces are
allowed. Each operation is applied
before taking the inner limit. In
particular independent sums and the
thresholds of Subsection~\ref{sec:threshold196}
between disjoint blocks are allowed.

By \eqref{eq:height186}, extension and
submodularity there is a finite $C_Z$
with $H(Z(t))\le C_Z e^t$ for all $t\in\R$.
By Proposition~\ref{prop:model186} and
the attainment argument of
Subsection~\ref{sec:entropy195},
\[
 r(Z(t))=r(Z(0)),\qquad
 \partial(C,Z(t))=\partial(C,Z(0))
 \qquad(t\in\R,\ C\in\mathcal K).
\]

\begin{theorem}\label{thm:first199}
Let $Q\ge1$ and $0<\rho\le1$.
For every $\epsilon>0$ and $0<\tau\le1$
there are arbitrarily large positive
integers $k$ and fixed expressions
$Z(t)$ in $k$ positions such that
\begin{align}
 1-r(Z(0))&\le R_k
        \exp\big(((d_1+1)\log Q+\epsilon)k\big),
                                             \label{eq:size199}\\
 \limsup_{Y\to\infty}\partial(Z(0),B_k(y_Y;0))
      &\le\tau R_k .                        \label{eq:approx199}
\end{align}
The same expressions work for every
choice satisfying \eqref{eq:generic197}.
\end{theorem}

\begin{proof}
\proofstep{Block thresholds}
Choose $0<\alpha<1/4$ so that
$\alpha\log(1/\rho)<\epsilon/4$ and
$0<\sigma\le \alpha\tau/96$.
Take $a$ sufficiently large in
Subsection~\ref{sec:geom197} for this $\sigma$
and large enough that
\[
   \frac{\log 2+\log(2P+1)}a
                  \le d_1\log Q+\epsilon/4 .
\]
This is possible since $m=O_Q(a)$
and $D_*=Q^a$. Now choose $M,\theta,\omega$
and the centers of
Proposition~\ref{prop:locals197}.
The mass $a_1=\theta(1-e^{-\omega})$
is fixed and positive. Let $N$ increase
and put
\[
       k=aN,\qquad t_0=\lfloor\alpha N\rfloor,\qquad
       V_x(t)=\mathcal D_{t_0}
                    \big((Z_x(t+i a\log Q))_{0\le i<N}\big).
\]
By \eqref{eq:rank196},
\begin{align*}
   1-r(V_x(0))
        &\le 2^N ((2P+\sigma)R_a)^{N-t_0}\\
        &\le R_k\,2^N(2P+1)^N \rho^{-\alpha k}\\
        &\le R_k\exp\big((d_1\log Q+\epsilon/2)k\big).
\end{align*}

\proofstep{The expression and its corank}
Use the constant $C$ of
Proposition~\ref{prop:joint198} for
$\zeta=\tau/4$ and select
\[
            J=\left\lceil\frac{4C k^2 Q^k}{\tau a_1}
                        \right\rceil+1
\]
of the centers, say $x_1,\ldots,x_J$, with
$|x_\mu-x_{\mu'}|\ge1$ for $\mu\ne\mu'$. Put
$Z(t)=\bigcap_{\mu=1}^J V_{x_\mu}(t)$.
The family $Z(t)$ is a fixed
expression since the selected
directions are integral. Since only $k$ varies in the
formula for $J$, we have $J\le\exp((\log Q+\epsilon/2)k)$
for large $N$. Summing the $J$ coranks gives
\[
 1-r(Z(0))\le J R_k\exp\big((d_1\log Q+\epsilon/2)k\big)
 \le R_k\exp\big(((d_1+1)\log Q+\epsilon)k\big),
\]
proving \eqref{eq:size199}.

\proofstep{The first interval}
Fix this $N$. Apply
Proposition~\ref{prop:joint198} with
$V=Z(0)$ for each sufficiently large
$Y$, and put $U_i=B_a(y^*;i a\log Q)$.
All $N$ blocks have the same limiting
corank $z_*\ge R_a/2$, with
$z_*^N\le2R_k$. For each fixed chosen
center the averaged directed excess
at twice the arithmetic depth from
$Z_x(i a\log Q)$ to $U_i$ is at most
$3\sigma R_a+o(1)$ as $Y\to\infty$ by
\eqref{eq:locals197}, uniformly in
the indicated prime pair.

Apply
\eqref{eq:relhalf196} before taking
the inner limit, then average over
extensions and pass to the limit.
The denominators are bounded away
from zero on an inner set of full
ultrafilter measure by \eqref{eq:sub198},
and the coranks at any one finite
stage are independent of the embedding.

By inclusion $sZ(0)\subseteq sV_x(0)$
and commutation of thresholds with
reduction this gives
\begin{align*}
  \partial(sZ(0),s B_k(y^*;0))
     &\le \frac{z_*^N}{t_0+1}
                       \frac{2N(3\sigma R_a+o(1))}{z_*}\\
     &\le (24\sigma/\alpha)R_k+o(1)
                       \le\tau R_k/4+o(1).
\end{align*}
Only finitely many centers and shifts
are in use for this limit.

\proofstep{Conclusion}
Sum \eqref{eq:arith188} over the
disjoint intervals for $Z(0)$ and
$B_k(y^*;0)$. Divide by $Y$ and pass
to upper limits as in
Lemma~\ref{lem:weigh146}. The fixed
height of $Z(0)$ divided by $Y$
tends to zero, while \eqref{eq:h198}
bounds the moving contribution. Thus
\[
 \limsup_{Y\to\infty}\partial(Z(0),B_k(y^*;0))
      \le \frac{\tau R_k}4+
             \frac{C k^2 Q^k R_k}{J a_1}
      \le\frac{\tau R_k}2 .
\]
By \eqref{eq:test198} the upper limit for the original target
is at most $\tau R_k/2+\zeta R_k=3\tau R_k/4$, proving
\eqref{eq:approx199}. This also shows
why no bound on $C_Z$ uniform in $k$
is asserted. The limit in $Y$ was
taken with the entire expression fixed.
\end{proof}
\subsection{The second interval for an entire fixed expression}
\label{sec:expr200}

\sectionopening{In this subsection, we strengthen the second local comparison, following the proof of Theorem~\ref{thm:fixed194}, so that it applies to an entire fixed expression of Subsection~\ref{sec:first199} at twice the arithmetic depth (Proposition~\ref{prop:expr200}). This is the form needed for \eqref{eq:deep196} in the proof of Theorem~\ref{thm:run202}.}

Fix any expression $Z(t)$ as in
Subsection~\ref{sec:first199}. For $x=-l$,
$l\ge0$ integral, let $\mathfrak p$
range over $\mathcal W(Y,x,\omega)$.
At an extension $\tau$ of its embedding
write $s_\tau^{(2)}$ for saturated
reduction at twice the depth
$b$ in \eqref{eq:depth188}. For a
real-valued quantity $D_\tau$ at
finite $T_0$ write
\[
          [D_\tau]_{\mathfrak p}
                =\lim_{\mathcal U_0}\mathbb E_\tau D_\tau .
\]

We use bounded quantities here.
In particular $[(D_\tau-c)^+]_{\mathfrak p}$
tests the excess over a bound before
averaging. Denote by $Z_{T_0}(t)$
the finite expression on the defining
representatives.
\begin{proposition}\label{prop:expr200}
For every $\delta>0$ there are fixed
$\theta>0$ and $0<\omega\le1/2$
such that for every fixed $l\ge0$
integral and every fixed $v\ge0$,
\begin{align}
  D_\tau&=\Delta\big(
        s_\tau^{(2)} Z_{T_0}(v-l),
        s_\tau^{(2)} Z_{T_0}(v+\log Y)\big),\nonumber\\
  \lim_{Y\to\infty}\ 
    \max_{\mathfrak p}
         [(D_\tau-\delta)^+]_{\mathfrak p}&=0 .
                                                  \label{eq:tail200}
\end{align}
The parameters $\theta,\omega$ are
independent of $l,v$. Uniformity of
convergence as $l,v$ vary is not asserted.
\end{proposition}

\begin{proof}
\proofstep{A single value}
First take a single value with
fixed shift $w$ in its position.
Additional full factors preserve
the finite distances exactly. If the
single value has limiting corank
zero, the same is true at both shifts.
The finite reduced distance is at most
the sum of their field coranks at
every embedding, so \eqref{eq:tail200}
holds immediately in this case.

For positive limiting corank use the proof
of Theorem~\ref{thm:fixed194} with
$t_i=e^{v+w}$. In place of $K^2$
use any fixed $K_1^2\ge1$ dominating
the ratios $|S|/(e^w u_0D(g))$ in
all summands of the expression. This
allows negative $w$, since it is
only this ratio with $e^{v+w}$ in
the denominator that was bounded
there. The roots at the finitely
many points belong to $F$.
For a fixed $0<\gamma\le1/4$ take
\[
       \theta=\gamma^2/(8dK_1^2W_0),
       \qquad \omega=\gamma/W_0 ,
\]
halving the first parameter to
allow twice the depth.

Use the three families of spaces
$X_j,I_j,A_j$ of the proof of
Theorem~\ref{thm:fixed194}. The
comparison of the reduced subspaces
$X_0,X_1$ holds at every extension,
with the same finite-width error,
by \eqref{eq:div139} and interleaving.
Consequently for
$e_\tau=\partial(s_\tau^{(2)} I_1,
                   s_\tau^{(2)} I_0)$,
\[
              [(e_\tau-\gamma^2)^+]_{\mathfrak p}
                                 =O(1/\log p).
\]
Indeed \eqref{eq:whole155} holds at
each extension. The difference of the
two field tests has inner limit zero
and is independent of the extension.
Twice the distance between the reduced subspaces
has upper limit at most $\gamma^2$,
and the remaining term is twice the
nonnegative old loss whose average
is $O(1/\log p)$ by \eqref{eq:mean155}.

\proofstep{The flag discrepancy}
Apply \eqref{eq:one193} at each
extension. The difference of the field
objectives has inner limit zero by
Lemma~\ref{lem:shift193} and the
old flag discrepancy has mean
$O(1/\log p)$ by \eqref{eq:budget192}
as in Subsection~\ref{sec:fixed194}. Hence
\[
 \left[\big(\partial(s_\tau^{(2)} A_1,
                 s_\tau^{(2)} A_0)-2\gamma\big)^+
                 \right]_{\mathfrak p}=O_\gamma(1/\log p).
\]

The difference between the two directed excesses is
$r(A_1)-r(A_0)$, again with inner limit zero.
The distance from the second to the
third value has upper limit at most
$2\gamma$ uniformly in the extension,
by the field comparison and contraction.
Thus \eqref{eq:tail200} holds for
one value with tolerance $6\gamma$.
The bounds tend to zero as $Y$
increases for fixed $l,v$, since
$p\ge Y e^{l-\omega}$.

\proofstep{Lattice operations}
For completeness we check the passage
through a lattice operation. Suppose
$U_0,V_0$ are two old subexpressions
and $U_1,V_1$ their new values. All
three field ranks, of the two
arguments and of their intersection,
have the same inner limits at the
two shifts by Proposition~\ref{prop:model186}.
Here $Y$ is fixed during this limit.
Abbreviate $s=s_\tau^{(2)}$. In the
direction from new to old we have
\begin{align*}
 \partial(s(U_1\cap V_1),s(U_0\cap V_0))
    &\le\partial(sU_1,sU_0)+\partial(sV_1,sV_0)
                              +L_s(U_0,V_0).
\end{align*}
Indeed the first space is contained
in $sU_1\cap sV_1$ and one loses
only the old intersection loss on
returning from $sU_0\cap sV_0$.
For sums the reversed estimate is
\[
 \partial(s(U_0+V_0),s(U_1+V_1))
 \le\partial(sU_0,sU_1)+\partial(sV_0,sV_1)+L_s(U_0,V_0).
\]
Indeed $s(U_1+V_1)$ contains $sU_1+sV_1$, while
$s(U_0+V_0)$ contains $sU_0+sV_0$ with codimension $L_s(U_0,V_0)$.

In each case the opposite directed
excess differs by a quantity with inner
limit zero, uniformly in the extension.
The old loss has mean $O(1/\log p)$
by \eqref{eq:det142} since at fixed
$v,l$ the defining representatives
have bounded normalized height.
The bound follows from
\eqref{eq:height186} and submodularity
before the inner limit.

\proofstep{Conclusion}
If both arguments satisfy \eqref{eq:tail200}
with tolerance $c$, then their sum or intersection
does so with tolerance $4c$ by the
preceding bounds and
$(x+y)^+\le x^++y^+$. Full and zero
spaces have error zero. If $h$ is the largest number of
successive operations from any initial subspace to the final
expression, take $\gamma$ so small that
$6\gamma\,4^h\le\delta$. This proves
the proposition.
\end{proof}

It follows that for any fixed finite
list of shifts $v_i\ge0$, outside
a set of extensions of limiting mean
weight tending to zero, all the deep
distances are at most $2\delta$. Indeed,
with $D_\tau$ as in Proposition~\ref{prop:expr200}
for $v=v_i$,
\[
 \mathbf 1_{\{D_\tau>2\delta\}}\le\frac{(D_\tau-\delta)^+}{\delta}.
\]
Sum these bounds over $i$ before the limits.
No bound on the heights of the new
expressions is used in this argument.
\subsection{Reducing the error in successive constant subspaces}
\label{sec:stages201}

\sectionopening{In this subsection, we approximate the last member $W_L$ of a chain of families $W_0,\ldots,W_L$ by a constant, one step at a time (Lemma~\ref{lem:stages201}). This avoids a loss when the auxiliary spaces have much larger corank than the final target: at each step only the part left over from the previous approximation enters the intersection bound again. The lemma is applied in the proof of Theorem~\ref{thm:run202}.}

In the lattice of Subsection~\ref{sec:ultra188}
fix $L\ge1$ and families
$W_j(t)$, $0\le j\le L$, $t\in\R$.
Suppose that there are $U,V>0$ such that
\begin{align}
   1-r(W_0(0))&\le U,\qquad
                H(W_j(t))\le V e^t ,          \label{eq:mass201}\\
  \partial(C,W_j(t))&=\partial(C,W_j(0))
                         \qquad(C\in\mathcal K). \label{eq:fix201}
\end{align}
Use fixed $\theta>0$, $0<\omega\le1/2$
in the second interval and put
$a_2=\theta(1-e^{-\omega})$. Fix
$0<\beta\le U$. Suppose for $1\le j\le L$
and every fixed integer $l\ge0$,
\begin{equation}\label{eq:local201}
  \limsup_{Y\to\infty}
   \max_{\mathfrak p\in\mathcal W(Y,-l,\omega)}
       \partial(s W_{j-1}(-l),s W_j(\log Y))\le\beta/4 .
\end{equation}

\begin{lemma}\label{lem:stages201}
Put $D=(U/\beta)^{1/L}$. There is
$C\in\mathcal K$ satisfying
\begin{align}
     \partial(C,W_L(0))&\le\beta,\qquad
     1-r(C)\le L(4U+8VD/a_2).             \label{eq:cost201}
\end{align}
\end{lemma}

\begin{proof}
\proofstep{Intersections of shifts}
Put $d_j=\beta D^{L-j}$. Start with
$C_0$ the full space, so
$\partial(C_0,W_0(0))\le d_0=U$.
Inductively take a constant $C_{j-1}$
with $\partial(C_{j-1},W_{j-1}(0))\le d_{j-1}$. Put
\[
     J=1+\left\lceil \frac{4V}{a_2d_j}\right\rceil,\qquad
     P_b=C_{j-1}\cap
               \bigcap_{l=b}^{b+J-1} W_{j-1}(-l)
                     \quad(b=1,2,\ldots).
\]
Since $H(C_{j-1})=0$, \eqref{eq:mass201} and submodularity give
\[
 H(P_b)\le V\sum_{l=b}^{b+J-1}e^{-l}\longrightarrow0\qquad(b\to\infty).
\]
Further
\begin{equation}\label{eq:increment201}
   r(C_{j-1})-r(P_b)
       \le\sum_{l=b}^{b+J-1}\partial(C_{j-1},W_{j-1}(-l))
       \le Jd_{j-1}
\end{equation}
by the intersection rank inequality
and \eqref{eq:fix201}. The right side
involves $d_{j-1}$ even when the
corank of each space being intersected
is close to one.

\proofstep{The next step}
Fix an ultrafilter $\mathcal U$ tending
to infinity in $Y$. Use $Q_Y=W_j(\log Y)$
in Lemma~\ref{lem:weigh146} with
$E_*=1$. For each fixed $b$ inclusion
and \eqref{eq:local201} at the $J$
disjoint centers give
\[
         b_Q(P_b)\le\beta/4+\frac{V}{J a_2}
                              \le d_j/2 .
\]

On the closed interval $P\subseteq C_{j-1}$
use the defect
\[
        c(P)=\frac{b_Q(P)}{d_j}+
         \frac{r(C_{j-1})-r(P)}{2Jd_{j-1}} .
\]
This is nonnegative, continuous and
submodular by Lemma~\ref{lem:weigh146}
and the rank identity. The interval
is closed by continuity of directed
excess, hence complete, contains zero
and is stable under sum and intersection.
Thus the proof of Lemma~\ref{lem:neutral132}
applies there with the restriction of
the function used in Subsection~\ref{sec:ultra188}.
Its zeros are the constants of the
interval.

As $c(P_b)\le1$ and
$H(P_b)\to0$, there is a constant
$C_j\subseteq C_{j-1}$ with $c(C_j)\le1$.
By \eqref{eq:fix201} this gives
\[
     \partial(C_j,W_j(0))=b_Q(C_j)\le d_j,\qquad
     r(C_{j-1})-r(C_j)\le2Jd_{j-1}
                                \le4U+8VD/a_2 ,
\]
using $d_{j-1}=D d_j$ and $d_{j-1}\le U$.
Since $d_L=\beta$, the first inequality gives the required
excess. Summing the second gives
\[
 1-r(C_L)=\sum_{j=1}^L\big(r(C_{j-1})-r(C_j)\big)
 \le L(4U+8VD/a_2).
\]
\end{proof}

The families in \eqref{eq:local201}
need not be the same at successive
steps. The next application will
decrease the number of required
selected positions from one step to
the next. This permits a very small
local error at fixed interval mass.
\subsection{An entropy bound for the moving geometric progression}
\label{sec:run202}

\sectionopening{In this subsection, we obtain a constant subspace at the exponent $2r$ in the model of Subsection~\ref{sec:model186} (Theorem~\ref{thm:run202} and Corollary~\ref{cor:all202}). We apply Lemma~\ref{lem:stages201} to thresholds of the fixed expression of Theorem~\ref{thm:first199}, with the local estimates from Proposition~\ref{prop:expr200} and \eqref{eq:deep196}. Corollary~\ref{cor:profile202} gives the resulting bound \eqref{eq:lim202} for the integral of the growth function.}

As in Subsection~\ref{sec:geom197},
$r=n/[F:\Q]$. There is no assumption
of an automorphism interchanging two
placements.

\begin{theorem}\label{thm:run202}
Let $Q\ge1$ and $\rho>0$. For every
$\epsilon>0$ and $0<\tau\le1$
there are arbitrarily large integers
$k$ with a single $C\in\mathcal K$
in the $k$ external positions satisfying
\begin{align}
    1-r(C)&\le R_k
              \exp\big((2r\log Q+\epsilon)k\big),
                                              \label{eq:size202}\\
    \limsup_{Y\to\infty}\partial(C,B_k(y_Y;0))
                  &\le\tau R_k .              \label{eq:approx202}
\end{align}
The choice of $C$ works for every
family satisfying \eqref{eq:generic197}.
\end{theorem}
\begin{proof}
\proofstep{The families $W_j$}
Choose $0<\alpha<1/4$ with
$2\alpha\log(1/\rho)<\epsilon/8$.
Apply Theorem~\ref{thm:first199} with
errors $\epsilon/8$ and $\alpha\tau/4$,
choosing a length $b_0$ so large that
$\log2/b_0<\epsilon/8$. Denote its
fixed expression by $Z(t)$ and put
\[
 h_1=(d_1+1)\log Q+\epsilon/8,\qquad
 z=R_{b_0}\exp(h_1 b_0),\qquad H(Z(t))\le C_Ze^t .
\]
Take $C_Z\ge1$. By Theorem~\ref{thm:first199}, $1-r(Z(t))\le z$
for every $t$, where $z$ may exceed one.

Let $N$ grow and use $k=b_0N$.
For an integer $L\ge1$ to be fixed
independently of $N$, put
\[
  t_j=\lfloor(2-j/L)\alpha N\rfloor,\qquad
  W_j(t)=\mathcal D_{t_j}
     \big((Z(t+i b_0\log Q))_{0\le i<N}\big),
                            \qquad 0\le j\le L .
\]
Each $W_j(t)$ is a fixed expression,
so \eqref{eq:fix201} holds. Define
\[
 \begin{aligned}
 U&=R_k\exp(h_2 k),\qquad
    h_2=h_1+(\log2)/b_0+2\alpha\log(1/\rho),\\
 V&=C_Z N \rho^{-b_0} Q^k U,\qquad
        \beta=\tau R_k/2 .
 \end{aligned}
\]
By Lemma~\ref{lem:size196} we have
\eqref{eq:mass201}. Indeed
\[
       2^N z^{N-t_j}
       \le 2^N R_k \rho^{-2\alpha k}
                       \exp(h_1 k)=U ,
\]
and, using $1/z\le\rho^{-b_0}$,
\[
 H(W_j(t))\le \frac{2^N z^{N-t_j}}{z}\,C_Z N Q^k e^t
 \le V e^t .
\]
Take $L$ so large that $h_2/L<\epsilon/8$.
Then
\[
 D=(U/\beta)^{1/L}=(2/\tau)^{1/L}\exp(h_2 k/L)
 \le\exp(\epsilon k/4)
\]
for all sufficiently large $N$.

\proofstep{The local condition}
We verify \eqref{eq:local201} at
interval parameters fixed before $N$.
Choose $0<\delta<1/2$ so small that
\[
              2(2\delta)^{\alpha/L}<\rho^{b_0}.
\]
Apply Proposition~\ref{prop:expr200}
to $Z$ with tolerance $\delta/2$,
obtaining $\theta,\omega$ and hence
$a_2>0$ independent of $N$. At every
fixed $N,l$ the finitely many shifts
$v=i b_0\log Q$ give simultaneous deep
distances $\le\delta$ outside a set
of embeddings whose mean weight tends
to zero in the indicated order of
limits.

At all other embeddings apply
\eqref{eq:deep196} at the two depths,
using
\[
             t_{j-1}-t_j+1\ge\alpha N/L .
\]
The thresholds commute with reduction,
and every local excess is at most one.
Thus
\begin{align*}
 \limsup_{Y\to\infty}
  \max_{\mathfrak p\in\mathcal W(Y,-l,\omega)}
  \partial(sW_{j-1}(-l),sW_j(\log Y))
        &\le 2^N (2\delta)^{\alpha N/L}
         \le \beta/4
\end{align*}
for all sufficiently large $N$.
The first bound holds for every fixed $l$. The second is
independent of $l$ since
\[
 \frac{2^N(2\delta)^{\alpha N/L}}{\beta}
 =\frac2\tau\left(\frac{2(2\delta)^{\alpha/L}}{\rho^{b_0}}\right)^N\to0 .
\]
This proves \eqref{eq:local201} with
the needed order of quantifiers.

\proofstep{The corank}
By Lemma~\ref{lem:stages201} there
is a constant $C$ with
$\partial(C,W_L(0))\le\beta$ and
\[
 \frac{1-r(C)}{R_k}
 \le L e^{h_2 k}
   \left(4+\frac{8 C_Z N\rho^{-b_0}}{a_2}
                    Q^k e^{\epsilon k/4}\right).
\]
The logarithm of this bound divided
by $k$ has upper limit at most
$h_2+\log Q+\epsilon/4<2r\log Q+\epsilon$
as $d_1+2=2r$. The possibly large
constant $C_Z/a_2$ is fixed. This
proves \eqref{eq:size202}.

\proofstep{The approximation}
Finally compare $W_L(0)$ against
$B_k(y_Y;0)$ over the field. For each
of the $N$ separate blocks, the
directed excess from $Z(i b_0\log Q)$
to $B_{b_0}(y_Y;i b_0\log Q)$ has upper
limit $\le\alpha\tau R_{b_0}/4$. This
is \eqref{eq:approx199} and common
shift invariance at each fixed $Y$.
Each target block corank tends to
$R_{b_0}$ by \eqref{eq:cor197}.
Apply \eqref{eq:relative196}, taking
first the inner limit and then the
upper limit as $Y$ increases. Since
$t_L+1\ge\alpha N$, we obtain
\[
 \limsup_{Y\to\infty}\partial(W_L(0),B_k(y_Y;0))
      \le R_k\frac{N}{t_L+1}\frac{\alpha\tau}4
      \le \tau R_k/4 .
\]
Adding $\beta$ gives $\tau R_k/4+\beta=3\tau R_k/4$ as an
upper bound, proving \eqref{eq:approx202}.
In fact, after $b_0$ has been chosen,
the result holds for $k=b_0N$ for every
sufficiently large integer $N$.
\end{proof}

\begin{corollary}\label{cor:all202}
For every $\epsilon,\tau>0$ the
assertions \eqref{eq:size202} and
\eqref{eq:approx202} hold for every
sufficiently large integer $k$.
\end{corollary}
\begin{proof}
Use the last assertion of the proof
with $\epsilon/2$ and $\min(1,\tau/2)$.
Write $k=b_0N+s$ with $0\le s<b_0$.
Extend the constant for $b_0N$ by
the full last $s$ positions. Its
corank is unchanged, and the extra
factor $\rho^{-s}$ relative to $R_k$
is bounded by $\rho^{-b_0}$, absorbed
by $e^{\epsilon k/2}$ for large $k$.
For the excess, projecting to the
quotient of the full target multiplies
the earlier excess by the product
of the $s$ additional coranks by the
tensor quotient identity. This product tends to $\rho^s$
by \eqref{eq:cor197}, giving the upper bound
$\min(1,\tau/2)R_{b_0N}\rho^s\le\tau R_k$.
\end{proof}

Fix a family as in \eqref{eq:generic197}
and an ultrafilter tending to infinity
in $Y$. Define
\begin{align}
 h_{k,Q}(u)&=\frac{1}{R_k}\inf_{C\in\mathcal K}
       \left(\lim_{\mathcal U}\partial(C,B_k(y_Y;0))
                         +\frac{1-r(C)}u\right),\nonumber\\
 \mathcal E_{k,Q}&=\int_1^\infty
                         h_{k,Q}(u)\frac{du}u-1 .
                                             \label{eq:profile202}
\end{align}

\begin{corollary}\label{cor:profile202}
For every $Q\ge1$ we have
\begin{equation}\label{eq:lim202}
       \limsup_{k\to\infty}\frac{\mathcal E_{k,Q}}k
                              \le 2r\log Q .
\end{equation}
The same holds on replacing the
ultralimit in the definition by the
ordinary upper limit.
\end{corollary}
\begin{proof}
The full and zero constants give
the upper bound $\min(1,1/(R_k u))$
by \eqref{eq:cor197}. For large $k$
use Corollary~\ref{cor:all202}
to bound the growth function by
$\tau+\exp((2r\log Q+\epsilon)k)/u$.
Put $A=\exp((2r\log Q+\epsilon)k)$,
$B=1/R_k$. As in Corollary~\ref{cor:relation131},
if $A\le B$ the three ranges give
\[
 \int_1^\infty h_{k,Q}(u)\,\frac{du}{u}
 \le \log A+\tau\log(B/A)+
       \int_A^B\frac{A}{u^2}\,du+
       \int_B^\infty\frac{B}{u^2}\,du
 \le \log A+\tau\log B+2 .
\]
If $A>B$, the integral is at most
$\log B+1\le\log A+1$. Thus
\[
     \mathcal E_{k,Q}\le
       1+(2r\log Q+\epsilon)k+\tau k\log(1/\rho).
\]
Divide by $k$ and let $\epsilon,\tau$
decrease to zero. All the constants
are selected before taking the limit
in $Y$, so the upper-limit version
follows as well.
\end{proof}

This proves a geometric progression
estimate for a specific model with a
moving point.

It does not require a
prior bound on the expression height
uniform in the length $b_0$ of the
first progression. In contrast, the
estimate \eqref{eq:single122} would
require a logarithmic bound in the
\emph{number of positions} when
the scale list contains high
multiplicities. Neither the above
choice of $b_0$ nor the subsequent
choice of the interval mass has
given that bound.
\section{Height zero, internal subspaces and graphs}\label{sec:grp48}

\sectionopening{In this section, we treat cases in which the integral $\mathcal E_{\mathbf w}$ of the growth function is $o(k)$ or logarithmic. Subsection~\ref{sec:sub203} applies the case $Q=1$ of Theorem~\ref{thm:run202} to scale lists covered by few short intervals (Theorem~\ref{thm:sub203}). Subsections~\ref{sec:finite204} and~\ref{sec:triple205} give conditions under which every fixed value $A(y;t)$ has height zero (Proposition~\ref{prop:finite204}, Theorem~\ref{thm:blocks204} and Proposition~\ref{prop:internal205}); under this vanishing condition Subsection~\ref{sec:growth206} proves the logarithmic bound \eqref{eq:ent206}. Subsection~\ref{sec:graph207} brings four internal subspaces close to the graph form \eqref{eq:normal207} of an operator $T$, and Subsection~\ref{sec:atoms208} shows that the limiting proportions $a_{\boldsymbol\lambda,j}(t)$ of Jordan blocks of $T$ do not depend on the shift $t$ (Proposition~\ref{prop:fixed208}).}

\subsection{Scale lists in a short logarithmic interval}
\label{sec:sub203}

\sectionopening{In this subsection, we use the case $Q=1$ of Theorem~\ref{thm:run202} to construct constants for lists of scales covered by few intervals of a fixed short length, and deduce $\mathcal E_{\mathbf w}=o(k)$ for such lists (Theorem~\ref{thm:sub203}).}

The case $Q=1$ of
Theorem~\ref{thm:run202} is covered
directly by its proof,
without passing to the limit from
$Q\ge1$. Indeed $D_*=1$, $m=1+a$,
and the interval mass used at the
first step is positive at each fixed
block length. The number of first
centers needed in Subsection~\ref{sec:first199}
is $O(k^2)$ at fixed block length.
In the second step the factor $Q^k$
in $V$ is one. No estimate involved
division by $Q-1$.

For a list $\mathbf w=(w_1,\ldots,w_k)$
of real numbers, let $B_{\mathbf w}(y)$
denote \eqref{eq:sum186} in the inner
limit with $t_i=e^{w_i}$ and $\xi=0$.
Put $\mathcal E_{\mathbf w}$ for the
integral in \eqref{eq:profile202} with
this target at $y_Y$. The choice
of $\mathcal U$ and the family satisfying
\eqref{eq:generic197} may be arbitrary.
The upper-limit convention also works.
Write $N_h(\mathbf w)$ for the least
number of real intervals of length $h$
covering the entries of $\mathbf w$.

\begin{theorem}\label{thm:sub203}
For every $\epsilon>0$, $0<\tau\le1$,
there are $h,c>0$ and $k_0$ such
that whenever $k\ge k_0$ and
$N_h(\mathbf w)\le ck$, there is
a constant $C$ with
\begin{equation}\label{eq:sub203}
       1-r(C)\le e^{\epsilon k}R_k,\qquad
       \limsup_{Y\to\infty}
            \partial(C,B_{\mathbf w}(y_Y))\le\tau R_k
\end{equation}
for every family in \eqref{eq:generic197}.

Thus for any sequence of such lists
with $k\to\infty$ and
$N_h(\mathbf w)=o(k)$ at every fixed
$h>0$ one has
\begin{equation}\label{eq:lim203}
                 \mathcal E_{\mathbf w}=o(k).
\end{equation}
This includes all lists of logarithmic
diameter $o(k)$ and all lists with
$o(k)$ distinct scales, even if the
scales in the latter assertion are
arbitrarily far apart.
\end{theorem}
\begin{proof}
\proofstep{A constant on one block}
Take $0<\alpha<1/4$ with
$\alpha\log(1/\rho)<\epsilon/4$.
By Theorem~\ref{thm:run202} with
$Q=1$, fix a block length $b$ with
$(\log2)/b<\epsilon/4$ and a constant
$C_*$ in $b$ positions such that
\[
     1-r(C_*)\le R_b e^{\epsilon b/4},\qquad
     \limsup_Y\partial(C_*,B_b(y_Y;0))
                           \le \alpha\tau R_b/4 .
\]
By joint rank invariance with constants
the same upper bound holds for every
common shift of the $b$ positions.

For a single position of any fixed
point we have
\begin{equation}\label{eq:cont203}
    \Delta(A(y;w),A(y;w'))\le2W_0 |w-w'|.
\end{equation}
Indeed use the internal exchange in
Proposition~\ref{prop:near140}, which
bounds both directed excesses between
the subspaces. The field relation and
external flag assignment are contractions
by Lemmas~\ref{lem:relation138} and
\ref{lem:flag181}. The full extensions
and changes in internal basis do not
alter the external flags.

\proofstep{Short intervals}
Choose $h>0$ so small that
$2W_0 b h\le\alpha\tau R_b/4$.
In any block of $b$ entries of $\mathbf w$
in one interval of length $h$, replace
all the shifts by a common endpoint.
For a common endpoint $w_*$, \eqref{eq:cont203} and the
triangle inequality for sums bound the distance by
\[
 2W_0\sum_{i\text{ in the block}}|w_i-w_*|
 \le 2W_0 b h\le\alpha\tau R_b/4 .
\]
Thus $C_*$ has limiting upper excess at most
$\alpha\tau R_b/2$ against the actual block. This choice of $h$ after $b$
is allowed even when $R_b$ is small.

\proofstep{Assembling the blocks}
Assign each position to one of its
covering intervals and form as many
disjoint blocks of size $b$ as possible
in each. Take $c>0$ so small that
$bc<1/2$ and $bc\log(1/\rho)<\epsilon/4$.
There are $N$ complete blocks and
$s<b N_h(\mathbf w)\le bck$ unused
entries, so $k=bN+s$ and $N\ge1$
for large $k$. On the complete blocks
take $\mathcal D_t$ of the $N$
independent copies of $C_*$ with
$t=\lfloor\alpha N\rfloor$, and
extend by the full unused factors.
Reorder the positions as originally
given. Permutation of a coordinate
basis preserves height by the formula
for minors, so this defines a constant
$C$ by \eqref{eq:h196}.
Its corank satisfies
\begin{align*}
    1-r(C)&\le 2^N R_b^{N-t} e^{\epsilon b N/4}\\
          &\le R_k \exp\big(
        k(\log2)/b+\epsilon k/4
                 +(s+\alpha k)\log(1/\rho)\big)
          \le R_k e^{\epsilon k}.
\end{align*}

The block coranks of the target tend
to $R_b$ by shift invariance and
\eqref{eq:cor197}. Use \eqref{eq:relative196}
in the complete blocks and multiply
by the limiting corank $\rho^s$ of
the unused part as in
Corollary~\ref{cor:all202}. We obtain
\[
 \limsup_Y\partial(C,B_{\mathbf w}(y_Y))
 \le R_k\frac{N}{t+1}\,\frac{\alpha\tau}2
                                 \le\tau R_k .
\]
This proves \eqref{eq:sub203}.

\proofstep{The integral}
The estimate of Subsection~\ref{sec:run202} and nonnegativity
of the growth function give
\[
 -1\le\mathcal E_{\mathbf w}\le1+\epsilon k+\tau k\log(1/\rho).
\]
Divide by $k$ and let the two tolerances decrease to
zero. If $\max_i w_i-\min_i w_i=o(k)$, then
$N_h(\mathbf w)\le1+o(k)$ for each fixed $h>0$,
while $N_h(\mathbf w)\le\#\{w_1,\ldots,w_k\}$
for every $h>0$.
\end{proof}

In particular the tower in
Subsection~\ref{sec:thresh131} has only $j$
distinct scales in $k=2^j-1$ positions.
The conclusion here for its moving
lattice growth function is
$\mathcal E_{\mathbf w}=o(2^j)$.
The prescribed bound in \eqref{eq:single122}
is of order $j$ on a subsequence.
The preceding choice of $b$ after
fixing $\epsilon,\tau$ has no rate
that would give this improvement.
\subsection{When every fixed value has height zero}
\label{sec:finite204}

\sectionopening{In this subsection, we give sufficient conditions on the coefficient relation under which every fixed value $A(y;t)$ has height zero: bounded external dimension (Proposition~\ref{prop:finite204}) and approximation by relations on separate coordinate blocks (Theorem~\ref{thm:blocks204}). Under this condition the first interval suffices for the logarithmic growth estimate of Subsection~\ref{sec:growth206}. We allow the dimensions in the coefficient relation to tend to infinity.}

\subsubsection{Bounded external dimension}
Fix $y$. For a finite model with
$\dim E_0=e$ the external value is
a flag on $E_0$ repeated on the
selector. The following observation
uses continuity in the width variable
together with constancy of its rank
distribution.

\begin{proposition}\label{prop:finite204}
If $e_0$ is bounded along $\mathcal U_0$
in Subsection~\ref{sec:model186}, then for
every $y$ and all real $t,t'$,
\[
            \Delta(A(y;t),A(y;t'))=0,\qquad
                           H(A(y;t))=0 .
\]
\end{proposition}
\begin{proof}
We may take $e_0=e$ on a set in the
ultrafilter. For each $t$ describe the
rank function $u\mapsto r(Z_u(I(y;t)))$ by the $e$ thresholds
\[
 a_j(t)=\min\{u:r(Z_u(I(y;t)))\ge j/e\}\qquad(1\le j\le e)
\]
at the given $T_0$. At $u=1$ the
largest maximizer is the full space,
and the function is right continuous
below one as in the proof of
Theorem~\ref{thm:height183}. Put
$\bar a_j(t)=\lim_{\mathcal U_0}a_j(t)\in[0,1]$.
At the given $T_0$ we have
$r(Z_u(I(y;t)))=\frac1e\#\{j:a_j(t)\le u\}$, so
\[
 \lim_{\mathcal U_0}r(Z_u(I(y;t)))
 =\frac1e\#\{j:\bar a_j(t)<u\}
 \qquad(u\notin\{\bar a_1(t),\ldots,\bar a_e(t)\}).
\]
The integral of this step function from zero to any given
$v$ is the limiting $f_{I(y;t)}(v)$.
Indeed the finite integral is
\[
 f_{I(y;t)}(v)=\frac1e\sum_{j=1}^e(v-a_j(t))^+ .
\]
By Lemma~\ref{lem:shift193}
these primitives agree for all $t$.
Thus the ordered lists of limiting
thresholds coincide.

At an interior
point the jump of the slope gives
its multiplicity divided by $e$,
the initial slope counts the zeros
and the remaining entries are ones.

Use the resulting common subdivision
of $[0,1]$. Inside each interval
$J$ of positive length choose its
midpoint $u_J$. For any two fixed
$t,t'$ the limiting distance
$\Delta(A(y;t),A(y;t'))$ equals
\begin{equation}\label{eq:gap204}
    \sum_J |J|
       \lim_{\mathcal U_0}
       \Delta(Z_{u_J}(I(y;t)),Z_{u_J}(I(y;t'))) .
\end{equation}

To see this, remove a neighborhood of
arbitrarily small length around each
limiting threshold. On the remaining
closed subintervals both finite rank
functions are constant eventually
along the ultrafilter, and so are
the flags by nesting. Integrating the
distances gives the formula because
the deleted lengths tend to zero and
the selector integral is exact.

Each summand inside the limit in
\eqref{eq:gap204} belongs to
$\{0,1/e,\ldots,1\}$. Hence any
nonzero distance is at least
$\min_J |J|/e>0$, uniformly over
the two shifts. By \eqref{eq:cont203},
\[
 2W_0|t-t'|<\min_J |J|/e\quad\Longrightarrow\quad
 \Delta(A(y;t),A(y;t'))=0.
\]
Subdivide the segment between $t$ and $t'$ into finitely many
such pieces and apply the triangle inequality.

The common class has height at most
$C_y e^t$ for all $t$ by
\eqref{eq:height186}. Let $t$ tend
to $-\infty$.
\end{proof}

\subsubsection{Approximation by relations on separate coordinates}
Write $\Delta_{E_0}$ for subspace
distance on $E_0^{\oplus W_0}\oplus E_0$
with dimensions divided by $e_0$.
Suppose that for every $\eta>0$ there
is a positive integer $B$ and a family
of relations $\mathcal R'$ such that
\begin{align}
   \lim_{\mathcal U_0}\Delta_{E_0}(\mathcal R,\mathcal R')
                                      &\le\eta,\label{eq:close204}\\
   \lim_{\mathcal U_0}
       h(\mathcal R')/(e_0T_0)&=0,\label{eq:small204}
\end{align}
and $\mathcal R'=\bigoplus_j\mathcal R'_j$
on a decomposition of the coordinate
basis of $E_0$ into blocks $E_j$ of
positive dimension $\le B$. Each
$\mathcal R'_j\subseteq E_j^{\oplus W_0}
\oplus E_j$. The number of blocks may
be unbounded.

\begin{theorem}\label{thm:blocks204}
Under \eqref{eq:close204}--\eqref{eq:small204}
with the indicated coordinate blocks,
every fixed $A(y;t)$ has height zero.
\end{theorem}
\begin{proof}
For fixed $X$ the image $\mathcal R[X]$ contracts distances
in $\mathcal R$ with the indicated normalizations. Indeed
intersect each relation with $X$ times the full target, then
project. Both operations contract
directed excess by injection for
intersections and surjection for
projection of the difference.
Tensoring by the full internal space
preserves the normalized distances.
The selector contracts by
\eqref{eq:contract181} and exact
integration. Thus the values for
$\mathcal R'$ are within $\eta$
of the required ones in the limit.

The field image for $\mathcal R'$
is a direct sum on the external blocks.
Its largest optimizer at every weight
is the sum of the respective largest
optimizers. Indeed it is invariant
under the change of sign in any one
block, hence splits by taking differences
and dividing by two. On split spaces
the objective is the dimension-weighted
average of the block objectives. It
is optimized exactly when all of them
are optimized. The same decomposition
therefore holds on the selector.

For each fixed point and shift its
common $q$ is eventually divisible
by the denominators required on
\emph{all} blocks, since the internal
space is the same and $e_j=\dim E_j
\le e_0$.

We claim that the two values for
$\mathcal R'$ at any fixed $t,t'$
have limiting distance zero. Otherwise
on a set in $\mathcal U_0$ the average
of the block distances with weights
$e_j/e_0$ exceeds some $\delta>0$.
The corresponding weighted average
of $h(\mathcal R'_j)/(e_jT_0)$ tends
to zero by additivity on coordinate
blocks. Thus one may choose a sequence
$T_0\to\infty$ and one block at each
of its terms with distance $\ge\delta/2$
and normalized height tending to zero.
Indeed write $d_j$ for the block distance, $w_j=e_j/e_0$
and $h_j=h(\mathcal R'_j)/(e_jT_0)$. Since $d_j\le1$,
\[
 \sum_{d_j\ge\delta/2}w_j\ge\delta/2,\qquad
 \min_{d_j\ge\delta/2}h_j\le\frac2\delta\sum_j w_j h_j .
\]
Pass to a subsequence
of constant block dimension.
Proposition~\ref{prop:finite204} applied
to this sequence gives a contradiction.

To apply it literally use the selector
of \eqref{eq:q186} for the chosen block
itself. The distance is the same for
either selector eventually because
both compute exactly the integral
of the distance between the two field
flags. The earlier proofs work on a
subsequence, or one may use the zero
relation at unused integers and an
ultrafilter containing the chosen
sequence.

It follows that the limiting distance
between the two original values is
at most $2\eta$. Let $\eta$ decrease
to zero and apply the height bound
as in Proposition~\ref{prop:finite204}.
\end{proof}

The condition on the coordinate blocks
is important for this proof. An arbitrary
change of external basis may have large
height.

The proof also works with any
change preserving the vanishing in
\eqref{eq:small204} after putting
the blocks in coordinate form, since
the comparison of the original and
approximating values uses rank distance
and simultaneous external changes
preserve that distance.
\subsection{Elementary configurations of the internal subspaces}
\label{sec:triple205}

\sectionopening{In this subsection, we give a sufficient condition for the vanishing of the heights $H(A(y;t))$ which, unlike those of Subsection~\ref{sec:finite204}, places no further restriction on the coefficient relation: the internal subspaces in each polynomial coordinate form one of the elementary configurations of Lemma~\ref{lem:internal205} (Proposition~\ref{prop:internal205}). An example of four lines shows the limitation of this argument. The resulting classes enter Subsection~\ref{sec:growth206}.}

\begin{lemma}\label{lem:internal205}
Let $P$ be finite dimensional over
$\overline{\Q}$. For a finite family
of subspaces of $P$ either of the
following conditions permits a single
change of basis after which every
member has height $\le(\dim P)\log 2$.
\begin{enumerate}
\item Apart from zero and $P$ there
are at most three distinct members.
\item The members are the union of
two chains under inclusion.
\end{enumerate}
\end{lemma}
\begin{proof}
In the second case include zero and
$P$ in both chains, indexing them
by increasing subspaces $U_i,V_j$
starting at zero. In $U_i\cap V_j$
choose a complement $W_{ij}$ to
\[
 (U_{i-1}\cap V_j)+(U_i\cap V_{j-1})\qquad(i,j\ge1).
\]
Then
\[
 U_i\cap V_j=\bigoplus_{\substack{a\le i,\ b\le j\\a,b\ge1}} W_{ab}.
\]
Induct on $i+j$ using that the two
earlier rectangles intersect in
$U_{i-1}\cap V_{j-1}$, already
decomposed by their common indices.
A basis made of bases of all the
complements puts both chains in
coordinate form, with height zero.

For the first case write the spaces
as $A,B,C$, repeating or using zero
as necessary. Split off $A\cap B\cap C$
by any projection onto it. The kernels
of the restricted projections give
the remaining three spaces in the
common kernel. When the common
intersection is zero, project onto
$A\cap B$ killing $C$, possible by
disjointness. This projection preserves
each of the three spaces and splits
off a common part of $A,B$ with zero
third space. Repeat for the two
remaining pairs. We are left with
pairwise disjoint spaces.

Choose a complement of $C\cap(A+B)$
in $C$ and split it off by a projection
killing $A+B$. Now $C\subseteq A\oplus B$.
In a basis of $C$ write the vectors
as $a_i+b_i$ with $a_i\in A$, $b_i\in B$.
Both lists are independent because
both projections of $C$ are injective.
Extend the lists to bases of the
respective spaces, and then complete
the ambient basis, including all
previously split parts.

The resulting
three spaces have bases consisting
of coordinate vectors and sums of
two distinct coordinate vectors.
For each individual space the supports
of its basis vectors are disjoint.
If $m$ vectors in such a basis $(v_i)$ have two nonzero entries,
then the exterior product has exactly $2^m$ nonzero coordinates,
each equal to $\pm1$. Its norm at every archimedean place is
$2^{m/2}$ and the minimum valuation at each finite place is zero.
Thus \eqref{eq:height142} gives height $(m/2)\log 2$,
where $2m\le\dim P$.
\end{proof}

\begin{proposition}\label{prop:internal205}
Suppose that for a fixed point $y$
and each fixed shift, in every
polynomial coordinate the original
subspaces satisfy one of the
two conditions of Lemma~\ref{lem:internal205}
for $\mathcal U_0$-almost all $T_0$.
Then $H(A(y;t))=0$ for every $t$.
In particular this holds at all
points if each polynomial coordinate
is used by at most three original
summands. There is no bound here on
the total number of coordinates.
\end{proposition}
\begin{proof}
Take the tensor product of the
internal changes. These fix each
test $V\otimes P$ in \eqref{eq:flag181}
and preserve the coefficient relation
extended by $P$. Hence they leave
the external flags unchanged.

After the changes, extension by the
other full coordinates and $E_0$
gives height at most $(\dim E_0)(\dim P)
\log 2$ per summand in the notation of Subsection~\ref{sec:model186}.
After division by $(\dim E_0)(\dim P)T_0$, the sum of the $W_0$
bounds is at most $W_0\log 2/T_0\to0$. Apply \eqref{eq:small186},
\eqref{eq:hrel145} and \eqref{eq:height183}
to conclude.
\end{proof}

There is a limitation to replacing
three by four in this elementary
change of basis argument. For example
let $L_1,L_2,L_3,L_4$ be the four
lines in $\overline{\Q}^2$ generated
by $(1,0),(0,1),(1,1),(1,N)$ with
integer $N\ge2$. For any common
invertible change of coordinates
and nonzero vectors $v_i$ on the
transformed lines put
$d_{ij}=\det(v_i,v_j)$. Then
\[
       \frac{d_{14}d_{23}}{d_{13}d_{24}}=N,\qquad
             \log N\le \sum_{i=1}^4 h(\langle v_i\rangle).
\]
The identity follows by cancellation
of the rescalings and determinants.

For the inequality the projective
height with maximum norm at infinity
of the pair of products on the left
is $\log N$ by \eqref{eq:norm142}.
At every archimedean embedding each
product is bounded by the product
of the four Euclidean lengths. At
each finite place the valuation of
either product is at least the sum
of the four coordinate minima. Sum
these inequalities as in
\eqref{eq:height142}.

This example
only limits a universal normal form
for arbitrary quadruples. It gives
no lower bound for the height of a
specific external flag in the polynomial model.
\subsection{Logarithmic growth for the moving model under a vanishing condition}
\label{sec:growth206}

\sectionopening{In this subsection, we prove the logarithmic growth bound \eqref{eq:ent206} on the full scale list under the vanishing condition \eqref{eq:van206}, which holds for the classes of Subsections~\ref{sec:finite204} and~\ref{sec:triple205} (Theorem~\ref{thm:growth206}). The proof uses only the count and the selection of Subsection~\ref{sec:geom197} and the first interval; no geometric progression is needed.}

Suppose throughout this
subsection that
\begin{equation}\label{eq:van206}
  H(A(y;t))=0\quad\text{for every fixed
                 point $y$ and real shift $t$}.
\end{equation}
This holds in particular under the
conditions of Theorem~\ref{thm:blocks204}
or of Proposition~\ref{prop:internal205}
at all points. It suffices to impose
\eqref{eq:van206} on the shaped points
in use.

A direct consequence of
\eqref{eq:arith188} is
\begin{equation}\label{eq:loss206}
       \partial(sV,sW)=\partial(V,W)
                       \qquad(V,W\in\mathcal K)
\end{equation}
at \emph{each} arithmetic pair of
positive weight. Indeed the difference
$\partial(V,W)-\partial(sV,sW)$
is the nonnegative loss bounded after
multiplication by its weight by zero.
This applies at each fixed $Y$ even
when $W$ depends on $Y$.

\begin{theorem}\label{thm:growth206}
Use \eqref{eq:van206}, $\rho>0$ and
\eqref{eq:generic197}. For every
sufficiently large integer $m$ and
every $\mathbf w=(w_1,\ldots,w_k)\in\R^k$
with $1\le k\le m-1$ and
$\max_i w_i-\min_i w_i\le m$ put
\[
  D_*=\exp(\max_i w_i-\min_i w_i),\qquad
                P=m^{1+c_0}D_*^{d_1}.
\]
There is a single $C\in\mathcal K$,
independent of the family in
\eqref{eq:generic197}, with
\begin{align}
       1-r(C)&\le(2P+1)R_k,\label{eq:codim206}\\
   \limsup_{Y\to\infty}\partial(C,B_{\mathbf w}(y_Y))
              &\le 3R_k/m .\label{eq:approx206}
\end{align}
Consequently
\begin{equation}\label{eq:ent206}
    \mathcal E_{\mathbf w}
        \le (1+c_0)\log m+d_1\log D_*
                         +1+\log3+3\log(1/\rho).
\end{equation}
\end{theorem}
\begin{proof}
A common shift does not change the
rank against any constant by
Proposition~\ref{prop:model186}
and the attainment argument of
Subsection~\ref{sec:entropy195}. We may thus
take $\min_i w_i=0$ and use
$1\le t_i=e^{w_i}\le D_*$.
Use the count and selection of
Subsection~\ref{sec:geom197} with $a=k$,
$\sigma=1/m$ and this $m$ and $D_*$.

We spell out why no geometric
progression is needed. The extension
argument there uses only $a\le m-1$,
$1\le t_i\le D_*$ and $\log D_*\le m$
in Theorem~\ref{thm:count187}.
Its extra factor is bounded by
\[
 \left(\frac{\rho}{\rho-4/m^{10}}\right)^m
 =\exp\big(O_\rho(m^{-9})\big)\longrightarrow1
\]
independently of the list. The two levels are taken
at $m^{10}$ and at a sufficiently
large integer $M$ satisfying
\eqref{eq:choice197} with $U=k\lambda^{k-1}$.
The comparison on a line, the refinement
and the mixed sum estimates in
Proposition~\ref{prop:locals197}
hold at these scales by $t_i\ge1$,
with the same level excess.

Allow also nonintegral nonzero
directions over $\overline{\Q}$ in
$\mathcal Q_X$ for index zero. This
does not affect replacement by
Corollary~\ref{cor:replace150} with
the increased initial level as in
Subsection~\ref{sec:geom197}, since the
successful moves choose integer
coordinates regardless of the initial
coordinates.

The old directions
remain integral. The only requirement
on index zero in the rank calculation
is membership in $\mathcal Q_X$,
since it is compared with its own
reduction. Hence \eqref{eq:locals197}
applies at $t=0$ to $y_Y$ for all
sufficiently large $Y$ by
\eqref{eq:generic197}. All the choices
for large $X$ and then $Y$ may depend
on the fixed list.

Use just one of the resulting centers
$x$ and put $C=Z_x(0)$. By
\eqref{eq:van206} all its entries
belong to $\mathcal K$, as do the
new targets at each fixed $Y$. Use
closure under lattice operations and
extension by full factors. The
corank estimate in
Proposition~\ref{prop:locals197}
gives \eqref{eq:codim206}. The prime
interval is eventually nonempty by
\eqref{eq:weight146}. Use
\eqref{eq:loss206} at any one pair
in the interval, with twice its depth,
to get \eqref{eq:approx206} directly
from \eqref{eq:locals197}.

Thus the growth function is at most
$3/m+(2P+1)/u$, as well as at most
$\min(1,1/(R_k u))$. Integrate as in
Corollary~\ref{cor:relation131} to obtain
\[
 \mathcal E_{\mathbf w}\le 1+\log(2P+1)+\frac{3k}{m}\log(1/\rho).
\]
Use $2P+1\le3P$ and $k/m\le1$ to get \eqref{eq:ent206}.
\end{proof}

For the tower \eqref{eq:rank131}
we may take $m=2^j$ and $D_*=4^{j-1}$
for large $j$. In this model
\begin{equation}\label{eq:tower206}
       \limsup_{j\to\infty}
        \frac{\mathcal E_{\mathbf w}}j
                   \le(1+c_0+2d_1)\log 2 .
\end{equation}
More generally if $D\ge1$, $k\le D$ and
$e^{w_i}\in[D^{-1},D]$ for $1\le i\le k$,
take $m$ the maximum of
the fixed lower threshold and
$\lceil 2D\rceil+1$. Then $D_*\le D^2$
and \eqref{eq:ent206} gives
\[
    \mathcal E_{\mathbf w}
              \le (1+c_0+2d_1)\log D+O(1)
\]
with the additive constant depending
on the original model. This is the
numerical growth bound of
\eqref{eq:grows122} for these growth
functions.

The condition \eqref{eq:van206}
concerns every inner value before
the outer limit. It does not say
that the outer target is a single
constant independent of $Y$.
\subsection{A fourth subspace given by a graph}
\label{sec:graph207}

\sectionopening{In this subsection, we treat configurations \eqref{eq:graph207} of four internal subspaces by the shift invariance of tensor ranks (Lemma~\ref{lem:test207}), and bring them close to the graph form \eqref{eq:normal207} of an operator (Lemma~\ref{lem:repair207}). This avoids any bound on the height of their change of basis, or on the heights of the parameters of individual Jordan blocks. The operator is studied in Subsection~\ref{sec:atoms208}.}

Fix an inner sequence of spaces $P$
of positive dimensions, with a width
parameter $t$ as in Subsection~\ref{sec:near140}.
For this subsection focus on one such
polynomial coordinate, for a fixed
point with algebraic roots. Let
$A,B,C,D$ denote four of its subspaces,
each depending on $T_0,t$.
Assume at shift zero in the inner
limit that
\begin{equation}\label{eq:graph207}
 \begin{gathered}
    r(A)=r(B)=r(C)=r(D)=1/2,\\
 r(A\cap B)=r(A\cap C)=r(B\cap C)=r(B\cap D)=0 .
 \end{gathered}
\end{equation}
These are conditions on normalized
ranks. In particular the finite
dimensions need not be even. The
same limits hold at any fixed $t$ by
Theorem~\ref{thm:finite143}, using
equality of the two vectors as a
coefficient condition for intersections.

One can check \eqref{eq:graph207}
directly by counting orders. For each summand $U$ let $w_U$
be its cutoff and $\psi_U(z)$ the sum of its orders at $z$,
zero for missing roots. By divisibility over the field the
limiting ranks satisfy
\[
 \begin{aligned}
 r(U)&=\left(w_U-\sum_z\psi_U(z)\right)^+,\\
 r(U\cap V)&=\left(\min(w_U,w_V)-\sum_z\max(\psi_U(z),\psi_V(z))\right)^+.
 \end{aligned}
\]

For any fixed integer $b\ge1$ the
tensor power $P^{\otimes b}$ carries
the $4b$ subspaces given by the four
entries in each of the $b$ positions
with the other positions unrestricted.
In a fixed finite list of variables
in this tensor space allow homogeneous
linear equations with rational
coefficients and conditions that
specified rational linear combinations
belong to specified such subspaces.
Project the solution to any fixed
set of the variables. We will use
two properties of these operations.
\begin{lemma}\label{lem:test207}
The dimension of the projection divided
by $\dim P^{\otimes b}$ has an inner
limit independent of the fixed shift
$t$. The same holds after first
doubling each $P$ and each subspace by
a coordinate direct sum with itself.
Moreover, changing the subspaces
inside a fixed ambient space changes
the normalized dimension by at most
the sum of the distances over occurrences
of conditions.
\end{lemma}
\begin{proof}
Introduce one new variable for each
membership condition and equate it to
the indicated combination. Treat
unrestricted variables as full summands
with cutoff one and no positive orders.
The solution rank is a test of the
form \eqref{eq:tensor140}, with $b$
coordinates of the indicated width,
a fixed rational coefficient space,
and auxiliary dimension one.
The extra variables are uniquely
determined. For the solution space $S$ and coordinate
projection $\pi$,
\[
 \dim\pi S=\dim S-\dim(S\cap\ker\pi).
\]
Apply
Theorem~\ref{thm:finite143} to both.
Doubling merely repeats each system
$2^b$ times.

For the last claim replace each
condition by membership in the
intersection of the two alternatives.
Each successive restriction loses
at most the corresponding directed
excess, by mapping the old solution
to the quotient of the old test
space by the intersection. Projection
can only decrease this loss. Compare
the two solutions through this common
restriction and sum.
\end{proof}

\subsubsection{Putting the four spaces in graph form}
A quadruple in a space $P'$ of
dimension $2N$ has graph form if in
some decomposition $P'=H\oplus H$,
$\dim H=N$, its entries are
\begin{equation}\label{eq:normal207}
 H\oplus0,\quad 0\oplus H,\quad
 \{(x,x):x\in H\},\quad
 \{(x,T x):x\in H\}
\end{equation}
for a linear endomorphism $T$.
A change of basis of $H$ conjugates $T$.

\begin{lemma}\label{lem:repair207}
Under \eqref{eq:graph207}, for every
fixed $t$ the doubled configuration
can be changed to graph form with
total distance tending to zero along
$\mathcal U_0$.
\end{lemma}
\begin{proof}
Here $P'=P\oplus P$ and $N=\dim P$.
Write $o(N)$ for a dimension whose
ratio to $N$ tends to zero in the
inner limit. First enlarge or restrict
each entry to dimension $N$, changing
$o(N)$ dimensions since the doubled
ranks tend to $1/2$. All four
intersection dimensions in
\eqref{eq:graph207} remain $o(N)$
by contraction. Keep the first entry
and change the second to a complement
by keeping a complement of its
intersection with the first and
extending to a full complement.
This changes $o(N)$ dimensions.

In the resulting decomposition the
two coordinate projections on the
third space have kernels of dimension
$o(N)$. Write $C_*$ for this third space and $\pi_1,\pi_2$
for the projections. Choose a complement $L$ in $C_*$ to
$\ker(\pi_1|_{C_*})+\ker(\pi_2|_{C_*})$. Then
$\dim L=N-o(N)$ and both projections on $L$ are injective.
Thus $L$ is the graph of an isomorphism
between subspaces of codimension
$o(N)$ in the two summands. Extend
the isomorphism by matching complementary
bases and use it to identify the
summands. The new third space is
the diagonal and is within distance
$o(1)$ of the old one.

The first
projection on the fourth space has
kernel of dimension $o(N)$. Its
restriction to a complement of that
kernel gives the graph of a map on a
subspace of codimension $o(N)$ in
the first summand. Extend the map
by zero on any complement of its
domain. This gives the fourth space
in \eqref{eq:normal207} and proves
the claim.
\end{proof}

The graph of $T$ on the first summand
can be tested without choosing the
decomposition. In the notation of
\eqref{eq:normal207} the condition
$T x=x'$ on $x,x'$ in the first
entry is precisely
\begin{equation}\label{eq:test207}
      \exists y\in B,\qquad x+y\in D,\quad x'+y\in C .
\end{equation}

For tensor powers restrict $x,x'$
to all first entries, giving
$H^{\otimes b}$, and impose
\eqref{eq:test207} on one position
extended by the other full ones.
The condition is exactly $T_i x=x'$
for the operator on position $i$.
This follows by a basis expansion in
the other coordinates. In view of
Lemma~\ref{lem:test207}, fixed tests
built this way after the changes in
Lemma~\ref{lem:repair207} still have
limiting ranks independent of $t$.
\subsection{Equalizers of independent copies of an operator}
\label{sec:atoms208}

\sectionopening{In this subsection, we show that for the operator $T(t)$ of the graph form of Lemma~\ref{lem:repair207} the limiting proportions $a_{\boldsymbol\lambda,j}(t)$ of Jordan blocks do not depend on the shift $t$ (Proposition~\ref{prop:fixed208}). The proof combines the formula \eqref{eq:equal208} for the equalizers of independent copies of an operator with the continuity in $t$ (Lemma~\ref{lem:cont208}) and the shift invariance of Lemma~\ref{lem:test207}.}

We work over $\overline{\Q}$. For
an endomorphism $T$ of a space of
dimension $N>0$ write
\begin{equation}\label{eq:atom208}
 d_{\lambda,j}(T)=\frac{\dim\ker(T-\lambda)^j
            -\dim\ker(T-\lambda)^{j-1}}{N},
         \qquad j\ge1 .
\end{equation}
This is the number of Jordan blocks
of eigenvalue $\lambda$ of size
at least $j$, divided by $N$.

We recall a proof of the decomposition
used here. Take the monic annihilating
polynomial of least degree, which
exists by linear dependence of the
powers. It splits into powers of
distinct linear factors. For coprime
polynomials $f,g$ with $f(T)g(T)=0$,
the identity $a f+b g=1$ gives the
direct sum of the kernels of $f(T)$
and $g(T)$ by applying it to each
vector and to vectors in the intersection.
Iterate to reduce to a nilpotent
operator $U=T-\lambda$.

If $U^l=0$ and $U^{l-1}x\ne0$, the
chain $x,Ux,\ldots,U^{l-1}x$ is
independent, by applying powers of
$U$ to a relation starting at its
first nonzero coefficient. Choose a
linear form $f$ taking value one on
the last vector and zero on the others.
Then
\[
        v\longmapsto
          \sum_{i=0}^{l-1} f(U^{l-1-i}v)\,U^i x
\]
is the identity on the chain and
commutes with $U$. Its kernel is an
invariant complement. Continue there.
Counting the kernel increments on
each chain proves the description of
\eqref{eq:atom208}, including
$\sum_{\lambda,j}d_{\lambda,j}(T)=1$.

\begin{lemma}\label{lem:equal208}
For $b\ge2$ the operators on the
$b$ independent tensor positions
satisfy
\begin{equation}\label{eq:equal208}
   \frac{1}{N^b}\dim\bigcap_{i=2}^b
                 \ker(T_i-T_1)
             =\sum_{\lambda,j} d_{\lambda,j}(T)^b .
\end{equation}
\end{lemma}
\begin{proof}
Decompose into tensors of Jordan
blocks. If the eigenvalues do not
all agree, one difference is $aI+U$ with $a\ne0$ and
$U$ nilpotent by the binomial formula for the commuting
nilpotent parts. For $U^m=0$,
\[
 (aI+U)^{-1}=a^{-1}\sum_{j=0}^{m-1}(-U/a)^j.
\]

For common eigenvalue and block lengths
$l_i$, identify the tensor of the dual
blocks with the algebra
\[
        \overline{\Q}[x_1,\ldots,x_b]/
                          (x_1^{l_1},\ldots,x_b^{l_b})
\]
by using the reversed dual chain
basis in each factor. The transposed
nilpotent parts act by multiplication
by $x_i$. The dimension of the
common kernel in the original space
equals the dimension of the dual
space modulo the sum of the images
of the transposed differences. This
is the quotient by $x_i-x_1$ for $2\le i\le b$, hence
isomorphic to $\overline{\Q}[x]/(x^{\min_i l_i})$. Since
\[
 \min_i l_i=\sum_{j\ge1}\prod_i\mathbf 1_{\{l_i\ge j\}},
\]
summing over all ordered choices of blocks gives the formula.
\end{proof}

Use the graph forms from
Lemma~\ref{lem:repair207}. Denote the
operator by $T(t)$, suppressing
dependence on $T_0$. We will track
individual eigenvalues along sequences.
For any fixed sequence of algebraic
numbers $\boldsymbol\lambda=(\lambda_{T_0})$
and fixed $j$ put
\[
      a_{\boldsymbol\lambda,j}(t)
          =\lim_{\mathcal U_0}d_{\lambda_{T_0},j}(T(t)).
\]
The eigenvalue need not persist
from one finite dimension to the
next. This definition includes an
arbitrary choice of a largest atom
at a given shift.
\begin{lemma}\label{lem:cont208}
For each $\boldsymbol\lambda,j$ the
function $a_{\boldsymbol\lambda,j}(t)$
is continuous.
\end{lemma}
\begin{proof}
The kernel of $(T(t)-\lambda_{T_0})^j$
is the projection to $x_0$ of the
conditions $x_0,\ldots,x_j\in A$,
$x_j=0$ and
\[
             T(t)x_i=x_{i+1}+\lambda_{T_0}x_i
                                   \quad(0\le i<j)
\]
using \eqref{eq:test207}. The rank
divided by $N$ is twice the rank in
the full doubled space. The distance
estimate in Lemma~\ref{lem:test207}
also holds for arbitrary common
coefficients, including these
$\lambda_{T_0}$, by its proof.
We only use this estimate here.

For two fixed shifts extend both
internal spaces by the other's
unrestricted space. This repeats
the operators independently in a
basis of that factor, preserving
normalized kernel dimensions. Apply
the exchange of
Proposition~\ref{prop:near140}
in the original polynomial bases,
extended by the doubling factors
and rearranging tensor coordinates
as necessary. The four distances are
at most $2|t-t'|$ each in the inner
limit. Indeed the exchange gives
this bound before the changes to
graph form, and these changes have
vanishing defect at both fixed shifts.
The comparison may use the graph
subspaces in the original bases,
since \eqref{eq:test207} is intrinsic.
The finite number of membership
conditions now bounds the difference
of the two normalized kernel
dimensions by $C_j |t-t'|$ in the
limit. Subtract the same bound for
$j-1$, using zero for the kernel of
the identity. This proves continuity
uniformly in the sequence chosen.
\end{proof}

\begin{proposition}\label{prop:fixed208}
For every fixed $\boldsymbol\lambda,j$,
$a_{\boldsymbol\lambda,j}(t)$ is
constant on the whole real line.
\end{proposition}
\begin{proof}
Let $\delta_1(t)\ge\delta_2(t)\ge\cdots$ be the numbers
$d_{\lambda,j}(T(t))$ in nonincreasing order,
including multiplicities, extended
by zeros, and put
$s_i(t)=\lim_{\mathcal U_0}\delta_i(t)$.
Then $\delta_i(t)\le1/i$ since
$\sum_i\delta_i(t)=1$.
Thus for every integer $b\ge2$
\[
    \sum_i s_i(t)^b
       =\lim_{\mathcal U_0}
               \sum_{\lambda,j}d_{\lambda,j}(T(t))^b
\]
by the uniform tail bound
$\sum_{i>M}i^{-b}\le M^{1-b}/(b-1)\to0$.

The right side is independent of $t$ by
\eqref{eq:equal208} and
Lemma~\ref{lem:test207}. Indeed the
common kernel is the projection of
the simultaneous tests $T_i x=x'$
for all $1\le i\le b$ on the tensor
power of the first entry. Here the
equations use only rational
coefficients. The normalization in
\eqref{eq:equal208} multiplies that
of Lemma~\ref{lem:test207} by the
fixed factor $2^b$.

These power sums determine the ordered list. For $b>2$,
\[
 s_1^b\le\sum_i s_i^b\le s_1^{b-2}\sum_i s_i^2,\qquad
 s_1=\lim_{b\to\infty}\left(\sum_i s_i^b\right)^{1/b}.
\]
This also holds if $s_1=0$. Subtract its contribution
from every sum and repeat for each following index.
Write $s_i$ for the resulting common values.

If $a_{\boldsymbol\lambda,j}(t)>0$, then
on a set in the ultrafilter
$d_{\lambda_{T_0},j}(T(t))=\delta_i(t)$ for some
$i\le\lceil 2/a_{\boldsymbol\lambda,j}(t)\rceil$,
choosing $i$ arbitrarily among equal values. One
such $i$ is attained on a set
in the ultrafilter, so
$a_{\boldsymbol\lambda,j}(t)=s_i$. By Lemma~\ref{lem:cont208}
the function is continuous with
values in $\{0,s_1,s_2,\ldots\}$.
It must be constant since any interval
of positive length contains a smaller
interval bounded away from zero with
infinitely many different values,
whereas $s_i\le1/i$.
\end{proof}
\section{Four subspaces and successive quotients}\label{sec:grp49}

\sectionopening{In this section, we show that the values $A(y;t)$ have height zero when the summands of each polynomial coordinate are given by four subspaces, first under the rank conditions \eqref{eq:graph207} and then without them. Subsection~\ref{sec:match209} matches two graph configurations at different shifts in rank distance (Theorem~\ref{thm:match209}) and deduces height zero (Corollary~\ref{cor:graphs209}). Subsections~\ref{sec:reflect210} and~\ref{sec:stable211} show that in each dimension only finitely many indecomposable quadruples have a pair that is not complementary (Proposition~\ref{prop:except211}), and Subsection~\ref{sec:trace212} reads off their multiplicities from projected dimensions. Subsection~\ref{sec:rem213} combines these facts to remove \eqref{eq:graph207} (Theorem~\ref{thm:four213}), and Subsection~\ref{sec:layer214} extends the matching to four subspaces in each successive quotient of a flag (Theorem~\ref{thm:layers214}).}

\subsection{Matching two graph configurations in rank distance}
\label{sec:match209}

\sectionopening{In this subsection, we treat the Jordan blocks of the operators of Lemma~\ref{lem:repair207} whose individual eigenvalues have vanishing mass. There may be many of them; Lemma~\ref{lem:cyclic209} shows that this part of the Jordan data contributes little to the rank distance, even if the eigenvalues at two shifts are unrelated. Together with Proposition~\ref{prop:fixed208} this gives a matching of the graph configurations at two fixed shifts (Theorem~\ref{thm:match209}) and height zero for the values (Corollary~\ref{cor:graphs209}).}

\begin{lemma}\label{lem:cyclic209}
Suppose in dimension $n_0>0$ an
endomorphism $T$ has at most $p$
Jordan blocks for any one eigenvalue.
Then in some basis it differs from
the single nilpotent shift by a map
of rank at most $p$.
\end{lemma}
\begin{proof}
Distribute the blocks into at most
$p$ groups with no repeated eigenvalue
inside a group. For one group of total
dimension $l$ take $x$ the sum of the
initial chain vectors of the blocks in
the group. By independence of the chains,
\[
 f(T)x=0\ \Longrightarrow\
 \prod_\lambda (X-\lambda)^{l_\lambda}\mid f(X),\qquad
 \sum_\lambda l_\lambda=l,
\]
where $l_\lambda$ is the block length and the factors are
pairwise coprime. Every nonzero annihilator therefore has degree at least $l$.
Hence $x,T x,\ldots,T^{l-1}x$ form
a basis. Concatenate these bases.
Except at the last column of each
group, $T$ takes each basis vector
to the next one. Replacing those
columns gives the claimed shift.
\end{proof}

\begin{theorem}\label{thm:match209}
Under \eqref{eq:graph207}, for any
two fixed shifts $t,t'$ extend the
two doubled quadruples by each other's
full doubled space. There exist internal linear
isomorphisms between the resulting
spaces taking the first quadruple to
the second up to distances tending
to zero in the inner limit.
\end{theorem}
\begin{proof}
\proofstep{Reduction to graph forms}
First work on doubled spaces at each
shift and extend each by the other's
full doubled space. Replace both by
the graph forms of
Lemma~\ref{lem:repair207} before this
extension. This changes the total
distance by $o(1)$. The graph forms
on the common ambient dimension
$2N_*$ have operators $T_1,T_2$
on spaces of equal dimension $N_*$,
formed by repeating the respective
operators over the other full factor.
The normalized $d_{\lambda,j}$
are unchanged. In particular for
every fixed $j$,
\begin{equation}\label{eq:uniform209}
       \lim_{\mathcal U_0}\max_\lambda
             |d_{\lambda,j}(T_1)-d_{\lambda,j}(T_2)|=0 .
\end{equation}
Choose at each finite stage an
eigenvalue attaining the maximum
and apply Proposition~\ref{prop:fixed208}
to that sequence. This is why it
was important to allow sequences of
arbitrary algebraic numbers in the
continuity argument.

\proofstep{Blocks of large mass}
For $\delta>0$ choose an integer
$J$ with $1/(J+1)\le\delta$. At
each finite stage
\[
 \#\{\lambda:\ d_{\lambda,1}(T_1)\ge\delta\ \text{or}\ d_{\lambda,1}(T_2)\ge\delta\}\le 2/\delta .
\]
For these eigenvalues and
each size $j\le J$ match as many
identical blocks as possible across
the two spaces.

For each selected eigenvalue the normalized number of blocks
of exact size $j$ for $T_i$ is
\[
 d_{\lambda,j}(T_i)-d_{\lambda,j+1}(T_i).
\]
Thus the normalized unmatched count is bounded by the sum of
the maxima in \eqref{eq:uniform209} for $j,j+1$. The remaining
spaces have the same dimension, as
the matched blocks agree. For either
operator each eigenvalue now has
at most $(\delta+o(1))N_*$ remaining
blocks. Indeed for the selected
eigenvalues the blocks of size above
$J$ number at most $N_* /(J+1)$
in total, and the small unmatched
counts just bounded are $o(N_*)$.
For unselected eigenvalues the
original total was less than
$\delta N_*$ each.

\proofstep{The remaining blocks}
On the remaining spaces of positive
dimension use Lemma~\ref{lem:cyclic209}
on each side. In the resulting bases
the ranks of the differences from a
common shift are at most
$(\delta+o(1))N_*$ each. Matching
these bases and the matched Jordan
bases therefore identifies the two
operators up to rank
$(2\delta+o(1))N_*$. For empty
remaining spaces the difference
is zero. Apply the same identification
on the two copies of the first
summand in \eqref{eq:normal207}.
It matches the first three entries
exactly. For their fourth entries, the intersection of the graphs
is the graph on $\ker(T_1-T_2)$, so
\[
 \Delta(\operatorname{graph}T_1,\operatorname{graph}T_2)
 =\frac{\operatorname{rank}(T_1-T_2)}{N_*}\le 2\delta+o(1).
\]
Let
$\delta$ decrease to zero, taking
at each finite stage an identification
minimizing the total distance, possible
by the finite set of values.

\proofstep{Conclusion}
The original doubled quadruples obey
the same limiting assertion by the
triangle inequality and invariance of
rank distance under simultaneous
changes of basis.
\end{proof}

\begin{corollary}\label{cor:graphs209}
Suppose at a fixed point $y$ each
polynomial coordinate either satisfies
the conditions of
Proposition~\ref{prop:internal205}
or admits four subspaces as in
\eqref{eq:graph207} such that every
summand in that coordinate is one of
the four, zero, full, or given up to
vanishing distance by a fixed finite
expression in them using sums and
intersections. The expressions are
required to work at every fixed shift.
Then $H(A(y;t))=0$ for every fixed
$t$. If the conditions hold at all
the shaped points in use,
Theorem~\ref{thm:growth206} applies.
\end{corollary}
\begin{proof}
Fix $t$ and replace it by a fixed
$t'$ only on the coordinates having
graph form in the limit. This mixed
model has the same external spaces,
since $q$ in \eqref{eq:q186} is
independent of the shifts. At fixed
$t,t'$ the total internal dimension
is still $O(T_0^a)$, so the common
selector still integrates exactly
for the two models.

Use Theorem~\ref{thm:match209} in
every changed coordinate. Doubling
and full extensions do not change
the external flag by
Lemma~\ref{lem:flag181}. Take the
tensor of the internal isomorphisms,
using the identity on all unchanged
coordinates. Its action on the
specified expressions matches them
up to vanishing distance by contraction
for sums and intersections.

The number of summands and operations
is fixed, so the two enlarged subspaces
after this change have distance
tending to zero. Use the contraction
of the field relation and of the
external flag in \eqref{eq:contract181}.
The mixed value therefore represents
exactly the original class.

Now bound the height of the mixed
value in its original coordinates,
making the changes of
Lemma~\ref{lem:internal205} only
in the unchanged polynomial positions.
Those summands contribute zero after
normalization in the limit, as in
Proposition~\ref{prop:internal205}.
For the changed positions the original
polynomial estimates \eqref{eq:Ht143}
give a bound $C_y e^{t'}$ on the
limiting normalized height, independent
of $t'$. Extension by the other
coordinates does not change these
normalized estimates. Apply
\eqref{eq:small186}, \eqref{eq:hrel145}
and \eqref{eq:height183} and let
$t'\to-\infty$. No bound is required
on the height of a graph identification.
\end{proof}

The displayed rank hypotheses on a
quadruple express the existence, up
to distances tending to zero, of two
axes, an identification between them
and one more graph. Arbitrary systems
of several maps on the same pair of
axes would require simultaneous
control of those maps. Matching the
Jordan blocks of individual maps
would not give a common change of
basis.
\subsection{Four subspaces with a noncomplementary pair}
\label{sec:reflect210}

\sectionopening{In this subsection, we begin the removal of \eqref{eq:graph207} for four subspaces, which is completed in Subsection~\ref{sec:rem213}. The finite-dimensional setting is the classical four-subspace problem of Gel'fand and Ponomarev \cite[pp.~762--765]{GP210}. Their graph example on p.~762 also explains the appearance of a single operator in Subsection~\ref{sec:graph207}. For clarity we give a proof of the decomposition facts needed here, using the reflections of Bernstein, Gel'fand and Ponomarev \cite[Theorem~1.1, pp.~21--23]{BGP210}. The result is Lemma~\ref{lem:defect210} on the indecomposable quadruples of nonzero defect; defect zero is treated in Subsection~\ref{sec:stable211}.}

An ordered quadruple $X=(H;A_1,\ldots,A_4)$
over $\overline{\Q}$ has dimensions
$n=\dim H$ and $a_i=\dim A_i$.
A morphism $X\to X'$ is a linear
map of ambient spaces carrying each
$A_i$ into the corresponding $A_i'$.
Use direct sums on all five spaces.
A nonzero quadruple is indecomposable
if it has no direct sum decomposition
into two nonzero quadruples. Every
one is a sum of indecomposables by
induction on $n$. We call a pair
$(A_i,A_j)$, $i\ne j$, complementary if
$A_i\oplus A_j=H$. Define the defect
\[
                 f(X)=\sum_i a_i-2n .
\]
We first handle nonzero defect.

\subsubsection{Reflection at a vertex}
Regard the four inclusions as four
arrows pointing from the four outer
vertices of a star to its center.
For intermediate steps allow arbitrary
orientations and linear maps on the
arrows, with morphisms the families
of vertex maps commuting with the
arrows. The vertex-simple diagram has
a one-dimensional space at the
specified vertex and zero elsewhere.
For inward inclusions the two notions
of morphism and direct decomposition
agree. More generally, with arrows
pointing to the center every indecomposable
diagram other than an outer vertex-simple
has injective arrows, as a nonzero
kernel splits off by choosing a
complement at its source.

At a sink $v$, a vertex with only
incoming arrows, take the map from
the sum of the adjacent spaces to
the one at $v$. It is surjective
for an indecomposable other than
the vertex-simple at $v$, since a
complement of the image splits off.
Replace the vertex space by the kernel
and reverse the arrows there, using
the projections from the kernel into
the adjacent spaces. At a source use
the reverse construction, taking the
cokernel of the map to the sum of the
adjacent spaces. In this case that
map is injective for an indecomposable
other than the vertex-simple at the
source. The new arrows are given
by inclusion followed by quotient.

On the diagrams where the required
surjectivity or injectivity holds,
these constructions give inverse
operations up to natural isomorphism.
Indeed a map commuting with arrows
induces the restriction on the kernel
or the map of quotients respectively.
The cokernel of the kernel inclusion
at a sink is the original vertex
space by surjectivity. The kernel
of the quotient map at a source is
the image of the original vertex
space by injectivity. The identifications
respect all arrows and morphisms.
Thus the operations preserve the
spaces of morphisms between the
eligible diagrams. They preserve
indecomposability as well, since any
direct summands of the transformed
diagram have the required reverse
injectivity or surjectivity and the
reverse construction distributes over
direct sums. No nonzero such summand
becomes zero on reversing the step.

All constructions preserve existence
of a representative given by rational
matrices, by elementary elimination.

\begin{lemma}\label{lem:defect210}
For each $n>0$ the indecomposables
of nonzero defect have finitely many
isomorphism types, each with a
representative over $\Q$. They satisfy
\[
        |f(X)|\le2,\qquad |2a_i-n|\le2,\qquad
                      \dim(A_i\cap A_j)\le2\quad(i\ne j).
\]
Moreover if $X$ is indecomposable of
defect zero and $Y$ indecomposable
of positive defect, every morphism
$Y\to X$ is zero.
\end{lemma}
\begin{proof}
\proofstep{Negative defect}
For negative defect first reflect
at the center and then at the four
outer vertices, all as sinks at the
moment of reflection. If $X$ is the
central vertex-simple, stop. Otherwise
the new central dimension is
$n'=\sum_i a_i-n=n+f(X)$.

If it is zero the reflected diagram
is supported on the outer vertices
and indecomposable, so it is a single
outer vertex-simple. The original
has $n=1$ and just one $a_i=1$,
of defect $-1$. Stop also in this
case. For $n'>0$ the outer reflections
can all be performed as the center
remains nonzero. The new spaces are
\[
  H'=\ker\left(\bigoplus_i A_i\longrightarrow H\right),
      \qquad A'_i=\ker(H'\longrightarrow A_i).
\]
They define an indecomposable
quadruple with dimensions $a'_i=n'-a_i$,
whence
\begin{equation}\label{eq:reflect210}
    f(X')=f(X),\qquad
       2a'_i-n'=f(X)-(2a_i-n).
\end{equation}
Also $\dim(A'_i\cap A'_j)=\dim(A_k\cap A_l)$
when $\{k,l\}$ is the complementary
pair of indices, by setting the
$i,j$ components of a vector in
$H'$ equal to zero.

The ambient dimension decreases
strictly. The terminal cases above
have defect $-2$ or $-1$, and all
pair intersections zero. The individual
deviations $2a_i-n$ are obtained by
alternately applying $x\mapsto f(X)-x$
and the identity to the terminal
deviations. For defect $-2$ they
are $-1$, while for defect $-1$ they
belong to $\{-2,-1,0,1\}$.
This gives the asserted bounds.
The finite choices at termination
and the inverse reflection operations
give finitely many rational representatives
at each $n$.

\proofstep{Positive defect}
For positive defect pass to the
quadruple of annihilators in $H^\vee$.
Transposition reverses morphisms, and
\[
 f(X^\vee)=-f(X),\qquad 2\dim A_i^\perp-n=-(2a_i-n).
\]
By the negative case
$A_i^\perp\cap A_j^\perp=0$ for $i\ne j$. Hence $A_i+A_j=H$ and
$\dim(A_i\cap A_j)=a_i+a_j-n\le2$.

\proofstep{Morphisms into defect zero}
The same sequence of sink reflections
can continue indefinitely on an
indecomposable of defect zero because
$n'=n>0$ at every round. Apply it
simultaneously to the two dual
quadruples in a morphism $X^\vee\to
Y^\vee$, using the annihilator
convention. Stop just before the
next reflection at a sink where
the second diagram is vertex-simple.
Such a step occurs by the negative
case, placing the occupied outer
vertex first among the outer
reflections when $n'=0$. The first
diagram has surjective incoming map
at that sink. Hence any morphism
to this vertex-simple is zero, since
it vanishes on the incoming images.
Preservation of morphism spaces and
duality give the final assertion.
\end{proof}
\subsection{The case of defect zero}
\label{sec:stable211}

\sectionopening{In this subsection, we treat the quadruples of defect zero left open by Lemma~\ref{lem:defect210}. We filter them by stable quadruples, classify the stable ones (Lemma~\ref{lem:simple211}), and show that the filtration of an indecomposable lies in one group of stable types. This gives Proposition~\ref{prop:except211}: in each dimension only finitely many indecomposables have a pair that is not complementary. It is used in the proof of Theorem~\ref{thm:four213}.}

For a subspace $W\subseteq H$ write
$X|W$ for the quadruple of the
intersections $A_i\cap W$, and
$X/W$ for the quadruple of the images
in $H/W$. Their defects sum to $f(X)$.
A quadruple of defect zero will be
called semistable if $f(X|W)\le0$
for every $W$, and stable if the
inequality is strict for every
nonzero proper $W$. Every indecomposable
of defect zero is semistable. Otherwise
in a decomposition of $X|W$ with
positive defect some indecomposable
of positive defect would map nontrivially
to $X$, contrary to
Lemma~\ref{lem:defect210}.

When $X$ is semistable and $f(X|W)=0$,
both $X|W$ and $X/W$ are semistable
by restriction and by taking preimages,
respectively. Indeed the defect on
each preimage is the sum of the two
restricted defects. Repeating on a
nonzero proper $W$ of defect zero,
one obtains a finite filtration
$0=W_0\subset\cdots\subset W_l=H$
with stable successive quadruples
$(X|W_j)/W_{j-1}$. Filtrations are
always taken in this sense.

\begin{lemma}\label{lem:simple211}
A nonzero stable quadruple is of
one of the following forms.
\begin{enumerate}
\item In dimension one, exactly two
entries $i,j$ are full. Denote it
by $S_{ij}$.
\item In dimension two, the entries
are four distinct lines.
\end{enumerate}
Every morphism between nonisomorphic
stable quadruples is zero.
\end{lemma}
\begin{proof}
In dimension one the assertion follows
from defect zero. In larger dimension
any pairwise intersection containing
a line gives a proper line of
nonnegative defect. Thus all pairs
are disjoint. Since $\sum a_i=2n$,
\[
 a_i+a_j\le n,\qquad \sum_{i<j}(n-a_i-a_j)=6n-3\sum_i a_i=0 .
\]
Thus every pair is complementary, and we have
\eqref{eq:normal207} by identifying
the first two summands by the graph
of the third. An eigenvector of the
fourth operator gives a two-dimensional
subspace, one copy of the eigenline
in each summand, meeting all four
entries in at least a line. Stability
forces this to be the whole space.
The stated one- and two-dimensional
forms are stable by inspection of
their proper subspaces.

For a nonzero morphism let $K$ be
its kernel and $J$ its image on
ambient spaces. The restricted source
defect on $K$ is nonpositive, so the
quotient defect is nonnegative. This
quotient has the same ambient dimension
as $J$ and its four entries are
contained in those of the restricted
target on $J$. The latter defect is
nonpositive. Equality follows throughout,
forcing $K=0$, $J$ full by stability
and equality of all entry spaces on
$J$. This proves the assertion.
\end{proof}

Group the stable types by placing
$S_{ij}$ and $S_{kl}$ together for
each partition into two pairs, and
using separate groups for each
isomorphism class of four distinct
lines. We justify that an indecomposable
semistable quadruple has its filtration
inside one group.

For diagrams $X,Y$ with respective
dimensions $(n;a_i),(m;b_i)$ put
\[
         \chi(X,Y)=nm+\sum_i a_i b_i-m\sum_i a_i .
\]
This is additive on the dimensions
in a filtration. Between stable
members of different groups it is
zero. Indeed for two $S$'s it is
the number of common occupied
indices minus one, and that number
of common indices is one. For a
two-dimensional member all four
outer dimensions are one, and
substitution gives zero with every
stable member in either order.

We claim that an extension with
quotient $X$ and subobject $Y$
splits whenever they have filtrations
in disjoint sets of groups. First
$\operatorname{Hom}(X,Y)=0$ by
Lemma~\ref{lem:simple211}. To see
this for the filtrations, first map
a stable source to the successive
quotients of the target from the
last one down. Vanishing forces the
image into the preceding stage.
For a filtered source restrict to
its first stable stage. The map
kills it and hence factors through
the corresponding quotient. Induct
on the length.

Choose vector space splittings at
all five vertices of the extension.
In subobject and quotient order each
arrow has diagonal blocks $y_i,x_i$
from the two diagrams, and a further
block $X_i\to Y_0$ above the diagonal.
Here subscript zero denotes the center
and positive subscripts the outer
vertices. Changing the splittings
alters these further blocks by
the map
\[
 \begin{aligned}
  \bigoplus_{i=0}^4\operatorname{Hom}(X_i,Y_i)
       &\longrightarrow
             \bigoplus_{i=1}^4\operatorname{Hom}(X_i,Y_0),\\
       (g_i)&\longmapsto (y_i g_i-g_0 x_i)_i .
 \end{aligned}
\]
Its kernel is $\operatorname{Hom}(X,Y)$,
and the dimension of the source minus
that of the target is $\chi(X,Y)=0$.
It is therefore onto, so the extra
blocks can be eliminated.

Finally, by induction the penultimate
stage of a stable filtration is a
sum of diagrams, each filtered within
one group. Adjoin the final stable
quotient using the same splittings.
The components of all the extra blocks
into the groups different from that
of the quotient can be eliminated by
the map above separately in each
summand. Those summands then split
off. The remaining diagram is filtered
within the group of the quotient.
This proves the claim about
indecomposables.

\begin{proposition}\label{prop:except211}
In each ambient dimension $n$
there are only finitely many
indecomposable quadruples, up to
isomorphism, for which some pair
is not complementary. Each of these
has a rational representative.
Every indecomposable quadruple
satisfies
\begin{equation}\label{eq:small211}
      |2a_i-n|\le2,\qquad
             \dim(A_i\cap A_j)\le2\qquad(i\ne j).
\end{equation}
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:defect210} it remains
to consider defect zero. If a fixed
pair is complementary in each successive
factor of a filtration then it is
complementary in the whole diagram.
Indeed an element of its intersection
projects to zero in the last quotient,
so belongs to the intersection in
the preceding stage. Induct and use
additivity of dimensions. This handles
all groups of four distinct lines.

Permute indices in a two-pair group
so that the stable factors are
$S_{12}$ and $S_{34}$. Every pair
crossing this partition is complementary
by the same argument, also in each
stage of the filtration. Write
$H=A_1\oplus A_3$. Then $A_2$
is the graph of $T:A_1\to A_3$,
and $A_4$ is the graph of
$S:A_3\to A_1$ in reversed order.
The operator $U(x,y)=(S y,T x)$
lowers the filtration by one. Indeed
\[
 W_j=(W_j\cap A_1)\oplus(W_j\cap A_3)
\]
and the restricted graphs have full domains there by the cross
complementarities. On each successive factor one summand is zero,
so both induced maps vanish. Hence $U W_j\subseteq W_{j-1}$ and
$U$ is nilpotent.

Decompose $U$ into alternating chains.
In the chain argument of
Subsection~\ref{sec:atoms208}, choose the
starting vector in one summand,
possible by taking a component with
nonzero last image. Choose the linear
form for the projection zero on the
summand opposite to the last chain
vector. Then the projection respects
the decomposition into the two
summands, since applying $U$ switches
them and nonzero coefficients in
the projection select exactly the
original summand. The invariant
complement is likewise split.

Consequently these chains give a
direct decomposition of the original
quadruple by the graph description.
Indecomposability forces a single
chain. In its basis the two maps
have only zeros and ones. The
starting summand and length fix
the configuration. The two summand
dimensions differ by at most one
and the only possible nonzero pair
intersections are the kernels of
$T,S$, each of dimension at most
one. This proves all assertions.
\end{proof}

\subsection{Extracting individual multiplicities by a trace pairing}
\label{sec:trace212}

\sectionopening{In this subsection, we express the multiplicity $m_M(X)$ of an indecomposable $M$ in a decomposition of $X$ as the rank of a trace pairing (Lemma~\ref{lem:trace212}) and, when $M$ has a rational representative, as a difference of projected dimensions of the form in Lemma~\ref{lem:test207} (Lemma~\ref{lem:read212}). The calculation works for any fixed finite number of subspaces. The resulting weights $w_M$ of \eqref{eq:mass212} are used in Subsection~\ref{sec:rem213}.}

Write $H_X$ for the
ambient space of $X$, $A_i^X$ for
its entries, and $n_X=\dim H_X$.
Fix a nonzero indecomposable $M$
over $\overline{\Q}$. On
$\operatorname{Hom}(M,X)\times
\operatorname{Hom}(X,M)$ use the
bilinear form
\begin{equation}\label{eq:trace212}
                 (F,G)\longmapsto
                         \operatorname{tr}_{H_M}(G F).
\end{equation}
The morphism spaces here impose
all the subspace conditions.

\begin{lemma}\label{lem:trace212}
The rank of \eqref{eq:trace212}
equals the number $m_M(X)$ of
copies isomorphic to $M$ in any
decomposition of $X$ into
indecomposables. In particular the
multiplicities are independent of
the decomposition.
\end{lemma}
\begin{proof}
For an endomorphism of $M$ the
decomposition into generalized
eigenspaces is a decomposition of
the whole configuration. Indeed the
projections are polynomials in the
endomorphism by the coprime
factor argument in
Subsection~\ref{sec:atoms208}, so preserve
each entry. Thus every endomorphism
has a single eigenvalue. It is either
nilpotent or invertible, in the latter
case with inverse preserving the
entries by equality of dimensions.

For $X$ indecomposable, invertibility
of $GF$ would give a retraction
$R=(GF)^{-1}G$ of $F$. Then $FR$
is a projection preserving each
entry and yields a nonzero direct
summand isomorphic to $M$. Hence
$X$ would be isomorphic to $M$.

If the types differ, all pairings
are therefore zero. For $X=M$ write
$F=c\,1+F_0$ with
$c=\operatorname{tr}(F)/n_M$ and
$F_0$ nilpotent, by the single
eigenvalue property. The endomorphism
$GF_0$ cannot be invertible, so
has trace zero. Consequently
\[
 \operatorname{tr}(GF)=c\,\operatorname{tr}(G)
 =\operatorname{tr}(G)\operatorname{tr}(F)/n_M.
\]
This form has rank one since the
characteristic is zero. Finally,
\eqref{eq:trace212} is the direct
sum of the pairings on the summands
of $X$, proving the claim.
\end{proof}
\begin{lemma}\label{lem:read212}
If $M$ has a rational representative,
$m_M(X)$ is a difference of projected
dimensions of the form in
Lemma~\ref{lem:test207} on one copy
of $X$, with as many subspaces
as $X$ has entries. The equations
depend only on that representative.
\end{lemma}
\begin{proof}
Identify the vector space of all
linear maps $H_M\to H_X$ with
$H_X\otimes H_M^\vee$. The trace
pairing on all maps in the two
directions is perfect by the matrix
units. In this identification the
annihilator of $\operatorname{Hom}(X,M)$
equals
\[
            L=\sum_i A_i^X\otimes (A_i^M)^\perp .
\]
Indeed for an elementary tensor the trace pairing is
$\operatorname{tr}(G(x\otimes l))=l(Gx)$.
Taking the indicated $x,l$ gives
exactly the morphism conditions on
$G$, and taking the annihilator a
second time recovers $L$.
We have proved
\begin{equation}\label{eq:read212}
 m_M(X)=\dim\operatorname{Hom}(M,X)
       -\dim\big(\operatorname{Hom}(M,X)\cap L\big).
\end{equation}

In rational coordinates of $M$ the
first space consists of $n_M$ columns
in $H_X$ whose combinations along
basis vectors of $A_i^M$ belong to
$A_i^X$. For the second require
also that the column array be the
sum over $i$ and over a fixed
rational basis $l$ of $(A_i^M)^\perp$
of arrays $x_{i,l}\otimes l$ with
$x_{i,l}\in A_i^X$. Project away
these additional variables.
These are the required tests.
\end{proof}

In particular when the entries are
polynomial summands at one coordinate,
for each fixed such $M$ the limit
\begin{equation}\label{eq:mass212}
        w_M=\lim_{\mathcal U_0}
                   \frac{n_M m_M(X(t))}{n_{X(t)}}
\end{equation}
is independent of $t$ by
Lemma~\ref{lem:test207}. Its proof
allows any fixed finite list of
subspaces. The weight is the fraction
of the ambient dimension occupied
by all copies of that type.

\subsection{Matching arbitrary quadruples}
\label{sec:rem213}

\sectionopening{In this subsection, we remove the rank conditions \eqref{eq:graph207} from Theorem~\ref{thm:match209}. Under two assumptions on projected dimensions, which hold for quadruples of polynomial summands, Theorem~\ref{thm:four213} matches arbitrary quadruples at two fixed shifts. The exceptional summands are matched exactly, using Proposition~\ref{prop:except211} and the weights of Subsection~\ref{sec:trace212}; the remaining summands satisfy \eqref{eq:graph207} and are matched as in Theorem~\ref{thm:match209}.}

For each real shift $t$, consider
a sequence $X(t)$ of ordered quadruples
of positive ambient dimension over
$\overline{\Q}$, indexed as before
by $T_0$. We will use two assumptions.
\begin{enumerate}
\item For every fixed $b\ge1$ the
projected dimensions on $b$ tensor
positions in Lemma~\ref{lem:test207},
divided by the ambient tensor
dimension, have inner limits
independent of $t$ for rational tests.
\item For $b=1$, allow the coefficients
of a fixed system to be arbitrary
sequences of algebraic numbers,
the same at all shifts. The normalized
projected dimensions have inner
limits continuous in $t$.
\end{enumerate}

These assumptions hold for quadruples
of polynomial summands. The first is
Lemma~\ref{lem:test207}. For the
second, extend each of two spaces
by the other's full space. Projection
ranks then have the same normalized
values as before extension, by taking
a basis in the extra space. As in
Lemma~\ref{lem:cont208}, use
Proposition~\ref{prop:near140} and
the last part of Lemma~\ref{lem:test207}
to see that the limiting difference
is bounded by $2|t-t'|$ times the
number of occurrences of membership
conditions. This argument takes
place before any change to graph form.

\begin{theorem}\label{thm:four213}
Under these two assumptions,
the conclusion of
Theorem~\ref{thm:match209} holds
for $X(t)$ at every pair of fixed
shifts, without any further rank
conditions on the four entries.
\end{theorem}
\begin{proof}
Call an indecomposable exceptional
if some pair of entries is not
complementary. In each dimension
there are finitely many such types
and they have rational representatives
by Proposition~\ref{prop:except211}.
Fix one representative $M$ of each.
By the first assumption and
Lemma~\ref{lem:read212}, each
$w_M$ in \eqref{eq:mass212} exists
and is independent of $t$. For every
finite set $\mathcal F$ of these representatives,
$\sum_{M\in\mathcal F}w_M\le1$.
Put
\[
                 \kappa=1-\sum_M w_M .
\]
\proofstep{Selecting a finite part at each index}
For each fixed $t$ choose
$K=K(T_0,t)$ tending to infinity
along $\mathcal U_0$ so that the sum
$S$ of the exceptional summands of
$X=X(t)$ of dimension $\le K$ satisfies
\begin{equation}\label{eq:ell213}
       \sum_M\left|
       \frac{n_M m_M(S)}{n_X}-w_M
             \right|\ \longrightarrow\ 0
                    \qquad(\mathcal U_0).
\end{equation}
Indeed for each fixed $k\ge1$,
\[
 \sum_{n_M\le k}\left|\frac{n_M m_M(X)}{n_X}-w_M\right|<\frac1k
\]
for $\mathcal U_0$-almost all indices $T_0$. Take the largest
$k\le T_0$ with this property
at the current index, or zero
if none. It tends to infinity.
For $K\ge1$ the error in \eqref{eq:ell213} is bounded by
\[
 \frac1K+\sum_{n_M>K}w_M\longrightarrow0
\]
by convergence of the series of weights.

Write $X=S\oplus R$. Thus
$n_R/n_X\to\kappa$. If $\kappa>0$,
use $R$ only on the set where
$n_R>0$, filling in arbitrary
nonzero quadruples elsewhere
for its separate tests.

Every exceptional summand left in
$R$ has ambient dimension $>K$.
The estimates \eqref{eq:small211}
on each such summand, with zero
deviations and zero intersections
on the other summands, show that
$R$ satisfies \eqref{eq:graph207}
at every fixed $t$. Indeed $R$ has at most $n_R/(K+1)$
exceptional summands, so
\[
 |2\dim A_i^R-n_R|\le\frac{2n_R}{K+1},\qquad
 \dim(A_i^R\cap A_j^R)\le\frac{2n_R}{K+1}\quad(i\ne j).
\]
\proofstep{Ranks on the residual summands when $\kappa>0$}
For a fixed rational test on $b$
positions let $D(X_1,\ldots,X_b)$
be its projected dimension, allowing
a different quadruple in each
position. Before normalization $D$
is additive for direct sums separately
in each argument. All conditions,
variables and projections split
in the resulting tensor decomposition.
Also $0\le D\le c\prod_i n_{X_i}$
for $c$ the number of variables
retained. Thus
\begin{equation}\label{eq:expand213}
 \frac{D(R,\ldots,R)}{n_X^b}=
     \sum_{J\subseteq\{1,\ldots,b\}}
       (-1)^{|J|}\frac{D(X_1^J,\ldots,X_b^J)}{n_X^b},
 \qquad
 X_i^J=\begin{cases}S&i\in J,\\ X&i\notin J.\end{cases}
\end{equation}

Expand each occurrence of $S$ as
a sum of the $M$'s with multiplicities.
Each resulting term is the normalized
dimension for the list with those
$M$'s inserted, times the product
over those positions of the weights
$n_M m_M(S)/n_X$. The normalized
dimensions have limits independent
of $t$ for every fixed list of
insertions. In fact take rational
bases on the inserted factors.
For a membership condition in
one of their entries impose the
corresponding rational linear
equations on the coordinate array.
A membership condition in a remaining
position is imposed on every
component separately. This gives a
fixed rational test on the remaining
copies of $X$, with a further fixed
normalization by the product of
inserted dimensions. If no positions
remain, the test has a fixed value.

The omitted terms when restricting
the inserted types to $n_M\le l$
have total absolute value in each
summand of \eqref{eq:expand213}
at most
\[
            c |J|\sum_{n_M>l} n_M m_M(S)/n_X ,
\]
by summing first on one omitted
position and bounding all other
weight sums by one. In the inner
limit this bound tends to zero as
$l\to\infty$ by \eqref{eq:ell213}.
Hence \eqref{eq:expand213} has an
inner limit independent of $t$.
Dividing the limit by $\kappa^b$
proves the first assumption for $R$.

For the second assumption use
$D(R)=D(X)-D(S)$ on one position,
with the allowed varying coefficients.
For fixed $M$ the values $D(M)/n_M$
are bounded by $c$ and their inner
limit is independent of $t$, since
the coefficient sequences are common.
By the same tail bound the limit of
$D(S)/n_X$ is independent of $t$.
That of $D(X)/n_X$ is continuous
by assumption, so the normalized
limit for $R$ is continuous after
division by $\kappa$.
\proofstep{Graph forms and matching}
When $\kappa>0$, apply
Lemma~\ref{lem:repair207} to the
doubled residual sequences. It uses
only \eqref{eq:graph207}. Their
graph forms still satisfy the two
assumptions since doubling preserves
normalized ranks and the distances
of the changes tend to zero. Indeed
on each tensor position the distance
of an extended entry equals that
before extension, and the distance
bound in Lemma~\ref{lem:test207}
is independent of the test
coefficients.

The proof of Proposition~\ref{prop:fixed208}
now applies verbatim. Its rational
equalizer tests use the first
assumption and continuity of the
kernel increments $d_{\lambda,j}$ follows
directly from the second applied to
the tests in Lemma~\ref{lem:cont208}.
In particular \eqref{eq:uniform209}
holds for these operators at any
two fixed shifts. To see this without
assuming equal finite dimensions,
use the two individual dimension
normalizations in \eqref{eq:atom208}
and choose a maximizing eigenvalue
at each index.

Fix now $t,t'$. Double the original
spaces and extend each by the other's
full doubled space. This repeats
every decomposition with the
corresponding multiplicity and
preserves all normalized weights.
In the two extended copies of $S$
match the smaller multiplicity of
each type exactly. The remaining
unmatched parts of these copies
together occupy a vanishing fraction
of the common dimension by
\eqref{eq:ell213} and the triangle
inequality. After removing the
matched spaces the two total
dimensions are equal. Their fraction
tends to $\kappa$. If $\kappa=0$ any
identification of these remaining
spaces suffices.

For $\kappa>0$, use the extended
doubled graph forms on the copies
of $R$. All multiplicities in the
extended $S$ before and after
matching are even. Thus each
unmatched part of $S$ can be
replaced by an arbitrary graph
form, say with zero operator. This
changes distances only by a vanishing
amount, even relative to the remaining
dimensions.
This change adds only a vanishing
proportion to the dimensions of the
operators. Hence \eqref{eq:uniform209}
continues to hold, as each normalized
block count is in $[0,1]$ and counts
before normalization are additive.
The two operators now have equal
dimensions and the matching argument
after \eqref{eq:uniform209} in
Theorem~\ref{thm:match209} applies.
Adjoin the exact identifications
already made on $S$ and undo the
changes, which again alters distances
only by a vanishing amount.
\end{proof}

\subsection{Vanishing for four generators in each successive quotient}
\label{sec:layer214}

\sectionopening{In this subsection, we describe one class of models that can have arbitrarily many different summands: those whose summands are given, up to vanishing distance, by tests in a fixed flag and in four subspaces of each of its successive quotients. Lemma~\ref{lem:layers214} reduces the matching to Theorem~\ref{thm:four213} on each quotient, and Theorem~\ref{thm:layers214} deduces height zero as in Corollary~\ref{cor:graphs209}.}

In a fixed
polynomial coordinate call a
subspace given by a test if it is
the projection to one variable of a
system as in Lemma~\ref{lem:test207}
on one position, using any of the
original summands and rational
coefficients. A test is fixed across
the finite indices and the shifts.
Membership in such a space can be
substituted into another system
by using a fresh copy of the
defining variables and imposing
the defining equations, then
projecting away the new variables.
In particular sums and intersections
are allowed.

Consider a fixed finite flag
\begin{equation}\label{eq:layer214}
           0=F_0\subseteq F_1\subseteq\cdots
                       \subseteq F_s=P
\end{equation}
of spaces given by tests. In each
$F_i/F_{i-1}$ take four subspaces
whose preimages in $F_i$ are given
by tests, allowing repetitions or
zero entries in the quotient.
Include the flag itself and the
preimages in a list of generators.
Assume every summand is given, up to
distance tending to zero at every
fixed shift, by a fixed rational
test in this list of generators.

For example it suffices if every
summand lies between two consecutive
members of the flag and there are
at most four different intermediate
summands assigned to each such pair,
with fixed assignments. In the
one-step case this includes any
four polynomial summands without
restrictions on their intersections.

\begin{lemma}\label{lem:layers214}
Under these assumptions the full
list of summands satisfies the matching
conclusion of Theorem~\ref{thm:match209}.
\end{lemma}
\begin{proof}
Write $L=F_i/F_{i-1}$ and
$\kappa_i=\lim_{\mathcal U_0}
                      \dim L/\dim P$.
The limit is independent of $t$ by
Lemma~\ref{lem:test207} applied to
the defining tests.
\proofstep{The assumptions on each quotient}
For $\kappa_i>0$ we verify the two
assumptions of Subsection~\ref{sec:rem213}
for the four subspaces in $L$,
ignoring indices outside a set
in the ultrafilter where $\dim L>0$.
For $b$ tensor factors put
\[
 U=F_i^{\otimes b},\qquad
 K=\sum_{a=1}^b
       F_i^{\otimes(a-1)}\otimes F_{i-1}
                   \otimes F_i^{\otimes(b-a)} .
\]
Then $U/K=L^{\otimes b}$, as is
seen in a basis adapted to the
flag. Both $U$ and $K$ are given
by tests in the full tensor.
Indeed an entry in a single position
with other positions full is
defined by the same equations
extended by those positions, as
seen by expansion in a basis there.
Intersecting these conditions on
different positions gives the tensor
of the required subspaces by taking
adapted bases in the respective
positions. Sums give $K$.

To lift a test in the quotient,
constrain all variables to $U$.
Replace each equation by membership
of its difference in $K$. For a
condition in position $a$ replace the
quotient entry by its preimage in
$F_i$ tensored with $F_i$ in the
other positions, plus $K$. This is
exactly its preimage in $U$. If
$c$ variables are retained and $D$ is the original projected
dimension, the lifted projection has dimension
\[
 D+c\dim K .
\]
Indeed every lift of the retained variables is allowed for each
projected solution, and the eliminated variables lift arbitrarily.

Thus for rational tests divide by
$(\dim P)^b$, apply
Lemma~\ref{lem:test207} to both
terms and divide the limiting
difference by $\kappa_i^b$. For
one position with varying coefficients
the same substitution uses only a
fixed number of conditions with
coefficients common to all shifts.
The initial continuity argument of
Subsection~\ref{sec:rem213} gives the second
assumption by the same subtraction
and division.
\proofstep{Matching the layers}
Now double at both fixed shifts
and extend each by the other's full
doubled space. Split the extended
flags into direct sums of their
successive layers. The two copies
of each layer have dimensions
differing by a vanishing fraction
of the common full dimension.
For $\kappa_i>0$, add zero entries
on a space of the missing dimension
to the smaller of the two layers.
The two extended quadruples match up
to vanishing distance. We give the
details, which are needed because the
extra factors in the extension are the
full spaces, not just the layers.

At each shift, repetition by any
positive multiplicity preserves
the two assumptions by direct
expansion in the extra factor.
Adding a vanishing proportion of
zero entries also preserves them.
If the added proportion is $\delta$, the part of a tensor test
involving the new summand has relative ambient dimension
$1-(1-\delta)^b\le b\delta$ by distributing the tensor over
direct sums. Choose
an even number of added zero
entries, possible since the two
extended dimensions are even.

In the proof of Theorem~\ref{thm:four213}
the exact matching of the exceptional
parts uses only common total dimension,
the limiting weights, and even
multiplicities. The graph comparison
uses only the equal dimensions after
this matching and the common limits
of the normalized block counts.
Consequently the proof applies
directly to these equally sized
amplifications. More explicitly,
one may take the graph forms of
the doubled residuals before the
extra repetitions, repeat them by
the indicated full factors, and
replace the added zero entries by
zero-operator graphs, which alters
distances only by a vanishing amount,
just as for the unmatched part of
$S$ in that proof.
\proofstep{Restriction to the original layers}
Write $T$ for the resulting isomorphism and $U,V$ for
the original source and target layers. Restrict to $U\cap T^{-1}V$.
In the enlarged layers,
\[
 \operatorname{codim}(U\cap T^{-1}V)
 \le \operatorname{codim}U+\operatorname{codim}V,
\]
a vanishing proportion. Intersecting
the matched subspaces with these
domains also loses at most those
dimensions per entry. For
$\kappa_i=0$ use the zero domain.
Sum these partial isomorphisms and
extend by arbitrary complementary
bases, possible because the full
dimensions are equal and the lost
proportions sum to zero in the limit.
The resulting isomorphism matches the
flag to vanishing distance. It also
matches every specified preimage,
which in any chosen splitting is the
sum of the entire lower layers and
its one quotient entry.

Finally rational tests commute with these
isomorphisms, doubling and full
extensions. Their distance is bounded
by the sum of the generator distances
over the occurrences, by the proof
of Lemma~\ref{lem:test207} applied to
one retained variable and the two
directed projection losses. The
assumed errors for the original
summands vanish at both shifts.
\end{proof}
\begin{theorem}\label{thm:layers214}
Suppose for a fixed point $y$ in
Subsection~\ref{sec:model186} each polynomial
coordinate either satisfies the
assumptions of this subsection or
meets the conditions of
Proposition~\ref{prop:internal205}.
Then every fixed value $A(y;t)$
has height zero. In particular
Theorem~\ref{thm:growth206} applies
when these conditions hold at all
the shaped points used there.
\end{theorem}
\begin{proof}
Repeat the comparison to a mixed
model in Corollary~\ref{cor:graphs209},
using Lemma~\ref{lem:layers214} in
place of Theorem~\ref{thm:match209}.
The lemma matches all the summands
simultaneously in each changed
coordinate. Thus the distance of
the resulting values is zero in
the inner limit for each fixed
comparison shift $t'$. The height
estimate for the mixed value still
uses the original summands at $t'$,
so is bounded by $C_y e^{t'}$
as there. Let $t'\to-\infty$.
\end{proof}

The theorem includes any four
summands per polynomial coordinate,
independently of the coefficient
dimension and of the number of
polynomial coordinates. No claim
is made here that the summands arising
in a general coefficient diagram
admit flags of the indicated kind.

\paperpart{Comparison of lattices}\label{part:lattices}

\section{Entropy increments and nonuniform growth}\label{sec:grp50}

\sectionopening{In this section, we study the passage from estimates along geometric progressions to the entropy conditions of Hypothesis~\ref{hyp:pair129}. Subsection~\ref{sec:runs215} shows that the estimate \eqref{eq:run215} on a dense family gives the entropy increments of the first part of that hypothesis (Proposition~\ref{prop:up215}). Subsection~\ref{sec:sharp216} shows that the improvements of the second part force a lower bound on the geometric exponent, so that systems compared with models satisfying \eqref{eq:van206} cannot be dense (Corollary~\ref{cor:sharp216}). Subsection~\ref{sec:sub217} proves subadditivity of the entropy (Theorem~\ref{thm:sub217}) and deduces the geometric rates $e_Q$; Subsection~\ref{sec:dyadic218} uses it to choose the comparison system along dyadic towers (Theorem~\ref{thm:dyadic218}). Subsection~\ref{sec:example219} constructs examples in which the numerical assumptions hold but the conclusion of Proposition~\ref{prop:small123} fails (Proposition~\ref{prop:example219}).}

\subsection{From estimates along geometric progressions to an entropy increment}
\label{sec:runs215}

\sectionopening{In this subsection, we return to the systems of Subsection~\ref{sec:layers126} and give the exact comparison needed to pass from a geometric estimate to the first part of Hypothesis~\ref{hyp:pair129} (Proposition~\ref{prop:up215}). We then describe a sufficient comparison of the systems with the polynomial models of Subsection~\ref{sec:model186}, which gives the required estimate with $d=2r$ by Corollary~\ref{cor:profile202}.}

All statements for the systems in
this section use the scaling
\eqref{eq:flow122}. Write
\[
     L_j(X,Q)=\prod_{i=0}^{j-1}\psi_{Q^i}X,
       \qquad Q>1,\quad L_0(X,Q)=\mathbf1.
\]

For systems $X,Y$ set
\[
 \delta_{\mathcal E}(X,Y)=
   \sup_M\big|\mathcal E(XM)-\mathcal E(YM)\big| .
\]
It is finite by representing each
system by a cyclic one up to
\eqref{eq:equiv127} and using
\eqref{eq:add128}. It is a
pseudometric by the triangle
inequality. It is invariant under
the simultaneous action of $\psi_s$,
since $M$ ranges over all systems
and $\mathcal E$ is invariant.
Product with any common factor is
a contraction by associativity. In
particular
\begin{equation}\label{eq:near215}
   \big|\mathcal E(L_j(X,Q))-
           \mathcal E(L_j(Y,Q))\big|
                \le j\,\delta_{\mathcal E}(X,Y),
\end{equation}
by replacing one factor at a time.

\begin{proposition}\label{prop:up215}
Let $d\ge0$. Suppose a family
$\mathcal D$ dense for $\delta_{\mathcal E}$
satisfies
\begin{equation}\label{eq:run215}
    \liminf_{j\to\infty}
          \frac{\mathcal E(L_j(Y,Q))}{j}
         \le d\log Q \qquad
               (Y\in\mathcal D,\ Q\ge2).
\end{equation}
Then \eqref{eq:run215} holds on all
systems. For every $X$ with $S(X)\le a$
and $a\ge2$ and every $\epsilon>0$
there exist arbitrarily large $j$
such that
\begin{align}
   O_j&=\prod_{i=1}^{j}\psi_{a^{-i}}X,
       &S(O_j)&\le a/(a-1),\nonumber\\
   \mathcal E(O_j X)&\le\mathcal E(O_j)
                                  +d\log a+\epsilon .
                                           \label{eq:increment215}
\end{align}
Consequently if $\mathcal T$ is
closed under products and positive
scalings, the first part of
Hypothesis~\ref{hyp:pair129} holds
with $B=2$.
\end{proposition}
\begin{proof}
Approximate a given $X$ to within
$\eta>0$ by one $Y$ before taking
the inferior limit in \eqref{eq:near215}
and then let $\eta$ decrease to zero.
For the second assertion use
\eqref{eq:size122} to bound $S(O_j)$
by $a\sum_{i\ge1}a^{-i}=a/(a-1)$.
The product identities
\[
   \psi_{a^j}O_j=L_j(X,a),\qquad
   \psi_{a^j}(O_j X)=L_{j+1}(X,a)
\]
give the same identities on entropy without the scalings.
If every increment from index $J$ onward exceeded
$d\log a+\epsilon$, summation for $j>J$ would give
\[
 \mathcal E(L_j(X,a))>\mathcal E(L_J(X,a))+(j-J)(d\log a+\epsilon),
\]
contradicting \eqref{eq:run215} after division by $j$. Taking any
$0<\epsilon\le2$ gives the assertion
about $\mathcal T$, as one may
choose $j\ge1$.
\end{proof}
\subsubsection{The direction of transfer}
Here is a sufficient comparison that
does not require identifying two
infima. Take an individual system
$Y_0$ and $Q\ge2$. For $j\ge1$ use
\eqref{eq:equiv127} to choose a
cyclic representative
$X_{A_j}\sim L_j(Y_0,Q)$, and set
$R_j'=1-\dim_F A_j>0$. On the
polynomial side fix one model of
Subsection~\ref{sec:model186} with $\rho>0$,
the family and limit as in
\eqref{eq:profile202}, and
$R_j=\rho^j$. The fields and ideals
in the two descriptions need not
be identified. Ask that for each
model constant $C$ used as a
competitor there be a principal
right ideal $D$ of $K$ with
\begin{equation}\label{eq:lift215}
 \begin{aligned}
 \frac{1-\dim_K D}{R_j'}&\le
                   \frac{1-r(C)}{R_j},\\
 \frac{\operatorname{exc}(DF,A_j)}{R_j'}
       &\le\frac{\lim_{\mathcal U}
                   \partial(C,B_j(y_Y;0))}{R_j}.
 \end{aligned}
\end{equation}
Here $F$ on the left denotes the
ambient coefficient ring of
Subsection~\ref{sec:thresh131}. On the right
the model uses its own number field,
as in Subsection~\ref{sec:model186}.

If this holds for all constants,
\eqref{eq:relation131} gives the
pointwise upper comparison of the
growth function of the system by
$h_{j,Q}$ and
hence the same comparison of
entropies. In particular \eqref{eq:run215}
holds with $d=2r$ by
Corollary~\ref{cor:profile202}.

For \eqref{eq:run215} it suffices, for each $\epsilon,\tau>0$,
to have \eqref{eq:lift215} for the constants of
Theorem~\ref{thm:run202} on an unbounded set of its good lengths.
Indeed, put $\nu_j=\exp((2r\log Q+\epsilon)j)$.
Using $D$ with the given $A_j$ in \eqref{eq:relation131} gives
$h_{L_j(Y_0,Q)}(u)\le\tau+\nu_j/u$.

For the tail choose a cyclic representative of $Y_0$ of support
rank $\sigma>0$. As in the proof of \eqref{eq:rank131}, each
shift has an equivalent cyclic representative of rank $\sigma$.
Their product in disjoint copies has support rank $\sigma^j$.
Its function is the same by \eqref{eq:equiv127}, so the zero ideal
gives $h_{L_j(Y_0,Q)}(u)\le\sigma^{-j}/u$ without transferring
$D$ to this product. Integrating the minimum of these two bounds
and $1$ as in Corollary~\ref{cor:relation131} gives
\[
 \mathcal E(L_j(Y_0,Q))\le 1+\log\nu_j+\tau j\log(1/\sigma).
\]
Divide by $j$ and take the inferior limit before sending the
tolerances to zero. The same proof permits a factor $\exp(o(j))$
on the first right side of \eqref{eq:lift215} and an additive
$o(1)$ on the second.

One can obtain the density needed
in Proposition~\ref{prop:up215} by
requiring the cyclic systems used
for the comparison to approximate
every proper principal kernel in
\eqref{eq:distance128}, by
Proposition~\ref{prop:cont128} and
Theorem~\ref{thm:rows127}. This
separates a concrete requirement
on constants from a density
requirement on systems. Neither is
a consequence of an upper bound
on the rank of a tuple of polynomial
spaces alone.

\subsection{A lower test on the geometric exponent}
\label{sec:sharp216}

\sectionopening{In this subsection, we show that the second part of Hypothesis~\ref{hyp:pair129} imposes a restriction on any dense family used for the first part. An improvement $V$ at $t$ raises the entropy by about $d\log t$ (Lemma~\ref{lem:sharp216}), which bounds the geometric exponent of $V$ from below and its distance from systems of smaller exponent (Proposition~\ref{prop:sharp216}). Consequently the systems compared with the models of Subsection~\ref{sec:runs215} cannot be dense (Corollary~\ref{cor:sharp216}). We continue with the systems and the scaling of Subsection~\ref{sec:runs215}, assuming also Hypothesis~\ref{hyp:height126}.}

\begin{lemma}\label{lem:sharp216}
Suppose $V$ gives an improvement at $t\ge1$
with parameters $d,C$ of
Definition~\ref{def:gain129}. For
every $X$ of finite size one has
\begin{equation}\label{eq:sharp216}
  \mathcal E(XV)\ge\mathcal E(X)+d\log t
                   -d\log(1+S(X))-2Cd-2 .
\end{equation}
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:log129}, with
$N=\mathbf1$, keep the term
$d\log(1+z)$ before the final
estimate by $dz$ and drop the
nonnegative term involving $R$.
Apply the result to the systems
$Y_i,p_i$ from
Theorem~\ref{thm:layers126} for $X$
at tolerance $\gamma>0$. All have
finite size, and averaging gives
\[
 \begin{aligned}
 \mathcal E(XV)
   &\ge\mathbb E\mathcal E(Y_iV)\\
   &\ge\mathcal E(X)-\gamma+d\log t
        -d\,\mathbb E\log(1+S(Y_i))-2Cd-2\\
   &\ge\mathcal E(X)-\gamma+d\log t
             -d\log(1+S(X))-2Cd-2 ,
 \end{aligned}
\]
by concavity of the logarithm and
\eqref{eq:layers126}. Let $\gamma$
decrease to zero.
\end{proof}

\begin{proposition}\label{prop:sharp216}
If also $S(V)\le Ct$ then at each
$Q>1$ one has
\begin{equation}\label{eq:low216}
 \liminf_{j\to\infty}
    \frac{\mathcal E(L_j(V,Q))}{j}
   \ \ge\ d\log t-
       d\log\left(1+\frac{Ct}{Q-1}\right)-2Cd-2 .
\end{equation}
Consequently if $d_0<d$ and
$Y_0$ satisfies \eqref{eq:run215}
with $d_0$ in place of $d$, then
for $t\ge2$
\begin{equation}\label{eq:gap216}
 \delta_{\mathcal E}(Y_0,V)
   \ \ge\ (d-d_0)\log t-d\log(1+2C)-2Cd-2 .
\end{equation}
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:sharp216} with
$X_j=\prod_{i=1}^j\psi_{Q^{-i}}V$,
including $X_0=\mathbf1$. Then
\[
 S(X_j)\le Ct\sum_{i=1}^j Q^{-i}\le Ct/(Q-1).
\]
The difference
of entropies in \eqref{eq:sharp216}
is
$\mathcal E(L_{j+1}(V,Q))-
\mathcal E(L_j(V,Q))$.
Sum the lower bounds and divide by
the number of terms. This proves
\eqref{eq:low216}. Take $Q=t$,
use $t/(t-1)\le2$ and apply
\eqref{eq:near215} on a subsequence
realizing the inferior limit for
$Y_0$.
\end{proof}

\begin{corollary}\label{cor:sharp216}
Suppose one has improvements for arbitrarily
large $t$ as in the second part of
Hypothesis~\ref{hyp:pair129} with
$d=2r$. The systems whose growth
functions along geometric progressions
are bounded above by those
of models satisfying \eqref{eq:van206}
at this same $r$ cannot be dense
for $\delta_{\mathcal E}$. This
includes systems satisfying the full
comparison \eqref{eq:lift215} with
models of Theorem~\ref{thm:layers214}.
In particular this family cannot
approximate every proper principal
kernel in the metric of
\eqref{eq:distance128}.
\end{corollary}
\begin{proof}
For fixed $Q\ge2$ and $j$ positions
use the shifts $i\log Q$,
$0\le i<j$, in Theorem~\ref{thm:growth206}.
Take $m=1+\lceil(1+\log Q)j\rceil$.
Then $\log D_*=(j-1)\log Q\le m$,
and $\log m=o(j)$. By \eqref{eq:ent206},
\[
 \limsup_{j\to\infty}\frac{\mathcal E_{\mathbf w}}{j}
 \le d_1\log Q,\qquad d_1=2r-2
\]
by \eqref{eq:expo187}. This also
bounds the entropy rate for the
systems in the assertion, since
their growth functions are bounded above
at every scale. For every such system $Y_0$ and each improvement $V$ at $t\ge2$,
\eqref{eq:gap216} with $d_0=2r-2$ gives
\[
 \delta_{\mathcal E}(Y_0,V)\ge
 2\log t-2r\log(1+2C)-4Cr-2.
\]
The right side tends to infinity independently of $Y_0$. The last assertion
follows from the density implication
at the end of Subsection~\ref{sec:runs215}.
\end{proof}

The same obstruction holds if, for each fixed $Q\ge2$,
one can make the comparison \eqref{eq:lift215} along an unbounded
set of lengths $j$ just for the constants of
Theorem~\ref{thm:growth206} with the shifts and $m$ above.
Keep one model satisfying \eqref{eq:van206} fixed for each system
and ratio. Indeed, the tail estimate of
\S\ref{sec:runs215} with $\nu_j=2P+1$ and $\tau=3/m$ gives
\[
 \mathcal E(L_j(Y_0,Q))\le
 1+\log(2P+1)+(3j/m)\log(1/\sigma),
\]
where $\sigma$ is the support rank of a fixed cyclic representative
of $Y_0$. Since $\log(2P+1)=d_1(j-1)\log Q+O_Q(\log j)$
for this model, the inferior limit in \eqref{eq:run215}
is at most $d_1\log Q$. This suffices for \eqref{eq:gap216}.
The constants of Theorem~\ref{thm:run202} alone give the exponent
$2r$, so that argument gives no gap.

The obstruction depends on the improvements and the size axioms.
It leaves open a logarithmic bound for general models by a
different method.

\subsection{A product bound from nested coefficient ideals}
\label{sec:sub217}

\sectionopening{In this subsection, we prove the subadditivity $\mathcal E(XY)\le\mathcal E(X)+\mathcal E(Y)$ of the entropy for the systems of Subsection~\ref{sec:layers126} (Theorem~\ref{thm:sub217}). The argument approximates each growth function through a finite chain of nested coefficient ideals and requires no size functions. It gives the geometric rates $e_Q$ of Corollary~\ref{cor:rate217}, and it allows us to restrict the growth estimates needed for the auxiliary systems in the comparison (Subsection~\ref{sec:dyadic218}).}

\begin{theorem}\label{thm:sub217}
For any two systems $X,Y$ one has
\[
                  \mathcal E(XY)
                   \le\mathcal E(X)+\mathcal E(Y).
\]
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:rows127} and
\eqref{eq:equiv127} we may replace
each by a cyclic system with an
idempotent generator. Write
$X=pK$, $R=\dim_F pF>0$ and
$A=(1-p)F$. For a principal right
ideal $C$ of $K$ write
\[
   c(C)=\dim_K C,\qquad
   a(C)=\dim_F pCF=\operatorname{exc}(CF,A),
\]
where $pCF$ denotes the generated
right ideal. If $C\subseteq C'$ then
\[
 0\le a(C')-a(C)\le c(C')-c(C),
\]
the first inequality by monotonicity and the second by
projection and equality of the two
dimension conventions on extended
ideals. By \eqref{eq:relation131}
\begin{equation}\label{eq:poly217}
             u h_X(u)=
                \min_C\frac{u a(C)+1-c(C)}R .
\end{equation}

\proofstep{A finite approximation}
Choose mesh points
$1=u_0<u_1<\cdots<u_m$.
At each point take a minimizing
ideal of the form
$\{x\in K:px\in J\}$, using
Proposition~\ref{prop:min125} with
a minimizing image ideal $J$.
These ideals are nested decreasingly
by the proposition, and at one we
can take $K$. Use also
$C_0=\{x\in K:px=0\}$, principal
by Lemma~\ref{lem:closed125} and
regularity. Order the resulting list
increasingly without repetitions as
\[
                 C_0\subsetneq C_1
                  \subsetneq\cdots\subsetneq C_l=K .
\]
In particular $a(C_0)=0$.
For $1\le i\le l$ define
\[
       a_i=a(C_i)-a(C_{i-1}),\qquad
       c_i=c(C_i)-c(C_{i-1}),\qquad
       \lambda_i=c_i/a_i .
\]

Here $a_i>0$ since each $C_i$ is the
full preimage of $p C_i F$ in the
indicated sense. Equal dimensions
would give equal nested image ideals
by faithfulness and then equal
preimages. Also $\lambda_i\ge1$.
For $1\le i<l$ optimality of $C_i$
at one of the mesh points $u$ gives
$\lambda_{i+1}\le u\le\lambda_i$
by comparison with its two neighbors.
Thus $\lambda_1\ge\lambda_2\ge\cdots\ge\lambda_l$.
Put $\pi_i=a_i/R$, so $\sum_i\pi_i=1$.
If we minimize in \eqref{eq:poly217}
only over the list and divide by $u$,
we obtain
\begin{equation}\label{eq:mesh217}
    h_X^*(u)=\sum_{i=1}^l
               \pi_i\min(1,\lambda_i/u).
\end{equation}
Indeed each increment included contributes
$a_i/R$, and one omitted contributes
$c_i/(uR)$, since $c(C_l)=1$.
Including the $i$-th increment contributes less than omitting it
exactly when $\lambda_i>u$,
and $\{i:\lambda_i>u\}$ is an initial segment of
$\{1,\ldots,l\}$ since the $\lambda_i$ are nonincreasing.

Take successive meshes with
$u_m\to\infty$ and maximum ratio of
successive mesh points tending to
one. Then $h_X^*(u)\to h_X(u)$ at
every fixed $u\ge1$ by equality at
the mesh points, monotonicity and
continuity of $h_X$. The latter
follows from concavity of $u h_X(u)$.
Moreover $h_X^*(u)\le1/(Ru)$ by
$C_0$. Thus dominated convergence
and integration of each summand give
\begin{equation}\label{eq:mean217}
     \mathcal E(X)=\lim_{\rm meshes}
                      \sum_i \pi_i\log\lambda_i .
\end{equation}
Here for $\lambda\ge1$,
\[
 \int_1^\infty \min(1,\lambda/u)\frac{du}u
 =\int_1^\lambda\frac{du}u+\lambda\int_\lambda^\infty\frac{du}{u^2}
 =1+\log\lambda.
\]

\proofstep{Forming a competitor in the product}
For $Y=qK$ with idempotent $q$
write $R',D_j,a_j',c_j',\lambda_j',\pi_j'$
for the corresponding data.
For principal ideals $C,D$ in the
respective rings write $C\boxtimes D$
for the principal ideal generated
by the product of their generating
idempotents in the two independent
copies. We use this notation both
over $K$ and over $F$. It is
well defined since replacing a
generator by another of the same
ideal gives mutual divisibility
on the right, which persists in
the product by commutation. The
dimension is the product of the two
dimensions by \eqref{eq:copies15}.

More generally, if $J$ is closed under decreasing either
index down to zero, write $c_0=c(C_0)$ and $c'_0=c(D_0)$ for the initial
dimensions. Then
\[
 \dim_K\left(\sum_{(i,j)\in J} C_i\boxtimes D_j\right)
 =\sum_{(i,j)\in J} c_i c'_j .
\]
The same formula holds over $F$ with the corresponding increments.

To prove it, split each of the two
flags by taking successive direct
complements, possible by regularity
as in Subsection~\ref{sec:exact125}. Projection
onto each summand along the others
is left multiplication by an idempotent.
These idempotents are pairwise
orthogonal in both orders within
each flag. The products in the two
copies remain orthogonal, so the
sum of their right ideals is direct.
Expanding the generators of the
flag members into sums of these
idempotents gives exactly the stated
pairs by closure under decreasing
indices. If a flag ends in a proper
principal ideal, first add a
complement to the whole ring and
ignore it in the dimension sum.

Let $w=\epsilon(p)\omega(q)$.
Then $XY=wK$ and the image of
$(C_i\boxtimes D_j)F$ under $w$
is precisely
\[
                       (pC_iF)\boxtimes(qD_jF).
\]
In fact if $c,d$ are the chosen
idempotents, the projected generator
is $\epsilon(pc)\omega(qd)$.
One can replace $pc,qd$ by
idempotent generators of their
respective ideals by the same
mutual divisibility argument.
Thus the dimension formula also
applies to the images, using the
increments $a_i,a_j'$ there.

Take all pairs with $i=0$ or $j=0$
and also those with $i,j>0$ and
$\lambda_i\lambda_j'\ge u$.
This set is closed under decreasing
indices. In the sum of the corresponding
coefficient ideals the indices at
zero contribute nothing to the image
dimension. For positive indices the
contribution to the normalized
quantity in \eqref{eq:poly217} is
$a_i a_j'/(RR')$ on included pairs
and $c_i c_j'/(u RR')$ on omitted
pairs, since the two coefficient
flags end in their full rings.
Using \eqref{eq:poly217} for $w$
now gives
\begin{equation}\label{eq:prod217}
   h_{XY}(u)\le
      \sum_{i,j\ge1}\pi_i\pi_j'
                    \min(1,\lambda_i\lambda_j'/u).
\end{equation}
Integrate and subtract one to obtain
$\mathcal E(XY)\le
\sum_i \pi_i\log\lambda_i+
\sum_j\pi_j'\log\lambda_j'$.
Let both meshes refine as in
\eqref{eq:mean217}. This proves the
theorem.
\end{proof}

\begin{corollary}\label{cor:rate217}
For each fixed $Q>1$ and $X$,
one has a limit given by
\[
     e_Q(X)=\lim_{j\to\infty}
       \frac{\mathcal E(L_j(X,Q))}{j}
       =\inf_{j\ge1}\frac{\mathcal E(L_j(X,Q))}{j}.
\]
It is invariant under $\psi_s$,
satisfies $|e_Q(X)-e_Q(Y)|\le
\delta_{\mathcal E}(X,Y)$ and
\[
       \max(e_Q(X),e_Q(Y))\le e_Q(XY)
                                       \le e_Q(X)+e_Q(Y).
\]
\end{corollary}
\begin{proof}
The identity $L_{j+k}=L_j\psi_{Q^j}L_k$
with $X,Q$ fixed gives subadditivity
in length by the theorem. With $L_0=\mathbf1$, fix
$k>0$ and write $j=mk+i$ with $0\le i<k$.
Thus
\[
 \mathcal E(L_j)\le m\mathcal E(L_k)+\max_{0\le i<k}\mathcal E(L_i).
\]
Divide by $j$ and take the upper
limit, then the infimum over $k$.
This gives the assertion since the
lower limit is at least this infimum.
Apply \eqref{eq:near215}, the scaling
identity, product monotonicity and
Theorem~\ref{thm:sub217} to
$L_j(XY,Q)=L_j(X,Q)L_j(Y,Q)$
for the other claims.
\end{proof}

In particular, if $r=1$, all the
systems with the upper comparison
of Corollary~\ref{cor:sharp216}
have $e_Q=0$ for every $Q\ge2$.
So does the closure for
$\delta_{\mathcal E}$ of all finite
products of their shifts. Even this
larger class cannot supply the
required density in the presence
of the indicated improvements.

\subsection{A dyadic choice of the comparison system}
\label{sec:dyadic218}

\sectionopening{In this subsection, we show that the auxiliary system in \eqref{eq:pair129} can be chosen so that its towers are subproducts of slightly longer dyadic towers $U_j$ of the initial systems (Lemma~\ref{lem:absorb218}). This matters because, unlike a general entropy upper bound, the single-tower estimate \eqref{eq:single122} concerns special lists with repetitions. Theorem~\ref{thm:dyadic218} deduces the conclusions of Theorem~\ref{thm:abs130} and Corollary~\ref{cor:finite130} from estimates along these towers, and Corollary~\ref{cor:dyadic218} reduces them, by Theorem~\ref{thm:sub217}, to separate estimates for the comparison system and the improvement.}

For a system $X$ write
\[
              U_j(X)=\prod_{r=0}^{j-1}
                             (\psi_{4^{-r}}X)^{2^r}.
\]
As usual $U_0=\mathbf1$. Say that
$X$ divides $Y$ if $Y=XZ$ for some
system $Z$.
\begin{lemma}\label{lem:absorb218}
For $b,k\ge1$ integral set
$O=\prod_{i=1}^k\psi_{4^{-bi}}X$.
For every $j\ge1$, $U_j(O)$ divides
$U_{j+bk}(X)$. In particular, for every $A$,
\[
 \liminf_{j\to\infty}\frac{\mathcal E(U_j(X))}{j}\le A
 \ \Longrightarrow\
 \liminf_{j\to\infty}\frac{\mathcal E(U_j(O))}{j}\le A .
\]
\end{lemma}
\begin{proof}
At scale $4^{-s}$ the formal
multiplicity on the left is
\[
       \sum_{\substack{1\le i\le k\\0\le s-bi<j}}
                     2^{s-bi}
             \le 2^s\sum_{i=1}^{\infty}2^{-bi}
             = \frac{2^s}{2^b-1}\le 2^s .
\]
Only $0\le s<j+bk$ occur. This gives
divisibility even when distinct scales
act by the same map. For the last
assertion use product monotonicity
and subtract the fixed $bk$ from the
indices on the good subsequence.
\end{proof}

\begin{theorem}\label{thm:dyadic218}
Assume the systems of
Subsection~\ref{sec:layers126}, the scaling
\eqref{eq:flow122} and
Hypothesis~\ref{hyp:height126}.
Let $A,d\ge0$, $B,C\ge1$ be fixed.
Suppose for every $N$ there are
$t\ge2$, a system $V$ giving an
improvement at $t$ with parameters $d,C$,
and a system $X$ such that
\begin{align}
       S(X)&\le Bt,\qquad
       \mathcal E(MVN)\le\mathcal E(MX)+B
                            &&\text{for every }M,\label{eq:proxy218}\\
       \liminf_{j\to\infty}
            \frac{\mathcal E(U_j(X))}{j}&\le A .
                                             \label{eq:dyad218}
\end{align}
For this $X$ require also
\eqref{eq:run215} just at the least
power of four $a\ge Bt$.
Then Theorem~\ref{thm:abs130} holds
with $S(O)\le2$ and uniform constants
depending only on $B,C,d,\epsilon$,
with $O$ always satisfying
\eqref{eq:single122} at the same $A$.
Hence the conclusions of
Corollary~\ref{cor:finite130} follow
under its remaining hypotheses on
the realizing sets, small sets, counting,
continuity and, where applicable,
the ring, copy and specialization
conditions.
\end{theorem}
\begin{proof}
Write $a=4^b$ with $b\ge1$. Use
the summation argument of
Proposition~\ref{prop:up215} on
this $X,a$ with $\epsilon=1$. For
some $k\ge1$ we get
$O=\prod_{i=1}^k\psi_{4^{-bi}}X$
of size $\le2$ with
\[
 \mathcal E(OVN)\le\mathcal E(OX)+B
    \le\mathcal E(O)+d\log t+D,
       \qquad D=1+B+d\log(4B),
\]
since $a<4Bt$. We also have
\eqref{eq:single122} for this $O$
by Lemma~\ref{lem:absorb218}.
Use as $\mathcal T$ for
Hypothesis~\ref{hyp:abs123} the
collection of all such $O$.
These are the hypotheses used in the
proof of Theorem~\ref{thm:abs130}
after its initial application of
Proposition~\ref{prop:pair129}.
Indeed that proof needs only
the improvement of $V$, the last entropy
inequality and the bound on $S(O)$.
In the notation there take
$A_*=D+2d+2Cd+3$, using $2$ as
the size bound. The same averaging,
with the same choice of $O$ for
every factor of $N$, gives
\eqref{eq:abs130}. Finally
Theorem~\ref{thm:rows123} uses
\eqref{eq:single122} only on the
collection just specified. Apply
it and Corollary~\ref{cor:model120}
as in Corollary~\ref{cor:finite130}.
\end{proof}

\begin{corollary}\label{cor:dyadic218}
Retain Hypothesis~\ref{hyp:height126} and assume
\eqref{eq:run215} on a dense family
as in Proposition~\ref{prop:up215}.
Suppose there are fixed
$A_0,A_1\ge0$, $C\ge1$ such that
\begin{enumerate}
\item for every $N$ there is some $Y$
of finite size with
$\mathcal E(MN)\le\mathcal E(MY)+1$
for every $M$, and
$\limsup_j\mathcal E(U_j(Y))/j\le A_0$,
\item there are systems $V$ giving
improvements with parameters $d,C$
at arbitrarily
large $t$, with $S(V)\le Ct$ and
$\liminf_j\mathcal E(U_j(V))/j\le A_1$.
\end{enumerate}
Then Theorem~\ref{thm:dyadic218}
applies with $A=A_0+A_1$, $B=C+1$.
\end{corollary}
\begin{proof}
Choose $Y$ before choosing an
improvement $V$ at $t\ge\max(2,S(Y))$. Put $X=YV$.
Then \eqref{eq:proxy218} follows
from \eqref{eq:size122} and the
comparison at $MV$. The geometric
estimate for $X$ follows by density.
As $U_j(X)=U_j(Y)U_j(V)$, apply
Theorem~\ref{thm:sub217} on a good
subsequence for $V$ to obtain
\eqref{eq:dyad218}. The superior limit for $Y$
ensures control on this same
subsequence. Separate inferior limits
would give no such assurance.
\end{proof}

The first family in this corollary
need only give a one-sided comparison.
Nevertheless Corollary~\ref{cor:sharp216}
still obstructs using solely the
vanishing class at $d=2r$. Indeed,
at each of the $j$ positions in $L_j(N,Q)$, scale back
by $Q^{-i}$, apply the comparison in the first item with the rescaled remaining product as $M$,
and scale forward again. Thus for $Q>1$,
\[
 \mathcal E(L_j(N,Q))\le\mathcal E(L_j(Y,Q))+j,
 \qquad e_Q(N)\le e_Q(Y)+1 .
\]
Taking $N=V$ and $Q=t$ in \eqref{eq:low216} and using
$e_t(Y)\le(2r-2)\log t$ would give
$2\log t\le 2r\log(1+2C)+4Cr+3$
for arbitrarily large $t$.
The weaker closure requirements in
Theorem~\ref{thm:dyadic218} therefore
still leave a substantive growth
problem.

\paragraph{One tower for the approximant and the improving system.}
There is a way to use only an inferior limit when the improvements
are powers of dilates of a fixed system. Work in the common model
following Corollary~\ref{cor:finite130}, with the scaling and height
hypotheses of Theorem~\ref{thm:dyadic218}. Take the far data of
order $r-1$, mirror and tame data of
\cite[Proposition~51.602(f)]{LiuGrand}, with the same tame data
as in \cite[Proposition~51.564]{LiuGrand}. Use the setting of
\cite[Definition~51.557]{LiuGrand} and write $S$ for its sights.
Identify the flows on systems with the action $\psi$ in multiplicative
parameters. Put $d=2r$.

Applying \cite[Proposition~51.602(f)]{LiuGrand} gives a fixed
$Z=\mathrm{sys}(A)$ with $A$ tame. Indeed the setting supplies
the unit system and stable structure, its edge cube has volume one,
and tracking along the Fr\'echet filter implies tracking along the
specified nonprincipal ultrafilter. Take $S'=S$ in that proposition.
Thus for some $C\ge1$ and each $t\ge2$ there are $\lambda>0$
and an integer $p\ge0$ with
\[
 V=(\psi_\lambda Z)^p,\qquad S(V)\le Ct,
\]
giving the improvement of Definition~\ref{def:gain129} by the
normalization of the hull above. The system $Z$ is fixed before
$t$ is chosen.

It now suffices to prove, for some common $A_0\ge0$ and every
proper tame subobject $D$ of one copy, the estimate
\[
 \liminf_{l\to\infty}
 \frac{\mathcal E(U_l(YZ))}{l}\le A_0,\qquad Y=\mathrm{sys}(D).
\]
In particular the test requires neither arbitrary powers of $Z$
nor a choice of $D$ depending on the tower depth. To see this,
fix $N$. Applying \cite[Lemma~51.565(a)]{LiuGrand} with the
approximant chosen in its proof from the dense tame class gives
Hypothesis~\ref{hyp:dense128} for these $Y$. Indeed take the
distance less than the rank of the complementary ideal as well
as the prescribed tolerance. Corollary~\ref{cor:dense128}
gives one such $Y$ of finite size satisfying \eqref{eq:approx128}
with error one. Choose $t\ge\max(2,S(Y))$ and take $V$ as above.
Then $X=YV$ satisfies \eqref{eq:proxy218} with $B=C+1$ by
applying the approximation at $MV$. Applying
\cite[Proposition~51.564]{LiuGrand} to $X$ at each fixed $Q\ge2$
and letting the error decrease to zero gives \eqref{eq:run215}.

Choose $b\ge0$ integral with $2^b\ge p$. For $l>b$ set $j=l-b$.
At level $i+b$ of $U_l(Z)$ there are $2^{i+b}$ factors of
scale $4^{-i-b}$. Consequently $U_j(V)$ divides
$\psi_{\lambda 4^b}U_l(Z)$, since it needs only $p2^i$ factors
at scale $\lambda4^{-i}$ for $0\le i<j$. Also $U_j(Y)$ divides
$U_l(Y)$. By Theorem~\ref{thm:sub217}, invariance of entropy
under scaling and monotonicity under products,
\[
 \mathcal E(U_j(X))
 \le \mathcal E(U_l(Y))+\mathcal E(U_l(Z))
 \le 2\mathcal E(U_l(YZ)).
\]
Along a sequence realizing the displayed inferior limit for $YZ$,
$l/j\to1$ since $b$ is fixed for this $N$. This proves
\eqref{eq:dyad218} with $A=2A_0$, independently of $p,\lambda,t,N$.
Theorem~\ref{thm:dyadic218} now applies. For example, it suffices
to verify the hypotheses of Corollary~\ref{cor:tower134} for
$O=YZ$ with the common exponents in \eqref{eq:exponent131}.

\paragraph{The single subobject to be counted.}
Take specifically the tame class constructed in the proof of
\cite[Proposition~51.564, following Lemma~51.616]{LiuGrand}.
It consists of the short and bounded subobjects of
\cite[Proposition~51.615 and Lemma~51.616]{LiuGrand}.
We show that the preceding test on $YZ$ is a test on a
\emph{single} proper member of this class in one coordinate.

Place $D$ and $A$ in disjoint positions, denoting the copies by
$D'$ and $A'$. The class is stable under these changes of position.
Their sum $J=D'+A'$ belongs to the same class. Indeed their direct
sum is the intersection of the two coordinate preimages, and
addition is a constant matrix. In particular $J$ is bounded at
every composite and finite on both legs, since a far height and
its mirror give two of the composites. More explicitly, if the
two copies have widening constants $b_1,b_2$ for a given far
height of divergent excess and a given mirror, the intersection
and image estimates of \cite[Lemma~51.616]{LiuGrand} give
$(b_1+b_2)R^n$ and $b_1+b_2$ as the respective height bounds
for $J$ at every width $R>0$.

To check the system represented by $J$, write $D'=eF$, $A'=fF$
using the copied idempotents in the principal ideal model of
\S\ref{sec:near128} with the same independent positions. They
commute. Put $g=(1-e)(1-f)$. Then
\[
 J=(1-g)F,\qquad
 \dim_F(gF)=(1-\dim_F D')(1-\dim_F A')>0 .
\]
Indeed $ge=gf=0$ and $1-g=e+f-ef$, and the rank formula follows
by independence. Thus $J$ is proper. The two cyclic systems have
product generated by $g$, so in these coordinates $X_J=gK$
represents the product. A change of defining idempotent preserves
\eqref{eq:equiv127}. This equivalence also passes through each
$\psi_t$, since one can write any test factor as $\psi_t M$
and use \eqref{eq:flow122}. Replacing factors one at a time now gives
\[
           \mathcal E(U_l(YZ))=\mathcal E(U_l(X_J))
                       \qquad(l\ge1).
\]
The height estimates above were made on $J$ itself. They do not
rely on invariance of height under \eqref{eq:equiv127}.

In particular one can check \eqref{eq:height134} without
changing cyclic representatives. Use the two placements given
by a far height and its mirror, with $H_D$ the corresponding
height, preserving ranks and independent copies and intertwining
the dilations with the height scaling. We spell out why the height laws used in
\cite[Lemma~38.26, proof]{LiuGrand} apply here. On each placement
use the bundle height (negative degree at zero twist).
For independent bounded one-coordinate subobjects $P,Q$,
their tensor product identifies with $P\cap Q$ after reindexing
the singleton coordinates. The independent tensor degree formula
at zero twist therefore gives
\[
 H_D(P\cap Q)=r(Q)H_D(P)+r(P)H_D(Q).
\]
For submodularity, apply the kernel and image height inequality
to the difference map on $P\oplus Q$. Its image is $P+Q$.
Its kernel projects onto $P\cap Q$ by the first projection,
which cannot increase height. Thus
\[
 H_D(P\cap Q)+H_D(P+Q)\le H_D(P\oplus Q)=H_D(P)+H_D(Q).
\]
These arguments use the bundle laws on the two placements separately.

Take $\rho=1-\dim_F J$ and let $H_0$ be the
larger of the two heights of $J$, finite by boundedness above.
For the rescaled tower use the actual kernels $\psi_t J$ in
independent positions, where the action on kernels is understood
through the given flows. They have corank $\rho$ and height
at most $tH_0$ on either placement. At each join the preceding
sum $P$ and the next kernel $Q$ are bounded and independent,
so substitution of the intersection formula into the last
inequality gives \eqref{eq:join134}. Coranks multiply by the
same idempotent calculation as for $J$. Consequently, with
$m=2^j$, $R=\rho^{m-1}$, both joined heights are at most
$RH_0m(m-1)/(2\rho)$ by the calculation after
\eqref{eq:join134}. This proves \eqref{eq:height134} for all
sufficiently large $j$ with these placements.

Thus one needs the repeated-tower bound only on these short,
bounded $J$. The entropy assertion in
\cite[Proposition~51.615(3)]{LiuGrand} concerns unrepeated runs.
Applying Corollary~\ref{cor:tower134} still requires the quantitative
counting and reduction hypotheses there for the chosen class.
For a comparison that only requires joint realizations one
position at a time, see Proposition~\ref{prop:transfer15}.

\subsection{The limits of nonuniform growth estimates}
\label{sec:example219}

\sectionopening{In this subsection, we test the numerical assumptions used in Subsections~\ref{sec:runs215}--\ref{sec:dyadic218} by constructing two commutative monoids with size and scaling (Proposition~\ref{prop:example219}). In them all these assumptions hold, together with either of two growth conditions, but the conclusion of Proposition~\ref{prop:small123} fails. These are examples for the inequalities, with no claim that they arise from the coefficient rings.}

\begin{proposition}\label{prop:example219}
Fix $d\ge0$. The numerical properties
of Subsection~\ref{sec:tower122} preceding
Hypothesis~\ref{hyp:log122}, the
inequalities \eqref{eq:tang121},
\eqref{eq:gain121} and \eqref{eq:ruz124}
for growth functions,
entropy subadditivity, \eqref{eq:run215}
on all systems, both properties of
Hypothesis~\ref{hyp:pair129} and
even Hypothesis~\ref{hyp:abs123}
do not imply the conclusion of
Proposition~\ref{prop:small123}.
This failure persists under either
one of the following additional
conditions.
\begin{enumerate}
\item For any prescribed $0<\beta\le1$
the entropy on the lists of
\eqref{eq:grows122} is
$O_O((1+\log D)^{1+\beta})$.
\item The same entropy is at most
$E_O\log D+b_O$ with finite $E_O,b_O$
for every individual system $O$.
\end{enumerate}
\end{proposition}
\begin{proof}
\proofstep{The monoids}
A system $X$ consists of two finite
multisets. The first consists of
bounded real intervals of positive
length, the second of pairs $(i,w)$
with $i$ a positive integer and
$w>0$. Multiplication concatenates
the multisets. Scaling by $s>0$
translates each interval by $\log s$
and replaces $w$ by $sw$.
Write $J_X$ for the union of the
intervals, $|J_X|$ for its length,
and $n_i(X)$ for the number of
pairs with first coordinate $i$.
For all $T>0$ set
\[
   \theta_T(X)=S(X)=
          \sum_{I\ {\rm in}\ X}\int_I e^x\,dx
             +\sum_{(i,w)\ {\rm in}\ X} w .
\]
Both sums here include multiplicity.
This size is additive, scales by $s$
and vanishes only on the identity,
so has the required properties.

For increasing concave functions
$f_i:[0,\infty)\to[0,\infty)$ with
$f_i(0)=0$ and $f_i(x)=o(x)$ at
infinity, put
\[
   F(X)=d|J_X|+\sum_i f_i(n_i(X)),
        \qquad h_X(u)=\min(1,e^{F(X)}/u).
\]
Then
\[
 \mathcal E(X)+1=\int_1^{e^{F(X)}}\frac{du}u+
 e^{F(X)}\int_{e^{F(X)}}^\infty\frac{du}{u^2}=F(X)+1.
\]
The growth functions
$h_X$ have the required monotonicity and concavity
properties and are invariant under
scaling. The entropy is subadditive
since each concave summand is
subadditive. Indeed, at positive
$a+b$ use concavity between zero
and $a+b$ at each of $a,b$ and
add. Product monotonicity is immediate.

In \eqref{eq:tang121} take slope one
when $u\le e^{F(X)}$, zero otherwise.
In the first case the growth function
of the product is one, and in the
second it dominates the other growth
function, proving
\eqref{eq:gain121}. The premise of
\eqref{eq:power121} even forces
$u\le e^{F(X)}/2$.

For \eqref{eq:ruz124} observe that
\[
            F(NM)+F(P)\le F(NP)+F(PM).
\]
For unions this follows by counting
the two indicator functions at each
point. For each $f_i$ it follows by
decreasing increments, since the
increment from $P$ to $NP$ is
at least that from $PM$ to $NPM$,
which in turn dominates the
difference from $PM$ to $NM$.
Consequently
$h_{NM}(au)h_P(p)\le
(e^{F(PM)}/u)(e^{F(NP)}/(ap))$.
If either factor on the right is
at least one, \eqref{eq:ruz124} follows
from the bound one on each growth
function. Otherwise the product on the
right is at most the sum of the two
corresponding growth functions. Use $v+w\le1+vw$ for
$v,w\in[0,1]$ on the left.

\proofstep{Geometric progressions}
For a fixed system write $L$ for
the length of a bounded interval
containing $J_X$, taking zero for
an empty union. For $L_j(X,Q)$ the
union has length at most
$L+(j-1)\log Q$ when $j\ge1$.
Each count is multiplied by $j$, so
\[
 \mathcal E(L_j(X,Q))\le d(L+(j-1)\log Q)+\sum_i f_i(jn_i(X))
 =d(L+(j-1)\log Q)+o(j)
\]
by finite support in $i$. This proves \eqref{eq:run215}. The telescoping
proof of \eqref{eq:increment215}
then gives \eqref{eq:up129} for the
class of all systems.

\proofstep{An improvement}
Take $V$ to be the single interval
$[0,\log t]$ for $t\ge2$. It has
size $t-1$ and gives an improvement
with $C=1$. To see this, first note
\begin{equation}\label{eq:mass219}
        |J_X\cap[0,\infty)|\le\log(1+S(X)).
\end{equation}
Indeed, with $J=J_X\cap[0,\infty)$ and $l=|J|$,
\[
 S(X)\ge\int_J e^x\,dx\ge\int_0^l e^x\,dx=e^l-1
\]
by exchanging the part above $l$ for the missing part of $[0,l]$. Thus
if $T\ge1+S(X)$ we have
$F(XV)\ge F(X)+d\log(t/T)$.
For $h_X(p)=1$ this gives
$h_{XV}(p(t/T)^d)=1$, as required.

In fact \eqref{eq:abs123} holds with
$K_\epsilon=2^d$ and $D_0=2$.
Replace $J_N$ by its part in
$(-\infty,0]$, represented by
intervals with disjoint interiors
and omitting parts of zero length.
Keep the same counts $n_i(N)$,
choosing positive weights with
total at most one. The resulting
system $O$ has size at most two.
By \eqref{eq:mass219},
\[
   F(NY)-F(OY)\le d\log(1+S(N))
                 \le \log(2^d B_0^d)
\]
for all $Y$ if $B_0\ge1$ and
$2^d S(N)\le B_0$.
This proves even the comparison
of the growth functions without an additive
error.

\proofstep{The two growth conditions}
For the two growth conditions take,
respectively,
\begin{align*}
 {\rm (i)}\quad & f_i(x)=(1+\log(1+x))^{1+\beta}-1,\\
 {\rm (ii)}\quad & f_i(x)=i\log(1+x).
\end{align*}
The first has second derivative
\[
 (1+\beta)\frac{(1+\log(1+x))^{\beta-1}}{(1+x)^2}
                 (\beta-1-\log(1+x))\le0 .
\]
Both choices have all the required
properties. On a list of at most $D$
scales in $[1/D,D]$, the interval
contribution is at most
$d(L+2\log D)$ and each count at
most $Dn_i(X)$. Substitution gives
the two stated bounds.

\proofstep{Failure of uniformity}
It remains to prove failure of
\eqref{eq:small123} with
\eqref{eq:rich122}. Take $\delta=1/4$
and $s_0=1$, and allow arbitrary
$s>0$. Suppose the conclusion holds,
with constants $T,C',e$.
For every $N$ of size at most one,
the system $V_1$ at level one in
that conclusion satisfies
\[
       F(V_1)\ge\log\mu-e\log2+\log(1-\delta/2),
 \qquad F(NP)\le\log\mu+\log(C'\delta).
\]
This holds also when $V_1$ is the
identity. Thus for every such $N$ the common bound
\[
 F(NP)-F(V_1)\le\log(C'\delta)+e\log2-\log(1-\delta/2)
\]
holds.

But $P$ contains $V_1^2$ as a
factor. If $N$ contains $n$ pairs
of index $i$ of total weight one,
then with $m=n_i(V_1)$ we obtain
\begin{equation}\label{eq:fail219}
       F(NP)-F(V_1)\ge f_i(n+2m)-f_i(m).
\end{equation}

For (ii) take $n=1$ and let $i$
increase. The right side of \eqref{eq:fail219} is then
\[
 i\log\frac{2+2m}{1+m}=i\log2 .
\]
For (i) fix $i$ and let
$n$ increase. For $0\le m\le\sqrt n$
the right side is at least
$f_i(n)-f_i(\sqrt n)$, which tends
to infinity since after division
by $(\log n)^{1+\beta}$ it tends
to $1-2^{-1-\beta}$. For
$m>\sqrt n$ use
$\log(1+2m)-\log(1+m)\ge\log(3/2)$
when $m\ge1$. The mean value theorem
gives
\[
 f_i(2m)-f_i(m)\ge
      (1+\beta)(1+\log(1+m))^\beta\log(3/2).
\]
This too tends to infinity uniformly
in the indicated range. Both cases
contradict the common bound.
\end{proof}
For the index pairs alone the
inequality \eqref{eq:fail219} uses
only the two copies at level one.
Thus changing the estimates at very
late levels cannot by itself cure
the loss of uniformity in these
examples. For each individual system
the entropy of its tower divided by
the number $2^j-1$ of positions
still tends to zero. Indeed the
length of the union of intervals
is $O_X(1+j)$ and every nonzero
count has been multiplied by $2^j-1$,
to which the sublinear functions
$f_i$ apply. In case (ii) the
entropy divided by $j$ even has a
finite upper limit for each system
separately.

\subsection{Transferring a tower estimate one factor at a time}
\label{sec:transfer15}

\sectionopening{In this subsection, we return to the principal ideals of \S\ref{sec:near128}.
Proposition~\ref{prop:fieldselect15} concerns external ideals
in one field model. The estimate needed for the single kernel
$J$ of \S\ref{sec:dyadic218} concerns the entropy of a repeated
product. If the corresponding entropy estimate is available for
approximating systems, we can compare the factors before forming
their product. Proposition~\ref{prop:transfer15} bounds the errors
in the two directions separately.}

\begin{proposition}[Directed errors in a product]\label{prop:transfer15}
Let $A_i,B_i$ be proper principal ideals of the same ranked
extension $K\subseteq F$ as in Proposition~\ref{prop:cont128},
for $1\le i\le k$. Put
\[
 \rho_i=1-dA_i,\quad x_i=\partial(A_i,B_i),\quad
 y_i=\partial(B_i,A_i),\qquad d=\dim_F .
\]
Here $\partial$ denotes directed excess. With
$\varphi(t)=-t\log t$ and $\varphi(0)=0$, one has
\[
 \mathcal E\Big(\prod_i X_{A_i}\Big)
 \le \mathcal E\Big(\prod_i X_{B_i}\Big)
 +\sum_i\frac{(1+\log(1/\rho_i))x_i+\varphi(y_i)}{\rho_i}.
\]
\end{proposition}
\begin{proof}
Fix one pair $A,B$, omit its index and put $C=A\cap B$.
Use $D_M$ of \S\ref{sec:near128} with any remaining product
$M$, including the unit. Since $dA-dC=x$ and $dB-dC=y$,
the two opposite bounds in \eqref{eq:mod128} give
\[
 D_M(A)-D_M(B)
 \le\varphi(1-x)+\varphi(y)\le x+\varphi(y).
\]
The second inequality follows from $-t\log t\le1-t$.
Write $b=\mathcal E(X_BM)-\mathcal E(M)$.
As $1-dB=\rho+x-y$, we obtain
\[
 \rho\big(\mathcal E(X_AM)-\mathcal E(X_BM)\big)
 \le x+\varphi(y)+(x-y)b .
\]
By \eqref{eq:add128}, $b\ge0$. If $x>y$, the same bound gives
$b\le\log(1/(\rho+x-y))\le\log(1/\rho)$. If $x\le y$, the
last term is nonpositive. Divide by $\rho$ and replace one
factor at a time. The estimate is uniform in the remaining
product, so the sum telescopes.
\end{proof}

For example, take the $k=m-1$ scaled copies of $J$ in the
configuration of \S\ref{sec:thresh131}, $m=2^j$, so every
$\rho_i=\rho>0$ is fixed for this $J$. Along an unbounded set
of indices suppose that
\[
 \sum_i x_i=o(j),\qquad Y_j=\sum_i y_i=o(1).
\]
Then the comparison contributes $o(j)$. Indeed concavity gives
$\sum_i\varphi(y_i)\le Y_j\log(k/Y_j)$ when $Y_j>0$,
and this is $o(j)$ since $\log k\le j\log2$ and
$Y_j\log(1/Y_j)\to0$. If $Y_j=0$ then $\sum_i\varphi(y_i)=0$. Thus inner approximations $B_i\subseteq A_i$ with
$x_i=O_J(1/m)$ suffice, as do two-sided distances
$O_J(m^{-10})$. There is no division by $\rho^{m-1}$.

In particular suppose on these same indices the approximating
product is equivalent in the sense of \eqref{eq:equiv127}
to $X_{B^{(j)}}$ and admits \eqref{eq:small131} for that
kernel with $\log\nu_j\le A_0j+o(j)$ and
$\varepsilon_j\log(1/(1-dB^{(j)}))=o(j)$.
By Corollary~\ref{cor:relation131} and scale invariance,
$\liminf_j\mathcal E(U_j(X_J))/j\le A_0$.
Only $A_0$ needs to be uniform in $J$. Where the flow preserves
rank and inclusion, a single approximation to $J$ at each $j$
can be used at all the scales by transporting it along a
rank-preserving lattice action. The assertion still requires
the approximating product estimate at that index. Density
alone gives no control of its starting index, and matching
the separate ranks of two factors does not bound $x_i,y_i$
without a joint realization of the pair.

\begin{proposition}[Two coefficient tests at each depth]\label{prop:twotests15}
In the preceding application put $m=2^j$. Suppose the
approximating product is equivalent to $X_{B^{(j)}}$, with
$R_j=1-dB^{(j)}>0$ and $\log(1/R_j)=O_J(m)$. On the
same unbounded set of indices take a point $y=y_j$ as in
Theorem~\ref{thm:entropy195} at the $m-1$ scales of
\S\ref{sec:thresh131}. Denote its joined kernel by $A_y$,
its corank by $R_y$ and its parameter there by $L_y$.
For $s=j,m$ put $u_s=L_y s^5$. There are constants
$C_s\in\mathcal K$ with
\[
 \frac{\partial(C_s,A_y)+(1-r(C_s))/u_s}{R_y}\le 4/s.
\]
Suppose for one such choice at each scale there is a principal
ideal $D_s\subseteq K$ with
\[
 \frac{\operatorname{exc}(D_sF,B^{(j)})+(1-\dim_K D_s)/u_s}{R_j}
 \le C_J\left(
 \frac{\partial(C_s,A_y)+(1-r(C_s))/u_s}{R_y}+\frac1s\right),
\]
where $C_J$ is independent of $j$. Then
\[
 \mathcal E(X_{B^{(j)}})\le\log L_y+5\log j+O_J(1).
\]
\end{proposition}
\begin{proof}
Take $\sigma=1/s$ in \eqref{eq:h195}. The normalized infimum
in \eqref{eq:field195} is at most $3/s$, so an approximation
within $1/s$ suffices. By Lemma~\ref{lem:relation131} the module
function $h=h_{X_{B^{(j)}}}$ satisfies $h(u_s)\le5C_J/s$.
It is decreasing and bounded by $\min(1,1/(R_j u))$, using
the full and zero ideals. Put $v=\max(u_m,1/R_j)$. Integrating
over the intervals with successive endpoints
$1,u_j,u_m,v,\infty$ gives
\[
 \mathcal E(X_{B^{(j)}})+1
 \le \log u_j+\frac{5C_J}{j}\log\frac{u_m}{u_j}
       +\frac{5C_J}{m}\log\frac{v}{u_m}+\frac1{R_jv}.
\]
Here $\log(u_m/u_j)\le5j\log2$ and
$\log(v/u_m)\le\log(1/R_j)$. This proves the assertion.
\end{proof}

In particular, let $d'_j,K_j,W_{0,j},C_{y_j},\rho_{y_j}$
be the parameters of Theorem~\ref{thm:entropy195} for these
points. If for some fixed $\alpha\ge0$ we have
\[
 d'_j K_j^2 W_{0,j}^2 C_{y_j}\rho_{y_j}^{-4}
 \le m^{\alpha+o(1)},
\]
then $L_{y_j}\le m^{5+\alpha+o(1)}$ by
$\sum_i t_i=m(m-1)/2$. The two tests and the directed error
conditions following Proposition~\ref{prop:transfer15} give
\[
 \liminf_j \frac{\mathcal E(U_j(X_J))}{j}
                    \le(5+\alpha)\log2 .
\]
The exponent must be common to the kernels $J$, whereas
$C_J$ and the constants in the corank bound may vary.
The latter bound is automatic for a product of $m-1$ independent
kernels whose coranks are bounded below by a positive constant
depending on $J$.

This reduces the comparison to two individual constants.
It does not identify $\mathcal K$ with the ideals over $K$.
For example, when $R_j=R_y$ it suffices to carry $A_y$ and
the two constants into a common rank lattice with $B^{(j)}$
and the extended ideals $D_sF$, preserving their pairwise
excesses on each side, with
\[
 \partial(D_sF,C_s)+\partial(A_y,B^{(j)})\le R_j/s,
 \qquad 1-\dim_K D_s\le1-r(C_s)+u_s R_j/s.
\]
Indeed the directed triangle inequality gives the required
comparison with $C_J=2$. The density in
\cite[Proposition~51.615(1)]{LiuGrand} gives no bound on
the parameters of the approximant as the tolerance decreases.
The entropy clause there concerns the runs of
\cite[Proposition~51.564]{LiuGrand}, with one factor at each
scale. Neither statement supplies these two comparisons for
the repeated product.

\begin{lemma}[Coefficient ideals in the field model]\label{lem:graphlift15}
Fix a list of scales in \S\ref{sec:ultra188}. Let $F_0$ be
the ring of sequences of $N$ by $N$ matrices over
$\overline{\Q}$ modulo sequences whose normalized ranks tend
to zero along $\mathcal U_0$, with $N=N(T_0)$ as there.
Let $K_0\subseteq F_0$ consist of classes admitting representatives
$P$ with
\[
 \lim_{\mathcal U_0}
 \frac{h_{\rm abs}(\operatorname{graph}P)}{NT_0}=0 .
\]
Then $K_0$ is a unital regular subring. The subspaces of
$\mathcal K$ are exactly the images of its idempotents.
In particular, let $B_0$ be the right ideal of $F_0$ given
by projection onto $A(0)$ of \eqref{eq:field195}. Then
\[
 h_y(u)=\frac1R\inf_{D\subseteq K_0}
 \left(\operatorname{exc}(DF_0,B_0)
             +\frac{1-\dim_{K_0}D}{u}\right),
\]
where $D$ ranges over principal right ideals and dimensions
are measured by normalized matrix rank.
\end{lemma}
\begin{proof}
Rank subadditivity and the rank bound for a product make the
null sequences a two-sided ideal. The image of a class is
well defined in $\mathcal L_0$, since each directed excess
between two images is at most the rank of the difference.
At finite width every matrix has an inner inverse by choosing
complements to its kernel and image. Hence $F_0$ is regular.

Call a family $W=W(T_0)$ of subspaces of a fixed number of copies of the
ambient space negligible in height if
\[
 \lim_{\mathcal U_0}\frac{h_{\rm abs}(W)}{NT_0}=0 .
\]
This property passes to direct sums,
sums, intersections and coordinate projections by
Proposition~\ref{prop:det142} and the projection argument
before \eqref{eq:hrel145}. It also passes to images and
preimages by fixed rational matrices on the copy indices.
Indeed their graphs consist of $N$ copies of a fixed graph
up to coordinate permutation, hence contribute $O(N)$ in height.
Intersect with the restriction on the appropriate coordinates
and project. These operations apply to graphs of sums and
compositions of operators by introducing their intermediate
variables. This proves the subring assertion, including the
identity and additive inverses.

For a representative $P$ as in the statement, its kernel
and image are negligible in height. Choose coordinate
complements $U$ to the kernel and $V$ to the image at each
width, by extending bases with standard basis vectors. These
complements have height zero even though the selected indices
may vary. Restrict the graph to arguments in $U$, interchange
the two coordinates and add $V\oplus0$. This gives the graph
of the inverse on the image extended by zero on $V$. It is
negligible in height and represents an inner inverse in $K_0$.

Conversely take $C\in\mathcal K$ with representatives of
vanishing normalized height by Lemma~\ref{lem:metric188}.
Choose a coordinate complement $V$ as above. The subspace
\[
 \{(c+v,c):c\in C,\ v\in V\}
\]
at each width is the graph of a projection onto $C$ and is
negligible in height by the fixed matrix argument. This gives
the required idempotent. The reverse inclusion follows by
projecting a graph onto its second coordinate.

Finally the principal right ideal of a matrix class consists
exactly of the classes whose images lie in its image in the
rank lattice. Indeed, projecting onto that image changes such
a matrix by rank equal to its directed excess over the image,
zero in the limit. The projected matrix factors through the
given matrix by its inner inverse. The same argument works in
$K_0$ using its own inner inverse. For $F_0$ every subspace
family has a projection, so this identification preserves
intersections and dimensions. Extension of an idempotent ideal
from $K_0$ to $F_0$ keeps the same image and rank. Substitution
in \eqref{eq:field195} proves the formula.
\end{proof}

In particular, when the coefficient extension in
Proposition~\ref{prop:twotests15} is this $K_0\subseteq F_0$
and $B^{(j)}=B_0$, both tests transfer with equality of the
normalized defects. For a different extension it suffices to
realize the two projection images and the kernel there with
the ranks and intersections used in that proposition. A map
sending the original coefficients to zero-height subspaces
alone gives the opposite direction of inclusion.

\section{Losses at roots and primes}\label{sec:grp51}

\sectionopening{In this section, we measure the loss in the comparison of polynomial widths of Subsection~\ref{sec:mono139} for the monomial interleaving. Subsection~\ref{sec:loss220} states the asymptotic formula $2\Phi$ for the normalized distance (Theorem~\ref{thm:loss220}) and proves the upper bound. Subsection~\ref{sec:local221} bounds the high-row minors at one node (Lemma~\ref{lem:local221}), and Subsection~\ref{sec:join222} combines the nodes by simultaneous interpolation to prove the lower bound. Subsection~\ref{sec:newton223} gives the exact limit at a fixed prime in terms of lower convex polygons of coefficient valuations (Theorem~\ref{thm:newton223}). Subsection~\ref{sec:ram224} proves two estimates, Lemmas~\ref{lem:ram224} and~\ref{lem:factor224}, for substitutions that may depend on all the nodes and on the depth.}

\subsection{Measuring the loss in the comparison of polynomial widths}
\label{sec:loss220}

\sectionopening{In this subsection, we compute the loss in the comparison of polynomial widths for the actual monomial interleaving (Theorem~\ref{thm:loss220}) and prove its upper bound. The lower bound is proved in Subsections~\ref{sec:local221} and~\ref{sec:join222}.}

In \eqref{eq:mono139} the depth at a
prime is divided by the smaller width
and multiplied by the number of nodes.
It is important to know if the latter
factor can be removed. For example,
at a large old center of density $D$
the available height estimate for the
summands grows proportionally to $D$.
A corresponding increase of the depth
in Subsection~\ref{sec:fixed194} would offset
that increase in the height bound.
The computation below
allows simultaneous changes in the
depth, the width, the prime, the
number of nodes and the power of the
prime used to compare widths.

Use the notation of
Subsection~\ref{sec:mono139}, taking $p$ an odd
prime, $q=p^b$ with $b\ge1$, $H\ge2$,
$k\ge1$ integral for the depth, and
$E=\mathbb Z_p/(p^k)$. Let $L\ge1$ be
the number of nodes. The roots
$z_i,z_i'\in\mathbb Z_p$ satisfy
$z_i'\equiv z_i\bmod p$ with distinct
residues across nodes. Assume every
node is a unit, except that we allow
one node with $z_i=z_i'=0$. Write
$S_*$ for the unit nodes. For
$0\le w\le1$, $\psi_i\ge0$ set
\begin{equation}\label{eq:loss220}
 \begin{aligned}
   B&=\lfloor q H w\rfloor,\qquad
   a_i=\lfloor H\psi_i\rfloor,\qquad n_i=q a_i,\\
   F&=\prod_i(T^q-z_i)^{a_i},&
   G&=\prod_i(T-z_i')^{\lfloor qH\psi_i\rfloor},\\
   \kappa&=k/H,& W&=(w-\textstyle\sum_i\psi_i)^+ .
 \end{aligned}
\end{equation}
Consider the finite maximum
\begin{equation}\label{eq:max220}
   \Phi=\max
       \left\{\sum_{i\in S_*}
                       \left(x_i-\frac{x_i^2}{\kappa}\right):
              \ 0\le x_i\le\psi_i,\quad
                   \sum_{i\in S_*}x_i\le W\right\}.
\end{equation}

Only $W$ counts the zero node. One
may impose $x_i\le\kappa/2$, since
truncating there cannot decrease the
objective. Here and below a distance
is divided by the full width $qH$,
including when $w<1$.
\begin{theorem}\label{thm:loss220}
For every positive integer $h$ one has
\begin{equation}\label{eq:bound220}
 \left|\frac{d(V_B(F),V_B(G))}{qH}-2\Phi\right|
  \ \ll\ \frac1p+\frac{Lh}{H}
                       +\frac{1+\log(2H)/\log p}{h}
\end{equation}
with an absolute constant. In
particular the error tends to zero
if $p,H\to\infty$ and $L=o(H)$,
uniformly in the other data.
\end{theorem}

We prove the upper bound in the rest
of this subsection and the lower bound
in Subsections~\ref{sec:local221}
and~\ref{sec:join222}. The integer $h$ is an
auxiliary depth in the proof. In
particular it need not be less than
the depth $k$ of the original problem.

\subsubsection{Lengths from minors}
For a matrix $M$ over $\mathbb Z_p$
write $S_l(M)$ for the minimum of
the valuations of its $l$-rowed
minors, with $S_0=0$ and value
infinite if all such minors vanish.
The length of the image modulo $p^k$
divided by $k$ is
\begin{equation}\label{eq:len220}
       \max_{l\ge0}\big(l-S_l(M)/k\big).
\end{equation}

The same formula works over a
discrete valuation ring with
uniformizer $\varpi$ and $p$ a unit
times $\varpi^e$, normalizing
$v(p)=1$ and dividing length by
$ek$. In fact take a nonzero entry
of smallest valuation as pivot,
clear its column and row by integral
operations and continue on the
remaining rectangle. This gives a
diagonal with nondecreasing valuations
$\sigma_j$. Invertible integral
changes preserve the ideals of
minors by determinant expansion in
both directions. Thus $S_l$ is the
sum of the $l$ smallest valuations
and the normalized length is
$\sum_j(1-\sigma_j/k)^+$, giving
\eqref{eq:len220}. For a square
matrix of size $l$ with nonzero
determinant the length is in
particular at least
$l-v(\det M)/k$. We use normalized
lengths throughout.

\subsubsection{The upper bound}
Replace $G$ first by
$G_0=\prod_i(T-z_i')^{n_i}$.
The change in distance is at most
$qL$, by inclusion and the monic
degree formula of Subsection~\ref{sec:mono139}.
For $\sum_i\psi_i\ge w$ both
$V_B(F)$ and $V_B(G_0)$ have length
at most $qL$ and $\Phi=0$. Thus
assume $\sum_i\psi_i<w$ and put
\[
          D=B-\sum_i n_i\ge0 .
\]

The two spaces have equal length.
Half their distance is the image
length of the map
\begin{equation}\label{eq:map220}
 E[T]_{<D}\longrightarrow
       \bigoplus_{i\in S_*}E[U]/(U^{n_i}),\qquad
        g\longmapsto \big(F(z_i'+U)g(z_i'+U)\big)_i .
\end{equation}
Indeed multiplication by $F$
identifies the source with $V_B(F)$
and the kernel of the map corresponds
to its intersection with $V_B(G_0)$.
The condition at the possible zero
node already holds. At distinct nodes the linear factors
generate the unit ideal by subtraction. For $1=a+b$ with $a,b$
in the two respective ideals, expanding $(a+b)^{m+n-1}$ gives
$1\in(a^m,b^n)$ for $m,n\ge1$. Successive coprimality proves
the kernel assertion.

Ignore the summands
with $n_i=0$. In the $i$-th summand
all factors of $F$ except its own
are units, since their constant terms
are units by the residue assumption.
We can therefore compute the length
by taking the Taylor coefficients
of $g$ at the nodes followed in
each summand by multiplication by
$f_i^{a_i}$, where
\[
                    f_i(U)=(z_i'+U)^q-z_i .
\]

For clarity we use zero-based row
and column indices. The matrix $M_i$
of this multiplication modulo
$U^{n_i}$ is integral over $\mathbb Z_p$.
Since $f_i(U)\equiv U^q\bmod p$,
\begin{equation}\label{eq:entry220}
       v_p((M_i)_{uv})\ge\frac{n_i-u+v}{q}.
\end{equation}
Indeed to lower the degree from
$n_i$ to $u-v$ requires replacing at
least $(n_i-u+v)/q$ leading terms,
each replacement raising the valuation
by at least one. Zero entries satisfy
the same inequality.

For an $l_i$-rowed minor, the last $l_i$ rows and first $l_i$
columns minimize the sum of the numerators in \eqref{eq:entry220}
at
\[
 \sum_{u=n_i-l_i}^{n_i-1}(n_i-u)+\sum_{v=0}^{l_i-1}v=l_i^2 .
\]
Expanding the minors
of the full map through the block
diagonal matrix, a minor using
$l_i$ rows from each node thus has
valuation at least $\sum_i l_i^2/q$.
In fact each nonzero block determinant
uses just as many columns as rows,
and the Taylor matrix is integral.

By \eqref{eq:len220} divide the image
length by $qH$ and put $x_i=l_i/(qH)$.
It is bounded above by the maximum
in \eqref{eq:max220} with bound
$D/(qH)\le W+L/H$ on $\sum_i x_i$, since
$l_i\le n_i$ and $\sum l_i\le D$.
Increasing this bound by $L/H$ can
increase the maximum by at most
$L/H$. One need only decrease some
coordinates in $[0,\kappa/2]$ by
that total amount or less, and the
summand is $1$-Lipschitz there.
This proves the upper estimate in
\eqref{eq:bound220}.

\subsection{The high rows at one node}
\label{sec:local221}

\sectionopening{In this subsection, we work with a single unit node of \eqref{eq:map220} and suppress its index. After rescaling the variable by a root of $p$, we show that the block of the multiplication matrix in its last rows and first columns has nearly full normalized image length (Lemma~\ref{lem:local221}). Subsection~\ref{sec:join222} combines these blocks over all nodes.}

Write
$n=qa$, $a\ge1$. Define
\begin{equation}\label{eq:eps221}
 \epsilon=
   \begin{cases}
        0&\text{if } v_p((z')^q-z)=1,\\
        q/p&\text{otherwise},
   \end{cases}
       \qquad d=q-\epsilon,\qquad \pi^d=p .
\end{equation}
Thus $1-1/p\le d/q\le1$. All the
roots of $p$ in this calculation
may be taken compatibly in a single
extension by $\varpi^{e}=p$ for
$e=q(q-q/p)$, so $\pi=\varpi^{e/d}$.

The ring $\mathcal O=\mathbb Z_p[\varpi]$
is a discrete valuation ring with
uniformizer $\varpi$. Indeed write
every element as
$\sum_{j=0}^{e-1}a_j\varpi^j$.
The nonzero terms have distinct
valuations modulo one, proving
uniqueness and giving the valuation
of the sum by the smallest term.
Dividing out the corresponding power
of $\varpi$ leaves a unit since the
constant term is then a unit and
the remaining terms have positive
valuation. Inversion here follows
by a geometric series, convergent
coordinatewise in this finite sum
of copies of $\mathbb Z_p$.
We use the extension of $v_p$ as in
Subsection~\ref{sec:valuation142}.

Set
\[
             F_1(X)=\pi^{-q} f(\pi X).
\]
Its multiplication matrix $N$ for
$F_1^a$ modulo $X^n$ satisfies
\begin{equation}\label{eq:scale221}
          M_{uv}=\pi^{n-u+v}N_{uv},
\end{equation}
where $M$ is the original matrix.
We need a large minor of $N$ with
small valuation, with its rows
and columns confined to specified
ends of the matrix.
\begin{lemma}\label{lem:local221}
The polynomial $F_1$ is integral.
For $0\le t\le a$ integral put $l=dt$.
At auxiliary depth $p^h$, $h\ge1$,
the submatrix of $N$ consisting of
the last $l$ rows and first $l$
columns has normalized image length
at least
\begin{equation}\label{eq:length221}
       l-4qh-\frac{4l\log(2a)}{h\log p}.
\end{equation}
This estimate is uniform in the
unit node and in $b$ for $q=p^b$.
\end{lemma}
\begin{proof}
\proofstep{The shape of $F_1$}
We may take $t>0$.
For $0<j<q$ one has
$v_p\binom qj=b-v_p(j)$. Indeed
$\binom qj=(q/j)\binom{q-1}{j-1}$ and modulo $p$,
\[
 (1+X)^{q-1}=\frac{1+X^q}{1+X}=\sum_{i=0}^{q-1}(-1)^iX^i.
\]
Using \eqref{eq:eps221} gives
\begin{equation}\label{eq:form221}
 F_1(X)=X^q+cX^\epsilon B_1(X)+C_1(X),\quad
 c\in\mathcal O^\times,\quad B_1(0)=1,\quad
            [X^j]B_1\in\pi^j\mathcal O ,
\end{equation}
with $C_1$ supported in degrees below
$\epsilon$ and its coefficients of
valuation at least $1/2$.
For $\epsilon=0$ take
$c=((z')^q-z)/p$. The coefficients
of positive degrees $j<q$ are all
multiples of $\pi^j$ since $d=q$.
For $\epsilon=q/p$, the coefficient
of degree $\epsilon$ is a unit
because $\binom q{q/p}$ has
valuation one. Those of degrees
$j$ with $\epsilon<j<q$ are
multiples of $\pi^{j-\epsilon}$.
All terms of $f$ below degree
$\epsilon$ have coefficient
valuation at least two, including
the constant by \eqref{eq:eps221}.
After scaling the valuation is at
least $2-q/d\ge1/2$ as $p\ge3$.
This proves \eqref{eq:form221}.

\proofstep{Removing $C_1$}
Work over $E_h=\mathcal O/(p^h)$.
Write $F_2=F_1-C_1$, so
$C_1^{2h}=0$. Replacing multiplication
by $F_1^a$ with that by $F_2^a$
in the indicated matrix changes
either directed excess of the images
by at most $2qh$. In fact, before
projecting to the chosen rows,
take polynomials of degree $<n+l$.
The two spaces $F_j^a P_l$ for
$j=1,2$ each have length $l$ by
monicity, where $P_l$ now denotes
polynomials over $E_h$ of degree
$<l$. Their common subspace contains
\[
            F_1^{a+2h-1} P_{(l-q(2h-1))^+},
\]
by expanding in $F_2,C_1$. Its
length is at least $l-2qh$, and
projection cannot increase either
directed excess.

\proofstep{Removing $B_1$}
Remove the monomial $X^{\epsilon a}$
from $F_2^a$. The same high-row
matrix is now the projection on
the last $l$ coefficients of the
map on $P_l$ given by multiplication
by $(X^d+c B_1)^a$ in
$A=E_h[X]/(X^{da})$.
Denote that multiplication by $R$,
and let $R_0$ be multiplication by
$(X^d+c)^a$ in $A$. The unit $B_1$
permits an integral triangular
change of basis
\[
 U(X^{r+ds})=X^r\left(\frac{X^d}{B_1}\right)^s,
              \qquad 0\le r<d,\quad0\le s<a.
\]
Its diagonal entries are one, and
$R U=B_1^a U R_0$. Indeed $U$
intertwines multiplication by $X^d$
with multiplication by $X^d/B_1$,
including on the terminal vectors.
For every integer $m$, even negative,
$[X^j]B_1^m$ is divisible by $\pi^j$
in the truncated ring, by the
coefficient product rule and the
finite geometric expansion of the
inverse. Thus both $U$ and $B_1^a U$
send $P_v$ into $P_{\min(da,v+dh)}$
for $0\le v\le da$, since $\pi^{dh}=p^h$.

Write $J=P_{da-l}$ inside $A$,
so projection to the last $l$
coefficients has kernel $J$. Using
$\partial$ for the difference of
normalized lengths of a submodule
and its intersection with another,
we have
\[
 \begin{aligned}
       \partial(RP_l,J)
       &\ge\partial(RUP_l,J)-dh\\
       &\ge\partial(RUP_l,B_1^a UJ)-2dh
                  =\partial(R_0P_l,J)-2dh .
 \end{aligned}
\]
The first inequality uses
$\partial(UP_l,P_l)\le dh$ and
contraction under a linear image.
The second uses
$\partial(J,B_1^a UJ)\le dh$,
since these spaces have equal length
and the reverse bound follows from
the degree estimate.
\proofstep{The determinant}
For $R_0$ separate the powers of
$X$ by their residue class modulo
$d$. Each of the $d$ resulting
square blocks has size $t$ and
entries, with indices $0\le i,j<t$,
\[
                 \binom a{t+j-i}c^{t+j-i},
\]
where out-of-range binomial
coefficients are zero. Unit row and
column factors remove the powers
of $c$. We claim
\begin{equation}\label{eq:det221}
    \det\left(\binom a{t+j-i}\right)_{0\le i,j<t}
       =\prod_{j=0}^{t-1}
                  \frac{(a+j)!\,j!}{(a-t+j)!\,(t+j)!}.
\end{equation}

For this calculation in characteristic
zero take $x_j=t+j$ and multiply
column $j$ by
$x_j!(a+t-1-x_j)!/a!$. One gets
the evaluations at $x_j$ of
\[
 P_i(x)=(x)_{\underline i}
                  (a+t-1-x)_{\underline{t-1-i}},
\]
where $(x)_{\underline m}$ denotes
the product of $x-r$ for $0\le r<m$.
This identity includes the zero
entries. Each polynomial has degree
at most $t-1$. The determinant of
their evaluation matrix at $t+j$
equals that at $j$, since translation
acts on the coefficient space of
these polynomials by a triangular
matrix with diagonal one. The latter
evaluation matrix is upper triangular
with diagonal $j!(a+t-1-j)!/a!$.
Undoing the column factors and
reversing the index in the ratio
of the factorials involving $a$
gives \eqref{eq:det221}.

The $p$-valuation of \eqref{eq:det221}
is at most $4t\log(2a)/\log p$.
Indeed $v_p(m!)$ counts the
multiples of each positive power
of $p$ up to $m$, so equals
$\sum_{s\ge1}\lfloor m/p^s\rfloor$.
For each $j,s$, the four unfloored terms cancel because
$(a+j)+j-(a-t+j)-(t+j)=0$. The error is at most four,
and there are no terms for $p^s>2a$. Apply \eqref{eq:len220}
to the $d$ blocks, then account for
the two earlier losses $2dh+2qh$.
This gives \eqref{eq:length221}.
\end{proof}

\subsection{Simultaneous interpolation at the prescribed roots}
\label{sec:join222}

\sectionopening{In this subsection, we complete the lower bound of Theorem~\ref{thm:loss220} by combining the blocks of Lemma~\ref{lem:local221} at all the nodes. It is essential to have a single polynomial $g$ in \eqref{eq:map220}: different choices of its unrestricted Taylor coefficients at different nodes would give a larger source than the given one. We then discuss examples and the role of the depth parameter.}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:loss220}]
\proofstep{Choice of the orders}
Assume $\sum_i\psi_i<w$. Choose
maximizing $x_i$ in \eqref{eq:max220}
with $x_i\le\kappa/2$. For $i\in S_*$
use $d_i,\pi_i$ from
\eqref{eq:eps221} and put
\[
     t_i=\lfloor H x_i\rfloor,\qquad
          l_i=d_i t_i,\qquad l=\sum_{i\in S_*}l_i.
\]
Then $t_i\le a_i$, $t_i\le k/2$ and
$l\le D$, since
$\sum_i l_i\le qH(w-\sum_i\psi_i)$
and the left side is integral.
In this proof unspecified sums on
$l_i,t_i$ are over unit nodes only.
Omit nodes with $l_i=0$ from all
matrix constructions. Use the common
extension ring $\mathcal O$ of
Subsection~\ref{sec:local221}.

\proofstep{Interpolation coordinates}
Restrict the source of
\eqref{eq:map220} to polynomials
of degree $<l$. Use as coordinates
their first $l_i$ Taylor coefficients
at every selected node. This is
an integral isomorphism over
$\mathbb Z_p$, since the polynomials
$(T-z_i')^{l_i}$ are pairwise
comaximal, their product is monic
of degree $l$, and simultaneous
remainders modulo comaximal factors are arbitrary.
Indeed put $P_i=(T-z_i')^{l_i}$ and $Q_i=\prod_{j\ne i}P_j$.
Choose $R_i Q_i\equiv1\bmod P_i$. For prescribed remainders $g_i$ take
\[
 g=\sum_i g_iR_iQ_i\bmod\prod_i P_i
\]
with degree less than $l$.
\proofstep{Scaling}
As in the upper bound, remove the
unit multipliers in each target.
At node $i$ keep the last $l_i$
coefficients, indexed by
$n_i-l_i\le u<n_i$. Write $A$ for
the resulting integral square matrix
before reduction. Rows are indexed
by $(i,u)$, columns by $(j,v)$ with
$0\le v<l_j$. In the fraction field
of $\mathcal O$ form
\begin{equation}\label{eq:scale222}
        A'_{iu,jv}
              =\pi_i^{u-n_i-l_i}
                         A_{iu,jv}\pi_j^{l_j-v}.
\end{equation}
The contributions of the prescribed
Taylor coefficients to $A'$ are
exactly the diagonal blocks of
Lemma~\ref{lem:local221}, by
\eqref{eq:scale221}. For an
unprescribed coefficient of order
$w'\ge l_i$ at node $i$ in column
$(j,v)$, the extra factor multiplying
an integral entry of $N_i$ is
\[
                   \pi_i^{w'-l_i}\pi_j^{l_j-v}.
\]
Indeed the original Taylor coefficient
is integral and the row scaling is
applied to the column $w'$ of $M_i$.
This proves integrality of $A'$.

Modulo $p^h$ all such extra terms
vanish except possibly in the final
$d_j h$ columns at each node $j$.
On deleting those columns the
remaining matrix agrees with the
corresponding part of the direct
sum of the high-row matrices.
It follows that the normalized
image length of $A'$ at this
auxiliary depth is at least
$l-\Delta_0$, where
\[
       \Delta_0=5qLh+\frac{4qH\log(2H)}{h\log p}.
\]
Here we used \eqref{eq:length221},
$l\le qH$, $a_i\le H$ and the fact
that deleting one column loses at
most one in normalized length.

By the proof of \eqref{eq:len220},
some $m$-rowed minor of $A'$ with
$m\ge l-\Delta_0$ has valuation
at most $mh$. Take for $m$ the
number of diagonal valuations
strictly below $h$, including the
empty minor if there are none.

\proofstep{Undoing the scaling}
Undo \eqref{eq:scale222} for exactly
these rows and columns. For the
full set of indices the valuation
added by the inverse scalings is
\[
       \sum_i \left(
           \sum_{u=n_i-l_i}^{n_i-1}
                     \frac{n_i+l_i-u}{d_i}
             +\sum_{v=0}^{l_i-1}\frac{v-l_i}{d_i}
                         \right)
               =\sum_i\frac{l_i^2}{d_i}.
\]
Discarding rows can only decrease
this addition. Discarding columns
can increase it, by at most
$(l-m)\max_i t_i\le\Delta_0 k/2$,
taking the maximum as zero if no
node was selected. Thus
\[
          S_m(A)\le mh+\sum_i l_i^2/d_i+\Delta_0 k/2 .
\]

The unscaled matrix has entries
in $\mathbb Z_p$. Its minor
valuations are unchanged in the
extension. The length of the image
of \eqref{eq:map220} at the original
depth $p^k$ is at least that of $A$
because we restricted the source
and projected the target.
Now \eqref{eq:len220} gives the
lower bound
\[
          l-\sum_i\frac{l_i^2}{d_i k}
                    -\frac32\Delta_0-\frac{mh}{k}.
\]
Since $m\le l\le qLk/2$, the last
term is at most $qLh/2$. Dividing
the main terms by $qH$ gives
\[
   \sum_i \frac{d_i}{q}
       \left(\frac{t_i}H-\frac{(t_i/H)^2}{\kappa}\right)
                     \ge \Phi-\frac LH-\frac1p .
\]
Indeed the summands before their
factors $d_i/q$ are nonnegative,
their sum is at most one, and the
loss to rounding is at most $1/H$
per node on the $1$-Lipschitz
interval. Use $d_i/q\ge1-1/p$.
Taking twice the image length for
the distance with $G_0$ and undoing
the replacement of $G$ proves
\eqref{eq:bound220}.

\proofstep{The choice of $h$}
Finally take
$h=\left\lceil\sqrt{(H/L)(1+\log(2H)/\log p)}
\right\rceil$.
By distinct residues $p\ge L$, so
\[
 \frac LH\left(1+\frac{\log(2H)}{\log p}\right)
 \ll\begin{cases}
 H^{-1/2}(1+\log(2H))&L\le\sqrt H,\\
 L/H&L>\sqrt H .
 \end{cases}
\]
In the first case use $\log p\ge\log3$ and in the second
$p\ge L>\sqrt H$. Both bounds tend to zero for
$H\to\infty$ and $L=o(H)$, proving the simultaneous limit.
\end{proof}
\subsubsection{Examples and the depth parameter}
When $W\ge\sum_{i\in S_*}\psi_i$,
the bound on $\sum_i x_i$ in
\eqref{eq:max220} is inactive and the contribution
of a positive order at a unit node
$\psi$ to $\Phi$ is
\[
       \psi\,g(\kappa/\psi),\qquad
       g(s)=
       \begin{cases}
          s/4&0<s\le2,\\
          1-1/s&s\ge2.
       \end{cases}
\]
This follows by taking
$x=\min(\psi,\kappa/2)$.

For example take $w=1$ and equal
orders $\psi_i=1/(2L)$ at $L$
distinct unit nodes. For
$\kappa\le1/L$ we have
$2\Phi=L\kappa/2$. For fixed
$\kappa>0$ and $L$ increasing to
infinity this normalized distance
tends to one under the simultaneous
limit in the theorem. These examples
use no separation of a node from
a root fixed by the $q$-power map
to unexpectedly high precision.
They also show why there is no
uniform estimate by a fixed constant
times $k/H$ in place of the sum over nodes
in \eqref{eq:div139}. To see
this, take $k/H$ tending to
$1/L$ at each fixed $L$ before
letting $L$ increase.

A version occurs with one fixed
order function. Use dimension one
over $\Q$, $u_0=1$,
$g_\infty=X^{-1}$, $g_f=1$,
$\alpha=1$, and take
\[
     \phi(v_\infty,v_f)=
        \tfrac12(1-2|v_\infty-1|)^+
                          \mathbf1_{\widehat{\mathbb Z}}(v_f).
\]
The nonzero orders are at positive
integers $j$ in $(X/2,3X/2)$ with
$z_j'=z_j=j$ and
$\psi_j=(1-2|j/X-1|)^+/(2X)$.
As $X\to\infty$ the sum tends to
$1/4$ by Riemann summation, whereas
$\max\psi_j\le1/(2X)$. Use $w=1$,
take $X$ sufficiently large, and
$p>2X$ so all nodes are units.
Fix $\kappa_0>0$ and take
$k=\lceil\kappa_0 H\rceil$.
For large $X$ all nodes are in
the second case of $g$, so
\[
      2\Phi=2\sum_j\psi_j
                 -\frac2\kappa\sum_j\psi_j^2
                      \ \longrightarrow\ \tfrac12 .
\]

In particular one may take the
upper or lower limit first in $H$,
then let $p$ tend to infinity, and
finally increase $X$. The error
bound of Theorem~\ref{thm:loss220}
tends to zero in this order. The
same argument for any nonnegative
smooth compactly supported real
function on $(1/2,3/2)$ of integral
in $(0,1/2)$ gives twice its integral.
For the full cutoff $w=1$, interleaving
$q$ copies of the shorter polynomial
space instead of using $V_B(F)$
changes the normalized distance by
at most $1/H$, as proved in
Subsection~\ref{sec:mono139}.

At a negative shift $-l$ the width
in this example is $H=e^{-l}X T_0$.
Increasing the depth proportionally
to $X$ at fixed $l$ and fixed
positive precision factor would
give the nonvanishing loss just
computed, however small that factor.
This is an obstruction for the
monomial change of coordinates on
the original subspace. A different simultaneous
identification, or contraction when
taking the relation and the optimal
flag, need not retain this loss.

\subsection{The exact limit at a fixed prime}
\label{sec:newton223}

\sectionopening{In this subsection, we give the exact inner limit of the normalized distance of Theorem~\ref{thm:loss220} at a single fixed prime, where the term $1/p$ in \eqref{eq:bound220} need not go to zero (Theorem~\ref{thm:newton223}). This question is suggested by the order of limits in the arithmetic comparison. The proof follows Subsections~\ref{sec:loss220}--\ref{sec:join222}, with the lower convex polygons $\chi_i$ of the coefficient valuations in place of the estimate \eqref{eq:entry220}.}

Fix $p,q,w,z_i,z_i',\psi_i$ as in
Subsection~\ref{sec:loss220} and let $H\to\infty$
with $k/H\to\kappa_0\in(0,\infty)$.
Omit any nodes of order zero. For
$i\in S_*$ let $r_i$ be the least
degree of a nonzero coefficient of
$f_i(U)=(z_i'+U)^q-z_i$. Thus
$r_i$ is zero or one. Let $\chi_i$
on $[r_i,q]$ be the lower convex
polygon of the points
\[
             \big(j,v_p([U^j]f_i)\big)
\]
with zero coefficients omitted.
Equivalently, take the lower boundary
of their convex hull. Every edge
has negative slope, since
$v_p([U^q]f_i)=0$ and $v_p([U^j]f_i)>0$ for $0\le j<q$.
\begin{theorem}\label{thm:newton223}
In this notation one has
\begin{equation}\label{eq:newton223}
 \begin{aligned}
  \lim_{H\to\infty}
       \frac{d(V_B(F),V_B(G))}{2qH}
     &=\max_{\mathbf x}
        \sum_{i\in S_*} x_i\left(
         1-\frac{\psi_i}{\kappa_0}
                \chi_i\left(q(1-x_i/\psi_i)\right)\right),\\
 0\le x_i&\le\psi_i(1-r_i/q),\qquad
                        \sum_{i\in S_*}x_i\le W .
 \end{aligned}
\end{equation}
Here the second line specifies the
domain of the maximum.
\end{theorem}
\begin{proof}
\proofstep{The upper bound}
The case $\sum_i\psi_i\ge w$ follows
as in Subsection~\ref{sec:loss220}. Otherwise
use the integral Taylor map there
with the unit multipliers removed.
For a line $c-su$ containing an edge
of $\chi_i$, we have $s>0$ and
\begin{equation}\label{eq:support223}
 v_p((M_i)_{uv})\ge c a_i-s(u-v),
\end{equation}
by expanding $f_i^{a_i}$. An
$l_i$-rowed minor thus has valuation
at least $l_i(c a_i-s(n_i-l_i))$,
using the last rows and first
columns as before. For a nonzero
minor $l_i\le n_i-r_i a_i$, since
the first $r_i a_i$ rows vanish.
Maximizing the bound over the edges
therefore gives
\begin{equation}\label{eq:lower223}
       l_i a_i\chi_i\big((n_i-l_i)/a_i\big).
\end{equation}
We take $H$ large enough that $a_i>0$
at the retained nodes.

For each $H$ take a minor realizing
\eqref{eq:len220} for the full map
and let $l_i$ count its rows at each
node. Its valuation is at least the
sum of \eqref{eq:lower223} by
expansion through the block product.
On any subsequence realizing the
upper limit take a further one where
every $l_i/(qH)$ converges. Its
limits obey the domain restrictions
in \eqref{eq:newton223} by the
row bounds and $\sum_i l_i\le D$.
Divide \eqref{eq:len220} by $qH$,
use continuity of the polygons and
$a_i/H\to\psi_i$ to obtain the
upper bound.

\proofstep{Initial terms on an edge}
Every edge here contains exactly
two of the coefficient points.
Indeed by the binomial valuation
calculation of
Lemma~\ref{lem:local221}, the lower
polygon of the positive-degree
points alone consists of the
successive segments connecting
$(p^j,b-j)$, $0\le j\le b$.
Their slopes increase strictly, and
all intermediate degrees are strictly
above the corresponding segments.
The line through two consecutive
vertices has intercept
$b-j+1/(p-1)$ for the segment starting
at $p^j$. As $p$ is odd, no integral
constant-term valuation is on such
a line. Adding the constant-term
point when present may remove initial
segments but cannot give a third
point on any edge.

\proofstep{Choice of the rows}
Choose a maximizing vector in
\eqref{eq:newton223}. At each node
start with
\[
       l_i^0=\min\big(\lfloor qH x_i\rfloor,
                                    n_i-r_i a_i\big).
\]
Then $\sum l_i^0\le D$ and
$l_i^0/(qH)\to x_i$.
Choose an edge with endpoints at
degrees $r<t$ containing
$(n_i-l_i^0)/a_i$ in its horizontal
interval. Write its line as
$c_i-s_i u$ and set $d_i=t-r$ for
this paragraph and the rest of this
proof. Decrease $l_i^0$ by less than
$d_i$ to $l_i$ so that
\[
              n_i-l_i=r a_i+d_i v_i,\qquad
                       0\le v_i\le a_i
\]
Explicitly,
\[
 v_i=\left\lceil\frac{n_i-l_i^0-r a_i}{d_i}\right\rceil,\qquad
 l_i=n_i-r a_i-d_i v_i .
\]
The new abscissa stays on the chosen edge since $v_i\le a_i$,
and $t a_i\le n_i$ ensures $l_i\ge0$.

Choose an integer $e$ clearing
the denominators of all edge
intercepts and slopes at all nodes.
In the extension with $\varpi^e=p$
use $p^\lambda=\varpi^{e\lambda}$
for $\lambda\in e^{-1}\mathbb Z$.
The polynomial
\[
      F_i^\circ(X)=p^{-c_i}f_i(p^{s_i}X)
\]
is integral. Modulo $\varpi$ it has
just its two edge terms. Let
$G_i^\circ(X)=C_i X^r+C_i' X^t$
be these terms with their actual unit
coefficients in $F_i^\circ$. The
scaled multiplication matrix $N_i$
for $(F_i^\circ)^{a_i}$ modulo $X^{n_i}$
satisfies
\begin{equation}\label{eq:matrix223}
   (M_i)_{uv}=p^{c_i a_i-s_i(u-v)}(N_i)_{uv}.
\end{equation}
Set $h=\lceil\sqrt H\rceil$.
All constants in the rest of this
proof may depend on the fixed data,
including $p,q$ and the finitely
many edges.

\proofstep{The blocks at each node}
We claim that modulo $p^h$ the
block of $N_i$ in the last $l_i$
rows and first $l_i$ columns has
normalized image length at least
$l_i-o(H)$. First, changing $F_i^\circ$
to $G_i^\circ$ changes each directed
excess by at most $q e h$, by the
common multiple proof of
Lemma~\ref{lem:local221}. We give
the details for the possible drop in
degree. Both polynomials are
primitive, meaning their reductions
modulo $\varpi$ are nonzero, so
multiplication by either is injective
on polynomials over
$\mathcal O/(p^h)$. For a nonzero
multiplier take the least valuation
of any of its coefficients and pass
to that layer of the $\varpi$-adic
filtration. The product there is the
product of two nonzero polynomials
over the residue field.

Before projecting, the two images
on polynomials of degree $<l_i$
contain the image of
$(F_i^\circ)^{a_i+eh-1}$ on
polynomials of degree
$<(l_i-q(eh-1))^+$. Indeed expand
using $F_i^\circ=G_i^\circ+
(F_i^\circ-G_i^\circ)$. Terms with
at least $eh$ differences vanish.
After factoring out
$(G_i^\circ)^{a_i}$ each remaining
quotient has degree at most
$q(eh-1)$. This proves the claimed
bound for the change.

For $(G_i^\circ)^{a_i}$ the row
offset $n_i-l_i=r a_i+d_i v_i$
permits splitting the block by the
residue of each relative row or
column index modulo $d_i$. In each
resulting block of size $m$ the
entries, up to unit row and column
factors, are
$\binom{a_i}{v_i+j-j'}$ for relative
row $j$ and column $j'$ between
zero and $m-1$. The determinant of
this matrix equals
\[
           \prod_{j=0}^{m-1}
               \frac{(a_i+j)!\,j!}
                    {(a_i-v_i+j)!\,(v_i+j)!}.
\]
For this form of \eqref{eq:det221}
transpose first, then use its proof
with $m$ evaluation polynomials,
$x_j=v_i+j$ and $a_i+m-1-x_j$
in the column factor. It requires
only $0\le v_i\le a_i$.
The same floor calculation bounds
the total valuation over the blocks
by $O(H\log(2H))$. Thus the length
loss at depth $p^h$ is
$O(H\log(2H)/h)+O(h)=o(H)$.
\proofstep{Combining the edges}
Use the same Hermite columns as in
Subsection~\ref{sec:join222}. In place of
\eqref{eq:scale222} multiply the
selected rows and columns respectively
by
\[
     p^{s_i(u-l_i)-c_i a_i},
            \qquad p^{s_j(l_j-v)} .
\]
Equation~\eqref{eq:matrix223} gives
the specified blocks of $N_i$ on
the prescribed coefficients. An
unprescribed order $w'\ge l_i$ now
contributes an integral multiple
of
$p^{s_i(w'-l_i)+s_j(l_j-v)}$.
Only the last $\lceil h/s_j\rceil$ columns at node $j$
can be affected modulo $p^h$. Since all slopes $s_j$ are positive
in a fixed finite list, $\sum_j\lceil h/s_j\rceil=O(h)$.
Thus with
$l=\sum_i l_i$ the scaled matrix
has normalized image length at
least $l-o(H)$. Take a minor of
size $m=l-o(H)$ and valuation
at most $mh=o(H^2)$ as in
Subsection~\ref{sec:join222}.

For the full set of rows and columns
undoing the two scalings adds
\[
      \sum_i l_i\big(c_i a_i-s_i(n_i-l_i)\big)
        =\sum_i l_i a_i\chi_i((n_i-l_i)/a_i)
\]
to the valuation, by summing the
arithmetic progressions of exponents.
For the minor used here the change
in this sum is $o(H^2)$, since each
deleted row and column has scaling
valuation $O(H)$ and only $o(H)$
were deleted. Consequently
\eqref{eq:len220} for the restricted
map at depth $p^k$ gives a lower
bound of
\[
      m-\frac1k\sum_i l_i a_i\chi_i((n_i-l_i)/a_i)
                 -o(H).
\]
Divide by $qH$ and use
$l_i/(qH)\to x_i$, $k/H\to\kappa_0$
and $a_i/H\to\psi_i$. The change
from $G_0$ to $G$ is negligible
at fixed data. This proves the
other inequality.
\end{proof}

For example, when $q=p$ and
$v_p((z_i')^p-z_i)=1$, the polygon
on $[0,p]$ is the line $1-u/p$.
The corresponding objective summand
is exactly $x_i-x_i^2/\kappa_0$.
At the other extreme, if $(z_i')^p=z_i$,
the polygon starts at one and is
$(p-u)/(p-1)$. The upper bound on
$x_i$ is then $(1-1/p)\psi_i$ and
the objective summand is
$x_i-px_i^2/((p-1)\kappa_0)$.
This explains why lifting a residue
to an exact root does not remove
the loss in the large-prime limit.

\subsection{An estimate for integral rational functions}
\label{sec:ram224}

\sectionopening{In this subsection, we prepare to show that the loss in Subsection~\ref{sec:join222} persists for a larger class of changes of coordinates, allowing the substitution to depend on all the nodes and on the depth. Lemma~\ref{lem:ram224} uses a divided derivative of low order to bound how many Taylor coefficients at different nodes can simultaneously have valuation above a given threshold. Lemma~\ref{lem:factor224} bounds the loss of multiplication by a primitive polynomial.}

Let $\mathcal O$ be the valuation
ring of a finite extension of
$\Q_p$ with $v(p)=1$, for any
prime $p$. Write bars for reduction
modulo its maximal ideal, and put
$E=\mathcal O/(p^k)$, $k$ a positive
integer. Use the length normalization
of \eqref{eq:len220}. These conventions
are unchanged if we pass to a further
finite extension when computing
normalized image lengths. Indeed
the same Smith entries can be used,
with the same $v$-valuations.

For $f$ a polynomial or a formal
power series write $D_j f$ for
the coefficient of $U^j$ in
$f(T+U)$. In particular
\[
   D_j T^i=\binom ij T^{i-j}\quad(i\ge j),
        \qquad
   D_j(fg)=\sum_{r=0}^j D_r f\,D_{j-r}g.
\]
Both identities follow by coefficient
comparison.

\begin{lemma}\label{lem:ram224}
Let $q,h\ge1$ be integers, and
$A,C\in\mathcal O[T]$ of degrees at
most $q$, with $\bar A,\bar C$
coprime and linearly independent
over the residue field. For any $L$ elements
$y_i\in\mathcal O$ with distinct
residues and any $\xi_i\in\mathcal O$
put
\[
    e_i=\min\{j\ge0:
      v([U^j](A(y_i+U)-\xi_i C(y_i+U)))\le h\}.
\]
Then
\begin{equation}\label{eq:ram224}
                   \sum_{i=1}^L e_i\le 2q+(L-1)J,\qquad J=\max(1,\lfloor q/p^h\rfloor).
\end{equation}
\end{lemma}
\begin{proof}
\proofstep{A coefficient of $W$}
The minima exist since at least
one coefficient of each translated
polynomial is a unit by independence.
There is an integer $1\le j\le J$
for which
\begin{equation}\label{eq:wr224}
              W=C D_j A-A D_j C
\end{equation}
has a coefficient of valuation at
most $h$. To prove this assertion
alone we may interchange $A,C$,
which negates $W$. Thus take
$C(0)$ a unit using coprimality.
The expansion $R=A/C$ at zero
is an integral power series. Some
coefficient of positive degree
$s\le q$ is a unit, since otherwise
the polynomial $A-R(0)C$ of degree
at most $q$ would reduce to zero.
If $v_p(s)\le h$ take $j'=1$.
Otherwise take $j'=p^{v_p(s)-h}$.
In both cases $1\le j'\le J$
and $\binom{s}{j'}$ has valuation
at most $h$. In the second case,
$\binom{s-1}{j'-1}$ is a unit,
as modulo $p$ the power series
$(1+T)^{s-1}$ agrees with
$1/(1+T)$ below degree $p^{v_p(s)}$.
Use $\binom{s}{j'}=(s/j')\binom{s-1}{j'-1}$.
Hence
\[
 v([T^{s-j'}]D_{j'}R)=v_p\binom{s}{j'}+v([T^s]R)\le h .
\]

Take the least positive $j$ with
this property. By the product rule,
\[
 W=C^2D_j R
           +\sum_{a=1}^{j-1} C(D_{j-a}C)D_a R .
\]
All coefficients of the sum have
valuation $>h$. The coefficients
of the first term cannot all have
valuation $>h$, since $C^{-2}$ is
integral as a power series. This
proves the assertion about $W$.

\proofstep{Counting the roots}
Return to the original order of
$A,C$. With $f_i=A-\xi_i C$ the
polynomial $W$ also equals
$C D_j f_i-f_i D_j C$. The
coefficients of $W(y_i+U)$ in degrees
less than $(e_i-j)^+$ have
valuation $>h$, by the formulas for
the divided derivative at $y_i$.
Divide $W$ by a coefficient of
smallest valuation. Its nonzero
reduction then has a root of
multiplicity at least $(e_i-j)^+$
at each $\bar y_i$ with $e_i>j$.
Consequently
\[
       \sum_i(e_i-j)^+\le\deg W\le2q-j-1.
\]
In the last inequality the two
possible terms of degree $2q-j$
cancel, since both use the same
binomial coefficient $\binom qj$.
For $L\ge1$,
\[
 \sum_i e_i\le Lj+\sum_i(e_i-j)^+\le 2q+(L-1)j-1\le2q+(L-1)J,
\]
proving \eqref{eq:ram224}. The empty case is
immediate.
\end{proof}

Write $\ell$ for normalized length.
If $M$ is an endomorphism of a
finite module, its loss is
$\ell(\ker M)$, equivalently the
colength of its image. For a submodule $N$,
$\ell(\ker M\cap N)\le\ell(\ker M)$. Applying this with
$N=\operatorname{im}M_1$ gives, for endomorphisms $M_1,M_2$,
\[
 \ell(\ker(M_2M_1))=\ell(\ker M_1)+\ell(\ker M_2\cap\operatorname{im}M_1)
 \le\ell(\ker M_1)+\ell(\ker M_2).
\]

\begin{lemma}\label{lem:factor224}
Let $f\in\mathcal O[U]$ be primitive,
meaning it has some unit coefficient.
If $v([U^e]f)\le h$, then multiplication
by $f$ on $E[U]/(U^a)$ for $a\ge1$
has loss at most $e+ah/k$.
\end{lemma}
\begin{proof}
Pass to an extension splitting $f$.
Rescale its linear factors to be
primitive integral polynomials. Their
product is primitive by reduction,
so the remaining scalar is a unit.
At least one term in the expansion
of the coefficient of degree $e$
has valuation $\le h$. In that term
the constant coefficients from all
but $e$ factors have product of
valuation $\le h$. Multiplication
by these factors together is
triangular with this product on
the diagonal. Its determinant has
valuation $\le ah$, giving loss
at most $ah/k$ by
\eqref{eq:len220}.

Each of the other $e$ factors
either has unit constant coefficient,
or reduces to a nonzero multiple
of $U$. In the second case its
matrix has a unit minor of size
$a-1$, obtained by omitting the
first row and last column. Thus
each factor has loss at most one. By subadditivity the total
loss is at most $ah/k+e$.
\end{proof}

\section{Rational substitutions and prescribed flags}\label{sec:grp52}

\sectionopening{In this section, we first bound from below the distance between submodules of $P_{qH}$ with prescribed zeros, transformed by changes of variables of a restricted kind, and submodules with zeros at other nodes, and we then return to the remaining comparison of Subsection~\ref{sec:first191}. Subsection~\ref{sec:rat225} proves this for rational substitutions (Theorem~\ref{thm:rat225}). Subsection~\ref{sec:rec226} allows isomorphisms that satisfy the recurrence of a rational substitution only approximately (Theorem~\ref{thm:rec226}), and Subsection~\ref{sec:avg227} replaces that recurrence by a test on average over monic polynomials (Corollary~\ref{cor:avg227}). Subsection~\ref{sec:sort228} chooses, for a sequence of small height, a flag of constants before the family against which it is tested (Theorem~\ref{thm:sort228} and Corollary~\ref{cor:sort228}). Subsection~\ref{sec:signed229} applies this flag to the data of Theorem~\ref{thm:first191} and reduces the remaining condition \eqref{eq:cond191} to a comparison on one prescribed flag (Corollary~\ref{cor:target229}).}

\subsection{Separation under rational substitutions}
\label{sec:rat225}

\sectionopening{In this subsection, we write the polynomials of $P_b$ as binary forms and compare two submodules of $P_{qH}$ of the same length: $\mathcal B=BF^*P_D$, obtained from prescribed zeros by the substitution $F\mapsto F(A,C)$, and $\mathcal G=GP_D$, given by zeros at arbitrary other nodes. Theorem~\ref{thm:rat225} bounds their distance from both sides, using Lemmas~\ref{lem:ram224} and~\ref{lem:factor224}. Lemma~\ref{lem:change225} identifies the changes of variables covered by the theorem, and the last part of the subsection gives its uniform consequences, in particular for the triangular order function of Subsection~\ref{sec:join222}.}

Use $E,P_b,d$ as in
Subsections~\ref{sec:mono139} and~\ref{sec:ram224}.
Throughout this section write the
polynomials in $P_b$ as binary
forms of degree $b-1$ by
homogenization in $X,Y$ with
$T=X/Y$. Take $P_0=0$.

Multiplication by any primitive
form of degree $a$ embeds $P_b$
as a direct summand of $P_{a+b}$.
Indeed the reduction is injective
over a polynomial ring over a field.
A maximal minor is therefore a unit,
so row operations split the map.

Use $P_b$ over $\mathcal O$ or
its residue field as well when
specified. All forms defining
multipliers below are integral and
are reduced in the indicated
coefficient ring. In particular
points of the projective line are
given by integral pairs with a unit
coordinate, up to unit scaling.

Let $q\ge1$, $H\ge2$ be integers,
and let $A,C$ be binary forms of
degree $q$ whose reductions have
no common projective zero over an
algebraic closure of the residue
field. Equivalently,
\[
 \gcd\big(\bar A(T,1),\bar C(T,1)\big)=1,\qquad
 \max\big(\deg\bar A(T,1),\deg\bar C(T,1)\big)=q .
\]
They are linearly independent. For a
form $F$ in two variables use the
notation $F^*=F(A,C)$.

Take
\[
 F=\prod_j(X-z_j Y)^{a_j},\qquad
 S=\sum_j a_j,\qquad
 \mu=\max_j a_j ,
\]
with $z_j\in\mathcal O$ distinct
modulo the maximal ideal, and
$a_j$ positive integers. Put
$\mu=0$ for the empty list.

Allow an arbitrary additional
primitive factor $B$ of degree
$q\delta$ on the target side,
where $\delta$ is an integer and
$0\le\delta\le H-S$. Set
\[
      D=q(H-S-\delta),\quad
      n=q(S+\delta),\quad
      \mathcal B=B F^*P_D,\qquad
      \mathcal G=G P_D
\]
in $P_{qH}$. Here $G$ is the
product of powers of primitive
linear forms with distinct
projective reductions, of total
degree $n$. Denote the number
of these nodes by $L$. Their
orders and positions can be
independent of the old ones.
Both $\mathcal B$ and $\mathcal G$
are summands of length $D$.

\begin{theorem}\label{thm:rat225}
For every positive integer $h$,
with $J=\max(1,\lfloor q/p^h\rfloor)$,
\begin{equation}\label{eq:rat225}
  \min(D,qS)-
       \mu\left(2q+LJ+\frac{nh}{k}\right)
       \ \le\ \tfrac12 d(\mathcal B,\mathcal G)
       \ \le\ \min(D,n).
\end{equation}
In particular if $\delta=0$, then
\begin{equation}\label{eq:full225}
   0\le 2\min(S/H,1-S/H)
          -\frac{d(\mathcal B,\mathcal G)}{qH}
       \le\frac{2\mu}{H}
               \left(2+\frac{LJ}{q}+\frac{Sh}{k}\right).
\end{equation}
\end{theorem}

\begin{proof}
\proofstep{Coordinates}
We can suppose $D,n>0$. Otherwise
the inequalities follow at once.
After a finite extension there is
a projective change of coordinates
on the target making all the zeros
of $G$ finite modulo the maximal
ideal. Indeed we can make the
residue field arbitrarily large
by adjoining the roots of
$T^{p^a-1}-1$ for large $a$,
since they have distinct reductions
by the derivative criterion.

Choose a point outside the list
as infinity and lift an invertible
matrix over the residue field.
The resulting coordinate changes
on forms are invertible at every
degree. They respect products,
preserve primitivity and preserve
the condition on $A,C$. Normalized
image lengths are unchanged.
In these coordinates discard a
unit scalar to write
\[
            G(T,1)=\prod_{i=1}^L(T-y_i)^{n_i}
\]
with $y_i\in\mathcal O$ of distinct
residues. Suppress $Y=1$ on the
other forms as well.

\proofstep{The upper bound}
Simultaneous Taylor remainders
give a surjection
\[
     P_{qH}\longrightarrow
        \bigoplus_{i=1}^L E[U]/(U^{n_i}),
       \qquad f\longmapsto(f(y_i+U))_i,
\]
with kernel $\mathcal G$, by the
monic division and interpolation of
Subsection~\ref{sec:join222}. Consequently
half the distance is the length of
the image of $\mathcal B$. This
gives the upper bound.

\proofstep{The image of $BP_D$}
First take the image of $B P_D$.
Its length is at least its rank
after reduction to the residue
field, by lifting a nonzero minor.
Over that field the kernel on $P_D$
consists of the multiples of
$\bar G/\gcd(\bar G,\bar B)$.
Write $e=\deg(\bar G/\gcd(\bar G,\bar B))$.
Since $e\ge n-q\delta=qS$, the rank is
\[
 D-(D-e)^+=\min(D,e)\ge\min(D,qS).
\]
This also bounds the image length from below.

\proofstep{Multiplication by $F^*$}
Now multiply by $F^*$ on the
Taylor quotients. At $y_i$ there
is at most one index $j$ with
$\bar A(\bar y_i)=\bar z_j\bar C(\bar y_i)$.
Indeed such an equality forces
$\bar C(\bar y_i)\ne0$. Every
factor except this possible one
is a unit in the quotient, since
the constant coefficient is a unit
and $U$ is nilpotent. For the
exceptional factor use
$\xi_i=z_j$ in Lemma~\ref{lem:ram224},
choosing $\xi_i$ arbitrarily at
unmatched nodes. Each polynomial
$A-\xi_i C$ is primitive and
remains so after translation.
By Lemma~\ref{lem:factor224}
and subadditivity the loss at a
matched node is at most
$a_j(e_i+n_i h/k)$. Summing and
using \eqref{eq:ram224} proves
\eqref{eq:rat225}.
\end{proof}

\subsubsection{The changes of variables covered}
With $0\le i<q$, take $f_i\in P_H$,
and consider
\begin{equation}\label{eq:change225}
    U_H((f_i)_i)=
      \sum_{i=0}^{q-1} X^iY^{q-1-i} f_i(A,C)
                              \ \in P_{qH}.
\end{equation}
Thus the $i$th multiplier in one
variable is $T^i C^{H-1}$ with
argument $A/C$. The homogeneous
formula requires no inversion
in the truncated ring.

\begin{lemma}\label{lem:change225}
For integral $A,C$ of homogeneous
degree $q$, \eqref{eq:change225}
is an isomorphism if and only if
$\bar A,\bar C$ have no common
projective zero. In this case,
for each homogeneous $F_0$ of
degree $s\le H$,
\[
       U_H\big((F_0P_{H-s})^{\oplus q}\big)
                    = F_0^* P_{q(H-s)} .
\]
\end{lemma}
\begin{proof}
A common zero would annihilate
the entire reduced image by
evaluation, since $H\ge2$.
Conversely consider over the residue
field a relation
$\sum_{a=0}^{H-1} b_a\bar A^a\bar C^{H-1-a}=0$
with $b_a$ homogeneous of degree
$q-1$. Coprimality implies
$\bar A\mid b_0$, so $b_0=0$ by
degree. Cancel $\bar A$ and repeat.
This proves injectivity between
spaces of the same dimension,
hence invertibility over $E$ by
the determinant. Factoring out
$F_0^*$ and applying this
isomorphism at width $H-s$
proves the image formula, where
width one gives the displayed
monomial basis and width zero
gives the zero space.
\end{proof}

In particular $B=C^\delta$ in
Theorem~\ref{thm:rat225} covers
the old cutoff at degree $<H-\delta$,
since this contributes $Y^\delta$
to $F_0$. A new cutoff at
$<q(H-\delta)$ contributes
$Y^{q\delta}$ to $G$. The lower
bound also allows $B$ having many
zeros among the target nodes.

\subsubsection{Uniform consequences}
In the case $q\ge p$ and $L\le p+1$
take $h=1$. If $S/H\to\sigma$,
$\delta/H\to1-w$, and
\begin{equation}\label{eq:small225}
                \frac\mu H+\frac\mu k\longrightarrow0 ,
\end{equation}
then
\begin{equation}\label{eq:lim225}
      \liminf\frac{d(\mathcal B,\mathcal G)}{qH}
                   \ \ge\ 2\min(w-\sigma,\sigma).
\end{equation}
This is a limit and equality for
$w=1$. There is no restriction on
the variation of the prime, the
field extension, the coefficients
of the change of variables, or the
matching of nodes.

For $L>p+1$
one may use any $h$ such that
$\mu LJ=o(qH)$ and $\mu h=o(k)$,
in addition to $\mu=o(H)$.

For example take $a_j=\lfloor H\psi_j\rfloor$
and $\delta=H-\lfloor wH\rfloor$,
with $\sum\psi_j<w$. Changing the
new orders $qa_j$ to
$\lfloor qH\psi_j\rfloor$ and the
new cutoff $q\lfloor wH\rfloor$ to
$\lfloor qwH\rfloor$ changes the
normalized distance by at most
$(L_0+1)/H$ if $L_0$ counts all the original
finite nodes, including zero orders.
Indeed changing one exponent or
the cutoff by one gives nested
submodules of length difference
at most one by monic division.

For the fixed triangular order function
of Subsection~\ref{sec:join222}, let $X\to\infty$,
$p>2X$, $q\ge p$, $H/X\to\infty$,
and take $k/H$ bounded below by
any positive constant. The estimates
$L_0\le X+1$, $\mu/H\le1/(2X)$
and the Riemann sum there give
$\sigma=1/4$. Thus at full cutoff
the distance tends to $1/2$ for
\emph{every} invertible substitution
\eqref{eq:change225}. At any fixed
$w>1/4$ the lower bound in
\eqref{eq:lim225} is positive.
Doubling the order function gives the
corresponding full-cutoff limit
one. All these limits apply if
the substitutions are chosen
after the two lists of nodes.

\subsection{Changes of variables known only approximately}
\label{sec:rec226}

\sectionopening{In this subsection, we replace the rational substitution \eqref{eq:change225} of Subsection~\ref{sec:rat225} by an arbitrary $E$-linear isomorphism $U$, and measure by the number $r$ of \eqref{eq:r226} how far a part of $U$ is from the recurrence satisfied by \eqref{eq:change225}. Lemma~\ref{lem:rec226} shows that $U$ then carries $(F_0P_{H-s})^{\oplus q_0}$ into $F_0^*P_D$ up to length $sr$, and Theorem~\ref{thm:rec226} deduces a lower bound for the distance from Theorem~\ref{thm:rat225}. For the triangular order function at full cutoff, the normalized distance can tend to zero only if $\liminf r_0/q\ge1$.}

Consider any $E$-linear isomorphism
$U:P_H^{\oplus q}\to P_{qH}$.
Restrict it to some $q_0$ copies,
$1\le q_0\le q$, writing $U_0$
for that injection. We measure the
failure of the recurrence satisfied
by \eqref{eq:change225} by the number
\begin{equation}\label{eq:r226}
   r=\ell\big(\operatorname{im}
       [g\longmapsto C U_0(Xg)-A U_0(Yg)]\big)
       \qquad(g\in P_{H-1}^{\oplus q_0}).
\end{equation}
The target of the map in brackets
is $P_{qH+q}$. Length here is still
normalized by the length of the
coefficient ring alone. The two
forms $A,C$ satisfy the same
condition as in Subsection~\ref{sec:rat225}
and can depend on $U_0$.

\begin{lemma}\label{lem:rec226}
Let $F_0$ be any primitive binary
form of degree $s\le H$, and set
$D=q(H-s)$. Then
\[
 \ell\Big(\big(U_0\big((F_0 P_{H-s})^{\oplus q_0}\big)+F_0^*P_D\big)\big/F_0^*P_D\Big)\le sr .
\]
\end{lemma}

\begin{proof}
\proofstep{The joint kernel}
The cases $s=0,H$ are immediate.
On $g\in P_{H-s}^{\oplus q_0}$
impose vanishing of the map
in \eqref{eq:r226} at each
$X^iY^{s-1-i}g$, $0\le i<s$.
The joint kernel has colength
at most $sr$ by the map to the
direct sum of the $s$ images.
Writing $u_i=U_0(X^iY^{s-i}g)$,
$0\le i\le s$, gives
\[
           C u_{i+1}=A u_i,\qquad
                 C^s u_s=A^s u_0 .
\]
\proofstep{A common quotient}
We claim $u_0=C^s b$, $u_s=A^s b$
for a common $b\in P_D$. Over the
residue field this follows by
coprimality of the two homogeneous
polynomials, using degree $qH-1$
for the $u_i$. For example one
can factor the two forms into
linear factors over an extension,
where each factor is prime by
taking it as one coordinate.
The quotient descends since
multiplication by a primitive
form has a left inverse on its
image over the original field.
\proofstep{Lifting the quotient}
Lift this common quotient one
digit at a time. Subtract the two
products with a lift of the
residue quotient. Both differences
are divisible by a uniformizer.
After division by it the same
identity holds modulo one fewer
power of the uniformizer. Induction
then gives the claim at the full
depth.

\proofstep{Conclusion}
Finally multiplication by
$C$ is injective on forms of every
degree, so the recurrence gives
$u_i=A^i C^{s-i}b$ successively.
Linearity proves
$U_0(F_0 g)=F_0^* b$ on the joint
kernel, as desired.
\end{proof}

\begin{theorem}\label{thm:rec226}
Take $F_0=Y^\delta F$,
$s=S+\delta$, and
$\mathcal V=(F_0P_{H-s})^{\oplus q}$
in the setting of Theorem~\ref{thm:rat225}.
For any integer $1\le k_0\le k$
compute $r_0$ by \eqref{eq:r226}
after reduction to depth $k_0$,
normalizing by the length at that
depth. For each positive integer
$h$, set $J=\max(1,\lfloor q/p^h\rfloor)$.
Then
\begin{equation}\label{eq:rec226}
\begin{split}
 \tfrac12 d(U\mathcal V,\mathcal G)
 \ \ge\ &\min(D,qS)-(q-q_0)(H-s)-s r_0\\
        &-\mu\left(2q+LJ+\frac{nh}{k_0}\right).
\end{split}
\end{equation}
\end{theorem}
\begin{proof}
First use $k_0=k$. Write
$\mathcal B=F_0^*P_D$, and let
$\pi$ be the projection modulo
$\mathcal G$. The image of the
chosen copies from $\mathcal V$
under $U$ has length $q_0(H-s)$.
By Lemma~\ref{lem:rec226} its
intersection with $\mathcal B$
has colength in $\mathcal B$
at most $(q-q_0)(H-s)+sr$.
Projection cannot increase this colength, so
\[
 \ell(\pi U\mathcal V)\ge
 \ell(\pi\mathcal B)-(q-q_0)(H-s)-sr.
\]
Apply Theorem~\ref{thm:rat225}
to $\mathcal B$ with $B=C^\delta$,
and use $\ell(\pi U\mathcal V)
=\tfrac12 d(U\mathcal V,\mathcal G)$.

For smaller depth, multiplication
by $F_0$ and the quotient by
$\mathcal G$ are compatible with
reduction since both submodules
are given by split injections.
Thus $\pi U$ on the indicated
multiples is represented by one
matrix and its reductions. Formula
\eqref{eq:len220} is nondecreasing
in depth for that matrix with
fixed integral lifts. The lower
bound at $k_0$ persists at $k$.
\end{proof}

In particular for $q_0=q$, $q\ge p$,
$L\le p+1$, \eqref{eq:lim225}
continues to hold if $r_0=o(q)$
and \eqref{eq:small225} holds at
$k_0$. One may use
$k_0=\lceil\sqrt{\mu H}\rceil$
when $\mu>0$, $\mu=o(H)$ and $k/H$
is bounded below by a positive
constant. There is no recurrence
assumption at the remaining digits.

For the triangular order function
and full cutoff, any sequence of
isomorphisms $U$ with
$d(U\mathcal V,\mathcal G)/(qH)\to0$
must satisfy
\[
                \liminf r_0/q\ \ge\ 1
\]
for every such choice of forms and
depths. Indeed in
\eqref{eq:rec226} we have $s=S$
with $S/H\to1/4$, the first term
equals $qS$ eventually, and the
last term is $o(qH)$ with $h=1$.
Rounding the target orders changes
the distance by a vanishing amount,
as before.

For the doubled order function at
full cutoff with
$S/H\to1/2$, even a subcollection
with $\liminf q_0/q>0$ and
$r_0=o(q)$ gives
\[
    \liminf\frac{d(U\mathcal V,\mathcal G)}{qH}
                     \ \ge\ \liminf q_0/q .
\]
In particular using a bounded
number of different rational
substitutions on groups of copies
cannot make that distance tend to
zero, since we can select a largest
group at every stage.

The unrestricted situation for a
single pair of summands of
equal rank is different.
An isomorphism carrying one to the
other always exists by extending
their bases to bases of the free
ambient modules. Thus restrictions
on the change of variables or on
simultaneous matching are essential.

\begin{remark}[Scope of the distance estimates]
Lower bounds for the distance under simultaneous matching by
unrestricted $E$-linear isomorphisms, and for the contraction after
applying a relation and extracting a flag, are not proved in this paper:
Theorems~\ref{thm:rat225} and~\ref{thm:rec226} and
Corollary~\ref{cor:avg227} treat only the restricted changes of
variables described there. These bounds are not part of
Theorems~A and~B and are not used in their proofs (Table~\ref{tab:deps}).
\end{remark}

\subsection{An average test for polynomial submodules}
\label{sec:avg227}

\sectionopening{In this subsection, we weaken the hypothesis on the change of variables of Subsection~\ref{sec:rec226} in a different way. We test it on average over monic polynomials of a given degree, and assume no identity between individual polynomial vectors. Lemma~\ref{lem:avg227} bounds the error $e(B_*)$ at every prescribed $B_*$ by the mean error $\bar e$, and Corollary~\ref{cor:avg227} gives the asymptotic form, which we then apply in the full-cutoff setting of Subsection~\ref{sec:rec226}.}

Work in one variable over $E$ with
residue field of cardinality $Q$.
Fix $1\le s<H$ and an automorphism
$M$ of $P_H^{\oplus q}$. For each
monic $B$ of degree $s$ put
\[
 V(B)=(B P_{H-s})^{\oplus q},\qquad
 e(B)=\tfrac12 d(MV(B),V(B)),\qquad
 \bar e=\mathbb E_B e(B),
\]
where $B$ is uniform over the
finite set of all such polynomials.

The number $e(B)$ equals the
normalized length of the projection
of $MV(B)$ modulo $V(B)$.
Let $\|L\|$ denote the normalized
length of the image of any linear
map $L$ over $E$. It does not
increase under composition on either
side, and is subadditive under
addition by containment in the sum
of the images.

\begin{lemma}\label{lem:avg227}
Take integers $r\ge1$, $1\le u\le s$
and $b\ge0$ with
$H=rs+u+b$. Define
\[
        N=1+(r-1)(1+\lceil s/u\rceil).
\]
If $Q\ge 4(r+5)^2 N$, then for
every monic $B_*$ of degree $s$,
\begin{equation}\label{eq:avg227}
           e(B_*)\le qb+16N(r\bar e+qb).
\end{equation}
\end{lemma}

\begin{proof}
\proofstep{The decomposition \eqref{eq:errors227}}
Choose $\lambda\in E$ with both
$\lambda$ and $1-\lambda$ units.
For a product $T$ of $r-1$ monic
polynomials $D_i$ of degree $s$
define
\[
 L_B:g\longmapsto TB g,\qquad
                g\in P_u^{\oplus q}.
\]
For now suppose the $D_i$ and $B$
have pairwise coprime reductions.
Such pairs are comaximal over $E$,
since a lift of a residue identity
gives one up to a polynomial in the
nilpotent maximal ideal. The product
ideal is the intersection by
successive use of comaximality.
Consequently $\operatorname{im}L_B$
has colength $qb$ in
$V(B)\cap\bigcap_i V(D_i)$.
The map $L_B$ splits, by its monic
leading minor. Thus there is a
decomposition
\begin{equation}\label{eq:errors227}
    M L_B=L_B M_B+E_B,\qquad
    \|E_B\|\le e(B)+\sum_i e(D_i)+qb .
\end{equation}
Indeed take $M_B$ by composing
$M L_B$ with a left inverse to
$L_B$. The complementary projection
identifies the error with the image
in the quotient by $\operatorname{im} L_B$.
The projection modulo the larger
intersection has image length at
most the sum of the individual
numbers $e(B)$ and $e(D_i)$, by injection of its target into
the direct sum of the quotients.
This proves \eqref{eq:errors227}.

\proofstep{Comparison at two polynomials}
For a pair $B,D$ with coprime
reductions, the two maps $L_B,L_D$
together from a direct sum have
a left inverse. Indeed over the
residue field one cancels $\bar T$
and uses $u\le s$ and coprimality
to get injectivity, then lifts a
unit minor.

Let $P=\lambda B+(1-\lambda)D$.
Apply the decomposition to
$L_P=\lambda L_B+(1-\lambda)L_D$,
assuming the required coprimalities
with the factors of $T$.
The map
\[
       \lambda L_B(M_B-M_P)
             +(1-\lambda)L_D(M_D-M_P)
\]
has image length at most
$\|E_B\|+\|E_D\|+\|E_P\|$.
Use the left inverse, divide
by the respective units and
subtract the two coordinates.
It follows that
\[
       \|M_B-M_D\|
             \le\|E_B\|+\|E_D\|+\|E_P\|.
\]

Now set $C=(B_*-\lambda B)/(1-\lambda)$
and $P'=\lambda C+(1-\lambda)D$.
The same argument for $C,D$
bounds $\|M_C-M_D\|$.
Using $L_{B_*}=\lambda L_B+(1-\lambda)L_C$
and subtracting $L_{B_*}M_C$
from $M L_{B_*}$ therefore bounds
the image length of $M L_{B_*}$
modulo $V(B_*)$ by
\begin{equation}\label{eq:pol227}
     2\|E_B\|+2\|E_C\|+2\|E_D\|
                             +\|E_P\|+\|E_{P'}\|.
\end{equation}
No condition has been imposed on
the reductions of $B_*$ and the
factors of $T$.

\proofstep{Products spanning $V(B_*)$}
We construct at most $N$ products
$T$ for which the images of
$L_{B_*}$ span all but length
$qb$ of $V(B_*)$.
Take independent uniform monic
$D_1,\ldots,D_{r-1},D_0$ of
degree $s$. Start with
$T_0=\prod_{i=1}^{r-1}D_i$.

For each $1\le j<r$ replace $D_j$
in this product by each of
\[
       D_0,\qquad D_0+X^a
        \qquad (a=0,u,2u,\ldots,\ a<s),
\]
where $X$ denotes the
polynomial variable. This uses
at most $N$ products in total.
For pairwise coprime reductions of
$D_1,\ldots,D_{r-1}$ we have
\[
               \sum_T T P_u=P_{H-s-b}.
\]

Indeed, taking differences produces
$(T_0/D_j)P_s$ for every $j$,
since the intervals of length $u$
starting at the listed $a$ cover
$0,\ldots,s-1$. These submodules
give arbitrary remainders modulo
the $D_j$ by comaximality. The
kernel of simultaneous remainders
on $P_{H-s-b}$ is precisely
$T_0 P_u$. This also proves the
identity for $r=1$ with $T_0=1$.
Multiplication by $B_*$ gives
the asserted span and colength.

\proofstep{Random choice}
Finally choose $B,D$ independently
and uniformly, independent of the
$D_i$. Each of $B,C,D,P,P'$ is
uniform, and $B,D$ as well as $C,D$
are independent pairs. For a fixed
product its factors are independent
uniform monic polynomials and
independent of these five variables.
The probability of a failure of
coprimality for any required pair is
at most $1/(Q-1)$ per pair. Indeed
there are at most $Q^a$ monic
irreducibles of degree $a$ over
the residue field, and for $a\le s$
each divides both reductions with
probability $Q^{-2a}$, by counting
monic quotients.

Thus the failure probability per pair is at most
\[
 \sum_{a=1}^s Q^a Q^{-2a}\le\frac1{Q-1}.
\]
For each product there are at most
$(r+5)^2$ pairs to check, including
the pairs among the original factors
when checking $T_0$. With probability
at least $1/2$ all these tests
therefore pass. On this event
$e(B_*)$ is bounded by $qb$ plus
the sum of \eqref{eq:pol227} over
our products. Substitute the upper
bounds in \eqref{eq:errors227} and
take conditional expectation. For
a nonnegative random variable the
conditional expectation on this event
is at most twice its unconditional
expectation. Each bound on one error
has unconditional expectation
$r\bar e+qb$, proving
\eqref{eq:avg227}.
\end{proof}

\begin{corollary}\label{cor:avg227}
Suppose $s/H\to\sigma\in(0,1)$
and $Q\to\infty$. If $\bar e=o(qH)$
then $\sup_B e(B)=o(qH)$.
\end{corollary}
\begin{proof}
For $1/\sigma$ nonintegral take
$r=\lfloor1/\sigma\rfloor$,
$u=H-rs$ and $b=0$. For
$1/\sigma=m$ integral take
$r=m-1$, $u=\min(s,H-rs)$
and $b=(H-ms)^+$. In each case,
eventually $1\le u\le s$, $r,N$
are bounded and $b=o(H)$.
Apply Lemma~\ref{lem:avg227}.
\end{proof}

For example use $M=U_H^{-1}U$
at depth $k_0$ in the full-cutoff
setting of Subsection~\ref{sec:rec226},
where $U_H$ is any one invertible
rational substitution and $U$ is
an arbitrary isomorphism.
Take $s=S$, $S/H\to\sigma\in(0,1)$,
$q\ge p$, $L\le p+1$, $Q\to\infty$,
$\mu/H+\mu/k_0\to0$.
If $U$ and $U_H$ take $V(B)$ to
submodules of mean distance $o(qH)$,
the corollary gives the same bound
at the prescribed $B=F(T,1)$.

By the triangle inequality and
\eqref{eq:full225},
$d(U\mathcal V,\mathcal G)/(qH)$
therefore tends to
$2\min(\sigma,1-\sigma)$ at that
depth. By the monotonicity in the
proof of Theorem~\ref{thm:rec226}
and the general upper bound from
the ranks and coranks, the same
conclusion holds at the original
depth.

The average here is over
\emph{all} monic polynomials of
the given degree, including those
that do not split. The conclusion
does not assume that the one
prescribed polynomial is typical.

\subsection{One constant for simultaneous tests}
\label{sec:sort228}

\sectionopening{In this subsection, we return to the remaining comparison of Subsection~\ref{sec:first191}. There a single family was to work against all constants. We obtain a constant before choosing the family, which reverses the order of these two quantifiers at the expense of a controlled increase in the allowed corank. In a complete metric lattice with a height, Theorem~\ref{thm:sort228} constructs constants $C_\theta$ from a sequence of small height, by the sorting of Subsection~\ref{sec:sort182}, and Corollary~\ref{cor:sort228} bounds the entire flag $(C_\theta)$. Both are applied in Subsection~\ref{sec:signed229}.}

Use any complete lattice in the
rank metric of Subsection~\ref{sec:neutral132}
with the rank formula for sums and
intersections. Assume a nonnegative
lower semicontinuous height $H$,
possibly infinite, with
\[
        H(X+Y),\ H(X\cap Y)\le H(X)+H(Y),
                     \qquad H(0)=H(1)=0 ,
\]
where $1$ denotes the full space.

Call elements of height zero
constants. For a sequence $P_b$
with $H(P_b)\to0$ and any free
ultrafilter $\mathcal D$ on the
positive integers write
\[
       f(X)=\lim_{\mathcal D}\partial(X,P_b).
\]

This is increasing, submodular
and $1$-Lipschitz. For submodularity
use the inclusion
$(X\cap P_b)+(Y\cap P_b)
\subseteq (X+Y)\cap P_b$
and the rank formula, and then
pass to the limit.

\begin{theorem}\label{thm:sort228}
For $0<\theta<1$ let $C_\theta$
be the largest minimizer of
\[
               f(X)+\theta(1-r(X)).
\]
It exists and is a constant. With
$\lambda=\lim_{\mathcal D}(1-r(P_b))$
one has
\begin{equation}\label{eq:sort228}
    1-r(C_\theta)\le\lambda/\theta,
     \qquad (1-\theta)g(C_\theta)
                         \le\lim_{\mathcal D} g(P_b)
\end{equation}
for \emph{every} nonnegative increasing
Lipschitz submodular function $g$.
\end{theorem}
\begin{proof}
\proofstep{The largest minimizer}
Apply the minimization argument of
Lemma~\ref{lem:neutral132} with
identically zero auxiliary height
to the displayed function. There is a
minimizer. The minimizers are closed
under sums, intersections and limits.
Let $S_j$ be the sum of the first $j$ terms
of a sequence of minimizers whose ranks tend
to the supremum. For $i\le j$,
\[
 \Delta(S_i,S_j)=r(S_j)-r(S_i).
\]
The bounded increasing ranks converge, so the
sums are Cauchy and converge by completeness. The limit is a
minimizer of largest rank, containing
every minimizer by the sum property.
Comparison with the full space
proves the first bound.

Also
$C_\theta\subseteq C_{\theta'}$
for $\theta<\theta'$. Indeed compare
the first minimizer with the
intersection and the second with
the sum. By submodularity this gives
\[
     (\theta'-\theta)\partial(C_\theta,C_{\theta'})\le0 .
\]
As $\theta'$ decreases to $\theta$,
the nested minimizers converge
in rank distance and their limit
is a minimizer at $\theta$, by
continuity. Hence it equals
$C_\theta$ by maximality.

\proofstep{Sorting}
Fix $\theta<\theta'<1$ and put
$Z=C_\theta$, $Z'=C_{\theta'}$,
$v=1-\theta$, $v'=1-\theta'$.
We sort $M$ members of the given
sequence as in Subsection~\ref{sec:sort182}.
They will be selected in the
course of the construction. Given
the first $i$ terms, let $S_a$ be
the list at stage $i$, $S_a^-$
the list for the terms intersected
first with $Z$, and $S_a^+$ the
list for the terms added first to $Z'$.

Use $\epsilon=M^{-2}$. For the
next term $J=P_b$ require
\begin{equation}\label{eq:choose228}
 \begin{aligned}
   H(J)&\le 2^{-M}\epsilon,\qquad
   g(J)\le\lim_{\mathcal D}g(P_b)+\epsilon,\\
   |\partial(X,J)-f(X)|&\le\epsilon
       \quad\text{for }X=0,1,Z,Z',S_a^-,S_a^+
                           \quad(1\le a\le i).
 \end{aligned}
\end{equation}
These are finitely many conditions
in $\mathcal D$, so they can be
imposed together, including the
four fixed tests when $i=0$.
The choices may depend on $g$.
The minimizers do not.

\proofstep{Recursions}
Extend the lower list by zeros and
define
\[
 F_i(d)=\sum_{a=1}^d(r(Z)-r(S^-_a)),\qquad
 G_i(d)=\sum_{d<a\le i}(r(S^+_a)-r(Z')) .
\]
For $d\ge1$ the identity for initial
segments of the lists in
Subsection~\ref{sec:sort182} gives
\begin{align*}
 F_i(d)-F_{i+1}(d)
   &=r(Z)-r(S_d^-)-\partial(Z,J)+\partial(S_d^-,J)\\
   &\ge v(F_i(d)-F_i(d-1))-2\epsilon ,
\end{align*}
by optimality at $Z$.

Similarly, for $1\le d\le i$,
\begin{align*}
 G_{i+1}(d)-G_i(d)
    &=r(S^+_d)-r(Z')-\partial(S_d^+,J)+\partial(Z',J)\\
    &\le v'(G_i(d-1)-G_i(d))+2\epsilon
\end{align*}
by optimality at $Z'$. For $d>i$
this last inequality holds since
the left side vanishes. At $d=0$
the increase of $G_i(0)$ is at
most $v'+2\epsilon$, using $1$
in place of $S^+_d$.
It follows that
\[
 \begin{aligned}
 F_M(d)&\le\mathbb E(d-B_M(v))^++2M\epsilon,\\
 G_M(d)&\le\mathbb E(B_M(v')-d)^++2M\epsilon ,
 \end{aligned}
\]
where $B_M(w)$ is binomial of
parameters $M,w$. Indeed the two
recurrences for the upper bounds
are equalities by conditioning on
the final trial, with the indicated
error at each step. At stage zero
the bounds are $d,0$.

At $d=\lfloor Mv\rfloor$ for $F_M$
and $d'=\lceil Mv'\rceil$ for $G_M$
these bounds are both at most
$\sqrt M/2+2M\epsilon$ by the
variance bound $M/4$.

\proofstep{Height zero}
Take $M$ large enough that $d>d'$.
Write $S_a$ now for the final list.
Monotonicity of insertion gives
$S_a^-\subseteq S_a\subseteq S_a^+$.
Hence
\[
 \sum_{d'<a\le d}\Delta(S_a,Z)
   \le F_M(d)+G_M(d')
               +(d-d')\big(r(Z')-r(Z)\big).
\]
In fact the lower list lies inside
$Z$ and the upper contains $Z'$.

Each $S_a$ has height $\le\epsilon$.
Indeed at stage $i$ each entry has
height at most $(2^i-1)2^{-M}\epsilon$
by induction. On insertion the
carrying term in position $a\ge2$
is $J\cap S_{a-1}$ from the previous
stage. Submodularity therefore gives the bound
\[
 2(2^i-1)2^{-M}\epsilon+2^{-M}\epsilon
   =(2^{i+1}-1)2^{-M}\epsilon.
\]

Let $M\to\infty$ with $\theta'$
fixed. There are $d-d'\sim
M(\theta'-\theta)$ terms, so one
can find an entry of height tending
to zero and distance to $Z$ at most
$r(Z')-r(Z)+o(1)$. Letting $\theta'$
decrease to $\theta$ and choosing
successively large $M$ gives a
sequence tending to $Z$ in distance
and to zero in height. This proves
$H(Z)=0$ by lower semicontinuity.

\proofstep{The bound for $g$}
Finally if $K$ is a Lipschitz
constant for $g$, then for $a\le d$
\[
             g(Z)\le g(S_a^-)+K(r(Z)-r(S_a^-))
                    \le g(S_a)+K(r(Z)-r(S_a^-)).
\]
Sum and use submodularity at each replacement
of two terms by their sum and intersection as in \eqref{eq:cost182}.
Nonnegativity and \eqref{eq:choose228}
give
\[
       d\,g(Z)\le
          M\left(\lim_{\mathcal D}g(P_b)+\epsilon\right)
                                       +K F_M(d).
\]
Divide by $M$ and take the limit.
\end{proof}

The same construction retains
the entire flag, including a sharp
average corank.

\begin{corollary}\label{cor:sort228}
For every nonnegative Lipschitz
submodular $g$, without assuming
monotonicity, one has
\begin{equation}\label{eq:flag228}
       \int_0^1 g(C_\theta)\,d\theta
                      \le\lim_{\mathcal D}g(P_b),
  \qquad
       \int_0^1 (1-r(C_\theta))\,d\theta=\lambda.
\end{equation}
\end{corollary}
\begin{proof}
Use $C_0=0$ and $C_1=1$ for the
two endpoints of integration. These
are minimizers at the corresponding
parameters, since $f(0)=0$ and
$f(1)-f(X)\le1-r(X)$. The integrands
are Riemann integrable. Indeed
$\Delta(C_s,C_t)=r(C_t)-r(C_s)$
for $s<t$. Thus for a function $g$ with
Lipschitz constant $K$ and any partition $(s_i)$,
\[
 \sum_i |g(C_{s_i})-g(C_{s_{i-1}})|
 \le K\sum_i(r(C_{s_i})-r(C_{s_{i-1}}))\le K.
\]
On a uniform mesh the sum of the oscillations
times the mesh size therefore tends to zero.

For a fixed mesh of $l$ equal
intervals choose $M$ a multiple of
$l$. Impose \eqref{eq:choose228}
for every consecutive pair of
parameters on the mesh at once.
Only finitely many tests are needed
at each insertion. The same
calculation for each block of
$M/l$ indices gives
\[
 \frac1M\sum_{a=1}^M\Delta(S_a,C_{\theta_a})
                 \le l\big(M^{-1/2}+4\epsilon\big)+1/l,
 \qquad
 \theta_a=\frac1l\left\lfloor
            \frac{M-a}{M/l}\right\rfloor .
\]

Here the lower parameter of the
block corresponds to the larger
index, and the differences of
endpoint ranks telescope. Use the
Lipschitz bound to compare the
mesh sum for $g$ with the mean of
$g(S_a)$. The latter is at most
$\lim_{\mathcal D}g(P_b)+\epsilon$
by insertion. Let $M$ tend to
infinity and then refine the mesh.
This gives the inequality. Apply
it to the two modular functions
$r$ and $1-r$, whose sum is
identically one, to get the
equality.
\end{proof}

\subsection{A comparison on one prescribed flag}
\label{sec:signed229}

\sectionopening{In this subsection, we apply Theorem~\ref{thm:sort228} and Corollary~\ref{cor:sort228} to the data of Theorem~\ref{thm:first191} and Proposition~\ref{prop:conditional191}, without assuming \eqref{eq:Hprime191}--\eqref{eq:Cprime191}. This gives a flag of constants $C_\theta$, chosen before the families and the ultrafilter, with the bounds of Theorem~\ref{thm:budget229}. Corollary~\ref{cor:target229} reduces \eqref{eq:cond191} to the comparison \eqref{eq:target229} on this flag, and the weaker bound \eqref{eq:weaker229} to the comparison \eqref{eq:one229} on one of its members. Proposition~\ref{prop:dual229} rewrites the latter as a problem for spaces of linear forms.}

Use the data of
Theorem~\ref{thm:first191} and
Proposition~\ref{prop:conditional191},
including their two intervals,
but do not assume
\eqref{eq:Hprime191}--\eqref{eq:Cprime191}.
Take $B_Y$ from Proposition~\ref{prop:point190}.
For a given $\Psi\ge1$ put
\[
  J_2=\left\lceil\frac{\Psi}{\sigma a_2}\right\rceil,
 \qquad P_b=\bigcap_{l=b}^{b+J_2-1} Z(-l)
             \quad(b\ge0),\qquad
           W_Y=Z(\log Y).
\]
The two ranks of interest are
\begin{equation}\label{eq:two229}
 \begin{aligned}
       \lambda=1-r(P_0)&\le J_1J_2(2P+\sigma)R,\\
           1-r(B_Y)&\le eR
 \end{aligned}
\end{equation}
for large $Y$. The first follows
from \eqref{eq:rank191}, and the
second from the corank bound
$\rho(1+1/m)$ in the proof of
\eqref{eq:height190}, raised to the
power $m-1$. Here $e=\exp(1)$.

For $0<\theta<1$ let $C_\theta$
be the largest minimizer over
constants $C$ of
\begin{equation}\label{eq:choice229}
           \partial(C,P_0)+\theta(1-r(C)).
\end{equation}
Extend by $C_0=0,C_1=1$. These
choices can be made before
selecting $B_Y$ or the ultrafilter
$\mathcal U$ on $Y$. Call a family
$V=(V_Y)$ in $\mathcal L$ admissible
if
\[
              \lim_{\mathcal U} H(V_Y)/Y\le\Psi R .
\]

Write $x(V)=\lim_{\mathcal U}
\partial(W_Y,V_Y)$, and as before
$b_V(C)=\lim_{\mathcal U}\partial(C,V_Y)$.

\begin{theorem}\label{thm:budget229}
The flag \eqref{eq:choice229} exists.
It satisfies
\begin{equation}\label{eq:cost229}
 \int_0^1 (1-r(C_\theta))\,d\theta=\lambda,\qquad
       1-r(C_\theta)\le\lambda/\theta
                      \quad(0<\theta<1).
\end{equation}
For every admissible family $V$
one has
\begin{equation}\label{eq:budget229}
       \int_0^1 b_V(C_\theta)\,d\theta\le x(V)+2\eta,
  \qquad
       (1-\theta)b_V(C_\theta)\le x(V)+2\eta .
\end{equation}
\end{theorem}
\begin{proof}
\proofstep{The flag}
By \eqref{eq:dec191} and submodularity,
\[
 H(P_b)\le C_{\mathcal F}
 \sum_{l=b}^{b+J_2-1}e^{-l}\longrightarrow0
 \qquad(b\to\infty).
\]
The rank of $P_b$
and each $\partial(C,P_b)$ for
a constant $C$ are independent of
$b$ by Proposition~\ref{prop:model186}
on the fixed finite expression,
using an attaining representative
of $C$ as in Subsection~\ref{sec:first191}.
Apply Theorem~\ref{thm:sort228} and
Corollary~\ref{cor:sort228} with
any free ultrafilter in $b$. The
largest unrestricted minimizer
there is itself constant. It
therefore equals the largest
minimizer of \eqref{eq:choice229},
independently of this ultrafilter.
This gives \eqref{eq:cost229}.

\proofstep{The bound at each center}
For any fixed $b$, use the second
interval argument of
Proposition~\ref{prop:conditional191}
at centers $-l$ for $b\le l<b+J_2$.

More explicitly, in the local
reduction $s$ use $P_b\subseteq Z(-l)$
and the directed triangle inequality
through $sW_Y$. The part from $sW_Y$
to $sV_Y$ is at most
$\partial(W_Y,V_Y)$. The other part
is at most the sum over the
fixed list of the reduced distances
between the individual entries of
$Z(-l)$ and $W_Y$, up to the loss
on the fixed intersection. Indeed
the two intersections have equal
rank so one may reverse the excess,
and the reduction of the moving
intersection is contained in the
intersection of the reduced entries.
The fixed loss tends to zero by
Lemma~\ref{lem:stack146}. Thus the
limiting weighted mean at each
center is at most
\[
      x(V)+J_1(P/\sigma)3U/M_2
                     \ \le\ x(V)+\eta
\]
by Theorem~\ref{thm:windows189}
with \eqref{eq:speed191}. The
center may be zero. Use
Lemma~\ref{lem:weigh146} to get
\[
          b_V(P_b)\le x(V)+\eta+
                      \frac{\Psi R}{J_2a_2}\le x(V)+2\eta .
\]
\proofstep{The integral bound}
Now $b_V$ is nonnegative, increasing,
submodular and $1$-Lipschitz on
$\mathcal L$ by the rank identities
and passage to the limit. Apply
\eqref{eq:flag228} to obtain the
integral bound. The pointwise one
follows by monotonicity.
\end{proof}

\subsubsection{The remaining signed estimate}

Let $L=\lceil e/\sigma\rceil$
and $C_i^*=C_{i/L}$ for $0\le i<L$.
A sufficient comparison is now
\begin{equation}\label{eq:target229}
   \inf_{V\ \mathrm{admissible}}\left[
       x(V)+\frac1L\sum_{i=0}^{L-1}
                    (b_B(C_i^*)-b_V(C_i^*))\right]
                                   \le4\eta .
\end{equation}
In particular the same prescribed
flag suffices for all $u$. One may
even work at just one member
$C^*=C_{\sigma/e}$, replacing
\eqref{eq:target229} by
\begin{equation}\label{eq:one229}
   \inf_{V\ \mathrm{admissible}}
       \big[x(V)+b_B(C^*)-\min(eR,b_V(C^*))\big]
                                \le4\eta ,
\end{equation}
where $0<\sigma\le1$.

\begin{corollary}\label{cor:target229}
Under \eqref{eq:target229} one has
\eqref{eq:cond191} with the same
parameters. Under \eqref{eq:one229}
one has
\begin{equation}\label{eq:weaker229}
   \mathcal B(u)\le7\sigma+
        \frac{eJ_1J_2(2P+\sigma)}{\sigma u}
                       \qquad(u>0).
\end{equation}
\end{corollary}

\begin{proof}
\proofstep{The entire flag}
Since both functions of $\theta$
are increasing,
\[
 \begin{aligned}
 \int_0^1 b_B(C_\theta)\,d\theta
       &\le\frac1L\sum_{i<L} b_B(C_i^*)+\frac{eR}{L},\\
 \frac1L\sum_{i<L} b_V(C_i^*)
       &\le\int_0^1 b_V(C_\theta)\,d\theta .
 \end{aligned}
\]
For the error use \eqref{eq:two229}
and telescope the endpoint
differences. Thus \eqref{eq:budget229}
and \eqref{eq:target229} bound
the first integral by $7\eta$.
Using the whole flag as competitors and applying
\eqref{eq:cost229}, we obtain
\[
 R\mathcal B(u)
 \le\int_0^1\left(b_B(C_\theta)+\frac{1-r(C_\theta)}{u}\right)d\theta
 \le 7\eta+\frac{\lambda}{u}.
\]
Thus $\mathcal B(u)\le7\sigma+\lambda/(Ru)$.

\proofstep{A single member}
For the single member, put
$\theta=\sigma/e$ and note that
\[
     \min(eR,b_V(C^*))\le
        (1-\theta)b_V(C^*)+\theta eR
                       \le x(V)+3\eta .
\]
Hence \eqref{eq:one229} gives
$b_B(C^*)\le7\eta$ and the
pointwise part of \eqref{eq:cost229}
gives \eqref{eq:weaker229}.
\end{proof}

There is no need in either
estimate to compare the entire
lattices of the two placements.
For example in \eqref{eq:one229}
put
\[
       \Lambda_\theta=
        \sup_{V\ \mathrm{admissible}}
               \big(\min(eR,b_V(C_\theta))-x(V)\big).
\]
Then $0\le\Lambda_{\sigma/e}\le3\eta$,
by taking the full space and by
\eqref{eq:budget229}. The missing
lower bound is
$\Lambda_{\sigma/e}\ge b_B(C^*)-4\eta$.
For any $\theta$ one always has
\[
     \min(eR,b_V(C_\theta))-x(V)
                 \le\partial(C_\theta,Z(0))
\]
by the directed triangle inequality
and joint shift invariance.

With
no height restriction, the choice
$V_Y=I^{[k]}(y_Y;\log Y)$ meets
both \eqref{eq:target229} and
\eqref{eq:one229}, by
\eqref{eq:first191} and the
invariance argument at the end
of Subsection~\ref{sec:first191}. Its
available height bound is still
quadratic in $Y$. Thus we have
reduced the list of tests, while
retaining a quantitative height
condition on the comparison.

\subsubsection{The equivalent problem for linear forms}

In the lattice of Subsection~\ref{sec:ultra188}
use the coordinate duality in the
finite spaces and write $X^\perp$
for the annihilator. It induces an
order-reversing isometry, since the
dimension formula interchanges
directed excess and its reverse
under annihilators. By
\eqref{eq:perp151} and the infimum
in \eqref{eq:height188} one has
$H(X^\perp)=H(X)$.

\begin{proposition}\label{prop:dual229}
For any constant $C$ and
$0\le s\le r(C)$,
\begin{equation}\label{eq:dual229}
 \sup_V\big(\min(s,b_V(C))-x(V)\big)
            =\sup_U\lim_{\mathcal U}
                                r(U_Y\cap W_Y^\perp).
\end{equation}
On the left $V$ is admissible.
On the right the family $U$ in
the dual lattice is admissible and
satisfies $r(U_Y)=s$ and
$U_Y\cap C^\perp=0$ for each $Y$.
In particular for $C=C^*$ and
$s=\min(eR,r(C^*))$ the right side
equals $\Lambda_{\sigma/e}$.
\end{proposition}
\begin{proof}
\proofstep{From $U$ to $V$}
From any such $U$ take $V_Y=U_Y^\perp$.
Then $\partial(C,V_Y)=s$ and
$\partial(W_Y,V_Y)=s-r(U_Y\cap W_Y^\perp)$,
giving one inequality.

\proofstep{From $V$ to $U$}
By admissibility, the set of $Y$ for which $H(V_Y)<\infty$
belongs to $\mathcal U$. Replace $V_Y$ by the full space outside
this set. This preserves admissibility, $b_V(C)$ and $x(V)$,
and allows the finite-height construction for every $Y$.
At a fixed $Y$ take
representatives of $C$ and
$V_Y^\perp$ attaining their heights.
In a finite space of dimension $N$
denote these by $C'$ and $T$.
Take $a=\min(\lfloor sN\rfloor,\dim C')$.
Intersect $T$ with coordinate
hyperplanes killing $T\cap (C')^\perp$,
using a set of pivot coordinates
on that intersection. This drops
exactly its dimension, since the
chosen coordinates have full rank
already on the intersection. The
surviving space is disjoint from
$(C')^\perp$. By further coordinate
cuts if necessary, keep a subspace
$T'$ of dimension
\[
   \min\big(a,\dim T-\dim(T\cap(C')^\perp)\big).
\]
Adjoin coordinate axes independent
modulo $(C')^\perp+T'$ until the
dimension is $a$. The axes span the quotient,
whose dimension is
\[
 N-\dim((C')^\perp+T')=\dim C'-\dim T'\ge a-\dim T'.
\]

For every coordinate subspace $E'$ and every $T''$,
submodularity gives
\[
 h_{\rm abs}(T''\cap E')+h_{\rm abs}(T''+E')
 \le h_{\rm abs}(T'')+h_{\rm abs}(E')=h_{\rm abs}(T'').
\]
Both heights on the left are nonnegative, so none of the
coordinate cuts or extensions increases height. The resulting spaces
give $U_Y$ with the required rank
and transversality in the inner limit,
since $N\to\infty$ and $s\le r(C)$.
They also satisfy $H(U_Y)\le H(V_Y^\perp)$.
The intermediate spaces $T'$ give
subspaces of $U_Y\cap V_Y^\perp$
of rank $\min(s,\partial(C,V_Y))$.
Their excess outside $W_Y^\perp$ is
at most $\partial(W_Y,V_Y)$ by
duality. Taking the outer limit
proves the other inequality.
\end{proof}

Thus, by Proposition~\ref{prop:dual229} with $C=C^*$ and
$s=\min(eR,r(C^*))$, \eqref{eq:one229} is equivalent to
\[
 \sup_U\lim_{\mathcal U} r(U_Y\cap W_Y^\perp)\ \ge\ b_B(C^*)-4\eta ,
\]
with $U$ as on the right of \eqref{eq:dual229}.
Only the height of $U_Y$ is constrained. No bound is required on
the height of $U_Y\cap W_Y^\perp$.

\begin{proposition}[A coordinate form of the transverse test]\label{prop:chart15}
In a finite coordinate space of dimension $n$ over $\overline{\Q}$
take subspaces $C,W$ and let $F=C^\perp$. In the dual space choose
a coordinate complement $E$ to $F$, and denote the remaining
coordinate space by $B$. There is a shear $S$ fixing $E$ and sending
$B$ onto $F$ with the following property. For every coordinate
subspace $I$ of $E$ and matrix $Z$ from $I$ to the remaining
coordinates, let $P_Z$ be the column matrix with identity on $I$
and entries $Z$ elsewhere. Put $U_Z=S\operatorname{im}P_Z$ and
$J_Z=U_Z^\perp$. If $M$ is a basis matrix for $W$, then
\begin{align*}
 n\partial(C,J_Z)&=\dim I,\qquad
 n\partial(W,J_Z)=\operatorname{rank}(M^{\mathsf T}SP_Z),\\
 \left|h_{\rm abs}(J_Z)-h_{\rm abs}(\operatorname{im}P_Z)\right|
 &\le h_{\rm abs}(C)+n\log 2 .
\end{align*}
Every subspace transverse to $F$ occurs as some $U_Z$.
\end{proposition}
\begin{proof}
Write $F=\{(Db,b):b\in B\}$ in $E\oplus B$, and set
$S(e,b)=(e+Db,b)$. The projection to $E$ of $\operatorname{im}P_Z$
is injective, so $U_Z\cap F=0$. Conversely, for any transverse
subspace $U$, project $S^{-1}U$ to $E$ and select independent rows
of this projection of number $\dim U$. Normalizing these rows to
the identity gives the asserted coordinates. The rank of the pairing
of $U_Z$ with $C$ is $\dim I$ by transversality, and its pairing
with $W$ has matrix $M^{\mathsf T}SP_Z$. This proves the first line.

Every minor of $S$ or $S^{-1}$ is zero or, up to sign, a minor of
$D$, allowing the empty minor. Indeed expand first along the selected
columns from $E$ and then along the remaining rows from $B$.
The minors of $D$ occur up to sign among the maximal minors of
$\binom{D}{1_B}$. On exterior powers the maximum entry norm of the
shear at a finite embedding is therefore bounded by the local
maximum norm of this vector of maximal minors. At an infinite
embedding the operator norm is at most the Euclidean norm of the
matrix entries, hence at most $2^n$ times the norm of the same
vector, since the exterior power has dimension at most $2^n$.
Apply these bounds to the exterior product of the columns of $P_Z$
and use the inverse for the reverse inequality. Summation in
\eqref{eq:height142} gives the claimed estimate by duality.
\end{proof}

Here is a sufficient matrix estimate for \eqref{eq:one229}.
Use the increased initial height allowance in the list-dependent
comparison following Proposition~\ref{prop:conditional191}, so
$b_B(C^*)\le\partial(C^*,W_Y)+\eta$. At each width use the
proposition with representatives of $C^*,W_Y$ and take
\[
 \dim I=\min\{\lfloor eRn\rfloor,n\partial(C,W)\}.
\]
One can choose $I$ so that some $Z_0$ gives
$M^{\mathsf T}SP_{Z_0}=0$. Indeed take a complement to
$W^\perp\cap F$ inside $W^\perp$, of dimension $n\partial(C,W)$,
and use a subspace of the prescribed dimension in the converse
construction. There is no height estimate for $Z_0$ from this argument.

It suffices to find matrices $Z$ for which, first taking the inner
limit and then the limit in $Y$,
\[
 \lim_{\mathcal U}\lim_{\mathcal U_0}
 \frac{h_{\rm abs}(\operatorname{im}P_Z)}{nT_0Y}\le\Psi R,\qquad
 \lim_{\mathcal U}\lim_{\mathcal U_0}
 \frac{\operatorname{rank}(M^{\mathsf T}SP_Z)}{n}\le3\eta .
\]
Indeed choose an attaining representative of $C^*$ of normalized
height zero. The shear defect disappears on division by $nT_0$,
so $J_Z$ gives an admissible family by \eqref{eq:height188}
(replace it by the full space outside a set in $\mathcal U$ if
the inner height limit is infinite there). Its excess against $C^*$
in the order $\partial(C^*,J_Z)$ is at least $b_B(C^*)-\eta$
in the limit since $b_B(C^*)\le eR$. The other excess contributes at
most $3\eta$, proving the assertion. In particular the second
bound follows from the same bound on
$\operatorname{rank}(Z-Z_0)/n$, by subtracting the two matrices
inside the rank. This formulation allows the projected domain
in $E$ to vary while preserving transversality.

A small difference between the height of a relation and that of
its vertical kernel need not give the matrix estimate above.
The following example allows arbitrary mixing among copies and
arbitrary finite extensions of the coefficient field.

\begin{proposition}[Height of approximate sections]\label{prop:sectioncost15}
For integers $a\ge2$ and $d\ge1$ consider the relation
\[
       \mathcal R_a=\{(x,y,z): ax=a^2y+z\},
       \qquad x,y,z\in\overline{\Q}^{\,d},
\]
with argument $x$, and let $K_a$ be its subspace with $x=0$. Then
\[
 h_{\rm abs}(\mathcal R_a)-h_{\rm abs}(K_a)
      =\frac d2\log\left(1+\frac{a^2}{1+a^4}\right).
\]
For any algebraic $d$ by $d$ matrices $U,V$ put
$r=\operatorname{rank}(a1_d-a^2U-V)$ and
$G=\{(x,Ux,Vx)\}$. If $2r\le d$, then
\[
 h_{\rm abs}(G)\ge(d-2r)\log(a-1)-\tfrac{d-r}{2}\log 3 .
\]
For $0\le2r\le d$ the coefficient $d-2r$ of $\log a$
is optimal up to an additive error $O(d)$ in the height.
\end{proposition}
\begin{proof}
The first identity follows by direct sums and duality from the
primitive vectors $(a,-a^2,-1)$ and $(0,1,-a^2)$ for one copy,
the first spanning the annihilator of the relation and the second
spanning the vertical kernel.

Set $P(t)=t1_d-t^2U-V$. The identity
\[
 P(t)-P(a)=(t-a)(1_d-(t+a)U)
\]
has an invertible right hand side over the rational function field,
as seen at $t=-a$. Thus $P(t)$ has rank at least $k=d-r$
over that field. Choose a nonzero minor $f(t)$ of size $k$.
It is divisible by $(t-a)^{k-r}$, since expanding its columns
about $P(a)$ gives zero whenever more than $r$ constant columns
are used.

Let $c$ be the leading coefficient of $f$, and let $w$ be the
vector of maximal minors of the matrix with block rows $1_d,U,V$.
Expanding the selected rows of $P(t)$ gives at most $3^k$ terms,
each a signed monomial times a minor of the stacked matrix on the
selected columns. Adjoin the identity rows for the omitted columns.
This gives a maximal minor up to sign, or zero for a repeated row.
The nonzero terms use distinct row sets, since the selected row
indices are distinct and the adjoined rows are fixed.
Consequently $|c|_v\le\|w\|_v$ at every finite embedding. At an
infinite embedding, Cauchy--Schwarz gives
$\max_{|t|=1}|f(t)|\le 3^{k/2}\|w\|_v$.
On the same circle $|t-a|\ge a-1$. The maximum modulus there
of $f(t)/(t-a)^{k-r}$ is at least $|c|_v$, by extracting its
leading coefficient by integration on the circle.
Combine the estimates, sum logarithms as in \eqref{eq:height142}
and use the product formula for $c$.

Finally take $r$ two-dimensional blocks with
\[
 P(t)=\begin{pmatrix}t&-1\\-t^2&t\end{pmatrix}.
\]
Each has rank one at $a$ and uses fixed integral $U,V$.
On the remaining $d-2r$ coordinates take $U=0,V=a$,
of graph height $\tfrac12\log(1+a^2)$ per coordinate.
Additivity gives the asserted upper estimate.
\end{proof}

This obstruction concerns general relations. An application to
$W_Y$ would have to use the structure of its defining equations.

\section{Slopes, residues and phases}\label{sec:grp53}

\sectionopening{In this section, we impose root conditions at many slopes in one relation, pass them through one change of basis, and construct lattice data to which this applies. Subsection~\ref{sec:lang230} splits the equation \eqref{eq:lang230} over the truncated ring $J$ (Lemma~\ref{lem:split230}). Subsection~\ref{sec:jet231} builds from it one relation for each array of orders, together with one automorphism bringing all values close to submodules with prescribed zeros (Theorem~\ref{thm:jet231}). Subsection~\ref{sec:weight232} transfers such bounds to coefficient tests (Proposition~\ref{prop:weight232}), and Subsection~\ref{sec:arity233} shows that a bounded number of copies in the domain suffices (Proposition~\ref{prop:arity233}). Subsection~\ref{sec:dual234} constructs two lattices whose pairing has asymptotically the phase $\angle_p(a(x)d(y))$ (Proposition~\ref{prop:dual234}), and Subsection~\ref{sec:phase235} proves equidistribution and phase estimates on them (Lemmas~\ref{lem:mesh235} and~\ref{lem:phase235}).}

\subsection{Several slopes in the same relation}
\label{sec:lang230}

\sectionopening{In this subsection, we prepare the comparison of root conditions that run in different directions, as needed for a possible second placement. We return to the equation of Subsection~\ref{sec:lang172}. That subsection treated a single slope and Subsection~\ref{sec:pencil173} used a pencil; here we impose conditions at many slopes in one relation. Lemma~\ref{lem:split230} splits the equation \eqref{eq:lang230} over the ring $J$ of the chosen slopes and identifies its branches with those of Subsection~\ref{sec:lang172}. It is used in Subsection~\ref{sec:jet231}.}

We start with a polynomial in one
variable with zeros at slopes $s$
modulo a prime $p$. The resulting
polynomial has zeros in a second variable,
with a rule read on the lines
\[
                 (a,k+sa)\in\mathbb F_p^2 .
\]
A single relation must work before
the slopes are chosen, and one
change of basis must work for all
the prescribed rules. We work over
truncated valuation rings. This
will exhibit the exact precision
and the order of the limits in
this part of the comparison.

Let $E=\mathcal O/(p^D)$ with
$\mathcal O$ as in Subsection~\ref{sec:ram224}
and $D\ge1$ integral. We use
$\ell(E)=1$. For $a\in\mathbb F_p$
write $[a]\in\{0,\ldots,p-1\}$
for its integer representative.

Use variables $c,x,z$ and the
equation
\begin{equation}\label{eq:lang230}
                   z^p-z=(c-c^p)x .
\end{equation}
At $x=[a]+U$ we want the branch
which at $U=0$ reduces modulo $p$
to $[k]-c[a]$. The signs ensure that
over $c=[s]$ the branch indexed by
$k+sa$ has value $k$ modulo $p$
at $x=[a]$.

Write $Z_{a,k}(c,U)$ for this
solution of \eqref{eq:branch172}
in the renamed variables. We may
take it as a series in $E[c][[U]]$
since the branches are compatible
under truncation by uniqueness.
For $0\le i<p$, $r\ge0$,
Lemma~\ref{lem:degree172}, applied with
$x$-width at least $\max(D+1,r+1)$
and $c$-width one, gives
\begin{equation}\label{eq:deg230}
        \deg_c[U^r] Z_{a,k}^i
                              \le p-1+p(D-1+r).
\end{equation}

Now fix integers $\gamma_s\ge0$
of positive sum $L'$, and write
\[
       \Gamma(c)=\prod_{s\in\mathbb F_p}
                (c-[s])^{\gamma_s},\qquad
       J=E[c]/(\Gamma),\qquad
       h=D-1+\max_s\gamma_s .
\]

\begin{lemma}\label{lem:split230}
In $J$ one has $(c-c^p)^h=0$.
Write $\zeta_k(x)=Z_{0,k}(c,x)$
in $J[[x]]$. Then $\zeta_k^i$ is a
polynomial of degree $<h$ for
every integer $i\ge0$. The
$\zeta_k$ are $p$ roots of
\eqref{eq:lang230} giving the
isomorphism
\begin{equation}\label{eq:split230}
 J[x,z]/(z^p-z-(c-c^p)x)
                \ \longrightarrow\ \prod_{k\in\mathbb F_p} J[x]
\end{equation}
by substitution. In
$J_s=E[c]/((c-[s])^{\gamma_s})$
for $\gamma_s>0$ one has
\begin{equation}\label{eq:branch230}
       \zeta_k([a]+U)=Z_{a,k+sa}(c,U)
                             \qquad\text{in }J_s[[U]] .
\end{equation}
\end{lemma}
\begin{proof}
By pairwise comaximality,
$J=\prod_{s:\gamma_s>0}J_s$.
In $J_s$ we have $c-c^p\in(p,c-[s])$, so
\[
 (c-c^p)^h\in(p,c-[s])^h=0.
\]
At $a=0$
each iterate for \eqref{eq:branch172}
is a polynomial in $(c-c^p)x$.
Therefore so is each of its powers.
All terms of $x$-degree $\ge h$
vanish after reduction in $J$, so
the stabilized coefficients give
the degree bound.

Modulo $(p,c-[s])$ in $J_s$ the
roots reduce to $k$. The evaluation
matrix is invertible by the same
Vandermonde argument as for
\eqref{eq:phi172}. This proves
\eqref{eq:split230} since
\eqref{eq:lang230} is monic of
degree $p$ in $z$. Over each $J_s$,
\eqref{eq:branch230} is exactly
\eqref{eq:match172}, using
$[k+sa]-[s][a]\equiv [k]\pmod p$.
\end{proof}

\subsection{A common linear relation for the slope conditions}
\label{sec:jet231}

\sectionopening{In this subsection, we construct, for prescribed orders $o_\lambda$ on $\mathbb F_p^2$, one linear relation $\mathcal R_\lambda$ for each index $\lambda$, imposing these orders on the branches $Z_{a,l}$ of Subsection~\ref{sec:lang230}. The relations do not depend on $\Gamma$. Theorem~\ref{thm:jet231} bounds their values from below, and shows that for every $\Gamma$ as in Subsection~\ref{sec:lang230} one automorphism brings all values close to submodules defined by prescribed zeros in $x$. This uses Lemma~\ref{lem:split230}.}

Fix integral widths $N\ge1$ and
$M\ge L\ge1$. For a variable $x$
let $P_N(x)$ denote the polynomials
of degree $<N$ over $E$. Use the
module
\[
    \mathcal F_L=
        P_L(c)\otimes_E P_N(x)\otimes_E P_p(z),
                   \qquad \ell(\mathcal F_L)=pLN .
\]
We identify the last factor also
with the $p$ coordinates indexed
by $k\in\mathbb F_p$. For a finite
list of indices $\lambda$ prescribe
integer cutoffs $0\le n_\lambda\le N$
and integer orders
$0\le o_\lambda(a,l)\le O$ on
$\mathbb F_p^2$. Suppose
\begin{equation}\label{eq:wide231}
            L+p(D+O)\le M ,\qquad
       d_\lambda=\sum_{a,l}o_\lambda(a,l).
\end{equation}
Fix an integer $0\le H<N$ to account
for the increase of the $x$-degree
in the substitution. The construction
up to this point is independent of
the choice of $\Gamma$.

\begin{theorem}\label{thm:jet231}
There exist $E$-linear relations
\[
    \mathcal R_\lambda\subset
        P_M(c)^{\oplus d_\lambda}\oplus\mathcal F_L
\]
with the following properties.
For $K\subseteq P_M(c)$ put
\[
 \mathcal R_\lambda(K)=
 \{f\in\mathcal F_L:\exists x\in K^{\oplus d_\lambda},
                 \ (x,f)\in\mathcal R_\lambda\}.
\]
For any submodule $K$ we have
\begin{equation}\label{eq:low231}
       \ell(\mathcal R_\lambda(K))
        \ge pL(n_\lambda-H)^+
                    -d_\lambda(M-\ell(K)).
\end{equation}

Take any $\Gamma$ from
Subsection~\ref{sec:lang230} with $L'\le M$
and $h\le H$, and put
$K_\Gamma=V_M(\Gamma)$.
For any $b:\mathbb F_p\to\mathbb F_p$
there exists an automorphism $U$ of
$\mathcal F_L$ such that \eqref{eq:bound231}
below holds for every
index $\lambda$ and every list of nonnegative
integral orders $\psi_j$ satisfying
\begin{equation}\label{eq:follows231}
    \psi_j\le o_\lambda(j+b(k),k+s(j+b(k)))
       \qquad (k,j\in\mathbb F_p,\ \gamma_s>0).
\end{equation}
Namely with $d_\psi=\sum_j\psi_j$,
$L_\psi=\#\{j:\psi_j>0\}$,
$G_\psi(x)=\prod_j(x-[j])^{\psi_j}$
and
\[
     \mathcal G_{\lambda,\psi}
        =P_L(c)\otimes V_{n_\lambda}(G_\psi)
                            \otimes E^p ,
\]
one has
\begin{equation}\label{eq:bound231}
\begin{split}
   d\big(U\mathcal R_\lambda(K_\Gamma),
                     \mathcal G_{\lambda,\psi}\big)
 \le{}& pLH+2pN|L-L'|
                  +(d_\lambda L'-pLd_\psi)^+\\
      &+pL(D-1)L_\psi .
\end{split}
\end{equation}
\end{theorem}

\begin{proof}
\proofstep{The relations and \eqref{eq:low231}}
Restrict $f\in\mathcal F_L$ to
$x$-degree $<(n_\lambda-H)^+$.
For each $(a,l)$ form
the following $o_\lambda(a,l)$
polynomials in $c$,
\begin{equation}\label{eq:jets231}
     [U_0^r] f(c,[a]+U_0,Z_{a,l}(c,U_0)),
                       \qquad 0\le r<o_\lambda(a,l).
\end{equation}
They belong to $P_M(c)$.
Indeed the degree of a contributing
coefficient is bounded by
$L-1+(p-1)+p(D-1+r)$
by \eqref{eq:deg230}, which is
less than $M$ by \eqref{eq:wide231}.
Take the pairs consisting of this tuple and $f$.
On the indicated space of polynomials $f$, let
$A$ send $f$ to the tuple in \eqref{eq:jets231}.
Then
\[
 \mathcal R_\lambda(K)=\ker\bigl(f\mapsto
 A(f)\bmod K^{\oplus d_\lambda}\bigr).
\]
The image has length at most
$d_\lambda\ell(P_M(c)/K)$, proving \eqref{eq:low231}.

\proofstep{The automorphism on $\mathcal F_{L'}$}
Next identify $J=E[c]/(\Gamma)$
with $P_{L'}(c)$ as modules by
monic division. On $\mathcal F_{L'}$
use the isomorphism
\eqref{eq:split230} modulo $x^N$,
writing each component by its
unique representative of degree
$<N$ in $x$. In component $k$ apply
the further isomorphism
$x\mapsto x+[b(k)]$ on representatives.
Translation is applied \emph{after}
taking representatives. It need
not preserve the ideal $(x^N)$.
Write $\Phi$ for the resulting
automorphism of $\mathcal F_{L'}$.

\proofstep{Extension to $\mathcal F_L$}
Use the usual inclusions by degree
for the spaces $\mathcal F_L$ and
$\mathcal F_{L'}$. There is an
automorphism $U$ of $\mathcal F_L$
agreeing with $\Phi$ on
\[
  \mathcal H=
       \{f\in\mathcal F_L\cap\mathcal F_{L'}:
                           \Phi f\in\mathcal F_L\},
 \qquad
  \ell(\mathcal F_L/\mathcal H)
                      \le pN|L-L'| .
\]
For $L'\le L$ the submodule is
$\mathcal F_{L'}$. For $L'> L$
use the map from $\mathcal F_L$
to $\mathcal F_{L'}/\mathcal F_L$
induced by $\Phi$ to get the bound.

For the extension, let $\pi$ be a
uniformizer and $d$ the length
of $E$ before normalization.
By the diagonalization of
Subsection~\ref{sec:loss220}, in a suitable
basis $e_i$ the submodule is
generated by $\pi^{a_i}e_i$
for some of the indices and
$0\le a_i<d$. Their images under
the injection are $\pi^{a_i}v_i$
for integral vectors $v_i$, since
they are killed by $\pi^{d-a_i}$.
The $v_i$ are independent modulo
$\pi$. Indeed $\pi^{d-1}v_i$ are
the images of the independent
socle vectors $\pi^{d-1}e_i$,
where independence is over the
residue field. Thus we may extend
the $v_i$ to a basis by lifting
a completion over the residue field.
Sending $e_i$ to $v_i$ on the
specified indices gives the required
extension.

\proofstep{Divisibility}
Consider $f\in\mathcal H\cap
\mathcal R_\lambda(K_\Gamma)$.
Substitution of $\zeta_k$ gives
degree $<n_\lambda$ in $x$, by
the degree bound $<h$ for each
power, the initial restriction on
$f$ and $h\le H$. Thus no term was
discarded in truncating modulo $x^N$.
Before translation the Taylor
coefficients of orders
$<o_\lambda(a,k+sa)$ vanish at
$x=[a]$ in $J_s$, by
\eqref{eq:branch230} and the
conditions \eqref{eq:jets231}.
Taking $a=j+b(k)$ and using
\eqref{eq:follows231}, we obtain
divisibility of the translated
component by
\[
          (x+[b(k)]-[j+b(k)])^{\psi_j}
\]
in every $J_s$ with $\gamma_s>0$,
hence in $J$. Since the factor
is monic with coefficients in $E$,
this is coefficientwise divisibility
in the basis $1,c,\ldots,c^{L'-1}$,
by taking remainders. Only the
first $\min(L,L')$ coordinates are
used by $\Phi f=Uf$.

\proofstep{Remainders}
For each $j$ the indicated factor
uses either $x-[j]$ or $x-[j]+p$.
As in Lemma~\ref{lem:wrap172}, the
possible remainders after imposing
the order at $[j]$ have length
at most $(D-1)/2$ per nonzero
order and coordinate, since their
coefficients at degrees $\psi_j-i$
in $x-[j]$ belong to $p^i E$ for
$1\le i\le\psi_j$. Here
$\ell(p^i E)=(1-i/D)^+$.
Summing over the $p$ components,
$L$ coordinates and $L_\psi$ nodes
and including the contribution of
$\mathcal F_L/\mathcal H$, the image of
$U\mathcal R_\lambda(K_\Gamma)$
modulo $\mathcal G_{\lambda,\psi}$
has length at most
\[
          pN|L-L'|+\tfrac12 pL(D-1)L_\psi .
\]

\proofstep{Conclusion}
If $n_\lambda\le d_\psi$ the target
is zero and this already suffices.
Otherwise its length is
$pL(n_\lambda-d_\psi)$. The source
length is at least
$pL(n_\lambda-H)-d_\lambda L'$
by \eqref{eq:low231}. For source $S$ and target $T$,
\[
 d(S,T)=2\ell(S/(S\cap T))+\ell(T)-\ell(S).
\]
Substitution gives \eqref{eq:bound231}.
\end{proof}

When $L=L'$ no extension of a
partial isomorphism is needed.
In this case there is also exact
containment in a free summand,
\begin{equation}\label{eq:contain231}
       U\mathcal R_\lambda(K_\Gamma)
                           \ \subseteq\ \mathcal G_{\lambda,\psi^-},
            \qquad \psi^-_j=(\psi_j-D+1)^+ .
\end{equation}
Indeed the remainders just computed
are zero in degrees below $\psi^-_j$.
Use the simultaneous vanishing at
all nodes, which are pairwise
comaximal. This slightly larger
space can be useful when tensoring
by a coefficient submodule that
is not free.

\subsection{Coefficient tests over the truncated ring}
\label{sec:weight232}

\sectionopening{In this subsection, we transfer bounds in rank distance to coefficient tests. Over a field such a bound can often be multiplied by the rank of a coefficient projection. For the truncated rings used here this deduction needs some care, as the example below shows. Lemma~\ref{lem:weight232} gives the estimate when the comparison side consists of free summands, and Proposition~\ref{prop:weight232} applies it to the relations of Theorem~\ref{thm:jet231}. The result is used in Subsection~\ref{sec:arity233}.}

Let $B$ be a free $E$-module
of rank $b\ge1$ and let $A_i$ be free
$E$-modules of finite ranks for a
finite list of indices $i$.
Given
$C\subseteq\bigoplus_i A_i$,
write $C_i$ for its image in $A_i$.
For $X_i\subseteq B$ define
\[
 \begin{aligned}
     w(C)&=\sum_i\ell(C_i),\\
     \mathcal S(C,\mathbf X)
         &=(C\otimes B)\cap
                     \bigoplus_i(A_i\otimes X_i),\\
     s(C,\mathbf X)&=\ell(\mathcal S(C,\mathbf X))/b .
 \end{aligned}
\]
All tensors are over $E$ and the
intersections are in
$\bigoplus_i(A_i\otimes B)$.

For every automorphism $\phi$ of $B$,
\[
 s\big(C,(\phi X_i)_i\big)=s(C,\mathbf X).
\]
If the summands belong to several
different polynomial coordinates,
one may vary them one at a time.

Here each summand uses at most one
condition in each coordinate.
Tensor $A_i$ and $C$ with the
remaining full factors and intersect
the enlarged $C$ with the remaining
summand conditions before applying
the test. Each projected length
increases by at most the product
of the remaining full ranks as a
factor. This cancels on dividing
by those ranks in the normalized
test.

For a single summand with $E=\mathbb Z/p^2$,
$A_i=B=E$, $C=X_i=pE$ and $Y_i=0$,
$s(C,\mathbf X)-s(C,\mathbf Y)=1/2$,
whereas $w(C)d(X_i,Y_i)=1/4$.
The following estimate uses a free
summand on the comparison side.

\begin{lemma}\label{lem:weight232}
For each $i$ let $W_i\subseteq W_i^+$
be free summands of $B$ with
$X_i\subseteq W_i^+$. Put
\[
  \alpha_i=\ell(W_i^+/W_i)/b,\qquad
  \beta_i=\ell(W_i/(W_i\cap X_i))/b .
\]
Then
\begin{equation}\label{eq:weight232}
 -\sum_i\beta_i\ell(C_i)
       \le s(C,\mathbf X)-s(C,\mathbf W)
       \le\sum_i\alpha_i\ell(C_i).
\end{equation}
\end{lemma}
\begin{proof}
For the upper bound enlarge each
$X_i$ to $W_i^+$ and then take
remainders modulo $W_i$. The kernel
on solutions is $\mathcal S(C,\mathbf W)$
and each image is in
$C_i\otimes (W_i^+/W_i)$. Indeed the
pair of summands splits simultaneously
by restricting a retraction from $B$
onto $W_i$ to $W_i^+$ and extending
bases. Thus the coordinate intersection
and projection are computed on copies
of $C_i$. This gives the upper bound.

For the lower bound map solutions
for $\mathbf W$ to remainders modulo
the $X_i$ in each summand. The kernel is
contained in $\mathcal S(C,\mathbf X)$.
The projection to summand $i$ before
reduction lies in $C_i\otimes W_i$
because $W_i$ splits. Diagonalize
$C_i$ inside $A_i$ with summands
$\pi^a E$ in separate coordinates,
where $\pi$ is a uniformizer and $d$
the unnormalized length of $E$.
With $Q_i$ the image of $W_i$ in
$B/X_i$, the image in each such
coordinate lies in $\pi^a Q_i$.

For any finite module $Q$, multiplication by $\pi$ gives surjections
\[
 \pi^j Q/\pi^{j+1}Q\twoheadrightarrow
 \pi^{j+1}Q/\pi^{j+2}Q.
\]
The first $a$ of the $d$ layers thus account for
at least $a/d$ of the length of $Q_i$. Hence
\[
       \ell(\pi^a Q_i)
                \le(1-a/d)\ell(Q_i)
                     =\ell(\pi^a E)b\beta_i
                         \qquad(0\le a\le d).
\]
Sum over the diagonal coordinates
and the summands and divide by $b$.
\end{proof}

\begin{proposition}\label{prop:weight232}
In Theorem~\ref{thm:jet231}, the
right side of \eqref{eq:bound231}
divided by $pLN$ also bounds the
absolute change in the coefficient
tests per unit of weight, using the
maximum of these error bounds among
the summands. More precisely, select
for each $i$ an index $\lambda$ and a
list of orders $\psi$ satisfying
\eqref{eq:follows231}, with a common
$\Gamma$ and $b(k)$, and put
\[
       X_i=\mathcal R_\lambda(K_\Gamma),
            \qquad W_i=\mathcal G_{\lambda,\psi}.
\]
If $\epsilon_i$ denotes the right
side of \eqref{eq:bound231} divided
by $pLN$, then
\[
      |s(C,\mathbf X)-s(C,\mathbf W)|
                       \le\sum_i\epsilon_i\ell(C_i).
\]
The result remains true for target
orders $\psi'_j\ge\psi_j$, on adding
$\sum_j(\psi'_j-\psi_j)/N$ to
$\epsilon_i$ in the corresponding summand.
\end{proposition}

\begin{proof}
Apply the common automorphism $U$
of Theorem~\ref{thm:jet231} to the
$X_i$. For these transformed summands
$\beta_i\le\epsilon_i$ by
\eqref{eq:bound231}. To construct
$W_i^+$, first use
$G^+=\mathcal G_{\lambda,\psi^-}$
of \eqref{eq:contain231}.
This contains $W_i$ and
$U(X_i\cap\mathcal H)$ by the
remainder calculation, even for
$L\ne L'$. Its rank exceeds the
rank of $W_i$ by at most
$pL(D-1)L_\psi$ by monic division.

In the proof of
Theorem~\ref{thm:jet231} the quotient
$\mathcal F_L/\mathcal H$ embeds in
a free module of rank $pN|L-L'|$.
Consequently $X_i/(X_i\cap\mathcal H)$
has at most that many generators by
diagonalization. The image of $U X_i$
in $\mathcal F_L/G^+$ needs at most
as many generators. Since this last
ambient quotient is free, the image
lies in a free summand of rank at
most $pN|L-L'|$ by diagonalizing
a matrix of the generators. Take the
preimage of that summand for $W_i^+$.
It splits and has
\[
         \ell(W_i^+/W_i)
                  \le pL(D-1)L_\psi+pN|L-L'| .
\]
This gives $\alpha_i\le\epsilon_i$,
proving the main assertion by
Lemma~\ref{lem:weight232}.

For the changed orders use that lemma
again with nested monic summands.
Their normalized rank difference
is at most the stated additional
error by monic division.
\end{proof}

\subsection{A fixed number of copies in the domain}
\label{sec:arity233}

\sectionopening{In this subsection, we show that the number of copies of a space of the target rank needed to impose the equations \eqref{eq:jets231} is bounded, although the number of these equations can grow with the widths. Proposition~\ref{prop:arity233} gives the precise statement, including the rounding errors. It combines Theorem~\ref{thm:jet231} with Proposition~\ref{prop:weight232}, and its numerical data are produced in Subsection~\ref{sec:dual234}.}

Fix integers $m\ge2$, $B\ge1$,
and real $0<\theta<1$, $\kappa\ge0$.
At a fixed prime choose widths
$M,N\to\infty$, both divisible
by $m$, with
\[
      M/N\longrightarrow \omega>2p\kappa,
                          \qquad D/N\longrightarrow0 .
\]
Use $L=M/m$ and $H=\lfloor\theta N\rfloor$.
For each index $\lambda$ take an array
$0\le O_\lambda(a,l)\le\kappa$ on
$\mathbb F_p^2$, with
\[
   M_\lambda=\frac1p\sum_{a,l}O_\lambda(a,l)
                         \le B .
\]
The cutoff in the target will be
the full width $N$. Use
$o_\lambda(a,l)=\lfloor N O_\lambda(a,l)\rfloor$.
Condition \eqref{eq:wide231} holds
for large widths since $L\le M/2$.

Take real $\gamma_s\ge0$ with
$0<\sum_s\gamma_s\le1$ and
$\omega\max_s\gamma_s<\theta$.
Use the polynomial
\[
       \Gamma_M(c)=
               \prod_s(c-[s])^{\lfloor M\gamma_s\rfloor}.
\]
The degree $L'$ is eventually
positive, $L'\le M$, and
$D-1+\max_s\lfloor M\gamma_s\rfloor\le H$.
Let $J_0\subseteq\mathbb F_p$
be a set of nodes. For each
$\lambda$ let $0\le u_{\lambda,j}\le1$
be supported on $J_0$.

\begin{proposition}\label{prop:arity233}
There are relations constructed
from the arrays alone at the
specified widths, with $mB$ copies in
the domain, each copy and the target
of rank $pLN$. On each copy impose the condition
\begin{equation}\label{eq:copy233}
               V_M(\Gamma_M)^{\oplus pN/m}.
\end{equation}
Suppose for some $b:\mathbb F_p\to
\mathbb F_p$ and $\delta\ge0$
one has for every $\lambda$,
every $k,j$ and every $s$ with
$\gamma_s>0$
\begin{equation}\label{eq:table233}
\left| O_\lambda(j+b(k),k+s(j+b(k)))
                  -u_{\lambda,j}\right|
                         \le \delta\,\mathbf 1_{J_0}(j) .
\end{equation}
Then after a single automorphism
the values for all indices $\lambda$ differ
from
\[
    P_L(c)\otimes V_N\left(
      \prod_j(x-[j])^{\lfloor N u_{\lambda,j}\rfloor}
                                     \right)\otimes E^p
\]
by normalized distance at most
\begin{equation}\label{eq:err233}
   \theta+3\delta |J_0|+(2+B)
                     \left|m\sum_s\gamma_s-1\right|
       +\frac{2mp}{M}+\frac{(D+1)p}{N} .
\end{equation}
The absolute error in a coefficient
test as in Subsection~\ref{sec:weight232}
is bounded by the same number
times its weight, with arbitrary
repetitions of the indices.
\end{proposition}

\begin{proof}
\proofstep{Grouping the copies}
The number of coordinates in the domain
of rank $M$ in Theorem~\ref{thm:jet231}
satisfies $d_\lambda\le BpN$.
Add unused coordinates up to $BpN$
and group them into $mB$ blocks
of $pN/m$ coordinates. Each block
has rank $MpN/m=pLN$, since
\[
 (BpN)M=(mB)(pN/m)M=(mB)pLN.
\]
Thus \eqref{eq:copy233} gives
exactly the original condition.
This grouping uses no $\gamma_s$
or choice of $b$.

\proofstep{Masses}
For a fixed active $s$, as $k,j$
vary the two arguments in
\eqref{eq:table233} run bijectively
through the array. The inverse is
\[
 (a,l)\longmapsto (k,j)=(l-sa,a-b(l-sa)).
\]
Hence
\[
        M_\lambda\le \sum_j u_{\lambda,j}+\delta|J_0|.
\]
Apply Theorem~\ref{thm:jet231}
with $\psi_j=\lfloor
 N(u_{\lambda,j}-\delta)^+\rfloor$,
which satisfies \eqref{eq:follows231}
by \eqref{eq:table233}. Now
\[
    \frac{d_\lambda}{pN}\le M_\lambda,
 \quad \frac{d_\psi}{N}\ge\sum_j u_{\lambda,j}
                                      -\delta |J_0|-p/N,
 \quad 0\le m\sum_s\gamma_s-\frac{L'}L\le\frac{mp}{M}.
\]
It follows that the positive part
in \eqref{eq:bound231} divided by
$pLN$ is at most
$2\delta |J_0|+p/N+B|m\sum_s\gamma_s-1|$.

\proofstep{Error terms}
Restoring the original floors in
the target changes the normalized
distance by at most $\delta|J_0|+p/N$.
The other three terms in
\eqref{eq:bound231} contribute at most
\[
    \theta+2\left|m\sum_s\gamma_s-1\right|
               +\frac{2mp}{M}+\frac{(D-1)p}{N}.
\]
Adding gives \eqref{eq:err233}
by the triangle inequality and
Proposition~\ref{prop:weight232}.
The argument is pointwise once
the two width conditions hold.
In particular no coefficient
dimension occurs in the error
per unit weight.
\end{proof}

For a collection of candidate
arrays with no a priori mass bound,
one may set $O_\lambda=0$ whenever
the original $M_\lambda>B$ before
forming any relation. If
\eqref{eq:table233} holds for the
original arrays and
$\sum_j u_{\lambda,j}+\delta|J_0|\le B$,
the mass calculation in the proof
shows that none was replaced.
This permits a choice of the
relations before the particular
test giving the masses.

The normalized tests of these
targets agree with those of the
individual spaces $V_N$ in the
displayed product. Indeed the
common full factors give $pL$
independent copies of the same
equations and multiply the
normalizing denominator by the
same $pL$.

\subsection{Two lattices with compatible residue directions}
\label{sec:dual234}

\sectionopening{In this subsection, we produce numerical data for Proposition~\ref{prop:arity233}. The two integer variables indexing the array will come from a lattice direction and an additive phase, and it matters that their product in the residue field gives the phase of the pairing of two lattices. Proposition~\ref{prop:dual234} constructs the two lattices, from the constructions of Theorem~\ref{thm:lattice152} and Proposition~\ref{prop:pair174}. Their phases are studied in Subsection~\ref{sec:phase235}.}

Use the number field action, integral
generator $T_0$, shape constant and
directions of Subsection~\ref{sec:lattice152}.
On the dual side use $T_0^{\mathsf T}$
as the action of the same generator.
One can also twist that side by a
fixed signed permutation $J$, using
$J T_0^{\mathsf T}J^{-1}$ and multiplying
the dual lattice matrix on the left
by $J$. The shape constant is unchanged.

Take degree-one primes $(p,\iota)$
of $F$ tending to infinity as in
Proposition~\ref{prop:prime133},
omitting the discriminant of the
minimal polynomial $f$ of the
chosen generator $\vartheta$.
Use $\lambda=\overline{\iota(\vartheta)}$.

Write $\mathbb T=\A/\Q$ for the
additive quotient by the diagonal
rationals and $\langle\cdot\rangle$
for its projection. For $j\in\mathbb F_p$
define
\begin{equation}\label{eq:angle234}
  u_{p,v}=\begin{cases}
     1&v=p,\\
     1/p&v\ne p,
  \end{cases}
         \qquad \angle_p(j)=\langle[j]u_p\rangle .
\end{equation}
In particular the real component
of $u_p$ is $1/p$.
The angle map need not be additive.
However, if $z\in\Q$ is integral
at $p$, then
\begin{equation}\label{eq:phase234}
        \langle z u_p\rangle-\angle_p(\bar z)
                                \longrightarrow0
\end{equation}
uniformly in $z$. Indeed subtract
the rational $(z-[\bar z])/p$ from
$(z-[\bar z])u_p$. The result
vanishes away from $p$ and belongs
to $\mathbb Z_p$ there. Any fixed
neighborhood of zero contains all
such adeles for large $p$. In
particular
\[
 \angle_p(i)+\angle_p(j)-\angle_p(i+j)\longrightarrow0
 \qquad\text{uniformly in }i,j\in\mathbb F_p .
\]

\begin{proposition}\label{prop:dual234}
Let $D,D'>0$ satisfy $DD'=p$
and $D,D'\to\infty$. There are
stable matrices $g,h$ for the two
actions with the following properties,
using the untwisted convention for $h$.
\begin{enumerate}
\item The densities are $D,D'$,
respectively. The points are shaped
at $D^{1/n},(D')^{1/n}$, and
\[
       \|g_\infty\|_{\max}\ll D^{-1/n},
       \qquad \|h_\infty\|_{\max}\ll (D')^{-1/n}.
\]
\item There are nonzero residue
rows $\alpha,\beta$ for the two
rational actions on the source,
each an eigenrow with eigenvalue
$\lambda$. On rational columns
integral at $p$ put
\[
                a(x)=\alpha\bar x,\qquad d(y)=\beta\bar y.
\]
Then, uniformly over such columns,
\begin{equation}\label{eq:pair234}
        \langle (hy)^{\mathsf T}gx\rangle
                 -\angle_p(a(x)d(y))\longrightarrow0 .
\end{equation}
For any fixed compact set in
$\A^n$ and sufficiently large $p$,
the columns with $gx$ there are
integral at $p$, and $a$ is
injective on them. The analogous
assertion holds for $hy$ and $d$.

\item Each residue row lifts to a
nonzero integral direction. The lifts
can be required to lie in any given
nonempty subsets open on lines of
the respective spaces of directions.
\end{enumerate}
\end{proposition}

\begin{proof}
\proofstep{The basis $B$}
Apply the congruence and basis
construction in the proof of
Theorem~\ref{thm:lattice152} with
identity lattice matrix, initial
action $T_0^{\mathsf T}$, and any
fixed nonzero integral direction for
that action. There $G=I$, $T=T_0$
and the initial density is one.
It gives a nonzero row $\alpha$ with
$\alpha\bar T_0=\lambda\alpha$ and
an integral matrix $B$ with
\[
    B\mathbb Z^n=\{x\in\mathbb Z^n:\alpha\bar x=0\},
       \quad |\det B|=p,\quad
               \|B\|_{\max}\le S p^{1/n},
\]
where $S$ is the shape constant.
By \eqref{eq:pair174} and its proof,
with the same basis,
\[
      A=p B^{-1}\ \text{ is integral},\quad
      \Theta'=B^{-1}T_0 B\ \text{ is integral},\quad
      \bar A=\beta^{\mathsf T}\alpha
\]
for a nonzero row $\beta$ with
$\beta\bar\Theta'{}^{\mathsf T}
=\lambda\beta$. In fact the kernel
of $\bar B$ is spanned by
$\beta^{\mathsf T}$, so the row
space of $\bar B$ is exactly the
annihilator of $\beta^{\mathsf T}$.
The cofactor formula gives
\[
 \|B^{-1}\|_{\max}\le
 \frac{(n-1)!(S p^{1/n})^{n-1}}p\ll p^{-1/n}.
\]

\proofstep{The matrices $g,h$}
Set $g_\infty=D^{-1/n}I$, $g_f=I$,
and take
\[
    h_\infty=D^{1/n}B^{-\mathsf T},\qquad
    h_\ell=B^{-\mathsf T}\quad(\ell\ne p),\qquad
    h_p=M_p^{-\mathsf T},
\]
where $\ell$ denotes a finite place
and $M_p$ is the integral invertible
matrix from the finite component
construction of
Proposition~\ref{prop:pair174}.
There $T_0 M_p=M_p\Theta'$.
Thus $T_0^{\mathsf T}h=h\Theta'{}^{\mathsf T}$
at every place, and the finite part of
$h$ is integral invertible. The
determinants give the stated densities.
The bounds on $B,B^{-1}$ give the
asserted real sizes including
$\|h_\infty^{-1}\|_{\max}\le S(D')^{1/n}$.

\proofstep{The pairing}
Away from $p$ the pairing equals
$y^{\mathsf T}Ax/p$. At $p$ it is
integral, so it differs from
$(y^{\mathsf T}Ax) u_p$ by an
adele supported at $p$ with integral
component. Use \eqref{eq:phase234}
and $\bar A=\beta^{\mathsf T}\alpha$
to get \eqref{eq:pair234}.

\proofstep{Integrality and injectivity}
On any fixed compact set choose
a common positive integer $e$ clearing
the finite denominators of all points
$gx$ and $hy$ ($x,y\in\Q^n$) in this set.
It clears the denominators
of $x,y$ by integral invertibility,
so they are integral at $p$ for
$p\nmid e$. If $a(x)=a(x')$ on
this set then $e(x-x')$ belongs
to $B\mathbb Z^n$ and has size
$O(D^{1/n})$. Every nonzero vector
of $B\mathbb Z^n$ has size
$\gg p^{1/n}$ by the bound on
$B^{-1}$. Since $D'=p/D\to\infty$,
this gives $x=x'$. For the other
lattice the kernel of $\beta$
on integral columns is
$B^{\mathsf T}\mathbb Z^n$ by the
row space identity and the index $p$.
Use the same argument with $D'$
in place of $D$.

\proofstep{Lifting the residue rows}
For the last assertion let $T$ be
either integral source matrix
$T_0,\Theta'{}^{\mathsf T}$, and
$u$ an integral lift of the desired
residue row. Put
\[
           F_\vartheta(X)=\frac{f(X)}{X-\vartheta}
                                    \in\mathcal O_F[X].
\]
We have
\[
 uF_\vartheta(T)(T-\vartheta I)=uf(T)=0,
 \qquad \overline{uF_\vartheta(T)}=\bar f'(\lambda)\bar u.
\]
Thus $uF_\vartheta(T)$ is an integral eigenrow
with eigenvalue $\vartheta$. The derivative
scalar is nonzero. Multiply by an
integer lifting its inverse.

To enter any prescribed nonempty set
open on lines, add combinations of
an integral basis of directions with
coefficients in $p\mathbb Z$.
Here a basis means a field basis
with integral entries. Such a
translate of a grid meets the set.
Indeed start at a point in the set,
use coordinates in that basis with
origin at the lift, and change one
coordinate at a time to an element
of $p\mathbb Z$, avoiding the
finitely many forbidden values on
the line. The residue row stays
nonzero.
\end{proof}

For example a fixed finite list
of tests of Subsection~\ref{sec:ray161}
on either side can be made close
to their respective limiting
infima in characteristic zero,
by Corollary~\ref{cor:common161}
and intersection of the good sets.
This uses a fixed tolerance before
the prime tends to infinity.
In particular $D=D'=\sqrt p$ is
allowed.

The construction gives
no assertion that the ranks of
all these tests persist in the
truncated rings at the same prime.
The distinction is important when
the coefficients and the lifts
themselves vary with $p$.

\subsection{Uniform phase estimates on the lattices}
\label{sec:phase235}

\sectionopening{In this subsection, we show that the lattices of Proposition~\ref{prop:dual234} give many phases on a small neighborhood of zero. After fixing the volumes on $\A^n$ and $\mathbb T$, Lemma~\ref{lem:mesh235} proves the equidistribution of the lattice points and of the angles $\angle_p(j)$. Lemma~\ref{lem:phase235} proves that every phase is approximated, uniformly even in frequencies that vary with the prime, away from a specified set of exceptions.}

Use ordinary volume at infinity
and give $\widehat{\mathbb Z}$
volume one in the finite adeles.
In particular a finite coset of
$N\widehat{\mathbb Z}$, for a
positive integer $N$, has volume
$1/N$. These integration conventions
on continuous functions of compact
support follow by averaging on
the finite congruence quotients
and taking uniform limits. The
averages are compatible since all
fibers of a quotient map have the
same size.

More explicitly, on
$e^{-1}\widehat{\mathbb Z}$
use the $eN$ cosets of
$N\widehat{\mathbb Z}$, taking
$N$ through factorials. Uniform
continuity makes the sums with
one value per coset converge
independently of the values
chosen within each coset, and
the normalization gives volume $e$.

Use product volumes for powers
of $\A$. We use the analogous
probability integral on $\mathbb T$,
computed on $[0,1)\times
\widehat{\mathbb Z}$. Indeed each
class has a unique representative
there. Clear the finite denominators
and use the Chinese remainder theorem
to subtract a rational leaving the
finite component integral. Subtract
an integer for the real coordinate.
Uniqueness follows since the only
integral finite rational with real
absolute value less than one is zero.

The same tiling argument gives
translation invariance by partitioning
a translate into parts carried back
by diagonal rationals. Only finitely
many translates meet a fixed compact
set, by bounded denominators and
bounded real size. This also proves
discreteness and closedness of the
diagonal rationals. The quotient
is compact, from the closed tile.

\begin{lemma}\label{lem:mesh235}
For $g$ or $h$ of
Proposition~\ref{prop:dual234},
or their fixed signed permutations,
write $G$ for the matrix and
$\Delta$ for its density. Then
for $f$ continuous of compact
support on $\A^n$ one has
\begin{equation}\label{eq:mesh235}
    \frac1\Delta\sum_{x\in\Q^n}
                f(Gx-u)\longrightarrow\int_{\A^n}f
                       \quad\text{uniformly in }u\in\A^n.
\end{equation}
For every compact $K_0\subset\A^n$,
\[
 \#\{x\in\Q^n:\ Gx\in u+K_0\}=O(\Delta)
 \qquad\text{uniformly in }u\in\A^n .
\]
For any continuous
function $F$ on $\mathbb T$,
\begin{equation}\label{eq:angle235}
        \frac1p\sum_{j\in\mathbb F_p}
                  F(\angle_p(j))\longrightarrow
                      \int_{\mathbb T}F .
\end{equation}
Both statements are uniform for
uniformly bounded equicontinuous
families on a common compact support.
\end{lemma}
\begin{proof}
For the first statement it suffices
to consider a real box of finite
side lengths times a finite adelic
coset of $N\widehat{\mathbb Z}^n$.
Indeed such boxes give upper bounds
on compact sets and finite partitions
on which the oscillation of each
function is small. One may include
all the supports in the interior of
one larger compact box and approximate
there. For any translate the finite
condition gives a coset of
$N\mathbb Z^n$ in $\Q^n$, since
$G_f$ preserves $N\widehat{\mathbb Z}^n$
and every finite adelic coset
has a rational representative.

The real components $(Gx)_\infty$,
for $x$ in this coset, thus have
cells of volume $N^n/\Delta$ and
diameter $O(N\Delta^{-1/n})$ by
the real matrix bound.
Using the inner and outer enlargements
of the box by that diameter proves
convergence of the normalized count
to its real volume divided by $N^n$,
uniformly in the translation.

For the second assertion use the
representatives of \eqref{eq:angle234}
in the tile. For $p\nmid N$, the
finite class modulo $N$ is
$[j]p^{-1}\bmod N$, since the
component at $p$ is integral.
Within each finite class the real
values $[j]/p$ are therefore equally
spaced by $N/p$, with endpoint gaps
at most $N/p$ for $p>N$. The same
partition argument gives
\eqref{eq:angle235}.
\end{proof}

For a positive integer $N$ let
$\chi_N:\mathbb T\to\R/\mathbb Z$
be given by
\[
    \chi_N(\langle z\rangle)
         =\frac{z_\infty-r}{N}\pmod1,\qquad
                  z_f-r\in N\widehat{\mathbb Z},
                         \quad r\in\Q.
\]
Existence of $r$ follows by clearing
denominators as above, and choices
differ by $N\mathbb Z$. Thus this
is an additive map on the quotient,
and $\chi_N(\langle Nz\rangle)
=\chi_1(\langle z\rangle)$. If
$\delta>0$, $t\in\mathbb T$ and
$\chi_N(t)\in(-\delta,\delta)+\mathbb Z$,
then $t=\langle z\rangle$ for some
$z\in\A$ with $|z_\infty|<N\delta$
and $z_f\in N\widehat{\mathbb Z}$.

\begin{lemma}\label{lem:phase235}
Let $G$ be as above. Given
neighborhoods $\mathcal V$ of
zero in $\A^n$ and $\mathcal W$
of zero in $\mathbb T$, there is
a fixed compact set $K\subset\A^n$
such that for all sufficiently
large primes the following holds.
Whenever
\begin{equation}\label{eq:tube235}
                \zeta\notin G^{-\mathsf T}\Q^n+K,
\end{equation}
each $\theta\in\mathbb T$ admits
an $x\in\Q^n$ with
\[
        Gx\in\mathcal V,\qquad
        \langle\zeta^{\mathsf T}Gx\rangle
                                      \in\theta+\mathcal W.
\]
\end{lemma}
\begin{proof}
Choose $N$ large enough in divisibility
and $\epsilon,\delta>0$ small enough
that the box
$(-\epsilon,\epsilon)^n\times
N\widehat{\mathbb Z}^n$ is in
$\mathcal V$, and $\|\chi_N(v)\|<\delta$
implies $v\in\mathcal W$.
Here $\|\cdot\|$ on $\R/\mathbb Z$
is distance to the nearest integer.

For each coordinate use
$x=N j e_i$, $j$ integral,
$|j|\le L=\lfloor c\Delta^{1/n}\rfloor$,
with $c>0$ sufficiently small
independently of the prime.
The points $Gx$ lie in the box.
Their $\chi_N$ values are
$j\tau_i$, where
\[
        \tau_i=\chi_1(\langle(G^{\mathsf T}\zeta)_i\rangle).
\]

Choose a fixed integer $B$ with
$1/B<\delta$. For each $i$ there
is $1\le b_i\le B$ with
$\|b_i\tau_i\|\le1/B$, by placing
$0,\tau_i,\ldots,B\tau_i$ in $B$
equal subintervals. If
$\|b_i\tau_i\|\ge 2B/L$ for some
$i$, the multiples with indices
of size at most $L$ come within
$\delta$ of every point of
$\R/\mathbb Z$. Indeed use signed
steps of index $b_i$, of real
length $\|b_i\tau_i\|$, up to
$\lfloor L/b_i\rfloor$ steps.
For $L\ge2B$ these steps cover at least one turn, since
\[
 \lfloor L/b_i\rfloor\|b_i\tau_i\|
 \ge (L/B-1)2B/L\ge1.
\]

Otherwise for $b=\prod_i b_i\le B^n$
each $\|b\tau_i\|=O(1/L)$. There
is then $v\in\Q^n$ such that
$bG^{\mathsf T}\zeta-v$ has real
size $O(\Delta^{-1/n})$ and integral
finite components. Multiply by
$b^{-1}G^{-\mathsf T}$. The real
size is now bounded by the shape
condition, and the finite part
lies in $((B^n)!)^{-1}
\widehat{\mathbb Z}^n$. Hence
$\zeta-G^{-\mathsf T}(v/b)$ belongs
to a fixed compact set $K$,
contrary to \eqref{eq:tube235}.
\end{proof}

For every fixed $\zeta$ outside
$K$, \eqref{eq:tube235} holds
eventually. Indeed an element
$G^{-\mathsf T}v$ in a fixed
compact set forces the denominators
of $v$ to be bounded and its real
size to be $O(\Delta^{-1/n})$, so
$v=0$ eventually.

For varying
frequencies an exclusion is necessary.
Every $\zeta\in G^{-\mathsf T}\Q^n$
satisfies $\langle\zeta^{\mathsf T}Gx\rangle=0$
for all $x\in\Q^n$,
even if the frequencies leave
every compact set.

\section{The frequency comparison}\label{sec:grp54}

\sectionopening{In this section, we prove the frequency comparison and begin the choice of a pair of lattices at which two finite lists of reduced rank tests are simultaneously close to their constants. Subsection~\ref{sec:freq236} combines the relations of Proposition~\ref{prop:arity233} with the adelic pairing of Subsection~\ref{sec:dual234}: relations independent of the frequency $\xi$ have values close to the spaces with prescribed orders (Theorem~\ref{thm:freq236}). The remaining subsections concern the reduced tests. Subsection~\ref{sec:precision237} compares reductions at different widths and starting precisions (Proposition~\ref{prop:precision237}), Subsection~\ref{sec:bounded238} chooses one short direction for a finite list of tests (Lemma~\ref{lem:bounded238}), and Subsection~\ref{sec:starts239} chooses one prime and one pair for the two lists (Proposition~\ref{prop:starts239}). Subsections~\ref{sec:vary240} and~\ref{sec:first241} move the paired directions along a line and show that all but boundedly many parameters preserve both lists (Lemmas~\ref{lem:vary240} and~\ref{lem:second240}, Proposition~\ref{prop:first241}). These results are combined in Theorem~\ref{thm:common242}.}

\subsection{The frequency comparison at a pair of lattices}
\label{sec:freq236}

\sectionopening{In this subsection, we combine the relations of Proposition~\ref{prop:arity233} with the adelic pairing of Subsection~\ref{sec:dual234}. Theorem~\ref{thm:freq236} gives relations, independent of the frequency $\xi$, whose values are within a prescribed normalized distance of the spaces with orders \eqref{eq:ord236}. After the proof we record two consequences of the construction, among them the limit \eqref{eq:graph236}, and we note what the theorem does not give for the height problem of \eqref{eq:dual229}.}

Use $g,h,J,\alpha,\beta$,
$a(x),d(y)$ and $D,D'$ as in
Subsection~\ref{sec:dual234}. In this subsection
$D$ is the lattice density.
Write $D_0$ for the depth of
$E=\mathcal O/(p^{D_0})$.
Fix $w,\kappa>0$ and finitely many
continuous functions of compact support
\[
     F_\lambda:\A^n\times\mathbb T
                   \longrightarrow [0,\kappa] .
\]
Take a positive integer $B$ with
$\int F_\lambda<Bw$ for each index $\lambda$.
At a frequency $\xi\in\A^n$ put
$\zeta=J^{\mathsf T}\xi$. For
$j\in\mathbb F_p$ the desired
normalized order is
\begin{equation}\label{eq:ord236}
       u_{\lambda,j}(\xi)=
       \frac1{wD}\sum_{a(x)=j}
                F_\lambda(gx,\langle\zeta^{\mathsf T}gx\rangle).
\end{equation}

All sums with $a,d$ use columns in
$\Q^n$ integral at $p$. In this
formula the support enforces that
condition for large $p$. At most
one term is nonzero by injectivity
on compact sets. For a nonnegative
continuous bump $\varphi$ of compact
support and $w'>0$, the orders in the domain are
\begin{equation}\label{eq:in236}
       \gamma_s(\xi)=
       \frac1{w'D'}\sum_{d(y)=s}\varphi(Jhy-\xi).
\end{equation}

\begin{theorem}\label{thm:freq236}
For any $0<\epsilon<1$, there is
a compact set $K\subset\A^n$
and there are a neighborhood
$\mathcal V$ of zero and $\nu>0$
as follows. Take any such $\varphi$
supported in $\mathcal V$ with
$\|\varphi\|_\infty\le\nu$ and
$0<\mu=\int\varphi\le\kappa$.
For any $t\ge1$ put
\begin{equation}\label{eq:mult236}
        m=\lfloor 2t\kappa/\mu\rfloor+1,
                       \qquad w'=m\mu .
\end{equation}
At each sufficiently large prime
of the construction, let $T$ tend
to infinity with widths $N,M$
divisible by $m$ and
\begin{equation}\label{eq:width236}
         N/T\to twD,\qquad M/T\to w'p,
                                \qquad D_0/T\to0 .
\end{equation}
Then at all sufficiently large
widths there are relations on $mB$ copies of the form in
Proposition~\ref{prop:arity233},
independent of $\xi$, such that
the following holds at every
frequency $\xi$ satisfying
\begin{equation}\label{eq:far236}
       \xi_p\in\mathbb Z_p^n,\qquad
                  \zeta\notin g^{-\mathsf T}\Q^n+K .
\end{equation}
With the orders \eqref{eq:in236}
in \eqref{eq:copy233}, the values
after one common automorphism
are within normalized distance
$\epsilon$ of the spaces with
orders \eqref{eq:ord236}, using
the floors in Proposition~\ref{prop:arity233}.
This automorphism may depend on
$\xi$. The bound on the absolute
change of every coefficient test
is $\epsilon$ times its weight.
\end{theorem}

\begin{proof}
\proofstep{Compact sets and constants}
Let $K_1$ be the union of the
projections of the supports of the
$F_\lambda$ on $\A^n$. Fix a symmetric
compact neighborhood $V_0$ of zero,
and set $K_2=K_1+V_0$. Put
\[
         S=\{x\in\Q^n:gx\in K_2\},\qquad J_0=a(S).
\]
There is $C\ge1$ independent of
$p$ such that $|S|\le CD$ by
Lemma~\ref{lem:mesh235}. For large
$p$ all columns in $S$ are integral
at $p$ and $a$ is injective there.
Take $0<\theta=\epsilon/4$ and
choose $\delta_0>0$ with
$3\delta_0 C/w<\epsilon/4$.

\proofstep{Neighborhoods and bounds on the bump}
Choose a neighborhood $V_1$ of
zero in $V_0$ and a symmetric
neighborhood $W$ of zero in
$\mathbb T$ sufficiently small
that, with $4W=W+W+W+W$,
\[
 |F_\lambda(z+z',\rho+\rho')-F_\lambda(z,\rho)|<\delta_0
 \qquad(\text{all }\lambda,\ z\in\A^n,\ \rho\in\mathbb T,\
 z'\in V_1,\ \rho'\in4W).
\]
This is possible by
uniform continuity on a common
compact enlargement of the supports
and vanishing outside. Take
$\mathcal V\subseteq V_0$ so small
that
\begin{equation}\label{eq:thin236}
       \langle v^{\mathsf T}J u\rangle\in W
          \qquad(v\in\mathcal V,\ u\in K_2+V_0),
\end{equation}
by continuity and compactness.
Set $\nu=\theta w/2$.

Bumps of arbitrarily small positive
mass exist under these restrictions,
for example products of continuous
real tent functions and indicators
of finite congruence neighborhoods,
multiplied by a sufficiently small
positive constant.

\proofstep{The arrays}
Independently of the frequency take
\[
       O_\lambda(j,l)=\frac1{wD}
            \sum_{a(x)=j} F_\lambda(gx,\angle_p(l)).
\]
These are bounded by $\kappa/(wD)$.
Moreover
\[
        M_\lambda=\frac1p\sum_{j,l}O_\lambda(j,l)
                  \longrightarrow \frac1w\int F_\lambda<B.
\]
Indeed the inner average in $l$
converges uniformly on $K_1$ by
\eqref{eq:angle235}. The error
times $|S|/(wD)$ tends to zero.
Apply \eqref{eq:mesh235} to the
resulting phase integral, which is
continuous and has compact support.
Thus the arrays meet the required
mass bound without a choice of
frequency.

\proofstep{The line widths and slopes}
The data of \eqref{eq:mult236} give
$m\ge2$ and
$2t\kappa<w'\le3t\kappa$.
In particular
\[
      \omega=\frac{w'p}{twD}>\frac{2p\kappa}{wD}.
\]
For $\xi_p\in\mathbb Z_p^n$,
all the $y$ contributing to
\eqref{eq:in236} are integral at
$p$ for large $p$ since $Jh_p$
is integral invertible. They have
distinct $d(y)$ by applying the
injectivity assertion to pairwise
differences in the fixed compact
set $J^{-1}(V_0-V_0)$, including
comparison with zero. Therefore
\begin{align}
    \omega\max_s\gamma_s
        &\le\frac{\|\varphi\|_\infty}{tw}
                                     \le\theta/2,\nonumber\\
       m\sum_s\gamma_s
        &=\frac1{\mu D'}\sum_{y\in\Q^n}
                              \varphi(Jhy-\xi)\longrightarrow1
                                                \label{eq:gam236}
\end{align}
uniformly for these frequencies
by \eqref{eq:mesh235}. Both
calculations use $DD'=p$.

\proofstep{The signs of the translations}
Take $K$ given by Lemma~\ref{lem:phase235}
for $G=g$, $V_1$ and $W$. For
each $k$ choose $x_k$ with
\[
        gx_k\in V_1,\qquad
        \angle_p(k)+\langle\zeta^{\mathsf T}g x_k\rangle\in W,
                          \qquad b(k)=a(x_k).
\]
The $x_k$ are integral at $p$ for
large $p$. For $j=a(x)$ with $x\in S$
and $\gamma_s>0$, take a contributing
$y$ with $d(y)=s$. Then
\begin{align*}
   \angle_p(k+s(j+b(k)))
      &\in \angle_p(k)+\angle_p(s\,a(x+x_k))+W\\
      &\subseteq \angle_p(k)+
              \langle (hy)^{\mathsf T}g(x+x_k)\rangle+2W\\
      &\subseteq \angle_p(k)+
              \langle \zeta^{\mathsf T}g(x+x_k)\rangle+3W\\
      &\subseteq \langle\zeta^{\mathsf T}gx\rangle+4W .
\end{align*}
The first two steps follow from
\eqref{eq:phase234} and
\eqref{eq:pair234} uniformly.
For the third step, $J^{\mathsf T}J=I$ and
$\zeta=J^{\mathsf T}\xi$ give
\[
 \langle(hy-\zeta)^{\mathsf T}g(x+x_k)\rangle
 =\langle(Jhy-\xi)^{\mathsf T}Jg(x+x_k)\rangle\in W
\]
by \eqref{eq:thin236} with $v=Jhy-\xi$.
This explains the positive
translation in the first argument
of \eqref{eq:table233} and the
negative angle used in choosing
$x_k$.

The value of the array at the
translated indices is the value
at $x+x_k$ divided by $wD$, allowing
zero. Indeed if another $x'$ gives
a nonzero contribution there,
$g(x'-x_k)$ belongs to $K_2$ and
$a(x'-x_k)=j$. This forces
$x'-x_k=x$ by injectivity. If
$j\notin J_0$ the same argument
shows there is no contribution.
Together with the phase calculation
and $gx_k\in V_1$, this proves
\eqref{eq:table233} with
$\delta=\delta_0/(wD)$. The desired
orders are at most one for large $p$.

\proofstep{Conclusion}
Finally the first two terms of
\eqref{eq:err233} have sum at most
$\epsilon/2$. Choose $p$ large
so that the term involving
\eqref{eq:gam236} is $<\epsilon/4$
and $1/2<m\sum\gamma_s<3/2$.
At this fixed $p$ the two last terms
are $<\epsilon/4$ in sum for large
widths by \eqref{eq:width236}. The total error is then
$<\epsilon/2+\epsilon/4+\epsilon/4=\epsilon$.

The bounds $0<L'\le M$ and
$D_0-1+\max_s\lfloor M\gamma_s\rfloor
\le\lfloor\theta N\rfloor$
in Proposition~\ref{prop:arity233}
hold uniformly, by the strict
excess in \eqref{eq:gam236} and the
bound $\theta/2$ above. In particular
$L'/L\ge 1/2-mp/M>0$ eventually.
All required
relations were constructed from
the arrays before choosing $\xi$.
This proves the theorem.
\end{proof}

Two consequences of the construction
clarify its scope. First, at each
fixed $\xi$ with $\zeta\notin K$
the conditions \eqref{eq:far236}
hold for all sufficiently large
primes. Thus the inner width limit
may be taken at a fixed prime,
followed by the large prime limit
at fixed frequency, and finally
the frequency may leave compact
sets.

The same proof works with
the two lattices interchanged,
using $Jh$ and $Jg$ as the pair
since their pairing is unchanged.
Use $J^{-1}$ for the reverse twist
to recover $g$ as the bump lattice.
The reverse phase vector is then
$J\xi$ with its own compact
exception and dual lattice.

In \eqref{eq:width236} write
$w'pT=w'D'(DT)$. Matching this
width with a reverse target of
weight $w'$ requires
$t_{\rm rev}T_{\rm rev}=DT$
at the level of the leading terms.
With $t=t_{\rm rev}=1$ the two
successive density multipliers
give $DD'=p$. This calculation
alone does not identify spaces
at widths differing by $p$.

The limits here are for each fixed
bump and fixed $t$. There is no
uniform estimate as the mass of
the bump tends to zero.

Second, for any continuous
$F$ of compact support on
$\A^n\times\mathbb T$ we recover
\begin{equation}\label{eq:graph236}
    \int_{\A^n} F(u,\langle\zeta^{\mathsf T}u\rangle)\,du
                       \longrightarrow
              \int_{\A^n\times\mathbb T}F
\end{equation}
as $\zeta$ leaves compact sets.
It suffices by decomposing into
real and imaginary parts and then
positive and negative parts to
take $F\ge0$. Use $w=1$, take
$\kappa,B$ large enough and fix
any positive $\delta_0$ in the
phase argument. From the bijection
of array indices and
\eqref{eq:table233}, the absolute
difference of the array mass and
$\sum_j u_{\lambda,j}(\xi)$ is
at most $C\delta_0$. The constant
$C$ depends on the compact support
and $V_0$ alone.

For each fixed $\zeta$ outside
the resulting compact $K$, pass
to the limit in $p$ with
$\xi=J\zeta$. By \eqref{eq:mesh235}
the order sum converges to the
left integral and the array mass
to the right one. Let $\delta_0$
tend to zero. No uniform
convergence of the Riemann sums
for unbounded fixed-support
frequencies has been used.

The statement of
Theorem~\ref{thm:freq236} is
a comparison of polynomial
submodules and all their weighted
coefficient tests after reduction.
To apply it to the height problem
of \eqref{eq:dual229} one still
needs joint preservation of ranks
for the relevant expressions in
the two lattices and a lift of
the comparison with the required
global height. The widths and
the common number of copies in the domain by
themselves give neither conclusion.

\subsection{Simultaneous reductions at different starting precisions}
\label{sec:precision237}

\sectionopening{In this subsection, we prove a simultaneous rank statement for the tests of Subsection~\ref{sec:rank159}. Two operations allow the same residue calculation to be used at very different densities: the first multiplies the polynomial widths by a power $p^a$, and the second increases the depth $k_\theta$ in the valuation ring. Proposition~\ref{prop:precision237} shows that the reduced limits converge as $a\to\infty$, lie between the characteristic-zero limit and the reduction at any smaller starting depth up to the error \eqref{eq:start237}, and depend only on the residues of the roots. The order of the estimates for these operations is important. The proposition is used in Subsections~\ref{sec:starts239}--\ref{sec:old243}.}

Use \eqref{eq:tensor140}, with fixed
positive widths $\lambda_j T_0$
before multiplication by a common
factor. Write $m_\sigma$ for the
number of roots in summand $\sigma$
and put
\[
     L=\sum_{\sigma=1}^W
                    \frac{m_\sigma}{\lambda_{j(\sigma)}} .
\]
Roots are elements of $F$ integral
at a fixed embedding $\iota:F\to\Q_p$.
Use auxiliary data $(E_0,C)$ of
dimension $b_0$ and height as in
Theorem~\ref{thm:finite143}, and fix
a nonprincipal ultrafilter $\mathcal U_0$
on the positive integers $T_0$.
For each $T_0$ choose an extension
$\tau$ of $\iota$ to the coefficient
field. All the tests in a finite list
may use a common field by taking
a compositum. The valuation ring
$\mathcal O$ is that of the local
field obtained by completion at
$\tau$. Put
\[
      E_\theta=\mathcal O/(p^{k_\theta}),
      \qquad k_\theta=\lceil\theta T_0\rceil,
                      \qquad \theta>0 .
\]
Use normalized length over this
ring, so $\ell(E_\theta)=1$.

Let $f$ denote the $\mathcal U_0$-limit
of the characteristic-zero test at
the starting widths. For $a\ge0$
integral, write $R_a(\theta)$ for
the $\mathcal U_0$-limit of the
corresponding test at widths
$p^a\lambda_j T_0$, using the
intersection of the two saturated
reductions over $E_\theta$.
We always divide by $b_0$ times
the product of the full polynomial
ranks at the widths in use.
Thus we reduce the coefficient
subspace and form the polynomial
submodules with the original roots
in $\mathcal O$, by the monic basis
argument of Subsection~\ref{sec:mono139}.
Define $R_a^*(\theta)$ in the same
way with the roots replaced by the
integer representatives of their
residues, keeping the multiplicities
at the separate nodes.

\begin{proposition}\label{prop:precision237}
The two sequences have a common
ordinary limit $R(\theta)$ as
$a\to\infty$, with
\begin{align}
 \max\{|R_a(\theta)-R(\theta)|,\,
       |R_a^*(\theta)-R(\theta)|\}
              &\le 2L\theta p^{-a},             \label{eq:tail237}\\
 f\le R(\theta)&\le R_0(\delta)+2L\delta
                     \qquad(0<\delta\le\theta).
                                                  \label{eq:start237}
\end{align}
The limit is nonincreasing in $\theta$.
It depends on the roots only through
their residues and is invariant
under multiplying all these residues
by the same nonzero scalar in
$\mathbb F_p$. It is unchanged on
multiplying all starting widths
by any fixed integral power of $p$.
\end{proposition}
\begin{proof}
\proofstep{The limit as $a\to\infty$}
For $b>a$, apply \eqref{eq:div139}
with $q=p^{b-a}$, $k=k_\theta$ and
smaller widths $H=p^a\lambda_jT_0$.
One may take either representative
for each root at either width since
the two are congruent modulo
$p\mathcal O$ and their images there
belong to the prime field. This last
condition concerns reduction modulo
$p$, even at ramified extensions.

Interleave the $q$ copies in each
polynomial coordinate. All summands
use the same map on that coordinate.
For each unrounded width $H$,
\[
 0\le\lfloor qH\rfloor-q\lfloor H\rfloor\le q-1.
\]
Thus the full interleaved tensor has relative
rank tending to one at fixed $a,b,p$. The
coefficient module on the smaller
tensor is the restriction of the
larger one to the initial ranges,
so the total error there is $o(1)$
after normalization. Extending each
unrestricted factor to the full range
also contributes an error $o(1)$.

By the cutoff
calculation following
\eqref{eq:div139} and the contraction
of intersection, any two of these
tests at exponents $a,b$ differ
in the limit by at most
\[
        \sum_\sigma
         \frac{2m_\sigma\theta}{p^a\lambda_{j(\sigma)}}
                                  =2L\theta p^{-a}.
\]
This proves the Cauchy assertion,
equality of the limits and
\eqref{eq:tail237}.

\proofstep{Comparison with the field test}
By Theorem~\ref{thm:finite143}
the characteristic-zero value at
each fixed $a$ has limit $f$.
At each finite stage the increase
under reduction is, up to the
dimension normalization, a sum
of terms $\min(v/k_\theta,1)$ with
$v\ge0$ independent of $\theta$.
Indeed use the diagonal form of
the combined column lattice as in
\eqref{eq:depth170}. Consequently
$R_a(\theta)$ dominates $f$ and
is nonincreasing in $\theta$.
Pass to the limit and use
\eqref{eq:tail237} with $a=0$ at
$\delta$ to get \eqref{eq:start237}.

\proofstep{Residues, scalars and widths}
Dependence only on residues follows
from $R_a^*$, and the lower bound
therefore applies to every lift of
these residues satisfying the stated
hypotheses. For scalar invariance,
multiply all roots by a lift of the
scalar in $\mathbb Z_p^\times$.
The inverse change of variable in
each polynomial factor preserves
all cutoffs and the coefficient
test, and the resulting roots may
again be replaced by the chosen
representatives by the comparison
just proved. Finally a fixed integral
power in the widths merely translates
the index of the limit.
\end{proof}

Thus different tests may start with
quite different $\delta$, provided
the embeddings are the same. At a
single common $\theta$ above them
all the error in \eqref{eq:start237}
is still charged at the starting
depth of each test. This applies
separately to the two intersections
in Lemma~\ref{lem:whole170}. It does
not assert monotonicity for the
difference of two intersection ranks.

\subsection{Uniform choice of a direction before reduction}
\label{sec:bounded238}

\sectionopening{In this subsection, we choose, for a finite list of tests at a stable lattice $g$ of controlled shape \eqref{eq:sh238}, one short nonzero integral direction $\alpha$ at which every characteristic-zero test is within $\eta$ of its constant $b_{\mathcal T}$ of Theorem~\ref{thm:ray161} (Lemma~\ref{lem:bounded238}). The lemma also bounds the heights of the subspaces after a change of polynomial bases. It is applied at both points of a pair in Subsection~\ref{sec:starts239}.}

Use a finite list of tests
\eqref{eq:tensor140} with the roots
and orders \eqref{eq:profile153},
widths $t_j u_j D(g)T_0$ for fixed
$t_j,u_j>0$, and \eqref{eq:small143}
on each coefficient space. The
coefficient data at each $T_0$
are independent of the lattice,
direction, dilation exponent and
arithmetic depth. Here $u_j$
is the parameter $u_0$ for every
summand at coordinate $j$. The order functions
may be arbitrary continuous nonnegative
functions of compact support.
For a test $\mathcal T$ let
$f_{\mathcal T}(g,\alpha)$ be its
characteristic-zero limit along
$\mathcal U_0$, and $b_{\mathcal T}$
the constant of
Theorem~\ref{thm:ray161}, with
the action and order functions of the test.
Here $T_0$ denotes the width parameter
and $T_{\rm act}$ the matrix of
$\vartheta$.

Fix $C_0\ge1$. We consider stable
$g$ of density $Y$ satisfying
\begin{equation}\label{eq:sh238}
     \|g_\infty^{-1}\|_{\max}\le C_0Y^{1/n}.
\end{equation}
Thus $\|g_\infty\|_{\max}
\ll_{C_0,n}Y^{-1/n}$ by cofactors.
Theorem~\ref{thm:ray161} applies
uniformly here. Indeed the proof
of Lemma~\ref{lem:compact157}
works with any fixed $C_0$, since
$\Theta=g_\infty^{-1}T_{\rm act}g_\infty$
is integral and bounded, there are
finitely many choices of rational
coordinates, and $Y^{1/n}g_\infty$
and its inverse lie in compact sets.

\begin{lemma}\label{lem:bounded238}
Given $\eta>0$, for sufficiently
large $Y$ in \eqref{eq:sh238} and
every $Z\ge Y^{1/n}$ there is a
nonzero integral direction $\alpha$
such that
\begin{align}
 |f_{\mathcal T}(g,\alpha)-b_{\mathcal T}|
             &<\eta
                          &&\text{for every test}, \label{eq:all238}\\
 |\alpha|_* &\ll_\eta Z^{r-1},
       \qquad \alpha z\ne0
      &&(z\in\mathbb Z^n,\ 0<\|z\|_\infty\le Z).
                                                    \label{eq:short238}
\end{align}
All active roots are integral and
distinct for distinct columns in
the union of the supports. One can
change the polynomial bases, simultaneously
within each test and invertibly at
every $p>C_F Y$, so that
\begin{equation}\label{eq:ht238}
  \limsup_{T_0\to\infty}
    \frac{h_{\rm abs}(X)+h_{\rm abs}(C\otimes B)}
                {b_0\dim B\, T_0}
       \ll_\eta Y(1+\log(Z/Y^{1/n})).
\end{equation}
Here $X,B$ refer to the subspace and
full tensor in \eqref{eq:tensor140}
at the stated starting widths.
Implicit constants may also depend
on the fixed list, field action and
$C_0$.
\end{lemma}
\begin{proof}
\proofstep{Enlarging $Z$}
Choose $e\ge1$ integral and
$A\ge1$ so that every active column
$x$ satisfies $ex\in\mathbb Z^n$
and $\|ex\|_\infty\le AY^{1/n}$
as in Subsection~\ref{sec:prof153}. We may
increase $Z$ to $\max(Z,2AY^{1/n})$,
which changes the bounds by a bounded multiplicative factor.
For each possible $\Theta$ choose
once an integral basis of directions
over $F$.

\proofstep{Sublevel sets}
At step $i$ take the simultaneous
sublevel set
\[
       f_{\mathcal T}<b_{\mathcal T}
                  +(1+i/r)\eta/2,\qquad 0\le i\le r .
\]
The initial set is nonempty for
large $Y$ by Theorem~\ref{thm:ray161}
and the line argument of
Subsection~\ref{sec:jet149}. Indeed each
individual set is nonempty and
open on lines. Intersect two such
sets using the line between a point
of each and then use induction.
All are invariant under multiplication
by nonzero scalars by the corresponding
change of polynomial variable.

At each step the number of failures
along a line through a current point
is $O_\eta(Y)$. For each test apply
Theorem~\ref{thm:jet149} with
increment $\eta/(4r)$ to any finite
subset of failures for that test.
The increases have limit at least
$\eta/(2r)$, so the smaller increment
holds simultaneously along $\mathcal U_0$.
In that theorem $S\ll1/T_0$ and
$D\ll YT_0$ by the column count
and boundedness of the order functions.
Thus any such finite subset has cardinality at most
\[
 \frac{2SD}{(\eta/(4r))^2}\ll_\eta Y,
\]
uniformly in the line and the subset.

\proofstep{Choice of the direction}
Apply Theorem~\ref{thm:choose162}
with $\nu\ll_\eta Z^n$ large enough
to cover also the $O(Z^n)$ linear
conditions $\alpha z\ne0$. These
are proper since $F$-linear forms
separate vectors in the rational
space with its field action.
Multiply the resulting direction
by $e$. This gives \eqref{eq:short238}
using $dr=n$, the bounded bases
and scalar invariance. It also
gives integral roots and separates
them on the supports by the choice
of the enlarged $Z$. The lower
bound in \eqref{eq:all238} holds
for every direction by
Theorem~\ref{thm:ray161}.

\proofstep{The bound on $|\gamma|_*$}
We record the dependence on the
order functions more precisely. If $Z/Y^{1/n}$
is sufficiently large depending on
the list, $\eta$ and $C_0$, we may
use $\nu=(3Z)^n$ with no enlargement
of $Z$. Then $\alpha=e\gamma$ with
$|\gamma|_*\le C_1 Z^{r-1}$ for
$C_1$ depending just on the field,
action and $C_0$.

\proofstep{Heights}
For \eqref{eq:ht238}, use
Theorem~\ref{thm:jet165} with $M=Y$.
We have
\[
     Y\psi(x)\ll1,\qquad
     \sum_x\psi(x)\ll1,\qquad
     \frac{|\alpha x|_*^d}{Y}
        \ll_\eta (Z/Y^{1/n})^{n-d}
\]
on the active lists, by the same
column bound and \eqref{eq:short238}.
Sum the individual estimates over
summands as in Proposition~\ref{prop:slots165}.
The unrestricted polynomial tensor
in $C\otimes B$ is unchanged, so
its normalized height tends to zero
by \eqref{eq:small143}.
\end{proof}

\subsection{One prime for the two initial tests}
\label{sec:starts239}

\sectionopening{In this subsection, we choose one prime $p$ and one pair $g,h$ as in Subsection~\ref{sec:dual234} at which a first list of reduced tests at $(g,\alpha)$ and a second list at $(h,\beta')$ are within $3\eta$ of their constants (Proposition~\ref{prop:starts239}); here $\beta'$ is a residue eigenrow that need not be the paired row $\beta$. The prime is chosen by averaging the losses under reduction over $KY\le p\le2KY$, using Lemma~\ref{lem:bounded238} and Proposition~\ref{prop:precision237}.}

Fix two finite lists as in
Subsection~\ref{sec:bounded238}, one for
$T_{\rm act}$ and one for
$JT_{\rm act}^{\mathsf T}J^{-1}$
with $J$ a signed permutation.
We use the point $Jh$ on the
second side. Equivalently pull
back each of its order functions by $J$
and use $h$ for the transposed
action. The two descriptions use
the same source matrix, directions
and widths, so the constants are
the same by Theorem~\ref{thm:ray161}.

We use the latter description in
the proof. Write $R_{\mathcal T}
(g,\alpha;\theta)$ for the limit
of Proposition~\ref{prop:precision237}
at a residue direction $\alpha$,
using the reductions of the
active columns. We only use it
when all these columns are
integral at $p$. One can lift
the row as in Proposition~\ref{prop:dual234}
to see that this is well-defined.

\begin{proposition}\label{prop:starts239}
Let $\eta>0$. For all sufficiently
large $K$, then every sufficiently
large $Y$, one can choose
\[
  KY\le p\le2KY,\qquad
  \iota:F\to\Q_p,\qquad
  D=Y,\qquad D'=p/Y ,
\]
common extensions $\tau$ as in
Subsection~\ref{sec:precision237}, and a
pair $g,h$ as in the construction
of Subsection~\ref{sec:dual234}, with rows
$\alpha,\beta$, such that
\begin{align}
 R_{\mathcal T}(g,\alpha;\theta)
          &\le b_{\mathcal T}+3\eta
                         &&\text{on the first list},\nonumber\\
 R_{\mathcal T}(h,\beta';\theta)
          &\le b_{\mathcal T}+3\eta
                         &&\text{on the second list}
                                          \label{eq:le239}
\end{align}
for every $\theta\ge1$, with
$\beta'$ a nonzero residue eigenrow
for the same source action and
eigenvalue as $\beta$.
The matrix $B$ defining the pair
and its inverse satisfy
\begin{equation}\label{eq:B239}
    \|B\|_{\max}\le C p^{1/n},\qquad
             \|B^{-1}\|_{\max}\le C p^{-1/n}
\end{equation}
for a constant depending only
on the field and action.
The row $\beta'$ in \eqref{eq:le239}
need not be the paired row $\beta$.
\end{proposition}
\begin{proof}
\proofstep{The prime and the matrix $B$}
Put $P=KY$, $g_\infty=Y^{-1/n}I$
and $g_f=I$. Choose $c\in(0,1)$
small depending only on the field
and action. At $Z=cP^{1/n}$ take
the direction $e\gamma$ of
Lemma~\ref{lem:bounded238} with
$C_0=1$. Choose $K$ large enough
to use the bound independent of the
order functions on $|\gamma|_*$.
For $z\in\mathbb Z^n$,
$0<\|z\|_\infty\le Z$, we get
\[
     0<|N_{F/\Q}(\gamma z)|
       \le (n C_1 Z^r)^d=(n C_1)^d c^n P<P
\]
by the choice of $c$. Thus the row
$\alpha$ obtained by reducing
$e\gamma$ separates up to $Z$ at
every degree-one pair $(p,\iota)$
with $P\le p\le2P$ for large $Y$.
Indeed $p\nmid e$ and a zero
reduction would force divisibility
of the displayed norm by $p$.

Throughout we omit the fixed
exceptional primes of Subsection~\ref{sec:dual234}.
The lattice of index $p$ defined
by $\ker\alpha$ therefore has
minimum $\gg p^{1/n}$ for the
maximum norm. The bounded basis
argument in Proposition~\ref{prop:pair174}
applied to this integral lattice
gives $B$ with \eqref{eq:B239}
using cofactors for the inverse.
Form $h$ and $\beta$ as in
Subsection~\ref{sec:dual234}. Thus
\eqref{eq:sh238} holds for $h$
with an absolute shape constant
for the given action.

\proofstep{Averaging over the first list}
For a fixed pair and $T_0$, at
starting depth $k_\delta$ let
$\mathcal L_g$ be the sum over
the first list of the increases
of the normalized intersections
under reduction, with roots
from $e\gamma$. These numbers
are nonnegative. Write $\mathbb E$
for the uniform average over
extensions $\tau$ of $\iota$ to
the common coefficient field at
$T_0$. By \eqref{eq:det142} we have
\begin{equation}\label{eq:av239}
  \sum_{P\le p\le 2P,\,\iota}
      \log p\,
       \lim_{\mathcal U_0}\mathbb E\mathcal L_g
                \ll_\eta \delta^{-1}Y(1+\log K).
\end{equation}
Indeed choose $K>C_F$ so that
the same changes of basis used
in \eqref{eq:ht238} preserve
all the local losses. Divide
the determinant bound for each
test by $b_0\dim B_{\rm pol}\,T_0$,
with $B_{\rm pol}$ its full
polynomial tensor. The ratio of the
field degree to the number of
extensions is $[F:\Q]$. Each
extension over each rational
prime occurs at most once and
$k_\delta/T_0\ge\delta$.
Use \eqref{eq:ht238} and take the
limit for the finite family.
Here the width factors and
order functions are fixed as $K,Y$ vary.

\proofstep{Choice of the pair}
For the first list the quantities
$L$ of Subsection~\ref{sec:precision237}
are bounded independently of $K,Y$
by the column count. Fix
$0<\delta\le1$ making $2L\delta<\eta$
for each of them. By
Proposition~\ref{prop:prime133}
the weight sum in \eqref{eq:av239}
is $(1+o(1))P$. Increase $K$
so that $\delta^{-1}(1+\log K)/K$
times the implicit constant is
less than $\eta/4$. For all
sufficiently large $Y$ one can
therefore fix a pair with
$\lim_{\mathcal U_0}\mathbb E\mathcal L_g
<\eta/2$.

\proofstep{Using the second list at this pair}
Here $D'\in[K,2K]$. Apply
Lemma~\ref{lem:bounded238} at $h$
with $Z=(D')^{1/n}$, taking $K$
above the required threshold.
Reduce the resulting direction
to $\beta'$. Its entries have
house $O_{\eta,K}(1)$, so it
remains nonzero for large $Y$
by the same norm argument. All
active columns are integral at
$p$ on both sides for large $Y$.
The $L$ for the second list are
again bounded by the column count.
Choose $0<\delta'\le1$ making
$2L\delta'<\eta$ for each second
test. The analogous sum of losses
$\mathcal L_h$ at $k_{\delta'}$
satisfies
\[
   \lim_{\mathcal U_0}\mathbb E\mathcal L_h
             \ll_\eta \frac{K}{\delta'\log p}
                         <\eta/2
\]
for large $Y$ at fixed $K$.
Indeed \eqref{eq:ht238} now gives
$O_\eta(K)$, and \eqref{eq:det142}
applies to this single pair.
This bound is uniform in the
chosen pair. It allows the
second direction to be chosen
after fixing the prime.

\proofstep{Choice of the extensions}
For each $T_0$ choose an extension
minimizing $\mathcal L_g+\mathcal L_h$.
The minimum is at most the mean, so
\[
 \lim_{\mathcal U_0}\min_\tau(\mathcal L_g+\mathcal L_h)
 \le\lim_{\mathcal U_0}\mathbb E\mathcal L_g
   +\lim_{\mathcal U_0}\mathbb E\mathcal L_h<\eta.
\]
By nonnegativity each individual
increase then has limit less than
$\eta$. Apply \eqref{eq:start237}
to these choices and use
\eqref{eq:all238} at the starting
points. This gives \eqref{eq:le239}
simultaneously.
\end{proof}

\subsection{Varying the paired directions}
\label{sec:vary240}

\sectionopening{In this subsection, we move the second direction along the line $y_c=(\beta+c\beta')^{\mathsf T}$ through the data of Proposition~\ref{prop:starts239}. Lemma~\ref{lem:vary240} constructs, for each parameter $c$ in a set $\mathcal C_p$ of cardinality at least $3p/4$, a first lattice $g_c$ paired with the fixed $h$, with the size and separation bounds of Proposition~\ref{prop:dual234}. Lemma~\ref{lem:second240} shows that all but $O_{\eta,K}(1)$ parameters preserve the second tests. The first tests are treated in Subsection~\ref{sec:first241}.}

Use the data of
Proposition~\ref{prop:starts239}.
For $c\in\mathbb F_p$ put
$y_c=(\beta+c\beta')^{\mathsf T}$.
The parameter $c$ will vary on a
set $\mathcal C_p$ containing zero
of cardinality at least $3p/4$.
We require a basis of controlled
size at every member of this set.

\begin{lemma}\label{lem:vary240}
For all sufficiently large $p$ as
above one can choose $\mathcal C_p$
and stable $g_c$ of density $Y$
with residue eigenrows $\alpha_c$
satisfying the following conditions.
\begin{enumerate}
\item $g_0=g$, $\alpha_0=\alpha$.
The matrices $g_c,h$ satisfy the
size and pairing conclusions of
Proposition~\ref{prop:dual234}
with rows $\alpha_c,y_c^{\mathsf T}$,
and with fixed shape constants
depending only on the field and
action. The separation on any
given compact set holds for
sufficiently large $K$ and then
sufficiently large $Y$.
\item Put $G=u_p h^{-\mathsf T}$
with $u_p$ of \eqref{eq:angle234}.
For every $c\in\mathcal C_p$,
\eqref{eq:pair174}--\eqref{eq:arch174}
hold with $g_c,G,\alpha_c,y_c$
for every $N_0$ prime to $p$.
Furthermore
\begin{equation}\label{eq:op240}
  p\|G_\infty\|_{\max}\ll (D')^{1/n},\qquad
  \|G_\infty^{-1}\|_{\max}/p\ll (D')^{-1/n}.
\end{equation}
\item Each $y_c$ separates up to
$c_1 p^{1/n}$ for a constant
$c_1>0$ depending only on the
field and action.
\end{enumerate}
\end{lemma}
\begin{proof}
\proofstep{The set $\mathcal C_p$}
At $c=0$ the kernel of $\beta$
on integral columns is
$B^{\mathsf T}\mathbb Z^n$.
By \eqref{eq:B239} its nonzero
vectors have maximum norm
$\gg p^{1/n}$. For $c_1$ small
enough, every nonzero integral
column of norm at most $c_1 p^{1/n}$
therefore excludes at most one
parameter by the equation
$(\beta+c\beta')z=0$ modulo $p$.
Choose $c_1$ smaller if necessary
so that $(2c_1p^{1/n}+1)^n<p/4$
for large $p$. The remaining parameters form
$\mathcal C_p$, with
\[
 |\mathcal C_p|\ge p-(2c_1p^{1/n}+1)^n>3p/4.
\]
This works also when the two
rows are proportional.

\proofstep{The matrices $A_c$ and $B_c$}
Write $\Theta'$ for the stable
source matrix of $G$, so
$h\Theta'{}^{\mathsf T}
=T_{\rm act}^{\mathsf T}h$.
Choose an integral basis matrix
$C_c$ of the kernel of $y_c^{\mathsf T}$
on integral columns with
$|\det C_c|=p$,
$\|C_c\|_{\max}\ll p^{1/n}$ and
$\|C_c^{-1}\|_{\max}\ll p^{-1/n}$.
Use the same bounded basis argument
as in Subsection~\ref{sec:starts239} and
take $C_{c=0}=B^{\mathsf T}$.
Put
\[
    B_c=C_c^{\mathsf T},\qquad
    A_c=pC_c^{-\mathsf T}.
\]
The columns of $A_c$ reduce into
the orthogonal complement of the
image of $\bar C_c$, namely
$\mathbb F_p y_c$. By the index
$p^{n-1}$, $A_c\mathbb Z^n$ is the
full inverse image of this line.
Hence $\bar A_c=y_c\alpha_c$ with
$\alpha_c\ne0$. The line is
preserved by $\bar\Theta'$.
Thus $\Theta_c=A_c^{-1}\Theta'A_c$
is integral and
$\alpha_c\bar\Theta_c=\lambda\alpha_c$.

\proofstep{The lattices $g_c$}
Use $(g_c)_v=G_v A_c$ away from $p$
and the completion in
Proposition~\ref{prop:pair174} at
$p$, keeping $g$ at zero. This last
choice works since $G_v=g_v B/p$
away from $p$. We obtain the claimed
congruences at all $N_0$ prime to
$p$. The determinant gives
$D(G)=p^n/D'=p^{n-1}Y$, hence
$D(g_c)=Y$. The bounds for $G$
follow from those for $h$.
In particular
\[
   (g_c)_\infty=h_\infty^{-\mathsf T}
                        C_c^{-\mathsf T},
   \qquad
   \|(g_c)_\infty^{-1}\|_{\max}
                        \ll (p/D')^{1/n}.
\]

Away from $p$ the pairing of
$hy$ with $g_c x$ is exactly
$y^{\mathsf T} A_c x/p$, and
at $p$ it is integral for columns
integral there. Thus
\eqref{eq:phase234} gives
\eqref{eq:pair234} uniformly.
The kernels on integral columns
are $B_c\mathbb Z^n$ and
$C_c\mathbb Z^n$, by the identities
and indices. Both have minimum
$\gg p^{1/n}$. The separation on
compact sets now follows by clearing
denominators exactly as in
Subsection~\ref{sec:dual234}, since
$Y/p\le1/K$ and $D'/p=1/Y$.
\end{proof}

We next compare the second tests.
All limits use the same embeddings
as \eqref{eq:le239}.

\begin{lemma}\label{lem:second240}
For each second test $\mathcal T$,
all but $O_{\eta,K}(1)$ parameters
$c\in\mathcal C_p$ satisfy
\begin{equation}\label{eq:second240}
 R_{\mathcal T}(h,\beta+c\beta';1)
       \le R_{\mathcal T}(h,\beta';1)+\eta .
\end{equation}
The implicit constant is independent
of $Y,p$ for fixed $K$ and the
given lists.
\end{lemma}
\begin{proof}
Discard $c=0$. By scalar invariance
use $\beta'+s\beta$ with $s=1/c$
and compare to $s=0$. At each
active column $x$ lift the two
values $\beta'\bar x,\beta\bar x$
by integer representatives and
take the affine root with these
coefficients and parameter $[s]$.
These roots give the required limit
by \eqref{eq:tail237} and its proof,
since each is congruent to the
corresponding root modulo $p$.

At widths $p^a t_j u_j D'T_0$
and depth $T_0$ apply
Theorem~\ref{thm:jet149}.
The number of nodes per summand is
$O(D')$, the sum of the normalized
orders per summand is bounded, and
$D'\in[K,2K]$. The two quantities
in that theorem therefore satisfy
\[
      S\ll1/(p^a T_0),\qquad
                          D\ll K p^a T_0
\]
for large $T_0$, with constants
depending on the lists and shape.
All distinct parameters have unit
differences. Any set of failures
of \eqref{eq:second240} gives
simultaneous increases of at least
$\eta/2$ for $a$ large enough,
then for $T_0$ in a member of
$\mathcal U_0$, since $p$ is fixed
for both limits. By \eqref{eq:jet149} the number
of failures is at most
\[
 \frac{2SD}{(\eta/2)^2}\ll K/\eta^2.
\]
\end{proof}

\subsection{Preserving the first tests on the same line}
\label{sec:first241}

\sectionopening{In this subsection, we show that along the line of Subsection~\ref{sec:vary240} all but $O_{\eta,K}(1)$ parameters also preserve the first tests at $(g_c,\alpha_c)$ (Proposition~\ref{prop:first241}). For order functions as in Subsection~\ref{sec:parallel175} the proof uses Proposition~\ref{prop:parallel175} and the bound \eqref{eq:sum173} for the generic submodules of Subsection~\ref{sec:pencil173}; general continuous order functions are then approximated. Together with Lemma~\ref{lem:second240} this gives Theorem~\ref{thm:common242}.}

\begin{proposition}\label{prop:first241}
With the same choices, for each
first test $\mathcal T$ all but
$O_{\eta,K}(1)$ parameters
$c\in\mathcal C_p$ satisfy
\begin{equation}\label{eq:first241}
 R_{\mathcal T}(g_c,\alpha_c;1)
          \le R_{\mathcal T}(g,\alpha;1)+\eta
\end{equation}
for sufficiently large $Y$ at fixed
$K$. The bound on the number of
exceptions is independent of $p,Y$.
\end{proposition}
\begin{proof}
\proofstep{Grouped orders}
First suppose the order functions satisfy
the hypotheses of
Subsection~\ref{sec:parallel175}. Write
$K_0$ for the bound called $K$
there, and $N_0$ for the common
finite period. Use $G$ of
Lemma~\ref{lem:vary240} and put
\[
   u=\beta^{\mathsf T},\quad
   v=\beta'{}^{\mathsf T},\quad
   o_\sigma(j,l)
      =\frac{F_{\phi_\sigma}(ju+lv)}
                   {u_{j(\sigma)}Y},\quad
   d_{\sigma,c}(j)=o_\sigma(j,cj).
\]
Here $j,l\in\mathbb F_p$ and
$F_\phi$ is the sum \eqref{eq:sum175}.
By \eqref{eq:one175}, $d_{\sigma,c}(j)$
is exactly the sum of the orders
\eqref{eq:profile153} over nodes
of residue $j$ at $(g_c,\alpha_c)$.

At any fixed $p$, replacing
the sum of the floors of orders
at equal residues by the floor of
the sum changes the normalized
test by $o(1)$ as $T_0\to\infty$.
Indeed at a residue with contributions $x_1,\ldots,x_j$,
\[
 0\le\left\lfloor\sum_i x_i\right\rfloor
      -\sum_i\lfloor x_i\rfloor\le j-1.
\]
The corresponding principal submodules are nested,
so the change of length before normalization is at
most the total number of nodes.

\proofstep{Application of Proposition~\ref{prop:parallel175}}
By \eqref{eq:op240} and
\eqref{eq:point175}, $F_\phi$ is
bounded independently of $p,Y$,
so $o_*=\max_{\sigma,j,l}o_\sigma(j,l)
\ll1/Y$. In particular for large
$Y$ these data satisfy the hypotheses
on the sizes of the orders in
Proposition~\ref{prop:parallel175}.
There $r_0=Y$ and the bound on
$p\|G_\infty\|_{\max}$ depends only
on $K$ and the fixed action.
Since every $y_c$ under consideration
separates up to $c_1p^{1/n}$,
the proposition applies for each
fixed $0<\delta<1/4$ and sufficiently
large $Y$. This gives
\eqref{eq:parallel173}--\eqref{eq:mass173}
with a fixed $M\ge1$ and
translations common to the summands
at each parameter. The arrays are
independent of the parameter.

\proofstep{Intersection with the coefficient space}
Take widths $p^a t_i u_i Y T_0$
and arithmetic depth $T_0$, with
$N_i$ the integer widths and
$N_-,N_+$ their minimum and maximum.
We use \eqref{eq:per173} with
$D=T_0$ and the auxiliary integers
\[
    a_i=\lfloor\delta N_i\rfloor,\qquad
    t=\left\lfloor\delta\min_i a_i/M\right\rfloor.
\]
In particular $a$ is the exponent
of the common dilation whereas
$a_i$ is a degree bound in the
branch construction. Work at fixed
$p$ with $a$ sufficiently large
and then $T_0$ sufficiently large.
Thus $D+a_i\le N_i$ and $t\ge1$.

Let $\mathcal X$ be the direct sum
of the generic submodules of
Subsection~\ref{sec:pencil173} with the
unrestricted factors and the
auxiliary space. Let $\mathcal D$
be the reduced coefficient module
tensored with all full factors
and extended as a constant module
over the generic coefficient ring.
Normalize by the full rank of
one enlarged summand. Use
\[
    F_*=r(\mathcal X\cap\mathcal D),\qquad
    L_c=r(s_{c,t}\mathcal X\cap s_{c,t}\mathcal D)
                  -F_* .
\]
By Lemma~\ref{lem:spec167},
Proposition~\ref{prop:loss167}
and \eqref{eq:sum173},
\begin{align}
    L_c&\ge0,\nonumber\\
    \sum_{c\in\mathcal C_p}L_c
       &\le \frac{W M}{t}
           \left(\delta N_+
                        +p(T_0+N_+o_*)\right)
                           \ll_{\delta,K}1 .
                                            \label{eq:sum241}
\end{align}
Indeed $\mathcal D$ has height
zero, $1/t\le 4M/(\delta^2 N_-)$,
$N_+/N_-$ is bounded, $po_*\ll K$,
and $pT_0/N_-\ll p^{1-a}/Y$.
This is the point at which taking
the large widths before using
the bound is essential.

\proofstep{Comparison with the finite tests}
Write $F_c$ for the finite test
with grouped orders $d_{\sigma,c}$
at the integer representatives.
Specialization extends the coefficient
subspace by the full constant factors.
The maps $\Phi_c$ in \eqref{eq:phi172}
are identical on the summands sharing
a coordinate, so the tensor of
these maps preserves the coefficient
condition. Extension by full free
factors does not change $F_c$.
By contraction of intersection
and \eqref{eq:per173},
\[
    |F_c-F_*-L_c|
       \le W\left(5\delta+
                 \frac{(p+1)T_0+3p}{N_-}\right).
\]

Choose $\delta$ so small that the
first term including $W$ is below
$\eta/16$, and take $a$, then $T_0$,
large enough to make the second
term below $\eta/16$ as well.
Since $L_0\ge0$, we have
$F_c-F_0\le L_c+\eta/4$.

Any failures of \eqref{eq:first241}
give simultaneous differences
$F_c-F_0>3\eta/4$ for sufficiently
large $a$ and then on a member
of $\mathcal U_0$, by the grouping
argument and
Proposition~\ref{prop:precision237}.
Their number is bounded by
\eqref{eq:sum241} divided by
$\eta/2$.

\proofstep{Continuous order functions}
Approximate each order function uniformly
within $\epsilon$ by nonnegative
order functions as in
Subsection~\ref{sec:parallel175}, all supported
in a fixed compact enlargement.
For example enclose its support
in the product of a real box
with room to spare and a compact
open finite box. By uniform
continuity partition the finite
box into cosets of a common
sufficiently small open subgroup.
Use values at one representative
on each coset and interpolate the
real variables on a sufficiently
fine rectangular grid, linearly in
each variable separately. This
preserves nonnegativity and gives
a Lipschitz function vanishing at
the real boundary, extending by
zero. Take a common multiple of
the finitely many periods.

The number of relevant columns per
summand in this enlargement is $O(Y)$
uniformly in $c$, by
\eqref{eq:sh238}. Changing the
orders changes a normalized
test in the limit by $O(\epsilon)$
uniformly in $c$. At each node
intersect via the polynomial with
the larger of the two exponents
there, and sum the absolute
differences, at most
$\epsilon/(u_{j(\sigma)}Y)$ per
node before rounding. The floor
errors vanish for fixed $p$ as
$T_0\to\infty$.

Choose $\epsilon$
so both changes in \eqref{eq:first241}
are below $\eta/4$. Apply the
proved assertion with $\eta/2$
to the approximating order functions
on the same line. Its proof requires
only the geometric estimates on
that line, which do not change
under approximation.
\end{proof}

\section{Fixed polynomial spaces and external expressions}\label{sec:grp55}

\sectionopening{In this section, we complete the choice of pairs of lattices and pass from scalar rank tests to the reductions of external lattice expressions. Subsection~\ref{sec:common242} combines the results of Section~\ref{sec:grp54} into one pair at which both lists of reduced tests are close to their constants (Theorem~\ref{thm:common242}). Subsections~\ref{sec:old243} and~\ref{sec:second244} add fixed polynomial coordinates to the tests, in the latter at widths scaled by the second density $D'$ (Theorem~\ref{thm:old243} and Proposition~\ref{prop:second244}). Subsection~\ref{sec:out245} shows that the reduction of an expression is close to the expression evaluated on reduced leaves (Theorem~\ref{thm:out245}). Subsection~\ref{sec:same246} identifies the reductions of a fixed expression on the two sides (Corollary~\ref{cor:same246}) and deduces the comparison \eqref{eq:exchange246} of excesses.}

\subsection{Simultaneous approximation of both lists of ranks}
\label{sec:common242}

\sectionopening{In this subsection, we choose a parameter on the line of Subsection~\ref{sec:vary240} outside the exceptional sets of Lemma~\ref{lem:second240} and Proposition~\ref{prop:first241}. Theorem~\ref{thm:common242} gives a pair at which both lists of reduced tests are within $\epsilon$ of their constants, at every depth $\theta\ge1$ and also at the widths \eqref{eq:width242}. The result has no hypothesis about how close the minima of different tests are to each other: each test is compared to its own limit.}

\begin{theorem}\label{thm:common242}
For the two finite lists of
Subsection~\ref{sec:starts239} and any
$\epsilon>0$, choose $K$ sufficiently
large, then $Y$ sufficiently large.
There exist a degree-one pair with
$KY\le p\le2KY$, stable matrices
$g,h$ of densities $Y,p/Y$, paired
residue rows $\alpha,\beta$, and
a common choice of the extensions
$\tau$ of Subsection~\ref{sec:precision237}
such that
\begin{align}
  |R_{\mathcal T}(g,\alpha;\theta)
                 -b_{\mathcal T}|&<\epsilon
                              &&\text{on the first list},\nonumber\\
  |R_{\mathcal T}(Jh,\beta;\theta)
                 -b_{\mathcal T}|&<\epsilon
                              &&\text{on the second list}
                                      \label{eq:both242}
\end{align}
simultaneously for every fixed
$\theta\ge1$. The pairing is
\eqref{eq:pair234} for $g,h$,
with the size and separation of
Lemma~\ref{lem:vary240}.
The shape constants are independent
of the lists and $\epsilon$.
Both rows lift to integral directions.
For every such lift each of its
characteristic-zero tests differs
from its $b_{\mathcal T}$ by less
than $\epsilon$, and the difference
between the reduced limit and the
corresponding field value is
nonnegative and less than $\epsilon$.
One may also require, in addition,
\eqref{eq:both242} for the limits
using the following widths with
a common $T=p^aT_0$,
\begin{equation}\label{eq:width242}
    t_j u_j YT \quad\text{on the first list},
     \qquad
    t_j u_j pT \quad\text{on the second}.
\end{equation}
Here $T_0\to\mathcal U_0$ first
and $a\to\infty$ next at fixed $p$.
\end{theorem}
\begin{proof}
\proofstep{Choice of the parameter}
Use $\eta<\epsilon/5$ in
Proposition~\ref{prop:starts239}.
In $\mathcal C_p$ remove all
exceptional parameters of
Lemma~\ref{lem:second240} and
Proposition~\ref{prop:first241}.
At fixed $K$ the number remaining is at least
$|\mathcal C_p|-O_K(1)>0$ for large $Y$.
Choose such a $c$. Use $g_c,h$ and the
rows $\alpha_c,\beta+c\beta'$.
At $\theta=1$ the upper bounds
in \eqref{eq:le239} increase by
at most $\eta$ for each test.
Proposition~\ref{prop:precision237}
gives the same upper bounds
for every $\theta\ge1$.

\proofstep{Lower bounds}
Every row lifts by the last
argument of Subsection~\ref{sec:dual234}.
At each lift the reduced limit
dominates the field test by
\eqref{eq:start237}. By the uniform
lower bound of Theorem~\ref{thm:ray161}
at the shapes \eqref{eq:sh238},
all these field tests are greater
than $b_{\mathcal T}-\eta$ for
large $K$ and then large $Y$.
This proves also the assertion
about losses.
\proofstep{The widths \eqref{eq:width242}}
We give details for the additional
choice \eqref{eq:width242}. The first
list is unchanged. In the proof of
Proposition~\ref{prop:starts239},
after fixing the pair, keep all
second tests and include a second
copy of each with starting widths
$t_j u_j T_0$. For that copy multiply
all its original starting widths
by $1/D'$. At fixed $p,Y$ this is
a common scalar independent of $T_0$,
so Theorem~\ref{thm:finite143}
gives identical field tests.
The short direction chosen for the
original tests still works.
Theorem~\ref{thm:jet165} gives
$O_\eta(1)$ in \eqref{eq:ht238}
for the added tests, since the width
factor there decreases by $D'$ and
the normalized orders stay fixed.
For these tests $L\ll K$ in
Subsection~\ref{sec:precision237}. Choose
$\delta'>0$ smaller, depending
on $K$, before imposing the lower
threshold on $Y$. Then the entire
second loss bound is still
$O_\eta(K/(\delta'\log p))$.
Choose the common extensions for
this enlarged sum.

In the proof
of Lemma~\ref{lem:second240} the
new bounds give
\[
 S\ll K/(p^a T_0),\qquad D\ll p^aT_0,\qquad
 2SD/(\eta/2)^2\ll K/\eta^2.
\]
Thus the bound for the number of exceptions is unchanged,
and we can avoid all these exceptions
at once. In the new copies take
the exponent $a+1$ instead of $a$,
permitted by
Proposition~\ref{prop:precision237}.
This proves \eqref{eq:width242}
with the same pair and extensions.
\end{proof}

\subsection{Including fixed polynomial spaces in the two tests}
\label{sec:old243}

\sectionopening{In this subsection, we enlarge the tests of Theorem~\ref{thm:common242} by fixed coordinates, that is, polynomial coordinates of fixed widths $\lambda_iT_0$ carrying fixed roots in $F$, and we show that the theorem still holds for the enlarged tests (Theorem~\ref{thm:old243}). The subsection ends with a remark allowing the limit in \eqref{eq:small143} to be taken along $\mathcal U_0$ in Subsections~\ref{sec:precision237}--\ref{sec:old243}.}

We enlarge the lists in
Theorem~\ref{thm:common242}. A test
may also have finitely many
coordinates of widths $\lambda_iT_0$
with fixed $\lambda_i>0$. Summands
using them have fixed finite lists
of roots in $F$, fixed normalized
orders and cutoffs. These coordinates
are separate from the coordinates
at $g$ or $Jh$, respectively.
Call them the fixed coordinates.

All summands, including these, occur
in one test \eqref{eq:tensor140}
with the same hypothesis
\eqref{eq:small143}. The new summands
can represent fixed points at
arbitrary fixed positive widths.

\begin{theorem}\label{thm:old243}
The constants $b_{\mathcal T}$ exist
also for the enlarged tests.
Theorem~\ref{thm:common242} holds
for these tests, multiplying
\emph{all} the widths on each side
by the corresponding multiplier.
In particular in \eqref{eq:width242}
the widths of the fixed coordinates
are $\lambda_i T$ on the first
side and $\lambda_i Y T$ on the
second, where $T=p^aT_0$.
\end{theorem}
\begin{proof}
\proofstep{The field tests}
Let $B_0$ be the tensor of the full
fixed polynomial spaces, and
$B_1$ the tensor of the full
variable spaces. After permutation,
put
\[
  C'=(C\otimes B_0)\cap
        \bigoplus_\sigma(E_0\otimes U_\sigma),
\]
where $U_\sigma$ is the prescribed
condition in $B_0$ in a fixed
summand and $B_0$ otherwise.
In the remaining test with coefficient
space $C'$ and auxiliary dimension
$b_0\dim B_0$, use full conditions
in the fixed summands. An unused
full variable coordinate can be
added if necessary. This test is
exactly the field test by taking
a basis in $B_1$. Moreover
\[
      h_{\rm abs}(C')/(b_0\dim B_0\,T_0)=O(1)
\]
by submodularity and \eqref{eq:Ht143}
on the fixed order functions. This is
\eqref{eq:height159}, sufficient
for Theorem~\ref{thm:ray161}.
It proves existence of the constants
and uniform convergence of the
infima in the indicated shapes.

The field tests remain invariant
under a common change of scale by
Theorem~\ref{thm:finite143} on the
original test with both kinds of
coordinates. Applying that theorem
directly to $C'$ could fail its
hypothesis on height.

\proofstep{The arithmetic reductions}
Use the original test throughout
the arithmetic reductions. At
every prime under consideration
the fixed roots are integral at
$\iota$ once we exclude finitely
many primes. Thus the proof of
Proposition~\ref{prop:precision237}
works unchanged, with a fixed
additive contribution to $L$.
In Lemma~\ref{lem:bounded238}
use the test with $C'$ for the
choice on lines. Only the variable
roots are to be separated. For
\eqref{eq:ht238} use the identity
on the fixed coordinates, which
contribute $O(1)$ to the bound
by \eqref{eq:Ht143} before absorption
in $O_\eta(Y)$. This verifies
the averaging argument
\eqref{eq:av239} and the estimate
at the second point.

\proofstep{The estimates on the lines}
On the lines, intersect the reduced
coefficient module with the fixed
summand conditions first, at the
current widths and depth, as in
the definition of $C'$. This is a
constant submodule with respect to
the parameter on the line, and
may have torsion. It need not be
the reduction of $C'$. The algebra
of the intersection is valid over
the truncated ring by taking a
basis of the full remaining tensor.
Use Theorem~\ref{thm:jet149} for
this module on the second line.
The scalar substitution of
Lemma~\ref{lem:second240} acts
only on variable coordinates
and leaves the fixed conditions
unchanged.
On the first line it has height
zero for the polynomial parameter
of Subsection~\ref{sec:chain167}. Thus
\eqref{eq:sum241} holds with just
the variable widths in $N_-,N_+$.

Finally, in the additional second
copy in Theorem~\ref{thm:common242}
start the fixed widths at
$\lambda_i T_0/D'$. Their contribution
to \eqref{eq:ht238} is $O(1/D')$,
and their contribution to $L$
is $O(D')=O(K)$. Hence all the
estimates there apply and the
exponent $a+1$ gives
$p^{a+1}\lambda_iT_0/D'=\lambda_i YT$.
\end{proof}

One may replace the limit in
\eqref{eq:small143} throughout
Subsections~\ref{sec:precision237}--\ref{sec:old243}
by a limit along $\mathcal U_0$.

Indeed the first part of the proof
of Theorem~\ref{thm:finite143}
uses precisely this limit for the
heights. The boundedness hypothesis
of Subsection~\ref{sec:rank159} can then
be arranged by discarding the
indices where the normalized
coefficient height exceeds one.
The same restriction to a member
of $\mathcal U_0$ works for any
fixed finite list. In the estimates
of \eqref{eq:ht238} take the limit
along $\mathcal U_0$ for the
coefficient part. All other terms
are controlled as before.

\subsection{Testing at a scale depending on the second density}
\label{sec:second244}

\sectionopening{In this subsection, we use that the first point in Theorem~\ref{thm:common242} changes when we choose a parameter on the line, while the second lattice matrix stays fixed. This allows a stronger conclusion about incidences with fixed points on that side: Proposition~\ref{prop:second244} admits second tests with fixed coordinates of starting width $\lambda_iD'T_0$, compared with the minima \eqref{eq:min244} at $Jh$. The factor $p$ in the resulting widths permits the identification of the two sides in Subsection~\ref{sec:same246}.}

\begin{proposition}\label{prop:second244}
In addition to Theorem~\ref{thm:old243}
allow finitely many further second
tests. In each such test a fixed
coordinate may have starting width
$\lambda_i D'T_0$ in place of
$\lambda_iT_0$. As before,
$D'=p/Y=D(h)$. For these tests
replace $b_{\mathcal T}$ throughout
the second conclusion of
Theorem~\ref{thm:common242} by
\begin{equation}\label{eq:min244}
     m_{\mathcal T}(Jh)
             =\inf_\gamma f_{\mathcal T}(Jh,\gamma)
\end{equation}
at the selected matrix and the
stated starting widths. This applies
also to the extra copies with all
starting widths divided by $D'$.
Consequently the new coordinates
in those copies have width
$\lambda_i pT$ in \eqref{eq:width242}.
\end{proposition}
\begin{proof}
At a given $h$ absorb the fixed
coordinates into $C'$ for the
direction choice as in
Subsection~\ref{sec:old243}. The sublevel
sets at tolerance $\eta/2$ above
\eqref{eq:min244} are nonempty by
definition and open on lines by
Theorem~\ref{thm:jet149}. The
estimate on the number of failures
is unchanged: the variation involves
only variable nodes and the same
normalized ranks, independently
of the auxiliary dimension and
the height of $C'$. The proof of
Lemma~\ref{lem:bounded238} thus gives
a common short direction within
$\eta$ of every required value,
including the additional minima.

The original tests with specified
limits still satisfy the uniform
bounds at all directions.

For each new test the bound \eqref{eq:Ht143}
contributes $O(D')$ on the extra fixed
coordinates and $O(1)$ on dividing
all widths by $D'$. The corresponding
contributions to $L$ are $O(1/D')$
and $O(1)$. Theorem~\ref{thm:finite143}
still applies at this $h$ before
absorption, giving the same field
minimum for both choices.
Thus the singleton determinant
estimate and the enlarged choice
of common extensions apply.

In Lemma~\ref{lem:second240}
these conditions remain fixed on
the line. Only the comparison at
$h$ is needed, so the field lower
bound for the additional tests is
immediate from \eqref{eq:min244}.
This proves the result.
\end{proof}

In particular an ordinary fixed
coordinate of the first list and
a density-scaled fixed coordinate
of the second can be tested at
widths $\lambda_iT$ and $\lambda_i pT$.
Their roots, cutoffs and normalized
orders can be identical, with no
dependence on the lattice data.
It is the factor $p$ here that
permits the identification after
reduction.

\subsection{From the scalar tests to external lattice expressions}
\label{sec:out245}

\sectionopening{In this subsection, we pass from scalar tests to the expressions built by sums and intersections from the leaves listed below. Theorem~\ref{thm:out245} shows that, at the pairs of Theorem~\ref{thm:common242}, the reduction $sV$ of each expression $V$ is close to the expression $V^s$ evaluated on reduced leaves, and that the field rank of $V[a]$ is nearly independent of $a$ and of the lifts. The proof interpolates the leaves by Theorem~\ref{thm:code184} and Proposition~\ref{prop:encode185} and applies Theorem~\ref{thm:old243} and Proposition~\ref{prop:second244} to the equations of the tree.}

We pass to the actual subspaces in
Subsection~\ref{sec:model186}. Take a fixed
finite list of expressions on each
side. In an expression one can use
any of the following leaves in a
common external space of dimension
$N=(e_0q)^k$.
\begin{enumerate}
\item A subspace $A$ at one position of the
variable point, extended by the
other full external factors, with
a fixed shift.
\item The corresponding value at
a fixed point over $F$, with a
fixed shift. On the second side
one may add $\log D'$ to that shift.
\item A fixed subspace of normalized
height tending to zero along
$\mathcal U_0$, including zero
and the full space.
\end{enumerate}
Use sums and intersections to build
the expressions. Different templates
with common external spaces may
be used, with the coefficient height
hypothesis \eqref{eq:small186} for
each.

Choose the factorial in
\eqref{eq:q186} large enough for
all the internal dimensions, using
the largest number of polynomial
coordinates. Every fixed common
multiplier of the widths is permitted
in taking the inner limit. A shift
of the whole expression is applied
to all leaves of the first two kinds.

Use the enlargement of the lists
in Proposition~\ref{prop:second244}.
Set $s$ equal to saturated reduction
at the selected $\tau$ at depth
$T_0$. Write $V[a]$ for a field
expression $V$ with additional shift
$a\log p$ on the first side and
$a\log p+\log Y$ on the second.

The expressions are taken at integral
lifts of the selected rows, with entries
in $\mathcal O_F$, fixed before
taking the $T_0$ limit. For
each expression let $V^s[a]$
denote the evaluation of its tree
after applying $s$ to each leaf
at these widths. All distances are
normalized by the full ambient size.
We write
\[
     \mathcal D(U,V)=
        \limsup_{a\to\infty}\lim_{\mathcal U_0}
                                     \Delta(U[a],V[a])
\]
for such families. The same notation
will be used when an argument already
includes reduction.

The embeddings
$\tau$ are the same for every $a$:
the field at $T_0$ may be taken to
contain the templates, constants
and $F$. Subspaces defined by the
selectors over these fields
are unchanged by extension, as
proved in Subsection~\ref{sec:height183}.

\begin{theorem}\label{thm:out245}
For any $\epsilon>0$, choose the
pairs of Theorem~\ref{thm:common242}
with sufficiently many scalar tests
and sufficiently small tolerance.
Then for all expressions in the
given lists, including all subexpressions,
\begin{equation}\label{eq:out245}
              \mathcal D(sV,V^s)<\epsilon .
\end{equation}
This holds for every choice of the
integral lifts, at each fixed pair.
There is also a computation using
only reduced coefficient relations
and polynomial summands with residue
roots in place of the reductions of
the leaves of the first two kinds.
The distance of that computation
from $sV$ can be made less than
$\epsilon$. For each $V$ the
inner field rank of $V[a]$ differs
by less than $\epsilon$ from a
single number independent of $a$
and the lifts. For the expressions
without the additional $\log D'$
in the second kind of leaf, this
number can be taken independent
of the selected pair.
\end{theorem}
\begin{proof}
\proofstep{Interpolation of the leaves}
Choose an interpolation precision
$D$ and use
Theorem~\ref{thm:code184} and
Proposition~\ref{prop:encode185}
at each leaf of the first two kinds.
Give different occurrences separate
internal coordinates, extending by
the full tensor of the unused ones.
Every occurrence then uses the same
external space extended by a full
tensor $P$. Write $\widetilde V$
for the resulting expression.
If $l$ bounds the number of leaves
we have
\begin{equation}\label{eq:approx245}
      \Delta(V\otimes P,\widetilde V)
                       \le l/(2D)
\end{equation}
eventually at each fixed pair and
each fixed $a$, by contraction.
For all coefficient subspaces used
below height is divided by $NT_0$
before the extension by $P$. In
particular each leaf relation has
normalized height tending to zero
by \eqref{eq:coeff185} and extension
by full external factors.

\proofstep{Equations for a tree}
Keep all variables, writing $x_v$ for the value at
vertex $v$. At a leaf retain the variables
for the summands in the domain of its relation.
At a constant leaf use
just its specified subspace. Internal
vertices have unrestricted values.
The product of these conditions
before extension by $P$ is a subspace
$U$ in a fixed number of copies
of the external space. Let $E$ impose, at each
internal vertex $v$ with successors $u,w$,
\[
 \begin{cases}
 x_v=x_u+x_w &\text{for a sum},\\
 x_v=x_u=x_w &\text{for an intersection}.
 \end{cases}
\]
Put $E^0=E\cap\{x_{\rm root}=0\}$. The
two coefficient subspaces
\[
                C_1=U\cap E,\qquad C_0=U\cap E^0
\]
have normalized height tending to
zero. Indeed $E,E^0$ have height
$O(N)$ by the fixed rational matrix
argument of Subsection~\ref{sec:encode185}
and the assertion follows by
submodularity.

Let $X$ impose the polynomial
conditions on the summands in the domain with
full spaces on all the other
variables. The two tests
\[
       W_i=(C_i\otimes P)\cap X,\qquad i=0,1,
\]
use the normalization $N\dim P$.
They have precisely the form of
Theorem~\ref{thm:old243} or
Proposition~\ref{prop:second244},
using full summands for unrestricted
variables. Projection to the root gives
\[
 0\longrightarrow W_0\longrightarrow W_1
 \longrightarrow\widetilde V\longrightarrow0,
 \qquad r(\widetilde V)=r(W_1)-r(W_0).
\]
Use the two tests for every tree and
subtree with a common tolerance
$\delta>0$. The difference of the
two limiting ranks is independent
of common shift by
Theorem~\ref{thm:finite143}. The
individual field ranks are within
$\delta$ of their respective constants
or their minima at $Jh$. This
proves the field rank conclusion
with error $2\delta+l/(2D)$ by
\eqref{eq:approx245}.

\proofstep{Projection after reduction}
Write $\widehat W_i=(sC_i\otimes sP)
\cap sX$. We have $sW_i\subseteq
\widehat W_i$. By
Theorem~\ref{thm:common242} with
the stated enlargements,
\[
 \limsup_{a\to\infty}\lim_{\mathcal U_0}
   \big(r(\widehat W_i)-r(sW_i)\big)\le\delta
 \qquad(i=0,1).
\]
To evaluate the tree over the
truncated ring, however, we use
$C'_1=sU\cap sE$, $C'_0=sU\cap sE^0$.

For large $p$ the spaces $sE,sE^0$
are the solution spaces of the same
equations over the ring, by row
reduction over the rationals and
exclusion of the finitely many
prime denominators and nonunit
pivots. By \eqref{eq:det142},
\[
 \frac{\ell(C'_i)-\ell(sC_i)}N
      \le [F:\Q]\,
      \frac{h_{\rm abs}(U)+h_{\rm abs}(E_i)}
           {NT_0\log p}
                     \quad\text{on average over extensions},
\]
where $E_1=E$ and $E_0=E^0$ in
this formula. The right side tends
to zero along $\mathcal U_0$ at
the fixed prime.

We can and do
include this finite sum of
nonnegative discrepancies in the
choice of $\tau$ in
Subsection~\ref{sec:starts239}, multiplying
the sum by a fixed large constant
before minimizing. More explicitly,
if the sum of the other initial
losses has mean with limit below
$\eta$, the enlarged sum with weight
$M_0$ on these discrepancies still
has mean with limit below $\eta$.
The original initial bounds persist,
and the sum of the discrepancies
has limit at most $\eta/M_0$.
All these coefficient equations
are independent of the final line
parameter and of $a$. Choose $M_0$
to make this last bound $<\delta$.

\proofstep{The recomputed expression}
Let $W'_i=(C'_i\otimes sP)\cap sX$.
Since $sC_i\subseteq C'_i$,
we have $sW_i\subseteq W'_i$, and by contraction
\[
 e_i=r(W'_i)-r(sW_i)\quad\text{satisfies}\quad
 \limsup_{a\to\infty}\lim_{\mathcal U_0}e_i\le2\delta .
\]
The recomputed expression $V'$
with reduced leaf relations and
reduced polynomial summands is the
projection of $W'_1$ with kernel
$W'_0$. Projecting integral representatives gives
$\operatorname{pr}_{\rm root}(sW_1)\subseteq s\widetilde V$.
Since $sW_1\subseteq W'_1$, we get
\[
 r(V'\cap s\widetilde V)\ge r(W_1)-r(W'_0)
   =r(\widetilde V)-e_0,\qquad
 r(V')=r(\widetilde V)+e_1-e_0.
\]
Consequently
\[
      \Delta(V',s\widetilde V)\le e_1+e_0.
\]
This proves that, after extension by full factors,
$\mathcal D(V',sV)\le4\delta+l/(2D)$, since
reduction contracts distance.
At each leaf the same proof has
bound $4\delta+1/(2D)$.
Using the leaf estimates and
contraction up the tree gives
\[
      \mathcal D(sV,V^s)
              \le4(1+l)\delta+l/D .
\]
\proofstep{Residue roots}
Finally we may replace every root
in $V'$ by its residue representative.
The comparison \eqref{eq:div139}
with exponent one at the amplified
widths has error tending to zero
in the two limits, since at fixed
$p$ each list is finite and each
width divided by the depth tends
to infinity. This applies also to
the fixed coordinates. Use the
contraction of a relation from
Lemma~\ref{lem:relation138}, whose
proof works by additivity of lengths.
Take $D$ large and then $\delta$
small to prove the theorem.
\end{proof}

\subsection{Identifying the two copies of a fixed expression}
\label{sec:same246}

\sectionopening{In this subsection, we compare a fixed expression $Z$, taken at shift $0$ on the first side and at shift $\log D'$ on the second. Corollary~\ref{cor:same246} shows that, at the choices of Theorem~\ref{thm:out245}, the reductions of the two copies agree in the limit. We then deduce the comparison \eqref{eq:exchange246} of the excesses of $Z$ against expressions of the two lists, which is used in Corollary~\ref{cor:bridge249}.}

Write $Z(t)$ for a fixed expression
of Subsection~\ref{sec:first199} with all
roots in $F$, also allowing leaves
of the third kind of
Subsection~\ref{sec:out245}. Their coordinates
and representatives are unchanged
by the shift. On the first side
take $Z(0)$, and on the second
take $Z(\log D')$. We use exactly
the same external space on both
sides, including the same bases
of the selector spaces.

\begin{corollary}\label{cor:same246}
In the choices of
Theorem~\ref{thm:out245}, for every
fixed finite list of $Z$ we can
also require
\begin{equation}\label{eq:same246}
  \limsup_{a\to\infty}\lim_{\mathcal U_0}
     \Delta\big(s Z(a\log p),
                s Z((a+1)\log p)\big)<\epsilon .
\end{equation}
Equivalently the two terms are
the reductions of the first
and second expressions at the
respective shifts of that theorem.
\end{corollary}
\begin{proof}
\proofstep{Reduction to the internal factors}
Indeed $\log D'+\log Y=\log p$.
Include the two expressions and
use a common interpolation precision
in Theorem~\ref{thm:out245}, with
error below $\epsilon/3$ for each
recomputed expression. The equations
on their external variables, including
the reduced coefficient relations,
are identical. Compare each internal
polynomial space of width
$\lambda p^aT_0$ with that of
width $\lambda p^{a+1}T_0$.
Here $\lambda>0$ absorbs the fixed
point, weight and shift. Interleave
$p$ copies as in Subsection~\ref{sec:mono139}.
The relative loss of full dimension
from integer parts tends to zero
at each fixed $p,a$.

\proofstep{Restriction to the smaller ranges}
One may
temporarily restrict to the smaller
full ranges in the larger space:
for the polynomial conditions this
changes the distance by at most the sum of the
relative losses over all their
factors per summand, by projection
to the omitted coordinates. The
additional cutoff discrepancy in
each summand is also negligible since
$0\le\lfloor pHw\rfloor-p\lfloor Hw\rfloor<p$
at width $H=\lambda p^aT_0$. On
the restricted full tensor the
constant coefficient relations
are unchanged. Conditions for
constant leaves can also be
restricted with this loss. More
explicitly, intersecting all
variables with the smaller full
ranges before projection changes the distance
by at most the number of copies
of the full tensor in the tree
times the relative loss. This
number is fixed at the chosen
interpolation precision.
\proofstep{Comparison of the summands}
For each summand \eqref{eq:div139}
then gives an error with inner
upper limit at most $2m/(\lambda p^a)$,
with $m$ its number of roots,
since the depth is $T_0$. Thus
the resulting reduced computations
agree up to distance tending to
zero as $a\to\infty$, by contraction
in each summand. Extension by full
factors and interleaving act on
internal coordinates only. Hence
the two external subspaces in
\eqref{eq:same246} are compared
in the original common basis, and
the triangle inequality proves
the assertion. Equality in distance
zero is obtained on taking a further
limit of pairs chosen with tolerances
tending to zero.
\end{proof}

More generally, let $A$ be any
expression of the first list,
and $A'$ any expression of the
second in the same external space.
At a fixed chosen pair let
\[
        d=\mathcal D(sA,sA').
\]
Suppose \eqref{eq:same246} holds,
and the distance from the reduction
of the meet to the meet of the
reductions is below $\epsilon$
in $\mathcal D$ for $Z(0),A$ on
the first side and $Z(\log D'),A'$
on the second. The latter two
bounds follow by applying
Theorem~\ref{thm:out245} with
tolerance $\epsilon/3$ to the
two entries and their meet on
each side, using contraction.
Then
\begin{equation}\label{eq:exchange246}
  \left|\partial(Z(0),A)
           -\partial(Z(\log D'),A')\right|
                      \le d+3\epsilon .
\end{equation}
Here the excesses are field values
after taking $\mathcal U_0$.

To see \eqref{eq:exchange246},
common shift invariance of the
field ranks permits either shift
in Subsection~\ref{sec:out245} on its own
side, by Proposition~\ref{prop:model186}.
Reduction preserves the rank of
each field expression. Thus the
two errors for the meets contribute at
most $2\epsilon$ in total on
replacing field excesses by
reduced excesses. Apply the
triangle inequality and
\eqref{eq:same246} to these
reduced excesses. A constant $C$
in place of $Z$ introduces no error in
\eqref{eq:same246}, since it is
literally the same subspace.

\begin{remark}[The mixed distance]
Inequality~\eqref{eq:exchange246} bounds the difference of the two
excesses by the mixed distance $d=\mathcal D(sA,sA')$. A bound for $d$
when $A,A'$ are the moving expressions is not proved in this paper. For
the remaining height comparison~\eqref{eq:weaker229} it would suffice, by
Theorem~\ref{thm:aux247}, that one family $J$ with
$\lim_{\mathcal V}H_Y/Y\le\Psi R$ satisfy~\eqref{eq:goal247}. These
comparisons are not part of Theorems~A and~B and are not used in their proofs (Table~\ref{tab:deps}).
\end{remark}

\section{Weighted comparisons at the first point}\label{sec:grp56}

\sectionopening{In this section, we reduce the remaining height comparison \eqref{eq:weaker229} to a lower bound for one weighted comparison, and we produce from one argument on the second lattice a subspace satisfying the reduced form of that bound. Subsection~\ref{sec:aux247} formulates the comparison with arbitrary auxiliary variables (Theorem~\ref{thm:aux247}), and Subsection~\ref{sec:score248} tests it at one interpolation precision (Proposition~\ref{prop:score248}). Subsection~\ref{sec:bridge249} chooses the first point so that both incidences in \eqref{eq:goal247} hold, also after reduction (Lemma~\ref{lem:bridge249} and Corollary~\ref{cor:bridge249}). Subsection~\ref{sec:half250} compares tensor sums at half the arithmetic depth (Lemma~\ref{lem:half250}), and Subsection~\ref{sec:freq251} combines these results with Theorem~\ref{thm:freq236} to construct the subspaces $J(\xi)$ of Theorem~\ref{thm:freq251}.}

\subsection{A single weighted comparison with auxiliary variables}
\label{sec:aux247}

\sectionopening{In this subsection, we give a version of the remaining height comparison of Subsection~\ref{sec:signed229} in which the second family may still have arbitrarily many internal variables. Theorem~\ref{thm:aux247} shows that \eqref{eq:weaker229} follows from the lower bound \eqref{eq:goal247} for one family $J$ with $\lim_{\mathcal V}H_Y/Y\le\Psi R$. The subsection ends with a check of the coefficient $1-\theta$ on the family $I^{[k]}(y_Y;\log Y)$.}
Use Subsection~\ref{sec:signed229} with
$0<\sigma\le1$ and put
\[
    \theta=\sigma/e,\qquad C^*=C_\theta,\qquad
                        W_Y=Z(\log Y).
\]

At each $Y,T_0$ extend the external
space of dimension $N=(e_0q)^k$
by the full tensor factor $P_{Y,T_0}$
of any finite dimension $d_{Y,T_0}\ge1$.
Use arbitrary subspaces $J_{Y,T_0}$
of the resulting spaces over
$\overline{\Q}$. For $D\in\mathcal L$
define
\[
   g_Y(D)=\lim_{\mathcal U_0}
       \partial(D_{T_0}\otimes P_{Y,T_0},J_{Y,T_0}),
   \qquad
   H_Y=\lim_{\mathcal U_0}
      \frac{h_{\rm abs}(J_{Y,T_0})}{Nd_{Y,T_0}T_0}.
\]
The excess is normalized by
$Nd_{Y,T_0}$. Full extension is
isometric, so the first expression
is independent of representatives
for $D$. With $\mathcal V$ any free
ultrafilter tending to infinity on
the chosen densities $Y$, put
\[
       g(D)=\lim_{\mathcal V}g_Y(D),
       \qquad x(J)=\lim_{\mathcal V}g_Y(W_Y).
\]
Here $\mathcal V$ can differ from
the ultrafilter used to define
$b_B$ in Subsection~\ref{sec:first191}.

\begin{theorem}\label{thm:aux247}
If $\lim_{\mathcal V}H_Y/Y\le\Psi R$,
then
\begin{equation}\label{eq:upper247}
    \int_0^1 g(C_v)\,dv\le x(J)+2\eta,
         \qquad
         (1-\theta)g(C^*)-x(J)\le 2\eta .
\end{equation}
It suffices for \eqref{eq:weaker229}
that, up to arbitrarily small loss,
some such family satisfy
\begin{equation}\label{eq:goal247}
      (1-\theta)g(C^*)-x(J)
                         \ge b_B(C^*)-5\eta .
\end{equation}
There is no prescribed rank for $J$
and no requirement that it be
close to a full tensor extension
of an external subspace.
\end{theorem}
\begin{proof}
\proofstep{Properties of $g$}
The function $g$ is nonnegative,
increasing, submodular and
$1$-Lipschitz. Indeed tensoring
with a full factor commutes with
sums and intersections and multiplies
dimensions by the dimension of
that factor. Use the corresponding
properties of directed excess
in the first variable and take
the limits.

\proofstep{The upper bounds}
For each $b$ apply the prime
interval argument of
Theorem~\ref{thm:budget229} to
$P_b$ with the new factors.
At each finite index tensoring
with the full factor repeats the
matrices, saturated reductions
and intersections in a direct
sum. Thus every normalized fixed
loss and the comparison between
the reduced $Z(-l)$ and $W_Y$
are unchanged. Use a common
field including $J_{Y,T_0}$, allowed
by Proposition~\ref{prop:arith188}.
The remaining local excess from
the reduction of $W_Y$ extended
by the full factor to that of $J$
is bounded above, after averaging
and taking the inner limit, by
$g_Y(W_Y)$. The total weighted
loss for $P_b,J$ at all the
pairs used is at most
$H(P_b)+H_Y$ by \eqref{eq:det142}
on an attaining representative
of $P_b$, divided by
$Nd_{Y,T_0} T_0$. Here the full
factor repeats the height of $P_b$
exactly $d_{Y,T_0}$ times.

Consequently the same sum over
$J_2$ disjoint intervals gives
\[
    g(P_b)\le x(J)+\eta+
                \frac{\Psi R}{J_2a_2}\le x(J)+2\eta .
\]
This holds for each fixed $b$,
since $H(P_b)/Y$ tends to zero.
Apply \eqref{eq:flag228} on the
original lattice with this $g$,
and use monotonicity for the
pointwise estimate. This proves
\eqref{eq:upper247}. In particular
the choice of $C^*$ stays the
same for every enlargement and
every $\mathcal V$.

\proofstep{Sufficiency}
Combining \eqref{eq:goal247}
with \eqref{eq:upper247} and taking the loss to zero gives
\[
 b_B(C^*)-5\eta\le (1-\theta)g(C^*)-x(J)\le 2\eta,
 \qquad b_B(C^*)\le 7\eta.
\]
Now
$1-r(C^*)\le\lambda/\theta$ by
\eqref{eq:cost229}. Taking this
constant in $\mathcal B(u)$ gives
\eqref{eq:weaker229}.
\end{proof}

There is a useful check on the
coefficient $1-\theta$. Taking
$J_Y=I^{[k]}(y_Y;\log Y)$ with
$d_{Y,T_0}=1$ and the original
ultrafilter gives
\[
   g(C^*)=b_B(C^*),\qquad x(J)\le4\eta
\]
by common shift invariance and
\eqref{eq:first191}. Since
$b_B(C^*)\le eR$ by \eqref{eq:two229},
\eqref{eq:goal247} follows exactly.
The available height estimate for
this choice is $O_m(RY^2)$.
The issue is to obtain the same
inequality with a height estimate $O_m(RY)$
with the desired dependence on $m$.

\subsection{Testing the signed comparison at one precision}
\label{sec:score248}

\sectionopening{In this subsection, we write the two sides of \eqref{eq:goal247}, for the image $J=\mathcal R[X]$ of a relation, by the identity \eqref{eq:score248}, and we replace the subspaces at the individual positions by their interpolations of Proposition~\ref{prop:encode185} at precision $D$. Proposition~\ref{prop:score248} bounds the errors of these replacements and gives a precision \eqref{eq:prec248}, polynomial in $m$, at which \eqref{eq:goal247} can be tested.}

For a field relation $\mathcal R$
and a subspace $X$ on any one of the
enlarged spaces, put $J=\mathcal R[X]$,
$M=\mathcal R[0]$ and
\[
       f_D=r(X\cap\mathcal R^{-1}D),\qquad
       \mathcal R^{-1}D
          =\{x:(x,y)\in\mathcal R
                         \text{ for some }y\in D\}.
\]
Ranks in these formulas always use
the full dimension of one target space
as denominator. In particular $f_0$
refers to the kernel condition.
With $C,W$ denoting full extensions
of $C^*,W_Y$, respectively,
\begin{align}
 (1-\theta)\partial(C,J)-\partial(W,J)
    &=(1-\theta)\partial(C,M)-\partial(W,M)
                                  \nonumber\\
    &\quad + f_W-(1-\theta)f_C-\theta f_0 .
                                               \label{eq:score248}
\end{align}

Indeed the relation restricted to
values in $D$ has multivalued
part $M\cap D$, domain
$\mathcal R^{-1}D$ and the same
kernel. Applying \eqref{eq:image138} gives
\[
 r(J\cap D)=r(M\cap D)+f_D-f_0,\qquad
 \partial(D,J)=\partial(D,M)-f_D+f_0.
\]
This calculation also works
with normalized lengths over the
truncated ring.

For rational
$\theta=i/j$ the negative terms
$(1-\theta)f_C+\theta f_0$ give
one normalized test on $j$ copies,
with $j-i$ conditions at $C$ and
$i$ at zero. The approximation error is
independent of the ranks of redundant summands
in the domain. Replacing $\theta$ by $\theta+\delta$
changes the left side of \eqref{eq:score248} by
$-\delta\partial(C,J)$, of absolute value
at most $|\delta|$ since $\partial(C,J)\le1$.

For $D\ge1$ let $\widehat B_Y$ and
$\widehat W_Y$ be obtained from
$B_Y$ and $W_Y$ by replacing each
subspace at each position using
Proposition~\ref{prop:encode185}
at precision $D$, with independent
internal polynomial factors across
positions and occurrences. Extend
all spaces under comparison by
unused full factors. Write
$l=|\mathcal F|$ and
$U=k\lambda^{k-1}$ with
$\lambda=\rho(1+1/m)$.

\begin{proposition}\label{prop:score248}
In the inner limit and for all
sufficiently large $Y$ the errors
of these replacements satisfy
\begin{equation}\label{eq:approx248}
  \Delta(\widehat B_Y,B_Y)\le U/(2D),
           \qquad
  \Delta(\widehat W_Y,W_Y)\le lU/(2D).
\end{equation}
In particular one can test
\eqref{eq:goal247} with an additional
loss of at most $\eta$ by choosing
\begin{equation}\label{eq:prec248}
          D\ge \frac{(l+1)ke}{2\rho\sigma},
\end{equation}
using $\widehat W_Y$ on the left
and $\widehat B_Y$ in the definition
of $b_B(C^*)$ on the right. The
precision can be chosen polynomial
in $m$ uniformly for
$1/m\le\sigma\le1$.
\end{proposition}
\begin{proof}
In one position the rank of the
approximating subspace equals the
true rank, by \eqref{eq:uniform184}
and Theorem~\ref{thm:height183}.
For $B_Y$ the limiting corank is
at most $\lambda$ by
Subsection~\ref{sec:point190}. For each old
point it is also at most $\lambda$
by the level $2$ at $m^{10}$ and
the separate lower bounds on the
two tests used in
Theorem~\ref{thm:count187}. These
bounds apply at all common shifts
by Proposition~\ref{prop:model186}.

Replace one position at a time
in an independent sum. Modulo the
sum over all remaining positions,
the two spaces are the extensions
of the two position subspaces by
the tensor of the remaining
quotients. This follows by choosing
bases adapted to those other
positions. Their distance is
therefore the one-position distance
multiplied by the product of the
other coranks. Summing and taking the inner limit gives
\[
 \sum_{i=1}^k\frac{\lambda^{k-1}}{2D}
    =\frac{k\lambda^{k-1}}{2D}=\frac U{2D}.
\]
Intersection across
$l$ points is a contraction in each
argument, proving \eqref{eq:approx248}.

For subspaces $S_1,S_2,T_1,T_2$ of one space,
\[
 |\partial(S_1,T_1)-\partial(S_2,T_1)|\le\Delta(S_1,S_2),\qquad
 |\partial(S_1,T_1)-\partial(S_1,T_2)|\le\Delta(T_1,T_2).
\]
Thus the
two sides of \eqref{eq:goal247}
together change by at most
$(l+1)U/(2D)\le\eta$ using
$\lambda^{k-1}\le eR/\rho$ and
\eqref{eq:prec248}. Finally
$l\le J_1P/\sigma$ by
Theorem~\ref{thm:first191},
with $P$ and $J_1$ polynomially
bounded by \eqref{eq:select187}
and \eqref{eq:J191}.
\end{proof}

For example a lower bound with
$4\eta$ loss on the approximated
quantities at \eqref{eq:prec248}
implies \eqref{eq:goal247}. Allowing
$5\eta$ instead gives the conclusion
of \eqref{eq:weaker229} with
$8\sigma$ in place of $7\sigma$.
The height constraint in
Theorem~\ref{thm:aux247} concerns
$J$ itself, measured before any
further unused full factors are
added. It is not imposed on the
approximating spaces that test $J$.

\subsection{The two tests at the first point}
\label{sec:bridge249}

\sectionopening{In this subsection, we arrange that the first member of a pair also works for the two specific incidences in \eqref{eq:goal247}; merely having the right individual corank would not imply either incidence. Lemma~\ref{lem:bridge249} chooses a direction $\alpha^\circ$ at $g_Y$ that keeps the excess against $C^*$ and makes the excess against $Z$ small, using Theorems~\ref{thm:slide150}, \ref{thm:jet149} and~\ref{thm:choose162}. Corollary~\ref{cor:bridge249} transfers both bounds to the reductions at the pairs of Theorem~\ref{thm:out245} and gives \eqref{eq:reduced249}.}

Use Subsections~\ref{sec:point190}--\ref{sec:first191}
with $1/m\le\sigma\le1$. The constants
$C,H_0$ there may be increased by
fixed factors depending only on
the template, field action and
$\rho$ before the choice of
$\mathcal F$. We impose
$C\ge\max(8C_1 C_\rho,112(r+1)C_\rho)$
and take $H_0$ at least four times
the height constant needed below
for the shortened directions.
Take $m$ sufficiently
large. Write $g_Y$ for the matrix
of Proposition~\ref{prop:point190}
and
\[
        B(g_Y,\alpha)=I^{[k]}((g_Y,\alpha);0).
\]

Use $B_Y$ as in Subsection~\ref{sec:signed229},
$Z=Z(0)$ from Theorem~\ref{thm:first191}
and $C^*=C_{\sigma/e}$ from
Subsection~\ref{sec:signed229}. In particular
the first family and the latter two
test spaces are already chosen.

\begin{lemma}\label{lem:bridge249}
Fix any finite first list of
Theorem~\ref{thm:old243} and any
positive tolerance. For sufficiently
large $Y$ there is a nonzero integral
direction $\alpha^\circ$ at $g_Y$
giving all the field tests within
the tolerance of their constants,
such that, writing $B^\circ_Y
=B(g_Y,\alpha^\circ)$,
\begin{align}
  \partial(C^*,B^\circ_Y)
       &\ge \partial(C^*,B_Y)-\eta/8,\label{eq:from249}\\
  \limsup_{Y\to\infty}\partial(Z,B^\circ_Y)
       &\le \tfrac52\eta+\eta/8 .                 \label{eq:to249}
\end{align}
\end{lemma}
\begin{proof}
\proofstep{Parameters}
For the line moves use precision
$M$ from Subsection~\ref{sec:first191} with
$w=M^6$, $h=M^{-7}$ and
$\theta_0=h/(2K_0^2)$, where $K_0$
dominates the fixed bounds on the order functions
of Theorem~\ref{thm:count187}.
We may take $M$ rounded upwards.
The verification in the proof of
that theorem applies with these
parameters: the number of summands
is at most $M^6$ and the excess at
any fixed level up to $20+12r$
is available since $M\ge m^2$.
The estimates on the line hold with
\[
   H_i=K_0^2 Y t_i,\qquad
   \bar H\le K_0^2 Y m^2 .
\]
They hold with any external test
space. In particular the size and
coefficients of that space do not
enter the exceptional set bound.

With $U=k\lambda^{k-1}$, choose
the initial $C$ large enough that
\begin{equation}\label{eq:error249}
           (14r+14)U/M\le\eta/8.
\end{equation}
This uses $U\le(e/\rho)mR$,
$M\ge C m P/\sigma^2$ and $P\ge1$.

\proofstep{The direction $\alpha^\circ$}
First choose a direction close to
all the indicated minima also
satisfying $q_{\pm,M}< b_{\pm,M}
+1/(4M)$ and lying off zero.
The open sets on lines argument
of Lemma~\ref{lem:bounded238}
applies, using the absorption in
Subsection~\ref{sec:old243} and restricting
the lower tolerances by
Theorem~\ref{thm:ray161}.
Take this direction integral, as in
Corollary~\ref{cor:common161}.
On the line from the direction
of $B_Y$ to the chosen direction,
all but finitely many parameters
satisfy the strict upper bounds,
since the sets are open on lines.
The required lower bounds hold
throughout. Apply
Theorem~\ref{thm:slide150} with
initial level $2$, test $C^*$ and
a sufficiently large finite set
of such integral parameters. This
gives $\alpha^\circ$ with loss at
most $14U/M$ in \eqref{eq:from249}.
If the two directions coincide
use their common value.

\proofstep{Shortening against $Z$}
We still need \eqref{eq:to249}.
The direction $\alpha^\circ$ might
have large height. Starting there,
we shorten against $Z$, retaining
level $2$ at $M$. We give details
of the narrower level restriction.
In the bounded basis of directions
of Subsection~\ref{sec:short163}, at step $i$
use the two inequalities
\[
       q_{\pm,M}\le b_{\pm,M}
                            +\frac{1+i/r}{4M}
                           \qquad (0\le i\le r)
\]
together with
\[
       \partial(Z,B_Y^\circ)
         \le\partial(Z,B(g_Y,\alpha))+14i U/M .
\]
These are nested conditions invariant
under nonzero scalar multiplication.
Indeed the external flags are
unchanged by scalar substitution
in the internal variables. Along
a line at step $i$, the excess
condition at step $i+1$ fails for at most
\[
 3\bar H/(h\theta_0)+1
   =6K_0^2\bar H M^{14}+1\ll M^{14}m^2Y
\]
parameters by Theorem~\ref{thm:slide150}
at initial level $2$.
The other failures are
$O(M^{14}Y)$ by
Theorem~\ref{thm:jet149} at
increment $1/(8rM)$ exactly as
in Subsection~\ref{sec:point190}.

Use Theorem~\ref{thm:choose162}
with $\nu_0=C_2 M^{14}m^2 Y$
to cover these failures and all
the separation hyperplanes in
\eqref{eq:sep190}. After the fixed
scalar multiplication of
Subsection~\ref{sec:point190}, this gives
a direction $\alpha^*$ of level
at most $2$ and house at most
$C_3(M^{14} m^2Y)^{(r-1)/n}$.
The proof of \eqref{eq:height190}
still applies, since $m^2\le M$
and replacing $M^{14}$ by $M^{15}$
only increases the logarithmic
estimate by a fixed factor. This
justifies the announced choice of
$H_0$, independently of $Z$ and
the additional finite tests.
\proofstep{The arithmetic estimate}
We keep the spare factors in
the proof of Theorem~\ref{thm:first191}.
By the choice of $C$ the rightmost
bound in \eqref{eq:slack191} can
be replaced by $\eta^2/4$.
Consequently the term
$(l+1)\delta+l\delta'$ there
is at most $\eta/4$ since
$l\le\nu/\eta$. Also the actual
height constant is at most $H_0/4$
with $J_1$ still as in \eqref{eq:J191}.
Thus the arithmetic estimate gives
\[
     \limsup_Y\partial(Z,B(g_Y,\alpha^*))
               \le 2\eta+\eta/4+\eta/4
                                      =\tfrac52\eta .
\]
Now \eqref{eq:error249} proves
\eqref{eq:to249}. The additional
field tests were required at
$\alpha^\circ$ only.
\end{proof}

\begin{corollary}\label{cor:bridge249}
There are choices in
Theorem~\ref{thm:out245} with
$D'\to\infty$, $Y\to\infty$,
such that, writing $A$ for
$I^{[k]}$ at the first point and
$W'=Z(\log D')$ on the second
side, we have
\begin{equation}\label{eq:reduced249}
 \liminf_{a\to\infty}\lim_{\mathcal U_0}
 \left[(1-\theta)\partial(sC^*,sA[a])
               -\partial(sW'[a],sA[a])\right]
                  \ge b_B(C^*)-\frac{31}8\eta ,
             \qquad\theta=\sigma/e .
\end{equation}
Here $Z(t)$ denotes the expression
before fixing its shift at zero.
We may require any further fixed
finite lists of the same kind and
arbitrarily small positive tolerances.
\end{corollary}
\begin{proof}
\proofstep{Field ranks at the first point}
Take $C^*$ on an attaining
representative from
Lemma~\ref{lem:metric188}. Include
$A,C^*,Z(0)$ and both meets of
$A$ with these fixed entries.
Use the same interpolation tests
at the reference points of
Lemma~\ref{lem:bridge249} as in the
first list of
Theorem~\ref{thm:out245}. By its
proof, field ranks at the reference
point and at the chosen first
point are within arbitrarily small
tolerance of the same numbers.
Indeed each is approximated by
the difference of the same two
scalar test constants with error
$2\delta+l/(2D)$ at the chosen
precision and scalar tolerance.
This uses no control of the height
of $\alpha^\circ$.

\proofstep{The bounds after reduction}
Choose $K$ arbitrarily large
and $Y$ sufficiently large in
a member of the ultrafilter for
$b_B$, so $\partial(C^*,B_Y)$
is arbitrarily close to $b_B(C^*)$.
By \eqref{eq:from249}--\eqref{eq:to249}
the field excesses against the
first point then have the bounds
\[
     \partial(C^*,A)\ge b_B(C^*)-\eta/8-\delta',
          \qquad
     \partial(Z(0),A)\le\tfrac52\eta+\eta/8+\delta'
\]
for any prescribed $\delta'>0$
by taking the tolerances sufficiently
small. Common shift invariance gives
the same bounds for the first list
shifted by $a\log p$. By the meet
comparison used in
\eqref{eq:exchange246} these bounds
persist after reduction with a further
loss of at most $\delta'$ in each,
in the corresponding lower and upper
limits. Use \eqref{eq:same246} to
replace $sZ(a\log p)$ in the second
by $sW'[a]$ with an error of at most $\delta'$.
Finally $\theta b_B(C^*)\le\eta$ by
\eqref{eq:two229}. Thus the total
loss is at most
\[
 \eta+\eta/8+\tfrac52\eta+\eta/8+5\delta'
   =15\eta/4+5\delta',
\]
giving
\eqref{eq:reduced249} for
$\delta'<\eta/40$.
\end{proof}

\subsection{Extracting a tensor sum at half the arithmetic depth}
\label{sec:half250}

\sectionopening{In this subsection, we prepare the use of relations on the second lattice for the value \eqref{eq:reduced249}. An error independent of the small corank in each of the $k$ positions would be too large if we simply summed the errors. Here one arithmetic parameter suffices for a direct calculation: Lemma~\ref{lem:half250} bounds the distance of two tensor sums at half the arithmetic depth by the errors in each position weighted by the coranks of the other positions. It is applied in Theorem~\ref{thm:freq251} with the bound \eqref{eq:delta250}.}

Let $E_2=\mathcal O/(p^{2b})$,
$E_1=\mathcal O/(p^b)$ for a
finite extension of $\Q_p$ with
valuation ring $\mathcal O$, and
$b\ge1$. Multiplication by $p^b$
identifies $E_1^n$ with $p^b E_2^n$.
For $J\subseteq E_2^n$ put
\[
      J^\flat=\{x\in E_1^n:p^b x\in J\}.
\]
The multiplication uses any lift
of $x$. This operation requires
no choice of generators of $J$.
In particular $J^\flat$ is the
reduction to $E_1$ of $J$ when
$J$ is a free summand.

\begin{lemma}\label{lem:half250}
In each of $k$ factors $E_2^{n_i}$
let $A_i$ be a free summand and
$J_i$ a submodule. Write
$\rho_i=1-r(A_i)$,
$\delta_i=\Delta(A_i,J_i)$.
On the tensor of the $E_1$-factors
use the sum of the full extensions,
denoted by $\sum_i\widetilde{\cdot}$.
Then
\begin{equation}\label{eq:half250}
  \Delta\left(\sum_i\widetilde{A_i^\flat},
               \sum_i\widetilde{J_i^\flat}\right)
       \le 2\sum_i\delta_i
                         \prod_{j\ne i}(\rho_j+2\delta_j).
\end{equation}
\end{lemma}
\begin{proof}
\proofstep{Free summands at half the depth}
Intersecting with $p^b E_2^{n_i}$
contracts distance. Passing from
this layer to $E_1$ doubles
normalized length, so that
$\Delta(A_i^\flat,J_i^\flat)
\le2\delta_i$. More is true:
$A_i^\flat\cap J_i^\flat$ contains
a free summand $G_i$ in the full
space with
\[
                r(G_i)\ge r(A_i)-2\delta_i .
\]
Indeed, in a basis for $A_i$,
put $A_i\cap J_i$ in diagonal form
as a sum of ideals $\pi^v E_2$.
Here $\pi$ is a uniformizer and
$0\le v\le2d$ where $d$ is the
length of $E_1$ before normalization.
Each $v>d$ contributes more than $1/2$
to $\ell(A_i/(A_i\cap J_i))$,
and each $v\le d$ gives a full
basis direction at the lower depth.
The chosen basis extends to the
full space, proving the assertion.

\proofstep{The tensor sums}
Replace one factor at a time in
the sum. In the step changing
position $i$, both sums contain
the full extensions of $G_j$,
$j\ne i$. Modulo their sum, the
remaining common terms can only
decrease distance. The quotient
by these full extensions is the
tensor with the free quotients by
$G_j$ in the other positions,
as is seen in adapted bases.
Thus in the original normalization the defect of step $i$ is at most
\[
 2\delta_i\prod_{j\ne i}(1-r(G_j))
 \le2\delta_i\prod_{j\ne i}(\rho_j+2\delta_j).
\]
Sum these estimates to obtain
\eqref{eq:half250}.
\end{proof}

For $k=m-1$ in Subsection~\ref{sec:bridge249}
suppose that $\lim\rho_i\le\rho(1+1/m)$ and
$\limsup\delta_i\le\delta_*$ for $1\le i\le k$, where
\begin{equation}\label{eq:delta250}
          \delta_*=\frac{\rho\sigma}{64 e^2 k}.
\end{equation}
Then the upper limit of
\eqref{eq:half250} is less than
$\eta/16$. Indeed $\rho(1+1/m)+2\delta_*\le\rho(1+2/m)$, hence
\[
 \big(\rho(1+1/m)+2\delta_*\big)^{k-1}
   \le\big(\rho(1+2/m)\big)^{k-1}\le e^2R/\rho ,
\]
so the upper limit of the bound is at most $2k\delta_*e^2R/\rho=\eta/32$.

This reasoning applies also to
successive limits, taking limits
first and then upper limits of
nonnegative quantities in the
finite products.

In the application
$A_i$ will be the reductions of
the individual subspaces at the individual positions.
Their tensor sum before reduction
is carried to the sum after
reduction, by extending an integral
basis of each saturated summand
and using the resulting product
basis.

\subsection{Approximating the first subspaces from the second lattice}
\label{sec:freq251}

\sectionopening{In this subsection, we apply the frequency comparison of Theorem~\ref{thm:freq236} to \eqref{eq:reduced249}. Theorem~\ref{thm:freq251} gives a concrete subspace $J(\xi)$ on a free enlargement of the second side, with equations over the truncated ring, which is close to the reduced first subspace \eqref{eq:close251} and satisfies the lower bound \eqref{eq:lower251}. The proof combines Corollary~\ref{cor:bridge249} with Lemma~\ref{lem:half250}. We keep track of which part of the construction depends on the prime. Corollary~\ref{cor:arity251} bounds the number of copies in the domain by $O(m^{17})$.}

We first record two conventions
in applying Theorem~\ref{thm:freq236}.
\begin{enumerate}
\item One can prescribe a different
cutoff $0\le n_\lambda\le N$ for
each target summand at the same width.
Indeed use this cutoff in
Theorem~\ref{thm:jet231}. The bound
\eqref{eq:bound231} and
Proposition~\ref{prop:weight232}
already allow it. The proof of
Proposition~\ref{prop:arity233}
compares orders at a common cutoff
in each summand, with an error at most
the sum of their changes by monic
division. All other terms in
\eqref{eq:err233} stay the same.
\item In \eqref{eq:width236} one may
round down each width to a multiple
of the integer in \eqref{eq:mult236}.
In comparing an expression built
before and after rounding, restrict
its full internal factors to their
initial ranges and extend the
restricted spaces by zero. At fixed
$p$ each dimension then changes
by a bounded amount. Rounding
the cutoff and the exponents
according to the new widths changes
each cutoff and each exponent by
a bounded amount as well, since
the normalized orders are bounded.
There are finitely many nodes at
fixed $p$. Thus the lost full
ranges and the changes in the
orders change the normalized
distance by $o(1)$ as $T_0$ grows. For a
coefficient relation this follows
by restricting all its variables
as in Subsection~\ref{sec:same246}, then
using contraction for the changes
in orders. In particular the error
in comparing an image to the full
extension of a prescribed external
space is unaffected in the limit.
\end{enumerate}

For the construction let $\phi_\lambda$
be the fixed order functions of
Subsection~\ref{sec:model186}. For position
$i$ in \eqref{eq:sum186}, write $u_j$
for the weight of its polynomial
coordinate $j$, and put
\[
    t=1,\qquad w_{ij}=t_i u_j,\qquad
       F_{i\lambda}(u,z)=t_i\phi_\lambda(u)
\]
in Subsection~\ref{sec:freq236}. This gives
the exact normalized orders at
the original widths, with no
phase dependence. Use common bounds
\[
  \kappa\ge\max(1,\max_{i,\lambda}t_i
                                      \|\phi_\lambda\|_\infty),
  \qquad B>\max_\lambda\int\phi_\lambda/u_{j(\lambda)}
\]
with $B$ integral. Write $m_0$ for
the integer $m$ in \eqref{eq:mult236},
to distinguish it from the tensor
parameter. Use one common bump
$\varphi$ with mass $\mu$ and
$w'=m_0\mu$. This is possible by
intersecting finitely many prescribed
neighborhoods and taking the least
of the upper bounds on the size
of the bump.

With $T=p^aT_0$ use
the rounded widths
\begin{equation}\label{eq:round251}
  N_{ij}=m_0\left\lfloor w_{ij} YT/m_0\right\rfloor,
  \qquad M=m_0\left\lfloor w'pT/m_0\right\rfloor,
                    \qquad L=M/m_0 .
\end{equation}

For a frequency $\xi$ as in
\eqref{eq:far236} take over
$E_2=\mathcal O/(p^{2T_0})$ the
single subspace
\begin{equation}\label{eq:input251}
 K_\xi=V_M\left(\prod_s(c-[s])^{\lfloor M\gamma_s(\xi)\rfloor}\right),
    \qquad
 \gamma_s(\xi)=\frac1{w'D'}\sum_{d(y)=s}
                                         \varphi(Jhy-\xi).
\end{equation}
Thus $K_\xi$ is a polynomial
condition on $Jh$ at the second
width of \eqref{eq:width242}.
The cutoff is full. For fixed
$\xi$ all its active nodes are
among the integral columns at $p$
for large $p$.

\begin{theorem}\label{thm:freq251}
Under the hypotheses of
Subsection~\ref{sec:bridge249}, the pairs
may be chosen with the following
additional property. There are
relations over $E_2$, independent
of $\xi$, giving one submodule
$J_i(\xi)$ per position from the
single subspace \eqref{eq:input251}
and its full extensions. Set
\[
      J(\xi)=\sum_i\widetilde{J_i(\xi)^\flat}
                         \quad\text{over }E_1=\mathcal O/(p^{T_0}),
\]
using separate internal factors
for different positions, and
$s$ as in Subsection~\ref{sec:out245}.
With unused full factors understood,
\begin{align}
  \limsup_{a\to\infty}\lim_{\mathcal U_0}
          \Delta(J(\xi),sA[a])&\le\eta/16 ,
                                               \label{eq:close251}\\
 \liminf_{a\to\infty}\lim_{\mathcal U_0}
   \left[(1-\theta)\partial(sC^*,J(\xi))
            -\partial(sW'[a],J(\xi))\right]
                       &\ge b_B(C^*)-4\eta .   \label{eq:lower251}
\end{align}
These estimates hold at each
selected pair for every frequency
in \eqref{eq:far236}, with a common
compact exception in that formula.
The number of copies in the domain is
bounded independently of the
prime and widths for fixed $m$,
template and $\sigma$. The
relations themselves may depend
on the pair and widths.
\end{theorem}
\begin{proof}
\proofstep{Choice of the pairs}
For each position use
Proposition~\ref{prop:encode185}
at a precision $D$ with
$1/(2D)<\delta_*/8$, and let
$w_0$ bound the number of summands
in that relation. The argument of
Theorem~\ref{thm:out245} for a
single leaf works also at depth
$2T_0$. Indeed use $\theta=2$
in \eqref{eq:both242}, and the
mean errors of the fixed coefficient
equations are still negligible
at twice the depth by Smith
monotonicity. We can include
both depths in the same choice
of the extensions. Thus for all
$i$ the image of the reduced
coefficient relation on the
conditions at the residue roots differs from
the full extension of the saturated
reduction of the actual subspace at
that position by less than $\delta_*/2$
in the iterated upper limit.
This is ensured by choosing a
sufficiently small scalar tolerance
for these additional tests.

Include
also the two field tests for the
level at $M$ of
Subsection~\ref{sec:bridge249}, here referring
to that subsection's precision, so each
position has limiting corank at
most $\rho(1+1/m)$. This follows
from \eqref{eq:rho186} and the
uniform approximations to the two
test constants, with the same
corank at every common shift.
All these requirements are compatible
with \eqref{eq:reduced249} by
Corollary~\ref{cor:bridge249}.

\proofstep{Application of Theorem~\ref{thm:freq236}}
Apply Theorem~\ref{thm:freq236}
with accuracy $\delta_*/(4w_0)$,
using the conventions above.
The arithmetic depth is $2T_0$.
For clarity, in its proof the
conditions on the prime come
from the compact sets, the
shape bounds and the estimates
for the two densities tending
to infinity.
They apply here by taking $K$ large
and then $Y$ large, since the
bounds of Lemma~\ref{lem:vary240}
are uniform in the lists. In
particular the compact exception,
the neighborhood and the bound
on the bump are chosen using
only the fixed order functions, tolerance
and uniform shape bounds. Fix
the bump before choosing the pair.

For the width estimates,
$2T_0/T=2p^{-a}$ becomes small
by taking $a$ large at each fixed
$p$, then $T_0$ large. In detail, in the inner limit
\[
 \frac M{N_{ij}}\to\frac{w'p}{w_{ij}Y},\qquad
 \frac{2m_0p}M\to0,\qquad
 \frac p{N_{ij}}\to0,\qquad
 \frac{2pT_0}{N_{ij}}\to\frac{2p^{1-a}}{w_{ij}Y}.
\]
The strict
width and degree inequalities
therefore hold for large $a$
and then large $T_0$. The finite
bound \eqref{eq:err233} gives the
claimed accuracy in the iterated
limits.

\proofstep{The relations}
To specify the relations, replace
each full polynomial factor of width
$N_{ij}$ in the interpolation construction
by a free factor of dimension
$pLN_{ij}$. For each summand on that
coordinate use the relation of
Proposition~\ref{prop:arity233}
with the summand's cutoff, supplying
$m_0B$ copies of
\[
                      K_\xi^{\oplus p N_{ij}/m_0}
\]
extended by the unused full
factors and the full external space
of that position. Its free ambient
factor has dimension
$Mp N_{ij}/m_0=pLN_{ij}$.
Use the resulting submodules
as the summand conditions for the
reduced coefficient relation.
The composite is a relation, since
one may retain the intermediate
variables, intersect the equations
and project. Denote its value by
$J_i(\xi)$. It uses at most
$w_0m_0 B$ full copies in the domain in
the sense of \eqref{eq:copy233}.

\proofstep{Comparison with the reduced subspaces}
On each enlarged internal factor
the change of basis supplied by
Theorem~\ref{thm:freq236} works on
all the summands using that factor.
Apply the tensor of these changes
to the comparison. It preserves
both the extended coefficient
relation and the full extension
of the actual external subspace.
Contraction in the summands bounds
the total additional error by
$w_0\delta_*/(4w_0)=\delta_*/4$,
with vanishing integer-part errors
as above. Thus in
Lemma~\ref{lem:half250} we may
take $A_i$ equal to the full
extension of the actual reduction
at twice the depth and $J_i=J_i(\xi)$,
with limiting upper errors at most
\[
 \delta_*/2+w_0\delta_*/(4w_0)=3\delta_*/4<\delta_*.
\]
The half-depth
reductions of the $A_i$ are the
corresponding summands at depth
$T_0$ by the same saturated bases.
The lemma gives \eqref{eq:close251}
without requiring freeness of
the relation images. For the signed estimate, write $T=sA[a]$, $J=J(\xi)$,
$C=sC^*$ and $W=sW'[a]$ at each finite stage. The directed triangle inequalities give
\[
 \begin{aligned}
 (1-\theta)\partial(C,J)-\partial(W,J)
 &\ge (1-\theta)\partial(C,T)-\partial(W,T)\\
 &\quad -(1-\theta)\partial(J,T)-\partial(T,J).
 \end{aligned}
\]
The last two terms contribute at most $\Delta(J,T)$ in total.
Thus \eqref{eq:reduced249} and \eqref{eq:close251}
give \eqref{eq:lower251}, even with the separate bounds
$31/8+2/16=4$.
\end{proof}

\begin{corollary}\label{cor:arity251}
In Theorem~\ref{thm:freq251} the
total number of copies in the domain can
be taken $O(m^{17})$, with constant
depending on the fixed template and
$\rho$. For that construction the
estimates hold for every $\xi$
integral at $p$, including zero.
\end{corollary}
\begin{proof}
\proofstep{The bump}
The functions $F_{i\lambda}$ used
here are independent of phase.
In the proof of
Theorem~\ref{thm:freq236} take
$b(k)=0$ throughout. In fact
$O_\lambda(j,l)=u_{\lambda,j}$
for every $l$ in that proof,
so \eqref{eq:table233} holds
with zero error, without the
exception in frequency. We now
need only a fixed compact support
for the bump, for injectivity on
its differences, and the bound
on its supremum for the maximal
slope order. Take a fixed continuous
nonnegative function of compact
support with positive integral
and supremum one. Multiply it by
a sufficiently small fixed constant
times $\delta_*/w_0$, using
$\min_{ij}w_{ij}\ge\min_j u_j>0$.
This gives the needed bound and
$\mu\asymp\delta_*/w_0$. All the
other requirements on the bump,
including $0<\mu\le\kappa$, then
hold. In the mass bound take $B$
fixed since $t_i$ cancels.

\proofstep{Counting the copies}
By \eqref{eq:delta250} take
$D=O(m/\sigma)$ and $w_0=O(D^3)$
by Proposition~\ref{prop:encode185}.
Also $\kappa=O(m^2)$ since
$t_i\le m^2$. Thus $m_0\ll
m^2 w_0/\delta_*$ and the total
is at most
\[
          k w_0m_0 B\ll m^3(m/\sigma)^7
                              \le m^{17}.
\]
This counts only blocks in the domain,
each of the dimension of one enlarged
target position. It gives
no bound on the size of a matrix
describing the relation within
those blocks.
\end{proof}

\paperpart{Jet maps and the arithmetic graph}\label{part:jets}

\section{Jet equations, determinants and congruences}\label{sec:grp57}

\sectionopening{In this section, we study the jet map \eqref{eq:ev252}, which is the list of equations \eqref{eq:jets231} defining the relation of Subsection~\ref{sec:jet231}, with no bound on the degrees in the slope variable $c$. Subsection~\ref{sec:plane252} describes its kernel as a plane interpolation problem (Theorem~\ref{thm:plane252}), and Subsection~\ref{sec:div253} extracts from this description a common divisor with explicit values on every branch (Theorem~\ref{thm:div253}). Subsection~\ref{sec:det254} computes the determinant and the cokernel of the jet map slope by slope (Theorem~\ref{thm:det254}), and Subsection~\ref{sec:wt255} deduces from the line counts $L_{s,k}$ the lengths of the spaces of sections of bounded degree and the polynomial height (Theorem~\ref{thm:wt255}). Subsection~\ref{sec:cross256} composes two congruences into the graph of a matrix $T$ over $A[1/G]$ (Theorem~\ref{thm:cross256}), which is estimated in Section~\ref{sec:grp58}.}

\subsection{The kernel of the jet equations as a plane interpolation problem}
\label{sec:plane252}

\sectionopening{In this subsection, we return to the equations defining the relation in Subsection~\ref{sec:jet231}, and we compute the space of solutions with all the arguments zero before imposing a bound on degree in the slope (Theorem~\ref{thm:plane252}). Lemma~\ref{lem:degree252} relates the degrees of a solution to those of its parameter $Q$. This also gives a way of choosing sections with many prescribed zeros, which is used in Subsection~\ref{sec:div253}.}

Throughout the next calculations
we distinguish polynomial degree
in this one variable from absolute
height over a number field.

Take $p,E,D,[j],c,x,z,Z_{j,k}$
as in Subsection~\ref{sec:lang230}. We allow
as well the residue field of $E$,
taking $D=1$ in that case. Use the
notation
\[
 A=E[c],\qquad G=c^p-c,\qquad
 B=z-z^p,\qquad
 \mathcal A=A[x,z]/(B-Gx).
\]

For $s\in\mathbb F_p$ let $\omega_s$
be the solution of $\omega_s^p=\omega_s$
congruent to $[s]$ modulo $p$.
The iteration of Subsection~\ref{sec:lang172}
gives existence and uniqueness.
These elements have pairwise unit
differences, so
\[
 G=\prod_s(c-\omega_s),\qquad
 -B=\prod_k(z-\omega_k).
\]
The use of $\omega_s$ here does
not change the nodes $[j]$ in $x$.

Take $N\ge1$ and nonnegative
integers $e_v$ for $v=(j,k)\in\mathbb F_p^2$.
Write
\[
 \begin{split}
 u_v(c)&= Z_{j,k}(c,0),\qquad
 P=\prod_v (z-u_v(c))^{e_v},\\
 e&=\sum_v e_v,\qquad
 L_{s,k}=\sum_j e_{j,k+sj},\qquad
 r=pN-e .
 \end{split}
\]
We assume $r\ge0$ unless otherwise
indicated. Write $A[z]_{<r}$ for
the polynomials of $z$-degree $<r$,
with the zero module at $r=0$.
Consider the $A$-linear map
\begin{equation}\label{eq:ev252}
 \begin{split}
 \mathcal V_N&=\bigoplus_{0\le a<p,\ 0\le b<N}
                      A z^a x^b
                  \ \xrightarrow{\ \mathcal J\ }\
               \bigoplus_{v} A[U]/(U^{e_v}),\\
 f&\longmapsto
         \big(f(c,[j]+U,Z_{j,k}(c,U))\bmod U^{e_v}\big)_{v}.
 \end{split}
\end{equation}
The domain is a submodule of
$\mathcal A$ since the defining
equation is monic up to sign in $z$.
Thus $\mathcal J$ is exactly the
list \eqref{eq:jets231}, with no
bound on the degrees in $c$.

\begin{theorem}\label{thm:plane252}
Put $I_{s,k}=(c-\omega_s,z-\omega_k)$
in $A[z]$. The kernel of
\eqref{eq:ev252} is given bijectively
by
\begin{equation}\label{eq:kernel252}
 G^{N-1}f=P Q,\qquad
 Q\in A[z]_{<r}\cap
       \bigcap_{s,k} I_{s,k}^{(N-1-L_{s,k})^+}.
\end{equation}
Here the equality is in $\mathcal A$.
For $e\ge pN$ the kernel is zero.
The formulas hold over the given
rings, with ordinary powers of
ideals.
\end{theorem}
\begin{proof}
\proofstep{Two identities}
First note
\begin{equation}\label{eq:special252}
 Z_{j,k}(\omega_s,U)=\omega_{k-sj}.
\end{equation}
Indeed the right side has the
required residue and satisfies
the equation at $G=0$, so uniqueness
holds in each truncation.

For distinct $v=(j,k),w=(j',k')$
we have
\begin{equation}\label{eq:difference252}
 u_w-u_v\ \in\
 \begin{cases}
 A^\times,&j=j',\\
 (c-\omega_s)A^\times,& j\ne j',
                \quad s=(k'-k)/(j'-j).
 \end{cases}
\end{equation}
In the second case the claimed
factor divides by \eqref{eq:special252},
and the quotient is congruent
modulo $p$ to the nonzero constant
$[j]-[j']$ by monic division.
In the first case the difference
itself has this unit property,
with constant $[k']-[k]$.

\proofstep{Localization}
Localize at $G$. The localization maps
of $\mathcal A$ and of both modules of
\eqref{eq:ev252} are injective, as all are free
over $A$ and $G$ is monic. After
localization we put $x=B/G$ and
obtain the polynomial ring in $z$.
The map
\[
 f=\sum f_{ab}z^a x^b\longmapsto
 \widetilde f=\sum f_{ab}G^{N-1-b}z^a B^b
                \in A[z]_{<pN}
\]
therefore represents $G^{N-1}f$.
Its image before localization is
\begin{equation}\label{eq:image252}
 A[z]_{<pN}\cap (G,B)^{N-1}
   = A[z]_{<pN}\cap\bigcap_{s,k}I_{s,k}^{N-1}.
\end{equation}

For the first assertion the $z^a B^b$
for $a<p$, $b\ge0$ form a basis
over $A$ by triangularity in degree
with unit leading coefficients.
In this basis, for $g_{ab}\in A$ with
finitely many nonzero,
\[
 \sum_{a,b}g_{ab}z^aB^b\in(G,B)^{N-1}
 \iff G^{(N-1-b)^+}\mid g_{ab}\ \text{for all }a,b,
\]
by expanding the multiples of its generators.
For the second assertion use the
two factorizations above and the
Chinese remainder theorem. The
$I_{s,k}$ are pairwise comaximal
and have product $(G,B)$.

\proofstep{The jets after localization}
Over $A[1/G]$ the jet at $v$ can
equivalently be taken in the variable
$z-u_v$, since
\[
 [U] Z_{j,k}(c,U)=\frac{G}{1-pu_v^{p-1}}
\]
is then a unit. Indeed substitution
on the truncated Taylor basis is
triangular with the successive
powers of this unit on the diagonal.
By \eqref{eq:difference252} the
different factors $z-u_v$ are now
comaximal. Hence $\mathcal J f=0$ if and only if $P$ divides
$\widetilde f$ in $A[1/G][z]$.
The remainder on division by the
monic $P$ lies in $A[z]$ and is zero
there if zero after localization.
This proves the claim for $e\ge pN$
and otherwise gives
$\widetilde f=PQ$ with
$\deg_z Q<r$.

\proofstep{Orders at the points}
Finally use coordinates $t=c-\omega_s$,
$y=z-\omega_k$ at one of the points.
The lowest nonzero homogeneous part
of $P$ in these coordinates has
degree $L_{s,k}$. It is a unit times
a product of $L_{s,k}$ factors
$y-\alpha t$ by \eqref{eq:special252}.
Here and below a factor is counted
with its multiplicity. This
homogeneous part is a nonzero
divisor by monicity up to a unit
in $y$. Thus even with torsion coefficients,
\[
 \operatorname{ord}_{I_{s,k}}(PQ)
 =L_{s,k}+\operatorname{ord}_{I_{s,k}}(Q)
 \qquad(Q\ne0).
\]

Using \eqref{eq:image252} proves
both implications of
\eqref{eq:kernel252}.
\end{proof}

\paragraph{A degree that keeps track of the precision.}
For a nonzero coefficient $a\in E$
put $v(a)=\max\{h:a\in p^h E\}$.
For a nonzero polynomial $H=\sum_{i,j}a_{ij}c^iz^j$
with $a_{ij}\in E$ put
\[
 w(H)=\max\{\,i+j-pv(a_{ij}) : i,j\ge0,\ a_{ij}\ne0\,\},
\]
and set $w(0)=-\infty$.
Then
\[
        w(H)\le\deg H\le w(H)+p(D-1)
\]
for total degree. We use this
weight also in one variable. We have
\[
 w(HH')\le w(H)+w(H'),\qquad
 w(H+H')\le\max\{w(H),w(H')\}.
\]

\begin{lemma}\label{lem:degree252}
For \eqref{eq:kernel252} one has
\begin{equation}\label{eq:wt252}
        \max_{a,b}\big(w(f_{ab})+a\big)
                         =w(Q)+e-p(N-1).
\end{equation}
\end{lemma}
\begin{proof}
In computing $w(\widetilde f)$,
the leading terms of
$G^{N-1-b}z^aB^b$ have distinct
$z$-exponents $a+pb$. All the
other terms have smaller total
degree. Consequently the maximum
weight cannot cancel and is the
left side of \eqref{eq:wt252}
plus $p(N-1)$.

More explicitly,
at a term of maximal weight,
adding a coefficient of smaller
weight at the same monomial does
not change the exponent $v$.

By the induction in the proof
of Lemma~\ref{lem:degree172},
$w\big(u_{j,k}-([k]-[j]c)\big)\le0$. Thus
$w\big((z-u_{j,k})H\big)=w(H)+1$ for every polynomial $H$ in $c,z$.
To see equality
choose a term of maximal weight
and largest $z$-exponent among
such terms in the multiplicand.
Its multiple by $z$ cannot cancel
at this weight. Apply this rule
to all the factors of $P$ and use
$\widetilde f=PQ$.
\end{proof}

\subsection{A common divisor and its values on every branch}
\label{sec:div253}

\sectionopening{In this subsection, we take out of the kernel of Theorem~\ref{thm:plane252} the largest factor $H_0$ of $P$ formed from powers of $c-\omega_s$. Theorem~\ref{thm:div253} shows that the multiples $Hz^ix^b$ of the remaining factor $H$ form a basis of the kernel after $G$ is inverted, bounds their degrees by Lemma~\ref{lem:degree252}, and computes the values of $H$ on every branch; these values are used in Subsection~\ref{sec:cross256}.}

With the notation of Subsection~\ref{sec:plane252}
put
\[
 m_s=\min_k L_{s,k},\qquad
 H_0=\prod_s(c-\omega_s)^{m_s},
                 \qquad \Delta=e-\sum_s m_s .
\]
In particular $\Delta\ge0$, since
$m_s\le e/p$. We suppose $r>0$.

\begin{theorem}\label{thm:div253}
There is an element $H$ of
$\mathcal A$ satisfying $H_0 H=P$.
For $0\le i<p$, $b\ge0$,
$i+pb<r$, the $r$ elements
\[
                       H z^i x^b
\]
lie in $\ker\mathcal J$, are linearly
independent over $A$ and form a
basis there after $G$ is inverted.
In their expressions in $\mathcal V_N$
each coefficient of $z^a x^l$ has
degree in $c$ at most
\begin{equation}\label{eq:degree253}
                    \Delta+i-a+p(D-1).
\end{equation}
On \emph{every} branch $w=(j',k')$
one has the identity in $A[[U]]$
\begin{equation}\label{eq:div253}
 H(c,[j']+U,Z_{j',k'}(c,U))
  = U^{e_w}\Phi_w(c,U)
       \prod_s(c-\omega_s)^{L_{s,k'-sj'}-m_s},
                      \qquad \Phi_w\in A[[U]]^\times .
\end{equation}
In particular $H_0$ is the largest
divisor of $P$ in $\mathcal A$
formed from the indicated powers
of $c-\omega_s$.
\end{theorem}
\begin{proof}
\proofstep{The elements $Hz^ix^b$}
For each allowed $i,b$,
$m_s\le\lfloor e/p\rfloor\le N-1-b$.
Thus
\[
               Q= \frac{G^{N-1-b}}{H_0}\,z^i B^b
\]
is a polynomial of $z$-degree
$<r$. Its order at $(\omega_s,\omega_k)$
is at least $N-1-m_s$, hence
\eqref{eq:kernel252} applies.
Taking $i=b=0$ gives $H$ and the
other choices give its displayed
multiples, as seen on inverting $G$.
They are independent and give
the asserted basis by triangularity
in $z$ after the same localization.
Lemma~\ref{lem:degree252} gives
\eqref{eq:degree253} since
$w(Q)=p(N-1)+i-\sum_s m_s$.

\proofstep{Values on the branches}
Write $Z=Z_{j',k'}(c,U)$. We have
\[
  (Z-u_w)\left(1-\sum_{a=0}^{p-1}
                         Z^a u_w^{p-1-a}\right)=G U ,
\]
and the second factor is a unit
since its constant term in $U$ is
$1-pu_w^{p-1}$. For $v\ne w$
with first coordinate $j'$,
$Z-u_v$ is a unit by
\eqref{eq:difference252}. For any
other $v$ this difference is
divisible by $c-\omega_s$ for
the unique finite slope joining
$v$ and $w$, by \eqref{eq:special252}
coefficient by coefficient. The
quotient is a unit by its constant
term and \eqref{eq:difference252}.

In the product the node $w$ contributes $U^{e_w}$
and $e_w$ to the exponent at every slope. The
exponent left at $s$ after cancelling the monic
factors of $H_0$ is
\[
 e_w+\sum_{j\ne j'}e_{j,k'+s(j-j')}-m_s
    =L_{s,k'-sj'}-m_s,
\]
proving \eqref{eq:div253}.

For any $s$
choose $w$ on a line attaining
$m_s$. Its coefficient of $U^{e_w}$
on the right is a unit upon
evaluation at $c=\omega_s$.
Thus no further factor at this
slope can divide $H$.
\end{proof}

The full order at $w$ is useful
when one list of imposed zeros
overlaps another. For example,
the first $q$ coefficients
starting at $U^{e_w}$ of the
product of $H$ with any element
of $\mathcal A$ are the first
$q$ coefficients of that element,
acted on by an invertible
triangular matrix over $A$ and
the scalar product of powers
in \eqref{eq:div253}. This statement
also holds after any specialization
of $A$, even if the scalar becomes
a zero divisor.

If nonnegative
$S_s,m$ satisfy $S_s+L_{s,k}\ge m$
for every $s,k$, then
\[
 \frac{\prod_s(c-\omega_s)^{S_s}}{G^m}P
        = H\prod_s(c-\omega_s)^{S_s+m_s-m}
                              \quad\text{in }\mathcal A[1/G].
\]
Thus the more general expression
also belongs to $\mathcal A$.
Its corresponding degree bound
has $e+\sum_s S_s-pm$ in place
of $\Delta$.

\subsection{The determinant and the cokernel of the jet map}
\label{sec:det254}

\sectionopening{In this subsection, we compute the loss in imposing the jets without estimating each line by its minimum. Theorem~\ref{thm:det254} gives the determinant of the jet map \eqref{eq:ev252} in the square case $e=pN$ and, for $e\le pN$, its cokernel as a direct sum over the slopes. It is used in Subsections~\ref{sec:wt255}, \ref{sec:cross256} and~\ref{sec:spec258}.}

In
this section a binomial symbol
$\binom{a}{2}$ for an arbitrary
integer $a$ means $a(a-1)/2$.
All lengths are normalized by
$\ell(E)=1$ as before.

\begin{theorem}\label{thm:det254}
If $e=pN$, the determinant in
\eqref{eq:ev252}, in the indicated
monomial and Taylor bases, satisfies
\begin{equation}\label{eq:det254}
 \det\mathcal J \ \in\
    A^\times\prod_s(c-\omega_s)^{d_s},\qquad
 d_s=\frac12\sum_k (L_{s,k}-N)^2 .
\end{equation}
If $e\le pN$, put
\begin{align}
 D_s&=\sum_{l=1}^{N-1}
            \min\left\{r,\sum_k(l-L_{s,k})^+\right\},
                                             \label{eq:D254}\\
 d_s&=\sum_k\binom{N-L_{s,k}}2-D_s .
                                             \label{eq:d254}
\end{align}
The cokernel in \eqref{eq:ev252}
is a direct sum over $s$ of
modules killed by powers of
$c-\omega_s$. The corresponding
summand is free over $E$ of rank
$d_s$. In the square case this
agrees with \eqref{eq:det254}.
Moreover on setting $c=\omega_s$
the image is a direct summand
of rank $\sum_k\min(N,L_{s,k})$
over $E$.
\end{theorem}
\begin{proof}
\proofstep{Polynomial evaluation}
Write $T$ for the codomain and
$V=A[z]_{<pN}$. First take
ordinary polynomial evaluation
\[
   \mathcal T: V\longrightarrow T,\qquad
          q\longmapsto
          (q(c,Z_{j,k}(c,U))\bmod U^{e_v})_v.
\]
On $A[z]_{<e}$ its square matrix
has determinant, up to a unit,
\begin{equation}\label{eq:base254}
    G^{\sum_v\binom{e_v}{2}}
       \prod_{v<w}(u_w-u_v)^{e_ve_w}
       \ \in\ A^\times
       \prod_s(c-\omega_s)^{\sum_k \binom{L_{s,k}}2}.
\end{equation}

Indeed order the nodes, and use
instead of the monomials the basis
\[
 \prod_{v<w}(z-u_v)^{e_v}(z-u_w)^i,
                              \qquad 0\le i<e_w ,
\]
with $w$ running in order. These
polynomials are monic of consecutive
degrees. The matrix is triangular
by node and Taylor degree. Its
diagonal at $(w,i)$ is
$\prod_{v<w}(u_w-u_v)^{e_v}$
times $(G/(1-pu_w^{p-1}))^i$.
By \eqref{eq:difference252} the exponent at $s$ is
\[
 \sum_v\binom{e_v}2+
 \sum_k\sum_{j<j'}e_{j,k+sj}e_{j',k+sj'}
   =\sum_k\binom{L_{s,k}}2,
\]
using any ordering of the first coordinates.
Extra columns when $e<pN$ do not change
the image by division by $P$.

\proofstep{The determinant}
The inclusion $\iota:\mathcal V_N\to V$
given by $f\mapsto\widetilde f$
has determinant $\pm G^{p\binom N2}$
by the triangular basis in
\eqref{eq:image252}. We have
\begin{equation}\label{eq:comp254}
             \mathcal T\iota=G^{N-1}\mathcal J.
\end{equation}
If $e=pN$, taking determinants
and cancelling powers of $G$
gives exponents
\[
 \sum_k\binom{L_{s,k}}2+p\binom N2-(N-1)e
  =\sum_k\binom{N-L_{s,k}}2
  =\frac12\sum_k (L_{s,k}-N)^2.
\]
They are nonnegative. This proves
\eqref{eq:det254}.

\proofstep{Cokernels of triangular matrices}
We give details of the cokernel
calculation since ranks modulo the
maximal ideal alone might miss
torsion. For a finite module
annihilated by a power of $G$
we use the decomposition into
its $s$-parts from the Chinese
remainder theorem. This is exact
by the idempotents for any common
sufficiently large power. The
cokernel of $\mathcal T$ has
$s$-part free over $E$ of rank
$\sum_k\binom{L_{s,k}}2$.

Indeed a triangular square matrix
with nonzero divisors on the
diagonal has cokernel filtered
by the quotients by those diagonal
entries. To see this for a lower
triangular matrix, project to
the first coordinate modulo the
first entry. The kernel is the
cokernel of the remaining square
block, since no nonzero multiple
of the first column has zero
first entry. Repeat. For the
diagonal entries just obtained,
each quotient splits into the
corresponding powers of the linear
factors and is free over $E$ by
monic division. Such a filtration
splits over $E$ by lifting bases
of its successive quotients.

Likewise, writing $M=\iota(\mathcal V_N)$,
the $s$-part of $V/M$ is free of
rank $p\binom N2$ over $E$.

\proofstep{The kernel of $\mathcal T$}
Let $K=\ker\mathcal T=P A[z]_{<r}$
by the same localized division as
in Subsection~\ref{sec:plane252}. We claim
\begin{equation}\label{eq:loss254}
        \big(K/(K\cap M)\big)_s
                      \ \simeq\ E^{D_s}
              \qquad\text{over }E .
\end{equation}

In view of \eqref{eq:kernel252},
this is the quotient for $Q$ by
the plane vanishing requirements.
They separate over $s$ by the Chinese
remainder theorem in $c$ on each
of the $r$ coefficients. For fixed
$s$ write $Q$ in powers of
$t=c-\omega_s$. Its coefficient
at $t^h$ must be divisible by
\[
      \prod_k(z-\omega_k)^{(N-1-h-L_{s,k})^+}.
\]
The product criterion follows
from the pairwise unit differences.
For monic $\Pi\in E[z]$ of degree $b$,
the image in $E[z]/(\Pi)$ of the polynomials
of $z$-degree $<r$ is free over $E$ of rank $\min(r,b)$.
Summing with $l=N-1-h$ proves
\eqref{eq:loss254}.

\proofstep{Splitting}
The injection of $K/(K\cap M)$
into $V/M$ splits over $E$ on each
part. In fact any injection between
finite free modules over $E$ is
injective modulo the maximal ideal
on the chosen bases. A nontrivial
dependence there could be lifted
and multiplied by a generator of
the socle to contradict injectivity.
Thus the images extend to a basis
by lifting an invertible matrix.
We obtain a free quotient $V/(M+K)$
of rank $p\binom N2-D_s$ on the
$s$-part.

\proofstep{The cokernel of the jet map}
There are exact sequences
\[
\begin{aligned}
 0&\longrightarrow V/(M+K)
       \longrightarrow T/\mathcal T(M)
       \longrightarrow T/\mathcal T(V)
       \longrightarrow 0,\\
 0&\longrightarrow T/\mathcal J(\mathcal V_N)
      \xrightarrow{\ G^{N-1}\ } T/\mathcal T(M)
       \longrightarrow T/G^{N-1}T
       \longrightarrow 0 .
\end{aligned}
\]
The second uses \eqref{eq:comp254}
and injectivity of multiplication
by $G$. Both rightmost terms
are free over $E$ and the first
sequence gives freeness of the
middle term. In the second sequence
the complementary summand is also
free, by completing the image of
a splitting to a basis as above.
Subtracting ranks on the $s$-part gives
\[
 p\binom N2-D_s+\sum_k\binom{L_{s,k}}2-(N-1)e
  =\sum_k\binom{N-L_{s,k}}2-D_s.
\]
This proves \eqref{eq:d254} by the first equality
in the determinant calculation, valid for general $e$.

\proofstep{The fiber at $c=\omega_s$}
Finally set $c=\omega_s$.
By \eqref{eq:special252} and
Vandermonde inversion in $z$
we have $p$ independent polynomial
spaces in $x$ of degree $<N$,
indexed by $k$. Their maps are
ordinary Taylor evaluation with
orders $e_{j,k+sj}$ at the $[j]$.
Identify the target for $k$ with
remainders by the monic product
of degree $L_{s,k}$ using the
Chinese remainder theorem. The
image is a direct summand of
rank $\min(N,L_{s,k})$ as claimed.
\end{proof}

For example take $p=3$, $E=\mathbb Z/9\mathbb Z$,
$N=1$ and simple orders at
$(0,0),(1,2),(2,2)$. Each of the
three slopes joins one pair, so
the determinant is a unit times
$c^3-c$. At $c=[2]=2$ it is
$6$ times a unit and is nonzero,
whereas at $c=\omega_2=-1$ it
vanishes. Replacing the roots in
\eqref{eq:det254} by integer
representatives would give a
false identity.

\subsection{Section lengths and polynomial height from the line counts}
\label{sec:wt255}

\sectionopening{In this subsection, we count the sections of bounded weighted degree in the kernel of the jet map. Theorem~\ref{thm:wt255} bounds the length of the space $\mathcal K_M$ of such sections by the number $h_*$, computed from the line counts through \eqref{eq:D254}, compares $h_*$ with the polynomial height $h_{\rm pol}$, and expresses $h_*$ in terms of the original orders. Corollary~\ref{cor:ratio255} extends the bounds to several arrays with a common parameter $Q$.}

Define
\[
 \mathcal K_M=\Big\{f=\sum_{a,b}f_{ab}z^ax^b\in\mathcal V_N:\
   \mathcal J f=0,\ \deg_c f_{ab}+a<M\ \text{for all }a,b\Big\}.
\]
The shift by $a$ permits an exact
count in large degree over a field.
Put
\begin{equation}\label{eq:h255}
                h_*=\sum_s D_s-\frac{r(r+1-2p)}{2}.
\end{equation}

Here the $D_s$ are as in
\eqref{eq:D254}. Define
$h_{\rm pol}$ over the residue
field to be the largest degree
of the maximal minors of a
polynomial basis matrix of
$\ker\mathcal J$ over that field,
with the coefficients of $z^a x^b$
as ambient coordinates. Take
$h_{\rm pol}=0$ at rank zero.

\begin{theorem}\label{thm:wt255}
For $M\ge0$ integral and $e\le pN$,
\begin{equation}\label{eq:lower255}
        \ell(\mathcal K_M)
           \ \ge\ rM-h_*-rp(D-1).
\end{equation}
For $M\ge pN$ one also has
$\ell(\mathcal K_M)\le rM-h_*$,
with equality over the residue
field. The polynomial height satisfies
\begin{equation}\label{eq:pol255}
           h_*-(p-1)r\le h_{\rm pol}\le h_* .
\end{equation}
In terms of the original orders,
\begin{align}
 h_*={}&\frac{(p-1)r}{2}
         +\frac12\left[p\sum_v e_v^2
                -\sum_j\left(\sum_k e_{j,k}\right)^2\right]
                                -\sum_s d_s .  \label{eq:var255}
\end{align}
The correction $d_s$ is zero
whenever every $L_{s,k}\le N$.
\end{theorem}

\begin{proof}
\proofstep{The lower bound}
By \eqref{eq:wt252} every allowed
$Q$ of total degree
\[
               <M+r-p-p(D-1)
\]
yields a section. At $z$-degree
$i<r$ the number of coefficients
in the ambient space is at least
$M+r-p-p(D-1)-i$, with negative
counts simply weakened bounds.
Subtracting at most $\sum_s D_s$ by \eqref{eq:loss254} gives
\[
 \ell(\mathcal K_M)\ge
 \sum_{i=0}^{r-1}(M+r-p-p(D-1)-i)-\sum_s D_s
 =rM-h_*-rp(D-1),
\]
which proves \eqref{eq:lower255}.

Over the residue field the degree
test with $D=1$ is exact.
For $M\ge pN$ no count is negative.
The full quotient in \eqref{eq:loss254}
is reached, since each of the $r$
coefficients can use a representative
of degree $<p(N-1)$ in $c$ for its
residues modulo $G^{N-1}$.
This proves the equality over the
residue field.

For general $E$
filter the space of sections by
intersection with successive powers
of the maximal ideal times the
ambient coefficient module. In
each layer the leading coefficients
give an injection into solutions
of the same linear equations over
the residue field, since the
equations are defined over $E$.
The normalized length is bounded
by that residue dimension.

\proofstep{The polynomial height}
For clarity, over a field write
$A$ for its polynomial ring in $c$.
The kernel has rank $r$ over
the fraction field by
\eqref{eq:base254} and \eqref{eq:comp254}.
Take an $A$-basis, which exists
since a submodule of $A^n$ is free.
Indeed projection to the first
coordinate has principal image,
and lifting its generator if nonzero
splits off that summand, leaving
the induction in $n-1$ coordinates.
Choose the basis to minimize the
sum of degrees $b_i$ of its
columns, measured by the largest
degree of an entry. The columns
of leading coefficients are
independent. Otherwise a column
of highest degree in a dependence
could have its degree lowered by
subtracting polynomial multiples
of the other columns, matching
degrees by powers of $c$.

Consequently the largest degree
of the maximal minors is
$\sum_i b_i$. A change of basis
multiplies them by a nonzero
constant. The minors have no
nonconstant common factor since
the quotient is the image of
$\mathcal J$, hence free by the
same argument. Thus a basis can
be completed to a basis of the
ambient space, whose determinant
is a unit. Independence of the
leading columns also gives the
dimension at the ordinary cutoff
$\deg_c f_{ab}<M$ as
$\sum_i(M-b_i)^+$. For large $M$
this is $rM-h_{\rm pol}$.
The weighted cutoff includes
the ordinary cutoff at $M-(p-1)$
and is included in the ordinary
cutoff at $M$. For large $M$ this gives
\[
 r(M-(p-1))-h_{\rm pol}\le rM-h_*\le rM-h_{\rm pol},
\]
proving \eqref{eq:pol255}.

\proofstep{The formula for $h_*$}
Finally
\[
 \begin{split}
 \sum_{s,k}\binom{N-L_{s,k}}2
       &=\tfrac12(r^2-pr)
                     +\tfrac12\sum_{s,k}(L_{s,k}-e/p)^2,\\
 \sum_{s,k}(L_{s,k}-e/p)^2
       &=p\sum_v e_v^2
                 -\sum_j\left(\sum_k e_{j,k}\right)^2 .
 \end{split}
\]
For the second identity expand
the squares. A pair of distinct
nodes with different first
coordinates occurs at exactly
one slope, a pair of distinct
nodes in the same column at none,
and each diagonal term at $p$
slopes. Subtracting the squared
mean removes $e^2$ from the
sum. Substitution of
\eqref{eq:d254} now gives
\eqref{eq:var255}.

For fixed $s$ put $a_k=(L_{s,k}-N)^+$,
$b_k=(N-L_{s,k})^+$ and $A_s=\sum_k a_k$, so
$\sum_k b_k=A_s+r$. Since
$\binom{-a_k}{2}=a_k(a_k+1)/2$ and
$\binom{b_k}{2}=\sum_{h=1}^{N-1}(b_k-h)^+$,
substituting $l=N-h$ in \eqref{eq:D254} gives
\[
 d_s=\sum_k\frac{a_k(a_k+1)}2+
 \sum_{h=1}^{N-1}\left(A_s-\sum_k\min(h,b_k)\right)^+.
\]
Indeed the summand left after subtracting the minimum is
$(\sum_k(b_k-h)^+-r)^+$. When $L_{s,k}\le N$ for every $k$,
all $a_k$ vanish and hence $d_s=0$.
\end{proof}

\begin{corollary}\label{cor:ratio255}
Consider any finite nonempty list
of arrays with the same $e$.
In the direct sum of the corresponding
kernels impose that $Q$ in
\eqref{eq:kernel252} is common to
all components. The section bounds
and \eqref{eq:pol255} hold for this
space with $D_s$ computed from
\[
           L_{s,k}=\min_i L^{(i)}_{s,k}
\]
in \eqref{eq:D254}. For two arrays
the new $h_*$ exceeds the average
of the two old ones by at most
\[
              \frac{N-1}{2}
                      \sum_{s,k}|L^{(1)}_{s,k}-L^{(2)}_{s,k}|.
\]
\end{corollary}
\begin{proof}
The common parameter is equivalent
to the polynomial identities
$P_i\widetilde f_j=P_j\widetilde f_i$
on the kernels, because the $P_i$
are monic in $z$. They impose a
saturated system over the polynomial
ring over the residue field and
are linear over $E[c]$. Taking
the maximum of the required
vanishing orders amounts to taking
the stated minima. The degree
comparison in \eqref{eq:wt252}
is identical for each component.
Thus the preceding proof, including
the reduction in layers, applies
unchanged.

For fixed $s,l$ write $F(L)=\min\{r,\sum_k(l-L_{s,k})^+\}$.
Since the positive part and truncation are $1$-Lipschitz,
\[
 0\le F(L)-F(L^{(i)})\le\sum_k(L^{(i)}_{s,k}-L_{s,k}).
\]
Average over the two arrays and sum over $s,l$.
\end{proof}

This compares sections obtained
by multiplication by two different
divisors. Next we impose a different
relation, namely congruence modulo
a prescribed list of jets.

\subsection{Two congruences and a matrix over the slope line with the singular slopes removed}
\label{sec:cross256}

\sectionopening{In this subsection, we work over $R=A[1/G]$ and compose two congruences modulo prescribed lists of jets, from $\Omega v'$ to an element $y$ of the kernel $X$ and from $y$ to $\Omega v$. Theorem~\ref{thm:cross256} shows that the resulting relation is the graph of a matrix $T=T_bT_{b'}^{-1}$ and bounds the degrees of its factors, using \eqref{eq:det254} and \eqref{eq:div253}. The matrix $T$ is estimated in Section~\ref{sec:grp58}.}

Take $N=m+n$ with $m\ge0$, $n>0$,
and work for the moment over
$R=A[1/G]$. Put $d=pn$. Take an
array of orders $e_v$ of sum $pm$
and integers $a_j\ge0$ of sum $m$.
Write
\[
  \Omega(x)=\prod_j(x-[j])^{a_j},
  \qquad F=P/G^m,\qquad
  \mathcal L=\mathcal V_n\otimes_A R .
\]

In $\mathcal V_N\otimes_A R$ the
kernel $X$ of the jets with orders
$e_v$ is $F\mathcal L$. The kernel
$X_0$ for the orders $e^0_{j,k}=a_j$
is $\Omega\mathcal L$. Indeed
putting $x=B/G$ identifies the
degree spaces with polynomials of
degrees $<pN$ and $<pn$ in $z$,
respectively. The first assertion
follows by division by $P$.
For the second observe
\[
       \prod_k(z-u_{j,k})=z^p-z+G[j]
                              =-G(x-[j])
\]
in the algebra, since the given
roots have unit differences at
each fixed $j$.

Use two further arrays $b_v,b'_v$
of nonnegative integers of sum $d$
each. Assume that each column $j$
used by either array satisfies
\begin{equation}\label{eq:disjoint256}
          a_j=0,\qquad e_{j,k}=0
                             \quad (k\in\mathbb F_p).
\end{equation}
Denote their jet maps on the full
space by $\mathcal J_b,\mathcal J_{b'}$,
and the restrictions to $\mathcal L$
by $J_b,J_{b'}$. Both restrictions
are invertible by \eqref{eq:det254}
applied with width $n$.

For $w=(j',k')$ in a used column
put
\begin{equation}\label{eq:diag256}
 d_w(s)= L_{s,k'-sj'}-m,\qquad
 D_w=\prod_s(c-\omega_s)^{d_w(s)}.
\end{equation}
Then $\sum_s d_w(s)=0$, since each
zero node with positive order lies
on exactly one finite-slope line
through $w$. Use $D_b$ for the
diagonal matrix with block
$D_w I_{b_w}$.

\begin{theorem}\label{thm:cross256}
For each $u\in\mathcal L$ the
congruence in the unknown
$v\in\mathcal L$
\[
                  \mathcal J_b(Fu-\Omega v)=0
\]
has a unique solution $v=T_bu$,
with
\begin{equation}\label{eq:T256}
          T_b=(W_bJ_b)^{-1}D_b U_b J_b .
\end{equation}
Here $W_b\in{\rm GL}_d(E)$ and
$U_b\in{\rm GL}_d(A)$ are block
diagonal by node. Within each
block the row of index $i$,
starting at zero, has entry degrees
bounded as follows,
\[
 \begin{array}{c|cc}
  &J_b& U_b,\ U_b^{-1}\\ \hline
  \text{degree in }c & p-1+p(D-1+i)& p(D-1+i).
 \end{array}
\]
The same holds for $b'$.
In particular the relation on
$\mathcal L$ consisting of
$(v',v)$ for which there exists
$y\in X$ with
\[
 \mathcal J_{b'}(\Omega v'-y)=0,\qquad
 \mathcal J_b(y-\Omega v)=0
\]
is the graph of
\begin{equation}\label{eq:cross256}
                      T=T_b T_{b'}^{-1}.
\end{equation}
\end{theorem}

\begin{proof}
\proofstep{The formula for $T_b$}
The block of $W_b$ is multiplication
on jets by $\Omega([j']+U)$.
Its constant term is a unit by
\eqref{eq:disjoint256}. For the
other multiplier, on the same
branch \eqref{eq:div253} gives
$F=D_w\Phi_w$. Thus $U_b$ consists
of the truncated multiplication
matrices of the units $\Phi_w$.
Equality of the two jet lists is
exactly $D_b U_b J_b u=W_b J_b v$.
This proves \eqref{eq:T256}. For the same $y=Fu$
the two congruences give
\[
 v'=T_{b'}u,\qquad v=T_bu=T_bT_{b'}^{-1}v',
\]
which proves \eqref{eq:cross256}.

\proofstep{Admissible series}
To verify the degrees, the estimate
on $J_b$ follows from \eqref{eq:deg230}.
Call a series $\sum_i q_i(c)U^i$
admissible here if $w(q_i)\le pi$
for all $i$, with weight as in
Lemma~\ref{lem:degree252}. The
admissible series form a subring.
When $q_0$ reduces modulo $p$ to
an invertible constant, the inverse
is admissible. Indeed $q_0$ is that
constant lifted to a unit plus an
element of $pA$ of weight $\le0$.
Finite geometric expansion gives $w(q_0^{-1})\le0$.
Writing $\sum_i a_i U^i$ for the inverse, we have
\[
 a_0=q_0^{-1},\qquad
 a_i=-q_0^{-1}\sum_{j=1}^i q_j a_{i-j}\quad(i>0).
\]
Induction gives $w(a_i)\le pi$.

\proofstep{Degrees of the factors}
By \eqref{eq:disjoint256} every
factor entering $\Phi_w$ has
the form
\[
       \frac{Z_{j',k'}(c,U)-u_{j,k}(c)}
            {c-\omega_s},
       \qquad j\ne j',\quad
                          s=(k'-k)/(j'-j).
\]
Writing the numerator as $\sum_i\nu_i(c)U^i$, we have
$w(\nu_0)\le1$ and $w(\nu_i)\le pi$ for $i>0$, by the proof
of Lemma~\ref{lem:degree172}.
Monic division here lowers weight
by one, because multiplication by
$c-\omega_s$ increases it by one.
At order zero the quotient is
a unit constant modulo $p$ by
\eqref{eq:difference252}. Thus
each factor and its inverse are
admissible. Passing from weight to
degree gives the claimed row bound.
\end{proof}

\section{Twisted bounds at singular and thickened slopes}\label{sec:grp58}

\sectionopening{In this section, we estimate the matrix $T$ of Theorem~\ref{thm:cross256} in two ways. Subsection~\ref{sec:twist257} bounds the loss of sections for the tensor powers of $T$ after a scalar twist (Theorem~\ref{thm:twist257}). Subsections~\ref{sec:spec258} and~\ref{sec:thick259} compare the graph of $T$ at a singular slope $c=\omega_s$, and modulo a power of a translated slope coordinate, with the relation obtained by solving the congruences directly (Theorems~\ref{thm:spec258} and~\ref{thm:thick259}). Subsection~\ref{sec:thickcount} refines these bounds by an exact count of jets (Theorem~\ref{thm:thickcount}), and Subsection~\ref{sec:osc260} evaluates both estimates on a family of arrays given by oscillating order functions (Theorem~\ref{thm:osc260}).}

\subsection{A twisted degree bound for every tensor power}
\label{sec:twist257}

\sectionopening{In this subsection, we give a finite estimate for the matrix $T$ of \eqref{eq:cross256}, with explicit dependence on the width, the tensor exponent and the precision. Lemma~\ref{lem:cost257} lists the formal properties of the defect $h_M(S;\tau)$ defined below, and Theorem~\ref{thm:twist257} bounds the defect of $T^{\otimes l}$ by the means and variances of the exponents $d_w(s)$ of \eqref{eq:diag256}.}

For $S\in{\rm GL}_q(R)$
and an integer vector $\tau$ on
the slopes put $D(\tau)=
\prod_s(c-\omega_s)^{\tau_s}$.
With $V=E[c]_{<M}^q$ for $M\ge1$
define
\begin{equation}\label{eq:cost257}
 h_M(S;\tau)= M-\frac1q
      \ell\{f\in V:D(-\tau)S f\in V\}.
\end{equation}
We call $h_M(S;\tau)$ the defect
of $S$ at $\tau$, and write $h_M(S)=h_M(S;0)$.
It measures the loss in imposing
the same cutoff on both sides of
a graph after a scalar twist.

\begin{lemma}\label{lem:cost257}
For invertible matrices $S,S'$ over $R$
(of the same size in the case of $SS'$),
\[
 h_M(S^{-1})=h_M(S),\qquad
 h_M(SS')\le h_M(S)+h_M(S'),\qquad
 h_M(S\otimes S')\le h_M(S)+h_M(S').
\]
In particular,
twists may be added in either
product inequality. If $S\in{\rm GL}_q(R)$
has entries in $E[c]$ and its $i$th row
has degree at most $u_i\ge0$, then
$h_M(S)\le\frac1q\sum_{i=1}^q u_i$. A diagonal
matrix with entries $D(\delta_i)$
has defect at $\tau$ equal to the
average of
\begin{equation}\label{eq:diag257}
 \min\left\{M,\ \max\left(
  \sum_s(\delta_i(s)-\tau_s)^+,
  \sum_s(\tau_s-\delta_i(s))^+
                        \right)\right\}.
\end{equation}
\end{lemma}
\begin{proof}
\proofstep{Inversion, products and tensor products}
At twist zero, applying $S^{-1}$ gives
\[
 qh_M(S)=\ell(SV/(SV\cap V))
 =\ell(V/(V\cap S^{-1}V))=qh_M(S^{-1}),
\]
since $\ell(S^{-1}V)=\ell(V)$. For composition compare
$S S'V$, $S V$ and $V$. The loss
from the first to the third is
at most the sum of the two
intermediate losses, by first
intersecting all three. An extra
identity factor repeats a direct
sum and leaves the normalized
defect unchanged. Factor a tensor
product into the two actions on
separate coordinates and apply
the composition inequality.

\proofstep{Twists and polynomial matrices}
Scalar matrices commute and
multiply by adding their exponents,
giving the claims about twists.
In a polynomial row only $u_i$
coefficients above the cutoff
can occur. Requiring them to
vanish lowers the length by at most $u_i$.

\proofstep{Diagonal matrices}
Finally in one diagonal position
cancel common factors and write
the scalar as $A_+/A_-$ with
coprime monic numerator and
denominator. By comaximality the admissible
polynomials are exactly
\[
 f=A_-g,\qquad \deg g<M-\max(\deg A_+,\deg A_-).
\]
This gives \eqref{eq:diag257} including
the case of a nonpositive cutoff.
\end{proof}

Take the data of Subsection~\ref{sec:cross256}.
For each of $b,b'$ use the probability
measure on nodes with weights
$b_w/d,b'_w/d$ respectively. Let
$\mu_b(s),v_b(s)$ denote the mean
and variance of $d_w(s)$ for the
first distribution, and similarly
for the second. Write
\[
  C_b=2(p-1)+3p(D-1)
                 +\frac{3p}{d}\sum_w\binom{b_w}{2}.
\]

\begin{theorem}\label{thm:twist257}
For every $M,l\ge1$ and every
integral twist $\tau$ of sum zero,
\begin{align}
 h_M(T^{\otimes l};\tau)
  \le{}& l(C_b+C_{b'})
    +\tfrac12\|l(\mu_b-\mu_{b'})-\tau\|_1 \notag\\
  &+\tfrac{\sqrt l}{2}
       \sum_s\big(\sqrt{v_b(s)}
                       +\sqrt{v_{b'}(s)}\big)
       .                                      \label{eq:twist257}
\end{align}
\end{theorem}

\begin{proof}
\proofstep{The factor $T_b^{\otimes l}$}
For $T_b^{\otimes l}$ at any
twist $\lambda$ of sum zero,
apply Lemma~\ref{lem:cost257}
to \eqref{eq:T256}, assigning
the whole twist to $D_b^{\otimes l}$.
The two copies of $J_b$, with
one inverted, and the single
$U_b$ contribute in total at most
$lC_b$ by the row bounds.
The constant change of basis
contributes zero.

A uniformly chosen
diagonal entry in the tensor
power has exponent vector
$S_l$ equal in distribution to
the sum of $l$ independent copies
of $d_w$ under the first measure.
Since each vector has sum zero,
\eqref{eq:diag257} gives a contribution
at most
\[
 \tfrac12\mathbb E\|S_l-\lambda\|_1
    \le\tfrac12\|l\mu_b-\lambda\|_1
            +\tfrac{\sqrt l}2\sum_s\sqrt{v_b(s)}
\]
by Cauchy--Schwarz and additivity
of variance. This argument uses
independence across tensor positions
only.

\proofstep{Rounding the mean of $b'$}
Order the slopes as $s_1,\ldots,s_p$. For $u$
uniform on $[0,1)$ put
\[
 x_i=\sum_{j=1}^i l\mu_{b'}(s_j),\qquad
 \lambda'(s_i)=\lfloor x_i+u\rfloor-\lfloor x_{i-1}+u\rfloor.
\]
Since $x_0=x_p=0$,
\[
 \sum_{i=1}^p\lambda'(s_i)=\lfloor x_p+u\rfloor-\lfloor x_0+u\rfloor=0 .
\]
For $1\le i\le p$,
\[
 \lambda'(s_i)\in\big\{\lfloor l\mu_{b'}(s_i)\rfloor,
   \lfloor l\mu_{b'}(s_i)\rfloor+1\big\},\qquad
 \mathbb E\lambda'(s_i)=l\mu_{b'}(s_i),
\]
the mean by $\mathbb E\lfloor x+u\rfloor=x$.
Use $\lambda=\tau+\lambda'$
on the first factor in
\eqref{eq:cross256} and $-\lambda'$
on the inverse of the second.
Before the variance bound, the
two diagonal contributions are bounded by
\[
 \tfrac12\mathbb E\|S_l-\tau-\lambda'\|_1
       +\tfrac12\mathbb E\|S'_l-\lambda'\|_1 ,
\]
where $S'_l$ uses $b'$ and the
sums are independent of the
rounding.

For any integer $a$,
$|a-x|$ is affine between
consecutive integers. Averaging
over $u$ therefore replaces
$\lambda'$ by $l\mu_{b'}$ exactly
in the two norms, since both
diagonal exponents and $\tau$
are integral. Applying the
variance bound at these real
centers proves \eqref{eq:twist257}.
\end{proof}

\subsection{Comparison at a singular slope}
\label{sec:spec258}

\sectionopening{In this subsection, we compare at a singular slope $c=\omega_s$ two relations: the reduction $\mathcal G_s$ of the graph in \eqref{eq:cross256}, which was found after inverting $G$, and the relation $\mathcal R_s$ obtained by solving the congruences directly at $c=\omega_s$. To compare them one must allow denominator cancellation before specializing. Theorem~\ref{thm:spec258} bounds their distance by line counts, using Theorem~\ref{thm:det254}.}

Put
\[
 \Lambda=E[[t]],\qquad
     c=\omega_s+t,\qquad
 K=\Lambda[1/t].
\]
We have $G=t$ times a unit of
$\Lambda$. The same $T$ therefore
defines a matrix over $K$. Let
$\mathcal G_s\subset E^d\oplus E^d$
be the image modulo $t$ of
\[
          {\rm graph}_K(T)\cap\Lambda^{2d}.
\]

Define $\mathcal R_s$ by imposing
the following equations directly
over $E$ at $c=\omega_s$, and
then projecting onto $(v',v)$,
\begin{equation}\label{eq:spec258}
 \mathcal J_e y=0,\qquad
 \mathcal J_{b'}(\Omega v'-y)=0,\qquad
 \mathcal J_b(y-\Omega v)=0.
\end{equation}
Here $y$ uses the $pN$ coordinates
of $\mathcal V_N$, the other two
variables the $d$ coordinates of
$\mathcal V_n$. For arrays we
write $L_{s,k}(e)$ and so on to
indicate the array being summed.
Set
\[
 \begin{aligned}
 A_s&=\sum_k(m-L_{s,k}(e))^+,\qquad
 B_s=\sum_k(n-L_{s,k}(b))^+,\\
 B'_s&=\sum_k(n-L_{s,k}(b'))^+,\qquad
 C_s=\sum_k\big(N-L_{s,k}(e)-L_{s,k}(\max(b,b'))\big)^+ .
 \end{aligned}
\]
The maximum is taken node by node.

For two submodules $U,V$ use the
unnormalized distance
$\Delta(U,V)=\ell(U)+\ell(V)-2\ell(U\cap V)$.

\begin{theorem}\label{thm:spec258}
We have $\ell(\mathcal G_s)=d$ and
\begin{equation}\label{eq:dist258}
 \Delta(\mathcal G_s,\mathcal R_s)
          \le A_s+B_s+B'_s+C_s
          \le 2A_s+B_s+B'_s+\min(B_s,B'_s).
\end{equation}
In particular if the second list
$b'$ is constant in $k$ on each
column then $\Delta\le 2A_s+B_s$.
If $A_s=B_s=B'_s=0$, then
$\mathcal G_s=\mathcal R_s$.
\end{theorem}
\begin{proof}
\proofstep{The reduced graph}
For either the graph or the
solution module of \eqref{eq:spec258}
over $K$, projection to $v'$ is
an isomorphism onto $K^d$, by
Theorem~\ref{thm:cross256} over $K$.
The portion with all coordinates
integral corresponds under this
projection to some $L$ with
$t^a\Lambda^d\subset L\subset\Lambda^d$
for a finite $a$. Indeed a single
power of $t$ clears the finitely
many denominators. Its image on
reducing all coordinates modulo $t$
is isomorphic to $L/tL$, since a
solution with all coordinates
divisible by $t$ can be divided
by $t$ within the integral
solutions. We have
\[
 \ell(L/tL)=\ell(\Lambda^d/tL)
                         -\ell(\Lambda^d/L)=d,
\]
by using $t\Lambda^d/tL\simeq\Lambda^d/L$.
This proves the graph assertion,
and gives a submodule of length
$d$ of the solutions of
\eqref{eq:spec258} at $t=0$.
The argument requires no freeness
of the reduced solutions over $E$.

\proofstep{The full solution module}
Let $\mathcal S$ be the full
solution module at $t=0$.
The possible $y$ have length
at most $d+A_s$ by the last
assertion of Theorem~\ref{thm:det254}
since $\sum_k L_{s,k}(e)=pm$.
Given $y$, the solution directions
in $v,v'$ have lengths $B_s,B'_s$,
respectively, by the same assertion
at width $n$. Multiplication by
$\Omega$ gives an invertible change
on the required jets.

Projection of $\mathcal S$ to
$(v',v)$ loses exactly $C_s$.
Indeed, in the kernel $y$ is
killed by all three jet lists.
The required orders are
$e+\max(b,b')$ by \eqref{eq:disjoint256}.
The special-fiber computation by
ordinary polynomial remainders
applies to this list regardless
of its total. Thus
\[
       \ell(\mathcal R_s)
                    \le d+A_s+B_s+B'_s-C_s .
\]

The projected integral solutions
after reduction lie in both
relations and have length at least
$d-C_s$. Thus
\[
 \Delta(\mathcal G_s,\mathcal R_s)
 \le d+(d+A_s+B_s+B'_s-C_s)-2(d-C_s)
 = A_s+B_s+B'_s+C_s.
\]
For the second inequality of \eqref{eq:dist258}, use
$\max(b,b')\ge b,b'$ and $(u+v)^+\le u^++v^+$ to obtain
$C_s\le A_s+\min(B_s,B'_s)$.
\end{proof}

\subsection{The graph at a thickened slope}
\label{sec:thick259}

\sectionopening{In this subsection, we compare with the coefficient tests in Subsection~\ref{sec:jet231}. We replace the singular slope of Subsection~\ref{sec:spec258} by a translated slope coordinate $\vartheta$ and work modulo $\vartheta^q$. Theorem~\ref{thm:thick259} extends Theorem~\ref{thm:spec258} to this setting, and compares the graph, after one change of coordinates $\Phi_n$, with the direct sum $\overline{\mathcal R}_s$ of relations on the lines of slope $s$.}

Let
$q\ge1$ and $\epsilon\in pE$. In
the notation of Subsection~\ref{sec:spec258}
put
\[
 \vartheta=t-\epsilon,\qquad
 B_q=\Lambda/(\vartheta^q),\qquad
 h=D-1+q.
\]
Thus the slope coordinate is
$c=\omega_s+\epsilon+\vartheta$.
In particular $\epsilon=[s]-\omega_s$
is allowed. Substitution gives
$\Lambda=E[[\vartheta]]$ since
$\epsilon$ is nilpotent. Indeed
every fixed coefficient receives
only finitely many contributions
and the two translations are
inverse. Also $\Lambda[1/\vartheta]=K$,
by the finite geometric expansion
of the inverse after translation.

We may work at the integer slopes
used to define $\Gamma$ even though
the exact factorization in
\eqref{eq:det254} used $\omega_s$.

Define $\mathcal G_{s,q,\epsilon}$
by reducing the same integral graph
as in Subsection~\ref{sec:spec258} modulo
$\vartheta^q$. Define
$\mathcal R_{s,q,\epsilon}$ by
solving \eqref{eq:spec258} directly
over $B_q$, where $c$ now has the
value just specified.

Write
$\overline{\mathcal R}_s$ for the
relation over $E$ obtained at
$c=\omega_s$ by writing all
polynomials componentwise in
$z=\omega_k$. More explicitly, for
each $k$ the intermediate variable
is a polynomial $y_k$ in $x$ of
degree $<N$, the two polynomials
$v'_k,v_k$ have degree $<n$, and
we impose the following orders at
$x=[j]$,
\begin{equation}\label{eq:line259}
 \begin{array}{c|ccc}
  &y_k&\Omega v'_k-y_k&y_k-\Omega v_k\\ \hline
  \text{order at least}& e_{j,k+sj}& b'_{j,k+sj}& b_{j,k+sj}.
 \end{array}
\end{equation}
Project away all $y_k$. The
direct sum of these relations is
$\overline{\mathcal R}_s$.

\begin{theorem}\label{thm:thick259}
With lengths still over $E$ one has
$\ell(\mathcal G_{s,q,\epsilon})=qd$
and
\begin{align}
 \frac1q\Delta(\mathcal G_{s,q,\epsilon},
                 \mathcal R_{s,q,\epsilon})
       &\le A_s+B_s+B'_s+C_s .           \label{eq:spec259}
\end{align}
There is one automorphism $\Phi_n$
of the $d$ coordinates over $B_q$
independent of the four arrays
such that
\begin{align}
 \frac1q\Delta\big((\Phi_n\oplus\Phi_n)
           \mathcal G_{s,q,\epsilon},
           \overline{\mathcal R}_s\otimes_E B_q\big)
       &\le A_s+B_s+B'_s+C_s+3(p-1)(h-1).
                                                \label{eq:thick259}
\end{align}
The same choice works for all
such comparisons at the given
width and slope.
\end{theorem}
\begin{proof}
\proofstep{The first comparison}
In the sandwich argument of
Theorem~\ref{thm:spec258} use
$\vartheta$ as parameter and
reduce modulo $\vartheta^q$.
The image has length
$\ell(L/\vartheta^q L)=qd$
for both the graph and the
integral solutions of the three
equations, by the same subtraction.
For the full solution module
over $B_q$ the upper bound
$q(d+A_s+B_s+B'_s)$ follows
by the following rank observation.

A matrix over $B_q$ of residual
rank $u$ modulo the maximal ideal
has a unit $u$-rowed minor.
Row and column operations isolate
a unit block of that size, so
the kernel has length at most
$q$ times the residual nullity.
The residual equations are exactly
the special equations over the
residue field, where
Theorem~\ref{thm:spec258} bounded
the solution dimension by
$d+A_s+B_s+B'_s$. Likewise the
kernel of projection on the full
solution module has length $c_0$
at most $q C_s$, by applying this
observation with $v=v'=0$.

The projected module has length
at most $q(d+A_s+B_s+B'_s)-c_0$
and its intersection with the
graph has length at least $qd-c_0$.
This proves \eqref{eq:spec259}.

\proofstep{Polynomial branches}
Over $B_q$, the element $G$ belongs
to $(p,\vartheta)$, so $G^h=0$.
As in Lemma~\ref{lem:split230}
there are $p$ polynomial branches
$\zeta_k(x)$ giving the product
decomposition. For every $k$ and
every $a\ge0$ we have
$\deg_x\zeta_k(x)^a<h$, and
\[
        \zeta_k([j]+U)=Z_{j,k+sj}(c,U).
\]
Indeed the iteration starts at
$[k]$ and stays polynomial in
$Gx$, with the matching residual
value at $x=[j]$. For either
$u=n$ or $u=N$, define $\Phi_u$
by evaluating at $\zeta_k(x)$
and taking representatives modulo
$x^u$. It is invertible by the
Vandermonde argument over
$B_q[x]/x^u$.

\proofstep{Restricted polynomials}
At width $u$ impose on a polynomial
$\sum f_{ab}z^a x^b$ the conditions
\[
             G^{u-b} f_{ab}=0\quad(a>0).
\]
Indeed $[x^j]\zeta_k(x)^a$ is
divisible by $G^j$, so these
conditions prevent all tails
at the cutoff. The loss in length
at one width is at most
\[
  (p-1)\sum_{i\ge1}\ell((p,\vartheta)^i)
                         =(p-1)q(h-1)/2 .
\]
For the equality the layer of
$\vartheta^j$ in the ideal has
length $(1-(i-j)^+/D)^+$.
Hence for $0\le j<q$ we get
\[
 \sum_{i\ge1}(1-(i-j)^+/D)^+
 =j+\sum_{a=1}^{D-1}(1-a/D)=j+(D-1)/2.
\]

On the three restricted polynomials
multiplication by $\Omega$ after
substitution on the two smaller
ones still gives degree $<N$
since $\deg\Omega=m$.
Thus on this restriction the three
equations agree exactly with
\eqref{eq:line259} in the new
coordinates. The two full solution
modules in those coordinates
therefore have a common submodule
of codimension at most $3(p-1)q(h-1)/2$
in each. Projecting cannot increase
the losses.

The line equations
and their projection over $B_q$
give the scalar extension of the
ones over $E$, since $B_q$ is free
over $E$. Applying the triangle
inequality with \eqref{eq:spec259}
proves \eqref{eq:thick259}.
\end{proof}

\subsection{Exact jet counts at every thickness}
\label{sec:thickcount}

\sectionopening{In this subsection, we give an exact calculation at the untranslated slope: Theorem~\ref{thm:thickcount} computes the cokernel and the kernel of the jet map \eqref{eq:ev252} over $\Lambda/t^q$. It does not require the total number of jets to be at most $pN$, and it refines the bounds of Theorem~\ref{thm:thick259}.}

Fix a single array $e$, write
$L_k=L_{s,k}(e)$, $e_{\rm tot}=\sum_kL_k$
and $t=c-\omega_s$. For $q\ge1$
and $l\in\mathbb Z$ put
\[
 \begin{aligned}
 r_l&=\sum_k\#\{j\in\mathbb Z:
             0\le j<L_k,\ l\le j<l+q\},\\
 a_l&=p(N-l^+)^+,\qquad
 H_q(e,N)=\sum_{l\in\mathbb Z}(r_l-a_l)^+ .
 \end{aligned}
\]
We have $r_l=0$ for all but finitely many $l\in\mathbb Z$.

\begin{theorem}\label{thm:thickcount}
Over $\Lambda/t^q$ the cokernel
of \eqref{eq:ev252} is free over
$E$ of rank $H_q(e,N)$. Its kernel
is free over $E$ of rank
\begin{equation}\label{eq:kerthick}
               q(pN-e_{\rm tot})+H_q(e,N).
\end{equation}
For the translated quotient
$\Lambda/(t-\epsilon)^q$ of
Subsection~\ref{sec:thick259} these same
ranks bound the respective lengths
from above.
\end{theorem}
\begin{proof}
\proofstep{A basis of the jet module of a line}
First work over $\Lambda$. For
the nodes $v=(i,k+si)$ of the
$k$th line, form the series
\[
           V_v(t,U)
                =\frac{Z_{i,k+si}(c,U)-\omega_k}{t}.
\]
It has coefficients in $\Lambda$
by \eqref{eq:special252}. In
the jet module of this line the
$L_k$ vectors
\[
                 (V_v(t,U)^j\bmod U^{e_v})_v ,
                          \qquad 0\le j<L_k ,
\]
are a basis over $\Lambda$.

Indeed the constant terms at
distinct nodes have unit differences
by \eqref{eq:difference252}, and
each coefficient of $U$ is a unit
by the derivative formula of
Subsection~\ref{sec:plane252} and the fact
that $G/t$ is a unit. The triangular
basis proof of \eqref{eq:base254}
therefore applies.

\proofstep{The domain}
Use $\widetilde f$ from
Subsection~\ref{sec:plane252} and write
\[
          \widetilde f=\sum_{i\ge0}t^i H_i(z).
\]
At $l=N-1-i$ the possible $H_i$
are precisely the polynomials
of degree $<pN$ divisible by
$B^{l^+}$, independently at each
$i$. This follows from
\eqref{eq:image252}, or by using
the basis $z^a B^b$, since its
coefficients are arbitrary multiples
of $t^{N-1-b}$ for $0\le b<N$.
This space has $E$-rank $a_l$.
For $i<0$ take no columns, in
agreement with $a_l=0$.

\proofstep{The jet values}
Scale the jet values by the unit
$(G/t)^{N-1}$. On the $k$th line
the contribution of $H_i$ is the
sum of terms
\begin{equation}\label{eq:taylorthick}
    t^{j-l}\left([y^j]H_i(\omega_k+y)\right)
                   (V_v(t,U)^j\bmod U^{e_v})_v .
\end{equation}
Terms with $j<l$ vanish by the
divisibility just proved. We can
use the formal polynomials before
reducing the jet values modulo $t^q$
since every polynomial over the quotient
lifts, and $l\le-q$ cannot contribute.
The lifted columns may be redundant
over the quotient. We use them only
to compute the image and return to
the original free source for the
kernel calculation.

For $0\le j<L_k$ the coefficient
in \eqref{eq:taylorthick} goes to
the basis coordinate $j$ at order
$j-l$ if that order belongs to
$[0,q)$. Assign this row
to the block $l$, giving $r_l$
rows altogether. A term with
$j\ge L_k$ expands in coordinates
$j'<L_k$ with coefficients in
$\Lambda$. It can contribute
at orders $b\ge j-l$ only, hence
in blocks $j'-b<l$.

\proofstep{Block triangular form}
Order the blocks by decreasing
$l$. The resulting matrix is
block lower triangular. The
diagonal map with $a_l$ columns
and $r_l$ rows is split injective
or split surjective, according
to which size is smaller. Indeed
after removing $B^{l^+}$ the
specified coefficients are
initial Taylor segments at the
$\omega_k$, up to invertible
triangular changes on the segments
since $B$ has simple roots.
They therefore amount to taking
a remainder by a monic product
of degree $r_l$ on polynomials
of degree $<a_l$.

The numbers of columns and rows satisfy
\[
 \begin{aligned}
 &a_l=0 &&(l\ge N),\\
 &a_{l-1}-a_l=p,\quad r_{l-1}-r_l\le p &&(1\le l\le N),\\
 &a_{l-1}=a_l=pN,\quad r_{l-1}\le r_l &&(l\le0).
 \end{aligned}
\]
Thus
the injective blocks precede the
surjective ones, with square
invertible blocks allowed on
either side. In each injective
block use its split pivots to
clear all contributions below
and split off $r_l-a_l$ unused
rows. The remaining blocks
together surject by successive
solution from the top. This proves
the free cokernel formula.

\proofstep{The kernel and the translated quotient}
The original quotient map has
free source and target over $E$.
Splitting off the free cokernel
and then the free image as in
Theorem~\ref{thm:det254} gives
the asserted free kernel, whose rank is
\[
 qpN-(qe_{\rm tot}-H_q(e,N))
   =q(pN-e_{\rm tot})+H_q(e,N).
\]
After translation
and reduction modulo the maximal
ideal of $E$ the coefficient
matrix in the $\vartheta$-basis
is the same as for the untranslated
problem over the residue field.
A residual minor of maximal rank
lifts to a unit minor, proving
both length bounds.
\end{proof}

For example $H_1(e,N)=
\sum_k(L_k-N)^+$. More generally
we may replace the upper bound
$q(A_s+B_s+B'_s+C_s)$ for the
distance in \eqref{eq:spec259} by
\begin{align*}
   &H_q(e,N)+H_q(b,n)+H_q(b',n)\\
   &\qquad+q\left(pN-\sum_v e^*_v\right)
                         +H_q(e^*,N),\qquad
            e^*=e+\max(b,b').
\end{align*}

Indeed, apply \eqref{eq:kerthick}
to the three upper bounds on the
intermediate variable and the two
solution directions, then to the
kernel of projection. In particular
the second term of the graph
comparison, coming from the change
to independent line coordinates,
is unaffected by this refinement.

\subsection{An oscillating order function and the mean twist}
\label{sec:osc260}

\sectionopening{In this subsection, we compute both estimates, Theorems~\ref{thm:twist257} and~\ref{thm:thick259}, on a single family of arrays, whose orders are given asymptotically by oscillating order functions $z_{j,k},u_{j,k}$ on $\mathbb F_p^2$. Theorem~\ref{thm:osc260} expresses the resulting bounds through the finite Fourier transforms $\widehat\kappa,\widehat\nu$.}

Let
$p>2$ be fixed, $\zeta=\exp(2\pi i/p)$
and $|\theta|=1$. Choose nonnegative
real $\alpha_j,\beta_j$ and complex
$\kappa_j,\nu_j$ on $\mathbb F_p$,
satisfying
\[
 \alpha_j\beta_j=0,\qquad
 |\kappa_j|\le\alpha_j,\quad
 |\nu_j|\le\beta_j,\qquad
 \alpha=\sum_j\alpha_j,\quad
 \beta=\sum_j\beta_j>0,\qquad
 \alpha+\beta=1 .
\]
In this section $\widehat f(s)=
\sum_j f_j\zeta^{-sj}$ without a
normalizing multiplier. Put
\[
 z_{j,k}=\alpha_j+
          \Re(\kappa_j\overline\theta\zeta^{-k}),
 \qquad
 u_{j,k}=\beta_j+
          \Re(\nu_j\overline\theta\zeta^{-k}).
\]
We use the notation of
Subsection~\ref{sec:cross256}, writing
$z_{j,k},u_{j,k}$ here for the
order functions only. Let $N\to\infty$
and $m=\lfloor\alpha N\rfloor$,
$n=N-m$. Choose integral orders
such that, uniformly for $\theta$,
\begin{equation}\label{eq:round260}
 \begin{aligned}
     e_{j,k}&=Nz_{j,k}+O_p(1),&
     a_j&=N\alpha_j+O_p(1),\\
     b_{j,k}&=Nu_{j,k}+O_p(1),&
     b'_{j,k}&=N\beta_j+O_p(1),
 \end{aligned}
\end{equation}
with the required totals $pm,m,pn,pn$,
respectively, $b'$ constant on each
column and no support outside the
indicated columns.

To do this scale
each nonzero array proportionally
to its prescribed total, then round
entries down and add one at the
necessary number of fractional
entries. For $b'$ use the column
values with total $n$ and repeat.
Scaling changes any one entry
by at most $p$, since the original
totals differ by at most $p$.
A zero array has target total zero.

\begin{theorem}\label{thm:osc260}
Write
\[
 U_s=\frac{\Re(\widehat\kappa(s)
                        \overline{\widehat\nu(s)})}{2\beta},
 \qquad
 C=\frac{3p}\beta\sum_j\left(\beta_j^2+
                         \frac{|\nu_j|^2}4\right)
       \le\frac{15p}4\max_j\beta_j .
\]
Then $\sum_s U_s=0$. Let $D/N\to0$,
and take twists $\tau_N$ of sum
zero with $\tau_N/N\to\sigma$.
For each fixed positive integer
$l$, uniformly over the cutoff
$M\ge1$ and the phase $\theta$,
\begin{equation}\label{eq:osc260}
 \limsup_{N\to\infty}
   \frac{h_M(T^{\otimes l};\tau_N)}{N}
  \le l C+\frac12\|lU-\sigma\|_1
                      +c_p\sqrt l\sum_s|\widehat\kappa(s)| ,
\end{equation}
where $c_p=1/\sqrt2$ for $p>3$
and $c_3=1$. If $q/N\to\gamma$
at slope $s$ with $q\ge1$, then
\begin{equation}\label{eq:near260}
 \limsup_{N\to\infty}
 \frac{\Delta\big((\Phi_n\oplus\Phi_n)
           \mathcal G_{s,q,\epsilon},
           \overline{\mathcal R}_s\otimes_E B_q\big)}{qpn}
  \le\frac{2|\widehat\kappa(s)|+|\widehat\nu(s)|}
                    {2\sqrt2\,\beta}+\frac{3\gamma}{\beta}
\end{equation}
uniformly in $\theta$ and the
allowed translations.
\end{theorem}

\begin{proof}
\proofstep{The means}
The limiting line sums are
\[
 \begin{aligned}
 L_{s,k}(e)/N
    &=\alpha+\Re(\widehat\kappa(s)
                     \overline\theta\zeta^{-k})+o(1),\\
 L_{s,k}(b)/N
    &=\beta+\Re(\widehat\nu(s)
                     \overline\theta\zeta^{-k})+o(1).
 \end{aligned}
\]
All errors here and below are
uniform in the phase with $p$
fixed. For $w$ in the line indexed
by $k$ the exponent $d_w(s)$ is
the same. Thus
\[
 \frac{\mu_b(s)}N=
 \frac N{pn}\sum_k\left(\frac{L_{s,k}(e)}N-\frac mN\right)
                   \frac{L_{s,k}(b)}N.
\]
In fact
\[
 \frac1p\sum_k
       \Re(v\zeta^{-k})\Re(w\zeta^{-k})
                       =\tfrac12\Re(v\overline w)
\]
since the first two nontrivial
powers of $\zeta$ have zero character
sum. We conclude that
$\mu_b(s)/N=U_s+o(1)$, while
$\mu_{b'}(s)=0$ exactly by the
flat second list. This gives
$\sum_s U_s=0$, also immediate by
character orthogonality and
$\kappa_j\overline{\nu_j}=0$.

\proofstep{The variances}
At $p>3$ an additional multiplication
by the oscillatory part of the
second line leaves the same second
moment as with a flat weight,
because all products of three
real first harmonics average to
zero. Indeed only the exponents
$\pm1,\pm3$ occur. Hence
\[
 \frac{v_b(s)}{N^2},\ \frac{v_{b'}(s)}{N^2}
   \le\frac{|\widehat\kappa(s)|^2}2+o(1)\qquad(p>3).
\]
At $p=3$ the direct bounds
$v_b(s)/N^2,v_{b'}(s)/N^2\le|\widehat\kappa(s)|^2+o(1)$ hold.

\proofstep{Conclusion}
The limit of $C_b/N$ is
\[
 \frac{3}{2\beta}\sum_{j,k}u_{j,k}^2
          =\frac{3p}{2\beta}
                  \sum_j(\beta_j^2+|\nu_j|^2/2)
\]
by the same two-harmonic calculation,
and that of $C_{b'}/N$ is obtained
by setting $\nu_j=0$. This proves
\eqref{eq:osc260} by
Theorem~\ref{thm:twist257}.

To see
\eqref{eq:near260}, for any mean-zero real function $f$
on the finite set of line indices we have
\[
 \mathbb E(-f)^+=\tfrac12\mathbb E|f|
       \le\tfrac12(\mathbb E f^2)^{1/2}.
\]
Thus
$A_s/(pN)\le|\widehat\kappa(s)|/(2\sqrt2)+o(1)$
and $B_s/(pN)\le|\widehat\nu(s)|/(2\sqrt2)+o(1)$.
Use $B'_s=0$ and
Theorem~\ref{thm:thick259}.
\end{proof}

\section{Fourier identities and translated tests}\label{sec:grp59}

\sectionopening{In this section, we apply the estimates of Section~\ref{sec:grp58} to arrays obtained from functions on $\A^{r_0}$ through a pair of lattices, and let the prime grow. Subsection~\ref{sec:poisson262} proves an exact Fourier identity for the sums over a residue direction (Lemma~\ref{lem:poisson262}) and the limits of these sums (Lemma~\ref{lem:sum262}). Subsection~\ref{sec:adv263} combines them with Theorem~\ref{thm:osc260} into a twisted bound uniform in the phases (Theorem~\ref{thm:adv263}). Subsection~\ref{sec:far264} gives a uniform estimate at the slopes used by translated tests (Proposition~\ref{prop:far264}), and Subsection~\ref{sec:conc265} shows that a single space of sections serves for all these tests (Theorem~\ref{thm:conc265} and Corollary~\ref{cor:conc265}). Subsection~\ref{sec:line266} prepares the identification of the line relations \eqref{eq:line259} by congruences in one polynomial variable (Lemmas~\ref{lem:change266} and~\ref{lem:align266}).}

\subsection{The exact Fourier identity for a residue direction}
\label{sec:poisson262}

\sectionopening{In this subsection, we prove the exact Fourier identity \eqref{eq:poisson262}, which identifies the finite Fourier transform of the sums of a test $f$ over the residue classes of the first lattice of a pair with the sums of $\widehat f$ over the slopes of the second (Lemma~\ref{lem:poisson262}). Lemma~\ref{lem:sum262} gives the limits of such sums as the densities grow. The consequences \eqref{eq:local262} and \eqref{eq:far262} at the end are used in Subsections~\ref{sec:adv263} and~\ref{sec:far264}.}

Use the paired matrices of
Proposition~\ref{prop:dual234} or
Lemma~\ref{lem:vary240}, renaming
them $g,h$ and their residue maps
$a,d$. Write $D_g,D_h$ for their
densities, with $D_gD_h=p$.
The dimension of the lattices
will be $r_0$, distinct from the
integer widths in the preceding
sections. Fix a signed permutation
$J$ on the second lattice, with
the identity allowed. Write
\[
 \xi_y=Jhy,\qquad
 \mathcal O_g f(j)=\sum_{a(x)=j} f(gx),
 \qquad
 \mathcal O_h^J F(s)=\sum_{d(y)=s} F(\xi_y)
\]
for rational columns integral at
$p$. Take the character and Fourier
transform
\[
 \chi(z)=\exp(2\pi i\chi_1(\langle z\rangle)),
 \qquad
 \widehat f(v)=\int f(u)\chi(-v^{\mathsf T}u)\,du
\]
with Subsection~\ref{sec:phase235} measures.

A smooth test here is a finite sum
of products of smooth compactly
supported real-place functions
with finite adelic coset indicators.
Its Fourier transform has rapid
decay at infinity and fixed finite
level. We use the same terminology
for complex-valued tests.

\begin{lemma}\label{lem:poisson262}
For fixed smooth $f$ and all
sufficiently large $p$, simultaneously
for $s\in\mathbb F_p$,
\begin{equation}\label{eq:poisson262}
 \frac1{D_g}\sum_j\mathcal O_g f(j)\zeta^{-sj}
           =\mathcal O_h^J(\widehat f\circ J^{\mathsf T})(s),
               \qquad \zeta=\exp(2\pi i/p).
\end{equation}
\end{lemma}

\begin{proof}
\proofstep{The character identity}
In the indicated constructions
there is an integral matrix $B_0$
of determinant $\pm p$ such that
\[
 h_v^{\mathsf T}g_v=B_0^{-1}
                      \quad(v\ne p),\qquad
  y^{\mathsf T}(p B_0^{-1})x\equiv d(y)a(x)\pmod p .
\]
Here $B_0$ is $B$ of
Subsection~\ref{sec:dual234} or $B_c$ of
Subsection~\ref{sec:vary240}, and
$B_0^{\mathsf T}\mathbb Z^{r_0}$
is the kernel of $d$ on integral
columns. At $p$ both matrices
are integral invertible. Thus
for $x,y$ integral at $p$ we have
the exact scalar identity
\[
         \chi((hy)^{\mathsf T}gx)=\zeta^{d(y)a(x)}.
\]
Indeed put $b=y^{\mathsf T}(p B_0^{-1})x$
and subtract the diagonal rational
$(b-[\bar b])/p$. The finite part
then lies in $\widehat{\mathbb Z}$
and the real part is $[\bar b]/p$.

\proofstep{Summation over the first lattice}
Choose an integral $y_s$ with
$d(y_s)=s$. The left side of
\eqref{eq:poisson262} is the
normalized sum of
$f(gx)\chi(-(hy_s)^{\mathsf T}g x)$
over all rational $x$, since the
support forces integrality at $p$
for large $p$. By the coset proof
following \eqref{eq:squarepoisson},
valid in every dimension, it equals
\[
      \sum_{z\in\Q^{r_0}}
               \widehat f(hy_s+g^{-\mathsf T}z).
\]
The two negative signs in the modulated test
and the Fourier transform give the shift
\[
 \mathcal F\big(f(u)\chi(-(hy_s)^{\mathsf T}u)\big)(v)
      =\widehat f(v+hy_s).
\]
The change of variables
by $g$ contributes exactly $D_g$.

\proofstep{The dual sum}
The finite test at $p$ for
$\widehat f$ is the indicator
of integral vectors for large
$p$, term by term. Thus $z$ must
be integral there. Such columns
correspond bijectively to $y$
integral at $p$ with $d(y)=s$
by $y=y_s+B_0^{\mathsf T}z$.
This follows from the integral
kernel identity by clearing
denominators prime to $p$.
Away from $p$ we have
$h B_0^{\mathsf T}=g^{-\mathsf T}$,
and at $p$ the difference applied
to $z$ is integral. Consequently
the summand equals $\widehat f(hy)$.
This proves \eqref{eq:poisson262}
including the signed permutation,
since $J^{\mathsf T}\xi_y=hy$.
\end{proof}

Let $D_g,D_h\to\infty$ with the
shape bounds of the two constructions.
For an array $V$ on the slopes use
the scaled norm
$\|V\|_{1,h}=D_h^{-1}\sum_s|V_s|$.

\begin{lemma}\label{lem:sum262}
Suppose $f$ on $\A^{r_0}$ is
continuous, supported over a
compact set in the finite coordinates,
and bounded in absolute value by
$C_L(1+|u_\infty|)^{-L}$ for every
$L>0$. Then
\begin{equation}\label{eq:sum262}
 \frac1{D_h}\sum_y f(\xi_y)\to\int f,
 \qquad \|\mathcal O_h^J f\|_{1,h}\to\int |f|.
\end{equation}
Moreover for each $\delta>0$ there
is a fixed compact set $K$ such
that the sum of absolute values in
each single slope outside $K$ is
less than $\delta$ for all large
$p$.
\end{lemma}
\begin{proof}
\proofstep{Points per slope}
Use a fixed finite box
$H^{-1}\widehat{\mathbb Z}^{r_0}$
for the support. Lemma~\ref{lem:mesh235}
bounds the number of points in a
unit real cube over that box by
$O(D_h)$. The diameter and separation
bounds used there are uniform in
the allowed shapes. For two points
in the same slope we have
$y-y'=B_0^{\mathsf T}z/H$ for some
integral column $z$. Thus their
real coordinates differ by
$Jg_\infty^{-\mathsf T}z/H$.
For distinct points this has norm
$\gg D_g^{1/r_0}/H$. Hence each
unit cube contains at most one
point per slope for all large
primes.

\proofstep{Tails}
Sum the decay bound on the unit
cubes outside a large box, using
$L>r_0+1$. This makes both the
global tail divided by $D_h$
and the unnormalized tail per
slope arbitrarily small. On a
fixed compact set the slope
projection is eventually injective.
For a compact truncation by a
continuous cutoff the two limits
therefore follow from the mesh
estimate on $f$ and $|f|$.
The tail estimates remove the
cutoff and also give the last
assertion.
\end{proof}

For continuous compactly supported
$\nu$ put
\[
    V_s=\frac1{D_g}\sum_j
             \mathcal O_g\nu(j)\zeta^{-sj},
       \qquad v(\xi)=\widehat\nu(J^{\mathsf T}\xi).
\]
We will need two consequences,
including one away from a fixed
compact set,
\begin{align}
 \sup_{\xi_y\in K}|V_{d(y)}-v(\xi_y)|
                      &\longrightarrow0
       \quad\text{for every compact } K,\label{eq:local262}\\
 \sup_{\{s:\ \xi_y\notin K_\delta\
                 \text{for all } d(y)=s\}} |V_s|
                      &\le\delta\quad
                \text{for all large }p,        \label{eq:far262}
\end{align}
where $K_\delta$ is a suitable
compact set. We use the convention
$\sup\emptyset=0$ in \eqref{eq:local262} and \eqref{eq:far262}.

For
\eqref{eq:local262} use the exact
character identity and apply
Lemma~\ref{lem:mesh235} to
$\nu(u)\chi(-\xi^{\mathsf T}Ju)$
with $\xi$ in a fixed compact
set. This family has common
support and is equicontinuous.

For \eqref{eq:far262} approximate
$\nu$ uniformly by a smooth test
with support in one fixed compact
box. Indeed first partition the
finite box into congruence cosets
on which the oscillation is small,
using a single representative
per coset. Smooth the real slices
by convolution with a nonnegative
smooth function of integral one
supported in a ball of small
radius. Such a function is obtained
by scaling and normalizing
$\exp(-1/(1-|x|^2))$ on the unit
ball, extended by zero. Uniform
continuity bounds the error.

The mesh count on this common
box makes the change in $V_s$
small uniformly in $s$. For the
smooth approximation use
Lemmas~\ref{lem:poisson262}
and~\ref{lem:sum262} on its
transform. In particular this
proof of \eqref{eq:far262} uses
no integrability of $v$.

\subsection{A uniform twisted bound on the paired lattices}
\label{sec:adv263}

\sectionopening{In this subsection, we combine the two orders of limits, in $T_0'$ and in the paired primes. The arrays of Subsection~\ref{sec:osc260} are taken from functions $\psi,\beta,\kappa,\nu$ on $\A^{r_0}$ by \eqref{eq:array263}. Lemma~\ref{lem:adv263} computes the limits of the quantities in Theorem~\ref{thm:osc260}, and Theorem~\ref{thm:adv263} gives the resulting twisted bound for tensor products of the matrices $T_i$, uniformly in the phases.}

On $\A^{r_0}$ take
continuous compactly supported
functions $\psi,\beta,\kappa,\nu$,
where
\[
    \psi\ge|\kappa|,\qquad
    \beta\ge|\nu|,\qquad
    \psi\beta=0,\qquad
    b=\int\beta>0 .
\]
Assume that $\kappa$ is a smooth
test. Set
\[
 \begin{aligned}
     w&=\int(\psi+\beta),&
     f(\xi)&=\widehat\kappa(J^{\mathsf T}\xi),&
     v(\xi)&=\widehat\nu(J^{\mathsf T}\xi),\\
     \mu(\xi)&=\frac{\Re(f(\xi)\overline{v(\xi)})}{2b},&
     b_p&=\frac1{D_g}\sum_x\beta(gx),&
     w_p&=\frac1{D_g}\sum_x(\psi+\beta)(gx).
 \end{aligned}
\]

The sums on the first lattice
can be taken over all rational
columns for large $p$. By the
mesh result $b_p\to b$, $w_p\to w$.
Use the arrays of Subsection~\ref{sec:osc260}
given in order by
\begin{equation}\label{eq:array263}
 (\alpha_j,\beta_j,\kappa_j,\nu_j)
    =\frac{1}{w_pD_g}
                \mathcal O_g(\psi,\beta,\kappa,\nu)(j).
\end{equation}

They satisfy $\alpha_j\beta_j=0$
for all $j$, since the residue map
is injective on the common compact
box for large primes. The scalar
$\beta=\sum_j\beta_j$ of that subsection
equals $b_p/w_p$. We denote the array
of limiting means there by $U^{(p)}$.

\begin{lemma}\label{lem:adv263}
One has $\int\mu=0$ and
\begin{align}
 \big\|w_p U^{(p)}-\mathcal O_h^J\mu\big\|_{1,h}
                                  &\longrightarrow0,\label{eq:mean263}\\
 \frac{w_p}{D_h}\sum_s|\widehat{\kappa_{\rm arr}}(s)|
                                  &\longrightarrow\int|f|,\label{eq:noise263}\\
 \frac{w_p C}{D_h}
                  &\longrightarrow
       \frac3b\int(\beta^2+|\nu|^2/4)
                       \le\frac{15}4\|\beta\|_\infty .
                                                    \label{eq:cost263}
\end{align}
Here $\kappa_{\rm arr}$ is the
third array of \eqref{eq:array263},
and $C$ is from
Theorem~\ref{thm:osc260}.
\end{lemma}
\begin{proof}
\proofstep{The means}
Write $F_s=\mathcal O_h^J f(s)$
and use $V_s$ from
Subsection~\ref{sec:poisson262}.
By \eqref{eq:poisson262} the two
finite transforms are $F_s/w_p$
and $V_s/w_p$ respectively.
Consequently
\[
       w_p U_s^{(p)}=\frac{\Re(F_s\overline{V_s})}{2b_p}.
\]
We have $|V_s|\le b_p$ and
$|v|\le b$. Thus the error in
\eqref{eq:mean263} is bounded by
\[
 \frac1{2D_h}\sum_y |f(\xi_y)|
       \left|V_{d(y)}/b_p-v(\xi_y)/b\right| .
\]
Use \eqref{eq:local262} on a fixed
compact box and the tail bound
of Lemma~\ref{lem:sum262} outside.
Since $\sum_sU_s^{(p)}=0$,
\eqref{eq:sum262} applied to $\mu$
gives $\int\mu=0$. The same lemma
applied to $f$ proves \eqref{eq:noise263}.

\proofstep{The row contribution}
Finally injectivity on the
support and $D_gD_h=p$ give
\[
       \frac{w_p C}{D_h}
       =\frac{3}{b_p D_g}\sum_x
          \big(\beta(gx)^2+|\nu(gx)|^2/4\big),
\]
which proves \eqref{eq:cost263}
by the mesh estimate and
$|\nu|\le\beta$.
\end{proof}

Take an integer $l\ge1$ and a
real continuous test $\sigma$
of integral zero with compact
support, or more generally with
the support and decay bounds
of Lemma~\ref{lem:sum262}. Use
a parameter $T_0'>0$ tending to
infinity at each fixed prime.
The following width conventions
make both normalizations explicit,
\begin{equation}\label{eq:width263}
       N/(T_0'D_g)\to w,\qquad
                 D/N\to0 .
\end{equation}

Here $D$ is the precision exponent
of the ring. In particular $N$
may be chosen by rounding the
prescribed width. The use of
$w_p$ in \eqref{eq:array263} is
needed even with $w$ fixed in
\eqref{eq:width263}. The two
generally differ at fixed $p$.

Fix a nonnegative continuous
compactly supported function
$\varphi_0$ of integral one.
Take
\[
 \sigma^{(p)}=\mathcal O_h^J(\sigma-c_p'\varphi_0),
 \qquad c_p'=\frac{\sum_y\sigma(\xi_y)}
                         {\sum_y\varphi_0(\xi_y)} .
\]
Thus $c_p'\to0$ and the adjustment
is uniformly small per slope by
compact separation. Take a zero-sum integral
vector $\tau$ obtained by rounding
$T_0'D_g\sigma^{(p)}$ within one
per coordinate.

\begin{theorem}\label{thm:adv263}
At each phase $\theta_i$ construct
the matrix $T_i$ of \eqref{eq:cross256}
using \eqref{eq:array263} and
\eqref{eq:round260}. Then for
$S=T_1\otimes\cdots\otimes T_l$,
\begin{align}
 \limsup_{p\to\infty}\limsup_{T_0'\to\infty}
           \sup_{M,\theta_1,\ldots,\theta_l}
                \frac{h_M(S;\tau)}{T_0'p}
 \ \le{}& \frac{3l}{b}\int(\beta^2+|\nu|^2/4)
                  +\frac12\int|l\mu-\sigma| \notag\\
        &\quad+\sqrt{l/2}\int |f|.                \label{eq:limit263}
\end{align}
The outer limit uses the paired
lattices with $D_g,D_h\to\infty$.
In particular if
\[
  l\|\beta\|_\infty\le\eta,\qquad
  \sqrt l\int|f|\le\eta,\qquad
  \int|l\mu-\sigma|\le\eta
\]
with $\eta>0$, the bound is
less than $5\eta$.
\end{theorem}

\begin{proof}
\proofstep{Row contributions and variances}
The proof of Theorem~\ref{thm:twist257}
works with different matrices in
the tensor positions. Add the
individual row contributions and the
individual means, and use the
square root of the sum of the
variances at each slope, since
the diagonal exponents are sampled
independently in the tensor
product. The estimates of
Theorem~\ref{thm:osc260} for each
mean, row contribution and variance are
uniform in the phase and have the
same majorants in all positions.
Thus \eqref{eq:osc260} holds for
$S$ with limiting twist
$\sigma^{(p)}/w$. Multiply by
$w/D_h$ using \eqref{eq:width263}.
The terms from the row contribution and
variance have the asserted limits
as upper bounds by \eqref{eq:cost263}
and \eqref{eq:noise263}, since
$w/w_p\to1$.

\proofstep{The mean error}
For the mean error we have
\[
       \|l w U^{(p)}-\sigma^{(p)}\|_{1,h}
                          \longrightarrow\int |l\mu-\sigma| .
\]
Indeed \eqref{eq:mean263} and
boundedness of $\|U^{(p)}\|_{1,h}$
allow replacement of $w U^{(p)}$
by $\mathcal O_h^J\mu$. The adjustment
of the twist contributes $o(1)$ in this
norm. Apply \eqref{eq:sum262} to
$l\mu-\sigma$. This proves
\eqref{eq:limit263}. The final
constant follows from
$15/4+1/2+1/\sqrt2<5$.
\end{proof}

\subsection{Slopes usable for translated tests}
\label{sec:far264}

\sectionopening{In this subsection, we give the uniform specialization estimate for a translated bump $\varphi$. Its translate by $\xi$ determines the active slopes, at which we impose the orders $q_s$ of \eqref{eq:depth264}. Proposition~\ref{prop:far264} bounds, outside the tube \eqref{eq:tube264}, the left side of \eqref{eq:near260} at these slopes, using Lemmas~\ref{lem:sum262} and~\ref{lem:adv263}.}

Keep the data of
Subsection~\ref{sec:adv263}. Let $\varphi$
be continuous, nonnegative with
compact support in $U$. At
$\xi\in\A^{r_0}$ with $\xi_p$
integral call a slope $s$ active if
\[
       \gamma_s(\xi)=
            \sum_{d(y)=s}\varphi(\xi_y-\xi)>0 .
\]
Here $U$ can be any fixed compact
set containing the support.
For each active slope take
\begin{equation}\label{eq:depth264}
      q_s=\max(1,\lfloor T_0'D_g\gamma_s(\xi)\rfloor).
\end{equation}
The coefficient in this prescription
is $T_0'D_g$, even though the
support test itself uses $h$.

\begin{proposition}\label{prop:far264}
For every $\delta>0$ there is a
fixed compact set $K$ such that
for all sufficiently large primes
and all $\xi$ as above satisfying
\begin{equation}\label{eq:tube264}
         \xi\notin Jg^{-\mathsf T}\Q^{r_0}+K,
\end{equation}
every active slope has
$|F_s|+|V_s|\le\delta$, with
$F_s,V_s$ as in the proof of
Lemma~\ref{lem:adv263}. Moreover,
at each fixed sufficiently large
prime, uniformly in $\xi$, the
phase and the allowed translations,
the upper limit in $T_0'$ of the left
side of \eqref{eq:near260} with
$q=q_s$ is at most
\begin{equation}\label{eq:err264}
       \frac{\delta}{\sqrt2\,b_p}
                   +\frac{3w_p\|\varphi\|_\infty}{w b_p}.
\end{equation}
The threshold for the inner limit
can depend on the prime.
\end{proposition}

\begin{proof}
\proofstep{At most one node per slope}
By Lemma~\ref{lem:sum262} and
\eqref{eq:far262} choose a
compact $K_0$ making both absolute
values at most $\delta/2$ at
slopes with no point $\xi_y$ there.
Suppose $\xi_y-\xi\in U$ at an
active node and $\xi_{y'}\in K_0$
with $d(y)=d(y')$. Then
$y-y'=B_0^{\mathsf T}z$ with $z$
rational integral at $p$.
Consequently
$\xi_y-\xi_{y'}-Jg^{-\mathsf T}z$
is supported only at $p$ and
integral there. Taking
\[
 K=K_0-U+
          \big(\{0\}\times\widehat{\mathbb Z}^{\,r_0}\big)
\]
in \eqref{eq:tube264} excludes
this possibility. For every $\xi$ as above
and every slope $s$,
\[
 \#\{\xi_y\in\xi+U:\ d(y)=s\}\le1 .
\]
Indeed the difference of
two such points would lie in
the fixed compact $U-U$ with
residue zero, forcing the difference
to be zero by compact separation.
Thus $\gamma_s(\xi)\le\|\varphi\|_\infty$.

\proofstep{The bound}
By \eqref{eq:width263} we have
$q_s/N\le \|\varphi\|_\infty/w+o(1)$
uniformly, including when the
largest integer in \eqref{eq:depth264}
is one. In \eqref{eq:near260}
use $\widehat{\kappa_{\rm arr}}(s)=F_s/w_p$,
the analogous identity for $\nu$,
and $\beta_{\rm arr}=b_p/w_p$
for the total weight. This gives
\eqref{eq:err264}, also for varying
$q_s/N$ by taking a convergent
subsequence of these bounded
ratios if necessary.
\end{proof}

\subsection{A single space of sections for all translated tests}
\label{sec:conc265}

\sectionopening{In this subsection, we treat translated tests whose width in \eqref{eq:depth264} is very small relative to the available polynomial degree. Theorem~\ref{thm:conc265} gives a relative comparison even in that case: one space of polynomial solutions, restricted modulo a product $\Gamma$ of powers of translated slopes, misses a fraction of the local graphs bounded by $h_M(S)/M$. Corollary~\ref{cor:conc265} combines this with Theorem~\ref{thm:adv263} and Proposition~\ref{prop:far264}.}

Use $R=E[c,1/G]$ and let
$S\in{\rm GL}_d(R)$ be arbitrary.
Include a twist in $S$ if desired.
For $M\ge0$ write
\[
 \mathcal B_M(S)=\{(u,v)\in(E[c]_{<M}^d)^2:v=Su\},
 \qquad
 b_M=\ell(\mathcal B_M(S))/d=M-h_M(S),
\]
where $h_0(S)=0$. For a monic
product
\begin{equation}\label{eq:gamma265}
 \Gamma=\prod_{s:q_s>0}(c-\omega_s-\epsilon_s)^{q_s},
 \qquad \epsilon_s\in pE,\qquad
                1\le L=\sum_s q_s\le M ,
\end{equation}
write $\mathcal B_M(S)|_\Gamma$
for the simultaneous image of
both coordinates modulo $\Gamma$.
Identify it with a submodule of
the direct sum over the indicated
slopes. Define $\mathcal G(S;\Gamma)$
to be the direct sum of the
integral graphs reduced at each
such slope as in
Subsection~\ref{sec:thick259}, with $T$
replaced by $S$.

\begin{theorem}\label{thm:conc265}
For every integer $M\ge0$ we have $h_{M+1}(S)\ge h_M(S)$, and for every integer $M\ge1$,
\[
 h_{M+1}(S)-h_M(S)\le h_M(S)-h_{M-1}(S).
\]
For every
\eqref{eq:gamma265},
\[
 \mathcal B_M(S)|_\Gamma\ \subseteq\
                     \mathcal G(S;\Gamma),
 \qquad \ell(\mathcal G(S;\Gamma))=dL ,
\]
and the missing fraction satisfies
\begin{equation}\label{eq:conc265}
 1-\frac{\ell(\mathcal B_M(S)|_\Gamma)}{dL}
         =\frac{h_M(S)-h_{M-L}(S)}{L}
                         \le\frac{h_M(S)}{M}.
\end{equation}
In particular the bound is
independent of the nodes, individual
orders and total degree $L$.
\end{theorem}

\begin{proof}
\proofstep{Monotonicity and concavity}
Multiplication by $c$ induces
an injection
\[
     \mathcal B_M/\mathcal B_{M-1}
              \longrightarrow \mathcal B_{M+1}/\mathcal B_M
                              \qquad(M\ge1).
\]
Indeed if both multiplied
coordinates have degree $<M$,
the original coordinates have
degree $<M-1$. Thus the increments
of $b_M$ are nondecreasing. They
cannot exceed one, since projection
to the first factor is injective
and $b_M\le M$ for all $M$.
Since $h_M=M-b_M$, we get
\[
 0\le h_{M+1}-h_M\le h_M-h_{M-1}\qquad(M\ge1).
\]

\proofstep{The inclusion}
The inclusion follows by
viewing a polynomial solution as
an integral solution at each
slope. The local lengths are $d q_s$
by the sandwich argument of
Theorem~\ref{thm:thick259} and the
factors in \eqref{eq:gamma265}
at distinct slopes are comaximal.

\proofstep{The missing fraction}
The kernel of restriction on
$\mathcal B_M$ equals
$\Gamma\mathcal B_{M-L}$. Both
coordinates must be divisible by
$\Gamma$. Division lowers their
degrees by $L$ and preserves their
equation since $\Gamma$ is a
nonzero divisor in $R$.
Conversely every such product
is in the kernel. The image thus
has length $d(b_M-b_{M-L})$, giving
the equality in \eqref{eq:conc265}.
By concavity and $h_0=0$,
\[
 h_{M-L}\ge(1-L/M)h_M,\qquad
 \frac{h_M-h_{M-L}}L\le\frac{h_M}M.
\]
\end{proof}

As one consequence the polynomial
graphs actually exhaust the local
graphs for every fixed $\Gamma$ as
$M$ increases. In fact $h_M(S)$
is bounded independently of $M$,
by clearing a common denominator
$G^a$ and applying
Lemma~\ref{lem:cost257} to the
resulting polynomial matrix and
the inverse scalar. Its increments
are nonnegative multiples of
$1/(d\,\operatorname{length}(E))$ where
$\operatorname{length}(E)$ is the ordinary
composition length of $E$.
Thus $h_M$ is eventually constant.

\begin{corollary}\label{cor:conc265}
In Subsection~\ref{sec:far264} fix one
phase and take $S=T$ without
a twist. Let
\[
 H=\frac3b\int(\beta^2+|\nu|^2/4)
                +\frac12\int|\mu|+\frac1{\sqrt2}\int|f|.
\]
Suppose $0<\int\varphi<w'$ and
$M/(T_0'p)\to w'$ at each prime.
Form $\Gamma_\xi$ using the active
slopes with \eqref{eq:depth264}
and $\epsilon_s=[s]-\omega_s$.
The single space $\mathcal B_M(T)$
works simultaneously for these
products. More precisely, for
every $\delta>0$, outside the
tube in \eqref{eq:tube264}, the
distance from the restricted
space in the coordinates of
Theorem~\ref{thm:thick259} to
\[
           \bigoplus_{s:q_s>0}
                  \overline{\mathcal R}_s\otimes_E B_{q_s}
\]
divided by $d\deg\Gamma_\xi$
has successive upper limits,
first in $T_0'$ and then in the
paired primes, at most
\begin{equation}\label{eq:far265}
               \frac{H}{w'}
                 +\frac{\delta}{\sqrt2\, b}
                 +\frac{3\|\varphi\|_\infty}{b}.
\end{equation}
The bound holds with the supremum
over the allowed $\xi$ taken
before these limits.
\end{corollary}

\begin{proof}
\proofstep{The degree of $\Gamma_\xi$}
The error from rounding all the
$q_s$ is at most $p$, counting
inactive slopes as order zero.
Thus $L/(T_0'p)$ differs from
$D_h^{-1}\sum_y\varphi(\xi_y-\xi)$
by at most $1/T_0'$. Since $\xi_p$
is integral, nonzero terms use
$p$-integral $y$ for large $p$.
The uniform mesh estimate gives
the limit $\int\varphi$ in the
stated order. In particular the
cutoffs in \eqref{eq:gamma265}
hold eventually.

\proofstep{The bound}
By
Theorem~\ref{thm:adv263} at $l=1$
and $\sigma=0$ the successive
upper limit of $h_M(T)/M$ is at
most $H/w'$. Apply
\eqref{eq:conc265} and then
\eqref{eq:err264} in each summand,
averaging the latter estimates
with weights $q_s/L$. Use
$w_p/w\to1$ and $b_p\to b$.
\end{proof}

The restricted space need not
split as a sum over the slopes
at finite $M$. The common larger
space in \eqref{eq:conc265}
does split, which is sufficient
for this estimate.

\subsection{Balanced congruences in one polynomial variable}
\label{sec:line266}

\sectionopening{In this subsection, we prepare the identification of the relations in \eqref{eq:line259}, for which we will change the coordinate on each line and then adjust the orders to exact totals. The coordinate changes must be shared by both ends of a relation, and by the whole list of phases. Lemma~\ref{lem:change266} bounds the effect on a composite relation of changing its modules and of translating the orders, and Lemma~\ref{lem:align266} gives an isomorphism $A_t:L_tP\to P$ that changes any relation in $(L_tP)^2$ by at most $2\Delta(L_tP,P)$.}

Continue to write $N=m+n$,
$n>0$. Let $\mathcal P=E[x]_{<N}$
and for an array $r$ of nonnegative
integer orders on $\mathbb F_p$
put
\[
    V(r)=\{f\in\mathcal P:
              \textstyle\prod_j(x-[j])^{r_j}\mid f\}.
\]
For $X,P,B,B'\subseteq\mathcal P$
write
\begin{equation}\label{eq:relation266}
 \begin{split}
 \mathcal C(X,P,B,B')=\{(u',u)\in P\oplus P:
            \ &\text{there is }y\in X\text{ with}\\
             &u'-y\in B',\quad y-u\in B\}.
 \end{split}
\end{equation}
All distances in this section
use unnormalized length as in
Subsection~\ref{sec:spec258}.

\begin{lemma}\label{lem:change266}
For $X,P,B,B',\widetilde X,\widetilde P,\widetilde B,\widetilde B'\subseteq\mathcal P$,
\[
 \begin{aligned}
 \Delta\big(\mathcal C(X,P,B,B'),\,
        \mathcal C(\widetilde X,\widetilde P,\widetilde B,\widetilde B')\big)
  \le{}&\Delta(X,\widetilde X)+2\Delta(P,\widetilde P)\\
   &+\Delta(B,\widetilde B)+\Delta(B',\widetilde B').
 \end{aligned}
\]
Also, for
$t\in\mathbb F_p$ write
$L_t f(x)=f(x+[t])$ and
$r^t_j=r_{j+t}$. Then
\begin{equation}\label{eq:shift266}
     \Delta(L_t V(r),V(u))
       \le\sum_j|r^t_j-u_j|+(D-1)\#\{j:r_j>0\}.
\end{equation}
\end{lemma}

\begin{proof}
\proofstep{Composite relations}
Intersect the five conditions on
$(u',u,y)$ and project away $y$.
For a fixed linear map $f$ the injection
\[
 \frac{f^{-1}(U)}{f^{-1}(U)\cap f^{-1}(V)}
 \lhook\joinrel\longrightarrow \frac U{U\cap V}
\]
shows that pullback does not increase directed excess.
Intersection has excess at most the
sum of the excesses and projection
cannot increase them. Apply this in
both directions.

\proofstep{Translated orders}
For order changes
alone, increasing one order by one
imposes at most one new coefficient
condition, so the sum of the absolute
changes suffices. The factors of
the translated product use roots
$[j]$ or $[j]-p$. As in the proof
of Lemma~\ref{lem:wrap172}, the
possible remainders at each active
node have length at most $(D-1)/2$.
The two modules at the translated
and the renumbered orders have the
same length by monic division.
Doubling this directed estimate
and adding the order changes gives
\eqref{eq:shift266}.
\end{proof}

Fix now $P=V(a)$ with
$\sum_j a_j=m$, and
$B'=V(b^0)$ with $\sum_j b^0_j=n$.
Suppose the nodes split into two
disjoint sets such that $a$ is
supported in the first and $b^0$
in the second. For any $r,u$ on
the first and second sets with
totals $m,n$, respectively, put
$X=V(r)$, $B=V(u)$. Then
\begin{equation}\label{eq:split266}
      P\oplus B=P\oplus B'
                   =X\oplus B=X\oplus B'=\mathcal P .
\end{equation}

Indeed divisibility by both
products in any one decomposition
implies divisibility by their
monic product of degree $N$ by
comaximality. The intersection
is zero and the two lengths sum
to $N$. Hence \eqref{eq:relation266}
is an automorphism graph on $P$.
One first projects from $P$ to
$X$ along $B'$ and then to $P$
along $B$.

\begin{lemma}\label{lem:align266}
There is an isomorphism
$A_t:L_t P\to P$ identical on
$L_t P\cap P$, depending only
on $P,t$. Applying $A_t$ on
both coordinates of any relation
in $(L_tP)^2$ changes the relation
in $\mathcal P^2$ by at most
$2\Delta(L_tP,P)$.
\end{lemma}
\begin{proof}
Both modules are free of rank $n$
by monic division. Identify each
with $E^n$ and extend the prescribed
isomorphism on the two copies of
the intersection by the diagonal
basis and socle argument in the
proof of Theorem~\ref{thm:jet231}.
In a relation in $(L_tP)^2$ the
requirement that both entries lie
in $P$ lowers the length by at most twice
the directed loss from $L_tP$
to $P$, which equals
$\Delta(L_tP,P)$ by equal lengths.
This restricted relation is fixed.
The whole relation and its image
also have equal length, proving
the asserted bound.
\end{proof}

\section{Identification, tensoring and mean-zero twists}\label{sec:grp60}

\sectionopening{In this section, we compare the reduced graphs of tensor products of the matrices $T_\theta$ of Subsection~\ref{sec:adv263} with graphs of explicit automorphisms of the first lattice, and we choose the order functions so that the twist is an arbitrary smooth test of integral zero. Subsection~\ref{sec:align267} gives, at one active slope, a change of coordinates carrying the reduced graph close to the graph of the balanced automorphism $A_{\theta,\xi}^{\oplus p}$ (Theorem~\ref{thm:align267}), and Subsection~\ref{sec:tensor268} shows that such comparisons pass to tensor products (Corollary~\ref{cor:prod268}). In Subsection~\ref{sec:global269} one change of polynomial basis, independent of the frequency, gives the comparison for all phases and slopes at once (Theorem~\ref{thm:global269}), and Subsection~\ref{sec:sec270} combines it with the defect bounds for the two section spaces (Corollary~\ref{cor:sec270}). Subsection~\ref{sec:sigma271} realizes any smooth mean-zero twist by order functions with disjoint supports (Theorem~\ref{thm:sigma271}), and Subsection~\ref{sec:sparse272} treats tests of positive relative width on a compact set of translations (Proposition~\ref{prop:sparse272}).}

\subsection{A common identification with the first lattice}
\label{sec:align267}

\sectionopening{In this subsection, we balance the arrays \eqref{eq:orders267} to integer orders and compare, at a single active slope and without a polynomial cutoff, the reduced graph $\mathcal G_{s,q_s,\epsilon_s}(T_\theta)$ with the graph of the automorphism $A_{\theta,\xi}^{\oplus p}$ defined by these orders (Theorem~\ref{thm:align267}). The proof uses Lemmas~\ref{lem:phase235}, \ref{lem:change266} and~\ref{lem:align266} and Proposition~\ref{prop:far264}.}

Use the functions of
Subsection~\ref{sec:adv263} and put
\[
 z_\xi(u)=\chi(\xi^{\mathsf T}Ju),\qquad
 \begin{aligned}
  \psi_{\theta,\xi}(u)&=\psi(u)+
         \Re(\kappa(u)\overline{\theta z_\xi(u)}),\\
  \beta_{\theta,\xi}(u)&=\beta(u)+
         \Re(\nu(u)\overline{\theta z_\xi(u)}).
 \end{aligned}
\]
We choose the flat arrays $a_j,b^0_j=b'_{j,k}$
of \eqref{eq:round260} once for all
phases. As in Subsection~\ref{sec:line266}
write $P=V(a)$ and $B'=V(b^0)$.
At a given phase and frequency
define two real arrays
\begin{equation}\label{eq:orders267}
       (R_j,U_j)=
       \frac{N}{w_pD_g}
          \mathcal O_g(\psi_{\theta,\xi},\beta_{\theta,\xi})(j).
\end{equation}
Balance the first to integer orders
$r_j$ of sum $m$ on the columns
of $\psi$, and the second to $u_j$
of sum $n$ on the columns of $\beta$.
Choose them to satisfy
\begin{equation}\label{eq:balance267}
 \sum_j |R_j-r_j|\le\left|\sum_j R_j-m\right|+p,
 \qquad
 \sum_j |U_j-u_j|\le\left|\sum_j U_j-n\right|+p .
\end{equation}

For this, rescale to the desired
sum when the initial sum is positive
and then round. If it is zero,
place the target mass on any
available column. Positive target
mass requires that such a column
exists by the definitions and
$b_p>0$. Use a rule fixed independently
of the active slope and line index.

Let $A_{\theta,\xi}$ denote the
automorphism of $P$ with graph
\[
        \mathcal C(V(r),P,V(u),B')
\]
as in \eqref{eq:split266}. Identify
$P$ with $E^n$ by multiplication
by $\Omega$. Write $A_{\theta,\xi}^{\oplus p}$
for the direct sum over the line
index $k$. We first compare with
a single active slope, without
using a polynomial cutoff.

\begin{theorem}\label{thm:align267}
For every $\varepsilon>0$ there
are a neighborhood $\mathcal U$
of zero and a compact set $K$
such that the following holds.
Take any nonnegative continuous
bump $\varphi$ supported in
$\mathcal U$ with
$\|\varphi\|_\infty$ sufficiently
small in terms of $\varepsilon,b$.
Use the prime and width limits
of Subsection~\ref{sec:adv263} and
\eqref{eq:depth264}, and assume
\[
      \xi_p\text{ integral},\qquad
      \xi\notin Jg^{-\mathsf T}\Q^{r_0}+K .
\]
For each active slope and all
sufficiently large parameters in
the indicated order there exists
a single $B_{q_s}$-linear change
of coordinates $C_{s,\xi}$ on
$B_{q_s}^{d}$, $d=pn$, such that
\begin{equation}\label{eq:align267}
 \frac{1}{q_s d}
 \Delta\left((C_{s,\xi}\oplus C_{s,\xi})
        \mathcal G_{s,q_s,\epsilon_s}(T_\theta),
        {\rm graph}(A_{\theta,\xi}^{\oplus p})
                     \otimes_E B_{q_s}\right)
                          \le\varepsilon
\end{equation}
simultaneously for every phase.
Here $\epsilon_s=[s]-\omega_s$
is permitted, and the compact
set may be chosen for all such
bumps. The changes act on the two
coordinates in the same way.
\end{theorem}

\begin{proof}
\proofstep{The estimate \eqref{eq:alignorder267}}
Choose a small number $\lambda>0$.
We first prove the following estimate,
where $t_k\in\mathbb F_p$ may
depend on $\xi,k$ but is independent
of $s,\theta$. Use the four arrays
of the $k$th line in
\eqref{eq:line259}, writing for
example $e^s_k(j)=e_{j,k+sj}$.
With the superscript $t$ denoting
the renumbering of \eqref{eq:shift266},
we can arrange
\begin{align}
 &\sum_j\left(
 |(e^s_k)^{t_k}_j-R_j|+
 |(b^s_k)^{t_k}_j-U_j|+
 |a^{t_k}_j-a_j|+
 |(b^0)^{t_k}_j-b^0_j|\right)\notag\\
 &\hspace{45mm}\le\lambda N+O_p(1).
                                              \label{eq:alignorder267}
\end{align}
All bounds are uniform in $k,s,\theta$
at the allowed frequencies.

\proofstep{Proof of \eqref{eq:alignorder267}}
To prove this, let $\mathcal W$
be a small neighborhood of zero
in the ambient space of the first lattice
and fix a compact box
containing the supports of the
four functions and their translates
by $\mathcal W$ in either direction.
It can be chosen before shrinking
$\mathcal W$. By Lemma~\ref{lem:phase235},
applied at frequency $J^{\mathsf T}\xi$,
we can choose rational columns $x_k$
with
\[
         g x_k\in\mathcal W,\qquad
             |\zeta^k z_\xi(gx_k)-1|\le\delta
\]
for any fixed small $\delta>0$,
by enlarging the tube. Here use
a representative of the desired
phase in $\mathbb T$ and continuity
of the character. These columns
are integral at $p$ for large $p$.
Put $t_k=a(x_k)$ with $a(x)$
the residue map on columns.

At an active slope choose $y$
with $\xi_y-\xi\in\mathcal U$
and $d(y)=s$. For $j=a(x)$ the
exact character identity gives
\begin{equation}\label{eq:phase267}
     \zeta^{k+s(j+t_k)}
           =\zeta^k z_{\xi_y}(gx_k) z_{\xi_y}(gx).
\end{equation}
Uniformly on the fixed compact
box the right side is within
$3\delta$ of $z_\xi(gx)$ if
$\mathcal U$ is sufficiently
small. This follows by continuity
of the character on the pairing
of a compact set and a small
neighborhood of zero, also for
$gx_k$.

The first array on the
left of \eqref{eq:alignorder267},
before rounding and with index
$j$, uses $\psi,\kappa$ at
$g(x+x_k)$ with precisely the
phase in \eqref{eq:phase267}.
This follows by replacing each
column in the sum for $j+t_k$
by $x+x_k$. The same
description holds for the second
array and for both flat arrays
without the phase. Each function
has uniformly small change when
$\mathcal W$ is small. Only
$O(D_g)$ points enter, by
Lemma~\ref{lem:mesh235}. Multiplying
by $N/(w_pD_g)$ and using $w_p\to w>0$
gives \eqref{eq:alignorder267}
by first choosing the neighborhoods
and $\delta$ sufficiently small
in terms of $\lambda$. Rounding
contributes $O_p(1)$ at this step.

\proofstep{Balancing}
Enlarge $K$ by the compact
exception in Proposition~\ref{prop:far264},
using a fixed compact neighborhood
containing $\mathcal U$. We can
ensure $|F_s|+|V_s|\le\delta$ on
every active slope. The line sum
calculation of Subsection~\ref{sec:osc260}
gives
\[
 \left|\sum_j(e^s_k)^{t_k}_j-m\right|
  +\left|\sum_j(b^s_k)^{t_k}_j-n\right|
            \le N\delta/w_p+O_p(1).
\]
It follows from \eqref{eq:balance267}
that replacing $R,U$ by $r,u$
in \eqref{eq:alignorder267} changes
the upper bound there to
$(2\lambda+\delta/w_p)N+O_p(1)$.

\proofstep{The coordinate change on one line}
For the $k$th component in
\eqref{eq:line259} identify
$v',v$ with $\Omega v',\Omega v$
in $P$. Its relation is then
\eqref{eq:relation266} for the four
corresponding line orders. Apply
$L_{t_k}$ to every variable and
then $A_{t_k}$ of
Lemma~\ref{lem:align266} to the
two entries of the projected
relation. Return to the $n$
coordinates by dividing by
$\Omega$. This is one and the same
invertible change on both entries,
independent of the phase. In the
ambient $\mathcal P^2$ the distance
from the desired graph in $P^2$
is bounded by
\[
        4(2\lambda+\delta/w_p)N+O_p(1+D)
\]
by Lemmas~\ref{lem:change266}
and \ref{lem:align266}.

Indeed
the flat order $a$ is charged
twice for the relation and twice
more for the alignment. The other
three orders are each charged once.
Since the final modules lie in
$P^2$, their distance there is
the same.

\proofstep{Conclusion}
Now compose the map $\Phi_n$ of
Theorem~\ref{thm:thick259} with
these $p$ coordinate changes
extended to $B_{q_s}$, obtaining
$C_{s,\xi}$. Extension multiplies
lengths by $q_s$ since the larger
ring is free of that rank over $E$.
Divide the sum by $q_s pn$.
The upper limit of the last
comparison at a fixed prime is
at most $4(2\lambda+\delta/w_p)w_p/b_p$
since $n/N\to b_p/w_p$ and
$D/N\to0$. Add \eqref{eq:err264}.

Here $\lambda,\delta$ and the
supremum of the bump may all
be chosen small enough to make
the sum strictly below
$\varepsilon$ for all large
primes. The successive choices
of compact exceptions are finite
unions and do not depend on the
phase or active slope. This
proves \eqref{eq:align267}.
\end{proof}

\subsection{Tensoring a comparison at one slope}
\label{sec:tensor268}

\sectionopening{In this subsection, we bound the relative codimension of the image of a tensor product of submodules $X_i\subseteq B_q^{d_i}$ (Lemma~\ref{lem:prod268}) and deduce that the normalized distance of reduced graphs from graphs of automorphisms is subadditive under tensor products, up to the factor $l^2$ (Corollary~\ref{cor:prod268}). The corollary is used in Subsection~\ref{sec:global269}.}

All tensor products in this section
use the same local parameter. In
particular the truncation ring
$B_q=E[\vartheta]/\vartheta^q$
is generally not a chain ring.
Even if a submodule has large
length it need not contain a free
summand of comparably large rank.
We give the estimate needed here
without that assertion.

\begin{lemma}\label{lem:prod268}
For $1\le i\le l$ let
$X_i\subseteq B_q^{d_i}$ have
relative codimension
$\delta_i=1-\ell(X_i)/(q d_i)$,
where $d_i\ge1$. Put $d_*=\prod_i d_i$.
The image $X$ of $\bigotimes_{B_q} X_i$
in $B_q^{d_*}$ satisfies
\begin{equation}\label{eq:prod268}
        1-\ell(X)/(q d_*)\le l^2\sum_i\delta_i.
\end{equation}
\end{lemma}
\begin{proof}
\proofstep{Leading positions}
Write $\pi$ for a uniformizer and
$e$ for the ordinary length of $E$.
A leading position in a vector over
$B_q$ is specified by a triple
$(a,b,j)$, first the least power
$a<q$ of $\vartheta$ present, then
the least $\pi$-valuation $b<e$ among
the coefficients there, and finally
the first coordinate $j$ attaining
it. A submodule $Y$ has $e\ell(Y)$
distinct leading positions among
its nonzero vectors. Indeed the
filtration by vanishing at successive
positions has each quotient a
subspace of one residue-field copy.
A quotient has dimension one precisely
when the corresponding position
occurs.

\proofstep{Tensor products of leading vectors}
For a target position
$(a,b,(j_i)_i)$ suppose that
\[
       (\lfloor a/l\rfloor,\lfloor b/l\rfloor,j_i)
\]
occurs in $X_i$ for every $i$.
Take the tensor of corresponding
vectors, with the ordinary
lexicographic order on coordinate
tuples. Its first two leading
indices are the sums of the first
two indices, since those sums
are strictly below $q,e$ and
the product of the leading unit
coefficients is a unit. Its first
coordinate tuple at those indices
is $(j_i)_i$. Multiplying by
\[
 \vartheta^{a-l\lfloor a/l\rfloor}
 \pi^{b-l\lfloor b/l\rfloor}
\]
gives the desired position. Each missing position
in $X_i$ can exclude at most
$l^2 d_*/d_i$ target positions,
by the two floor functions.
Counting their union gives
\[
 eqd_* - e\ell(X)
 \le\sum_i(eqd_i-e\ell(X_i))\,l^2d_*/d_i
 =eqd_*l^2\sum_i\delta_i.
\]
Division by $eqd_*$ proves \eqref{eq:prod268}.
\end{proof}

Let $S_i$ be invertible $d_i$-rowed
matrices over $K=E[[t]][1/t]$
as in Subsection~\ref{sec:spec258}. Use
$\mathcal G_i$ for the reductions
of their integral graphs modulo
$\vartheta^q$ and use $\mathcal G_*$
for the analogous reduction of the
graph of $\bigotimes_K S_i$.

\begin{corollary}\label{cor:prod268}
For $A_i\in{\rm GL}_{d_i}(B_q)$,
\begin{equation}\label{eq:graph268}
 \frac{\Delta\big(\mathcal G_*,
              {\rm graph}(\bigotimes_{B_q} A_i)\big)}
                   {q d_*}
      \le l^2\sum_i
           \frac{\Delta(\mathcal G_i,{\rm graph}(A_i))}{q d_i}.
\end{equation}
\end{corollary}

\begin{proof}
Take $X_i=\{x:(x,A_i x)\in\mathcal G_i\}$.
The two graphs have length $q d_i$,
so the individual normalized distances
are $2\delta_i$. For each such pair
lift to an integral pair on the
actual graph of $S_i$. Tensoring
the first and second entries separately gives
an integral pair on the graph of $\bigotimes_K S_i$.
Consequently the image $X$ of
Lemma~\ref{lem:prod268} maps by
the tensor of the $A_i$ to pairs
in $\mathcal G_*$. Now both graphs
on the left have length $q d_*$.
Apply \eqref{eq:prod268}.
\end{proof}

We have only used an inclusion of
tensor images in the reduced graph.
Equality of the two constructions
is unnecessary.

\subsection{Retaining the phases in a common polynomial basis}
\label{sec:global269}

\sectionopening{In this subsection, we construct one change of polynomial basis $C$, independent of the translated test, whose reductions are the maps $\Phi_n$ at every slope and thickness, and we bound the change \eqref{eq:gauge269} of the defect under conjugation by its tensor powers (Lemma~\ref{lem:global269}). The conjugated tensor product $\widetilde S$ then has reduced graphs close to the graph of the direct sum $A^*_\xi$ over the rotated phases of the automorphisms of Subsection~\ref{sec:align267}, uniformly in the phases, the frequency and the test product (Theorem~\ref{thm:global269}).}

There is a useful simplification
when a direct sum of rotated phases
is admissible. Keep the index $k$
of each line as the phase index.
One can then make a single change
of polynomial basis, independent
of the translated test, with
an arbitrarily small normalized
change of the defect. This assertion will
use thin evaluations. The width
of the ambient sections stays
proportional to $T_0'p$.

\begin{lemma}\label{lem:global269}
Fix $Q\ge1$ and put $H=D+Q-1$.
There exists $C\in{\rm GL}_{pn}(E[c])$
such that its entries have degree
at most $p(H-1)$ and its reduction
at every slope and every thickness
$q\le Q$, including all the
translations of Subsection~\ref{sec:thick259},
is $\Phi_n$ of that subsection.
For $C_l=C^{\otimes l}$,
$S\in{\rm GL}_{(pn)^l}(R)$, every
$M\ge1$ and every integral twist
$\tau$ one has
\begin{equation}\label{eq:gauge269}
 \big|h_M(C_l S C_l^{-1};\tau)-h_M(S;\tau)\big|
                        \le 2lp(H-1).
\end{equation}
\end{lemma}
\begin{proof}
\proofstep{The series $\rho_k$ and the matrix $C$}
For each $k$ there is a series
$\rho_k(y)\in E[[y]]$ with constant
term $\omega_k$ and
$\rho_k-\rho_k^p=y$.
Indeed at every positive order
the new coefficient occurs with
unit multiplier $1-p\omega_k^{p-1}$.
In the basis $z^a x^b$, $a<p$,
$b<n$, define the $k$th component
of its image under $C$ to be
\[
        \sum_{\substack{0\le i<H\\i+b<n}}
         \big([y^i]\rho_k(y)^a\big) G^i x^{i+b}.
\]

\proofstep{Properties of $C$}
In increasing $x$-degree this
matrix is block triangular with
the same constant Vandermonde
matrix $(\omega_k^a)_{k,a}$ on
the diagonal. Thus
\[
 \det C=\left(\det(\omega_k^a)_{k,a}\right)^n\in E^\times,
 \qquad \deg_c C\le p(H-1).
\]
Modulo a
thickened slope $G^H=0$. There
$\rho_k(Gx)=\zeta_k(x)$ by the
equation and uniqueness, so the
matrix becomes $\Phi_n$ exactly.
By Lemma~\ref{lem:cost257} the
matrix and its inverse have
defect at most $p(H-1)$ each.
Tensoring, composing and repeating
with the inverse conjugation
proves \eqref{eq:gauge269}.
\end{proof}

Use $T_\theta$ of
Subsection~\ref{sec:adv263}, with the flat
arrays fixed as in Subsection~\ref{sec:align267}.
Define
\[
    \widetilde T_\theta=C T_\theta C^{-1},
       \qquad
    A^*_{\theta,\xi}=\bigoplus_{k\in\mathbb F_p}
                         A_{\theta\zeta^k,\xi}.
\]
The summands on the right are the
balanced automorphisms on the first
lattice in the fixed coordinates
$P=\Omega E[x]_{<n}$. Here the
balance rule of \eqref{eq:balance267}
is applied to each rotated phase.
In particular the direct sum uses
the same indexing for every $\xi$.
Since $p>2$,
\[
 \frac1p\sum_{k\in\mathbb F_p}\theta\zeta^k
   =\frac1p\sum_{k\in\mathbb F_p}(\theta\zeta^k)^2=0 .
\]

\begin{theorem}\label{thm:global269}
Use \eqref{eq:width263} and choose
$Q=Q(T_0',p)$ with $Q\ge1$,
$Q/T_0'\to0$ for each fixed
prime. Let $l$ be fixed and write
\[
       \widetilde S=\bigotimes_{i=1}^l
                         \widetilde T_{\theta_i},\qquad
       A^*_\xi=\bigotimes_{i=1}^l A^*_{\theta_i,\xi}.
\]
The estimate \eqref{eq:limit263}
holds with $\widetilde S$ in
place of $S$. For each
$\varepsilon>0$ there are a
neighborhood $\mathcal U$ of
zero and a compact $K$ such that
the following simultaneous
comparison holds. Take any
$\xi$ integral at $p$ satisfying
\eqref{eq:tube264} with this $K$.
Use any product \eqref{eq:gamma265}
with $q_s\le Q$ for which every
active $s$ has some $y$ with
$d(y)=s$, $\xi_y-\xi\in\mathcal U$.
Then with $d_*=d^l$,
\begin{equation}\label{eq:global269}
 \frac{\Delta\big(\mathcal G(\widetilde S;\Gamma),
       {\rm graph}(A^*_\xi)\otimes_E(E[c]/\Gamma)\big)}
                      {d_* L}\le\varepsilon .
\end{equation}
This holds for all sufficiently
large primes, and at each such
prime for all sufficiently large
$T_0'$, uniformly in the phases,
$\xi$ and $\Gamma$. Both modules
in \eqref{eq:global269} are in
the original polynomial quotient
coordinates. In particular no
further frequency-dependent
change of basis occurs.
\end{theorem}

\begin{proof}
\proofstep{Phases at the active slopes}
The change of the defect divided
by $T_0'p$ tends to zero at fixed
$p$ by \eqref{eq:gauge269} and
$(D+Q)/T_0'\to0$. At any of the
slopes in the statement, choose
$y$ as indicated. Uniformly on the
fixed compact support on the first
lattice,
\[
  \left|\zeta^{k+s a(x)}-
          \zeta^k z_\xi(gx)\right|
    =|z_{\xi_y}(gx)-z_\xi(gx)|\le\delta
\]
when $\mathcal U$ is small enough.
Here $\delta>0$ is arbitrary.
The equality uses the exact character
identity in Subsection~\ref{sec:poisson262}.
The same exclusion of a compact
set as in the proof of
Proposition~\ref{prop:far264}
ensures $|F_s|+|V_s|\le\delta$,
using just the existence of $y$.

\proofstep{Comparison on one line}
For one phase $\theta$ compare
the line arrays with \eqref{eq:orders267}
at phase $\theta\zeta^k$. Before
balancing, their total absolute
error for $e,b$ is at most
\[
 \frac{N\delta}{w_pD_g}
              \sum_x(|\kappa(gx)|+|\nu(gx)|)+O_p(1)
                    \le N\delta+O_p(1).
\]
The flat arrays agree exactly.
The total discrepancies of the
two line sums from $m,n$ are
at most $N\delta/w_p+O_p(1)$
by the same calculation as in
Subsection~\ref{sec:align267}. Hence
\eqref{eq:balance267} gives combined
error at most
$N(2\delta+\delta/w_p)+O_p(1)$
after balancing. By
Lemma~\ref{lem:change266} this is
also a bound on the distance
between the two projected relations
on that line. No translation in
$x$ was used.

\proofstep{The tensor comparison}
The normalized error for a single
graph is therefore bounded in
the inner upper limit by
\[
       (2\delta+\delta/w_p)w_p/b_p
                  +\frac{2|F_s|+|V_s|}{2\sqrt2\,b_p}.
\]
Indeed \eqref{eq:near260} applies
with $\gamma=0$, and $C$ is
integral invertible at the slope,
so the two copies of $\Phi_n$
act exactly on the reduced graph
under conjugation. The displayed
bound is uniform for $q_s\le Q$,
by \eqref{eq:thick259}. Choose
$\delta$ sufficiently small that
the bound is strictly less than
$\varepsilon/l^3$ for large $p$.

Now \eqref{eq:graph268} gives
the tensor comparison on each
summand. For submodules $U_i,V_i$ of the summands $W_i$ of a
finite direct sum $\bigoplus_iW_i$,
\[
 \Delta\Big(\bigoplus_iU_i,\bigoplus_iV_i\Big)=\sum_i\Delta(U_i,V_i).
\]
Apply the Chinese remainder theorem. The
weighted error is less than
\[
 \sum_{s:q_s>0}\frac{q_s}{L}\,l^2
            \sum_{i=1}^l\frac{\varepsilon}{l^3}
   =\varepsilon.
\]
Since $A^*_\xi$ acts on the coordinate
factor only, it commutes with the
Chinese remainder identification.
This proves \eqref{eq:global269}.
\end{proof}

\subsection{Divisor and value comparisons for the same matrix}
\label{sec:sec270}

\sectionopening{In this subsection, we compare the restrictions of the two section spaces $\mathcal B_M(\widetilde S)$ and $\mathcal B_M(D(-\tau)\widetilde S)$ with the graph of $A^*_\xi$, by combining Theorem~\ref{thm:global269} with \eqref{eq:conc265} and \eqref{eq:limit263} (Corollary~\ref{cor:sec270}). The two bounds differ only through the twist $\sigma$ in $H_l(\sigma)$.}

We make the relation between the
two estimates explicit. Keep
$\widetilde S$ of
Theorem~\ref{thm:global269}
and the integer vector $\tau$
of Subsection~\ref{sec:adv263}. Write
\[
  H_l(\sigma)=\frac{3l}b\int(\beta^2+|\nu|^2/4)
                +\frac12\int|l\mu-\sigma|
                +\sqrt{l/2}\int|f|.
\]
Assume $\sigma$ has compact
support. Round the twist so
that a zero coordinate remains
zero, by rounding fractional
coordinates only. Consider either
of the two fixed section spaces
\[
 \mathcal B_M(\widetilde S),
                  \qquad
 \mathcal B_M(D(-\tau)\widetilde S).
\]
They can be used before choosing
the frequency, with different
error bounds.

\begin{corollary}\label{cor:sec270}
Take $M/(T_0'p)\to w'>0$.
Use the same range of $\xi,\Gamma$
as in Theorem~\ref{thm:global269},
enlarging its compact exception
if necessary. For either space
restrict both coordinates modulo
$\Gamma$. For the second space
only, multiply the second coordinate
of the result by the image of
$D(\tau)$ in $(E[c]/\Gamma)^\times$.
The distances of these results
from
$\operatorname{graph}(A^*_\xi)\otimes_E(E[c]/\Gamma)$,
divided by $d_*L$, have successive
upper limits at most
\[
        \varepsilon+H_l(0)/w',\qquad
        \varepsilon+H_l(\sigma)/w'
\]
respectively, uniformly for all
the indicated tests and phases.
\end{corollary}

\begin{proof}
The support of the twist uses
only slopes with some point $\xi_y$
in the fixed compact union of the
supports of $\sigma,\varphi_0$.
By the tube argument of
Subsection~\ref{sec:far264} we may exclude
such slopes from the active ones.
Here take $\mathcal U$ relatively
compact as in the proof of
Theorem~\ref{thm:global269}.
Thus every factor in $D(\tau)$
having nonzero exponent is a unit
at the active slopes, including
after translation. In particular
the local integral graph of
$D(-\tau)\widetilde S$ is carried
to that of $\widetilde S$ by
the specified multiplication.
It preserves the distance between
the corresponding restrictions.
Apply \eqref{eq:conc265} to the
two spaces and then
\eqref{eq:global269}, using
\eqref{eq:limit263} with the two
twists and \eqref{eq:gauge269}.
This proves the bounds.
\end{proof}

For instance one may take
$Q=\lceil\sqrt{D T_0'}\rceil$
in Theorem~\ref{thm:global269}.
Then $D/Q\to0$, while the total
degree of the test product is at
most $pQ=o(M)$ at each fixed prime.
The relative estimates above
remain valid even at this scale.

In the second comparison the
scalar multiplying the second coordinate
remains explicit. A small twisted loss
alone does not bound the untwisted loss.

\subsection{Disjoint order functions realizing any smooth mean-zero twist}
\label{sec:sigma271}

\sectionopening{In this subsection, we supply the three small quantities in Theorem~\ref{thm:adv263} for an arbitrary real smooth test $\sigma$ of integral zero. Lemma~\ref{lem:sigma271} gives smooth tests $K,L$ with disjoint supports such that $\widehat K$ and $\widehat K\,\overline{\widehat L}$ are close to $\sigma\circ J$, and Theorem~\ref{thm:sigma271} builds from them order functions satisfying \eqref{eq:small271}.}

This construction concerns the
mean and the defect of the polynomial
sections. We will specify separately
what it gives about the values.

\begin{lemma}\label{lem:sigma271}
Let $\sigma$ be as above and
$\delta>0$. There are smooth tests
$K,L$ with disjoint closed supports,
$L\ge0$, $\int L=1$, such that
\begin{equation}\label{eq:pair271}
    \|\widehat K-\sigma\circ J\|_1<\delta,\qquad
    \|\widehat K\,\overline{\widehat L}
                           -\sigma\circ J\|_1<\delta .
\end{equation}
In addition $K$ can be taken
zero throughout a neighborhood
of the support of $L$.
\end{lemma}
\begin{proof}
\proofstep{The function $\phi$}
Put $S=\sigma\circ J$ and
$\phi=\mathcal F^{-1}S$ with the
sign convention of
Subsection~\ref{sec:poisson262}. By the
Fourier calculation following
\eqref{eq:squarepoisson}, $\phi$
has fixed finite level and rapidly
decreasing smooth real slices,
including all derivatives.
We have $\phi(0)=\int S=0$.

\proofstep{A cutoff near zero}
Take a compact open subgroup $H$
of the finite coordinates on which
$\phi(u_\infty,u_f)=\phi(u_\infty,0)$.
Fix a smooth cutoff $\lambda$
equal to one on the real unit
ball and vanishing outside the
ball of radius two. It can be
obtained by convolving the
indicator of a slightly larger
ball with a smooth bump of small
radius. We claim
\[
 \left\|\mathcal F\left[
     \lambda(u_\infty/a)\mathbf1_H(u_f)\phi(u)\right]\right\|_1
                       =O_\phi(a)
                    \qquad (0<a<1).
\]

The Fourier transform of $\mathbf1_H$
has integral norm one by the
coset calculation. Real dilation
does not change the integral norm
of a Fourier transform. Thus the
remaining estimate concerns
$\lambda(v)\phi(av,0)$ on a fixed
ball. It and every derivative of
any fixed order are $O_\phi(a)$ by
$\phi(0)=0$, the mean-value theorem
and differentiation of the
second factor.

For clarity the
real Fourier integral norm of a
smooth rapidly decreasing $g$ is
bounded by
\[
 C_{r_0}\Big(\|g\|_1+
                    \sum_j\|\partial_j^{r_0+1}g\|_1\Big).
\]
Indeed on the unit ball use $\|g\|_1$.
Outside it integrate by parts
$r_0+1$ times in a coordinate
of maximal frequency and integrate
the resulting bound. This proves
the claim.

\proofstep{The tests $K$ and $L$}
Let $R>2$ be large and put
\[
 K(u)=\lambda(u_\infty/R)\phi(u)-
              \lambda(u_\infty/a)\mathbf1_H(u_f)\phi(u).
\]
The transform of the first term
converges to $S$ in integral
norm as $R\to\infty$. Apply the
same integration by parts estimate
to each real slice of the removed
tail, using rapid decay and the
finite coset decomposition. Hence
$R$ large and $a$ small give
$\|\widehat K-S\|_1<\delta/2$.

This $K$ vanishes on the product
of the open real ball of radius
$a$ and $H$. Choose $L$ nonnegative
of mass one with compact support
inside this set and sufficiently
near zero that
\[
       \int |S|\,|1-\overline{\widehat L}|<\delta/2 .
\]
This is possible because the
characters in the compact support
of $S$ are uniformly close to one
on a sufficiently small neighborhood
of zero. A product of a normalized
real bump and a normalized compact
open indicator suffices. Since
$|\widehat L|\le1$,
\[
 \|\widehat K\,\overline{\widehat L}-S\|_1
 \le\|\widehat K-S\|_1+\int |S|\,|1-\overline{\widehat L}|
 <\delta,
\]
proving \eqref{eq:pair271}.
\end{proof}

\begin{theorem}\label{thm:sigma271}
For every smooth real test
$\sigma$ of integral zero, every
$w>0$ and $\eta>0$, the order functions
of Subsection~\ref{sec:adv263} can be
chosen smooth of total width $w$
with
\begin{equation}\label{eq:small271}
  l\|\beta\|_\infty\le\eta,\qquad
  \sqrt l\int |f|\le\eta,\qquad
  \int|l\mu-\sigma|<\eta .
\end{equation}
This is possible for all sufficiently
large integers $l$ and then for
every sufficiently small positive
$b=\int\beta$. Consequently one
may impose \eqref{eq:global269}
and a twisted defect of
successive upper limit $<5\eta$
in \eqref{eq:limit263} on the same
matrices. For the untwisted defect
one has $H_l(0)<5\eta+\|\sigma\|_1/2$.
\end{theorem}
\begin{proof}
\proofstep{Construction}
Take $K,L$ from
Lemma~\ref{lem:sigma271} at
$\delta=\eta$. Let $P$ be a
nonnegative smooth test of positive
integral, disjoint in support from
$L$, with $P\ge |K|$. For example
cover the compact support of $K$
by finitely many smaller boxes
whose enlargements miss the
support of $L$. Sum real bump
functions times finite coset
indicators supported in the
enlargements, each at least
$\|K\|_\infty$ on its smaller box.
If $K=0$ take a nonzero bump
away from $L$. Set
\[
 \kappa=\frac2l K,\qquad
 \nu=\beta=bL,\qquad
 \psi=\frac{w-b}{\int P}P .
\]

\proofstep{Choice of $l$ and $b$}
Choose $l$ with
$4\int P/l\le w$ and
$2\|\widehat K\|_1/\sqrt l\le\eta$.
For $0<b<w/2$ we have
\[
 \psi=\frac{w-b}{\int P}P\ge\frac{2P}l\ge|\kappa|,
 \qquad \sqrt l\,\|\widehat\kappa\|_1
      =2\|\widehat K\|_1/\sqrt l\le\eta,
\]
giving the middle inequality of \eqref{eq:small271}.
Further require $lb\|L\|_\infty\le\eta$.
The last inequality follows from
\[
        l\mu(\xi)=\Re\big(
             \widehat K(J^{\mathsf T}\xi)
             \overline{\widehat L(J^{\mathsf T}\xi)}\big)
\]
and \eqref{eq:pair271} since
$J$ preserves the measure.
The remaining estimates follow
from Theorems~\ref{thm:adv263}
and \ref{thm:global269} and the
triangle inequality.
\end{proof}

In particular this works for the
difference of a smooth test and
any translate of it. All choices of
the order functions precede the selection
of the paired primes. The allowed
error in the graph comparison can
be made small after choosing $l,b$
by increasing the compact exception
and reducing the active neighborhood.

The assertion concerns the specified
graphs over the truncated rings.
It does not give a bound for the
absolute height of a number-field
graph with those reductions.

\subsection{Tests of positive relative width on a compact set}
\label{sec:sparse272}

\sectionopening{In this subsection, we treat tests of positive relative width. A fixed nonzero bump in \eqref{eq:depth264} can give orders of size $T_0'D_g$, beyond the hypothesis $Q=o(T_0')$ of Theorem~\ref{thm:global269}. For a prescribed compact family of translations there is a different degree bound: Lemma~\ref{lem:sparse272} gives one matrix $C_*$ for finitely many slopes, and Proposition~\ref{prop:sparse272} uses it in \eqref{eq:global269} for all translations in a compact set $\mathcal D$.}

\begin{lemma}\label{lem:sparse272}
For any finite list of slopes
with respective upper orders
$Q_s\ge1$, let
\[
          P_*=\prod_s(c-\omega_s)^{D-1+Q_s}.
\]
There is a single matrix
$C_*\in{\rm GL}_{pn}(E[c])$ with
entry degrees $<\deg P_*$ giving
$\Phi_n$ at all those slopes, at
every thickness $q_s\le Q_s$
and every allowed translation.
For an empty list take the
constant Vandermonde matrix on
each $x$-degree and omit the
strict degree bound.
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:global269} take
$Q=\max_s Q_s$ for the nonempty
case. Reduce each entry by monic
division modulo $P_*$. The block
triangular form and constant
diagonal blocks are unchanged.
At the indicated translated
slope $c-\omega_s$ belongs to
$(p,\vartheta)$, so $P_*$ is zero
there. This proves the claim.
\end{proof}

\begin{proposition}\label{prop:sparse272}
Fix the order functions, $l$ and
$\varepsilon>0$. There are a
compact exception $K$ and a
compact neighborhood $\mathcal U$
of zero as in
Theorem~\ref{thm:global269}.
Given any compact set $\mathcal D$
of translations, there is
$\lambda>0$ such that a single
matrix $C_*$ at each $p,T_0'$
works in
\eqref{eq:global269} for all
$\xi\in\mathcal D$ satisfying
\eqref{eq:tube264}, with any
nonnegative continuous bump
supported in $\mathcal U$
of supremum at most $\lambda$,
and orders \eqref{eq:depth264}.
The tensor bound \eqref{eq:limit263}
for this conjugation holds with
an additional $\varepsilon$ on the
right. For each fixed nonzero
bump the test degree divided by
$T_0'p$ tends to its positive
integral in the successive limits.
If also $M/(T_0'p)$ has successive
lower limit at least $w'>0$, the
amplitude may be chosen depending
on $w'$ to ensure $\deg\Gamma\le M$
eventually for all the tests.
\end{proposition}
\begin{proof}
\proofstep{The conjugation}
Use all the slopes of points $\xi_y$ in
$\mathcal D+\mathcal U$. There are
at most $C_{\mathcal D} D_h$
of them by the mesh count for this
fixed compact set. Each slope can
contribute at most one point $\xi_y$ in
a translate of $\mathcal U$ for
large $p$. Take as common upper
order $1+\lfloor T_0'D_g\lambda\rfloor$.
The preceding lemma gives an
additional normalized defect
in the successive upper limits
of at most
\[
    \limsup_p\limsup_{T_0'\to\infty}
      \frac{2l C_{\mathcal D}D_h
                     (D+T_0'D_g\lambda)}{T_0'p}
                 \le 2l C_{\mathcal D}\lambda .
\]

\proofstep{The graph comparison and the test degree}
In \eqref{eq:near260} the extra
term for a single graph is at
most $3\lambda w_p/(wb_p)$ in
the inner upper limit. Thus in
the proof of Theorem~\ref{thm:global269}
choose the initial error with
strict margin, for instance at
most $\varepsilon/(3l^3)$ per
graph, and then make $\lambda$
small enough to meet both bounds.

The test degree assertion follows
from the proof of
Corollary~\ref{cor:conc265}.
Products of degree zero may be
omitted. Indeed the common upper order gives
\[
 \frac{\deg\Gamma}{T_0'p}
     \le C_{\mathcal D}
        \left(\lambda+\frac1{T_0'D_g}\right).
\]
For the last assertion take
$C_{\mathcal D}\lambda<w'/2$.
The tensor estimate itself imposes
no lower bound on $M$.
\end{proof}

Here the order of choices matters.
The compact set $\mathcal D$ may
be prescribed after the exception
and the neighborhood, and before
the positive bump amplitude.
There is no claim of one such
positive amplitude for every
compact set at once.

\section{Arithmetic directions and local lattice estimates}\label{sec:grp61}

\sectionopening{In this section, we construct the arithmetic directions used in the height estimates: linear forms on rational columns with prescribed $p$-adic approximations, small conjugates at infinity and controlled denominators (Theorem~\ref{thm:small273}). Subsection~\ref{sec:small273} states the theorem and proves a finite Fourier bound for signed sums of random points of a box (Lemma~\ref{lem:mix273}). The proof of the theorem occupies Subsections~\ref{sec:dir274}, \ref{sec:local275} and~\ref{sec:cap277}: fixed-point equations define the direction (Lemmas~\ref{lem:fixed274} and~\ref{lem:logs274}), a lattice argument at each finite embedding gives the local bound \eqref{eq:local275} (Lemma~\ref{lem:local275}), and the local bounds are summed with the prime sum bound of Lemma~\ref{lem:c32-prime}. Subsection~\ref{sec:generic277} shows that finitely many algebraic conditions can be imposed on the direction (Corollary~\ref{cor:generic277}); the results are used in Sections~\ref{sec:grp62} and~\ref{sec:grp63}.}

\subsection{An arithmetic direction with prescribed local values}
\label{sec:small273}

\sectionopening{In this subsection, we turn to an arithmetic ingredient for estimating the height of the one-variable congruences. For a node $x$ one would like to use a linear form on rational columns in place of $[a(x)]$, with small conjugates at infinity on a large box of columns. By the product formula one must then allow denominators. Theorem~\ref{thm:small273} controls those denominators using one additive residue map at each of certain small primes; the prime prescribed for the comparison may be different. We also prove the finite Fourier bound of Lemma~\ref{lem:mix273}, used in the proof of the theorem in Subsections~\ref{sec:dir274}--\ref{sec:cap277}.}

Use the conventions of
Subsection~\ref{sec:valuation142}. Thus on
a number field $L$ take the embeddings
into $\C$ and into $\overline\Q_q$
for each rational prime $q$, with
$|q|_v=q^{-1}$ at $v$ over $q$.
Write
\[
    \deg D=\frac1{[L:\Q]}\sum_v D_v
\]
for a finitely supported array of
real numbers on these embeddings.
In particular
$\deg(\log|a|_v)_v=0$ for $a\ne0$
by \eqref{eq:norm142}.
For a finite embedding $v$ write
$q_v$ for its rational prime. For
a nonzero $a$ in a number field
its house is the maximum of the
absolute values of its complex
conjugates. Write $\|\cdot\|_\infty$
for the largest coordinate norm
of a rational column at infinity.

Fix a number field $F$, a positive
integer $k$, $n=k[F:\Q]$ and a
rational linear isomorphism
$\Theta:\Q^n\to F^k$.
The constants through
Subsection~\ref{sec:cap277} can depend on
these fixed data only.

\begin{theorem}\label{thm:small273}
There exist $C\ge1$ and a finite
set of primes with the following
property. Choose $X\ge1$, a prime
$p$ outside the set, an embedding
$F\to\overline\Q_p$, and any
$\alpha_i\in F$ integral at this
embedding, $1\le i\le k$.
Let $M\ge1$ and $J\ge0$ be integers.
There are a finite extension
$L/F$ with an extension of this
embedding, $z_i\in L$ and
$b_1,\ldots,b_J\in L$ such that
\begin{enumerate}
\item The $z_i,b_j$ are linearly
independent over $F$. At the
chosen embedding,
\[
                  v_p(z_i-\alpha_i)\ge M .
\]
\item Put
$\lambda(t)=\sum_i\Theta(t)_i z_i$.
Then for every complex embedding
$\sigma$ one has
\[
       |\sigma\lambda(t)|\le C\|t\|_\infty/X,\qquad
       |\sigma b_j|\le C .
\]
\item Let $\mathcal H$ be the additive
subgroup generated by $\lambda(\mathbb Z^n)$
and the $b_j$. There are nonnegative
finitely supported arrays $R,\theta$
on the finite embeddings, and additive
maps $\ell_v:\mathcal H\to\mathbb F_{q_v}$,
such that
\begin{align}
 \deg R&\le C,\qquad
  0\le\theta_v\le
   \mathbf1_{\{q_v\le X^n\}}\log q_v,       \label{eq:cap273}\\
 \log|u|_v
    &\le R_v-\theta_v\big(
          \mathbf1_{\{\ell_v(u)=0\}}-1/q_v\big)
                     \quad (0\ne u\in\mathcal H).   \label{eq:hit273}
\end{align}
\end{enumerate}
\end{theorem}

The point is that $C$ is independent
of the size of the prescribed lifts,
of $M,J$ and of $X,p$. The field
degree is unrestricted. The maps
$\ell_v$ need not be reductions of
the prescribed row. In particular
if $p>X^n$ the coefficient $\theta_v$
at every embedding over $p$ is zero.
We prove the theorem in
Subsections~\ref{sec:dir274}, \ref{sec:local275} and~\ref{sec:cap277}.

\paragraph{A finite Fourier bound.}
Let $s=\lfloor X\rfloor+1$,
$\mathcal B=\{0,\ldots,s-1\}^n$.
For a nonzero homomorphism
$r:\mathbb Z^n\to\mathbb F_q$
define
\[
  a_j=\mathbb E_{x\in\mathcal B}
                   \exp(2\pi i [jr(x)]/q),\qquad
  E(r)=\frac1q\sum_{j\ne0}|a_j|^2.
\]
The expectation is uniform. Use
independent uniform $x_i,y_i\in\mathcal B$
and write $W=\sum_{i=1}^m(x_i-y_i)$.

\begin{lemma}\label{lem:mix273}
One can choose $m$ depending only
on $n$ such that for every $q,r,X$
as above and every $b\in\mathbb F_q$
\begin{equation}\label{eq:mix273}
 \Pr(r(W)=b)\le\frac1q+\frac18 E(r).
\end{equation}
Also $\Pr(W=t)\le s^{-n}$ for
every $t\in\mathbb Z^n$.
\end{lemma}
\begin{proof}
We prove $\sum_{j\ne0}|a_j|^{2m}
\le\frac18\sum_{j\ne0}|a_j|^2$.
Write $r_i=r(e_i)$, where $e_i$
are the standard vectors, and let
$\|x\|$ denote distance to $\mathbb Z$.
Set $h=64$,
$\delta=1/(16\pi n h)$ and
\[
           S=\{j:\max_i\|[jr_i]/q\|
                                     \le\delta/s\}.
\]

\proofstep{The indices in $S$}
Represent the coordinate vectors
of $S$ in $[-\delta/s,\delta/s]^n$
before reduction modulo one.
The map from indices to the torus
is injective since $r\ne0$. Sums
of $h$ of these representatives
incur no identification modulo one
except equality, since $2h\delta/s<1$.
For finite nonempty sets of real vectors in
lexicographic order,
\[
 |A+B|\ge |A|+|B|-1.
\]
Indeed first add the least member
of the second set to all of the
first, then the greatest of the
first to the rest of the second.
Thus the $h$-fold sumset $hS=S+\cdots+S$
satisfies $|hS|\ge1+h(|S|-1)$.
On $hS$ one has $|a_j|\ge1-2\pi n h\delta$
by the distance of each summand
from one. It follows that
\[
            |S|-1\le\frac2h\sum_{j\ne0}|a_j|^2 .
\]

\proofstep{The indices outside $S$}
Outside $S$ one factor of the
product for $a_j$ is
$A(u)=s^{-1}\sum_{a=0}^{s-1}
\exp(2\pi i a u)$ with $\|u\|>\delta/s$.
When $\|u\|\ge1/s$ the geometric
sum gives $|A(u)|\le1/(2s\|u\|)\le1/2$.
Otherwise
\[
 1-|A(u)|^2
   =\frac{2}{s^2}\sum_{b=1}^{s-1}
            (s-b)(1-\cos(2\pi b u))
                  \ge \delta^2/16 .
\]
Indeed $\#(\mathbb Z\cap[s/4,s/2])\ge s/8$ for $s\ge2$
(by direct inspection below eight),
and $1-\cos(2\pi bu)\ge8b^2\|u\|^2$ for $b\in[s/4,s/2]$ by the
chord bound for the sine.

\proofstep{Conclusion}
Choose $m\ge1$ with
$(1-\delta^2/16)^{m-1}\le1/16$.
Splitting the sum at $S$ gives
\[
 \sum_{j\ne0}|a_j|^{2m}
 \le (2/h+1/16)\sum_{j\ne0}|a_j|^2
 \le\tfrac18\sum_{j\ne0}|a_j|^2
\]
since $2/h+1/16<1/8$. By independence and finite Fourier inversion,
\[
 \Pr(r(W)=b)=\frac1q\sum_j
       \exp(-2\pi i[jb]/q)|a_j|^{2m}
 \le\frac1q+\frac18 E(r),
\]
giving \eqref{eq:mix273}. Fixing
all variables except $x_1$ proves
the last assertion.
\end{proof}

\subsection{Polynomial equations for the prescribed direction}
\label{sec:dir274}

\sectionopening{In this subsection, we begin the proof of Theorem~\ref{thm:small273}. We choose integral data for $\Theta$ and vectors $t_i(w)$ with the two properties listed below, define the direction by the fixed-point equations \eqref{eq:fixed274} (Lemma~\ref{lem:fixed274}), adjoin the offsets $b_j$ through roots of unity, and prove the archimedean assertions of the theorem together with the local mean bounds \eqref{eq:logs274} (Lemma~\ref{lem:logs274}). The finite embeddings are treated in Subsections~\ref{sec:local275} and~\ref{sec:cap277}.}

Choose positive integers $A,B$
so that $T=A\Theta$ carries
$\mathbb Z^n$ into $\mathcal O_F^k$
and there are $v_i\in\mathbb Z^n$
with $T v_i=B e_i$ for $1\le i\le k$.
These choices are possible by
clearing denominators in the
isomorphism and its inverse.
We exclude the primes dividing $A$.

Choose a rational basis
$\omega_1,\ldots,\omega_{[F:\Q]}$
of $F$ consisting of algebraic
integers such that multiplication
by each $\omega_j$ preserves
$T(\mathbb Z^n)$. Indeed multiply
each member of any rational basis
by an integer clearing both the
denominators of its action in
this lattice and those needed for
integrality. Write $L_j$ for the
corresponding integral endomorphism
of $\mathbb Z^n$.

Use $m,\mathcal B,W$ of
Lemma~\ref{lem:mix273} and let
\[
       t_i(w)=\lceil H X\rceil v_i+w
\]
for any possible value $w$ of $W$.
Choose a fixed $H$ sufficiently
large. Then the following hold
with a constant $C_0$.
\begin{enumerate}
\item For every complex embedding
and vector $u\in\C^k$, if
$|u_i|=\max_j|u_j|$ then
\[
           |(Tt_i(w))\cdot u|\ge X |u_i|,
\]
where the embedding is applied
to the coefficients.
\item For arbitrary choices $w_i$,
the $n$ integral vectors
$L_j t_i(w_i)$ are rationally
independent with norms $\le C_0 X$.
\end{enumerate}
Indeed $\|w\|_\infty\le mX$ and
the error vector $Tw$ has sum of
absolute coordinate values bounded
by a fixed multiple of $X$ at
every embedding. Take $HB$ larger
than that multiple plus one.

The first assertion then implies
that the vectors $Tt_i(w_i)$ form an
$F$-basis. Multiplying them by
the rational basis of $F$ gives
the second assertion, since the
endomorphisms and the $v_i$ are
fixed.

Let $\mathcal W=\mathcal B^{2m}$
with $W(\omega)$ the signed sum
above and put
\[
 P_i(u,b)=\prod_{\omega\in\mathcal W}
            (b+Tt_i(W(\omega))\cdot u),
                     \qquad D_0=|\mathcal W|.
\]
Thus products include all repetitions.
Take $a_i=\alpha_i/A$ and choose
$\pi^{(k+1)[F:\Q]!}=p$ in the
algebraic closure at the specified
embedding. For a positive integer
$Q$ solve
\begin{equation}\label{eq:fixed274}
 x_i=a_i+p^M\pi^i+p^{M+1}P_i(x,0)^Q
                     \qquad (1\le i\le k).
\end{equation}
We shall choose $Q$ large after the
other parameters have been
fixed.

\begin{lemma}\label{lem:fixed274}
There is an algebraic solution
integral at the chosen embedding.
Its entries are independent over
$F$. Taking $z_i=A x_i$ gives
the required approximations and
$\lambda(t)=Tt\cdot x$.
\end{lemma}
\begin{proof}
\proofstep{Existence}
Iterate the right side starting
at zero in the product of the
valuation rings in the completion
of $\overline\Q_p$. All coefficients
in the polynomials $P_i$ are integral.
Subtraction of two monomials by
changing one factor at a time
shows that the polynomial parts
before multiplication by $p^{M+1}$
are $1$-Lipschitz in the maximum
norm there. The iterates $x^{(j)}$ remain integral and satisfy
\[
 \|x^{(j+1)}-x^{(j)}\|_\infty
 \le p^{-M-1}\|x^{(j)}-x^{(j-1)}\|_\infty\qquad(j\ge1).
\]
They converge to an integral solution.

\proofstep{Algebraicity}
For algebraicity, the Jacobian of
the equations, with all terms moved
to the left, is the identity modulo
$p$ at the solution. If the field
$F(\pi,x_1,\ldots,x_k)$ had positive
transcendence degree over $F(\pi)$,
take a maximal algebraically
independent subset of the $x_i$.

The partial derivative sending one
member to one and the others to
zero extends to the full field.
Indeed on adjoining an algebraic
element $a$ of minimal polynomial
$f$, set $Da=-(Df)(a)/f'(a)$ with
$D$ on the coefficients in the
numerator. The denominator is
nonzero in characteristic zero,
and this rule kills the defining
relation, giving a derivation on
the quotient. Repeat for the
finitely many remaining elements.
Applying this derivation to
\eqref{eq:fixed274} puts the
column of derivatives in the kernel
of the invertible Jacobian, a
contradiction.

\proofstep{Independence and approximation}
At the chosen embedding we have
\[
      v_p(x_i-a_i)=M+\frac{i}{(k+1)[F:\Q]!}.
\]
By Subsection~\ref{sec:valuation142},
$v_p(F^\times)\subseteq([F:\Q]!)^{-1}\mathbb Z$. Hence
in any $F$-linear combination of
the $x_i$, the nonzero terms from
the differences $x_i-a_i$ have
pairwise distinct valuations
modulo this group, also distinct
from the valuation class of the
combined constant if nonzero.
A nontrivial combination therefore
has a unique term of least valuation
and cannot vanish. Since $A$ is
a unit at $p$, this also proves
the approximation assertion.
\end{proof}

For each of $J$ steps take a root
of unity outside the number field
generated so far and let $b_j$ be
a root of
\[
                   P_1(x,b_j)=\text{that root of unity}.
\]
Such a choice is possible since
a number field contains only
finitely many roots of unity.
Their monic minimal polynomials
have integer coefficients, bounded
degree and coefficients bounded
by the corresponding binomial
coefficients, since all conjugates
have modulus one. For the integer
coefficient assertion one can
also use monic division of
$X^a-1$ for an order $a$ and
Gauss's lemma, which follows by
reducing primitive products modulo
each prime. The polynomial in
$b_j$ is monic of positive degree.

Every choice of root lies outside
the previous field, so independence
over $F$ is preserved. Let $L$ be
the resulting field with the
embedding used in the construction.
For every place $v$ in our
normalization one has
\begin{equation}\label{eq:offset274}
       \mathbb E\log|b_j+\lambda(t_1(W))|_v=0 .
\end{equation}
Here $|P_1(x,b_j)|_v=1$ at every embedding $v$.

\begin{lemma}\label{lem:logs274}
For any $\delta_0>0$ one can choose
$Q$ with $\delta=1/(QD_0)\le\delta_0$
so that the archimedean assertions
of Theorem~\ref{thm:small273} hold,
and at finite embeddings
\begin{equation}\label{eq:logs274}
   \mathbb E\log|\lambda(t_i(W))|_v
             \le \delta M_v^++D_v,\qquad
   M_v=\log\max\big(
     \{|\lambda(e_j)|_v\}_{j=1}^n
                  \cup\{|b_a|_v\}_{a=1}^J\big) .
\end{equation}
The $D_v$ are nonnegative, finitely
supported and satisfy $\deg D\le1$.
\end{lemma}
\begin{proof}
\proofstep{Finite embeddings}
No factor of $P_i(x,0)$ vanishes
by independence and the basis
property of the $t_i$.
For any embedding put
$u_i=a_i+p^M\pi^i$. Equation
\eqref{eq:fixed274} gives exactly
\[
  \mathbb E\log|\lambda(t_i(W))|_v
        =\delta\big(\log|x_i-u_i|_v
                          -(M+1)\log|p|_v\big).
\]
At finite embeddings
$B x_i=\lambda(v_i)$, whence
$\log|x_i|_v\le M_v+\log|B|_v^{-1}$.
Thus one may take
\[
 D_v=\delta\big(\log|B|_v^{-1}
        +\max_i\log^+|u_i|_v
        +(M+1)\log|p|_v^{-1}\big).
\]

Here $\log^+0=0$. The expression
in parentheses is defined over
the fixed field $F(\pi)$, so its
normalized degree is unchanged
on extension to $L$. Choose $Q$
so that $\deg D\le1$, $\delta\le
\min(1/2,\delta_0)$ and
$\delta\log(2+2\max_i\operatorname{house}(u_i))\le1$.

\proofstep{Complex embeddings}
At a complex embedding write
$Y=\max_i|x_i|_v$ and take an
index attaining it. The first
basis estimate of this subsection
gives
\[
    \log(XY)\le
      \mathbb E\log|\lambda(t_i(W))|_v
                              \le 1+\delta\log^+Y .
\]
Since $X\ge1$, we get $\log^+Y\le 1/(1-\delta)\le2$,
hence $\log(XY)\le1+2\delta\le2$ and $Y\le \exp(2)/X$. The fixed
linear form $T$ then gives the
claimed house bound on $\lambda$.
The $\lambda(t_1(W))$ are bounded
at infinity by a fixed constant.
By \eqref{eq:offset274}, at each complex embedding $v$ there is
$\omega\in\mathcal W$ with $|b_j+\lambda(t_1(W(\omega)))|_v\le1$,
which bounds every $b_j$ as well.
\end{proof}

\subsection{A local lattice estimate for the denominators}
\label{sec:local275}

\sectionopening{In this subsection, we continue the proof of Theorem~\ref{thm:small273} at one finite embedding $v$. Using the nested lattices $K_t$ and the counts \eqref{eq:counts275}, we construct the coefficient $\theta_v$ and the residue map $\ell_v$ satisfying \eqref{eq:loss275}, and we bound $M_v$ in \eqref{eq:local275} by the local mean of Lemma~\ref{lem:logs274} and the Fourier bound of Lemma~\ref{lem:mix273} (Lemma~\ref{lem:local275}). These bounds are summed over $v$ in Subsection~\ref{sec:cap277}.}

Fix a finite embedding $v$, write
$q=q_v$, and use $M_v$ of
\eqref{eq:logs274}. The rational
prime $q$ in the following proof
is unrelated to the thickness of
a slope. For $t>0$ put
\[
 H_t=\{u\in\mathcal H:|u|_v\le\exp(M_v-t)\},
          \qquad
 K_t=\{x\in\mathbb Z^n:\lambda(x)\in H_t\}.
\]
The quotient $\mathcal H/H_t$ is
a finite $q$-group since it is
finitely
generated and
$q^{\lceil t/\log q\rceil}(\mathcal H/H_t)=0$.
An element attaining $M_v$ gives
$|\mathcal H/H_t|\ge q^{\lceil t/\log q\rceil}$, and
$H_{t'}\subseteq H_t$ for $0<t\le t'$.

Consider the $k+J$ lists of
nonzero elements
\[
       \lambda(t_i(W)),\qquad
                   b_j+\lambda(t_1(W))
\]
as $W$ varies. Put
\[
 u_v=\min_{\mathcal Y}\max_{y\in\mathcal Y}\big(M_v-\log|y|_v\big),
\]
the minimum being over the $k+J$ lists $\mathcal Y$.
All these numbers
are nonnegative and finite. For
$0<t\le u_v$ each list meets
$H_t$. We record three consequences.
\begin{enumerate}
\item In $\mathcal H/H_t$ each
$b_j$ equals the class of a
$\lambda(x)$, so
\[
         I_t=[\mathbb Z^n:K_t]
                    =|\mathcal H/H_t|.
\]
\item $K_t$ contains $n$ independent
vectors of norm at most $C_0 X$.
Indeed choose one $t_i(w_i)$
from each unshifted list which
maps into $H_t$. Applying $L_j$
multiplies its value by the
algebraic integer $\omega_j$,
of absolute value at most one.
Use Subsection~\ref{sec:dir274}.

\item There is a constant $A_0\ge1$
with
\begin{equation}\label{eq:counts275}
     I_t\le A_0 X^n,\qquad
       \Pr(W\in x+K_t)\le A_0/I_t
                           \quad(x\in\mathbb Z^n).
\end{equation}
Indeed the sublattice generated
by the $n$ independent vectors
has a fundamental parallelepiped
in a box of radius $nC_0 X$.
Each coset of $K_t$ therefore
has an integral representative
in this box, proving the index
bound by counting. For the second
bound add each of these $I_t$
representatives to every point
of $(x+K_t)$ in the support of $W$.
All resulting sums are distinct,
since the representative is
determined by the resulting coset.
The sums lie in a box of radius
$(m+nC_0)X$ with $O(X^n)$ integral
points. Now apply the individual
probability bound of
Lemma~\ref{lem:mix273}.
\end{enumerate}

Put $\mathcal I_v=\{t\in(0,u_v]:I_t=q\}$ and
\[
 \theta_v=
 \begin{cases}
  \text{the length of }\mathcal I_v, & q\le X^n,\\
  0, & q>X^n.
 \end{cases}
\]
By monotonicity of $t\mapsto I_t$,
$\mathcal I_v$ is an initial interval when
nonempty, of length at most
$\log q$. On the interior of $\mathcal I_v$ all
$H_t$ are equal, by equality of
indices and nesting.

Use the map
$\ell_v$ from $\mathcal H$ to
their common quotient identified
with the additive group of
$\mathbb F_q$. By the first assertion,
$\ell_v\circ\lambda$ is not the zero map on $\mathbb Z^n$. When $\theta_v=0$
take the zero map. Write
$E_v=E(\ell_v\circ\lambda)$
when $\theta_v>0$, and zero
otherwise. We have
\begin{equation}\label{eq:loss275}
       \log|u|_v\le M_v-
           \theta_v\mathbf1_{\{\ell_v(u)=0\}}
              \qquad (0\ne u\in\mathcal H)
\end{equation}
by taking the supremum over
the interval.

\begin{lemma}\label{lem:local275}
There is a constant $A_1$ such
that, with
\[
       J_v=A_1\mathbf1_{\{q\le A_0 X^n\}}
             (\log q)(X^{-n}+q^{-2}),
\]
one has
\begin{equation}\label{eq:local275}
 M_v\le\delta M_v^++D_v+
              \theta_v/q+\theta_v E_v/8+J_v .
\end{equation}
\end{lemma}
\begin{proof}
\proofstep{The integral formula}
Choose a list attaining the minimum
in $u_v$, and let $Y$ be its random
entry. By \eqref{eq:logs274} or
\eqref{eq:offset274} we have
\[
 \begin{split}
  M_v&=\mathbb E\log|Y|_v+
                   \int_0^{u_v}\Pr(Y\in H_t)\,dt\\
     &\le\delta M_v^++D_v+
                   \int_0^{u_v}\Pr(Y\in H_t)\,dt .
 \end{split}
\]
\proofstep{The interval defining $\theta_v$}
On the interval defining
$\theta_v$, membership is a single
equation on $(\ell_v\circ\lambda)(W)$
with a prescribed right side,
so the contribution is at most
$\theta_v(1/q+E_v/8)$ by
Lemma~\ref{lem:mix273}.

For all
remaining $t$ in the integral
use \eqref{eq:counts275}, since
the condition selects a coset
of $K_t$. A nonempty range requires
$q\le A_0 X^n$. In $0<t\le\log q$
the remaining indices are at least
$q^2$ if $q\le X^n$, and at least
$q>X^n$ otherwise. In
$(j-1)\log q<t\le j\log q$ with
$j\ge2$ they are at least $q^j$.
Now $\sum_{j\ge2}q^{-j}=1/(q(q-1))\le2/q^2$,
which proves the result.
\end{proof}

\subsection{Summation of the local estimates}
\label{sec:cap277}

\sectionopening{In this subsection, we sum the local bounds of Lemma~\ref{lem:local275} over the finite embeddings and finish the proof of Theorem~\ref{thm:small273}. Lemma~\ref{lem:c32-prime} records the elementary prime sum bound \eqref{eq:prime276} and its consequences for $\theta$ and $J$; the bound is used again in Subsection~\ref{sec:inv278}.}

\begin{lemma}\label{lem:c32-prime}
There is a constant $C_1$ such that,
with rational primes in the sum,
\begin{equation}\label{eq:prime276}
                  \sum_{q\le Z}\log q\le C_1 Z
                         \quad (Z\ge1).
\end{equation}
Consequently
\[
       \deg\theta\le C_1 X^n,\qquad
       \deg J\ll 1 .
\]
\end{lemma}

\begin{proof}
Each prime in $(a,2a]$
divides $\binom{2a}a\le4^a$ for
integral $a\ge1$. For the least integer $k\ge0$ with $2^k\ge Z$,
\[
 \sum_{q\le Z}\log q\le(\log 4)\sum_{i=0}^{k-1}2^i
 = (2^k-1)\log 4\le 2Z\log 4.
\]
For the consequences, recall that
there are $[L:\Q]$ embeddings above
each rational prime in our convention,
and use the definitions of $\theta_v$
and $J_v$ in Subsection~\ref{sec:local275},
together with $\sum_{j\ge2}j^{-2}\log j<\infty$.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:small273}]
\proofstep{The bound \eqref{eq:hit273}}
Choose $\delta_0\le X^{-n}$ in
Lemma~\ref{lem:logs274} and set
\[
     R_v=2(D_v+J_v+\delta\theta_v)
                                    +\tfrac14\theta_v E_v .
\]
By \eqref{eq:local275},
$M_v\le R_v+\theta_v/q_v$.
For $M_v\le0$ this is immediate. Otherwise,
\[
 M_v-\theta_v/q_v\le
 \frac{D_v+J_v+\delta\theta_v/q_v+\theta_v E_v/8}{1-\delta}
 \le R_v
\]
since $1/(1-\delta)\le2$.
Thus \eqref{eq:loss275} gives
\eqref{eq:hit273}. We must show
that $\deg R$ is bounded. So far
we know only that it is finite.

\proofstep{The bound on $\deg R$}
For distinct $x,y$ of $\mathcal B$,
$\lambda(x-y)\ne0$. By the archimedean
bound there is a fixed $C_2\ge1$ with
$|\sigma\lambda(x-y)|\le C_2$ for every complex embedding $\sigma$. Apply the product formula
and \eqref{eq:hit273} to obtain
\[
 \deg\big(\theta_v
    (\mathbf1_{\{\ell_v(\lambda(x-y))=0\}}-1/q_v)\big)_v
                             \le\deg R+\log C_2 .
\]
For equal $x,y$ the left side
is at most $\deg\theta$. Average
over independent $x,y$ uniform
on $\mathcal B$. By character
orthogonality,
$\Pr\big(\ell_v(\lambda(x))=\ell_v(\lambda(y))\big)=1/q_v+E_v$ whenever
$\theta_v>0$. It follows that
\[
     \deg(\theta_v E_v)_v
         \le\deg R+\log C_2+\frac{\deg\theta}{s^n}
         \le\deg R+O(1).
\]
The definition of $R$ and
Lemma~\ref{lem:c32-prime} therefore
give
\[
 \deg R\le O(1)+\deg R/4,\qquad \tfrac34\deg R\ll1,
\]
since $\delta\le X^{-n}$. This is the desired uniform bound.

All other assertions were proved
in Subsection~\ref{sec:dir274}. Enlarging
one constant to cover all of
them proves the theorem.
\end{proof}

\subsection{Preserving finite tests while choosing the direction}
\label{sec:generic277}

\sectionopening{In this subsection, we show that the construction of Theorem~\ref{thm:small273} can avoid finitely many algebraic exceptional sets, so that generic ranks and dimensions are realized at the chosen direction (Corollary~\ref{cor:generic277}). We then describe the residue rows that are linear over $\mathcal O_F$, show that finitely many identifications suffice for the paired lattices of Subsections~\ref{sec:dual234} and~\ref{sec:vary240}, and obtain one number field serving all embeddings above $p$.}

One may avoid finitely many
algebraic exceptional sets in the
same construction. It is important
here that the extension field and
the requested accuracy are selected
for the particular tests.

\begin{corollary}\label{cor:generic277}
In Theorem~\ref{thm:small273},
fix a number field $K\supseteq F$ with an embedding $K\to\overline{\Q}_p$
extending the chosen embedding of $F$, and finitely many nonzero
polynomials in the $k$ variables with coefficients in $K$. After replacing
$L$ by the compositum of $L$ and $K$ inside $\overline{\Q}_p$, with the
arrays $R,\theta,\ell_v$ pulled back by restriction of embeddings, one may
require each of them to be nonzero
at $z=(z_i)$, with no change to $C$
or the excluded primes. In particular
one may realize the generic ranks
of a finite list of matrices
whose entries are rational functions of $(z_i)$ with coefficients
in $K$, and the
simultaneous generic dimensions
of subspaces formed by finitely
many sums, intersections, images
and preimages using those matrices.
\end{corollary}
\begin{proof}
In $\prod_i(\alpha_i+p^M\mathbb Z)$
choose a point $\alpha'$ at which
the product of the polynomials
is nonzero. A nonzero polynomial
cannot vanish on a product of
infinite subsets of a field, by
induction on the variables and
the root bound in one variable.
By continuity at $\alpha'$ a
sufficiently small $p$-adic
neighborhood contains no zero of
the product. Apply
Theorem~\ref{thm:small273} with
$\alpha'$ and an increased
precision putting the answer in
this neighborhood.

The absolute bounds
are unchanged by restriction of
embeddings and normalized summation.

For the last assertion perform
Gaussian elimination first over
the rational function field,
recording the finitely many nonzero
pivots and denominators. Subspaces
in the statement have bases
obtained by such operations,
including kernels for intersections
and projections for images. Avoid
the vanishing of the recorded
numerators and denominators.
\end{proof}

\paragraph{A residue row.}
For a fixed rational identification
$\Theta$ use a fixed integral
basis of $F$ for the coordinates
in $F^k$, omitting primes dividing
the denominators of the change
of coordinates and its inverse.
If a row on $\mathbb F_p^n$ is
linear over the reduction of
$\mathcal O_F$ through a degree-one
place, it is given by $k$ scalar
residues in this description.
Indeed after scalar extension
along $\mathcal O_F\to\mathbb F_p$
the free module $\mathcal O_F^k$
becomes $\mathbb F_p^k$, and the
row vanishes on the kernel of
this extension. Lift the scalars
by integers and apply the theorem
at the indicated embedding. The
new $\lambda$ has the given
residue on every $p$-integral
rational column. It retains the
field action since
$\lambda(\Theta^{-1}(a\Theta t))
=a\lambda(t)$ for $a\in F$.

For the eigenrows of
Subsection~\ref{sec:dual234} in a fixed
source identification one may
also check linearity by writing
an integral basis in powers of
the generator, omitting its
fixed denominators. For an
arbitrary row one can take
$F=\Q$ and $\Theta$ the identity
if field linearity is unnecessary.

For the paired lattices of
Subsections~\ref{sec:dual234} and
\ref{sec:vary240} there is no
need for unboundedly many
identifications. Indeed the
integral source matrix on the
first side is
$g_\infty^{-1}T_{\rm act}g_\infty$.
Its entries are bounded uniformly
since $\|g_\infty^{-1}\|\ll D_g^{1/n}$ by \eqref{eq:sh238} and hence
$\|g_\infty\|\ll D_g^{-1/n}$ by cofactors.
Thus only finitely many integral
matrices occur.

The second side
has the same property with its
fixed transpose action. Choose a
rational field basis for each
such source and take the finite
union of exceptions and the
maximum of the constants.

Here
$x$ with $gx$ in a fixed compact
box has real size $O(D_g^{1/n})$
and bounded finite denominators,
so $X=D_g^{1/n}$ is the appropriate
scale on the first side. Similarly
take $X=D_h^{1/n}$ on the other.

This uniformity does not imply
that the chosen embedding of $L$
over $p$ has a positive proportion
of the normalized degree independent
of $L$.

\paragraph{One field and a choice at each embedding.}
Suppose the prescribed $\alpha_i$
are integral at \emph{all} places
of $F$ above $p$. There is one
number field $L$ for which the
conclusion holds at every embedding
above $p$ with the directions
and offsets allowed to depend on
the embedding.

Indeed, do the
construction once for each
embedding of $F$ above $p$.
Take the normal closure over $\Q$
of the compositum of the resulting
fields inside one algebraic closure.

For an embedding $v$ of this
closure above $p$, use the solution
belonging to $v|_F$. Its designated
local embedding extends to the
closure by successively taking
roots of minimal polynomials.
The extension and $v$ have the
same image since the field is
normal. Their composite with
$v^{-1}$ on the left gives an
$F$-automorphism. Apply it to
the solution and transport the
arrays and maps by restriction
along this new inclusion of its
field. Every embedding of the
smaller field has the same
number of extensions, so the
normalized estimates are unchanged.

This argument works as well when
the data are specified separately
for each embedding of $F$.
In particular it applies to the
integral lifts just used. It
does not make one fixed direction
accurate at all these places.

\section{Inverse differences and weighted suprema}\label{sec:grp62}

\sectionopening{In this section, we bound sums of logarithms of the directions of Theorem~\ref{thm:small273} over boxes of differences, and we construct one polynomial basis for all the jets. Subsection~\ref{sec:inv278} gives a simultaneous bound for the logarithms of all small differences and of their inverses (Proposition~\ref{prop:inv278}), based on the bound of Lemma~\ref{lem:energy278} for the sums $H_v(\alpha)$. Subsection~\ref{sec:wave279} keeps the supremum over translates of a test inside the sum over places (Theorem~\ref{thm:wave279}), and Subsection~\ref{sec:weighted280} replaces the dependence on the support by two weighted suprema, uniformly in the frequency (Theorem~\ref{thm:weighted280}). Subsection~\ref{sec:jet281} bounds the coefficients of one basis of monic polynomials at all jet nodes (Lemma~\ref{lem:jet281}) and deduces the bound \eqref{eq:v281} for the height of the evaluation matrices.}

\subsection{A bound for inverse differences}
\label{sec:inv278}

\sectionopening{In this subsection, we continue with Theorem~\ref{thm:small273}. The upper bound \eqref{eq:hit273} is useful for evaluating polynomials; to divide by a polynomial one needs to control small differences as well. Taking a separate height bound for every difference and then adding the bounds can lose a factor growing with $X$. Lemma~\ref{lem:energy278} bounds the sums $H_v(\alpha)$ defined below, and Proposition~\ref{prop:inv278} gives a simultaneous estimate for all differences in a box.}

At each finite embedding write
\[
 r_v(t)=\ell_v(\lambda(t)),\quad
 e_v(a)=\exp(2\pi i[a]/q_v),\quad
 H_v(\alpha)=\frac1{q_v}\sum_{j\in\mathbb F_{q_v}^\times}
        \left|\sum_{t\in\mathbb Z^n}
                         \alpha(t)e_v(jr_v(t))\right|^2 .
\]
Here $\alpha$ is a finitely
supported complex function.
Extend $\theta$ by zero at infinity.
Throughout this section $B\ge1$,
and the implicit constant can
depend on the fixed data of
Theorem~\ref{thm:small273}.
We use $\deg\theta\ll X^n$ from
\eqref{eq:cap273} and the prime
sum bound of Lemma~\ref{lem:c32-prime}.

\begin{lemma}\label{lem:energy278}
If $\alpha$ is supported on
$\|t\|_\infty\le BX$, then
\begin{equation}\label{eq:energy278}
 \deg(\theta_v H_v(\alpha))_v
 \ll (1+\log B)\|\alpha\|_1^2
                   + X^n\|\alpha\|_2^2 .
\end{equation}
Here $\|\alpha\|_1=\sum_t|\alpha(t)|$ and
$\|\alpha\|_2=\big(\sum_t|\alpha(t)|^2\big)^{1/2}$.
\end{lemma}
\begin{proof}
For nonnegative weights,
orthogonality gives
\[
 H_v(\alpha)=\sum_{x,y}\alpha(x)\alpha(y)
      \left(\mathbf1_{\{r_v(x-y)=0\}}-\frac1{q_v}\right).
\]
For $x\ne y$ the algebraic number
$\lambda(x-y)$ is nonzero. Its
house is at most $2CB$. As in
Subsection~\ref{sec:cap277}, the product
formula and \eqref{eq:hit273} give
\[
 \deg\Big(\theta_v\big(\mathbf1_{\{r_v(x-y)=0\}}-1/q_v\big)\Big)_v
   \le\deg R+\log(2CB).
\]
For $x=y$
use $\deg\theta$. Summing gives
\eqref{eq:energy278}.

For complex
weights write $\alpha=\alpha_1-\alpha_2+i(\alpha_3-\alpha_4)$,
where $\alpha_1,\alpha_2$ and $\alpha_3,\alpha_4$ are the positive
and negative parts of the real and of the imaginary part of $\alpha$.
Use
\[
 \left|\sum_{i=1}^4 z_i\right|^2\le4\sum_{i=1}^4|z_i|^2
\]
and $\|\alpha_l\|_1\le\|\alpha\|_1$, $\|\alpha_l\|_2\le\|\alpha\|_2$
for $1\le l\le4$.
\end{proof}

Fix a positive integer $M$ and
$b\in L$ with $Mb\in\mathcal H$
and house at most $B$ for $b$.
For $t\in\mathbb Z^n$ write
\[
 c_t=b+\lambda(t/M),\qquad
 L_v(t)=
 \begin{cases}
    \log|c_t|_v& c_t\ne0,\\
    0& c_t=0.
 \end{cases}
\]
The zero convention simply omits
a node from a sum of logarithms.
It never licenses division by zero.
At finite embeddings define
\[
 d_v(t)=\theta_v
   \left(\mathbf1_{\{\ell_v(Mb)+r_v(t)=0\}}
                             -1/q_v\right),
 \qquad d_v(t)=0\quad\text{at infinity}.
\]

\begin{proposition}\label{prop:inv278}
One has
\begin{align}
  \deg\left(\sum_{\|t\|_\infty\le BX}
           |L_v(t)+d_v(t)|\right)_v
       &\ll (BX)^n(1+\log(BM)),                  \label{eq:err278}\\
  \deg\left(\max_{\|t\|_\infty\le BX}
                        |L_v(t)|\right)_v
       &\ll (BX)^n(1+\log(BM)).                  \label{eq:inv278}
\end{align}
\end{proposition}
\begin{proof}
\proofstep{Differences in a larger box}
Take independent uniform $x,y$
on $\{0,\ldots,h-1\}^n$, with
$h=\lceil 2BX\rceil+1$, and
denote their common law by $\alpha$.
For every $\|t\|_\infty\le BX$ we have
\[
 \Pr(x-y=t)=h^{-2n}\prod_{i=1}^n(h-|t_i|)\ge(2h)^{-n}.
\]
We first estimate the mean over all differences
in this larger box.

\proofstep{The positive part}
Write $A_v=L_v+d_v$.
At nonzero nodes \eqref{eq:hit273}
applied to $Mc_t$ gives
$A_v(t)\le R_v-\log|M|_v$
at a finite embedding. At infinity
use $A_v(t)\le\log((1+3C)B)$.
The additional positive part at a
zero node contributes at most $\theta_v$.
Since $\lambda$ is injective
there is at most one such $t$ and
its probability is at most $h^{-n}$.
Thus
\[
 \deg\big(\mathbb E\, A_v(x-y)^+\big)_v
  \le\deg R+\log M+\log((1+3C)B)
                      +h^{-n}\deg\theta .
\]
\proofstep{The signed mean}
For the signed mean, $\deg L(t)=0$
for every $t$. Orthogonality gives
\[
 \mathbb E\,d_v(x-y)
  = \frac{\theta_v}{q_v}
       \sum_{j\ne0} e_v(j\ell_v(Mb))
       \left|\sum_x\alpha(x)e_v(jr_v(x))\right|^2 .
\]
Hence
$\deg(|\mathbb E\,d_v(x-y)|)_v
 \ll 1+\log B$ by Lemma~\ref{lem:energy278}
with $3B$. The identity
$|A_v|=2A_v^+-A_v$ now gives
$\deg\big(\mathbb E\,|A_v(x-y)|\big)_v\ll1+\log(BM)$. The lower
bound on each difference probability
proves \eqref{eq:err278}.
Finally $\max|L_v|\le\theta_v+\sum|A_v|$
on the indicated box, proving
\eqref{eq:inv278}.
\end{proof}

The two estimates play different
roles. In the first, the centered
term is removed before summing
absolute values. In the second,
the same term contributes just
$\theta_v$ at each embedding
because the maximum is taken first.
For example \eqref{eq:inv278}
bounds the degree of an array majorizing
the logarithmic sizes of the inverses
of all nonzero differences in the box.

\subsection{Uniformity under additive modulation}
\label{sec:wave279}

\sectionopening{In this subsection, we need the maximum over translates of a test \emph{inside} the sum over places. The frequency will be fixed when taking this maximum. We give two estimates. Theorem~\ref{thm:wave279} uses an integral norm, with a constant depending on the support, and gives the bound \eqref{eq:field279} for differences of nodes. The estimate of Subsection~\ref{sec:weighted280} uses weighted suprema and allows noncompact real slices.}

\begin{theorem}\label{thm:wave279}
Use $M,b,B,L_v$ as in
Proposition~\ref{prop:inv278}.
Let $\rho$ be any homomorphism
$\mathbb Z^n\to\A^n$.
Let $F$ be a smooth test as in
Subsection~\ref{sec:poisson262}.
Consider any family of translates
$u$ such that
\[
       F(\rho(t)+u)=0
             \quad\text{if }\|t\|_\infty>BX .
\]
For any unitary character $\omega$
of $\mathbb Z^n$ one has
\begin{equation}\label{eq:wave279}
 \deg\left(\sup_u
  \left|\frac1{X^n}\sum_{t\in\mathbb Z^n}
       L_v(t)\omega(t) F(\rho(t)+u)\right|\right)_v
 \ll B^n(1+\log(BM))\,\|\widehat F\|_1 .
\end{equation}
The constant is independent of
$\rho,\omega$, the family and
the prescribed residue data.
\end{theorem}
\begin{proof}
\proofstep{The part with $L_v+d_v$}
The Fourier inversion formula
following \eqref{eq:squarepoisson}
gives $\|F\|_\infty\le\|\widehat F\|_1$.
Consequently \eqref{eq:err278}
bounds the part with $L_v+d_v$.
It remains to bound the part
with $d_v$ at finite places.

\proofstep{Representation by differences}
Use two integer cubes
\[
 U=\{x:\|x\|_\infty\le 2BX\},
 \qquad V=\{y:\|y\|_\infty\le BX\}.
\]
Every difference $t$ on the support has exactly
$|V|$ representations $t=x-y$ with $(x,y)\in U\times V$.
Thus for any summand $f$ on this support, extended by zero,
\[
 \frac1{X^n}\sum_t f(t)
 =\frac{|U|}{X^n}\mathbb E_{x\in U,\,y\in V}f(x-y),
\]
with independent uniform $x,y$. Apply this to the term with
$d_v$ before Fourier inversion.

\proofstep{Fourier inversion}
For a dual variable $z$ put
\[
 \omega_z(t)=\omega(t)\chi(z^{\mathsf T}\rho(t)),
 \quad
 \alpha_z(x)=\frac{\mathbf1_U(x)}{|U|}\omega_z(x),
 \quad
 \beta_z(y)=\frac{\mathbf1_V(y)}{|V|}\omega_z(y).
\]
Expand $F$ by Fourier inversion.
The translation contributes just
$\chi(z^{\mathsf T}u)$. For each
$z$ the remaining average is
\[
 \frac{\theta_v}{q_v}\sum_{j\ne0}
       e_v(j\ell_v(Mb))
   \left(\sum_x\alpha_z(x)e_v(jr_v(x))\right)
   \overline{\left(\sum_y\beta_z(y)e_v(jr_v(y))\right)} .
\]
Its absolute value is at most
$\theta_v(H_v(\alpha_z)+H_v(\beta_z))/2$.
By \eqref{eq:energy278},
$\deg\big(\theta_v(H_v(\alpha_z)+H_v(\beta_z))/2\big)_v\ll1+\log B$
for every $z$, since
$\|\alpha_z\|_2^2,\|\beta_z\|_2^2\ll(BX)^{-n}$.
Multiply by $|\widehat F(z)|$,
integrate and use $|U|/X^n\ll B^n$.
The degree here is a finite sum
and the majorant works for every
translate. This proves \eqref{eq:wave279}.
\end{proof}

\paragraph{A version for differences of nodes.}
Return to the first lattice $g$
of Subsection~\ref{sec:poisson262} with
$r_0=n$, $X^n=D_g$.
Here we take its finite component
in $\mathrm{GL}_n(\widehat{\mathbb Z})$
and $\|g_\infty^{-1}\|\ll X$.
For a rational column $x$ set
\[
 \mathcal L_v(x)=\log|\lambda(x)|_v\quad(x\ne0),
 \qquad \mathcal L_v(0)=0 .
\]
Fix a compact box $\mathcal D$
in $\A^n$. Suppose the support of
$F$ at the finite places is in
$M^{-1}\widehat{\mathbb Z}^{\,n}$
and enlarge $M$ to a multiple
covering the finite coordinates of
$\mathcal D$ as well. For a real
support of radius $A\ge1$ in the
maximum norm define
\begin{align}
 \mathcal P_{\xi,\mathcal D}(F)
  &=\deg\left(
  \sup_{gy\in\mathcal D}
  \left|\frac1{D_g}\sum_{x\in\Q^n}
      F(gx)\overline{z_\xi(gx)}\mathcal L_v(x-y)
  \right|\right)_v                                      \notag\\
 &\ll_{\mathcal D,M} A^n(1+\log A)\|\widehat F\|_1 .
                                                        \label{eq:field279}
\end{align}
Here $y$ ranges over rational
columns, and $\sup\emptyset=0$.
The constant includes the
norm bound and fixed field data.

Indeed put $t=M(x-y)$,
$\rho(t)=g(t/M)$, $u=gy$,
$b=0$ and $\omega=\overline{z_\xi\circ\rho}$.
All contributing columns occur
in this substitution and
$\|t\|_\infty\ll_{\mathcal D,M} AX$.
The omitted factor
$\overline{z_\xi(gy)}$ has modulus
one. Apply Theorem~\ref{thm:wave279}.

There is no condition here on
the size or finite level of $\xi$.
One may take the supremum over
$\xi$ of the left side of
\eqref{eq:field279}. Taking that
supremum separately at each
embedding would require a different
argument.

\subsection{A uniform bound in two weighted suprema}
\label{sec:weighted280}

\sectionopening{In this subsection, we replace the support-dependent bound of Theorem~\ref{thm:wave279} by the norm $\|F\|_\diamond$, which allows noncompact real support, and bound $\mathcal P_{\xi,\mathcal D}(F)$ of \eqref{eq:field279} uniformly in the frequency $\xi$ (Theorem~\ref{thm:weighted280}). Corollary~\ref{cor:origin280} gives the case $\mathcal D=\{0\}$ and interprets it through normalized heights.}

For smooth rapidly decreasing
real slices, now allowing
noncompact real support, set
\[
  \|F\|_\diamond=\sup_{u\in\A^n}
       (1+\|u_\infty\|_\infty)^{n+1/2}
                   \max\{|F(u)|,|\widehat F(u)|\}.
\]
A test $F$ has level dividing $M$ if
$F(u)=0$ unless $u_f\in M^{-1}\widehat{\mathbb Z}^{\,n}$, and
$F(u_\infty,u_f+w)=F(u_\infty,u_f)$ for all
$w\in M\widehat{\mathbb Z}^{\,n}$. We assume
the same support and invariance for
the finite coordinates of any
test appearing below, with $M$
fixed. The Fourier transform also
has this property by orthogonality
on the finite group. We extend
$\deg$ to absolutely summable
arrays by the same normalized sum.

\begin{theorem}\label{thm:weighted280}
Use $g,\mathcal D,M$ as in
\eqref{eq:field279} and assume also
$\|g_\infty\|\ll X^{-1}$.
For any smooth test of level
dividing $M$ with rapidly decreasing
real slices and derivatives,
\begin{equation}\label{eq:weighted280}
   \sup_{\xi\in\A^n}\mathcal P_{\xi,\mathcal D}(F)
                    \ll_{\mathcal D,M}\|F\|_\diamond .
\end{equation}
In particular the implicit constant
is independent of the frequency
even as its finite conductor grows.
\end{theorem}
\begin{proof}
\proofstep{The part with $L_v+d_v$}
Use the substitution $t=M(x-y)$
from \eqref{eq:field279}. We will
use the Fourier control only for
$d_v(t)$. For $L_v(t)+d_v(t)$ the
size bound
\[
   |F(g(t/M)+gy)|\ll_{\mathcal D,M}
      (1+\|t\|_\infty/X)^{-n-1/2}\|F\|_\diamond
\]
follows from $\|g_\infty^{-1}\|\ll X$.
For $\|t\|_\infty\le X$ apply
\eqref{eq:err278} with $B=1$,
$b=0$. On the shell
$2^{j-1}X<\|t\|_\infty\le2^j X$
use $B=2^j$ in that estimate.
The total after division by $X^n$
is at most a constant times
\[
     \|F\|_\diamond\left(
       1+\sum_{j\ge1}(1+j)2^{-j/2}\right).
\]

In particular this part converges
absolutely even with the supremum
over $gy\in\mathcal D$ inside the
degree and the sum. The $d_v$
part itself is supported on
finitely many embeddings and
converges absolutely at each
one by the same pointwise decay.

\proofstep{The measure $\mathfrak m$}
Write $\mathbb T^n=\mathbb R^n/\mathbb Z^n$
and $e(x)=\exp(2\pi i x)$.
Associate to the homomorphism
$r_v$ a point $a_v\in\mathbb T^n$
such that $e_v(r_v(t))=e(a_v\cdot t)$.
The following positive measure is
independent of $\xi$ and $F$,
\[
 \mathfrak m=
 \frac1{[L:\Q]}\sum_{v\text{ finite}}
   \frac{\theta_v}{q_v}\sum_{j\ne0}\delta_{ja_v}.
\]
Put $c_n=1/(12n)$. Every cube
$Q\subseteq\mathbb T^n$ of side $c_n/X$ satisfies
$\mathfrak m(Q)\ll1$.
Indeed for center $\gamma$ put
$\alpha(t)=\mathbf1_{\mathcal B}(t)
             e(-\gamma\cdot t)/|\mathcal B|$,
with $\mathcal B$ as in
Subsection~\ref{sec:small273}. The integral
of $|\sum_t\alpha(t)e(a\cdot t)|^2$
against $\mathfrak m$ is
$\deg(\theta_v H_v(\alpha))_v\ll1$
by \eqref{eq:energy278}. For $a\in Q$,
$\Re\sum_t\alpha(t)e(a\cdot t)\ge1/2$ since
$|(a-\gamma)\cdot t|\le nc_n$
using the centered representatives.
This proves the assertion, also
for cubes crossing a coordinate
boundary.

\proofstep{Finite Fourier expansion}
For the finite variable $u_f$,
expand $F$ on the group
$M^{-1}\widehat{\mathbb Z}^{\,n}/
 M\widehat{\mathbb Z}^{\,n}$.
At $u=g(t/M)+gy$ its finite
coordinate belongs to this group.
The order of the group is
$[M^{-1}\widehat{\mathbb Z}^{\,n}:M\widehat{\mathbb Z}^{\,n}]=M^{2n}$,
so there are at most $M^{2n}$ terms of the form
\[
        F_\eta(g_\infty t/M+g_\infty y)
          \,e(\gamma_\eta\cdot t)\,\epsilon_\eta(y)
\]
with $|\epsilon_\eta(y)|=1$ and
$\gamma_\eta$ independent of $y,v$.
The functions $F_\eta$ are the
finite Fourier coefficients,
so their real transforms are
$M^{-n}\widehat F(z,\eta)$ with
representatives and signs chosen
to match the global character.
In fact the finite transform
integrates each coset with volume
$M^{-n}$ while the finite Fourier
coefficient gives it weight $M^{-2n}$.
In particular
\[
       |\widehat {F_\eta}(z)|
          \le \|F\|_\diamond (1+\|z\|_\infty)^{-n-1/2}.
\]

\proofstep{Poisson summation}
Write $A=g_\infty/M$.
Include $\omega(t)$ in the finite
phase to obtain $e(\gamma\cdot t)$
for a fixed $\gamma$ in each term.
Expanding the centered residue
indicator by nontrivial characters,
then taking absolute values, bounds
its contribution to the degree
by a sum over $\eta$ of integrals
against $\mathfrak m(da)$ of
\[
 \sup_{gy\in\mathcal D}
 \left|X^{-n}\sum_{t\in\mathbb Z^n}
           F_\eta(At+g_\infty y)e((\gamma+a)\cdot t)\right|.
\]

Real Poisson summation as proved
by the periodization argument
following \eqref{eq:squarepoisson} bounds this
integrand by
\[
 \frac{1}{X^n|\det A|}
    \sum_{m\in\mathbb Z^n}
       |\widehat {F_\eta}(A^{-\mathsf T}(m-\gamma-a))|.
\]
The translation only affects the
phase. The reverse convention for
the real Fourier character negates
the argument and gives the same
decay estimate. One has
$\|XA\|,\|(XA)^{-1}\|\ll1$, with constants depending on
the fixed data. The last bound
is therefore at most a constant
times
\[
 \|F\|_\diamond \sum_{m\in\mathbb Z^n}
       (1+X\|m-\gamma-a\|_\infty)^{-n-1/2}.
\]
Extend the translated torus measure
periodically to $\mathbb R^n$ using
half-open fundamental cubes. The
integral of the sum is bounded by
partitioning the covering space into
half-open cubes of side $c_n/X$.
Each has mass $O(1)$, also after
reflection. The sum of the upper
bounds of the weight on these
cubes is
$O_n(\sum_{k\in\mathbb Z^n}
 (1+\|k\|_\infty)^{-n-1/2})=O_n(1)$.
Indeed for $h\ge1$,
$\#\{k\in\mathbb Z^n:\|k\|_\infty=h\}=(2h+1)^n-(2h-1)^n=O_n(h^{n-1})$.
Summing over the finite Fourier
coefficients proves
\eqref{eq:weighted280}.
\end{proof}

\begin{corollary}\label{cor:origin280}
For real coefficients
$w(x)=\Re(F(gx)\overline{z_\xi(gx)})$
the array
\[
     \frac1{D_g}\sum_{x\ne0}
                        w(x)\log|\lambda(x)|_v
\]
has degree zero, and the degree
of its positive part is bounded
by $O_M(\|F\|_\diamond)$ uniformly
in $\xi$. For compactly supported
$F$ this is the limit as $T\to\infty$
of the absolute logarithmic height
divided by $TD_g$ of
\[
       \prod_{x\ne0}\lambda(x)^{\lfloor T w(x)\rfloor}.
\]
\end{corollary}
\begin{proof}
Use $\mathcal D=\{0\}$ in
Theorem~\ref{thm:weighted280}.
Absolute summability for fixed $g$
as proved there permits the product
formula term by term. For compact
support only finitely many columns
occur. Their logarithm arrays have
finite support and rounding changes
the result by at most the sum of their absolute
values divided by $TD_g$, which
tends to zero for fixed $g,L$.
\end{proof}

\subsection{One polynomial basis for all the jets}
\label{sec:jet281}

\sectionopening{In this subsection, we fix one basis of monic polynomials $P_i$, independent of the jet nodes, multiplicities and oscillations, and bound its Taylor coefficients at all nodes $c$ of bounded house simultaneously (Lemma~\ref{lem:jet281}). We then record the properties \eqref{eq:graph281}--\eqref{eq:diag281} of the height $\mathfrak h$ of a graph and deduce the bound \eqref{eq:v281} for the evaluation matrix $V$.}

We use the directions of
Theorem~\ref{thm:small273} and
a fixed positive integer $M$.
In the next sections $n$ denotes
the lattice dimension. We write
$d$ for the width denoted by $n$
in Subsection~\ref{sec:line266}.
Choose a periodic list $(x_i,y_i)$,
$i\ge0$, cycling once through
$\mathcal B^2$ in any fixed order,
and put
\[
  P_i(Z)=\prod_{0\le h<i}
             \big(Z+\lambda(y_h-x_h)\big),\qquad
  H=|\mathcal B|^2.
\]
These monic polynomials give a
basis in every degree cutoff,
independent of the jet nodes,
multiplicities and oscillations.

\begin{lemma}\label{lem:jet281}
For every $B\ge1$ there is a
nonnegative finitely supported
array $D$ of degree $O(1+\log(BM))$
such that simultaneously for all
$c$ of house at most $B$ with
$Mc\in\mathcal H$, all $i,j\ge0$
and all embeddings $v$,
\begin{equation}\label{eq:jet281}
     \left|[Z^j] P_i(c+Z)\right|_v
        \le \exp\big(iD_v+(j+H)\theta_v\big).
\end{equation}
\end{lemma}
\begin{proof}
\proofstep{Infinite places}
At infinite places take
$D_v=\log(2(B+2C))$. For
$h<i$ the constant of factor $h$ satisfies
$|c+\lambda(y_h-x_h)|_v\le B+2C$. Thus
\[
 |[Z^j]P_i(c+Z)|_v\le 2^i(B+2C)^i=\exp(iD_v).
\]
\proofstep{Finite embeddings}
At a finite embedding put
$G_v=R_v-\log|M|_v\ge0$.
By \eqref{eq:hit273},
\[
 |c+\lambda(y_h-x_h)|_v\le\exp(G_v-a_{h,v}),\qquad
 a_{h,v}=\theta_v\left(
  \mathbf1_{\{\ell_v(Mc)+M r_v(y_h-x_h)=0\}}
                       -1/q_v\right).
\]
This bound includes the case
of a zero factor constant.

Put $E_v=\theta_vH_v(\alpha)$, with $\alpha$ uniform on $\mathcal B$,
if $q_v\nmid M$, and $E_v=\theta_v$ if $q_v\mid M$. Then
\[
 \Big|\frac1H\sum_{0\le h<H}a_{h,v}\Big|\le E_v .
\]
Indeed, where $q_v\nmid M$, expand the indicator by
characters as in the proof of
Proposition~\ref{prop:inv278}
and permute the nonzero indices
by multiplication by $M$; where $q_v\mid M$ use
$|a_{h,v}|\le\theta_v$.

By Lemma~\ref{lem:energy278}
and $\theta_v\le\log q_v$ we have
$\deg E\ll1+\log M$. Full periods
and one remaining segment give
$\sum_{h<i}a_{h,v}\ge-iE_v-H\theta_v$.
For order $j\le i$ omit the constants with indices
in a set $I$ of size $j$. Since $a_{h,v}\le\theta_v$,
\[
 \sum_{\substack{h<i\\h\notin I}}(G_v-a_{h,v})
 \le iG_v-\sum_{h<i}a_{h,v}+j\theta_v
 \le i(G_v+E_v)+(j+H)\theta_v.
\]
The strong triangle inequality proves \eqref{eq:jet281}
with $D_v=G_v+E_v$. Summing over
embeddings proves the assertion.
\end{proof}

\paragraph{Heights of graphs of matrices.}
For an invertible $d$ by $d$
matrix $A$ with algebraic entries
put
\[
   \mathfrak h(A)=\frac1d h(\{(x,Ax):x\in L^d\})
\]
in the convention \eqref{eq:height142},
extending $L$ as necessary.
We have
\begin{align}
 \mathfrak h(A^{-1})&=\mathfrak h(A),&
 \mathfrak h(AB)&\le \mathfrak h(A)+\mathfrak h(B),&
 \mathfrak h(A\otimes I_e)&=\mathfrak h(A).                    \label{eq:graph281}
\end{align}
For invertible $A,A'$ of sizes $d,d'$,
$\mathfrak h(A\oplus A')=\big(d\,\mathfrak h(A)+d'\,\mathfrak h(A')\big)/(d+d')$. If
$|A_{ij}|_v\le\exp(D'_v)$ with
$D'\ge0$, then
\begin{equation}\label{eq:entry281}
            \mathfrak h(A)\le\deg D'+\tfrac12\log(1+d).
\end{equation}
For a diagonal matrix
$\mathcal D=\operatorname{diag}(a_i)$,
\begin{equation}\label{eq:diag281}
  \mathfrak h(\mathcal D)\le
   \frac{\log 2}{2}+
      \frac12\deg\left(\frac1d\sum_{i=1}^d
                                      |\log|a_i|_v|\right)_v .
\end{equation}

Indeed the full column minors of
$\binom{I_d}{A}$ are, up to sign,
all minors of $A$, including the
empty minor. Inversion swaps the
two sets of coordinates of the
graph.

For composition, list the
minors of each size in a square
matrix indexed by row and column
subsets, and form the block diagonal
sum of these matrices over sizes.
The matrix for $AB$ is the product
of those for $A,B$ by determinant
expansion. The Euclidean norm of
its entries is submultiplicative
by Cauchy--Schwarz. At a finite
embedding the maximum norm is
submultiplicative. For a direct
sum the nonzero minors of the
full column matrix are products
of full column minors of the
blocks, up to sign, with all pairs
of choices represented. Both norms
therefore multiply. This also proves
the tensor identity by simultaneous
permutation of coordinates.

For \eqref{eq:entry281}, the
logarithms of the finite minors
are at most $dD'_v$. At infinity bound
the volume by the product of the
column norms as in
\eqref{eq:arch142}. Each norm is
at most $\sqrt{1+d}\exp(D'_v)$.

For one diagonal entry the local
logarithm is $(\log|a_i|_v)^+$
at finite places and at most
$(\log|a_i|_v)^++(\log 2)/2$
at infinity. Now apply the
product formula.

Let $V$ send coefficients in the
basis $P_0,\ldots,P_{d-1}$ to
Taylor coefficients through orders
$h_c-1$ at distinct nodes $c$ as
in Lemma~\ref{lem:jet281}, where
$h_c>0$ and $\sum h_c=d$.
It is invertible since a polynomial
in its kernel is divisible by the
product of the corresponding powers
of distinct monic linear factors,
of total degree $d$. With $h_*=\max h_c$
we have
\begin{equation}\label{eq:v281}
  \mathfrak h(V)=\mathfrak h(V^{-1})
     \ll d(1+\log(BM))+(h_*+H)X^n+\log(1+d)
\end{equation}
by \eqref{eq:jet281} and
\eqref{eq:entry281}. The term
$HX^n$ can be large. It will be
divided by $TX^n$ as $T\to\infty$
at a fixed outer lattice.

\section{The arithmetic graph and matching}\label{sec:grp63}

\sectionopening{In this section, we replace the integer roots in the relation \eqref{eq:relation266} by the arithmetic roots $\lambda(x)$ of Section~\ref{sec:grp61}, bound the heights of tensor products of the resulting number-field automorphisms, and show that their reductions at the place above $p$ can serve as comparison graphs. Subsection~\ref{sec:ratio282} factors each automorphism as $T_uT_{u'}^{-1}$ with $T_s$ a diagonal matrix conjugated by jet matrices \eqref{eq:ratio282}, bounds the jet factors (Proposition~\ref{prop:ratio282}) and the tensor products (Theorem~\ref{thm:ratio282}), and gives lower bounds for the jet matrices (Propositions~\ref{prop:jetlow282} and~\ref{prop:profile282}). Subsection~\ref{sec:c33-center} centres the two diagonal terms (Corollary~\ref{cor:center282}), controls them for integer orders (Proposition~\ref{prop:round282}) and by the $S$-unit theorem (Lemma~\ref{lem:sunit282}), and compares the result with the determinant lower bound (Proposition~\ref{prop:detlow282}). Subsection~\ref{sec:match283} matches the reductions with the graphs of Subsection~\ref{sec:align267} after one constant conjugation (Proposition~\ref{prop:match283} and Corollary~\ref{cor:match283}).}

\subsection{The arithmetic graph and its two diagonal factors}
\label{sec:ratio282}

\sectionopening{In this subsection, we form the relation \eqref{eq:relation266} with roots in the number field of Theorem~\ref{thm:small273}, factor the resulting automorphism as $A=T_uT_{u'}^{-1}$ in \eqref{eq:ratio282}, and bound the height of a tensor product of such automorphisms by jet terms and two diagonal terms (Theorem~\ref{thm:ratio282}). The jet terms are bounded with Lemma~\ref{lem:jet281} and \eqref{eq:inv278} (Proposition~\ref{prop:ratio282}); Propositions~\ref{prop:jetlow282} and~\ref{prop:profile282} show that the term $d$ in these bounds cannot be removed. The diagonal terms are treated in Subsection~\ref{sec:c33-center}.}

We work over the number field
of Theorem~\ref{thm:small273}.
Let $\mathcal X,\mathcal Y$ be
finite sets of rational columns
in $M^{-1}\mathbb Z^n$ of maximum
norm at most $BX$, with $B\ge1$.
At the first set take roots
$\lambda(x)$ and at the second
$c_y=b_0+\lambda(y)$, where
$Mb_0\in\mathcal H$ and $b_0$
has house at most $B$. Assume
$\lambda(x)\ne c_y$ for all $x\in\mathcal X$ and $y\in\mathcal Y$.
Within each set the roots are
distinct by linear independence.
Use nonnegative integer orders
\[
 \sum_{x\in\mathcal X}a_x
   =\sum_{x\in\mathcal X}r_x=m,\qquad
 \sum_{y\in\mathcal Y}u_y
   =\sum_{y\in\mathcal Y}u'_y=d>0.
\]
Put
\[
 \Omega=\prod_x (Z-\lambda(x))^{a_x},\quad
 R=\prod_x (Z-\lambda(x))^{r_x},\quad
 Q=R/\Omega ,\quad
 h_*=\max_y\max\{u_y,u'_y\}.
\]
For $s=u,u'$ write $V_s$ for
the Taylor matrix of Subsection~\ref{sec:jet281}
at the nodes $c_y$ with positive
orders $s_y$. On its target define
$D_s$ to be scalar multiplication
by $Q(c_y)$ on each block and
$U_s$ to be multiplication on the
same block by
\[
          Q(c_y+t)/Q(c_y)\pmod {t^{s_y}} .
\]
Both are invertible. The latter
is unipotent triangular in the
basis of ascending powers of $t$.

Use the four divisibility spaces
of \eqref{eq:split266}, over $L$
in degrees $<m+d$, with roots as
above, and identify the flat space
of multiples of $\Omega$ with
$L^d$ by multiplying the chosen
Newton basis by $\Omega$.
Write $A$ for the automorphism
given by \eqref{eq:relation266}.
Then
\begin{equation}\label{eq:ratio282}
 A=T_u T_{u'}^{-1},\qquad
 T_s=V_s^{-1}D_s U_s V_s .
\end{equation}

Indeed, for polynomials $f',f$
in the flat coordinates, write
the intermediate multiple of
$R$ as $Rj$ with $\deg j<d$.
The two divisibilities of
$\Omega f'-Rj$ and $Rj-\Omega f$
can be divided by the unit
$\Omega$ at each relevant jet.
They give $f'=T_{u'}j$ and
$f=T_u j$, in this order.

\begin{proposition}\label{prop:ratio282}
For $s=u,u'$ one has
\begin{equation}\label{eq:cheap282}
  2\mathfrak h(V_s)+\mathfrak h(U_s)
  \ll_{B,M}
    d+(h_*+H)X^n+h_*\Big(1+\log\Big(1+\frac{2m}{h_*}\Big)\Big)
    +\log(1+d).
\end{equation}
The bound is independent of the
particular orders and nodes in
the indicated boxes.
\end{proposition}
\begin{proof}
\proofstep{The jet matrices $V_s$}
The $V_s$ term follows from
\eqref{eq:v281} since all $c_y$ have house at most $(1+C)B$ (apply Lemma~\ref{lem:jet281} with $(1+C)B$ in place of $B$) and
$Mc_y\in\mathcal H$.
\proofstep{The unipotent matrices $U_s$}
For the other term use
\eqref{eq:inv278} with $-b_0$,
enlarging the box constant to
$2BM$ since $t=M(x-y)$.
It gives a common nonnegative array
$D'$ of degree $O_{B,M}(X^n)$
such that
$|(c_y-\lambda(x))^{-1}|_v\le
 \exp(D'_v)$ for all $x,y$.
The sign of the offset in this
application comes from
$\lambda(x-y)-b_0=-(c_y-\lambda(x))$.

The local power series is
\[
 \frac{Q(c_y+t)}{Q(c_y)}
   =\prod_x\left(1+\frac{t}{c_y-\lambda(x)}\right)^{r_x-a_x}.
\]
Before cancellation there are $m$ linear factors and
$m$ reciprocals. For $m>0$
a coefficient of order $j\ge1$
is a signed sum of at most
$\binom{2m+j-1}{j}$ products of
$j$ inverses. This counts weak
compositions of $j$ among all
$2m$ factors, allowing extra
choices in the linear factors.
At a finite embedding use the
bound $\exp(jD'_v)$.
At an infinite one the additional
logarithmic contribution is at most
\[
   j(1+\log(1+2m/j)),
\]
since $\binom{2m+j-1}{j}\le(2m+j)^j/j!$ and $j!\ge(j/e)^j$ by integrating
$\log x$. This is increasing in $j$: with $t=2m/j$ its derivative in $j$
is $1+\log(1+t)-t/(1+t)>0$. So for $j\le h_*$ it is at most
$h_*(1+\log(1+2m/h_*))$.
Order zero contributes nothing, and for
$m=0$ the matrix is the identity.

Since all orders are at most $h_*-1$ and $D'\ge0$, the entries are
bounded by $\exp(h_*D'_v)$ at finite embeddings and by
$\exp(h_*D'_v+h_*(1+\log(1+2m/h_*)))$ at infinite ones. Apply
\eqref{eq:entry281}; the archimedean addition contributes exactly
$h_*(1+\log(1+2m/h_*))$ to the degree.
This proves \eqref{eq:cheap282}.
\end{proof}

The term $d$ in \eqref{eq:v281} cannot be replaced by $o(d)$ with an
implied constant independent of $M$; see Proposition~\ref{prop:jetlow282}
and the remark following it.

\begin{proposition}\label{prop:jetlow282}
Let $V$ be the Taylor matrix of Subsection~\ref{sec:jet281} at distinct nodes
$c_1,\ldots,c_k$ with orders $h_1,\ldots,h_k>0$, $\sum_jh_j=d$, in the basis
$P_0,\ldots,P_{d-1}$, and put
$\delta=\prod_{1\le l<j\le k}(c_j-c_l)^{h_lh_j}$. Then, with the columns ordered by degree and the rows ordered node by node and by ascending order, $\det V=\delta$ (for other orderings $\det V=\pm\delta$, which does not affect heights), and
\[
 \mathfrak h(V)\ \ge\ \frac1d\deg\big(\log|\delta|_v\big)^+_v .
\]
If moreover $c_j=b_0+\lambda(y_j)$ with $y_j\in M^{-1}\mathbb Z^n$ and
$\|y_j-y_l\|_\infty\le X/(eC)$ for all $j,l$, where $C$ is the constant of
Theorem~\ref{thm:small273}, then $\mathfrak h(V)\ge(d-h_*)/2$ with
$h_*=\max_jh_j$.
\end{proposition}

\begin{proof}
Both $P_0,\ldots,P_{d-1}$ and the Newton basis $Q_0,\ldots,Q_{d-1}$ attached
to the list in which $c_1$ is repeated $h_1$ times, then $c_2$ repeated
$h_2$ times, and so on, consist of monic polynomials of degrees
$0,\ldots,d-1$. So the change of basis between them is unitriangular, and
$\det V$ may be computed in the basis $(Q_i)$. Put $H_j=h_1+\cdots+h_j$.
For $i\ge H_j$ the polynomial $Q_i$ is divisible by $(Z-c_j)^{h_j}$, so its
Taylor coefficients of order $<h_j$ at $c_j$ vanish. Hence the matrix is
block lower triangular with respect to the nodes. For
$i=H_{j-1}+s$ with $0\le s<h_j$ one has $Q_i=R_j(Z)(Z-c_j)^s$ with
$R_j=\prod_{l<j}(Z-c_l)^{h_l}$, and the coefficient of $t^r$ in
$R_j(c_j+t)t^s$ vanishes for $r<s$ and equals $R_j(c_j)$ for $r=s$. So the
diagonal block of node $j$ is triangular with determinant
$R_j(c_j)^{h_j}=\prod_{l<j}(c_j-c_l)^{h_lh_j}$, and $\det V=\delta$.

The graph of $V$ has the basis matrix $\binom{I_d}{V}$. Among its full
minors are $\det I_d=1$ and $\det V=\delta$. In \eqref{eq:height142},
$\log\|\sigma c\|_2\ge\log\max(1,|\sigma\delta|)=(\log|\sigma\delta|)^+$ at
every complex embedding, and
$-\min_Iv_\tau(c_I)\log p\ge-\min(0,v_\tau(\delta))\log p
=(\log|\delta|_\tau)^+$ at every finite embedding, since $|p|_\tau=p^{-1}$.
Summing gives $d\,\mathfrak h(V)\ge\deg(\log|\delta|_v)^+_v$.

For the last assertion, $\lambda$ is $\mathbb Q$-linear, so
$c_j-c_l=\lambda(y_j-y_l)$, and Theorem~\ref{thm:small273}, applied to
$M(y_j-y_l)$ and divided by $M$, gives
$|\sigma(c_j-c_l)|\le C\|y_j-y_l\|_\infty/X\le e^{-1}$ at every complex
embedding $\sigma$. Hence $\log|\sigma\delta|\le-\sum_{l<j}h_lh_j$ for all
$[L:\Q]$ complex embeddings. By \eqref{eq:norm142} the array
$(\log|\delta|_v)_v$ has degree zero, so
\[
 \deg(\log|\delta|_v)^+_v=\deg(\log|\delta|_v)^-_v
 \ge\frac1{[L:\Q]}\sum_\sigma(-\log|\sigma\delta|)\ge\sum_{l<j}h_lh_j
 =\frac{d^2-\sum_jh_j^2}2\ge\frac{d(d-h_*)}2 .
\]
Divide by $d$.
\end{proof}

So for clustered nodes the quantity $e_i$ of Theorem~\ref{thm:ratio282}
satisfies $e_i\ge2(d_i-h_{*,i})$, since it contains $2\mathfrak h(V_s)$ for
both jet lists. In the regime following Theorem~\ref{thm:ratio282} the lower limit of
the defect $e_i/(TX^n)$ of the factorisation \eqref{eq:ratio282} is then at
least $2b-2c/X^n$. Clustering forces $d\le(MX/(eC)+1)^nh_*$, so in this
regime $b\le c\,(M/(eC)+1/X)^n$.

The lower bound therefore does not
separate the term $b$ from the term $c$ in $O_{B,M}(b+c\,(1+\log(1+2w/c)))$; it shows only that the bound cannot hold in the form $K\,c\,(1+\log(1+2w/c))$ with $K$ independent of $M$: for $K'$ clustered nodes of equal order and $w/c$ bounded (for instance $m=0$, $w=0$), $b=K'c/X^n$ with $K'\asymp(MX/(eC))^n$, so $b/c\to\infty$ as $M\to\infty$.

For sharpness in \eqref{eq:v281}, fix the directions, $X$ and
$t\in\mathbb Z^n$ with $a=\lambda(t)\ne0$. Vary only the denominator
$M$ through primes at which $a$ is a unit at every embedding above $M$,
excluding just finitely many primes. Take $d=\lfloor M/(eC\|t\|_\infty)\rfloor$
simple nodes $c_j=ja/M$, $1\le j\le d$. Then $Mc_j\in\mathcal H$ and
the house of $c_j$ is at most $1$ by Theorem~\ref{thm:small273}.
Since $d<M$, $|c_j-c_l|_v=M$ for $j\ne l$ at each
embedding $v$ above $M$. These embeddings alone contribute
$\binom d2\log M$ to the normalized positive degree of $\delta$.
Thus $\mathfrak h(V)\ge (d-1)\log M/2$. With $B=h_*=1$ and $H$ fixed,
the additive terms are $O(1+\log d)$, ruling out $o(d)$ in place of
$d$ in the first term uniformly in $M$. This concerns the factorisation
only, not the height of the tensor product itself.

When the nodes are spread over the box, the differences $c_j-c_l$ may
have large archimedean conjugates and the archimedean argument above gives
no lower bound.

For a fixed set of nodes and orders growing in fixed proportions $\nu$,
the first inequality of Proposition~\ref{prop:jetlow282} gives growth of
order $d$ whenever the quantity $Q(\nu)$ below is positive, and nothing
when it vanishes, for instance when every difference $c_j-c_l$ is a root of
unity.

For $x\ne0$ write $h(x)=\deg(\log|x|_v)^+_v$
for its absolute logarithmic height (with $\max(1,|\cdot|)$ at infinity,
not the Euclidean convention of \eqref{eq:height142}); by Kronecker's theorem
\cite{BG}, $h(x)=0$ only if $x$ is a root of unity.

\begin{proposition}\label{prop:profile282}
Fix distinct $c_1,\ldots,c_k\in L$ and real $\nu_1,\ldots,\nu_k\ge0$, not
all zero. For $T\ge1$ let $h_j(T)\ge0$ be integers with $h_j(T)/T\to\nu_j$
as $T\to\infty$, and let $V_T$ be the Taylor matrix of
Subsection~\ref{sec:jet281} at the nodes $c_j$ with $h_j(T)>0$, with these orders (this is defined for all large $T$,
since $\sum_j\nu_j>0$).
Put
\[
 Q(\nu)=\deg\Big(\sum_{1\le l<j\le k}\nu_l\nu_j\log|c_j-c_l|_v\Big)^+_v .
\]
Then
\[
 \liminf_{T\to\infty}\frac{\mathfrak h(V_T)}T\ \ge\ \frac{Q(\nu)}{\sum_j\nu_j}.
\]
If $\nu=m/q$ with integers $m_j\ge0$ and $q\ge1$, then
$Q(\nu)=q^{-2}h\big(\prod_{l<j}(c_j-c_l)^{m_lm_j}\big)$, which is positive
unless this product is a root of unity.
\end{proposition}

\begin{proof}
Write $g_{jl}=(\log|c_j-c_l|_v)_v$. These finitely many arrays vanish off a
fixed finite set $E$ of embeddings, which does not depend on $T$. Nodes with
$h_j(T)=0$ contribute the factor $1$ to the product in
Proposition~\ref{prop:jetlow282}. So that proposition gives
$d_T\,\mathfrak h(V_T)\ge\deg(f_T)^+$, where
$f_T=\sum_{l<j}h_l(T)h_j(T)g_{jl}$ and $d_T=\sum_jh_j(T)$. Put
$f=\sum_{l<j}\nu_l\nu_jg_{jl}$. Pointwise $|a^+-b^+|\le|a-b|$, so
\[
 \big|\deg(f_T)^+-T^2\deg f^+\big|\le\sum_{l<j}
   \big|h_l(T)h_j(T)-T^2\nu_l\nu_j\big|\,\deg|g_{jl}|=o(T^2),
\]
since each $\deg|g_{jl}|$ is a fixed finite number (a sum over $E$). As
$d_T=T(\sum_j\nu_j+o(1))$, dividing gives the first assertion. For
$\nu=m/q$ one has $f=q^{-2}(\log|\alpha|_v)_v$ with
$\alpha=\prod_{l<j}(c_j-c_l)^{m_lm_j}\ne0$, so
$Q(\nu)=q^{-2}h(\alpha)$, and Kronecker's theorem gives the last
assertion.
\end{proof}

For every $\nu$, $Q(\nu)=0$ if and only if $\sum_{l<j}\nu_l\nu_j\log|c_j-c_l|_v=0$ at every embedding $v$, since this array has degree zero. For irrational $\nu$ we do not decide when this happens, and no positivity is claimed.

In the regime
following Theorem~\ref{thm:ratio282}, with a fixed set of nodes and orders $u_y(T)/T\to\nu_y$, $u'_y(T)/T\to\nu'_y$,
where $\sum_y\nu_y=\sum_y\nu'_y>0$ (the two sums agree since both order
lists sum to $d$), the defect of the factorisation
\eqref{eq:ratio282} therefore satisfies
$\liminf_Te_i/T\ge2Q(\nu)/\sum\nu+2Q(\nu')/\sum\nu'$, which is positive for
rational $\nu$ and $\nu'$ unless both products $\prod(c_y-c_{y'})^{m_ym_{y'}}$ and
$\prod(c_y-c_{y'})^{m'_ym'_{y'}}$, for $\nu=m/q$ and $\nu'=m'/q'$, are roots
of unity. The
constants depend on the configuration and are not uniform in $X$, $M$ or
$\nu,\nu'$.

Since the set of nodes is finite at fixed $X$ and $M$, $h_*\ge d/K$
with $K$ the number of nodes, so here too the terms $b$ and $c$ of the
regime are comparable up to constants depending on $B$, $M$ and $X$ (indeed every admissible $c$ satisfies $c\ge bX^n/K$, and the choice $c=\limsup h_*/T$ satisfies $c\le bX^n$).

\begin{theorem}\label{thm:ratio282}
Take $l$ such automorphisms $A_i$
and a nonzero algebraic scalar $a$,
all in a common number field.
For the $i$-th graph sample a node
$Y_i$ with probability $u_{i,y}/d_i$
and a node $Y'_i$ with probability
$u'_{i,y}/d_i$, independently over
the indices. At an embedding $v$
put
\[
 S_{i,v}(y)=\log|Q_i(c_{i,y})|_v.
\]
Let $e_i$ be the sum over the
two jet lists of the left side of
\eqref{eq:cheap282}. Then
\begin{align}
 \mathfrak h\left(a^{-1}
          \bigotimes_{i=1}^l A_i\right)
 &\le\sum_{i=1}^l e_i+\log 2                         \notag\\
 &\quad+\tfrac12\deg\left(\mathbb E
   \left|\sum_i S_{i,v}(Y_i)-\log|a|_v\right|\right)_v
                                                        \notag\\
 &\quad+\tfrac12\deg\left(\mathbb E
             \left|\sum_i S_{i,v}(Y'_i)\right|\right)_v .
                                                       \label{eq:tensor282}
\end{align}
The bound is unchanged if every
graph space is enlarged with an
identity tensor factor. More
generally, for every factorisation
$a=a_1a_2$ into nonzero numbers of
the common field,
\eqref{eq:tensor282} holds with
$\log|a|_v$ replaced by
$\log|a_1|_v$ and with the last
term replaced by
$\frac12\deg\big(\mathbb E\,
 |\sum_iS_{i,v}(Y'_i)+\log|a_2|_v|\big)_v$.
\end{theorem}
\begin{proof}
Factor the tensor product by
\eqref{eq:ratio282}, grouping the
matrices of each type together,
in their original order. In the first group of diagonal
matrices insert the scalar
$a_1^{-1}$, and in the second
group the scalar $a_2^{-1}$; this
is possible since scalars commute
with all factors, and the first
statement is the case $a_1=a$,
$a_2=1$.

For a tensor of matrices
$B_i$ one has
$\mathfrak h(\bigotimes B_i)\le
  \sum_i\mathfrak h(B_i)$
by writing $\bigotimes_iB_i$ as the product of the matrices $I\otimes\cdots\otimes B_i\otimes\cdots\otimes I$, each equal to $B_i\otimes I$ up to a simultaneous permutation of coordinates, which permutes the minors of the graph and so preserves $\mathfrak h$, and applying \eqref{eq:graph281}. Apply this
estimate only to the groups of
$V_s,U_s$ and their inverses.
The remaining two groups are
diagonal. In the first, the
logarithm at an index sampled
uniformly from the diagonal has
the distribution of $\sum_i S_{i,v}(Y_i)-\log|a_1|_v$.
The inverse group, multiplied
by $a_2^{-1}$, has logarithm
$-\sum_i S_{i,v}(Y'_i)-\log|a_2|_v$
in law, whose absolute value is
$|\sum_iS_{i,v}(Y'_i)+\log|a_2|_v|$.
Apply \eqref{eq:diag281} to each
group. The identity assertion
follows from \eqref{eq:graph281}.
\end{proof}

For instance, if $X$ is fixed,
$d/(TX^n)\to b>0$,
$\limsup m/(TX^n)\le w$, and
$\limsup h_*/T\le c$ as
$T\to\infty$, the upper limit
of the defect $e_i/(TX^n)$ in
this graph is
\[
        O_{B,M}\big(b+c\,(1+\log(1+2w/c))\big),
\]
where the implied constant depends only on $B$ and $M$ (and the fixed
data), not on $X\ge1$, and where $c\,(1+\log(1+2w/c))$ is read as $0$ for
$c=0$. Indeed
$h_*(1+\log(1+2m/h_*))$ is increasing in $h_*$ and in $m$, so its upper
limit divided by $TX^n$ is at most $cY^{-1}(1+\log(1+2wY/c))$ with $Y=X^n\ge1$ (for $c=0$ the upper limit is $0$, since
$h_*\le\epsilon T$ eventually for every $\epsilon>0$ and $\epsilon(1+\log(1+2(w+1)Y/\epsilon))\to0$ as $\epsilon\to0$; when $b>0$ this case does not occur, since $h_*\ge d/K$ with $K$ the number of nodes), and $\log(1+aY)\le\log(1+a)+\log Y$, $\log Y\le Y/e$ give
$Y^{-1}(1+\log(1+aY))\le2+\log(1+a)$. The term $HX^n/(TX^n)$ tends to
zero. For $c=O(b)$ and $w=O(b)$ the defect is therefore $O_{B,M}(b)$, with
no limit in $X$ required.

Computations in a model case ($n=1$, $L=\Q$, $\lambda(t)=t/X$, $\Omega=(Z-\lambda(x_1))^m$,
$R=(Z-\lambda(x_2))^m$ and one node of order $s$) suggest that, for small
fixed $s$ and growing $m$, the logarithmic term has the right order in $m$
there, with $\mathfrak h(U_s)$ growing like $\frac s4\log m+O_s(1)$; this
is numerical evidence in a toy model, not a proof.

The improvement from grouping the diagonal factors (a single $\log2$ and centred, independent sums) is not available if one bounds
the two diagonal contributions for every
factor separately.

\subsection{Centred diagonal terms and the determinant bound}
\label{sec:c33-center}

\sectionopening{In this subsection, we bound the two diagonal terms of \eqref{eq:tensor282} by means and variances (Corollary~\ref{cor:center282}), extend Theorem~\ref{thm:weighted280} to an offset $b_0$ (Proposition~\ref{prop:offset282}), and bound the means uniformly in the frequency for integer orders obtained by rounding Fourier weights (Proposition~\ref{prop:round282} and Corollary~\ref{cor:round282}). A choice of the scalar given by the $S$-unit theorem makes the mismatch terms bounded (Lemma~\ref{lem:sunit282}), and the determinant gives a lower bound which differs from the upper bound by at most the jet term and a constant (Proposition~\ref{prop:detlow282}).}

The two diagonal terms of \eqref{eq:tensor282} can be centred.
For an embedding $v$ put
\[
 \mu_{i,v}=\mathbb E\,S_{i,v}(Y_i),\quad
 \mu'_{i,v}=\mathbb E\,S_{i,v}(Y'_i),\quad
 \sigma_{i,v}^2=\operatorname{Var}S_{i,v}(Y_i),\quad
 \sigma'^2_{i,v}=\operatorname{Var}S_{i,v}(Y'_i).
\]

\begin{corollary}\label{cor:center282}
In Theorem~\ref{thm:ratio282},
\begin{align*}
 \mathfrak h\Big(a^{-1}\bigotimes_{i=1}^lA_i\Big)
 &\le\sum_{i=1}^le_i+\log2
   +\deg\Big(\sum_i\mu_{i,v}-\log|a|_v\Big)^+_v
   +\deg\Big(\sum_i\mu'_{i,v}\Big)^+_v\\
 &\quad+\tfrac12\deg\Big(\big(\textstyle\sum_i\sigma_{i,v}^2\big)^{1/2}
        +\big(\sum_i\sigma'^2_{i,v}\big)^{1/2}\Big)_v .
\end{align*}
In particular, for $A_i=A$ and $a=a_0^l$ with $a_0$ a nonzero algebraic
number,
\[
 \limsup_{l\to\infty}\frac1l\,\mathfrak h\big(a_0^{-l}A^{\otimes l}\big)
   \le e+\deg(\mu_v-\log|a_0|_v)^+_v+\deg(\mu'_v)^+_v ,
\]
where $e,\mu,\mu'$ are the common values. The two variance terms contribute $O_A(l^{1/2})$ and disappear after
division by $l$. More generally, if $a_0=\alpha\beta$ with $\alpha,\beta$
nonzero algebraic numbers in the common field, the same bound holds with
the last two terms replaced by
$\deg(\mu_v-\log|\alpha|_v)^+_v+\deg(\mu'_v+\log|\beta|_v)^+_v$.
\end{corollary}

\begin{proof}
For a real random variable $Z$ of finite variance and real $\alpha$,
\[
 \mathbb E|Z-\alpha|\le|\mathbb EZ-\alpha|+\mathbb E|Z-\mathbb EZ|
 \le|\mathbb EZ-\alpha|+(\operatorname{Var}Z)^{1/2}.
\]
By independence over $i$,
\[
 \operatorname{Var}\!\left(\sum_i S_{i,v}(Y_i)\right)
 =\sum_i\sigma_{i,v}^2,
\]
and similarly for the $Y'_i$. Since $\deg$ is a
normalised sum over embeddings, it is linear and monotone on finitely
supported arrays. We apply the pointwise bound before taking $\deg$, and
\eqref{eq:tensor282} gives the bound with $\frac12\deg|\cdot|$ in place
of $\deg(\cdot)^+$.

Each $Q_i(c_{i,y})$ is a nonzero algebraic number, since the two root sets are disjoint, so
by the product formula the array $(S_{i,v}(y))_v$ has degree zero for every
$y$, and hence so do $(\mu_{i,v})_v$ and $(\mu'_{i,v})_v$; likewise
$(\log|a|_v)_v$. For an array $f$ of degree zero, $|f|=2f^+-f$ gives
$\frac12\deg|f|=\deg f^+$. In the special case the sums of variances
grow linearly in $l$, and their square roots grow like $l^{1/2}$. For the
last assertion apply the general form of Theorem~\ref{thm:ratio282} with
$a_1=\alpha^l$ and $a_2=\beta^l$; the array $(\mu'_v+\log|\beta|_v)_v$ again
has degree zero.
\end{proof}

The mismatch terms are degrees of positive parts of arrays of degree
zero. Here
$\mu_{i,v}=\sum_y\frac{u_{i,y}}{d_i}\sum_x(r_{i,x}-a_{i,x})\log|\lambda(x-y)-b_0|_v$,
and similarly for $\mu'_{i,v}$ with the orders $u'$. When $b_0=0$ and the
differences $r_x-a_x$ are roundings of $TD_g$ times real Fourier weights
$w(x)$ as in Corollary~\ref{cor:origin280}, this is an average over shifts
$y$ of arrays controlled uniformly in the frequency by
Theorem~\ref{thm:weighted280}, with $\mathcal D$ a box containing
$g\mathcal Y$, up to the rounding and truncation errors. The case
$b_0\ne0$ is covered by the following variant.

\begin{proposition}\label{prop:offset282}
Let $b_0\in L$ with $Mb_0\in\mathcal H$ and house at most $B_0$. Replace
$\mathcal L_v(x)$ in \eqref{eq:field279} by
\[
 \mathcal L^{b_0}_v(x)=\log|\lambda(x)-b_0|_v\quad(\lambda(x)\ne b_0),
 \qquad \mathcal L^{b_0}_v(x)=0\quad(\lambda(x)=b_0),
\]
and write $\mathcal P^{b_0}_{\xi,\mathcal D}$ for the resulting quantity.
Then \eqref{eq:field279} and \eqref{eq:weighted280} hold for
$\mathcal P^{b_0}_{\xi,\mathcal D}$, with implicit constants depending also
on $B_0$ and still independent of $\xi$.
\end{proposition}

\begin{proof}
In the substitution $t=M(x-y)$ one has $\lambda(x-y)-b_0=b+\lambda(t/M)$
with $b=-b_0$. Then $Mb\in\mathcal H$ (also if $M$ is enlarged to a
multiple as in \eqref{eq:field279}), $b$ has house at most $B_0$, and
$\mathcal L^{b_0}_v(x-y)=L_v(t)$ in the notation of
Proposition~\ref{prop:inv278}, including the zero convention.
Proposition~\ref{prop:inv278} and Theorem~\ref{thm:wave279} are stated for
such $b$. For \eqref{eq:field279} apply Theorem~\ref{thm:wave279} with
$B=\max(B_0,B_1)$, where $B_1X$ bounds $\|t\|_\infty$ on the support.

For
\eqref{eq:weighted280} repeat its proof. In the size estimate use \eqref{eq:err278} with $b=-b_0$, with
$B=\max(1,B_0)$ on $\|t\|_\infty\le X$ and with $B=\max(2^j,B_0)$ on the
shell $2^{j-1}X<\|t\|_\infty\le2^jX$. The terms with $2^j<B_0$ are finitely many, and they
contribute $O_{B_0,M}(\|F\|_\diamond)$. The remaining terms are bounded as
before.

In the Fourier part the centred indicator is now that of
$\ell_v(Mb)+r_v(t)=0$. Its expansion by the nontrivial characters
$j\in\mathbb F_{q_v}^\times$ carries the extra factors
$e_v(j\ell_v(Mb))$, as in the proof of Theorem~\ref{thm:wave279}. These
have modulus one and disappear when absolute values are taken, so the
measure $\mathfrak m$ and the rest of the argument are unchanged.
\end{proof}

In the application above, $\lambda(x-y)-b_0=\lambda(x)-c_y\ne0$ for all
$(x,y)\in\mathcal X\times\mathcal Y$, since the two root sets are disjoint.
So the zero convention is not used in $\mu_{i,v}$ and $\mu'_{i,v}$
themselves.

The orders must be nonnegative integers with $\sum_xr_x=\sum_xa_x$, while
Fourier weights are real and need not sum to zero. The next statement
controls both discrepancies uniformly in the frequency.

Fix the data of
\eqref{eq:field279}, assume also $\|g_\infty\|\ll X^{-1}$ as in
Theorem~\ref{thm:weighted280}, and take $b_0$ as in
Proposition~\ref{prop:offset282}. Let
$F$ be a compactly supported test as in Theorem~\ref{thm:weighted280}, with
real support of radius $A\ge1$, and fix a real-valued auxiliary test $\varphi$ of
the same kind with $\Phi=\sum_{x\in\Q^n}\varphi(gx)\ne0$. Put
\[
 w(x)=\Re\big(F(gx)\overline{z_\xi(gx)}\big),\qquad
 W=\sum_xw(x),\qquad
 \tilde w(x)=w(x)-\frac W\Phi\,\varphi(gx),
\]
so that $\sum_x\tilde w(x)=0$, the sums being finite.

\begin{proposition}\label{prop:round282}
For $T>0$ there are integers $k_x$, supported on the finite set $S$ of
columns $x$ with $\tilde w(x)\ne0$, such that $|k_x-T\tilde w(x)|\le1$ and
$\sum_xk_x=0$. Put $r_x=k_x^+$ and $a_x=k_x^-$. For any probability
weights $p_y$ on a finite set $\mathcal Y$ with $g\mathcal Y\subseteq\mathcal
D$, and with $\lambda(x)\ne b_0+\lambda(y)$ for $x\in S$, $y\in\mathcal Y$,
put
\[
 \mu_v=\sum_yp_y\sum_xk_x\log|\lambda(x-y)-b_0|_v .
\]
Then $(\mu_v)_v$ has degree zero and
\[
 \frac{\deg(\mu_v)^+_v}{TD_g}
 \ll_{\mathcal D,M,B_0}
 \|F\|_\diamond+\frac{|W|}{|\Phi|}\|\varphi\|_\diamond
   +\frac{(A'X)^n(1+\log A'+X^n)}{TD_g},
\]
where $A'$ is the larger of the support radii of $F$ and $\varphi$. The
implicit constant is independent of $\xi$ and $T$.
\end{proposition}

\begin{proof}
\proofstep{The integers $k_x$}
If $S$ is empty take all $k_x=0$. Otherwise write $T\tilde w(x)=n_x+f_x$ with $n_x=\lfloor T\tilde w(x)\rfloor$ and
$0\le f_x<1$ on $S$. Then $\delta=-\sum_xn_x=\sum_xf_x$ is an integer with
$0\le\delta<|S|$. Choose $I\subseteq S$ with $|I|=\delta$. Then
\[
 k_x=n_x+\mathbf1_I(x),\qquad
 \sum_x k_x=0,\qquad |k_x-T\tilde w(x)|=|\mathbf1_I(x)-f_x|\le1.
\]
Each array
$(\log|\lambda(x-y)-b_0|_v)_v$ has degree zero by the product formula, so
$\mu$ does as well.

\proofstep{The two terms}
Write $\epsilon_x=k_x-T\tilde w(x)$. Pointwise in $v$,
$(f+g)^+\le f^++|g|$ and $(\sum_yp_yf_y)^+\le\sup_y|f_y|$ give
\[
 \mu_v^+\le T\sup_y\Big|\sum_x\tilde w(x)\mathcal L^{b_0}_v(x-y)\Big|
   +\sup_y\sum_{x\in S}|\mathcal L^{b_0}_v(x-y)| .
\]

By the definition of $\tilde w$ and Proposition~\ref{prop:offset282} with
\eqref{eq:weighted280}, the degree of the first term is at most
$TD_g(\mathcal P^{b_0}_{\xi,\mathcal D}(F)
 +|W/\Phi|\,\mathcal P^{b_0}_{0,\mathcal D}(\varphi))
 \ll TD_g(\|F\|_\diamond+|W/\Phi|\|\varphi\|_\diamond)$. The zero
convention does not enter $\mu$ by the hypothesis on $\mathcal Y$, so
$\mathcal L^{b_0}_v$ agrees with the logarithms used in $\mu$.

For the
second term, with $t=M(x-y)$ as in Proposition~\ref{prop:offset282}, all
differences lie in a box $\|t\|_\infty\le B'X$ with
$B'\ll_{\mathcal D,M,B_0}A'$, and $b=-b_0$. The supremum over $y$ is at most
the sum over that box of $|L_v(t)|\le|L_v(t)+d_v(t)|+|d_v(t)|$. Here
$|d_v|\le\theta_v$, and $\deg\theta\le C_1X^n$ by \eqref{eq:prime276}, so
the $d_v$ terms contribute $O((B'X)^nX^n)$. Applying \eqref{eq:err278}
with $B=\max(B',B_0)$ to the rest bounds the degree of the second term by
$O((B'X)^n(1+\log(B'M)+X^n))$. Divide by $TD_g$.
\end{proof}

Thus, as $T\to\infty$ with $X$ and $A'$ fixed, $\deg(\mu)^+/(TD_g)$ is
at most $O(\|F\|_\diamond+|W/\Phi|\|\varphi\|_\diamond)+o(1)$, with
constants uniform in $\xi$; the $o(1)$ term is not uniform in $X$.
Explicitly, the error term divided by the main scale is
$O(A'^n(1+\log A'+X^n)/T)$, since $D_g=X^n$. It is $o(1)$ whenever $A'$
stays bounded and $X^n=o(T)$; in particular in any iterated limit with
$T\to\infty$ first.

\begin{corollary}\label{cor:round282}
There is $X_1$, depending on $\varphi$, $M$ and the implicit constant in
$\|g_\infty\|\ll X^{-1}$, such that if $\widehat\varphi(0)\ne0$ and
$X\ge X_1$, then $|\Phi|\ge\frac12D_g|\widehat\varphi(0)|$ and
$|W|\ll D_g\|F\|_\diamond$ uniformly in $\xi$. Hence in
Proposition~\ref{prop:round282}
\[
 \frac{\deg(\mu_v)^+_v}{TD_g}\ll_{\mathcal D,M,B_0}
 \|F\|_\diamond\Big(1+\frac{\|\varphi\|_\diamond}{|\widehat\varphi(0)|}\Big)
 +\frac{A'^n(1+\log A'+X^n)}{T},
\]
with an implicit constant independent of $\xi$, $T$ and $X\ge X_1$.
\end{corollary}

\begin{proof}
\proofstep{The Poisson formula}
By the Poisson summation formula over $\Q^n\subset\A^n$ (the coset
argument following \eqref{eq:squarepoisson}, valid in every dimension),
applied to the test $u\mapsto f(u)\chi(-a^{\mathsf T}u)$, whose transform is
$\widehat f(\cdot+a)$, and using $|\det g|_{\A}^{-1}=D_g$ since
$g_f\in\mathrm{GL}_n(\widehat{\mathbb Z})$, for a test $f$ of level dividing
$M$ and $a\in\A^n$,
\[
 \frac1{D_g}\sum_{x\in\Q^n}f(gx)\chi(-a^{\mathsf T}gx)
   =\sum_{z\in\Q^n}\widehat f(a+g^{-\mathsf T}z).
\]
The factor $\overline{z_\xi(gx)}$ has this form for a suitable $a$
depending on $\xi$, namely $a=J^{\mathsf T}\xi$.

\proofstep{Separation of the dual points}
A term on the right is nonzero only if the finite
component of $a+g^{-\mathsf T}z$ lies in $M^{-1}\widehat{\mathbb Z}^{\,n}$.
Since $g_f\in\mathrm{GL}_n(\widehat{\mathbb Z})$, these $z$ form a coset of
$M^{-1}\mathbb Z^n$, possibly empty. For distinct such $z,z'$,
$\|g_\infty^{-\mathsf T}(z-z')\|_\infty\ge\|z-z'\|_\infty/\|g_\infty^{\mathsf T}\|
 \ge c_0X/M$, where $c_0>0$ depends on $n$ and the implicit constant. So
the real components $u_z$ of the points $a+g^{-\mathsf T}z$ are
$c_0X/M$-separated, and $|\widehat f(a+g^{-\mathsf T}z)|\le\|f\|_\diamond
(1+\|u_z\|_\infty)^{-n-1/2}$. For $c_0X/M\ge1$ each unit cube contains at
most $O_n(1)$ of the $u_z$. Hence the right side is $O_n(\|f\|_\diamond)$, since a
$1$-separated set has $O_n((1+k)^{n-1})$ points with
$k\le\|u\|_\infty<k+1$ and $\sum_k(1+k)^{n-1}(1+k)^{-n-1/2}<\infty$. With $f=F$ this gives
$|W|\le\big|\sum_xF(gx)\overline{z_\xi(gx)}\big|\ll D_g\|F\|_\diamond$.
\proofstep{The lower bound for $|\Phi|$}
With $f=\varphi$ and $a=0$, the term $z=0$ is $\widehat\varphi(0)$. Every
other term has $\|u_z\|_\infty\ge c_0X/M$, so the remaining sum is
$O_n(\|\varphi\|_\diamond(c_0X/M)^{-1/2})$, by summing over dyadic shells
in which a $c_0X/M$-separated set has $O_n((2^j)^n)$ points of norm at most
$2^jc_0X/M$. Choose $X_1\ge M/c_0$ so that this is at most
$\frac12|\widehat\varphi(0)|$ for $X\ge X_1$. Insert both bounds in
Proposition~\ref{prop:round282}.
\end{proof}

So, in the regime $X\ge X_1$, $A'=O(1)$ and $X^n=o(T)$, and with $\varphi$
fixed, integer balanced orders give mismatch terms
$\deg(\mu_v)^+_v/(TD_g)$ of size $O(\|F\|_\diamond)+o(1)$, uniformly in
the frequency.

\begin{lemma}\label{lem:sunit282}
Let $L$ be a number field and $S$ a finite set of places of $L$ containing
the archimedean ones. There is $C(L,S)$ with the following property. Let
$f$ be a real array on the embeddings of $L$, as in
Subsection~\ref{sec:small273}, which is constant on the embeddings inducing each
place, vanishes at the embeddings over places outside $S$, and has
$\deg f=0$. Then there is an $S$-unit $a\in L^\times$ with
$|f_v-\log|a|_v|\le C(L,S)$ at every embedding $v$, and moreover $\deg\,|f_v-\log|a|_v|_v\le C(L,S)$, hence also $\deg(f_v-\log|a|_v)^+_v\le C(L,S)$.
\end{lemma}

\begin{proof}
For a place $w$ let $n_w$ be the number of embeddings inducing it, so that
$n_w=1,2,[L_w:\Q_q]$ for real, complex and finite places over $q$; all
embeddings inducing $w$ give the same absolute value $|\cdot|_w$, and
$\|\cdot\|_w=|\cdot|_w^{n_w}$ is the normalised absolute value at $w$.
The arrays in the statement are the vectors $(f_w)_{w\in S}$ with
$\sum_{w\in S}n_wf_w=0$, forming a hyperplane $H_S\subset\mathbb R^S$, and
$\deg f=[L:\Q]^{-1}\sum_{w\in S}n_wf_w$. For an $S$-unit $a$ the array
$(\log|a|_v)_v$ is of this kind: it is constant on the embeddings over each
place, vanishes off $S$, and has degree zero by \eqref{eq:norm142}.

The
linear isomorphism $(f_w)\mapsto(n_wf_w)$ carries $H_S$ onto the trace-zero
hyperplane and $(\log|a|_w)_w$ onto $(\log\|a\|_w)_w$. By Dirichlet's
$S$-unit theorem \cite{Neu}, the vectors $(\log\|a\|_w)_{w\in S}$ for
$S$-units $a$ form a lattice of rank $|S|-1$ in that hyperplane. Hence the
vectors $(\log|a|_w)_w$ form a lattice $\Lambda$ of full rank in $H_S$.

Let
$C_0$ be the covering radius of $\Lambda$ for the maximum norm and choose
$a$ with $\max_{w\in S}|f_w-\log|a|_w|\le C_0$; off $S$ both arrays
vanish. For $g=f-\log|a|$ we get
$\deg g^+\le\deg|g|=[L:\Q]^{-1}\sum_{w\in S}n_w|g_w|\le|S_0|\,C_0$, where $S_0$ is
the set consisting of $\infty$ and the rational primes below $S$, because
$\sum_{w\mid q}n_w=[L:\Q]$ for each $q\in S_0$. Take
$C(L,S)=|S_0|\,C_0\ge C_0$.
\end{proof}

In Corollary~\ref{cor:center282} with the orders of
Proposition~\ref{prop:round282}, take $f=\mu$ and apply the lemma with the
following set $S_\mu$ of places, not to be confused with the set $S$ of
columns in Proposition~\ref{prop:round282}: $S_\mu$ consists of the
archimedean places and the places $w$ with $|\lambda(x-y)-b_0|_w\ne1$ for
some $y\in\mathcal Y$ and some column $x$ with $F(gx)\ne0$ or
$\varphi(gx)\ne0$ and $\lambda(x-y)\ne b_0$. These finitely many columns give
finitely many nonzero values, so $S_\mu$ is finite. Here $L$ is the field of Theorem~\ref{thm:small273}, which contains all
$\lambda(x)$, $b_0$ and the values $Q(c_y)$. The set $S_\mu$ depends on
$L$, $\lambda$, $b_0$, $g$, $\mathcal Y$ and the supports of $F$ and
$\varphi$, but not on the orders, on $T$ or on the frequency $\xi$; in
particular it is independent of $T$ when the set of nodes $\mathcal Y$ is kept
fixed.

Since $k_x\ne0$ only where
$\tilde w(x)\ne0$, hence only where $F(gx)\ne0$ or $\varphi(gx)\ne0$, and
there $\lambda(x-y)\ne b_0$ by the hypothesis of
Proposition~\ref{prop:round282}, $\mu$ vanishes off $S_\mu$. The array $\mu'$ is formed from the same integers $k_x$ and
the same nodes, with the weights $u'_y/d$ in place of $u_y/d$, so it also
vanishes off $S_\mu$; both are constant on the embeddings over each place.

Applying the lemma to $f=\mu$ and to $f=-\mu'$, and using
$\deg g^+=\deg(-g)^+$ for arrays $g$ of degree zero, gives $\alpha,\beta$,
depending on $T$ and $\xi$, with
\[
 \deg(\mu_v-\log|\alpha|_v)^+_v+\deg(\mu'_v+\log|\beta|_v)^+_v
   \le 2C(L,S_\mu),
\]
uniformly in $T$ and $\xi$. For fixed $T$ and $\xi$ the orders, and hence
$A$, $\alpha$ and $\beta$, are fixed as $l\to\infty$. So with
$a_0=\alpha\beta$ in the general form of Corollary~\ref{cor:center282} both mismatch terms in the limit bound are $O_{L,S_\mu}(1)$, so the upper limit is at most $e+2C(L,S_\mu)$. This uses that $a_0$ may be chosen freely.

If an application prescribes
$a=a_0^l$ with $a_0$ in the common field, the split $a_0=\alpha\beta$ is
still free. Taking $\beta$ from the lemma for $f=-\mu'$ and
$\alpha=a_0/\beta$ makes the two mismatch terms
$\deg(\mu_v-\mu'_v-\log|a_0|_v)^+_v+O_{L,S_\mu}(1)$.

This is optimal up to
$O_{L,S_\mu}(1)$: for arrays $x,y$ of degree zero,
$\deg x^++\deg y^+=\deg x^++\deg(-y)^+\ge\deg(x-y)^+$, and with
$x=\mu-\log|\alpha|$, $y=\mu'+\log|\beta|$ one has
$x-y=\mu-\mu'-\log|a_0|$. In that case
$\deg(\mu_v-\mu'_v-\log|a_0|_v)^+_v\le\deg(\mu_v)^+_v+\deg(\mu'_v)^+_v
+\deg(\log|a_0|_v)^+_v$, using $\deg(-f)^+=\deg f^+$ for arrays of degree
zero. Proposition~\ref{prop:round282} and Corollary~\ref{cor:round282},
applied with the weights $u_y/d$ and with $u'_y/d$, bound the first two
terms, and the last term is the absolute logarithmic height of $a_0$,
which does not depend on $T$ or $\xi$ when $a_0$ does not.

The determinant gives a matching lower bound.

\begin{proposition}\label{prop:detlow282}
In Theorem~\ref{thm:ratio282}, for every nonzero $a$ in the common field,
\[
 \mathfrak h\Big(a^{-1}\bigotimes_{i=1}^lA_i\Big)\ \ge\
 \deg\Big(\sum_{i=1}^l(\mu_{i,v}-\mu'_{i,v})-\log|a|_v\Big)^+_v .
\]
In particular, for $A_i=A$ and every $l\ge1$ and nonzero $a_0$,
$\frac1l\,\mathfrak h(a_0^{-l}A^{\otimes l})\ge
\deg(\mu_v-\mu'_v-\log|a_0|_v)^+_v$.
\end{proposition}

\begin{proof}
By \eqref{eq:ratio282}, $\det T_s=\det D_s\det U_s=\prod_yQ(c_y)^{s_y}$,
since $U_s$ is unipotent and the conjugation by $V_s$ does not change the
determinant. Hence $\det A_i=\prod_yQ_i(c_{i,y})^{u_{i,y}-u'_{i,y}}$, and
$\frac1{d_i}\log|\det A_i|_v=\sum_y\frac{u_{i,y}-u'_{i,y}}{d_i}S_{i,v}(y)
=\mu_{i,v}-\mu'_{i,v}$. Put $B=a^{-1}\bigotimes_iA_i$, of size
$D=\prod_id_i$. Since $\det(A\otimes A')=(\det A)^{d'}(\det A')^{d}$ for
square matrices of sizes $d,d'$, one has
\[
 \det B=a^{-D}\prod_i(\det A_i)^{D/d_i},\qquad
 \frac1D\log|\det B|_v=\sum_i(\mu_{i,v}-\mu'_{i,v})-\log|a|_v.
\]
The full
minors of $\binom{I_D}{B}$ include $1$ and $\det B$, so, as in the proof
of Proposition~\ref{prop:jetlow282}, $D\,\mathfrak h(B)\ge
\deg(\log|\det B|_v)^+_v$. Divide by $D$.
\end{proof}

\paragraph{Exact centring after finite extension.}
The preceding $S$-unit estimate keeps the splitting scalars in $L$.
For a prescribed product $a$ we can remove the error depending on
the unit lattice, even for unequal factors. Write
\[
 B=a^{-1}\bigotimes_{i=1}^l A_i,\qquad
 H_a=\deg\Big(\sum_i(\mu_{i,v}-\mu'_{i,v})-\log|a|_v\Big)^+_v .
\]
Then
\begin{equation*}\tag{\thesection.3a}\label{eq:exactcenter15}
 0\le \mathfrak h(B)-H_a
 \le \sum_i e_i+\log 2+
 \tfrac12\deg\Big(
   \big(\textstyle\sum_i\sigma_{i,v}^2\big)^{1/2}
   +\big(\textstyle\sum_i\sigma'^2_{i,v}\big)^{1/2}\Big)_v .
\end{equation*}
Indeed the lower bound is Proposition~\ref{prop:detlow282}.
For each $i$ adjoin a root $\beta_i$ of
\[
 \beta_i^{d_i}=\prod_y Q_i(c_{i,y})^{-u'_{i,y}} .
\]
The factors $Q_i(c_{i,y})$ are nonzero. By the
definition of the weights, $\log|\beta_i|_{\tilde v}=-\mu'_{i,v}$ at every
embedding $\tilde v$ above $v$. Put $a_2=\prod_i\beta_i$ and $a_1=a/a_2$.
Apply the split form of Theorem~\ref{thm:ratio282} in this finite
extension. The second random sum after the scalar adjustment has
mean zero, and the first has mean
$\sum_i(\mu_{i,v}-\mu'_{i,v})-\log|a|_v$.
The variances are unchanged, so the argument of
Corollary~\ref{cor:center282} gives the upper bound.
Each original embedding has the same number of extensions.
Thus normalized degrees and the absolute graph height are unchanged.
Only the intermediate scalar factors use the extension. In particular
the matrix $B$ and its reduction wherever defined are unchanged.

For $A_i=A$ and $a=a_0^l$ with fixed nonzero $a_0$, put
$h_0=\deg(\mu_v-\mu'_v-\log|a_0|_v)^+_v$. At fixed $T,\xi$,
division by $l$ and passage to the limit give
\[
 h_0\le\liminf_{l\to\infty}\frac{\mathfrak h(a_0^{-l}A^{\otimes l})}{l}
 \le\limsup_{l\to\infty}\frac{\mathfrak h(a_0^{-l}A^{\otimes l})}{l}
 \le h_0+e .
\]
This still requires control of the determinant and jet terms.
For varying data the variance term in \eqref{eq:exactcenter15}
must also be estimated before passing to a joint limit.

\paragraph{A common bound for the variances.}
Use the data of Proposition~\ref{prop:round282} at a single frequency
$\xi$. Allow the $l$ factors to have different phases and jet orders
on the same two finite sets of nodes. Suppose their integer differences
of orders have the form
\[
 r_{i,x}-a_{i,x}
 =T\left(\Re\big(\gamma_i F(gx)\overline{z_\xi(gx)}\big)
              +c_i\varphi(gx)\right)+\epsilon_{i,x},
 \qquad |\gamma_i|,|c_i|\le B_1,\quad |\epsilon_{i,x}|\le B_2 ,
\]
with $c_i$ real. Take the differences and errors to vanish outside
the union of the two test supports, disjoint on the columns from
the second set of nodes. Let $V_l$ denote the term containing
the standard deviations in \eqref{eq:exactcenter15}. Then
\begin{equation*}\tag{\thesection.3b}\label{eq:phasevar15}
 \frac{V_l}{lTD_g}\ll_{\mathcal D,M,B_0}\frac1{\sqrt l}
 \left[B_1(\|F\|_\diamond+\|\varphi\|_\diamond)
       +\frac{B_2(A')^n(1+\log A'+X^n)}{T}\right].
\end{equation*}
Indeed, writing $L_v(x-y)=\mathcal L^{b_0}_v(x-y)$ here, put
\[
 H_v(f,\omega)=\sup_{y\in\mathcal Y}
 \left|\sum_x f(gx)\overline{z_\omega(gx)} L_v(x-y)\right|,
 \qquad E_v=\sup_{y\in\mathcal Y}\sum_{x\text{ in the union}}|L_v(x-y)|.
\]
Both random variables for every factor have absolute value bounded by
\[
 B_1T\big(H_v(F,\xi)+H_v(\varphi,0)\big)+B_2 E_v .
\]
This follows by taking the real part after summation, since
the logarithms are real. The same bound holds for each standard
deviation by the second moment inequality. Each square root of a sum
of $l$ variances therefore contributes at most $\sqrt l$ times this common
bound. Proposition~\ref{prop:offset282} and Theorem~\ref{thm:weighted280}
bound the degrees of the two $H_v$ by the respective norms times
$O_{\mathcal D,M,B_0}(D_g)$. The box estimate in the proof of
Proposition~\ref{prop:round282} bounds $\deg E$ by
$O_{\mathcal D,M,B_0}((A'X)^n(1+\log A'+X^n))$.
Dividing by $lTD_g$ proves \eqref{eq:phasevar15}.

The same estimate applies to the average of the variance terms
when each factor is a direct sum over phases with common bounds
$B_1,B_2$. Distribute the tensor product over the sums and apply
\eqref{eq:exactcenter15} separately to each tuple of phases.
The normalized graph height of a block sum is the dimension-weighted
average of the block heights. Indeed, after permuting rows the graph
basis is block diagonal. Its nonzero maximal minors select exactly
the column count of each block in rows from that block, and factor
as products of block minors up to sign. Both the Euclidean norm and
the finite maximum norm of the minor vector thus multiply.
This argument averages the determinant and jet bounds as well.
It requires a common frequency and the displayed control of the
orders. An aggregate rounding error alone does not give the
pointwise error bound used here.

For example, take the orders of \eqref{eq:orders267} with
$\psi$ also a smooth test, under the shape and level hypotheses
of \eqref{eq:phasevar15}. Suppose $\int\psi>0$ and there is an
active slope. Write $T=N/(w_pD_g)$ and $q_\theta=m/\sum_jR_j$.
The ratio $q_\theta$ is defined and $q_\theta\le2$ after enlarging the excluded
tube and taking the indicated limits. Indeed
$m/N\to(\int\psi)/w>0$ in the iterated limits by \eqref{eq:array263},
and the estimates \eqref{eq:alignorder267} and the line sum bound
immediately following it give
\[
 \left|\sum_jR_j-m\right|\le(\lambda+\delta/w_p)N+O_p(1)
\]
with $\lambda,\delta$ arbitrarily small. Use proportional rescaling
and rounding as in \eqref{eq:balance267}. By injectivity on the box,
at each node the difference $r_j-a_j$ is
\[
 T\left(\Re(q_\theta\overline\theta\kappa(gx)
           \overline{z_\xi(gx)})+(q_\theta-1)\psi(gx)\right)+O_p(1)
\]
by \eqref{eq:round260}. Thus \eqref{eq:phasevar15} applies with
$F=\kappa$, $\varphi=\psi$ and $B_1=2$. The $O_p(1)$ error disappears
after division by $T$ at fixed prime. Since $w_p\to w>0$, the
variance contribution divided by $lN$ is consequently
$O(l^{-1/2})$ in these iterated limits, uniformly over the phase
tuples at each permitted frequency. If $\psi=0$ then $m=0$ and
the diagonal logarithms vanish identically.

\paragraph{The determinant after averaging the phases.}
For the direct sums in \eqref{eq:amix283}, let $\tau_i$ be independent
uniform choices from $\theta_i\{\zeta^k:k\in\mathbb F_p\}$ and put
\[
 D_{i,v}(\tau_i)=\mu_{i,v}(\tau_i)-\mu'_{i,v}(\tau_i),\qquad
 M_v=\sum_i\mathbb E D_{i,v}(\tau_i)-\log|a|_v .
\]
Every tuple has the same block dimension. Denote by $\overline H_a$
the average of $H_a$ in \eqref{eq:exactcenter15} over these tuples.
Then
\begin{equation*}\tag{\thesection.3c}\label{eq:phaseavg15}
 0\le\overline H_a-\deg(M_v)^+_v
 \le \tfrac12\deg\Big(\textstyle\sum_i
           \operatorname{Var}D_{i,v}(\tau_i)\Big)^{1/2}_v .
\end{equation*}
Indeed, for the random sum $Z=\sum_i D_{i,v}(\tau_i)-\log|a|_v$
at each embedding, convexity gives the lower bound and
$2(\mathbb E Z^+-(\mathbb EZ)^+)=\mathbb E|Z|-|\mathbb EZ|
\le\mathbb E|Z-\mathbb EZ|$ gives the upper bound by independence
and Cauchy--Schwarz. If the common majorant in the proof of
\eqref{eq:phasevar15} is $G_v$, then $|D_{i,v}|\le 2G_v$.
Thus the upper error is at most $\sqrt l\deg G$, with the same
normalized estimate as in \eqref{eq:phasevar15}.

The mean in \eqref{eq:phaseavg15} can retain a mixed term.
To compute it, suppress $i$, take $b_0=0$, and write
\[
 K_x=\kappa(gx)\overline{z_\xi(gx)},\qquad
 L_y=\nu(gy)\overline{z_\xi(gy)},\qquad
 P=\sum_x\psi(gx),\qquad B=\sum_y\beta(gy).
\]
Assume $P,B>0$. Put $h=\sum_x K_x/P$, $k=\sum_y L_y/B$,
$K_x^0=K_x-h\psi(gx)$ and $L_y^0=L_y-k\beta(gy)$.
Suppose $|h|,|k|<1$. For the proportional rescaling just used,
at fixed prime and fixed arithmetic nodes, as $N\to\infty$,
\[
 \frac{r_x-a_x}{T}=
 \frac{\Re(\overline\tau K_x^0)}{1+\Re(\overline\tau h)}+o(1),
 \qquad
 \frac{u_y-u'_y}{T}=
 \frac{\Re(\overline\tau L_y^0)}{1+\Re(\overline\tau k)}+o(1).
\]
Indeed $m/T\to P$ and $d/T\to B$. Divide each modulated array
by its total, multiply by its prescribed mass and subtract the
flat array. Each rounding contributes $O_p(1)/T$.
Since $D_v=d^{-1}\sum_{x,y}(r_x-a_x)(u_y-u'_y)
\log|\lambda(x-y)|_v$,
\[
 \lim_{N\to\infty}\frac{\mathbb E D_v}T=\frac1B\sum_{x,y}
 \mathbb E\bigg[\frac{\Re(\overline\tau K_x^0)}{1+\Re(\overline\tau h)}\,
 \frac{\Re(\overline\tau L_y^0)}{1+\Re(\overline\tau k)}\bigg]
 \log|\lambda(x-y)|_v .
\]
In particular, if $h=k=0$
and $p>2$, this limit is
\[
 \frac1{2B}\sum_{x,y}\Re(K_x\overline{L_y})\log|\lambda(x-y)|_v .
\]
The terms in $\tau^2$ and $\overline\tau^2$ vanish by summing
the geometric progression. For instance, at the level of these
finite arrays take two nodes on each side, with respective root
values $0,1$ and $2,3$, all flat weights one and both modulation
lists $(1,-1)$. The mean at the real embedding is
$\tfrac14\log(4/3)$. Thus phase averaging alone cannot discard
the determinant contribution even for exactly balanced modulations.

\subsection{Matching all first-lattice graphs at the prescribed place}
\label{sec:match283}

\sectionopening{In this subsection, we use the orders of Subsection~\ref{sec:align267} at the nodes of the two disjoint arrays, with $\lambda$ chosen as in Subsection~\ref{sec:generic277} and $b_0=0$, to form the automorphisms $A^L_{\theta,\xi}$ of Subsection~\ref{sec:ratio282}. After one conjugation independent of $\theta$ and $\xi$, their reductions at the chosen place above $p$ are close to the graphs of the automorphisms $A_{\theta,\xi}$ (Proposition~\ref{prop:match283}), so the tensor products \eqref{eq:amix283} may replace the comparison graph in Theorem~\ref{thm:global269} and Proposition~\ref{prop:sparse272} (Corollary~\ref{cor:match283}).}

Take the data of
Subsection~\ref{sec:align267}, with $d$ now
the single-line width previously
called $n$. Use all rational nodes
in the common fixed compact
supports, partitioned into
$\mathcal X,\mathcal Y$ for the
two disjoint arrays. More precisely
use the nonzero nodes of $\psi(gx)$
and $\beta(gy)$. For large $p$
the node index $j$ identifies
each node uniquely on their union
(see the injectivity statement following \eqref{eq:pair234} in
Subsection~\ref{sec:dual234}).

Choose $\lambda$ by
Subsection~\ref{sec:generic277} for the
eigenrow $a(x)$ with $X^n=D_g$.
Use $b_0=0$ in Subsection~\ref{sec:ratio282}.
At the chosen embedding above $p$
one then has
\begin{equation}\label{eq:roots283}
    \lambda(x)-[a(x)]\in p\mathcal O
        \qquad(x\in\mathcal X\cup\mathcal Y)
\end{equation}
with $\mathcal O$ the local
valuation ring. We use
$v_p(\lambda(x)-[a(x)])\ge1$ in
\eqref{eq:roots283}, even in a
ramified extension. Indeed the
integer lift agrees with the
eigenrow modulo the degree-one
unramified place of the fixed
field, after exclusion of its
finitely many ramified primes.
The source denominators are
prime to $p$.

Work over $E=\mathcal O/p^D$,
with lengths normalized so that a free $E$-module of rank $r$ has
length $r$, as in Subsection~\ref{sec:valuation142}. All earlier finite
calculations can be performed
directly over this ring. Indeed $\mathcal O/p^D$ is free of finite rank
over the coefficient ring of Subsection~\ref{sec:line266}; base change commutes
with sums and intersections of submodules and preserves normalized
lengths, so Lemmas~\ref{lem:change266}, \ref{lem:align266} and
\eqref{eq:global269} hold after base change with the same bounds.

For every phase and $\xi$ use
the orders $a_j,r_j,u_j,b^0_j$
of Subsection~\ref{sec:align267}, indexed
by nodes, for $a,r,u,u'$ in
\eqref{eq:ratio282}.
Denote that number-field
automorphism by $A^L_{\theta,\xi}$.
Both it and its inverse are
integral at the chosen embedding.
Indeed the change between monomials
and the Newton basis is unit
triangular over $\mathcal O$,
since the lifts of the eigenrow are integral
on integer columns. Differences
of roots at distinct nodes are
units by \eqref{eq:roots283}.
The jet matrices are invertible
over $\mathcal O$ by comaximality,
and the diagonal factors and
all power-series divisions use
units. Denote reduction by a bar.

Since the four modules are free over $\mathcal O$ and the decompositions
\eqref{eq:split266} hold over $\mathcal O$ by comaximality, the graph of
$\overline{A^L_{\theta,\xi}}$ is the relation \eqref{eq:relation266} over
$E$ formed with the roots $\lambda(x)\bmod p^D$.

\begin{proposition}\label{prop:match283}
There exists $W\in\mathrm{GL}_d(E)$
independent of $\theta,\xi$ such that
\begin{align}
 &\Delta\big(
    {\rm graph}(W A_{\theta,\xi} W^{-1}),
    {\rm graph}(\overline{A^L_{\theta,\xi}})\big)       \notag\\
 &\hspace{18mm}\le (D-1)
                    (5|\mathcal X|+2|\mathcal Y|).
                                                        \label{eq:match283}
\end{align}
Here $A_{\theta,\xi}$ on the left
uses the original integer-root
coordinates of Subsection~\ref{sec:align267}.
\end{proposition}
\begin{proof}
\proofstep{Replacing the roots}
For any one divisibility space,
replacing the roots by their
partners in \eqref{eq:roots283}
changes $\Delta$ by at most $D-1$
per active node. Indeed, at a
new root with order $h$ the
old product times an integral
polynomial has Taylor coefficient
of order $j<h$ in $p^{h-j}E$.
This follows by expanding the
old factor about the new root.
The sum of the possible coefficient
lengths is at most
$\sum_{i=1}^{D-1}(1-i/D)=(D-1)/2$
per node. Thus the same bound
per node applies to the directed
loss. Both spaces are free of
the same rank by monic division,
so the two directed losses agree.
Lemma~\ref{lem:change266} now
bounds the distance of the two
relations in the ambient pair
of polynomial spaces by
$(D-1)(3|\mathcal X|+2|\mathcal Y|)$.

\proofstep{The flat coordinates}
The two flat spaces of multiples
of the respective degree-$m$
products admit an isomorphism
fixing their intersection, by the
argument of Lemma~\ref{lem:align266}.
It uses only freeness and equal
rank of the two spaces. Apply
this isomorphism on both coordinates
of the integer-root graph, with an
additional error of at most
$2(D-1)|\mathcal X|$ by that
lemma's proof. In the two flat
bases the isomorphism is $W$.
All its choices involve only
the flat orders and the fixed
roots. This proves \eqref{eq:match283}.
\end{proof}

\begin{corollary}\label{cor:match283}
In Theorem~\ref{thm:global269} one
may use, as the comparison graph,
the reduction of
\begin{equation}\label{eq:amix283}
  \mathcal A^L_\xi=
     \bigotimes_{i=1}^l
       \left(\bigoplus_{k\in\mathbb F_p}
                       A^L_{\theta_i\zeta^k,\xi}\right).
\end{equation}
Use the same constant conjugation
by $(\bigoplus_k W)^{\otimes l}$
on the section matrix for every
$\xi$. Its twisted section estimate
is unchanged. The same replacement
applies in Proposition~\ref{prop:sparse272}.
\end{corollary}
\begin{proof}
\proofstep{Distances under direct sums and tensor products}
For endomorphisms $A,B$ the intersection of their graphs
corresponds to $\ker(A-B)$. Hence
\[
 \Delta({\rm graph}(A),{\rm graph}(B))=2\ell(\operatorname{im}(A-B)).
\]
Distances therefore add under direct sums. For automorphisms
on free factors of ranks $d_i$, put $d_*=\prod_i d_i$. Then
\[
 \frac{\ell(\operatorname{im}(\bigotimes_i A_i-\bigotimes_i B_i))}{d_*}
 \le\sum_i\frac{\ell(\operatorname{im}(A_i-B_i))}{d_i}.
\]
Indeed telescope the difference. In the term containing $A_i-B_i$,
the automorphisms in the other factors may be removed
without changing the image length.
Tensoring by an identity multiplies
that length by its rank.
\proofstep{The error in \eqref{eq:global269}}
The additional error in
\eqref{eq:global269} is consequently
at most, after division by $d_*L$ with $d_*=(pd)^l$ the domain rank in
\eqref{eq:global269},
\[
           l(D-1)(5|\mathcal X|+2|\mathcal Y|)/d ,
\]
since extension by the free
$E$-module $E[c]/\Gamma$ multiplies
all lengths by its rank.
At fixed sufficiently large $p$
the two sets of nodes are fixed,
$d/N\to b_p/w_p>0$, and $D/N\to0$.
Use half the desired tolerance
for the original comparison.

\proofstep{The section matrix}
Finally a constant invertible matrix
preserves every polynomial cutoff
and commutes with the scalar twist.
It also commutes with specialization
of a graph by applying it to both
coordinates before reduction.
This proves the claims about the
section matrix.
\end{proof}

\begin{proposition}[Scalar adjustment at one chosen place]\label{prop:adjust15}
Fix the data of Corollary~\ref{cor:match283}, including the depth
$D\ge1$ and a frequency $\xi$. For every $\epsilon>0$, after a finite
extension one may replace each factor $A^L_{\tau,\xi}$ in
\eqref{eq:amix283} by $a_{\tau}^{-1}A^L_{\tau,\xi}$ with
$a_{\tau}\equiv1\bmod p^D$ at the chosen embedding. The reduction
of the entire matrix is unchanged, and the determinant term $H_a$
in \eqref{eq:exactcenter15} is at most $\epsilon$ for every tuple
of phases, with $a$ the product of its scalars.
\end{proposition}
\begin{proof}
For a factor $A$ of size $d$ choose a $d$-th root $\delta$ of
$\det A$ in $\overline{\Q}_p$. This is an algebraic number and a
unit at the chosen place since both $A$ and its inverse are integral
there. Work in the completion of the enlarged number field at that
place. The image of $\delta$ in the finite unit group modulo $p^D$
has finite order $r$. Take arbitrarily large positive integers
$n\equiv1\bmod pr$. There is a root $b$ of $Z^n-\delta$ with
$b\equiv\delta\bmod p^D$. Indeed, $p^D\mid\delta^n-\delta$ and $n\delta^{n-1}$ is a unit. Put
$b^{(0)}=\delta$ and
\[
 b^{(k+1)}=b^{(k)}-\frac{(b^{(k)})^n-\delta}{n(b^{(k)})^{n-1}}
 \qquad(k\ge0).
\]
Taylor expansion gives
$v_p((b^{(k+1)})^n-\delta)\ge2v_p((b^{(k)})^n-\delta)$, and
$n(b^{(k+1)})^{n-1}$ remains a unit. Completeness gives the root
$b=\lim_kb^{(k)}$,
which is algebraic since it satisfies the polynomial.

Put $a_\tau=\delta/b$. This unit is congruent to one as required.
At every embedding $v$ of a common extension, the determinant
identity of Proposition~\ref{prop:detlow282} gives
\[
 \mu_v-\mu'_v-\log|a_\tau|_v
   =\log|b|_v=\frac1n\log|\delta|_v .
\]
Therefore $\deg(\mu_v-\mu'_v-\log|a_\tau|_v)^+_v=h(\delta)/n$, with $h$
the absolute logarithmic height. Choose $n$ with $h(\delta)/n\le
\epsilon/l$ for each of the finitely many factors. Take the compositum
inside $\overline{\Q}_p$ and add the inequalities using subadditivity
of the positive part. This proves the bound simultaneously for all
tuples. Reduction commutes with these direct sums and tensor products,
and extension of the local coefficient ring preserves the normalized
lengths as above.
\end{proof}

Thus the height of the adjusted matrix is bounded by the average
of the jet and variance terms of \eqref{eq:exactcenter15} plus
$\log 2+\epsilon$, by the block calculation following
\eqref{eq:phasevar15}. This adjustment changes the graphs in
characteristic zero. It preserves their reductions at the selected
place, without asserting preservation of intersections with other
field subspaces or imposing a bound on the extension degree.

\begin{corollary}[Height of a lift of the coordinate change]\label{cor:liftW15}
For every $\epsilon>0$ the matrix $W\in\mathrm{GL}_d(E)$ in
Proposition~\ref{prop:match283} has a lift $\widehat W$ over a finite
extension at the chosen embedding with
\[
 \mathfrak h(\widehat W)=\mathfrak h(\widehat W^{-1})
 \le \tfrac12\log(1+4d)+\epsilon .
\]
The same lift works for every frequency and phase using that $W$.
\end{corollary}
\begin{proof}
For each entry choose a representative $t$ integral at the chosen
place in the number field, using density in its completion.
If $t$ is a unit put $c=0$, and otherwise put $c=1$, so that
$\delta=t+c$ is a unit. The root construction in
Proposition~\ref{prop:adjust15} gives $b\equiv\delta\bmod p^D$
with $h(b)\le\epsilon/d$.
Use the entries $b_{ij}-c_{ij}$ in a common finite extension.
The determinant is a unit at the chosen place because its reduction
is invertible.

At an infinite embedding the Euclidean norm of column $j$ of the
graph basis $\binom{I_d}{\widehat W}$ is at most
$\sqrt{1+4d}\prod_i\max(1,|b_{ij}|_v)$.
The norm of its exterior product of columns is at most the product
of these bounds by orthogonalization. At a finite embedding each
maximal minor is bounded by $\prod_{i,j}\max(1,|b_{ij}|_v)$ by the
ultrametric inequality. Summing the logarithms with normalized
weights and dividing by $d$ proves the estimate, since
$\sum_{i,j}h(b_{ij})\le d\epsilon$.
Interchanging the two coordinate blocks identifies the graph of the
inverse with the original graph and preserves the height.
\end{proof}

\begin{remark}[Height and the signed estimate]
The height estimate for $\widehat W$ concerns a lift at one place.
The simultaneous lifting in Corollary~\ref{cor:match283} requires
height control compatible with the signed estimate. Theorem~B
uses (H2) directly in (I4). Theorem~A(d) instead applies (I1),
the first matching of (I2) and Proposition~\ref{prop:input}
through Corollary~\ref{cor:pairline}.
\end{remark}
\phantomsection

\par\medskip

\noindent\begin{minipage}{\linewidth}
\small
Department of Mathematics, Purdue University, West Lafayette, IN, 47907, USA
\par\smallskip
\href{mailto:liu2053@purdue.edu}{\texttt{liu2053@purdue.edu}}
\end{minipage}
\end{document}